\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,margin=.75in,headheight=20pt]{geometry}
\usepackage[X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{longtable}
\usepackage{pdflscape}
\usepackage{tikz}
\usepackage{pict2e}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume III (1866): Analysis, original Latin and German text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}

\input{glyphtounicode}
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/taurus}{2649}
\pdfglyphtounicode{tfm:wasy5/virgo}{264D}
\pdfglyphtounicode{tfm:wasy5/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/taurus}{2649}
\pdfglyphtounicode{tfm:wasy6/virgo}{264D}
\pdfglyphtounicode{tfm:wasy6/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/taurus}{2649}
\pdfglyphtounicode{tfm:wasy7/virgo}{264D}
\pdfglyphtounicode{tfm:wasy7/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/taurus}{2649}
\pdfglyphtounicode{tfm:wasy8/virgo}{264D}
\pdfglyphtounicode{tfm:wasy8/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/taurus}{2649}
\pdfglyphtounicode{tfm:wasy9/virgo}{264D}
\pdfglyphtounicode{tfm:wasy9/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/taurus}{2649}
\pdfglyphtounicode{tfm:wasy10/virgo}{264D}
\pdfglyphtounicode{tfm:wasy10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasyb10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasyb10/descnode}{260B}
\pdfglyphtounicode{tfm:wasyb10/opposition}{260D}
\pdfglyphtounicode{tfm:wasyb10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasyb10/earth}{2641}
\pdfglyphtounicode{tfm:wasyb10/mercury}{263F}
\pdfglyphtounicode{tfm:wasyb10/taurus}{2649}
\pdfglyphtounicode{tfm:wasyb10/virgo}{264D}
\pdfglyphtounicode{tfm:wasyb10/aquarius}{2652}
\pdfglyphtounicode{tfm:wasyb10/rightmoon}{263D}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume III\par}
\vspace{0.6em}
{\large G\"ottingen, 1866\par}
\vspace{2em}
{\large Analysis: the doctoral dissertation and the later proofs\\ of the fundamental theorem of algebra, the infinite series,\\ the papers on approximation and attraction, the manuscript papers\\ on interpolation, the arithmetic-geometric mean and elliptic functions\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable figures: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode. This one-document form: Claude Opus 5.5 (Anthropic), effort max; assembled from the corrected sources by Claude Fable 5.2 (Anthropic), effort max.\par\medskip
Gauss's text and Schering's editorial matter are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{Demonstratio nova theorematis}{orig-first-paper}
\DepositEntry{0}{Demonstratio nova altera}{orig-second-paper}
\DepositEntry{0}{Demonstratio tertia}{orig-third-paper}
\DepositEntry{0}{Beweis eines algebraischen Lehrsatzes}{orig-fourth-paper}
\DepositEntry{0}{Beiträge zur Theorie der algebraischen Gleichungen}{orig-fifth-paper}
\DepositEntry{0}{Anzeigen}{orig-anzeigen}
\DepositEntry{0}{Disquisitiones generales circa seriem infinitam}{orig-sixth-paper}
\DepositEntry{0}{Methodus nova integralium valores per approximationem inveniendi}{orig-seventh-paper}
\DepositEntry{0}{ANZEIGEN.}{orig-anzeigen206}
\DepositEntry{0}{DETERMINATIO SERIEI NOSTRAE PER AEQUATIONEM DIFFERENTIALEM SECUNDI ORDINIS.}{orig-nachlass216}
\DepositEntry{0}{Bemerkungen}{orig-nachlass-bemerkungen}
\DepositEntry{0}{Anzeigen. 1815 Juli 1.}{orig-anzeige-1815-pfaff}
\DepositEntry{0}{Bemerkungen über Logarithmentafeln}{orig-logarithmentafeln}
\DepositEntry{0}{Theoria interpolationis methodo nova tractata}{orig-interpolation-nachlass}
\DepositEntry{0}{Bemerkungen zur Interpolation}{orig-interpolation-bemerkungen}
\DepositEntry{0}{Determinatio attractionis}{orig-attraction-title}
\DepositEntry{0}{ANZEIGE. DETERMINATIO ATTRACTIONIS}{orig-work-native366}
\DepositEntry{0}{ARITHMETISCH GEOMETRISCHES MITTEL}{orig-work-native370}
\DepositEntry{0}{PARS II. DE FUNCTIONIBUS TRANSSCENDENTIBUS}{orig-agm-pars2}
\DepositEntry{0}{FORTSETZUNG DER UNTERSUCHUNGEN ÜBER DAS ARITHMETISCH GEOMETRISCHE MITTEL}{orig-agm-fortsetzung}
\DepositEntry{0}{Elegantiores integralis proprietates}{orig-lemniscatic-i}
\DepositEntry{0}{Einige neue Formeln die Lemniscatischen Functionen betreffend}{orig-lemn-new-formulas}
\DepositEntry{0}{De curva lemniscata}{orig-de-curva-lemniscata}
\DepositEntry{0}{Sammlung von Rechnungen}{orig-sammlung-rechnungen}
\DepositEntry{0}{Varia imprimis de integrali}{orig-transscendentes-i}
\DepositEntry{0}{Zur Theorie der transscendenten Functionen}{orig-transscendentes-ii}
\DepositEntry{0}{Zur Theorie der neuen Transscendenten III}{orig-transscendentes-iii}
\DepositEntry{0}{Hundert Theoreme über die neuen Transscendenten IV}{orig-transscendentes-iv}
\DepositEntry{0}{Zur Theorie der neuen Transscendenten V}{orig-transscendentes-v}
\DepositEntry{0}{Pentagramma mirificum}{orig-pentagramma}
\DepositEntry{0}{Bemerkungen}{orig-final-bemerkungen}
\DepositEntry{0}{Inhalt}{orig-original-inhalt}
\DepositEntry{0}{Druckvermerk}{orig-original-colophon}
\DepositEntry{0}{References}{orig-editorial-references}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Another New Proof}{en-second-paper}
\DepositEntry{0}{Third Proof}{en-third-paper}
\DepositEntry{0}{Proof of an Algebraic Theorem}{en-fourth-paper}
\DepositEntry{0}{Contributions to the Theory of Algebraic Equations}{en-fifth-paper}
\DepositEntry{0}{Reviews}{en-anzeigen}
\DepositEntry{0}{General Investigations of the Infinite Series}{en-sixth-paper}
\DepositEntry{0}{A New Method for Finding the Values of Integrals by Approximation}{en-seventh-paper}
\DepositEntry{0}{Reviews.}{en-anzeigen206}
\DepositEntry{0}{DETERMINATION OF OUR SERIES BY A DIFFERENTIAL EQUATION OF THE SECOND ORDER.}{en-nachlass216}
\DepositEntry{0}{Remarks}{en-nachlass-bemerkungen}
\DepositEntry{0}{Reviews. 1815 July 1.}{en-anzeige-1815-pfaff}
\DepositEntry{0}{Remarks on logarithm tables}{en-logarithmentafeln}
\DepositEntry{0}{Theory of interpolation treated by a new method}{en-interpolation-nachlass}
\DepositEntry{0}{Remarks on Interpolation}{en-interpolation-bemerkungen}
\DepositEntry{0}{Determination of Attraction}{en-attraction-title}
\DepositEntry{0}{REVIEW. DETERMINATION OF ATTRACTION}{en-work-native366}
\DepositEntry{0}{ARITHMETIC–GEOMETRIC MEAN}{en-work-native370}
\DepositEntry{0}{PART II. TRANSCENDENTAL FUNCTIONS}{en-agm-pars2}
\DepositEntry{0}{CONTINUATION OF THE INVESTIGATIONS ON THE ARITHMETIC–GEOMETRIC MEAN}{en-agm-fortsetzung}
\DepositEntry{0}{More elegant properties of the integral}{en-lemniscatic-i}
\DepositEntry{0}{Some New Formulas Concerning Lemniscatic Functions}{en-lemn-new-formulas}
\DepositEntry{0}{On the Lemniscate}{en-de-curva-lemniscata}
\DepositEntry{0}{Collection of Calculations}{en-sammlung-rechnungen}
\DepositEntry{0}{Miscellaneous topics, chiefly on the integral}{en-transscendentes-i}
\DepositEntry{0}{Concerning the theory of transcendental functions}{en-transscendentes-ii}
\DepositEntry{0}{Concerning the Theory of the New Transcendental Functions III}{en-transscendentes-iii}
\DepositEntry{0}{One Hundred Theorems on the New Transcendental Functions IV}{en-transscendentes-iv}
\DepositEntry{0}{Concerning the Theory of the New Transcendental Functions V}{en-transscendentes-v}
\DepositEntry{0}{The Wonderful Pentagram}{en-pentagramma}
\DepositEntry{0}{Remarks}{en-final-bemerkungen}
\DepositEntry{0}{Contents}{en-original-inhalt}
\DepositEntry{0}{Printer’s Imprint}{en-original-colophon}
\DepositEntry{0}{References}{en-editorial-references}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Ein weiterer neuer Beweis}{de-second-paper}
\DepositEntry{0}{Dritter Beweis}{de-third-paper}
\DepositEntry{0}{Beweis eines algebraischen Lehrsatzes}{de-fourth-paper}
\DepositEntry{0}{Beiträge zur Theorie der algebraischen Gleichungen}{de-fifth-paper}
\DepositEntry{0}{Anzeigen}{de-anzeigen}
\DepositEntry{0}{Allgemeine Untersuchungen über die unendliche Reihe}{de-sixth-paper}
\DepositEntry{0}{Neue Methode zur näherungsweisen Bestimmung der Werte von Integralen}{de-seventh-paper}
\DepositEntry{0}{ANZEIGEN.}{de-anzeigen206}
\DepositEntry{0}{BESTIMMUNG UNSERER REIHE DURCH EINE DIFFERENTIALGLEICHUNG ZWEITER ORDNUNG.}{de-nachlass216}
\DepositEntry{0}{Bemerkungen}{de-nachlass-bemerkungen}
\DepositEntry{0}{Anzeigen. 1815 Juli 1.}{de-anzeige-1815-pfaff}
\DepositEntry{0}{Bemerkungen über Logarithmentafeln}{de-logarithmentafeln}
\DepositEntry{0}{Theorie der Interpolation nach einer neuen Methode behandelt}{de-interpolation-nachlass}
\DepositEntry{0}{Bemerkungen zur Interpolation}{de-interpolation-bemerkungen}
\DepositEntry{0}{Bestimmung der Anziehung}{de-attraction-title}
\DepositEntry{0}{ANZEIGE. BESTIMMUNG DER ANZIEHUNG}{de-work-native366}
\DepositEntry{0}{ARITHMETISCH-GEOMETRISCHES MITTEL}{de-work-native370}
\DepositEntry{0}{TEIL II. TRANSZENDENTE FUNKTIONEN}{de-agm-pars2}
\DepositEntry{0}{FORTSETZUNG DER UNTERSUCHUNGEN ÜBER DAS ARITHMETISCH-GEOMETRISCHE MITTEL}{de-agm-fortsetzung}
\DepositEntry{0}{Elegantere Eigenschaften des Integrals}{de-lemniscatic-i}
\DepositEntry{0}{Einige neue Formeln zu den lemniskatischen Funktionen}{de-lemn-new-formulas}
\DepositEntry{0}{Über die Lemniskate}{de-de-curva-lemniscata}
\DepositEntry{0}{Sammlung von Rechnungen}{de-sammlung-rechnungen}
\DepositEntry{0}{Verschiedenes, vor allem über das Integral}{de-transscendentes-i}
\DepositEntry{0}{Zur Theorie der transzendenten Funktionen}{de-transscendentes-ii}
\DepositEntry{0}{Zur Theorie der neuen Transzendenten III}{de-transscendentes-iii}
\DepositEntry{0}{Hundert Sätze über die neuen Transzendenten IV}{de-transscendentes-iv}
\DepositEntry{0}{Zur Theorie der neuen Transzendenten V}{de-transscendentes-v}
\DepositEntry{0}{Das wunderbare Pentagramm}{de-pentagramma}
\DepositEntry{0}{Bemerkungen}{de-final-bemerkungen}
\DepositEntry{0}{Inhalt}{de-original-inhalt}
\DepositEntry{0}{Druckvermerk}{de-original-colophon}
\DepositEntry{0}{Literaturverzeichnis}{de-editorial-references}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~III of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~III}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1866; edited by Ernst Schering) holds Gauss's writings on analysis: the doctoral dissertation of 1799 and his later proofs of the fundamental theorem of algebra; the \emph{Disquisitiones generales circa seriem infinitam} and its continuation from the Nachlass; the papers on approximate integration, on the attraction of a planetary orbit and on algebraic equations; his notices and reviews; the manuscript papers on interpolation, on the arithmetic-geometric mean and on the lemniscatic and elliptic functions; his remarks on logarithm tables; and the editor's remarks. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1866 volume at the G\"ottinger Digitalisierungszentrum, PPN235999628 (\url{https://gdz.sub.uni-goettingen.de/id/PPN235999628}).

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max (October--November 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item the second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode (12--14 December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on one page size, with the editions' words unchanged. It was assembled from the corrected sources by Claude Fable~5.2 (Anthropic) at effort max, 15~December 2026.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan in November 2026. In December 2026 the 64 places of this volume that the first pass had marked as doubtful were checked against the scans a second time, each change with an independent second reading, and damaged print was settled from a second copy where one exists (GPT-6 Astra (OpenAI), ChatGPT Pro mode, 12--14 December 2026). Not every page was read a second time. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and Schering's editorial matter are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small DEMONSTRATIO NOVA THEOREMATIS}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{first-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\GaussNewcommand{\SecondArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{second-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\ThirdArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{third-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\FifthArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{fifth-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\SixthArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{sixth-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\SeventhArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{seventh-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\InterpolationArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{interpolation-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\AttractionArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{attraction-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\AGMArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{agm-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\expandafter\def\csname HistoricalNoteText27\endcsname{Signa derivationis explicantur in \textit{Disquisitionibus Arithmeticis} art. 162.}
\expandafter\def\csname HistoricalNoteText28\endcsname{\(L\) et \(N\) hic sunt vel utraque \(=0\) (quando \(n\) impar), vel resp. terminis \(\frac12n^{\mathrm{tis}},\ \frac12n+1^{\mathrm{tis}}\) seriei
\(1,\ A,\ B,\ C,\ D,\ E\) etc. aequales.}
\expandafter\def\csname HistoricalNoteText29\endcsname{Ceterum ex praecedd. sponte sequitur, si plures expressiones tales
$\frac{\alpha}{\surd(\beta+\gamma\cos\varphi)}$ ita comparatae sint, ut ipsarum
valores extremi aequales sint: terminos constantes ex ipsarum evolutione prodeuntes necessario aequales fieri, etiamsi omnes reliqui coëfficientes valde discrepent.}
\GaussNewcommand{\HistoricalNoteDouble}[1]{\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{\csname HistoricalNoteText#1\endcsname}\endgroup}
\expandafter\def\csname HistoricalNoteText30\endcsname{et perinde
\(\dfrac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}=4\dfrac{x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}}{x^{\prime}x^{\prime}-y^{\prime}y^{\prime}},\quad
\dfrac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}=4\dfrac{x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}}{x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}}\) etc.}
\GaussNewcommand{\slemn}{\operatorname{sin\,lemn}}
\GaussNewcommand{\clemn}{\operatorname{cos\,lemn}}
\GaussNewcommand{\LemnArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{lemn-i-art-#1}\centerline{\textbf{[#1.]}}\nobreak\smallskip}
\GaussNewcommand{\CurvaArticle}[2]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{lemn-ii-art-#1}\centerline{#2}\nobreak\smallskip}
\GaussNewcommand{\GaussIIITranscriptionDigits}[1]{\text{\ttfamily #1}}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\expandafter\def\csname HistoricalNoteText1\endcsname{Sub quantitate imaginaria hic semper intelligo quantitatem in forma $a+b\sqrt{-1}$ contentam, quamdiu $b$ non est $=0$. In hoc sensu expressio illa semper ab omnibus geometris primae notae accepta est, neque audiendos censeo, qui quantitatem $a+b\sqrt{-1}$ in eo solo casu imaginaria vocare voluerunt ubi $a=0$,
impossibilem vero quando non sit $a=0$, quum haec distinctio neque necessaria sit neque ullius utilitatis. ---
Si quantitates imaginariae omnino in analysi retineri debent (quod pluribus rationibus consultius videtur, quam
ipsas abolere, modo satis solide stabiliantur): necessario tamquam aeque possibiles ac reales spectandae sunt;
quamobrem reales et imaginarias sub denominatione communi \textit{quantitatum possibilium} complecti mallem: contra, \textit{impossibilem} dicerem quantitatem, quae conditionibus satisfacere debeat, quibus ne imaginariis quidem
concessis satisfieri potest, attamen ita, ut \textit{phrasis} haec idem significet ac si dicas, talem quantitatem in toto
magnitudinum ambitu non dari. Hinc vero genus peculiare quantitatum formare, neutiquam concederem.
Quodsi quis dicat, triangulum rectilineum aequilaterum rectangulum impossibile esse, nemo erit qui neget.
At si tale triangulum impossibile tamquam novum triangulorum genus contemplari, aliasque triangulorum proprietates ad illud applicare voluerit, ecquis risum teneat? Hoc esset verbis ludere seu potius abuti. --- Quamvis vero etiam summi mathematici saepius veritates, quae quantitatum ad quas spectant possibilitatem manifeste supponunt, ad tales quoque applicaverint quarum possibilitas adhuc dubia erat; neque abnuerim, huiusmodi licentias plerumque ad solam formam et quasi velamen ratiociniorum pertinere, quod veri geometrae
acies mox penetrare possit: tamen consultius, scientiaeque, quae tamquam perfectissimum claritatis et certitudinis exemplar merito celebratur, sublimitate magis dignum videtur, tales libertates aut omnino proscribere,
aut saltem parcius neque alias ipsis uti, nisi ubi etiam minus exercitati perspicere valeant, rem etiam absque
illarum subsidio etsi forsan minus breviter tamen aeque rigorose absolvi potuisse. --- Ceterum haud negaverim,
ea quae hic contra impossibilium abusum dixi, quodam respectu etiam contra imaginarias obiici posse: sed harum vindicationem nec non totius huius rei expositionem uberiorem ad aliam occasionem mihi reservo.}
\expandafter\def\csname HistoricalNoteText2\endcsname{Observare convenit, ill. \textsc{d'Alembert} in sua huius demonstrationis expositione considerationes geometricas adhibuisse, atque $X$ tamquam abscissam, $x$ tamquam ordinatam curvae spectavisse (secundum morem
omnium geometrarum primae huius saeculi partis, apud quos notio functionum minus usitata erat). Quia vero
omnia ipsius ratiocinia, si ad ipsorum essentiam solam respicis, nullis principiis geometricis, sed pure analyticis innituntur, et curvae imaginariae, ordinataeque imaginariae expressiones duriores esse lectoremque hodiernum facilius offendere posse videntur, formam repraesentationis mere analyticam hic adhibere malui. Hanc
annotationem ideo adieci, ne quis demonstrationem \textsc{d'Alembertianam} ipsam cum hac succincta expositione comparans aliquid essentiale immutatum esse suspicetur.}
\expandafter\def\csname HistoricalNoteText3\endcsname{Hacce occasione obiter adnoto, ex harum serierum numero plurimas esse, quae primo aspectu maxime
convergentes videantur, e. g. ad maximam partem eas, quibus ill. \textsc{Euler} in parte poster. \textit{Inst. Calc. Diff.}
Cap. VI. ad summam aliarum serierum quam proxime assignandam utitur p. 441--474 (reliquae enim series
p. 475--478 revera convergere possunt), quod, quantum scio, a nemine hucusque observatum est. Quocirca
magnopere optandum esset, ut dilucide et rigorose ostenderetur, cur huiusmodi series, quae primo citissime,
dein paullatim lentius lentiusque convergunt, tandemque magis magisque divergunt, nihilominus summam
proxime veram suppeditent, si modo non nimis multi termini capiantur, et quousque talis summa pro exacta
tuto haberi possit?}
\expandafter\def\csname HistoricalNoteText4\endcsname{Tota haec res multum illustrabitur per aliam disquisitionem sub prelo iam sudantem, ubi in argumento
longe quidem diverso, nihilominus tamen analogo, licentiam similem prorsus eodem iure usurpare
potuissem, ut hic in aequationibus ab omnibus analystis factum est. Quamquam vero plurium veritatum
demonstrationes adiumento talium fictionum paucis verbis absolvere licuisset, quae absque his perquam difficiles
evaserunt et subtilissima artificia requirunt, tamen illis omnino abstinere malui, speroque, paucis me satisfacturum
fuisse, si analystarum methodum imitatus essem.}
\expandafter\def\csname HistoricalNoteText5\endcsname{E. per errorem habet $C$, unde etiam postea perperam statuit $pqr=C$.}
\expandafter\def\csname HistoricalNoteText6\endcsname{In hanc expositionem error irrepsisse videtur, scilicet p. 118. l. 5. loco characteris $p$ (on choisissait
seulement celles où entrait $p$ etc.), necessario legere oportet, \textit{une même racine quelconque de l'équation
proposée}, aut simile quid, quum illud nullum sensum habeat.}
\expandafter\def\csname HistoricalNoteText7\endcsname{In tomo secundo eorundem \textit{Miscellaneorum} p. 337 dilucidationes ad hanc commentationem continentur:
attamen hae ad disquisitionem praesentem non pertinent, sed ad logarithmos quantitatum negativarum,
de quibus in eadem comm. sermo fuerat.}
\expandafter\def\csname HistoricalNoteText8\endcsname{Figura quarta constructa est supponendo $X=x^4-2xx+3x+10$, in qua itaque lectores disquisitionibus generalibus et abstractis minus assueti situm respectivum utriusque curvae in concreto intueri poterunt. Longitudo lineae $CG$ assumta est $=10$ ($CN=1{,}26255$.)}
\expandafter\def\csname HistoricalNoteText9\endcsname{Quando $S>\BareRoot{\frac12}$, conditio prima secundam; quando vero $S<\BareRoot{\frac12}$, secunda primam implicabit.}
\expandafter\def\csname HistoricalNoteText10\endcsname{Satis bene certe demonstratum esse videtur, curvam algebraicam neque alicubi subito abrumpi posse (uti e. g. evenit in curva transscendente, cuius aequatio $y=\frac1{\mathrm{log}\,x}$), neque post spiras infinitas in aliquo puncto se quasi perdere (ut spiralis logarithmica), quantumque scio nemo dubium contra hanc rem movit. Attamen si quis postulat, demonstrationem nullis dubiis obnoxiam alia occasione tradere suscipiam. In casu praesenti vero manifestum est, si aliquis ramus e. g. 2, ex circulo nullibi exiret (fig. 3), te in circulum inter 0 et 2 intrare, postea circa totum hunc ramum (qui in circuli spatio se perdere deberet) circummeare, et tandem inter 2 et 4 rursus ex circulo egredi posse, ita ut nullibi in tota via in lineam primam incideris. Hoc vero absurdum esse inde patet, quod in puncto, ubi in circulum ingressus es, superficiem primam supra te habuisti, in egressu, infra; quare necessario alicubi in superficiem primam ipsam incidere debuisti, sive in punctum lineae primae. --- Ceterum ex hoc ratiocinio principiis geometriae situs innixo, quae haud minus valida sunt, quam principia geometriae magnitudinis, sequitur tantummodo, si in aliquo ramo lineae primae in circulum intres, te alio loco ex circulo rursus egredi posse, semper in linea prima manendo, neque vero, viam tuam esse lineam continuam in eo sensu, quo in geometria sublimiori accipitur. Sed hic sufficit, viam esse lineam continuam in sensu communi, i. e. nullibi interruptam sed ubique cohaerentem.}
\expandafter\def\csname HistoricalNoteText11\endcsname{Revera quidem non nisi factor iste, qui est ille divisor communis, determinantem 0 habere potest.
Sed demonstratio huius propositionis hocce loco in quasdam ambages perduceret; neque etiam hic necessaria
est, quum factorem alterum, si et huius determinans evanescere posset, eodem modo tractare, ipsumque in
factores resolvere liceret.}
\expandafter\def\csname HistoricalNoteText12\endcsname{Vel nobis non monentibus quisque videbit, signa in art. praec. introducta restringi ad istum
solum articulum, et proin significationem characterum $\varphi,w$ praesentem non esse confundendam cum pristina.}
\expandafter\def\csname HistoricalNoteText13\endcsname{Uti iam per se manifestum est. Ceterum integrale indefinitum facile eruitur $=m\varphi+45^{0}-\mathrm{arc.tang}\frac UT$,
atque \textit{aliunde} demonstrari potest (per se enim nondum obvium est, quemnam valorem ex infinite multis functioni
multiformi $\mathrm{arc.\ tang.}\frac UT$ competentibus pro $\varphi=360^{0}$ adoptare oporteat), huius valorem usque ad $\varphi=360^{0}$
extensum statui debere $=m\times360^{0}$ sive $=2m\pi$. Sed hoc ad institutum nostrum non est necessarium.}
\expandafter\def\csname HistoricalNoteText14\endcsname{Es ist leicht zu zeigen, dass auch für den Werth $r=R$ selbst eine gleiche Folgeordnung noch
gültig bleibt, nur mit der Einschränkung, dass dann in ganz speciellen Fällen ein Uebergangswerth von $\rho$,
(d.\,i. ein solcher, für welchen $T$ oder $U=0$ wird) mit einer der Grössen $-\omega,\ \omega,\ 3\omega,\ 5\omega$ u.\,s.\,w. zusammenfallen kann, während für alle grösseren Werthe von $r$ jeder Uebergangswerth von $\rho$ \emph{zwischen} zweien dieser Grössen liegen muss. Ich halte mich jedoch dabei nicht auf, da für unsern Zweck zureicht, das Bestehen
jener Folgeordnung, von irgend einem Werthe von $r$ an, nachgewiesen zu haben.}
\expandafter\def\csname HistoricalNoteText15\endcsname{Dass sie allemal einen ganz bestimmten Lauf hat, beruhet darauf, dass sie einen Theil der äussern
Abgrenzung einer Fläche, für welche $T$ ein bestimmtes Zeichen hat, ausmachen soll: ich habe das positive
Zeichen gewählt, was an sich ganz willkürlich ist. So verstanden setzt sich z. B. die in $1$ eintretende Linie
durch $11$ nach $10$ fort: als Theil der Grenzlinie einer Fläche, worin $T$ negativ ist, würde die Linie $1.11$
nach $2$ fortgesetzt werden müssen. Spricht man hingegen nur von einer Linie worin $T=0$ ist, ohne sie als
Theil der Begrenzung einer bestimmten Fläche zu betrachten, so würde eher $11.9$ als natürliche Fortsetzung
von $1.11$ gelten können. Der hier gewählte Gesichtspunkt unterscheidet mein gegenwärtiges Verfahren von
dem von $1799$, und trägt wesentlich zur Vereinfachung der Beweisführung bei.}
\expandafter\def\csname HistoricalNoteText17\endcsname{Haec eliminatio, si pro
quantitatibus ipsis logarithmos introducimus, aequationibus tantummodo
linearibus applicanda erit.}
\expandafter\def\csname HistoricalNoteText18\endcsname{Quum hic valor inde a figura vigesima discrepet ab eo quem computavit clar. \textsc{Mascheroni} in Adnotat. ad \textsc{Euleri} \textit{Calculum Integr.}, adhortatus sum \textsc{Fridericum Bernhardum Gothofredum Nicolai}, iuvenem in calculo indefessum, ut computum illum repeteret ulteriusque extenderet. Invenit itaque per calculum duplicem, scilicet descendens tum a $z=50$ tum a $z=100$,
\[
\Psi0=-0{,}5772156649\ 0153286060\ 6512090082\ 4024310421
\]
Eidem calculatori exercitatissimo etiam debetur tabulae ad finem huius Sectionis annexae pars altera, exhibens valores functionis $\Psi z$ ad 18 figuras (quarum ultima haud certa), pro omnibus valoribus ipsius $z$ a 0 usque ad 1 per singulas partes centesimas. Ceterum methodi, per quas utraque tabula constructa est, innituntur partim theorematibus quae hic traduntur, partim calculi artificiis singularibus, quae alia occasione proferemus.}
\expandafter\def\csname HistoricalNoteText19\endcsname{Vix opus erit monere, characteres $T,T^{\prime},T^{\prime\prime}$ alio sensu hic accipi, quam in art. 2.}
\expandafter\def\csname HistoricalNoteText20\endcsname{Simul hinc. petitur demonstratio, quod $U$ cum
$\frac{\mathrm{d}U}{\mathrm{d}u}$ divisorem indeterminatum
communem habere nequit, neque adeo aequatio $U=0$ radices
\emph{aequales}.}
\expandafter\def\csname HistoricalNoteText21\endcsname{Ich habe grosse Strecken der Tafel in dieser Beziehung prüfen lassen: allein unter Tausenden von
Fällen ist nur eine einzige Ausnahme gefunden, nemlich bei dem Bogen \(27^{0}54^{\prime}0^{\prime\prime}\). Ich kann jedoch diese
Ausnahme, sowie etwanige andere, wenn dergl. noch hie und da vorkommen sollten, nur einem Versehen,
und nicht einem Vorsatze zuschreiben.}
\expandafter\def\csname HistoricalNoteText22\endcsname{Haecce solutionis pars iam ab ill. \textsc{Eulero} tradita est, per methodum a nostra aliquantum discrepantem. \textit{Inst. Calc. Integr.} T. II pag. 432.}
\expandafter\def\csname HistoricalNoteText23\endcsname{Confirmationi calculi inservit observatio ex art. 5 sine negotio derivanda, summam harum coëfficientium esse debere \(=1\).}
\expandafter\def\csname HistoricalNoteText24\endcsname{Adiecta eadem restrictione, quam in art. 10 exhibuimus.}
\expandafter\def\csname HistoricalNoteText25\endcsname{Forsan haud superfluum erit monere, nos analysin praecedentem consulto elegisse atque alii derivationi relationum III---VII praetulisse, quae quamquam aliquantulum elegantior videretur, tamen, accurate
examinata, quibusdam dubiis obnoxia inventa est, quae non sine ambagibus removere licuisset.}
\expandafter\def\csname HistoricalNoteText26\endcsname{Proprie quidem ex analysi praecedenti tantummodo sequitur, $-G^{\prime}$ et $-G^{\prime\prime}$ satisfacere debere aequationi 13, unde dubium esse videtur, annon liceat, utramque $-G^{\prime}$ et $-G^{\prime\prime}$ \textit{eidem} radici
negativae aequalem ponere, prorsus neglecta radice tertia. Sed facile perspicietur, siquidem aequationis radix secunda et tertia sint inaequales, ex $-G^{\prime}=\allowbreak -G^{\prime\prime}$ sequi $\gamma^{\prime}=\gamma^{\prime\prime}$, $\alpha^{\prime}=\alpha^{\prime\prime}$, $\varbeta^{\prime}=\varbeta^{\prime\prime}$, et proin
$-\alpha^{\prime}\alpha^{\prime\prime}-\varbeta^{\prime}\varbeta^{\prime\prime}+\allowbreak \gamma^{\prime}\gamma^{\prime\prime}=\allowbreak -\alpha^{\prime}\alpha^{\prime}-\varbeta^{\prime}\varbeta^{\prime}+\allowbreak \gamma^{\prime}\gamma^{\prime}=1$, quod aequationi quartae in [1] est contrarium. Conf. quae
infra de casu duarum radicum aequalium aequationis 13 dicentur.}
\expandafter\def\csname HistoricalNoteText31\endcsname{‘Ich brauche Ihnen wohl nicht zu sagen, dass die neuliche wunderliche Recension von \textsc{Legendre}’s \textit{Exercices de calcul Intégral} in unsern G. A. [Göttingische gelehrte Anzeigen 1817 August 14.] nicht von mir ist, da dieses Werk so manches der oben erwähnten Art enthält.’}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\clearpage\thispagestyle{empty}\SourceLeaf{002}
\vspace*{1cm}
\begin{center}\small
\textbf{CARL FRIEDRICH GAUSS WERKE}\\[1em]
\textbf{BAND III.}
\end{center}
\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{004}
\vspace*{1cm}
\begin{center}\small
\textbf{CARL FRIEDRICH GAUSS}\\[0.5em]
\textbf{WERKE}\\[1em]
\textbf{DRITTER BAND}\\[2em]
\includegraphics[width=1.65in]{orig_portrait_native004_complete.png}\\[2em]
\textbf{HERAUSGEGEBEN}\\[0.5em]
\textbf{VON DER}\\[0.5em]
\textbf{K\"ONIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\\[0.5em]
\textbf{ZU G\"OTTINGEN}\\[1em]
\textbf{1866.}
\end{center}
\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{006}
\vspace*{1cm}
\begin{center}\small
\textbf{DEMONSTRATIO NOVA}\\[0.75em]
\textbf{THEOREMATIS}\\[0.75em]
\textbf{OMNEM FUNCTIONEM ALGEBRAICAM}\\[0.5em]
\textbf{RATIONALEM INTEGRAM}\\[0.75em]
\textbf{UNIUS VARIABILIS}\\[0.75em]
\textbf{IN FACTORES REALES PRIMI VEL SECUNDI GRADUS}\\[0.75em]
\textbf{RESOLVI POSSE}\\[1.5em]
\textbf{QUAM PRO}\\[0.5em]
\textbf{OBTINENDIS SUMMIS IN PHILOSOPHIA HONORIBUS}\\[0.5em]
\textbf{INCLITO PHILOSOPHORUM ORDINI}\\[0.75em]
\textbf{ACADEMIAE IULIAE CAROLINAE}\\[1.5em]
\textbf{EXHIBUIT}\\[0.75em]
\textbf{CAROLUS FRIDERICUS GAUSS}\\[1.5em]
\rule{0.65\linewidth}{0.4pt}\\[0.75em]
\textbf{HELMSTADII}\\[0.5em]
\textbf{APUD C. G. FLECKEISEN. MDCCLXXXXIX.}
\end{center}

\clearpage

\mainmatter
\pdfbookmark[0]{Demonstratio nova theorematis}{orig-first-paper}\hypertarget{orig-first-paper}{}\zlabel{orig-first-paper}
\SourceLeaf{008}
\begin{center}\small
DEMONSTRATIO NOVA THEOREMATIS\\[5pt]
\textbf{OMNEM FUNCTIONEM ALGEBRAICAM RATIONALEM INTEGRAM}\\[5pt]
UNIUS VARIABILIS\\[5pt]
IN FACTORES REALES PRIMI VEL SECUNDI GRADUS RESOLVI POSSE.\\[8pt]
\rule{1.5cm}{0.3pt}
\end{center}
\Article{1}
Quaelibet aequatio algebraica determinata reduci potest ad formam
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M=0
\]
ita ut $m$ sit numerus integer positivus. Si partem primam huius aequationis per
$X$ denotamus, aequationique $X=0$ per plures valores inaequales ipsius $x$ satisfieri supponimus, puta ponendo $x=\alpha$, $x=\beta$, $x=\gamma$ etc. functio $X$ per
productum e factoribus $x-\alpha$, $x-\beta$, $x-\gamma$ etc. divisibilis erit. Vice versa, si
productum e pluribus factoribus simplicibus $x-\alpha$, $x-\beta$, $x-\gamma$ etc. functionem
$X$ metitur: aequationi $X=0$ satisfiet, aequando ipsam $x$ cuicunque quantitatum $\alpha$, $\beta$, $\gamma$ etc. Denique si $X$ producto ex $m$ factoribus talibus simplicibus
aequalis est (sive omnes diversi sint, sive quidam ex ipsis identici): alii factores
simplices praeter hos functionem $X$ metiri non poterunt. Quamobrem aequatio
$m^{\mathrm{ti}}$ gradus plures quam $m$ radices habere nequit; simul vero patet, aequationem
$m^{\mathrm{ti}}$ gradus \textit{pauciores} radices habere posse, etsi $X$ in $m$ factores simplices resolubilis sit: si enim inter hos factores aliqui sunt identici, multitudo modorum diversorum aequationi satisfaciendi necessario minor erit quam $m$. Attamen concinnitatis caussa geometrae dicere maluerunt, aequationem in hoc quoque casu $m$
radices habere, et tantummodo quasdam ex ipsis aequales inter se evadere: quod
utique sibi permittere poterunt.
\SourceLeaf{009}
\Article{2}
Quae hucusque sunt enarrata, in libris algebraicis sufficienter demonstrantur neque rigorem geometricum uspiam offendunt. Sed nimis praepropere et sine
praevia demonstratione solida adoptavisse videntur analystae theorema cui tota
fere doctrina aequationum superstructa est: \textit{Quamvis functionem talem ut $X$ semper in $m$ factores simplices resolvi posse}, sive hoc quod cum illo prorsus conspirat,
\textit{quamvis aequationem $m^{\mathrm{ti}}$ gradus revera habere $m$ radices}. Quum iam in aequationibus secundi gradus saepissime ad tales casus perveniatur, qui theoremati huic
repugnant: algebraistae, ut hos illi subiicerent, coacti fuerunt, fingere quantitatem quandam imaginariam cuius quadratum sit $-1$, et tum agnoverunt, si quantitates formae $a+b\sqrt{-1}$ perinde concedantur ut reales, theorema non modo pro
aequationibus secundi gradus verum esse, sed etiam pro cubicis et biquadraticis.
Hinc vero neutiquam inferre licuit, admissis quantitatibus formae $a+b\sqrt{-1}$ cuivis aequationi quinti superiorisve gradus satisfieri posse, aut uti plerumque exprimitur (quamquam phrasin lubricam minus probarem) radices cuiusvis aequationis ad formam $a+b\sqrt{-1}$ reduci posse. Hoc theorema ab eo, quod in titulo
huius scripti enunciatum est, nihil differt. si ad rem ipsam spectas, huiusque demonstrationem novam rigorosam tradere. constituit propositum praesentis dissertationis.

Ceterum ex eo tempore, quo analystae comperti sunt, infinite multas aequationes esse, quae nullam omnino radicem haberent, nisi quantitates formae
$a+b\sqrt{-1}$ admittantur, tales quantitates fictitiae tamquam peculiare quantitatum genus, quas \textit{imaginarias} dixerunt, ut a \textit{realibus} distinguerentur, consideratae
et in totam analysin introductae sunt; quonam iure? hoc loco non disputo. --- Demonstrationem meam absque omni quantitatum imaginariarum subsidio absolvam, etsi eadem libertate, qua omnes recentiores analystae usi sunt, etiam mihi
uti liceret.

\Article{3}
Quamvis ea, quae in plerisque libris elementaribus tamquam demonstratio
theorematis nostri afferuntur, tam levia sint, tantumque a rigore geometrico abhorreant, ut vix mentione sint digna: tamen, ne quid desideretur, paucis
illa attingam. `Ut demonstrent, quamvis aequationem
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M=0
\]
\SourceLeaf{010}
sive $X=0$, revera habere $m$ radices, suscipiunt probare, $X$ in $m$ factores
simplices resolvi posse. Ad hunc finem assumunt $m$ factores simplices $x-\alpha$,
$x-\beta$, $x-\gamma$ etc. ubi $\alpha$, $\beta$, $\gamma$ etc. adhuc sunt incognitae, productumque ex illis
aequale ponunt functioni $X$. Tum ex comparatione coëfficientium deducunt $m$
aequationes, ex quibus incognitas $\alpha$, $\beta$, $\gamma$ etc. determinari posse aiunt, quippe
quarum multitudo etiam sit $m$. Scilicet $m-1$ incognitas eliminari posse, unde
emergere aequationem, quae, quam placuerit, incognitam solam contineat.' Ut
de reliquis, quae in tali argumentatione reprehendi possent, taceam, quaeram
tantummodo, unde certi esse possimus, ultimam aequationem revera ullam radicem habere? Quidni fieri posset, ut neque huic ultimae aequationi neque propositae, ulla magnitudo in toto quantitatum realium atque imaginariarum ambitu
satisfaciat? --- Ceterum periti facile perspicient, hanc ultimam aequationem necessario cum proposita \textit{omnino identicam} fore, siquidem calculus rite fuerit institutus; scilicet eliminatis incognitis $\beta$, $\gamma$ etc. aequationem
\[
\alpha^m+A\alpha^{m-1}+B\alpha^{m-2}+\text{etc.}+M=0
\]
prodire debere. Plura de isto ratiocinio exponere necesse non est.

Quidam auctores, qui debilitatem huius methodi percepisse videntur, tamquam \textit{axioma} assumunt, quamvis aequationem revera habere radices, si non possibiles, impossibiles. Quid sub quantitatibus possibilibus et impossibilibus intelligi velint, haud satis distincte exposuisse videntur. Si quantitates possibiles
idem denotare debent ut reales, impossibiles idem ut imaginariae: axioma illud
neutiquam admitti potest, sed necessario demonstratione opus habet. Attamen
in illo sensu expressiones accipiendae non videntur, sed axiomatis mens haec potius videtur esse: `Quamquam nondum sumus certi, necessario dari $m$ quantitates reales vel imaginarias, quae alicui aequationi datae $m^{\mathrm{ti}}$ gradus satisfaciant,
tamen aliquantisper hoc supponemus; nam si forte contingeret, ut tot quantitates reales et imaginariae inveniri nequeant, certe effugium patebit, ut dicamus
reliquas esse impossibiles.' Si quis hac phrasi uti mavult quam simpliciter dicere, aequationem in hoc casu tot radices non habituram, a me nihil obstat: at
si tum his radicibus impossibilibus ita utitur tamquam aliquid veri sint, et e. g.
dicit, summam omnium radicum aequationis $x^m+Ax^{m-1}+\text{etc.}=0$ esse
$=-A$, etiamsi impossibiles inter illas sint (quae expressio proprie significat,
\textit{etiamsi aliquae deficiant}): hoc neutiquam probare possum. Nam radices impossibiles\SourceLeaf{011}, in tali sensu acceptae, tamen sunt radices, et tum axioma illud nullo modo
sine demonstratione admitti potest, neque inepte dubitares, annon aequationes
exstare possint, quae ne impossibiles quidem radices habeant?\HistoricalNote{1}

\Article{4}
Antequam aliorum geometrarum demonstrationes theorematis nostri recenseam, et quae in singulis reprehendenda mihi videantur, exponam: observo sufficere si tantummodo ostendatur, omni aequationi quantivis gradus
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M=0
\]
sive $X=0$ (ubi coëfficientes $A,B$ etc. reales esse supponuntur) ad minimum
uno modo satisfieri posse per valorem ipsius $x$ sub forma $a+b\sqrt{-1}$ contentum. Constat enim, $X$ tunc divisibilem fore per factorem realem secundi gradus
$xx-2ax+aa+bb$, si $b$ non fuerit $=0$, et per factorem realem simplicem
$x-a$, si $b=0$. In utroque casu quotiens erit realis, et inferioris gradus quam
$X$; et quum hic eadem ratione factorem realem primi secundive gradus habere debeat\SourceLeaf{012}, patet, per continuationem huius operationis functionem $X$ tandem in factores reales simplices vel duplices resolutum iri, aut, si pro singulis factoribus
realibus duplicibus binos imaginarios simplices adhibere mavis, in $m$ factores
simplices.

\Article{5}
Prima theorematis demonstratio illustri geometrae \textsc{d'Alembert} debetur, \textit{Recherches sur le calcul intégral, Histoire de l'Acad. de Berlin, Année} 1746.
p. 182 sqq. Eadem extat in \textsc{Bougainville}, \textit{Traité du calcul intégral, à Paris} 1754.
p. 47 sqq. Methodi huius praecipua momenta haec sunt.

Primo ostendit, si functio quaecunque $X$ quantitatis variabilis $x$ fiat $=0$
aut pro $x=0$ aut pro $x=\infty$, atque valorem infinite parvum realem positivum nancisci possit tribuendo ipsi $x$ valorem realem: hanc functionem etiam valorem infinite parvum realem negativum obtinere posse per valorem ipsius $x$ vel
realem vel sub forma imaginaria $p+q\sqrt{-1}$ contentum. Scilicet designante $\Omega$
valorem infinite parvum ipsius $X$, et $\omega$ valorem respondentem ipsius $x$, asserit
$\omega$ per seriem valde convergentem $a\Omega^\alpha+b\Omega^\beta+c\Omega^\gamma$ etc. exprimi posse, ubi exponentes $\alpha$, $\beta$, $\gamma$ etc. sint quantitates rationales continuo crescentes, et quae adeo
ad minimum in distantia certa ab initio positivae evadant, terminosque, in quibus adsint, infinite parvos reddant. Iam si inter omnes hos exponentes nullus
occurrat, qui sit fractio denominatoris paris, omnes terminos seriei reales fieri tum
pro positivo tum pro negativo valore ipsius $\Omega$; si vero quaedam fractiones denominatoris paris inter illos exponentes reperiantur, constare, pro valore negativo
ipsius $\Omega$ terminos respondentes in forma $p+q\sqrt{-1}$ contentos esse. Sed propter infinitam seriei convergentiam in casu priori sufficere, si terminus primus (i. e.
maximus) solus retineatur, in posteriori ultra eum terminum, qui partem imaginariam primus producat, progredi opus non esse.

Per similia ratiocinia ostendi posse, si $X$ valorem negativum infinite parvum ex valore reali ipsius $x$ assequi possit: functionem illam valorem realem
positivum infinite parvum ex valore reali ipsius $x$ vel ex imaginario sub forma
$p+q\sqrt{-1}$ contento adipisci posse.

Hinc secundo concludit, etiam valorem aliquem realem finitum ipsius $X$
dari, in casu priori negativum, in posteriori positivum, qui ex valore imaginario
ipsius $x$ sub forma $p+q\sqrt{-1}$ contento produci possit.

\SourceLeaf{013}
Hinc sequitur, si $X$ sit talis functio ipsius $x$, quae valorem realem $V$
ex valore ipsius $x$ reali $v$ obtineat, atque etiam valorem realem quantitate infinite parva vel maiorem vel minorem ex valore reali ipsius $x$ assequatur, eandem
etiam valorem realem quantitate infinite parva atque adeo finita vel minorem vel
maiorem quam $V$ (resp.) recipere posse, tribuendo ipsi $x$ valorem sub forma
$p+q\sqrt{-1}$ contentum. Hoc nullo negotio ex praecc. derivatur, si pro $X$ substitui concipitur $V+Y$, et pro $x$, $v+y$.

Tandem affirmat ill. \textsc{d'Alembert}, si $X$ totum intervallum aliquod inter duos
valores reales $R,S$ percurrere posse supponatur (i. e. tum ipsi $R$, tum ipsi $S$,
tum omnibus valoribus realibus intermediis aequalis fieri), tribuendo ipsi $x$ valores semper in forma $p+q\sqrt{-1}$ contentos; functionem $X$ quavis quantitate finita reali adhuc augeri vel diminui posse (prout $S>R$ vel $S<R$), manente $x$
semper sub forma $p+q\sqrt{-1}$. Si enim quantitas realis $U$ detur (inter quam
et $R$ supponitur $S$ iacere), cui $X$ per talem valorem ipsius $x$ aequalis fieri non
posset, necessario valorem \textit{maximum} ipsius $X$ dari (scilicet quando $S>R$; minimum vero, quando $S<R$), puta $T$, quem ex valore ipsius $x$, $p+q\sqrt{-1}$,
consequeretur, ita ut ipsi $x$ nullus valor sub simili forma contentus tribui posset,
qui functionem $X$ vel minimo excessu propius versus $U$ promoveret. Iam si in
hac aequatione inter $X$ et $x$ pro $x$ ubique substituatur $p+q\sqrt{-1}$, atque tum pars
realis, tum pars, quae factorem $\sqrt{-1}$ implicet, hoc omisso, cifrae aequentur:
ex duabus aequationibus hinc prodeuntibus (in quibus $p,q$ et $X$ cum constantibus permixtae occurrent) per eliminationem duas alias elici posse, in quarum altera $p,X$ et constantes reperiantur, altera a $p$ libera solas $q,X$ et constantes
involvat. Quamobrem quum $X$ per valores reales ipsarum $p,q$ omnes valores ab
ipsa $R$ usque ad $T$ percurrerit, per praecc. $X$ versus valorem $U$ adhuc propius accedere posse tribuendo ipsis $p,q$ valores tales $\alpha+\gamma\sqrt{-1}$, $\beta+\delta\sqrt{-1}$ resp. Hinc
vero fieri $x=\alpha-\delta+(\gamma+\beta)\sqrt{-1}$, i. e. adhuc sub forma $p+q\sqrt{-1}$ esse, contra hyp.

Iam si $X$ functionem talem ut $x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M$ denotare supponitur, nullo negotio perspicitur, ipsi $x$ tales valores reales tribui posse,
ut $X$ totum aliquod intervallum inter duos valores reales percurrat. Quare $x$
valorem aliquem sub forma $p+q\sqrt{-1}$ contentum talem nancisci poterit,
unde $X$ fiat $=0$. Q. E. D.\HistoricalNote{2}
\SourceLeaf{014}
\Article{6}
Quae contra demonstrationem \textsc{d'Alembertianam} obiici posse videntur, ad
haec fere redeunt.

1. Ill. d'A. nullum dubium movet de \textit{existentia} valorum ipsius $x$, quibus valores dati ipsius $X$ respondeant, sed illam supponit, solamque \textit{formam} istorum
valorum investigat.

Quamvis vero haec obiectio per se gravissima sit, tamen hic ad solam dictionis formam pertinet, quae facile ita corrigi potest, ut illa penitus destruatur.

2. Assertio, $\omega$ per talem seriem qualem ponit semper exprimi posse, certo
est falsa, si $X$ etiam functionem quamlibet transcendentem designare debet (uti
d'A. pluribus locis innuit). Hoc e. g. manifestum est, si ponitur $X=e^{\frac1x}$, sive
$x=\frac1{\log X}$. Attamen si demonstrationem ad eum casum restringimus, ubi $X$ est
functio algebraica ipsius $x$ (quod in praesenti negotio sufficit), propositio utique
est vera. --- Ceterum d'A. nihil pro confirmatione suppositionis suae attulit; cel.
\textsc{Bougainville} supponit, $X$ esse functionem algebraicam ipsius $x$, et ad inventionem seriei parallelogrammum \textsc{Newtonianum} commendat.

3. Quantitatibus infinite parvis liberius utitur, quam cum geometrico rigore consistere potest aut saltem nostra aetate (ubi illae merito male audiunt) ab
analysta scrupuloso concederetur, neque etiam saltum a valore infinite parvo ipsius $\Omega$ ad finitum satis luculenter explicat. Propositionem suam, $\Omega$ etiam valorem aliquem finitum consequi posse, non tam ex possibilitate valoris infinite
parvi ipsius $\Omega$ concludere videtur quam inde potius, quod denotante $\Omega$ quantitatem valde parvam, propter magnam seriei convergentiam, quo plures termini
seriei accipiantur, eo propius ad valorem verum ipsius $\omega$ accedatur, aut,
quo plurium partium summa pro $\omega$ accipiatur, eo exactius aequationi, quae relationem inter $\omega$ et $\Omega$ sive $x$ et $X$ exhibeat, satisfactum iri. Praeterea quod tota
haec argumentatio nimis vaga videtur, quam ut ulla conclusio rigorosa inde colligi possit: observo, utique dari series, quae quantumvis parvus valor quantitati,
\SourceLeaf{015}
secundum cuius potestates progrediuntur, tribuatur, nihilominus semper divergant, ita ut si modo satis longe continuentur, ad terminos quavis quantitate data
maiores pervenire possis\HistoricalNote{3}. Hoc evenit, quando coëfficientes seriei progressionem
hypergeometricam constituunt. Quamobrem necessario demonstrari debuisset, talem seriem hypergeometricam in casu praesenti provenire non posse.

Ceterum mihi videtur, ill. d'A. hic non recte ad series infinitas confugisse,
hasque ad stabiliendum theorema hoc fundamentale doctrinae aequationum haud
idoneas esse.

4. Ex suppositione, $X$ obtinere posse valorem $S$ neque vero valorem $U$,
nondum sequitur, inter $S$ et $U$ necessario valorem $T$ iacere, quem $X$ attingere
sed non superare possit. Superest adhuc alius casus: scilicet fieri posset, ut inter $S$ et $U$ limes situs sit, ad quem accedere quidem quam prope velis possit $X$,
ipsum vero nihilominus numquam attingere. Ex argumentis ab ill. d'A. allatis
tantummodo sequitur, $X$ omnem valorem, quem attigerit, adhuc quantitate
finita superare posse, puta quando evaserit $=S$, adhuc quantitate aliqua finita
$\Omega$ augeri posse; quo facto, novum incrementum $\Omega^{\prime}$ accedere, tunc iterum augmentum $\Omega^{\prime\prime}$ etc., ita ut quotcunque incrementa iam adiecta sint, nullum pro ultimo
haberi debeat, sed semper aliquod novum accedere possit. At quamvis \textit{multitudo}
incrementorum possibilium nullis limitibus sit circumscripta: tamen utique fieri
posset, ut si incrementa $\Omega,\Omega^{\prime},\Omega^{\prime\prime}$ etc. continuo decrescerent, nihilominus summa
$S+\Omega+\Omega^{\prime}+\Omega^{\prime\prime}$ etc. limitem aliquem numquam attingeret, quotcunque termini
considerentur.

Quamquam hic casus occurrere non potest, quando $X$ designat functionem
algebraicam integram ipsius $x$: tamen sine demonstratione, hoc fieri non posse,
methodus necessario pro incompleta habenda est. Quando vero $X$ est functio
transcendens, sive etiam algebraica fracta, casus ille utique locum habere potest,
e. g. semper quando valori cuidam ipsius $X$ valor infinite magnus ipsius $x$ respondet\SourceLeaf{016}. Tum methodus \textsc{d'Alembertiana} non sine multis ambagibus, et in quibusdam
casibus nullo forsan modo, ad principia indubitata reduci posse videtur.

Propter has rationes demonstrationem \textsc{d'Alembertianam} pro satisfaciente
habere nequeo. Attamen hoc non obstante verus demonstrationis nervus probandi
per omnes obiectiones neutiquam infringi mihi videtur, credoque eidem fundamento (quamvis longe diversa ratione, et saltem maiori circumspicientia) non solum demonstrationem rigorosam theorematis nostri superstrui, sed ibinde omnia
peti posse, quae circa aequationum \textit{transscendentium} theoriam desiderari queant.
De qua re gravissima alia occasione fusius agam; conf. interim infra art. 24.

\Article{7}
Post \textsc{d'Alembertum} ill. \textsc{Euler} disquisitiones suas de eodem argumento promulgavit, \textit{Recherches sur les racines imaginaires des équations, Hist. de l'Acad.
de Berlin A.} 1749, p. 223 sqq. Methodum duplicem hic tradidit: prioris summa
continetur in sequentibus.

Primo ill. E. suscipit demonstrare, si $m$ denotet quamcunque dignitatem
numeri 2, functionem $x^{2m}+Bx^{2m-2}+Cx^{2m-3}+\text{etc.}+M=X$ (in qua coëfficiens termini secundi est $=0$) semper in duos factores reales resolvi posse, in
quibus $x$ usque ad $m$ dimensiones ascendat. Ad hunc finem duos factores assumit,
\[
x^m-ux^{m-1}+\alpha x^{m-2}+\beta x^{m-3}+\text{etc.},\quad\text{et}\quad x^m+ux^{m-1}+\lambda x^{m-2}+\mu x^{m-3}\ \text{etc.}
\]
ubi coëfficientes $u,\alpha,\beta$ etc. $\lambda,\mu$ etc. adhuc incogniti sunt, horumque productum
aequale ponit functioni $X$. Tum coëfficientium comparatio suppeditat $2m-1$
aequationes, manifestoque demonstrari tantummodo debet, incognitis $u,\alpha,\beta$ etc.
$\lambda,\mu$ etc. (quarum multitudo etiam est $2m-1$) tales valores reales tribui posse, qui
aequationibus illis satisfaciant. Iam E. affirmat, si primo $u$ tamquam cognita
consideretur, ita ut multitudo incognitarum unitate minor sit quam multitudo
aequationum, his secundum methodos algebraicas notas rite combinatis omnes
$\alpha,\beta$ etc. $\lambda,\mu$ etc. rationaliter et sine ulla radicum extractione per $u$ et coëfficientes $B,C$ etc. determinari posse, adeoque valores reales nancisci, simulac $u$
realis fiat. Praeterea vero omnes $\alpha,\beta$ etc. $\lambda,\mu$ etc. eliminari poterunt, ita ut
prodeat aequatio $U=0$, ubi $U$ erit functio integra solius $u$ et coëfficientium
cognitorum. Hanc aequationem, ipsam per methodum eliminationis vulgarem evolvere, opus immensum foret, quando aequatio proposita $X=0$ est gradus aliquantum\SourceLeaf{017} alti; et pro gradu indeterminato, plane impossibile (iudice ipso E. p. 239).
Attamen hic sufficit, unam illius aequationis proprietatem novisse, scilicet quod
terminus ultimus in $U$ (qui incognitam $u$ non implicat) necessario est negativus,
unde sequi constat, aequationem ad minimum unam radicem realem habere, sive
$u$ et proin etiam $\alpha,\beta$ etc. $\lambda,\mu$ etc. ad minimum uno modo realiter determinari
posse: illam vero proprietatem per sequentes reflexiones confirmare licet. Quum
$x^m-ux^{m-1}+\alpha x^{m-2}+\text{etc.}$ supponatur esse factor functionis $X$: necessario $u$
erit summa $m$ radicum aequationis $X=0$, adeoque totidem valores habere debebit, quot modis diversis ex $2m$ radicibus $m$ excerpi possunt, sive per principia calculi combinationum $\frac{2m\mathbin{.}\overline{2m-1}\mathbin{.}\overline{2m-2}.\,.\,.\,.\,.\overline{m+1}}{1\mathbin{.}2\mathbin{.}3\ldots m}$ valores. Hic numerus semper erit impariter par (demonstrationem haud difficilem supprimo): si itaque ponitur $=2k$, ipsius semissis $k$ impar erit; aequatio $U=0$ vero erit gradus
$2k^{\mathrm{ti}}$. Iam quoniam in aequatione $X=0$ terminus secundus deest: summa
omnium $2m$ radicum erit 0; unde patet, si summa quarumcunque $m$ radicum
fuerit $+p$, reliquarum summam fore $-p$, i. e. si $+p$ est inter valores ipsius
$u$, etiam $-p$ inter eosdem erit. Hinc E. concludit, $U$ esse productum ex $k$
factoribus duplicibus talibus $uu-pp$, $uu-qq$, $uu-rr$ etc., denotantibus $+p$,
$-p$, $+q$, $-q$ etc. omnes $2k$ radices aequationis $U=0$, unde, propter multitudinem imparem horum factorum, terminus ultimus in $U$ erit quadratum producti $pqr$ etc. signo negativo affectum. Productum autem $pqr$ etc. semper ex
coëfficientibus $B,C$ etc. rationaliter determinari potest, adeoque necessario erit
quantitas realis. Huius itaque quadratum signo negativo affectum certo erit quantitas negativa. Q. E. D.

Quum hi duo factores reales ipsius $X$ sint gradus $m^{\mathrm{ti}}$ atque $m$ potestas
numeri 2: eadem ratione uterque rursus in duos factores reales $\frac12m$ dimensionum
resolvi poterit. Quoniam vero per repetitam dimidiationem numeri $m$ necessario
tandem ad binarium pervenitur, manifestum est, per continuationem operationis
functionem $X$ tandem in factores reales secundi gradus resolutam haberi.

Quodsi vero functio talis proponitur, in qua terminus secundus non deest,
puta $x^{2m}+Ax^{2m-1}+Bx^{2m-2}+\text{etc.}+M$, designante etiamnum $2m$ potestatem
binariam, haec per substitutionem $x=y-\frac{A}{2m}$ transibit in similem functionem
termino secundo carentem. Unde facile concluditur, etiam illam functionem in
factores reales secundi gradus resolubilem esse.

Denique proposita functione gradus $n^{\mathrm{ti}}$, designante $n$ numerum, qui non
\SourceLeaf{018}
est potestas binaria: ponatur potestas binaria proxime maior quam $n$, $=2m$,
multipliceturque functio proposita per $2m-n$ factores simplices reales quoscunque.
Ex resolubilitate producti in factores reales secundi gradus, nullo negotio
derivatur, etiam functionem propositam in factores reales secundi vel primi gradus
resolubilem esse debere.

\Article{8}
Contra hanc demonstrationem obiici potest

1. Regulam, secundum quam E. concludit, ex $2m-1$ aequationibus
$2m-2$ incognitas $\alpha,\beta$ etc. $\lambda,\mu$ etc. omnes rationaliter determinari posse,
neutiquam esse generalem, sed saepissime exceptionem pati. Si quis e. g. in art. 3.,
aliqua incognitarum tamquam cognita spectata, reliquas per hanc et coëfficientes
datos rationaliter exprimere tentat, facile inveniet, hoc esse impossibile, nullamque
quantitatem incognitam aliter quam per aequationem $m-1^{\mathrm{ti}}$ gradus
determinari posse. Quamquam vero hic statim a priori perspici potest, illud
necessario ita evenire debuisse: tamen merito dubitari posset, annon etiam in casu
praesenti pro quibusdam valoribus $m$ res eodem modo se habeat, ut incognitae
$\alpha,\beta$ etc. $\lambda,\mu$ etc. ex $u,B,C$ etc. aliter quam per aequationem gradus forsan
maioris quam $2m$ determinari nequeant. Pro eo casu, ubi aequatio $X=0$ est
quarti gradus, E. valores rationales coëfficientium per $u$ et coëfficientes datos eruit;
verum vero etiam in omnibus aequationibus altioribus fieri posse, utique explicatione
ampliori egebat. --- Ceterum operae pretium esse videtur, in formulas illas,
quae $\alpha,\beta$ etc. rationaliter per $u,B,C$ etc. exprimant, profundius et
generalissime inquirere; de qua re aliisque ad eliminationis theoriam (argumentum
haudquaquam exhaustum) pertinentibus alia occasione fusius agere suscipiam.

2. Etiamsi autem demonstratum fuerit, cuiusvis gradus sit aequatio $X=0$,
semper formulas inveniri posse, quae ipsas $\alpha,\beta$ etc. $\lambda,\mu$ etc. rationaliter per
$u,B,C$ etc. exhibeant: tamen certum est, pro valoribus quibusdam determinatis
coëfficientium $B,C$ etc. formulas illas \textit{indeterminatas} evadere posse, ita ut non
solum impossibile sit, incognitas illas rationaliter ex $u,B,C$ etc. definire, sed
adeo revera quibusdam in casibus valori alicui reali ipsius $u$ nulli valores reales
ipsarum $\alpha,\beta$ etc. $\lambda,\mu$ etc. respondeant. Ad confirmationem huius rei brevitatis
gratia ablego lectorem ad diss. ipsam E., ubi p. 236 aequatio quarti gradus fusius
explicata est. Statim quisque videbit, formulas pro coëfficientibus $\alpha,\beta$ indeterminatas\SourceLeaf{019} fieri, si $C=0$ et pro $u$ assumatur valor $0$, illorumque valores non solum
sine extractione radicum assignari non posse, sed adeo ne reales quidem esse,
si fuerit $BB-4D$ quantitas negativa. Quamquam vero in hoc casu $u$ adhuc
alios valores reales habere, quibus valores reales ipsarum $\alpha,\beta$ respondeant,
facile perspici potest: tamen vereri aliquis posset, ne huius difficultatis enodatio
(quam E. omnino non attigit) in aequationibus altioribus multo maiorem operam
facessat. Certe haec res in demonstratione exacta neutiquam silentio praeteriri
debet.

3. Ill. E. supponit tacite, aequationem $X=0$ habere $2m$ radices, harumque
summam statuit $=0$, ideo quod terminus secundus in $X$ abest. Quomodo
de hac licentia (qua omnes auctores de hoc argumento utuntur) sentiam, iam
supra art. 3 declaravi. Propositio, summam omnium radicum aequationis alicuius
coëfficienti primo, mutato signo, aequalem esse, ad alias aequationes applicanda
non videtur, nisi quae radices habent: iam quum per hanc ipsam demonstrationem
evinci debeat, aequationem $X=0$ revera radices habere, haud permissum
videtur, harum existentiam supponere. Sine dubio ii, qui huius paralogismi
fallaciam nondum penetraverunt, respondebunt, \textit{hic non demonstrari, aequationi
$X=0$ satisfieri posse} (nam hoc dicere vult expressio, eam habere radices),
\textit{sed tantummodo, ipsi per valores ipsius $x$ sub forma $a+b\sqrt{-1}$ contentos satisfieri
posse; illud vero tamquam axioma supponi.} At quum aliae quantitatum formae,
praeter realem et imaginariam $a+b\sqrt{-1}$ concipi nequeant, non satis luculentum
videtur, quomodo id, quod demonstrari debet, ab eo, quod tamquam axioma
supponitur, differat; quin adeo si possibile esset adhuc alias formas quantitatum
excogitare, puta formam $F,F^{\prime},F^{\prime\prime}$ etc.: tamen sine demonstratione admitti non
deberet, cuius aequationi per aliquem valorem ipsius $x$ aut realem, aut sub forma
$a+b\sqrt{-1}$, aut sub forma $F$, aut sub $F^{\prime}$ etc. contentum satisfieri posse. Quamobrem
axioma illud alium sensum habere nequit quam hunc: Cuivis aequationi
satisfieri potest \textit{aut} per valorem realem incognitae, \textit{aut} per valorem imaginarium
sub forma $a+b\sqrt{-1}$ contentum, \textit{aut} forsan per valorem sub forma alia hucusque
ignota contentum, \textit{aut} per valorem, qui sub nulla omnino forma continetur.
Sed quomodo huiusmodi quantitates, de quibus ne ideam quidem fingere potes
--- vera umbrae umbra --- summari aut multiplicari possint, hoc ea perspicuitate,
quae in mathesi semper postulatur, certo non intelligitur\HistoricalNote{4}.

\SourceLeaf{020}
Ceterum conclusiones, quas E. ex suppositione sua elicuit, per has obiectiones
haudquaquam suspectas reddere volo; quin potius certus sum, illas per methodum
neque difficilem neque ab \textsc{Euleriana} multum diversam ita comprobari
posse, ut nemini vel minimus scrupulus superesse debeat. Solam \textit{formam} reprehendo,
quae quamvis in \textit{inveniendis} novis veritatibus magnae utilitatis esse possit,
tamen in \textit{demonstrando}, coram publico, minime probanda videtur.

4. Pro demonstratione assertionis, productum $pqr$ etc. ex coëfficientibus
in $X$ \textit{rationaliter} determinari posse, ill. E. nihil omnino attulit. Omnia, quae
hac de re in aequationibus \textit{quarti gradus} explicat, haec sunt (ubi $a,b,c,d$ sunt
radices aequationis propositae $x^4+Bxx+Cx+D=0$):

\lq On m'objectera sans doute, que j'ai supposé ici, que la quantité $pqr$ était
une quantité réelle, et que son quarré $ppqqrr$ était affirmatif; ce qui était encore
douteux, vu que les racines $a,b,c,d$ étant imaginaires, il pourrait bien arriver,
que le quarré de la quantité $pqr$, qui en est composée, fut négatif. Or je réponds
à cela que ce cas ne saurait jamais avoir lieu; car quelque imaginaires que
soient les racines $a,b,c,d$, on sait pourtant, qu'il doit y avoir $a+b+c+d=0$:
$ab+ac+ad+bc+bd+cd=B$; $abc+abd+acd+bcd=-C$\HistoricalNote{5}; $abcd=D$,
ces quantités $B,C,D$ étant réelles. Mais puisque $p=a+b$, $q=a+c$,
$r=a+d$, leur produit $pqr=(a+b)(a+c)(a+d)$ est déterminable \textit{comme on
sait}, par les quantités $B,C,D$, et sera par conséquent réel, tout comme nous
avons vu, qu'il est effectivement $pqr=-C$, et $ppqqrr=CC$. On reconnaîtra
aisément de même, que dans les plus hautes équations cette même circonstance
doit avoir lieu, et qu'on ne saurait me faire des objections de ce
côté.\rq
Conditionem, productum $pqr$ etc. \textit{rationaliter} per $B,C$ etc. determinari
posse, E. nullibi adiecit, attamen semper subintellexisse videtur, quum absque
illa demonstratio nullam vim habere possit. Iam verum quidem est in aequationibus
quarti gradus, si productum $(a+b)(a+c)(a+d)$ evolvatur, obtineri
$aa(a+b+c+d)+abc+abd+acd+bcd=-C$, attamen non satis perspicuum
videtur, quomodo in omnibus aequationibus superioribus productum rationaliter
\SourceLeaf{021}
per coëfficientes determinari possit. Clar. \textsc{de Foncenex}, qui primus hoc observavit
(\textit{Miscell. phil. math. soc. Taurin.} T. I. p. 117), recte contendit, sine demonstratione
rigorosa huius propositionis methodum omnem vim perdere, illam vero
satis difficilem sibi videri confitetur, et quam viam frustra tentaverit, enarrat\HistoricalNote{6}.
Attamen haec res haud difficulter per methodum sequentem (cuius summam
addigitare tantummodo hic possum) absolvitur: Quamquam in aequationibus quarti
gradus non satis clarum est, productum $(a+b)(a+c)(a+d)$ per coëfficientes
$B,C,D$ determinabile esse, tamen facile perspici potest, idem productum
etiam esse $=(b+a)(b+c)(b+d)$, nec non $=(c+a)(c+b)(c+d)$,
denique etiam $=(d+a)(d+b)(d+c)$. Quare productum $pqr$ erit quadrans summae
$(a+b)(a+c)(a+d)+(b+a)(b+c)(b+d)+(c+a)(c+b)(c+d)+(d+a)(d+b)(d+c)$,
quam, si evolvatur, fore functionem rationalem integram radicum $a,b,c,d$ talem,
in quam omnes eadem ratione ingrediantur, nullo negotio a priori praevideri
potest. Tales vero functiones semper rationaliter per coëfficientes aequationis,
cuius radices sunt $a,b,c,d$, exprimi possunt. --- Idem etiam manifestum est,
si productum $pqr$ sub hanc formam redigatur:
\[
\tfrac12(a+b-c-d)\times\tfrac12(a+c-b-d)\times\tfrac12(a+d-b-c)
\]
quod productum evolutum omnes $a,b,c,d$ eodem modo implicaturum esse facile
praevideri potest. Simul periti facile hinc colligent, quomodo hoc ad altiores
aequationes applicari debeat. --- Completam demonstrationis expositionem, quam
hic apponere brevitas non permittit, una cum uberiori disquisitione de functionibus
plures variabiles eodem modo involventibus ad aliam occasionem mihi reservo.

Ceterum observo, praeter has quatuor obiectiones, adhuc quaedam alia in
demonstratione E. reprehendi posse, quae tamen silentio praetereo, ne forte censor
nimis severus esse videar, praesertim quum praecedentia satis ostendere videantur,
demonstrationem in ea quidem forma, in qua ab E. proposita est, pro
completa neutiquam haberi posse.

Post hanc demonstrationem, E. adhuc aliam viam theorema pro aequationibus,
quarum gradus non est potestas binaria, ad talium aequationum resolutionem
reducendi ostendit: attamen quum methodus haec pro aequationibus quarum

\SourceLeaf{022}
gradus est potestas binaria, nihil doceat, insuperque omnibus obiectionibus praecc.
(praeter quartam) aeque obnoxia sit ut demonstratio prima generalis: haud necesse
est illam hic fusius explicare.

\Article{9}
In eadem commentatione ill. E. theorema nostrum adhuc alia via confirmare
annixus est p 263, cuius summa continetur in his: Proposita aequatione
$x^n+Ax^{n-1}+Bx^{n-2}\ \text{etc.}=0$, hucusque quidem expressio analytica, quae ipsius
radices exprimat, inveniri non potuit, si exponens $n>4$; attamen certum esse
videtur (uti asserit E.), illam nihil aliud continere posse, quam operationes arithmeticas
et extractiones radicum eo magis complicatas, quo maior sit $n$. Si hoc
conceditur, E. optime ostendit, quantumvis inter se complicata sint signa radicalia,
tamen formulae valorem semper per formam $M+N\BareRoot{-1}$ repraesentabilem
fore, ita ut $M,N$ sint quantitates reales.

Contra hoc ratiocinium obiici potest, post tot tantorum geometrarum labores
perexiguam spem superesse, ad resolutionem generalem aequationum algebraicarum
umquam perveniendi, ita ut magis magisque verisimile fiat, talem resolutionem
omnino esse impossibilem et contradictoriam. Hoc eo minus paradoxum
videri debet, \textit{quum id, quod vulgo resolutio aequationis dicitur, proprie nihil aliud sit
quam ipsius reductio ad aequationes puras.} Nam aequationum purarum solutio hinc
non docetur sed supponitur, et si radicem aequationis $x^m=H$ per $\BareRoot[m]{H}$ exprimis,
illam neutiquam solvisti, neque plus fecisti, quam si ad denotandam radicem
aequationis $x^n+Ax^{n-1}+\text{etc.}=0$ signum aliquod excogitares, radicemque huic
aequalem poneres. Verum est, aequationes puras propter facilitatem ipsarum radices
per approximationem inveniendi, et propter nexum elegantem, quem omnes
radices inter se habent, prae omnibus reliquis multum praestare, adeoque neutiquam
vituperandum esse, quod analystae harum radices per signum peculiare denotaverunt:
attamen ex eo, quod hoc signum perinde ut signa arithmetica additionis,
subtractionis, multiplicationis, divisionis et evectionis ad dignitatem sub
nomine \textit{expressionum analyticarum} complexi sunt, minime sequitur cuiusvis aequationis
radicem per illas exhiberi posse. Seu, missis verbis, sine ratione sufficienti
supponitur, cuiusvis aequationis solutionem ad solutionem aequationum purarum
reduci posse. Forsan non ita difficile foret, impossibilitatem iam pro quinto gradu
omni rigore demonstrare, de qua re alio loco disquisitiones meas fusius proponam.
\SourceLeaf{023}
Hic sufficit, resolubilitatem generalem aequationum, in illo sensu acceptam. adhuc
valde dubiam esse, adeoque demonstrationem, cuius tota vis ab illa suppositione
pendet, in praesenti rei statu nihil ponderis habere.

\Article{10}
Postea etiam clar. \textsc{de Foncenex}, quum in demonstratione prima \textsc{Euleri} defectum
animadvertisset (supra art. 8 obiect. 4), quem tollere non poterat, adhuc
aliam viam tentavit et in comment. laudata p. 120 in medium protulit\HistoricalNote{7}.
Quae consistit in sequentibus.

Proposita sit aequatio $Z=0$, designante $Z$ functionem $m^{\mathrm{ti}}$ gradus incognitae
$z$. Si $m$ est numerus impar, iam constat, aequationem hanc habere
radicem realem; si vero $m$ est par, clar. F. sequenti modo probare conatur, aequationem
ad minimum unam radicem formae $p+q\BareRoot{-1}$ habere. Sit $m=2^n i$,
designante $i$ numerum imparem, supponaturque $zz+uz+M$ esse divisor
functionis $Z$. Tunc singuli valores ipsius $u$ erunt summae binarum radicum aequationis
$Z=0$ (mutato signo), quamobrem $u$ habebit $\frac{m\mathbin{.}m-1}{1\mathbin{.}2}=m^{\prime}$ valores,
et si $u$ per aequationem $U=0$ determinari supponitur (designante $U$ functionem
integram ipsius $u$ et coëfficientium cognitorum in $Z$), haec erit gradus $m^{\prime\mathrm{ti}}$.
Facile vero perspicitur, $m^{\prime}$ fore numerum formae $2^{n-1}i^{\prime}$, designante $i^{\prime}$ numerum
imparem. Iam nisi $m^{\prime}$ est impar, supponatur iterum, $uu+u^{\prime}u+M^{\prime}$ esse divisorem
ipsius $U$, patebitque per similia ratiocinia, $u^{\prime}$ determinari per aequationem $U^{\prime}=0$,
ubi $U^{\prime}$ sit functio $\frac{m^{\prime}\mathbin{.}m^{\prime}-1}{1\mathbin{.}2}^{\mathrm{ti}}$ gradus ipsius $u^{\prime}$. Posito vero $\frac{m^{\prime}\mathbin{.}m^{\prime}-1}{1\mathbin{.}2}=m^{\prime\prime}$, erit $m^{\prime\prime}$
numerus formae $2^{n-2}i^{\prime\prime}$, designante $i^{\prime\prime}$ numerum imparem. Iam nisi $m^{\prime\prime}$ est impar,
statuatur $u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime}+M^{\prime\prime}$ esse divisorem functionis $U^{\prime}$, determinabiturque
$u^{\prime\prime}$ per aequationem $U^{\prime\prime}=0$, quae si supponitur esse gradus $m^{\prime\prime\prime\mathrm{ti}}$, $m^{\prime\prime\prime}$ erit numerus
formae $2^{n-3}i^{\prime\prime\prime}$. Manifestum est, in serie aequationum $U=0$, $U^{\prime}=0$,
$U^{\prime\prime}=0$ etc. $n^{\mathrm{tam}}$ fore gradus imparis adeoque radicem realem habere. Statuemus
brevitatis gratia $n=3$, ita ut aequatio $U^{\prime\prime}=0$ radicem realem $u^{\prime\prime}$ habeat,
nullo enim negotio perspicitur, pro quovis alio valore ipsius $n$ idem ratiocinium
valere. Tunc coëfficientem $M^{\prime\prime}$ per $u^{\prime\prime}$ et coëfficientes in $U^{\prime}$ (quos fore functiones
integras coëfficientium in $Z$ facile intelligitur), sive per $u^{\prime\prime}$ et coëfficientes in

\SourceLeaf{024}
$Z$ rationaliter determinabilem fore asserit clar. de F., et proin realem. Hinc sequitur, radices aequationis $u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime}+M^{\prime\prime}=0$ sub forma $p+q\BareRoot{-1}$ contentas fore; eaedem vero manifesto aequationi $U^{\prime}=0$ satisfacient: quare dabitur valor aliquis ipsius $u^{\prime}$ sub forma $p+q\BareRoot{-1}$ contentus. Iam coëfficiens $M^{\prime}$ (eodem modo ut ante) rationaliter per $u^{\prime}$ et coëfficientes in $Z$ determinari potest, adeoque etiam sub forma $p+q\BareRoot{-1}$ contentus erit; quare aequationis $uu+u^{\prime}u+M^{\prime}$ radices sub eadem forma contentae erunt, simul vero aequationi $U=0$ satisfacient, i. e. aequatio haec habebit radicem sub forma $p+q\BareRoot{-1}$ contentam. Denique hinc simili ratione sequitur, etiam $M$ sub eadem forma contineri, nec non radicem aequationis $zz+uz+M=0$, quae manifesto etiam aequationi propositae $Z=0$ satisfaciet. Quamobrem quaevis aequatio ad minimum unam radicem formae $p+q\BareRoot{-1}$ habebit.

\Article{11}
Obiectiones 1, 2, 3, quas contra \textsc{Euleri} demonstrationem primam feci (art. 8), eandem vim contra hanc methodum habent, ea tamen differentia, ut obiectio secunda, cui \textsc{Euleri} demonstratio tantummodo in quibusdam casibus specialibus obnoxia erat, praesentem in omnibus casibus attingere debeat. Scilicet a priori demonstrari potest, etiamsi formula detur, quae coëfficientem $M^{\prime}$ rationaliter per $u^{\prime}$ et coëfficientes in $Z$ exprimat, hanc pro pluribus valoribus ipsius $u^{\prime}$ necessario indeterminatam fieri debere; similiterque formulam, quae coëfficientem $M^{\prime\prime}$ per $u^{\prime\prime}$ exhibeat, indeterminatam fieri pro quibusdam valoribus ipsius $u^{\prime\prime}$ etc. Hoc luculentissime perspicitur, si aequationem quarti gradus pro exemplo assumimus. Ponamus itaque $m=4$, sintque radices aequationis $Z=0$, hae $\alpha$, $\beta$, $\gamma$, $\delta$. Tum patet, aequationem $U=0$ fore sexti gradus ipsiusque radices $-(\alpha+\beta)$, $-(\alpha+\gamma)$, $-(\alpha+\delta)$, $-(\beta+\gamma)$, $-(\beta+\delta)$, $-(\gamma+\delta)$. Aequatio $U^{\prime}=0$ autem erit decimi quinti gradus, et valores ipsius $u^{\prime}$ hi
\[
\begin{gathered}
2\alpha+\beta+\gamma,\quad 2\alpha+\beta+\delta,\quad 2\alpha+\gamma+\delta,\\
2\beta+\alpha+\gamma,\quad 2\beta+\alpha+\delta,\quad 2\beta+\gamma+\delta,\\
2\gamma+\alpha+\beta,\quad 2\gamma+\alpha+\delta,\quad 2\gamma+\beta+\delta,\\
2\delta+\alpha+\beta,\quad 2\delta+\alpha+\gamma,\quad 2\delta+\beta+\gamma,\\
\alpha+\beta+\gamma+\delta,\quad\alpha+\beta+\gamma+\delta,\quad\alpha+\beta+\gamma+\delta
\end{gathered}
\]
Iam in hac aequatione, quippe cuius gradus est impar, subsistendum erit, habebitque ea revera radicem realem $\alpha+\beta+\gamma+\delta$ (quae primo coëfficienti in $Z$ mutato signo aequalis adeoque non modo realis sed etiam rationalis erit. si coëfficien\SourceLeaf{025}tes in $Z$ sunt rationales). Sed nullo negotio perspici potest, si formula detur, quae valorem ipsius $M^{\prime}$ per valorem respondentem ipsius $u^{\prime}$ rationaliter exhibeat, hanc necessario pro $u^{\prime}=\alpha+\beta+\gamma+\delta$ indeterminatam fieri. Hic enim valor \textit{ter} erit radix aequationis $U^{\prime}=0$, respondebuntque ipsi tres valores ipsius $M^{\prime}$, puta $(\alpha+\beta)(\gamma+\delta)$, $(\alpha+\gamma)(\beta+\delta)$ et $(\alpha+\delta)(\beta+\gamma)$, qui omnes irrationales esse possunt. Manifesto autem formula rationalis neque valorem irrationalem ipsius $M^{\prime}$ in hoc casu producere posset, neque tres valores diversos. Ex hoc specimine satis colligi potest, methodum clar. \textsc{de Foncenexii} neutiquam esse satisfacientem, sed si ab omni parte completa reddi debeat, multo profundius in theoriam eliminationis inquiri oportere.

\Article{12}
Denique ill. \textsc{La Grange} de theoremate nostro egit in comm. \textit{Sur la forme des racines imaginaires des équations, Nouv. Mém. de l'Acad. de Berlin} 1772, p. 222 sqq. Magnus hic geometra imprimis operam dedit, defectus in \textsc{Euleri} demonstratione prima supplere et revera praesertim ea, quae supra (art. 8) obiectionem secundam et quartam constituunt, tam profunde perscrutatus est. ut nihil amplius desiderandum restet, nisi forsan in disquisitione anteriori super theoria eliminationis (cui investigatio haec tota innititur) quaedam dubia superesse videantur. --- Attamen obiectionem tertiam omnino non attigit, quin etiam tota disquisitio superstructa est suppositioni, quamvis aequationem $m^{\mathrm{ti}}$ gradus revera $m$ radices habere.

Probe itaque iis, quae hucusque exposita sunt, perpensis, demonstrationem novam theorematis gravissimi ex principiis omnino diversis petitam peritis haud ingratam fore spero, quam exponere statim aggredior.

\Article{13}
\textsc{Lemma.} \textit{Denotante $m$ numerum integrum positivum quemcunque, functio $\sin\varphi\mathbin{.}x^m-\sin m\varphi\mathbin{.}r^{m-1}x+\sin(m-1)\varphi\mathbin{.}r^m$ divisibilis erit per $xx-2\cos\varphi\mathbin{.}rx+rr$.}

\textit{Demonstr.} Pro $m=1$ functio illa fit $=0$ adeoque per quemcunque factorem divisibilis; pro $m=2$ quotiens fit $\sin\varphi$, et pro quovis valore maiori quotiens erit $\sin\varphi\mathbin{.}x^{m-2}+\sin2\varphi\mathbin{.}rx^{m-3}+\sin3\varphi\mathbin{.}rrx^{m-4}+\text{etc.}+\sin(m-1)\varphi\mathbin{.}r^{m-2}$. Facile enim confirmatur, multiplicata hac functione per $xx-2\cos\varphi\mathbin{.}rx+rr$, productum functioni propositae aequale fieri.

\SourceLeaf{026}
\Article{14}
\textsc{Lemma.} \textit{Si quantitas $r$ angulusque $\varphi$ ita sunt determinati, ut habeantur aequationes}
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi+Br^{m-2}\cos(m-2)\varphi+\text{etc.}\\
&\hspace{3em}+Krr\cos2\varphi+Lr\cos\varphi+M=0\quad.\quad.\quad[1]\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi+Br^{m-2}\sin(m-2)\varphi+\text{etc.}\\
&\hspace{3em}+Krr\sin2\varphi+Lr\sin\varphi=0\quad.\quad.\quad[2]
\end{aligned}
\]
\textit{functio $x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+Kxx+Lx+M=X$ divisibilis erit per factorem duplicem $xx-2\cos\varphi\mathbin{.}rx+rr$, si modo $r\sin\varphi$ non $=0$; si vero $r\sin\varphi=0$, eadem functio divisibilis erit per factorem simplicem $x-r\cos\varphi$.}

\textit{Demonstr.} I. Ex art. praec. omnes sequentes quantitates divisibiles erunt per $xx-2\cos\varphi\mathbin{.}rx+rr$:
{\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{rll}
\sin\varphi\mathbin{.}rx^m&-\sin m\varphi\mathbin{.}r^m x&+\sin(m-1)\varphi\mathbin{.}r^{m+1}\\
A\sin\varphi\mathbin{.}rx^{m-1}&-A\sin(m-1)\varphi\mathbin{.}r^{m-1}x&+A\sin(m-2)\varphi\mathbin{.}r^m\\
B\sin\varphi\mathbin{.}rx^{m-2}&-B\sin(m-2)\varphi\mathbin{.}r^{m-2}x&+B\sin(m-3)\varphi\mathbin{.}r^{m-1}\\
&\text{etc.}&\text{etc.}\\
K\sin\varphi\mathbin{.}rxx&-K\sin2\varphi\mathbin{.}rrx&+K\sin\varphi\mathbin{.}r^3\\
L\sin\varphi\mathbin{.}rx&-L\sin\varphi\mathbin{.}rx&\qquad *\\
M\sin\varphi\mathbin{.}r&\qquad *&+M\sin(-\varphi)\mathbin{.}r
\end{array}
\]
}
Quamobrem etiam summa harum quantitatum per $xx-2\cos\varphi\mathbin{.}rx+rr$ divisibilis erit. At singularum partes primae constituunt summam $\sin\varphi\mathbin{.}rX$; secundae additae dant $0$, propter $[2]$; tertiarum vero aggregatum quoque evanescere, facile perspicitur, si $[1]$ multiplicatur per $\sin\varphi$, $[2]$ per $\cos\varphi$, productumque illud ab hoc subducitur. Unde sequitur, functionem $\sin\varphi\mathbin{.}rX$ divisibilem esse per $xx-2\cos\varphi\mathbin{.}rx+rr$, adeoque, nisi fuerit $r\sin\varphi=0$, etiam functionem $X$. Q. E. P.

II. Si vero $r\sin\varphi=0$, erit aut $r=0$ aut $\sin\varphi=0$. In casu priori erit $M=0$, propter $[1]$, adeoque $X$ per $x$ sive per $x-r\cos\varphi$ divisibilis; in posteriori erit $\cos\varphi=\pm1$, $\cos2\varphi=+1$, $\cos3\varphi=\pm1$ et generaliter $\cos n\varphi=\cos\varphi^n$. Quare propter $[1]$ fiet $X=0$, statuendo $x=r\cos\varphi$, et proin functio $X$ per $x-r\cos\varphi$ erit divisibilis. Q. E. S.

\SourceLeaf{027}
\Article{15}
Theorema praecedens plerumque adiumento quantitatum imaginariarum demonstratur, vid. \textsc{Euler} \textit{Introd. in Anal. Inf.} T. I. p. 110; operae pretium esse duxi, ostendere, quomodo aeque facile absque illarum auxilio erui possit. Manifestum iam est, ad demonstrationem theorematis nostri nihil aliud requiri quam ut ostendatur: \textit{Proposita functione quacunque $X$ formae $x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+Lx+M$, $r$ et $\varphi$ ita determinari posse, ut aequationes $[1]$ et $[2]$ locum habeant.} Hinc enim sequitur, $X$ habere factorem realem primi vel secundi gradus; divisio autem necessario producet quotientem realem inferioris gradus, qui ex eadem ratione quoque factorem primi vel secundi gradus habebit. Per continuationem huius operationis $X$ tandem in factores reales simplices vel duplices resolvetur. Illud itaque theorema demonstrare, propositum est sequentium disquisitionum.

\Article{16}
Concipiatur planum fixum infinitum (planum tabulae, fig. 1), et in hoc recta fixa infinita $GC$ per punctum fixum $C$ transiens. Assumta aliqua longitudine pro unitate ut omnes rectae per numeros exprimi possint, erigatur in quovis puncto plani $P$, cuius distantia a centro $C$ est $r$ angulusque $GCP=\varphi$, perpendiculum aequale valori expressionis
\[
r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi+\text{etc.}+Lr\sin\varphi
\]
quem brevitatis gratia in sequentibus semper per $T$ designabo. Distantiam $r$ semper tamquam positivam considero, et pro punctis, quae axi ab altera parte iacent, angulus $\varphi$ aut tamquam duobus rectis maior, aut tamquam negativus (quod hic eodem redit) spectari debet. Extremitates horum perpendiculorum (quae pro valore positivo ipsius $T$ supra planum accipiendae sunt, pro negativo infra, pro evanescente in plano ipso) erunt ad superficiem curvam continuam quaquaversum infinitam, quam brevitatis gratia in sequentibus \textit{superficiem primam} vocabo. Prorsus simili modo ad idem planum et centrum eundemque axem referatur alia superficies, cuius altitudo supra quodvis plani punctum sit
\[
r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi+\text{etc.}+Lr\cos\varphi+M
\]
quam expressionem brevitatis gratia semper per $U$ denotabo. Superficiem vero hanc, quae etiam continua et quaquaversum infinita erit, per denominationem

\SourceLeaf{028}
\textit{superficiei secundae} a priori distinguam. Tunc manifestum est, totum negotium in eo versari, ut demonstretur, ad minimum unum punctum dari, quod simul in plano, in superficie prima et in superficie secunda iaceat.

\Article{17}
Facile perspici potest, superficiem primam partim supra planum partim infra planum iacere; patet enim distantiam a centro $r$ tam magnam accipi posse, ut reliqui termini in $T$ prae primo $r^m\sin m\varphi$ evanescant; hic vero, angulo $\varphi$ rite determinato, tam positivus quam negativus fieri potest. Quare planum fixum necessario a superficie prima secabitur; hanc plani cum superficie prima intersectionem vocabo \textit{lineam primam}; quae itaque determinabitur per aequationem $T=0$. Ex eadem ratione planum a superficie secunda secabitur; intersectio constituet curvam per aequationem $U=0$ determinatam, quam \textit{lineam secundam} appellabo. Proprie utraque curva ex pluribus ramis constabit, qui omnino seiuncti esse possunt, singuli vero erunt lineae continuae. Quin adeo linea prima semper erit talis, quam complexam vocant, axisque $GC$ tamquam pars huius curvae spectanda; quicunque enim valor ipsi $r$ tribuatur, $T$ semper fiet $=0$, quando $\varphi$ aut $=0$ aut $=180^{0}$. Sed praestat complexum cunctorum ramorum per omnia puncta, ubi $T=0$, transeuntium tamquam unam curvam considerare (secundum usum in geometria sublimiori generaliter receptum), similiterque cunctos ramos per omnia puncta transeuntes, ubi $U=0$. Patet iam, rem eo reductam esse, ut demonstretur, ad minimum unum punctum in plano dari, ubi ramus aliquis lineae primae a ramo lineae secundae secetur. Ad hunc finem indolem harum linearum propius contemplari oportebit.

\Article{18}
Ante omnia observo, utramque curvam esse algebraicam, et quidem, si ad coordinatas orthogonales revocetur, ordinis $m^{\mathrm{ti}}$. Sumto enim initio abscissarum in $C$, abscissisque $x$ versus $G$, applicatis $y$ versus $P$, erit $x=r\cos\varphi$, $y=r\sin\varphi$, adeoque generaliter, quidquid sit $n$,
\[
\begin{aligned}
r^n\sin n\varphi={}&nx^{n-1}y-\frac{n\mathbin{.}n-1\mathbin{.}n-2}{1\mathbin{.}2\mathbin{.}3}x^{n-3}y^3\\
&+\frac{n\mathbin{.}\mathbin{.}\mathbin{.}n-4}{1\mathbin{.}\mathbin{.}\mathbin{.}\mathbin{.}5}x^{n-5}y^5-\text{etc.},\\
r^n\cos n\varphi={}&x^n-\frac{n\mathbin{.}n-1}{1\mathbin{.}2}x^{n-2}yy\\
&+\frac{n\mathbin{.}n-1\mathbin{.}n-2\mathbin{.}n-3}{1\mathbin{.}2\mathbin{.}3\mathbin{.}4}x^{n-4}y^4-\text{etc.}
\end{aligned}
\]
Quamobrem tum $T$ tum $U$ constabunt ex pluribus huiusmodi terminis $ax^{\alpha}y^{\beta}$,
\SourceLeaf{029}
denotantibus $\alpha$, $\beta$ numeros integros positivos, quorum summa, ubi maxima est, fit $=m$. Ceterum facile praevideri potest, cunctos terminos ipsius $T$ factorem $y$ involvere, adeoque lineam primam proprie ex recta (cuius aequatio $y=0$) et curva ordinis $m-1^{\mathrm{ti}}$ compositam esse; sed necesse non est ad hanc distinctionem hic respicere.

Maioris momenti erit investigatio, an linea prima et secunda crura infinita habeant, et quot qualiaque. In distantia infinita a puncto $C$ linea prima, cuius aequatio $\sin m\varphi+\frac{A}{r}\sin(m-1)\varphi+\frac{B}{rr}\sin(m-2)\varphi\ \text{etc.}=0$, confundetur cum linea, cuius aequatio $\sin m\varphi=0$. Haec vero exhibet $m$ lineas rectas in puncto $C$ se secantes, quarum prima est axis $GCG^{\prime}$, reliquae contra hanc sub angulis $\frac{1}{m}180$, $\frac{2}{m}180$, $\frac{3}{m}180$ etc. graduum inclinatae. Quare linea prima $2m$ ramos infinitos habet, qui peripheriam circuli radio infinito descripti in $2m$ partes aequales dispertiuntur, ita ut peripheria a ramo primo secetur in concursu circuli et axis, a secundo in distantia $\frac{1}{m}180^{0}$, a tertio in distantia $\frac{2}{m}180^{0}$ etc. Eodem modo linea secunda in distantia infinita a centro habebit asymptotam per aequationem $\cos m\varphi=0$ expressam, quae est complexus $m$ rectarum in puncto $C$ sub aequalibus angulis itidem se secantium, ita tamen, ut prima cum axe $CG$ constituat angulum $\frac{1}{m}90^{0}$, secunda angulum $\frac{3}{m}90^{0}$, tertia angulum $\frac{5}{m}90^{0}$ etc. Quare linea secunda etiam $2m$ ramos infinitos habebit, quorum singuli medium locum inter binos ramos proximos lineae primae occupabunt, ita ut peripheriam circuli radio infinite magno descripti in punctis, quae $\frac{1}{m}90^{0}$, $\frac{3}{m}90^{0}$, $\frac{5}{m}90^{0}$ etc. ab axe distant, secent. Ceterum palam est, axem ipsum semper duos ramos infinitos lineae primae constituere, puta primum et $m+1^{\mathrm{tum}}$. Luculentissime hic ramorum situs exhibetur in fig. 2, pro casu $m=4$ constructa, ubi rami lineae secundae, ut a ramis lineae primae distinguantur, punctati exprimuntur, quod etiam de figura quarta est tenendum\HistoricalNote{8}. --- Quum vero hae conclusiones maximi momenti sint, quantitatesque infinite magnae quosdam lectores offendere possint: illas etiam absque infinitorum subsidio in art. sequ. eruere docebo.

\Article{19}
\textsc{Theorema.} \textit{Manentibus cunctis ut supra, ex centro $C$ describi poterit circulus,}

\SourceLeaf{030}
\textit{in cuius peripheria sint $2m$ puncta, in quibus $T=0$, totidemque, in quibus $U=0$, et quidem ita, ut singula posteriora inter bina priorum iaceant.}

Sit summa omnium coëfficientium $A,B$ etc. $K,L,M$ positive acceptorum $=S$, accipiaturque $R$ simul $>S\BareRoot{2}$ et $>1$\HistoricalNote{9}: tum dico in circulo radio $R$ descripto ea, quae in theoremate enunciata sunt, necessario locum habere. Scilicet designato brevitatis gratia eo puncto huius circumferentiae, quod $\frac1m45$ gradibus ab ipsius concursu cum laeva parte axis distat, sive pro quo $\varphi=\frac1m45^{0}$, per (1); similiter eo puncto, quod $\frac3m45^{0}$ ab hoc concursu distat, sive pro quo $\varphi=\frac3m45^{0}$, per (3); porro eo, ubi $\varphi=\frac5m45^{0}$, per (5) etc. usque ad $(8m-1)$, quod $\frac{8m-1}m45$ gradibus ab illo concursu distat, si semper versus eandem partem progrederis, (aut $\frac1m45^{0}$ a parte opposita), ita ut omnino $4m$ puncta in peripheria habeantur, aequalibus intervallis dissita: iacebit inter $(8m-1)$ et (1) unum punctum, pro quo $T=0$; nec non sita erunt similia puncta singula inter (3) et (5); inter (7) et (9); inter (11) et (13) etc., quorum itaque multitudo $2m$; eodemque modo singula puncta, pro quibus $U=0$, iacebunt inter (1) et (3); inter (5) et (7); inter (9) et (11), quorum multitudo igitur etiam $=2m$; denique praeter haec $4m$ puncta alia in tota peripheria non dabuntur, pro quibus vel $T$ vel $U$ sit $=0$.

\textit{Demonstr.} I. In puncto (1) erit $m\varphi=45^{0}$ adeoque
\[ T=R^{m-1}(R\BareRoot{\tfrac12}+A\sin(m-1)\varphi+\tfrac BR\sin(m-2)\varphi+\text{etc.}+\tfrac L{R^{m-2}}\sin\varphi)
\] summa vero $A\sin(m-1)\varphi+\frac BR\sin(m-2)\varphi$ etc. certo non poterit esse maior quam $S$, adeoque necessario erit minor quam $R\BareRoot{\frac12}$: unde sequitur, in hoc puncto valorem ipsius $T$ certo esse positivum. A potiori itaque $T$ valorem positivum habebit, quando $m\varphi$ inter $45^{0}$ et $135^{0}$ iacet, i. e. a puncto (1) usque ad (3) valor ipsius $T$ semper positivus erit. Ex eadem ratione $T$ a puncto (9) usque ad (11) positivum valorem ubique habebit, et generaliter a quovis puncto $(8k+1)$ usque ad $(8k+3)$, denotante $k$ integrum quemcunque. Simili modo $T$ ubique inter (5) et (7), inter (13) et (15) etc. et generaliter inter $(8k+5)$ et $(8k+7)$ valorem negativum habebit, adeoque in omnibus his intervallis nullibi poterit esse $=0$. Sed quoniam in (3) hic valor est positivus, in (5) negativus: necessario alicubi inter (3) et (5) erit $=0$; nec non alicubi inter (7) et (9); inter (11) et (13) etc.
\SourceLeaf{031}
usque ad intervallum inter $(8m-1)$ et (1) incl., ita ut omnino in $2m$ punctis habeatur $T=0$. Q. E. P.

II. Quod vero praeter haec $2m$ puncta, alia, hac proprietate praedita, non dantur, ita cognoscitur. Quum inter (1) et (3); inter (5) et (7) etc. nulla sint, aliter fieri non posset, ut plura talia puncta exstent, quam si in aliquo intervallo inter (3) et (5), vel inter (7) et (9) etc. ad minimum duo iacerent. Tum vero necessario in eodem intervallo $T$ alicubi esset \textit{maximum}, vel \textit{minimum}, adeoque $\frac{\mathrm dT}{\mathrm d\varphi}=0$. Sed $\frac{\mathrm dT}{\mathrm d\varphi}=mR^{m-2}(R\cos m\varphi+\frac{m-1}mA\cos(m-1)\varphi+\text{etc.})$ et $\cos m\varphi$ inter (3) et (5) semper est negativus et $>\BareRoot{\frac12}$. Unde facile perspicitur, in toto hoc intervallo $\frac{\mathrm dT}{\mathrm d\varphi}$ esse quantitatem negativam; eodemque modo inter (7) et (9) ubique positivam; inter (11) et (13) negativam etc., ita ut in nullo horum intervallorum esse possit 0, adeoque suppositio consistere nequeat. Quare etc. Q. E. S.

III. Prorsus simili modo demonstratur, $U$ habere valorem negativum ubique inter (3) et (5), inter (11) et (13) etc. et generaliter inter $(8k+3)$ et $(8k+5)$; positivum vero inter (7) et (9), inter (15) et (17) etc. et generaliter inter $(8k+7)$ et $(8k+9)$. Hinc statim sequitur, $U=0$ fieri debere alicubi inter (1) et (3), inter (5) et (7) etc., i. e. in $2m$ punctis. In nullo vero horum intervallorum fieri poterit $\frac{\mathrm dU}{\mathrm d\varphi}=0$ (quod facile simili modo ut supra probatur): quamobrem plura quam illa $2m$ puncta in circuli peripheria non dabuntur, in quibus fiat $U=0$. Q. E. T. et Q.

Ceterum ea theorematis pars, secundum quam plura quam $2m$ puncta non dantur, in quibus $T=0$, neque plura quam $2m$, in quibus $U=0$, etiam inde demonstrari potest, quod per aequationes $T=0$, $U=0$ exhibentur curvae $m^{\mathrm{ti}}$ ordinis, quales a circulo tamquam curva secundi ordinis in pluribus quam $2m$ punctis secari non posse, ex geometria sublimiori constat.

\Article{20} Si circulus alius radio maiori quam $R$ ex eodem centro describitur, eodemque modo dividitur: etiam in hoc inter puncta (3) et (5) iacebit punctum unum, in quo $T=0$, itemque inter (7) et (9) etc., perspicieturque facile, quo minus radius huius circuli a radio $R$ differat, eo propius huiusmodi puncta inter (3) et (5) in utriusque circumferentia sita esse debere. Idem etiam locum habebit, si circulus radio aliquantum minori quam $R$, attamen maiori quam $S\BareRoot{2}$ et 1, describitur. Ex his nullo negotio intelligitur, circuli radio $R$ descripti

\SourceLeaf{032}
circumferentiam in eo puncto inter (3) et (5), ubi $T=0$, revera \textit{secari} ab aliquo ramo lineae primae; idemque valet de reliquis punctis, ubi $T=0$. Eodem modo patet. circumferentiam circuli huius in omnibus $2m$ punctis, ubi $U=0$, ab aliquo ramo lineae secundae secari. Hae conclusiones etiam sequenti modo exprimi possunt: Descripto circulo debitae magnitudinis e centro $C$, in hunc intrabunt $2m$ rami lineae primae totidemque rami lineae secundae, et quidem ita, ut bini rami proximi lineae primae per aliquem ramum lineae secundae ab invicem separentur. Vid. fig. 2, ubi circulus iam non infinitae sed finitae magnitudinis erit, numerique singulis ramis adscripti cum numeris, per quos in art. praec. et hoc limites certos in peripheria brevitatis caussa designavi, non sunt confundendi.

\Article{21} Iam ex hoc situ relativo ramorum in circulum intrantium tot modis diversis deduci potest, intersectionem alicuius rami lineae primae cum ramo lineae secundae intra circulum necessario dari, ut, quaenam potissimum methodus prae reliquis eligenda sit, propemodum nesciam. Luculentissima videtur esse haec: Designemus (fig. 2) punctum peripheriae circuli, ubi a laeva axis parte (quae ipsa est unus ex $2m$ ramis lineae primae) secatur, per 0; punctum proximum, ubi ramus lineae secundae intrat, per 1; punctum huic proximum, ubi secundus lineae primae ramus intrat, per 2, et sic porro usque ad $4m-1$, ita ut in quovis puncto numero pari signato ramus lineae secundae in circulum intret, contra ramus lineae secundae in omnibus punctis per numerum imparem expressis. Iam ex geometria sublimiori constat, quamvis curvam algebraicam, (sive singulas cuiusvis curvae algebraicae partes, si forte e pluribus composita sit) aut in se redeuntem aut utrimque in infinitum excurrentem esse, adeoque si ramus aliquis curvae algebraicae in spatium definitum intret, eundem necessario ex hoc spatio rursus alicubi exire debere\HistoricalNote{10}. Hinc concluditur facile, quodvis punctum numero pari \SourceLeaf{033}
signatum (seu, brevitatis caussa, \textit{quodvis punctum par}) per ramum lineae primae cum alio puncto pari intra circulum iunctum esse debere, similiterque quodvis punctum numero impari notatum cum alio simili puncto per ramum lineae secundae. Quamquam vero haec binorum punctorum connexio secundum indolem functionis $X$ perquam diversa esse potest, ita ut in genere determinari nequeat, tamen facile demonstrari potest, \textit{quaecunque demum illa sit, semper intersectionem lineae primae cum linea secunda oriri.}

\Article{22} Demonstratio huius necessitatis commodissime apagogice repraesentari posse videtur. Scilicet supponamus, iunctionem binorum quorumque punctorum parium, et binorum quorumque punctorum imparium ita adornari posse, ut nulla intersectio rami lineae primae cum ramo lineae secundae inde oriatur. Quoniam axis est pars lineae primae, manifesto punctum 0 cum puncto $2m$ iunctum erit. Punctum 1 itaque cum nullo puncto ultra axem sito, i. e. cum nullo puncto per numerum maiorem quam $2m$ expresso iunctum esse potest, alioquin enim linea iungens necessario axem secaret. Si itaque 1 cum puncto $n$ iunctum esse supponitur, erit $n<2m$. Ex simili ratione si 2 cum $n^{\prime}$ iunctum esse statuitur, erit $n^{\prime}<n$, quia alioquin ramus $2\ldots n^{\prime}$ ramum $1\ldots n$ necessario secaret. Ex eadem caussa punctum 3 cum aliquo punctorum inter 4 et $n^{\prime}$ iacentium iunctum erit, patetque si 3, 4, 5 etc. iuncta esse supponantur cum $n^{\prime\prime}$, $n^{\prime\prime\prime}$, $n^{\prime\prime\prime\prime}$ etc., $n^{\prime\prime\prime}$ iacere inter 5 et $n^{\prime\prime}$, $n^{\prime\prime\prime\prime}$ inter 6 et $n^{\prime\prime\prime}$ etc. Unde perspicuum est, tandem ad aliquod punctum $h$ perventum iri, quod cum puncto $h+2$ iunctum sit, et tum ramus, qui in puncto $h+1$ in circulum intrat, necessario ramum puncta $h$ et $h+2$ iungentem secabit. Quia autem alter horum duorum ramorum ad lineam primam, alter ad secundam pertinebit, manifestum iam est, suppositionem esse contradictoriam, adeoque necessario alicubi intersectionem lineae primae cum linea secunda fieri.
\SourceLeaf{034}
Si haec cum praecedentibus iunguntur. ex omnibus disquisitionibus explicatis colligetur, theorema, \textit{quamvis functionem algebraicam rationalem integram unius indeterminatae in factores reales primi vel secundi gradus resolvi posse}, omni rigore demonstratum.

\Article{23} Ceterum haud difficile ex iisdem principiis deduci potest, non solum unam sed ad minimum $m$ intersectiones lineae primae cum secunda dari, quamquam etiam fieri potest, ut linea prima a pluribus ramis lineae secundae in eodem puncto secetur, in quo casu functio $X$ plures factores aequales habebit. Attamen quum hic sufficiat, unius intersectionis necessitatem demonstravisse, fusius huic rei brevitatis caussa non immoror. Ex eadem ratione etiam alias harum linearum proprietates hic uberius non persequor, e. g. intersectionem semper fieri sub angulis rectis; aut si plura crura utriusque curvae in eodem puncto conveniant, totidem crura lineae primae affore, quot crura lineae secundae, haecque alternatim posita esse, et sub aequalibus angulis se secare etc.

Denique observo, minime impossibile esse, ut demonstratio praecedens, quam hic principiis geometricis superstruxi, etiam in forma mere analytica exhibeatur: sed eam repraesentationem, quam hic explicavi, minus abstractam evadere credidi, verumque nervum probandi hic multo clarius ob oculos poni, quam a demonstratione analytica exspectari possit.

Coronidis loco adhuc aliam methodum theorema nostrum demonstrandi addigitabo, quae primo aspectu non modo a demonstratione praecedente, sed etiam ab omnibus demonstrationibus reliquis supra enarratis maxime diversa esse videbitur, et quae nihilominus cum \textsc{d'Alembert}iana, si ad essentiam spectas proprie eadem est. Cum qua illam comparare, parallelismumque inter utramque explorare peritis committo, in quorum gratiam unice subiuncta est.

\Article{24} Supra planum figurae 4 relative ad axem $CG$ punctumque fixum $C$ descriptas suppono superficiem primam et secundam eodem modo ut supra. Accipe punctum quodcunque in aliquo ramo lineae primae situm sive ubi $T=0$, (e. g. quodlibet punctum $M$ in axe iacens), et nisi in hoc etiam $U=0$, progredere ex hoc puncto in linea prima versus eam partem, versus quam magnitudo \SourceLeaf{035}
absoluta ipsius $U$ decrescit. Si forte in puncto $M$ valor absolutus ipsius $U$ versus utramque partem decrescit, arbitrarium est, quorsum progrediaris; quid vero faciendum sit, si $U$ versus utramque partem crescat, statim docebo. Manifestum est itaque, dum semper in linea prima progrediaris, necessario tandem te ad punctum perventurum, ubi $U=0$, aut ad tale, ubi valor ipsius $U$ fiat minimum, e. g. punctum $N$. In priori casu quod quaerebatur, inventum est; in posteriori vero demonstrari potest, in hoc puncto plures ramos lineae primae sese intersecare (et quidem multitudinem parem ramorum), quorum semissis ita comparati sint, ut si in aliquem eorum deflectas (sive huc sive illuc) valor ipsius $U$ adhucdum decrescere pergat. (Demonstrationem huius theorematis, prolixiorem quam difficiliorem brevitatis gratia supprimere debeo.) In hoc itaque ramo iterum progredi poteris, donec $U$ aut fiat $=0$ (uti in fig. 4 evenit in $P$), aut denuo minimum. Tum rursus deflectes, necessarioque tandem ad punctum pervenies, ubi sit $U=0$.

Contra hanc demonstrationem obiici posset dubium, annon possibile sit, ut quantumvis longe progrediaris, et quamvis valor ipsius $U$ semper decrescat, tamen haec decrementa continuo tardiora fiant, et nihilominus ille valor limitem aliquem nusquam attingat; quae obiectio responderet quartae in art. 6. Sed haud difficile foret, terminum aliquem assignare, quem simulac transieris, valor ipsius $U$ necessario non modo semper rapidius mutari debeat, sed etiam \textit{decrescere} non amplius possit, ita ut antequam ad hunc terminum perveneris, necessario valor 0 iam affuisse debeat. Hoc vero et reliqua, quae in hac demonstratione addigitare tantummodo potui, alia occasione fusius exsequi mihi reservo.

\begin{center}
\rule{8cm}{0.3pt}\\[8pt]
\textit{Principia quibus haecce demonstratio innititur deteximus Initio Octob.} 1797.\\[8pt]
\rule{5cm}{0.3pt}
\end{center}

\clearpage
\SourceLeaf{036}
\pdfbookmark[1]{Figurae 1–4}{orig-first-paper-figures}
\thispagestyle{empty}
\begin{center}
\resizebox{\linewidth}{!}{

}

\small\textit{Gauss Werke Band III Seite 30}
\end{center}
\clearpage

\SourceLeaf{038}
\pdfbookmark[0]{Demonstratio nova altera}{orig-second-paper}\hypertarget{orig-second-paper}{}\zlabel{orig-second-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.25in}
{\large\bfseries DEMONSTRATIO NOVA ALTERA}\par
\vspace{.18in}
THEOREMATIS\par
\vspace{.35in}
{\Large\bfseries OMNEM FUNCTIONEM ALGEBRAICAM\par
\medskip RATIONALEM INTEGRAM}\par
\vspace{.25in}
UNIUS VARIABILIS\par
\vspace{.25in}
{\bfseries IN FACTORES REALES PRIMI VEL SECUNDI GRADUS}\par
\vspace{.25in}
RESOLVI POSSE\par
\vspace{.6in}
A U C T O R E\par
\vspace{.3in}
{\large CAROLO FRIDERICO GAUSS}\par
\vspace{.35in}
SOCIETATI REGIAE SCIENTIARUM TRADITA 1815. DEC. 7.\par
\vspace{.65in}
\rule{.88\linewidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.\par}
\medskip
Gottingae \textsc{mdcccxvi}.\par
\medskip
\rule{.88\linewidth}{.3pt}
\end{center}
\clearpage

\SourceLeaf{040}
\fancyhead[L]{\small DEMONSTRATIO NOVA ALTERA THEOREMATIS}
\begin{center}
\textbf{DEMONSTRATIO NOVA ALTERA THEOREMATIS}\\[12pt]
\textbf{OMNEM FUNCTIONEM ALGEBRAICAM RATIONALEM INTEGRAM}\\[12pt]
UNIUS VARIABILIS\\[12pt]
\textbf{IN FACTORES REALES PRIMI VEL SECUNDI GRADUS RESOLVI POSSE.}\\[12pt]
\rule{3cm}{0.3pt}
\end{center}

\SecondArticle{1} Quamquam demonstratio theorematis de resolutione functionum algebraicarum integrarum in factores, quam in commentatione sedecim abhinc annis promulgata tradidi, tum respectu rigoris tum simplicitatis nihil desiderandum relinquere videatur, tamen haud ingratum fore geometris spero, si iterum ad eandem quaestionem gravissimam revertar, atque e principiis prorsus diversis demonstrationem alteram haud minus rigorosam adstruere coner. Pendet scilicet illa demonstratio prior, partim saltem, a considerationibus geometricis: contra ea, quam hic exponere aggredior, principiis mere analyticis innixa erit. Methodorum analyticarum, per quas usque ad illud quidem tempus alii geometrae theorema nostrum demonstrare susceperunt, insigniores loco citato recensui, et quibus vitiis laborent copiose exposui. Quorum gravissimum ac vere radicale omnibus illis conatibus, perinde ac recentioribus, qui quidem mihi innotuerunt, commune: quod tamen neutiquam inevitabile videri in demonstratione analytica, iam tunc declaravi. Esto iam penes peritos iudicium, an fides olim data per has novas curas plene sit liberata.

\SecondArticle{2} Disquisitioni principali quaedam praeliminares praemittentur, tum ne quid deesse videatur, tum quod ipsa forsan tractatio iis quoque, quae ab aliis iam \SourceLeaf{041}
delibata fuerant, novam qualemcunque lucem affundere poterit. Ac primo quidem de altissimo divisore communi duarum functionum algebraicarum integrarum unius indeterminatae agemus. Ubi praemonendum, hic semper tantum de functionibus integris sermonem esse: e qualibus duabus si productum confletur, utraque huius \textit{divisor} vocatur. Divisoris \textit{ordo} ex exponente summae potestatis indeterminatae quam continet diiudicatur, nulla prorsus coëfficientium numericorum ratione habita. Ceterum quae ad divisores communes functionum pertinent, eo brevius absolvere licet, quod iis, quae ad divisores communes numerorum spectant, omnino sunt analoga.

Propositis duabus functionibus $Y,Y^{\prime}$ indeterminatae $x$, quarum prior sit ordinis altioris aut saltem non inferioris quam posterior, formabimus aequationes sequentes
\[
\begin{gathered} Y=qY^{\prime}+Y^{\prime\prime}\\ Y^{\prime}=q^{\prime}Y^{\prime\prime}+Y^{\prime\prime\prime}\\ Y^{\prime\prime}=q^{\prime\prime}Y^{\prime\prime\prime}+Y^{\prime\prime\prime\prime}\\ \text{etc. usque ad}\\ Y^{(\mu-1)}=q^{(\mu-1)}Y^{(\mu)}
\end{gathered}
\] ea scilicet lege, ut primo $Y$ dividatur sueto more per $Y^{\prime}$; dein $Y^{\prime}$ per residuum primae divisionis $Y^{\prime\prime}$, quod erit ordinis inferioris quam $Y^{\prime}$; tunc rursus residuum primum per secundum $Y^{\prime\prime\prime}$ et sic porro, donec ad divisionem absque residuo perveniatur, quod tandem necessario evenire debere inde patet, quod ordo functionum $Y^{\prime},Y^{\prime\prime},Y^{\prime\prime\prime}$ etc. continuo decrescit. Quas functiones perinde atque quotientes $q,q^{\prime},q^{\prime\prime}$ etc. esse functiones \textit{integras} ipsius $x$, vix opus est monere. His praemissis, manifestum est,

I. regrediendo ab ultima istarum aequationum ad primam, functionem $Y^{(\mu)}$ esse divisorem singularum praecedentium, adeoque certo divisorem communem propositarum $Y,Y^{\prime}$.

II. Progrediendo a prima aequatione ad ultimam, elucet, quemlibet divisorem communem functionum $Y,Y^{\prime}$ etiam metiri singulas sequentes, et proin etiam ultimam $Y^{(\mu)}$. Quamobrem functiones $Y,Y^{\prime}$ habere nequeunt ullum divisorem communem altioris ordinis quam $Y^{(\mu)}$, omnisque divisor communis eiusdem ordinis ut $Y^{(\mu)}$ erit ad hunc in ratione numeri ad numerum, unde hic ipse pro divisore communi summo erit habendus.

\par
\SourceLeaf{042}
III. Si $Y^{(\mu)}$ est ordinis 0, i. e. numerus, nulla functio indeterminatae $x$
proprie sic dicta ipsas $Y,Y^{\prime}$ metiri potest: in hoc itaque casu dicendum est, has
functiones divisorem communem non habere.

IV. Excerpamus ex aequationibus nostris penultimam; dein ex hac eliminemus $Y^{(\mu-1)}$ adiumento aequationis antepenultimae; tunc iterum eliminemus
$Y^{(\mu-2)}$ adiumento aequationis praecedentis et sic porro: hoc pacto habebimus
\[
\begin{aligned}
Y^{(\mu)}&=+kY^{(\mu-2)}-k^{\prime}Y^{(\mu-1)}\\
&=-k^{\prime}Y^{(\mu-3)}+k^{\prime\prime}Y^{(\mu-2)}\\
&=+k^{\prime\prime}Y^{(\mu-4)}-k^{\prime\prime\prime}Y^{(\mu-3)}\\
&=-k^{\prime\prime\prime}Y^{(\mu-5)}+k^{\prime\prime\prime\prime}Y^{(\mu-4)}\\
&\quad\text{etc.}
\end{aligned}
\]
si functiones $k,k^{\prime},k^{\prime\prime}$ etc. ex lege sequente formatas supponamus
\[
\begin{aligned}
k&=1\\
k^{\prime}&=q^{(\mu-2)}\\
k^{\prime\prime}&=q^{(\mu-3)}k^{\prime}+k\\
k^{\prime\prime\prime}&=q^{(\mu-4)}k^{\prime\prime}+k^{\prime}\\
k^{\prime\prime\prime\prime}&=q^{(\mu-5)}k^{\prime\prime\prime}+k^{\prime\prime}\\
&\quad\text{etc.}
\end{aligned}
\]
Erit itaque
\[
\pm k^{(\mu-2)}Y\mp k^{(\mu-1)}Y^{\prime}=Y^{(\mu)}
\]
valentibus signis superioribus pro $\mu$ pari, inferioribus pro impari. In eo itaque
casu, ubi $Y$ et $Y^{\prime}$ divisorem communem non habent, invenire licet hoc modo
duas functiones $Z,Z^{\prime}$ indeterminatae $x$ tales, ut habeatur
\[
ZY+Z^{\prime}Y^{\prime}=1
\]
V. Haec propositio manifesto etiam inversa valet, puta, si satisfieri potest
aequationi
\[
ZY+Z^{\prime}Y^{\prime}=1
\]
ita, ut $Z,Z^{\prime}$ sint functiones integrae indeterminatae $x$, ipsae $Y$ et $Y^{\prime}$ certo divisorem communem habere nequeunt.

\SourceLeaf{043}
\SecondArticle{3}
Disquisitio praeliminaris altera circa transformationem functionum symmetricarum versabitur. Sint $a,b,c$ etc. quantitates indeterminatae, ipsarum multitudo $m$, designemusque per $\lambda^{\prime}$ illarum summam, per $\lambda^{\prime\prime}$ summam productorum e
binis, per $\lambda^{\prime\prime\prime}$ summam productorum e ternis etc., ita ut ex evolutione producti
\[
(x-a)(x-b)(x-c)\, .\, .\, .\, .
\]
oriatur
\[
x^m-\lambda^{\prime}x^{m-1}+\lambda^{\prime\prime}x^{m-2}-\lambda^{\prime\prime\prime}x^{m-3}+\text{etc.}
\]
Ipsae itaque $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. sunt functiones symmetricae indeterminatarum $a,b,c$ etc.,
i. e. tales, in quibus hae indeterminatae eodem modo occurrunt, sive clarius, tales, quae per qualemcunque harum indeterminatarum inter se permutationem non
mutantur. Manifesto generalius, quaelibet functio integra ipsarum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc.
(sive has solas indeterminatas implicet, sive adhuc alias ab $a,b,c$ etc. independentes contineat) erit functio symmetrica integra indeterminatarum $a,b,c$ etc.

\SecondArticle{4}
Theorema inversum paullo minus obvium. Sit $\rho$ functio symmetrica indeterminatarum $a,b,c$ etc., quae igitur composita erit e certo numero terminorum
formae
\[
Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .
\]
denotantibus $\alpha,\beta,\gamma$ etc. integros non negativos, atque $M$ coëfficientem vel determinatum vel saltem ab $a,b,c$ etc. non pendentem (si forte aliae adhuc indeterminatae praeter $a,b,c$ etc. functionem $\rho$ ingrediantur). Ante omnia inter singulos hos terminos ordinem certum stabiliemus, ad quem finem primo ipsas indeterminatas $a,b,c$ etc. ordine certo per se quidem prorsus arbitrario disponemus, e. g. ita, ut $a$ primum locum obtineat, $b$ secundum, $c$ tertium etc. Dein
e duobus terminis
\[
Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\quad\text{et}\quad Ma^{\alpha^{\prime}}b^{\beta^{\prime}}c^{\gamma^{\prime}}\, .\, .\, .\, .
\]
priori ordinem altiorem tribuemus quam posteriori, si fit
\[
\begin{gathered}\text{vel}\quad\alpha>\alpha^{\prime},\quad\text{vel}\quad\alpha=\alpha^{\prime}\text{ et }\beta>\beta^{\prime},\\\text{vel}\quad\alpha=\alpha^{\prime},\ \beta=\beta^{\prime}\text{ et }\gamma>\gamma^{\prime},\quad\text{vel etc.}\end{gathered}
\]

\SourceLeaf{044}
i. e. si e differentiis $\alpha-\alpha^{\prime},\beta-\beta^{\prime},\gamma-\gamma^{\prime}$ etc. prima, quae non evanescit, positiva evadit. Quocirca quum termini eiusdem ordinis non differant nisi respectu
coëfficientis $M$, adeoque in terminum unum conflari possint, singulos terminos
functionis $\rho$ ad ordines diversos pertinere supponemus.

Iam observamus, si $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$ sit ex omnibus terminis functionis $\rho$ is,
cui ordo altissimus competat, necessario $\alpha$ esse maiorem, vel saltem non minorem, quam $\beta$. Si enim esset $\beta>\alpha$, terminus $Ma^\beta b^\alpha c^\gamma\, .\, .\, .\, .\, .$, quem functio $\rho$,
utpote symmetrica, quoque involvet, foret ordinis altioris quam $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$
contra hyp. Simili modo $\beta$ erit maior vel saltem non minor quam $\gamma$; porro $\gamma$
non minor quam exponens sequens $\delta$ etc.: proin singulae differentiae $\alpha-\beta$,
$\beta-\gamma,\gamma-\delta$ etc. erunt integri non negativi.

Secundo perpendamus, si e quotcunque functionibus integris indeterminatarum $a,b,c$ etc. productum confletur, huius terminum altissimum necessario
esse ipsum productum e terminis altissimis illorum factorum. Aeque manifestum
est, terminos altissimos functionum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. resp. esse $a,ab,abc$ etc. Hinc
colligitur, terminum altissimum e producto
\[
p=M{\lambda^{\prime}}^{\alpha-\beta}{\lambda^{\prime\prime}}^{\beta-\gamma}{\lambda^{\prime\prime\prime}}^{\gamma-\delta}\, .\, .\, .\, .\, .
\]
prodeuntem esse $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$; quocirca statuendo $\rho-p=\rho^{\prime}$, terminus altissimus functionis $\rho^{\prime}$ certo erit ordinis inferioris quam terminus altissimus functionis $\rho$. Manifesto autem $p$, et proin etiam $\rho^{\prime}$, fiunt functiones integrae symmetricae ipsarum $a,b,c$ etc. Quamobrem $\rho^{\prime}$ perinde tractata, ut antea $\rho$, discerpetur in $p^{\prime}+\rho^{\prime\prime}$, ita ut $p^{\prime}$ sit productum e potestatibus ipsarum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. in
coëfficientem vel determinatum vel saltem ab $a,b,c$ etc. non pendentem, $\rho^{\prime\prime}$ vero
functio integra symmetrica ipsarum $a,b,c$ etc. talis, ut ipsius terminus altissimus pertineat ad ordinem inferiorem, quam terminus altissimus functionis $\rho^{\prime}$.
Eodem modo continuando, manifesto tandem $\rho$ ad formam $p+p^{\prime}+p^{\prime\prime}+p^{\prime\prime\prime}$ etc.
redacta, i. e. in functionem integram ipsarum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. transformata erit.

\SecondArticle{5}
Theorema in art. praec. demonstratum etiam sequenti modo enunciare possumus: Proposita functione quacunque indeterminatarum $a,b,c$ etc. integra symmetrica $\rho$, assignari potest functio integra totidem aliarum indeterminatarum
$l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. talis, quae per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. transeat
\SourceLeaf{045}
in $\rho$. Facile insuper ostenditur, \textit{hoc unico tantum modo fieri posse.} Supponamus
enim, e duabus functionibus diversis indeterminatarum $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. puta tum
ex $r$, tum ex $r^{\prime}$ post substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. resultare eandem functionem ipsarum $a,b,c$ etc. Tunc itaque $r-r^{\prime}$ erit functio ipsarum
$l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. per se non evanescens, sed quae identice destruitur post illas substitutiones. Hoc vero absurdum esse, facile perspiciemus, si perpendamus, $r-r^{\prime}$
necessario compositam esse e certo numero partium formae
\[
M{l^{\prime}}^\alpha{l^{\prime\prime}}^\beta{l^{\prime\prime\prime}}^\gamma\, .\, .\, .\, .\, .
\]
quarum coëfficientes $M$ non evanescant, et quae singulae respectu exponentium
inter se diversae sint, adeoque terminos altissimos e singulis istis partibus prodeuntes exhiberi per
\[
Ma^{\alpha+\beta+\gamma+\text{etc.}}b^{\beta+\gamma+\text{etc.}}c^{\gamma+\text{etc.}}\, .\, .\, .\, .\, .
\]
et proin ad ordines diversos referendos esse, ita ut terminus absolute altissimus
nullo modo destrui possit.

Ceterum ipse calculus pro huiusmodi transformationibus pluribus compendiis insigniter abbreviari posset, quibus tamen hoc loco non immoramur, quum
ad propositum nostrum sola transformationis possibilitas iam sufficiat.

\SecondArticle{6}
Consideremus productum ex $m(m-1)$ factoribus
\[
\begin{aligned}
&(a-b)(a-c)(a-d)\, .\, .\, .\, .\, .\\
\times{}&(b-a)(b-c)(b-d)\, .\, .\, .\, .\, .\\
\times{}&(c-a)(c-b)(c-d)\, .\, .\, .\, .\, .\\
\times{}&(d-a)(d-b)(d-c)\, .\, .\, .\, .\, .\\
&\text{etc.}
\end{aligned}
\]
quod per $\pi$ denotabimus, et, quum indeterminatas $a,b,c$ etc. symmetrice involvat, in formam functionis ipsarum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. redactum supponemus. Transeat haec functio in $p$, si loco ipsarum $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. resp. substituuntur $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc.
His ita factis, ipsam $p$ vocabimus \textit{determinantem} functionis
\[
y=x^m-l^{\prime}x^{m-1}+l^{\prime\prime}x^{m-2}-l^{\prime\prime\prime}x^{m-3}+\text{etc.}
\]

\SourceLeaf{046}
Ita e. g. pro $m=2$ habemus
\[
p=-{l^{\prime}}^2+4l^{\prime\prime}
\]
Perinde pro $m=3$ invenitur
\[
p=-{l^{\prime}}^2{l^{\prime\prime}}^2+4{l^{\prime}}^3l^{\prime\prime\prime}+4{l^{\prime\prime}}^3-18l^{\prime}l^{\prime\prime}l^{\prime\prime\prime}+27{l^{\prime\prime\prime}}^2
\]
Determinans functionis $y$ itaque est functio coëfficientium $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. talis,
quae per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. transit in productum ex
omnibus differentiis inter binas quantitatum $a,b,c$ etc. In casu eo, ubi $m=1$,
i. e. ubi unica tantum indeterminata $a$ habetur, adeoque nullae omnino adsunt
differentiae, ipsum numerum 1 tamquam determinantem functionis $y$ adoptare
conveniet.

In stabilienda notione determinantis, coëfficientes functionis $y$ tamquam
quantitates indeterminatas spectare oportuit. Determinans functionis cum coëfficientibus determinatis
\[
Y=x^m-L^{\prime}x^{m-1}+L^{\prime\prime}x^{m-2}-L^{\prime\prime\prime}x^{m-3}+\text{etc.}
\]
erit numerus determinatus $P$, puta valor functionis $p$ pro $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime}$,
$l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. Quodsi itaque supponimus, $Y$ resolvi posse in factores simplices
\[
Y=(x-A)(x-B)(x-C)\, .\, .\, .\, .\, .
\]
sive $Y$ oriri ex
\[
\upsilon=(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .
\]
statuendo $a=A,b=B,c=C$ etc., adeoque per easdem substitutiones $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc.
resp. fieri $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ etc., manifesto $P$ aequalis erit producto e factoribus
\[
\begin{aligned}
&(A-B)(A-C)(A-D)\, .\, .\, .\, .\, .\\
\times{}&(B-A)(B-C)(B-D)\, .\, .\, .\, .\, .\\
\times{}&(C-A)(C-B)(C-D)\, .\, .\, .\, .\, .\\
\times{}&(D-A)(D-B)(D-C)\, .\, .\, .\, .\, .\\
&\text{etc.}
\end{aligned}
\]
Patet itaque, si fiat $P=0$, inter quantitates $A,B,C$ etc. duas saltem aequales reperiri debere; contra, si non fuerit $P=0$, cunctas $A,B,C$ etc. necessario inaequales esse. Iam observamus, si statuamus $\frac{\mathrm dY}{\mathrm dx}=Y^{\prime}$, sive

\SourceLeaf{047}
\[
\begin{gathered}Y^{\prime}=mx^{m-1}-(m-1)L^{\prime}x^{m-2}+(m-2)L^{\prime\prime}x^{m-3}\\-(m-3)L^{\prime\prime\prime}x^{m-4}+\text{etc.}\end{gathered}
\]
haberi
\[
\begin{aligned}
Y^{\prime}={}&(x-B)(x-C)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-C)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-B)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-B)(x-C)\, .\, .\, .\, .\, .\\
&+\text{etc.}
\end{aligned}
\]
Si itaque duae quantitatum $A,B,C$ etc. aequales sunt, e. g. $A=B$, $Y^{\prime}$ per
$x-A$ divisibilis erit, sive $Y$ et $Y^{\prime}$ implicabunt divisorem communem $x-A$.
Vice versa, si $Y^{\prime}$ cum $Y$ ullum divisorem communem habere supponitur, necessario $Y^{\prime}$ aliquem factorem simplicem ex his $x-A,x-B,x-C$ etc. implicare
debebit, e. g. primum $x-A$, quod manifesto fieri nequit, nisi $A$ alicui reliquarum $B,C,D$ etc. aequalis fuerit. Ex his omnibus itaque colligimus duo
\textsc{Theoremata}:

I. \textit{Si determinans functionis $Y$ fit $=0$, certo $Y$ cum $Y^{\prime}$ divisorem communem habet, adeoque, si $Y$ et $Y^{\prime}$ divisorem communem non habent, determinans functionis $Y$ nequit esse $=0$.}

II. \textit{Si determinans functionis $Y$ non est $=0$, certo $Y$ et $Y^{\prime}$ divisorem communem habere nequeunt; vel, si $Y$ et $Y^{\prime}$ divisorem communem habent, necessario determinans functionis $Y$ esse debet $=0$.}

\SecondArticle{7}
At probe notandum est, totam vim huius demonstrationis simplicissimae inniti suppositioni, functionem $Y$ in factores simplices resolvi posse: quae ipsa suppositio, hocce quidem loco, ubi de demonstratione generali huius resolubilitatis
agitur, nihil esset nisi petitio principii. Et tamen a paralogismis huic prorsus similibus non sibi caverunt omnes, qui demonstrationes analyticas theorematis principalis tentaverunt, cuius speciosae illusionis originem iam in ipsa disquisitionis
enunciatione animadvertimus, quum omnes in \textit{formam} tantum radicum aequationum inquisiverint, dum \textit{existentiam} temere suppositam demonstrare oportuisset.
Sed de tali procedendi modo, qui nimis a rigore et claritate abhorret, satis iam in
commentatione supra citata dictum est. Quamobrem iam theoremata art. praec.,
\SourceLeaf{048}
quorum altero saltem ad propositum nostrum non possumus carere, solidiori fundamento superstruemus: a secundo, tamquam faciliori initium faciemus.

\SecondArticle{8}
Denotemus per $\rho$ functionem
\[
\begin{aligned}
&\frac{\pi(x-b)(x-c)(x-d)\, .\, .\, .\, .\, .}{(a-b)^2(a-c)^2(a-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-c)(x-d)\, .\, .\, .\, .\, .}{(b-a)^2(b-c)^2(b-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-b)(x-d)\, .\, .\, .\, .\, .}{(c-a)^2(c-b)^2(c-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .}{(d-a)^2(d-b)^2(d-c)^2\, .\, .\, .\, .\, .}\\
&+\text{etc.}
\end{aligned}
\]
quae, quoniam $\pi$ per singulos denominatores est divisibilis, fit functio integra
indeterminatarum $x,a,b,c$ etc. Statuamus porro $\frac{\mathrm d\upsilon}{\mathrm dx}=\upsilon^{\prime}$, ita ut habeatur
\[
\begin{aligned}
\upsilon^{\prime}={}&(x-b)(x-c)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-c)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-b)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .\\
&+\text{etc.}
\end{aligned}
\]
Manifesto pro $x=a$, fit $\rho\upsilon^{\prime}=\pi$, unde concludimus, functionem $\pi-\rho\upsilon^{\prime}$ indefinite divisibilem esse per $x-a$, et perinde per $x-b,x-c$ etc., nec non
per productum $\upsilon$. Statuendo itaque
\[
\frac{\pi-\rho\upsilon^{\prime}}{\upsilon}=\sigma
\]
erit $\sigma$ functio integra indeterminatarum $x,a,b,c$ etc., et quidem, perinde ut $\rho$,
symmetrica ratione indeterminatarum $a,b,c$ etc. Erui poterunt itaque functiones duae integrae $r,s$, indeterminatarum $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., tales quae per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. transeant in $\rho,\sigma$ resp. Quodsi itaque analogiam sequentes, functionem
\[
\begin{gathered}mx^{m-1}-(m-1)l^{\prime}x^{m-2}+(m-2)l^{\prime\prime}x^{m-3}\\-(m-3)l^{\prime\prime\prime}x^{m-4}+\text{etc.}\end{gathered}
\]
i. e. quotientem differentialem $\frac{\mathrm dy}{\mathrm dx}$ per $y^{\prime}$ denotemus, ita ut $y^{\prime}$ per easdem illas
\SourceLeaf{049}
substitutiones transeat in $\upsilon^{\prime}$. patet, $p-sy-ry^{\prime}$ per easdem substitutiones transire
in $\pi-\sigma\upsilon-\rho\upsilon^{\prime}$, i. e. in 0, adeoque necessario iam per se identice evanescere
debere (art. 5): habemus proin aequationem identicam
\[
p=sy+ry^{\prime}
\]
Hinc si supponamus, ex substitutione $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. prodire
$r=R,s=S$, erit etiam identice
\[
P=SY+RY^{\prime}
\]
ubi quum $S,R$ sint functionis integrae ipsius $x$, $P$ vero quantitas determinata
seu numerus, sponte patet, $Y$ et $Y^{\prime}$ divisorem communem habere non posse, nisi
fuerit $P=0$. Quod est ipsum theorema posterius art. 6.

\SecondArticle{9}
Demonstrationem theorematis prioris ita absolvemus, ut ostendamus, in
casu eo, ubi $Y$ et $Y^{\prime}$ non habent divisorem communem, certo fieri non posse
$P=0$. Ad hunc finem primo, per praecepta art. 2 erutas supponimus duas
functiones integras indeterminatae $x$, puta $fx$ et $\varphi x$, tales, ut habeatur aequatio identica
\[
fx\, .\,Y+\varphi x\, .\,Y^{\prime}=1
\]
quam hic ita exhibemus:
\[
fx\, .\,\upsilon+\varphi x\, .\,\upsilon^{\prime}=1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}
\]
sive, quoniam habemus
\[
\begin{aligned}
\upsilon^{\prime}={}&(x-b)(x-c)(x-d)\, .\, .\, .\, .\\
&+(x-a)\, .\,\frac{\mathrm d[(x-b)(x-c)(x-d)\, .\, .\, .\, .]}{\mathrm dx}
\end{aligned}
\]
in forma sequente:
\[
\begin{aligned}
&\varphi x\, .\,(x-b)(x-c)(x-d)\, .\, .\, .\, .\\
&+\varphi x\, .\,(x-a)\, .\,\frac{\mathrm d[(x-b)(x-c)(x-d)\, .\, .\, .\, .]}{\mathrm dx}\\
&+fx\, .\,(x-a)(x-b)(x-c)(x-d)\, .\, .\, .\, .\\&=1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}
\end{aligned}
\]
Exprimamus brevitatis caussa
\[
fx\, .\,(y-Y)+\varphi x\, .\,\frac{\mathrm d(y-Y)}{\mathrm dx}
\]

\SourceLeaf{050}
quae est functio integra indeterminatarum $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc.
\[
\text{per}\quad F(x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\]
unde erit identice
\[
\begin{gathered}1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}\\=1+F(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\end{gathered}
\]
Habebimus itaque aequationes identicas [1]
\[
\begin{aligned}
&\varphi a\, .\,(a-b)(a-c)(a-d)\, .\, .\, .\, .\\&=1+F(a,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&\varphi b\, .\,(b-a)(b-c)(b-d)\, .\, .\, .\, .\\&=1+F(b,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&\varphi c\, .\,(c-a)(c-b)(c-d)\, .\, .\, .\, .\\&=1+F(c,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&\text{etc.}
\end{aligned}
\]
Supponendo itaque, productum ex omnibus
\[
\begin{gathered}
1+F(a,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
1+F(b,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
1+F(c,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
quod erit functio integra indeterminatarum $a,b,c$ etc., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. et quidem
functio symmetrica respectu ipsarum $a,b,c$ etc., exhiberi per
\[
\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\]
e multiplicatione cunctarum aequationum [1] resultabit aequatio identica nova [2]
\[
\pi\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .=\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
Porro patet, quum productum $\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .$ indeterminatas $a,b,c$ etc.
symmetrice involvat, inveniri posse functionem integram indeterminatarum
$l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. talem, quae per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. transeat
in $\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .$ Sit $t$ illa functio, eritque etiam identice [3]
\[
pt=\psi(l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime})
\]
quoniam haec aequatio per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. in identicam [2] transit.

Iam ex ipsa definitione functionis $F$ sequitur, identice haberi
\SourceLeaf{051}
\[
F(x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=0
\]
Hinc etiam identice erit
\[
\begin{gathered}
1+F(a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1\\
1+F(b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1\\
1+F(c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1\\
\text{etc.}
\end{gathered}
\]
et proin erit etiam identice
\[
\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1
\]
adeoque etiam identice [4]
\[
\psi(l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.},\ L^{\prime}.\,L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1
\]
Quamobrem e combinatione aequationum [3] et [4], et substituendo $l^{\prime}=L^{\prime}$,
$l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. habebimus [5]
\[
PT=1
\]
si per $T$ denotamus valorem functionis $t$ illis substitutionibus respondentem.
Qui valor quum necessario fiat quantitas finita, $P$ certo nequit esse $=0$. Q. E. D.

\SecondArticle{10}
E praecedentibus iam perspicuum est, quamlibet functionem integram $Y$
unius indeterminatae $x$, cuius determinans sit $=0$, decomponi posse in factores, quorum nullus habeat determinantem 0. Investigato enim divisore communi
altissimo functionum $Y$ et $\frac{\mathrm dY}{\mathrm dx}$, illa iam in duos factores resoluta habebitur. Si
quis horum factorum\HistoricalNote{11} iterum habet determinantem 0, eodem modo in duos factores resolvetur, eodemque pacto continuabimus, donec $Y$ in factores tales tandem
resoluta habeatur, quorum nullus habeat determinantem 0.

Facile porro perspicietur, inter hos factores, in quos $Y$ resolvitur, ad

\SourceLeaf{052}
minimum unum reperiri debere ita comparatum. ut inter factores numeri, qui eius
ordinem exprimit, binarius saltem non pluries occurrat, quam inter factores numeri $m$, qui exprimit ordinem functionis $Y$: puta, si statuatur $m=k\, .\,2^\mu$, denotante $k$ numerum imparem, inter factores functionis $Y$ ad minimum unus reperietur ad ordinem $k^{\prime}\, .\,2^\nu$ referendus, ita ut etiam $k^{\prime}$ sit impar, atque vel $\nu=\mu$,
vel $\nu<\mu$. Veritas huius assertionis sponte sequitur inde, quod $m$ est aggregatum numerorum, qui ordinem singulorum factorum ipsius $Y$ exprimunt.

\SecondArticle{11}
Antequam ulterius progrediamur, expressionem quandam explicabimus, cuius introductio in omnibus de functionibus symmetricis disquisitionibus maximam
utilitatem affert, et quae nobis quoque peropportuna erit. Supponamus, $M$ esse
functionem quandam ex indeterminatis $a,b,c$ etc., et quidem sit $\mu$ multitudo
earum, quae in expressionem $M$ ingrediuntur, nullo respectu habito aliarum indeterminatarum, si quas forte implicet ipsa $M$. Permutatis illis $\mu$ indeterminatis omnibus quibus fieri potest modis tum inter se tum cum $m-\mu$ reliquis ex
$a,b,c$ etc., orientur ex $M$ aliae expressiones ipsi $M$ similes, ita ut omnino habeantur
\[
m(m-1)(m-2)(m-3)\, .\, .\, .\, .\, .\,(m-\mu+1)
\]
expressiones, ipsa $M$ inclusa, quarum complexum simpliciter dicemus \textit{complexum
omnium $M$.} Hinc sponte patet, quid significet aggregatum omnium $M$, productum ex omnibus $M$ etc. Ita e. g. $\pi$ dicetur productum ex omnibus $a-b$,
$\upsilon$ productum ex omnibus $x-a$, $\upsilon^{\prime}$ aggregatum omnium $\frac{\upsilon}{x-a}$ etc.

Si forte $M$ est functio symmetrica respectu quarundam ex $\mu$ indeterminatis, quas continet, istarum permutationes inter se functionem $M$ non variant, quamobrem in complexu omnium $M$ quilibet terminus pluries, et quidem
$1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu$ vicibus reperietur, si $\nu$ est multitudo indeterminatarum, quarum
respectu $M$ est symmetrica. Si vero $M$ non solum respectu $\nu$ indeterminatarum
symmetrica est, sed insuper respectu $\nu^{\prime}$ aliarum, nec non respectu $\nu^{\prime\prime}$ aliarum etc.,
ipsa $M$ non variabitur sive binae e primis $\nu$ indeterminatis inter se permutentur,
sive binae e secundis $\nu^{\prime}$, sive binae e tertiis $\nu^{\prime\prime}$ etc., ita ut semper
\[
1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu\, .\quad1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime}\, .\quad1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime\prime}\text{ etc.}
\]
\SourceLeaf{053}
permutationes terminis identicis respondeant. Quare si ex his terminis identicis
semper unicum tantum retineamus, omnino habebimus
\[
\frac{m(m-1)(m-2)(m-3)\, .\, .\, .\, .\, .\,(m-\mu+1)}{1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu\, .\,1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime}\, .\,1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime\prime}\text{ etc.}}
\]
terminos, quorum complexum dicemus \textit{complexum omnium $M$ exclusis repetitionibus}, ut a \textit{complexu omnium $M$ admissis repetitionibus} distinguatur. Quoties nihil
expressis verbis monitum fuerit, repetitiones admitti semper subintelligemus.

Ceterum facile perspicietur, aggregatum omnium $M$, vel productum ex
omnibus $M$, vel generaliter quamlibet functionem symmetricam omnium $M$ semper fieri functionem .symmetricam indeterminatarum $a,b,c$ etc., sive admittantur repetitiones, sive excludantur.

\SecondArticle{12}
Iam considerabimus, denotantibus $u,x$ indeterminatas, productum ex omnibus $u-(a+b)x+ab$, exclusis repetitionibus, quod per $\zeta$ designabimus. Erit
itaque $\zeta$ productum ex $\frac12m(m-1)$ factoribus his
\[
\begin{gathered}
u-(a+b)x+ab\\
u-(a+c)x+ac\\
u-(a+d)x+ad\\
\text{etc.}\\
u-(b+c)x+bc\\
u-(b+d)x+bd\\
\text{etc.}\\
u-(c+d)x+cd\\
\text{etc. etc.}
\end{gathered}
\]
Quae functio quum indeterminatas $a,b,c$ etc. symmetrice implicet, assignari
poterit functio integra indeterminatarum $u,x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., per $z$ denotanda,
quae transeat in $\zeta$, si loco indeterminatarum $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. substituantur $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc.
Denique designemus per $Z$ functionem solarum indeterminatarum $u,x$, in
quam $z$ transit, si indeterminatis $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. tribuamus valores determinatos
$L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ etc.

Hae tres functiones $\zeta,z,Z$ considerari possunt tamquam functiones integrae ordinis $\frac12m(m-1)$ indeterminatae $u$ cum coëfficientibus indeterminatis, qui
\SourceLeaf{054}
quidem coëfficientes erunt
\[
\begin{aligned}
&\text{pro }\zeta,\quad\text{functiones indeterminatarum }x,a,b,c\text{ etc.}\\
&\text{pro }z,\quad\text{functiones indeterminatarum }x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.}\\
&\text{pro }Z,\quad\text{functiones solius indeterminatae }x.
\end{aligned}
\]
Singuli vero coëfficientes ipsius $z$ transibunt in coëfficientes ipsius $\zeta$ per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. nec non in coëfficientes ipsius $Z$ per substitutiones $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. Eadem, quae modo de coëfficientibus diximus, etiam de determinantibus functionum $\zeta,z,Z$ valebunt. Atque in
hos ipsos iam propius inquiremus, et quidem eum in finem, ut demonstretur

\textsc{Theorema.} \textit{Quoties non est $P=0$, determinans functionis $Z$ certo nequit
esse identice $=0$.}

\SecondArticle{13}
Perfacilis quidem esset demonstratio huius theorematis. si supponere liceret, $Y$ resolvi posse in factores simplices
\[
(x-A)(x-B)(x-C)(x-D)\, .\, .\, .\, .\, .
\]
Tunc enim certum quoque esset, $Z$ esse productum ex omnibus $u-(A+B)x+AB$,
atque determinantem functionis $Z$ productum e differentiis inter binas quantitatum
\[
\begin{gathered}
(A+B)x-AB\\
(A+C)x-AC\\
(A+D)x-AD\\
\text{etc.}\\
(B+C)x-BC\\
(B+D)x-BD\\
\text{etc.}\\
(C+D)x-CD\\
\text{etc. etc}
\end{gathered}
\]
Hoc vero productum identice evanescere nequit, nisi aliquis factorum per se identice fiat $=0$, unde sequeretur, duas quantitatum $A,B,C$ etc. aequales esse,
adeoque determinantem $P$ functionis $Y$ fieri $=0$, contra hyp.

\SourceLeaf{055}
At seposita tali argumentatione, quam ad instar art. 6 a petitione principii
proficisci manifestum est, statim ad demonstrationem stabilem theorematis art. 12
explicandam progredimur.

\SecondArticle{14}
Determinans functionis $\zeta$ erit productum ex omnibus differentiis inter binas $(a+b)x-ab$, quarum differentiarum multitudo est
\[
\frac12m(m-1)(\tfrac12m(m-1)-1)=\frac14(m+1)m(m-1)(m-2)
\]
Hic numerus itaque indicat ordinem determinantis functionis $\zeta$ respectu indeterminatae $x$. Determinans functionis $z$ quidem ad eundem ordinem pertinebit:
contra determinans functionis $Z$ utique ad ordinem inferiorem pertinere potest,
quoties scilicet quidam coëfficientes inde ab altissima potestate ipsius $x$ evanescunt.
Nostrum iam est demonstrare, in determinante functionis $Z$ \textit{omnes} certo coëfficientes evanescere non posse.

Propius considerando differentias illas, quarum productum est determinans functionis $\zeta$, deprehendemus, partem ex ipsis (puta differentias inter binas
$(a+b)x-ab$ tales, quae elementum commune habent) suppeditare
\[
\text{productum ex omnibus}\quad(a-b)(x-c)
\]
e reliquis vero (puta e differentiis inter binas $(a+b)x-ab$ tales, quarum elementa diversa sunt) oriri
\[
\text{productum ex omnibus}\quad(a+b-c-d)x-ab+cd,\quad\text{exclusis repetitionibus.}
\]
Productum prius factorem unumquemque $a-b$ manifesto $m-2$ vicibus continebit, quemvis factorem $x-c$ autem $(m-1)(m-2)$ vicibus, unde facile concludimus, hocce productum fieri
\[
=\pi^{m-2}\upsilon^{(m-1)(m-2)}
\]
Quodsi ita productum posterius per $\rho$ designamus, determinans functionis $\zeta$ erit
\[
=\pi^{m-2}\upsilon^{(m-1)(m-2)}\rho
\]
Denotando porro per $r$ functionem indeterminatarum $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. eam, quae
transit in $\rho$ per substitutiones $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc., nec non per $R$

\SourceLeaf{056}
functionem solius $x$, eam, in quam transit $r$ per substitutiones $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime}$,
$l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc., patet determinantem functionis $z$ fieri
\[
=p^{m-2}y^{(m-1)(m-2)}r
\]
determinantem functionis $Z$ autem
\[
=P^{m-2}Y^{(m-1)(m-2)}R
\]
Quare quum per hypothesin $P$ non sit $=0$, res iam in eo vertitur, ut demonstremus, $R$ certo identice evanescere non posse.

\SecondArticle{15}
Ad hunc finem adhuc aliam indeterminatam $w$ introducemus, atque productum ex omnibus
\[
(a+b-c-d)w+(a-c)(a-d)
\]
exclusis repetitionibus considerabimus, quod quum ipsas $a,b,c$ etc. symmetrice
involvat, tamquam functio integra indeterminatarum $w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. exhiberi
poterit. Denotabimus hanc functionem per $f(w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})$. Multitudo illorum factorum $(a+b-c-d)w+(a-c)(a-d)$ erit
\[
=\frac12m(m-1)(m-2)(m-3)
\]
unde facile colligimus, fieri
\[
f(0,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})=\pi^{(m-2)(m-3)}
\]
et proin etiam
\[
f(0,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})=p^{(m-2)(m-3)}
\]
nec non
\[
f(0,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=P^{(m-2)(m-3)}
\]
Functio $f(w,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.})$ generaliter quidem loquendo ad ordinem
\[
\frac12m(m-1)(m-2)(m-3)
\]
referenda erit: at in casibus specialibus utique ad ordinem inferiorem pertinere
potest, si forte contingat, ut quidam coëfficientes inde ab altissima potestate ipsius
$w$ evanescant: impossibile autem est, ut illa functio tota sit identice $=0$, quum
\SourceLeaf{057}
aequatio modo inventa doceat, functionis saltem terminum ultimum non evanescere. Supponemus, terminum altissimum functionis $f(w,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.})$, qui
quidem coëfficientem non evanescentem habeat, esse $Nw^\nu$. Si igitur substituimus
$w=x-a$, patet, $f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ esse functionem integram indeterminatarum $x,a$, sive quod idem est, functionem ipsius $x$ cum coëfficientibus ab
indeterminata $a$ pendentibus, ita tamen ut terminus altissimus sit $Nx^\nu$, et proin
coëfficientem determinatum ab $a$ non pendentem habeat, qui non sit $=0$. Perinde $f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.}),f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ erunt functiones integrae
indeterminatae $x$, tales ut singularum terminus altissimus sit $Nx^\nu$, terminorum
sequentium autem coëfficientes resp. a $b,c$ etc. pendeant. Hinc productum ex
$m$ factoribus
\[
\begin{gathered}
f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
erit functio integra ipsius $x$, cuius terminus altissimus erit $N^mx^{m\nu}$, dum terminorum sequentium coëfficientes pendent ab indeterminatis $a,b,c$ etc.

Consideremus iam porro productum ex $m$ factoribus his
\[
\begin{gathered}
f(x-a,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
f(x-b,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
f(x-c,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
quod quum sit functio indeterminatarum, $x,a,b,c$ etc., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. et quidem
symmetrica respectu ipsarum $a,b,c$ etc., exhiberi poterit tamquam functio indeterminatarum $x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. per
\[
\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\]
denotanda. Erit itaque
\[
\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
productum ex factoribus
\[
\begin{gathered}
f(x-a,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
f(x-b,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
f(x-c,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
\SourceLeaf{058}
et proin indefinite divisibilis per $\rho$, quum facile perspiciatur, quemlibet factorem
ipsius $\rho$ in aliquo illorum factorum implicari. Statuemus itaque
\[
\begin{aligned}
&\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&=\rho\psi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
ubi characteristica $\psi$ functionem integram exhibebit. Hinc vero facile deducitur,
etiam identice esse
\[
\begin{aligned}
&\varphi(x,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.},\allowbreak \ L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.})\\
&=R\psi(x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
Sed supra demonstravimus, productum e factoribus
\[
\begin{gathered}
f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
quod erit $=\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ habere terminum altissimum
$N^mx^{m\nu}$; eundem proin terminum altissimum habebit functio $\varphi(x,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.},\allowbreak $
$L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ adeoque certo non est identice $=0$. Quocirca etiam $R$ nequit
esse identice $=0$, neque adeo etiam determinans functionis $Z$. Q. E. D.

\SecondArticle{16}
\textsc{Theorema.} \textit{Denotet $\varphi(u,x)$}\HistoricalNote{12}\textit{ productum ex quotcunque factoribus talibus, in
quos indeterminatae $u,x$ lineariter tantum ingrediuntur, sive qui sint formae}
\[
\begin{gathered}
\alpha+\beta u+\gamma x\\
\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x\\
\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x\\
\text{etc.}
\end{gathered}
\]
\textit{sit porro $w$ alia indeterminata. Tunc functio}
\[
\varphi(u+w\, .\,\tfrac{\mathrm d\varphi(u,x)}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm d\varphi(u,x)}{\mathrm du})=\Omega
\]
\textit{indefinite erit divisibilis per $\varphi(u,x)$.}

\SourceLeaf{059}
\textit{Dem.} Statuendo
\[
\begin{aligned}
\varphi(u,x)&=(\alpha+\beta u+\gamma x)Q\\
&=(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)Q^{\prime}\\
&=(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)Q^{\prime\prime}\\
&\quad\text{etc.}
\end{aligned}
\]
erunt $Q,Q^{\prime},Q^{\prime\prime}$ etc. functiones integrae indeterminatarum $u,\allowbreak x,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \alpha^{\prime},\allowbreak \beta^{\prime},\allowbreak \gamma^{\prime}$,
$\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}$ etc. atque
\[
\begin{aligned}
\frac{\mathrm d\varphi(u,x)}{\mathrm dx}&=\gamma Q+(\alpha+\beta u+\gamma x)\, .\,\frac{\mathrm dQ}{\mathrm dx}\\
&=\gamma^{\prime}Q^{\prime}+(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm dx}\\
&=\gamma^{\prime\prime}Q^{\prime\prime}+(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm dx}\\
&\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm d\varphi(u,x)}{\mathrm du}&=\beta Q+(\alpha+\beta u+\gamma x)\, .\,\frac{\mathrm dQ}{\mathrm du}\\
&=\beta^{\prime}Q^{\prime}+(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm du}\\
&=\beta^{\prime\prime}Q^{\prime\prime}+(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm du}\\
&\quad\text{etc.}
\end{aligned}
\]
Substitutis hisce valoribus in factoribus, e quibus conflatur productum $\Omega$,
puta in
\[
\begin{gathered}
\alpha+\beta u+\gamma x+\beta w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x+\beta^{\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma^{\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x+\beta^{\prime\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\text{etc. resp.}
\end{gathered}
\]
hi obtinent valores sequentes
\[
\begin{gathered}
(\alpha+\beta u+\gamma x)(1+\beta w\, .\,\tfrac{\mathrm dQ}{\mathrm dx}-\gamma w\, .\,\tfrac{\mathrm dQ}{\mathrm du})\\
(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)(1+\beta^{\prime}w\, .\,\tfrac{\mathrm dQ^{\prime}}{\mathrm dx}-\gamma^{\prime}w\, .\,\tfrac{\mathrm dQ^{\prime}}{\mathrm du})\\
(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)(1+\beta^{\prime\prime}w\, .\,\tfrac{\mathrm dQ^{\prime\prime}}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\tfrac{\mathrm dQ^{\prime\prime}}{\mathrm du})\\
\text{etc.}
\end{gathered}
\]

\SourceLeaf{060}
quapropter $\Omega$ erit productum ex $\varphi(u,x)$ in factores
\[
\begin{gathered}
1+\beta w\, .\,\frac{\mathrm dQ}{\mathrm dx}-\gamma w\, .\,\frac{\mathrm dQ}{\mathrm du}\\
1+\beta^{\prime}w\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm dx}-\gamma^{\prime}w\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm du}\\
1+\beta^{\prime\prime}w\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm du}
\end{gathered}
\]
etc. i. e. ex $\varphi(u,x)$ in functionem integram indeterminatarum $u,x,w,\alpha,\beta,\gamma$,
$\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}$ etc. Q. E. D.

\SecondArticle{17}
Theorema art. praec. manifesto applicabile est ad functionem $\zeta$, quam abhinc per
\[
f(u,x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
exhiberi supponemus, ita ut
\[
f(u+w\, .\,\tfrac{\mathrm d\zeta}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm d\zeta}{\mathrm du},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
indefinite divisibilis evadat per $\zeta$: quotientem, qui erit functio integra indeterminatarum $u,x,w,a,b,c$ etc., symmetrica respectu ipsarum $a,b,c$ etc., exhibebimus per
\[
\psi(u,x,w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
Hinc concludimus, fieri etiam identice
\[
\begin{aligned}
&f(u+w\, .\,\tfrac{\mathrm dz}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dz}{\mathrm du},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
&=z\psi(u,x,w,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
nec non
\[
\begin{aligned}
&f(u+w\, .\,\tfrac{\mathrm dZ}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dZ}{\mathrm du},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
&=Z\psi(u,x,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
Quodsi itaque functionem $Z$ simpliciter exhibemus per $F(u,x)$, ita ut habeatur
\[
f(u,x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=F(u,x)
\]
erit identice
\[
\begin{aligned}
&F(u+w\, .\,\tfrac{\mathrm dZ}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dZ}{\mathrm du})\\
&=Z\psi(u,x,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]

\SourceLeaf{061}
\SecondArticle{18}
Si itaque e valoribus determinatis ipsarum $u,x$, puta ex $u=U,x=X$,
prodire supponimus
\[
\frac{\mathrm dZ}{\mathrm dx}=X^{\prime},\quad\frac{\mathrm dZ}{\mathrm du}=U^{\prime}
\]
erit identice
\[
\begin{aligned}
&F(U+wX^{\prime},\ X-wU^{\prime})\\
&=F(U,X)\, .\,\psi(U,X,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
Quoties $U^{\prime}$ non evanescit, statuere licebit
\[
w=\frac{X-x}{U^{\prime}}
\]
unde emergit
\[
\begin{aligned}
&F(U+\tfrac{XX^{\prime}}{U^{\prime}}-\tfrac{X^{\prime}x}{U^{\prime}},\ x)\\
&=F(U,X)\, .\,\psi(U,X,\tfrac{X-x}{U^{\prime}},L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
quod etiam ita enunciare licet:

Si in functione $Z$ statuitur $u=U+\frac{XX^{\prime}}{U^{\prime}}-\frac{X^{\prime}x}{U^{\prime}}$, transit ea in
\[
F(U,X)\, .\,\psi(U,X,\tfrac{X-x}{U^{\prime}},L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\]

\SecondArticle{19}
Quum in casu eo, ubi non est $P=0$, determinans functionis $Z$ sit
functio indeterminatae $x$ per se non evanescens, manifesto multitudo valorum determinatorum ipsius $x$, per quos hic determinans valorem 0 nancisci potest, erit
numerus finitus, ita ut infinite multi valores determinati ipsius $x$ assignari possint, qui determinanti illi valorem a 0 diversum concilient. Sit $X$ talis valor
ipsius $x$ (quem insuper \textit{realem} supponere licet). Erit itaque determinans functionis $F(u,X)$ non $=0$, unde sequitur, per theorema II. art. 6, functiones
\[
F(u,X)\quad\text{et}\quad\frac{\mathrm dF(u,X)}{\mathrm du}
\]
habere non posse divisorem ullum communem. Supponamus porro, exstare aliquem
valorem determinatum ipsius $u$, puta $U$ (sive realis sit, sive imaginarius i. e. sub
forma $g+h\BareRoot{-1}$ contentus), qui reddat $F(u,X)=0$, i. e. esse $F(U,X)=0$.
Erit itaque $u-U$ factor indefinitus functionis $F(u,X)$, et proin functio
$\frac{\mathrm dF(u,X)}{\mathrm du}$ certo per $u-U$ non divisibilis. Supponendo itaque, hanc functionem

\SourceLeaf{062}
$\frac{\mathrm dF(u,X)}{\mathrm du}$ nancisci valorem $U^{\prime}$, si statuatur $u=U$, certo esse nequit $U^{\prime}=0$. Manifesto autem $U^{\prime}$ erit valor quotientis differentialis partialis $\frac{\mathrm dZ}{\mathrm du}$ pro $u=U,x=X$:
quodsi itaque insuper pro iisdem valoribus ipsarum $u,x$ valorem quotientis differentialis partialis $\frac{\mathrm dZ}{\mathrm dx}$ per $X^{\prime}$ denotemus, perspicuum est per ea quae in art.
praec. demonstrata sunt, functionem $Z$ per substitutionem
\[
u=U+\frac{XX^{\prime}}{U^{\prime}}-\frac{X^{\prime}x}{U^{\prime}}
\]
identice evanescere, adeoque per factorem
\[
u+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})
\]
indefinite esse divisibilem. Quocirca statuendo $u=xx$, patet, $F(xx,x)$ divisibilem esse per
\[
xx+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})
\]
adeoque obtinere valorem 0, si pro $x$ accipiatur radix aequationis
\[
xx+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})=0
\]
i. e. si statuatur
\[
x=\frac{-X^{\prime}\pm\BareRoot{(4UU^{\prime}U^{\prime}+4XX^{\prime}U^{\prime}+X^{\prime}X^{\prime})}}{2U^{\prime}}
\]
quos valores vel reales esse vel sub forma $g+h\BareRoot{-1}$ contentos constat.

Facile iam demonstratur, per eosdem valores ipsius $x$ etiam functionem $Y$
evanescere debere. Manifesto enim $f(xx,x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})$ est productum ex omnibus $(x-a)(x-b)$ exclusis repetitionibus, et proin $=\upsilon^{m-1}$. Hinc sponte sequitur
\[
\begin{aligned}
f(xx,x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})&=y^{m-1}\\
f(xx,x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})&=Y^{m-1}
\end{aligned}
\]
sive $F(xx,x)=Y^{m-1}$, cuius itaque valor determinatus evanescere nequit, nisi simul evanescat valor ipsius $Y$.

\SecondArticle{20}
Adiumento disquisitionum praecedentium reducta est \textit{solutio} aequationis
$Y=0$, i. e. inventio valoris determinati ipsius $x$, vel realis vel sub forma
$g+h\BareRoot{-1}$ contenti, qui illi satisfaciat, ad solutionem aequationis $F(u,X)=0$,
\SourceLeaf{063}
siquidem determinans functionis $Y$ non fuerit $=0$. Observare convenit, si
omnes coëfficientes in $Y$, i. e. numeri $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ etc. sint quantitates reales,
etiam omnes coëfficientes in $F(u,X)$ reales fieri, siquidem, quod licet, pro $X$ quantitas realis accepta fuerit. Ordo aequationis secundariae $F(u,X)=0$ exprimitur per numerum $\frac12m(m-1)$: quoties igitur $m$ est numerus par formae $2^\mu k$ denotante $k$ indefinite numerum imparem, ordo aequationis secundariae exprimitur
per numerum formae $2^{\mu-1}k$.

In casu eo, ubi determinans functionis $Y$ fit $=0$, assignari poterit per
art. 10 functio alia $\mathfrak{Y}$ ipsam metiens, cuius determinans non sit $=0$, et cuius
ordo exprimatur per numerum formae $2^\nu k$, ita ut sit vel $\nu<\mu$, vel $\nu=\mu$. Quaelibet solutio aequationis $\mathfrak{Y}=0$ etiam satisfaciet aequationi $Y=0$: solutio aequationis $\mathfrak{Y}=0$ iterum reducetur ad solutionem alius aequationis, cuius ordo
exprimetur per numerum formae $2^{\nu-1}k$.

Ex his itaque colligimus, generaliter solutionem cuiusvis aequationis, cuius
ordo exprimatur per numerum parem formae $2^\mu k$, reduci posse ad solutionem
alius aequationis, cuius ordo exprimatur per numerum formae $2^{\mu^{\prime}}k$, ita ut sit
$\mu^{\prime}<\mu$. Quoties hic numerus etiamnum par est, i. e. $\mu^{\prime}$ non $=0$, eadem methodus denuo applicabitur, atque ita continuabimus, donec ad aequationem perveniamus, cuius ordo exprimatur per numerum imparem; et huius aequationis
coëfficientes omnes erunt reales, siquidem omnes coëfficientes aequationis primitivae reales fuerunt. Talem vero aequationem ordinis imparis certo solubilem esse
constat, et quidem per radicem realem, unde singulae quoque aequationes antecedentes solubiles erunt, sive per radices reales sive per radices formae $g+h\BareRoot{-1}$.

Evictum est itaque, functionem quamlibet $Y$ formae $x^m-L^{\prime}x^{m-1}+L^{\prime\prime}x^{m-2}-$
etc., ubi $L^{\prime},L^{\prime\prime}$ etc. sunt quantitates determinatae reales, involvere factorem indefinitum $x-A$, ubi $A$ sit quantitas vel realis vel sub forma $g+h\BareRoot{-1}$ contenta. In casu posteriori facile perspicitur, $Y$ nancisci valorem 0 etiam per substitutionem $x=g-h\BareRoot{-1}$, adeoque etiam divisibilem esse per $x-(g-h\BareRoot{-1})$,
et proin etiam per productum $xx-2gx+gg+hh$. Quaelibet itaque functio
$Y$ certo factorem indefinitum realem primi vel secundi ordinis implicat, et quum
idem iterum de quotiente valeat, manifestum est, $Y$ in factores reales primi vel
secundi ordinis resolvi posse. Quod demonstrare erat propositum huius commentationis.
\begin{center}\rule{3cm}{0.3pt}\end{center}

\clearpage
\SourceLeaf{064}
\pdfbookmark[0]{Demonstratio tertia}{orig-third-paper}\hypertarget{orig-third-paper}{}\zlabel{orig-third-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.25in}
{\large\bfseries THEOREMATIS}\par
\vspace{.35in}
{\Large\bfseries DE RESOLUBILITATE FUNCTIONUM\par
\medskip ALGEBRAICARUM INTEGRARUM}\par
\vspace{.35in}
{\bfseries IN FACTORES REALES}\par
\vspace{.35in}
{\large\bfseries DEMONSTRATIO TERTIA}\par
\vspace{.5in}
SUPPLEMENTUM COMMENTATIONIS PRAECEDENTIS\par
\vspace{.5in}
A U C T O R E\par
\vspace{.3in}
{\large CAROLO FRIDERICO GAUSS}\par
\vspace{.4in}
SOCIETATI REGIAE SCIENTIARUM TRADITUM 1816. JAN. 30.\par
\vspace{.65in}
\rule{.88\linewidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.\par}
\medskip
Gottingae \textsc{mdcccxvi}.\par
\medskip
\rule{.88\linewidth}{.3pt}
\end{center}
\clearpage

\fancyhead[L]{\small THEOREMATIS DE RESOLUBILITATE}
\SourceLeaf{066}
\begin{center}
\textbf{THEOREMATIS DE RESOLUBILITATE}\\[8pt]
\textbf{FUNCTIONUM ALGEBRAICARUM INTEGRARUM}\\[8pt]
\textbf{IN FACTORES REALES}\\[8pt]
DEMONSTRATIO TERTIA.\\[8pt]
SUPPLEMENTUM COMMENTATIONIS PRAECEDENTIS.\\[12pt]
\rule{3cm}{0.3pt}
\end{center}
Postquam commentatio praecedens typis iam expressa esset, iteratae de eodem argumento meditationes ad novam theorematis demonstrationem perduxerunt,
quae perinde quidem ac praecedens pure analytica est, sed principiis prorsus diversis innititur, et respectu simplicitatis illi longissime praeferenda videtur. Huic
itaque \textit{tertiae} demonstrationi pagellae sequentes dicatae sunto.

\ThirdArticle{1}
Proposita sit functio indeterminatae $x$ haecce:
\[
X=x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\text{etc.}+Lx+M
\]
in qua coëfficientes $A,B,C$ etc. sunt quantitates reales determinatae. Sint $r,\varphi$
aliae indeterminatae, statuamusque
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+Br^{m-2}\cos(m-2)\varphi\\
&\qquad+Cr^{m-3}\cos(m-3)\varphi+\text{etc.}+Lr\cos\varphi+M=t\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+Br^{m-2}\sin(m-2)\varphi\\
&\qquad+Cr^{m-3}\sin(m-3)\varphi+\text{etc.}+Lr\sin\varphi=u
\end{aligned}
\]
\SourceLeaf{067}
\[
\begin{aligned}
&mr^m\cos m\varphi+(m-1)Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+(m-2)Br^{m-2}\cos(m-2)\varphi\\
&\qquad+(m-3)Cr^{m-3}\cos(m-3)\varphi+\text{etc.}+Lr\cos\varphi=t^{\prime}\\
&mr^m\sin m\varphi+(m-1)Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+(m-2)Br^{m-2}\sin(m-2)\varphi\\
&\qquad+(m-3)Cr^{m-3}\sin(m-3)\varphi+\text{etc.}+Lr\sin\varphi=u^{\prime}\\[6pt]
&mmr^m\cos m\varphi+(m-1)^2Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+(m-2)^2Br^{m-2}\cos(m-2)\varphi\\
&\qquad+(m-3)^2Cr^{m-3}\cos(m-3)\varphi+\text{etc.}+Lr\cos\varphi=t^{\prime\prime}\\
&mmr^m\sin m\varphi+(m-1)^2Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+(m-2)^2Br^{m-2}\sin(m-2)\varphi\\
&\qquad+(m-3)^2Cr^{m-3}\sin(m-3)\varphi+\text{etc.}+Lr\sin\varphi=u^{\prime\prime}
\end{aligned}
\]
\[
\frac{(tt+uu)(tt^{\prime\prime}+uu^{\prime\prime})+(tu^{\prime}-ut^{\prime})^2-(tt^{\prime}+uu^{\prime})^2}{r(tt+uu)^2}=y
\]
Factorem $r$ manifesto e denominatore formulae ultimae tollere licet, quum
$t^{\prime},u^{\prime},t^{\prime\prime},u^{\prime\prime}$ per illum sint divisibiles. Denique sit $R$ quantitas positiva determinata, arbitraria quidem, attamen maior maxima quantitatum
\[
mA\BareRoot{2},\quad\BareRoot{(mB\BareRoot{2})},\quad\BareRoot[3]{(mC\BareRoot{2})},\quad\BareRoot[4]{(mD\BareRoot{2})}\quad\text{etc.}
\]
abstrahendo a signis quantitatum $A,B,C$ etc., i. e. mutatis negativis, si quae
adsint, in positivas. His ita praeparatis, dico, $tt^{\prime}+uu^{\prime}$ certo nancisci valorem
positivum, si statuatur $r=R$, quicunque valor (realis) ipsi $\varphi$ tribuatur.

\textit{Demonstratio.} Statuamus
\[
\begin{aligned}
&R^m\cos45^{0}+AR^{m-1}\cos(45^{0}+\varphi)\\
&\qquad+BR^{m-2}\cos(45^{0}+2\varphi)\\
&\quad+CR^{m-3}\cos(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\cos(45^{0}+(m-1)\varphi)+M\cos(45^{0}+m\varphi)=T\\
&R^m\sin45^{0}+AR^{m-1}\sin(45^{0}+\varphi)\\
&\qquad+BR^{m-2}\sin(45^{0}+2\varphi)\\
&\quad+CR^{m-3}\sin(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\sin(45^{0}+(m-1)\varphi)+M\sin(45^{0}+m\varphi)=U\\
&mR^m\cos45^{0}+(m-1)AR^{m-1}\cos(45^{0}+\varphi)\\
&\qquad+(m-2)BR^{m-2}\cos(45^{0}+2\varphi)\\
&\quad+(m-3)CR^{m-3}\cos(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\cos(45^{0}+(m-1)\varphi)=T^{\prime}\\
&mR^m\sin45^{0}+(m-1)AR^{m-1}\sin(45^{0}+\varphi)\\
&\qquad+(m-2)BR^{m-2}\sin(45^{0}+2\varphi)\\
&\quad+(m-3)CR^{m-3}\sin(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\sin(45^{0}+(m-1)\varphi)=U^{\prime}
\end{aligned}
\]
patetque

I. $T$ compositam esse e partibus
\SourceLeaf{068}
\[
\begin{aligned}
&\frac{R^{m-1}}{m\BareRoot{2}}[R+mA\BareRoot{2}\, .\,\cos(45^{0}+\varphi)]\\
&+\frac{R^{m-2}}{m\BareRoot{2}}[RR+mB\BareRoot{2}\, .\,\cos(45^{0}+2\varphi)]\\
&+\frac{R^{m-3}}{m\BareRoot{2}}[R^3+mC\BareRoot{2}\, .\,\cos(45^{0}+3\varphi)]\\
&+\frac{R^{m-4}}{m\BareRoot{2}}[R^4+mD\BareRoot{2}\, .\,\cos(45^{0}+4\varphi)]\\
&+\text{etc.}
\end{aligned}
\]
quas singulas, pro valore quolibet determinato reali ipsius $\varphi$, positivas evadere
facile perspicitur: hinc $T$ necessario valorem positivum obtinet. Simili modo
probatur, etiam $U,T^{\prime},U^{\prime}$ fieri positivas, unde etiam $TT^{\prime}+UU^{\prime}$ necessario
fit quantitas positiva.

II. Pro $r=R$ functiones $t,u,t^{\prime},u^{\prime}$ resp. transeunt in
\[
\begin{gathered}
T\cos(45^{0}+m\varphi)+U\sin(45^{0}+m\varphi)\\
T\sin(45^{0}+m\varphi)-U\cos(45^{0}+m\varphi)\\
T^{\prime}\cos(45^{0}+m\varphi)+U^{\prime}\sin(45^{0}+m\varphi)\\
T^{\prime}\sin(45^{0}+m\varphi)-U^{\prime}\cos(45^{0}+m\varphi)
\end{gathered}
\]
uti evolutione facta facile probatur. Hinc vero valor functionis $tt^{\prime}+uu^{\prime}$, pro
$r=R$, derivatur $=TT^{\prime}+UU^{\prime}$, adeoque est quantitas positiva. Q. E. D.

Ceterum ex iisdem formulis colligimus valorem functionis $tt+uu$, pro $r=R$,
esse $TT+UU$, adeoque positivum, unde concludimus, pro nullo valore ipsius $r$,
singulis $mA\BareRoot{2},\BareRoot{(mB\BareRoot{2})},\BareRoot[3]{(mC\BareRoot{2})}$ etc. maiori,
simul fieri posse $t=0,u=0$.

\ThirdArticle{2}
\textsc{Theorema.} \textit{Intra limites $r=0$ et $r=R$, atque $\varphi=0$ et $\varphi=360^{0}$
certo exstant valores tales indeterminatarum $r,\varphi$, pro quibus fiat simul $t=0$ et $u=0$.}

\textit{Demonstratio.} Supponamus theorema non esse verum, patetque, valorem
ipsius $tt+uu$ pro cunctis valoribus indeterminatarum intra limites assignatos
fieri debere quantitatem positivam, et proin valorem ipsius $y$ semper finitum. Consideremus integrale duplex
\[
\iint y\,\mathrm dr\,\mathrm d\varphi
\]
ab $r=0$ usque ad $r=R$, atque a $\varphi=0$ usque ad $\varphi=360^{0}$ extensum,
quod igitur valorem finitum plene determinatum nanciscitur. Hic valor, quem
\SourceLeaf{069}
per $\Omega$ denotabimus, idem prodire debebit, sive integratio primo instituatur secundum $\varphi$ ac dein secundum $r$, sive ordine inverso. At habemus \textit{indefinite}, considerando $r$ tamquam constantem,
\[
\int y\,\mathrm d\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}
\]
uti per differentiationem secundum $\varphi$ facile confirmatur. Constans non adiicienda, siquidem integrale a $\varphi=0$ incipiendum supponamus, quoniam pro
$\varphi=0$ fit $\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}=0$. Quare quum manifesto $\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}$ etiam evanescat pro
$\varphi=360^{0}$, integrale $\int y\,\mathrm d\varphi$ a $\varphi=0$ usque ad $\varphi=360^{0}$ fit $=0$, manente $r$
indefinita. Hinc autem sequitur $\Omega=0$.

Perinde habemus indefinite, considerando $\varphi$ tamquam constantem,
\[
\int y\,\mathrm dr=\frac{tt^{\prime}+uu^{\prime}}{tt+uu}
\]
uti aeque facile per differentiationem secundum $r$ confirmatur: hic quoque constans non adiicienda, integrali ab $r=0$ incipiente. Quapropter integrale ab
$r=0$ usque ad $r=R$ extensum fit per ea, quae in art. praec. demonstrata sunt,
$=\frac{TT^{\prime}+UU^{\prime}}{TT+UU}$ adeoque per theorema art. praec. semper quantitas positiva pro quolibet valore reali ipsius $\varphi$. Hinc etiam $\Omega$, i. e. valor integralis
\[
\int\frac{TT^{\prime}+UU^{\prime}}{TT+UU}\,\mathrm d\varphi
\]
a $\varphi=0$ usque ad $\varphi=360^{0}$, necessario fit quantitas positiva\HistoricalNote{13}. Quod est absurdum, quoniam eandem quantitatem antea invenimus $=0$: suppositio itaque
consistere nequit, theorematisque veritas hinc evicta est.

\ThirdArticle{3}
Functio $X$ per substitutionem $x=r(\cos\varphi+\sin\varphi\, .\,\BareRoot{-1})$ transit in $t+u\BareRoot{-1}$,
nec non per substitutionem $x=r(\cos\varphi-\sin\varphi\, .\,\BareRoot{-1})$ in $t-u\BareRoot{-1}$. Quodsi
igitur pro valoribus determinatis ipsarum $r,\varphi$, puta pro $r=g,\varphi=G$, simul
provenit $t=0,u=0$ (quales valores exstare in art. praec. demonstratum est),
$X$ per utramque substitutionem

\SourceLeaf{070}
\[
x=g(\cos G+\sin G\, .\,\BareRoot{-1}),\quad x=g(\cos G-\sin G\, .\,\BareRoot{-1})
\]
valorem 0 obtinet, et proin indefinite per
\[
x-g(\cos G+\sin G\, .\,\BareRoot{-1}),\quad\text{nec non per}\quad x-g(\cos G-\sin G\, .\,\BareRoot{-1})
\]
divisibilis erit. Quoties non est $\sin G=0$, neque $g=0$, hi divisores sunt
inaequales, et proin $X$ etiam per illorum productum
\[
xx-2g\cos G\, .\,x+gg
\]
divisibilis erit, quoties autem vel $\sin G=0$ adeoque $\cos G=\pm1$, vel $g=0$,
illi factores sunt identici scilicet $=x\mp g$. Certum itaque est, functionem $X$
involvere divisorem realem secundi vel primi ordinis, et quum eadem conclusio
rursus de quotiente valeat, $X$ in tales factores complete resolubilis erit. Q.~E.~D.

\ThirdArticle{4}
Quamquam in praecedentibus negotio quod propositum erat, iam plene perfuncti simus, tamen haud superfluum erit, adhuc quaedam de ratiocinatione art. 2
adiicere. A suppositione, $t$ et $u$ pro nullis valoribus indeterminatarum $r,\varphi$ intra limites illic assignatos simul evanescere, ad contradictionem inevitabilem delapsi sumus, unde ipsius suppositionis falsitatem conclusimus. Haec igitur contradictio cessare debet, si revera adsunt valores ipsarum $r,\varphi$, pro quibus $t$ et $u$
simul fiunt $=0$. Quod ut magis illustretur, observamus, pro talibus valoribus
fieri $tt+uu=0$, adeoque ipsam $y$ infinitam, unde haud amplius licebit, integrale duplex $\iint y\,\mathrm dr\,\mathrm d\varphi$ tamquam quantitatem assignabilem tractare. Generaliter quidem loquendo, denotantibus $\xi,\eta,\zeta$ indefinite coordinatas punctorum in
spatio, integrale $\iint y\,\mathrm dr\,\mathrm d\varphi$ exhibet volumen solidi, quod continetur inter quinque plana, quorum aequationes sunt
\[
\xi=0,\quad\eta=0,\quad\zeta=0,\quad\xi=R,\quad\eta=360^{0}
\]
atque superficiem, cuius aequatio $\zeta=y$, considerando eas partes tamquam negativas, in quibus coordinatae $\zeta$ sunt negativae. Sed tacite hic subintelligitur,
superficiem sextam esse \textit{continuum}, qua conditione cessante, dum $y$ evadit infinita, utique fieri potest, ut conceptus ille sensu careat. In tali casu de integrali
$\iint y\,\mathrm dr\,\mathrm d\varphi$ colligendo sermo esse nequit, neque adeo mirandum est, operationes
analyticas coeco calculo ad inania applicatas ad absurda perducere.

\SourceLeaf{071}
Integratio $\int y\,\mathrm d\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}$ eatenus tantum est integratio vera, i. e. summatio, quatenus inter limites, per quos extenditur, $y$ ubique est quantitas finita,
absurda autem, si inter illos limites $y$ alicubi infinita evadit. Si integrale tale
$\int\eta\,\mathrm d\xi$, quod generaliter loquendo exhibet aream inter lineam abscissarum atque
curvam, cuius ordinata $=\eta$ pro abscissa $\xi$, secundum regulas suetas evolvimus,
continuitatis immemores, saepissime contradictionibus implicamur. E. g. statuendo
$\eta=\frac1{\xi\xi}$, analysis suppeditat integrale $=C-\frac1\xi$, quo area recte definitur, quamdiu curva continuitatem servat; qua pro $\xi=0$ interrupta, si quis magnitudinem
areae inde ab abscissa negativa usque ad positivam inepte rogat, responsum absurdum a formula feret, eam esse negativam. Quid autem sibi velint haec similiaque
analyseos paradoxa, alia occasione fusius persequemur.

Hic unicam observationem adiicere liceat. Propositis \textit{absque restrictione}
quaestionibus, quae certis casibus absurdae evadere possunt, saepissime ita sibi
consulit analysis, ut responsum ex parte vagum reddat. Ita pro valore integralis
$\iint y\,\mathrm dr\,\mathrm d\varphi$ ab $r=e$ usque ad $r=f$, atque a $\varphi=E$ usque ad $\varphi=F$ extendendi, si valor ipsius $\frac ut$
\[
\begin{aligned}
&\text{pro }r=e,\ \varphi=E\quad\text{designatur per}\quad\theta\\
&\qquad r=e,\ \varphi=F\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime}\\
&\qquad r=f,\ \varphi=E\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime\prime}\\
&\qquad r=f,\ \varphi=F\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime\prime\prime}
\end{aligned}
\]
per operationes analyticas facile obtinetur
\[
\mathrm{Arc.\ tang}\,\theta-\mathrm{Arc.\ tang}\,\theta^{\prime}-\mathrm{Arc.\ tang}\,\theta^{\prime\prime}+\mathrm{Arc.\ tang}\,\theta^{\prime\prime\prime}
\]
Revera quidem integrale tunc tantum valorem certum habere potest, quoties $y$
inter limites assignatos semper manet finita: hic valor sub formula tradita utique
contentus, tamen per eam nondum ex asse definitur, quoniam Arc. tang. est functio
multiformis, seorsimque per alias considerationes (haud quidem difficiles) decidere
oportebit, quinam potissimum functionis valores in casu determinato sint adhibendi. Contra quoties $y$ alicubi inter limites assignatos infinita evadit, quaestio
de valore integralis $\iint y\,\mathrm dr\,\mathrm d\varphi$ absurda est: quo non obstante si responsum ab
analysi extorquere obstinaveris, pro methodorum diversitate modo hoc modo illud
reddetur, quae tamen singula sub formula generali ante tradita contenta erunt.
\begin{center}\rule{3cm}{0.3pt}\end{center}

\clearpage
\selectlanguage{german}
\SourceLeaf{072}
\pdfbookmark[0]{Beweis eines algebraischen Lehrsatzes}{orig-fourth-paper}\hypertarget{orig-fourth-paper}{}\zlabel{orig-fourth-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{2cm}
{\Large\bfseries BEWEIS}\par
\vspace{1cm}
\textsc{Eines}\par
\vspace{1cm}
{\Large\bfseries ALGEBRAISCHEN LEHRSATZES.}\par
\vspace{3cm}
\rule{0.85\linewidth}{0.4pt}\par\medskip
Journal für die reine und ang. Mathematik herausg. von \textsc{Crelle}. Band III.\par
\medskip Berlin 1828.\par\medskip
\rule{0.85\linewidth}{0.4pt}
\end{center}
\clearpage

\fancyhead[L]{\small BEWEIS EINES ALGEBRAISCHEN LEHRSATZES}
\SourceLeaf{074}
\begin{center}
\textsc{Beweis}\par\medskip
{\large\bfseries EINES ALGEBRAISCHEN LEHRSATZES.}\par\medskip
\rule{0.28\linewidth}{0.4pt}
\end{center}
Der Gegenstand dieses Aufsatzes ist der \textsc{Cartes}ische, gewöhnlich nach
\textsc{Harriot} benannte, Lehrsatz über den Zusammenhang der Anzahl der positiven
und negativen Wurzeln einer algebraischen Gleichung mit der Anzahl der
Abwechselungen und Folgen in den Zeichen der Coëfficienten. Man vermisst an
den von verschiedenen Schriftstellern versuchten Beweisen dieses Theorems die
Klarheit, Kürze und umfassende Allgemeinheit, die man bei einem so elementarischen
Gegenstande mit Recht verlangen kann, und eine neue Behandlung desselben scheint
daher nicht überflüssig zu sein.

Es sei $X$ eine algebraische ganze Function von $x$ von der Ordnung $m$,
nach absteigenden Potenzen von $x$ geordnet. Wir nehmen an (ohne Nachtheil
für die Allgemeinheit), dass das höchste Glied $x^m$ sei, und das niedrigste von
$x$ freie Glied nicht fehle; bloss die wirklich vorhandenen Glieder sollen
aufgestellt, also nicht die etwa fehlenden mit dem Coëfficienten $0$ angesetzt sein.

Wenn nicht alle Coëfficienten positiv sind, so werden sie einen oder mehrere
Zeichenwechsel darbieten. Es sei $-Nx^n$ das erste negative Glied, das erste
hierauf folgende positive $+Px^p$, das erste hierauf folgende negative $-Qx^q$
u.\,s.\,w. Es sind mithin $m,n,p,q$ u.\,s.\,w. abnehmende ganze Zahlen;
$N,P,Q$ u.\,s.\,w. positiv, und $X$ erscheint so dargestellt
\[
X=x^m+\,+\, .\, .\,-Nx^n-\,-\, .\, .\,+Px^p+\,+\, .\, .\,-Qx^q-\text{u.\,s.\,w.}
\]
\SourceLeaf{075}
Es werde $X$ mit dem einfachen Factor $x-\alpha$ multiplicirt, wo
$\alpha$ positiv vorausgesetzt wird. Man sieht leicht, dass in dem
Producte, $x^{n+1}$ einen negativen, $x^{p+1}$ einen positiven,
$x^{q+1}$ einen negativen Coëfficienten u.\,s.\,w., also das Product
diese Form erhalten wird:
\[
X(x-\alpha)=x^{m+1}\ldots-N^{\prime}x^{n+1}\ldots
+P^{\prime}x^{p+1}\, .\, .\,-Q^{\prime}x^{q+1}\ldots
\]
so dass $N^{\prime},P^{\prime},Q^{\prime}$ u.\,s.\,w. positiv werden. Die Zeichen zwischen
den aufgestellten Gliedern bleiben zwar unentschieden: allein es
ist klar, dass vom höchsten Gliede bis zur Potenz $x^{n+1}$ wenigstens
ein Zeichenwechsel, bis $x^{p+1}$ wenigstens zwei, bis $x^{q+1}$
wenigstens drei u.\,s.\,w. statt finden. Ist der letzte Zeichenwechsel
in $X$ bei dem Gliede $\pm Ux^u$, und bezeichnet man den Coëfficienten
von $x^{u+1}$ in $X(x-\alpha)$ durch $\pm U^{\prime}$, so wird $U^{\prime}$ positiv
sein, und bis zum Gliede $\pm U^{\prime}x^{u+1}$ haben dann wenigstens eben
so viele Zeichenwechsel, wie in $X$ sind, statt gefunden. Das letzte
Glied in $X(x-\alpha)$ wird aber das Zeichen $\mp$ haben; es muss
also bis dahin wenigstens noch ein Zeichenwechsel hinzugekommen sein.
Wir schliessen also, dass $X(x-\alpha)$ wenigstens einen Zeichenwechsel
mehr hat als $X$.

Es sei nun $X$ das Product aller einfachen Factoren, die den negativen
und imaginären Wurzeln einer Gleichung $y=0$ entsprechen, also wenn
$\alpha,\beta,\gamma$ u.\,s.\,w. die positiven Wurzeln derselben
Gleichung sind,
\[
y=X(x-\alpha)(x-\beta)(x-\gamma)\ldots
\]
Es finden sich also nach vorstehendem Satze, in $X(x-\alpha)$
wenigstens ein Zeichenwechsel, in $X(x-\alpha)(x-\beta)$ wenigstens
zwei, in $X(x-\alpha)(x-\beta)(x-\gamma)$ wenigstens drei u.\,s.\,w.
mehr als in $X$: folglich werden, auch wenn in $X$ gar kein
Zeichenwechsel vorkommt, in $y$ wenigstens so viele Zeichenwechsel
sein, wie positive Wurzeln. Man sieht von selbst, dass wenn die
Gleichung weder negative, noch imaginäre Wurzeln hat, man $X=1$ zu
setzen hat, und dieser Schluss seine Gültigkeit behält.

Es gehe $y$, wenn den Coëfficienten der Potenzen $x^{m-1}$,
$x^{m-3}$, $x^{m-5}$ u.\,s.\,w. die entgegengesetzten Zeichen
beigelegt werden, in $y^{\prime}$ über; sämmtliche Wurzeln der Gleichung
$y^{\prime}=0$ werden dann den Wurzeln der Gleichung $y=0$ entgegengesetzt
sein. Es wird daher in $y^{\prime}$ wenigstens eben so viele Zeichenwechsel
geben, als die Gleichung $y=0$ negative Wurzeln hat.
\par
\SourceLeaf{076}
Wir haben daher folgenden Lehrsatz:

\emph{Die Gleichung $y=0$ kann nicht mehr positive Wurzeln haben,
als es Zeichenwechsel in $y$ gibt, und nicht mehr negative Wurzeln,
als Zeichenwechsel in $y^{\prime}$ sind.}

Diese Einkleidung des Theorems scheint die zweckmässigste zu sein, da
sie die grösste Einfachheit mit der umfassendsten Allgemeinheit
vereinigt, und alle Gestalten des Satzes, die nur unter besondern
Bedingungen gelten, von selbst daraus fliessen.

Will man die Grenze der Anzahl der negativen Wurzeln unmittelbar an
den Zeichen der Coëfficienten von $y$ erkennen, so wird es nothwendig,
die \emph{unmittelbaren} Zeichenwechsel und Zeichenfolgen (bei
Gliedern, wo die Exponenten von $x$ um eine Einheit verschieden sind)
von den durch fehlende Glieder \emph{unterbrochenen} zu unterscheiden.
Offenbar wird jeder unmittelbare und jeder durch eine gerade Anzahl
fehlender Glieder unterbrochene Zeichenwechsel in $y^{\prime}$ zu einer
ähnlichen Zeichenfolge in $y$, während ein durch eine ungerade Anzahl
fehlender Glieder unterbrochener Zeichenwechsel in $y^{\prime}$ auch in $y$
ein ähnlicher Zeichenwechsel bleibt. Der zweite Theil des Theorems
lässt sich daher auch so ausdrücken:

Die Anzahl der negativen Wurzeln der Gleichung $y=0$ kann nicht
grösser sein, als die Anzahl der unmittelbaren und der durch eine
gerade Anzahl fehlender Glieder unterbrochenen Zeichenfolgen, addirt
zu der Anzahl der durch eine ungerade Anzahl fehlender Glieder
unterbrochenen Zeichenwechsel in $y$.

Fehlt in $y$ gar kein Glied, so ist die Anzahl der negativen Wurzeln
nicht grösser, als die Anzahl der Zeichenfolgen.

Bezeichnet man durch $A$ die Anzahl der unmittelbaren Zeichenwechsel,
und durch $B$ die Anzahl der unmittelbaren Zeichenfolgen in $y$, so
wird, wenn kein Glied fehlt, $A+B=m$ sein, also der Anzahl aller
Wurzeln gleich. Insofern diese Zeichen also bloss lehren, dass die
Anzahl der positiven Wurzeln nicht grösser als $A$, und die der
negativen nicht grösser als $B$ sein kann, bleibt es unentschieden,
ob oder wie viele imaginäre Wurzeln vorhanden sind. Weiss man aber
anders woher, dass die Gleichung keine imaginäre. Wurzeln hat, so
muss nothwendig $A$ der Anzahl der positiven, und $B$ der Anzahl der
negativen Wurzeln gleich sein.

Anders aber verhält es sich, wenn in $y$ Glieder fehlen. Um mit Klarheit
\SourceLeaf{077}
zu übersehen, was sich daraus in Beziehung auf die imaginären
Wurzeln schliessen lässt, bezeichnen wir durch $a$ die Anzahl der
durch eine gerade, durch $c$ die Anzahl der durch eine ungerade Anzahl
fehlender Glieder unterbrochenen Zeichenwechsel; durch $b$ und $d$
resp. die Anzahl der durch eine gerade und ungerade Anzahl fehlender
Glieder unterbrochenen Zeichenfolgen in $y$. Man sieht leicht, dass
$m-A-B-a-b-c-d$ der Anzahl sämmtlicher fehlender Glieder, die wir
durch $e$ bezeichnen wollen, gleich sein werde. Nun ist nach unserm
Lehrsatze die Anzahl der positiven Wurzeln höchstens $A+a+c$, die
Anzahl der negativen höchstens $B+b+c$, also die Anzahl aller
reellen Wurzeln höchstens
\[
A+B+a+b+2c=m+c-d-e
\]
Es muss daher die Anzahl der imaginären Wurzeln wenigstens $e-c+d$ sein.

Zählt man also alle fehlenden Glieder zusammen, jedoch so, dass man
in jeder Lücke zwischen einem Zeichenwechsel eine Einheit weniger,
zwischen einer Zeichenfolge aber eine Einheit mehr rechnet, als Glieder
fehlen, so oft deren Anzahl ungerade ist, so erhält man eine Zahl,
der die Anzahl der imaginären Wurzeln wenigstens gleich kommen muss.
\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}

\clearpage
\SourceLeaf{078}
\pdfbookmark[0]{Beiträge zur Theorie der algebraischen Gleichungen}{orig-fifth-paper}\hypertarget{orig-fifth-paper}{}\zlabel{orig-fifth-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.45in}
{\Large\bfseries BEITRÄGE ZUR THEORIE\par}
\bigskip
DER\par
\bigskip
{\Large\bfseries ALGEBRAISCHEN GLEICHUNGEN\par}
\bigskip\bigskip
VON\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
Vorgelesen in der Sitzung der Königl. Gesellschaft der Wissenschaften
am 16. Juli 1849.\par
\bigskip
\rule{0.6\linewidth}{0.4pt}\par
Abhandlungen der Königl. Gesellschaft der Wissenschaften zu Göttingen.
Band \textsc{iv}.\par
Göttingen, 1850.\par
\rule{0.6\linewidth}{0.4pt}
\end{center}
\clearpage

\fancyhead[L]{\small BEITRÄGE ZUR THEORIE}
\SourceLeaf{080}
\begin{center}
{\large\bfseries BEITRÄGE ZUR THEORIE\par}
\medskip
{\Large\bfseries DER ALGEBRAISCHEN GLEICHUNGEN.\par}
\medskip
\rule{0.18\linewidth}{0.4pt}
\end{center}

Es werden in dieser Denkschrift zwei verschiedene die algebraischen
Gleichungen betreffende Gegenstände behandelt. Zuerst stelle ich den
vor funfzig Jahren von mir gegebenen Beweis des Grundlehrsatzes der
Theorie der algebraischen Gleichungen in einer veränderten Gestalt
und mit erheblichen Zusätzen auf. Der zweite Theil ist einer speciellen
Behandlung der algebraischen Gleichungen mit drei Gliedern gewidmet,
und enthält Methoden, nicht bloss die reellen, sondern auch die
imaginären Wurzeln solcher Gleichungen mit Leichtigkeit zu bestimmen.

\begin{center}
\rule{0.18\linewidth}{0.4pt}\par
\medskip
\textbf{ERSTE ABTHEILUNG.}
\end{center}

Die im Jahre 1799 erschienene Denkschrift, \emph{Demonstratio nova
theorematis, omnem functionem algebraicam rationalem integram unius
variabilis in factores reales primi vel secundi gradus resolvi posse},
hatte einen doppelten Zweck, nämlich erstens, zu zeigen, dass
sämmtliche bis dahin versuchte Beweise dieses wichtigsten Lehrsatzes
der Theorie der algebraischen Gleichungen ungenügend und illusorisch
sind, und zweitens, einen neuen vollkommen strengen Beweis zu geben.
Es ist unnöthig, auf den erstern Gegenstand noch einmal zurückzukommen.
Dem dort gegebenen neuen Beweise habe ich selbst später noch zwei
andere folgen lassen, und ein vierter ist zuerst von
\textsc{Cauchy} aufgestellt. Diese vier Beweise \SourceLeaf{081}beruhen alle auf eben so vielen verschiedenen Grundlagen,
aber darin kommen sie alle überein, dass durch jeden derselben
zunächst nur das Vorhandensein \emph{Eines} Factors der betreffenden
Function erwiesen wird. Der Strenge der Beweise thut dies allerdings
keinen Eintrag: denn es ist klar, dass wenn von der vorgegebenen
Function dieser eine Factor abgelöset wird, eine ähnliche Function
von niederer Ordnung zurückbleibt, auf welche der Lehrsatz aufs
neue angewandt werden kann, und dass durch Wiederholung des
Verfahrens zuletzt eine vollständige Zerlegung der ursprünglichen
Function in Factoren der bezeichneten Art hervorgehen wird.
Indessen gewinnt ohne Zweifel jede Beweisführung eine höhere
Vollendung, wenn nachgewiesen wird, dass sie geeignet ist, das
Vorhandensein der sämmtlichen Factoren unmittelbar anschaulich
zu machen. Dass der erste Beweis in diesem Fall ist, habe ich
bereits in der gedachten Denkschrift angedeutet (Art. 23), ohne
es dort weiter auszuführen: dies soll jetzt ergänzt werden, und
ich benutze zugleich diese Gelegenheit, die Hauptmomente des ganzen
Beweises in einer abgeänderten und, wie ich glaube, eine
vergrösserte Klarheit darbietenden Gestalt zu wiederholen.
Was dabei die äussere Einkleidung des Lehrsatzes selbst betrifft,
so war die 1799 gebrauchte, dass die Function
$x^n+Ax^{n-1}+Bx^{n-2}+\mathrm{u.\,s.\,w.}$ sich in reelle
Factoren erster oder zweiter Ordnung zerlegen lässt, damals
deshalb gewählt, weil alle Einmischung imaginärer Grössen vermieden
werden sollte. Gegenwärtig, wo der Begriff der complexen Grössen
jedermann geläufig ist, scheint es angemessener, jene Form fahren
zu lassen und den Satz so auszusprechen, dass jene Function sich
in $n$ \emph{einfache} Factoren zerlegen lasse, wo dann die
constanten Theile dieser Factoren nicht eben reelle Grössen zu sein
brauchen, sondern für dieselben auch jede complexen Werthe
zulässig sein müssen. Bei dieser Einkleidung gewinnt selbst der
Satz noch an Allgemeinheit, weil dann die Beschränkung auf reelle
Werthe auch bei den Coëfficienten $A,B$ u.\,s.\,w. nicht
vorausgesetzt zu werden braucht, vielmehr jedwede Werthe für
dieselben zulässig bleiben.

\FifthArticle{1}
Wir betrachten demnach die Function der unbestimmten Grösse $x$
\[
x^n+Ax^{n-1}+Bx^{n-2}+\mathrm{u.\,s.\,w.}+Mx+N=X
\]
wo $A,B\,.\,.\,.\,.\,M,N$ bestimmte reelle oder imaginäre Coëfficienten
vorstellen.

\par
\SourceLeaf{082}
Aus der Elementaralgebra ist der Zusammenhang zwischen den Wurzeln der Gleichung $X=0$ und den einfachen Factoren von $X$ bekannt. Geschieht nemlich
jener Gleichung durch die Substitution $x=p$ Genüge, so ist $x-p$ ein Factor
von $X$, und gibt es $n$ verschiedene Arten, jener Gleichung Genüge zu leisten,
nemlich durch $x=p$, $x=p^{\prime}$, $x=p^{\prime\prime}$ u.\,s.\,w., so wird das Product $(x-p)$
$(x-p^{\prime})(x-p^{\prime\prime})\, .\, .\, .\, .$ mit $X$ identisch sein. Unter besondern Umständen kann
aber auch eine Auflösung, wie $x=p$, in $X$ den Factor $(x-p)^2$, oder $(x-p)^3$
oder irgend eine höhere Potenz bedingen, in welchen Fällen man die Wurzel $p$
wie zweimal, dreimal u.\,s.\,w. vorhanden betrachtet.

Verlangt man also nur den Beweis, dass die Function $X$ gewiss \textit{einen} einfachen Factor zulasse, so ist es zureichend, nur das Vorhandensein irgend einer
Wurzel der Gleichung $X=0$ nachzuweisen. Soll aber die vollständige Zerlegbarkeit der Function in einfache Factoren auf Einmal bewiesen werden, so muss
gezeigt werden, dass der Gleichung $X=0$ Genüge geleistet werden kann, entweder durch $n$ ungleiche Werthe von $x$, oder durch eine zwar geringere Anzahl
ungleicher Auflösungen, wovon aber ein Theil die Charactere der mehrfach geltenden gleichen Wurzeln dergestalt an sich trägt, dass die Zusammenzählung aller ungleichen und gleichen die Totalsumme $=n$ hervorbringt.

\FifthArticle{2}
Das ganze Gebiet der complexen Grössen, in welchem die der Gleichung
$X=0$ genügenden Werthe von $x$ gesucht werden sollen, ist ein Unendliches
von zwei Dimensionen, indem, wenn ein solcher Werth $x=t+iu$ gesetzt wird
(wo $i$ immer die imaginäre Einheit $\surd{-1}$ bedeutet), für $t$ und $u$ alle reellen
Werthe von $-\infty$ bis $+\infty$ zulässig sind. Wir haben nun zuvörderst aus diesem unendlichen Gebiete ein abgegrenztes endliches auszuscheiden, ausserhalb
dessen gewiss keine Wurzel der bestimmten Gleichung $X=0$ liegen kann.
Dies kann auf mehr als Eine Art geschehen: unserm Zweck am meisten gemäss
scheint die folgende zu sein.

Anstatt der Form $t+iu$ gebrauche man diese
\[
x=r(\cos\rho+i\sin\rho)
\]
wonach zur Umfassung des ganzen unendlichen Gebiets der complexen Grössen
$r$ durch alle positiven Werthe von $0$ bis $+\infty$, und $\rho$ von $0$ bis $360^{0}$, oder, was
\SourceLeaf{083}
dasselbe ist, von einem beliebigen Anfangswerthe bis an einen um $360^{0}$ grössern
Endwerth ausgedehnt werden muss.

Um für $r$ eine Grenze zu, erhalten, über welche hinaus kein Werth mehr
einer Wurzel der Gleichung $X=0$ entsprechen kann, setze ich zuvörderst die
Coëfficienten der einzelnen Glieder von $X$ in eine ähnliche Form, wie $x$, nemlich
\[
\begin{array}{l}
A=a(\cos\alpha+i\sin\alpha)\\
B=b(\cos\beta+i\sin\beta)\\
C=c(\cos\gamma+i\sin\gamma)\quad\mbox{u.\,s.\,w.}
\end{array}
\]
wo also $a,b,c$ bestimmte positive Grössen bedeuten sollen, abgesehen davon,
dass auch eine oder die andere darunter $=0$ sein kann. Ich betrachte sodann
die Gleichung
\[
r^n-\surd2\,.(ar^{n-1}+br^{n-2}+cr^{n-3}+\mbox{u.\,s.\,w.})=0
\]
welche, wie man leicht sieht, eine positive Wurzel hat, und zwar (\textsc{Harriots} Lehrsatz zufolge) nur Eine solche. Es sei $R$ diese Wurzel, wo dann von selbst klar
ist, dass für jeden positiven Werth von $r$, der grösser ist als $R$, der Werth von
$r^n-\surd2\,.(ar^{n-1}+br^{n-2}+cr^{n-3}+\mbox{u.\,s.\,w.})$ positiv sein, und dass dasselbe auch
von der Function
\[
nr^n-\surd2\,.((n-1)ar^{n-1}+(n-2)br^{n-2}+(n-3)cr^{n-3}+\mbox{u.\,s.\,w.})
\]
gelten wird, da dieselbe das $n$fache der ersten Function um
\[
\surd2\,.(ar^{n-1}+2br^{n-2}+3cr^{n-3}+\mbox{u.\,s.\,w.})
\]
also um eine positive Differenz übertrifft.

\FifthArticle{3}
Ich behaupte nun, dass die Grösse $R$ geeignet ist, eine solche Grenze für
die Werthe von $r$, wie im vorhergehenden Artikel gefordert ist, abzugeben. Der
Beweis dieses Satzes ist auf folgende Art zu führen.

Ich setze allgemein $X=T+iU$, wo selbstredend $T$ und $U$ reelle Grössen
bedeuten, und zwar wird
\[
\begin{array}{r@{}l}
T={}&r^n\cos n\rho+ar^{n-1}\cos((n-1)\rho+\alpha)+br^{n-2}\cos((n-2)\rho+\beta)\\
&{}+cr^{n-3}\cos((n-3)\rho+\gamma)+\mbox{u.\,s.\,w.}
\end{array}
\]
\SourceLeaf{084}
\[
\begin{array}{r@{}l}
U={}&r^n\sin n\rho+ar^{n-1}\sin((n-1)\rho+\alpha)+br^{n-2}\sin((n-2)\rho+\beta)\\
&{}+cr^{n-3}\sin((n-3)\rho+\gamma)+\mbox{u.\,s.\,w.}
\end{array}
\]
Man übersieht leicht, dass wenn für $r$ irgend ein positiver Werth grösser als $R$
gewählt wird, $T$ nothwendig dasselbe Zeichen haben wird wie $\cos n\rho$, so oft
dieser Cosinus absolut genommen nicht kleiner ist als $\surd\frac12$. Man braucht nemlich
nur $T$ in folgende Form zu setzen
\[
\begin{array}{r@{}l}
\pm T={}&\surd\frac12\,.r^n-ar^{n-1}-br^{n-2}-cr^{n-3}-\mbox{u.\,s.\,w.}\\
&{}+[\pm\cos n\rho-\surd\frac12]r^n\\
&{}+[1\pm\cos((n-1)\rho+\alpha)]ar^{n-1}\\
&{}+[1\pm\cos((n-2)\rho+\beta)]br^{n-2}\\
&{}+[1\pm\cos((n-3)\rho+\gamma)]cr^{n-3}\\
&{}+\mbox{u.\,s.\,w.}
\end{array}
\]
wo die obern Zeichen für den Fall eines positiven, die untern für den Fall eines
negativen $\cos n\rho$ gelten sollen, und wo der erste Theil des Ausdrucks auf der
rechten Seite positiv ist, in Folge des im vorhergehenden Artikel gegebenen Satzes,
von den folgenden aber wenigstens keiner negativ werden kann. Auf ganz ähnliche Weise erhellet (indem man in obiger Formel nur $U$ anstatt $T$ und durchgehends Sinus anstatt Cosinus schreibt), dass unter gleicher Voraussetzung in Beziehung auf $r$, allemal $U$ dasselbe Zeichen hat wie $\sin n\rho$, so oft dieser Sinus
absolut genommen nicht kleiner ist als $\surd\frac12$. Es hat demnach in allen Fällen wenigstens die eine der beiden Grössen $T,U$ ein voraus bestimmtes positives oder
negatives Zeichen, und es kann folglich für keinen Werth von $\rho$ die Function
$X=0$ werden. W.~Z.~B.~W.

\FifthArticle{4}
Um das Verhalten von $T$ und $U$ in Beziehung auf die Zeichen und deren
Wechsel (bei einem bestimmten, $R$ überschreitenden, Werthe von $r$) noch mehr
ins Licht zu setzen, lasse man $\rho$ alle Werthe zwischen zwei um $360^{0}$ verschiedenen Grenzen durchlaufen, wozu jedoch nicht $0$ und $360^{0}$, sondern, indem zur
Abkürzung
\[
\frac{45^{0}}{n}=\omega
\]
\SourceLeaf{085}
gesetzt wird, $-\omega$ und $(8n-1)\omega$ gewählt werden sollen. Den ganzen Zwischenraum theile ich in $4n$ gleiche Theile, so dass der erste sich von $-\omega$ bis $\omega$,
der zweite von $\omega$ bis $3\omega$, der dritte von $3\omega$ bis $5\omega$ u.\,s.\,w. erstreckt. Zuvörderst hat man auch noch die Werthe der Differentialquotienten $\frac{\mathrm{d}T}{\mathrm{d}\rho}$, $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ in Betracht zu ziehen, wofür man hat
\[
\begin{array}{rl}
\frac{\mathrm{d}T}{\mathrm{d}\rho}
&=-nr^n\sin n\rho-(n-1)ar^{n-1}\sin\bigl((n-1)\rho+\alpha\bigr)\\
&\qquad -(n-2)br^{n-2}\sin\bigl((n-2)\rho+\beta)\bigr)\\
&\qquad -(n-3)cr^{n-3}\sin\bigl((n-3)\rho+\gamma\bigr)-\mathrm{u.\,s.\,w.}\\
\frac{\mathrm{d}U}{\mathrm{d}\rho}
&=nr^n\cos n\rho+(n-1)ar^{n-1}\cos\bigl((n-1)\rho+\alpha\bigr)\\
&\qquad +(n-2)br^{n-2}\cos\bigl((n-2)\rho+\beta)\bigr)\\
&\qquad +(n-3)cr^{n-3}\cos\bigl((n-3)\rho+\gamma\bigr)+\mathrm{u.\,s.\,w.}
\end{array}
\]
Man erkennt daraus leicht, durch ähnliche Schlüsse wie im vorhergehenden Artikel und unter Zuziehung des Satzes am Schlusse von Art. 2, dass $\frac{\mathrm{d}T}{\mathrm{d}\rho}$ immer
das entgegengesetzte Zeichen von $\sin n\rho$ hat, so oft dieser Sinus absolut genommen nicht kleiner ist als $\surd\frac{1}{2}$, dass hingegen $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ immer dasselbe Zeichen wie
$\cos n\rho$ hat, so oft der absolute Werth dieses Cosinus nicht kleiner ist als $\surd\frac{1}{2}$.
Hieraus zieht man folgende Schlüsse.

In dem ersten Intervalle, d.\,i. von $\rho=-\omega$ bis $\rho=+\omega$, ist $T$ stets
positiv, $U$ hingegen für den Anfangswerth negativ, für den Endwerth positiv,
mithin dazwischen gewiss einmal $=0$, und zwar \emph{nur} einmal, weil in dem ganzen Intervalle $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ positiv ist.

In dem zweiten Intervalle ist $U$ stets positiv, $T$ zu Anfang positiv, am
Ende negativ, dazwischen einmal $T=0$ und zwar nur einmal, weil in dem
ganzen Intervalle $\frac{\mathrm{d}T}{\mathrm{d}\rho}$ negativ ist.

In dem dritten Intervalle ist $T$ stets negativ, $U$ einem Zeichenwechsel unterworfen, so dass \emph{einmal} $U=0$ wird.

Im vierten Intervalle ist $U$ stets negativ, $T$ \emph{einmal} $=0$.

In den folgenden Intervallen wiederholen sich in gleicher Ordnung diese
Verhältnisse, so dass das fünfte dem ersten, das sechste dem zweiten u.\,s.\,f.
gleichsteht.

\FifthArticle{5}
Aus der im vorhergehenden Artikel erörterten Folgeordnung der positiven
und negativen Werthe von $T$ und $U$, die bei jedem über $R$ hinausgehenden
\SourceLeaf{086}
Werthe von $r$ Statt findet\HistoricalNote{14}, lässt sich nun folgern, dass innerhalb des Gebiets
der kleinern Werthe von $r$ gewisse Kreuzungen in diesen Anordnungen vorhanden
sein müssen, die das Wesen unsers zu beweisenden Lehrsatzes in sich schliessen.
Ich werde die Beweisführung in einer der Geometrie der Lage entnommenen Einkleidung darstellen, weil jene dadurch die grösste Anschaulichkeit und Einfachheit gewinnt. Im Grunde gehört aber der eigentliche Inhalt der ganzen Argumentation einem höhern von Räumlichem unabhängigen Gebiete der allgemeinen
abstracten Grössenlehre an, dessen Gegenstand die nach der Stetigkeit zusammenhängenden Grössencombinationen sind, einem Gebiete, welches zur Zeit noch
wenig angebaut ist, und in welchem man sich auch nicht bewegen kann ohne
eine von räumlichen Bildern entlehnte Sprache.

\FifthArticle{6}
Das ganze Gebiet der complexen Grössen wird vertreten durch eine unbegrenzte Ebene, in welcher jeder Punkt, dessen Coordinaten in Beziehung auf
zwei einander rechtwinklig schneidende Achsen $t,u$ sind, als der complexen
Grösse $x=t+iu$ entsprechend betrachtet wird: bringt man diese complexe
Grösse in die Form $x=r(\cos\rho+i\sin\rho)$, so bedeuten $r,\rho$ die Polarcoordinaten
des entsprechenden Punkts. Der Inbegriff aller complexen Grössen, für welche
$r$ einerlei bestimmten Werth hat, wird demnach durch einen Kreis repräsentirt,
dessen Halbmesser dieser Werth, und dessen Mittelpunkt der Anfangspunkt der
Coordinaten ist. Denjenigen dieser Kreise, für welchen $r$ um eine nach Belieben gewählte Differenz grösser als $R$ ist, will ich mit $K$ bezeichnen, und mit
$(1),\,(2),\,(3)\,.\,.\,.\,.\,(2n)$ diejenigen Punkte auf demselben, welchen die beziehungsweise zwischen $\omega$ und $3\omega$, zwischen $5\omega$ und $7\omega$, zwischen $9\omega$ und $11\omega$ u.\,s.\,f.
bis zwischen $(8n-3)\omega$ und $(8n-1)\omega$ liegenden Werthe von $\rho$ entsprechen,
für welche nach dem 4. Artikel $T=0$ wird. Man bemerke dabei, dass für die
Punkte $(1),\,(3),\,(5)$ u.\,s.\,w. $U$ positiv, für die Punkte $(2),\,(4),\,(6)$ u.\,s.\,w. hingegen
negativ sein wird.
\SourceLeaf{087}
\FifthArticle{7}
Die Gesammtheit derjenigen Punkte in unserer Ebene, für welche $T$ positiv ist, bildet zusammenhängende Flächentheile, wie schon von selbst erhellet,
wenn man erwägt, dass bei einem stetigen Uebergange von einem Punkte zu einem andern $T$ sich nach der Stetigkeit ändert. Eben so bilden sämmtliche
Punkte, für welche $T$ negativ wird, zusammenhängende Flächentheile. Zwischen den Flächentheilen der ersten Art und denen der zweiten liegen Punkte, in
welchen $T=0$ wird, und nach der Natur der Function $T$ können diese Punkte
nicht auch Flächenstücke, sondern nur Linien bilden, welche einerseits die einen, andererseits die andern Flächentheile begrenzen.

Der ausserhalb $K$ liegende Raum enthält $n$ Flächen der ersten Art, die mit
eben so vielen der zweiten Art abwechseln, und wovon jede, von einem Stück der
Kreislinie $K$ an, zusammenhängend sich ins Unendliche erstreckt. Zugleich aber
ist klar, dass jedes dieser Flächenstücke sich über die Kreislinie hinaus in den
innern Raum fortsetzt, und dass in Beziehung auf die weitere Gestaltung folgende
Fälle Statt finden können.

1) Das betreffende von einem Theile von $K$ anfangende Flächenstück endigt sich isolirt innerhalb der Kreisfläche; seine peripherische Begrenzung besteht
dann nur aus zwei zusammenhängenden Stücken, wovon eines ein Bestandtheil
von $K$ ist, das andere innerhalb des Kreisraumes liegt. In der beigefügten Figur, welche sich auf eine Gleichung fünften Grades bezieht und wo die Zeichen
von $T$ in den verschiedenen Flächentheilen eingeschrieben sind, finden sich drei
der Flächen mit positivem $T$ in diesem Falle; die eine hat die Grenzlinien $10.1$
und $1.11.10$; die zweite diese $4.5$ und $5.12.4$; die dritte $6.7$ und $7.13.6$.
Flächentheile ähnlicher Art mit negativem $T$ finden sich zwei vor.

2) Das Flächenstück durchsetzt einfach die Kreisfläche dergestalt, dass es
mit einem an einer andern Stelle eintretenden Eine zusammenhängende Fläche
bildet. Die ganze peripherische Begrenzungslinie wird dann aus vier Stücken bestehen, von denen zwei der Kreislinie $K$ angehören, und die beiden andern dem
innern Raume. In unserer Figur findet sich dieser Fall bei dem durch $2.3;$
$3.0.8;\ 8.9;\ 9.11.2$ begrenzten Flächenstück.

3) Das Flächenstück spaltet sich im innern Kreisraume einmal oder mehreremale dergestalt, dass es mit noch zweien oder mehrern an andern Stellen eintretenden eine zusammenhängende Fläche bildet, deren ganze peripherische \SourceLeaf{088}Begrenzung dann aus sechs, acht oder mehrern Stücken in gerader Zahl bestehen
wird, die abwechselnd der Kreislinie und dem innern Raume angehören. In
unserer Figur tritt dies ein bei einem Flächentheile, dessen Begrenzung durch
die sechs Stücke $3.4;\ 4.12.5;\ 5.6;\ 6.13.7;\ 7.8;\ 8.0.3$ gebildet wird, in
welchem aber $T$ negativ ist.

\FifthArticle{8}

Bei einer vollständigen Aufzählung aller denkbaren Gestaltungen der in den
innern Kreisraum eintretenden Flächentheile würden den angegebenen Fällen
noch anderweitige Modificationen beigefügt werden müssen. Wenn z. B. ein solcher Flächentheil sich zwar in zwei Aeste spaltet, diese aber im innern Raume
sich wieder vereinigen, so würde dieser Fall, jenachdem nach der Vereinigung
die Fläche im Innern ihren Abschluss findet, oder (ohne neue Theilung) sich bis
zu einer andern Stelle der Kreislinie fortsetzt, dem ersten oder zweiten Falle des
vorhergehenden Artikels zugerechnet werden können, indem die Gestaltung der
Fläche nur durch das Einschliessen einer nicht zu ihr gehörenden Insel modificirt
sein würde. Uebrigens würde es nicht schwer sein, strenge zu beweisen, dass
bei der besondern Beschaffenheit der Function $T$ Modificationen dieser Art \emph{gar
nicht möglich} sind: für unsern Zweck ist dies jedoch unnöthig, indem es nur auf
die Folge der Stücke der \emph{äussern} Begrenzung jedes der in Rede stehenden Flächentheile (d. i. derjenigen, in welchen $T$ positiv ist) ankommt.

Wir haben nemlich schon bemerklich gemacht, dass die Anzahl dieser Stücke
allemal gerade ist (zwei im ersten Falle des vorhergehenden Artikels, vier im
zweiten, sechs oder mehrere im dritten), wovon wechselsweise eines der Kreislinie
$K$, eines dem innern Raume angehört. Ferner ist klar, dass wenn jene äussere
Begrenzungslinie immer in einerlei Sinn durchlaufen wird, wozu hier derjenige
gewählt werden soll, in welchem die Bezifferungen der Punkte von $K$ wachsen
(also, Beispiels halber in unserer Figur so, dass die Fläche immer rechts von der
Begrenzungslinie liegt), der Anfangspunkt und der Endpunkt eines der Kreislinie
angehörenden Stücks beziehungsweise durch eine gerade und die um eine Einheit
grössere ungerade Zahl bezeichnet sein wird, mithin der Anfangspunkt und der
Endpunkt jedes den innern Raum durchlaufenden Stücks allemal beziehungsweise
durch eine ungerade und eine gerade Zahl.

Es steht also fest, dass von den $n$ an einem mit einer ungeraden Zahl \SourceLeaf{089}bezeichneten Punkte von $K$ in den innern Raum eintretenden Linien, in denen
überall $T=0$ ist, eine jede auf eine ganz bestimmte Art\HistoricalNote{15} diesen Raum zusammenhängend durchläuft, bis sie an einer andern mit einer geraden Zahl bezeichneten Stelle wieder austritt. Da nun, wie schon oben (Schluss des 6. Art.) bemerkt
ist, in ihrem Anfangspunkte den Werth von $U$ positiv, am Endpunkte negativ
ist, so muss wegen der Stetigkeit der Werthänderung nothwendig in einem Zwischenpunkte $U=0$ werden. Dieser Punkt repräsentirt dann eine Wurzel der
Gleichung $X=0$; und da die Anzahl solcher Linien $=n$ ist, so ergeben sich
auf diese Weise allemal $n$ Wurzeln jener Gleichung.

\FifthArticle{9}

Wenn die gedachten Linien durch den Kreisraum gehen ohne ein Zusammentreffen mit einander, so ist klar, dass die so erhaltenen $n$ Wurzeln nothwendig ungleich sind. Ein solches freies Durchgehen findet sich in unsrer Figur bei
den Linien von $3$ nach $8$, von $5$ nach $4$ und von $7$ nach $6$, und es gehören
dazu die durch die Punkte $0,\ 12,\ 13$ repräsentirten Wurzeln. Wenn hingegen
zwei solcher Linien, oder mehrere, einen Punkt gemeinschaftlich haben, so ist
zwar darum noch nicht nothwendig, aber doch möglich, dass dieser Punkt zugleich derjenige ist, in welchem $U=0$ wird, in welchem Falle dann zwei oder
mehrere Wurzeln in Eine zusammenfallen, oder, wie es gewöhnlich ausgedrückt
wird, unter sich gleich sein werden. In unsrer Figur treffen die Linien $1.10$
und $9.2$ in dem Punkte $11$ zusammen, und in demselben wird zugleich $U=0$;
die Gleichung hat also ausser den schon aufgeführten drei ungleichen noch zwei
gleiche Wurzeln.

\FifthArticle{10}

Es bleibt nur noch übrig, nachzuweisen, dass wenn der eine Wurzel $=p$
\SourceLeaf{090}
repräsentirende Punkt $P$ in zweien oder mehrern Linien $T=0$ zugleich liegt,
das Quadrat von $x-p$ oder die der Anzahl jener concurrirenden Linien entsprechende höhere Potenz in $X$ als Factor enthalten sein wird. Der Beweis davon
beruhet auf folgenden Sätzen.

Man führe anstatt der unbestimmten Grösse $x$ eine andere $z$ ein, indem
man $x=z+p$ setzt. Es gehe durch diese Substitution $X$ in $Z$ über, wo also
$Z$ eine Function von $z$ von gleicher Ordnung wie $X$ von $x$ sein wird, deren constantes Glied aber fehlt. Indem man dieselbe nach aufsteigenden Potenzen von
$z$ ordnet, sei das niedrigste nicht verschwindende Glied
\[
=Kz^m\quad\mbox{und}\quad Z=Kz^m(1+\zeta)
\]
wo $\zeta$ die Form $Lz+L^{\prime}zz+L^{\prime\prime}z^3+\mbox{u.\,s.\,w.}+\frac{1}{K}z^{n-m}$ haben wird; endlich setze
man
\[
z=s(\cos\psi+i\sin\psi)
\]

Der reelle und der imaginäre Bestandtheil von $z$ drücken die Lage jedes
unbestimmten Punkts der Ebene als rechtwinklige Coordinaten, und die Grössen
$s$, $\psi$ die Polarcoordinaten ganz eben so relativ gegen den Punkt $P$ aus, wie die
Bestandtheile von $x$, und die Grössen $r$, $\varphi$ die relative Lage gegen den ursprünglichen Anfangspunkt bezeichnen. Die Verbindung eines bestimmten Werthes
von $s$ mit allen Werthen von $\psi$ in einer Ausdehnung von $360^{0}$ stellt also die
Punkte einer Kreislinie dar, die ihren Mittelpunkt in $P$ hat und deren Halbmesser $=s$ ist.

Setzt man nun $K=k(\cos\kappa+i\sin\kappa)$, und folglich
\[
Kz^m=ks^m(\cos(m\psi+\kappa)+i\sin(m\psi+\kappa))
\]
so wird für ein unendlich kleines $s$ die Grösse $\zeta$, die wenigstens von derselben
Ordnung ist wie $s$, neben der $1$ vernachlässigt, und mithin gesetzt werden dürfen
\[
T=ks^m\cos(m\psi+\kappa)
\]
woraus erhellet, dass während $\psi$ um $360^{0}$ wächst, das Zeichen von $T$ in $m$
Stücken der Kreisperipherie positiv, und in eben so vielen mit jenen abwechselnden negativ ist, oder dass $T$ in $2m$ Punkten $=0$ wird, nemlich für
$\psi=\frac{1}{m}(\kappa-90^{0})$, $\frac{1}{m}(\kappa+90^{0})$, $\frac{1}{m}(\kappa+270^{0})$ u.\,s.\,w. Es gehen demnach von $P$ \SourceLeaf{091}zusammen $2m$ Linien aus, in denen $T=0$ ist, oder wenn man sie paarweise so
verbindet, dass jede, wo, bei wachsendem $\psi$, das Zeichen aus $-$ in $+$ übergeht, zusammen mit der nächstfolgenden, wo der entgegengesetzte Uebergang
Statt findet, wie die Begrenzungslinie eines Flächentheils mit positivem $T$ betrachtet wird, so treffen in $P$ überhaupt $m$ dergleichen Begrenzungslinien zusammen.

Von der andern Seite ist klar, dass so wie $Z$ unbestimmt durch $z^m$ und
durch keine höhere Potenz von $z$ theilbar ist, $X$ den Factor $(x-p)^m$, aber keine
höhere Potenz von $x-p$ enthalten wird. Es ist also allemal, wenn $p$ irgend
eine Wurzel der Gleichung $X=0$ bedeutet, der Exponent der höchsten Potenz von $x-p$, durch welche $X$ theilbar ist, der Anzahl der \emph{in} $P$ zusammentreffenden Begrenzungslinien für Flächen mit positivem $T$ gleich, oder was dasselbe ist, der Anzahl solcher \emph{an} $P$ zusammentreffender Flächen.

Uebrigens ist es leicht, der Beweisführung eine von Einmischung unendlich
kleiner Grössen ganz unabhängige Einkleidung zu geben, und zwar ganz analog
der Schlussreihe in den Art.\,3 und 4. Es lässt sich nemlich ein Werth von $s$ nachweisen, für welchen, so wie für jeden kleinern, der ganze Cyklus aller Werthe
von $\psi$ dieselbe abwechselnde Folge von $m$ Stücken mit positivem $T$ und ebensovielen mit negativem darbietet. Diese Eigenschaft hat die positive Wurzel der
Gleichung
\[
0=m\surd\frac{1}{2}-(m+1)ls-(m+2)l^{\prime}ss-(m+3)l^{\prime\prime}s^3-\mbox{u.\,s.\,w.}
\]
wo $l$, $l^{\prime}$, $l^{\prime\prime}$ u.\,s.\,w. die positiven Quadratwurzeln aus den Normen der complexen
Grössen $L$, $L^{\prime}$, $L^{\prime\prime}$ u.\,s.\,w. bedeuten, oder wo
\[
\begin{array}{rl}
L&=l\,(\cos\lambda+i\sin\lambda)\\
L^{\prime}&=l^{\prime}(\cos\lambda^{\prime}+i\sin\lambda^{\prime})\\
L^{\prime\prime}&=l^{\prime\prime}(\cos\lambda^{\prime\prime}+i\sin\lambda^{\prime\prime})\ \mbox{u.\,s.\,w.}
\end{array}
\]
gesetzt ist. Ich glaube jedoch, die sehr leichte Entwicklung dieses Satzes hier
übergehen zu können.

Schliesslich mag noch bemerkt werden, dass bei der Beweisführung in der
Abhandlung von 1799 die Betrachtung \emph{zweier} Systeme von Linien erforderlich
war, das eine die Linien wo $T=0$, das andere diejenigen wo $U=0$ enthaltend, während in unserm jetzigen Verfahren die Betrachtung Eines Systems

\SourceLeaf{092}
ausgereicht hat; ich habe dazu das System der Begrenzungslinien der Flächentheile
mit positivem $T$ gewählt, es hätte aber eben so gut zu demselben Zweck die Betrachtung der Begrenzungslinien der Flächen mit positivem (oder negativem) $U$
dienen können.

\begin{center}\rule{0.16\linewidth}{0.4pt}\end{center}
\Needspace{8\baselineskip}
\begin{center}ZWEITE ABTHEILUNG.\end{center}

\FifthArticle{11}
Zur numerischen Bestimmung der Wurzeln solcher algebraischen Gleichungen, die nur aus drei Gliedern bestehen, lassen sich verschiedene Methoden anwenden, die hier einer Eleganz und Bequemlichkeit fähig werden, gegen welche
die mühsamen bei Gleichungen von weniger einfacher Gestalt unvermeidlichen
Operationen weit zurückstehen. Solche Methoden verdienen also wohl eine besondere Darstellung, zumal da Gleichungen von jener Form häufig genug vorkommen.

Es gilt dies zunächst von der Entwicklung der Wurzeln in unendliche Reihen. In der That lässt sich \textit{jede}, gleichviel ob reelle oder imaginäre, Wurzel einer Gleichung mit drei Gliedern durch eine convergente Reihe von einfachem
Fortschreitungsgesetz ausdrücken. Ich werde jedoch \textit{diese} Auflösungsart aus mehrern Gründen von meiner gegenwärtigen Betrachtung ganz ausschliessen, und bemerke hier nur, dass der Grad der Convergenz von dem gegenseitigen Verhalten
der Coëfficienten abhängig, dass sie desto langsamer ist, je näher dies Verhalten
demjenigen kommt, bei welchem die Gleichung zwei gleiche Wurzeln hat, und
dass in diesem Grenzfalle selbst sie schwächer ist, als bei irgendwelcher fallenden
geometrischen Progression. So bemerkenswerth auch diese Reihen in allgemeiner
theoretischer Rücksicht sind, so wird man doch, abgesehen von dem Falle, wo
ihre Convergenz eine sehr schnelle wird, in praktischer Beziehung immer den \textit{indirecten} Methoden den Vorzug geben, welche in den nachfolgenden Artikeln entwickelt werden sollen.

\FifthArticle{12}
Zur Auffindung der \textit{reellen} Wurzeln benutze ich meine im Jahre 1810 zuerst
gedruckte Hülfstafel für Logarithmen von Summen und Differenzen, oder, wo
eine grössere Genauigkeit verlangt wird, als Logarithmen mit fünf Zifern geben
\SourceLeaf{093}
können, die ähnliche aber erweiterte Tafel von \textsc{Matthiessen}. Ich habe ein paar
specielle Anwendungen dieses Verfahrens schon früher bekannt gemacht, nemlich
zur Auflösung der quadratischen Gleichungen bei der 1840 erschienenen zwanzigsten Ausgabe von \textsc{Vega}'s logarithmischem Handbuch, und zur Auflösung der
cubischen Gleichung; welche bei der parabolischen Bewegung zur Bestimmung
der wahren Anomalie dient, in Nro. 474 der Astronomischen Nachrichten. An
letzterm Orte ist auch bereits die allgemeine Anwendbarkeit des Verfahrens auf
alle algebraischen Gleichungen mit drei Gliedern bemerklich gemacht. Obgleich
nun die Ausführung dieses ganz elementarischen Gegenstandes gar keine Schwierigkeiten hat, so wird man doch, bei der ziemlich grossen Mannigfaltigkeit der
Fälle, einer übersichtlichen Sonderung derselben, und der Zusammenstellung der
gebrauchfertigen Vorschriften ein paar Seiten gern eingeräumt sehen.

Anstatt jener logarithmischen Hülfstafeln kann man sich auch der gewöhnlichen logarithmisch-trigonometrischen Tafeln bedienen: allein theils sind jene
im Allgemeinen für den gegenwärtigen Zweck von bequemerm Gebrauch, theils
gewähren sie doppelt so grosse Genauigkeit als die letztern. Ich würde daher die
Benutzung der trigonometrischen Tafeln für das in Rede stehende Geschäft auf
den seltenen Fall beschränken, wo man die durch siebenzifrige Logarithmen erreichbare Genauigkeit noch zu überschreiten wünscht und dazu die bekannten
zehnzifrigen Logarithmen in \textsc{Vlacq}'s oder \textsc{Vega}'s Thesaurus verwenden kann.
Uebrigens sind, wenn man sich der Hülfslogarithmen bedient, doppelt so viele
Fälle zu unterscheiden, als wenn die trigonometrischen Logarithmen gebraucht
werden. Als ein Nachtheil darf dies jedoch nicht angesehen werden: denn wenn
einmal die vollständige allgemeine Classification vorliegt, ist es leicht, jedem concreten Falle sein Fach anzuweisen, und das eigentliche indirecte Geschäft ist so
viel leichter auszuführen, wenn das ganze Fach nur den halben Umfang hat. Aber
gerade aus jenem Grunde ist für die Auflösung durch trigonometrische Logarithmen die allgemeine Classification kürzer und bequemer darzustellen, und ich werde
sie daher vorausschicken, da sodann die Classification für die andere Auflösungsform sich daraus von selbst ergibt.

\FifthArticle{13}
Die Ausführung der Methode wird, unmittelbar, nur auf Bestimmung der
\textit{positiven} Wurzeln einer vorgegebenen Gleichung gerichtet; die negativen ergeben
\SourceLeaf{094}
sich, indem man dasselbe Verfahren auf diejenige Gleichung anwendet, welche
aus jener durch Einführung der der ursprünglichen Unbekannten entgegengesetzten Grösse entsteht.

Die Gleichung setze ich in die Form
\[
x^{m+n}\pm e x^m\pm f=0
\]
wo $m$, $n$, $e$, $f$ gegebene \textit{positive} Grössen bedeuten. Diese Form umfasst eigentlich, nach Verschiedenheit der Combination der Zeichen, vier verschiedene Fälle,
wovon aber der erste, wo beidemal die oberen Zeichen gewählt werden, ausfällt,
da offenbar die Gleichung
\[
x^{m+n}+e x^m+f=0
\]
keine positive Wurzel haben kann. Uebrigens ist verstattet, vorauszusetzen, dass
$m$ und $n$ (worunter ganze Zahlen verstanden werden, obwohl die Anwendbarkeit
der Methode an sich davon unabhängig ist) keinen gemeinschaftlichen Divisor haben, indem auf diesen Fall jeder andere leicht zurückzuführen ist. Endlich werde
ich zur Abkürzung schreiben
\[
\frac{f^n}{e^{m+n}}=\lambda
\]

\Needspace{6\baselineskip}\begin{center}\textit{Erste Form.}\end{center}
\[
x^{m+n}+e x^m-f=0
\]
Indem man einen immer im ersten Quadranten zu nehmenden Winkel $\theta$
einführt, so dass
\[
\frac{x^{m+n}}{f}=\sin\theta^2,\quad
\frac{e x^m}{f}=\cos\theta^2
\]
wird, also (I)
\[
x^{m+n}=f\sin\theta^2,\quad
x^m=\frac{f\cos\theta^2}{e},\quad
x^n=e\mathrm{tang}\theta^2
\]
findet sich durch Elimination von $x$ die Gleichung
\[
\lambda=\frac{\sin\theta^{2m}}{\cos\theta^{2m+2n}}
\]
aus welcher $\theta$ bestimmt werden muss. Man erkennt leicht, dass der zweite Theil
dieser Gleichung als Function einer unbestimmten Grösse $\theta$ betrachtet, von $0$
\SourceLeaf{095}
bis $\infty$ wächst, während $\theta$ alle Werthe von $0$ bis $90^{0}$ durchläuft, und dass es
also einen, und nur einen Werth von $\theta$ gibt, der jener Gleichung Genüge leistet.
Nachdem derselbe gefunden ist, erhält man $x$ aus einer der Formeln I. Man bemerke, dass $\theta=45^{0}$ wird für $\lambda=2^n$, und dass folglich $\theta$ im ersten Octanten
zu suchen ist wenn $\lambda$ kleiner, im zweiten wenn $\lambda$ grösser ist als $2^n$.

\Needspace{6\baselineskip}\begin{center}\textit{Zweite Form.}\end{center}
\[
x^{m+n}-ex^m-f=0
\]
Man wird hier setzen
\[
fx^{-m-n}=\sin\theta^2,\quad ex^{-n}=\cos\theta^2
\]
oder (I)
\[
x^{m+n}=\frac{f}{\sin\theta^2},\quad
x^n=\frac{e}{\cos\theta^2},\quad
x^m=\frac{f\mathrm{cotang}\theta^2}{e}
\]
wonach also $\theta$ aus der Gleichung
\[
\lambda=\frac{\sin\theta^{2n}}{\cos\theta^{2m+2n}}
\]
zu bestimmen sein wird, was auf eine und nur auf eine Art geschehen kann: der
Werth von $x$ findet sich sodann durch eine der Gleichungen I. Im ersten oder
zweiten Octanten liegt $\theta$, jenachdem $\lambda$ kleiner oder grösser ist als $2^m$.

\Needspace{6\baselineskip}\begin{center}\textit{Dritte Form.}\end{center}
\[
x^{m+n}-ex^m+f=0
\]
Hier wird man setzen
\[
\frac{x^n}{e}=\sin\theta^2,\quad
\frac{fx^{-m}}{e}=\cos\theta^2
\]
oder (I)
\[
x^{m+n}=f\mathrm{tang}\theta^2,\quad
x^m=\frac{f}{e\cos\theta^2},\quad
x^n=e\sin\theta^2
\]
von welchen Formeln eine zur Bestimmung von $x$ dienen wird, sobald der Werth
von $\theta$ gefunden ist. Dieser ergibt sich durch Auflösung der Gleichung
\[
\lambda=\cos\theta^{2n}\sin\theta^{2m}
\]
Da das auf der rechten Seite stehende Glied dieser Gleichung, als Function einer
unbestimmten Grösse $\theta$ betrachtet, sowohl für $\theta=0$ als für $\theta=90^{0}$ verschwindet, so muss dazwischen ein grösster Werth liegen, und da das Differential des
\SourceLeaf{096}
Logarithmen dieser Function $=(2m\mathrm{cotg}\theta-2n\mathrm{tang}\theta)\,\mathrm{d}\theta$ ist, so findet der grösste
Werth Statt für $\theta=\theta^*$, wenn man $\surd\frac{m}{n}=\mathrm{tang}\theta^*$ setzt. Es wird demnach jene
Function von $0$ bis zu ihrem grössten Werthe, welcher offenbar
\[
=\frac{m^m n^n}{(m+n)^{m+n}}
\]
ist, zunehmen, und von da bis $0$ abnehmen, während $\theta$ von $0$ zu $\theta^*$ und von
da bis $90^{0}$ zunimmt. Der Maximumwerth ist daher jedenfalls grösser als der
Werth für $\theta=45^{0}$, d. i. grösser als $\frac{1}{2^{m+n}}$, den Fall ausgenommen, wo $m=n$,
und also $\frac{1}{2^{m+n}}$ selbst der Maximumwerth ist.

Man schliesst hieraus, dass jenachdem $\lambda$ grösser ist als
\[
\frac{m^m n^n}{(m+n)^{m+n}}
\]
oder kleiner, der Gleichung $\lambda=\cos\theta^{2n}\sin\theta^{2m}$ gar nicht oder durch zwei verschiedene Werthe von $\theta$ wird Genüge geleistet werden können. Im erstern Falle
hat die Gleichung $x^{m+n}-ex^m+f=0$ gar keine (positive) Wurzel, im andern
zwei. In dem speciellen Falle, wo
\[
\lambda=\frac{m^m n^n}{(m+n)^{m+n}}
\]
ist, fallen beide Auflösungen zusammen, und die Gleichung hat zwei gleiche Wurzeln, wofür man nach Gefallen eine der drei Formeln benutzen kann
\[
x^{m+n}=\frac{fm}{n},\quad
x^m=\frac{f(m+n)}{en},\quad
x^n=\frac{em}{m+n}
\]

Was übrigens in dem Falle, wo zwei Auflösungen wirklich vorhanden sind,
die Octanten betrifft, in welche die Werthe von $\theta$ fallen, so sieht man leicht,
dass wenn $\lambda$ grösser ist als $\frac{1}{2^{m+n}}$, beide Werthe von $\theta$ mit $\theta^*$ in demselben Octanten liegen, nemlich im ersten oder zweiten, jenachdem $m$ kleiner oder grösser
ist als $n$: ist hingegen $\lambda$ kleiner als $\frac{1}{2^{m+n}}$, so wird der eine Werth von $\theta$ im ersten, der andere im zweiten Octanten zu suchen sein. In dem speciellen Falle,
wo $\lambda=\frac{1}{2^{m+n}}$, ist $45^{0}$ selbst der eine Werth von $\theta$, und der andere liegt in demselben Octanten wie $\theta^*$.

Es mag noch die aus dieser Zergliederung aller drei Formen sich leicht ergebende Folge bemerkt werden, dass unsere Gleichung (insofern wir annehmen, dass
$m$ und $n$ keinen gemeinschaftlichen Divisor haben) nicht mehr als drei reelle
Wurzeln haben kann, was auch aus andern Gründen bekannt ist.
\SourceLeaf{097}
\FifthArticle{14}
Die vorstehenden Vorschriften werden nun leicht in diejenigen umgeschmolzen, die der Anwendung der Hülfslogarithmen entsprechen, da diese $A=\log a$.
$B=\log b$, $C=\log c$, betrachtet werden können wie die Logarithmen der Quadrate der Tangenten, Cosecanten und Secanten der von $45^{0}$ bis $90^{0}$ zunehmenden, oder, was dasselbe ist, wie die Logarithmen der Quadrate der Cotangenten,
Secanten und Cosecanten der von $45^{0}$ bis $0$ abnehmenden Winkel, also
\[
a=\mathrm{tang}\theta^2,\quad \frac{1}{b}=\sin\theta^2,\quad
\frac{1}{c}=\cos\theta^2
\]
für die Werthe von $\theta$ im zweiten Octanten, oder
\[
\frac{1}{a}=\mathrm{tang}\theta^2,\quad
\frac{1}{c}=\sin\theta^2,\quad
\frac{1}{b}=\cos\theta^2
\]
für die Werthe von $\theta$ im ersten Octanten.

Die vollständigen Vorschriften vereinige ich in folgendem Schema, wo eben
so wie oben
\[
\lambda=\frac{f^n}{e^{m+n}}
\]
gesetzt ist.

\Needspace{6\baselineskip}\begin{center}\textit{Erste Form.}\end{center}
\[
x^{m+n}+ex^m-f=0
\]
\textit{Erster Fall.} $\lambda>2^n$
\[
\lambda=a^{m+n}b^n=a^m c^n=\frac{c^{m+n}}{b^m}
\]
\[
x^{m+n}=\frac{f}{b},\quad x^m=\frac{f}{ec},\quad x^n=ea
\]
\textit{Zweiter Fall.} $\lambda<2^n$
\[
\lambda=\frac{b^n}{a^m}=\frac{c^n}{a^{m+n}}=\frac{b^{m+n}}{c^m}
\]
\[
x^{m+n}=\frac{f}{c},\quad x^m=\frac{f}{eb},\quad x^n=\frac{e}{a}
\]

\Needspace{6\baselineskip}\begin{center}\textit{Zweite Form.}\end{center}
\[
x^{m+n}-ex^m-f=0
\]
\textit{Erster Fall.} $\lambda>2^m$
\SourceLeaf{098}
\[
\lambda=a^{m+n}b^m=a^nc^m=\frac{c^{m+n}}{b^n}
\]
\[
x^{m+n}=fb,\quad x^m=\frac{f}{ea},\quad x^n=ec
\]
\textit{Zweiter Fall.}\quad $\lambda<2^m$
\[
\lambda=\frac{b^m}{a^n}=\frac{c^m}{a^{m+n}}=\frac{b^{m+n}}{c^n}
\]
\[
x^{m+n}=fc,\quad x^m=\frac{fa}{e},\quad x^n=eb
\]
\Needspace{6\baselineskip}\begin{center}\textit{Dritte Form.}\end{center}
\[
x^{m+n}-ex^m+f=0
\]
\textit{Erster Fall.}\quad $\frac{1}{\lambda}<\frac{(m+n)^{m+n}}{m^mn^n}$

Gar keine Auflösung.

\textit{Zweiter Fall.}\quad $\frac{1}{\lambda}=\frac{(m+n)^{m+n}}{m^mn^n}$

Zwei gleiche Wurzeln, zu deren Bestimmung eine der Gleichungen
\[
x^{m+n}=\frac{fm}{n},\quad x^m=\frac{f(m+n)}{en},\quad x^n=\frac{em}{m+n}
\]
dient.

\textit{Dritter Fall.}\quad $\frac{1}{\lambda}$ grösser als $\frac{(m+n)^{m+n}}{m^mn^n}$ aber nicht grösser als $2^{m+n}$, und zugleich
$m$ grösser als $n$.

Zwei Wurzeln, für welche
\[
\frac{1}{\lambda}=a^nb^{m+n}=\frac{c^{m+n}}{a^m}=b^mc^n
\]
\[
x^{m+n}=fa,\quad x^m=\frac{fc}{e},\quad x^n=\frac{e}{b}
\]
\textit{Vierter Fall.}\quad Für $\frac{1}{\lambda}$ dieselben Grenzen, wie im dritten Fall, aber $m$ kleiner
als $n$.

Zwei Wurzeln, für welche
\[
\frac{1}{\lambda}=a^mb^{m+n}=\frac{c^{m+n}}{a^n}=b^nc^m
\]
\[
x^{m+n}=\frac{f}{a},\quad x^m=\frac{fb}{e},\quad x^n=\frac{e}{c}
\]
\textit{Fünfter Fall.}\quad $\frac{1}{\lambda}$ grösser als $2^{m+n}$.

Zwei Wurzeln, wovon die eine durch die Formeln des dritten Falles, die
andere durch die des vierten bestimmt wird.
\SourceLeaf{099}
Es mag noch bemerkt werden, dass im dritten Falle der Werth von $a$, welcher der einen Wurzel entspricht, kleiner als $\frac{m}{n}$, der zur andern Wurzel gehörende grösser als $\frac{m}{n}$ ist; im vierten Falle verhalten sich die beiden Werthe von
$a$ auf ähnliche Weise gegen $\frac{n}{m}$.

\FifthArticle{15}
Ueber die Anwendung dieser Vorschriften ist noch folgendes beizufügen.

Zur Bestimmung jeder Wurzel sind zwei Operationen auszuführen: zuerst
aus $\lambda$ den dazu gehörenden Werth von $a$ (und damit zugleich den von $b$ oder $c$)
abzuleiten; sodann, aus diesem,den Werth von $x$ zu berechnen. Für jede dieser beiden Operationen kann man unter drei Formeln wählen; ich ziehe in den
meisten Fällen die zuerst angesetzten vor. Bei allen diesen Rechnungen hat man
es gar nicht mit den Grössen $\lambda$, $a$, $b$, $c$ selbst, sondern nur mit ihren Logarithmen zu thun. Die erste Operation ist eine indirecte, und beruhet demnach in der
Regel auf mehrern stufenweise fortschreitenden Annäherungen, wobei es bequem
gefunden werden wird, zu Anfang Tafeln mit einer geringern Anzahl von Zifern
zu gebrauchen. \textsc{Matthiessens} Tafel hat bekanntlich sieben Decimalen: die meinige fünf; \textsc{Encke} und \textsc{Ursin} haben sie mit vier Zifern abdrucken lassen, und wenn
man beim Anfange der Arbeit noch gar keine Kenntniss einer ersten groben Annäherung mitbringt, wird man es vielleicht vortheilhaft finden, einen noch kürzern Extract der Tafeln mit nur drei Zifern auf einem besondern Blättchen vor
sich zu haben, etwa so:
\[
\begin{array}[t]{c|c|}
A&B\\\hline
0&0{,}301\\
0{,}1&0{,}254\\
0{,}2&0{,}212\\
0{,}3&0{,}176\\
0{,}4&0{,}146\\
0{,}5&0{,}119\\
0{,}6&0{,}097\\
0{,}7&0{,}079\\
0{,}8&0{,}064\\
0{,}9&0{,}051\\
1{,}0&0{,}041
\end{array}
\begin{array}[t]{c|c|}
A&B\\\hline
1{,}0&0{,}041\\
1{,}1&0{,}033\\
1{,}2&0{,}027\\
1{,}3&0{,}021\\
1{,}4&0{,}017\\
1{,}5&0{,}014\\
1{,}6&0{,}011\\
1{,}7&0{,}009\\
1{,}8&0{,}007\\
1{,}9&0{,}005\\
2{,}0&0{,}004
\end{array}
\begin{array}[t]{c|c}
A&B\\\hline
2{,}0&0{,}004\\
2{,}1&0{,}003\\
2{,}2&0{,}003\\
2{,}3&0{,}002\\
2{,}4&0{,}002\\
2{,}5&0{,}001\\
2{,}9&0{,}001\\
3{,}0&0{,}000
\end{array}
\]
\SourceLeaf{100}
\FifthArticle{16}
Als Beispiel mag die Gleichung
\[
x^7+28x^4-480=0
\]
dienen, wo
\[
\lambda=\frac{6750}{823543},\quad \log\frac{1}{\lambda}=2{,}0863825
\]
wird. Die Gleichung hat die erste Form, mithin \textit{eine} positive Wurzel, und gehört, da $\lambda$ kleiner ist als $8$, zum zweiten Fall. Die erste Operation besteht darin,
dass der Gleichung $\log\frac{1}{\lambda}=4A-3B$ Genüge geschehe, also, wenn man die
Rechnung mit drei Decimalen anfängt, dieser
\[
2{,}086=4A-3B
\]
Ein flüchtiger Blick auf obige Tafel zeigt schon, dass $A$ zwischen $0{,}5$ und $0{,}6$
zu suchen sei. Es wird nämlich
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Fehler}\\\hline
0{,}5&1{,}643&-0{,}443\\
0{,}6&2{,}109&+0{,}023
\end{array}
\]
woraus sich auf einen genauern Werth $0{,}595$ schliessen lässt. Eine neue Rechnung nach den Tafeln mit fünf Decimalen, wo also $\log\frac{1}{\lambda}=2{,}08638$ zu setzen
ist, gibt
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Fehler}\\\hline
0{,}595&2{,}08501&-0{,}00137\\
0{,}596&2{,}08961&+0{,}00323
\end{array}
\]
woraus der noch genauere Werth $0{,}5953$ erkannt wird. Endlich für sieben Decimalen hat man
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Fehler}\\\hline
0{,}5952&2{,}0859279&-0{,}0004546\\
0{,}5953&2{,}0863885&+0{,}0000060
\end{array}
\]
Zu dem Werthe $A=0{,}5953$ muss also noch die Correction $-\frac{60}{4606}$ Einheiten
der vierten Decimale hinzukommen, in welcher Form ich sie beibehalte, da es,
wenn zur Bestimmung von $x$ die erste Formel
\SourceLeaf{101}
\[
x^{7}=\frac{f}{c}
\]
gebraucht werden soll, nur darauf ankommt, den entsprechenden Werth von $C$
zu finden. Diesen erhält man, indem man zu dem neben $A=0{,}5953$ stehenden Werthe $C=0{,}6935705$ die Correction $-\frac{60}{4606}\times798$ hinzufügt, letztere
wie Einheiten der siebenten Decimale betrachtet, also
\[
\begin{array}{rcl}
C&=&0{,}6935695\\
\log f&=&2{,}6812412\\ \hline
7\log x&=&1{,}9876717\\
\log x&=&0{,}2839531\\
x&=&1{,}9228841
\end{array}
\]

Zur Auffindung der negativen Wurzeln wird man $x=-y$ schreiben und
die positiven Wurzeln der Gleichung
\[
y^{7}-28y^{4}+480=0
\]
aufsuchen. Diese gehört zur dritten Form, und da $\frac{1}{\lambda}=\frac{823543}{6750}$ grösser ist als
$\frac{7^{7}}{3^{3}4^{4}}=\frac{823543}{6912}$, aber kleiner als $2^{7}=128$, zugleich auch $m$ grösser ist als $n$, so
gilt der dritte Fall, oder es finden zwei Wurzeln Statt, zu deren Ausmittlung
der Gleichung
\[
2{,}0863825=3A+7B
\]
genügt werden muss. Aus der Schlussbemerkung des 14. Art. weiss man, dass
der eine Werth von $A$ kleiner, der andere grösser sein muss als $\log\frac{4}{3}=0{,}12494$.
Auch ergeben sich die Grenzen der Werthe von $A$ sofort aus der obigen Tafel
mit dreizifrigen Logarithmen, nach welchen man erhält:
\[
\begin{array}{c|c|r}
A&3A+7B&\mbox{Fehler}\\ \hline
0{,}0&2{,}107&+0{,}021\\
0{,}1&2{,}078&-0{,}008\\
0{,}2&2{,}084&-0{,}002\\
0{,}3&2{,}132&+0{,}046
\end{array}
\]
Will man zur nähern Bestimmung zuerst vierzifrige Logarithmen gebrauchen, so
hat man zunächst für die erste Auflösung

\SourceLeaf{102}
\[
\begin{array}{r|r|r}
A&3A+7B&\mathrm{Fehler}\\\hline
0{,}05&2{,}0869&+0{,}0005\\
0{,}06&2{,}0847&-0{,}0017
\end{array}
\]
Sodann ergeben die fünfzifrigen Tafeln
\[
\begin{array}{r|r|r}
0{,}052&2{,}08667&+0{,}00029\\
0{,}053&2{,}08638&0
\end{array}
\]
Endlich die siebenzifrigen
\[
\begin{array}{r|r|r}
0{,}0529&2{,}0863943&+0{,}0000118\\
0{,}0530&2{,}0863660&-0{,}0000165
\end{array}
\]
Hienach wird
\[
\begin{array}{rcl}
A&=&0{,}0529417\\
\log f&=&2{,}6812412\\
7\log y&=&2{,}7341829\\
\log y&=&0{,}3905976\\
-y&=x=&-2{,}4580892
\end{array}
\]
Für die zweite Auflösung steht die Rechnung, auf ähnliche Weise geführt, folgendermaassen:
\[
\begin{array}{r|r|r}
A&3A+7B&\mathrm{Fehler}\\\hline
0{,}19&2{,}0843&-0{,}0021\\
0{,}20&2{,}0868&+0{,}0004
\end{array}
\]
\[
\begin{array}{r|r|r}
0{,}197&2{,}08627&-0{,}00011\\
0{,}198&2{,}08654&+0{,}00016
\end{array}
\]
\[
\begin{array}{r|r|r}
0{,}1975&2{,}0863805&-0{,}0000020\\
0{,}1976&2{,}0864082&+0{,}0000257
\end{array}
\]
\[
\begin{array}{rcl}
A&=&0{,}1975072\\
\log f&=&2.6812412\\\hline
7\log y&=&2{,}8787484\\
\log y&=&0{,}4112498\\
x&=&-2{,}5778036
\end{array}
\]
\SourceLeaf{103}
Die Gleichung, welche uns hier als Beispiel gedient hat, ist absichtlich so
gewählt, dass zwei ihrer Wurzeln wenig verschieden sind. In einem solchen
Falle sind, wie schon oben im Art.\ 11 bemerkt ist, die Reihen wegen ihrer sehr
langsamen Convergenz wenig brauchbar: auch bei der indirecten Auflösung ist
davon wenigstens eine schwache Analogie erkennbar, indem das Fortschreiten der
successiven Annäherungen bei den beiden negativen Wurzeln (welche eben die
wenig ungleichen sind) etwas träger ist, als bei der positiven. Ein wesentlicher
Unterschied ist aber der, dass die sehr langsame Convergenz der Reihen für sämmtliche Wurzeln eintritt, während bei dem indirecten Verfahren die, auch nur in
geringem Grade fühlbare, langsamere Annäherung lediglich bei den zwei wenig
verschiedenen Wurzeln vorkommt.

\FifthArticle{17}
Ganz verschieden von dem in den vorhergehenden Artikeln gelehrten Verfahren ist dasjenige, welches zur Bestimmung der imaginären Wurzeln angewandt
werden muss. Im Allgemeinen ist die Bestimmung der imaginären Wurzeln auf
indirectem Wege deswegen weit schwieriger, als die der reellen, weil jene aus
einem unendlichen Gebiet von zwei Dimensionen herausgesucht werden müssen,
diese nur aus einem Unendlichen von Einer Dimension, und gerade darum verdient ein sehr umfassender besonderer Fall, wo man jene Schwierigkeit umgehen
und die Frage in dasselbe Gebiet versetzen kann, zu welchem die Aufsuchung
der reellen Wurzeln gehört, eine eigne Ausführung. Einen solchen Fall bieten
die Gleichungen mit drei Gliedern dar.

Da die Methode mit gleicher Leichtigkeit angewandt werden kann, die Coëfficienten der Gleichung mögen reell oder imaginär sein, so lege ich sofort die allgemeine Form der Gleichung zum Grunde
\[
\mathrm{X}=x^{m+n}+e(\cos\varepsilon+i\sin\varepsilon)x^m+f(\cos\varphi+i\sin\varphi)=0
\]
wo $e$ und $f$ positive Grössen bedeuten: für einen reellen, positiven oder negativen, Coëfficienten ist dann der betreffende Winkel ($\varepsilon$ oder $\varphi$) entweder $0$ oder
$180^{0}$. Die Voraussetzung, dass $m$ und $n$ keinen gemeinschaftlichen Divisor haben, wird ohne Beeinträchtigung der Allgemeinheit auch hier beibehalten bleiben können. Eine der Gleichung Genüge leistende imaginäre Wurzel $x=t+iu$
setzt man in die Form $r(\cos\rho+i\sin\rho)$, wobei es für unsern gegenwärtigen Zweck
\SourceLeaf{104}
vortheilhafter ist, die sonst gewöhnliche Bedingung, dass $r$ positiv sein soll, hier
nicht zu machen, sondern anstatt derselben die, dass $\rho$ immer zwischen den Grenzen $0$ und $180^{0}$ genommen werden soll. In dem Fall, wo die Coëfficienten der
Gleichung beide reell sind, kann man den Umfang der Werthe von $\rho$ noch weiter auf die Hälfte verengen: denn da bekanntlich von den imaginären Wurzeln
einer solchen Gleichung je zwei zusammengehören, wie $t+iu$ und $t-iu$, so
wird offenbar für die eine Wurzel jedes Paars der Werth von $\rho$ zwischen $0$ und
$90^{0}$ fallen, und man braucht durch das indirecte Verfahren nur diese zu bestimmen, indem daraus die andere von selbst folgt durch Vertauschung von $\rho$ mit
$180^{0}-\rho$ und von $r$ mit $-r$.

\FifthArticle{18}
Das Wesen der Methode besteht in der Aufstellung einer Gleichung, welche
bloss $\rho$ ohne $r$ enthält. Um dazu zu gelangen, setze man die Gleichung $\mathrm{X}=0$
durch Division mit ihrem ersten Gliede in die Form
\[
1+e(\cos\varepsilon+i\sin\varepsilon)x^{-n}+f(\cos\varphi+i\sin\varphi)x^{-m-n}=0
\]
oder
\[
\begin{aligned}&1+er^{-n}(\cos(n\rho-\varepsilon)-i\sin(n\rho-\varepsilon))\\
&\quad+fr^{-m-n}(\cos[(m+n)\rho-\varphi]-i\sin[(m+n)\rho-\varphi])=0\end{aligned}
\]
Da nun hier die imaginären Theile einander aufheben müssen, so hat man\nobreak\hspace{.5em}(I)
\[
r^m=-\frac{f\sin((m+n)\rho-\varphi)}{e\sin(n\rho-\varepsilon)}
\]
Auf ähnliche Art erhält man, wenn die Gleichung $\mathrm{X}=0$ mit ihrem zweiten
oder dritten Gliede dividirt, und erwägt, dass in beiden Fällen die imaginären
Theile der neuen Gleichungen einander aufheben müssen, die Gleichungen
\[
\left.
\begin{array}{rcl}
r^{m+n}&=&\displaystyle\frac{f\sin(m\rho+\varepsilon-\varphi)}{\sin(n\rho-\varepsilon)}\\[1.2ex]
r^n&=&\displaystyle-\frac{e\sin(m\rho+\varepsilon-\varphi)}{\sin((m+n)\rho-\varphi)}
\end{array}
\right\}\quad\mathrm{(I)}
\]
Man sieht, dass jede der drei Gleichungen (I) auch schon aus der Verbindung der
beiden andern abgeleitet werden kann. Eliminirt man aber $r$ aus Verbindung
zweier, so erhält man (II)
\SourceLeaf{105}
\[
\lambda=(-1)^{m+n}\frac{\sin(m\rho+\varepsilon-\varphi)^m\sin(n\rho-\varepsilon)^n}{\sin((m+n)\rho-\varphi)^{m+n}}
\]
wo zur Abkürzung (eben so wie oben)
\[
\frac{f^n}{e^{m+n}}=\lambda
\]
gesetzt ist. Aus dieser Gleichung hat man die verschiedenen Werthe von $\rho$ zu
bestimmen; den Werth von $r$, welcher jedem Werthe von $\rho$ entspricht, findet
man sodann aus einer der Gleichungen (I), am besten aus der zweiten, rücksichtlich der absoluten Grösse, wobei jedoch in dem Falle, wo $m+n$ gerade ist, noch
eine der beiden andern Gleichungen zur Entscheidung des Zeichens hinzugezogen
werden muss.

\FifthArticle{19}
Die Auflösung der Gleichung II auf indirectem Wege wird man immer mit
Leichtigkeit beschaffen können, wozu noch die Berücksichtigung der folgenden
Bemerkungen beitragen wird.

1) Die Werthe von $\rho$ liegen zwischen $0$ und $180^{0}$; in dem Falle, wo die
Coëfficienten der vorgegebenen Gleichung reell sind, braucht man nur die halbe
Anzahl, nemlich die zwischen $0$ und $90^{0}$ liegenden. einzeln aufzusuchen.

2) In dem einen wie in dem andern Falle wird man zuerst das betreffende
Intervall in die verschiedenen Unterabtheilungen scheiden, die sich durch die
Zeichenabwechslungen in den Werthen der auf der rechten Seite der Gleichung
II stehenden Function von $\rho$ bilden. Die Uebergangswerthe von $\rho$ können offenbar nur solche sein, wo einer der Winkel $m\rho+\varepsilon-\varphi,\ n\rho-\varepsilon,\ (m+n)\rho-\varphi$
durch $180^{0}$ theilbar, und also jene Function selbst entweder $0$ oder unendlich
wird. Von jenen Unterabtheilungen bleiben dann diejenigen, in welchen der
Werth der Function negativ wird, schon von selbst aus der weitern Untersuchung
ausgeschlossen.

3) Falls man nicht schon auf andern Wegen genäherte Werthe von $\rho$ erlangen kann, wird man sich das indirecte Durchsuchen der geeigneten Intervalle
dadurch sehr erleichtern, dass man auf ähnliche Weise, wie aus den Beispielen
des 16. Artikels zu ersehen ist, die ersten Versuche nach abgekürzten Tafeln mit
wenigen Zifern ausführt, und in manchen Fällen möchte man wohl bequem
\SourceLeaf{106}
finden, zuerst nur die Sinuslogarithmen mit drei Zifern auf einem Blättchen etwa
von Grad zu Grad verzeichnet zu diesem Zweck zu verwenden.

\FifthArticle{20}
Zu weiterer Erläuterung mag die Berechnung der imaginären Wurzeln der
oben behandelten Gleichung
\[
x^7+28x^4-480=0
\]
als Beispiel dienen. Nach der Bezeichnung des Art. 17 haben wir hier zuvörderst,
wie oben, $m=4,\ n=3,\ e=28,\ f=480$, und sodann weiter $\varepsilon=0,\ \varphi=180^{0}$.
Die Formeln I des Art. 18 werden demnach
\[
\begin{aligned}
r^4&=\frac{480\sin7\rho}{28\sin3\rho}\\
r^7&=-\frac{480\sin4\rho}{\sin3\rho}\\
r^3&=-\frac{28\sin4\rho}{\sin7\rho}
\end{aligned}
\]
und die Formel II
\[
\frac{1}{\lambda}=\frac{823543}{6750}=\frac{\sin7\rho^7}{\sin3\rho^3\sin4\rho^4}
\]
aus welcher Gleichung zwei zwischen $0$ und $90^{0}$ liegende Werthe von $\rho$ zu bestimmen sind, da die Gleichung $\mathrm{X}=0$ neben ihren drei bereits ermittelten reellen Wurzeln noch zwei Paare zusammengehöriger imaginärer hat. Innerhalb
dieser Grenzen wird $\sin7\rho$ dreimal $=0$, nemlich für $\rho=25\frac57$ Grad, $51\frac37$
Grad und $77\frac17$ Grad, wobei $\sin7\rho^7$ jedesmal sein Zeichen ändert; $\sin3\rho$ wird
einmal $=0$ für $\rho=60^{0}$ gleichfalls mit Zeichenwechsel von $\sin3\rho^3$; endlich
$\sin4\rho$ wird einmal $=0$ für $\rho=45^{0}$, aber ohne Zeichenwechsel für $\sin4\rho^4$.
Erwägt man nun noch, dass der Werth von $\frac{\sin7\rho^7}{\sin3\rho^3\sin4\rho^4}$ für $\rho=0$ dem Grenzwerthe $\frac{7^7}{3^3 4^4}$ gleich zu setzen ist, so wird das Verhalten der Werthe jener Function
in den sechs Unterabtheilungen des Zwischenraumes von $0$ bis $90^{0}$ in folgender
Uebersicht zusammengefasst:
\SourceLeaf{107}
\[
\begin{array}{c|c}
\rho=0\ \text{Grad}&\frac{823543}{6912}\\
&+\\
25\frac57&0\\
&-\\
45&\infty\\
&-\\
51\frac37&0\\
&+\\
60&\infty\,.\\
&-\\
77\frac17&0\\
&+\\
90^{0}&\infty
\end{array}
\]
Man erkennt hieraus, dass sowohl im vierten als im sechsten Zwischenraume nothwendig ein der Formel II Genüge leistender Werth von $\rho$ liegen muss,
und eines Mehrern bedarf es für unsern Zweck nicht, da schon von vorne her fest
steht, dass es nur zwei solche Werthe gibt. Die Gleichung II setze ich in die Form
\[
7\log\sin7\rho-3\log\sin3\rho-4\log\sin4\rho=S=2{,}0863825
\]
Die Auffindung des zwischen $51\frac37$ und $60$ Grad liegenden Werthes durch
allmählige Annäherung vermittelst der Tafeln mit $3,\ 4,\ 5,\ 7$ Zifern zeigt folgendes Schema:
\[
\begin{array}{c|c|c}
\rho&S&\text{Fehler}\\
57^{0}&1{,}527&-0{,}559\\
58&2{,}354&+0{,}268
\end{array}
\]
\[
\begin{array}{c|c|c}
57^{0}40^{\prime}&2{,}0624&-0{,}0240\\
57\ 50&2{,}2057&+0{,}1193
\end{array}
\]
\[
\begin{array}{c|c|c}
57^{0}41^{\prime}&2{,}07658&-0{,}00980\\
57\ 42&2{,}09074&+0{,}00436
\end{array}
\]
\[
\begin{array}{c|c|c}
57^{0}41^{\prime}41^{\prime\prime}&2{,}0862962&-0{,}0000863\\
57\ 41\ 42&2{,}0865320&+0{,}0001495
\end{array}
\]
Hieraus $\rho=57^{0}41^{\prime}41^{\prime\prime}366$, und ferner nach der zweiten der Formeln I,
\SourceLeaf{108}
\[
\begin{array}{lrcl}
\log\sin4\rho&&=&9{,}8891425\,n\\
\mathrm{Compl.}\,\log\sin3\rho&&=&0{,}9193523\\
\log(-480)&&=&2{,}6812412\,n\\\hline
7\log r&&=&3{,}4897360\\
\log r&&=&0{,}4985337
\end{array}
\]
und damit
\[
x=+1{,}6843159+2{,}6637914\,i
\]
so wie die andere dazu gehörige Wurzel
\[
x=+1{,}6843159-2{,}6637914\,i
\]

Der andere zwischen $77\frac{1}{7}$ und $90^{0}$ liegende Werth von
$\rho$ wird durch Anwendung von Tafeln mit drei Decimalen als zwischen
$86^{0}$ und $87^{0}$ liegend erkannt. Die Rechnung in gleicher
Gestalt wie im vorhergehenden Falle steht so:
\[
\begin{array}{c|r|r}
\rho&S&\mathrm{Fehler}\\
86^{0}&1{,}885&-0{,}201\\
87&2{,}533&+0{,}447\\
\end{array}
\]
\[
\begin{array}{c|r|r}
86^{0}10^{\prime}&1{,}9907&-0{,}0957\\
86\;20&2{,}0946&+0{,}0082\\
\end{array}
\]
\[
\begin{array}{c|r|r}
86\;19&2{,}08409&-0{,}00229\\
86\;20&2{,}09447&+0{,}00809\\
\end{array}
\]
\[
\begin{array}{c|r|r}
86^{0}19^{\prime}13^{\prime\prime}&2{,}0863229&-0{,}0000596\\
86\;19\;14&2{,}0864970&+0{,}0001145
\end{array}
\]
\[
\rho=86^{0}19^{\prime}13^{\prime\prime}342
\]
\[
\begin{array}{lrcl}
\log\sin4\rho&&=&9{,}4049540\,n\\
\mathrm{Compl.}\,\log\sin3\rho&&=&0{,}0081108\,n\\
\log(-480)&&=&2{,}6812412\,n\\\hline
7\log r&&=&2{,}0943060\,n\\
\log r&&=&0{,}2991866\,n
\end{array}
\]
Zieht man vor, $r$ positiv zu haben, so braucht man nur zugleich für
$\rho$ den um $180^{0}$ vergrösserten Werth
$266^{0}19^{\prime}13^{\prime\prime}342$ anzusetzen. Die Wurzel selbst ist
\[
x=-0{,}1278113-1{,}9874234\,i
\]
und die andere dazu gehörige nur im Zeichen des imaginären Theils
davon verschieden.
\par\SourceLeaf{109}
Die sämmtlichen Wurzeln der Gleichung $x^7+28x^4-480=0$ sind demnach
\[
\begin{array}{l}
+1{,}9228841\\
-2{,}4580892\\
-2{,}5778036\\
+1{,}6843159+2{,}6637914\,i\\
+1{,}6843159-2{,}6637914\,i\\
-0{,}1278113+1{,}9874234\,i\\
-0{,}1278113-1{,}9874234\,i
\end{array}
\]
Die Summe der Wurzeln $+0{,}0000005$ ist so genau mit dem wahren
Werthe $0$ übereinstimmend, wie nur von dem Gebrauch siebenzifriger
Logarithmen erwartet werden durfte. In der andern Form hat man
\[
\begin{array}{r|r}
\log r&\rho\\\hline
0{,}2839531&0\\
0{,}3905976&180^{0}\\
0{,}4112498&180\\
0{,}4985337&57\;41^{\prime}41^{\prime\prime}366\\
0{,}4985337&302\;18\;18{,}634\\
0{,}2991866&93\;40\;46{,}658\\
0{,}2991866&266\;19\;13{,}342
\end{array}
\]
Die Summe der Logarithmen der Werthe von $r$ findet sich
$=2{,}6812411$, gleichfalls befriedigend genau mit dem Logarithmen
von $480$ übereinstimmend.

Es wird übrigens kaum nöthig sein zu erinnern, dass die in diesem so
wie die im 16. Artikel aufgestellten Rechnungen nur dazu bestimmt
sind, den Gang der Arbeit nach ihren Hauptmomenten zu erläutern,
keinesweges aber für die Form des kleinen Mechanismus der Operationen
maassgebend sein sollen. Geübtere Rechner werden meistens vorziehen,
nicht so viele Zwischenstufen anzuwenden, als in jenen Beispielen
geschehen ist. Ueberhaupt wird jeder in dergleichen Arbeiten
einigermassen erfahrene die Einzelheiten des Geschäfts leicht selbst
in diejenige Gestalt bringen, die den jedesmaligen Umständen und
seiner eignen individuellen Gewöhnung am meisten angemessen ist,
und es kann hier nicht der Ort sein, in solche Einzelheiten weiter
einzugehen.
\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\SourceLeaf{110}
\pdfbookmark[1]{Figura}{orig-fifth-paper-figure}
\thispagestyle{empty}
\begin{center}
\resizebox{\linewidth}{!}{

}

\small\textit{Gauss Werke Band III Seite 102}
\end{center}
\clearpage

\clearpage
\thispagestyle{empty}
\SourceLeaf{112}
\pdfbookmark[0]{Anzeigen}{orig-anzeigen}\hypertarget{orig-anzeigen}{}\zlabel{orig-anzeigen}
\fancyhead[L]{\small ANZEIGEN.}
\vspace*{.3\textheight}
\begin{center}{\Large\bfseries\addfontfeatures{LetterSpace=12}ANZEIGEN.}\end{center}
\vfill
\clearpage

\SourceLeaf{114}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1815 December 23.}{orig-anzeige1815}
\begin{center}
\rule{0.65\linewidth}{0.4pt}\par
Göttingische gelehrte Anzeigen. 1815 December 23.\par
\rule{0.65\linewidth}{0.4pt}
\end{center}

Am 7. December wurde der Königl. Societät vom Herrn Prof. \textsc{Gauss} eine Vorlesung übergeben, überschrieben:

\begin{center}
\emph{Demonstratio nova altera theorematis, omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse.}
\end{center}

Der hier ausgesprochene Lehrsatz, der wichtigste in der Theorie der Gleichungen, hat bekanntlich mehrere der ersten Geometer vielfältig beschäftigt. Die vornehmsten Versuche, einen vollkommen strengen Beweis davon zu geben, von \textsc{d'Alembert}, \textsc{Euler}, \textsc{Foncenex} und \textsc{Lagrange}, sind von dem Verf. gegenwärtiger Abhandlung bereits in einer vor sechszehn Jahren erschienenen Schrift zusammengestellt, und einer Prüfung unterworfen. So sehr man den Scharfsinn, welcher jene Arbeiten auszeichnet, anerkennen muss, so ist doch nicht zu leugnen, dass sie alle mehr oder weniger Lücken übrig lassen, wodurch die Beweiskraft zerstört wird, und wenn gleich durch \textsc{Lagrange}'s tiefeindringende Untersuchungen dem grössten Theile jener Mängel abgeholfen worden ist, so können doch auch die Bemühungen dieses grossen Geometers eben so wie die scharfsinnige Art, wie später \textsc{Laplace} diesen Gegenstand behandelt hat, gerade von dem Hauptvorwurfe, welcher alle jene versuchten Beweise trifft, nicht freigesprochen werden. Dieser besteht darin, dass man die Sache so genommen hat, als sei bloss die \emph{Form} der Wurzeln zu bestimmen, deren \emph{Existenz} man voraussetzte, ohne sie zu beweisen,
\SourceLeaf{115}
eine Schlussart, die gerade hier bloss illusorisch, und in der
That eine wahre \emph{petitio principii} ist. Alle die erwähnten Beweise
sind rein analytisch, auch der von \textsc{d'Alembert} nicht ausgenommen,
obgleich er in einer geometrischen Einkleidung erscheint, die aber
für die Sache selbst ganz gleichgültig ist; und man könnte daher sich
fast zu dem Schlusse verleiten lassen, als sei jene Voraussetzung,
deren Unzulässigkeit übrigens dem genannten Analysten selbst
entgangen ist, bei einer analytischen Behandlung gar nicht zu
vermeiden gewesen.

Der Verf. vorliegender Abhandlung hatte in der oben erwähnten Schrift
diesen Gegenstand auf eine ganz verschiedene Art behandelt, und
einen höchst einfachen neuen Beweis gegeben, welcher das
Eigenthümliche hat, dass er sich zum Theil auf die Geometrie der Lage
gründet, und übrigens in Ansehung der Strenge nichts zu wünschen übrig
zu lassen scheint. Zugleich hatte er aber schon damals erklärt, dass
er keinesweges für unmöglich halte, auf rein analytischem Wege zu
einem vollkommen strengen Beweise zu gelangen, und sich die
ausführliche Entwicklung seiner Ideen auf eine andere Zeit
vorbehalten. Andere Beschäftigungen hatten ihn bisher von diesem
Gegenstande abgezogen: die gegenwärtige Abhandlung ist bestimmt,
jene Zusage zu erfüllen.

Was nun diesen neuen Beweis selbst betrifft, so steht er dem erwähnten
frühern an Einfachheit und Kürze freilich sehr nach: allein dieser
Umstand liegt in der Beschaffenheit der subtilen Untersuchung selbst.
Immer bleibt es angenehm, neben einem höchst einfachen, aber zum
Theil auf Fremdartigem beruhenden Beweise des wichtigen Lehrsatzes,
noch einen zweiten zwar längern und künstlichern, aber für sich ganz
selbstständigen zu besitzen. Eine Darstellung der Hauptideen des neuen
Beweises, wenn sie nur einigermassen befriedigend ausfallen sollte,
würde übrigens bei weitem mehr Raum einnehmen, als der Zweck dieser
Blätter verstattet: wir müssen daher diejenigen, welche einen
Hauptreiz der Mathematik in der vollkommenen Klarheit ihrer Wahrheiten
und der höchsten Strenge ihrer Beweise finden, auf den bald
erscheinenden dritten Band der Commentationen der Societät verweisen.
\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}

\clearpage\SourceLeaf{116}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1816 März 2.}{orig-anzeige1816}
\begin{center}
\rule{0.45\linewidth}{0.4pt}\par
\textbf{Göttingische gelehrte Anzeigen.\quad 1816 März 2.}\par
\rule{0.45\linewidth}{0.4pt}
\end{center}

Nachdem die in diesen Anzeigen vom v. J. angezeigte Vorlesung des
Herrn Prof. \textsc{Gauss} bereits abgedruckt war, hatte derselbe bei
fortgesetzter Beschäftigung mit demselben Gegenstande das Glück,
dasselbe Ziel noch auf einem ganz neuen Wege zu erreichen. Er hat
hierüber am 30. Januar der königl. Societät eine kleine Abhandlung
eingereicht, die die Aufschrift führt:

\begin{center}
\emph{Theorematis de resolubilitate functionum algebraicarum integrarum
in factores reales demonstratio tertia.}
\end{center}

Die beiden frühern Beweise des wichtigsten Lehrsatzes in der Lehre
von den Gleichungen unterschieden sich dadurch, dass der erstere sehr
kurz und einfach, aber zum Theil auf geometrische Betrachtungen
gegründet war, der andere hingegen rein analytisch aber viel
complicirter, so dass es unmöglich wurde, in dem engen Raume dieser
Blätter einen genügenden Auszug daraus zu geben. Dagegen ist nun der
gegenwärtige dritte auf gänzlich verschiedenen Principien beruhende
Beweis ebenfalls rein analytisch, übertrifft aber selbst den ersten
so sehr an Einfachheit und Kürze, dass wir hier ganz füglich alles
Wesentliche desselben auf wenigen Seiten mittheilen können.

Es bezeichne $X$ die algebraische Function der unbestimmten Grösse $x$,
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\mathrm{u.\,s.\,w.}
\]
\SourceLeaf{117}
wo die Coëfficienten $A,B,C$ u.\,s.\,w. bestimmte reelle
Grössen sind. Es seien ferner $r$ und $\varphi$ zwei neue unbestimmte
Grössen, und man setze
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+Br^{m-2}\cos(m-2)\varphi+Cr^{m-3}\cos(m-3)\varphi
+\mathrm{u.\,s.\,w.}=t\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+Br^{m-2}\sin(m-2)\varphi+Cr^{m-3}\sin(m-3)\varphi
+\mathrm{u.\,s.\,w.}=u\\
&mr^m\cos m\varphi+(m-1)Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+(m-2)Br^{m-2}\cos(m-2)\varphi+(m-3)Cr^{m-3}\cos(m-3)\varphi
+\mathrm{u.\,s.\,w.}=t^{\prime}\\
&mr^m\sin m\varphi+(m-1)Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+(m-2)Br^{m-2}\sin(m-2)\varphi+(m-3)Cr^{m-3}\sin(m-3)\varphi
+\mathrm{u.\,s.\,w.}=u^{\prime}\\
&mmr^m\cos m\varphi+(m-1)^2Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+(m-2)^2Br^{m-2}\cos(m-2)\varphi\\
&\quad+(m-3)^2Cr^{m-3}\cos(m-3)\varphi
+\mathrm{u.\,s.\,w.}=t^{\prime\prime}\\
&mmr^m\sin m\varphi+(m-1)^2Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+(m-2)^2Br^{m-2}\sin(m-2)\varphi\\
&\quad+(m-3)^2Cr^{m-3}\sin(m-3)\varphi
+\mathrm{u.\,s.\,w.}=u^{\prime\prime}\\
&\frac{(tt+uu)(tt^{\prime\prime}+uu^{\prime\prime})+(tu^{\prime}-ut^{\prime})^2-(tt^{\prime}+uu^{\prime})^2}
{r(tt+uu)^2}=y
\end{aligned}
\]

Der Factor $r$ kann offenbar aus dem Nenner des Ausdrucks für $y$
wegeschafft werden, da $t^{\prime},u^{\prime},t^{\prime\prime},u^{\prime\prime}$ durch $r$ theilbar sind.

Es sei ferner $R$ eine beliebige bestimmte positive Grösse, mit der
einzigen Einschränkung, dass sie grösser sei als die grösste von folgenden
\[
mA\surd2,\quad\surd(mB\surd2),\quad
{}^3\!\surd(mC\surd2),\quad{}^4\!\surd(mD\surd2)\ \mathrm{etc.}
\]
abgesehen von dem Zeichen von $A,B,C$ u.\,s.\,w., oder indem man
alle als positiv betrachtet.

Endlich mögen noch folgende Bezeichnungen Statt finden:
\[
\begin{aligned}
&R^m\cos45^{0}+AR^{m-1}\cos(45^{0}+\varphi)
\\
&\quad+BR^{m-2}\cos(45^{0}+2\varphi)+CR^{m-3}\cos(45^{0}+3\varphi)
+\mathrm{u.\,s.\,w.}=T\\
&R^m\sin45^{0}+AR^{m-1}\sin(45^{0}+\varphi)
\\
&\quad+BR^{m-2}\sin(45^{0}+2\varphi)+CR^{m-3}\sin(45^{0}+3\varphi)
+\mathrm{u.\,s.\,w.}=U\\
&mR^m\cos45^{0}+(m-1)AR^{m-1}\cos(45^{0}+\varphi)
\\
&\quad+(m-2)BR^{m-2}\cos(45^{0}+2\varphi)
\\
&\quad+(m-3)CR^{m-3}\cos(45^{0}+3\varphi)+\mathrm{u.\,s.\,w.}=T^{\prime}\\
&mR^m\sin45^{0}+(m-1)AR^{m-1}\sin(45^{0}+\varphi)
\\
&\quad+(m-2)BR^{m-2}\sin(45^{0}+2\varphi)
\\
&\quad+(m-3)CR^{m-3}\sin(45^{0}+3\varphi)+\mathrm{u.\,s.\,w.}=U^{\prime}
\end{aligned}
\]

Nach allen diesen Vorbereitungen, welche wir der bequemern Uebersicht
wegen zusammengestellt haben, ergeben sich leicht nachstehende Folgerungen:

I. Die Grösse $T$ ist nothwendig positiv, welchen Werth man auch immer
der Grösse $\varphi$ beilege. Dies ist leicht zu übersehen, wenn man $T$
in folgende Form bringt:
\[
\begin{aligned}
&\frac{R^{m-1}}{m\surd2}(R+mA\surd2.\cos(45^{\mathrm{a}}+\varphi))\\
&\quad+\frac{R^{m-2}}{m\surd2}(RR+mB\surd2.\cos(45^{0}+2\varphi))\\
&\quad+\frac{R^{m-3}}{m\surd2}(R^3+mC\surd2.\cos(45^{0}+3\varphi))\\
&\quad+\frac{R^{m-4}}{m\surd2}(R^4+mD\surd2.\cos(45^{0}+4\varphi))\\
&\quad+\mathrm{u.\,s.\,w.}
\end{aligned}
\]
\SourceLeaf{118}
da jeder Theil einzeln genommen nothwendig positiv wird.
Auf ähnliche Weise ist leicht zu beweisen, dass für jeden Werth von
$\varphi$ auch $U,T^{\prime},U^{\prime}$ nothwendig positiv werden.

II. Für $r=R$ erhalten die Functionen $t,u,t^{\prime},u^{\prime}$ der Reihe nach
folgende Werthe
\[
\begin{gathered}
T\cos(45^{0}+m\varphi)+U\sin(45^{0}+m\varphi)\\
T\sin(45^{0}+m\varphi)-U\cos(45^{0}+m\varphi)\\
T^{\prime}\cos(45^{0}+m\varphi)+U^{\prime}\sin(45^{0}+m\varphi)\\
T^{\prime}\sin(45^{0}+m\varphi)-U^{\prime}\cos(45^{0}+m\varphi)
\end{gathered}
\]
Hieraus folgt, dass für $r=R$, $tt+uu=TT+UU$, $tt^{\prime}+uu^{\prime}=TT^{\prime}+UU^{\prime}$
also beide nothwendig positiv werden.

III. Es kann also für keinen Werth von $r$, der grösser ist als jede
der Grössen $mA\surd2$, $\surd(mB\surd2)$, ${}^3\!\surd(mC\surd2)$
u.\,s.\,w., zugleich $t=0$ und $u=0$ werden.

Das Haupttheorem ist nun folgendes:

\emph{Innerhalb der Grenzen $r=0$, $r=R$, und $\varphi=0$,
$\varphi=360^{0}$ (einschl.) gibt es gewiss Werthe für $r$ und $\varphi$,
aus denen zugleich $t=0$ und $u=0$ wird.}

Der Beweis davon wird auf folgende Art geführt. Wenn man annimmt,
das Theorem sei nicht wahr, so folgt, dass $tt+uu$ für jede Werthe
von $r$ und $\varphi$ zwischen den angegebenen Grenzen immer positiv,
und folglich $y$ immer \emph{endlich} werden muss. Betrachten wir nur
den Werth des doppelten Integrals
\[
\iint y\,\mathrm{d}r\,\mathrm{d}\varphi
\]
von $r=0$ bis $r=R$, und von $\varphi=0$ bis $\varphi=360^{0}$
erstreckt, der also eine ganz bestimmte endliche Grösse haben wird.
Dieser mit $\Omega$ zu bezeichnende Werth kann auf zweifache Art
gefunden werden, indem man entweder zuerst nach $\varphi$ und dann
nach $r$ integrirt, oder in umgekehrter Ordnung. Beide Wege müssen
nothwendig zu einerlei Resultate führen.

Nun hat man aber, wenn man $r$ als beständig betrachtet, unbestimmt
\[
\int y\,\mathrm{d}\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}
\]
wie man sich leicht durch Differentiation versichern kann. Eine beständige Grösse
\SourceLeaf{119}
ist bei der Integration nicht hinzuzufügen, insofern diese von
$\varphi=0$ anfangen soll, da für diesen Werth offenbar
\[
\frac{tu^{\prime}-ut^{\prime}}{tt+uu}=0
\]
wird: und da eben dies für $\varphi=360^{0}$ gilt, so ist der Werth von
$\int y\,d\varphi$, von $\varphi=0$ bis $\varphi=360^{0}$ erstreckt, $=0$,
bei jedem Werthe von $r$. Hieraus schliessen wir also $\Omega=0$.

Von der andern Seite hat man, wenn man $\varphi$ als beständig betrachtet,
unbestimmt
\[
\int y\,dr=\frac{tt^{\prime}+uu^{\prime}}{tt+uu}
\]
wie ebenfalls leicht durch die Differentiation nach $r$ bestätigt wird.
Auch hier ist keine beständige Grösse hinzuzusetzen, insofern die Integration
von $r=0$ anfangen soll. Das Integral $\int y\,dr$, von $r=0$ bis $r=R$
ausgedehnt, wird folglich nach II
\[
=\frac{TT^{\prime}+UU^{\prime}}{TT+UU}
\]
also gewiss positiv für jeden Werth von $\varphi$. Hieraus wird demnach
auch $\Omega$, d.\,i. der Werth des Integrals
\[
\int\frac{TT^{\prime}+UU^{\prime}}{TT+UU}\,d\varphi
\]
von $\varphi=0$ bis $\varphi=360^{0}$ ausgedehnt, nothwendig positiv werden,
welches mit dem erstern Resultate in Widerspruch steht. Die Voraussetzung
war folglich unstatthaft, und dadurch ist die Wahrheit des Theorems selbst
bewiesen.

Dass nun für jede Werthe von $r$ und $\varphi$, welche zugleich $t=0$
und $u=0$ geben,
\[
r(\cos\varphi+\sin\varphi\surd(-1))\quad\hbox{und}\quad
r(\cos\varphi-\sin\varphi\surd(-1))
\]
Wurzeln der Gleichung $X=0$ sind, oder dass die Function $X$ dann
entweder den Factor der zweiten Ordnung
\[
xx-2r\cos\varphi.x+rr
\]
(wenn weder $r$ noch $\sin\varphi$ verschwinden) oder den Factor der
ersten Ordnung
\[
x\mp r
\]
\SourceLeaf{120}
(wenn entweder $\sin\varphi=0$, also $\cos\varphi=\pm1$,
oder $r=0$ wird) enthält, ist bekannt genug, und braucht hier nicht erst
weiter entwickelt zu werden. Was von $X$ so eben bewiesen ist, gilt
nachher wieder von dem Quotienten, wenn $X$ durch jenen Factor dividirt
ist, u.\,s.\,f., woraus die vollständige Zerlegbarkeit der Function $X$ in
dergleichen Factoren erhellet.

Durch diese kurze Reihe von Schlüssen ist das eigentliche Ziel vollständig
erreicht. Nicht gefordert, aber doch gewünscht werden konnte noch eine
Erläuterung, in wiefern der obige Widerspruch --- der unvermeidlich war,
wenn man das Theorem als unwahr ansah --- wegfalle, wenn man von der
Wahrheit des Theorems ausgeht. Der Verf. hat darüber einige Winke gegeben,
die hier nur kurz berührt werden können. Ist das Theorem wahr, so sind
nicht mehr alle Werthe von $y$ endlich; es ist folglich nicht mehr ohne
Weiteres verstattet, $\iint y\,dr\,d\varphi$ als eine wirkliche bestimmte
Grösse anzunehmen, und man darf sich daher nicht wundern, dass der blosse
blinde Mechanismus des Calcüls, auf verschiedenen Wegen widersprechende
Resultate liefert. Die Analyse pflegt sehr häufig sich so zu helfen, dass
sie auf Fragen, die man ihr ohne Einschränkung vorlegt, obgleich sie in
gewissen Fällen ungereimt sein können, nur halbbestimmte Antworten gibt.
So ist es bei der Bestimmung des Werthes des Integrals $\iint y\,dr\,d\varphi$.
Soll dasselbe allgemein, von $r=k$ bis $r=l$ und von $\varphi=K$ bis
$\varphi=L$ erstreckt werden, und bezeichnet man den Werth von $\frac{u}{t}$
\[
\begin{array}{rcl}
\hbox{für }r=k,\quad\varphi=K&\hbox{durch}&\theta\\
r=k,\quad\varphi=L&\hbox{durch}&\theta^{\prime}\\
r=l,\quad\varphi=K&\hbox{durch}&\theta^{\prime\prime}\\
r=l,\quad\varphi=L&\hbox{durch}&\theta^{\prime\prime\prime}
\end{array}
\]
so geben die analytischen Operationen für jenes Integral den Ausdruck
\[
\mathrm{Arc\,tg}\,\theta-\mathrm{Arc\,tg}\,\theta^{\prime}
-\mathrm{Arc\,tg}\,\theta^{\prime\prime}+\mathrm{Arc\,tg}\,\theta^{\prime\prime\prime}
\]

Das Integral hat in der That nur dann einen wahren Werth, wenn $y$
innerhalb der angegebenen Grenzen immer endlich bleibt: dieser wahre
Werth ist dann unter obigem Ausdruck allerdings begriffen, aber an sich
dadurch noch nicht ganz bestimmt, da die Function Arc. tg. eine
vielförmige ist, und erst aus anderweitigen (übrigens nicht schwierigen)
Betrachtungen muss entschieden werden, \emph{welche}
\SourceLeaf{121}
Werthe dieser Function im bestimmten Fall zu nehmen sind.
So oft hingegen innerhalb der angegebenen Grenzen $y$ irgendwo unendlich
wird, ist eigentlich die Frage nach dem Werthe von $\iint y\,dr\,d\varphi$
ungereimt; unterfängt man sich, diese Ungereimtheit ignorirend, dennoch,
sie zu beantworten, so darf man sich nicht befremden lassen, auf einem
Wege diese, auf andern jene Antwort zu erhalten, welche verschiedene
Beantwortungen inzwischen allemal unter dem obigen halbbestimmten
Ausdrucke begriffen sind.

\par\medskip\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
\begingroup\small
\emph{Handschriftliche Bemerkungen.}

Die \emph{Bedingung} für $R$ kann auch so gestellt werden, dass es
grösser ist als $1$ und als die absolute Summe der Grössen $A,B,C$ etc.
in $\surd2$ multiplicirt. Es sei diese absolute Summe
$=\alpha A+\beta B+\gamma C+\delta D+\mathrm{etc.}$ so dass jeder der
Coëfficienten $\alpha,\beta,\gamma$ etc. entweder $+1$ oder $-1$ wird.
Dann ist der positive Werth von $T$ u.\,s.\,w. aus folgender Form klar
\[
\begin{aligned}&T=R^{m-1}\cos45^{0}\bigl(R-\surd2.(\alpha A+\varbeta B+\gamma C+\mathrm{etc.})\bigr)\\
&\quad+R^{m-1}\bigl(\alpha A+A\cos(45^{0}+\varphi)\bigr)\\
&\quad+R^{m-2}\bigl(\varbeta BR+B\cos(45^{0}+2\varphi)\bigr)+\mathrm{etc.}
\end{aligned}
\]

\emph{Lehrsatz.} Sind $a,b,c\,.\,.\,.\,m,n$ die Wurzeln der Gleichung
$fx=0$, $a^{\prime},b^{\prime},c^{\prime}\,.\,.\,.\,m^{\prime}$ die Wurzeln der Gleichung $f^{\prime}x=0$.
wo $f^{\prime}x=\frac{dfx}{dx}$, und werden durch dieselben Buchstaben die
entsprechenden Punkte in plano bezeichnet, so ist, wenn man sich in
$a,b,c\,.\,.\,.\,m,n$ gleiche abstossende oder anziehende Massen denkt,
die im umgekehrten Verhältniss der Entfernung wirken, in
$a^{\prime},b^{\prime},c^{\prime}\,.\,.\,.\,m^{\prime}$ Gleichgewicht.
\endgroup

\par\medskip\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}

\clearpage
\pdfbookmark[1]{Nachrichten. 1849 Juli 30.}{orig-anzeige_1849_122_124}
\SourceLeaf{122}
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
\begin{center}
\textbf{Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen. 1849 Juli 30.}
\end{center}

\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

 Die in der Sitzung der Königl. Gesellschaft der Wissenschaften am 16. Julius von dem Geh. Hofr. \textsc{Gauss} gehaltene Vorlesung bezog sich auf die
\begin{center}
\textit{Theorie der algebraischen Gleichungen.}
\end{center}
 Von der ausführlichen Denkschrift, die in Kurzem im Druck erscheinen wird, geben wir hier nur folgenden Bericht.

Sie besteht aus zwei Abtheilungen, deren jede einem besondern Gegenstande gewidmet ist.

Die erste Abtheilung beschäftigt sich mit dem Grundlehrsatz der Lehre von den algebraischen Gleichungen, nämlich mit der Zerlegbarkeit jeder rationalen bruchfreien algebraischen Function Einer veränderlichen Grösse in Factoren, worüber der Verf. schon im Jahre 1799 eine Denkschrift veröffentlicht hatte unter dem Titel \textit{Demonstratio nova theorematis, omnem functionem algebraicam rationalem} \textit{integram unius variabilis in factores reales primi vel secundi gradus resolvi posse.} Diese Denkschrift hatte einen doppelten Zweck, zuerst, zu zeigen, dass die sämmtlichen bis dahin versuchten Beweise des ausgesprochenen Lehrsatzes ungenügend und illusorisch waren, und zweitens, einen vollkommen strengen neuen Beweis zu geben. Es würde unnöthig sein, auf den ersten Gegenstand noch einmal zurückzukommen: dagegen aber muss bemerkt werden, dass der Verf. jenem ersten neuen Beweise späterhin noch zwei andere hat folgen lassen, die sich im 3. Bande
\SourceLeaf{123}
der \textit{Commentationes recentiores} unserer Societät befinden, und dass ein vierter von \textsc{Cauchy} zuerst aufgestellt ist. Alle diese vier vollkommen strengen Beweise beruhen auf eben so vielen ungleichen Grundlagen, darin aber kommen sie überein, dass sie sämmtlich \textit{unmittelbar} nur das Vorhandensein Eines Factors der betreffenden Function darthun. Der Strenge der Beweise geschieht hiedurch kein Eintrag. Denn es ist klar, dass nach Ablösung dieses einen Factors von der vorgegebenen Function eine ähnliche Function von niederer Ordnung zurückbleibt, auf welche der Lehrsatz aufs neue angewandt werden kann, und dass aus der fortgesetzten Wiederholung des Verfahrens zuletzt eine vollständige Zerlegung der ursprünglichen Function in Factoren der bezeichneten Art hervorgehen wird. Indessen gewinnt offenbar jede Beweisführung eine höhere Vollendung, wenn gezeigt wird, dass sie geeignet ist, das Vorhandensein sämmtlicher einzelnen Factoren auf einmal unmittelbar anschaulich zu machen. Der erste Beweis ist wirklich in diesem Falle, wie in der gedachten Denkschrift (Art. 23) bereits angedeutet, aber nicht weiter ausgeführt war. Die gegenwärtige Abhandlung gibt nun diese Erweiterung, jedoch nicht in der Gestalt eines Zusatzes zu der Denkschrift von 1799, sondern als Bestandtheil einer Umarbeitung derselben. Es wird nämlich der Beweis hier selbstständig von neuem aufgeführt, aber mit einigen wesentlichen Abänderungen im Gange, wodurch eine bedeutende Vereinfachung gewonnen ist. Verändert ist ausserdem auch die ganze Einkleidung, die bei der ältern Schrift absichtlich so gewählt war, dass alle Einmischung imaginärer Grössen gänzlich vermieden werden konnte. Da jedoch die Beweisführung sowohl ihrem \textit{Ursprunge} als ihrem wahren Wesen nach mit der Conception der complexen Grössen im innigsten Zusammenhang steht, was auch, seitdem diese in der Wissenschaft eingebürgert ist, aufmerksamen Lesern jener Denkschrift nicht entgangen ist, so hat Verf. es für angemessen gehalten, jene erste Einkleidung jetzt fallen zu lassen, und die Argumentation auf ihr eigentliches Feld zurück zu versetzen, deren Grundbegriffe jetzt Jedermann geläufig sind, zumal da dadurch nicht bloss grössere Einfachheit sondern auch noch etwas grössere Allgemeinheit gewonnen wird.

Die zweite Abtheilung ist den algebraischen Gleichungen mit drei Gliedern gewidmet. Diese haben das Eigenthümliche, dass von den zur numerischen Auflösung der Gleichungen bestimmten Methoden einige bei jenen einer Geschmeidigkeit und Eleganz fähig werden, von der ihre Anwendung auf Gleichungen von weniger einfacher Gestalt sehr weit entfernt bleibt. Dies gilt namentlich von der
\SourceLeaf{124}
Auflösung durch unendliche Reihen, und von der indirecten Methode. Es scheint daher die Entwicklung dieser Methoden für die Gleichungen von jener Form eine besondere Ausführung um so mehr zu verdienen, da das Vorkommen solcher Gleichungen in der That ein sehr häufiges ist.

Die Auflösung durch unendliche Reihen hat jedoch der Verf. von seinem gegenwärtigen Zweck gänzlich ausgeschlossen, und nur bemerkt, dass für \textit{jede} Wurzel einer solchen Gleichung, sei sie reell oder imaginär, eine convergente und nach einem leicht erkennbaren Gesetz fortschreitende Reihe gefunden werden kann. So schön aber auch diese Auflösungsart in allgemein theoretischer Beziehung ist, so wird man doch, wo es auf wirkliche praktische Anwendung ankommt, den indirecten Methoden in allen den Fällen den Vorzug geben, wo jene Convergenz nicht eine sehr schnelle ist.

Diese indirecten Methoden nun sind der Gegenstand der zweiten Abtheilung. Es handelt sich hier von \textit{zwei} Methoden, denn das Verfahren, welches zur Bestimmung der imaginären Wurzeln erfordert wird, ist ganz verschieden von dem für die reellen Wurzeln anzuwendenden. Von dem letztern hat der Verf. schon bei andern Gelegenheiten ein paar Proben an besondern Fällen gegeben, und dabei zugleich die allgemeine Anwendbarkeit des Verfahrens angedeutet. Obgleich diese Generalisirung durchaus keine Schwierigkeit hat, so hat der Verf. doch geglaubt, dass man gern die gebrauchfertigen Vorschriften zusammengestellt sehen würde, zumal weil die Anzahl der dabei zu unterscheidenden und einzeln zu behandelnden Fälle nicht unbeträchtlich ist.

Die Auffindung der imaginären Wurzeln auf indirectem Wege ist (insofern nicht schon einigermassen angenäherte Werthe anderswoher bekannt sind) deswegen viel schwieriger, als die der reellen, weil jene aus einem unendlichen Gebiete von zwei Dimensionen herausgesucht werden müssen, diese nur aus einem Unendlichen von Einer Dimension. Diese Schwierigkeit lässt sich bei den Gleichungen von drei Gliedern durch einen einfachen sehr nahe liegenden aber wie es scheint sonst bisher noch nicht benutzten Kunstgriff umgehen. Auch für diese Aufgabe sind die zur Auflösung erforderlichen Vorschriften vollständig und in gebrauchfertiger Gestalt mitgetheilt.
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage
\pdfbookmark[1]{Coytier. 1813 März 6.}{orig-anzeige_coytier_125_127}
\SourceLeaf{125}
\begin{center}
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
Göttingische gelehrte Anzeigen. 1813 März 6.
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
\end{center}

\textit{Recherches mathématiques ou diverses questions non résolues ou dont la solution} \textit{laisse quelque chose à désirer.} Par P. L. \textsc{Coytier.} \textit{Premier mémoire contenant} \textit{des observations générales sur les équations algébriques.} Paris 1813. \textit{Chez Eberhardt.} (16 Seiten in Quart.)\par

Wenn wir die wortreiche, schwülstige Vorrede recht verstehen, so soll der Zweck des gegenwärtigen Aufsatzes, und anderer, die ihm noch folgen sollen, dahin gehen, allerlei nach des Verfassers Meinung usurpirte Resultate der Analyse mit den Waffen der Synthese zu bekämpfen und umzustürzen. Aus dem Ganzen der Schrift sieht man aber, dass der Verfasser eigentlich mit den Wörtern Analyse und Synthese ihm eigenthümliche Begriffe verbindet, und bei jener sich ein blosses blindes Zeichenspiel, bei dieser eine reelle anschauliche Erkenntniss denkt. Ein solches Unternehmen verdient allerdings Lob. wenn sich ein solches blindes Zeichenspiel vorfindet, das sich den Namen Analyse anmasst; bei den meisten Versuchen dieser Art aber, diesseit und jenseit des Rheins gemacht, finden wir, dass die Blindheit nicht in dem Bekämpften, sondern in dem Bekämpfenden lag. Wohin gegenwärtige Schrift zu rechnen sei, möge man aus dem Inhalt, den wir kurz anzeigen wollen, beurtheilen.\par

Hauptsächlich ist die vorliegende Schrift gegen die Zerlegbarkeit der algebraischen Gleichungen in einfache Factoren gerichtet (schon in diesem Ausdrucke liegt eine Unrichtigkeit, die sich freilich auch manche andere Schriftsteller haben
\SourceLeaf{126}
zu Schulden kommen lassen). Der Verfasser nennt dieselbe auch öfters das Theorem von 1746, ohne Zweifel, weil \textsc{d’Alembert} um diese Zeit zuerst den Versuch eines strengen Beweises machte. Dass dieser Beweis von \textsc{d’Alembert}, eben so wie die Beweise von \textsc{Euler}, \textsc{Foncenex}, \textsc{Lagrange}, keineswegs befriedige, darüber haben wir schon vor 14 Jahren an einem andern Orte unser Urtheil erklärt, und eben so müssen wir freilich, unserer Ueberzeugung nach, von \textsc{Laplace}’s und \textsc{Lagrange}’s spätern Arbeiten über denselben Gegenstand urtheilen. Allein in diese Beweise selbst lässt sich unser Verfasser gar nicht ein: seine Bemerkungen sind ganz anderer Art, und nicht gegen die Beweise, sondern gegen den Lehrsatz selbst gerichtet. Er behauptet nemlich (um nur bei dem einfachsten Fall einer quadratischen Gleichung $xx-2ax+b=0$ stehen zu bleiben), $x-[a+\surd(aa-b)]$ sei gar kein einfacher Factor, weil $x-[a+\surd(aa-b)]=0$ gar keine Gleichung der ersten Ordnung, sondern eine wahre quadratische Gleichung sei. Man möge vor die Wurzelgrösse das Zeichen $+$, oder das Doppelzeichen $\pm$ schreiben, immer drücke sie beide Wurzeln zugleich aus. Jede Gleichung stelle eigentlich die Relation zwischen zwei veränderlichen und einer beständigen Lineargrösse dar, die Classification der Gleichungen und die Classification der Curven nach Ordnungen müsse aufs genaueste zusammenhangen, die Gleichung $x-[a+\surd(aa-b)]=0$ als identisch mit der Gleichung $xx-2ax+b=0$ betrachtet, und also erstere so gut, wie letztere, zur zweiten Ordnung gezählt werden. Diese Behauptungen machen den Inhalt der Schrift aus, und zeigen uns nichts, als die Verworrenheit der Begriffe des Verfassers. Die gemeine Algebra kennt gar keine veränderlichen Grössen, sondern bloss unbekannte und bekannte. Das Wurzelzeichen $\surd$ hat eigentlich in der mathematischen Zeichensprache eine doppelte Bedeutung (und dies ist allerdings eine kleine Unvollkommenheit); $\surd A$ soll entweder definirt werden, \textit{eine} Grösse, deren Quadrat $=A$, oder \textit{die} positive Grösse, deren Quadrat $=A$, insofern $A$ positiv ist. Es hängt von dem Analysten ab, wie er das Zeichen gebrauchen will, und ein denkender, vorsichtiger Analyst wird sich immer klar bewusst sein. und sich immer so ausdrücken, dass auch dem Leser kein Zweifel übrig bleibe, ob das Zeichen in unbestimmter oder in bestimmter Bedeutung gebraucht sei. \textit{Gleichungen} werden, wie wir schon oben andeuteten, gar nicht in Factoren zerlegt, sondern Functionen \textit{einer} veränderlichen Grösse. Also nicht die Gleichung $xx-2ax+b=0$, sondern die Function $xx-2ax+b$ wird in die Factoren $x-[a+\surd(aa-b)]$, $x-[a-\surd(aa-b)]$ zerlegt, und inso\SourceLeaf{127}%
fern man darin bloss $x$ als veränderlich betrachtet, \textit{nennt} man dieselben Factoren der ersten Ordnung. Immerhin mag der Verfasser, wenn er die Gleichung $xx-2ax+b=0$ als Ausdruck einer Curve, und $a$ oder $b$ als veränderlich betrachtet, den Factor $x-[a+\surd(aa-b)]$ einen Ausdruck der zweiten Ordnung nennen, er bestreitet dadurch keine \textit{Wahrheit}, sondern nur die Schicklichkeit einer \textit{Benennung} in einem Fall, worin man sie nicht gebraucht, und nie gebraucht hat.\par

Den meisten mathematischen Lesern dieser Blätter werden freilich diese Erörterungen überflüssig sein; wir glauben aber doch die Begriffe des Verfassers etwas entwickeln zu müssen, damit Niemand sich durch den Titel der Schrift verleiten lasse, neue Aufklärungen darin zu erwarten, wozu dem Verfasser die ersten Elemente zu fehlen scheinen.\par
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage
\pdfbookmark[1]{Fourier. 1833 Februar 25.}{orig-anzeige_fourier_128_130}
\SourceLeaf{128}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen.\quad 1833 Februar 25.\par \rule{0.55\linewidth}{0.4pt}
\end{center}
\textit{Analyse des équations déterminées par} \textsc{Fourier}.\quad\textit{Première partie.}\quad Paris 1831. \textit{Chez Firmin Didot frères.}\quad (XXIV und 258 S. in Quart.)

Nach dem Entwurf des Verfs. sollte dieses Werk aus zwei Abtheilungen bestehen, und die erstere ausser einer allgemeinen Uebersicht des Ganzen die beiden ersten Abschnitte, die zweite Abtheilung hingegen die fünf übrigen Abschnitte enthalten. Der Verf. wurde den Wissenschaften durch den Tod entrissen, als der Druck eben angefangen war. Indessen fand sich die ganze erste Abtheilung, die wir hier durch die Besorgung des Hrn. \textsc{Navier} erhalten, so gut wie vollständig ausgearbeitet vor, während der Rest von der Vollendung noch weit entfernt war: man muss dies um so mehr bedauern, da aus der allgemeinen Uebersicht hervorgeht, dass manche interessante Untersuchungen dafür bestimmt waren. Hier müssen wir, mit Uebergehung dessen, was wir zu erwarten gehabt hätten, wenn dem Verf. ein längeres Leben zu Theil geworden wäre, uns auf die Anzeige von dem einschränken, was wir wirklich erhalten haben.

Der Zweck des Werks ist, die numerische Auflösung der bestimmten algebraischen Gleichungen in einen ganz sichern und möglichst einfachen Gang zu bringen, namentlich die Anzahl der reellen und imaginären Wurzeln mit völliger Bestimmtheit auszumitteln, jene einzeln in feste Grenzen einzuschliessen und die stufenweise zu beliebiger Schärfe zu führende Annäherung zu ihren Werthen ganz methodisch anzuordnen. Die Hauptgrundlage des Ganzen bildet ein dem Verf.
\SourceLeaf{129}
eigenthümliches Theorem, welches als eine glückliche Generalisirung von \textsc{Descartes} Lehrsatz (gewöhnlich nach \textsc{Harriot} benannt) zu betrachten ist, und, dem Wesen nach, in Folgendem besteht. Es sei $X$ eine geordnete ganze algebraische Function von $x$ (mit lauter reellen Zahlencoëfficienten); ferner $a,a^{\prime}$ zwei beliebige bestimmte ungleiche reelle Grössen, und zwar $a^{\prime}-a$ positiv; durch die Substitutionen $x=y+a,\ x=y+a^{\prime}$ gehe $X$ in die gleichfalls geordneten Functionen $Y,Y^{\prime}$ über, in welchen die Coëfficienten resp. $g,g^{\prime}$ Zeichenfolgen enthalten: der ausnahmliche Fall, wo einer oder mehrere Coëfficienten verschwinden, wird hier der Kürze wegen bei Seite gesetzt. Dies vorausgesetzt, kann die Gleichung $X=0$ innerhalb der Grenzen $x=a,\ x=a^{\prime}$ nicht mehr als $g^{\prime}-g$ reelle Wurzeln enthalten, oder noch bestimmter, wenn die Anzahl der reellen Wurzeln zwischen jenen Grenzen $=\lambda$ ist, so ist allemal $g^{\prime}-g-\lambda$ entweder $=0$, oder eine gerade positive Zahl. Ist demnach die Differenz $g^{\prime}-g$, welche niemals negativ sein kann, $=0$, so gibt es zwischen jenen Grenzen gar keine reelle Wurzel; wird $g^{\prime}-g=1$, so enthalten die Grenzen eine reelle Wurzel und nicht mehr; ist endlich $g^{\prime}-g=2$. so bleibt einstweilen noch ungewiss, ob zwei reelle Wurzeln zwischen den Grenzen liegen oder gar keine. Anstatt zweier Grenzen $a,a^{\prime}$ kann man eine grössere Anzahl auf ganz ähnliche Art behandeln, und solche so wählen, dass erstlich der kleinsten eine Function $Y$ mit blossen Zeichenwechseln, der grössten eine mit blossen Zeichenfolgen entspricht, also wenn die entsprechenden Zahlen der Zeichenfolgen der Reihe nach mit $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$ u.\,s.\,f. bezeichnet werden, die erste, dieser Zahlen $=0$, die letzte der Ordnungszahl der Gleichung gleich wird; und zweitens, dass sämmtliche einzelne Differenzen $g^{\prime}-g,\ g^{\prime\prime}-g^{\prime},\ g^{\prime\prime\prime}-g^{\prime\prime}$ u.\,s.\,w. nur entweder $=1$ oder $=2$ werden\quad Dadurch werden dann sämmtliche reelle Wurzeln dergestalt zwischen Grenzen eingeschlossen, dass in jedem einzelnen Intervall entweder eine liegen muss, oder zwei liegen können. Wie im letztern Fall auf ganz methodische Art, nöthigenfalls durch weitere Verengung der Grenzen zur Entscheidung gebracht wird, ob die zwei reellen Wurzeln wirklich vorhanden sind, oder fehlen, kann hier des beschränkten Raumes wegen nicht näher ausgeführt werden. Wir bemerken nur, dass so oft dieser letzte Fall eintritt, es allemal innerhalb solcher Grenzen einen Zwischenwerth gibt, für welchen in der Function $Y$ ein Coëfficient vor dem letzten ausfällt, während der vorhergehende und folgende gleiche Zeichen haben. \textsc{Fourier} nennt solche Stellen kritische: jede solche kritische
\SourceLeaf{130}
Stelle bedingt demnach das Fehlen von zwei reellen Wurzeln: wenn aber \textsc{Fourier} sich zugleich so ausdrückt, dass jedesmal zwei solche ausfallende reelle Wurzeln \textit{imaginär} werden, so können wir diesen Ausdruck nicht ganz billigen, da er leicht zu einer Misdeutung Veranlassung geben könnte. In der That ist es zwar wahr, dass die Gleichung $X=0$ \textit{zusammen gezählt} genau so viele Paare imaginärer Wurzeln enthält, als solche Ausfälle oder kritische Stellen vorkommen: allein die Werthe aller imaginären Wurzeln sind an sich eben so bestimmte Grössen wie die reellen, und jener Ausdruck kann daher leicht so gedeutet werden, als ob jeder \textit{bestimmten} Lücke ein \textit{bestimmtes} Paar imaginärer Wurzeln angehörte, was jedoch nicht nur von \textsc{Fourier} \textit{nicht} nachgewiesen ist, sondern so lange, als tiefer eindringende Untersuchungen diesen interessanten Punkt noch nicht in helles Licht gesetzt haben, zweifelhaft bleiben muss. Uebrigens soll hiermit nicht gesagt werden, dass \textsc{Fourier} selbst den Ausdruck so verstanden habe; wir möchten eher das Gegentheil annehmen, und fast vermuthen, dass er über das Dasein oder Nichtdasein eines solchen bestimmten Zusammenhanges ungewiss geblieben, und absichtlich einer offenen Erklärung über den verfänglichen Ausdruck ausgewichen sei. Ueberhaupt hat \textsc{Fourier} in das Wesen und die Berechnung der imaginären Wurzeln in diesem Werke sich gar nicht eingelassen, und es bleibt daher noch ein weites Feld zu bearbeiten übrig.\par
Einem so gewandten Grössenforscher, wie \textsc{Fourier} war, konnte es. einmal im Besitz jenes schönen Lehrsatzes --- und nach den von Herrn \textsc{Navier} mitgetheilten Notizen ist jener in diesem Besitz schon seit sehr langer Zeit gewesen --- nicht schwer fallen, auf demselben die Anordnung der Technik der numerischen Auflösung der Gleichungen zu begründen, und diese Entwickelung ist mit grosser Vollständigkeit und Ausführlichkeit gegeben. Geübtere Leser möchten vielleicht eine etwas gedrängtere Darstellung und die Wegschneidung mancher Wiederholungen vorziehen, dem weniger geübten werden die vielen gut gewählten und ausführlich behandelten Beispiele willkommen sein. Jedenfalls sichert dieses Werk \textsc{Fourier}'s Namen auch in diesem Theile der Grössenlehre einen ehrenvollen Platz, den er in andern schon längst behauptet.\par
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage\SourceLeaf{132}\pdfbookmark[0]{Disquisitiones generales circa seriem infinitam}{orig-sixth-paper}\hypertarget{orig-sixth-paper}{}\zlabel{orig-sixth-paper}\thispagestyle{empty}
\begin{center}
DISQUISITIONES GENERALES

\medskip
CIRCA SERIEM INFINITAM
\[
\begin{aligned}&1+\frac{\alpha\beta}{1\mathbin{.}\gamma}x\\
&{}+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\mathbin{.}2\mathbin{.}\gamma(\gamma+1)}xx\\
&{}+\frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\mathbin{.}2\mathbin{.}3\mathbin{.}\gamma(\gamma+1)(\gamma+2)}x^3+\mathrm{etc.}
\end{aligned}
\]
\bigskip
PARS PRIOR

\bigskip
A U C T O R E

\bigskip
CAROLO FRIDERICO GAUSS

\bigskip
SOCIETATI REGIAE SCIENTIARUM TRADITA 1812. JAN. 30.

\bigskip
\rule{0.7\linewidth}{0.4pt}

Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{ii}.

Gottingae \textsc{mdcccxiii}.

\rule{0.7\linewidth}{0.4pt}
\end{center}

\clearpage\selectlanguage{english}\fancyhead[L]{\small DISQUISITIONES GENERALES}
\SourceLeaf{134}
\begin{center}
DISQUISITIONES GENERALES

\medskip
CIRCA SERIEM INFINITAM
\[
\begin{aligned}&1+\frac{\alpha\beta}{1\mathbin{.}\gamma}x\\
&{}+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\mathbin{.}2\mathbin{.}\gamma(\gamma+1)}xx\\
&{}+\frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\mathbin{.}2\mathbin{.}3\mathbin{.}\gamma(\gamma+1)(\gamma+2)}x^3+\mathrm{etc.}
\end{aligned}
\]
PARS PRIOR.

\medskip
\rule{0.13\linewidth}{0.4pt}

\medskip
\textit{INTRODUCTIO.}

\end{center}
\SixthArticle{1}
Series, quam in hac commentatione perscrutari suscipimus, tamquam functio
quatuor quantitatum $\alpha,\beta,\gamma,x$ spectari potest, quas ipsius \textit{elementa} vocabimus,
ordine suo elementum primum $\alpha$, secundum $\beta$, tertium $\gamma$, quartum $x$ distinguentes. Manifesto elementum primum cum secundo permutare licet: quodsi itaque brevitatis caussa seriem nostram hoc signo $F(\alpha,\beta,\gamma,x)$ denotamus, habebimus $F(\beta,\alpha,\gamma,x)=F(\alpha,\beta,\gamma,x)$.

\SixthArticle{2}
Tribuendo elementis $\alpha,\beta,\gamma$ valores determinatos, series nostra in functionem unicae variabilis $x$ transit, quae manifesto post terminum $1-\alpha^{\mathrm{tum}}$ vel
$1-\beta^{\mathrm{tum}}$ abrumpitur, si $\alpha-1$ vel $\beta-1$ est numerus integer negativus, in casibus reliquis vero in infinitum excurrit. In casu priori series exhibet functionem
algebraicam rationalem, in posteriori autem plerumque functionem transcendentem. Elementum tertium $\gamma$ debet esse neque numerus negativus integer neque
$=0$, ne ad terminos infinite magnos delabamur.
\SourceLeaf{135}
\SixthArticle{3}
Co\"efficientes potestatum $x^m$, $x^{m+1}$ in serie nostra sunt ut
\[
1+\frac{\gamma+1}{m}+\frac{\gamma}{mm}:1+\frac{\alpha+\beta}{m}+\frac{\alpha\beta}{mm}
\]
adeoque ad rationem aequalitatis eo magis accedunt, quo maior assumitur $m$. Si
itaque etiam elemento quarto $x$ valor determinatus tribuitur, ab huius indole
convergentia seu divergentia pendebit. Quoties scilicet ipsi $x$ tribuitur valor realis, positivus seu negativus, unitate minor, series certo, si non statim ab initio,
tamen post certum intervallum, convergens erit, atque ad summam finitam ex
asse determinatam perducet. Idem eveniet per valorem imaginarium ipsius $x$
formae $a+b\BareRoot{-1}$, quoties $aa+bb<1$. Contra pro valore ipsius $x$ reali unitateque maiori, vel pro imaginario formae $a+b\BareRoot{-1}$, quoties $aa+bb>1$, series si non statim tamen post certum intervallum necessario divergens erit, ita ut
de ipsius \textit{summa} sermo esse nequeat. Denique pro valore $x=1$ (seu generalius
pro valore formae $a+b\BareRoot{-1}$, quoties $aa+bb=1$) seriei convergentia seu divergentia ab ipsarum $\alpha,\beta,\gamma$ indole pendebit, de qua, atque in specie de summa
seriei pro $x=1$, in Sect. tertia loquemur.

Patet itaque, quatenus functio nostra tamquam summa seriei definita sit,
disquisitionem natura sua restrictam esse ad casus eos, ubi series revera convergat, adeoque quaestionem ineptam esse, quinam sit valor seriei pro valore ipsius
$x$ unitate maiori. Infra autem, inde a Sectione quarta, functionem nostram altiori principio superstruemus, quod applicationem generalissimam patiatur.

\SixthArticle{4}
Differentiatio seriei nostrae, considerando solum elementum quartum $x$
tamquam variabile, ad functionem similem perducit, quum manifesto habeatur
\[
\frac{\mathrm{d}F(\alpha,\beta,\gamma,x)}{\mathrm{d}x}
=\frac{\alpha\beta}{\gamma}F(\alpha+1,\beta+1,\gamma+1,x)
\]
Idem valet de differentiationibus repetitis.

\SixthArticle{5}
Operae pretium erit, quasdam functiones, quas ad seriem nostram reducere
licet, quarumque usus in tota analysi est frequentissimus, hic apponere.
\SourceLeaf{136}
\[
\begin{array}{rl}
\mathrm{I.}&(t+u)^n=t^nF(-n,\beta,\beta,-\frac{u}{t})
\end{array}
\]
ubi elementum $\beta$ est arbitrarium.
\[
\begin{array}{rl}
\mathrm{II.}&(t+u)^n+(t-u)^n=2t^nF(-\frac{1}{2}n,-\frac{1}{2}n+\frac{1}{2},\frac{1}{2},\frac{uu}{tt})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{III.}&(t+u)^n+t^n=2t^nF(-n,\omega,2\omega,-\frac{u}{t})
\end{array}
\]
denotante $\omega$ quantitatem infinite parvam.
\[
\begin{array}{rl}
\mathrm{IV.}&(t+u)^n-(t-u)^n=2nt^{n-1}uF(-\frac{1}{2}n+\frac{1}{2},-\frac{1}{2}n+1,\frac{3}{2},\frac{uu}{tt})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{V.}&(t+u)^n-t^n=nt^{n-1}uF(1-n,1.\ 2,-\frac{u}{t})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{VI.}&\log(1+t)=tF(1,1,2,-t)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{VII.}&\log\frac{1+t}{1-t}=2tF(\frac{1}{2},1,\frac{3}{2},tt)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{VIII.}&e^t=F(1,k,1,\frac{t}{k})=1+tF(1,k,2,\frac{t}{k})=1+t+\frac{1}{2}ttF(1,k,3,\frac{t}{k})\ \mbox{etc.}
\end{array}
\]
denotante $e$ basin logarithmorum hyperbolicorum, $k$ numerum infinite magnum.
\[
\begin{array}{rl}
\mathrm{IX.}&e^t+e^{-t}=2F(k,k^{\prime},\frac{1}{2},\frac{tt}{4kk^{\prime}})
\end{array}
\]
denotantibus $k$, $k^{\prime}$ numeros infinite magnos.
\[
\begin{array}{rl}
\mathrm{X.}&e^t-e^{-t}=2tF(k,k^{\prime},\frac{3}{2},\frac{tt}{4kk^{\prime}})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XI.}&\sin t=tF(k,k^{\prime},\frac{3}{2},-\frac{tt}{4kk^{\prime}})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XII.}&\cos t=F(k,k^{\prime},\frac{1}{2},-\frac{tt}{4kk^{\prime}})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XIII.}&t=\sin t.\ F(\frac{1}{2},\frac{1}{2},\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XIV.}&t=\sin t.\ \cos t.\ F(1,1,\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XV.}&t=\mathrm{tang}\,t.\ F(\frac{1}{2},1,\frac{3}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XVI.}&\sin nt=n\sin t.\ F(\frac{1}{2}n+\frac{1}{2},-\frac{1}{2}n+\frac{1}{2},\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XVII.}&\sin nt=n\sin t.\ \cos t.\ F(\frac{1}{2}n+1,-\frac{1}{2}n+1,\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XVIII.}&\sin nt=n\sin t.\ \cos t^{n-1}F(-\frac{1}{2}n+1,-\frac{1}{2}n+\frac{1}{2},\frac{3}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XIX.}&\sin nt=n\sin t.\ \cos t^{-n-1}F(\frac{1}{2}n+1,\frac{1}{2}n+\frac{1}{2},\frac{3}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XX.}&\cos nt=F(\frac{1}{2}n,-\frac{1}{2}n,\frac{1}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XXI.}&\cos nt=\cos t.\ F(\frac{1}{2}n+\frac{1}{2},-\frac{1}{2}n+\frac{1}{2},\frac{1}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XXII.}&\cos nt=\cos t^nF(-\frac{1}{2}n,-\frac{1}{2}n+\frac{1}{2},\frac{1}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XXIII.}&\cos nt=\cos t^{-n}F(\frac{1}{2}n+\frac{1}{2},\frac{1}{2}n,\frac{1}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\SourceLeaf{137}
\SixthArticle{6}
Functiones praecedentes sunt algebraicae atque transcendentes a logarithmis circuloque pendentes. Neutiquam vero \textit{harum} caussa disquisitionem nostram
\textit{generalem} suscipimus, sed potius in gratiam theoriae functionum transcendentium altiorum promovendae, quarum genus amplissimum series nostra complectitur. Huc, inter infinita alia, pertinent co\"efficientes ex evolutione functionis
$(aa+bb-2ab\cos\varphi)^{-n}$ in seriem secundum cosinus angulorum $\varphi$, $2\varphi$, $3\varphi$ etc.
progredientem orti, de quibus \textit{in specie} alia occasione fusius agemus. Ad formam
seriei nostrae autem illi co\"efficientes pluribus modis reduci possunt. Scilicet statuendo
\[
(aa+bb-2ab\cos\varphi)^{-n}=\Omega=A+2A^{\prime}\cos\varphi+2A^{\prime\prime}\cos2\varphi+2A^{\prime\prime\prime}\cos3\varphi+\mbox{etc.}
\]
habemus \textit{primo}
\[
\begin{array}{rl}
A&=a^{-2n}F(n,n,1,\frac{bb}{aa})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=na^{-2n-1}bF(n,n+1,2,\frac{bb}{aa})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}a^{-2n-2}bbF(n,n+2,3,\frac{bb}{aa})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}a^{-2n-3}b^3F(n,n+3,4.\ \frac{bb}{aa})
\end{array}
\]
\begin{center}etc.\end{center}
Si enim $aa+bb-2ab\cos\varphi$ consideratur tamquam productum ex $a-br$ in
$a-br^{-1}$ (designante $r$ quantitatem $\cos\varphi+\sin\varphi.\BareRoot{-1}$), fit $\Omega$ aequalis producto
\[
\begin{array}{rl}
\mbox{ex}&a^{-2n}
\end{array}
\]
\[
\begin{array}{rl}
\mbox{in}&1+n\frac{br}{a}+\frac{n(n+1)}{1\mathbin{.}2}.\ \frac{bbrr}{aa}+\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}.\ \frac{b^3r^3}{a^3}+\mbox{etc.}
\end{array}
\]
\[
\begin{array}{rl}
\mbox{in}&1+n\frac{br^{-1}}{a}+\frac{n(n+1)}{1\mathbin{.}2}.\ \frac{bbr^{-2}}{aa}+\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}.\ \frac{b^3r^{-3}}{a^3}+\mbox{etc.}
\end{array}
\]
Quod productum quum identicum esse debeat cum
\[
A+A^{\prime}(r+r^{-1})+A^{\prime\prime}(rr+r^{-2})+A^{\prime\prime\prime}(r^3+r^{-3})
\]
valores supra dati sponte prodeunt.

Porro habemus \textit{secundo}
\SourceLeaf{138}
\[
\begin{array}{rl}
A&=(aa+bb)^{-n}F(\frac12 n,\frac12 n+\frac12 .\,1,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=n(aa+bb)^{-n-1}abF(\frac12 n+\frac12,\frac12 n+1,2,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}(aa+bb)^{-n-2}aabbF(\frac12 n+1,\frac12 n+\frac32,3,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}(aa+bb)^{-n-3}a^3b^3F(\frac12 n+\frac32,\frac12 n+2,4,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\begin{center}etc.\end{center}
qui valores facile deducuntur ex
\[
\Omega(aa+bb)^n=1+n(r+r^{-1})\frac{ab}{aa+bb}+\frac{n(n+1)}{1\mathbin{.}2}(r+r^{-1})^2\frac{aabb}{(aa+bb)^2}+\mathrm{etc.}
\]
\textit{Tertio} fit
\[
\begin{array}{rl}
A&=(a+b)^{-2n}F(n,\frac12,1,\frac{4ab}{(a+b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=n(a+b)^{-2n-2}abF(n+1,\frac32,3,\frac{4ab}{(a+b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}(a+b)^{-2n-4}aabbF(n+2,\frac52,5,\frac{4ab}{(a+b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}(a+b)^{-2n-6}a^3b^3F(n+3,\frac72,7,\frac{4ab}{(a+b)^2})
\end{array}
\]
\begin{center}etc.\end{center}
Denique fit \textit{quarto}
\[
\begin{array}{rl}
A&=(a-b)^{-2n}F(n,\frac12,1,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=n(a-b)^{-2n-2}abF(n+1,\frac32,3,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}(a-b)^{-2n-4}aabbF(n+2,\frac52,5,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}(a-b)^{2n-6}a^3b^3F(n+3,\frac72,7,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\begin{center}etc.\end{center}
Valores illi atque hi facile eruuntur ex
\[
\begin{array}{rl}
\Omega(a+b)^{2n}&=(1-\frac{4ab\cos\frac12\varphi^2}{(a+b)^2})^{-n}
\end{array}
\]
\[
\begin{array}{rl}
&=1+n\frac{ab}{(a+b)^2}(r^{\frac12}+r^{-\frac12})^2+\frac{n(n+1)}{1\mathbin{.}2}\mathbin{.}\frac{aabb}{(a+b)^4}(r^{\frac12}+r^{-\frac12})^4+\mathrm{etc.}
\end{array}
\]
\[
\begin{array}{rl}
\Omega(a-b)^{2n}&=(1+\frac{4ab\sin\frac12\varphi^2}{(a-b)^2})^{-n}
\end{array}
\]
\[
\begin{array}{rl}
&=1+n\frac{ab}{(a-b)^2}(r^{\frac12}-r^{-\frac12})^2+\frac{n(n+1)}{1\mathbin{.}2}\mathbin{.}\frac{aabb}{(a-b)^4}(r^{\frac12}-r^{-\frac12})^4+\mathrm{etc.}
\end{array}
\]
\begin{center}\rule{.23\linewidth}{.4pt}\end{center}
\SourceLeaf{139}
\begin{center}\textit{SECTIO PRIMA.}\\[4pt]
\textit{Relationes inter functiones contiguas:}\end{center}
\SixthArticle{7}
\textit{Functionem} ipsi $F(\alpha,\beta,\gamma,x)$ \textit{contiguam} vocamus, quae ex illa oritur, dum
elementum primum, secundum, vel tertium unitate vel augetur vel diminuitur,
manentibus tribus reliquis elementis. Functio itaque primaria $F(\alpha,\beta,\gamma,x)$ sex
contiguas suppeditat, inter quarum binas ipsamque primariam aequatio persimplex linearis datur. Has aequationes, numero quindecim, hic in conspectum
producimus, brevitatis gratia elementum quartum quod semper subintelligitur $=x$
omittentes, functionemque primariam simpliciter per $F$ denotantes.
\[
\begin{array}{rcl}
{[1]}&0=&(\gamma-2\alpha-(\beta-\alpha)x)F+\alpha(1-x)F(\alpha+1,\beta,\gamma)\\
&&{}-(\gamma-\alpha)F(\alpha-1,\beta,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[2]}&0=&(\beta-\alpha)F+\alpha F(\alpha+1,\beta,\gamma)-\beta F(\alpha,\beta+1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[3]}&0=&(\gamma-\alpha-\beta)F+\alpha(1-x)F(\alpha+1,\beta,\gamma)-(\gamma-\beta)F(\alpha,\beta-1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[4]}&0=&\gamma(\alpha-(\gamma-\beta)x)F-\alpha\gamma(1-x)F(\alpha+1,\beta,\gamma)\\
&&{}+(\gamma-\alpha)(\gamma-\beta)xF(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[5]}&0=&(\gamma-\alpha-1)F+\alpha F(\alpha+1,\beta,\gamma)-(\gamma-1)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[6]}&0=&(\gamma-\alpha-\beta)F-(\gamma-\alpha)F(\alpha-1,\beta,\gamma)+\beta(1-x)F(\alpha,\beta+1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[7]}&0=&(\beta-\alpha)(1-x)F-(\gamma-\alpha)F(\alpha-1,\beta,\gamma)+(\gamma-\beta)F(\alpha,\beta-1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[8]}&0=&\gamma(1-x)F-\gamma F(\alpha-1,\beta,\gamma)+(\gamma-\beta)xF(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[9]}&0=&(\alpha-1-(\gamma-\beta-1)x)F+(\gamma-\alpha)F(\alpha-1,\beta,\gamma)\\
&&{}-(\gamma-1)(1-x)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[10]}&0=&(\gamma-2\beta+(\beta-\alpha)x)F+\beta(1-x)F(\alpha,\beta+1,\gamma)\\
&&{}-(\gamma-\beta)F(\alpha,\beta-1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[11]}&0=&\gamma(\beta-(\gamma-\alpha)x)F-\beta\gamma(1-x)F(\alpha,\beta+1,\gamma)\\
&&{}-(\gamma-\alpha)(\gamma-\beta)F(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[12]}&0=&(\gamma-\beta-1)F+\beta F(\alpha,\beta+1,\gamma)-(\gamma-1)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[13]}&0=&\gamma(1-x)F-\gamma F(\alpha,\beta-1,\gamma)+(\gamma-\alpha)xF(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[14]}&0=&(\beta-1-(\gamma-\alpha-1)x)F+(\gamma-\beta)F(\alpha,\beta-1,\gamma)\\
&&{}-(\gamma-1)(1-x)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[15]}&0=&\gamma(\gamma-1-(2\gamma-\alpha-\beta-1)x)F\\
&&{}+(\gamma-\alpha)(\gamma-\beta)xF(\alpha,\beta,\gamma+1)\\
&&{}-\gamma(\gamma-1)(1-x)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\SixthArticle{8}
Ecce iam demonstrationem harum formularum. Statuendo
\[
\frac{(\alpha+1)(\alpha+2)\mathinner{.\,.\,.}(\alpha+m-1)\beta(\beta+1)\mathinner{.\,.\,.\,.\,.}(\beta+m-2)}{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}m\mathbin{.}\gamma(\gamma+1)\mathinner{.\,.\,.\,.\,.}(\gamma+m-1)}=M
\]
\SourceLeaf{140}
erit. co\"efficiens potestatis $x^m$
\[
\begin{array}{lll}
\mbox{in }F&.\quad.\quad.\quad.\quad.\quad.&\alpha(\beta+m-1)M\\
\mbox{in }F(\alpha,\beta-1,\gamma)&.\quad.&\alpha(\beta-1)M\\
\mbox{in }F(\alpha+1,\beta,\gamma)&.\quad.&(\alpha+m)(\beta+m-1)M\\
\mbox{in }F(\alpha,\beta,\gamma-1)&.\quad.&\frac{\alpha(\beta+m-1)(\gamma+m-1)M}{\gamma-1}
\end{array}
\]
co\"efficiens autem potestatis $x^{m-1}$ in $F(\alpha+1,\beta,\gamma)$, seu co\"efficiens potestatis $x^m$
in $xF(\alpha+1,\beta,\gamma)$
\[
=m(\gamma+m-1)M
\]
Hinc statim demanat veritas formularum 5 et 3; permutando $\alpha$ cum $\beta$, oritur
ex 5 formula 12, atque ex his duabus per eliminationem 2. Perinde per eandem permutationem ex 3 oritur 6; ex 6 et 12 combinatis oritur 9, hinc per
permutationem 14, quibus combinatis habetur 7; denique ex 2 et 6 eruitur 1,
atque hinc permutando 10. Formula 8 simili modo ut supra formulae 5 et 3,
e consideratione co\"efficientium derivari potest (eodemque modo, si placeret, \textit{omnes}
15 formulae erui possent), vel elegantius ex iam notis sequenti modo. Mutando
in formula 5 elementum $\alpha$ in $\alpha-1$, atque $\gamma$ in $\gamma+1$, prodit
\[
0=(\gamma-\alpha+1)F(\alpha-1,\beta,\gamma+1)+(\alpha-1)F(\alpha,\beta,\gamma+1)-\gamma F(\alpha-1,\beta,\gamma)
\]
Mutando vero in formula 9 tantummodo $\gamma$ in $\gamma+1$, fit
\[
\begin{aligned}0={}&(\alpha-1-(\gamma-\beta)x)F(\alpha,\beta,\gamma+1)\\
&{}+(\gamma-\alpha+1)F(\alpha-1,\beta,\gamma+1)-\gamma(1-x)F(\alpha,\beta,\gamma)\end{aligned}
\]
E subtractione harum formularum statim oritur 8, atque hinc per permutationem 13. Ex 1 et 8 prodit 4, hincque permutando 11. Denique ex 8 et 9
deducitur 15.
\SixthArticle{9}
Si $\alpha^{\prime}-\alpha$, $\beta^{\prime}-\beta$, $\gamma^{\prime}-\gamma$, nec non $\alpha^{\prime\prime}-\alpha$, $\beta^{\prime\prime}-\beta$, $\gamma^{\prime\prime}-\gamma$ sunt numeri integri (positivi seu negativi), a functione $F(\alpha,\beta,\gamma)$ ad functionem $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$,
et perinde ab hac usque ad functionem $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$ transire licet per seriem similium functionum, ita ut quaelibet contigua sit antecedenti et consequenti, mutando scilicet primo elementum unum e.g. $\alpha$ continuo unitate, donec a $F(\alpha,\beta,\gamma)$
perventum sit ad $F(\alpha^{\prime},\beta,\gamma)$, dein mutando elementum secundum, donec perven\SourceLeaf{141}%
tum sit ad $F(\alpha^{\prime},\beta^{\prime},\gamma)$, denique mutando elementum tertium, donec perventum sit
ad $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$, et perinde ab hac usque ad $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$. Quum itaque per art. 7
habeantur aequationes lineares inter functionem primam, secundam atque tertiam,
et generaliter inter ternas quascunque consequentes huius seriei, facile perspicitur, hinc per eliminationem deduci posse aequationem linearem inter functiones
$F(\alpha,\beta,\gamma)$, $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$, $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$, ita ut generaliter loquendo e duabus functionibus, quarum tria elementa prima numeris integris differunt, quamlibet aliam
functionem eadem proprietate gaudentem derivare liceat, siquidem elementum
quartum idem maneat. Ceterum hic nobis sufficit, hanc veritatem insignem generaliter stabilivisse, neque hic compendiis immoramur, per quae operationes ad
hunc finem necessariae quam brevissimae reddantur.
\SixthArticle{10}
Propositae sint e. g. functiones
\[
F(\alpha,\beta,\gamma),\ F(\alpha+1,\beta+1,\gamma+1),\ F(\alpha+2,\beta+2,\gamma+2)
\]
inter quas aequationem linearem invenire oporteat. Iungamus ipsas per functiones contiguas sequenti modo:
\[
\begin{array}{rl}
F(\alpha,\varbeta,\gamma)&=F
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta,\gamma)&=F^{\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta+1,\gamma)&=F^{\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta+1,\gamma+1)&=F^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+1,\gamma+1)&=F^{\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+2,\gamma+1)&=F^{\prime\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+2,\gamma+2)&=F^{\prime\prime\prime\prime\prime\prime}
\end{array}
\]
Habemus itaque quinque aequationes lineares (e formulis 6, 13, 5 art. 7):
\[
\begin{array}{rcl}
\mathrm{I.}&0=&(\gamma-\alpha-1)F-(\gamma-\alpha-1-\varbeta)F^{\prime}-\varbeta(1-x)F^{\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{II.}&0=&\gamma F^{\prime}-\gamma(1-x)F^{\prime\prime}-(\gamma-\alpha-1)xF^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{III.}&0=&\gamma F^{\prime\prime}-(\gamma-\alpha-1)F^{\prime\prime\prime}-(\alpha+1)F^{\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{IV.}&0=&(\gamma-\alpha-1)F^{\prime\prime\prime}-(\gamma-\alpha-2-\varbeta)F^{\prime\prime\prime\prime}-(\varbeta+1)(1-x)F^{\prime\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{V.}&0=&(\gamma+1)F^{\prime\prime\prime\prime}-(\gamma+1)(1-x)F^{\prime\prime\prime\prime\prime}-(\gamma-\alpha-1)xF^{\prime\prime\prime\prime\prime\prime}
\end{array}
\]
Ex I et II prodit, eliminando $F^{\prime}$

\SourceLeaf{142}
\[
\mathrm{VI.}\quad 0=\gamma F-\gamma(1-x)F^{\prime\prime}-(\gamma-\alpha-\varbeta-1)xF^{\prime\prime\prime}
\]
Hinc atque ex III, eliminando $F^{\prime\prime}$
\[
\mathrm{VII.}\quad 0=\gamma F-(\gamma-\alpha-1-\varbeta x)F^{\prime\prime\prime}-(\alpha+1)(1-x)F^{\prime\prime\prime\prime}
\]
Porro ex IV atque V, eliminando $F^{\prime\prime\prime\prime\prime}$
\[
\mathrm{VIII.}\quad 0=(\gamma+1)F^{\prime\prime\prime}-(\gamma+1)F^{\prime\prime\prime\prime}+(\varbeta+1)xF^{\prime\prime\prime\prime\prime\prime}
\]
Hinc atque ex VII, eliminando $F^{\prime\prime\prime\prime}$,
\[
\begin{aligned}&\mathrm{IX.}\quad 0=\gamma(\gamma+1)F\\&{}-(\gamma+1)(\gamma-(\alpha+\varbeta+1)x)F^{\prime\prime\prime}\\&{}-(\alpha+1)(\varbeta+1)x(1-x)F^{\prime\prime\prime\prime\prime\prime}\end{aligned}
\]
\SixthArticle{11}
Si omnes relationes inter ternas functiones $F(\alpha,\beta,\gamma)$, $F(\alpha+\lambda,\beta+\mu,\gamma+\nu)$, $F(\alpha+\lambda^{\prime},\beta+\mu^{\prime},\gamma+\nu^{\prime})$, in quibus $\lambda,\mu,\nu,\lambda^{\prime},\mu^{\prime},\nu^{\prime}$ vel $=0$ vel $=+1$ vel $=-1$, exhaurire vellemus, formularum multitudo usque ad 325 ascenderet. Haud inutilis foret talis collectio, saltem simpliciorum ex his formulis: hoc vero loco sufficiat, paucas tantummodo apposuisse, quas vel ex formulis art.\ 7, vel si magis placet, simili modo ut duae priores ex illis in art.\ 8 erutae sunt, quivis nullo negotio sibi demonstrare poterit.
\[
\begin{aligned}&[16]\quad F(\alpha,\beta,\gamma)-F(\alpha,\beta,\gamma-1)\\&{}=-\frac{\alpha\beta x}{\gamma(\gamma-1)}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[17]\quad F(\alpha,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{\alpha x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[18]\quad F(\alpha+1,\beta,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{\beta x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[19]\quad F(\alpha,\beta+1,\gamma+1)-F(\alpha,\beta,\gamma)\\&{}=\frac{\alpha(\gamma-\beta)x}{\gamma(\gamma+1)}F(\alpha+1,\beta+1,\gamma+2)
\end{aligned}
\]
\[
\begin{aligned}&[20]\quad F(\alpha+1,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\&{}=\frac{\beta(\gamma-\alpha)x}{\gamma(\gamma+1)}F(\alpha+1,\beta+1,\gamma+2)
\end{aligned}
\]
\[
\begin{aligned}&[21]\quad F(\alpha-1,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{(\alpha-\beta-1)x}{\gamma}F(\alpha,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[22]\quad F(\alpha+1,\beta-1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{(\beta-\alpha-1)x}{\gamma}F(\alpha+1,\beta,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[23]\quad F(\alpha-1,\beta+1,\gamma)-F(\alpha+1,\beta-1,\gamma)\\&{}=\frac{(\alpha-\beta)x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\SourceLeaf{143}
\par\Needspace{9\baselineskip}\pdfbookmark[1]{Fractiones continuae}{orig-sixth-section-2}\begin{center}\textbf{\textit{SECTIO SECUNDA.}}\\[6pt]\textbf{\textit{Fractiones continuae.}}\end{center}
\SixthArticle{12}
Designando
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}\quad\hbox{per}\quad G(\alpha,\beta,\gamma,x)
\]
fit
\[
\frac{F(\alpha+1,\beta,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}=\frac{F(\beta,\alpha+1,\gamma+1,x)}{F(\beta,\alpha,\gamma,x)}=G(\beta,\alpha,\gamma,x)
\]
et proin, dividendo aequationem 19 per $F(\alpha,\beta+1,\gamma+1,x)$,
\[
1-\frac{1}{G(\alpha,\beta,\gamma,x)}=\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,G(\beta+1,\alpha,\gamma+1,x)
\]
sive
\[
[24]\qquad G(\alpha,\beta,\gamma,x)=\cfrac{1}{1-\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,G(\beta+1,\alpha,\gamma+1,x)}
\]
et quum perinde fiat
\[
G(\beta+1,\alpha,\gamma+1,x)=\cfrac{1}{1-\frac{(\beta+1)(\gamma+1-\alpha)}{(\gamma+1)(\gamma+2)}x\,G(\alpha+1,\beta+1,\gamma+2,x)}
\]
etc., resultabit pro $G(\alpha,\beta,\gamma,x)$ fractio continua
\[
[25]\qquad\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\cfrac{ax}{1-\cfrac{bx}{1-\cfrac{cx}{1-\cfrac{dx}{1-\hbox{etc.}}}}}}
\]
ubi
\[
\begin{array}{ll}
a=\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}&b=\frac{(\beta+1)(\gamma+1-\alpha)}{(\gamma+1)(\gamma+2)}\\[6pt]
c=\frac{(\alpha+1)(\gamma+1-\beta)}{(\gamma+2)(\gamma+3)}&d=\frac{(\beta+2)(\gamma+2-\alpha)}{(\gamma+3)(\gamma+4)}\\[6pt]
e=\frac{(\alpha+2)(\gamma+2-\beta)}{(\gamma+4)(\gamma+5)}&f=\frac{(\beta+3)(\gamma+3-\alpha)}{(\gamma+5)(\gamma+6)}
\end{array}
\]
etc., cuius lex progressionis obvia est.

Porro ex aequationibus 17, 18, 21, 22 sequitur
\SourceLeaf{144}
\[
\begin{array}{rl}
[26]&\frac{F(\alpha,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{\alpha x}{\gamma}G(\beta+1,\alpha,\gamma,x)}\\[12pt]
[27]&\frac{F(\alpha+1,\beta,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{\beta x}{\gamma}G(\alpha+1,\beta,\gamma,x)}\\[12pt]
[28]&\frac{F(\alpha-1,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{(\alpha-\beta-1)x}{\gamma}G(\beta+1,\alpha-1,\gamma,x)}\\[12pt]
[29]&\frac{F(\alpha+1,\beta-1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{(\beta-\alpha-1)x}{\gamma}G(\alpha+1,\beta-1,\gamma,x)}
\end{array}
\]
unde, substitutis pro functione $G$ eius valoribus in fractionibus continuis, totidem fractiones continuae novae prodeunt.

Ceterum sponte patet, fractionem continuam in formula 25 abrumpi, si e numeris $\alpha,\beta,\gamma-\alpha,\gamma-\beta$ aliquis fuerit integer negativus, alioquin vero in infinitum excurrere.
\SixthArticle{13}
Fractiones continuae in art.\ praec.\ erutae maximi sunt momenti, asserique potest, vix ullas fractiones continuas secundum legem obviam progredientes ab analystis hactenus erutas esse, quae sub nostris tamquam casus speciales non sint contentae. Imprimis memorabilis est casus is, ubi in formula 25 statuitur $\beta=0$, unde $F(\alpha,\beta,\gamma,x)=1$, adeoque, scribendo $\gamma-1$ pro $\gamma$
\[
\begin{aligned}
{}[30]\quad F(\alpha,1,\gamma)&=1+\frac{\alpha}{\gamma}x+\frac{\alpha(\alpha+1)}{\gamma(\gamma+1)}xx\\&{}+\frac{\alpha(\alpha+1)(\alpha+2)}{\gamma(\gamma+1)(\gamma+2)}x^3+\hbox{etc.}\\[9pt]
&=\cfrac{1}{1-\cfrac{ax}{1-\cfrac{bx}{1-\cfrac{cx}{1-\cfrac{dx}{1-\hbox{etc.}}}}}}
\end{aligned}
\]
ubi
\[
\begin{array}{ll}
a=\frac{\alpha}{\gamma}&b=\frac{\gamma-\alpha}{\gamma(\gamma+1)}\\[6pt]
c=\frac{(\alpha+1)\gamma}{(\gamma+1)(\gamma+2)}&d=\frac{2(\gamma+1-\alpha)}{(\gamma+2)(\gamma+3)}\\[6pt]
e=\frac{(\alpha+2)(\gamma+1)}{(\gamma+3)(\gamma+4)}&f=\frac{3(\gamma+2-\alpha)}{(\gamma+4)(\gamma+5)}
\end{array}
\]
\begin{center}etc.\end{center}
\SourceLeaf{145}
\SixthArticle{14}

Operae pretium erit, quosdam casus speciales huc adscripsisse. Ex formula I art. 5 sequitur, statuendo $t=1$, $\beta=1$
\[
[31]\qquad
(1+u)^n=
\cfrac{1}{1-\cfrac{nu}{1+\cfrac{\frac{n+1}{2}u}{1-\cfrac{\frac{n-1}{2\cdot3}u}{1+\cfrac{\frac{2(n+2)}{3\cdot4}u}{1-\cfrac{\frac{2(n-2)}{4\cdot5}u}{1+\mathrm{etc.}}}}}}}
\]

E formulis VI, VII art. 5 sequitur
\[
[32]\qquad
\log(1+t)=
\cfrac{t}{1+\cfrac{\frac12t}{1+\cfrac{\frac16t}{1+\cfrac{\frac26t}{1+\cfrac{\frac2{10}t}{1+\cfrac{\frac3{10}t}{1+\cfrac{\frac3{14}t}{1+\mathrm{etc.}}}}}}}}
\]
\[
[33]\qquad
\log\cfrac{1+t}{1-t}=
\cfrac{2t}{1-\cfrac{\frac13tt}{1-\cfrac{\frac{2\cdot2}{3\cdot5}tt}{1-\cfrac{\frac{3\cdot3}{5\cdot7}tt}{1-\cfrac{\frac{4\cdot4}{7\cdot9}tt}{1-\mathrm{etc.}}}}}}
\]
Mutando hic signa $-$ in $+$ prodit fractio continua pro arc. tang $t$.
\par
Porro habemus
\[
[34]\qquad
e^t=
\cfrac{1}{1-\cfrac{t}{1+\cfrac{\frac13t}{1-\cfrac{\frac16t}{1+\cfrac{\frac16t}{1-\cfrac{\frac1{10}t}{1+\cfrac{\frac1{10}t}{1-\mathrm{etc.}}}}}}}}
\]
\SourceLeaf{146}
\[
[35]\qquad
t=
\cfrac{\sin t\cos t}{1-\cfrac{\frac{1\cdot2}{1\cdot3}\sin t^2}{1-\cfrac{\frac{1\cdot2}{3\cdot5}\sin t^2}{1-\cfrac{\frac{3\cdot4}{5\cdot7}\sin t^2}{1-\cfrac{\frac{3\cdot4}{7\cdot9}\sin t^2}{1-\cfrac{\frac{5\cdot6}{9\cdot11}\sin t^2}{1-\mathrm{etc.}}}}}}}
\]

Statuendo $\alpha=3$, $\gamma=\frac52$, e formula 30 sponte sequitur fractio continua in \textit{Theoria motus corporum coelestium} art. 90 proposita. Ibidem duae aliae fractiones continuae prolatae sunt, quarum evolutionem hacce occasione supplere visum est. Statuendo
\[
Q=1-\cfrac{\frac{5\cdot8}{7\cdot9}x}{1-\cfrac{\frac{1\cdot4}{9\cdot11}x}{1-\frac{7\cdot10}{11\cdot13}x\ \mathrm{etc.}}}
\]
fit l. c. $\displaystyle x-\xi=\cfrac{x}{1+\frac{2x}{35Q}}=\frac{xQ}{Q+\frac2{35}x}$, adeoque
\[
\xi=\frac{\frac2{35}xx}{Q+\frac2{35}x}
\]
quae est formula prior: posterior sequenti modo eruitur. Statuendo
\[
R=1-\cfrac{\frac{1\cdot4}{7\cdot9}x}{1-\cfrac{\frac{5\cdot8}{9\cdot11}x}{1-\cfrac{\frac{3\cdot6}{11\cdot13}x}{1-\frac{7\cdot10}{13\cdot15}x\ \mathrm{etc.}}}}
\]
erit per formulam 25
\[
\frac1R=G(\frac12,\frac32,\frac72,x),
\qquad\mbox{atque}\qquad
\frac1Q=G(\frac52,-\frac12,\frac72,x)
\]
Hinc
\SourceLeaf{147}
\[
\begin{array}{rcl}
RF(\frac12,\frac52,\frac92,x)&=&F(\frac12,\frac32,\frac72,x)\\[4pt]
QF(\frac52,\frac12,\frac92,x)&=&F(\frac52,-\frac12,\frac72,x)
\end{array}
\]
sive permutando elementum primum cum secundo
\[
QF(\frac12,\frac52,\frac92,x)=F(-\frac12,\frac52,\frac72,x)
\]
\par
Sed per aequationem 21 habemus
\[
F(-\frac12,\frac52,\frac72,x)-F(\frac12,\frac32,\frac72,x)
=-\frac47xF(\frac12,\frac52,\frac92,x)
\]
unde fit $Q=R-\frac47x$, quo valore in formula supra data substituto prodit
\[
\xi=\frac{\frac2{35}xx}{R-\frac{18}{35}x}
\]
quae est formula posterior.
\par
Statuendo in formula 30, $\alpha=\frac mn$, $x=-\gamma nt$, fit pro valore infinite magno ipsius $\gamma$
\[
\begin{aligned}
{}[36]\qquad F(\frac mn,1,\gamma,-\gamma nt)
&=1-mt+m(m+n)tt\\&{}-m(m+n)(m+2n)t^3+\mathrm{etc.}\\[8pt]
&=\displaystyle\cfrac{1}{1+\cfrac{mt}{1+\cfrac{nt}{1+\cfrac{(m+n)t}{1+\cfrac{2nt}{1+\cfrac{(m+2n)t}{1+3nt\ \mathrm{etc.}}}}}}}
\end{aligned}
\]
\begin{center}\rule{0.27\textwidth}{0.4pt}\end{center}
\par\Needspace{9\baselineskip}\pdfbookmark[1]{De summa seriei}{orig-sixth-section-3}\begin{center}
\textit{SECTIO TERTIA.}\\[6pt]
\textit{De summa seriei nostrae statuendo elementum quartum $=1$, ubi simul quaedam aliae functiones}\\
\textit{transscendentes discutiuntur.}\\[6pt]
\end{center}
\SixthArticle{15}

Quoties elementa $\alpha,\beta,\gamma$ omnia sunt quantitates positivae, omnes co\"efficientes potestatum elementi quarti $x$ positivi evadunt: quoties vero ex illis elementis unum alterumve negativum est, saltem inde ab aliqua potestate $x^m$ omnes co\"efficientes eodem signo affecti erunt, si modo $m$ accipitur maior quam valor absolutus elementi negativi maximi. Porro hinc sponte patet, seriei summam pro
\SourceLeaf{148}
$x=1$ finitam esse non posse, nisi co\"efficientes saltem post certum terminum in infinitum decrescant, vel, ut secundum morem analystarum loquamur, nisi co\"efficiens termini $x^{\infty}$ sit $=0$. Ostendemus autem, et quidem, in gratiam eorum, qui methodis rigorosis antiquorum geometrarum favent, omni rigore,

\textit{primo}, co\"efficientes (siquidem series non abrumpatur), in infinitum crescere, quoties fuerit $\alpha+\beta-\gamma-1$ quantitas positiva.

\textit{secundo}, co\"efficientes versus limitem finitum continuo convergere, quoties fuerit $\alpha+\beta-\gamma-1=0$.

\textit{tertio}, co\"efficientes in infinitum decrescere, quoties fuerit $\alpha+\beta-\gamma-1$ quantitas negativa.

\textit{quarto}, summam seriei nostrae pro $x=1$, non obstante convergentia in casu tertio, infinitam esse, quoties fuerit $\alpha+\beta-\gamma$ quantitas positiva vel $=0$.

\textit{quinto}, summam vero \textit{finitam} esse, quoties $\alpha+\beta-\gamma$ fuerit quantitas negativa.

\SixthArticle{16}
Hanc disquisitionem generalius adaptabimus seriei infinitae $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ etc. ita formatae, ut quotientes $\frac{M^{\prime}}{M},\frac{M^{\prime\prime}}{M^{\prime}},\frac{M^{\prime\prime\prime}}{M^{\prime\prime}}$ etc. resp. sint valores fractionis
\[
\frac{t^{\lambda}+At^{\lambda-1}+Bt^{\lambda-2}+Ct^{\lambda-3}+\mathrm{etc.}}
{t^{\lambda}+at^{\lambda-1}+bt^{\lambda-2}+ct^{\lambda-3}+\mathrm{etc.}}
\]
pro $t=m$, $t=m+1$, $t=m+2$ etc. Brevitatis caussa huius fractionis numeratorem per $P$, denominatorem per $p$ denotabimus: praeterea supponemus, $P,p$ non esse identicas, sive differentias $A-a,B-b,C-c$ etc. non omnes simul evanescere.

I. Quoties e differentiis $A-a,B-b,C-c$ etc. prima quae non evanescit est positiva, assignari poterit limes aliquis $l$, quem simulac egressus est valor ipsius $t$, valores functionum $P$ et $p$ certo semper evadent positivi, atque $P>p$. Manifestum est, hoc evenire, si pro $l$ accipiatur radix maxima realis aequationis $p(P-p)=0$; si vero haec aequatio nullas omnino radices reales habeat, proprietatem illam pro omnibus valoribus ipsius $t$ locum habere. Quapropter in serie $\frac{M^{\prime}}{M},\frac{M^{\prime\prime}}{M^{\prime}},\frac{M^{\prime\prime\prime}}{M^{\prime\prime}}$ etc. saltem post certum intervallum (si non ab initio) omnes termini erunt positivi atque maiores unitate; quodsi itaque nullus neque $=0$ neque infinite magnus evadit, perspicuum est,
\SourceLeaf{149}
\textit{seriem $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. si non ab initio tamen post certum intervallum omnes suos terminos eodem signo affectos continuoque crescentes habituram esse.}

Eadem ratione, si e differentiis $A-a,B-b,C-c$ etc. prima quae non evanescit est negativa, series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. si non ab initio tamen post certum intervallum omnes suos terminos eodem signo affectos continuoque decrescentes habebit.

II. Si iam co\"efficientes $A,a$ sunt inaequales, termini seriei $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. ultra omnes limites sive in infinitum vel crescent vel decrescent, prout differentia $A-a$ est positiva vel negativa: hoc ita demonstramus. Si $A-a$ est quantitas positiva, accipiatur numerus integer $h$ ita, ut fiat $h(A-a)>1$, statuaturque $\frac{M^h}{m}=N$, $\frac{M^{\prime h}}{m+1}=N^{\prime}$, $\frac{M^{\prime\prime h}}{m+2}=N^{\prime\prime}$, $\frac{M^{\prime\prime\prime h}}{m+3}=N^{\prime\prime\prime}$ etc., nec non $tP^h=Q$, $(t+1)p^h=q$. Tunc patet, $\frac{N^{\prime}}{N},\frac{N^{\prime\prime}}{N^{\prime}},\frac{N^{\prime\prime\prime}}{N^{\prime\prime}}$ etc. esse valores fractionis $\frac{Q}{q}$ ponendo $t=m$, $t=m+1$, $t=m+2$ etc., ipsas $Q,q$ vero esse functiones algebraicas formae huius
\[
\begin{array}{l}
Q=t^{\lambda h+1}+hAt^{\lambda h}+\mathrm{etc.}\\
q=t^{\lambda h+1}+(ha+1)t^{\lambda h}+\mathrm{etc.}
\end{array}
\]
Quare quum per hyp. differentia $hA-(ha+1)$ sit quantitas positiva, termini seriei $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ etc. si non ab initio tamen post certum intervallum continuo crescent (per \textsc{i}); hinc termini seriei $mN,(m+1)N^{\prime},(m+2)N^{\prime\prime}$, $(m+3)N^{\prime\prime\prime}$ etc. necessario ultra omnes limites crescent, et proin etiam termini seriei $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., quippe quorum potestates exponente $h$ illis sunt aequales. Q.~E.~P.

Si $A-a$ est quantitas negativa, accipere oportet integrum $h$ ita, ut $h(a-A)$ fiat maior quam $1$, unde per ratiocinia similia termini seriei
\[
mM^h,\quad (m+1)M^{\prime h},\quad (m+2)M^{\prime\prime h},\quad (m+3)M^{\prime\prime\prime h}\quad\mathrm{etc.}
\]
post certum intervallum continuo decrescent. Quamobrem termini seriei $M^h$, $M^{\prime h},M^{\prime\prime h}$ etc. adeoque etiam termini huius $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. necessario in infinitum decrescent. Q.~E.~S.

III. Si vero co\"efficientes primi $A,a$ sunt aequales, termini seriei $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ etc. versus limitem finitum continuo convergent, quod ita demonstramus. Supponamus primo, terminos seriei post certum intervallum continuo crescere, sive e differentiis $B-b,C-c$ etc. primam quae non evanescat
\SourceLeaf{150}
esse positivam. Sit $h$ integer talis, ut $h+b-B$ fiat quantitas positiva, statuamusque
\[
M\left(\frac{m}{m-1}\right)^h=N,\quad
M^{\prime}\left(\frac{m+1}{m}\right)^h=N^{\prime},\quad
M^{\prime\prime}\left(\frac{m+2}{m+1}\right)^h=N^{\prime\prime}\quad\mathrm{etc.}
\]
atque $(tt-1)^hP=Q,\ t^{2h}p=q$, ita ut $\frac{N^{\prime}}{N},\frac{N^{\prime\prime}}{N^{\prime}}$ etc. sint valores fractionis $\frac{Q}{q}$ ponendo $t=m,\ t=m+1$ etc. Quum itaque habeatur
\[
\begin{array}{l}
Q=t^{\lambda+2h}+At^{\lambda+2h-1}+(B-h)t^{\lambda+2h-2}\quad\mathrm{etc.}\\
q=t^{\lambda+2h}+At^{\lambda+2h-1}+bt^{\lambda+2h-2}\quad\mathrm{etc.}
\end{array}
\]
atque per hyp. $B-h-b$ sit quantitas negativa, termini seriei $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ etc. post certum saltem intervallum continuo decrescent, adeoque termini seriei $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., qui illis resp. semper sunt minores, dum continuo crescunt, tantummodo versus limitem finitum convergere possunt. Q.~E.~P.

Si termini seriei $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. post certum intervallum continuo decrescunt, accipere oportet pro $h$ integrum talem, ut $h+B-b$ sit quantitas positiva, evinceturque per ratiocinia prorsus similia, terminos seriei
\[
M\left(\frac{m-1}{m}\right)^h,\quad
M^{\prime}\left(\frac{m}{m+1}\right)^h,\quad
M^{\prime\prime}\left(\frac{m+1}{m+2}\right)^h\quad\mathrm{etc.}
\]
post certum intervallum continuo crescere, unde termini seriei $M,M^{\prime},M^{\prime\prime}$ etc., qui illis resp. semper sunt maiores, dum continuo decrescunt, necessario tantummodo versus limitem finitum decrescere possunt. Q.~E.~S.

IV. Denique quod attinet ad \textit{summam} seriei, cuius termini sunt $M,M^{\prime},$ $M^{\prime\prime},M^{\prime\prime\prime}$ etc., in casu eo, ubi hi in infinitum decrescunt, supponamus primo, $A-a$ cadere inter $0$ et $-1$, sive $A+1-a$ esse vel quantitatem positivam vel $=0$. Sit $h$ integer positivus, arbitrarius in casu eo, ubi $A+1-a$ est quantitas positiva, vel talis qui reddat quantitatem $h+m+A+B-b$ positivam in casu eo ubi $A+1-a=0$. Tunc erit
\[
\begin{array}{l}
P(t-(m+h-1))=t^{\lambda+1}+(A+1-m-h)t^\lambda\\\qquad{}+(B-A(m+h-1))t^{\lambda-1}\quad\mathrm{etc.}\\
p(t-(m+h))=t^{\lambda+1}+(a-m-h)t^\lambda\\\qquad{}+(b-a(m+h))t^{\lambda-1}\quad\mathrm{etc.}
\end{array}
\]
ubi vel $A+1-m-h-(a-m-h)$ erit quantitas positiva, vel, si haec fit $=0$, saltem $B-A(m+h-1)-(b-a(m+h))$ positiva erit. Hinc (per \textsc{i}) pro quantitate $t$ assignari poterit valor aliquis $l$, quem simulac transgressa est, valores fractionis $\frac{P(t-(m+h-1))}{p(t-(m+h))}$ semper fient positivi atque unitate maiores. Sit $n$ integer
\SourceLeaf{151}
maior quam $l$ simulque maior quam $h$, sintque termini seriei $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. qui respondent valoribus $t=m+n,\ t=m+n+1,\ t=m+n+2$ etc., hi $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ etc. Erunt itaque
\[
\frac{(n+1-h)N^{\prime}}{(n-h)N},\quad
\frac{(n+2-h)N^{\prime\prime}}{(n+1-h)N^{\prime}},\quad
\frac{(n+3-h)N^{\prime\prime\prime}}{(n+2-h)N^{\prime\prime}}\quad\mathrm{etc.}
\]
quantitates positivae unitate maiores, unde
\[
N^{\prime}>\frac{(n-h)N}{n+1-h},\quad
N^{\prime\prime}>\frac{(n-h)N}{n+2-h},\quad
N^{\prime\prime\prime}>\frac{(n-h)N}{n+3-h}\quad\mathrm{etc.}
\]
adeoque summa seriei $N+N^{\prime}+N^{\prime\prime}+N^{\prime\prime\prime}+$ etc. maior summa seriei
\[
(n-h)N\left(\frac{1}{n-h}+\frac{1}{n+1-h}+\frac{1}{n+2-h}+\frac{1}{n+3-h}+\mathrm{etc.}\right)
\]
quotcunque termini colligantur. Sed posterior series, crescente terminorum numero in infinitum, omnes limites egreditur, quum summa seriei $1+\frac12+\frac13+\frac14+$ etc. quam infinitam esse constat etiam infinita maneat, si ab initio termini $1+\frac12+\frac13+\mathrm{etc.}$ $+\frac{1}{n-1-h}$ rescindantur. Quare summa seriei $N+N^{\prime}+N^{\prime\prime}+N^{\prime\prime\prime}+$ etc., adeoque etiam summa huius $M+M^{\prime}+M^{\prime\prime}+M^{\prime\prime\prime}+$ etc., cuius pars est illa, ultra omnes limites crescit.

V. Quoties autem $A-a$ est quantitas negativa absolute maior quam unitas, summa seriei $M+M^{\prime}+M^{\prime\prime}+M^{\prime\prime\prime}+$ etc. in infinitum continuatae certo erit finita. Sit enim $h$ quantitas positiva minor quam $a-A-1$, demonstrabiturque per ratiocinia similia, assignari posse valorem aliquem $l$ quantitatis $t$, ultra quem fractio $\frac{Pt}{p(t-h-1)}$ semper adipiscatur valores positivos unitate minores. Quodsi iam pro $n$ accipitur numerus integer ipsis $l,m,h+1$ maior, terminique seriei $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., valoribus $t=n,\ t=n+1,\ t=n+2$ etc. respondentes, designantur per $N,N^{\prime},N^{\prime\prime}$ etc., erit
\[
N^{\prime}<\frac{n-h-1}{n}\cdot N,\quad
N^{\prime\prime}<\frac{(n-h-1)(n-h)}{n(n+1)}\cdot N^{\prime}\quad\mathrm{etc.}
\]
adeoque summa seriei $N+N^{\prime}+N^{\prime\prime}+$ etc., quotcunque termini colligantur, minor producto ex $N$ in summam totidem terminorum seriei
\[
1+\frac{n-h-1}{n}+\frac{(n-h-1)(n-h)}{n(n+1)}+
\frac{(n-h-1)(n-h)(n-h+1)}{n(n+1)(n+2)}\quad\mathrm{etc.}
\]
Huius vero summa pro quolibet terminorum numero facile assignari potest; est scilicet
\[
\begin{array}{lr}
\mathrm{terminus\ primus}&=\displaystyle\frac{n-1}{h}-\frac{n-h-1}{h}
\end{array}
\]

\SourceLeaf{152}
\[
\begin{array}{@{}l@{\;}l@{}}
\text{summa duorum terminorum}&=\displaystyle\frac{n-1}{h}-\frac{(n-h-1)(n-h)}{hn}\\[7pt]
\text{summa trium terminorum}&=\displaystyle\frac{n-1}{h}-\frac{(n-h-1)(n-h)(n-h+1)}{hn(n+1)}\quad\text{etc.}
\end{array}
\]
et quum pars altera (per II) formet seriem ultra omnes limites decrescentem,
summa illa in infinitum continuata statui debet $=\frac{n-1}{h}$. Hinc $N+N^{\prime}+N^{\prime\prime}$ etc.
in infinitum continuata semper manebit minor quam $\frac{N(n-1)}{h}$, et proin $M+M^{\prime}+M^{\prime\prime}$
etc. certo ad summam finitam converget. Q.~E.~D.

VI. Ut ea, quae generaliter de serie $M,M^{\prime},M^{\prime\prime}$ etc. demonstravimus, ad
coëfficientes potestatum $x^m,x^{m+1},x^{m+2}$ etc. in serie $F(\alpha,\beta,\gamma,x)$, applicentur,
statuere oportebit $\lambda=2$, $A=\alpha+\beta$, $B=\alpha\beta$, $a=\gamma+1$, $b=\gamma$, unde quinque assertiones in art. praec. propositae sponte demanant.

\SixthArticle{17}
Disquisitio itaque de indole summae seriei $F(\alpha,\beta,\gamma,1)$ natura sua restringitur ad casum, quo $\gamma-\alpha-\beta$ est quantitas positiva, ubi illa summa semper
exhibet quantitatem finitam. Praemittimus autem observationem sequentem. Si
coëfficientes seriei $1+ax+bxx+cx^3+$ etc. $=S$ inde a certo termino ultra
omnes limites decrescunt, productum
\[
(1-x)S=1+(a-1)x+(b-a)xx+(c-b)x^3+\quad\text{etc.}
\]
pro $x=1$ statuere oportet $=0$, etiamsi summa ipsius seriei $S$ infinite magna
evadat. Quoniam enim collectis duobus terminis summa fit $=a$, collectis tribus $=b$, collectis quatuor $=c$ etc., limes summae in infinitum continuatae
est $=0$. Quoties itaque $\gamma-\alpha-\beta$ est quantitas positiva, statuere oportet
$(1-x)F(\alpha,\beta,\gamma-1,x)=0$ pro $x=1$, unde per aequationem 15 art. 7 habemus
\[
0=\gamma(\alpha+\beta-\gamma)F(\alpha,\beta,\gamma,1)+(\gamma-\alpha)(\gamma-\beta)F(\alpha,\beta,\gamma+1,1),\quad\text{sive}
\]
\[
[37]\qquad F(\alpha,\beta,\gamma,1)=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma(\gamma-\alpha-\beta)}F(\alpha,\beta,\gamma+1,1)
\]
Quare quum perinde fiat
\[
\begin{aligned}
F(\alpha,\beta,\gamma+1,1)&=\frac{(\gamma+1-\alpha)(\gamma+1-\beta)}{(\gamma+1)(\gamma+1-\alpha-\beta)}F(\alpha,\beta,\gamma+2,1)\\[6pt]
F(\alpha,\beta,\gamma+2,1)&=\frac{(\gamma+2-\alpha)(\gamma+2-\beta)}{(\gamma+2)(\gamma+2-\alpha-\beta)}F(\alpha,\beta,\gamma+3,1)
\end{aligned}
\]
et sic porro, erit generaliter, $k$ denotante integrum positivum quemcunque
\SourceLeaf{153}
\[
\begin{array}{@{}ll@{}}
&F(\alpha.\beta,\gamma,1)\quad\text{aequalis producto ex}\quad F(\alpha,\beta,\gamma+k,1)\\[6pt]
\text{in}&(\gamma-\alpha)(\gamma+1-\alpha)(\gamma+2-\alpha)\mathinner{.\,.\,.\,.}(\gamma+k-1-\alpha)\\[5pt]
\text{in}&(\gamma-\beta)(\gamma+1-\beta)(\gamma+2-\beta)\mathinner{.\,.\,.\,.}(\gamma+k-1-\beta)\\[8pt]
\multicolumn{2}{@{}l@{}}{\text{diviso per productum}}\\[6pt]
\text{ex}&\gamma(\gamma+1)(\gamma+2)\mathinner{.\,.\,.\,.}(\gamma+k-1)\\[5pt]
\text{in}&(\gamma-\alpha-\beta)(\gamma+1-\alpha-\beta)(\gamma+2-\alpha-\beta)\mathinner{.\,.\,.}(\gamma+k-1-\alpha-\beta)
\end{array}
\]
\SixthArticle{18}
Introducamus abhinc sequentem notationem:
\[
[38]\qquad \Pi(k,z)=\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}k}{(z+1)(z+2)(z+3)\mathinner{.\,.\,.\,.}(z+k)}k^z
\]
ubi $k$ natura sua subintelligitur designare integrum positivum, qua restrictione
$\Pi(k,z)$ exhibet functionem duarum quantitatum $k,z$ prorsus determinatam. Hoc
modo facile intelligitur, theorema in fine art. praec. propositum ita exhiberi posse
\[
[39]\qquad F(\alpha,\beta,\gamma,1)=\frac{\Pi(k,\gamma-1)\mathbin{.}\Pi(k,\gamma-\alpha-\beta-1)}{\Pi(k,\gamma-\alpha-1)\mathbin{.}\Pi(k,\gamma-\beta-1)}\mathbin{.}F(\alpha,\beta,\gamma+k,1)
\]
\SixthArticle{19}
Operae pretium erit, indolem functionis $\Pi(k,z)$ accuratius perpendere.
Quoties $z$ est integer negativus, functio manifesto valorem infinite magnum obtinet, simulac ipsi $k$ tribuitur valor satis magnus. Pro valoribus integris
ipsius $z$ non negativis autem habemus
\[
\begin{aligned}
\Pi(k,0)&=1\\[5pt]
\Pi(k,1)&=\frac{1}{1+\frac1k}\\[5pt]
\Pi(k,2)&=\frac{1\mathbin{.}2}{(1+\frac1k)(1+\frac2k)}\\[5pt]
\Pi(k,3)&=\frac{1\mathbin{.}2\mathbin{.}3}{(1+\frac1k)(1+\frac2k)(1+\frac3k)}
\end{aligned}
\]
etc. sive generaliter
\[
[40]\qquad \Pi(k,z)=\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.\,.}z}{(1+\frac1k)(1+\frac2k)(1+\frac3k)\mathinner{.\,.\,.\,.}(1+\frac zk)}
\]
\SourceLeaf{154}
Generaliter autem pro \textit{quovis} valore ipsius $z$ habemus
\[
[41]\qquad \Pi(k,z+1)=\Pi(k,z)\mathbin{.}\frac{1+z}{1+\frac{1+z}{k}}
\]
\[
[42]\qquad \Pi(k+1,z)=\Pi(k,z)\mathbin{.}\left\{\frac{(1+\frac1k)^{z+1}}{1+\frac{1+z}{k}}\right\}
\]
adeoque, quum $\Pi(1,z)=\frac1{z+1}$,
\[
[43]\qquad \Pi(k,z)=\frac1{z+1}\mathbin{.}\frac{2^{z+1}}{1^z\mathbin{.}(2+z)}\mathbin{.}\frac{3^{z+1}}{2^z(3+z)}\mathbin{.}\frac{4^{z+1}}{3^z(4+z)}\mathinner{.\,.\,.\,.}\frac{k^{z+1}}{(k-1)^z(k+z)}
\]
\SixthArticle{20}
Imprimis vero attentione dignus est \textit{limes}, ad quem pro valore dato ipsius
$z$ functio $\Pi(k,z)$ continuo converget, dum $k$ in infinitum crescit. Sit primo $h$
valor finitus ipsius $k$ maior quam $z$, patebitque, si $k$ transire supponatur ex $h$ in
$h+1$, logarithmum ipsius $\Pi(k,z)$ accipere incrementum, quod per seriem convergentem sequentem exprimitur
\[
\frac{z(1+z)}{2(h+1)^2}+\frac{z(1-zz)}{3(h+1)^3}+\frac{z(1+z^3)}{4(h+1)^4}+\frac{z(1-z^4)}{5(h+1)^5}+\quad\text{etc.}
\]
Si itaque $k$ e valore $h$ transit in $h+n$, logarithmus ipsius $\Pi(k,z)$ accipiet incrementum
\[
\begin{aligned}
&\tfrac12 z(1+z)\left(\frac1{(h+1)^2}+\frac1{(h+2)^2}+\frac1{(h+3)^2}+\text{etc.}+\frac1{(h+n)^2}\right)\\[5pt]
&+\tfrac13 z(1-zz)\left(\frac1{(h+1)^3}+\frac1{(h+2)^3}+\frac1{(h+3)^3}+\text{etc.}+\frac1{(h+n)^3}\right)\\[5pt]
&+\tfrac14 z(1+z^3)\left(\frac1{(h+1)^4}+\frac1{(h+2)^4}+\frac1{(h+3)^4}+\text{etc.}+\frac1{(h+n)^4}\right)\\[5pt]
&+\text{etc.}
\end{aligned}
\]
quod semper finitum manere, etiamsi $n$ in infinitum crescat, facile demonstrari
potest. Quare nisi iam in $\Pi(h,z)$ factor infinitus affuerit, i. e nisi $z$ sit numerus integer negativus, limes ipsius $\Pi(k,z)$ pro $k=\infty$ certo erit quantitas finita. Manifesto itaque $\Pi(\infty,z)$ tantummodo a $z$ pendet, sive functionem ipsius
$z$ ex asse determinatam exhibet, quae abhinc simpliciter per $\Pi z$ denotabitur.
Definimus itaque functionem $\Pi z$ per valorem producti
\[
\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}k\mathbin{.}k^z}{(z+1)(z+2)(z+3)\mathinner{.\,.\,.\,.}(z+k)}
\]
\SourceLeaf{155}
pro $k=\infty$, aut si mavis per limitem producti infiniti
\[
\frac{1}{z+1}.\frac{2^{z+1}}{1^z(2+z)}.
\frac{3^{z+1}}{2^z(3+z)}.\frac{4^{z+1}}{3^z(4+z)}\quad\mathrm{etc.}
\]

\SixthArticle{21}
Ex aequatione 41 statim sequitur aequatio fundamentalis
\[
\begin{array}{@{}ll@{}}
[44]&\displaystyle\Pi(z+1)=(z+1)\Pi z
\end{array}
\]
unde generaliter, designante $n$ integrum positivum quemcunque
\[
\begin{array}{@{}ll@{}}
[45]&\displaystyle\Pi(z+n)=(z+1)(z+2)(z+3)\,.\,.\,.\,.(z+n)\Pi z
\end{array}
\]
Pro valore integro negativo ipsius $z$ erit valor functionis $\Pi z$
infinite magnus; pro valoribus integris non negativis habemus
\[
\begin{array}{rcl}
\Pi0&=&1\\
\Pi1&=&1\\
\Pi2&=&2\\
\Pi3&=&6\\
\Pi4&=&24\quad\mathrm{etc.}
\end{array}
\]
atque generaliter
\[
\begin{array}{@{}ll@{}}
[46]&\displaystyle\Pi z=1.2.3\,.\,.\,.\,.z
\end{array}
\]
Sed male haec proprietas functionis nostrae tamquam ipsius definitio
venditatur, quippe quae natura sua ad valores integros restringitur,
et praeter functionem nostram infinitis aliis
(e.\,g.\ $\cos2\pi z.\Pi z$, $\cos\pi z^{2n}\Pi z$ etc., denotante $\pi$
semiperipheriam circuli, cuius radius $=1$) communis est.

\SixthArticle{22}
Functio $\Pi(k,z)$, etiamsi generalior videatur quam $\Pi z$, tamen
abhinc nobis superflua erit, quum facile ad posteriorem reducatur.
Colligitur enim e combinatione aequationum 38, 45, 46
\[
\begin{array}{@{}ll@{}}
[47]&\displaystyle\Pi(k,z)=\frac{k^z\Pi k.\Pi z}{\Pi(k+z)}
\end{array}
\]
Ceterum nexus harum functionum cum iis, quas clar.\ \textsc{Kramp}
\emph{facultates nu\SourceLeaf{156}mericas} nominavit, per se obvius est.
Scilicet facultas numerica, quam hic auctor per
$a^{bIc}$
designat, in signis nostris est

\[
=\frac{c^b b^{\frac{a}{c}-1}\Pi b}{\Pi(b,\frac{a}{c}-1)}
=\frac{c^b\Pi(\frac{a}{c}+b-1)}{\Pi(\frac{a}{c}-1)}
\]
Sed consultius videtur, functionem \emph{unius} variabilis in analysin
introducere, quam functionem trium variabilium, praesertim quum hanc
ad illam reducere liceat.

\SixthArticle{23}
Continuitas functionis $\Pi z$ interrumpitur, quoties ipsius valor fit
infinite magnus, i.\,e. pro valoribus integris negativis ipsius $z$.
Erit itaque illa positiva a $z=-1$ usque ad $z=\infty$, et quum pro
utroque limite $\Pi z$ obtineat valorem infinite magnum, inter ipsos
dabitur valor minimus, quem esse $=0{,}8856024$ atque respondere valori
$z=0{,}4616321$ invenimus. Inter limites $z=-1$ et $z=-2$, valor
functionis $\Pi z$ fit negativus, inter $z=-2$ atque $z=-3$ iterum
positivus et sic porro, uti ex aequ.\ 44 sponte sequitur. Porro patet,
si omnes valores functionis $\Pi z$ inter limites arbitrarios unitate
differentes e.\,g. a $z=0$ usque ad $z=1$ pro notis habere liceat,
valorem functionis pro quovis alio valore reali ipsius $z$ adiumento
aequationis 45 facile inde deduci posse. Ad hunc finem construximus
\emph{tabulam}, ad calcem huius sectionis annexam, quae ad figuras
viginti exhibet logarithmos briggicos functionis $\Pi z$, pro $z=0$
usque ad $z=1$ per singulas partes centesimas summa cura computatos,
ubi tamen monendum, figuram ultimam vigesimam interdum una duabusve
unitatibus erroneam esse posse.

\SixthArticle{24}
Quum limes functionis $F(\alpha,\beta,\gamma+k,1)$, crescente $k$ in
infinitum, manifesto sit unitas, aequatio 39 transit in hanc
\[
\begin{array}{@{}ll@{}}
[48]&\displaystyle F(\alpha,\beta,\gamma,1)=
\frac{\Pi(\gamma-1).\Pi(\gamma-\alpha-\beta-1)}
{\Pi(\gamma-\alpha-1).\Pi(\gamma-\beta-1)}
\end{array}
\]
quae formula exhibet solutionem completam quaestionis, quae obiectum
huius sectionis constituit. Sponte hinc sequuntur aequationes elegantes:
\SourceLeaf{157}
\[
\begin{array}{@{}ll@{}}
[49]&\displaystyle F(\alpha,\beta,\gamma,1)=F(-\alpha,-\beta,\gamma-\alpha-\beta,1)\\[3pt]
[50]&\displaystyle F(\alpha,\beta,\gamma,1).F(-\alpha,\beta,\gamma-\alpha,1)=1\\[3pt]
[51]&\displaystyle F(\alpha,\beta,\gamma,1).F(\alpha,-\beta,\gamma-\beta,1)=1
\end{array}
\]
in quarum prima $\gamma$, in secunda $\gamma-\beta$, in tertia
$\gamma-\alpha$ debet esse quantitas positiva.

\SixthArticle{25}
Applicemus formulam 48 ad quasdam ex aequationibus art.\ 5.
Formula XIII, statuendo $t=90^{0}=\frac12\pi$, fit
$\frac12\pi=F(\frac12,\frac12,\frac32,1)$, sive aequivalet aequationi notae
\[
\frac12\pi=1+\frac{1.1}{2.3}+\frac{1.1.3}{2.4.5}
+\frac{1.1.3.5}{2.4.6.7}+\mathrm{etc.}
\]
Quare quum per formulam 48 habeatur
$F(\frac12,\frac12,\frac32,1)=\frac{\Pi\frac12.\Pi(-\frac12)}{\Pi0.\Pi0}$,
atque sit $\Pi0=1$, $\Pi\frac12=\frac12\Pi(-\frac12)$, fit
$\pi=(\Pi(-\frac12))^2$ sive
\[
\begin{array}{@{}ll@{}}
[52]&\displaystyle\Pi(-\tfrac12)=\BareRoot{\pi}\\[3pt]
[53]&\displaystyle\Pi\tfrac12=\tfrac12\BareRoot{\pi}
\end{array}
\]
Formula XVI art.\ 5, quae aequivalet aequationi notae
\[
\sin nt=n\sin t-\frac{n(nn-1)}{2.3}\sin t^3
+\frac{n(nn-1)(nn-9)}{2.3.4.5}\sin t^5-\mathrm{etc.}
\]
atque generaliter pro quovis valore ipsius $n$ locum habet, si modo
$t$ limites $-90^{0}$ et $+90^{0}$ non transgrediatur, dat pro $t=\frac12\pi$
\[
\sin\frac{n\pi}{2}=
\frac{n\Pi\frac12.\Pi(-\frac12)}{\Pi(-\frac12n).\Pi\frac12n}
\]
unde deducitur formula elegans
\[
\Pi\frac12n.\Pi(-\frac12n)=\frac{\frac12n\pi}{\sin\frac12n\pi},
\quad\hbox{sive statuendo }n=2z
\]
\[
\begin{array}{@{}ll@{}}
[54]&\displaystyle\Pi(-z).\Pi(+z)=\frac{z\pi}{\sin z\pi}\\[3pt]
[55]&\displaystyle\Pi(-z).\Pi(z-1)=\frac{\pi}{\sin z\pi}
\end{array}
\]
nec non scribendo $z+\frac12$ pro $z$
\[
\begin{array}{@{}ll@{}}
[56]&\displaystyle\Pi(-\tfrac12+z).\Pi(-\tfrac12-z)=\frac{\pi}{\cos z\pi}
\end{array}
\]
\SourceLeaf{158}
E combinatione formulae 54 cum definitione functionis $\Pi$ sequitur,
$\frac{z\pi}{\sin z\pi}$ esse limitem producti infiniti
\[
\frac{(1.2.3.4\,.\,.\,.\,.k)^2}
{(1-zz)(4-zz)(9-zz)\,.\,.\,.\,.(kk-zz)}
\]
crescente $k$ in infinitum, adeoque
\[
\sin z\pi=z\pi(1-zz)(1-\frac{zz}{4})(1-\frac{zz}{9})\quad
\mathrm{etc.\ in\ inf.}
\]
similique modo ex 56 deducitur
\[
\cos z\pi=(1-4zz)(1-\frac{4zz}{9})(1-\frac{4zz}{25})\quad
\mathrm{etc.\ in\ inf.}
\]
formulae notissimae, quae ab analystis per methodos prorsus diversas
erui solent.

\SixthArticle{26}
Designante $n$ numerum integrum, valor expressionis
\[
\frac{n^{nz}\Pi(k,z).\Pi(k,z-\frac1n).\Pi(k,z-\frac2n)
\,.\,.\,.\,.\Pi(k,z-\frac{n-1}{n})}{\Pi(nk,nz)}
\]
rite collectus invenitur
\[
=\frac{(1.2.3\,.\,.\,.\,.k)^n n^{nk}}
{1.2.3\,.\,.\,.\,.nk.k^{\frac12(n-1)}}
\]
adeoque a $z$ est independens, sive idem manebit, quicunque valor ipsi
$z$. tribuatur. Exhiberi poterit itaque, quoniam $\Pi(k,0)=\Pi(nk,0)=1$,
per productum
\[
\Pi(k,-\frac1n).\Pi(k,-\frac2n).\Pi(k,-\frac3n)
\,.\,.\,.\,.\Pi(k,-\frac{n-1}{n})
\]
Crescente igitur $k$ in infinitum, nanciscimur
\[
\begin{gathered}
\frac{n^{nz}\Pi z.\Pi(z-\frac1n).\Pi(z-\frac2n)
\,.\,.\,.\,.\Pi(z-\frac{n-1}{n})}{\Pi nz}\\[4pt]
=\Pi(-\frac1n).\Pi(-\frac2n).\Pi(-\frac3n)
\,.\,.\,.\,.\Pi(-\frac{n-1}{n})
\end{gathered}
\]
Productum ad dextram, in se ipsum ordine factorum inverso multiplicatum,
producit, per form.\ 55,
\[
\frac{\pi}{\sin\frac1n\pi}.\frac{\pi}{\sin\frac2n\pi}.
\frac{\pi}{\sin\frac3n\pi}\,.\,.\,.\,.
\frac{\pi}{\sin\frac{n-1}{n}\pi}=\frac{(2\pi)^{n-1}}{n}
\]
Unde habemus theorema elegans
\SourceLeaf{159}
\[
\begin{aligned}
{}\text{[57]}\quad &
\frac{n^{nz}\Pi z.\Pi(z-\frac1n).\Pi(z-\frac2n).\,.\,.\,.
\Pi(z-\frac{n-1}{n})}{\Pi nz}
=\frac{(2\pi)^{\frac12(n-1)}}{\BareRoot n}
\end{aligned}
\]

\SixthArticle{27}
Integrale $\int x^{\lambda-1}(1-x^\mu)^\nu\,\mathrm{d}x$,
ita acceptum, ut evanescat pro $x=0$, exprimitur per seriem
sequentem, siquidem $\lambda,\mu$ sunt quantitates positivae:
\[
\frac{x^\lambda}{\lambda}
-\frac{\nu x^{\mu+\lambda}}{\mu+\lambda}
+\frac{\nu(\nu-1)x^{2\mu+\lambda}}{1.2.(2\mu+\lambda)}
-\mathrm{etc.}
=\frac{x^\lambda}{\lambda}F(-\nu,\frac\lambda\mu,
\frac\lambda\mu+1,x^\mu)
\]
Hinc ipsius valor pro $x=1$ erit
\[
=\frac{\Pi\frac\lambda\mu.\Pi\nu}
{\lambda\Pi(\frac\lambda\mu+\nu)}.
\]
Ex hoc theoremate omnes relationes, quas ill. \textsc{Euler} olim
multo labore evolvit, sponte demanant. Ita e. g. statuendo
\[
\int\frac{\mathrm{d}x}{\BareRoot{(1-x^4)}}=A,\qquad
\int\frac{xx\,\mathrm{d}x}{\BareRoot{(1-x^4)}}=B
\]
erit $A=\frac{\Pi\frac14.\Pi(-\frac12)}{\Pi(-\frac14)}$,
$B=\frac{\Pi\frac34.\Pi(-\frac12)}{3\Pi\frac14}
=\frac{\Pi(-\frac14).\Pi(-\frac12)}{4\Pi\frac14}$,
adeoque $AB=\frac14\pi$. Simul hinc sequitur, quoniam
$\Pi\frac14.\Pi(-\frac14)=\frac{\frac14\pi}{\sin\frac14\pi}
=\frac\pi{\BareRoot{8}}$,
\[
\Pi\frac14=\BareRoot[4]{(\frac18\pi AA)}
=\BareRoot[4]{\frac{\pi^3}{128BB}},\qquad
\Pi(-\frac14)=\BareRoot[4]{\frac{\pi^3}{8AA}}
=\BareRoot[4]{(2\pi BB)}
\]
Valor numericus ipsius $A$, computante \textsc{Stirling}, habetur
$=1{,}3110287771\;\allowbreak 4605987$, valor ipsius $B$, secundum eundem
auctorem, $=0{,}5990701173\;\allowbreak 6779611$, ex nostro calculo,
artificio peculiari innixo, $=0{,}5990701173\;\allowbreak 6779610372$.

Generaliter facile ostendi potest, valorem functionis $\Pi z$, si $z$
sit quantitas rationalis $=\frac m\mu$, denotantibus $m,\mu$
integros, ex $\mu-1$ valoribus determinatis talium integralium pro
$x=1$ deduci posse, et quidem permultis modis diversis. Accipiendo
enim pro $\lambda$ numerum integrum atque pro $\nu$ fractionem,
cuius denominator $=\mu$, valor illius integralis semper reducitur
ad tres $\Pi z$, ubi $z$ est fractio cum denominatore $=\mu$;
quodvis vero huiusmodi $\Pi z$ vel ad $\Pi(-\frac1\mu)$,
vel ad $\Pi(-\frac2\mu)$, vel ad $\Pi(-\frac3\mu)$ etc.
vel ad $\Pi(-\frac{\mu-1}{\mu})$ reduci potest per formulam 45,
siquidem $z$ revera est fractio; si enim $z$ est integer, $\Pi z$
per se constat. Ex illis vero integralium valoribus, generaliter
loquendo, quodvis $\Pi(-\frac m\mu)$,
\SourceLeaf{160}
si $m<\mu$, per eliminationem erui potest\HistoricalNote{17}.
Quin adeo semissis talium integralium sufficiet, si formulam 54
simul in auxilium vocamus. Ita e. g. statuendo
\[
\begin{gathered}
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)}}=C,\quad
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^2}}=D,\quad
\\\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^3}}=E,\quad
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^4}}=F,
\end{gathered}
\]
erit
\[
\begin{gathered}
C=\Pi\frac15.\Pi(-\frac15),\quad
D=\frac{\Pi\frac15.\Pi(-\frac25)}{\Pi(-\frac15)},\quad
\\E=\frac{\Pi\frac15.\Pi(-\frac35)}{\Pi(-\frac25)},\quad
F=\frac{\Pi\frac15.\Pi(-\frac45)}{\Pi(-\frac35)}
\end{gathered}
\]
Hinc propter $\Pi\frac15=\frac15\Pi(-\frac45)$, habemus
\[
\begin{gathered}
\Pi(-\frac15)=\BareRoot[5]{\frac{5C^4}{DEF}},\quad
\Pi(-\frac25)=\BareRoot[5]{\frac{25C^3D^3}{EEFF}},\quad
\\\Pi(-\frac35)=\BareRoot[5]{\frac{125CCDDEE}{F^3}},\\
\Pi(-\frac45)=\BareRoot[5]{(625CDEF)}
\end{gathered}
\]
Formulae 54, 55 adhuc suppeditant
\[
C=\frac\pi{\sin\frac15\pi},\qquad
\frac DF=\frac{\sin\frac15\pi}{\sin\frac25\pi}
\]
ita ut duo integralia $D,E$, vel $E$ et $F$ sufficiant, ad omnes
valores $\Pi(-\frac15)$, $\Pi(-\frac25)$ etc. computandos.

\SixthArticle{28}
Statuendo $y=\nu x$, atque $\mu=1$,
$\frac{\Pi\lambda.\Pi\nu}{\lambda\Pi(\lambda+\nu)}$
erit valor integralis
$\int\frac{y^{\lambda-1}(1-\frac y\nu)^\nu\,\mathrm{d}y}{\nu^\lambda}$ ab $y=0$ usque ad $y=\nu$, sive valor integralis
$\int y^{\lambda-1}(1-\frac y\nu)^\nu\,\mathrm{d}y$
inter eosdem limites
$=\frac{\nu^\lambda\Pi\lambda.\Pi\nu}{\lambda\Pi(\lambda+\nu)}
=\frac{\Pi(\nu,\lambda)}\lambda$ (form. 47), siquidem $\nu$
denotet integrum. Iam crescente $\nu$ in infinitum, limes ipsius
$\Pi(\nu,\lambda)$ erit $=\Pi\lambda$, limes ipsius
$(1-\frac y\nu)^\nu$ autem $e^{-y}$, denotante $e$ basin
logarithmorum hyperbolicorum. Quamobrem si $\lambda$ est positiva,
$\frac{\Pi\lambda}\lambda$ sive $\Pi(\lambda-1)$ exprimet integrale
$\int y^{\lambda-1}e^{-y}\,\mathrm{d}y$ ab $y=0$ usque ad
$y=\infty$, sive scribendo $\lambda$ pro $\lambda-1$,
$\Pi\lambda$ est valor integralis
$\int y^\lambda e^{-y}\,\mathrm{d}y$ ab $y=0$ usque ad
$y=\infty$, si $\lambda+1$ est quantitas positiva.

Generalius statuendo $y=z^\alpha$,
$\alpha\lambda+\alpha-1=\beta$, transit
$\int y^\lambda e^{-y}\,\mathrm{d}y$ in
$\int\alpha z^\beta e^{-z^\alpha}\,\mathrm{d}z$, quod itaque
inter limites $z=0$ atque $z=\infty$ sumtum exprimetur per
$\Pi(\frac{\beta+1}\alpha-1)$

\noindent sive

Valor integralis $\int z^\beta e^{-z^\alpha}\,\mathrm{d}z$,
a $z=0$ usque ad $z=\infty$ fit
$=\frac{\Pi(\frac{\beta+1}\alpha-1)}\alpha
=\frac{\Pi\frac{\beta+1}\alpha}{\beta+1}$
si modo $\alpha$ atque $\beta+1$ sunt quantitates positivae
(si utraque est negativa, in\SourceLeaf{161}tegrale per $-\frac{\Pi\frac{\beta+1}\alpha}{\beta+1}$
exprimetur). Ita e. g. pro $\beta=0$, $\alpha=2$, valor
integralis $\int e^{-zz}\,\mathrm{d}z$ invenitur
$=\Pi\frac12=\frac12\BareRoot\pi$.

\SixthArticle{29}
Ill. \textsc{Euler} pro summa logarithmorum
$\log1+\log2+\log3+\mathrm{etc.}+\log z$ eruit seriem
$(z+\frac12)\log z-z+\frac12\log2\pi
+\frac{\mathfrak A}{1.2z}-\frac{\mathfrak B}{3.4z^3}
+\frac{\mathfrak C}{5.6z^5}-\mathrm{etc.}$
ubi $\mathfrak A=\frac16$, $\mathfrak B=\frac1{30}$,
$\mathfrak C=\frac1{42}$ etc. sunt numeri \textsc{Bernoulliani}.
Per hanc itaque seriem exprimitur $\log\Pi z$; etiamsi enim primo
aspectu haec conclusio ad valores integros restricta videatur,
tamen rem propius contemplando invenietur, evolutionem ab
\textsc{Eulero} adhibitam (Instit. Calc. Diff. Cap.\,\textsc{vi}. 159)
saltem ad valores positivos fractos eodem iure applicari posse,
quo ad integros: supponit enim tantummodo functionem ipsius $z$,
in seriem evolvendam, esse talem, ut ipsius diminutio, si $z$
transeat in $z-1$, exhiberi possit per theorema \textsc{Taylori},
simulque ut eadem diminutio sit $=\log z$. Conditio prior innititur
\emph{continuitati} functionis, adeoque locum non habet pro
valoribus negativis ipsius $z$, ad quos proïn seriem illam
extendere non licet: conditio posterior autem functioni
$\log\Pi z$ generaliter competit sine restrictione ad valores
integros ipsius $z$. Statuamus itaque
\[
\begin{aligned}
{}\text{[58]}\quad &\log\Pi z=(z+\frac12)\log z-z+\frac12\log2\pi\\[4pt]
&+\frac{\mathfrak A}{1.2z}-\frac{\mathfrak B}{3.4z^3}
+\frac{\mathfrak C}{5.6z^5}-\frac{\mathfrak D}{7.8z^7}
+\mathrm{etc.}
\end{aligned}
\]
Quum hinc quoque habeatur
\[
\begin{aligned}
&\log\Pi2z=(2z+\frac12)\log2z-2z+\frac12\log2\pi\\[4pt]
&+\frac{\mathfrak A}{1.2.2z}-\frac{\mathfrak B}{3.4.8z^3}
+\frac{\mathfrak C}{5.6.32z^5}-\frac{\mathfrak D}{7.8.128z^7}
+\mathrm{etc.}
\end{aligned}
\]
atque per formulam 57, statuendo $n=2$,
\[
\log\Pi(z-\frac12)=\log\Pi2z-\log\Pi z
-(2z+\frac12)\log2+\frac12\log2\pi,\quad\text{fit}
\]
\[
\begin{aligned}
{}\text{[59]}\quad &\log\Pi(z-\frac12)=z\log z-z+\frac12\log2\pi\\[4pt]
&-\frac{\mathfrak A}{1.2.2z}+\frac{7\mathfrak B}{3.4.8z^3}
-\frac{31\mathfrak C}{5.6.32z^5}+\frac{127\mathfrak D}{7.8.128z^7}
-\mathrm{etc.}
\end{aligned}
\]
Hae duae series pro valoribus magnis ipsius $z$ ab initio satis
promte convergunt, ita ut summam approximatam commode satisque
exacte colligere liceat: attamen probe notandum est, pro quovis
valore dato ipsius $z$, quantumvis magno, praecisionem limitatam
tantummodo obtineri posse, quum numeri \textsc{Bernoulliani}
seriem hypergeometricam constituant, adeoque series illae, si modo
satis longe extendantur, certo e convergentibus divergentes evadant.
Ceterum negari nequit, theoriam talium serierum divergentium adhuc
quibusdam difficultatibus premi, de quibus forsan alia occasione
pluribus commentabimur.

\SourceLeaf{162}
\SixthArticle{30}
E formula 38 sequitur
\[
\frac{\Pi(k,z+\omega)}{\Pi(k,z)}
=\frac{z+1}{z+1+\omega}\cdot\frac{z+2}{z+2+\omega}\cdot\frac{z+3}{z+3+\omega}
\mathinner{.\,.\,.\,.}\frac{z+k}{z+k+\omega}\cdot k^{\omega}
\]
unde sumtis logarithmis, in series infinitas evolutis, prodit
\[
\begin{aligned}
{}\text{[60]}\quad&\log\Pi(k,z+\omega)=\log\Pi(k,z)\\
&+\omega\left(\log k-\frac{1}{z+1}-\frac{1}{z+2}-\frac{1}{z+3}-\text{etc.}-\frac{1}{z+k}\right)\\
&+\tfrac12\omega\omega\left(\frac{1}{(z+1)^2}+\frac{1}{(z+2)^2}+\frac{1}{(z+3)^2}+\text{etc.}+\frac{1}{(z+k)^2}\right)\\
&-\tfrac13\omega^3\left(\frac{1}{(z+1)^3}+\frac{1}{(z+2)^3}+\frac{1}{(z+3)^3}+\text{etc.}+\frac{1}{(z+k)^3}\right)\\
&+\text{etc. in inf.}
\end{aligned}
\]
Series, hic in $\omega$ multiplicata, quae, si magis placet, ita etiam exhiberi potest,
\[
\begin{aligned}
&-\frac{1}{z+1}+\log 2-\frac{1}{z+2}+\log\tfrac32-\frac{1}{z+3}\\[4pt]
&+\log\tfrac43-\frac{1}{z+4}+\log\tfrac54-\text{etc.}
+\log\frac{k}{k-1}-\frac{1}{z+k}
\end{aligned}
\]
e terminorum multitudine finita constat, crescente autem $k$ in infinitum, ad limitem certum converget, qui novam functionum transscendentium speciem nobis sistit, in posterum per $\Psi z$ denotandam.

Designando porro summas serierum sequentium, in \textit{infinitum} extensarum,
\[
\begin{array}{l}
\dfrac{1}{(z+1)^2}+\dfrac{1}{(z+2)^2}+\dfrac{1}{(z+3)^2}+\text{etc.}\\[10pt]
\dfrac{1}{(z+1)^3}+\dfrac{1}{(z+2)^3}+\dfrac{1}{(z+3)^3}+\text{etc.}\\[10pt]
\dfrac{1}{(z+1)^4}+\dfrac{1}{(z+2)^4}+\dfrac{1}{(z+3)^4}+\text{etc.}\\[10pt]
\text{etc.}
\end{array}
\]
resp. per $P,Q,R$ etc. (pro quibus signa functionalia introducere minus necessarium videtur), habebimus
\[
\begin{aligned}
{}\text{[61]}\quad&\log\Pi(z+\omega)=\log\Pi z+\omega\Psi z\\[4pt]
&+\tfrac12\omega\omega P-\tfrac13\omega^3Q+\tfrac14\omega^4R-\text{etc.}
\end{aligned}
\]
Manifesto functio $\Psi z$ erit functio derivata prima functionis $\log\Pi z$, adeoque
\[
{}\text{[62]}\qquad \frac{\mathrm{d}\Pi z}{\mathrm{d}z}=\Pi z\cdot\Psi z
\]
Perinde erit $P=\dfrac{\mathrm{d}\Psi z}{\mathrm{d}z}$, $Q=-\dfrac{\mathrm{dd}\Psi z}{2\mathrm{d}z^2}$, $R=+\dfrac{\mathrm{d}^3\Psi z}{2.3\mathrm{d}z^3}$ etc.

\SourceLeaf{163}
\SixthArticle{31}
Functio $\Psi z$ aeque fere memorabilis est atque functio $\Pi z$, quapropter insigniores relationes ad illam spectantes hic colligemus. E differentiatione aequationis 44 fit
\[
\Psi(z+1)=\Psi z+\frac{1}{z+1}\tag*{[63]}
\]
unde
\[
\Psi(z+n)=\Psi z+\frac{1}{z+1}+\frac{1}{z+2}+\frac{1}{z+3}+\text{etc.}+\frac{1}{z+n}\tag*{[64]}
\]
Huius adiumento a valoribus minoribus ipsius $z$ ad maiores progredi, vel a maioribus ad minores regredi licet: pro valoribus maioribus positivis ipsius $z$ functionis valores numerici satis commode per formulas sequentes e differentiatione aequationum 58, 59 oriundas computantur, de quibus tamen eadem sunt tenenda, quae in art. 29 circa formulas 58 et 59 monuimus:
\[
\Psi z=\log z+\frac{1}{2z}-\frac{\mathfrak{A}}{2zz}+\frac{\mathfrak{B}}{4z^4}-\frac{\mathfrak{C}}{6z^6}+\text{etc.}\tag*{[65]}
\]
\[
\Psi\left(z-\tfrac12\right)=\log z+\frac{\mathfrak{A}}{2\cdot2zz}-\frac{7\mathfrak{B}}{4\cdot8z^4}+\frac{31\mathfrak{C}}{6\cdot32z^6}-\text{etc.}\tag*{[66]}
\]
Ita pro $z=10$ computavimus
\[
\Psi z=2{,}3517525890\ 6672110764\ 743
\]
unde regredimur ad
\[
\Psi0=-0{,}5772156649\ 0153286060\ 653\HistoricalNote{18}
\]
Pro valore integro positivo ipsius $z$ fit generaliter
\[
\Psi z=\Psi0+1+\tfrac12+\tfrac13+\text{etc.}+\frac1z\tag*{[67]}
\]
Pro valore integro negativo autem manifesto $\Psi z$ fit quantitas infinite magna.
\SourceLeaf{164}
\SixthArticle{32}
Formula 55 nobis suppeditat $\log\Pi(-z)+\log\Pi(z-1)=\log\pi-\log\sin z\pi$, unde fit per differentiationem
\[
\Psi(-z)-\Psi(z-1)=\pi\operatorname{cotang}z\pi\tag*{[68]}
\]
Et quum e definitione functionis $\Psi$ generaliter habeatur
\[
\Psi x-\Psi y=-\frac1{x+1}+\frac1{y+1}-\frac1{x+2}+\frac1{y+2}-\frac1{x+3}+\text{etc.}\tag*{[69]}
\]
oritur series nota
\[
\pi\operatorname{cotang}z\pi=\frac1z-\frac1{1-z}+\frac1{1+z}-\frac1{2-z}+\frac1{2+z}-\frac1{3-z}+\text{etc.}
\]
Simili modo e differentiatione formulae 57 prodit
\[
\begin{aligned}
&\Psi z+\Psi\left(z-\frac1n\right)+\Psi\left(z-\frac2n\right)+\text{etc.}+\Psi\left(z-\frac{n-1}{n}\right)\\[4pt]
&=n\Psi nz-n\log n
\end{aligned}
\tag*{[70]}\]
adeoque statuendo $z=0$
\[
\begin{aligned}
&\Psi\left(-\frac1n\right)+\Psi\left(-\frac2n\right)+\Psi\left(-\frac3n\right)+\text{etc.}+\Psi\left(-\frac{n-1}{n}\right)\\[4pt]
&=(n-1)\Psi0-n\log n
\end{aligned}
\tag*{[71]}\]
Ita e. g. habetur
\[
\begin{aligned}
&\Psi\left(-\tfrac12\right)=\Psi0-2\log2=-1{,}9635100260\ 2142347944\ 099,\\[4pt]
&\quad\text{unde porro}
\end{aligned}
\]
\[
\Psi\tfrac12=+0{,}0364899739\ 7857652055\ 901.
\]
\SixthArticle{33}
Sicuti in art. praec. $\Psi\left(-\tfrac12\right)$ ad $\Psi0$ et logarithmum reduximus, ita generaliter $\Psi\left(-\frac mn\right)$, designantibus $m,n$ integros, quorum minor $m$, ad $\Psi0$ et logarithmos reducemus. Statuamus $\frac{2\pi}{n}=\omega$, sitque $\varphi$ alicui angulorum $\omega,2\omega,3\omega\ .\ .\ .\ .\ (n-1)\omega$ aequalis; unde $1=\cos n\varphi=\cos2n\varphi=\cos3n\varphi$ etc., $\cos\varphi=\cos(n+1)\varphi=\cos(n+2)\varphi$ etc., $\cos2\varphi=\cos(n+2)\varphi$ etc., nec non $\cos\varphi+\cos2\varphi+\cos3\varphi+\text{etc.}+\cos(n-1)\varphi+1=0$. Habemus itaque
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}=-n\cos\varphi+\cos\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+1}\cos(n+1)\varphi+\cos\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
&\cos2\varphi\cdot\Psi\frac{2-n}{n}=-\frac n2\cos2\varphi+\cos2\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+2}\cos(n+2)\varphi+\cos2\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
&\cos3\varphi\cdot\Psi\frac{3-n}{n}=-\frac n3\cos3\varphi+\cos3\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+3}\cos(n+3)\varphi+\cos3\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
etc. usque ad
\SourceLeaf{165}
\[
\begin{aligned}
&\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)
\\[4pt]
&=-\frac{n}{n-1}\cos(n-1)\varphi+\cos(n-1)\varphi\cdot\log2\\[4pt]
&-\frac{n}{2n-1}\cos(2n-1)\varphi
+\cos(n-1)\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
\[
\Psi0=-\frac nn\cos n\varphi+\log2-\frac{n}{2n}\cos2n\varphi+\log\tfrac32-\text{etc.}
\]
atque per \textit{summationem}
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}+\cos2\varphi\cdot\Psi\frac{2-n}{n}\\[4pt]
&+\cos3\varphi\cdot\Psi\frac{3-n}{n}+\text{etc.}\\[4pt]
&+\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)+\Psi0
\\[4pt]
&=-n(\cos\varphi+\tfrac12\cos2\varphi+\tfrac13\cos3\varphi+\tfrac14\cos4\varphi+\text{etc. in infin.})
\end{aligned}
\]
Sed habetur generaliter, pro valore ipsius $x$ unitate non maiori,
\[
\begin{aligned}
&\log(1-2x\cos\varphi+xx)\\[4pt]
&=-2(x\cos\varphi+\tfrac12xx\cos2\varphi+\tfrac13x^3\cos3\varphi+\text{etc.})
\end{aligned}
\]
quae quidem series facile sequitur ex evolutione $\log(1-rx)+\log\left(1-\frac xr\right)$, denotante $r$ quantitatem $\cos\varphi+\BareRoot{-1}\cdot\sin\varphi$. Hinc fit aequatio praecedens
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}+\cos2\varphi\cdot\Psi\frac{2-n}{n}\\[4pt]
&+\cos3\varphi\cdot\Psi\frac{3-n}{n}+\text{etc.}\\[4pt]
&+\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)
\\[4pt]
&=-\Psi0+\tfrac12n\log(2-2\cos\varphi)
\end{aligned}
\tag*{[72]}\]
Statuatur in hac aequatione deinceps $\varphi=\omega$, $\varphi=2\omega$, $\varphi=3\omega$ etc. usque ad $\varphi=(n-1)\omega$, multiplicentur singulae hae aequationes ordine suo per $\cos m\omega$, $\cos2m\omega$, $\cos3m\omega$ etc. usque ad $\cos(n-1)m\omega$, productorumque aggregato adiiciatur aequatio 71
\[
\begin{aligned}
&\Psi\frac{1-n}{n}+\Psi\frac{2-n}{n}+\Psi\frac{3-n}{n}+\text{etc.}+\Psi\left(-\frac1n\right)\\[4pt]
&=(n-1)\Psi0-n\log n
\end{aligned}
\]
Quodsi iam perpenditur, esse
\[
\begin{aligned}
&1+\cos m\omega\cdot\cos k\omega+\cos2m\omega\cdot\cos2k\omega\\[4pt]
&+\cos3m\omega\cdot\cos3k\omega
+\text{etc.}+\cos(n-1)m\omega\cdot\cos(n-1)k\omega=0
\end{aligned}
\]
denotante $k$ aliquem numerorum $1,2,3\ .\ .\ .\ .\ (n-1)$ exceptis his duobus $m$ atque $n-m$, pro quibus summa illa fit $=\tfrac12n$, patebit, ex summatione illarum aequationum prodire, post divisionem per $\frac n2$,
\[
\begin{aligned}
&\Psi\left(-\frac mn\right)+\Psi\left(-\frac{n-m}{m}\right)=
\\[4pt]
&2\Psi0-2\log n+\cos m\omega\cdot\log(2-2\cos\omega)\\[4pt]
&+\cos2m\omega\cdot\log(2-2\cos2\omega)
\\[4pt]
&+\cos3m\omega\cdot\log(2-2\cos3\omega)+\text{etc.}\\[4pt]
&+\cos(n-1)m\omega\cdot\log(2-2\cos(n-1)\omega)
\end{aligned}
\tag*{[73]}\]
Manifesto terminus ultimus huius aequationis fit $=\cos m\omega\cdot\log(2-2\cos\omega)$, pen\SourceLeaf{166}ultimus $=\cos 2m\omega.\log(2-2\cos 2\omega)$ etc., ita ut bini termini semper sint aequales, excepto, si $n$ est par, termino singulari $\cos\frac{n}{2}.m\omega\log(2-2\cos\frac{n}{2}\omega)$, qui fit $=+2\log 2$ pro $m$ pari, vel $=-2\log 2$ pro $m$ impari. Combinando iam cum aequatione 73 hanc
\[
\Psi\left(-\frac{m}{n}\right)-\Psi\left(-\frac{n-m}{n}\right)=\pi\operatorname{cotang}\frac{m}{n}\pi
\]
habemus, pro valore impari ipsius $n$, siquidem $m$ est integer positivus minor quam $n$
\[
\begin{aligned}
&{}\text{[74]}\qquad \Psi\left(-\frac{m}{n}\right)
\\[4pt]
&=\Psi 0+\tfrac12\pi\operatorname{cotang}\frac{m\pi}{n}-\log n\\[4pt]
&+\cos\frac{2m\pi}{n}.\log\left(2-2\cos\frac{2\pi}{n}\right)
\\[4pt]
&+\cos\frac{4m\pi}{n}.\log\left(2-2\cos\frac{4\pi}{n}\right)\\[4pt]
&+\cos\frac{6m\pi}{n}.\log\left(2-2\cos\frac{6\pi}{n}\right)+\text{etc.}
\\[4pt]
&+\cos\frac{(n-1)m\pi}{n}.\log\left(2-2\cos\frac{(n-1)\pi}{n}\right)
\end{aligned}
\]
Pro valore pari ipsius $n$ autem
\[
\begin{aligned}
&{}\text{[75]}\qquad \Psi\left(-\frac{m}{n}\right)
\\[4pt]
&=\Psi 0+\tfrac12\pi\operatorname{cotang}\frac{m\pi}{n}-\log n\\[4pt]
&+\cos\frac{2m\pi}{n}\log\left(2-2\cos\frac{2\pi}{n}\right)
\\[4pt]
&+\cos\frac{4m\pi}{n}\log\left(2-2\cos\frac{4\pi}{n}\right)+\text{etc.}\\[4pt]
&+\cos\frac{(n-2)m\pi}{n}\log\left(2-2\cos\frac{(n-2)\pi}{n}\right)
\pm\log 2
\end{aligned}
\]
ubi signum superius valet pro $m$ pari, inferius pro impari. Ita e.~g. invenitur
\[
\begin{aligned}
&\Psi\left(-\tfrac14\right)=\Psi 0+\tfrac12\pi-3\log 2, 
\\[4pt]
&\Psi\left(-\tfrac34\right)=\Psi 0-\tfrac12\pi-3\log 2
\\[4pt]
&\Psi\left(-\tfrac13\right)=\Psi 0+\tfrac12\pi\BareRoot{\tfrac13}-\tfrac32\log 3, 
\\[4pt]
&\Psi\left(-\tfrac23\right)=\Psi 0-\tfrac12\pi\BareRoot{\tfrac13}-\tfrac22\log 3
\end{aligned}
\]
Ceterum combinatis his aequationibus cum aequatione 64 sponte patet, $\Psi z$ generaliter pro \emph{quovis valore rationali} ipsius $z$, positivo seu negativo per $\Psi 0$ atque logarithmos determinari posse, quod theorema sane maxime est memorabile.

\SixthArticle{34}
Quum, per art.~28, $\Pi\lambda$ sit valor integralis $\int y^\lambda e^{-y}\mathrm{d}y$, ab $y=0$ usque ad $y=\infty$, siquidem $\lambda+1$ est quantitas positiva, fit differentiando secundum $\lambda$
\[
\frac{\mathrm{d}\Pi\lambda}{\mathrm{d}\lambda}
=\frac{\mathrm{d}\int y^\lambda e^{-y}\mathrm{d}y}{\mathrm{d}\lambda}
=\int y^\lambda e^{-y}\log y\,\mathrm{d}y
\]
sive
\[
\begin{aligned}
&[76]\qquad \Pi\lambda.\Psi\lambda=\int y^\lambda e^{-y}\log y.\mathrm{d}y,\\[4pt]
&\quad\text{ab }y=0\text{ usque ad }y=\infty
\end{aligned}
\]
\par\SourceLeaf{167}
{\raggedright\parindent=1.2em Generalius statuendo $y=z^\alpha$, $\alpha\lambda+\alpha-1=\beta$, valor integralis $\int z^\beta e^{-z^\alpha}\log z\,\mathrm{d}z$, a $z=0$ usque ad $z=\infty$, fit\par}
\[
\begin{aligned}
&=\frac{1}{\alpha\alpha}\Pi\left(\frac{\beta+1}{\alpha}-1\right).\Psi\left(\frac{\beta+1}{\alpha}-1\right)
\\[4pt]
&=\frac{1}{\alpha(\beta+1)}\Pi\frac{\beta+1}{\alpha}.\Psi\frac{\beta+1}{\alpha}
-\frac{1}{(\beta+1)^2}\Pi\frac{\beta+1}{\alpha}
\end{aligned}
\]
siquidem simul $\beta+1$ atque $\alpha$ sunt quantitates positivae, vel aequalis eidem quantitati cum signo opposito, si utraque $\beta+1$, $\alpha$ est negativa.

\SixthArticle{35}
At non solum productum $\Pi\lambda.\Psi\lambda$, verum etiam ipsa functio $\Psi\lambda$ per integrale determinatum exhiberi potest. Designante $k$ integrum positivum, patet valorem integralis $\int\frac{x^\lambda-x^{\lambda+k}}{1-x}.\mathrm{d}x$, ab $x=0$ usque ad $x=1$ esse
\[
=\frac{1}{\lambda+1}+\frac{1}{\lambda+2}+\frac{1}{\lambda+3}+\text{etc.}+\frac{1}{\lambda+k}
\]
Porro quum valor integralis $\int\left(\frac{1}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x$ generaliter sit $=\mathrm{Const.}+\log\frac{1-x^k}{1-x}$, idem inter limites $x=0$ atque $x=1$ erit $=\log k$, unde patet, valorem integralis $S=\int\left(\frac{1-x^\lambda+x^{\lambda+k}}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x$ inter eosdem limites esse
\[
=\log k-\frac{1}{\lambda+1}-\frac{1}{\lambda+2}-\frac{1}{\lambda+3}-\text{etc.}-\frac{1}{\lambda+k}
\]
quam expressionem denotabimus per $\Omega$. Discerpamus integrale $S$ in duas partes
\[
\int\left(\frac{1-x^\lambda}{1-x}\right)\mathrm{d}x+\int\left(\frac{x^{\lambda+k}}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x
\]
Pars prima $\int\frac{1-x^\lambda}{1-x}.\mathrm{d}x$, statuendo $x=y^k$ mutatur in
\[
\int\frac{ky^{k-1}-ky^{\lambda k+k-1}}{1-y^k}\mathrm{d}y
\]
unde sponte patet, illius valorem ab $x=0$ usque ad $x=1$, aequalem esse valori integralis
\[
\int\frac{kx^{k-1}-kx^{\lambda k+k-1}}{1-x^k}\mathrm{d}x
\]
inter eosdem limites, quum manifesto literam $y$ sub hac restrictione in $x$ mutare liceat. Hinc fit integrale $S$, inter eosdem limites
\[
=\int\left(\frac{x^{\lambda+k}}{1-x}-\frac{kx^{\lambda k+k-1}}{1-x^k}\right)\mathrm{d}x
\]
Hoc vero integrale, statuendo $x^k=z$, transit in
\SourceLeaf{168}
\[
\int\left(\frac{z^{\frac{\lambda+1}{k}}}{k(1-z)^{\frac{1}{k}}}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
\]
quod itaque inter limites $z=0$ atque $z=1$ sumtum aequale est ipsi $\Omega$. Sed crescente $k$ in infinitum, limes ipsius $\Omega$ est $\Psi\lambda$, limes ipsius $\frac{\lambda+1}{k}$ est $0$. limes ipsius $k(1-z)^{\frac{1}{k}}$ vero est $\log\frac{1}{z}$ sive $-\log z$. Quare habemus
\[
\begin{aligned}
&[77]\qquad \Psi\lambda\\[4pt]
&=\int\left(\frac{1}{\log\frac{1}{z}}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
=\int\left(-\frac{1}{\log z}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
\end{aligned}
\]
a $z=0$ usque ad $z=1$.

\SixthArticle{36}
Integralia determinata, per quae supra expressae sunt functiones $\Pi\lambda$, $\Pi\lambda.\Psi\lambda$, restringere oportuit ad valores ipsius $\lambda$ tales, ut $\lambda+1$ evadat quantitas positiva: haec restrictio ex ipsa deductione demanavit, reveraque facile perspicitur, pro aliis valoribus ipsius $\lambda$ illa integralia semper fieri infinita, etiamsi functiones $\Pi\lambda$, $\Pi\lambda.\Psi\lambda$ finitae manere possint. Veritati formula 77 certo eadem conditio subesse debet, ut $\lambda+1$ sit quantitas positiva (alioquin enim integrale certo infinitum evadit, etiamsi functio $\Psi\lambda$ maneat finita): sed deductio formulae primo aspectu generalis nullique restrictioni obnoxia esse videtur. Sed propius attendenti facile patebit, ipsi analysi, per quam formula eruta est, hanc restrictionem iam inesse. Scilicet tacite supposuimus, integrale $\int\frac{1-x^\lambda}{1-x}\mathrm{d}x$ cui aequale $\int\frac{kx^{k-1}-kx^{\lambda k+k-1}}{1-x^k}\mathrm{d}x$ substituimus, habere valorem \emph{finitum}, quae conditio requirit, ut $\lambda+1$ sit quantitas positiva. Ex analysi nostra quidem sequitur, haec duo integralia semper esse aequalia, si hoc extendatur ab $x=0$ usque ad $x=1-\omega$, illud ab $x=0$ usque ad $x=(1-\omega)^k$, quantumvis parva sit quantitas $\omega$, modo non sit $=0$: sed hoc non obstante in casu eo, ubi $\lambda+1$ non est quantitas positiva, duo integralia ab $x=0$ usque ad \emph{eundem} terminum $x=1-\omega$ extensa neutiquam ad aequalitatem convergunt, sed potius tunc ipsorum differentia, decrescente $\omega$ in infinitum, in infinitum crescet. Hocce exemplum monstrat, quanta circumspicientia opus sit in tractandis quantitatibus infinitis, quae in ratiociniis analyticis nostro iudicio eatenus tantum sunt admittendae, quatenus ad theoriam limitum reduci possunt.
\SourceLeaf{169}
\SixthArticle{37}
Statuendo in formula 77, $z=e^{-u}$, patet, illam etiam ita exhiberi posse
\[
\begin{aligned}
&\Psi\lambda=-\int\left(\frac{e^{-u}}{u}-\frac{e^{-u\lambda-u}}{1-e^{-u}}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{ab }u=\infty\text{ usque ad }u=0,\text{ i. e.}
\end{aligned}
\]
\[
\begin{aligned}
&\text{[78]}\qquad
\Psi\lambda=\int\left(\frac{e^{-u}}{u}-\frac{e^{-\lambda u}}{e^u-1}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{ab }u=0\text{ usque ad }u=\infty.
\end{aligned}
\]
(Perinde valor ipsius $\Pi\lambda$ in art. 28 allatus, mutatur statuendo
$e^{-y}=\upsilon$, in sequentem
\[
\Pi\lambda=\int\left(\log\frac{1}{\upsilon}\right)^\lambda\mathrm{d}\upsilon,
\quad\text{a }\upsilon=0\text{ usque ad }\upsilon=1)
\]
Porro patet e formula 77, esse
\[
\text{[79]}\qquad
\Psi\lambda-\Psi\mu=\int\frac{z^\mu-z^\lambda}{1-z}\mathrm{d}z,
\quad\text{a }z=0\text{ usque ad }z=1
\]
ubi praeter $\lambda+1$ etiam $\mu+1$ debet esse quantitas positiva.

Statuendo in eadem formula 77, $z=u^\alpha$, designante $\alpha$ quantitatem
positivam, fit
\[
\begin{aligned}
&\Psi\lambda=\int\left(-\frac{u^{\alpha-1}}{\log u}
-\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{ab }u=0\text{ usque ad }u=1
\end{aligned}
\]
et quum perinde statui possit, pro valore positivo ipsius $\beta$,
\[
\Psi\lambda=\int\left(-\frac{u^{\beta-1}}{\log u}
-\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}\right)\mathrm{d}u
\]
patet, fieri
\[
0=\int\left(\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}
+\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}
-\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}\right)\mathrm{d}u
\]
sive
\[
\int\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}\mathrm{d}u
=\int\left(\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}
-\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}\right)\mathrm{d}u
\]
integralibus semper ab $u=0$ usque ad $u=1$ extensis. Sed ponendo $\lambda=0$,
integrale posterius \emph{indefinite} assignari potest; est scilicet
$=\log\frac{1-u^\alpha}{1-u^\beta}$, si evanescere debet pro $u=0$;
quare quum pro $u=1$ statuere oporteat
$\frac{1-u^\alpha}{1-u^\beta}=\frac{\alpha}{\beta}$,
erit integrale
$\log\frac{\alpha}{\beta}=\int\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}\mathrm{d}u$,
ab $u=0$ usque ad $u=1$, quod theorema olim ab ill. \textsc{Euler} per alias
methodos erutum est.
\par\medskip\noindent\hfill\rule{.25\linewidth}{.4pt}\hfill\par

\clearpage\SourceLeaf{170}
\begingroup\fontsize{9}{10}\selectfont
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1}
\begin{center}
\fbox{\fbox{$
\begin{array}{r|r||r}
z&\log\Pi z&\Psi z\\ \hline
0.00&0.0000000000\ 0000000000&-0.5772156649\ 01532861\\
0.01&9.9975287306\ 5869172624&0.5608854578\ 68674498\\
0.02&9.9951278719\ 8879034144&0.5447893104\ 56179789\\
0.03&9.9927964208\ 8883589748&0.5289210872\ 85430502\\
0.04&9.9905334004\ 0842900595&0.5132748789\ 16830312\\
0.05&9.9883378587\ 9012046216&0.4978449912\ 99870371\\[.5ex]
0.06&9.9862088685\ 5581945437&0.4826259358\ 14825705\\
\end{array}$}}
\end{center}
\endgroup
\clearpage\SourceLeaf{171}
\begingroup\fontsize{9}{10}\selectfont
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1}
\begin{center}
\fbox{\fbox{$\begin{array}{r|r||r}
z&\log\Pi z&\Psi z\\ \hline
0.50&9.9475449406\ 8308573196&+0.0364899739\ 78576520\\
0.51&9.9477236538\ 6182228429&0.0457967895\ 61914496\\
0.52&9.9479426085\ 7494550351&0.0550221145\ 79551622\\
0.53&9.9482014538\ 7500065798&0.0641673073\ 66077154\\
0.54&9.9484998446\ 4251966174&0.0732336936\ 45365776\\
0.55&9.9488374414\ 4659973817&0.0822225675\ 39644344\\[.5ex]
0.56&9.9492139104\ 0978143536&0.0911351925\ 40635189\\
\end{array}$}}
\end{center}
\endgroup

\clearpage\SourceLeaf{172}\pdfbookmark[0]{Methodus nova integralium valores per approximationem inveniendi}{orig-seventh-paper}\hypertarget{orig-seventh-paper}{}\zlabel{orig-seventh-paper}\thispagestyle{empty}
\begin{center}
METHODUS NOVA

\medskip
INTEGRALIUM VALORES

PER APPROXIMATIONEM INVENIENDI

AUCTORE

CAROLO FRIDERICO GAUSS

SOCIETATI REGIAE SCIENTIARUM EXHIBITA 1814. SEPT. 16.

\par\bigskip\rule{.7\linewidth}{.4pt}\par\medskip
Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.

Gottingae \textsc{mdcccxvi}.
\par\medskip\rule{.7\linewidth}{.4pt}
\end{center}
\clearpage\fancyhead[L]{\small METHODUS NOVA INTEGRALIUM VALORES}
\SourceLeaf{174}
\begin{center}
METHODUS NOVA

INTEGRALIUM VALORES

PER APPROXIMATIONEM INVENIENDI.

\medskip\rule{.1\linewidth}{.4pt}
\end{center}
\SeventhArticle{1}
Inter methodos ad determinationem numericam approximatam integralium
propositas insignem tenent locum regulae, quas praeeunte summo \textsc{Newton}
evolutas dedit \textsc{Cotes}. Scilicet si requiritur valor integralis $\int y\,\mathrm{d}x$
ab $x=g$ usque ad $x=h$ sumendus, valores ipsius $y$ pro his valoribus extremis
ipsius $x$ et pro quotcunque aliis intermediis a primo ad ultimum incrementis
aequalibus progredientibus, multiplicandi sunt per certos co\"efficientes
numericos, quo facto productorum aggregatum in $h-g$ ductum integrale
quaesitum suppeditabit, eo maiore praecisione, quo plures termini in hac
operatione adhibentur. Quum principia huius methodi, quae a geometris rarius
quam par est in usum vocari videtur, nusquam quod sciam plenius explicata
sint, pauca de his praemittere ab instituto nostro haud alienum erit.

\SeventhArticle{2}
Sit $n+1$ multitudo terminorum, quos in usum vocare placuit, statuamusque
$h-g=\Delta$, ita ut valores ipsius $x$ sint $g$, $g+\frac{\Delta}{n}$,
$g+\frac{2\Delta}{n}$, $g+\frac{3\Delta}{n}$ etc. usque ad $g+\Delta$,
respondeantque iisdem resp. valores ipsius $y$ hi $A$, $A^{\prime}$, $A^{\prime\prime}$, $A^{\prime\prime\prime}$
etc. usque ad $A^{(n)}$: denique ponatur indefinite $x=g+\Delta t$, ita ut
$y$ etiam spectari possit tamquam functio ipsius $t$. Designemus per $Y$
functionem sequentem
\SourceLeaf{175}
\[
\begin{aligned}
&A.\;\frac{(nt-1)(nt-2)(nt-3)\ldotp\ldotp\ldotp\ldotp(nt-n)}{(-1)\quad(-2)\, .\,(-3)\ldotp\ldotp\ldotp\ldotp(-n)}\\
{}+{}&A^{\prime}.\;\frac{nt\, .\,(nt-2)\, .\,(nt-3)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{1\, .\,(-1)\quad(-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(1-n)}\\
{}+{}&A^{\prime\prime}.\;\frac{nt\, .\,(nt-1)\, .\,(nt-3)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{2.\quad1.\quad(-1)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(2-n)}\\
{}+{}&A^{\prime\prime\prime}.\;\frac{nt\, .\,(nt-1)\, .\,(nt-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{3.\quad2.\quad1\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(3-n)}\\
{}+{}&\text{etc.}\\
{}+{}&A^{(n)}.\;\frac{nt(nt-1)\, .\,(nt-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n+1)}{n\, .\,(n-1)\quad(n-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp1}
\end{aligned}
\]
sive $\sum\dfrac{A^{(\mu)}T^{(\mu)}}{M^{(\mu)}}$, ubi repraesentante $\mu$ singulos integros $0,1,2,3\ldotp\ldotp\ldotp n$,
\[
T^{(\mu)}=\frac{nt(nt-1)(nt-2)(nt-3)\ldotp\ldotp\ldotp\ldotp(nt-n)}{nt-\mu}
\]
\[
M^{(\mu)}\quad\text{valor ipsius }T\text{ pro }nt=\mu.
\]
Manifestum erit, $Y$ exhibere functionem algebraicam integram ipsius $t$ ordinis $n$, atque eius valores pro singulis $n+1$ valoribus ipsius $t$, puta $0,\frac1n,\frac2n,\frac3n\ldotp\ldotp\ldotp\ldotp1$ aequales esse valoribus ipsius $y$. Porro patet, si $Y^{\prime}$ sit functio alia integra pro iisdem valoribus cum $y$ conspirans, $Y^{\prime}-Y$ pro iisdem evanescere, adeoque per factores $t,t-\frac1n,t-\frac2n,t-\frac3n\ldotp\ldotp\ldotp\ldotp t-1$ et proin etiam per eorum productum (quod est ordinis $n+1$) divisibilem esse, unde patet, $Y^{\prime}$, nisi prorsus identica sit cum $Y$, certo ad altiorem ordinem ascendere debere, sive $Y$ ex omnibus functionibus integris ordinem $n$ haud egredientibus unicam esse, quae pro illis $n+1$ valoribus cum $y$ conspiret. Quodsi itaque $y$, in seriem secundum potestates ipsius $t$ progredientem evoluta, ante terminum qui implicat $t^{n+1}$ omnino abrumpitur, cum $Y$ identica erit: si vero saltem tam cito convergit, ut terminos sequentes spernere liceat, functio $Y$ inter limites $t=0,t=1$ sive $x=g,x=h$ ipsius $y$ vice fungi poterit.

\SeventhArticle{3}
Iam integrale nostrum $\int y\,\mathrm{d}x$ transit in $\Delta\int y\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ sumendum, cuius loco per ea, quae modo monuimus, adoptabimus $\Delta\int Y\,\mathrm{d}t$. Evolvendo itaque $T^{(\mu)}$ in
\[
\alpha t^n+\beta t^{n-1}+\gamma t^{n-2}+\delta t^{n-3}+\text{etc.}
\]
erit $\int T^{(\mu)}\,\mathrm{d}t$, a $t=0$ usque ad $t=1$,
\SourceLeaf{176}
\[
=\frac{\alpha}{n+1}+\frac{\beta}{n}+\frac{\gamma}{n-1}+\frac{\delta}{n-2}+\text{etc.}
\]
qua quantitate posita $=M^{(\mu)}R^{(\mu)}$, erit integrale quaesitum
\[
=\Delta(AR+A^{\prime}R^{\prime}+A^{\prime\prime}R^{\prime\prime}+A^{\prime\prime\prime}R^{\prime\prime\prime}+\text{etc.}+A^{(n)}R^{(n)})
\]
Exempli caussa apponemus computum co\"efficientis $R^{\prime\prime}$ pro $n=5$. Fit hic
\[
\begin{aligned}
T^{\prime\prime}&=5^5t^5-13\, .\,5^4t^4+59\, .\,5^3t^3-107\, .\,5^2tt+60\, .\,5\, .\,t\\[5pt]
M^{\prime\prime}&=2\times1\times(-1)\times(-2)\times(-3)=-12
\end{aligned}
\]
Hinc $-12R^{\prime\prime}=\allowbreak \frac{3125}{6}-1625+\allowbreak \frac{7375}{4}-\frac{2675}{3}+\allowbreak 150=\allowbreak -\frac{25}{12}$, adeoque $R^{\prime\prime}=\frac{25}{144}$.

Computus aliquanto brevior evadit, statuendo $2t-1=u$. Tunc fit
\[
T^{(\mu)}=\frac{\begin{gathered}(nu+n)(nu+n-2)(nu+n-4)\ldotp\ldotp\ldotp\\(nu-n+4)(nu-n+2)(nu-n)\end{gathered}}{2^n(nu+n-2\mu)}
\]
Ponamus
\[
\frac{\begin{gathered}(nnuu-nn)\, .\,(nnuu-(n-2)^2)\, .\,(nnuu-(n-4)^2)\\\, .\,(nnuu-(n-6)^2)\ldotp\ldotp\ldotp\ldotp\end{gathered}}{nnuu-(n-2\mu)^2}=U^{(\mu)}
\]
ubi numerator desinere debet in $\ldotp\ldotp\ldotp(nnuu-9)(nnuu-1)$, si $n$ est impar, vel in $\ldotp\ldotp\ldotp(nnuu-4)nu$, si $n$ est par, eritque
\[
T^{(\mu)}=\frac{(nu-n+2\mu)U^{(\mu)}}{2^n}
\]
Iam integrale $\int T^{(\mu)}\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ acceptum aequale est integrali
\[
\int\tfrac12 T^{(\mu)}\,\mathrm{d}u=\int\frac{nuU^{(\mu)}\,\mathrm{d}u}{2^{n+1}}+\int\frac{(2\mu-n)U^{(\mu)}\,\mathrm{d}u}{2^{n+1}}
\]
ab $u=-1$ usque ad $u=+1$.

Statuendo itaque
\[
U^{(\mu)}=\alpha u^{n-1}+\beta u^{n-3}+\gamma u^{n-5}+\delta u^{n-7}+\text{etc.}
\]
\begingroup\rightskip=0pt plus1fil\relax\noindent (sponte enim patet, potestates $u^{n-2},\allowbreak u^{n-4},\allowbreak u^{n-6}$ etc. abesse), integralis pars $\int\dfrac{nuU^{(n)}\,\mathrm{d}u}{2^{n+1}}$ evanescet pro valore impari ipsius $n$, pars altera $\int\dfrac{(2\mu-n)U^{(\mu)}\,\mathrm{d}u}{2^{n+1}}$ vero pro valore pari, unde integrale $\int T^{(\mu)}\,\mathrm{d}t$ fiet pro $n$ pari\par\endgroup
\[
=\frac{n}{2^n}\left(\frac{\alpha}{n+1}+\frac{\beta}{n-1}+\frac{\gamma}{n-3}+\frac{\delta}{n-5}+\text{etc.}\right)
\]
\SourceLeaf{177}
pro $n$ impari autem
\[
=\frac{2\mu-n}{2^n}\left(\frac{\alpha}{n}+\frac{\beta}{n-2}+\frac{\gamma}{n-4}+\frac{\delta}{n-6}+\text{etc.}\right)
\]
In exemplo nostro habetur
\[
U^{\prime\prime}=(25uu-25)(25uu-9)=625u^4-850uu+225,\quad\text{adeoque}
\]
\[
-12R^{\prime\prime}=-\tfrac1{32}\left(125-\tfrac{850}{3}+225\right)=-\tfrac{25}{12}\quad\text{ut supra.}
\]
Observare convenit, fieri $U^{(n-\mu)}=U^{(\mu)}$, adeoque $\int T^{(n-\mu)}\,\mathrm{d}t=\pm\int T^{(\mu)}\,\mathrm{d}t$. signo superiore valente pro $n$ pari, inferiore pro impari. Quare quum facile perspiciatur, perinde haberi $M^{(n-\mu)}=\pm M^{(\mu)}$, semper erit $R^{(n-\mu)}=R^{(\mu)}$, sive e co\"efficientibus $R,R^{\prime},R^{\prime\prime}\ldotp\ldotp\ldotp\ldotp R^{(n)}$ ultimus primo aequalis, penultimus secundo et sic porro.

\SeventhArticle{4}
Valores numericos horum co\"efficientium a \textsc{Cotesio} usque ad $n=10$ computatos ex \textit{Harmonia Mensurarum} huc adscribimus.

Pro $n=1$ sive terminis duobus.
\[
R=R^{\prime}=\tfrac12
\]
Pro $n=2$ sive terminis tribus.
\[
R=R^{\prime\prime}=\tfrac16,\ R^{\prime}=\tfrac23
\]
Pro $n=3$ sive terminis quatuor.
\[
R=R^{\prime\prime\prime}=\tfrac18,\ R^{\prime}=R^{\prime\prime}=\tfrac38
\]
Pro $n=4$ sive terminis quinque.
\[
\begin{gathered}
R=R^{\prime\prime\prime\prime}=\tfrac7{90},\quad R^{\prime}=R^{\prime\prime\prime}=\tfrac{16}{45},\\[5pt]
R^{\prime\prime}=\tfrac2{15}
\end{gathered}
\]
Pro $n=5$ sive terminis sex.
\[
\begin{gathered}
R=R^{\mathrm{V}}=\tfrac{19}{288},\quad R^{\prime}=R^{\prime\prime\prime\prime}=\tfrac{25}{96},\\[5pt]
R^{\prime\prime}=R^{\prime\prime\prime}=\tfrac{25}{144}
\end{gathered}
\]
Pro $n=6$ sive terminis septem.
\[
\begin{gathered}
R=R^{\mathrm{VI}}=\tfrac{41}{840},\quad R^{\prime}=R^{\mathrm{V}}=\tfrac9{35},\\[5pt]
R^{\prime\prime}=R^{\mathrm{IV}}=\tfrac9{280},\quad R^{\prime\prime\prime}=\tfrac{34}{105}
\end{gathered}
\]
Pro $n=7$ sive terminis octo.
\[
\begin{gathered}
R=R^{\mathrm{VII}}=\tfrac{751}{17280},\quad R^{\prime}=R^{\mathrm{VI}}=\tfrac{3577}{17280},\\[5pt]
R^{\prime\prime}=R^{\mathrm{V}}=\tfrac{49}{640},\quad R^{\prime\prime\prime}=R^{\prime\prime\prime\prime}=\tfrac{2989}{17280}
\end{gathered}
\]
Pro $n=8$ sive terminis novem.
\[
\begin{gathered}
R=R^{\mathrm{VIII}}=\tfrac{989}{28350},\quad R^{\prime}=R^{\mathrm{VII}}=\tfrac{2944}{14175},\\[5pt]
R^{\prime\prime}=R^{\mathrm{VI}}=-\tfrac{464}{14175},\quad R^{\prime\prime\prime}=R^{\mathrm{V}}=\tfrac{5248}{14175},\\[5pt]
R^{\mathrm{IV}}=-\tfrac{454}{2835}
\end{gathered}
\]
\SourceLeaf{178}
Pro $n=9$ sive terminis decem.
\[
\begin{gathered}
R=R^{\mathrm{IX}}=\frac{2857}{89600},\quad R^{\prime}=R^{\mathrm{VIII}}=\frac{15741}{89600},\\[5pt]
R^{\prime\prime}=R^{\mathrm{VII}}=\frac{27}{2240},\quad R^{\prime\prime\prime}=R^{\mathrm{VI}}=\frac{1209}{5600},\\[5pt]
R^{\mathrm{IV}}=R^{\mathrm{V}}=\frac{2889}{44800}
\end{gathered}
\]
Pro $n=10$ sive terminis undecim.
\[
\begin{gathered}
R=R^{\mathrm{X}}=\frac{16067}{598752},\quad R^{\prime}=R^{\mathrm{IX}}=\frac{26575}{149688}.\quad
R^{\prime\prime}=R^{\mathrm{VIII}}=-\frac{16175}{199584},\\[5pt]
R^{\prime\prime\prime}=R^{\mathrm{VII}}=\frac{5675}{12474},\quad R^{\mathrm{IV}}=R^{\mathrm{VI}}=-\frac{4825}{11088},\\[5pt]
R^{\mathrm{V}}=\frac{17807}{24948}.
\end{gathered}
\]

\SeventhArticle{5}

Quum formula $\Delta(AR+\allowbreak A^{\prime}R^{\prime}+\allowbreak A^{\prime}R^{\prime}+\allowbreak A^{\prime\prime}R^{\prime\prime}+\allowbreak \text{etc.}+\allowbreak A^{(n)}R^{(n)})$ integrale
$\int y\,\mathrm{d}x$ ab $x=g$ usque ad $x=g+\Delta$, sive integrale
$\Delta\int y\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ exacte quidem exhibeat,
quoties $y$ in seriem evoluta potestatem $t^n$ non transscendit, sed approximate
tantum, quoties $y$ ultra progreditur, superest, ut errorem, quem inducunt
termini proxime sequentes, assignare doceamus. Designemus generaliter per
$k^{(m)}$ differentiam inter valorem verum integralis $\int t^m\,\mathrm{d}t$
a $t=0$ usque ad $t=1$, atque valorem ex formula prodeuntem, ita ut sit
\[
\begin{aligned}
k&=1-R-R^{\prime}-R^{\prime\prime}-R^{\prime\prime\prime}-\text{etc.}-R^{(n)}\\
k^{\prime}&=\frac12-\frac1n(R^{\prime}+2R^{\prime\prime}+3R^{\prime\prime\prime}+\text{etc.}+nR^{(n)})\\
k^{\prime\prime}&=\frac13-\frac1{nn}(R^{\prime}+4R^{\prime\prime}+9R^{\prime\prime\prime}+\text{etc.}+nnR^{(n)})\\
k^{\prime\prime\prime}&=\frac14-\frac1{n^2}(R^{\prime}+8R^{\prime\prime}+27R^{\prime\prime\prime}+\text{etc.}\ n^3R^{(n)})
\end{aligned}
\]
etc. Patet igitur, si $y$ evolvatur in seriem
\[
K+K^{\prime}t+K^{\prime\prime}tt+K^{\prime\prime\prime}t^3+\text{etc.}
\]
differentiam inter valorem verum integralis $\int y\,\mathrm{d}t$ atque valorem
approximatum formulae exprimi per
\[
Kk+K^{\prime}k^{\prime}+K^{\prime\prime}k^{\prime\prime}+K^{\prime\prime\prime}k^{\prime\prime\prime}+\text{etc.}
\]
Sed manifesto $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. usque ad $k^{(n)}$ sponte fiunt $=0$:
correctio itaque formulae approximatae erit
\[
K^{(n+1)}k^{(n+1)}+K^{(n+2)}k^{(n+2)}+K^{(n+3)}k^{(n+3)}+\text{etc.}
\]

Indolem quantitatum $k^{(n+1}$, $k^{(n+2)}$ etc. infra accuratius
perscrutabimur; hic sufficiat, valores numericos primae aut secundae, pro
singulis valoribus ipsius $n$, apposuisse, ut gradus praecisionis, quam formula
approximata affert, inde aestimari possit.

\SourceLeaf{179}

\begin{longtable}{@{}l@{\quad}l@{}}
$\text{Pro }n=1\ \text{habemus }$ & $k^{\prime\prime}=-\frac16,\quad k^{\prime\prime\prime}=-\frac14,\quad k^{\prime\prime\prime\prime}=-\frac3{10}$ \\[16pt]
$\text{Pro }n=2\ \text{invenimus }$ & $k^{\prime\prime\prime}=0,\quad k^{\prime\prime\prime\prime}=-\frac1{120},\quad k^{\mathrm{V}}=-\frac1{48}$ \\[16pt]
$\text{Pro }n=3\ \text{fit }$ & $k^{\prime\prime\prime\prime}=-\frac1{270},\quad k^{\mathrm{V}}=-\frac1{108}$ \\[16pt]
$\text{Pro }n=4\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{V}}=0,\quad k^{\mathrm{VI}}=-\frac1{2688},\quad k^{\mathrm{VII}}=-\frac1{768}$ \\[16pt]
$\text{Pro }n=5\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VI}}=-\frac{11}{52500},\quad k^{\mathrm{VII}}=-\frac{11}{15000}$ \\[16pt]
$\text{Pro }n=6\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VII}}=0,\quad k^{\mathrm{VIII}}=-\frac1{38880},\quad k^{\mathrm{IX}}=-\frac1{8640}$ \\[16pt]
$\text{Pro }n=7\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VIII}}=-\frac{167}{10588410},\quad k^{\mathrm{IX}}=-\frac{167}{2352980}$ \\[16pt]
$\text{Pro }n=8\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{IX}}=0,\quad k^{\mathrm{X}}=-\frac{37}{17301504},\\[3pt]&k^{\mathrm{XI}}=-\frac{37}{3145728}\end{aligned}$ \\[16pt]\noalign{\vskip 8pt}
$\text{Pro }n=9\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{X}}=-\frac{865}{631351908},\\[3pt]&k^{\mathrm{XI}}=-\frac{865}{114791256}\end{aligned}$ \\[16pt]\noalign{\vskip 8pt}
$\text{Pro }n=10\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{XI}}=0,\quad k^{\mathrm{XII}}=-\frac{26927}{136500000000},\\[3pt]&k^{\mathrm{XIII}}=-\frac{26927}{21000000000}\end{aligned}$ \\[16pt]
\end{longtable}

Pro valore pari ipsius $n$ ubique hic fieri animadvertimus $k^{(n+1)}=0$,
ac praeterea $k^{(n+3)}=\frac{n+3}{2}k^{(n+2)}$; pro valore impari ipsius
$n$ autem ubique prodit $k^{(n+2)}=\frac{n+2}{2}k^{(n+1)}$. Ratio horum
eventuum facile e considerationibus sequentibus depromitur.

Designemus generaliter per $l^{(m)}$ differentiam inter valorem verum huius
integralis $\int(t-\frac12)^m\,\mathrm{d}t$ a $t=0$ usque ad $t=1$, atque
valorem eum, quem formula approximata profert, ita ut habeatur
\[
\begin{aligned}
l^{(m)}={}&\int(t-\tfrac12)^m\,\mathrm{d}t
-\bigl[(-\tfrac12)^mR+(\tfrac1n-\tfrac12)^mR^{\prime}
\\ &\qquad +(\tfrac2n-\tfrac12)^mR^{\prime\prime}+(\tfrac3n-\tfrac12)^mR^{\prime\prime\prime}+\text{etc.}\\
&\qquad +(\tfrac12-\tfrac1n)^mR^{(n-1)}+(\tfrac12)^mR^{(n)}\bigr]
\end{aligned}
\]
integrali a $t=0$ usque ad $t=1$ accepto. Manifesto pro valore impari ipsius
$m$ evanescet tum valor verus integralis tum valor approximatus: erit itaque
$l^{\prime}=0$, $l^{\prime\prime\prime}=0$, $l^{\mathrm{V}}=0$, $l^{\mathrm{VII}}=0$ etc. sive generaliter
$l^{(m)}=0$ pro valore impari ipsius $m$. Pro valore pari autem ipsius $m$,
formulae tribuimus formam hancce
\[
\begin{aligned}
l^{(m)}={}&\frac1{2^m(m+1)}-\frac2{n^m}\bigl((\tfrac12n)^mR
+(\tfrac12n-1)^mR^{\prime}\\ &\qquad +(\tfrac12n-2)^mR^{\prime\prime}+\text{etc.}\\
&\qquad +2^mR^{(\frac12n-2)}+R^{(\frac12n-1)}\bigr)
\end{aligned}
\]
si simul fuerit $n$ par; vel hanc
\[
\begin{aligned}
l^{(m)}={}&\frac1{2^m}\bigl(\frac1{m+1}-\frac2{n^m}\bigl(n^mR
+(n-2)^mR^{\prime}\\ &\qquad +(n-4)^mR^{\prime\prime}+\text{etc.}\\
&\qquad +3^mR^{(\frac12n-\frac32)}+R^{(\frac12n-\frac12)}\bigr)\bigr)
\end{aligned}
\]
si simul fuerit $n$ impar.
\par\SourceLeaf{180}
Si igitur per evolutionem ipsius $y$ in seriem secundum potestates ipsius
$t-\frac12$ progredientem prodit
\[
y=L+L^{\prime}(t-\tfrac12)+L^{\prime\prime}(t-\tfrac12)^2+L^{\prime\prime\prime}(t-\tfrac12)^3+\text{etc.}
\]
correctio valori approximato integralis $\int y\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ applicanda erit
\[
Ll+L^{\prime\prime}l^{\prime\prime}+L^{\prime\prime\prime\prime}l^{\prime\prime\prime\prime}+L^{\mathrm{VI}}l^{\mathrm{VI}}+\text{etc.}
\]
aut potius, quum $l^{(m)}$ necessario evanescat pro valore quovis integro ipsius $m$
haud maiori quam $n$, correctio erit
\[
L^{(n+2)}l^{(n+2)}+L^{(n+4)}l^{(n+4)}+L^{(n+6)}l^{(n+6)}+\text{etc.}
\]
pro $n$ pari, vel
\[
L^{(n+1)}l^{(n+1)}+L^{(n+3)}l^{(n+3)}+L^{(n+5)}l^{(n+5)}+\text{etc.}
\]
pro $n$ impari.

Facillime iam correctiones $l^{(m)}$ ad $k^{(m)}$ reducuntur et vice versa. Quum
enim habeatur
\[
(t-\tfrac12)^m=t^m-\tfrac12m\mathbin{.}t^{m-1}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}t^{m-2}+\text{etc.}
\]
erit
\[
l^{(m)}=k^{(m)}-\tfrac12m k^{(m-1)}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}k^{(m-2)}+\text{etc.}
\]
Et perinde fit
\[
k^{(m)}=l^{(m)}+\tfrac12m l^{(m-1)}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}l^{(m-1)}+\text{etc.}
\]

Ex posteriori formula eiicientur termini, ubi $l$ afficitur indice impari: utraque
autem continuanda est tantummodo usque ad indicem $n+1$ (inclus.). Manifesto
itaque habebimus
\[
\begin{aligned}
&\textit{pro $n$ pari}\\
&\qquad k^{(n+1)}=0\\
&\qquad k^{(n+2)}=l^{(n+2)}\\
&\qquad k^{(n+3)}=\frac{n+3}{2}\mathbin{.}l^{(n+2)}\\
&\textit{pro $n$ impari}\\
&\qquad k^{(n+1)}=l^{(n+1)}\\
&\qquad k^{(n+2)}=\frac{n+2}{2}\mathbin{.}l^{(n+1)}
\end{aligned}
\]
unde demanant observationes supra indicatae
\SourceLeaf{181}
\SeventhArticle{6}

Generaliter itaque loquendo praestabit, in applicanda methodo Cotesiana
ipsi $n$ tribuere valorem parem, seu terminorum multitudinem imparem in usum
vocare. Perparum scilicet praecisio augebitur, si loco valoris paris ipsius $n$ ad
imparem proxime maiorem ascendamus, quum error maneat eiusdem ordinis, licet
coëfficiente aliquantulum minori affectus. Contra ascendendo a valore impari
ipsius $n$ ad parem proxime sequentem, error duobus ordinibus promovebitur,
insuperque coëfficiens notabilius imminutus praecisionem augebit. Ita si quinque
termini adhibentur, sive pro $n=4$, error proxime exprimitur per $-\frac{1}{2688}K^6$
vel per $-\frac{1}{2688}L^6$; si statuitur $n=5$, error erit proxime $-\frac{11}{52500}K^6$ vel
$-\frac{11}{52500}L^6$, adeoque ne ad semissem quidem prioris depressus: contra faciendo
$n=6$, error fit proxime $=-\frac{1}{38880}K^8$ vel $=-\frac{1}{38880}L^8$, praecisioque tanto
magis aucta, quo citius series, in quam functio evolvitur, iam per se convergit.

\SeventhArticle{7}

Postquam haecce circa methodum Cotesii praemisimus, ad disquisitionem
generalem progredimur, abiiciendo conditionem, ut valores ipsius $x$ progressione
arithmetica procedant. Problema itaque aggredimur, determinare valorem integralis
$\int y\,\mathrm{d}x$ inter limites datos ex aliquot valoribus datis ipsius $y$, vel exacte vel
quam proxime. Supponamus, integrale sumendum esse ab $x=g$ usque ad
$x=g+\Delta$, introducamusque loco ipsius $x$ aliam variabilem $t=\frac{x-g}{\Delta}$, ita ut
integrale $\Delta\int y\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ investigare oporteat. Respondeant
$n+1$ valores dati ipsius $y$ hi $A,\ A^{\prime},\ A^{\prime\prime},\ A^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp A^{(n)}$ valoribus ipsius $t$ inaequalibus
his $a,\ a^{\prime},\ a^{\prime\prime},\ a^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp a^{(n)}$, designemusque per $Y$ functionem algebraicam integram
ordinis $n$ hancce:
\[
\begin{aligned}
& A\;\frac{(t-a^{\prime})(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a-a^{\prime})(a-a^{\prime\prime})(a-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a-a^{(n)})}\\[6pt]
&{}+A^{\prime}\;\frac{(t-a)(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a^{\prime}-a)(a^{\prime}-a^{\prime\prime})(a^{\prime}-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{\prime}-a^{(n)})}\\[6pt]
&{}+A^{\prime\prime}\;\frac{(t-a)(t-a^{\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a^{\prime\prime}-a)(a^{\prime\prime}-a^{\prime})(a^{\prime\prime}-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{\prime\prime}-a^{(n)})}\\[6pt]
&{}+\text{etc.}\\[6pt]
&{}+A^{(n)}\;\frac{(t-a)(t-a^{\prime})(t-a^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n-1)})}
{(a^{(n)}-a)(a^{(n)}-a^{\prime})(a^{(n)}-a^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{(n)}-a^{(n-1)})}
\end{aligned}
\]
Manifesto valores hujus functionis, si $t$ alicui quantitatum $a,\allowbreak \ a^{\prime},\allowbreak \ a^{\prime\prime},\allowbreak \ a^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp a^{(m)}$
aequalis ponitur, coincidunt cum valoribus respondentibus functionis $y$, unde per\SourceLeaf{182}
inde ut in art. 2. concludimus, $Y$ cum $y$ identicam esse. quoties $y$ quoque sit
functio algebraica integra ordinem $n$ non transscendens, aut saltem ipsius $y$ vice
fungi posse, si $y$ in seriem secundum potestates ipsius $t$ progredientem conversa
tantam convergentiam exhibeat, ut terminos altiorum ordinum negligere liceat.

\SeventhArticle{8}
Iam ad eruendum integrale $\int Y\,\mathrm{d}t$ singulas partes ipsius $Y$ consideremus.
Designemus productum,
\[
(t-a)(t-a^{\prime})(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})
\]
per $T$, fiatque per evolutionem huius producti
\[
T=t^{n+1}+\alpha t^n+\alpha^{\prime}t^{n-1}+\alpha^{\prime\prime}t^{n-2}+\text{etc.}+\alpha^{(n)}
\]
Numerator fractionis, per quam, in parte prima ipsius $Y$, multiplicata est $A$, fit
$=\frac{T}{t-a}$; numeratores in partibus sequentibus perinde sunt
$\frac{T}{t-a^{\prime}},\frac{T}{t-a^{\prime\prime}},\frac{T}{t-a^{\prime\prime\prime}}$ etc.
Denominatores vero nihil aliud sunt, nisi valores determinati horum numeratorum,
si resp. statuitur $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$ etc.: denotemus hos denominatores
resp. per $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., ita ut sit
\[
\begin{aligned}&Y=\frac{AT}{M(t-a)}+\frac{A^{\prime}T}{M^{\prime}(t-a^{\prime})}+\frac{A^{\prime\prime}T}{M^{\prime\prime}(t-a^{\prime\prime})}\\ &+\text{etc.}+\frac{A^{(n)}T}{M^{(n)}(t-a^{(n)})}\end{aligned}
\]
Quum fiat $T=0$, pro $t=a$, habemus aequationem identicam
\[
a^{n+1}+\alpha a^n+\alpha^{\prime}a^{n-1}+\alpha^{\prime\prime}a^{n-2}+\text{etc.}+\alpha^{(n)}=0
\]
adeoque
\[
\begin{aligned}
T={}&t^{n+1}-a^{n+1}+\alpha(t^n-a^n)+\alpha^{\prime}(t^{n-1}-a^{n-1})
\\ &+\alpha^{\prime\prime}(t^{n-2}-a^{n-2})+\text{etc.}\\
&+\alpha^{(n-1)}(t-a)
\end{aligned}
\]
Hinc dividendo per $t-a$ fit
\[
\begin{aligned}
\frac{T}{t-a}={}&t^n+at^{n-1}+aat^{n-2}+a^3t^{n-3}+\text{etc.}+a^n\\[4pt]
&+\alpha t^{n-1}+\alpha at^{(n-2)}+\alpha aat^{n-3}+\text{etc.}+\alpha a^{n-1}\\[4pt]
&\hspace{1.01em}+\alpha^{\prime}t^{n-2}+\alpha^{\prime}at^{n-3}+\text{etc.}+\alpha^{\prime}a^{n-2}\\[4pt]
&\hspace{2.01em}+\alpha^{\prime\prime}t^{n-3}+\text{etc.}+\alpha^{\prime\prime}a^{n-3}\\[4pt]
&\hspace{3.01em}+\text{etc. etc.}\\[4pt]
&\hspace{4.01em}+\alpha^{(n-1)}
\end{aligned}
\]
\SourceLeaf{183}
Valor huius functionis pro $t=a$ colligitur
\[
\begin{aligned}&=(n+1)a^n+n\alpha a^{n-1}+(n-1)\alpha^{\prime}a^{n-2}\\ &+(n-2)\alpha^{\prime\prime}a^{n-3}
+\text{etc.}+\alpha^{(n-1)}\end{aligned}
\]
Hinc $M$ aequalis valori ipsius $\frac{\mathrm{d}T}{\mathrm{d}t}$ pro $t=a$, uti etiam
aliunde constat. Perinde $M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$, etc. erunt valores ipsius
$\frac{\mathrm{d}T}{\mathrm{d}t}$ pro $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$ etc.

Porro invenimus valorem integralis $\int\frac{T\,\mathrm{d}t}{t-a}$, a $t=0$ usque ad $t=1$,
\[
\begin{aligned}
={}&\frac{1}{n+1}+\frac{a}{n}+\frac{aa}{n-1}+\frac{a^3}{n-2}+\text{etc.}+a^n\\[4pt]
&+\frac{\alpha}{n}+\frac{\alpha a}{n-1}+\frac{\alpha aa}{n-2}+\text{etc.}+\alpha a^{n-1}\\[4pt]
&\hspace{5.01em}+\frac{\alpha^{\prime}}{n-1}+\frac{\alpha^{\prime}a}{n-2}+\text{etc.}+\alpha^{\prime}a^{n-2}\\[4pt]
&\hspace{6.01em}+\frac{\alpha^{\prime\prime}}{n-2}+\text{etc.}+\alpha^{\prime\prime}a^{n-3}\\[4pt]
&\hspace{7.01em}+\text{etc. etc.}\\[4pt]
&\hspace{8.01em}+\alpha^{(n-1)}
\end{aligned}
\]
quos terminos ordine sequenti disponemus:
\[
\begin{aligned}
&a^n+\alpha a^{n-1}+\alpha^{\prime}a^{n-2}+\alpha^{\prime\prime}a^{n-3}+\text{etc.}+\alpha^{(n-1)}\\[4pt]
&\quad+\tfrac12(a^{n-1}+\alpha a^{n-2}+\alpha^{\prime}a^{n-3}+\text{etc.}+\alpha^{(n-2)})\\[4pt]
&\quad+\tfrac13(a^{n-2}+\alpha a^{n-3}+\alpha^{\prime}a^{n-4}+\text{etc.}+\alpha^{(n-3)})\\[4pt]
&\quad+\tfrac14(a^{n-3}+\alpha a^{n-4}+\alpha^{\prime}a^{n-5}+\text{etc.}+\alpha^{(n-4)})\\[4pt]
&\quad+\text{etc.}\\[4pt]
&\quad+\frac{1}{n-1}(aa+\alpha a+\alpha^{\prime})\\[4pt]
&\quad+\frac{1}{n}(a+\alpha)\\[4pt]
&\quad+\frac{1}{n+1}
\end{aligned}
\]
Sed manifesto eadem quantitas prodit, si in producto e multiplicatione functionis
$T$ in seriem infinitam
\[
t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}\ \text{etc.}
\]
orto, reiectis omnibus terminis, qui implicant potestates ipsius $t$ exponentibus
negativis (sive brevius, in producti parte ea, quae est functio integra ipsius $t$)
pro $t$ scribitur $a$. Supponamus itaque. fieri\HistoricalNote{19}
\[
T(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.})=T^{\prime}+T^{\prime\prime}
\]
\SourceLeaf{184}
ita ut $T^{\prime}$ sit functio integra ipsius $t$ in hoc producto contenta, $T^{\prime\prime}$ vero pars
altera, scilicet series descendens in infinitumque excurrens. Quo facto valor integralis
$\int\frac{T\,\mathrm{d}t}{t-a}$ a $t=0$ usque ad $t=1$ aequalis erit valori functionis $T^{\prime}$
pro $t=a$. Quodsi itaque valores determinatos functionis
\[
\frac{T^{\prime}}{\left(\dfrac{\mathrm{d}T}{\mathrm{d}t}\right)}
\]
pro $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$ etc. usque ad $t=a^{(n)}$ resp. per
$R,R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp R^{(n)}$ denotamus, integrale $\int Y\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ fiet
\[
=RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{etc.}+R^{(n)}A^{(n)}
\]
quod per $\Delta$ multiplicatum exhibebit valorem vel verum vel approximatum integralis
$\int y\,\mathrm{d}x$ ab $x=g$ usque ad $x=g+\Delta$.

\SeventhArticle{9}
Hae operationes aliquanto facilius perficiuntur, si loco indeterminatae $t$
introducitur alia $u=2t-1$. Scribimus quoque brevitatis caussa $b=2a-1$,
$b^{\prime}=2a^{\prime}-1$, $b^{\prime\prime}=2a^{\prime\prime}-1$ etc. Transeat $T$, substituto pro $t$ valore
$\tfrac12u+\tfrac12$, in $\frac{U}{2^{n+1}}$, sive sit
\[
U=(u-b)(u-b^{\prime})(u-b^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(u-b^n)
\]
Erit itaque $\frac{\mathrm{d}T}{\mathrm{d}t}=\frac{1}{2^n}\cdot\frac{\mathrm{d}U}{\mathrm{d}u}$,
adeoque $M,M^{\prime},M^{\prime\prime}$ etc. valores determinati ipsius
$\frac{1}{2^n}\cdot\frac{\mathrm{d}U}{\mathrm{d}u}$, si deinceps statuitur $u=b$, $u=b^{\prime}$, $u=b^{\prime\prime}$ etc.

Quum series $t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.}$ nihil aliud sit quam
$\log.\frac{1}{1-t^{-1}}=\log\frac{1+u^{-1}}{1-u^{-1}}$:
per substitutionem $t=\tfrac12u+\tfrac12$ necessario transibit in
$2u^{-1}+\tfrac23u^{-3}+\tfrac25u^{-5}+\tfrac27u^{-7}+\text{etc.}$ Quodsi itaque statuimus
\[
U(u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{etc.})=U^{\prime}+U^{\prime\prime}
\]
ita ut $U^{\prime}$ sit functio integra ipsius $u$ in hoc producto contenta, $U^{\prime\prime}$ vero pars
altera, puta series descendens infinita, patet esse
\[
T^{\prime}+T^{\prime\prime}=\frac{1}{2^n}(U^{\prime}+U^{\prime\prime})
\]
Sed manifesto $T^{\prime}$, tamquam functio integra ipsius $t$, per substitutionem
$t=\tfrac12u+\tfrac12$ necessario functionem integram ipsius $u$ producet: contra $T^{\prime\prime}$,
quae non continet nisi potestates negativas ipsius $t$, per eandem substitutionem
tantummodo potesta\SourceLeaf{185}tes negativas ipsius $u$ gignet. Quam ob rem $U^{\prime}$ nihil aliud erit quam $2^nT^{\prime}$ per hanc substitutionem transformata, ac perinde $U^{\prime\prime}$ producta erit ex $2^nT^{\prime\prime}$. Nihil itaque intererit, sive in $\dfrac{T^{\prime}}{\left(\dfrac{\mathrm{d}T}{\mathrm{d}t}\right)}$ substituamus $t=a$, sive in $\dfrac{U^{\prime}}{\left(\dfrac{\mathrm{d}U}{\mathrm{d}u}\right)}$ faciamus $u=b$, unde colligimus, $R, R^{\prime}, R^{\prime\prime}, R^{\prime\prime\prime}$ etc. etiam esse valores determinatos functionis $\dfrac{U^{\prime}}{\left(\dfrac{\mathrm{d}U}{\mathrm{d}u}\right)}$ pro $u=b$. $u=b^{\prime},\ u=b^{\prime\prime},\ u=b^{\prime\prime\prime}$ etc.

\SeventhArticle{10}
Antequam ulterius progrediamur, haecce praecepta per exemplum illustrabimus. Sit $n=5$, statuamusque $a=0,\ a^{\prime}=\frac15,\ a^{\prime\prime}=\frac25,\ a^{\prime\prime\prime}=\frac35,\ a^{\prime\prime\prime\prime}=\frac45,\ a^{\prime\prime\prime\prime\prime}=1$. Hinc fit
\[
T=t^6-3t^5+\tfrac{17}{5}t^4-\tfrac95t^3+\tfrac{274}{625}tt-\tfrac{24}{625}t
\]
Multiplicando per $t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\frac14t^{-4}+$ etc. obtinemus
\[
T^{\prime}=t^5-\tfrac52t^4+\tfrac{67}{30}t^3-\tfrac{17}{20}tt+\tfrac{913}{7500}t-\tfrac{19}{7500}
\]
Valores itaque co\"efficientium $R, R^{\prime}, R^{\prime\prime}, R^{\prime\prime\prime}, R^{\prime\prime\prime\prime}, R^{\prime\prime\prime\prime\prime}$ exprimuntur per functionem fractam
\[
\frac{\begin{gathered}t^5-\frac25t^4+\frac{67}{30}t^3\\-\frac{17}{20}tt+\frac{913}{7500}t-\frac{19}{7500}\end{gathered}}
{\begin{gathered}6t^5-15t^4+\frac{68}{5}t^3\\-\frac{27}{5}tt+\frac{548}{625}t-\frac{24}{625}\end{gathered}}
\]
in qua pro $t$ deinceps substituendi sunt valores $0,\ \frac15,\ \frac25,\ \frac35,\ \frac45,\ 1$. Aliquanto brevior est methodus altera, quae suppeditat $b=-1,\ b^{\prime}=-\frac35,\ b^{\prime\prime}=-\frac15,\ b^{\prime\prime\prime}=\frac15,\ b^{\prime\prime\prime\prime}=\frac35,\ b^{\prime\prime\prime\prime\prime}=1$
\[
\begin{aligned}
U&=u^6-\tfrac75u^4+\tfrac{259}{625}uu-\tfrac9{625}\\
U^{\prime}&=u^5-\tfrac{16}{15}u^3+\tfrac{277}{1875}u
\end{aligned}
\]
unde $R.\ R^{\prime},\ R^{\prime\prime}$ etc. erunt valores functionis fractae
\[
\frac{u^4-\frac{16}{15}uu+\frac{277}{1875}}
{6u^4-\frac{28}{5}uu+\frac{518}{625}}
\]
pro $u=-1,\ u=-\frac35,\ u=-\frac15$ etc. Utraque methodus eosdem numeros profert, quos in art. 4. ex Harmonia Mensurarum tradidimus. Ceterum in casu tali, qualem hocce exemplum sistit, ubi $a, a^{\prime}, a^{\prime\prime}$ etc. sunt quantitates rationales, valores denominatoris $\frac{\mathrm{d}T}{\mathrm{d}t}$ commodius in forma primitiva computantur, puta $(a-a^{\prime})(a-a^{\prime\prime}).(a-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a-a^{(n)})$ pro $t=a$ ac perinde de reliquis. Idem valet de denominatore $\frac{\mathrm{d}U}{\mathrm{d}u}$, qui pro $u=b$ fit $=(b-b^{\prime})(b-b^{\prime\prime})(b-b^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(b-b^{(n)})$.

\SourceLeaf{186}
\SeventhArticle{11}
Quoties $a, a^{\prime}, a^{\prime\prime}$ etc. vel ex parte vel omnes sunt irrationales,. utilis erit transformatio functionis fractae, ex qua numeros $R, R^{\prime}, R^{\prime\prime}$ etc. derivamus, in functionem integram: principia talis transformationis, quum in libris algebraicis non inveniantur, hoc loco breviter explicabimus. Propositis scilicet tribus functionibus integris $Z,\zeta,\zeta^{\prime}$ indeterminatae $z$, quaeritur functio integra, quae fractae $\frac Z\zeta$ vice fungi possit, quatenus pro $z$ accipitur radix quaecunque aequationis $\zeta^{\prime}=0$. Supponemus autem, $\zeta$ pro nullo horum valorum ipsius $z$ evanescere, sive quod eodem redit, $\zeta$ atque $\zeta^{\prime}$. nullum divisorem communem indeterminatum implicare. Exponentes potestatum altissimarum ipsius $z$ in $\zeta$ atque $\zeta^{\prime}$ per $k,k^{\prime}$ denotabimus.

Dividatur sueto more $\zeta$ per $\zeta^{\prime}$, donec residui ordo infra $k^{\prime}$ depressus sit; statuatur residuum $=\frac{\zeta^{\prime\prime}}{\lambda}$, eiusque ordo $=k^{\prime\prime}$, ita ut $\frac1\lambda z^{k^{\prime\prime}}$ sit residui terminus altissimus; divisionis quotientem ponemus $=\frac p\lambda$. Perinde ex divisione functionis $\zeta^{\prime}$ per $\zeta^{\prime\prime}$ prodeat residuum $\frac{\zeta^{\prime\prime\prime}}{\lambda^{\prime}}$ ordinis $k^{\prime\prime\prime}$, quotiens $\frac{p^{\prime}}{\lambda^{\prime}}$; dein rursus e divisione functionis $\zeta^{\prime\prime}$ per $\zeta^{\prime\prime\prime}$ prodeat residuum $\frac{\zeta^{\prime\prime\prime\prime}}{\lambda^{\prime\prime}}$ ordinis $k^{\prime\prime\prime\prime}$ atque quotiens $\frac{p^{\prime\prime}}{\lambda^{\prime\prime}}$ et sic porro, donec in serie functionum $\zeta^{\prime\prime},\ \zeta^{\prime\prime\prime}.\ \zeta^{\prime\prime\prime\prime}$ etc., quae singulae terminum suum altissimum co\"efficiente $1$ affectum habebunt, perveniatur ad $\zeta^{(m)}=1$. Hoc tandem evenire debere facile perspicitur, quum quaelibet functionum $\zeta,\ \zeta^{\prime}\ \zeta^{\prime\prime},\ \zeta^{\prime\prime\prime}$ etc. cum praecedenti divisorem communem indeterminatum habere nequeat, adeoque certo divisio absque residuo fieri nequeat, quamdiu divisor fuerit ordinis maioris quam $0$. Habebimus igitur seriem aequationum
\[
\begin{aligned}
\zeta^{\prime\prime}&=\lambda\zeta-p\zeta^{\prime}\\
\zeta^{\prime\prime\prime}&=\lambda^{\prime}\zeta^{\prime}-p^{\prime}\zeta^{\prime\prime}\\
\zeta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}\zeta^{\prime\prime}-p^{\prime\prime}\zeta^{\prime\prime\prime}\\
\zeta^{\prime\prime\prime\prime\prime}&=\lambda^{\prime\prime\prime}\zeta^{\prime\prime\prime}-p^{\prime\prime\prime}\zeta^{\prime\prime\prime\prime}\\
&\text{etc. usque ad}\\
\zeta^{(m)}&=\lambda^{(m-2)}\zeta^{(m-2)}-p^{(m-2)}\zeta^{(m-1)}
\end{aligned}
\]
ubi $\zeta^{\prime\prime},\allowbreak \ \zeta^{\prime\prime\prime},\allowbreak \ \zeta^{\prime\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\zeta^{(m)}$ sunt functiones integrae ipsius $z$ ordinis $k^{\prime\prime},\allowbreak \ k^{\prime\prime\prime},\allowbreak \ k^{\prime\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp k^{(m)}$; numeri $k^{\prime},\allowbreak \ k^{\prime\prime},\allowbreak \ k^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp k^{(m)}$ continuo decrescentes usque ad ultimum $k^{(m)}=0$; $p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime}$ etc. quoque functiones integrae ipsius $z$ ordinis $k-k^{\prime},\allowbreak \ k^{\prime}-k^{\prime\prime},\allowbreak \ k^{\prime\prime}-k^{\prime\prime\prime},\allowbreak \ k^{\prime\prime\prime}-k^{\prime\prime\prime\prime}$ etc. (excepto casu, ubi $k<k^{\prime}$, in quo manifesto statui debet $p=0$).

His ita praeparatis formamus \textit{secundam} seriem functionum integrarum ipsius $z$, puta $\eta,\ \eta^{\prime},\ \eta^{\prime\prime},\ \eta^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\eta^{(m)}$. Et quidem statuemus $\eta=1,\ \eta^{\prime}=0$, reliquas vero
\SourceLeaf{187}
singulas e binis praecedentibus per eandem legem derivamus, per quam functiones $\zeta,\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}$ etc. inter se nexae sunt, scilicet per aequationes
\[
\begin{aligned}
\eta^{\prime\prime}&=\lambda\eta-p\eta^{\prime}\\
\eta^{\prime\prime\prime}&=\lambda^{\prime}\eta^{\prime}-p^{\prime}\eta^{\prime\prime}\\
\eta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}\eta^{\prime\prime}-p^{\prime\prime}\eta^{\prime\prime\prime}\\
\eta^{\prime\prime\prime\prime\prime}&=\lambda^{\prime\prime\prime}\eta^{\prime\prime\prime}-p^{\prime\prime\prime}\eta^{\prime\prime\prime\prime}\quad\text{etc. usque ad}\\
\eta^{(m)}&=\lambda^{(m-2)}\eta^{(m-2)}-p^{(m-2)}\eta^{(m-1)}
\end{aligned}
\]
Manifesto $\eta^{\prime\prime}=\lambda$ hic est ordinis $0$; $\eta^{\prime\prime\prime}=-\lambda p^{\prime}$ ordinis $k^{\prime}-k^{\prime\prime}$, et perinde sequentes $\eta^{\prime\prime\prime\prime},\eta^{\prime\prime\prime\prime\prime}$ etc. resp. ordinis $k^{\prime}-k^{\prime\prime\prime},\ k^{\prime}-k^{\prime\prime\prime\prime}$ etc., ita ut ultima $\eta^{(m)}$ ascendat ad ordinem $k^{\prime}-k^{(m-1)}$.

Porro consideremus \textit{tertiam} functionum seriem, $\zeta-\zeta\eta,\ \zeta^{\prime}-\zeta\eta^{\prime},\ \zeta^{\prime\prime}-\zeta\eta^{\prime\prime},\ \zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime}$ etc., inter cuius terminos quosvis ternos consequentes manifesto similis relatio intercedet, scilicet
\[
\begin{aligned}
\zeta^{\prime\prime}-\zeta\eta^{\prime\prime}&=\lambda(\zeta-\zeta\eta)-p(\zeta^{\prime}-\zeta\eta^{\prime})\\
\zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime}&=\lambda^{\prime}(\zeta^{\prime}-\zeta\eta^{\prime})-p^{\prime}(\zeta^{\prime\prime}-\zeta\eta^{\prime\prime})\\
\zeta^{\prime\prime\prime\prime}-\zeta\eta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}(\zeta^{\prime\prime}-\zeta\eta^{\prime\prime})-p^{\prime\prime}(\zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime})
\end{aligned}
\]
Iam prima harum functionum fit $=0$, secunda $=\zeta^{\prime}$: hinc facile colligitur, singulas per $\zeta^{\prime}$ divisibiles fore.

Hinc autem nullo negotio sequitur, loco fractionis $\frac Z\zeta$ adoptari posse functionem integram $Z\eta^{(m)}$, quatenus quidem ipsi $z$ non tribuantur alii valores nisi qui sint radices aequationis $\zeta^{\prime}=0$: manifesto enim differentia $\frac{Z(1-\zeta\eta^{(m)})}{\zeta}$ pro tali valore ipsius $z$ necessario evanescit, quum $1-\zeta\eta^{(m)}=\zeta^{(m)}-\zeta\eta^{(m)}$ per $\zeta^{\prime}$ sit divisibilis.

Loco functionis $Z\eta^{(m)}$ etiam adoptari poterit eius residuum ex divisione per $\zeta^{\prime}$ ortum, cuius ordo erit inferior ordine functionis $\zeta^{\prime}$.

Ceterum hocce residuum commodius per algorithmum sequentem immediate eruere licet. Formentur aequationes sequentes
\[
\begin{aligned}
Z&=q^{\prime}\zeta^{\prime}+Z^{\prime}\\
Z^{\prime}&=q^{\prime\prime}\zeta^{\prime\prime}+Z^{\prime\prime}\\
Z^{\prime\prime}&=q^{\prime\prime\prime}\zeta^{\prime\prime\prime}+Z^{\prime\prime\prime}\\
Z^{\prime\prime\prime}&=q^{\prime\prime\prime\prime}\zeta^{\prime\prime\prime\prime}+Z^{\prime\prime\prime\prime}\quad\text{etc. usque ad}\\
Z^{(m-1)}&=q^{(m)}\zeta^{(m)}+Z^{(m)}
\end{aligned}
\]
\SourceLeaf{188}
scilicet deinceps dividendo $Z$ per $\zeta^{\prime}$, dein residuum primae divisionis $Z^{\prime}$ per $\zeta^{\prime\prime}$, tum residuum secundae divisionis per $\zeta^{\prime\prime\prime}$ ac sic porro. Quum residuum semper ad ordinem inferiorem pertineat quam divisor, ordo functionum $Z^{\prime},Z^{\prime\prime},Z^{\prime\prime\prime},Z^{\prime\prime\prime\prime}$ etc. erit resp. inferior quam $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}$ etc.; ultima vero $Z^{(m)}$ necessario fit $=0$, quum divisor $\zeta^{(m)}$ sit $=1$. Habemus itaque
\[
Z=q^{\prime}\zeta^{\prime}+q^{\prime\prime}\zeta^{\prime\prime}+q^{\prime\prime\prime}\zeta^{\prime\prime\prime}+q^{\prime\prime\prime\prime}\zeta^{\prime\prime\prime\prime}+\text{etc.}+q^{(m)}\zeta^{(m)}
\]
Quatenus autem pro $z$ solae radices aequationis $\zeta^{\prime}=0$ accipiuntur, fit $\zeta^{\prime}=0$, $\zeta^{\prime\prime}=\zeta\eta^{\prime\prime}$, $\zeta^{\prime\prime\prime}=\zeta\eta^{\prime\prime\prime}$, $\zeta^{\prime\prime\prime\prime}=\zeta\eta^{\prime\prime\prime\prime}$ etc., unde sub eadem restrictione erit
\[
\frac{Z}{\zeta}=q^{\prime\prime}\eta^{\prime\prime}+q^{\prime\prime\prime}\eta^{\prime\prime\prime}+q^{\prime\prime\prime\prime}\eta^{\prime\prime\prime\prime}+\text{etc.}+q^{(m)}\eta^{(m)}
\]
Ordo vero huius expressionis necessario erit infra $k^{\prime}$: quum enim ordo quotientium $q^{\prime\prime},q^{\prime\prime\prime},q^{\prime\prime\prime\prime}$ etc. esse debeat infra $k^{\prime}-k^{\prime\prime}$, $k^{\prime\prime}-k^{\prime\prime\prime}$, $k^{\prime\prime\prime}-k^{\prime\prime\prime\prime}$ etc., ordo singularum partium $q^{\prime\prime}\eta^{\prime\prime}$, $q^{\prime\prime\prime}\eta^{\prime\prime\prime}$, $q^{\prime\prime\prime\prime}\eta^{\prime\prime\prime\prime}$ etc. erit infra $k^{\prime}-k^{\prime\prime}$, $k^{\prime}-k^{\prime\prime\prime}$, $k^{\prime}-k^{\prime\prime\prime\prime}$ etc.

Denique adhuc observamus, si forte inter valores indeterminatae $z$, quos in fractione $\frac{Z}{\zeta}$ substituere oporteat, rationales cum irrationalibus mixti reperiantur, magis e re fore, illos ab his separare atque hos solos in aequatione $\zeta^{\prime}=0$ comprehendere. Pro rationalibus enim valoribus calculi compendio opus non erit; pro irrationalibus autem calculus tanto simplicior erit, quo minor fuerit gradus functionis integrae, ad quam fractam reducere licet.

\SeventhArticle{12}
Ecce nunc exemplum transformationis in art. praec explicatae. Proposita sit functio fracta
\[
\frac{z^6-\frac{50}{39}z^4+\frac{283}{715}zz-\frac{256}{15015}}{7z^6-\frac{105}{13}z^4+\frac{315}{143}zz-\frac{35}{429}}
\]
in qua $z$ indefinite repraesentat radices aequationis
\[
z^7-\frac{21}{13}z^5+\frac{105}{143}z^3-\frac{35}{429}z=0
\]
Si hic omnes septem radices complecti vellemus, ad functionem integram sexti ordinis delaberemur. Manifesto autem pro valore rationali $z=0$ computus fractionis obvius est, datque valorem $\frac{256}{1225}$: quapropter seposita hac radice in aequatione sexti gradus subsistemus:
\SourceLeaf{189}
\[
z^6-\frac{21}{13}z^4+\frac{105}{143}zz-\frac{35}{429}=0
\]
quo pacto facile praevidemus orturam esse functionem integram quarti ordinis. Iam ex applicatione praeceptorum praecedentium prodeunt sequentia:
\[
\begin{aligned}
\zeta&=7z^6-\frac{105}{13}z^4+\frac{315}{143}zz-\frac{35}{429}\\[5pt]
\zeta^{\prime}&=z^6-\frac{21}{13}z^4+\frac{105}{143}zz-\frac{35}{429}\\[5pt]
\zeta^{\prime\prime}&=z^4-\frac{10}{11}zz+\frac{5}{33}\\[5pt]
\zeta^{\prime\prime\prime}&=zz-\frac{3}{7}\\[5pt]
\zeta^{\prime\prime\prime\prime}&=1
\end{aligned}\]
\[\begin{aligned}
\lambda&=\frac{13}{42}&p&=\frac{13}{6}\\[5pt]
\lambda^{\prime}&=-\frac{4719}{280}&p^{\prime}&=-\frac{4719}{280}zz+\frac{3333}{280}\\[5pt]
\lambda^{\prime\prime}&=-\frac{147}{8}&p^{\prime\prime}&=-\frac{147}{8}zz+\frac{777}{88}
\end{aligned}\]
\[\begin{aligned}
\eta&=1\\[5pt]
\eta^{\prime}&=0\\[5pt]
\eta^{\prime\prime}&=\frac{13}{42}\\[5pt]
\eta^{\prime\prime\prime}&=\frac{20449}{3920}zz-\frac{14443}{3920}\\[5pt]
\eta^{\prime\prime\prime\prime}&=\frac{61347}{640}z^4-\frac{127413}{1120}zz+\frac{120263}{4480}
\end{aligned}\]
\[\begin{aligned}
Z&=z^6-\frac{50}{39}z^4+\frac{283}{715}zz-\frac{256}{15015};&q^{\prime}&=1\\[5pt]
Z^{\prime}&=\frac{1}{3}z^4-\frac{22}{65}zz+\frac{323}{5005}&q^{\prime\prime}&=\frac{1}{3}\\[5pt]
Z^{\prime\prime}&=-\frac{76}{2145}zz+\frac{632}{45045}&q^{\prime\prime\prime}&=-\frac{76}{2145}\\[5pt]
Z^{\prime\prime\prime}&=-\frac{4}{3465}&q^{\prime\prime\prime\prime}&=-\frac{4}{3465}
\end{aligned}
\]
Hinc tandem derivatur functio integra fractioni propositae aequivalens:
\[
-\frac{1859}{16800}z^4-\frac{1573}{29400}zz+\frac{7947}{39200}
\]

\SeventhArticle{13}
Ad determinandum gradum praecisionis, qua formula nostra integralis $RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{etc.}+R^{(n)}A^{(n)}$ gaudet, statuamus generaliter
\[
Ra^m+R^{\prime}a^{\prime}{}^m+R^{\prime\prime}a^{\prime\prime}{}^m+\text{etc.}+R^{(n)}a^{(n)m}=\frac{1}{m+1}-k^{(m)}
\]
ita ut $k^{(m)}$ sit differentia inter integralis $\int t^m\,\mathrm{d}t$ a $t=0$ usque ad $t=1$ sumti valorem verum atque approximatum. Habebimus itaque, singulis fractionibus in series evolutis,
\SourceLeaf{190}
\[
\begin{aligned}
&\frac{R}{t-a}+\frac{R^{\prime}}{t-a^{\prime}}+\frac{R^{\prime\prime}}{t-a^{\prime\prime}}+\text{etc.}+\frac{R^{(n)}}{t-a^{(n)}}\\
&\quad=(1-k)t^{-1}+(\tfrac12-k^{\prime})t^{-2}+(\tfrac13-k^{\prime\prime})t^{-3}\\ &\qquad+(\tfrac14-k^{\prime\prime\prime})t^{-4}+\text{etc.}\\
&\quad=t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.}-\theta
\end{aligned}
\]
si statuimus
\[
\theta=kt^{-1}+k^{\prime}t^{-2}+k^{\prime\prime}t^{-3}+k^{\prime\prime\prime}t^{-4}+\text{etc.}
\]
sive potius (quum iam sciamus, $k$, $k^{\prime}$, $k^{\prime\prime}$, $k^{\prime\prime\prime}$ etc. usque ad $k^{(n)}$ sponte evanescere debere)
\[
\theta=k^{(n+1)}t^{-(n+2)}+k^{(n+2)}t^{-(n+3)}+k^{(n+3)}t^{-(n+4)}+\text{etc.}
\]

Multiplicando per $T$ fit
\[
\begin{aligned}&T\left(\frac{R}{t-a}+\frac{R^{\prime}}{t-a^{\prime}}+\frac{R^{\prime\prime}}{t-a^{\prime\prime}}+\text{etc.}+\frac{R^{(n)}}{t-a^{(n)}}\right)\\ &=T^{\prime}+T^{\prime\prime}-T\theta\end{aligned}
\]
Pars prior huius aequationis est functio integra ipsius $t$ ordinis $n$, eiusque valores determinati pro $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$ etc. resp. fiunt $MR$, $M^{\prime}R^{\prime}$, $M^{\prime\prime}R^{\prime\prime}$ etc.: quapropter, quum eadem valeant de functione $T^{\prime}$, uti ex ipso modo numeros $R$, $R^{\prime}$, $R^{\prime\prime}$ etc. determinandi perspicuum est, necessario illa pars prior aequationis identica esse debet cum $T^{\prime}$, adeoque $T^{\prime\prime}=T\theta$. Oritur itaque $\theta$ ex evolutione fractionis $\frac{T^{\prime\prime}}{T}$, quo pacto co\"efficientes $k^{(n+1)}$, $k^{(n+2)}$ etc. quousque libet determinari poterunt. Quibus inventis correctio valoris nostri approximati integralis $\int y\,\mathrm{d}t$ erit
\[
=k^{(n+1)}K^{(n+1)}+k^{(n+2)}K^{(n+2)}+\text{etc.}
\]
si series, in quam evolvitur $y$, est
\[
y=K+K^{\prime}t+K^{\prime\prime}tt+K^{\prime\prime\prime}t^3+\text{etc.}
\]

\SeventhArticle{14}
Si magis placet, correctionem exprimere per co\"efficientes seriei secundum potestates ipsius $t-\tfrac12$ progredientis
\[
y=L+L^{\prime}(t-\tfrac12)+L^{\prime\prime}(t-\tfrac12)^2+L^{\prime\prime\prime}(t-\tfrac12)^3+\text{etc.}
\]
illa erit
\SourceLeaf{191}
\[
=l^{(n+1)}L^{(n+1)}+l^{(n+2)}L^{(n+2)}+l^{(n+3)}L^{(n+3)}+\text{etc.}
\]
si generaliter per $l^{(m)}$ exprimimus correctionem valoris approximati integralis $\int(t-\tfrac12)^m\,\mathrm{d}t$. Hae correctiones $l^{(m)}$ cum correctionibus $k^{(m)}$ nexae erunt per aequationem
\[
\begin{aligned}&l^{(m)}=k^{(m)}-\tfrac12mk^{(m-1)}+\tfrac14\cdot\frac{m\cdot m-1}{1\cdot2}k^{(m-2)}\\ &-\tfrac18\cdot\frac{m\cdot m-1\cdot m-2}{1\cdot2\cdot3}k^{(m-3)}+\text{etc.}\end{aligned}
\]
Quo vero illas independenter eruere possimus, perpendamus, functionem $\theta$ per substitutionem $t=\tfrac12u+\tfrac12$ transire in
\[
\begin{aligned}
&\phantom{{}+{}}2k(u^{-1}-u^{-2}+u^{-3}-u^{-4}+\text{etc.})\\
&+4k^{\prime}(u^{-2}-2u^{-3}+3u^{-4}-4u^{-5}+\text{etc.})\\
&+8k^{\prime\prime}(u^{-3}-3u^{-4}+6u^{-5}-10u^{-6}+\text{etc.})\\
&+16k^{\prime\prime\prime}(u^{-4}-4u^{-5}+10u^{-6}-20u^{-7}+\text{etc.})\\
&+\text{etc.}
\end{aligned}
\]
sive in
\[
\begin{aligned}
&2ku^{-1}+4(k^{\prime}-\tfrac12)u^{-2}+8(k^{\prime\prime}-\tfrac12\cdot2k^{\prime}+\tfrac14k)u^{-3}\\
&\qquad+16(k^{\prime\prime\prime}-\tfrac12\cdot3k^{\prime\prime}+\tfrac14\cdot3k^{\prime}-\tfrac18k)u^{-4}+\text{etc.}
\end{aligned}
\]
sive in
\[
2lu^{-1}+4l^{\prime}u^{-2}+8l^{\prime\prime}u^{-3}+16l^{\prime\prime\prime}u^{-4}+\text{etc.}
\]
sive denique, quum a priori sciamus, $l$, $l^{\prime}$, $l^{\prime\prime}$, $l^{\prime\prime\prime}$ etc. usque ad $l^{(n)}$ sponte evanescere, in
\[
\begin{aligned}&2^{n+2}l^{(n+1)}u^{-(n+2)}+2^{n+3}l^{(n+2)}u^{-(n+3)}\\ &+2^{n+4}l^{(n+4)}u^{-(n+4)}+\text{etc.}\end{aligned}
\]
At $\theta=\frac{T^{\prime\prime}}{T}$; quare quum $T$, $T^{\prime\prime}$ per substitutionem $t=\tfrac12u+\tfrac12$ transeant in $\frac{U}{2^{n+1}}$, $\frac{U^{\prime\prime}}{2^n}$, (art. 9), functio $\theta$ per eandem substitutionem transibit in $\frac{2U^{\prime\prime}}{U}$. Quodsi itaque seriem ex evolutione fractionis $\frac{U^{\prime\prime}}{U}$ oriundam per $\Omega$ designamus, erit
\[
\begin{aligned}&\Omega=2^{n+1}l^{(n+1)}u^{-(n+2)}+2^{n+2}l^{(n+2)}u^{-(n+3)}\\ &+2^{n+3}l^{(n+3)}u^{-(n+4)}+\text{etc.}\end{aligned}
\]
quo pacto co\"efficientes $l^{(n+1)}$, $l^{(n+2)}$ etc. quousque lubet erui poterunt.

Ita in exemplo art. 10 invenimus
\[
\begin{aligned}
U^{\prime\prime}&=-\tfrac{176}{13125}u^{-1}-\tfrac{304}{28125}u^{-3}-\tfrac{2576}{309375}u^{-5}-\text{etc.}\\
\Omega&=-\tfrac{176}{13125}u^{-7}-\tfrac{832}{28125}u^{-9}-\tfrac{189856}{4296875}u^{-11}-\text{etc.}
\end{aligned}
\]

\SourceLeaf{192}
adeoque correctio valoris approximati integralis
\[
=-\frac{11}{52500}L^{\mathrm{VI}}-\frac{13}{112500}L^{\mathrm{VIII}}-\frac{5933}{137500000}L^{\mathrm{X}}-\text{etc.}
\]
\SeventhArticle{15}
Coëfficiens $K^{(m)}$ functionis $y$ in seriem evolutae fit, per theorema \textsc{Taylori},
aequalis valori ipsius
\[
\frac{1}{1.2.3\mathinner{.\,.\,.\,.}m}\mathbin{.}\frac{\mathrm{d}^m y}{\mathrm{d}t^m}
\quad\text{sive}\quad
\frac{\Delta^m}{1.2.3\mathinner{.\,.\,.\,.}m}\mathbin{.}\frac{\mathrm{d}^m y}{\mathrm{d}x^m}
\]
pro $t=0$ sive $x=g$; perinde coëfficiens $L^{(m)}$ est valor eiusdem expressionis
pro $t=\frac12$ sive $u=0$ sive $x=g+\frac12\Delta$: utrique coëfficienti \textit{ordinem} $m$ tribuemus. Generaliter itaque loquendo integratio nostra usque ad ordinem $n$ inclus.
exacta erit, quicunque valores pro $a,a^{\prime},a^{\prime\prime}\mathinner{.\,.\,.\,.}a^{(n)}$ accipiantur. Attamen hinc
nihil obstat, quominus pro valoribus harum quantitatum scite electis praecisio ad
altiorem gradum evehatur. Ita iam supra vidimus, in methodo \textsc{Cotesii} i. e. pro
$a=0,a^{\prime}=\frac1n,a^{\prime\prime}=\frac2n,a^{\prime\prime\prime}=\frac3n$ etc. praecisionem sponte ad ordinem $n+1$ inclus.
extendi, quoties $n$ sit numerus par. Generaliter patet, si valores $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc.
ita fuerint electi, ut in functione $T^{\prime\prime}$ vel $U^{\prime\prime}$ ab initio excidat terminus unus pluresve, praecisionem totidem gradibus ultra ordinem $n$ promotum iri, quot termini
exciderint. Hinc facile colligitur, quum multitudo quantitatum quas eligere conceditur sit $n+1$, per idoneam earum determinationem praecisionem semper ad
ordinem $2n+1$ inclus. evehi posse, quo pacto adiumento $n+1$ terminorum eundem praecisionis ordinem assequi licebit, ad quem attingendum $2n+1$ vel $2n+2$
terminos in usum vocare oporteret, si \textsc{Cotesii} methodum sequeremur.

\SeventhArticle{16}
Totum hoc negotium in eo vertitur, ut pro quovis valore dato ipsius $n$ functionem $T$ eruamus formae $t^{n+1}+\alpha t^n+\alpha^{\prime}t^{n-1}+\alpha^{\prime\prime}t^{n-2}$ etc. itaque comparatam, ut
in producto
\[
T(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.})
\]
evoluto potestates $t^{-1},t^{-2},t^{-3}\mathinner{.\,.\,.\,.}t^{-(n+1)}$ omnes nanciscantur coëfficientem $0$;
aut si magis placet, functionem $U$ formae $u^{n+1}+\beta u^n+\beta^{\prime}u^{n-1}+\beta^{\prime\prime}u^{n-2}+$ etc.,
cuius productum per $u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\frac17u^{-7}+$ etc. liberum evadat a potesta\SourceLeaf{193}%
tibus $u^{-1},u^{-2},u^{-3},u^{-4}\mathinner{.\,.\,.\,.}u^{-(n+1)}$. Modus posterior aliquanto simplicior erit:
quum enim facile perspiciatur, coëfficientes ipsius $U$, ut conditioni praescriptae
satisfiat, alternatim evanescere debere, sive statui $\beta=0,\beta^{\prime\prime}=0,\beta^{\prime\prime\prime\prime}=0$ etc.,
laboris dimidia fere pars iam absoluta censenda erit. Evolvamus casus quosdam
simpliciores.

I. Pro $n=0$, coëfficiens unicus ipsius $t^{-1}$ in producto
\[
(t+\alpha)(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\text{etc.})
\]
evanescere debet. Qui quum fiat $=\frac12+\alpha$, habemus $\alpha=-\frac12$, sive $T=t-\frac12$.
Perinde $U=u$.

II. Pro $n=1$, determinatio ipsius $T$ pendet a duabus aequationibus
\[
\begin{aligned}
0&=\tfrac13+\tfrac12\alpha+\alpha^{\prime}\\
0&=\tfrac14+\tfrac13\alpha+\tfrac12\alpha^{\prime}
\end{aligned}
\]
unde deducimus $\alpha=-1,\alpha^{\prime}=+\frac16$, sive $T=tt-t+\frac16$. Determinatio functionis $U$ unicam aequationem affert
\[
0=\tfrac13+\beta^{\prime}
\]
unde $\beta^{\prime}=-\frac13$, sive $U=uu-\frac13$.

III. Pro $n=2$, functio $T$ determinatur adiumento trium aequationum
\[
\begin{aligned}
0&=\tfrac14+\tfrac13\alpha+\tfrac12\alpha^{\prime}+\alpha^{\prime\prime}\\
0&=\tfrac15+\tfrac14\alpha+\tfrac13\alpha^{\prime}+\tfrac12\alpha^{\prime\prime}\\
0&=\tfrac16+\tfrac15\alpha+\tfrac14\alpha^{\prime}+\tfrac13\alpha^{\prime\prime}
\end{aligned}
\]
unde nanciscimur $\alpha=-\frac32,\alpha^{\prime}=\frac35,\alpha^{\prime\prime}=-\frac1{20}$, adeoque $T=t^3-\frac32tt+\frac35t-\frac1{20}$.
Ad determinandam $U$ unica aequatio sufficit
\[
0=\tfrac15+\tfrac13\beta^{\prime}
\]
unde $\beta^{\prime}=-\frac35$ sive $U=u^3-\frac35u$.

Attamen hunc modum, qui calculos continuo molestiores adducit, hic ulterius non persequemur, sed ad fontem genuinum solutionis generalis progrediemur.
\SourceLeaf{194}
\SeventhArticle{17}
Proposita fractione continua
\[
\varphi=\cfrac{v}{w+\cfrac{v^{\prime}}{w^{\prime}+\cfrac{v^{\prime\prime}}{w^{\prime\prime}+\cfrac{v^{\prime\prime\prime}}{w^{\prime\prime\prime}+\text{etc.}}}}}
\]
constat, fractiones continuo magis appropinquantes inveniri per algorithmum
sequentem. Formentur duae quantitatum series, $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$ etc.,
$W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$ etc. per hasce formulas
\[
\begin{array}{ll}
V=0&W=1\\[4pt]
V^{\prime}=v&W^{\prime}=wW\\[4pt]
V^{\prime\prime}=w^{\prime}V^{\prime}+v^{\prime}V&W^{\prime\prime}=w^{\prime}W^{\prime}+v^{\prime}W\\[4pt]
V^{\prime\prime\prime}=w^{\prime\prime}V^{\prime\prime}+v^{\prime\prime}V^{\prime}&W^{\prime\prime\prime}=w^{\prime\prime}W^{\prime\prime}+v^{\prime\prime}W^{\prime}\\[4pt]
V^{\prime\prime\prime\prime}=w^{\prime\prime\prime}V^{\prime\prime\prime}+v^{\prime\prime\prime}V^{\prime\prime}&W^{\prime\prime\prime\prime}=w^{\prime\prime\prime}W^{\prime\prime\prime}+v^{\prime\prime\prime}W^{\prime\prime}
\end{array}
\]
etc. eritque
\[
\begin{aligned}
\cfrac VW&=0\\[9pt]
\cfrac{V^{\prime}}{W^{\prime}}&=\cfrac vw\\[9pt]
\cfrac{V^{\prime\prime}}{W^{\prime\prime}}&=\cfrac v{w+\cfrac{v^{\prime}}{w^{\prime}}}\\[9pt]
\cfrac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}&=\cfrac v{w+\cfrac{v^{\prime}}{w^{\prime}+\cfrac{v^{\prime\prime}}{w^{\prime\prime}}}}
\end{aligned}
\]
et sic porro. Praeterea constat, vel facile ex ipsis aequationibus praecedentibus
confirmatur, esse
\[
\begin{aligned}
VW^{\prime}-V^{\prime}W&=-v\\
V^{\prime}W^{\prime\prime}-V^{\prime\prime}W^{\prime}&=+vv^{\prime}\\
V^{\prime\prime}W^{\prime\prime\prime}-V^{\prime\prime\prime}W^{\prime\prime}&=-vv^{\prime}v^{\prime\prime}\\
V^{\prime\prime\prime}W^{\prime\prime\prime\prime}-V^{\prime\prime\prime\prime}W^{\prime\prime\prime}&=+vv^{\prime}v^{\prime\prime}v^{\prime\prime\prime}
\end{aligned}
\]
etc. Hinc perspicuum est, seriei
\[
\frac v{WW^{\prime}}-\frac{vv^{\prime}}{W^{\prime}W^{\prime\prime}}+\frac{vv^{\prime}v^{\prime\prime}}{W^{\prime\prime}W^{\prime\prime\prime}}-\frac{vv^{\prime}v^{\prime\prime}v^{\prime\prime\prime}}{W^{\prime\prime\prime}W^{\prime\prime\prime\prime}}+\text{etc.}
\]
\SourceLeaf{195}
\[
\begin{array}{ll}
\text{terminum primum esse}&=\dfrac{V^{\prime}}{W^{\prime}}\\[10pt]
\text{summam duorum terminorum primorum}&=\dfrac{V^{\prime\prime}}{W^{\prime\prime}}\\[10pt]
\text{summam trium terminorum primorum}&=\dfrac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}\\[10pt]
\text{summam quatuor terminorum primorum}&=\dfrac{V^{\prime\prime\prime\prime}}{W^{\prime\prime\prime\prime}}
\end{array}
\]
et sic porro; quocirca series ipsa vel in infinitum vel usque dum abrumpatur continuata ipsam fractionem continuam $\varphi$ exprimet. Simul hinc habetur differentia
inter $\varphi$ atque singulas fractiones appropinquantes $\frac{V^{\prime}}{W^{\prime}},\frac{V^{\prime\prime}}{W^{\prime\prime}},\frac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}$ etc.

E formula 33 art. 14 \textit{Disquisitionum generalium circa seriem infinitam} mutando $t$ in $\frac1u$, facile obtinemus transformationem seriei
\[
\varphi=u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{etc.}
\]
in fractionem continuam sequentem
\[
\cfrac{1}{u-\cfrac{\cfrac13}{u-\cfrac{\cfrac{2\mathbin{.}2}{3\mathbin{.}5}}{u-\cfrac{\cfrac{3\mathbin{.}3}{5\mathbin{.}7}}{u-\cfrac{\cfrac{4\mathbin{.}4}{7\mathbin{.}9}}{u-\text{etc.}}}}}}
\]
ita ut habeatur
\[
\begin{aligned}
v&=1,\ v^{\prime}=-\tfrac13,\ v^{\prime\prime}=-\tfrac4{15},\ v^{\prime\prime\prime}=-\tfrac9{35},\ v^{\prime\prime\prime\prime}=-\tfrac{16}{63}\ \text{etc.}\\
w&=w^{\prime}=w^{\prime\prime}=w^{\prime\prime\prime}=w^{\prime\prime\prime\prime}\ \text{etc.}=u.
\end{aligned}
\]
Hinc pro $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$ etc. $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$ etc. nanciscimur valores sequentes
\[
\begin{aligned}&V=0,\\[5pt]&\qquad W=1\\[5pt]&V^{\prime}=1,\\[5pt]&\qquad W^{\prime}=u\\[5pt]&V^{\prime\prime}=u,\\[5pt]&\qquad W^{\prime\prime}=uu-\tfrac13\\[5pt]&V^{\prime\prime\prime}=uu-\tfrac4{15},\\[5pt]&\qquad W^{\prime\prime\prime}=u^3-\tfrac35u\end{aligned}\]
\[\begin{aligned}&V^{\prime\prime\prime\prime}=u^3-\tfrac{11}{21}u,\\[5pt]&\qquad W^{\prime\prime\prime\prime}=u^4-\tfrac67uu+\tfrac3{35}\\[5pt]&V^{\mathrm{V}}=u^4-\tfrac79uu+\tfrac{64}{945},\\[5pt]&\qquad W^{\mathrm{V}}=u^5-\tfrac{10}{9}u^3+\tfrac5{21}u\\[5pt]&V^{\mathrm{VI}}=u^5-\tfrac{34}{33}u^3+\tfrac15u,\\[5pt]&\qquad W^{\mathrm{VI}}=u^6-\tfrac{15}{11}u^4+\tfrac5{11}uu-\tfrac5{231}\\[5pt]&V^{\mathrm{VII}}=u^6-\tfrac{50}{39}u^4+\tfrac{283}{715}uu-\tfrac{256}{15015},\\[5pt]&\qquad W^{\mathrm{VII}}=u^7-\tfrac{21}{13}u^5+\tfrac{105}{143}u^3-\tfrac{35}{429}u\ \text{etc.}\end{aligned}
\]
\SourceLeaf{196}
Levi attentione adhibita elucet, singulas $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$ etc. $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$ etc.
fieri functiones integras indeterminatae $u$; terminum altissimum in $V^{(m)}$ fieri
$u^{m-1}$, potestatesque $u^{m-2},u^{m-4},u^{m-6}$ etc. abesse; terminum altissimum vero in
$W^{(m)}$ fieri $u^m$, atque abesse potestates $u^{m-1},u^{m-3},u^{m-5}$ etc. Per ea autem, quae
supra demonstravimus, erit
\[
\begin{aligned}&\varphi=\frac1{WW^{\prime}}+\frac1{3W^{\prime}W^{\prime\prime}}+\frac{2\mathbin{.}2}{3\mathbin{.}3\mathbin{.}5W^{\prime\prime}W^{\prime\prime\prime}}\\[5pt]&+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7W^{\prime\prime\prime}W^{\prime\prime\prime\prime}}+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathbin{.}4\mathbin{.}4}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7\mathbin{.}7\mathbin{.}9W^{\prime\prime\prime\prime}W^{\prime\prime\prime\prime\prime}}+\text{etc.}\end{aligned}
\]
ac proin generaliter
\[
\begin{aligned}
\varphi-\frac{V^{(m)}}{W^{(m)}}&=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.} m\mathbin{.}m}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.}(2m-1)(2m+1)W^{(m)}W^{(m+1)}}\\[5pt]
&\quad+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(m+1)(m+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2m+1)(2m+3)W^{(m+1)}W^{(m+2)}}\\[5pt]
&\quad+\text{etc.}
\end{aligned}
\]
Si igitur $\varphi-\frac{V^{(m)}}{W^{(m)}}$ in seriem descendentem convertitur, eius terminus primus erit
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.} m\mathbin{.}m u^{-(2m+1)}}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.}(2m-1)(2m+1)}
\]
Productum vero $\varphi W^{(m)}$ compositum erit e functione integra $V^{(m)}$ atque serie
infinita, cuius terminus primus
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.} mmu^{-(m+1)}}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2m-1)(2m+1)}
\]
Hinc igitur sponte inventa est functio $U$ ordinis $n+1$; quae conditioni in
art. praec. stabilitae satisfacit, scilicet ut productum $\varphi U$ liberum evadat a potestatibus $u^{-1},u^{-2},u^{-3}\mathinner{.\,.\,.\,.\,.} u^{-(n+1)}$. Scilicet non est alia quam $W^{(n+1)}$, simulque patet, $U^{\prime}$ aequalem fieri ipsi $V^{(m+1)}$, nec non terminum primum ipsius
$U^{\prime\prime}$ esse
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}\mathbin{.}u^{-(n+2)}
\]
Quodsi igitur pro $b,b^{\prime},b^{\prime\prime}\mathinner{.\,.\,.\,.\,.} b^{(n)}$ accipiuntur radices aequationis $W^{(n+1)}=0$,
valoresque coëfficientium $R,R^{\prime},R^{\prime\prime}\mathinner{.\,.\,.\,.\,.} R^{(n)}$ per praecepta supra tradita eruntur, formula nostra integralis praecisione gaudebit ad ordinem $2n+1$ ascendente, eiusque correctio exprimetur proxime per
\[
\begin{aligned}&\frac1{2^{2n+2}}\mathbin{.}\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}L^{(2n+2)}\\[5pt]&=\frac{1\mathbin{.}1\mathbin{.}2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{2\mathbin{.}6\mathbin{.}6\mathbin{.}10\mathbin{.}10\mathbin{.}14\mathinner{.\,.\,.\,.\,.}(4n+2)(4n+6)}L^{(2n+2)}\end{aligned}
\]
\SourceLeaf{197}
\SeventhArticle{18}
Disquisitiones art. praec. functiones idoneas $U$ pro singulis valoribus numeri $n$ invenire quidem docent, sed successive tantum, dum a valoribus minoribus ad maiores transeundum est. Facile autem animadvertimus, has functiones
generaliter exprimi per
\[
\begin{aligned}&
u^{n+1}-\frac{(n+1)n}{2\mathbin{.}(2n+1)}u^{n-1}
\\[5pt]&+\frac{(n+1)n(n-1)(n-2)}{2\mathbin{.}4(2n+1)(2n-1)}u^{n-3}
\\[5pt]&-\frac{(n+1)n(n-1)(n-2)(n-3)(n-4)}{2\mathbin{.}4\mathbin{.}6\mathbin{.}(2n+1)(2n-1)(2n-3)}u^{n-5}\\ &
+\text{etc.}
\end{aligned}
\]
sive etiam, si characteristica $F$ ad normam commentationis supra citatae utimur, per
\[
u^{n+1}F(-\tfrac12n,\ -\tfrac12(n+1),\ -(n+\tfrac12),\ u^{-2})
\]
Haecce inductio facile in demonstrationem rigorosam convertitur per methodum
vulgo notam, aut, si ita videtur, adiumento formulae 19 in comment. cit. Functio
$U$, si magis placet, etiam ordine terminorum inverso, exprimi potest per
\[
\pm\frac{3\mathbin{.}5\mathbin{.}7\mathinner{.\,.\,.\,.}(n+1)}{(n+3)(n+5)\mathinner{.\,.\,.\,.}(2n+1)}\mathbin{.}uF(-\tfrac12n,\ \tfrac12(n+3),\ \tfrac32,\ uu)
\]
pro $n$ pari, valente signo superiori vel inferiori, prout $\frac12n$ par est vel impar
aut per
\[
\pm\frac{1\mathbin{.}3\mathbin{.}5\mathinner{.\,.\,.\,.} n}{(n+2)(n+4)\mathinner{.\,.\,.\,.}(2n+1)}F(-\tfrac12(n+1),\ \tfrac12n+1,\ \tfrac12,\ uu)
\]
pro $n$ impari, valente signo superiori vel inferiori, prout $\frac12(n+1)$ par est vel impar.

Functio $U^{\prime}$ expressionem generalem aeque simplicem non admittit: facile
tamen ex ipsa genesi quantitatum $V,V^{\prime},V^{\prime\prime}$ etc. colligitur, terminum ultimum
ipsius $U^{\prime}$ pro $n$ pari fieri
\[
=\pm\frac{2\mathbin{.}2\mathbin{.}4\mathbin{.}4\mathbin{.}6\mathbin{.}6\mathinner{.\,.\,.\,.\,.} n\mathbin{.}n}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9\mathbin{.}11\mathbin{.}13\mathinner{.\,.\,.\,.\,.}(2n-1)(2n+1)}
\]
signo superiori vel inferiori valente, prout $\frac12n$ par est vel impar.

Functio $U^{\prime\prime}=\varphi W^{(n+1)}-V^{(n+1)}$, cuius terminum primum iam in art.
praec. assignare docuimus, etiam per algorithmum recurrentem evolvi potest,
quum manifesto generaliter habeatur
\[
\begin{aligned}
\varphi W^{\prime\prime}-V^{\prime\prime}&=w^{\prime}(\varphi W^{\prime}-V^{\prime})+v^{\prime}(\varphi W-V)\\
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=w^{\prime\prime}(\varphi W^{\prime\prime}-V^{\prime\prime})+v^{\prime\prime}(\varphi W^{\prime}-V^{\prime})\\
\varphi W^{\prime\prime\prime\prime}-V^{\prime\prime\prime\prime}&=w^{\prime\prime\prime}(\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime})+v^{\prime\prime\prime}(\varphi W^{\prime\prime}-V^{\prime\prime})
\end{aligned}
\]
\SourceLeaf{198}
etc. adeoque eo quem tractamus casu
\[
\begin{aligned}&\varphi W^{(m+2)}-V^{(m+2)}=u(\varphi W^{(m+1)}-V^{(m+1)})\\[5pt]&-\frac{(m+1)^2}{(2m-1)(2m+1)}(\varphi W^{(m)}-V^{(m)})\end{aligned}
\]
Ita invenimus
\[
\begin{aligned}
\varphi W-V&=u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{etc.}\\
\varphi W^{\prime}-V^{\prime}&=\tfrac13u^{-2}+\tfrac15u^{-4}+\tfrac17u^{-6}+\tfrac19u^{-8}+\text{etc.}\\
\varphi W^{\prime\prime}-V^{\prime\prime}&=\tfrac4{45}u^{-3}+\tfrac8{105}u^{-5}+\tfrac4{63}u^{-7}+\tfrac{112}{2079}u^{-9}+\text{etc.}\\
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=\tfrac4{175}u^{-4}+\tfrac8{315}u^{-6}+\tfrac4{165}u^{-8}+\tfrac{16}{715}u^{-10}+\text{etc.}
\end{aligned}
\]
etc. quas series ita quoque exhibere licet
\[
\begin{aligned}
\varphi W-V&=u^{-1}\left(1+\frac{1\mathbin{.}2}{2\mathbin{.}3}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{1\mathbin{.}2\mathbin{.}3\mathbin{.}4}{2\mathbin{.}4\mathbin{.}3\mathbin{.}5}u^{-4}+\frac{1\mathbin{.}2\mathbin{.}3\mathbin{.}4\mathbin{.}5\mathbin{.}6}{2\mathbin{.}4\mathbin{.}6\mathbin{.}3\mathbin{.}5\mathbin{.}7}u^{-6}+\text{etc.}\right)\\[4pt]
\varphi W^{\prime}-V^{\prime}&=\tfrac13u^{-2}\left(1+\frac{2\mathbin{.}3}{2\mathbin{.}5}u^{-4}\right.\\[3pt]&\qquad\left.+\frac{2\mathbin{.}3\mathbin{.}4\mathbin{.}5}{2\mathbin{.}4\mathbin{.}5\mathbin{.}7}u^{-4}+\frac{2\mathbin{.}3\mathbin{.}4\mathbin{.}5\mathbin{.}6\mathbin{.}7}{2\mathbin{.}4\mathbin{.}6\mathbin{.}5\mathbin{.}7\mathbin{.}9}u^{-6}+\text{etc.}\right)\\[4pt]
\varphi W^{\prime\prime}-V^{\prime\prime}&=\tfrac4{45}u^{-3}\left(1+\frac{3\mathbin{.}4}{2\mathbin{.}7}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{3\mathbin{.}4\mathbin{.}5\mathbin{.}6}{2\mathbin{.}4\mathbin{.}7\mathbin{.}9}u^{-4}+\frac{3\mathbin{.}4\mathbin{.}5\mathbin{.}6\mathbin{.}7\mathbin{.}8}{2\mathbin{.}4\mathbin{.}6\mathbin{.}7\mathbin{.}9\mathbin{.}11}u^{-6}+\text{etc.}\right)\\[4pt]
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=\tfrac4{175}u^{-4}\left(1+\frac{4\mathbin{.}5}{2\mathbin{.}9}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{4\mathbin{.}5\mathbin{.}6\mathbin{.}7}{2\mathbin{.}4\mathbin{.}9\mathbin{.}11}u^{-4}+\frac{4\mathbin{.}5\mathbin{.}6\mathbin{.}7\mathbin{.}8\mathbin{.}9}{2\mathbin{.}4\mathbin{.}6\mathbin{.}9\mathbin{.}11\mathbin{.}13}u^{-6}+\text{etc.}\right)
\end{aligned}
\]
etc. Hanc inductionem sequentes habebimus generaliter
\[
U^{\prime\prime}=\varphi W^{(n+1)}-V^{(n+1)}\quad\text{aequalem producto ex}
\]
\[
\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathbin{.}4\mathbin{.}4\mathinner{.\,.\,.\,.\,.}(n+1)\mathbin{.}(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7\mathbin{.}7\mathbin{.}9\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}u^{-(n+2)}
\]
in seriem infinitam
\[
1+\frac{(n+2)(n+3)}{2(2n+5)}u^{-2}+\frac{(n+2)(n+3)(n+4)(n+5)}{2\mathbin{.}4\mathbin{.}(2n+5)(2n+7)}u^{-4}+\text{etc.}
\]
aut si magis placet in $F(\frac12n+1,\ \frac12n+\frac32,\ n+\frac52,\ u^{-2})$. Haec quoque inductio
facillime ad plenam certitudinem evehitur vel per methodum vulgo notam vel adiumento formulae 19 in commentatione saepius citatae.

\SeventhArticle{19}
Quum sufficiat, functionum $T,U$ alterutram nosse, posterioris determinationem tamquam simpliciorem praetulimus. Quae quemadmodum evolutioni
seriei $u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\text{etc.}$ in fractionem continuam innixa est, per ratiocinia similia ex evolutione seriei $t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\frac14t^{-4}+\text{etc.}$ in fractionem
continuam
\SourceLeaf{199}
\[
\cfrac1{t-\cfrac{\frac12}{1-\cfrac{\frac16}
{t-\cfrac{\frac26}{1-\cfrac{\frac2{10}}
{t-\cfrac{\frac3{10}}{1-\mathrm{etc.}}}}}}}
\]
derivare potuissemus algorithmum ad determinandam
functionem $T$ pro valoribus successivis numeri $n$. Ad eandem
vero conclusionem pervenimus perpendendo, $T$ nihil aliud esse
quam $\frac U{2^{n+1}}$ seu $\frac{W^{(n+1)}}{2^{n+1}}$,
si pro $u$ scribitur $2t-1$, quo pacto functiones successive pro
$T$ adoptandae habentur per algorithmum sequentem:
\[
\begin{aligned}
W&=1\\
\tfrac12W^{\prime}&=t-\tfrac12\\
\tfrac14W^{\prime\prime}&=(t-\tfrac12).\tfrac12W^{\prime}-\frac{1.1}{2.6}W
\\[3pt]&\qquad=tt-t+\tfrac16\\
\tfrac18W^{\prime\prime\prime}&=(t-\tfrac12).\tfrac14W^{\prime\prime}-\frac{2.2}{6.10}.\tfrac12W^{\prime}
\\[3pt]&\qquad=t^3-\tfrac32tt+\tfrac35t-\tfrac1{20}\\
\tfrac1{10}W^{\prime\prime\prime\prime}&=(t-\tfrac12).\tfrac18W^{\prime\prime\prime}-\frac{3.3}{10.14}.\tfrac14W^{\prime\prime}
\\[3pt]&\qquad=t^4-2t^3+\tfrac97tt-\tfrac27t+\tfrac1{70}
\end{aligned}
\]
etc. Per inductionem hinc resultat generaliter
\[
\begin{aligned}
T={}&t^{n+1}-\frac{(n+1)^2}{1.(2n+2)}t^n
+\frac{(n+1)^2.nn}{1.2.(2n+2)(2n+1)}t^{n-1}\\
&-\frac{(n+1)^2.nn.(n-1)^2}{1.2.3.(2n+2)(2n+1).2n}t^{n-2}
+\mathrm{etc.}
\end{aligned}
\]
sive $T=t^{n+1}F(-(n+1),-(n+1),-2(n+1),t^{-1})$,
cui inductioni facile est demonstrationis vim conciliare.
Si magis arridet, $T$ ordine terminorum inverso etiam per
\[
\pm\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{2.6.10.14\mathinner{.\,.\,.\,.\,.}(4n+2)}
F(n+2,-(n+1),1,t)
\]
exprimi potest, ubi signum superius valet pro $n$ impari,
inferius pro pari. Simili denique modo generaliter $T^{\prime\prime}$
aequalis invenitur producto ex
\[
\frac{1.1.2.2.3.3\mathinner{.\,.\,.\,.\,.}(n+1).(n+1)}
{2.6.6.10.10.14\mathinner{.\,.\,.\,.\,.}(4n+2).(4n+6)}t^{-(n+2)}
\]
in seriem infinitam
\[
\begin{aligned}
1&+\frac{(n+2)^2}{1.(2n+4)}t^{-1}
+\frac{(n+2)^2(n+3)^2}{1.2.(2n+4)(2n+5)}t^{-2}\\
&+\frac{(n+2)^2.(n+3)^2(n+4)^2}
{1.2.3.(2n+4)(2n+5)(2n+6)}t^{-3}+\mathrm{etc.}
\end{aligned}
\]
sive in $F(n+2,n+2,2n+4,t^{-1})$
\SourceLeaf{200}
\SeventhArticle{20}
Quum in functione $U$ potestates $u^n$, $u^{n-2}$, $u^{n-4}$
etc. absint, e radicibus aequationis $U=0$ binae semper erunt
magnitudine aequales signis oppositae, quibus pro valore pari
ipsius $n$ adhuc associare oportet radicem singularem $0$.
Inventis radicibus, valores coëfficientium $R,R^{\prime},R^{\prime\prime}$ etc.
secundum methodum art. 11 habebuntur per functionem integram
ipsius $u$, quae pro valore impari ipsius $n$ erit formae
\[
\gamma u^{n-1}+\gamma^{\prime}u^{n-3}+\gamma^{\prime\prime}u^{n-5}+\mathrm{etc.}
\]
pro valore pari autem, si excluditur coëfficiens radici $u=0$
respondens, formae
\[
\gamma u^{n-2}+\gamma^{\prime}u^{n-4}+\gamma^{\prime\prime}u^{n-6}+\mathrm{etc.}
\]
Exemplum art. 12 ipsam hanc reductionem exhibet pro $n=6$.
Manifesto igitur valoribus oppositis ipsius $u$ semper respondent
coëfficientes aequales. Ceterum in casu eo, ubi $n$ est par,
coëfficiens radici $u=0$ respondens facile generaliter a priori
assignari potest. Habebitur hic coëfficiens, si in
$\frac{U^{\prime}}{(\frac{\mathrm{d}U}{\mathrm{d}u})}$ substituitur
$u=0$. Valorem numeratoris $U^{\prime}$ pro $u=0$ iam in art. 18
tradidimus, valor denominatoris autem ibinde erit
\[
\begin{aligned}&=\pm\frac{3.5.7\mathinner{.\,.\,.\,.\,.}(n+1)}
{(n+3)(n+5)\mathinner{.\,.\,.\,.\,.}(2n+1)}\\[5pt]&=\pm\frac{3.3.5.5.7.7\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}
{3.5.7.9.11\mathinner{.\,.\,.\,.\,.}(2n+1)}\end{aligned}
\]
adeoque coëfficiens quaesitus
\[
=\left(\frac{2.4.6.8\mathinner{.\,.\,.\,.\,.} n}
{3.5.7.9\mathinner{.\,.\,.\,.\,.}(n+1)}\right)^2
\]

\SeventhArticle{21}
Functio integra ipsius $u$ coëfficientes $R,R^{\prime},R^{\prime\prime}$ etc.
repraesentans in eo quem hic tractamus casu etiam independenter
a methodo generali art. 11 erui potest sequenti modo.
Differentiando aequationem
\[
\varphi-\frac{U^{\prime}}U=\frac{U^{\prime\prime}}U
\]
substituendo dein $\frac{\mathrm{d}\varphi}{\mathrm{d}u}
=\frac1{1-uu}$, ac multiplicando per $UU(uu-1)$, obtinemus
\[
\begin{aligned}&(uu-1)U^{\prime}\frac{\mathrm{d}U}{\mathrm{d}u}
-U\left(\frac{\mathrm{d}U^{\prime}}{\mathrm{d}u}.(uu-1)+U\right)\\[5pt]&=(uu-1)UU\frac{\mathrm{d}(\frac{U^{\prime\prime}}U)}{\mathrm{d}u}\end{aligned}
\]
\SourceLeaf{201}
Termini huius aequationis ad laevam manifesto constituunt
functionem integram ipsius $u$: itaque necessario in parte ad
dextram coëfficientes potestatum ipsius $u$ cum exponentibus
negativis sese destruere debent.

Sed $\frac{\mathrm{d}\frac{U^{\prime\prime}}U}{\mathrm{d}u}$ producit
seriem infinitam incipientem a termino
\[
-\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2u^{-(2n+4)}
\]
qua igitur per $(uu-1)UU$ multiplicata nihil aliud prodire
poterit nisi quantitas constans
\[
-\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2
\]
Hinc colligimus\HistoricalNote{20}
\[
(uu-1)U^{\prime}\frac{\mathrm{d}U}{\mathrm{d}u}
+\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2
\]
divisibilem esse per $U$, quamobrem functioni fractae
$\frac{U^{\prime}}{(\frac{\mathrm{d}U}{\mathrm{d}u})}$,
quae coëfficientes $R,R^{\prime},R^{\prime\prime}$ etc. suggerit,
aequivalebit functio integra
\[
-\left(\frac{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}
{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}U^{\prime}\right)^2.(uu-1)
\]
Loco huius functionis, quae est ordinis $2n+2$, manifestoque
solas potestates pares ipsius $u$ implicat, adoptari poterit
residuum ex eius divisione per $U$ ortum, quod erit ordinis $n$,
seu $n-1$, prout $n$ par est seu impar. Si vero in casu priori
coëfficientem eum, qui respondet radici $u=0$, excludere malumus,
loco illius functionis eius residuum ex divisione per $\frac Uu$
ortum adoptabimus, quod tantummodo ad ordinem $n-2$ ascendet.

\SeventhArticle{22}
Ut praesto sint, quae ad applicationem methodi hucusque expositae
requiruntur. adiungere visum est, pro valoribus successivis
numeri $n$, valores numericos tum quantitatum $a,a^{\prime},a^{\prime\prime}$ etc.,
tum coëfficientium $R,R^{\prime}.R^{\prime\prime}$ etc. ad sedecim figuras
computatos, una cum horum logarithmis ad decem figuras.

\SourceLeaf{202}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\par\Needspace{12\baselineskip}\begin{center}I.\quad\textit{Terminus unus}, \(n=0\).\end{center}
\[
\begin{array}{l}
U=u,\quad U^{\prime}=1,\quad T=t-\frac{1}{2},\quad T^{\prime}=1.\\
a=0{,}5\\
R=1
\end{array}
\]
\noindent Correctio formulae integralis proxime \(=\frac{1}{12}L^{\prime\prime}\).

\par\Needspace{12\baselineskip}\begin{center}II.\quad\textit{Termini duo}, \(n=1\).\end{center}
\[
\begin{array}{l}
U=uu-\frac{1}{2},\quad U^{\prime}=u\\
T=tt-t+\frac{1}{6},\quad T^{\prime}=t-\frac{1}{2}\\
a=0{,}2113248654\ 051871\\
a^{\prime}=0{,}7886751345\ 948129\\
R=R^{\prime}=\frac{1}{2}
\end{array}
\]
\noindent Correctio proxime \(=\frac{1}{180}L^{\prime\prime\prime\prime}\)

\par\Needspace{12\baselineskip}\begin{center}III.\quad\textit{Termini tres}, \(n=2\).\end{center}
\[
\begin{array}{l}
U=u^3-\frac{3}{5}u,\quad U^{\prime}=uu-\frac{4}{15}\\
T=t^3-\frac{3}{2}tt+\frac{3}{5}t-\frac{1}{20},\quad T^{\prime}=tt-t+\frac{11}{60}\\
a=0{,}1127016653\ 792583\\
a^{\prime}=0{,}5\\
a^{\prime\prime}=0{,}8872983346\ 207417\\
R=R^{\prime\prime}=\frac{5}{18}\\
R^{\prime}=\frac{4}{9}
\end{array}
\]
\noindent Correctio proxime \(=\frac{1}{2800}L^{\mathrm{VI}}\).

\par\Needspace{12\baselineskip}\begin{center}IV.\quad\textit{Termini quatuor}, \(n=3\).\end{center}
\[
\begin{array}{l}
U=u^4-\frac{6}{7}uu+\frac{3}{35}\\
U^{\prime}=u^3-\frac{11}{21}u\\
T=t^4-2t^3+\frac{9}{7}tt-\frac{2}{7}t+\frac{1}{70}\\
T^{\prime}=t^3-\frac{3}{2}tt+\frac{13}{21}t-\frac{5}{84}\\
\qquad a=0{,}0694318442\ 029754\\
\qquad a^{\prime}=0{,}3300094782\ 075677\\
\qquad a^{\prime\prime}=0{,}6699905217\ 924323\\
\qquad a^{\prime\prime\prime}=0{,}9305681557\ 970246
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime}=0{,}1739274225\ 687284&\mathrm{log.}=&9{,}2403680612\\
R^{\prime}=R^{\prime\prime}=0{,}3260725774\ 312716&\mathrm{log.}=&9{,}5133142764
\end{array}
\]
\noindent Horum co\"efficientium expressio generalis \(-\frac{35}{144}uu+\frac{17}{48}\)

\noindent Correctio proxime \(=\frac{1}{44100}L^{\mathrm{VIII}}\)
\endgroup
\SourceLeaf{203}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\par\Needspace{12\baselineskip}\begin{center}V.\quad\textit{Termini quinque}, \(n=4\).\end{center}
\[
\begin{array}{l}
U=u^5-\frac{10}{9}u^3+\frac{5}{21}u\\
U^{\prime}=u^4-\frac{7}{9}uu+\frac{64}{945}\\
T=t^5-\frac{5}{2}t^4+\frac{20}{9}t^3-\frac{5}{6}tt+\frac{5}{42}t-\frac{1}{252}\\
T^{\prime}=t^4-2t^3+\frac{47}{36}tt-\frac{11}{36}t+\frac{137}{75600}\\
\qquad a=0{,}0469100770\ 306680\\
\qquad a^{\prime}=0{,}2307653449\ 471585\\
\qquad a^{\prime\prime}=0{,}5\\
\qquad a^{\prime\prime\prime}=0{,}7692346550\ 528415\\
\qquad a^{\prime\prime\prime\prime}=0{,}9530899229\ 693320
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime\prime}=0{,}1184634425\ 280945&\mathrm{log.}=&9{,}0735843490\\
R^{\prime}=R^{\prime\prime\prime}=0{,}2393143352\ 496832&&9{,}3789687142\\
R^{\prime\prime}=\frac{64}{225}=0{,}2844444444\ 444444&&9{,}4539974559
\end{array}
\]
\noindent Expressio generalis horum co\"efficientium, excluso \(R^{\prime\prime}\),
\[
-\frac{91}{400}uu+\frac{1099}{3600}
\]
\noindent Correctio proxime \(=\frac{1}{698544}L^{\mathrm{X}}\)

\clearpage\begin{center}VI.\quad\textit{Termini sex}, \(n=5\).\end{center}
\[
\begin{array}{l}
U=u^6-\frac{15}{11}u^4+\frac{5}{11}uu-\frac{5}{231}\\
U^{\prime}=u^5-\frac{34}{33}u^3+\frac{1}{5}u\\
T=t^6-3t^5+\frac{75}{22}t^4-\frac{20}{11}t^3\\\qquad+\frac{5}{11}tt-\frac{1}{22}t+\frac{1}{924}\\
T^{\prime}=t^5-\frac{5}{2}t^4+\frac{74}{33}t^3-\frac{19}{22}tt+\frac{29}{220}t-\frac{7}{1320}\\
\qquad a=0{,}0337652428\ 984240\\
\qquad a^{\prime}=0{,}1693953067\ 668678\\
\qquad a^{\prime\prime}=0{,}3806904069\ 584015\\
\qquad a^{\prime\prime\prime}=0{,}6193095930\ 415985\\
\qquad a^{\prime\prime\prime\prime}=0{,}8306046932\ 331322\\
\qquad a^{\prime\prime\prime\prime\prime}=0{,}9662347571\ 015760
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime\prime\prime}=0{,}0856622461\ 895852&\mathrm{log.}=&8{,}9327894580\\
R^{\prime}=R^{\prime\prime\prime\prime}=0{,}1803807865\ 240693&&9{,}2561902763\\
R^{\prime\prime}=R^{\prime\prime\prime}=0{,}2339569672\ 863455&&9{,}3691359831
\end{array}
\]
\noindent Co\"efficientium expressio generalis
\[
-\frac{77}{800}u^4-\frac{7}{75}uu+\frac{23}{96}
\]
\noindent Correctio proxime \(=\frac{1}{11099088}L^{\mathrm{XII}}\)
\endgroup
\SourceLeaf{204}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\clearpage\begin{center}VII.\quad\textit{Termini septem}, \(n=6\).\end{center}
\[
\begin{array}{l}
U=u^7-\frac{21}{13}u^5+\frac{105}{143}u^3-\frac{35}{429}u\\
U^{\prime}=u^6-\frac{50}{39}u^4+\frac{283}{715}uu-\frac{256}{15015}\\
T=t^7-\frac{7}{2}t^6+\frac{63}{13}t^5-\frac{175}{52}t^4\\\qquad+\frac{175}{143}t^3-\frac{63}{286}tt+\frac{7}{429}t-\frac{1}{3432}\\
T^{\prime}=t^6-3t^5+\frac{535}{156}t^4-\frac{145}{78}t^3+\frac{1377}{2860}tt-\frac{223}{4290}t+\frac{323}{240240}\\
\qquad a=0{,}0254460438\ 286202\\
\qquad a^{\prime}=0{,}1292344072\ 003028\\
\qquad a^{\prime\prime}=0{,}2970774243\ 113015\\
\qquad a^{\prime\prime\prime}=0{,}5\\
\qquad a^{\prime\prime\prime\prime}=0{,}7029225756\ 886985\\
\qquad a^{\prime\prime\prime\prime\prime}=0{,}8707655927\ 996972\\
\qquad a^{\prime\prime\prime\prime\prime\prime}=0{,}9745539561\ 713798
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime\prime\prime\prime}=0{,}0647424830\ 844348&\mathrm{log.}=&8{,}8111893529\\
R^{\prime}=R^{\prime\prime\prime\prime\prime}=0{,}1398526957\ 446384&&9{,}1456708421\\
R^{\prime\prime}=R^{\prime\prime\prime\prime}=0{,}1909150252\ 525595&&9{,}2808401093\\
R^{\prime\prime\prime}=\frac{256}{1225}=0{,}2089795918\ 367347.&&9{,}3201038766
\end{array}
\]
\noindent Horum co\"efficientium, \(R^{\prime\prime\prime}\) excluso, expressio generalis
\[
-\frac{1859}{16800}u^4-\frac{1373}{29400}uu+\frac{7947}{39200}
\]
\noindent Correctio proxime \(=\frac{1}{176679360}L^{\mathrm{XIV}}\)

\SeventhArticle{23}
Coronidis loco methodi nostrae efficaciam ob oculos ponemus computando
valorem integralis
\[
\int\frac{\mathrm{d}x}{\log x}
\]
ab \(x=100000\) usque ad \(x=200000\).
\[
%
\]
\endgroup
\SourceLeaf{205}
\[
\begin{gathered}\mbox{IV.\quad Ex terminis quatuor . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&1501{,}957053\\
\Delta R^{\prime}A^{\prime}&=&2763{,}769240\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&2711{,}454637\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1429{,}062040\\ \hline
\mbox{Summa}&=&8406{,}242970
\end{array}\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{V.\quad Ex terminis quinque . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&1024{,}879445\\
\Delta R^{\prime}A^{\prime}&=&2041{,}833335\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&2386{,}601133\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1980{,}509616\\
\Delta R^{\prime\prime\prime\prime}A^{\prime\prime\prime\prime}&=&972{,}419588\\ \hline
\mbox{Summa}&=&8406{,}243117
\end{array}\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{VI.\quad Ex terminis sex . . . . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&741{,}912854\\
\Delta R^{\prime}A^{\prime}&=&1545{,}757256\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&1976{,}737668\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1950{,}466223\\
\Delta R^{\prime\prime\prime\prime}A^{\prime\prime\prime\prime}&=&1488{,}588550\\
\Delta R^{\mathrm{V}}A^{\mathrm{V}}&=&702{,}780570\\ \hline
\mbox{Summa}&=&8406{,}243121
\end{array}\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{VII.\quad Ex terminis septem . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&561{,}1213804\\
\Delta R^{\prime}A^{\prime}&=&1202{,}0551998\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&1621{,}6290819\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1753{,}4212406\\
\Delta R^{\prime\prime\prime\prime}A^{\prime\prime\prime\prime}&=&1584{,}9790252\\
\Delta R^{\mathrm{V}}A^{\mathrm{V}}&=&1152{,}0681116\\
\Delta R^{\mathrm{VI}}A^{\mathrm{VI}}&=&530{,}9690816\\ \hline
\mbox{Summa}&=&8406{,}2431211
\end{array}\right.\end{gathered}
\]

E calculis clar. \textsc{Bessel} valor eiusdem integralis inventus est $=8406{,}24312$.

\begin{center}\rule{0.24\linewidth}{0.3pt}\end{center}

\clearpage\SourceLeaf{206}
\selectlanguage{german}\fancyhead[L]{\small ANZEIGE.}\pdfbookmark[0]{ANZEIGEN.}{orig-anzeigen206}\hypertarget{orig-anzeigen206}{}\zlabel{orig-anzeigen206}
\begin{center}\textbf{A N Z E I G E N.}\end{center}
\par\Needspace{9\baselineskip}\begin{center}
\rule{0.52\linewidth}{0.3pt}\par\medskip
Göttingische gelehrte Anzeigen.\quad 1812 Februar 10.\par\medskip
\rule{0.52\linewidth}{0.3pt}
\end{center}

Die logarithmischen und Kreisfunctionen, als die einfachsten Arten der
transscendenten Functionen, sind diejenigen, womit sich die Analysten am
meisten beschäftigt haben. Sie verdienten diese Ehre sowohl wegen ihres steten
Eingreifens in fast alle mathematische Untersuchungen, theoretische und practische,
als wegen des fast unerschöpflichen Reichthums an interessanten Wahrheiten, den
ihre Theorie darbietet\quad Weit weniger sind bisher andere transscendente Functionen
bearbeitet, die sich auf jene nicht zurückführen lassen, sondern als eigne
höhere Gattungen betrachtet werden müssen, die nur in speciellen Fällen mit
jenen zusammenhängen. Und doch sind manche solcher Functionen nicht minder
fruchtbar an interessanten Relationen, und daher dem, welcher die Analyse um
ihrer selbst willen ehrt, nicht minder wichtig; so wie ihr häufiges Vorkommen
bei mancherlei andern Untersuchungen sie dem empfehlen muss, der gern erst
nach practischem Nutzen fragt. Professor \textsc{Gauss} hat sich mit Untersuchungen
über dergleichen höhere transscendente Functionen schon seit vielen Jahren
beschäftigt. deren weit ausgedehnte Resultate das Gesagte bestätigen. Einen,
verhältnissmässig freilich nur sehr kleinen, Theil derselben, der gleichsam als
Einleitung zu einer künftig zu liefernden Reihe von Abhandlungen angesehen werden
kann, hat er am 30. Januar unter der Aufschrift

\begin{center}\emph{Disquisitiones generales circa seriem infinitam}\end{center}
\[
\begin{aligned}&1+\frac{\alpha.\beta}{1.\gamma}x
+\frac{\alpha.\alpha+1.\beta.\beta+1}{1.2.\gamma.\gamma+1}xx
\\[5pt]&+\frac{\alpha.\alpha+1.\alpha+2.\beta.\beta+1.\beta+2}{1.2.3.\gamma.\gamma+1.\gamma+2}x^3+\mathit{etc.}\end{aligned}
\]
\begin{center}\emph{Pars prior,}\end{center}
\SourceLeaf{207}
als eine Vorlesung der königl. Gesellschaft der Wissenschaften übergeben, woraus
wir hier die Hauptmomente des Inhalts anzeigen wollen.

Die transscendenten Functionen haben ihre wahre Quelle allemal. offen liegend
oder versteckt, im Unendlichen. Die Operationen des Integrirens, der Summationen
unendlicher Reihen, der Entwickelung unendlicher Producte, ins Unendliche
fortlaufender continuirlicher Brüche, oder überhaupt die Annäherung an
eine Grenze durch Operationen, die nach bestimmten Gesetzen ohne Ende fortgesetzt
werden --- diess ist der eigentliche Boden, auf welchem die transscendenten
Functionen erzeugt werden, oder wenn man lieber sich eines andern Bildes
bedienen will, diess sind die eigentlichen Wege, auf welchen man dazu gelangt.
Zu \emph{einem} Ziele führen gewöhnlich mehrere solcher Wege: die Umstände und die
Zwecke, welche man sich vorsetzt, müssen bestimmen, welchen man zuerst oder
vorzugsweise wählen will. Die Reihe, welche den Gegenstand gegenwärtiger Abhandlung
ausmacht, ist von einer sehr umfassenden Allgemeinheit. Sie stellt,
je nachdem die Grössen $\alpha$, $\beta$, $\gamma$ (welche nebst $x$ der Verfasser durch die Benennungen
erstes, zweites, drittes, viertes \emph{Element} unterscheidet, so wie er, Kürze
halber, die ganze durch die Reihe dargestellte Function mit den Zeichen $F(\alpha,\beta,\gamma,x)$
bezeichnet) so oder anders bestimmt werden, algebraische, logarithmische, trigonometrische
oder höhere transscendente Functionen dar, und man kann behaupten,
dass bisher kaum irgend eine transscendente Function von den Analysten untersucht
sei, die sich nicht auf diese Reihe zurückführen liesse. Eine grosse
Menge von Wahrheiten, welche in Beziehung auf solche schon in Betrachtung gezogene
Functionen schon aufgefunden sind, lassen sich aus der allgemeinen Natur
der durch unsere Reihen dargestellten Function ableiten, und schon um desswillen
würden Untersuchungen darüber die Aufmerksamkeit der Geometer verdienen,
obwohl diess nur als Nebensache, und die Eröffnung des Zuganges zu neuen
Wahrheiten als Hauptzweck zu betrachten ist. Gegenwärtige Abhandlung enthält
nur erst die Hälfte von den allgemeinen Untersuchungen des Verfassers, deren
zu grosser Umfang eine Theilung nothwendig machte. Hier gilt eben die
Reihe selbst als Ursprung der transscendenten Functionen, welche in dem weitern
Verfolg der Arbeit aus einer allgemeiner anwendbaren Quelle werden abgeleitet,
und aus einem höheren Gesichtspunkte betrachtet werden. Die erstere
Erzeugung macht, ihrer Natur nach, die Einschränkung auf die Fälle nothwendig,
wo die Reihe convergirt, also wo das vierte Element $x$. positiv oder negativ,
\SourceLeaf{208}
den Werth $1$ nicht überschreitet: die andere Erzeugungsart wird diese Beschränkung wegräumen. Allein eben die erstere Erzeugungsart führt schon zu einer Menge merkwürdiger Wahrheiten auf einem bequemern und gleichsam mehr elementarischen Wege, und desswegen hat der Verf. damit den Anfang gemacht.

Diese erste Hälfte der Untersuchungen zerfällt in drei Abschnitte, welchen einige allgemeine Bemerkungen voraus geschickt sind. Um eine Probe von der ausgedehnten Anwendbarkeit der Reihe zu geben, sind auf dieselbe zuvörderst $23$ verschiedene Reihenentwickelungen algebraischer, logarithmischer und trigonometrischer Functionen zurück geführt, so wie, als ein Beispiel höherer transcendenter Functionen, die Coëfficienten der aus der Entwickelung von $(aa+bb-2ab\cos\varphi)^n$ entspringenden, nach den Cosinus der Vielfachen von $\varphi$ fortschreitenden, Reihe, und zwar letztere auf drei verschiedene Arten.

Der \textit{erste Abschnitt} beschäftigt sich mit den Relationen zwischen solchen Reihen von der obigen Form, in welchen die Werthe eines der drei ersten Elemente um eine Einheit verschieden, die Werthe der drei übrigen hingegen gleich sind. Dergleichen Reihen nennt der Verf. \textit{series contiguae}, im Deutschen könnte man sie etwa \textit{verwandte Reihen} nennen. Jeder Reihe $F(\alpha,\beta,\gamma,x)$ stehen also sechs verwandte zur Seite, nämlich $F(\alpha+1,\beta,\gamma,x)$, $F(\alpha-1,\beta,\gamma,x)$, $F(\alpha,\beta+1,\gamma,x)$, $F(\alpha,\beta-1,\gamma,x)$, $F(\alpha,\beta,\gamma+1,x)$, $F(\alpha,\beta,\gamma-1,x)$, und es wird hier gezeigt, dass es zwischen der ersten und je zweien der verwandten eine lineare Gleichung gibt. Funfzehn Gleichungen entspringen auf diese Weise. Es folgt hieraus das wichtige Theorem, dass, wenn $\alpha^{\prime}-\alpha$, $\alpha^{\prime\prime}-\alpha$, $\varbeta^{\prime}-\varbeta$, $\varbeta^{\prime\prime}-\varbeta$, $\gamma^{\prime}-\gamma$, $\gamma^{\prime\prime}-\gamma$, ganze Zahlen sind, auch zwischen $F(\alpha,\varbeta,\gamma,x)$, $F(\alpha^{\prime},\varbeta^{\prime},\gamma^{\prime},x)$, $F(\alpha^{\prime\prime},\varbeta^{\prime\prime},\gamma^{\prime\prime},x)$, eine lineare Gleichung Statt findet, und also, allgemein zu reden, aus den Werthen zweier dieser Functionen der Werth der dritten abgeleitet werden kann. Einige der einfachsten oder sonst merkwürdigen Fälle hat der Verf. hier noch besonders zusammengestellt.

Der \textit{zweite Abschnitt} gibt Verwandlungen in continuirliche Brüche, und zwar für die Quotienten
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)},\quad
\frac{F(\alpha,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)},\quad
\frac{F(\alpha-1,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}
\]
auf welche sich noch drei andere durch die offenbar verstattete Vertauschung der beiden ersten Elemente zurück führen lassen. Von diesen Lehrsätzen sind fast alle bisher bekannte Entwickelungen in continuirliche Brüche nur specielle Fälle.
\SourceLeaf{209}
Vorzüglich merkwürdig ist der Fall, wo man in der zweiten Entwickelung $\beta=0$ setzt. Es folgt daraus ein Lehrsatz, welchen wir seiner umfassenden Anwendbarkeit wegen hier beifügen. Die Function $F(\alpha,1,\gamma.x)$ oder, was einerlei ist, die Reihe
\[
1+\frac{\alpha}{\gamma}x
+\frac{\alpha\,.\,\alpha+1}{\gamma\,.\,\gamma+1}xx
+\frac{\alpha\,.\,\alpha+1\,.\,\alpha+2}{\gamma\,.\,\gamma+1\,.\,\gamma+2}x^3+\mathrm{etc.}
\]
gibt den continuirlichen Bruch
\[
\dfrac{1}{\displaystyle 1-\dfrac{ax}{\displaystyle 1-\dfrac{bx}{\displaystyle 1-\dfrac{cx}{\displaystyle 1-\dfrac{dx}{1-\mathrm{etc.}}}}}}
\]
wo die Coëfficienten $a,b,c,d$ etc. nach folgendem Gesetze fortschreiten:
\[
\begin{array}{ll}
a=\dfrac{\alpha}{\gamma}&b=\dfrac{\gamma-\alpha}{\gamma(\gamma+1)}\\[6pt]
c=\dfrac{(\alpha+1)\gamma}{(\gamma+1)(\gamma+2)}&d=\dfrac{2(\gamma+1-\alpha)}{(\gamma+2)(\gamma+3)}\\[6pt]
e=\dfrac{(\alpha+2)(\gamma+1)}{(\gamma+3)(\gamma+4)}&f=\dfrac{3(\gamma+2-\alpha)}{(\gamma+4)(\gamma+5)}\quad\mbox{u.\,s.\,f.}
\end{array}
\]
Hiernach lassen sich z.\,B. die Potenz eines Binomium, die Reihen für $\log(1+x)$, $\log\dfrac{1+x}{1-x}$, für Exponentialgrössen, für den Bogen durch die Tangente oder durch den Sinus u.\,a. in unendliche continuirliche Brüche verwandeln. Auch beruhen hierauf die in der \textit{Theoria motus corporum coelestium} gegebenen Verwandlungen in solche Brüche, deren Beweise hier von dem Verfasser nachgeholt werden.

Bei weitem den grössten Theil der Abhandlung nimmt der \textit{dritte Abschnitt} ein, in welchem von dem Werthe der Reihe gehandelt wird, wenn man das vierte Element $=1$ setzt. Nachdem zuvörderst mit geometrischer Schärfe bewiesen, dass die Reihe für $x=1$ nur dann zu einer endlichen Summe convergire, wenn $\gamma-\alpha-\beta$ eine positive Grösse ist, führt der Verf. diese Summe, oder $F(\alpha,\beta,\gamma,1)$ auf den Ausdruck $\dfrac{\Pi(\gamma-1)\,.\,\Pi(\gamma-\alpha-\beta-1)}{\Pi(\gamma-\alpha-1)\,.\,\Pi(\gamma-\beta-1)}$ zurück, wo die Charakteristik $\Pi$ eine eigene Art transcendenter Functionen andeutet, deren Erzeugung der Verf. auf ein unendliches Product gründet. Diese in der ganzen Analyse höchst wichtige Function ist im Grunde nichts anders als \textsc{Eulers} inexplicable Function
\[
\Pi z=1\,.\,2\,.\,3\,.\,4\,.\,.\,.\,.\,.\,z
\]
\SourceLeaf{210}
allein \textit{diese} Erzeugungsart oder Definition ist, nach des Verf. Urtheil, durchaus unstatthaft, da sie nur für ganze positive Werthe von $z$ einen klaren Sinn hat. Die vom Verf. gewählte Begründungsart ist allgemein anwendbar, und gibt selbst bei imaginären Werthen von $z$ einen eben so klaren Sinn, wie bei reellen, und man läuft dabei durchaus keine Gefahr, auf solche Paradoxen und Widersprüche zu gerathen, wie ehedem Hr.\ \textsc{Kramp} bei seinen numerischen Facultäten, die sich, wie man leicht zeigen kann, auf obige Function zurückführen lassen, aber zur Aufnahme in die Analyse weniger geeignet scheinen, als diese, da jene von drei Grössen abhängig sind, diese nur von Einer abhängt, und doch als eben so allgemein betrachtet werden muss. Der Verf. wünscht dieser transscendenten Function $\Pi z$ in der Analyse das Bürgerrecht gegeben zu sehen, wozu vielleicht die Wahl eines eigenen Namens für dieselbe am beförderlichsten sein würde: das Recht dazu mag demjenigen vorbehalten bleiben, der die wichtigsten Entdeckungen in der Theorie dieser der Anstrengungen der Geometer sehr würdigen Function machen wird. Hier ist von dem Verf. bereits eine bedeutende Anzahl merkwürdiger, sie betreffender, Theoreme zusammen gestellt, wovon ein Theil als neu zu betrachten ist. Der Raum verstattet uns nicht, in das Detail derselben hier einzugehen: nur das eine heben wir davon aus, dass der Werth des Integrals $\int x^{\lambda-1}(1-x^\mu)^\nu\,\mathrm{d}x$ von $x=0$ bis $x=1$ leicht auf die Function $\Pi$ zurückgeführt werden kann, und dass alle die von \textsc{Euler} für dergleichen Integrale zum Theil mühsam gefundenen Relationen sich mit grösster Leichtigkeit aus den allgemeinen Eigenschaften jener Functionen ableiten lassen, so wie umgekehrt allemal $\Pi z$, wenn $z$ eine Rationalgrösse ist, sich durch einige solche bestimmte Integrale darstellen lässt.

Nicht weniger merkwürdig ist die aus der Differentiation von $\Pi z$ entspringende, gleichfalls transscendente, Function, oder vielmehr
\[
\frac{\mathrm{d}\log\Pi z}{\mathrm{d}z}=\frac{\mathrm{d}\Pi z}{\Pi z\,.\,\mathrm{d}z}
\]
welche der Verfasser mit $\Psi z$ bezeichnet hat, und die gleichfalls eine besondere \textit{Benennung} verdiente. Von den zahlreichen merkwürdigen Eigenschaften dieser Function, welche in der Abhandlung aufgestellt sind, führen wir hier nur die Eine an, dass allgemein $\Psi z-\Psi 0$, wenn $z$ eine rationale Grösse ist, auf Logarithmen und Kreisfunctionen zurückgeführt werden kann; $\Psi 0$ selbst aber ist die bekannte, von \textsc{Euler} und Andern untersuchte, Zahl $0{,}5772156649\,.\,.\,.\,.$ negativ genommen, welche der Verfasser hier, nach einer von ihm selbst geführten Rech\SourceLeaf{211}%
nung, auf 23 Decimalen mittheilt, wovon die letzten von \textsc{Mascheroni}'s Bestimmung etwas abweichen. Uebrigens hängen sowohl $\Pi z$, als $\Psi z$, mit mehreren merkwürdigen Integralen für bestimmte Werthe der veränderlichen Grösse zusammen.

Diesem dritten Abschnitte ist noch eine unter der Aufsicht des Professors \textsc{Gauss} von Hrn.\ \textsc{Nicolai} mit grösster Sorgfalt berechnete Tafel für $\log\Pi z$ und für $\Psi z$ beigefügt, worin das Argument $z$ durch alle einzelnen Hunderttheile von 0 bis 1 fortschreitet; aus der Theorie dieser Functionen ist klar, dass man auf diese Werthe von $z$ alle andere leicht zurück führen kann.

\par\Needspace{9\baselineskip}\begin{center}
\rule{0.6\linewidth}{0.4pt}\par\medskip
Göttingische gelehrte Anzeigen.\quad 1814 September 26.\par\medskip
\rule{0.6\linewidth}{0.4pt}
\end{center}\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1814 September 26.}{orig-anzeige1814}

Der königl.\ Societät wurde am 16.\ September von dem Prof.\ \textsc{Gauss} eine Vorlesung eingereicht überschrieben:

\begin{center}
\textit{Methodus nova integralium valores per approximationem inveniendi.}
\end{center}

Unter den verschiedenen Methoden zur genäherten Bestimmung der Integrale, oder wie es in der Sprache der ältern Analysten hiess, zur genäherten Quadratur krummliniger Figuren, ist die \textsc{Newton}-\textsc{Cotes}ische, welche sich auf die Interpolationsmethode gründet, eine der brauchbarsten. \textsc{Newton} hatte eine Auflösung der Aufgabe gegeben, durch eine beliebige Anzahl gegebener Punkte eine parabolische Curve zu ziehen, deren immer leicht ausführbare Quadratur dann näherungsweise die Stelle der Quadratur der eigentlich vorgegebenen durch jene Punkte gehenden Curve vertreten kann, und zwar desto genauer, je mehr Punkte man in Anwendung bringt. \textsc{Newton} hatte es indessen bei dieser allgemeinen Andeutung bewenden lassen und nur gleichsam beispielsweise für den Fall von vier in gleichen Zwischenräumen liegenden Ordinaten $A$, $B$, $C$, $D$ den genäherten Flächenraum zwischen der ersten und letzten, wenn deren Entfernung $=R$ ist, durch $(\frac{1}{8}A+\frac{3}{8}B+\frac{3}{8}C+\frac{1}{8}D)R$ angeführt. \textsc{Cotes}, welcher für sich, und noch ehe \textsc{Newtons} Schrift \textit{Methodus differentialis} erschienen war, schon im Jahre 1707 ähnliche Untersuchungen angestellt hatte, wurde durch die zierliche Form, in welcher \textsc{Newton} das Endresultat in obigem Beispiele dargestellt hatte (\textit{pulcherrima et}

\SourceLeaf{212}
\textit{utilissima regula} nennt es \textsc{Cotes}) bewogen, diese Vorschriften weiter und bis auf
den Fall von 11 Ordinaten auszudehnen. Immer erscheint so der verlangte
Flächenraum in der Gestalt des Products der Basis, oder der Entfernung der
äussersten Ordinaten, in die Summe der durch bestimmte Zahlcoëfficienten multiplicirten
Ordinaten, und zwar haben zwei gleich weit vom Anfang und Ende
abliegende Ordinaten allemal gleiche Coëfficienten. Diese Quadraturcoëfficienten
bis zu dem Fall von 11 Ordinaten gibt \textsc{Cotes} am Schluss der Abhandlung \textit{de methodo differentiali},
welche einen Theil der \textit{Harmonia mensurarum} ausmacht, ohne
sich über das Verfahren, wodurch er sie berechnet hat, weiter zu erklären. Vielleicht
hat man es dieser anspruchlosen Kürze, womit bloss das Endresultat dargestellt
ist, zuzuschreiben, dass diese schöne und zweckmässige Methode von den
Analysten weniger gekannt und benutzt zu sein scheint, als sie es verdient.

Bei dieser Methode liegt durchaus die Voraussetzung gleicher Abstände zwischen
den Ordinaten zum Grunde. Allerdings scheint beim ersten Anblick diese
Voraussetzung am einfachsten und natürlichsten zu sein, und es war noch nicht
in Frage gekommen, ob es nicht demungeachtet noch vortheilhafter sein könne,
Ordinaten in ungleichen Abständen zum Grunde zu legen. Um diese Frage zu
entscheiden, musste zuerst die Theorie der Quadraturcoëfficienten in unbeschränkter
Allgemeinheit entwickelt, und der Grad der Genauigkeit des Resultats bestimmt
werden. Es zeigte sich, dass die Bedingungen, wovon dieser Grad der
Genauigkeit abhängt, von der Art sind, dass man dieselbe durch zweckmässig
gewählte Ordinaten in ungleichen Abständen allerdings verdoppeln kann, so dass
man mit einer beliebigen Anzahl gehörig gewählter Ordinaten eben so weit reicht,
als mit der doppelten Anzahl von Ordinaten in gleichen Abständen. Diese Untersuchungen,
nebst der vollständigen Theorie der zweckmässigsten Auswahl der
Ordinaten, der dabei anzuwendenden Quadraturcoëfficienten und der Bestimmung
des Grades der Genauigkeit, welchen dieses Verfahren gewährt, machen den
Hauptinhalt der vorliegenden Abhandlung aus.

Aus der kurzen Entwickelung der Theorie der \textsc{Cotes}ischen Quadraturcoëfficienten,
welche der Verf. vorausschicken zu müssen glaubte, berühren wir hier
nur dasjenige, was den Grad der Genauigkeit betrifft, welchen die dadurch gefundenen
genäherten Integrale haben. Vor allen muss hier bemerkt werden, dass
die Anwendbarkeit dieser Methode, eben so wie das Interpoliren, auf der Voraussetzung
beruhe, dass die Ordinaten innerhalb des zu quadrirenden Raumes
\SourceLeaf{213}
sich durch eine convergirende Reihe darstellen lassen. Es sei \(x\) die Abscisse, \(y\)
die Ordinate, und das Integral \(\int y\,\mathrm{d}x\) werde von \(x=g\) bis \(x=h\) verlangt.
Man führe statt \(x\) eine andere veränderliche Grösse ein, indem man etwa
\(x=g+(h-g)t\), oder auch \(x=\frac12(g+h)+\frac12(h-g)u\) setzt. Hier muss also
\(y\) sich durch Reihen wie
\[
\alpha+\alpha^{\prime}t+\alpha^{\prime\prime}tt+\alpha^{\prime\prime\prime}t^3+\text{etc.}
\]
oder
\[
\varbeta+\varbeta^{\prime}u+\varbeta^{\prime\prime}uu+\varbeta^{\prime\prime\prime}u^3+\text{etc.}
\]
darstellen lassen, die convergiren, jene, wenigstens so lange \(t\), diese so lange \(u\)
nicht grösser wird als 1. Man mag daher Kürze wegen den Coëfficienten \(\alpha^{\prime}\) und \(\beta^{\prime}\)
die Ordnung 1, den Coëfficienten \(\alpha^{\prime\prime}\) und \(\beta^{\prime\prime}\) die Ordnung 2 u.\,s.\,w. beilegen. Diess
vorausgesetzt, wird gezeigt, dass die Fehler, denen man sich bei der \textsc{Cotes}ischen
Methode aussetzt, zwar immer von einer höhern Ordnung werden, je grösser die
Anzahl der zum Grunde gelegten Werthe von \(y\) ist, jedoch so, dass eine ungerade
Anzahl und die zunächst grössere gerade Anzahl immer Fehler von einerlei
Ordnung hervorbringen. So ist für drei Ordinaten der Fehler sehr nahe
\(=\frac{1}{120}(h-g)\alpha^{\prime\prime\prime\prime}\), für vier Ordinaten nahe \(=\frac{1}{270}(h-g)\alpha^{\prime\prime\prime\prime}\); sodann für
fünf Ordinaten nahe \(=\frac{1}{2688}(h-g)\alpha^{\mathrm{VI}}\) und für sechs Ordinaten nahe
\(=\frac{11}{52500}(h-g)\alpha^{\mathrm{VI}}\) u.\,s.\,f. Man sieht hieraus, dass es im Allgemeinen vortheilhaft
sein wird, bei Anwendung der \textsc{Cotes}ischen Methode eine ungerade Anzahl von
Ordinaten zu benutzen.

Der Verf. geht hierauf zu der allgemeinen Untersuchung über, wo die Einschränkung,
dass die Ordinaten gleiche Abstände von einander haben, wegfällt.
Sind hier \(A,A^{\prime},A^{\prime\prime}\) u.\,s.\,w. die Werthe von \(y\). die entsprechenden Werthe von \(t\)
hingegen \(a,a^{\prime},a^{\prime\prime}\) u.\,s.\,w., oder \(b,b^{\prime},b^{\prime\prime}\) u.\,s.\,w. die entsprechenden Werthe von \(u\), und
ihre Anzahl \(n+1\), so wird das genäherte Integral wiederum die Gestalt haben
\[
(h-g)(RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{etc.})
\]
wo \(R,R^{\prime},R^{\prime\prime}\) u.\,s.\,w. Zahlcoëfficienten sind, die unabhängig von der Function \(y\)
bloss durch \(a,a^{\prime},a^{\prime\prime}\) u.\,s.\,w., oder durch \(b,b^{\prime},b^{\prime\prime}\) u.\,s.\,w. bestimmt werden. Die Untersuchungen
des Verf. geben für diese Bestimmung folgendes Resultat. Es sei
\[
T=(t-a)(t-a^{\prime})(t-a^{\prime\prime})\,\ldotp\,\ldotp\,\ldotp\,\ldotp
\]
\SourceLeaf{214}
Aus der Multiplication dieser ganzen Function von \(t\), welche auf die Ordnung
\(n+1\) steigt, in die unendliche Reihe, welche den Logarithmen von \(\frac{t}{t-1}\) vorstellt,
nemlich
\[
t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\text{etc.}
\]
ergebe sich das Product \(T^{\prime}+T^{\prime\prime}\), so dass \(T^{\prime}\) die darin enthaltene ganze Function
von \(t\) bezeichnet, so wie \(T^{\prime\prime}\) die übrige mit negativen Potenzen von \(t\) ins Unendliche
fortlaufende Reihe. Diess vorausgesetzt, ergeben sich die Quadraturcoëfficienten
\(R,R^{\prime},R^{\prime\prime}\) u.\,s.\,w., wenn man in \(\frac{T^{\prime}\mathrm{d}t}{\mathrm{d}T}\) für \(t\) der Reihe nach die Werthe
\(a,a^{\prime},a^{\prime\prime}\) u.\,s.\,w. substituirt. Auf eine ähnliche und noch etwas bequemere Art
leitet man jene Coëfficienten aus \(b,b^{\prime},b^{\prime\prime}\) u.\,s.\,w. ab, indem man die Function
\[
(u-b)(u-b^{\prime})(u-b^{\prime\prime})\,\ldotp\,\ldotp\,\ldotp\,\ldotp
\]
durch \(U\), ihr Product in die unendliche Reihe
\[
u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\text{etc.}
\]
durch \(U^{\prime}+U^{\prime\prime}\) bezeichnet (so dass \(U^{\prime}\) die darin enthaltene ganze Function von
\(u\) vorstellt), und dann in \(\frac{U^{\prime}\mathrm{d}u}{\mathrm{d}U}\) für \(u\) der Reihe nach die Werthe \(b,b^{\prime},b^{\prime\prime}\) u.\,s.\,w.
substituirt. Statt der gebrochenen Functionen \(\frac{T^{\prime}\mathrm{d}t}{\mathrm{d}T},\frac{U^{\prime}\mathrm{d}u}{\mathrm{d}U}\) lassen sich auch ganze
Functionen von \(t\) und \(u\) finden, welche die Stelle von jenen vertreten können,
und für deren Bestimmung der Verf. eine allgemeine Methode entwickelt.

Der Grad der Genauigkeit der Integrationsformel hängt nun von der Beschaffenheit
der Reihe \(T^{\prime\prime}\) oder \(U^{\prime\prime}\) ab. Im Allgemeinen ist der Fehler zwar von
der Ordnung \(n+1\); allein wenn von den ersten Gliedern jener Reihen einige
ausfallen, so wird der Fehler von einer höhern Ordnung, so dass wenn \(T^{\prime\prime}\) erst
mit der Potenz \(t^{-m}\) oder \(U^{\prime\prime}\) mit der Potenz \(u^{-m}\) anfängt, der Fehler von der
Ordnung \(n+m\) wird.

Hieraus ergab sich nun, dass in so fern die Werthe \(a,a^{\prime},a^{\prime\prime}\) u.\,s.\,w., oder
\(b,b^{\prime},b^{\prime\prime}\) u.\,s.\,w. willkürlich gewählt werden können, diese sich so bestimmen lassen
müssen, dass die ersten \(n+1\) Glieder von \(T^{\prime\prime}\) oder \(U^{\prime\prime}\) wirklich ausfallen;
wovon die Folge sein wird, dass der Fehler der Integrationsformel auf die Ordnung
\(2n+2\) kommt. Die Untersuchung schreitet demnach zu der Bestimmung
derjenigen Functionen \(T\) und \(U\), für jeden Werth von \(n\), fort, wodurch der
angegebenen Bedingung Genüge geleistet wird. Der beschränkte Raum erlaubt
\SourceLeaf{215}
uns nicht, in das Einzelne dieser Untersuchung hier einzugehen: wir bemerken
also hier nur, dass diese Functionen ein sehr einfaches Fortschreitungsgesetz
befolgen, und in genauem Zusammenhange stehen mit der Entwicklung der Reihen
\[
\begin{aligned}
&t^{-1}+\tfrac{1}{2}t^{-2}+\tfrac{1}{3}t^{-3}+\tfrac{1}{4}t^{-4}+\mathit{etc.}\\
&u^{-1}+\tfrac{1}{3}u^{-3}+\tfrac{1}{5}u^{-5}+\tfrac{1}{7}u^{-7}+\mathit{etc.}
\end{aligned}
\]
in continuirliche Brüche, die der Verf. in einer frühern Abhandlung
[\textit{Disquisitiones generales circa seriem infinitam}
\(1+\frac{\alpha.\beta}{1.\gamma}x+\mathit{etc.}\)] gegeben hat.\,---
Offenbar gibt demnächst die Auflösung der Gleichung \(T=0\) oder \(U=0\)
die Werthe von \(a,a^{\prime},a^{\prime\prime}\) u.\,s.\,w. oder \(b,b^{\prime},b^{\prime\prime}\) u.\,s.\,w.,
und die Werthe der Quadraturcoëfficienten werden nach den allgemeinen Regeln
bestimmt, die in diesem Falle noch besondere Vereinfachungen vertragen.
Uebrigens werden allerdings in den meisten Fällen sowohl die Werthe von
\(a,a^{\prime},a^{\prime\prime}\) u.\,s.\,w. als die Quadraturcoëfficienten Irrationalgrössen.
Diess ist indess an sich sehr gleichgültig, sobald nur ihre numerischen
Werthe ein für allemal mit einem angemessenen Grad von Genauigkeit berechnet
sind. Ist diess der Fall, so wird die Anwendung dieser Methode auf irgend
eine Anzahl von Ordinaten wenig oder gar nicht mehr Mühe machen, als die
Anwendung der \textsc{Cotes}ischen Methode auf eine eben so grosse Anzahl,
da hingegen letztere auf eine doppelt so grosse Anzahl angewandt werden
müsste, um ungefähr dieselbe Genauigkeit des Resultats zu geben, wie erstere.

Um für die Anwendung dieser neuen Methode nichts zu wünschen übrig zu
lassen, hat der Verf. noch die numerischen Werthe von \(a,a^{\prime},a^{\prime\prime}\)
u.\,s.\,w., so wie von \(R,R^{\prime},R^{\prime\prime}\) u.\,s.\,w., auf 16 Decimalen
berechnet, mitgetheilt, zugleich mit den \textsc{Brigg}ischen Logarithmen
der letztern auf 10 Decimalen, alles bis zu dem Fall von sieben Ordinaten.
In diesem letzten Fall wird der Fehler der Integrationsformel nahe
\(=\frac{1}{176679360}\alpha^{\mathrm{XIV}}\), woraus man abnehmen
kann, dass in den meisten in der Ausübung vorkommenden Fällen schon eine
geringere Anzahl zureichen wird. Um die Anwendung der Vorschriften und ihre
verhältnissmässige Schärfe noch mehr zu versinnlichen, ist als Beispiel die
Berechnung von \(\int\frac{\mathrm{d}x}{\log x}\) von \(x=100000\)
bis \(x=200000\) beigefügt, wo schon bei der Anwendung von vier Werthen
der Fehler nur \(\frac{1}{56000000}\) des Ganzen ist, und bei einer
grössern Anzahl sich in den unvermeidlichen Fehlern verliert, die selbst
die grössern Logarithmentafeln noch übrig lassen.
\par\begin{center}\rule{0.22\linewidth}{0.3pt}\end{center}

\clearpage\selectlanguage{english}\fancyhead[L]{\small NACHLASS.}\pdfbookmark[0]{DETERMINATIO SERIEI NOSTRAE PER AEQUATIONEM DIFFERENTIALEM SECUNDI ORDINIS.}{orig-nachlass216}\hypertarget{orig-nachlass216}{}\zlabel{orig-nachlass216}
\SourceLeaf{216}
\begin{center}
\textbf{N A C H L A S S.}\par\medskip
\textbf{DETERMINATIO SERIEI NOSTRAE}\par\medskip
\textbf{PER AEQUATIONEM DIFFERENTIALEM SECUNDI ORDINIS.}\par\medskip
\rule{0.08\linewidth}{0.3pt}\par\bigskip
\end{center}
\SixthArticle{38}
Statuendo brevitatis causa \(F(\alpha,\beta,\gamma,x)=P\), habemus per art. 4
\[
\frac{\mathrm{d}P}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}
F(\alpha+1,\beta+1,\gamma+1,x)
\]
atque hinc differentiando denuo
\[
\frac{\mathrm{dd}P}{\mathrm{d}x^2}
=\frac{\alpha\beta(\alpha+1)(\beta+1)}{\gamma(\gamma+1)}
F(\alpha+2,\beta+2,\gamma+2,x)
\]
Hinc aequatio IX art. 10 suppeditat
\[
\text{[80]}\qquad
0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)
\frac{\mathrm{d}P}{\mathrm{d}x}-(x-xx)\frac{\mathrm{dd}P}{\mathrm{d}x^2}
\]
Haecce aequatio differentio-differentialis tamquam definitio exactior
functionis nostrae considerari potest; sed quoniam \(P=F(\alpha,\beta,\gamma,x)\)
non est integrale completum sed particulare tantum (quod constantes non
accesserunt), adiicere oportet conditionem, ut \(P\) incipiat a valore 1
pro \(x=0\) simulque pro eodem valore ipsius \(x\) supponatur
\(\frac{\mathrm{d}P}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}\)
atque
\(\frac{\mathrm{dd}P}{\mathrm{d}x^2}
=\frac{\alpha\beta(\alpha+1)(\beta+1)}{\gamma(\gamma+1)}\).

Ita pro quovis valore ipsius \(x\), ad quem a valore \(x=0\) per gradus
continuos transiisti, ita tamen, ut valorem \(x=1\), pro quo \(x-xx=0\),
non attigeris, \(P\) erit quantitas perfecte determinata; sed manifesto
\emph{hoc modo} ad valores reales ipsius \(x\) positivos unitate majores
pervenire nequis nisi transeundo per va\SourceLeaf{217}%
lores imaginarios, quod quum infinitis modis diversis absque continuitatis
praejudicio fieri possit, hinc nondum liquet, annon eidem valori ipsius
\(x\) plures, quin adeo infinite multi valores discreti ipsius \(P\)
respondeant, sicuti in pluribus functionibus transscendentibus magis notis
evenire constat. Sed de hoc argumento in posterum fusius loqui nobis
reservamus, quum hoc loco casus is potissimum, ubi \(x\) accipitur infra
vel saltem non ultra unitatem positivam, atque \(P\) aequalis summae
seriei \(F(\alpha,\beta,\gamma,x)\) tractetur.

\SixthArticle{39}
Scribendo in aequatione 80, \(1-y\) pro \(x\), transit ea in hanc
\[
\begin{aligned}&0=\alpha\beta P-(\alpha+\beta+1-\gamma-(\alpha+\beta+1)y)
\frac{\mathrm{d}P}{\mathrm{d}y}\\&-(y-yy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}\end{aligned}
\]
quae habet formam similem ut illa. Hinc statim prodit aliud integrale particulare
\[
\begin{aligned}&P=F(\alpha,\beta,\alpha+\beta+1-\gamma,y)\\&=F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
unde per principia nota sequitur integrale completum aequationis 80,
\[
\begin{aligned}&\text{[81]}\qquad
P=MF(\alpha,\beta,\gamma,x)\\&+NF(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
denotantibus \(M,N\) constantes arbitrarias.

Ceterum obiter hic observamus, ad formam aequationis 80 facile reduci
posse aequationem generaliorem
\[
0=AP+(B+Cy)\frac{\mathrm{d}P}{\mathrm{d}y}
+(D+Ey+Fyy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}
\]
Sunto enim radices aequationis \(0=D+Ey+Fyy\) hae.\ \(y=a,y=b\),
sive \(D+Ey+Fyy\) indefinite aequalis producto \(F(y-a)(y-b)\)
patetque statuendo \(\frac{y-a}{b-a}=x\) atque determinando
\(\alpha,\beta,\gamma\) ita ut fiat
\[
\alpha\beta=\frac{A}{F},\quad
\alpha+\beta+1=\frac{C}{F},\quad
\gamma=-\frac{B+aC}{F(b-a)}
\]
illam transire in aequationem 80.

\SixthArticle{40}
Adiumento aequationis differentialis 80 eruere licet complura theoremata
maxime memorabilia circa seriem nostram, tum generalia tum magis specialia,
neque dubitamus, quin multa plura atque graviora adhuc lateant, ulterioribus
curis servata. Quae hactenus nobis revelare contigit, hic in conspectum
producamus.
\par\SourceLeaf{218}
Statuamus $P=(1-x)^\mu P^{\prime}$, eritque
\[
\begin{aligned}
\frac{\mathrm{d}P}{\mathrm{d}x}&=-\mu(1-x)^{\mu-1}P^{\prime}+(1-x)^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\
\frac{\mathrm{dd}P}{\mathrm{d}x^2}&=\mu(\mu-1)(1-x)^{\mu-2}P^{\prime}-2\mu(1-x)^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\&\qquad+(1-x)^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}
\end{aligned}
\]
Quibus valoribus in aequatione 80 substitutis prodit dividendo per $(1-x)^{\mu-1}$
\[
\begin{aligned}
0={}&P^{\prime}\{\alpha\beta(1-x)+(\gamma-(\alpha+\beta+1)x)\mu-x(\mu\mu-\mu)\}\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{(\gamma-(\alpha+\beta+1)x)-2\mu x\}(1-x)\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}\{x-xx\}(1-x)
\end{aligned}
\]
Determinemus $\mu$ ita, ut multiplicator ipsius $P^{\prime}$ per $1-x$ divisibilis evadat, quod fiet vel statuendo $\mu=0$ vel $\mu=\gamma-\alpha-\beta$. Suppositio prior nihil novi doceret, sed valor posterior substitutus producit
\[
\begin{aligned}&0=P^{\prime}\{\alpha\beta-\alpha\gamma-\beta\gamma+\gamma\gamma\}-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-(2\gamma-\alpha-\beta+1)x\}\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}\{x-xx\}\end{aligned}
\]
sive
\[
\begin{aligned}&0=P^{\prime}(\gamma-\alpha)(\gamma-\beta)-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-((\gamma-\alpha)+(\gamma-\beta)+1)x\}\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(x-xx)\end{aligned}
\]
quae prorsus eandem formam habet ut aequatio 80. Quare quum pro $x=0$, manifesto fiat $P^{\prime}=1$ atque $\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}-\mu=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma}$, patet ipsius integrale esse $P^{\prime}=F(\gamma-\alpha,\gamma-\beta,\gamma,x)$, ita ut generaliter habeatur
\[
\text{[82]}\qquad F(\gamma-\alpha,\gamma-\beta,\gamma,x)=(1-x)^{\alpha+\beta-\gamma}F(\alpha,\beta,\gamma,x)
\]
Hinc petenda est transformatio seriei
\[
1+\frac{2\,.\,8}{9}x+\frac{3\,.\,8\,.\,10}{9\,.\,11}xx+\frac{4\,.\,8\,.\,10\,.\,12}{9\,.\,11\,.\,13}x^3+\text{etc.}=F(2,4,\tfrac{9}{2},x)
\]
in
\[
\begin{aligned}&(1-x)^{-\frac{3}{2}}\left(1+\frac{1\,.\,5}{2\,.\,9}x+\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,9\,.\,11}xx+\text{etc.}\right)\\&=(1-x)^{-\frac{3}{2}}F(\tfrac{5}{2},\tfrac{1}{2},\tfrac{9}{2},x)\end{aligned}
\]
quam in Ephemeridibus Astronomicis Berolinensibus 1814 p. 257 [Zusatz zu Art. 90 und 100 der Theoria motus] sine demonstratione indicaveramus.

\SixthArticle{41}

Statuamus porro $P=x^\mu P^{\prime}$, ita ut fiat
\[
\begin{aligned}
\frac{\mathrm{d}P}{\mathrm{d}x}&=\mu x^{\mu-1}P^{\prime}+x^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\
\frac{\mathrm{dd}P}{\mathrm{d}x^2}&=(\mu\mu-\mu)x^{\mu-2}P^{\prime}+2\mu x^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}+x^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}
\end{aligned}
\]
\SourceLeaf{219}
quibus valoribus in 80 substitutis, fit dividendo per $x^{\mu-1}$
\[
\begin{aligned}
0={}&P^{\prime}\{\alpha\beta x-(\gamma-(\alpha+\beta+1)x)\mu-(1-x)(\mu\mu-\mu)\}\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-(\alpha+\beta+1)x+2\mu(1-x)\}x\\
&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(xx-x^3)
\end{aligned}
\]
Multiplicator ipsius $P^{\prime}$ in hac formula fit divisibilis per $x$ statuendo $\mu=0$ vel $\mu=1-\gamma$; valor posterior producit
\[
\begin{aligned}
0={}&P^{\prime}(\alpha\beta+\alpha+\beta+1-2\gamma-\alpha\gamma-\beta\gamma+\gamma\gamma)\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}(2-\gamma-(\alpha+\beta+3-2\gamma)x)\\
&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(x-xx)
\end{aligned}
\]
Comparando hanc aequationem cum 80, cuius forma prorsus similis est, patet quae illic fuerant $P$, $\alpha$, $\beta$, $\gamma$ hic esse $P^{\prime}$, $\alpha+1-\gamma$, $\beta+1-\gamma$, $2-\gamma$: quare quum illius integrale completum assignaverimus, manifestum est, $P^{\prime}$ contentam fore sub formula
\[
\begin{aligned}
P^{\prime}={}&MF(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&+NF(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
denotantibus $M$, $N$ quantitates constantes, sive
\[
\begin{aligned}
&\text{[83]}\qquad F(\alpha,\beta,\gamma,x)\\&=Mx^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&+Nx^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
ubi constantes $M$, $N$ ab elementis $\alpha$, $\beta$, $\gamma$ pendebunt.

\SixthArticle{42}

Ex aequatione 82 sequitur
\[
\begin{aligned}
&F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\&=(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)\\[5pt]
&F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)\\&=x^{\gamma-1}F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
unde statuendo
\[
\frac{1}{N}=f(\alpha,\beta,\gamma),\qquad-\frac{M}{N}=g(\alpha,\beta,\gamma)
\]
\SourceLeaf{220}
aequatio 83 fit
\[
\begin{aligned}
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&=f(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma,x)\\
&\quad+g(\alpha,\beta,\gamma)(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
Eidem aequationi adiumento formulae 82 hanc quoque formam tribuere licet
\[
\begin{aligned}
&x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)=\\
&f(\alpha,\beta.\gamma)(1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha,\gamma-\beta,\gamma,x)
\\&+g(\alpha,\beta,\gamma)x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)
\end{aligned}
\]
sive dividendo per \(x^{1-\gamma}\), mutandoque resp.\ \(\alpha,\beta,\gamma\) in \(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma\)
\[
\begin{aligned}
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&\quad=g(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)F(\alpha,\beta,\gamma,x)\\
&\qquad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
Quae quum identica esse debeat cum formula praecedenti, habemus
\[
g(\alpha,\beta,\gamma)=f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)
\]
itaque
\[
\begin{aligned}
\text{[84]}\quad &F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=f(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma,x)\\
&\quad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
\SixthArticle{43}
Iam ut indolem functionis \(f(\alpha,\beta,\gamma)\) eruamus, statuamus \(x=0\). Tunc patet, esse \(F(\alpha,\beta,\gamma,x)=1.\ x^{1-\gamma}=0\), quoties quidem \(1-\gamma\) fuerit quantitas positiva. Sed per aequationem 48 habemus
\[
F(\alpha,\beta,\alpha+\beta+1-\gamma,1)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Quare sub eadem restrictione demonstratum est, fieri
\[
\text{[85]}\qquad f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Hanc vero formulam generalem esse, ita demonstramus.
\par\SourceLeaf{221}
Differentiando aequationem 84 provenit
\[
\begin{aligned}
&-\frac{\alpha\beta}{\alpha+\beta+1-\gamma}F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&=\frac{\alpha\beta}{\gamma}f(\alpha,\beta,\gamma)F(\alpha+1,\beta+1,\gamma+1.\ x)\\
&\quad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}\\&\qquad\Bigl\{((1-\gamma)(1-x)-(\gamma-\alpha-\beta)x)F(1-\alpha,1-\beta,2-\gamma,x)\\
&\qquad+\frac{(1-\alpha)(1-\beta)}{2-\gamma}(x-xx)F(2-\alpha,2-\beta,3-\gamma,x)\Bigr\}
\end{aligned}
\]
Sed per formulam IX art.\ 10 fit mutando \(\alpha,\beta,\gamma\) in \(-\alpha,-\beta,1-\gamma\)
\[
\begin{aligned}
&(1-\gamma)(2-\gamma)F(-\alpha,-\beta,1-\gamma,x)\\&=(2-\gamma)(1-\gamma+(\alpha+\beta-1)x)F(1-\alpha,1-\beta,2-\gamma,x)\\
&\quad+(1-\alpha)(1-\beta)(x-xx)F(2-\alpha,2-\beta,3-\gamma,x)
\end{aligned}
\]
unde aequatio praecedens transit in hanc
\[
\begin{aligned}
&F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&=-\frac{\alpha+\beta+1-\gamma}{\gamma}f(\alpha,\beta,\gamma)F(\alpha+1,\beta+1,\gamma+1.\ x)\\
&\quad-\frac{(\alpha+\beta+1-\gamma)(1-\gamma)}{\alpha\beta}f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}F(-\alpha,-\beta,1-\gamma,x)
\end{aligned}
\]
Mutando autem in aequatione 84, \(\alpha,\beta,\gamma\) in \(\alpha+1,\beta+1,\gamma+1\) fit
\[
\begin{aligned}
&F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&\quad=f(\alpha+1,\beta+1,\gamma+1)F(\alpha+1,\beta+1,\gamma+1,x)\\
&\qquad+f(\alpha+1-\gamma,\beta+1-\gamma,1-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}F(-\alpha,-\beta,1-\gamma,x)
\end{aligned}
\]
Quare quum facile perspiciatur, has duas aequationes identicas esse debere, fit generaliter
\[
f(\alpha+1,\beta+1,\gamma+1)=\frac{\alpha+\beta+1-\gamma}{-\gamma}f(\alpha,\beta,\gamma)
\]
sive mutando \(\alpha,\beta,\gamma\) in \(\alpha-1,\beta-1,\gamma-1\)
\[
\begin{aligned}
f(\alpha,\beta,\gamma)&=\frac{\alpha+\beta-\gamma}{1-\gamma}f(\alpha-1,\beta-1,\gamma-1)\\
&=\frac{\alpha+\beta-\gamma\,.\,\alpha+\beta-\gamma-1}{1-\gamma\,.\,2-\gamma}f(\alpha-2,\beta-2,\gamma-2)
\end{aligned}
\]
etc.\ unde facile concluditur, esse generaliter pro quovis valore integro ipsius \(k\)
\[
f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha+\beta-\gamma-k)\Pi(k-\gamma)}.f(\alpha-k,\beta-k,\gamma-k)
\]

\par\SourceLeaf{222}
Sed quoties $1-(\gamma-k)$ sive $k+1-\gamma$ est quantitas positiva, demonstravimus
esse (formula 85)
\[
f(\alpha-k,\beta-k,\gamma-k)
=\frac{\Pi(\alpha+\beta-\gamma-k)\Pi(k-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Quare quum $k$, quidquid sit $\gamma$, semper accipi possit tantus, ut $k+1-\gamma$ evadat
quantitas positiva, erit \textit{generaliter}
\[
f(\alpha,\beta,\gamma)
=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
et proin
\[
f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)
=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}
\]
ita ut formula nostra fiat
\[
\begin{aligned}[c]
[86]\quad &F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}F(\alpha,\beta,\gamma,x)\\
&\quad+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{1-\gamma}\\&\qquad(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
sive mutata $\gamma$ in $\alpha+\beta+1-\gamma$
\[
\begin{aligned}[c]
[87]\quad &F(\alpha,\beta,\gamma,1-x)\\
&=\frac{\Pi(\gamma-1)\Pi(\gamma-\alpha-\beta-1)}{\Pi(\gamma-\alpha-1)\Pi(\gamma-\beta-1)}F(\alpha,\beta,\alpha+\beta+1-\gamma,x)\\
&\quad+\frac{\Pi(\gamma-1)\Pi(\alpha+\beta-\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{\gamma-\alpha-\beta}\\&\qquad(1-x)^{1-\gamma}F(1-\alpha,1-\beta,\gamma+1-\alpha-\beta,x)
\end{aligned}
\]

Si magis placet, scribere licet

in formula 86
\[
\begin{aligned}&\text{pro }(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)\\&\ .\ .\ .\ .\ F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\end{aligned}
\]
in formula 87
\[
\begin{aligned}&\text{pro }(1-x)^{1-\gamma}F(1-\alpha,1-\beta,\gamma+1-\alpha-\beta,x)\\&\ .\ .\ .\ .\ F(\gamma-\alpha,\gamma-\beta,\gamma+1-\alpha-\beta,x)\end{aligned}
\]

\SixthArticle{44}

Quoties itaque elemento quarto in aliqua. serie sub forma nostra contenta
valor tribuitur inter $0{,}5$ et $1$, convergentiae lentiori per formulas praecedentes
remedium affertur, quippe quae illam in duas alias series similes dispescunt,
\SourceLeaf{223}
eo citius convergentes, quo tardius illa convergebat. Sed excipere oportet casus
speciales, ubi haec transformatio non succedit, quoties scilicet in serie transformanda differentia inter elementum tertium summamque duorum elementorum primorum fit numerus integer. Si enim in formula 86 $\gamma$ est $=0$ vel aequalis numero negativo integro, manifesto $F(\alpha,\beta,\gamma,x)$ fit series inepta (art. 2)
atque factor $\Pi(\gamma-2)$ infinitus; si vero $\gamma$ est integer positivus unitate major
$F(1-\alpha,1-\beta,2-\gamma,x)$ atque $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$ fiunt series ineptae et $\Pi(-\gamma)$ infinitus; denique si $\gamma=1$ duae series transformatae $F(\alpha,\beta,\gamma,x)$
atque $F(1-\alpha,1-\beta,2-\gamma,x)$ vel $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$, quae ideo
cum $F(\alpha,\beta,\gamma,x)$ identica evadit, hocce quidem incommodo non laborant, sed
nihilominus transformatio nullius est usus, quum utraque series transformata per
co\"efficientem infinitum $\Pi(-1)$ multiplicata sit. Operae itaque pretium erit ostendere, quomodo in his quoque casibus convergentia lentior in citiorem mutari possit.

\SixthArticle{45}

Sit $k$ numerus integer positivus (sive etiam $=0$) designemusque $k+1$
primos terminos seriei $F(\alpha,\beta,\gamma,x)$ per $X$. Terminus sequens erit
\[
=\frac{\alpha.\alpha+1.\alpha+2\ .\ .\ .\ .\ \alpha+k.\beta.\beta+1.\beta+2\ .\ .\ .\ .\ \beta+k}
{1\ .\ 2\ .\ 3\ .\ .\ .\ .\ k+1.\gamma.\gamma+1.\gamma+2\ .\ .\ .\ .\ \gamma+k}x^{k+1}
\]
qui etiam ita exhiberi potest
\[
\frac{\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}\ .\
\frac{\Pi(\alpha+k)\Pi(\beta+k)}{\Pi(k+1)\Pi(\gamma+k)}x^{k+1}
\]
similique modo termini sequentes. Hinc colligitur
\[
\mathrm{I.}\qquad
\frac{\Pi(\alpha+\beta-\gamma)(\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\ .\ F(\alpha,\beta,\gamma,x)
\quad\text{exprimi posse per}
\]
\[
\begin{aligned}&\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\ .\ X\\&+\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\\&\qquad\Sigma\left\{\frac{\Pi(\alpha+k+t)\Pi(\beta+k+t)}{\Pi(k+t+1)\Pi(\gamma+k+t)}x^{k+1+t}\right\}\end{aligned}
\]
si pro $t$ omnes valores $0,1,2,3$ etc in infinitum substitui concipiuntur.

Simili modo $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$ exprimi potest per
\[
\frac{\Pi(1-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\Sigma\left(\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi t\,\Pi(1-\gamma+t)}x^t\right)
\]
$t$ perinde ut ante determinato, adeoque quum sit $\Pi(1-\gamma)=(1-\gamma)\Pi(-\gamma)$ atque $\Pi(\gamma-1)=-(1-\gamma)\Pi(\gamma-2)$, patet esse
\SourceLeaf{224}
\[
\begin{aligned}[c]
\mathrm{II.}\qquad&\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&=-\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\\&\qquad\Sigma\left\{\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi t\,\Pi(1-\gamma+t)}x^{1+t-\gamma}\right\}
\end{aligned}
\]
Hinc formula 86 etiam ita exhiberi potest:
\[
\begin{aligned}[c]
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}X\\
&\quad+\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\\&\qquad\Sigma\Bigl\{\frac{\Pi(\alpha+k+t)\Pi(\beta+k+t)}{\Pi(k+t+1)\Pi(\gamma+k+t)}x^{k+1+t}
\\&\qquad-\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi t}x^{1+t-\gamma}\Bigr\}
\end{aligned}
\]
Haecce expressio protinus ostendit, singulas differentias, quae sunt sub signo $\Sigma$,
fieri $=0$, si supponatur $\gamma=-k$, sed quum hic simul fiat $\Pi(\gamma-1)$ quantitas infinite magna, productum finitum evadere posse patet. Cuius valorem ut
per quantitates finitas exprimamus, statuamus primo $\gamma+k=\omega$, unde fit
\[
\Pi(\gamma-1).\gamma.(\gamma+1)(\gamma+2)\ .\ .\ .\ .\ (\gamma+k-1)\omega=\Pi\omega
\]
sive
\[
\Pi(\gamma-1)=\frac{\Pi\omega}{\omega(\omega-1)(\omega-2)\ .\ .\ .\ .\ (\omega-k)}
\]
Rei summa vertitur itaque in eo, ut videamus, quid fiat
\[
\begin{aligned}&\frac{1}{\omega}\Bigl\{\frac{\Pi(\alpha-\gamma+t+\omega)\Pi(\beta-\gamma+t+\omega)}{\Pi(t-\gamma+1+\omega)\Pi(t+\omega)}x^{1+t-\gamma+\omega}\\&\qquad-\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi t}x^{1+t-\gamma}\Bigr\}\end{aligned}
\]
si $\omega$ in infinitum decrescat. Per principia nota autem hinc resultat
\[
-\frac{\mathrm{d}U}{\mathrm{d}\gamma}
\]
si brevitatis caussa statuimus
\[
\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi(t-k-\gamma)}x^{1+t-\gamma}=U
\]
solamque $\gamma$ tamquam variabilem spectamus. Sed hinc fit
\[
\begin{aligned}&\frac{\mathrm{d}U}{U\mathrm{d}\gamma}
=-\Psi(\alpha-\gamma+t)-\Psi(\beta-\gamma+t)\\&\qquad+\Psi(t-\gamma+1)+\Psi(t-k-\gamma)-\log x\end{aligned}
\]
Hinc colligitur pro $\gamma=-k$
\SourceLeaf{225}
\[
\begin{aligned}[c]
[88]\quad &F(\alpha,\beta,\alpha+\beta+1+k,1-x)\\
&=\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha+k)\Pi(\beta+k)}X\\
&\quad+\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha+k)\Pi(\beta+k)(-1)(-2)\ldotp\ldotp\ldotp\ldotp(-k)}\\&\qquad\Sigma\{(\log x\\
&\qquad+\Psi(\alpha+t+k)+\Psi(\beta+t+k)-\Psi(t+k+1)-\Psi t)
\\&\qquad\frac{\Pi(\alpha+t+k)\Pi(\beta+t+k)}{\Pi(t+k+1)\Pi t}x^{1+t+k}\}\\
&=\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha+k)\Pi(\beta+k)}X
\pm\frac{\Pi(\alpha+\beta+k)x^{1+k}}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(k+1)}Y
\end{aligned}
\]
ubi
\[
\begin{aligned}[c]
&Y=\{\log x+\Psi(\alpha+k)+\Psi(\beta+k)-\Psi(k+1)-\Psi(0)\}\\&\qquad F(\alpha+k+1,\beta+k+1,k+2,x)\\
&+A\frac{\alpha+k+1.\beta+k+1}{1. k+2}x\\
&+(A+B)\frac{\alpha+k+1.\alpha+k+2.\beta+k+1.\beta+k+2}{1.2. k+2. k+3}xx\\
&+(A+B+C)\\&\qquad\frac{\alpha+k+1.\alpha+k+2.\alpha+k+3.\beta+k+1.\beta+k+2.\beta+k+3}{1.2.3. k+2. k+3. k+4}x^3\\
&+\text{etc.}
\end{aligned}
\]
atque
\[
\begin{aligned}[c]
A&=\frac{1}{\alpha+k+1}+\frac{1}{\beta+k+1}-\frac{1}{k+2}-1\\
B&=\frac{1}{\alpha+k+2}+\frac{1}{\beta+k+2}-\frac{1}{k+3}-\frac12\\
C&=\frac{1}{\alpha+k+3}+\frac{1}{\beta+k+3}-\frac{1}{k+4}-\frac13,\\
&\text{etc.}
\end{aligned}
\]
signumque superius vel inferius accipiendum est, prout $k$ est numerus par vel
impar.

\SixthArticle{46}
Hoc itaque modo $F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)$ transmutatur, si $\gamma$ est $0$
vel integer negativus. Casum $\gamma=+1$ prorsus simili modo tractare possumus,
sive brevius statuere possumus in ratiociniis praecedentidus $k=-1$, unde $X$
prorsus evanescit atque obtinemus:
\SourceLeaf{226}
\[
\begin{aligned}[c]
[89]\quad &F(\alpha,\beta,\alpha+\beta,1-x)\\
&=-\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)}
\\&\qquad\{\log x+\Psi(\alpha-1)+\Psi(\beta-1)-2\Psi(0)\}F(\alpha,\beta,1,x)\\
&\quad-\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)}
\{A\frac{\alpha.\beta}{1}x\\
&\quad+(A+B)\frac{\alpha.\alpha+1.\beta.\beta+1}{1.2.1.2}xx\\
&\quad+(A+B+C)\frac{\alpha.\alpha+1.\alpha+2.\beta.\beta+1.\beta+2}{1.2.3.1.2.3}x^3\\
&\quad+\text{etc.}\}
\end{aligned}
\]
ubi
\[
\begin{aligned}&A=\frac1\alpha+\frac1\beta-2,\\&
B=\frac1{\alpha+1}+\frac1{\beta+1}-\frac22.\\&
C=\frac1{\alpha+2}+\frac1{\beta+2}-\frac23,\\&\text{etc.}\end{aligned}
\]
Ita e.\ g.\ pro $\alpha=\frac12$, $\beta=\frac12$ obtinemus (cfr.\ form.\ 52, 71)
\[
\begin{aligned}[c]
[90]\quad &F(\tfrac12,\tfrac12,1,1-x)\\
&=-\frac1\pi\log\tfrac1{16}x. F(\tfrac12,\tfrac12,1,x)\\
&\quad-\frac1\pi\{2.\frac{1.1}{2.2}x
\\&\qquad+(2+\tfrac13)\frac{1.1.3.3}{2.2.4.4}xx
\\&\qquad+(2+\tfrac13+\tfrac2{15})\frac{1.1.3.3.5.5}{2.2.4.4.6.6}x^3\\
&\qquad+(2+\tfrac4{3.4}+\tfrac4{5.6}+\tfrac4{7.8})
\frac{1.1.3.3.5.5.7.7}{2.2.4.4.6.6.8.8}x^4+\text{etc.}\}\\
&=-\frac1\pi\{\log\tfrac1{16}xF(\tfrac12,\tfrac12,1,x)
\\&\qquad+\tfrac12x+\tfrac{21}{64}xx+\tfrac{185}{768}x^3+\tfrac{18655}{98304}x^4\\
&\qquad+\tfrac{102501}{655360}x^5+\tfrac{1394239}{10485760}x^6+\text{etc.}\}
\end{aligned}
\]
Denique casum tertium, ubi $\gamma$ est integer positivus unitate maior, seorsim
tractare haud necesse est, quum sit
\[
\begin{aligned}&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&=x^{\gamma-1}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
transformatioque seriei $F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)$ pro $\gamma>1$
ad casum primum sponte reducatur.

\SixthArticle{47}
Transimus ad alias transformationes, inter quas primum locum obtineat
substitutio $x=\frac{y}{y-1}$. Hinc fit $\mathrm{d}x=-\frac{\mathrm{d}y}{(y-1)^2}$, adeoque
\[
\frac{\mathrm{d}P}{\mathrm{d}x}=-\frac{\mathrm{d}P}{\mathrm{d}y}(1-y)^2,
\quad\text{differentiando denuo fit}
\]
\[
\mathrm{d}\frac{\mathrm{d}P}{\mathrm{d}x}=-(1-y)^2\mathrm{d}\frac{\mathrm{d}P}{\mathrm{d}y}
+2(1-y)\mathrm{d}P,\quad\text{adeoque}
\]
\[
\frac{\mathrm{dd}P}{\mathrm{d}x^2}=+(1-y)^4\frac{\mathrm{dd}P}{\mathrm{d}y^2}
-2(1-y)^3\frac{\mathrm{d}P}{\mathrm{d}y}
\]
\SourceLeaf{227}
Quibus valoribus substitutis transit aequatio 80 in hanc
\[
\begin{aligned}&0=\alpha\beta P+(1-y)(\gamma+(\alpha+\beta-1-\gamma)y)\frac{\mathrm{d}P}{\mathrm{d}y}\\&+(1-y)(y-yy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}\end{aligned}
\]
Ut vero obtineamus aequationem ipsi 80 similem, statuamus $P=(1-y)^\mu P^{\prime}$, unde
\[
\begin{aligned}[c]
\frac{\mathrm{d}P}{\mathrm{d}y}
&=-\mu(1-y)^{\mu-1}P^{\prime}+(1-y)^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\
\frac{\mathrm{dd}P}{\mathrm{d}y^2}
&=(\mu\mu-\mu)(1-y)^{\mu-2}P^{\prime}-2\mu(1-y)^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}
\\&\qquad+(1-y)^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}
\end{aligned}
\]
Quibus substitutis fit post divisionem per $(1-y)^\mu$
\[
\begin{aligned}[c]
&0=P^{\prime}\{\alpha\beta-\mu(\gamma+(\alpha+\beta-1-\gamma)y+y(\mu\mu-\mu)\}\\
&+\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\{\gamma+(\alpha+\beta-1-\gamma)y-2\mu y\}(1-y)\\
&+\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\{y-yy\}(1-y)
\end{aligned}
\]
Determinemus $\mu$ ita, ut multiplicator ipsius $P^{\prime}$ per $1-y$ divisibilis evadat,
quod fiet statuendo vel $\mu=\alpha$ vel $\mu=\beta$. Valor prior mutat aequationem praecedentem in hanc
\[
\begin{aligned}&0=\alpha(\beta-\gamma)P^{\prime}+(\gamma-(\gamma+\alpha+1-\beta)y)\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\&+(y-yy)\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
sive
\[
\begin{aligned}&0=\alpha(\gamma-\beta)P^{\prime}-(\gamma-(\gamma-\beta+\alpha+1)y)\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\&-(y-yy)\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
cui ita satisfaciendum est, ut fiat pro $y=0$, $P^{\prime}=1$ atque
$\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}=\frac{\alpha(\gamma-\beta)}{\gamma}$. Hinc
autem deducitur $P^{\prime}=F(\alpha,\gamma-\beta,\gamma,y)$ adeoque habetur
\[
\begin{aligned}&[91]\quad F(\alpha,\beta,\gamma,x)=(1-y)^\alpha F(\alpha,\gamma-\beta,\gamma,y)\\&=(1-x)^{-\alpha}F(\alpha,\gamma-\beta,\gamma,-\tfrac{x}{1-x})\end{aligned}
\]
Si pro $\mu$ valorem alterum $\beta$ adoptavissemus, prodiisset prorsus simili modo
\[
[92]\quad F(\alpha,\beta,\gamma,x)=(1-x)^{-\beta}F(\beta,\gamma-\alpha,\gamma,-\tfrac{x}{1-x})
\]
quae formula quoque e praecedenti per solam permutationem elementorum $\alpha$, $\beta$
sponte sequitur. Adiumento formulae modo inventae valores serierum nostrarum
pro valoribus negativis elementi quarti semper ad valores similium serierum pro
valoribus positivis elementi quarti interque $0$ et $1$ sitis reducitur, quum fiat
\[
F(\alpha,\beta,\gamma,-x)=(1+x)^{-\alpha}F(\alpha,\gamma-\beta,\gamma,\tfrac{x}{1+x})
\]
\SourceLeaf{228}
\SixthArticle{48}

Operae pretium erit ostendere, quomodo adiumento transformationum
82,91 omnes formulae in art. 5 collectae perfacile e solo theoremate binomiali
deduci possint. Protinus enim inde sequuntur formulae I---IV. Formulae VI---IX hinc sponte sequuntur, si \(e^x\) spectatur tamquam limes potestatis
\(\left(1+\frac{x}{i}\right)^i\) vel \(\left(1-\frac{x}{i}\right)^{-i}\), atque \(\log x\) tamquam limes ipsius \(i(x^{\frac{1}{i}}-1)\), crescente \(i\)
in infinitum. Porro ex
\[
\begin{aligned}[c]
\cos n\varphi+\BareRoot{-1}.\sin n\varphi&=(\cos\varphi+\BareRoot{-1}.\sin\varphi)^n\\
\cos n\varphi-\BareRoot{-1}.\sin n\varphi&=(\cos\varphi-\BareRoot{-1}.\sin\varphi)^n
\end{aligned}
\]
sequitur per subtractionem et additionem formula XVIII et XXII atque hinc
per formulam 82 statim XIX et XXIII; hinc rursus per formulam 91 deducuntur XVI, XVII, XX et XXI. Statuendo \(t\) pro \(nt\) atque \(n\) infinitum ex XVI et
XX sequuntur XI et XII; statuendo vero \(n\) infinite parvum ex XVI---XVIII
sequuntur XIII---XV.

\SixthArticle{49}

Ex substitutione \(x=\frac{1}{y}\) simili modo evadit
\[
\begin{aligned}&0=\alpha\beta P-(\alpha+\beta-1-(\gamma-2)y)y\frac{\mathrm{d}P}{\mathrm{d}y}\\&+(yy-y^3)\frac{\mathrm{d}\mathrm{d}P}{\mathrm{d}y^2}\end{aligned}
\]
Statuendo dein \(P=y^\mu P^{\prime}\), fit
\[
\begin{aligned}[c]
&\mathrm{I.}\qquad 0=P^{\prime}(\alpha\beta-\mu(\alpha+\beta-1)\\&\qquad+\mu(\gamma-2)y+(\mu\mu-\mu)(1-y))\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}(\alpha+\beta-1-(\gamma-2)y-2\mu(1-y))y\\
&+(yy-y^3)\frac{\mathrm{d}\mathrm{d}P^{\prime}}{\mathrm{d}y^2}
\end{aligned}
\]
Ut multiplicator ipsius \(P^{\prime}\) per \(y\) divisibilis evadat, statui debet vel \(\mu=\alpha\) vel
\(\mu=\beta\); valor prior producit
\[
\begin{aligned}&\mathrm{II.}\qquad
0=P^{\prime}\alpha(\gamma-\alpha-1)-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}(\beta-\alpha-1-(\gamma-2\alpha-2)y)\\&+(y-yy)\frac{\mathrm{d}\mathrm{d}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
cuius integrale \textit{particulare} fit
\[
P^{\prime}=F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y)
\]
\par\SourceLeaf{229}
Satisfit igitur aequationi I per integrale particulare
\[
P=y^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y).
\]
et perinde valor alter \(\mu=\beta\) suppeditat alterum integrale particulare
\[
P=y^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,y)
\]
unde integrale completum habetur
\[
\begin{aligned}&P=Ay^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y)\\&+By^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,y)\end{aligned}
\]
designantibus \(A,B\) constantes, quae vero non sunt arbitrariae sed penitus determinatae, quum \(P\) non sit integrale completum aequationis 80, sed particulare tantum. At ne determinatio valorum constantium \(A,B\) in ambages inutiles nos deducat, eandem aequationem alio modo per ea, quae iam evolvimus, deducemus.

Statuendo in aequatione 91 \(-\frac{x}{1-x}=1-z\), mutandoque in aequat. 86
\(\beta\) in \(\gamma-\beta\), \(\gamma\) in \(\alpha+1-\beta\), \(x\) in \(z\), colligetur
\[
\begin{aligned}[c]
&(1-x)^\alpha F(\alpha,\beta,\gamma,x)\\&=
\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}F(\alpha,\gamma-\beta,\alpha+1-\beta,z)\\
&+\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}z^{\beta-\alpha}F(\beta,\gamma-\alpha,\beta+1-\alpha,z)
\end{aligned}
\]
Sed per aequatt. 91, 92
\[
\begin{aligned}[c]
&F(\alpha,\gamma-\beta,\alpha+1-\beta,z)\\&=(1-z)^{-\alpha}F\left(\alpha,\alpha+1-\gamma,\alpha+1-\beta,-\frac{z}{1-z}\right)\\[5pt]
&F(\beta,\gamma-\alpha,\beta+1-\alpha,z)\\&=(1-z)^{-\beta}F\left(\beta,\beta+1-\gamma,\beta+1-\alpha,-\frac{z}{1-z}\right)
\end{aligned}
\]
His substitutis, nec non \(z=\frac{1}{1-x}\), \(1-z=-\frac{x}{1-x}\), \(-\frac{z}{1-z}=\frac{1}{x}\), habemus
\[
\begin{aligned}[c]
&[93]\qquad F(\alpha,\beta,\gamma,x)\\&=
\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}(-x)^{-\alpha}F\left(\alpha,\alpha+1-\gamma,\alpha+1-\beta,\frac{1}{x}\right)\\
&+\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}(-x)^{-\beta}F\left(\beta,\beta+1-\gamma,\beta+1-\alpha,\frac{1}{x}\right)
\end{aligned}
\]
quae convenit cum aequatione supra inventa, si statuatur
\[
\begin{aligned}[c]
A&=\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}(-1)^\alpha\\
B&=\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}(-1)^\beta
\end{aligned}
\]
\SourceLeaf{230}
ubi notandum, esse
\[
\begin{array}{rcl}
(-1)^\alpha&=&\cos\alpha k\pi+\BareRoot{-1}\,.\sin\alpha k\pi\\
(-1)^\beta&=&\cos\beta k\pi+\BareRoot{-1}\,.\sin\beta k\pi
\end{array}
\]
designante \(k\) indefinite integrum imparem quemcunque.

\SixthArticle{50}
Per aequationem 93 valor functionis nostrae pro valoribus elementi quarti unitate maioribus ad casum eum reducitur, ubi elementum quartum unitate minus est. Simul patet, valoribus elementi quarti \textit{negativis}, unitate maioribus, semper unum valorem realem functionis \(F\) respondere, positivis vero tunc tantum respondere posse valorem realem functionis, si \(\alpha\) et \(\beta\) sint vel integri vel fractiones rationales, quarum denominatores sint impares; in casibus reliquis \(F(\alpha,\beta,\gamma,x)\) pro valore positivo ipsius \(x\) unitate maiore tantummodo valores imaginarios admittit.

\SixthArticle{51}
Relationes inter plures functiones \(F\) hactenus evolutae omnes lineares fuerunt: adiicimus aliam diversi generis. Sit
\[
\begin{array}{rcl}
P&=&F(\alpha,\beta,\gamma,x)\\
Q&=&x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
R&=&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)
\end{array}
\]
ita ut \(P,\ Q.\ R\) sint tria integralia particularia aequationis 80, sive sit
\[
\begin{aligned}
\mathrm{I.}\quad&0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dP}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}P}{\mathrm dx^2}\\[4pt]
\mathrm{II.}\quad&0=\alpha\beta Q-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dQ}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}Q}{\mathrm dx^2}\\[4pt]
\mathrm{III.}\quad&0=\alpha\beta R-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dR}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}R}{\mathrm dx^2}
\end{aligned}
\]
Multiplicando aequationem primam per \(Q\), secundam per \(P\), fit subtrahendo
\[
\begin{aligned}&0=(\gamma-(\alpha+\beta+1)x)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}\\&+(x-xx)\frac{Q\mathrm{dd}P-P\mathrm{dd}Q}{\mathrm dx^2}\end{aligned}
\]
Haec vero aequatio per \(x^{\gamma-1}(1-x)^{\alpha+\beta-\gamma}\) multiplicata integrabilis evadit atque suppeditat
\SourceLeaf{231}
\[
[94]\qquad A=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}
\]
Prorsus simili modo habetur
\[
\begin{array}{rl}
[95]&B=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\dfrac{R\mathrm dQ-Q\mathrm dR}{\mathrm dx}\\[11pt]
[96]&C=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\dfrac{R\mathrm dP-P\mathrm dR}{\mathrm dx}
\end{array}
\]
Constantes \(A,\ B,\ C\) facile determinantur per methodum sequentem.

Pro \(x=0\), fit \(P=1\); porro \(x^\gamma Q=xF(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\) fit \(=0\) pro \(x=0\); ipsius differentiale autem per \(\mathrm dx\) divisum, puta \(\gamma x^{\gamma-1}Q+x^\gamma\frac{\mathrm dQ}{\mathrm dx}\) fit \(=1\); hinc colligitur \(\frac{x^\gamma\mathrm dQ}{\mathrm dx}=1-\gamma\) pro \(x=0\), adeoque
\[
A=\gamma-1
\]
Ut vero etiam \(B\) et \(C\) determinemus, resumamus aequationem
\[
R=f(\alpha,\beta,\gamma)P+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)Q
\]
quae differentiata dat
\[
\frac{\mathrm dR}{\mathrm dx}=f(\alpha,\beta,\gamma)\frac{\mathrm dP}{\mathrm dx}+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\frac{\mathrm dQ}{\mathrm dx}
\]
Multiplicando primam per \(\frac{\mathrm dQ}{\mathrm dx}\), secundam per \(Q\), fit subtrahendo
\[
\frac{Q\mathrm dR-R\mathrm dQ}{\mathrm dx}=f(\alpha,\beta,\gamma)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}\quad\mbox{adeoque}
\]
\[
B=(1-\gamma)f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(1-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Similiter multiplicata aequatione priore per \(\frac{\mathrm dP}{\mathrm dx}\), posteriore per \(P\), subtractio dat
\[
\frac{R\mathrm dP-P\mathrm dR}{\mathrm dx}=f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}
\]
adeoque
\[
\begin{aligned}&C=(\gamma-1)f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}\end{aligned}
\]
Si magis placet, hae tres aequationes etiam ita exhiberi possunt, ut functiones derivatae \(\frac{\mathrm dP}{\mathrm dx},\ \frac{\mathrm dQ}{\mathrm dx},\ \frac{\mathrm dR}{\mathrm dx}\) per functiones finitas exprimantur; ita e. g. fit formula 96,

\SourceLeaf{232}
\[
\begin{aligned}
{}[97]\quad&\frac1\gamma F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&\qquad F(\alpha+1,\beta+1,\gamma+1,x)\\
&+\frac1{\alpha+\beta+1-\gamma}F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\&\qquad F(\alpha,\beta,\gamma,x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-1)}{\Pi\alpha\Pi\beta}x^{-\gamma}(1-x)^{\gamma-\alpha-\beta-1}
\end{aligned}
\]
\SixthArticle{52}
Denotando functionem $F(-\alpha,-\beta,1-\gamma,x)$ per $S$, erit
\[
0=\alpha\beta S-(1-\gamma+(\alpha+\beta-1)x)\frac{\mathrm dS}{\mathrm dx}-(x-xx)\frac{\mathrm{dd}S}{\mathrm dx^2}
\]
Combinata hac aequatione cum I art. praec. fit
\[
0=\alpha\beta\left(\frac{S\mathrm dP+P\mathrm dS}{\mathrm dx}\right)
-(1-2x)\frac{\mathrm dP}{\mathrm dx}\mathbin{.}\frac{\mathrm dS}{\mathrm dx}
-(x-xx)\frac{\mathrm dS\mathrm{dd}P+\mathrm dP\mathrm{dd}S}{\mathrm dx^2}
\]
quae est integrabilis atque suppeditat
\[
\mathrm{Const.}=\alpha\beta PS-(x-xx)\frac{\mathrm dP}{\mathrm dx}\mathbin{.}\frac{\mathrm dS}{\mathrm dx}
\]
Valor quantitatis constantis sponte demanat $=\alpha\beta$ ex $x=0$. Si formam finitam mavis, habes
\[
\begin{aligned}
{}[98]\quad&F(\alpha,\beta,\gamma,x)F(-\alpha,-\beta,1-\gamma,x)\\
&-\frac{\alpha\beta}{\gamma-\gamma\gamma}\\&\qquad(x-xx)F(\alpha+1,\beta+1,\gamma+1,x)\\&\qquad F(1-\alpha,1-\beta,2-\gamma,x)=1
\end{aligned}
\]
Transformando hic singulas quatuor functiones secundum formulam 82 ac
dein scribendo $\gamma-\alpha,\gamma-\beta$ pro $\alpha,\beta$, habebis
\[
\begin{aligned}
{}[99]\quad&(1-x)F(\alpha,\beta,\gamma,x)F(1-\alpha,1-\beta,1-\gamma,x)\\
&-\frac{\gamma-\alpha\mathbin{.}\gamma-\beta}{\gamma-\gamma\gamma}\\&\qquad xF(\alpha,\beta,\gamma+1,x)F(1-\alpha,1-\beta,2-\gamma,x)=1
\end{aligned}
\]
\begin{center}\textit{Quaedam theoremata specialia.}\end{center}
\SixthArticle{53}
Relationes omnes quas hactenus eruimus eatenus sunt generalissimae, quod
elementa $\alpha,\beta,\gamma$ nullis circumscribuntur conditionibus. Praeterea autem plures
alias invenimus, quae conditiones speciales inter elementa $\alpha,\beta,\gamma$ supponunt:
multo vero plures sine dubio adhuc latent, easque ipsas quas hic trademus
fortasse ex altioribus principiis derivare in posterum licebit.
\par\SourceLeaf{233}
Statuamus primo in aequ. 80, $x=\frac{4y}{(1+y)^2}$ unde
\[
\mathrm dx=\mathrm dy\mathbin{.}\frac{4(1-y)}{(1+y)^3}
\]
adeoque
\[
\begin{aligned}
\frac{\mathrm dP}{\mathrm dx}&=\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(1+y)^3}{4(1-y)}\\
\frac{\mathrm{dd}P}{\mathrm dx}&=\mathrm d\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(1+y)^3}{4(1-y)}\\&\qquad+\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(2-y)(1+y)^2}{2(1-y)^2}\mathrm dy\\
\frac{\mathrm{dd}P}{\mathrm dx^2}&=\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac{(1+y)^6}{16(1-y)^2}\\&\qquad+\frac{(2-y)(1+y)^5}{8(1-y)^3}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}
\end{aligned}
\]
Hinc fit aequatio illa
\[
\begin{aligned}
0={}&\alpha\beta P\\
&-(\gamma(1+y)^2-4(\alpha+\beta+1)y)\frac{1+y}{4(1-y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}\\
&-\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac{y(1+y)^2}4
-\frac{y(2-y)(1+y)}{2(1-y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}
\end{aligned}
\]
sive
\[
\begin{aligned}
&0=4\alpha\beta(1-y)P\\
&-(\gamma(1+y)^2-4(\alpha+\beta+1)y-2y(2-y)(1+y))\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)(1+y)^2\frac{\mathrm{dd}P}{\mathrm dy^2}\\
&0=4\alpha\beta(1-y)P\\
&-(1+y)(\gamma-(4\alpha+4\beta-2\gamma)y+(\gamma-2)yy)\frac{\mathrm dP}{\mathrm dy}\\
&-(1+y)^2(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
Statuendo $P=(1+y)^{2\alpha}Q$, hinc deducitur
\[
\begin{aligned}
\mathrm I.\quad 0={}&2\alpha(2\beta-\gamma+(2\alpha+1-\gamma)y)Q\\
&-(\gamma-(4\beta-2\gamma)y+(\gamma-4\alpha-2)yy)\frac{\mathrm dQ}{\mathrm dy}\\
&-(y-yy)(1+y)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Iam supponendo esse $\beta=\alpha+\frac12$, haec aequatio induit formam sequentem
\[
\begin{aligned}
0={}&2\alpha(2\alpha+1-\gamma)Q\\
&-(\gamma-(4\alpha+2-\gamma)y)\frac{\mathrm dQ}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
cuius integrale est
\[
Q=F(2\alpha,2\alpha+1-\gamma,\gamma,y)
\]
\SourceLeaf{234}
ita ut resultet
\[
\begin{aligned}&[100]\quad(1+y)^{2\alpha}F(2\alpha,2\alpha+1-\gamma,\gamma,y)\\&=F(\alpha,\alpha+\tfrac12,\gamma,\tfrac{4y}{(1+y)^2})\end{aligned}
\]
\SixthArticle{54}
Si loco relationis $\beta=\alpha+\frac12$, hanc adoptamus $\gamma=2\beta$, aequatio I art.
praec. fit
\[
\begin{aligned}
0={}&2\alpha(2\alpha+1-2\beta)yQ\\
&-(2\beta-(4\alpha+2-2\beta)yy)\frac{\mathrm dQ}{\mathrm dy}\\
&-y(1-yy)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Iam statuendo $yy=z$, fit
\[
\begin{aligned}
\frac{\mathrm dQ}{\mathrm dy}&=2y\frac{\mathrm dQ}{\mathrm dz}\\
\frac{\mathrm{dd}Q}{\mathrm dy^2}&=4yy\frac{\mathrm{dd}Q}{\mathrm dz^2}+\frac{2\mathrm dQ}{\mathrm dz}
\end{aligned}
\]
adeoque
\[
\begin{aligned}
0={}&\alpha(\alpha+\tfrac12-\beta)Q\\
&-(\beta+\tfrac12-(2\alpha+\tfrac32-\beta)z)\frac{\mathrm dQ}{\mathrm dz}\\
&-(z-zz)\frac{\mathrm{dd}Q}{\mathrm dz^2}
\end{aligned}
\]
cuius integrale quum sit
\[
Q=F(\alpha,\alpha+\tfrac12-\beta,\beta+\tfrac12,z)
\]
habemus
\[
\begin{aligned}&[101]\quad(1+y)^{2\alpha}F(\alpha,\alpha+\tfrac12-\beta,\beta+\tfrac12,yy)\\&=F(\alpha,\beta,2\beta,\tfrac{4y}{(1+y)^2})\end{aligned}
\]
\SixthArticle{55}
Statuamus secundo $x=4y-4yy$, unde
\[
\begin{aligned}
\mathrm dx&=4\mathrm dy(1-2y)\\
\frac{\mathrm dP}{\mathrm dx}&=\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac1{4(1-2y)}\\
\frac{\mathrm{dd}P}{\mathrm dx^2}&=\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac1{16(1-2y)^2}
+\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac1{8(1-2y)^3}
\end{aligned}
\]
unde aequatio 80 fit
\SourceLeaf{235}
\[
\begin{aligned}
&0=4\alpha\beta P\\
&-(\gamma-(4\alpha+4\beta+2)y+(4\alpha+4\beta+2)yy)\frac1{(1-2y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
Ut in membro secundo fractionem auferre liceat, statuere oportet $\gamma=\alpha+\beta+\frac12$,
unde prodibit
\[
\begin{aligned}
0={}&4\alpha\beta P\\
&-(\alpha+\beta+\tfrac12-(2\alpha+2\beta+1)y)\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
cuius integrale est
\[
P=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)
\]
unde habemus
\[
\begin{aligned}&[102]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,4y-4yy)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)\end{aligned}
\]
Si in hac aequatione $y$ mutaremus in $1-y$, prodiret inde
\[
F(\alpha,\beta,\alpha+\beta+\tfrac12,4y-4yy)=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,1-y)
\]
unde sequi videtur paradoxon
\[
F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,1-y)
\]
quae aequatio certo est falsa. Quod ut solvamus, meminisse oportet, quod probe
distinguendum est inter duas significationes characteristicae $F$, quatenus scilicet
\textit{vel} repraesentat functionem, cuius indoles exprimitur per aequationem differentialem 80, \textit{vel} solam summam seriei infinitae. Posterior, quamdiu elementum
quartum inter $-1$ et $+1$ situm est, semper exhibet quantitatem ex asse determinatam, sed cavendum est, ne hos limites excedas, quum alioquin nulla prorsus significatio supersit. Prior vero significatio repraesentat functionem generalem, quae quidem secundum legem continuitatis semper mutatur, si elementum
quartum fluxu continuo mutatur, sive ipsi valores reales sive imaginarios tribuas,
si modo semper valores 0 et 1 evites. Hinc patet, in posteriori sensu functionem
pro aequalibus elementi quarti valoribus (transitu seu potius reditu per quantitates imaginarias facto) valores inaequales adipisci posse, e quibus is quem \textit{series} $F$
\SourceLeaf{236}
repraesentat unicus tantum est, adeoque neutiquam est contradictorium, quod,
dum \textit{aliquis} valor functionis $F(\alpha,\beta,\alpha+\beta+\frac12,4y-4yy)$ est aequalis ipsi
$F(2\alpha,2\beta,\alpha+\beta+\frac12,y)$, \textit{alius} valor fit $=F(2\alpha,2\beta,\alpha+\beta+\frac12,1-y)$ foretque aeque
absurdum, hinc aequalitatem horum valorum concludere, ac si ex $\mathrm{Arc.\ sin}\frac12=30^{0}$,
$\mathrm{Arc.\ sin}\frac12=150^{0}$ concluderes $30^{0}=150^{0}$. --- Si vero characteristicam $F$ accipimus in significatione minus generali, scilicet, ut tantummodo repraesentet summam seriei $F$, ratiocinia ea, per quae aequationem 102 eruimus, necessario supponunt, $y$ tantummodo eousque a valore 0 crescere, donec evaserit $x=1$, i. e. usque ad
$y=\frac12$. In hoc ipso puncto autem \textit{continuitas} seriei $P=F(\alpha,\beta,\alpha+\beta+\frac12,4y-4yy)$
interrumpetur, quum manifesto $\frac{\mathrm dP}{\mathrm dy}$ e valore positivo (finito) subito ad negativum saliat. Itaque in hac significatione aequatio 102 extensionem ultra limites
$y=\frac12-\BareRoot{\frac12}$ usque ad $y=\frac12$ non patitur. Si mavis, eandem aequationem ita
quoque exhibere potes
\[
\begin{aligned}&[103]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,x)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\sqrt{1-x}}2)\end{aligned}
\]
sive ita
\[
\begin{aligned}&[104]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,1-x)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\end{aligned}
\]
unde tamquam corollarium sequitur (formula 48)
\[
\begin{aligned}
{}[105]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac12)&=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12)}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)}\\
&=\frac{\Pi(\alpha+\beta-\tfrac12)\BareRoot{\pi}}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)}
\end{aligned}
\]
\SixthArticle{56}
Ex applicatione formulae 87 ad aequationem 104 sequitur
\[
\begin{aligned}&[106]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&=AF(\alpha,\beta,\tfrac12,x)+B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
unde patet, seriem
\[
F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-t}2)
\]
exhiberi posse per seriem
\[
\begin{aligned}&A+Bt+A\frac{\alpha\mathbin{.}\beta}{1\mathbin{.}\tfrac12}\mathbin{.}tt\\&+B\frac{\alpha+\tfrac12\mathbin{.}\beta+\tfrac12}{1\mathbin{.}\tfrac32}t^3\\&+A\frac{\alpha\mathbin{.}\alpha+1\mathbin{.}\beta\mathbin{.}\beta+1}{1\mathbin{.}2\mathbin{.}\tfrac12\mathbin{.}\tfrac32}t^4+\text{etc.}\end{aligned}
\]
statuendo brevitatis caussa
\SourceLeaf{237}
\[
\begin{aligned}&A=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12)}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)},\\&
B=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac32)}{\Pi(\alpha-1)\Pi(\beta-1)}\end{aligned}
\]
Hinc colligere licet, esse
\[
\begin{aligned}&[107]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=AF(\alpha,\beta,\tfrac12,x)-B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
Quodsi cui haec conclusio haud satis legitima videatur, (quam tamen extra
omne dubium collocare haud difficile foret) ad eandem aequationem sequenti modo
pervenire possemus. Ex aequatione 87 fit
\[
\begin{aligned}
&F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=CF(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\
&\quad+D\left(\frac{1-x}4\right)^{\frac12-\alpha-\beta}F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)
\end{aligned}
\]
statuendo brevitatis caussa
\[
\begin{aligned}&C=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12-\alpha-\beta)}{\Pi(\alpha-\beta-\tfrac12)\Pi(\beta-\alpha-\tfrac12)},\\&
D=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(\alpha+\beta-\tfrac32)}{\Pi(2\alpha-1)\Pi(2\beta-1)}\end{aligned}
\]
Ex aequatione 104 autem facile deducitur
\[
\begin{aligned}
&F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)\\&=F(\tfrac12-\alpha,\tfrac12-\beta,\tfrac32-\alpha-\beta,1-x)\\
&=EF(\tfrac12-\alpha,\tfrac12-\beta,\tfrac12,x)\\&\qquad+G\BareRoot{x}\mathbin{.}F(1-\alpha,1-\beta,\tfrac32,x)
\end{aligned}
\]
statuendo brevitatis caussa
\[
\begin{aligned}&E=\frac{\Pi(\tfrac12-\alpha-\beta)\Pi(-\tfrac12)}{\Pi(-\alpha)\Pi(-\beta)},\\&
G=\frac{\Pi(\tfrac12-\alpha-\beta)\Pi(-\tfrac32)}{\Pi(-\tfrac12-\alpha)\Pi(-\tfrac12-\beta)}\end{aligned}
\]
Hinc rursus sequitur per aequationem 82
\[
\begin{aligned}
&F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)\\
&\quad=E(1-x)^{\alpha+\beta-\frac12}F(\alpha,\beta,\tfrac12,x)\\&\qquad+G\BareRoot{x}\mathbin{.}(1-x)^{\alpha+\beta-\frac12}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)
\end{aligned}
\]
His substitutis colligitur statuendo
\[
AC+DE2^{2\alpha+2\beta-1}=M,\quad BC+DG2^{2\alpha+2\beta-1}=N
\]
\[
\begin{aligned}&F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=MF(\alpha,\beta,\tfrac12,x)+N\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
cuius \textit{forma} convenit cum aequatione 107. Iam possemus quidem e sola natura
functionis $\Pi$ derivare $M=A$, $N=-B$, quum per aequ. 55, 56 facile demonstretur, esse
\[
\begin{aligned}&C=\frac{\cos(\alpha-\beta)\pi}{\cos(\alpha+\beta)\pi},\\&
\frac{DE2^{2\alpha+2\beta-1}}A=-\frac{2\sin\alpha\pi\sin\beta\pi}{\cos(\alpha+\beta)\pi},\\&
\frac{DG2^{2\alpha+2\beta-1}}B=-\frac{2\cos\alpha\pi\cos\beta\pi}{\cos(\alpha+\beta)\pi},\end{aligned}
\]
\SourceLeaf{238}
sed hoc labore ne opus quidem est. Patet enim, statuendo $x=0$, fieri debere
\[
M=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac12)=A
\]
differentiando vero illam aequationem prodit
\[
\begin{aligned}
&x^{-\frac12}\frac{\alpha\beta}{\alpha+\beta+\tfrac12}F(2\alpha+1,2\beta+1,\alpha+\beta+\tfrac32,\tfrac{1+\BareRoot{x}}2)\\
&\quad=2\alpha\beta MF(\alpha+1,\beta+1,\tfrac32,x)\\
&\qquad+\tfrac23(\alpha+\tfrac12)(\beta+\tfrac12)N\BareRoot{x}\mathbin{.}F(\alpha+\tfrac32,\beta+\tfrac32,\tfrac52,x)\\&\qquad+\tfrac12Nx^{-\frac12}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)
\end{aligned}
\]
unde statuendo $x=0$ prodit
\[
\begin{aligned}
N&=\frac{2\alpha\beta}{\alpha+\beta+\tfrac12}F(2\alpha+1,2\beta+1,\alpha+\beta+\tfrac32,\tfrac12)\\
&=\frac{2\alpha\beta}{\alpha+\beta+\tfrac12}\mathbin{.}\frac{\Pi(\alpha+\beta+\tfrac12)\Pi(-\tfrac12)}{\Pi\alpha\Pi\beta}\\
&=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac32)}{\Pi(\alpha-1)\Pi(\beta-1)}=-B
\end{aligned}
\]
\SixthArticle{57}
E combinatione aequationum 106, 107 habemus itaque
\[
\begin{aligned}
{}[108]\quad&2AF(\alpha,\beta,\tfrac12,x)\\
&\quad=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&\qquad+F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)
\end{aligned}
\]
\[
\begin{aligned}
{}[109]\quad&2B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\\
&\quad=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&\qquad-F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)
\end{aligned}
\]
Mutando in aequatione 109 $\alpha$ in $\alpha-\frac12$, $\beta$ in $\beta-\frac12$, facile videbis, inde prodire
\[
\begin{aligned}
{}[110]\quad&\frac{\alpha-\tfrac12\mathbin{.}\beta-\tfrac12}{\alpha+\beta-\tfrac12}A\BareRoot{x}\mathbin{.}F(\alpha,\beta,\tfrac32,x)\\
&\quad=F(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&\qquad-F(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\tfrac{1-\BareRoot{x}}2)
\end{aligned}
\]
\clearpage\selectlanguage{german}\fancyhead[L]{\small BEMERKUNGEN.}\pdfbookmark[0]{Bemerkungen}{orig-nachlass-bemerkungen}\hypertarget{orig-nachlass-bemerkungen}{}\zlabel{orig-nachlass-bemerkungen}\SourceLeaf{239}
\begin{center}\textbf{BEMERKUNGEN.}\par\smallskip\rule{.15\linewidth}{.4pt}\end{center}
In der Handschrift bildet die \textit{Determinatio seriei nostrae per aequationem differentialem etc.} den zweiten Theil einer Abhandlung, die den Titel führt, \lq\textit{Disquisitiones generales circa functiones a serie infinita $1+\frac{\alpha.\beta}{1.\gamma}x+$ etc. pendentes auctore} \textsc{Carolo Friderico Gauss} \textit{societati regiae traditae Nov.} 1811.\rq\ Der erste Theil ist nach einer weitern Ausführung der Einzelheiten in die 1812 Jan. 30 veröffentlichte bekannte Abhandlung übergegangen. Dabei sind aus 27 Artikel 37 geworden, und die 65 numerirten Gleichungen bis zu 79 vermehrt. An jene schliessen sich die Nummern der Artikel und Gleichungen des zweiten Theils in der Handschrift an, zur Bequemlichkeit des Lesers hat man sie aber nach denen der veröffentlichten Abhandlung sich fortsetzen lassen und auch auf diese die vorkommenden Citate bezogen.

Das Handexemplar der gedruckten Abhandlung \textit{Disqu. gen. circa seriem etc.} enthält zu Art. 28 die Aufzeichnung
\[
\begin{aligned}&\textit{Die beste Definition von }\Pi\textit{ ist dass}\\&
\Pi m=\int_{-\infty}^{+\infty}e^{(m+1)x}e^{-e^x}\,\mathrm dx\end{aligned}
\]
ferner die Gleichung 58 auch noch in dieser Form
\[
\begin{aligned}&[58]\qquad \log\Pi z=(z+\tfrac12)\log z-z+\tfrac12\log2\pi\\&+\tfrac16.\tfrac12 P+\tfrac18.\tfrac23 Q+\tfrac1{10}.\tfrac34 R\\&+\tfrac1{12}.\tfrac45 S+\text{etc.}\end{aligned}
\]
die unmittelbar aus 61, 62 und 57 abgeleitet werden kann.

In einem Notizbuche ist mit Hülfe der Gleichung 58 unter der \textsc{Euler}'schen Form der Werth von $\log\Pi(10+i)$ und daraus der von $\log\Pi i$ zu
$9{,}7173075-17^{0}16^{\prime}57^{\prime\prime}693\,i$ und
$\Pi i=+0{,}4980156-0{,}1549496i$ berechnet (nach dem Jahre 1847).

Der Art. 48 ist hier so wiedergegeben, wie er nach vielfachen Durchstreichungen von Worten und ganzen Sätzen in der Handschrift gelesen werden muss; nach Absicht des Verfassers dürften aber wohl noch die Worte \lq\textit{e solo theoremate binomiali}\rq\ fortzulassen sein.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.4\linewidth}{.4pt}\end{center}
\clearpage\fancyhead[L]{\small ANZEIGE.}\pdfbookmark[0]{Anzeigen. 1815 Juli 1.}{orig-anzeige-1815-pfaff}\hypertarget{orig-anzeige-1815-pfaff}{}\zlabel{orig-anzeige-1815-pfaff}\SourceLeaf{240}
\begin{center}\textbf{A N Z E I G E N.}\par\bigskip
\rule{.85\linewidth}{.4pt}\par
Göttingische gelehrte Anzeigen.\quad1815 Juli 1.\par
\rule{.85\linewidth}{.4pt}\end{center}
Der Königl. Societät ist durch Hrn. Prof. \textsc{Gauss} eine handschriftliche Abhandlung des Hrn. Prof. \textsc{Pfaff} in Halle vorgelegt, überschrieben:
\begin{center}\textit{Methodus generalis, aequationes differentiarum partialium, nec non aequationes differentiales vulgares, utrasque primi ordinis, inter quotcunque variabiles, complete integrandi.}\end{center}
Die Lehre von den partiellen Differentialgleichungen des ersten Grades verdankt bekanntlich \textsc{Lagrange} zwei wichtige Erweiterungen, nemlich die allgemeine Integration derselben, wenn sie entweder, bei einer beliebigen Anzahl veränderlicher Grössen, die partiellen Differentialquotienten bloss linearisch enthalten, oder ohne Einschränkung in Rücksicht der Form, wenn der veränderlichen Grössen nur drei sind. Ueber diese beiden Fälle war man eigentlich bisher noch nicht hinausgegangen, und das von \textsc{Lagrange} bei den partiellen Differentialgleichungen dreier veränderlicher Grössen angewandte Verfahren würde bei einer grössern Anzahl besondere Schwierigkeiten haben. Wir haben es daher als eine merkwürdige Bereicherung der Integralrechnung anzusehen, dass es dem scharfsinnigen Verfasser der vorliegenden Abhandlung gelungen ist, die allgemeine Integration der partiellen Differentialgleichungen des ersten Grades für \textit{jede} Anzahl von veränderlichen Grössen zu finden. Er hat bei dieser Untersuchung einen ei\SourceLeaf{241}%
genthümlichen Weg gewählt, und sie an einen andern nicht weniger interessanten Zweig der Integralrechnung angeknüpft, nemlich an die Lehre von den gewöhnlichen Differentialgleichungen (des ersten Grades) zwischen mehr als zwei veränderlichen Grössen, deren wahre Natur bekanntlich erst \textsc{Monge} uns kennen gelehrt hat, obwohl die Integration derselben von diesem Geometer nur für die einfachsten Fälle vollendet ist. Von dieser Gattung von Differentialgleichungen giebt Hr. \textsc{Pfaff} die allgemeine Integration, und die der partiellen Differentialgleichungen erscheint dann nur als ein besonderer Fall von jener. Bei diesen Untersuchungen wird die allgemeine Integration der Differentialgleichungen von jedem Grade zwischen zwei veränderlichen Grössen \textit{vorausgesetzt}, welches ganz in der Ordnung ist, eben so wie man in den höhern Theilen der Mathematik die allgemeine Auflösung der algebraischen Gleichungen postulirt.

Wir glauben den Freunden der höhern Mathematik einen angenehmen Dienst zu erweisen, wenn wir sie durch gegenwärtige Anzeige in den Besitz dieser schönen Erweiterung der Integralrechnung setzen. Freilich würde ein Auszug aus der 144 Quartseiten starken Abhandlung, in welchem wir dem Verfasser Schritt für Schritt folgen und nichts Wesentliches übergehen wollten, die Grenzen des uns vergönnten Raumes weit überschreiten. Wir wollen daher versuchen, indem wir uns bloss an die \textit{Sache} halten, in einer etwas veränderten Darstellung das Wesentliche so herauszuheben, dass Kenner sich dasselbe vollkommen aneignen können.

Als die Hauptoperation des ganzen Geschäfts muss angesehen werden die Reduction eines Differentialausdrucks
\[
\Omega=p\,\mathrm dx+p^{\prime}\mathrm dx^{\prime}+p^{\prime\prime}\mathrm dx^{\prime\prime}+\text{etc.}+p^{(n-1)}\mathrm dx^{(n-1)}
\]
wo jeder der Coëfficienten $p,p^{\prime},p^{\prime\prime}$ u. s. w. Function der veränderlichen Grössen $x,x^{\prime},x^{\prime\prime}$ u. s. w. ist auf die Form
\[
\Omega=\lambda(q\,\mathrm dy+q^{\prime}\mathrm dy^{\prime}+q^{\prime\prime}\mathrm dy^{\prime\prime}+\text{etc.}+q^{(n-2)}\mathrm dy^{(n-2)});
\]
so dass $\lambda,y,y^{\prime},y^{\prime\prime}$ u. s. f. Functionen von $x,x^{\prime},x^{\prime\prime}$ u. s. w. seien, hingegen $q,q^{\prime},q^{\prime\prime}$ u. s. f. Functionen von $y,y^{\prime},y^{\prime\prime}$ u. s. w., und dass die Anzahl der letztern veränderlichen Grössen um eine kleiner sei, als die Anzahl der veränderlichen Grössen $x,x^{\prime},x^{\prime\prime}$ u. s. f.

Diese Verwandlung, welche wir Kürze halber mit (I) bezeichnen wollen, beschränkt sich auf den Fall, wo $n$ eine gerade Zahl ist; wir werden weiter un\SourceLeaf{242}%
ten entwickeln, wie sie ausgeführt werden müsse, und sie, um die Uebersicht
nicht zu stören, hier einstweilen voraussetzen.

\par
In dem Fall. wo $n$ eine ungerade Zahl ist, würde die Verwandlung I nur
unter speciellen Bedingungen zwischen den Coëfficienten $p,p^{\prime},p^{\prime\prime}.\,.\,.$ möglich
sein; allgemein aber lässt sich in diesem Falle $\Omega$ auf die Form
\[
p^{*}\mathrm{d}x+\lambda(q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{etc.}
+q^{(n-3)}\mathrm{d}y^{(n-3)})
\]
bringen. Man sehe nemlich einstweilen $x$ in $\Omega$ als constant an, und verwandle
unter dieser Voraussetzung nach (I)
\[
p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\mathrm{etc.}
+p^{(n-1)}\mathrm{d}x^{(n-1)}
\]
wo nunmehr die Anzahl der veränderlichen Grössen $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}.\,.\,.$ gerade sein
wird, in
\[
\lambda(q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{etc.}
+q^{(n-3)}\mathrm{d}y^{(n-3)})=\lambda\Omega^{\prime}
\]
Hier werden also $q,q^{\prime},q^{\prime\prime}$ u.\,s.\,w. Functionen von $y,y^{\prime},y^{\prime\prime}$ u.\,s.\,w. sein, diese hingegen, eben so wie $\lambda$, Functionen von $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}.\,.\,.\,.$, von welchen Grössen
jedoch die erste $x$ als constant behandelt werden muss, um aus der Entwickelung von $\lambda\Omega^{\prime}$
\[
p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\mathrm{etc.}
\]
zu erhalten. Das Glied, welches noch hinzukommt, wenn bei jener Entwicklung
auch $x$ als veränderlich betrachtet wird, ist
\[
=(q\cdot\frac{\mathrm{d}y}{\mathrm{d}x}
+q^{\prime}\cdot\frac{\mathrm{d}y^{\prime}}{\mathrm{d}x}
+q^{\prime\prime}\cdot\frac{\mathrm{d}y^{\prime\prime}}{\mathrm{d}x}+\mathrm{etc.})\lambda\mathrm{d}x
\]
Man hat daher, um die obige Form zu erhalten, nur
\[
p^{*}=p-\lambda(q\cdot\frac{\mathrm{d}y}{\mathrm{d}x}
+q^{\prime}\cdot\frac{\mathrm{d}y^{\prime}}{\mathrm{d}x}
+q^{\prime\prime}\cdot\frac{\mathrm{d}y^{\prime\prime}}{\mathrm{d}x}+\mathrm{etc.})
\]
zu setzen. Diese Verwandlung von $\Omega$ in $p^{*}\mathrm{d}x+\lambda\Omega^{\prime}$, welche auf ungerade Werthe von $n$ beschränkt ist, wollen wir mit II bezeichnen. Offenbar kann dieselbe
Reduction abermals auf $\Omega^{\prime}$ angewandt und
\[
\begin{aligned}
&\Omega^{\prime}=q^{*}\mathrm{d}y+\lambda^{\prime}(r\mathrm{d}z+r^{\prime}\mathrm{d}z^{\prime}+r^{\prime\prime}\mathrm{d}z^{\prime\prime}+\mathrm{etc.}\\&\qquad+r^{(n-5)}\mathrm{d}z^{(n-5)})\\
&=q^{*}\mathrm{d}y+\lambda^{\prime}\Omega^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{243}
gesetzt werden, und so abermals $\Omega^{\prime\prime}=r^{*}\mathrm{d}z+\lambda^{\prime\prime}\Omega^{\prime\prime\prime}$ bis man zuletzt auf einen
Ausdruck kommt, der bloss Eine veränderliche Grösse enthält. Dadurch ist also
$\Omega$ auf die Form
\[
p^{*}\mathrm{d}x+\lambda q^{*}\mathrm{d}y+\lambda\lambda^{\prime}r^{*}\mathrm{d}z+\mathrm{etc.}
\]
gebracht, oder auf die Form
\[
P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z+\mathrm{etc.}
\]
wo die Anzahl der veränderlichen Grössen $x,y,z$ u.\,s.\,w. $=\frac12(n+1)$, und wo die
sämmtlichen $n$ Grössen $y,z$ u.\,s.\,w. $P,Q,R$ u.\,s.\,w. Functionen von $x,x^{\prime},x^{\prime\prime}$ u.\,s.\,w.
sein werden. Diess Reductionsverfahren mag durch III bezeichnet werden.

Wendet man diess Verfahren III in dem Fall, wo ursprünglich eine gerade
Anzahl veränderlicher Grössen vorgegeben war, auf den durch die Reduction I
erhaltenen Ausdruck
\[
q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{etc.}
\]
an, so kommt dadurch
\[
\begin{aligned}&\Omega=p\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+\mathrm{etc.}
+p^{(n-1)}\mathrm{d}x^{(n-1)}\\&\qquad\text{in die Form}\end{aligned}
\]
\[
Q\mathrm{d}y+R\mathrm{d}z+\mathrm{etc.}
\]
so dass die Anzahl der veränderlichen Grössen $y,z$ u.\,s.\,w. $=\frac12 n$ wird. und alle
$n$ Grössen $Q,R$ u.\,s.\,f. $y,z$ u.\,s.\,f. Functionen von $x,x^{\prime},x^{\prime\prime}$ u.\,s.\,w. werden.
Diese Reduction werde mit IV bezeichnet.

Diese allgemeine Transformabilität der Differentialausdrücke nach III und
IV ist ein eben so neuer als merkwürdiger Lehrsatz, der sich zwar in der Abhandlung des Hrn \textsc{Pfaff} nicht ausdrücklich ausgesprochen findet, aber sich leicht
aus den dortigen Untersuchungen folgern lässt.

Es lassen sich nun daraus die Auflösungen der im Eingange dieser Anzeige
erwähnten Aufgaben mit Leichtigkeit ableiten.

\medskip
1) Um die Differentialgleichung
\[
0=p\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+\mathrm{etc.}
\]
oder
\[
0=\Omega
\]
\SourceLeaf{244}
zu integriren, wo $p,p^{\prime},p^{\prime\prime}$ u.\,s.\,w. gegebne Functionen der $n$ veränderlichen
Grössen $x,x^{\prime},x^{\prime\prime}$ u.\,s.\,w. sind, wird man, wenn $n$ gerade ist nach IV
\[
\Omega=Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\mathrm{etc.}
\]
machen, wo $Q,y.R,z,S,u$ u.\,s.\,w. zusammen $n$ gegebne Functionen von $x,x^{\prime},x^{\prime\prime}$
sein werden. Die Differentialgleichung
\[
0=Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\mathrm{etc.}
\]
wird also der vorgegebnen gleichgeltend und ihre allgemeinste Integration in folgendem System von $\frac12 n$ Gleichungen enthalten sein:
\[
\begin{aligned}&0=\varphi(y,z,u\ \mathrm{etc.}),\\&
\frac1Q\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}y}
\\&=\frac1R\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}z}
\\&=\frac1S\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}u}=\mathrm{etc.}\end{aligned}
\]
wo $\varphi$ eine willkürliche Function vorstellt. und die Differentialquotienten, wie
sich von selbst versteht, \textit{partielle} sind. In so fern vermittelst der Gleichung
$0=\varphi(y,z,u\ \mathrm{etc.})$ die Grösse $y$ sich durch die übrigen bestimmen lässt, kann
man die Auflösung auch durch folgende Gleichungen darstellen:
\[
\begin{gathered}
y=\psi(z,u.\,.\,.\,.)\\
\frac{\mathrm{d}\psi(z,u.\,.\,.\,.)}{\mathrm{d}z}=-\frac RQ\\
\frac{\mathrm{d}\psi(z,u.\,.\,.\,.)}{\mathrm{d}u}=-\frac SQ\\
\text{u.\,s.\,f.}
\end{gathered}
\]
Genau genommen wäre indessen diese Auflösung weniger allgemein, da die willkürliche Function $\varphi(y,z,u.\,.\,.\,.)$ auch solche unter sich begreift, in welchen $y$
nicht mit vorkommt.

\medskip
2) Zur Integration derselben Differentialgleichung in dem Falle, wo $n$ ungerade ist, wird man $\Omega$ nach III in folgende Form setzen
\[
\Omega=P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z+\mathrm{etc.}
\]
wo $P,Q,y,R,z$ u.\,s.\,w. zusammen $n$ gegebne Functionen von $x,x^{\prime},x^{\prime\prime}$ u.\,s.\,w.
sein werden. Die allgemeinste Integration der Differentialgleichung $\Omega=0$ beruhet dann auf folgendem System von $\frac12(n+1)$ Gleichungen:
\[
\begin{aligned}&0=\varphi(x,y,z.\,.\,.),\\&
\frac1P\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}x}
=\frac1Q\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}y}
\\&=\frac1R\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}z}=\mathrm{etc.}\end{aligned}
\]
\par\SourceLeaf{245}
3) Die allgemeine Integration einer gegebenen partiellen Differentialgleichung
des ersten Grades, d.\,i. einer endlichen Gleichung zwischen den partiellen Differentialquotienten
\[
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime}}=p^{\prime},\qquad
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime\prime}}=p^{\prime\prime},\qquad
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime\prime\prime}}=p^{\prime\prime\prime},\quad\text{u.\,s.\,f.}
\]
und $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ u.\,s.\,w. (wo $x$ eine erst zu bestimmende Function der $m$ veränderlichen Grössen $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ u.\,s.\,w. vorstellt) ist nichts anders, als die allgemeine Integration der gewöhnlichen Differentialgleichung
\[
0=-\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}
\]
Da nemlich vermöge jener endlichen Gleichung eine der Grössen $p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ u.\,s.\,w.
z.\,B. $p^{\prime}$ als Function der übrigen $p^{\prime\prime},p^{\prime\prime\prime}$ u.\,s.\,w. und $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ u.\,s.\,w. dargestellt werden kann, so ist die eben angegebne Differentialgleichung als eine zwischen den $2m$ veränderlichen Grössen $x,x^{\prime},x^{\prime\prime}$ u.\,s.\,w. $p^{\prime\prime},p^{\prime\prime\prime}$ u.\,s.\,w. zu betrachten, in welcher die Differentiale $\mathrm{d}p^{\prime\prime},\mathrm{d}p^{\prime\prime\prime}$ u.\,s.\,w. mit dem Coëfficienten $0$ behaftet sind. Um also die Integration auszuführen, wird man den Differentialausdruck
\[
-\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}
\]
auf die Form
\[
Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\text{etc.}
\]
bringen, wo die $2m$ Grössen $Q,y,R,z,S.\ u$ u.\,s.\,w. bekannte Functionen von
$x,x^{\prime},x^{\prime\prime}\, .\, .\, .\, .\, p^{\prime\prime},p^{\prime\prime\prime}\, .\, .\, .\, .$ sein werden. Die Integration ist sodann in demselben
System von Gleichungen wie oben (1) enthalten, und wenn man sich aus ihnen
$p^{\prime\prime},p^{\prime\prime\prime}$ u.\,s.\,w. eliminirt denkt, bleibt Eine endliche Gleichung zwischen $x,x^{\prime},x^{\prime\prime}.x^{\prime\prime\prime}$
etc. zurück. Die \emph{wirkliche} Elimination kann freilich nur ausgeführt werden, in so
fern für $\varphi$ \emph{bestimmte} Functionen angenommen werden; allein dieser Umstand beruhet auf der Natur des Problems und nicht auf der Unvollkommenheit der Analyse, welche, so lange sie beim Allgemeinen stehen bleibt, die Auflösung nur in
jener Form geben kann.

Uebrigens sieht man von selbst, dass auf ähnliche Art die Integration \emph{mehrerer} neben einander bestehender partieller Differentialgleichungen in unsrer Gewalt ist.

Es bleibt uns jetzt nichts weiter übrig, als nur noch eine allgemeine Me\SourceLeaf{246}%
thode für die oben mit (I) bezeichnete Transformation anzugeben. Was für
Functionen von $x,x^{\prime},x^{\prime\prime}$ u.\,s.\,w. auch immer für $y,y^{\prime},y^{\prime\prime}$ u.\,s.\,w. angenommen
werden, so ist klar, dass, wenigstens allgemein zu reden, durch Elimination die
Grössen $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ u.\,s.\,w. sich als Functionen von $x,y,y^{\prime},y^{\prime\prime}$ u.\,s.\,w. werden darstellen lassen, deren Differentiation $n-1$ Gleichungen hervorbringen wird:
\[
\begin{aligned}
\mathrm{d}x^{\prime}&=\xi^{\prime}\mathrm{d}x+\alpha^{\prime}\mathrm{d}y+\varbeta^{\prime}\mathrm{d}y^{\prime}+\gamma^{\prime}\mathrm{d}y^{\prime\prime}+\text{etc.}\\
\mathrm{d}x^{\prime\prime}&=\xi^{\prime\prime}\mathrm{d}x+\alpha^{\prime\prime}\mathrm{d}y+\varbeta^{\prime\prime}\mathrm{d}y^{\prime}+\gamma^{\prime\prime}\mathrm{d}y^{\prime\prime}+\text{etc.}\\
\mathrm{d}x^{\prime\prime\prime}&=\xi^{\prime\prime\prime}\mathrm{d}x+\alpha^{\prime\prime\prime}\mathrm{d}y+\varbeta^{\prime\prime\prime}\mathrm{d}y^{\prime}+\gamma^{\prime\prime\prime}\mathrm{d}y^{\prime\prime}+\text{etc.}\quad\text{u.\,s.\,w.}
\end{aligned}
\]
Hier sind also die Coëfficienten $\xi^{\prime},\xi^{\prime\prime},\xi^{\prime\prime\prime}$ u.\,s.\,w. $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ u.\,s.\,w. Functionen von
$x,y,y^{\prime},y^{\prime\prime}$ u.\,s.\,w., und in dieser Beziehung werden wir ihre partiellen Differentialquotienten nach $x$ durch Einschliessung in Klammern unterscheiden: offenbar können jene Grössen auch als Functionen von $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ u.\,s.\,w. angesehen
werden, in welcher Beziehung wir den partiellen Differentialquotienten nach $x$
ohne Klammer schreiben wollen, so dass $\left(\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}x}\right)$ wohl von $\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}x}$ unterschieden werden muss. Dasselbe gilt von $\left(\frac{\mathrm{d}p}{\mathrm{d}x}\right)$ und $\frac{\mathrm{d}p}{\mathrm{d}x}$ u.\,s.\,w. Damit nun $\Omega$ nach Substitution jener Werthe von $\mathrm{d}x^{\prime},\mathrm{d}x^{\prime\prime},\mathrm{d}x^{\prime\prime\prime}$ u.\,s.\,w. die vorgeschriebene Form erhalte,
muss offenbar \emph{erstlich} $\mathrm{d}x$ herausfallen, also folgende Bedingungsgleichung [1]
Statt finden:
\[
0=p+p^{\prime}\xi^{\prime}+p^{\prime\prime}\xi^{\prime\prime}+p^{\prime\prime\prime}\xi^{\prime\prime\prime}+\text{etc.}
\]
Ferner sollen die Coëfficienten von $\mathrm{d}y,\mathrm{d}y^{\prime},\mathrm{d}y^{\prime\prime}$ u.\,s.\,w. nemlich
\[
\begin{aligned}
p^{\prime}\alpha^{\prime}+p^{\prime\prime}\alpha^{\prime\prime}+p^{\prime\prime\prime}\alpha^{\prime\prime\prime}+\text{etc.}&=A\\
p^{\prime}\beta^{\prime}+p^{\prime\prime}\beta^{\prime\prime}+p^{\prime\prime\prime}\beta^{\prime\prime\prime}+\text{etc.}&=B\\
p^{\prime}\gamma^{\prime}+p^{\prime\prime}\gamma^{\prime\prime}+p^{\prime\prime\prime}\gamma^{\prime\prime\prime}+\text{etc.}&=C,\quad\text{u.\,s.\,w.}
\end{aligned}
\]
die Form $\lambda q,\lambda q^{\prime},\lambda q^{\prime\prime}$ u.\,s.\,w. erhalten, so dass $q,q^{\prime},q^{\prime\prime}$ u.\,s.\,w. bloss Functionen
von $y,y^{\prime},y^{\prime\prime}$ u.\,s.\,w. werden; damit diess geschehe, müssen wir \emph{zweitens} haben [2]:
\[
\frac{1}{A}\cdot\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)
=\frac{1}{B}\cdot\left(\frac{\mathrm{d}B}{\mathrm{d}x}\right)
=\frac{1}{C}\cdot\left(\frac{\mathrm{d}C}{\mathrm{d}x}\right)\text{etc.}
=\frac{1}{\lambda}\cdot\left(\frac{\mathrm{d}\lambda}{\mathrm{d}x}\right)
\]
Nun ist aber
\[
\begin{aligned}
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)={}&
p^{\prime}\left(\frac{\mathrm{d}\alpha^{\prime}}{\mathrm{d}x}\right)
+p^{\prime\prime}\left(\frac{\mathrm{d}\alpha^{\prime\prime}}{\mathrm{d}x}\right)
+p^{\prime\prime\prime}\left(\frac{\mathrm{d}\alpha^{\prime\prime\prime}}{\mathrm{d}x}\right)+\text{etc.}\\
&+\alpha^{\prime}\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime}\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime\prime}\left(\frac{\mathrm{d}p^{\prime\prime\prime}}{\mathrm{d}x}\right)+\text{etc.}
\end{aligned}
\]
\SourceLeaf{247}
Substituirt man hier
\[
\left(\frac{\mathrm{d}\alpha^{\prime}}{\mathrm{d}x}\right)=\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}y},\qquad
\left(\frac{\mathrm{d}\alpha^{\prime\prime}}{\mathrm{d}x}\right)=\frac{\mathrm{d}\xi^{\prime\prime}}{\mathrm{d}y}.\quad\text{etc.}
\]
und subtrahirt
\[
\begin{aligned}
0={}&\frac{\mathrm{d}p}{\mathrm{d}y}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}y}+\text{etc.}\\
&+p^{\prime}\cdot\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}y}
+p^{\prime\prime}\cdot\frac{\mathrm{d}\xi^{\prime\prime}}{\mathrm{d}y}+\text{etc.}
\end{aligned}
\]
welche Gleichung entsteht, wenn man [1] nach $y$ differentiirt, so wird
\[
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)=
\left\{\begin{aligned}
&\phantom{-\frac{\mathrm{d}p}{\mathrm{d}y}}+\alpha^{\prime}\cdot\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime}\cdot\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)+\text{etc.}\\
&-\frac{\mathrm{d}p}{\mathrm{d}y}-\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}
-\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}y}-\text{etc.}
\end{aligned}\right.
\]
Da man nun ferner hat
\[
\begin{aligned}
\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)&=\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime}}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime}}+\text{etc.}\\
\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)&=\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x^{\prime}}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x^{\prime\prime}}+\text{etc.},\quad\text{u.\,s.\,w.}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}p}{\mathrm{d}y}&=\alpha^{\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime}}
+\alpha^{\prime\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime\prime}}
+\alpha^{\prime\prime\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime\prime\prime}}+\text{etc.}\\
\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}&=\alpha^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime}}
+\alpha^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime}}
+\alpha^{\prime\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime\prime}}+\text{etc.},\quad\text{u.\,s.\,w.}
\end{aligned}
\]
so wird nach diesen Substitutionen
\[
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)=k^{\prime}\alpha^{\prime}+k^{\prime\prime}\alpha^{\prime\prime}+k^{\prime\prime\prime}\alpha^{\prime\prime\prime}+\text{etc.}
\]
werden, wo
\[
\begin{array}{r@{}l@{}l@{}l@{}l@{}l}
k^{\prime}={}&(1,0)&\quad *\quad&+(1,2)\xi^{\prime\prime}&+(1,3)\xi^{\prime\prime\prime}&+\text{etc.}\\
k^{\prime\prime}={}&(2,0)&+(2,1)\xi^{\prime}&\quad *\quad&+(2,3)\xi^{\prime\prime\prime}&+\text{etc.}\\
k^{\prime\prime\prime}={}&(3,0)&+(3,1)\xi^{\prime}&+(3.2)\xi^{\prime\prime}-&\quad *\quad&+\text{etc.}
\end{array}
\]
u.\,s.\,w. wenn man Kürze halber allgemein
\[
\frac{\mathrm{d}p^{(\mu)}}{\mathrm{d}x^{(\nu)}}
-\frac{\mathrm{d}p^{(\nu)}}{\mathrm{d}x^{(\mu)}}
\]
durch $(\mu,\nu)$ bezeichnet, so dass allgemein $(\mu,\mu)=0$, und $(\nu,\mu)=-(\mu.\nu)$ wird.
Ferner sieht man leicht, dass auch
\[
\begin{aligned}
\left(\frac{\mathrm{d}B}{\mathrm{d}x}\right)&=k^{\prime}\beta^{\prime}+k^{\prime\prime}\beta^{\prime\prime}+k^{\prime\prime\prime}\beta^{\prime\prime\prime}+\text{etc.}\\
\left(\frac{\mathrm{d}C}{\mathrm{d}x}\right)&=k^{\prime}\gamma^{\prime}+k^{\prime\prime}\gamma^{\prime\prime}+k^{\prime\prime\prime}\gamma^{\prime\prime\prime}+\text{etc.}
\end{aligned}
\]
\SourceLeaf{248}
u.\ s.\ w. wird, und dass folglich den Gleichungen [2] werde Genüge geleistet werden, wenn \(k^{\prime},\,k^{\prime\prime},\,k^{\prime\prime\prime}\) u.\ s.\ w. resp. den Grössen \(p^{\prime}.\,p^{\prime\prime},\,p^{\prime\prime\prime}\) u.\ s.\ w. proportional werden. Setzt man übrigens noch
\[
k=\quad *\quad +(0,1)\xi^{\prime}+(0,2)\xi^{\prime\prime}+(0,3)\xi^{\prime\prime\prime}+\text{etc.}
\]
so hat man die identische Gleichung
\[
0=k+k^{\prime}\xi^{\prime}+k^{\prime\prime}\xi^{\prime\prime}+k^{\prime\prime\prime}\xi^{\prime\prime\prime}+\text{etc.}
\]
aus welcher mit [1] verbunden leicht gefolgert wird, dass auch \(k\) der Grösse \(p\) proportional sein muss; diese letztere Proportionalität kann die Stelle der Gleichung [1] vertreten. Mit Hülfe der \(n-1\) Gleichungen
\[
\frac{k}{p}=\frac{k^{\prime}}{p^{\prime}}=\frac{k^{\prime\prime}}{p^{\prime\prime}}=\frac{k^{\prime\prime\prime}}{p^{\prime\prime\prime}}=\text{u.\ s.\ w.}
\]
können nun die bisher unbekannten Functionen \(\xi^{\prime},\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) u.\ s.\ w., deren Anzahl gleichfalls \(n-1\) ist, bestimmt werden; jedoch zeigt eine nähere Betrachtung, dass diese Bestimmung nur für gerade Werthe von \(n\) ausführbar ist; für ungerade \(n\) wird allemal, sobald die Grössen \(\xi^{\prime}.\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) u.\ s.\ w. bis auf eine eliminirt sind, diese von selbst herausfallen und bloss eine \emph{Bedingungsgleichung} zwischen \(p,\,p^{\prime},\,p^{\prime\prime}\) u.\ s.\ w. übrig bleiben. In diesem Umstande liegt der Grund, warum die Verwandlung (I) auf gerade Werthe von \(n\) beschränkt werden muss.

Die Bedingungen der Verwandlung I sind also jetzt darauf zurückgeführt, dass die partiellen Differentialquotienten \(\bigl(\frac{\mathrm{d}x^{\prime}}{\mathrm{d}x}\bigr),\ \bigl(\frac{\mathrm{d}x^{\prime\prime}}{\mathrm{d}x}\bigr),\ \bigl(\frac{\mathrm{d}x^{\prime\prime\prime}}{\mathrm{d}x}\bigr)\) u.\ s.\ w., in so fern \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) u\ s.\ w. als Functionen von \(x,\,y,\,y^{\prime},\,y^{\prime\prime}\) u.\ s.\ w. betrachtet werden, die jetzt als bekannte Functionen von \(x,\,x^{\prime},\,x^{\prime\prime}\) u.\ s.\ w. dargestellten Werthe \(\xi^{\prime},\xi^{\prime\prime},\xi^{\prime\prime\prime}\) u.\ s.\ w. erhalten. Diess lässt sich auch so ausdrücken: In so fern \(y,\,y^{\prime},\,y^{\prime\prime}\) u.\ s.\ w. als constant und also \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) u.\ s.\ w. bloss als Functionen der veränderlichen Grösse \(x\) betrachtet werden, muss folgenden \(n-1\) Differentialgleichungen Genüge geleistet werden
\[
\mathrm{d}x^{\prime}=\xi^{\prime}\mathrm{d}x,\qquad
\mathrm{d}x^{\prime\prime}=\xi^{\prime\prime}\mathrm{d}x,\qquad
\mathrm{d}x^{\prime\prime\prime}=\xi^{\prime\prime\prime}\mathrm{d}x,\quad\text{u.\ s.\ w.}
\]
oder wenn man die ursprünglichen Gleichungen vorzieht, aus deren Combination diese eigentlich entstanden waren, folgenden:
\SourceLeaf{249}
\[
\begin{aligned}
&\quad *\qquad +\frac{(0,1)}{p}\mathbin{.}\mathrm{d}x^{\prime}
 +\frac{(0,2)}{p}\mathbin{.}\mathrm{d}x^{\prime\prime}
 +\frac{(0,3)}{p}\mathbin{.}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}\\
&=\frac{(1,0)}{p^{\prime}}\mathbin{.}\mathrm{d}x\qquad *\quad
 +\frac{(1,2)}{p^{\prime}}\mathbin{.}\mathrm{d}x^{\prime\prime}
 +\frac{(1,3)}{p^{\prime}}\,\mathrm{d}x^{\prime\prime\prime}+\text{etc.}\\
&=\frac{(2,0)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x
 +\frac{(2,1)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x^{\prime}\qquad *\quad
 +\frac{(2,3)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}\\
&=\text{u.\ s.\ w.}
\end{aligned}
\]
Die Integration dieser Gleichungen gehört aber in das Gebiet der gewöhnlichen Integralrechnung, und wird hier vorausgesetzt; sie wird, allgemein zu reden, \(n-1\) von einander unabhängige Constanten enthalten \(H,\,H^{\prime},\,H^{\prime\prime},\,H^{\prime\prime\prime}\) u.\ s.\ w., die als gegebene Functionen von \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) u.\ s.\ w. erscheinen, so dass man \(n-1\) endliche Gleichungen erhält
\[
H=X,\qquad H^{\prime}=X^{\prime},\qquad H^{\prime\prime}=X^{\prime\prime},\quad\text{u.\ s.\ w.}
\]
wenn \(X,\,X^{\prime},\,X^{\prime\prime}\) u.\ s.\ w. diese Functionen vorstellen. Es erhellt also aus dieser Analyse, dass den vorgeschriebenen Bedingungen Genüge geleistet sein wird, wenn man eben diese Functionen für \(y,\,y^{\prime},\,y^{\prime\prime}\) u.\ s.\ w. wählt, oder
\[
y=X,\qquad y^{\prime}=X^{\prime},\qquad y^{\prime\prime}=X^{\prime\prime},\quad\text{u.\ s.\ w.}
\]
setzt.

Eine Bemerkung wollen wir hier noch beifügen. Wir haben mit Vorbedacht gesetzt, dass die Integration, \emph{allgemein zu reden}, \(n-1\) von einander unabhängige Constanten gebe. In speciellen Fällen nemlich, d.\ i. wenn die Coefficienten \(p,\,p^{\prime},\,p^{\prime\prime}\) u.\ s.\ w. so beschaffen sind, dass obige \(n-1\) Differentialgleichungen nicht von einander unabhängig sind, sondern eine schon aus Combination der übrigen abgeleitet werden kann, gilt diess nicht mehr: hier wird auch die Bestimmung von \(\xi^{\prime},\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) u.\ s.\ w. durch Elimination nicht mehr ausführbar sein. Dieser Fall müsste eigentlich als Ausnahme besonders behandelt werden; wir begnügen uns indessen hier um so mehr mit einer \emph{kurzen Andeutung}, wie man sich dabei verhalten könne, da der Verf. ihn nicht berührt hat. Man braucht nemlich an die Stelle der einen von obigen Differentialgleichungen, die schon in den andern enthalten ist, nur irgend eine andere willkürliche in diesen noch nicht enthaltene linearische Gleichung zwischen \(\mathrm{d}x,\,\mathrm{d}x^{\prime},\,\mathrm{d}x^{\prime\prime}\) u.\ s.\ w. zu setzen, um das vorige anwenden zu können. Am bequemsten wird es immer sein, eines von diesen Differentialien \(=0\) zu setzen, oder eine von den veränderlichen Grössen \(x,\,x^{\prime},\,x^{\prime\prime}\) u.\ s.\ w.
\SourceLeaf{250}
als constant zu behandeln, z. B. \(x\), wenn nicht zufällig \(\mathrm{d}x=0\) schon aus den
vorhandenen Gleichungen folgt. In diesem Fall wird eine von den Integralgleichungen sein
\[
H=x
\]
und wenn man \(y=x\) setzt, so lässt sich zeigen, dass in dem verwandelten Ausdrucke von \(\Omega\) allemal von selbst \(q=0\) wird.

\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\fancyhead[L]{\small LOGARITHMENTAFELN.}\pdfbookmark[0]{Bemerkungen über Logarithmentafeln}{orig-logarithmentafeln}\hypertarget{orig-logarithmentafeln}{}\zlabel{orig-logarithmentafeln}
\begin{center}
BEMERKUNGEN ÜBER LOGARITHMENTAFELN.
\end{center}

\begin{center}
\rule{0.65\linewidth}{0.3pt}\\
Monatliche Correspondenz, herausg. vom Freih. v. \textsc{Zach}. 1802 Nov.\\
\rule{0.65\linewidth}{0.3pt}
\end{center}

\begin{center}2.\end{center}

Zu dem S. 497 des vorigen Heftes gegebenen Verzeichniss aller Druckfehler der Stereotype-Ausgabe der \textsc{Callet}'schen logarithm. Tafeln hat Dr. \textsc{Gauss} die
Güte gehabt, noch folgende Errata anzuzeigen:

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}\begin{tabular}{@{}p{0.30\linewidth}lll@{}}
\textit{Log. Sin. de Seconde en Seconde}
& \(4^{0}\;15^{\prime}\;5^{\prime\prime}\quad\sin 8.8690096\) & lies & \(8.8700096\) \\
& \(4\quad15\quad6\quad\sin 8.8690379\) & --- & \(8.8700379\) \\
\textit{Log. Sin. de} \(10\) \textit{en} \(10\) \textit{Secondes}
& \(\mathrm{Arc}\,21^{0}\;27^{\prime}\;20^{\prime\prime}\) & lies & \(21^{0}\;27^{\prime}\;30^{\prime\prime}\).
\end{tabular}
\end{center}

Für \(33^{0}\) unten statt 59 Deg. lies 56 Deg. (nur in einigen Abdrücken).

\Needspace{9\baselineskip}\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1811 Mai 25.}{orig-prasse-1811}
\begin{center}
\rule{0.60\linewidth}{0.3pt}\\
Göttingische gelehrte Anzeigen. 1811 Mai 25.\\
\rule{0.60\linewidth}{0.3pt}
\end{center}

\textit{Logarithmische Tafeln für die Zahlen, Sinus und Tangenten, neu geordnet
von \textup{\textsc{Moritz von Prasse}}, ordentlichem Professor der Mathematik zu Leipzig.} 80 Seiten in Octav. Leipzig. In Commission bei P. J. Besson.

Diese Tafeln enthalten dasselbe. was die beliebten kleinen Tafeln von \textsc{Lalande} haben, nemlich die Logarithmen aller Zahlen bis 10000, und die Logarith\SourceLeaf{251}%
men der Sinus und Tangenten für alle einzelnen Minuten des Quadranten; alles
auf fünf Decimalen. Allein Hr. v. \textsc{Prasse} hat dieses bei einem nicht viel grössern
Format auf den dritten Theil der Seitenzahl reducirt, indem er die bei den grössern
Tafeln übliche Einrichtung anwandte, immer je zehn Logarithmen in Eine Zeile,
und die ersten Ziffern nur Einmal anzusetzen, wobei aber alle Differenzen haben
wegbleiben müssen. Es scheint also hierdurch an Bequemlichkeit wieder verloren zu gehen, was an Kürze gewonnen wird. Da indessen hierüber nur nach
wirklichem Gebrauche geurtheilt werden kann, so hat Rec., der sich an die kleinen \textsc{Lalande}'schen Tafeln gewöhnt hat, diese eine Zeitlang bei Seite gelegt, und
sich der vorliegenden zu bedienen versucht. Er hat gefunden, dass jene kleinen
Unbequemlichkeiten von dem Vortheile, viel weniger blättern zu müssen, bei den
Logarithmen der Zahlen, die hier auf 31, bei \textsc{Lalande} auf 111 Seiten stehen,
merklich überwogen werden, und er bedient sich daher dieser neuen Tafeln gern.
Nicht so hat er es bei den trigonometrischen Tafeln gefunden, die hier 40, bei
\textsc{Lalande} 90 Seiten einnehmen, besonders desswegen, weil bei Hrn. v. \textsc{Prasse} die
Bogen von 0 bis 90 Grad fortlaufen, und daher die Sinus und Tangenten von den
Cosinus und Cotangenten getrennt sind. Diess ist um so beschwerlicher, da die
Fälle so sehr häufig sind, wo man z. B. von einem Bogen den Sinus und Cosinus
zugleich nöthig hat, oder wo man, ohne den Bogen selbst zu brauchen, aus dem
Sinus oder der Tangente den Cosinus verlangt. Hier würde er also allemal die
\textsc{Lalande}'schen Tafeln vorziehen, und er hätte gewünscht, dass Hr. v. \textsc{Prasse} lieber jede Seite noch einmal in der Mitte durch eine Horizontallinie getheilt hätte,
um jene unangenehme Trennung zu vermeiden, wobei die Zusammendrängung in
den kleinen Raum doch hätte Statt finden können.

Ausserdem unterscheiden sich diese Tafeln noch dadurch, dass allemal die
letzte Ziffer eines jeden Logarithmen, wenn sie vergrössert worden ist, mit einer
andern Schrift gesetzt ist. Hr. v. P. glaubt dadurch grössere Genauigkeit bei den
Rechnungen befördern zu können. Allein da man doch meistens in der Ausübung
nur mit Logarithmen zu rechnen hat, die interpolirt werden müssen, so kann
man nicht ohne Beschwerde auf jenen Umstand Rücksicht nehmen, und so oft
man glaubt, dass die nur auf eine halbe Einheit in der fünften Decimale zuverlässigen Logarithmen nicht genug genaue Resultate geben können, so thut man
besser, grössere Tafeln mit sechs oder sieben Decimalen anzuwenden. Rec. kann
daher diese Einrichtung, die, allgemein zu reden, allerdings die Genauigkeit der
\SourceLeaf{252}
Rechnung zu \emph{verdoppeln} dienen kann, nicht für sehr nützlich anerkennen, zumal
da die Cursivzahlen neben den andern dem Auge unangenehm, und hin und wieder nicht scharf genug sind. Sonst ist der Druck nett; nur werden diejenigen,
die dergleichen Tafeln viel brauchen, stärkeres Papier wünschen.

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Prasse. 1814 December 19.}{orig-prasse1814}
\begin{center}
\rule{0.63\linewidth}{0.3pt}\\
Göttingische gelehrte Anzeigen. 1814 December 19.\\
\rule{0.63\linewidth}{0.3pt}
\end{center}

\emph{Tables logarithmiques pour les nombres, les sinus et les tangentes, disposées
dans un nouvel ordre par M. \textup{\textsc{de Prasse}}, professeur des mathématiques à Berlin} (zu
Leipzig) \emph{corrigées et précédées d’une introduction traduite de l’allemand et accompagnée de notes et d’un avertissement par} M. \textsc{Halma} 1814. Paris. 80 Seiten. Preis
Ein Frank.

Ein neuer Abdruck der geschmeidigen von \textsc{Prasse}’schen Tafeln, welche wir
in diesen Blättern [1811 Mai 25] angezeigt haben. Unser dortiges Urtheil über
die von dem französischen Herausgeber unverändert beibehaltene Anordnung der
Tafeln haben wir durch einen drei Jahre länger fortgesetzten Gebrauch derselben
in allen Stücken bestätigt gefunden. In Ansehung der Schönheit des Drucks und
Papiers scheint uns die Französische Ausgabe der Deutschen eher nachzustehen;
doch sind mehrere Druckfehler der letztern hier berichtigt. Wenn man übrigens
bei einem Werke dieser Art, das der verstorbene von \textsc{Prasse} gewiss nicht Gewinnes halber, sondern zum Dienste der Wissenschaft auf seine Kosten unternahm,
auch nicht weiter untersuchen will, in wie fern Hr. \textsc{Halma} zu einem neuen Abdrucke berechtigt war, so kann man doch nicht umhin, sich zu wundern, dass
derselbe, aus Besorgniss seinerseits wieder nachgedruckt zu werden, die einzelnen Exemplare mit seinem Namenszuge bezeichnet hat, und die Nachdrucker gerichtlich zu belangen droht.
\SourceLeaf{253}
\par\Needspace{10\baselineskip}\pdfbookmark[1]{Tafel zur bequemern Berechnung. 1812.}{orig-gauss1812log}
\begin{center}
\rule{0.66\linewidth}{0.3pt}\\
Monatliche Correspondenz, herausg. vom Freih. v. \textsc{Zach}. 1812. Nov.\\
\rule{0.66\linewidth}{0.3pt}
\end{center}

\emph{Tafel zur bequemern Berechnung des Logarithmen der Summe oder Differenz
zweier Grössen, welche selbst nur durch ihre Logarithmen gegeben sind. Von Herrn
Prof.} \textsc{Gauss}.

Je weiter sich beständig die Geschäfte der rechnenden Astronomen ausdehnen, desto wichtiger wird ihnen jede, wenn auch an sich nur kleine Erleichterung derselben. Die \emph{Monatliche Correspondenz} hat sich hierin schon vielfältige
Verdienste erworben, indem sie mancherlei Tafeln aufgenommen hat, deren kleiner Umfang nicht verstattete, sie besonders herauszugeben. Ich lege daher gern
in derselben eine kleine Tafel nieder, die freilich nicht eigentlich astronomisch
ist, aber besonders doch den rechnenden Astronomen willkommen sein wird, und
die etwa in Zukunft sehr zweckmässig mit einem neuen Abdruck der kleinen \textsc{La
Lande}’schen Tafeln verbunden werden könnte. Das Geschäft, was sie erleichtern soll, kommt bei astronomischen Rechnungen alle Augenblick vor; es erfordert sonst ein dreimaliges, oder wenn man eine leichte Verwandlung anwendet,
doch nothwendig ein zweimaliges Aufschlagen in den Logarithmen-Tafeln, was
hier auf ein einziges gebracht wird. Die Idee dazu hat \textsc{Leonelli}, so viel ich weiss,
zuerst angegeben; allein seine Meinung war, eine solche Tafel für Rechnungen
mit 14 Decimalen zu construiren, und gerade dies kann ich nicht zweckmässig
finden. Sie würde bei einer solchen Ausdehnung einen grossen Folioband füllen,
ihre Berechnung würde eine ungeheuere Arbeit und Zeit erfordern, und sie würde
fast nie von Nutzen, und immer nur von wenig Nutzen sein, da so scharfe Rechnungen so selten --- in der eigentlichen practischen Astronomie nie --- vorkommen, dass die verhältnissmässig doch nur kleine Erleichterung die Construction,
ja nicht einmal den Ankauf einer solchen Tafel belohnen würde. Ich habe diese
Tafel zu meinem eigenen Gebrauch für Rechnungen mit 5 Decimalen, die in der
Ausübung die häufigsten sind, schon vor vielen Jahren construirt, und die, wenn
auch \emph{jedesmal} kleine, doch wenn sie viele Tausendmale wiederkehrt, sehr erhebliche Erleichterung, hat mir die darauf gewandte Mühe bereits reichlich ersetzt.
Es wäre zu wünschen, dass jemand sich der Arbeit unterzöge, eine ähnliche Tafel in 10 oder 100 mal so grosser Ausdehnung für Rechnungen mit 7 Decimalen zu
\SourceLeaf{254}
construiren, die als ein sehr schätzbares Supplement den gewöhnlichen Logarithmen-Tafeln beigefügt werden könnte.

Die Einrichtung der aus drei Columnen bestehenden Tafel ist sehr einfach.
Die erste Columne \(A\) geht von 0 bis 2 durch alle Tausendtheile, von da bis \(3,4\)
durch alle Hunderttheile, und von \(3,4\) bis \(5,0\) durch alle Zehntheile; mit \(5,0\)
kann die Tafel für 5 Decimalen als geschlossen angesehen werden, da die zweite
Columne für diesen und für grössere Werthe von \(A\) verschwindet, und die Zahlen der dritten Columne denen der ersten gleich werden. Setzt man eine Zahl
der ersten Columne \(A=\log m\), so ist in der zweiten Columne \(B=\log(1+\frac{1}{m})\)
und in der dritten Columne \(C=\log(1+m)\), so dass immer \(C=A+B\). Man
kann also auch die Zahlen der drei Columnen als die doppelten Logarithmen der
Tangenten, Cosecanten und Secanten der Winkel von \(45^{0}\) bis \(90^{0}\) betrachten.
Die Anwendung davon ist nun folgende:

\begin{center}
I.\quad \emph{Aus den Logarithmen zweier Grössen \(a,b\) den Logarithmen der Summe
zu finden.}
\end{center}

Es sei \(\log a\) der grössere Logarithm., man gehe mit \(\log a-\log b\) in die
Columne \(A\) ein, und nehme daneben entweder aus der zweiten Columne \(B\), oder
aus der dritten Columne \(C\). Man hat dann
\[
\begin{aligned}
&\log(a+b)=\log a+B\\
\text{oder}\qquad &\log(a+b)=\log b+C.
\end{aligned}
\]

\begin{center}
II.\quad \emph{Aus den Logarithmen zweier Grössen \(a,b\) den Logarithmen der Differenz
zu finden.}
\end{center}

\emph{Erstens,} ist die Differenz der Logarithmen \(\log a-\log b\) grösser als \(0,30103\),
so suche man dieselbe in \(C\), wodurch man hat
\[
\begin{aligned}
&\log(a-b)=\log a-B\\
\text{oder}\qquad &\log(a-b)=\log b+A
\end{aligned}
\]

\emph{Zweitens,} ist \(\log a-\log b\) kleiner als \(0,30103\), so suche man es in \(B\), wodurch wird
\[
\begin{aligned}
&\log(a-b)=\log a-C\\
\text{oder}\qquad &\log(a-b)=\log b-A
\end{aligned}
\]
\SourceLeaf{255}
Es gibt daher bei jeder Aufgabe zwei Auflösungsarten; man thut aber wohl,
sich an eine bestimmte zu gewöhnen, um sich den Gebrauch der Tafel desto leichter mechanisch zu machen. Mir ist dies bei der jedesmal zuerst angesetzten Manier am bequemsten gefallen.

\Needspace{12\baselineskip}\begin{center}\textit{Beispiele:}\end{center}

I. Aus $\log a=0{,}36173$ und $\log b=0{,}23045$ den Logarithmen der Summe
zu finden, sucht man $0{,}13128$ in $A$, wobei man findet
\[
\begin{array}{rcr}
B&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}24033\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}36173\\\hline
\log(a+b)&\cdot\;\cdot&0{,}60206
\end{array}
\qquad
\begin{array}{rcr}
C&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}37161\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}23045\\\hline
&&0{,}60206
\end{array}
\]

II. Aus $\log a=0{,}89042$, und $\log b=0{,}24797$ den Logarithm. der Differenz zu finden. Da $\log a-\log b=0{,}64245$ grösser als $0{,}30103$, so sucht
man es in der Columne $C$, woneben man findet
\[
\begin{array}{rcr}
B&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}11227\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}89042\\\hline
\log(a-b)&\cdot\;\cdot&0{,}77815
\end{array}
\qquad
\begin{array}{rcr}
A&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}53018\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}24797\\\hline
&&0{,}77815
\end{array}
\]

III. Aus $\log a=0{,}25042$, $\log b=0{,}19033$ den Logarithmen der Differenz zu finden. Hier gibt $\log a-\log b=0{,}06009$ in $B$ aufgesucht.
\[
\begin{array}{rcr}
C&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}88871\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}25042\\\hline
\log(a-b)&\cdot\;\cdot&9{,}36171
\end{array}
\qquad
\begin{array}{rcr}
A&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}82862\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}19033\\\hline
&&9{,}36171
\end{array}
\]

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Pasquich. 1817 October 4.}{orig-pasquich1817}
\begin{center}
\rule{0.65\linewidth}{0.4pt}\\
Göttingische gelehrte Anzeigen. 1817 October 4.\\
\rule{0.65\linewidth}{0.4pt}
\end{center}

\textit{Abgekürzte Logarithmisch-Trigonometrische Tafeln, mit neuen Zusätzen zur
Abkürzung und Erleichterung trigonometrischer Rechnungen, herausgegeben von }\textsc{Joh.}
\textsc{Pasquich}\textit{, Director der Königl. Ofner Sternwarte.} Leipzig. In der Weidmannschen
Buchhandlung 1817. XXXII und 228 Seiten in Octav. (Auch mit Lateinischem Titel.)
\par\SourceLeaf{256}
Kleinere logarithmische Tafeln, mit fünf Decimalen, sind bei denjenigen,
die viel mit Zahlenrechnungen zu verkehren haben, besonders bei den Astronomen, sehr beliebt, weil in der That die Fälle, wo sie ausreichen, häufig. ja die häufigeren, sind, und durch ein bequemes Format und eine mässige Grösse die Arbeit
sehr erleichtert wird. Die kleinen netten \textsc{Lalande}'schen und die \textsc{Prasse}'schen
Tafeln sind in Jedermanns Händen; bei letztern ist das Zusammendrängen in einen kleinen Raum so weit wie möglich getrieben, zum Theil aber allerdings auf
Kosten der Bequemlichkeit. Die Herausgabe der vorliegenden auch nur auf fünf
Stellen gehenden Tafeln ist, wie in der Vorrede berichtet wird, durch den von
\textsc{Gauss} in der monatlichen Correspondenz 1812 geäusserten Wunsch veranlasst,
dass die daselbst zuerst abgedruckte Tafel zur bequemen Berechnung der Logarithmen der Summen und Differenzen einer neuen Ausgabe der \textsc{Lalande}'schen Tafeln einverleibt werden möchte. Der neue Abdruck dieser Hülfstafel in gegenwärtiger Sammlung wird denjenigen angenehm sein, denen der erste Abdruck
nicht zu Gebote stand, oder denen der Gebrauch derselben in der M. C. zu beschwerlich war. Ausserdem zeichnet sich diese Sammlung noch durch eine neue
von Hrn. \textsc{Pasquich} berechnete den trigonometrischen Tafeln beigefügte Hülfstafel aus, deren wir unten mit mehrern erwähnen werden.

Die Logarithmen der Zahlen gehen, wie bei \textsc{Lalande} und von \textsc{Prasse} bis
10000, und sind, so wie bei jenen, hier in ihrer natürlichen Ordnung gedruckt.
Doch vermisst man ungern ein Paar Erleichterungsmittel, welche bei den \textsc{Lalande}'schen Tafeln Statt finden; es sind nemlich theils die \textit{Differenzen} nicht beigefügt, theils die untersten Logarithmen jeder Spalte oben in der nächstfolgenden
nicht wiederholt. In den \textsc{Prasse}'schen Tafeln findet man zwar diese Bequemlichkeit auch nicht, allein dort werden sie durch den kleinen Raum der Tafel mehr
als ersetzt, da jene auf 24 Seiten eben dasselbe liefern, was bei \textsc{Pasquich} auf 56
Seiten eines beträchtlich grössern Formats steht. Dies scheinen zwar nur Kleinigkeiten, und sie sind es auch für alle, die nur dann und wann einmal Logarithmen aufzuschlagen haben, aber nicht für solche, die Logarithmen-Tafeln beständig zur Hand haben müssen.

In den trigonometrischen Tafeln enthält immer jede Seite zur linken die
Logarithmen der Sinus, Cosinus, Tangenten und Cotangenten, und zwar so,
dass je drei Seiten zwei Grade fassen. Diese Einrichtung, welche durch das gewählte Format und die Schrift herbeigeführt wurde, scheint uns etwas unbequem;
\SourceLeaf{257}
wir hätten entweder ein kleineres Format, immer mit einem halben Grad auf der
Seite, oder ein etwas weniges längeres mit kleinerer Schrift, so dass ein ganzer
Grad auf die Seite gekommen wäre (wie in \textsc{Shervins} Tafeln) vorgezogen. Von diesen Logarithmen sind immer nur die vier, drei oder zwei letzten Ziffern, so lange
die vorhergehenden ungeändert bleiben, abgedruckt, wodurch dem Copiisten, dem
Setzer und dem Corrector die Arbeit erleichtert wurde, und die Tafeln ein reinlicheres Ansehen erhalten: dem ungeachtet können wir diese Einrichtung bei
Tafeln, die zum täglichen Gebrauch bestimmt sind, nicht unbedingt billigen, da
das Auge immer die, wenn auch nur kleine, Mühe hat, in der Columne erst in
die Höhe zu gehen, und die übrigen Ziffern zu finden. Die Differenzen der Logarithmen findet man hier sogleich mit 60 dividirt; eine Einrichtung, welche auch
in einigen andern Tafeln gewählt ist, in der Absicht, das Interpoliren zu erleichtern. Ob diese Erleichterung wirklich Statt findet, oder nicht, wird von der Gewöhnung des Rechners abhängen. Rec. findet in dieser Beziehung die \textsc{Lalande}schen Tafeln, wo die ganzen Differenzen angesetzt sind, wenigstens nicht unbequemer. Bei der Kleinheit der Zahlen, mit denen zu operiren ist, macht ein
etwas geübter Rechner die zum Behuf des Interpolirens nöthigen Operationen
leicht im Kopfe, und findet fast immer diesen oder jenen Local-Vortheil zu benutzen Gelegenheit. Dabei hat man noch die angenehme Gewissheit, sein Interpolations-Resultat so scharf zu erhalten, als es möglich ist; bei der von Hrn. \textsc{Pasquich} gewählten Einrichtung hingegen ist, allgemein zu reden, der Fehler des
Interpolirens etwas grösser, welches indessen ausführlicher zu entwickeln hier
nicht der Ort ist.

Die Seite zur rechten enthält bei den trigonometrischen Tafeln die Quadrate
der Sinus, Cosinus, Tangenten und Cotangenten, welche zur Erleichterung des
Interpolirens dienen sollen, wenn man aus dem Logarithmen eines Sinus, Cosinus, einer Tangente oder Cotangente den Logarithmen einer der drei andern trigonometrischen Functionen verlangt, ohne den Bogen selbst nöthig zu haben.
Diese Operation kömmt allerdings äusserst häufig vor, und das gewöhnliche Verfahren erfordert beim Interpoliren eine Multiplication und eine Division, wo mit
Hrn. \textsc{Pasquich}'s Hülfstafel eine Multiplication ausreicht. Es ist nemlich, für das
Interpoliren hinreichend genau,
\SourceLeaf{258}
\[
\begin{aligned}
\Delta\log\cos\varphi&=-\operatorname{tang}\varphi^{2}.\Delta\log\sin\varphi\\
\Delta\log\operatorname{tang}\varphi&=-\Delta\log\operatorname{cotang}\varphi=(1+\operatorname{tang}\varphi^{2}).\Delta\log\sin\varphi\\
\Delta\log\sin\varphi&=-\operatorname{cotang}\varphi^{2}.\Delta\log\cos\varphi\\
\Delta\log\operatorname{tang}\varphi&=-\Delta\log\operatorname{cotang}\varphi=-(1+\operatorname{cotang}\varphi^{2}).\Delta\log\cos\varphi\\
\Delta\log\sin\varphi&=\cos\varphi^{2}.\Delta\log\operatorname{tang}\varphi=-\cos\varphi^{2}.\Delta\log\operatorname{cotang}\varphi\\
\Delta\log\cos\varphi&=-\sin\varphi^{2}.\Delta\log\operatorname{tang}\varphi=\sin\varphi^{2}.\Delta\log\operatorname{cotang}\varphi
\end{aligned}
\]
Inzwischen muss Rec. gestehen, dass er dem ungeachtet das gewöhnliche Verfahren zum Interpoliren nicht bloss eben so bequem, sondern sogar bequemer findet. Theils wird es immer erst einige Mühe kosten, sich die obigen sechs Formeln so mechanisch zu machen, dass man sie ohne alles Besinnen oder ohne ein
besonderes Blatt neben sich zu legen, richtig anwendet; theils ist es beschwerlich, den Multiplications-Factor erst auf der andern Seite aufzusuchen, oder vielmehr zusammen zu suchen, da die oben erwähnte Trennung der ersten und letzten Ziffern auch hier beim Abdruck gewählt ist; endlich hat man bei dem gewöhnlichen Verfahren es immer nur mit kleinen Zahlen zu thun, mit denen man
leicht im Kopf rechnet, da hingegen die Quadrate in \textsc{Pasquich}'s Tafeln mit fünf
Decimalen angesetzt sind, die man freilich nicht alle braucht, aber die gerade deswegen, wie jeder erfahrne Rechner weiss, störend sind. Ausserdem können wir
hier nicht unerwähnt lassen, dass das gewöhnliche Verfahren, allgemein zu reden,
\textit{schärfer} ist, als diese künstlichere Interpolation (die Gründe dieser Behauptung,
von der man vielleicht bei einer weniger genauen Prüfung gerade das Gegentheil
glauben könnte, würden für diesen Ort zu weitläuftig sein). Wir begnügen uns
das Gesagte bloss durch ein Beispiel zu erläutern. Soll zu \(\log\cos\varphi=9{,}92478\)
der \(\log\operatorname{tang}\varphi\) gesucht werden, so findet man den Proportionaltheil aus \textsc{Pasquich}'s Tafel durch die Berechnung von \(4\times(1+2{,}4170)=13{,}668\) oder am nächsten \(=14\), also \(\log\operatorname{tang}\varphi=9{,}80850\), während die gewöhnliche Methode den
Proportionaltheil eben so bequem durch die Entwicklung von \(\frac{4\times28}{9}=12\frac49\), am
nächsten \(=12\), und den gesuchten Logarithmen \(=9{,}80848\) gibt. In diesem
Beispiele ist auch das Resultat der gewöhnlichen Methode das schärfere; in andern Fällen kann auch das umgekehrte Verhältniss Statt finden, aber im Durchschnitt wird der Vortheil in dieser Beziehung auf Seiten des gewöhnlichen Verfahrens sein. Uebrigens wollen wir nicht in Abrede stellen, dass dieser Theil
der Tafel, wenn auch das Interpoliren nicht dadurch gewinnt, doch zuweilen für
\SourceLeaf{259}
andere Zwecke angenehm sein könne; allein die Bequemlichkeit logarithmischer
Handtafeln, die man zum täglichen Gebrauch bestimmt, verliert natürlich in demselben Verhältniss, als ihr Umfang vergrössert wird. Wir bemerken noch, dass
in dem ersten Grade die trigonometrischen Logarithmen von \(10\) zu \(10\) Secunden
bis \(56\) Minuten, und in den vier letzten Minuten von \(20\) zu \(20\) Secunden angesetzt sind.

Die \textsc{Gauss}ische Tafel für die Logarithmen der Summen und Differenzen ist
ganz unverändert abgedruckt. Inconsequent scheint es uns aber zu sein, wenn
der Verf. in der Einleitung den Nutzen einer ähnlichen Tafel mit sieben Decimalen in Zweifel zieht. Ist anders eine solche Tafel zweckmässig eingerichtet, so ist
ihr Nutzen bei scharfen Rechnungen gerade eben so gross, als der Nutzen der
hier wieder abgedruckten Tafeln bei Rechnungen mit fünf Decimalen: bei den
kleinern Tafeln, eben so wie bei den grössern, wird der dadurch zu erhaltende
Zeitgewinn natürlich nur solchen Personen fühlbar, die \textit{viel} zu rechnen haben.
Wir haben jetzt bald die Erscheinung einer solchen grössern Tafel, von einer geschickten Hand berechnet, zu erwarten.

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Matthiessen. 1819 Januar 30.}{orig-matthiessen1819}\medskip\hrule\smallskip
\begin{center}
Göttingische gelehrte Anzeigen. 1819 Januar 30.
\end{center}
\smallskip\hrule\medskip

[E. A. \textsc{Matthiessen}.] \textit{Tafel zur bequemern Berechnung des Logarithmen der
Summe oder Differenz zweier Grössen, welche selbst nur durch ihre Logarithmen gegeben sind.} Altona 1818. Bei J. F. Hammerich. Einleitung 33 S. Die Tafeln
212 S. in Quart. (Titel und Einleitung auch in lateinischer Sprache.)

Bei etwas ausgedehnten Rechnungen ist jede Abkürzung schätzbar; auch
solche Hülfsmittel, die bei einer einmaligen Anwendung nur einen kleinen Vortheil gewähren, werden durch oft wiederkehrende Benutzung wichtig. Ein solches Erleichterungsmittel ist eine im Jahr 1812 in der monatlichen Correspondenz
zuerst gegebene Hülfstafel, um aus den Logarithmen zweier Grössen unmittelbar
die Logarithmen ihrer Summe oder Differenz abzuleiten: man erreicht dadurch
mit Einem Aufschlagen, wozu man sonst ein dreimaliges oder wenigstens zweimaliges nöthig hätte. Im Besitz einer solchen Tafel wird man mit Vortheil manche
\SourceLeaf{260}
Formeln in ihrer ursprünglichen Gestalt beibehalten können, denen man sonst
wohl, durch Einführung von Hülfswinkeln, eine zur Rechnung bequemere Form
zu geben sucht. Die erwähnte Tafel war nur für Rechnungen mit fünf Decimalen
bestimmt: eben weil solche Rechnungen am häufigsten vorkommen, lag dies Bedürfniss am nächsten. Der bei Bekanntmachung derselben geäusserte Wunsch,
dass jemand sich der Mühe unterziehen möchte, eine ähnliche Tafel in grösserm
Umfange und mit sieben Decimalen zu berechnen, hat die vorliegenden Tafeln
veranlasst, deren Verfasser, Hr. \textsc{Matthiessen}, sich durch diese mühsame Arbeit
ein Recht auf den Dank aller derer erworben hat, die viel mit logarithmischen
Rechnungen zu thun haben. Die Vorrede gibt Nachricht von der Methode, deren sich der Verfasser zur Berechnung bedient hat, und von seiner lobenswerthen
Sorgfalt, die Tafel auch in der letzten Ziffer durchgehends zuverlässig zu machen.
Bei Tafeln dieser Art ist auch die äussere Einrichtung keinesweges gleichgültig.
Der Verf. hatte anfangs eine Anordnung im Sinn, deren Zweck war, die Tafel in
den möglich kleinsten Raum zusammenzudrängen. Allein da die ganze Bestimmung der Tafel nur dahin geht, die Rechnungen zu \textit{erleichtern}, so würde jene
ganz verfehlt werden, wenn die Anordnung der Tafel zu künstlich wäre, und eine
beschwerliche Aufmerksamkeit erforderte. Der Verf. entschloss sich daher bei
reiferer Ueberlegung mit Recht, jene wenn gleich sinnreiche Anordnung bei Seite
zu setzen, und statt derselben eine einfachere zu wählen, obgleich der Umfang
des Bandes dadurch beträchtlich vergrössert wurde. Vielleicht wird mancher,
der die Tafeln gebraucht, mit uns wünschen, dass der Verf. hierin lieber noch
etwas weiter gegangen wäre, und die Columne \(B\) und \(C\) jede vollständig hätte
abdrucken lassen, deren vier letzte, beiden gemeinschaftliche, Ziffern nur einmal
dastehen. Der Ueberblick würde dadurch noch bequemer geworden sein, und
das Format wäre auch dadurch nicht vergrössert, wenn etwas kleinere Schrift gewählt wäre, welches ohne Nachtheil, vielleicht selbst mit Vortheil für das gefällige Ansehen, hätte geschehen können. Auch die fast zu strenge Oekonomie mit
den Ziffern, wo in der Regel nur die vierte abgedruckt ist, so lange die vorhergehenden ungeändert bleiben, und mit den Proportionaltheilen, die immer nur
Einmal angesetzt sind, und also zuweilen ein Zurück- oder Vorausblättern nöthig
machen, thut der Bequemlichkeit einigen Eintrag. Endlich hätten wir gewünscht,
dass der letzte Theil der Tafel S. 212 in einer zehnmal. grössern Ausdehnung gegeben wäre, um die zweiten Differenzen unmerklich zu machen; es wäre dazu
\SourceLeaf{261}
nur Eine Seite mehr erforderlich gewesen. Alle diese Bemerkungen, die zum
Theil mit auf individueller Gewöhnung beruhen mögen, sollen das Verdienstliche
dieser Arbeit keinesweges schmälern, welches gewiss von allen anerkannt wird,
die von derselben Gebrauch zu machen Gelegenheit nehmen werden.

\par\Needspace{12\baselineskip}\pdfbookmark[1]{Gauss an Schumacher. 1822 November 25.}{orig-schumacher1822}\begin{center}\rule{0.72\linewidth}{0.3pt}\par Astronomische Nachrichten, herausg. v. \textsc{Schumacher}. Nr. 24. Beilage 2. 1822 Dec.\par\rule{0.72\linewidth}{0.3pt}\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Schumacher}.
\end{center}
\begin{flushright}
Göttingen 1822. Nov. 25.
\end{flushright}
--- --- Den von Herrn Professor \textsc{Encke} geäusserten Wunsch Logarithmentafeln mit
6 Ziffern betreffend, habe ich schon öfters gehegt, und Sie werden sich gewiss
vielfältigen Dank erwerben, wenn Sie solche veranlassten. Alles, was Herr \textsc{Encke}
über das Aeussere und Innere sagt, unterschreibe ich als meine eigene Meinung,
nur die Proportionaltheile scheinen mir überflüssig, und alles Ueberflüssige schadet dem leichten übersichtlichen Gebrauch. Bei solchen Dingen hängt freilich
manches von individueller Gewöhnung ab; indessen wenn einige, die Gebrauch
von Tafeln machen, anders gewöhnt sind als ich, so sind doch auch wohl andere
eben so gewöhnt; und daher berühre ich noch einen Umstand, nämlich die Abänderung der \(4^{\mathrm{ten}}\) Ziffer für die Logarithmentafeln. Sie kennen die Einrichtung,
die in dieser Beziehung in \textsc{Callet}'s Tafeln gemacht ist, und einige haben dies als
eine Verbesserung betrachtet. Ich gestehe, dass ich der entgegengesetzten Meinung bin, und die \textit{regelmässige} Abtheilung von 5 zu 5 Zeilen durch horizontale
Striche, wie sie in \textsc{Sherwin}'s und andern Tafeln ist, für etwas, bei häufigem Gebrauche \textit{viel} wesentlicheres und bequemeres halte, daher ich mich der \textsc{Callet}'schen Logarithmen auch niemals bedienen mag. Bei meiner vieljährigen Praxis
weiss ich auch nicht einen einzigen Fall, wo der Gebrauch der \textsc{Sherwin}'schen Tafeln mich bei der \(4^{\mathrm{ten}}\) Ziffer zu einem Rechnungsfehler verleitet hätte, daher ich
auch auf die Sternchen bei \textsc{Vega} und andern Tafeln gar keinen Werth lege, und
des bessern Papiers und der schönern Ziffern wegen, mich lieber an die \textsc{Sherwin}'schen halte. Wer auf solche Warnungszeichen einen Werth setzt, kann sich
leicht in seinem Exemplare an den betreffenden Stellen rothe oder grüne Punkte
machen. ---

\clearpage\fancyhead[L]{\small ANZEIGEN. LOGARITHMISCHE TAFELN.}
\SourceLeaf{262}
\pdfbookmark[1]{Babbage. 1828 Januar 19.}{orig-babbage1828}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen. 1828 Januar 19.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Table of logarithms of the natural numbers, from} 1 \textit{to} 108000, \textit{by} \textsc{Charles}
\textsc{Babbage.} \textit{Stereotyped. London. Printed for J. Mawman.} 1827. 202 S. gr. 8.

Dieser neue Abdruck der Logarithmentafeln zeichnet sich vor andern durch
eine geflissentlichere Beachtung kleiner Nebenumstände aus. Wer nur von Zeit
zu Zeit einmal veranlasst wird, einige Logarithmen in den Tafeln aufzusuchen,
verlangt von ihnen hauptsächlich nur möglich grösste Correctheit. Allein für andere, denen die Tafeln ein tägliches Arbeitsgeräth sind, bleiben auch die geringfügigsten Umstände, die auf die Bequemlichkeit des Gebrauchs Einfluss haben
können, nicht mehr gleichgültig. Farbe, Stärke und Schönheit des Papiers;
Format; Grösse, Schärfe und gefälliger Schnitt der Typen: Beschaffenheit der
Druckerschwärze; Anordnung der Zahlen, um das was man sucht ohne Ermüdung des Auges schnell und sicher zu finden; Vorhandensein von allem, was man
braucht, aber auch Abwesenheit von allem, was man nicht brauchen mag, und
was sonst die leichte Uebersicht nur stören würde, alle diese Umstände erhalten
eine gewisse Wichtigkeit bei einem Geschäfte, welches man täglich hundert mal
wiederholt. Freilich hängt dabei manches von der Individualität des Rechnenden
und von seiner Gewohnheit ab, so dass nicht wohl Eine Ausgabe allen am besten
gefallen kann; dem Kurzsichtigen ist ein grosses Format beschwerlich, und er
zieht kleinere Typen vor, während es sich bei dem Weitsichtigen umgekehrt verhält; der weniger geübte Rechner legt einen Werth auf diesen oder jenen Zusatz,
welchen der geübtere, der mehrere Theile der Operationen ohne Anstrengung im
Kopf macht, lieber wegwünscht, weil alles Ueberflüssige nur störend wirkt. Inzwischen gibt es doch auch allgemeingültige Regeln. Der Herausgeber der vorliegenden Tafeln hat in der Vorrede ein Dutzend solcher Vorschriften zusammengestellt, die er aus der Vergleichung vieler Logarithmentafeln abgeleitet hat, und
die meistens sogleich von selbst einleuchten, obwohl einige davon nur unter Einschränkungen anzuerkennen sein möchten.

Was die gegenwärtige Ausgabe der Logarithmentafeln am meisten von andern unterscheidet, ist, dass sie auf farbiges (gelbes) Papier abgedruckt ist: man
gewöhnt sich daran bald, und findet es, besonders zum Gebrauche bei Licht, an%
\SourceLeaf{263}genehmer als weisses. Die Anordnung ist im Wesentlichen die gewöhnliche.
Nach einem Wechsel der dritten Ziffer ist für die übrigen Logarithmen in derselben Zeile die vierte Ziffer mit andern Typen, etwa halb so gross wie die übrigen,
gesetzt. Für Ref., der überhaupt auf solche Warnungszeichen wenig Werth setzt,
haben diese Typen, auch nach einem Gebrauch von ein paar Monaten, noch nicht
das fremdartig Störende verloren, und er würde den in \textsc{Vega}’s Tafel gebrauchten
Sternchen, oder den Punkten, die in die bessern Exemplare von \textsc{Taylor}’s Tafeln
eingedruckt sind, den Vorzug geben. Sternchen hat der Herausgeber desswegen
nicht gebrauchen wollen, weil sonst die Columnen zu breit geworden, und dann
für die Verwandlung der Zahlen, als Secunden betrachtet, in Grade, Minuten
und Secunden kein Raum geblieben wäre. Referent würde diese Verwandlungscolumne (eben so eingerichtet, wie man sie aus \textsc{Callet}’s Tafeln kennt) gern entbehrt haben; ein geübter Rechner wird nicht, einer so leicht selbst im Kopfe zu
machenden Verwandlung wegen, erst die Tafeln aufblättern; zweckmässig ist es
aber, dass der Herausgeber diese Columnen wenigstens durch eine starke Linie
von der Logarithmentafel geschieden hat. Endlich ist der Fall wo die letzte Ziffer eine Vergrösserung erlitten hat, (weil der weiter fortlaufende Logarithm als
achte Ziffer 5 oder eine grössere gehabt haben würde) durch einen unter diese siebente Ziffer gesetzten Punkt ausgezeichnet; diese Einrichtung ist wenigstens besser, als die von \textsc{Prasse} gewählte, durch Typen von anderer Form; doch behalten
auch so einige Ziffern noch etwas unangenehm Fremdartiges, was nach unserer
schon bei Anzeige der \textsc{Prasse}’schen Tafeln in diesen Blättern [1811 Mai 25] erwähnten Ansicht durch den Nutzen nicht aufgewogen wird.

Uebrigens lassen Typen und Papier bei dieser Ausgabe der Logarithmentafeln nichts zu wünschen übrig, und auf die Correctheit ist die ausgezeichnetste
Sorgfalt verwandt. Bei einer Ausgabe, wo auf die kleinen die Bequemlichkeit
des Gebrauchs angehenden Umstände so viel Sorgfalt verwandt ist, fällt die spärliche Ansetzung der Proportionaltheile auf; häufig muss man, um diejenigen zu
finden, die man eben braucht, voraus- oder zurückblättern.
\SourceLeaf{264}
\pdfbookmark[1]{Hassler. 1831 März 31.}{orig-hassler1831}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen. 1831 März 31.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Tabulae logarithmicae et trigonometricae notis septem decimalibus expressae.}
\textit{In forma minima. Purgatae ab erroribus praecedentium tabularum cura} F. K. \textsc{Hassler.} New York. G. C. und H. Carvill.

Diese transatlantische Ausgabe der Logarithmentafeln zeichnet sich durch
eine ganz vorzügliche Nettigkeit des stereotypisch ausgeführten Drucks aus. Sie
enthält, durchgehends auf sieben Decimalstellen, die Logarithmen der Zahlen
bis 100000, die Logarithmen der Sinus, Tangenten, Cosinus und Cotangenten
im ersten Grade durch alle Secunden, in den beiden folgenden von zehn zu zehn
Secunden, und für alle übrigen Grade des Quadranten von dreissig zu dreissig
Secunden. Ausserdem die natürlichen Sinus und Tangenten durchgehends von
dreissig zu dreissig Secunden. Und diess alles in dem Raum von 312 Seiten in
klein Octav oder gross Duodez. Eine solche Zusammendrängung war freilich nur
durch sehr kleine Typen zu erreichen, welche, bei aller Schönheit, doch wohl
für die meisten nicht kurzsichtigen Augen zum täglichen Gebrauch fast zu klein
sein möchten. Auf die Correctheit scheint eine ganz besondere Sorgfalt gewandt
zu sein, wenigstens ist uns bei dem eine Zeitlang versuchten häufigen Gebrauch
gar kein Druckfehler aufgestossen.

\pdfbookmark[1]{Auflösung quadratischer Gleichungen. 1840.}{orig-quadratisch1840}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par \textsc{Vega} und \textsc{Hülsse.} Sammlung mathematischer Tafeln. 1840.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Auflösung quadratischer Gleichungen in der Form, dass nicht die Coëfficienten}
\textit{der Gleichung selbst, sondern deren Logarithmen gegeben sind, und dass man auch}
\textit{nicht ihre Wurzeln selbst (oder eine derselben), sondern vielmehr deren Logarithmen}
\textit{zu anderweitiger Benutzung nöthig hat.}

Die Ausführung dieses Geschäfts, bloss mit Hülfe der gewöhnlichen Logarithmentafeln, erfordert nothwendig ein vierfaches Aufschlagen in denselben; man
reicht mit einem zweifachen Aufschlagen aus, wenn man entweder die trigonometrischen Logarithmentafeln oder die Tafeln für Logarithmen von Summen und
\SourceLeaf{265}
Differenzen benutzt; man reicht mit einem einfachen Aufschlagen aus, wenn letztere Tafel, wie hier, durch die Zusatzcolumnen $D$, $E$ und $F$ erweitert ist.

Die vierte Columne, $D$, enthält $B+C$, die fünfte, $E$, enthält $A+C$,
die sechste, $F$, enthält $B-A$. Nehmen wir an, dass die Zahlen selbst, denen
die Logarithmen $A$, $B$, $C$ zugehören, beziehungsweise $a$, $b$, $c$ sind, so enthielte
also die vierte Columne die Logarithmen von $bc$, die fünfte die von $ac$, die
sechste die von $\frac{b}{a}$.

Es mag noch darauf aufmerksam gemacht werden, dass die Logarithmen in
der sechsten Columne $F$, welche bis zu $A=0{,}208$ positiv sind, von $A=0{,}209$
an negativ werden (S.\ 640); es ist ziemlich gleichgültig, ob sie in dieser negativen Form oder, wie hier, durch ihre Complemente angesetzt werden; also könnte
z.\ B.\ für $A=0{,}367$ unter $F$ stehen $-0{,}21180$ oder, wie hier, $9{,}78820$.

Für die Anwendung dieser Zusatzcolumnen auf die Auflösung der quadratischen Gleichung
\[
pxx+qx+r=0
\]
selbst müssen vier verschiedene Fälle unterschieden werden, nämlich
\begin{enumerate}
\item[I.] $p$ und $r$ haben gleiche Zeichen und $\frac{qq}{pr}$ ist nicht kleiner als $4$;
\item[II.] $p$ und $r$ haben gleiche Zeichen und $\frac{qq}{pr}$ ist kleiner als $4$;
\item[III.] $p$ und $r$ haben entgegengesetzte Zeichen und $-\frac{pr}{qq}$ ist grösser als $2$;
\item[IV.] $p$ und $r$ haben entgegengesetzte Zeichen und $-\frac{pr}{qq}$ ist kleiner als $2$.
\end{enumerate}
Der Fall, wo $-\frac{pr}{qq}=2$ ist, kann sowohl zu III.\ als zu IV.\ gezählt werden.

Im Falle II.\ sind die Wurzeln imaginär, in den übrigen erhält man jede der
beiden Wurzeln auf eine doppelte Art. Durch folgendes Schema ist alles leicht
zu übersehen, wobei
\[
\frac{q}{p}=h,\quad \frac{r}{q}=g
\]
gesetzt ist, theils zur Abkürzung, theils weil die Rechnung wirklich in dieser
Form am bequemsten geführt wird.

\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.7}\begin{tabular}{rlll}
 & & \emph{Erste Wurzel.} & \emph{Zweite Wurzel.} \\
I. & $+\frac{h}{g}=bc=d$ & $-\frac{h}{b}=-gc$ & $-gb=-\frac{h}{c}$ \\
II. & $+\frac{h}{g}<4$ & Imaginär. & Imaginär. \\
III. & $-\frac{g}{h}=ac=e$ & $+ha=-\frac{g}{c}$ & $+\frac{g}{a}=-hc$ \\
IV. & $-\frac{g}{h}=\frac{b}{a}=f$ & $+\frac{h}{a}=-\frac{g}{b}$ & $+ga=-hb$
\end{tabular}\endgroup
\end{center}
\par
\SourceLeaf{266}
Die Beweise der Vorschriften wird sich jeder leicht selbst entwickeln können. Ein Beispiel des Gebrauchs mag zum Ueberfluss noch hergesetzt werden.

\begin{center}
\begin{tabular}{rl}
Es sei gegeben & $\log p=0{,}69897$ \\
 & $\log q=0{,}84510$ \\
 & $\log r=0{,}77815\,\mathrm{n}$ \\
Also & $\log h=0{,}14613$ \\
 & $\log g=9{,}93305\,\mathrm{n}$ \\
 & $\log(-\frac{g}{h})=9{,}78692$
\end{tabular}
\end{center}

Man sieht sogleich, dass hier der Fall IV.\ statt findet und also $9{,}78692$ in
der sechsten Columne unter $B-A$ oder $F$ zu suchen sein wird. Was von der
Tafel (S.\ 643) hier nöthig wäre ist nur Folgendes:
\begin{center}
\begin{tabular}{c|c|c}
$A$ & $B$ & $B-A$ oder $F$ \\
$0{,}367$ & $0{,}15520$ & $9{,}78820$ \\
$0{,}368$ & $0{,}15489$ & $9{,}78689$
\end{tabular}
\end{center}
Zu $F=9{,}78692$ gehört also
\begin{center}
\begin{tabular}{l}
$A=0{,}36798=\log a$, woraus $\log\frac{h}{a}=9{,}77815$, $\log ga=0{,}30103\,\mathrm{n}$ oder \\
$B=0{,}15490=\log b$, woraus $\log(-\frac{g}{b})=9{,}77815$, $\log(-hb)=0{,}30103\,\mathrm{n}$.
\end{tabular}
\end{center}

\par\Needspace{12\baselineskip}\pdfbookmark[1]{Vega. Thesaurus Logarithmorum. 1851.}{orig-vega1851}
\begin{center}
\rule{0.7\linewidth}{0.4pt}\par
Astronomische Nachrichten. Nr.\ 756. 1851. Mai 2.\par
\rule{0.7\linewidth}{0.4pt}
\end{center}
\begin{center}\emph{Einige Bemerkungen zu} \textsc{Vega}'s \emph{Thesaurus Logarithmorum, von Herrn}\par
\emph{Geheimen Hofrath} \textsc{Gauss}.\end{center}

Der \emph{Thesaurus Logarithmorum} von \textsc{Vega} ist bekanntlich seinem grössten
Theile nach ein neuer Abdruck der grössern \textsc{Vlacq}'schen Logarithmentafeln. In
der Vorrede führt \textsc{Vega} eine nicht unbeträchtliche Anzahl von Fehlern im Original an, die er verbessert hat, mit dem Zusatz, dass er ausser diesen noch eine
sehr grosse Menge von Unrichtigkeiten an der letzten Ziffer der Logarithmen berichtigt habe, zu dem Betrage von einer, zwei, drei, vier Einheiten. Mit gleicher Sorgfalt seien auch die neu hinzugekommenen Tafeln (namentlich also die in
\SourceLeaf{267}
den beiden ersten Graden für alle einzelnen Secunden angegebenen Logarithmen
der trigonometrischen Grössen) berechnet, geprüft und berichtigt. \textsc{Vega} scheint
nun mit der Hoffnung sich geschmeichelt zu haben, dass auf diese Weise seine
Tafeln fast fehlerfrei geworden seien, und verspricht, um zu \emph{vollkommen} fehlerfreien Tafeln zu gelangen, für die erste Anzeige jedes etwa noch stehen gebliebenen Fehlers, der zu falscher Rechnung Anlass geben könne (\emph{pro sphalmatibus calculum turbantibus}) eine Prämie von einem Ducaten zu bezahlen. Ob diese vom
$1^{\mathrm{sten}}$ October $1794$ datirte Ausgelobung jemals Folge gehabt hat, ist mir nicht
bekannt.

Es ist mir zweifelhaft, ob \textsc{Vega} sich ganz klar gemacht habe, was für Fehler als möglicher Weise zu falschen Rechnungen Anlass gebend betrachtet werden sollten. Für alle Tafeln, welche bestimmt sind, theoretisch feststehende
irrationale Grössen darzustellen, gilt bekanntlich der Grundsatz, dass die Tabulargrösse dem wahren Werthe allemal so nahe kommen soll, als bei der gewählten Anzahl von Decimalstellen möglich ist, und es darf folglich die Abweichung
niemals mehr als eine halbe Einheit der letzten Decimale betragen. Jeder Verstoss gegen diese strenge Norm ist ein Fehler, der möglicherweise einen sich auf
die strenge Uebereinstimmung verlassenden Rechner zu einem unrichtigen Resultate verleiten kann. Lässt man diese strenge Auslegung fahren, und mischt in
sein Urtheil eine Rücksicht auf \emph{Erheblichkeit} der Unrichtigkeit ein, so verirrt
sich die Entscheidung in das Gebiet der Willkühr. Der schon vorhin erwähnte
Umstand, dass \textsc{Vega} selbst von Correctionen an den \textsc{Vlacq}'schen Tafeln spricht,
die nur eine Einheit in der letzten Stelle betrugen, und dass er vollkommene Fehlerfreiheit wie sein Ziel bezeichnet, scheint allerdings darauf hinzudeuten, dass
er die strenge Auslegung im Sinne gehabt. Auch habe ich den ersten Theil des
Thesaurus, der die Logarithmen der laufenden ganzen Zahlen enthält, bei sehr
vielen gelegentlich gemachten Vergleichungen mit mehrstelligen Bestimmungen
immer sehr correct gefunden.

Es sind seit jener Zeit bei mehrern andern logarithmischen Tafeln, in der
Absicht ihre Correctheit zu vervollständigen, ähnliche Ausbietungen von Preisen
für die erste Anzeige von Fehlern in den Zahlen gemacht: ich weiss jedoch nicht,
ob dieselben einen Erfolg gemacht haben, mit Ausnahme des bei Tauchnitz in
Leipzig $1847$ von \textsc{Köhler} herausgegebenen logarithmisch-trigonometrischen Handbuchs. Der Verleger dieser Tafeln versprach bei dem ersten Erscheinen, für die erste
\SourceLeaf{268}
binnen einer gesetzten Frist eingesandte Anzeige eines jeden Fehlers, welcher
falsche Resultate veranlassen könne, einen Louisd'or zu bezahlen, und nach einem gedruckten Bericht vom 1. Juli 1848 ist diese Prämie für vier zur Anzeige
gebrachte Fehler wirklich ausgezahlt. Was nun dabei eine ehrende Erwähnung
verdient, ist der Umstand, dass dem einen dieser Fehler jene Qualification nur
unter Anerkennung obiger strengen Auslegung zugesprochen werden konnte. Es
war nemlich der Logarithm von \(103000\), welcher, auf \(12\) Stellen genau,
\[
=5{,}012837224705
\]
ist, in den ersten Abdrücken mit acht Ziffern
\[
=5{,}01283723
\]
angesetzt, während die principmässig abgekürzte Zahl \(5{,}01283722\) ist. Es ist
zu wünschen, dass in künftig vorkommenden ähnlichen Fällen, diese Entscheidung als Präcedenz respectirt werde.

Bekannte sich \textsc{Vega} zu derselben strengen Auslegung. so hätte es ihm leicht
gehen mögen, wie dem König Shiram, dessen Kornkammern nicht ausreichten,
dem Erfinder des Schachspiels die ihm zugesagte Belohnung zu gewähren.

Dass die von \textsc{Vega} ausgebotene Belohnung, unter jener Voraussetzung. ihm
theuer zu stehen kommen konnte, lässt sich schon, ohne alles Nachrechnen, aus
einem Umstande erkennen, der leicht zu bestätigen, jedoch meines Wissens anderweit noch nirgends zur Sprache gebracht ist. Dieser Umstand besteht darin,
dass in der Tafel für die Logarithmen der trigonometrischen Grössen die Zahlen
der Sinuscolumne fast ohne Ausnahme\HistoricalNote{21} der Summe der Zahlen der Cosinuscolumne und der Tangentencolumne genau gleich sind. Da alle diese Zahlen nur
abgekürzte Werthe der irrationalen genauen Grössen sind, so ist klar, dass bei
streng richtiger Abkürzung jene Gleichheit nicht Statt finden wird, in allen den
Fällen, wo die Abweichungen von den genauen Werthen in der zweiten und dritten Columne gleiche Zeichen haben, und ihre Summe mehr als eine halbe Einheit der letzten Decimale beträgt. Man übersieht leicht, dass bei einer grossen
\SourceLeaf{269}
Menge von Fällen dieser Ausnahmefall durchschnittlich einmal unter vieren vorkommen wird, was sich bei wirklicher Abzählung in solchen siebenziffrigen Tafeln, wo auf die Richtigkeit der letzten Ziffer mit Sorgfalt gehalten ist, bestätigt
findet. (Es hat z. B. eine solche Abzählung in den erwähnten \textsc{Köhler}'schen Tafeln an den \(900\) einzelnen Minuten von \(30^{0}0^{\prime}\) bis \(44^{0}59^{\prime}\) genau \(225\) solcher Fälle
ergeben, welche vollkommene Uebereinstimmung allerdings für zufällig zu halten ist). \textsc{Vega}'s Thesaurus enthält die Logarithmen der Sinus, Cosinus und Tangenten von \(22680\) Bogen. Unter der Voraussetzung also, dass alle Zahlen in
zweien dieser Columnen scharf nach dem Princip abgekürzt seien, wird man, mit
einer geringen Unsicherheit im Mehr oder Weniger, in der dritten Columne \(5670\)
Logarithmen erwarten dürfen, die um eine Einheit unrichtig angesetzt sind. Für
den Preis von so vielen Ducaten würden wohl befähigte Personen zur vollständigen Neurechnung bereit gewesen sein.

Welche zwei Columnen die ursprünglichen sind, wird man aus der Vergleichung mit anderweitigen auf mehr als zehn Stellen zuverlässigen Bestimmungen erkennen können, schon an wenigen Bögen und mit Gewissheit, wenn die
Voraussetzung der strengen Richtigkeit der ursprünglichen Columnen zutrifft, im
entgegengesetzten Fall aber an einer etwas beträchtlichern Menge wenigstens mit
überwiegender Wahrscheinlichkeit.

Einiges hiezu dienliche findet man schon fertig vor am Schluss der Decimaltafeln, welche \textsc{Hobert} und \textsc{Ideler} 1799 geliefert haben, und die zwar nur mit
sieben Ziffern abgedruckt sind, aber in der Handschrift auf doppelt so viele vollendet waren. Es werden daselbst \(138\) fehlerhafte Logarithmen des \textsc{Vega}'schen
Thesaurus angezeigt, von denen \(127\), um genau gesetzmässig zu werden, einer
Correction von einer Einheit in der zehnten Stelle bedürfen, \(10\) einer Correction von
zwei Einheiten, und eine drei Einheiten. Von den \(127\) fallen \(49\) auf Sinus, \(35\)
auf Cosinus und \(43\) auf Tangenten; die übrigen \(11\) Correctionen, von \(2\) oder \(3\)
Einheiten, beziehen sich blos auf Tangenten. Die betreffenden Bögen sind die
mit \(27\) Minuten messbaren, und die nicht mit angeführten sind diejenigen, wo
die Logarithmen keiner Correctionen bedurften. Es hätten übrigens diese Vergleichungen auch ohne die \textsc{Hobert-Ideler}'schen handschriftlichen Tafeln gemacht
werden können, da die allgemein verbreiteten \textsc{Callet}'schen Tafeln die Logarithmen der Sinus und Cosinus auf \(14\) Ziffern für alle Tausendtheile des Quadranten
enthalten. Wenn man aus diesen auch noch das Nöthige für alle Bögen unter
\SourceLeaf{270}
zwei Grad entlehnt, die durch \(5^{\prime}24^{\prime\prime}\) aber nicht durch \(27^{\prime}\) messbar sind, so gewinnt man die Vergleichung \textsc{Vega}'scher Logarithmen von \(118\) Bögen mit schärfern Bestimmungen, wovon die Resultate in folgendem Abriss (I) zusammengestellt sind:
\[
\begin{array}{rccc}
 & \mathrm{Sin.} & \mathrm{Cos.} & \mathrm{Tang.} \\
0 & 65 & 75 & 54 \\
1 & 53 & 43 & 53 \\
2 &    &    & 10 \\
3 &    &    & 1
\end{array}
\]
Die Bedeutung dieser Zahlen, z. B. der in der letzten Columne ist, dass unter
\(118\) Tangenten-Logarithmen \(54\) richtig angesetzt sind, \(53\) einer Correction von
einer Einheit in der zehnten Stelle bedürfen, \(10\) einer Correction von zwei Einheiten, und einer der Correction von drei Einheiten. Es folgt hieraus schon entschieden, dass \emph{keine} Columne der \textsc{Vega}'schen Tafel durchaus richtig angesetzt
ist, und mit überwiegender Wahrscheinlichkeit, dass die Tangenten-Logarithmen
die abgeleiteten sind, durch die einfache Subtraction der Zahlen der Cosinuscolumne von denen der Sinuscolumne.

Die Verfasser der erwähnten Decimaltafeln hätten übrigens doppelt so viele
Vergleichungen aus ihrer Handschrift geben können. Man kann sich aber eine
noch viel grössere Ausbeute verschaffen, wenn man die höchst schätzbare Tafel
von \textsc{Brigg}'s (in der nach dessen Tode von \textsc{Gellibrand} 1633 herausgegebenen Trigonometria Britannica) benutzt, welche die Logarithmen der Sinus und Cosinus
für alle Hunderttheile der gewöhnlichen Grade auf \(14\) Ziffern liefert, und aus
welcher \textsc{Callet} die oben erwähnten Zahlen entlehnt hat. Sie enthält das Material, um \textsc{Vega}'s Tafeln bei \(1060\) Bögen, also zusammen \(3180\) Logarithmen, prüfen zu können. Ich selbst habe mich jedoch darauf beschränkt, diese Prüfung
an \(81\) Bögen oder an \(243\) Logarithmen, von \(14^{0}0^{\prime}\) bis \(18^{0}0^{\prime}\) vorzunehmen, wovon
das Resultat hier folgt (II):
\[
\begin{array}{rccc}
 & \mathrm{Sin.} & \mathrm{Cos.} & \mathrm{Tang.} \\
0 & 29 & 56 & 36 \\
1 & 52 & 25 & 42 \\
2 &    &    & 3
\end{array}
\]
\par
\SourceLeaf{271}
Wirft man die Gruppen (I) und (II) zusammen, so jedoch, dass man die
beiden gemeinschaftlichen Bögen nur einmal in Rechnung bringt, so erhält man
für 190 Bögen folgende Ausbeute (III):
\begin{center}
\begin{tabular}{rrrr}
 & Sin. & Cos. & Tang. \\
0 & 89 & 126 & 87 \\
1 & 101 & 64 & 90 \\
2 & & & 12 \\
3 & & & 1
\end{tabular}
\end{center}
Will man diese Zahlen zu einer Abschätzung des Verhältnisses zwischen den
richtigen und unrichtigen Logarithmen anwenden, so muss man erst noch einen
kleinen Abzug machen. Es ist in (I) der Logarithm des Sinus von $45^{0}$ zweimal
gezählt, nemlich zugleich auch als $\log\cos45^{0}$; es ist ferner in der Tangentencolumne auch der Logarithm der Tangente von $45^{0}$ mitgezählt, der doch rational
ist. Dasselbe gilt von (III) und man muss daher, zu obigem Zweck, das Resultat davon so aussprechen, dass unter 568 geprüften irrationalen Logarithmen 301
sich als richtig, und 267 als unrichtig ausgewiesen haben. Dürfte man dies Verhältniss als durchschnittlich zutreffend betrachten, so würden unter den 68038
irrationalen Logarithmen des \textsc{Vega}'schen Thesaurus (indem man, wie billig, die
Cotangenten nicht mitzählt) nach der Wahrscheinlichkeit etwa 31983 fehlerhafte
anzunehmen sein.

Wahrscheinlich ist aber diese Zahl noch bedeutend zu klein. Ich finde in
meinen Papieren die vor längerer Zeit und zu andern Zwecken auf 14 Ziffern gemachte Berechnung der trigonometrischen Logarithmen für ein paar Gruppen von
Bögen, die nicht sprungsweise, sondern in denselben Intervallen wie die \textsc{Vega}'schen Tafeln, fortschreiten, woraus wenigstens hervorgeht, dass obiges Resultat
(III) noch keinen richtigen Maassstab für die Ungenauigkeit dieser Tafeln abgibt.
Während bei jenen 190 Bögen kein einziger Fall vorkommt, wo der Logarithm
eines Sinus oder eines Cosinus um mehr als \textit{eine} Einheit verbessert werden müsste,
sind solche Fälle gar nicht selten bei denjenigen Bögen, die \textit{nicht} in der Trigonometria Britannica vorkommen, und wo also das zur Vergleichung nöthige erst
durch besondere Rechnung herbeigeschafft werden muss. Ich füge daher die Resultate jener Rechnungen hier bei, da sie dazu dienen können, unserer Vorstellung von dem Grade der Ungenauigkeit der Zahlen in \textsc{Vega}'s Thesaurus eine festere Haltung zu geben.

\par
\SourceLeaf{272}
Die Vergleichung der Zahlen im Thesaurus bei den 21 Bögen von $15^{0}38^{\prime}20^{\prime\prime}$ bis $15^{0}41^{\prime}40^{\prime\prime}$ mit den schärfer berechneten hat ergeben (IV):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&4&12&1\\
1&9&8&8\\
2&6&1&6\\
3&2&&4\\
4&&&2
\end{tabular}\end{center}
Die Fälle, wo die grössten Abweichungen vorkommen, sind:
\[
\begin{array}{l l r r r}
15^{0}40^{\prime}20^{\prime\prime},&\text{wo die Correctionen}&+3,&-1,&+4\\
15\quad41\quad30,&\text{wo folgende}&+3,&0,&+4
\end{array}
\]
an die Logarithmen des Sinus, des Cosinus und der Tangente angebracht werden müssen.

\Needspace{11\baselineskip}Ebenso hat die Vergleichung der \textsc{Vega}'schen Zahlen bei den 93 Bögen, von $1^{0}19^{\prime}52^{\prime\prime}$ bis $1^{0}21^{\prime}24^{\prime\prime}$ mit schärferer Rechnung folgende ergeben (V):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&38&30&17\\
1&39&56&41\\
2&15&7&22\\
3&1&&11\\
4&&&2
\end{tabular}\end{center}
Die grössten Abweichungen finden Statt bei den Bögen $1^{0}20^{\prime}10^{\prime\prime}$ und $1^{0}20^{\prime}15^{\prime\prime}$; und die nöthigen Correctionen betragen bei ersterm $-2,+1,-4$, bei dem andern $-2,+2,-4$.

Die Gruppen IV und V haben nicht gleichen Ursprung, da die Zahlen des Thesaurus zu der Gruppe IV aus \textsc{Vlacq}'s Trigonometria Artificialis genommen sind, die andern hingegen zu den neu hinzugekommenen gehören, welche unter \textsc{Vega}'s Leitung und Aufsicht von dem Lieutenant \textsc{Dorfmund} berechnet sind. Nach obigen Abrissen erscheinen die letztern wie etwas weniger ungenau als die erstern, wiewohl die Gruppe IV zu wenig zahlreich ist, um ein sicheres Urtheil zu begründen. Jedenfalls folgt aus dem Zusammenwerfen beider Gruppen eine Schätzung
\SourceLeaf{273}
für die Totalungenauigkeit der Tafeln, die eher etwas zu günstig sein wird, als umgekehrt. Aus dieser Vereinigung folgt, für 114 Bögen (VI):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&42&42&18\\
1&48&64&49\\
2&21&8&28\\
3&3&&15\\
4&&&4
\end{tabular}\end{center}
Es sind also hier unter 342 Logarithmen nur 102. die keiner Verbesserung bedürfen, gegen 240 ungenaue. Nach diesem Verhältniss würde man unter den 68038 irrationalen Logarithmen 47746 ungenaue erwarten können.

Die Summe der Quadrate der Abweichungen findet sich für die Sinus 159, für die Cosinus 96, für die Tangenten 360. Als mittlern Fehler mag man also annehmen für die Sinus $1{,}18$, für die Cosinus $0{,}92$, für die Tangenten $1{,}78$. Man kann hienach nicht zweifeln, dass die Tangenten-Logarithmen die abgeleiteten sind.

\begin{samepage}
Dass die Zahlen der Cosinuscolumne weniger ungenau sind, als die der Sinuscolumne, rührt wohl ohne Zweifel wenigstens theilweise, daher, dass bei den erstern die zur Ausfüllung erforderlichen Interpolationsmethoden einfacher ausfallen, möglicherweise können indess noch andere Ursachen mitgewirkt haben, worüber sich nur unsichere Vermuthungen aufstellen lassen würden.
\begin{center}\bigskip\rule{.3\linewidth}{.4pt}\end{center}
\end{samepage}

\clearpage
\fancyhead[L]{\small THEORIA INTERPOLATIONIS}
\pdfbookmark[0]{Theoria interpolationis methodo nova tractata}{orig-interpolation-nachlass}\hypertarget{orig-interpolation-nachlass}{}\zlabel{orig-interpolation-nachlass}
\begingroup
\GaussNewcommand{\arraystretch}{1.35}
\SourceLeaf{274}
\begin{center}\textbf{NACHLASS.}\par\bigskip
\textbf{THEORIA INTERPOLATIONIS}\par\medskip
\textbf{METHODO NOVA TRACTATA.}\par\medskip
\rule{.15\linewidth}{.4pt}\end{center}
\InterpolationArticle{1}
\textsc{Problema.}\quad\textit{Invenire summam seriei}
\[
\begin{aligned}
&\frac{a^n}{(a-b)(a-c)(a-d)(a-e)\ldots}\\[5pt]
&+\frac{b^n}{(b-a)(b-c)(b-d)(b-e)\ldots}\\
&+\frac{c^n}{(c-a)(c-b)(c-d)(c-e)\ldots}\\[5pt]
&+\frac{d^n}{(d-a)(d-b)(d-c)(d-e)\ldots}\\
&+\frac{e^n}{(e-a)(e-b)(e-c)(e-d)\ldots}+\text{etc.}
\end{aligned}
\]
\textit{ubi $a,b,c,d,e$ sunt $m$ quantitates diversae, atque $n$ numerus integer quicunque positivus, negativus sive etiam 0.}

\textit{Solutio.}\quad Faciendo brevitatis caussa
\[
\begin{aligned}
\frac1{(a-b)(a-c)(a-d)(a-e)\ldots}&=\alpha\\
\frac1{(b-a)(b-c)(b-d)(b-e)\ldots}&=\beta\\
\frac1{(c-a)(c-b)(c-d)(c-e)\ldots}&=\gamma\\
\frac1{(d-a)(d-b)(d-c)(d-e)\ldots}&=\delta,\ \text{etc.}
\end{aligned}
\]
ita ut summa quaesita, quam per $S^n$ denotabimus fiat $=\alpha a^n+\beta b^n+\gamma c^n+\delta d^n+$ etc.: manifestum est, si $x$ exprimat quantitatem indeterminatam, ex evolutione aggregati
\SourceLeaf{275}
\[
P=\frac\alpha{1-ax}+\frac\beta{1-bx}+\frac\gamma{1-cx}+\frac\delta{1-dx}+\text{etc.}
\]
in seriem secundum potestates ipsius $x$ ascendentem, prodire
\[
S^{0}+S^1x+S^2xx+S^3x^3+\text{etc.}\quad\text{in infn.}
\]
Statuatur $(1-ax)(1-bx)(1-cx)(1-dx)\ldots=Q$, eritque $Q$ functio integra indeterminatae $x$, ad ordinem $m^{\mathrm{tum}}$ ascendens: $PQ$ autem fiet functio integra ordinis $m-1^{\mathrm{ti}}$ puta $=$
\[
\begin{aligned}
&\alpha(1-bx)(1-cx)(1-dx)\ldots\\
&+\beta(1-ax)(1-cx)(1-dx)\ldots\\
&+\gamma(1-ax)(1-bx)(1-dx)\ldots\\
&+\delta(1-ax)(1-bx)(1-cx)\ldots\\
&+\text{etc.}
\end{aligned}
\]
Qua propius considerata, patebit, per substitutionem $x=\frac1a$ omnes partes praeter primam evanescere, hanc vero abire in
\[
\alpha(1-\tfrac ba)(1-\tfrac ca)(1-\tfrac da)\ldots=\frac1{a^{m-1}}
\]
Simili modo per substitutionem $x=\frac1b$ evanescent omnes partes praeter secundam, quae fit $=\frac1{b^{m-1}}$. Perinde per substitutiones $x=\frac1c$, $x=\frac1d$ etc. transit $PQ$ in $\frac1{c^{m-1}}$, $\frac1{d^{m-1}}$ etc. Hinc vero sequitur, $PQ-x^{m-1}$ per omnes has substitutiones valorem 0 obtinere, quod fieri nequit, nisi fuerit identice $=0$, sive $PQ=x^{m-1}$; alioquin enim aequatio $PQ-x^{m-1}=0$, quae non maioris quam $m-1^{\mathrm{ti}}$ ordinis est, $m$ radices diversas $\frac1a,\frac1b,\frac1c,\frac1d\ldots$ haberet.

Iam sit
\[
Q=1-Ax+Bxx-Cx^3+Dx^4-\text{etc.}
\]
nempe $A$ summa quantitatum $a,b,c,d\ldots$; $B$ summa productorum e binis; $C$ summa productorum e ternis etc., patetque, quum ex evolutione fractionis $\frac{x^{m-1}}Q=P$ prodire debeat
\[
S^{0}+S^1x+S^2xx+S^3x^3+\text{etc.}
\]
primo: esse debere $S^{0}=0$, $S^1=0$, $S^2=0$ etc. usque ad $S^{m-2}=0$\HistoricalNote{22}, tunc
\SourceLeaf{276}
vero fieri $S^{m-1}=1$, $S^m=A$, tandemque terminos ulteriores tamquam membra seriei recurrentis per legem sequentem determinari:
\[
\begin{aligned}
S^m&=A\\
S^{m+1}&=AS^m-BS^{m-1}=AA-B\\
S^{m+2}&=AS^{m+1}-BS^m+CS^{m-1}=A^3-2BA+C\\
&\text{etc.}
\end{aligned}
\]
Facile quidem hinc colligitur $S^{m+1}$ esse $=aa+bb+cc+\ldots+B$ sive summam quadratorum cum summa omnium productorum e binis diversis quantitatum $a,b,c,d\ldots$; sed quo clarius perspiciatur, quonam modo termini sequentes ex elementis $a,b,c,d\ldots$ formentur, observamus $\frac1Q$ esse productum e seriebus
\[
\begin{aligned}
&1+ax+aaxx+a^3x^3+\text{etc.}\\
&1+bx+bbxx+b^3x^3+\text{etc.}\\
&1+cx+ccxx+c^3x^3+\text{etc.}\\
&1+dx+ddxx+d^3x^3+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
Hoc vero productum est $=\Sigma a^\lambda b^\mu c^\nu\ldots\times x^{\lambda+\mu+\nu.\,.}$, ubi exponentibus $\lambda,\mu,\nu\ldots$ omnes valores integri a 0 usque in infn. tribuendi omnibusque quibus fieri potest modis combinandi sunt. Quocirca ut in serie, in quam $\frac1Q$ evolvitur, eius termini, qui continet $x^{n+1-m}$, coëfficientem obtineamus, numerum $n+1-m$ omnibus quibus fieri potest modis in $n$ partes integras $\lambda+\mu+\nu+.\,.$ (inter quas etiam pars 0 admittitur) discerpere oportet, omnibus quoque permutationibus harum partium permissis; atque tunc singula producta $a^\lambda b^\mu c^\nu\ldots$ in summam colligere, quae erit coëfficiens quaesitus, simulque $=S^n$. Levi attentione adhibita patebit, huic regulae prorsus aequivalere sequentem: Ex $m$ quantitatibus $a,b,c,d\ldots$ omnes combinationes $n+1-m$ elementorum colligendae, admissis repetitionibus, et singulae tamquam producta considerandae, quorum aggregatum erit $=S^n$. Quare erit ut supra $S^{m+1}$ summa omnium productorum e binis quantitatum $a,b,c,d\ldots$ tum diversis tum identicis; $S^{m+2}$ summa omnium productorum e ternis diversis seu identicis etc.

Nihil iam superest, nisi ut summam progressionis nostrae pro valoribus negativis ipsius $n$ definire doceamus. Ad quem finem partem primam summae $S^{-n}$, puta $\frac{a^{-n}}{(a-b)(a-c)(a-d)\ldots}$ sub hanc formam ponemus
\SourceLeaf{277}
\[
\pm\frac1{abcd\ldots}\times\frac{(\frac1a)^{m+n-2}}{(\frac1a-\frac1b)(\frac1a-\frac1c)(\frac1a-\frac1d)\ldots}
\]
ubi signum superius vel inferius adoptandum est, prout $m$ impar est vel par, similisque transformatio etiam ad partes reliquas applicari poterit. Quamobrem si per characterem $T$ designetur expressio, quae perinde ex $\frac1a,\frac1b,\frac1c,\frac1d.\,.$ oritur, ut $S$ ex $a,b,c,d\ldots$, manifesto fiet $S^{-n}=\pm\frac{T^{m+n-2}}{abcd\ldots}$. Hoc itaque modo hic casus ad praecedentem reductus est, fitque
\[
S^{-1}=\pm\frac1{abcd\ldots},\qquad S^{-2}=\pm\frac{\frac1a+\frac1b+\frac1c+\frac1d+.\,.}{abcd\ldots},
\]
$S^{-3}$ aequalis producto ex $\pm\frac1{abcd\ldots}$ in summam omnium productorum e binis quantitatum $\frac1a,\frac1b,\frac1c,\frac1d\ldots$ diversis aut identicis etc.
\InterpolationArticle{2}
Applicabimus disquisitionem praecedentem ad eum casum, ubi quantitatibus $a,b,c,d$ valores imaginarii tribuuntur: hac ratione ad quasdam insignes relationes perfacile perveniemus, quae alia methodo tractatae maiores difficultates obiicerent. Sit $E$ basis logarithmorum naturalium, $i$ quantitas imaginaria $\BareRoot{-1}$; consideremus loco quantitatum realium $a,b,c\ldots$ imaginarias $E^{ia},E^{ib},E^{ic},E^{id}\ldots$ et $E^{-ia},E^{-ib},E^{-ic},E^{-id}\ldots$, statuamusque
\[
\begin{aligned}
&\frac{E^{ina}}{(E^{ia}-E^{ib})(E^{ia}-E^{ic})(E^{ia}-E^{id})\ldots}\\
&+\frac{E^{inb}}{(E^{ib}-E^{ia})(E^{ib}-E^{ic})(E^{ib}-E^{id})\ldots}\\
&+\frac{E^{inc}}{(E^{ic}-E^{ia})(E^{ic}-E^{ib})(E^{ic}-E^{id})\ldots}\\
&+\frac{E^{ind}}{(E^{id}-E^{ia})(E^{id}-E^{ib})(E^{id}-E^{ic})\ldots}+\text{etc.}=S^n,\quad\text{atque}
\end{aligned}
\]
\[
\begin{aligned}
&\frac{E^{-ina}}{(E^{-ia}-E^{-ib})(E^{-ia}-E^{-ic})(E^{-ia}-E^{-id})\ldots}\\
&+\frac{E^{-inb}}{(E^{-ib}-E^{-ia})(E^{-ib}-E^{-ic})(E^{-ib}-E^{-id})\ldots}\\
&+\frac{E^{-inc}}{(E^{-ic}-E^{-ia})(E^{-ic}-E^{-ib})(E^{-ic}-E^{-id})\ldots}\\
&+\frac{E^{-ind}}{(E^{-id}-E^{-ia})(E^{-id}-E^{-ib})(E^{-id}-E^{-ic})\ldots}+\text{etc.}=T^n
\end{aligned}
\]
\SourceLeaf{278}
Designando itaque multitudinem quantitatum $a,b,c,d\ldots$ per $m$, erunt $S^{0},S^1,S^2\ldots S^{m-2}$, nec non $T^{0},T^1,T^2\ldots T^{m-2}$ omnes $=0$; porro $S^{m-1}=T^{m-1}=1$; $S^m$ summa quantitatum $E^{ia},E^{ib},E^{ic},E^{id}\ldots$; $S^{m+1}$ summa productorum omnium e binis diversis seu identicis; $S^{m+2}$ summa productorum e ternis etc.; et perinde valores summarum $T^m,T^{m+1},T^{m+2}$ etc. e quantitatibus $E^{-ia},E^{-ib},E^{-ic},E^{-id}\ldots$ formandi erunt.

Iam quum constet, esse $E^{ix}+E^{-ix}=2\cos x$, $E^{ix}-E^{-ix}=2i\sin x$, facile perspicietur, valorem expressionis $\frac12(S^n+T^n)$, qui pro $n=0,1,2\ldots m-2$ fit $=0$, pro $n=m-1$ autem $=1$, pro $n=m$ fieri
\[
=\cos a+\cos b+\cos c+\cos d\,.\,.\,.\,.
\]
similiterque fieri $\frac12(S^{m+1}+T^{m+1})$ summam cosinuum omnium angulorum, qui oriuntur addendo \textit{binos} ex his $a,b,c,d.\,.$ diversos seu identicos; $\frac12(S^{m+2}+T^{m+2})$ summam cosinuum omnium angulorum, qui oriuntur addendo ex iisdem \textit{ternos} etc. Perinde erit $\frac{S^n-T^n}{2i}=0$ pro $n=0,1,2\ldots m-1$; porro $=\sin a+\sin b+\sin c+\sin d+.\,.$ pro $n=m$; et similiter $\frac{S^{m+1}-T^{m+1}}{2i}$ erit summa sinuum omnium angulorum, qui oriuntur addendo ex his $a,b,c,d\ldots$ binos diversos seu identicos; $\frac{S^{m+2}-T^{m+2}}{2i}$ summa sinuum omnium angulorum, qui oriuntur ex iisdem, ternos combinando etc.

Summarum $S^n,T^n$ partes nunc propius considerabimus. Est
\[
\begin{aligned}E^{ia}-E^{ib}&=E^{\frac12i(a+b)}(E^{\frac12i(a-b)}-E^{\frac12i(b-a)})\\
&=2iE^{\frac12i(a+b)}\sin\tfrac12(a-b)\end{aligned}
\]
perinde
\[
E^{ia}-E^{ic}=2iE^{\frac12i(a+c)}\sin\tfrac12(a-c)\quad\text{etc.}
\]
Quamobrem in $S^n$ partis primae denominator fit
\[
=(2i)^{m-1}E^{\frac12i(b+c+d\ldots+(m-1)a)}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots
\]
statuendoque $a+b+c+d+\ldots=s$, haec pars ipsa
\[
=\frac{E^{i((n+1-\frac12m)a-\frac12s)}}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
Simili modo habetur
\[
E^{-ia}-E^{-ib}=-2iE^{-\frac12i(a+b)}\sin\tfrac12(a-b)
\]
unde tandem pars prima summae $T^n$ provenit
\SourceLeaf{279}
\[
=\frac{\pm E^{-i((n+1-\frac12m)a-\frac12s)}}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
ubi signum superius vel inferius valet, prout $m$ impar est vel par. Quam cum parte prima summae $S^n$ addendo, sive ab eadem subtrahendo, concludimus fieri \textit{primo} pro valore impari ipsius $m$ partem primam summae $\frac12(S^n+T^n)$
\[
=\frac{\cos((n+1-\frac12m)a-\frac12s)}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
partem primam summae $\frac{S^n-T^n}{2i}$
\[
=\frac{\sin((n+1-\frac12m)a-\frac12s)}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
\textit{secundo} pro valore pari ipsius $m$ partem primam summae $\frac12(S^n+T^n)$
\[
=\frac{\sin((n+1-\frac12m)a-\frac12s)}{2^{m-1}i^{m-2}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
partem primam summae $\frac{S^n-T^n}{2i}$
\[
=\frac{-\cos((n+1-\frac12m)a-\frac12s)}{2^{m-1}i^{m-2}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
Manifesto partes sequentes expressionum $\frac12(S^n+T^n)$, $\frac{S^n-T^n}{2i}$ primae prorsus analogae erunt, atque inde per solam commutationem characteris $a$ cum $b,c,d\ldots$ orientur. Iam designando per $k$ angulum arbitrarium ponendoque $n+1-\frac12m=\lambda$, adiumento formularum
\[
\begin{aligned}
\cos(\lambda a+k)&=\cos(k+\tfrac12s)\cos(\lambda a-\tfrac12s)\\&\qquad-\sin(k+\tfrac12s)\sin(\lambda a-\tfrac12s)\\
\sin(\lambda a+k)&=\cos(k+\tfrac12s)\sin(\lambda a-\tfrac12s)\\&\qquad+\sin(k+\tfrac12s)\cos(\lambda a-\tfrac12s)
\end{aligned}
\]
haud difficile perveniemus ad summationem serierum sequentium
\[
\begin{aligned}
&\frac{\cos(\lambda a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}\\
&+\frac{\cos(\lambda b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\ldots}\\
&+\frac{\cos(\lambda c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\ldots}\\
&+\frac{\cos(\lambda d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\ldots}+\text{etc.}=U^\lambda
\end{aligned}
\]
atque
\SourceLeaf{280}
\[
\begin{aligned}
&\frac{\sin(\lambda a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}\\
&+\frac{\sin(\lambda b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\ldots}\\
&+\frac{\sin(\lambda c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\ldots}\\
&+\frac{\sin(\lambda d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\ldots}+\text{etc.}=V^\lambda.
\end{aligned}
\]
\begin{center}\textit{Casus primus, si $m$ est impar.}\end{center}
In hoc casu $\lambda$ debet esse non numerus integer sed fractione $\frac12$ affectus sive numeri imparis semissis. Ad valores \textit{negativos} ipsius $\lambda$ non opus est respicere, quum habeatur $\cos(-\lambda a+k)=\cos(\lambda a-k)$ atque $\sin(-\lambda a+k)=-\sin(\lambda a-k)$, adeoque summatio pro valore negativo e summatione pro opposito positivo per solam mutationem ipsius $k$ in $-k$ sponte demanat: haec observatio manifesto etiam in casu sequenti valebit. Iam patet facile, pro $n=0,1,\ldots m-2$, sive pro $\lambda=-\frac12m+1,-\frac12m+2,\ldots\frac12m-1$, sive ut valores negativos omittamus, pro $\lambda=\frac12,\frac32,\frac52\ldots\frac12m-1$ fieri tum $U^\lambda=0$, tum $V^\lambda=0$; porro
\[
\begin{aligned}
U^{\frac12m}&=(2i)^{m-1}\cos(\tfrac12s+k),\\V^{\frac12m}&=(2i)^{m-1}\sin(\tfrac12s+k)\\
U^{\frac12m+1}&=(2i)^{m-1}\{\cos(\tfrac12s+k+a)+\cos(\tfrac12s+k+b)\\&\qquad+\cos(\tfrac12s+k+c)\\
&\qquad+\cos(\tfrac12s+k+d)+\text{etc.}\}\\
V^{\frac12m+1}&=(2i)^{m-1}\{\sin(\tfrac12s+k+a)+\sin(\tfrac12s+k+b)\\&\qquad+\sin(\tfrac12s+k+c)\\
&\qquad+\sin(\tfrac12s+k+d)+\text{etc.}\}
\end{aligned}
\]
$U^{\frac12m+2}$ vel $V^{\frac12m+2}$ aequalem producto ex $(2i)^{m-1}$ in summam cosinuum vel sinuum omnium angulorum, qui oriuntur addendo $\frac12s+k$ cum binis angulorum $a,b,c,d\ldots$ diversis seu identicis; $U^{\frac12m+3}$ vel $V^{\frac12m+3}$ aequalem producto ex $(2i)^{m-1}$ in summam cosinuum vel sinuum omnium angulorum, qui oriuntur addendo $\frac12s+k$ cum ternis ex iisdem etc. Ceterum vix opus erit admonere, potestatem quantitatis imaginariae $i$ cum exponente pariter pari fieri $=+1$, cum impariter pari $=-1$.
\begin{center}\textit{Casus secundus, si $m$ est par.}\end{center}
In hoc casu $\lambda$ debet esse numerus integer, fitque pro $\lambda=0,1,2\ldots\frac12m-1$ tum $U^\lambda=0$, tum $V^\lambda=0$. Porro erit
\SourceLeaf{281}
\[
\begin{aligned}
U^{\frac12m}&=2^{m-1}i^{m-2}\sin(\tfrac12s+k),\\
V^{\frac12m}&=-2^{m-1}i^{m-2}\cos(\tfrac12s+k);\\
U^{\frac12m+1}&=2^{m-1}i^{m-2}\{\sin(\tfrac12s+k+a)+\sin(\tfrac12s+k+b)\\&\qquad+\sin(\tfrac12s+k+c)\\
&\qquad+\sin(\tfrac12s+k+d)+\text{etc.}\}\\
V^{\frac12m+1}&=-2^{m-1}i^{m-2}\{\cos(\tfrac12s+k+a)+\cos(\tfrac12s+k+b)\\&\qquad+\cos(\tfrac12s+k+c)\\
&\qquad+\cos(\tfrac12s+k+d)+\text{etc.}\}
\end{aligned}
\]
$U^{\frac12m+2},U^{\frac12m+3}$ etc. aequalis producto ex $2^{m-1}i^{m-2}$ in summam sinuum omnium angulorum, qui oriuntur addendo $\frac12s+k$ cum binis, ternis etc. angulorum $a,b,c\ldots$ diversis seu identicis; $V^{\frac12m+2},U^{\frac12m+3}$ etc. aequalis producto ex $-2^{m-1}i^{m-2}$ in summam cosinuum omnium angulorum, qui oriuntur addendo $\frac12s+k$ cum binis, ternis etc. eorundem angulorum.
\InterpolationArticle{3}
Sit $X$ functio indeterminatae $x$ huius formae
\[
\alpha+\beta x+\gamma xx+\delta x^3+\text{etc.}
\]
quae non excurrat in infinitum, sed abrumpatur, neque ultra terminum, qui continet $x^{m-1}$ egrediatur, ita ut multitudo coëfficientium non sit maior quam $m$. Tunc si pro $m$ valoribus diversis ipsius $x$, puta $a,b,c,d\ldots$ valores correspondentes ipsius $X$ sunt cogniti, puta $=A,B,C,D\ldots$ ex his valor ipsius $X$ valori alicui alii ipsius $x$ respondens sequenti modo concinne eruetur. Sit $t$ valor novus ipsius $x$, atque $T$ valor respondens ipsius $X$, ita ut sequentes $m+1$ aequationes locum habeant
\[
\begin{aligned}
A&=\alpha+\beta a+\gamma aa+\delta a^3+\ldots\\
B&=\alpha+\beta b+\gamma bb+\delta b^3+\ldots\\
C&=\alpha+\beta c+\gamma cc+\delta c^3+\ldots\\
D&=\alpha+\beta d+\gamma dd+\delta d^3+\ldots\\
&\text{etc.}\\
T&=\alpha+\beta t+\gamma tt+\delta t^3+\ldots
\end{aligned}
\]
\endgroup

\par
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{282}
Multiplicentur hae aequationes resp. per
\[
\begin{gathered}
\frac{1}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.\,.}(a-t)}\\[4pt]
\frac{1}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.\,.}(b-t)}\\[4pt]
\frac{1}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.\,.}(c-t)}\\[4pt]
\frac{1}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.\,.}(d-t)}\\
\text{etc.}\\
\frac{1}{(t-a)(t-b)(t-c)\mathinner{.\,.\,.\,.}}
\end{gathered}
\]
prodeatque inde per productorum additionem
\[
\begin{aligned}
&\frac{A}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}(a-t)}\\
&{}+\frac{B}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}(b-t)}\\
&{}+\frac{C}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}(c-t)}\\
&{}+\frac{D}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}(d-t)}\\
&{}+\text{etc.}\\
&{}+\frac{T}{(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}=W
\end{aligned}
\]
Tunc ex art. 1, ubi $m$ idem denotabat, quod hic nobis est $m+1$, facile concludetur, fieri $W=0$; quamobrem multiplicando per $(t-a)(t-b)(t-c)\mathinner{.\,.\,.}$ prodit
\[
\begin{aligned}
T={}&\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}A\\
&{}+\frac{(t-a)(t-c)(t-d)\mathinner{.\,.\,.}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}}B\\
&{}+\frac{(t-a)(t-b)(t-d)\mathinner{.\,.\,.}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}}C\\
&{}+\frac{(t-a)(t-b)(t-c)\mathinner{.\,.\,.}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}}D\\
&{}+\text{etc.}
\end{aligned}
\]
\InterpolationArticle{4}
Formula in art. praec. inventa, ita comparata est, ut sponte sine omni calculo pateat, si pro $t$ quantitatum $a,b,c,d\mathinner{.\,.}$ aliqua in illa substituatur, valorem
respondentem $A,B,C,D\mathinner{.\,.}$ inde prodire. Neque hoc solo respectu sese commendat: certo enim ad usum practicum longe commodissima est, saltem quoties uni\SourceLeaf{283}%
cus tantum valor ipsius $X$ e valoribus datis computandus est. Quando plures
sunt eruendi, transformatio sequens formulae nostrae nonnunquam praeferri
poterit
\[
\begin{aligned}
T={}&A+(t-a)\left(\frac{A}{a-b}+\frac{B}{b-a}\right)\\
&{}+(t-a)(t-b)\left(\frac{A}{(a-b)(a-c)}+\frac{B}{(b-a)(b-c)}+\frac{C}{(c-a)(c-b)}\right)\\
&{}+(t-a)(t-b)(t-c)\left(\frac{A}{(a-b)(a-c)(a-d)}+\frac{B}{(b-a)(b-c)(b-d)}\right.\\
&\qquad\left.{}+\frac{C}{(c-a)(c-b)(c-d)}+\frac{D}{(d-a)(d-b)(d-c)}\right)\\
&{}+\text{etc.}
\end{aligned}
\]
(quae ex formula art. 3 facillime derivatur, si in hac multitudo quantitatum
$a,b,c,d\mathinner{.\,.\,.}$ ab una $a$ ad duas $a,b$, inde ad tres $a,b,c$ etc. successive increscere
concipitur et quisque valor ipsius $T$ hoc modo oriens a sequenti subtrahitur).
Ponantur coëfficientes
\[
\begin{gathered}\frac{A}{a-b}+\frac{B}{(b-a)},\quad
\frac{A}{(a-b)(a-c)}+\frac{B}{(b-a)(b-c)}+\frac{C}{(c-a)(c-b)}\text{ etc.}\\
=A^{\prime},\ A^{\prime\prime}\text{ etc.}\end{gathered}
\]
porro designetur per $B^{\prime},B^{\prime\prime}$ etc. id, quod fit ex $A^{\prime},A^{\prime\prime}$ etc. si pro $a,b,c\mathinner{.\,.\,.}$
resp. scribitur $b,c,d\mathinner{.\,.\,.}$ atque pro $A,B,C\mathinner{.\,.\,.}$ resp. $B,C,D\mathinner{.\,.\,.}$; similiter designetur per $C^{\prime},C^{\prime\prime}$ etc. id quod fit ex $A^{\prime},A^{\prime\prime}$ etc., si pro $a,b,c\mathinner{.\,.\,.}$ resp. substituitur $c,d,e\mathinner{.\,.\,.}$ et pro $A,B,C\mathinner{.\,.\,.}$ resp. $C,D,E\mathinner{.\,.\,.}$ et sic porro. Tunc habebimus
\[
\begin{array}{lll}
A^{\prime}=\dfrac{A-B}{a-b},&B^{\prime}=\dfrac{B-C}{b-c},&C^{\prime}=\dfrac{C-D}{c-d}\ \mathinner{.\,.\,.}\\[5pt]
A^{\prime\prime}=\dfrac{A^{\prime}-B^{\prime}}{a-c},&B^{\prime\prime}=\dfrac{B^{\prime}-C^{\prime}}{b-d},&C^{\prime\prime}=\dfrac{C^{\prime}-D^{\prime}}{c-e}\ \mathinner{.\,.\,.}\\[5pt]
A^{\prime\prime\prime}=\dfrac{A^{\prime\prime}-B^{\prime\prime}}{a-d},&B^{\prime\prime\prime}=\dfrac{B^{\prime\prime}-C^{\prime\prime}}{b-e},&C^{\prime\prime\prime}=\dfrac{C^{\prime\prime}-D^{\prime\prime}}{c-f}\ \mathinner{.\,.\,.}\\
\text{etc.}&&
\end{array}
\]
atque
\[\begin{aligned}
T&=A+A^{\prime}(t-a)+A^{\prime\prime}(t-a)(t-b)\\&+A^{\prime\prime\prime}(t-a)(t-b)(t-c)+\mathinner{.\,.}
\end{aligned}\]
Multitudo quantitatum $A^{\prime},B^{\prime},C^{\prime}$ etc. hic computandarum erit $m-1$, multitudo
quantitatum $A^{\prime\prime},B^{\prime\prime},C^{\prime\prime}$ etc. erit $m-2$ et sic porro.
\InterpolationArticle{5}
Sequens quoque mutatio formulae art. 3 non sine fructu in usum vocari
poterit. Sit $\mathfrak{X}$ functio integra arbitraria indeterminatae $x$, neque tamen altioris
\SourceLeaf{284}
quam $m-1^{\mathrm{ti}}$ ordinis; atque $\mathfrak{A},\mathfrak{B},\mathfrak{C}.\mathfrak{D}\mathinner{.\,.\,.\,.}\mathfrak{T}$ eius valores pro $x=a,b,c,d\mathinner{.\,.\,.}t$
resp. Tunc per art. 1 erit
\[
\begin{aligned}
0={}&\frac{\mathfrak{A}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}(a-t)}\\
&{}+\frac{\mathfrak{B}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}(b-t)}\\
&{}+\frac{\mathfrak{C}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}(c-t)}\\
&{}+\frac{\mathfrak{D}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}(d-t)}\\
&{}+\text{etc.}\\
&{}+\frac{\mathfrak{T}}{(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}
\end{aligned}
\]
Hinc facile deducitur
\[
\begin{aligned}
T={}&\mathfrak{T}\\
&{}+\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}(A-\mathfrak{A})\\
&{}+\frac{(t-a)(t-c)(t-d)\mathinner{.\,.\,.}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}}(B-\mathfrak{B})\\
&{}+\frac{(t-a)(t-b)(t-d)\mathinner{.\,.\,.}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}}(C-\mathfrak{C})\\
&{}+\frac{(t-a)(t-b)(t-c)\mathinner{.\,.\,.}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}}(D-\mathfrak{D})\\
&{}+\text{etc.}
\end{aligned}
\]
Quodsi functio $\mathfrak{X}$ ita eligitur, ut valores functionis $X$ hi $A,B,C,D\mathinner{.\,.\,.}$ prope
per illam repraesententur, hoc lucramur, ut coëfficientes
$\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}$ etc.
per quantitates parvas multiplicandi sint. Potest etiam pro $\mathfrak{X}$ quantitas constans
assumi, e. g. una ex his $A,B,C,D\mathinner{.\,.\,.}$; in quo casu pars una e valore ipsius
$T$ excidet. Aut ita determinari potest $\mathfrak{X}$, ut duae pluresve harum quantitatum
per $\mathfrak{X}$ repraesententur, in quo casu totidem partes ex $T$ excident.
\InterpolationArticle{6}
Quae praecedunt, suppositioni innituntur, functionem $X$ ultra potestatem
$x^{m-1}$ non egredi, sive differentiam $m^{\mathrm{tam}}$ una cum superioribus evanescere, in
quo casu methodus interpolationis rigorose vera est. Si vero illa suppositio locum
non habet, interpolatio eo tantummodo tendit, ut loco functionis $X$ functio \textit{simplicissima} eruatur, per quam valoribus propositis $A,B,C,D\mathinner{.\,.\,.}$ satisfiat. Iam
ut errorem, qui a neglectis differentiis superioribus nascitur, diiudicare possimus,
\SourceLeaf{285}
sint termini in \(X\) post potestatem \(x^{m-1}\) hi \(\mu x^m+\nu x^{m+1}+\text{etc.}\) Erit itaque in art. 3
non \(W=0\), sed ut ex art. 1 sequitur, \(W=\mu+\nu(a+b+c+d+\mathinner{.\,.\,.}+t)+\text{etc.}\)
Hinc valori ipsius \(T\) illic tradito adhuc adiici debet
\[
(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}\times\{\mu+\nu(a+b+c+d+\mathinner{.\,.\,.}+t)+\text{etc.}\}
\]

\InterpolationArticle{7}
Casus in praxi maxime frequens est, ubi \(a,b,c,d\mathinner{.\,.\,.}\) progressionem arithmeticam constituunt. Ponendo intervallum \(=1\), ita ut sit \(b=a+1,\ c=a+2\)
etc., formula art. 4 fit
\[
\begin{aligned}
T={}&A\\
&+(t-1)(B-A)\\
&+(t-1)(t-2)\left(\frac{C-2B+A}{2}\right)\\
&+(t-1)(t-2)(t-3)\left(\frac{D-3C+3B-A}{6}\right)\\
&+\text{etc.}
\end{aligned}
\]
sive
\[\begin{aligned}
T&=A+A^{\prime}(t-1)+A^{\prime\prime}(t-1)(t-2)\\&+A^{\prime\prime\prime}(t-1)(t-2)(t-3)+\mathinner{.\,.}
\end{aligned}\]
ubi \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc. computantur per algorithmum sequentem
\[
\begin{array}{lll}
A^{\prime}=B-A,&B^{\prime}=C-B,&C^{\prime}=D-C\quad\text{etc.}\\
2A^{\prime\prime}=B^{\prime}-A^{\prime},&2B^{\prime\prime}=C^{\prime}-B^{\prime},&2C^{\prime\prime}=D^{\prime}-C^{\prime}\quad\text{etc.}\\
3A^{\prime\prime\prime}=B^{\prime\prime}-A^{\prime\prime},&3B^{\prime\prime\prime}=C^{\prime\prime}-B^{\prime\prime},&3C^{\prime\prime\prime}=D^{\prime\prime}-C^{\prime\prime}\quad\text{etc.}
\end{array}
\]
etc., quae formula cum vulgata interpolationis formula per differentias omnino
convenit.

\InterpolationArticle{8}
Si pro satis multis valoribus ipsius \(x\) in serie arithmetica progredientibus
\(a,a+1,a+2\mathinner{.\,.\,.}\) valores respondentes functionis \(X\) cogniti sunt, ut seriem \(m\)
valorum successivorum ipsius \(x\) ad libitum eligere liceat ad computum ipsius \(T\):
quaestio oritur, \emph{quosnam} valores ad hunc finem praeferre maxime praestet, siquidem plures quam \(m\) adhibere sive ultra differentiam \(m-1^{\mathrm{tam}}\) egredi nolimus?
\SourceLeaf{286}
Manifesto hoc ita est decidendum, ut error a differentia \(m^{\mathrm{ti}}\) ordinis oriundus fiat
quam minimus; hic vero error fit
\[
=(t-a)(t-a-1)(t-a-2)\mathinner{.\,.\,.\,.}(t-a-m+1)\frac{\Delta}{1.2.3\mathinner{.\,.\,.} m}
\]
si adhibentur termini ad \(x=a,a+1,a+2,\mathinner{.\,.\,.} a+m-1\) pertinentes, vel
\[
=(t-a-1)(t-a-2)(t-a-3)\mathinner{.\,.\,.\,.}(t-a-m)\frac{\Delta}{1.2.3\mathinner{.\,.\,.} m}
\]
si adhibentur termini ad \(x=a+1,a+2,a+3,\mathinner{.\,.\,.} a+m\) pertinentes, vel
\[
=(t-a+1)(t-a)(t-a-1)\mathinner{.\,.\,.}(t-a-m+2)\frac{\Delta}{1.2.3\mathinner{.\,.\,.\,.}m}
\]
si adhibentur termini ad \(x=a-1,a,a+1,\mathinner{.\,.\,.} a+m-2\) pertinentes, designando
per \(\Delta\) differentiam ordinis \(m^{\mathrm{ti}}\), quae siquidem ad differentias superiorum ordinum
non respicitur, hic tamquam constans considerari potest. Quodsi igitur \(m\) termini
ad \(x=a,a+1,a+2,\mathinner{.\,.\,.} a+m-1\) pertinentes maxime idonei sunt, ex illis
tribus expressionibus prima debet esse minima adeoque sine respectu signi \(t-a<\)
vel saltem non \(>t-a-m\), nec non \(t-a+1>\) vel saltem non \(<t-a-m+1\).
Ex conditione priore facile deducitur, \(t-a-m\) esse debere quantitatem negativam inter \(-\frac12m\) et \(-\infty\) sitam, unde \(t-a\) iacebit inter \(+\frac12m\) et \(-\infty\); ex
conditione posteriore autem erit \(t-a+1\) quantitas positiva atque inter \(\frac12m\) et
\(+\infty\) sita; quare \(t-a\) iacebit inter \(\frac12m-1\) et \(\frac12m\). Hinc sequitur, si \(m\) fuerit numerus par, valores ad interpolationem adhibendos ita eligendos esse, ut
prior semissis ab una parte, posterior ab altera termini quaesiti iaceant; si autem
\(m\) fuerit impar, termini ii sunt eligendi, quorum medius quaesito iaceat quam
proximus. Quoties in hoc casu \(t\) est exacte medius inter duos valores consecutivos ipsius \(x\), respectu erroris a neglecta differentia \(m^{\mathrm{ti}}\) ordinis generaliter loquendo nihil interest, sive terminus quaesito praecedens sive sequens pro medio
adhibendorum adoptetur.

\InterpolationArticle{9}
\emph{Exempla.} I. Invenire oporteat \(\log.\sin 24^{0}30^{\prime}\), si logarithmi sinuum per singulos gradus habentur, ita ut differentiae quartae et superiores negligantur. In
hoc itaque casu secundum praecepta art. praec. adhibebimus logarithmos sinuum
arcuum \(23^{0},24^{0},25^{0},26^{0}\), quibus per \(A,B,C,D\) designatis provenit per formulam art. 3 logarithmus quaesitus
\SourceLeaf{287}
\[
=-\frac{1}{16}A+\frac{9}{16}B+\frac{9}{16}C-\frac{1}{16}D
\]
cuius valor numericus ex
\[
\begin{aligned}
A&=9{,}5918780\\
B&=9{,}6093133\\
C&=9{,}6259483\\
D&=9{,}6418420
\end{aligned}
\]
eruitur \(9{,}6177271.5\); tabulae dant \(9{,}6177270\).

Quodsi hic loco \(\log.\sin 23^{0}\), logarithmum \(\sin 27^{0}=E=9{,}6570468\) adhibuissemus, formula
\[
+\frac{5}{16}B+\frac{15}{16}C-\frac{5}{16}D+\frac{1}{16}E
\]
dedisset \(9{,}6177267\,.\,375\).

Formula art. praec. pro hoc casu dat errorem ex neglecta differentia quarta
\(\Delta\) oriundum \(=\frac{3}{128}\Delta\), si \(A,B,C,D\), contra \(=-\frac{5}{128}\Delta\), si \(B,C,D\)\raisebox{-0.3ex}{:}\,\(E\) adhibentur; qui error valori calculato adiiciendus est. In exemplo nostro habetur
\(\Delta=-0{,}0000066\); correctio hinc calculata utrumque computum cum tabulis
conciliat.

II. Sit tempus novilunii 16 Junii 1806 e longitudinibus solis et lunae pro
singulis diebus computandum, ita ut differentiarum usque ad quartam incl. ratio
habeatur. Habentur in ephemeridibus Parisiensibus pro meridie vero loci sequentes

\begin{center}
\begin{tabular}{r@{\qquad}rrr@{\qquad}rrr}
&\multicolumn{3}{c}{longit. solis}&\multicolumn{3}{c}{longit. lunae}\\
1806 Junii 14&\(82^{0}\)&\(39^{\prime}\)&\(12^{\prime\prime}\)&\(53^{0}\)&\(19^{\prime}\)&\(15^{\prime\prime}\)\\
15&83&36&30&67&29&43\\
16&84&33&48&81&59&52\\
17&85&31&7&96&44&9\\
18&86&28&24&111&35&30
\end{tabular}
\end{center}

Sunt hic valores dati ipsius \(x\) differentiae inter longitudinem solis et lunae, valores respondentes ipsius \(X\) tempora, quae inde a meridie 16 Junii numerabuntur; quaeriturque valor ipsius \(X\) valori \(x=0\) respondens. Fit igitur
\SourceLeaf{288}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-29^{0}&19^{\prime}&57^{\prime\prime}&=&-105596^{\prime\prime}&A&=&-2\\
b&=&-16&6&47&=&-58007&B&=&-1\\
c&=&-2&33&56&=&-9236&C&=&0\\
d&=&+11&13&2&=&+40382&D&=&+1\\
e&=&+25&7&6&=&+90426&E&=&+2\\
t&=&0&&&&&&&
\end{array}
\]
Hinc computatur
\[
\begin{aligned}
\frac{(t-b)(t-c)(t-d)(t-e)}{(a-b)(a-c)(a-d)(a-e)}&=+0{,}0149084\\[5pt]
\frac{(t-a)(t-c)(t-d)(t-e)}{(b-a)(b-c)(b-d)(b-e)}&=-0{,}1050660\\[5pt]
\frac{(t-a)(t-b)(t-d)(t-e)}{(c-a)(c-b)(c-d)(c-e)}&=+0{,}9624567\\[5pt]
\frac{(t-a)(t-b)(t-c)(t-e)}{(d-a)(d-b)(d-c)(d-e)}&=+0{,}1434435\\[5pt]
\frac{(t-a)(t-b)(t-c)(t-d)}{(e-a)(e-b)(e-c)(e-d)}&=-0{,}0157429
\end{aligned}
\]
His coëfficientibus\HistoricalNote{23} per \(-2,-1,0,1,2\) resp. multiplicatis, productorum summa
fit \(=+0{,}1872069\); quare novilunium erit 16 Junii, \(4^{\mathrm h}29^{\prime}34^{\prime\prime}7\) temp. ver.
Paris. sive \(4^{\mathrm h}29^{\prime}41^{\prime\prime}4\) temp. med.; Connaissance des tems habet \(4^{\mathrm h}27^{\prime}42^{\prime\prime}\).

\InterpolationArticle{10}
Sit \(X\) functio arcus indeterminati \(x\) huius formae
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos 2x+\alpha^{\prime\prime\prime}\cos 3x+\text{etc.}\\
&\quad+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\text{etc.}
\end{aligned}
\]
quae non excurrat in infinitum, sed cum \(\cos mx\) et \(\sin mx\) abrumpatur, ita
ut multitudo coëfficientium (incognitorum) sit \(2m+1\). Pro totidem valoribus diversis ipsius \(x\), puta \(a,b,c,d\) etc. dati sint valores respondentes functionis \(X\),
puta \(A,B,C,D\mathinner{.\,.\,.}\) (Ceterum valores ipsius \(x\), quorum differentia est peripheria integra sive eius multiplum, manifesto hic pro diversis haberi nequeunt). Ex
his datis quaeritur formula pro valore \(T\), quem functio \(X\) pro quocunque alio
valore ipsius \(x\), puta \(t\) nanciscitur. Habentur itaque \(2m+2\) aequationes
\SourceLeaf{289}
\[
\begin{aligned}
A&=\alpha+\alpha^{\prime}\cos a+\alpha^{\prime\prime}\cos 2a+\alpha^{\prime\prime\prime}\cos 3a+\text{etc.}\\
 &\quad+\beta^{\prime}\sin a+\beta^{\prime\prime}\sin 2a+\beta^{\prime\prime\prime}\sin 3a+\text{etc.}\\
B&=\alpha+\alpha^{\prime}\cos b+\alpha^{\prime\prime}\cos 2b+\alpha^{\prime\prime\prime}\cos 3b+\text{etc.}\\
 &\quad+\beta^{\prime}\sin b+\beta^{\prime\prime}\sin 2b+\beta^{\prime\prime\prime}\sin 3b+\text{etc.}\\
C&=\alpha+\alpha^{\prime}\cos c+\alpha^{\prime\prime}\cos 2c+\alpha^{\prime\prime\prime}\cos 3c+\text{etc.}\\
 &\quad+\beta^{\prime}\sin c+\beta^{\prime\prime}\sin 2c+\beta^{\prime\prime\prime}\sin 3c+\text{etc.}\\
D&=\alpha+\alpha^{\prime}\cos d+\alpha^{\prime\prime}\cos 2d+\alpha^{\prime\prime\prime}\cos 3d+\text{etc.}\\
 &\quad+\beta^{\prime}\sin d+\beta^{\prime\prime}\sin 2d+\beta^{\prime\prime\prime}\sin 3d+\text{etc.}\\
 &\text{etc.}\\
T&=\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos 2t+\alpha^{\prime\prime\prime}\cos 3t+\text{etc.}\\
 &\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin 2t+\beta^{\prime\prime\prime}\sin 3t+\text{etc.}
\end{aligned}
\]
Multiplicando has aequationes resp. per
\[
\begin{gathered}
\frac{1}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[6pt]
\frac{1}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[6pt]
\frac{1}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[6pt]
\frac{1}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
\text{etc.}\\[6pt]
\frac{1}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}}
\end{gathered}
\]
addendoque producta prodeat
\[
\begin{aligned}
&\frac{A}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[6pt]
+{}&\frac{B}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[6pt]
+{}&\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[6pt]
+{}&\frac{D}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
+{}&\text{etc.}\\[6pt]
+{}&\frac{T}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}=W
\end{aligned}
\]
\SourceLeaf{290}
Tunc ex art. 2, ubi $m$ idem erat, quod hic est $2m+2$, adeoque casus secundus locum habet, fit $W=0$; quamobrem multiplicando per
\[
\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}
\]
prodit
\[
\begin{aligned}
T={}&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}}A\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}}B\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}}C\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}}D\\[5pt]
&+\text{etc.}
\end{aligned}
\]
Quum haec formula indefinite pro valore quocunque ipsius $t$ locum habeat, manifestum est, si producta sinuum in numeratoribus in cosinus sinusque arcuum
multiplicium evolvantur, id quod provenit cum
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\alpha^{\prime\prime\prime}\cos3t+\text{etc.}\\
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\beta^{\prime\prime\prime}\sin3t+\text{etc.}
\end{aligned}
\]
\emph{identicum} esse debere, unde coëfficientes $\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ etc. innotescent. Ceterum formula pro $T$, ut hic exhibita est, ita est comparata, ut sponte et sine calculo pateat, substitutis pro $t$ resp. $a,b,c,d$ etc. valoribus propositis $A,B,C,D$
etc. probe satisfieri.

\InterpolationArticle{11}

Si multitudo valorum datorum $A,B,C,D$ etc. unitate minor esset, quam
supposuimus, puta $=2m$, hi non sufficient ad determinationem $2m+1$ coëfficientium incognitorum, nisi inter eos relatio aliqua cognita fuerit. In hoc itaque casu expressio generalis pro $T$ aliter exhiberi nequit, nisi ita, ut constantem incognitam implicet. Ratiocinia art. praec. hic adhiberi non possunt, quoniam summatio $W=0$, ex art. 2 petita, suppositioni innixa est, multitudinem
quantitatum $A,B\mathinner{.\,.\,.}T$ esse parem. Formula quidem in art. praec. pro $T$ inventa valoribus $A,B$ etc. generaliter satisfacit, sive horum multitudo par sit
sive impar: sed levi attentione perspicitur, ex evolutione productorum e sinubus
prodire, in nostro casu, expressionem propositae non similem, sed huius formae
\SourceLeaf{291}
\[
\begin{aligned}
&\mathfrak{A}\cos\tfrac12t+\mathfrak{A}^{\prime}\cos\tfrac32t+\mathfrak{A}^{\prime\prime}\cos\tfrac52t+\text{etc.}\\
&\quad+\mathfrak{B}\sin\tfrac12t+\mathfrak{B}^{\prime}\sin\tfrac32t+\mathfrak{B}^{\prime\prime}\sin\tfrac52t+\text{etc.}
\end{aligned}
\]
Quamobrem pro hoc casu viam aliam ingredi oportebit.

Multiplicetur $X$ per $\cos(\tfrac12x+k)$, proditque, si termini ultimi in $X$ statuuntur $\alpha^m\cos mx+\beta^m\sin mx$
\[
\begin{aligned}
&\alpha\cos(\tfrac12x+k)+\tfrac12\alpha^{\prime}\cos(\tfrac32x+k)\\&\qquad+\tfrac12\alpha^{\prime\prime}\cos(\tfrac52x+k)+\mathinner{.\,.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\alpha^m\cos((m+\tfrac12)x+k)\\
&+\tfrac12\alpha^{\prime}\cos(\tfrac12x-k)+\tfrac12\alpha^{\prime\prime}\cos(\tfrac32x-k)\\&\qquad+\tfrac12\alpha^{\prime\prime\prime}\cos(\tfrac52x-k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\alpha^m\cos((m-\tfrac12)x-k)\\
&\hspace{2em}+\tfrac12\beta^{\prime}\sin(\tfrac32x+k)+\tfrac12\beta^{\prime\prime}\sin(\tfrac52x+k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\beta^m\sin((m+\tfrac12)x+k)\\
&+\tfrac12\beta^{\prime}\sin(\tfrac12x-k)+\tfrac12\beta^{\prime\prime}\sin(\tfrac32x-k)\\&\qquad+\tfrac12\beta^{\prime\prime\prime}\sin(\tfrac52x-k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\beta^m\sin((m-\tfrac12)x-k)
\end{aligned}
\]
Iam si in hac expressione pro $x$ successive substituitur $a,b,c,d\mathinner{.\,.\,.\,.}t$, quod
inde provenit resp. per
\[
\begin{aligned}
&\frac{1}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
&\text{etc.}\\[1ex]
&\frac{1}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
\end{aligned}
\]
multiplicatur, productorumque aggregatum $=W$ ponitur: ex iis, quae in art. 2,
(in casu priori, ubi $m$ idem erat, quod hic est $2m+1$) tradidimus, facile sequitur, haberi
\[
\begin{aligned}
W={}&\tfrac12(2i)^{2m}\alpha^m\cos(\tfrac12(a+b+c+d+\mathinner{.\,.\,.}+t)+k)\\
&+\tfrac12(2i)^{2m}\beta^m\sin(\tfrac12(a+b+c+d+\mathinner{.\,.\,.}+t)+k)
\end{aligned}
\]
Ex altera vero parte erit
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{292}
\[
\begin{aligned}
W={}&\frac{A\cos(\tfrac12a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[5pt]
&+\frac{B\cos(\tfrac12b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[5pt]
&+\frac{C\cos(\tfrac12c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[5pt]
&+\frac{D\cos(\tfrac12d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\[5pt]
&+\text{etc.}\\[5pt]
&+\frac{T\cos(\tfrac12t+k)}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
\end{aligned}
\]
Quodsi iam quantitatem $k$, quae prorsus arbitraria est, $=-\tfrac12t$ ponimus,
summam autem $a+b+c+d+\mathinner{.\,.\,.}=s$ (exclusa $t$), prodit, multiplicando per
$\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}$
\[
\begin{aligned}
T={}&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}}A\cos\tfrac12(t-a)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}}B\cos\tfrac12(t-b)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}}C\cos\tfrac12(t-c)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}}D\cos\tfrac12(t-d)\\[5pt]
&+\text{etc.}\\[5pt]
&+2^{2m-1}i^{2m}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}\\[5pt]
&\qquad\times\{\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s\}
\end{aligned}
\]
Circa hanc formulam quasdam adhuc annotationes adiicimus

I. Est $i^{2m}=+1$, vel $-1$, prout $m$ par est vel impar.

II. Quum formula indefinite pro quovis valore ipsius $t$ valeat, necessario,
evolutis sinuum productis in sinus et cosinus arcuum multiplicium, cum formula
pro $X$, si pro $x$ scribitur $t$, identica erit, i. e. cum
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\text{etc.}\\[5pt]
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\text{etc.}
\end{aligned}
\]
III. Determinantur itaque omnes coëfficientes $\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ etc. per quantitates cognitas, atque unicam incognitam
$\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s$, quamobrem, si
qua inter illos relatio insuper datur, omnes ex asse facile poterunt assignari.
\par\SourceLeaf{293}
IV. Quodsi autem tantummodo expressio eiusdem formae ut
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\text{etc.}\\[5pt]
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\text{etc.}
\end{aligned}
\]
quaeritur (sive cum hac identica sit, sive non), per quam valores propositi
$A,B,C,D$ etc. repraesententur, si pro $t$ resp. $a,b,c,d$ etc. substituitur: quantitas
$\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s$ ex incognita \emph{arbitraria} evadit, quam si placet etiam $=0$
statuere licebit; reveraque formula nostra pro $T$ ita comparata est, ut absque
calculo sponte pateat, hacce eam proprietate praeditam esse.

\InterpolationArticle{12}
Operae pretium erit, transformationem ei analogam, quam in art. 4 explicavimus,
etiam ad formulas art. 10 et art. praec., si ibi $\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s=0$
ponitur, applicare, quo pacto hos duos casus diversos sub formula unica comprehendere licebit.
Crescat itaque multitudo quantitatum $a,b,c,d\mathinner{.\,.\,.}$ successive
ab una $a$, ad duas $a,b$, deinde ad tres $a,b,c$ etc.; evolvatur alternis vicibus
per artt. 10 et 11 valor, quem $t$ pro singulis his suppositionibus nanciscitur, tandem
quisque valor a proxime sequente subtrahatur, sequenti modo:
\[
\begin{aligned}
&A\\[5pt]
&\frac{\sin\tfrac12(t-b)}{\sin\tfrac12(a-b)}A\cos\tfrac12(t-a)\\[5pt]
&+\frac{\sin\tfrac12(t-a)}{\sin\tfrac12(b-a)}B\cos\tfrac12(t-b)\\[5pt]
&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}A\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}B\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}C\\[5pt]
&\text{etc.}
\end{aligned}
\]
Hic differentia inter valorem primum et secundum fit
\[
=\sin\tfrac12(t-a)\cos\tfrac12(t-b)
\left\{\frac{A}{\sin\tfrac12(a-b)}+\frac{B}{\sin\tfrac12(b-a)}\right\}
\]
Differentia inter valorem secundum et tertium
\[
\begin{aligned}
={}&\sin\tfrac12(t-a)\sin\tfrac12(t-b)\left\{
\frac{A\cos\tfrac12(a-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}\right.\\[5pt]&\qquad\left.
+\frac{B\cos\tfrac12(b-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}\right.\\[5pt]&\qquad\left.
+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}\right\}
\end{aligned}
\]
Quae operatio si ultra continuatur, facile emergit lex generalis. Scilicet statuendo
\SourceLeaf{294}
\[
\begin{aligned}
A^{\prime}={}&\frac{A}{\sin\tfrac12(a-b)}+\frac{B}{\sin\tfrac12(b-a)}\\[5pt]
A^{\prime\prime}={}&\frac{A\cos\tfrac12(a-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}\\[5pt]
&+\frac{B\cos\tfrac12(b-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}\\[5pt]
&+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}\\[5pt]
A^{\prime\prime\prime}={}&\frac{A}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)}\\[5pt]
&+\frac{B}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)}\\[5pt]
&+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)}\\[5pt]
&+\frac{D}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)}\\[5pt]
\end{aligned}\]
\[\begin{aligned}
A^{\prime\prime\prime\prime}={}&\frac{A\cos\tfrac12(a-e)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\sin\tfrac12(a-e)}\\[5pt]
&+\frac{B\cos\tfrac12(b-e)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\sin\tfrac12(b-e)}\\[5pt]
&+\frac{C\cos\tfrac12(c-e)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\sin\tfrac12(c-e)}\\[5pt]
&+\frac{D\cos\tfrac12(d-e)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\sin\tfrac12(d-e)}\\[5pt]
&+\frac{E}{\sin\tfrac12(e-a)\sin\tfrac12(e-b)\sin\tfrac12(e-c)\sin\tfrac12(e-d)}
\end{aligned}
\]
etc. fiet
\[
\begin{aligned}
T={}&A+A^{\prime}\sin\tfrac12(t-a)\cos\tfrac12(t-b)\\[5pt]
&+A^{\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\\[5pt]
&+A^{\prime\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\cos\tfrac12(t-d)\\[5pt]
&+A^{\prime\prime\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\\[5pt]
&+A^{\mathrm{V}}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\\[5pt]&\qquad \sin\tfrac12(t-d)\sin\tfrac12(t-e)\cos\tfrac12(t-f)\\[5pt]
&+A^{\mathrm{VI}}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\\[5pt]&\qquad \sin\tfrac12(t-d)\sin\tfrac12(t-e)\sin\tfrac12(t-f)\\[5pt]
&+\text{etc.}
\end{aligned}
\]
quae progressio ad totidem terminos continuanda est, quot valores functionis $X$
dati sunt.

Coëfficientes $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime},A^{\prime\prime\prime\prime}$ etc. etiam per algorithmum sequentem computari possunt.
Designetur per $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime},B^{\prime\prime\prime\prime}$ etc. id quod illi resp. fiunt, si
\[
a,\quad A,\quad b,\quad B,\quad c,\quad C,\quad d,\quad D\quad\text{etc.}
\]
resp. mutantur in
\[
b,\quad B,\quad c,\quad C,\quad d,\quad D,\quad e,\quad E\quad\text{etc.}
\]
Porro transeant
\[\begin{gathered}
A^{\prime},A^{\prime\prime},A^{\prime\prime\prime},A^{\prime\prime\prime\prime}\text{ etc.}\quad\text{in}\quad C^{\prime},C^{\prime\prime},C^{\prime\prime\prime},C^{\prime\prime\prime\prime}\text{ etc.}\quad
\\[5pt]\text{vel in}\quad D^{\prime},D^{\prime\prime},D^{\prime\prime\prime},D^{\prime\prime\prime\prime}\text{ etc. etc.}
\end{gathered}\]
si
\SourceLeaf{295}
\[
a,\ A,\ b,\ B,\ c,\ C,\ d,\ D\quad\text{etc.}
\]
resp. mutantur in
\[
c,\ C,\ d,\ D,\ e,\ E,\ f,\ F\quad\text{etc.}
\]
vel in
\[
d,\ D,\ e,\ E,\ f,\ F,\ g,\ G\quad\text{etc.}
\]
\hspace*{2em}etc.

Tunc erit
\[\begin{gathered}
A^{\prime}=\frac{A-B}{\sin\tfrac12(a-b)},\\[5pt]
B^{\prime}=\frac{B-C}{\sin\tfrac12(b-c)},\\[5pt]
C^{\prime}=\frac{C-D}{\sin\tfrac12(c-d)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime}=\frac{A^{\prime}\cos\tfrac12(a-c)-B^{\prime}}{\sin\tfrac12(a-c)},\\[5pt]
B^{\prime\prime}=\frac{B^{\prime}\cos\tfrac12(b-d)-C^{\prime}}{\sin\tfrac12(b-d)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime\prime}=\frac{A^{\prime\prime}\cos\tfrac12(a-c)+A^{\prime}\sin\tfrac12(a-c)-B^{\prime\prime}}{\sin\tfrac12(a-d)},\\[5pt]
B^{\prime\prime\prime}=\frac{B^{\prime\prime}\cos\tfrac12(b-d)+B^{\prime}\sin\tfrac12(b-d)-C^{\prime\prime}}{\sin\tfrac12(b-e)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime\prime\prime}=\frac{A^{\prime\prime\prime}\cos\tfrac12(a-e)-B^{\prime\prime\prime}}{\sin\tfrac12(a-e)},\\[5pt]
B^{\prime\prime\prime\prime}=\frac{B^{\prime\prime\prime}\cos\tfrac12(b-f)-C^{\prime\prime\prime}}{\sin\tfrac12(b-f)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\mathrm{V}}=\frac{A^{\prime\prime\prime\prime}\cos\tfrac12(a-e)+A^{\prime\prime\prime}\sin\tfrac12(a-e)-B^{\prime\prime\prime\prime}}{\sin\tfrac12(a-f)},\\[5pt]
B^{\mathrm{V}}=\frac{B^{\prime\prime\prime\prime}\cos\tfrac12(b-f)+B^{\prime\prime\prime}\sin\tfrac12(b-f)-C^{\prime\prime\prime\prime}}{\sin\tfrac12(b-g)}\quad\text{etc.}
\end{gathered}\]
\[
A^{\mathrm{VI}}=\frac{A^{\mathrm{V}}\cos\tfrac12(a-g)-B^{\mathrm{V}}}{\sin\tfrac12(a-g)},\qquad
B^{\mathrm{VI}}=\frac{B^{\mathrm{V}}\cos\tfrac12(b-h)-C^{\mathrm{V}}}{\sin\tfrac12(a-h)}\quad\text{etc.}
\]
etc.

Lex formationis hic satis obvia est, si modo observetur, numeratores in valoribus pro $A^{\prime\prime}$, $A^{\prime\prime\prime}$, $A^{\prime\prime\prime\prime}$, $A^{\mathrm{V}}$, $A^{\mathrm{VI}}$ etc. (valor pro $A^{\prime}$ ab hac regula excipiendus est) alternis vicibus e duabus vel tribus partibus constare.

\InterpolationArticle{13}
\textsc{Theorema.}\quad\textit{Si $X$ est functio arcus $x$ formae $(F)$}
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos 2x+\alpha^{\prime\prime\prime}\cos 3x+\text{etc.}\\[5pt]
&\phantom{\alpha}+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\text{etc.}
\end{aligned}
\]
\textit{vel huius formae $(G)$}
\[
\begin{aligned}
&\gamma\cos\tfrac12x+\gamma^{\prime}\cos\tfrac32x+\gamma^{\prime\prime}\cos\tfrac52x+\text{etc.}\\[5pt]
&+\delta\sin\tfrac12x+\delta^{\prime}\sin\tfrac32x+\delta^{\prime\prime}\sin\tfrac52x+\text{etc.}
\end{aligned}
\]
\textit{positoque $x=a$, valor functionis $X$ fit $=0$: erit $X$ divisibilis per $\sin\tfrac12(x-a)$, quotiensque in casu priore formae $G$, in posteriore formae $F$.}

\textit{Demonstratio.\quad Casus prior.}\quad Si in functione $X$ pro quavis parte $\cos nx$ substituitur $\cos nx-\cos na$, pro quavis parte $\sin nx$ autem $\sin nx-\sin na$,
\SourceLeaf{296}
denique pro $\alpha$, $\alpha-\alpha$ sive $0$, manifestum est, partes determinatas hoc modo adiunctas, mutuo se tollere adeoque functionem $X$ hoc modo non variari. Singulae vero partes ipsius $X$ nunc per $\sin\tfrac12(x-a)$ divisibiles erunt, puta
\[
\begin{aligned}
\frac{\cos nx-\cos na}{\sin\tfrac12(x-a)}
&=-2\sin((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{-}\text{etc.}\\[5pt]
&\phantom{=}{-}2\sin((\tfrac12x+(n-\tfrac12)a)
\end{aligned}
\]
\[
\begin{aligned}
\frac{\sin nx-\sin na}{\sin\tfrac12(x-a)}
&=+2\cos((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac52)x-\tfrac52a)\\[5pt]
&\phantom{=}{+}\text{etc.}\\[5pt]
&\phantom{=}{+}2\cos(\tfrac12x+(n-\tfrac12)a)
\end{aligned}
\]
Uterque coëfficiens manifesto ad formam $G$ reduci potest, quamobrem etiam tota $X$ per $\sin\tfrac12(x-a)$ divisibilis, quotiensque ad formam $G$ reducibilis est. Q.~E.~D.

\textit{Casus posterior.}\quad Si in functione $X$ pro quavis parte $\cos nx$ (designante iam $n$ non ut ante integrum, sed integri imparis semissem) substituitur $\cos nx-\cos\tfrac12(x-a)\cos na$, pro quavis parte $\sin nx$ autem $\sin nx-\cos\tfrac12(x-a)\sin na$, manifestum est, partes, quae hoc modo functioni $X$ accedunt, mutuo se tollere, adeoque $X$ non variari. Singulae autem partes ipsius $X$ nunc per $\sin\tfrac12(x-a)$ divisibiles erunt, puta
\[
\begin{aligned}
\frac{\cos nx-\cos\tfrac12(x-a)\cos na}{\sin\tfrac12(x-a)}\qquad\\[5pt]&=-2\sin((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{-}\text{etc.}\\[5pt]
&\phantom{=}{-}2\sin(x+(n-1)a)\\[5pt]
&\phantom{=}{-}\sin na
\end{aligned}
\]
\[
\begin{aligned}
\frac{\sin nx-\cos\tfrac12(x-a)\sin na}{\sin\tfrac12(x-a)}\qquad\\[5pt]&=+2\cos((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{+}\text{etc.}\\[5pt]
&\phantom{=}{+}2\cos(x+(n-1)a)\\[5pt]
&\phantom{=}{+}\cos na
\end{aligned}
\]
\SourceLeaf{297}
ut per multiplicationem facile confirmatur. Uterque quotiens est formae $F$. Quamobrem functio tota $X$ per $\sin\tfrac12(x-a)$ divisibilis, quotiensque ad formam $F$ reducibilis erit. Q.~E.~D.

\InterpolationArticle{14}
\textsc{Theorema.}\quad\textit{Si functio $X$ formae $F$ vel $G$ pro pluribus valoribus diversis\HistoricalNote{24} ipsius $x$, puta $a$, $b$, $c$, $d$ etc. fit $=0$, per productum}
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\,.
\]
\textit{divisibilis, quotiensque vel eiusdem formae erit ut $X$ vel diversae, prout multitudo valorum $a$, $b$, $c$, $d$ $.\,.\,.\,.$ par est vel impar.}

\textit{Demonstr.}\quad Ponatur $X=X^{\prime}\sin\tfrac12(x-a)$, sitque $M$ valor ipsius $X^{\prime}$ pro $x=b$. Hinc $M\sin\tfrac12(b-a)$ erit valor ipsius $X$ pro $x=b$, qui quum esse debeat $=0$, necessario erit $M=0$. Quare $X^{\prime}$ divisibilis erit per $\sin\tfrac12(x-b)$ et simili ratione quotiens hinc oriundus per $\sin\tfrac12(x-c)$, et sic porro. Quare $X$ divisibilis erit per productum
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\quad\text{Q.~E.~D.}
\]
Altera theorematis pars tam obvia est, ut demonstratione opus non sit.

Ceterum aeque obvium est theorema inversum, si $X$ per productum
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\,.
\]
divisibilis sit, ipsius valorem fieri $=0$, si ipsi $x$ aliquis valorum $a$, $b$, $c$, $d$ etc. tribuatur.

\InterpolationArticle{15}
Ex theoremate praec. sequitur, si functionis $X$, formae $F$, valores pro $x=a$, $b$, $c$, $d$ etc. resp. sint $A$, $B$, $C$, $D$ etc., quamvis aliam similem functionem arcus $x$, quae iisdem valoribus satisfaciat, sub formula $X+PY$ contentam esse debere, ubi per $P$ designamus productum
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\quad\text{etc.}
\]
per $Y$ autem functionem indefinitam arcus $x$, quae sit vel formae $F$ vel formae
\SourceLeaf{298}
\(G\), prout multitudo valorum \(a,b,c,d\) etc., quam per \(\mu\) designabimus, par est vel impar. Iam observamus:

I. In artt. 10, 11, 12 eruere docuimus functionem \(X\) ordinis \(m^{\mathrm{ti}}\) (i.e. ultra \(\cos mx\) et \(\sin mx\) non progredientem), quae \(\mu\) valoribus propositis \(A,B,C,D\) etc. satisfaciat, ita ut \(m\) sit \(=\frac{1}{2}\mu-\frac{1}{2}\), vel \(\frac{1}{2}\mu\), prout \(\mu\) impar est vel par. Productum \(P\) manifesto est ordinis \({\frac{1}{2}\mu}^{\mathrm{ti}}\). Quando itaque \(\mu\) impar est, adeoque \(Y\) vel ordinis \({\frac{1}{2}}^{\mathrm{ti}}\) vel altioris, erit \(PY\) ordinis ad minimum \({\frac{1}{2}\mu+\frac{1}{2}}^{\mathrm{ti}}\) adeoque ordinis altioris quam \(X\), unde colligitur, functiones alias quam \(X\), quae iisdem valoribus propositis satisfaciant, non dari, nisi ordinis altioris. Quando vero \(\mu\) est par, \(PY\) tunc tantummodo fit ordinis \({\frac{1}{2}\mu}^{\mathrm{ti}}\), si pro \(Y\) accipitur quantitas definita; quare in hoc casu infinite multae quidem functiones similis formae et ordinis ut \(X\) dantur, quae iisdem valoribus satisfaciunt, omnes autem sub forma \(X+hP\) comprehensae erunt, designante \(h\) quantitatem definitam. Eaedem conclusiones ex methodo, per quam in artt. 10, 11 functionem \(X\) derivavimus, sponte sequuntur.

II. Vice versa autem, si quae functio \(X^{\prime}\) aliunde innotuisset, quae omnibus quidem valoribus propositis \(A,B,C,D\) etc. satisfacit, sed ad altiorem quam opus est ordinem ascendit, functionem \(Y\) ita determinare licebit, ut \(X^{\prime}+PY\) ad ordinem \({\frac{1}{2}\mu-\frac{1}{2}}^{\mathrm{tum}}\) vel \({\frac{1}{2}\mu}^{\mathrm{tum}}\) (prout \(\mu\) impar est vel par) deprimatur. Sint termini summi in \(X^{\prime}\), \(K\cos nx+L\sin nx\); in \(P\), \(k\cos\frac{1}{2}\mu x+l\sin\frac{1}{2}\mu x\), accipianturque pro terminis summis in \(Y\) hi
\[
\rho=-\frac{2(Kk+Ll)}{kk+ll}\cos(n-\tfrac{1}{2}\mu)x
     +\frac{2(Kl-Lk)}{kk+ll}\sin(n-\tfrac{1}{2}\mu)x
\]
Hinc calculo facto invenietur, coëfficientes ipsorum \(\cos nx\) et \(\sin nx\) in \(X^{\prime}+PY\) fieri \(=0\), siquidem fuerit \(n>\frac{1}{2}\mu\); similique modo ex terminis summis functionis evolutae \(X^{\prime}+P\rho\) (qui erunt ordinis \({n-1}^{\mathrm{ti}}\)) definientur termini proxime inferiores in \(Y\) (ordinis \({n-\frac{1}{2}\mu-1}^{\mathrm{ti}}\)). Haec operatio eousque repetenda erit, donec \(X^{\prime}+PY\) depressa sit ad ordinem non altiorem quam \(\frac{1}{2}\mu\), adeoque ad ordinem \({\frac{1}{2}\mu-\frac{1}{2}}^{\mathrm{tum}}\), quando \(\mu\) impar est, ad ordinem \({\frac{1}{2}\mu}^{\mathrm{tum}}\), quando \(\mu\) par est. Ulterius hanc depressionem non patere, nullo negotio perspicitur.

III. In casu itaque priore (quando \(\mu\) impar est) hoc modo necessario ad eandem functionem \(X\) perveniemus, quam per methodum supra traditam e valoribus datis \(A,B,C,D\) etc. eruissemus. In casu posteriore autem methodus modo exposita suppeditat functionem, quae quidem eiusdem ordinis erit, cuius est functio, per methodum art. 12, sive per methodum art. 11, si terminus ultimus
\SourceLeaf{299}
\(=0\) ponitur, oriunda, attamen ab hac diversa esse potest. Sit functio illa \(X^{\prime\prime}\), haec \(X^{\prime\prime\prime}\); adeoque \(X^{\prime\prime\prime}=X^{\prime\prime}+hP\), designante \(h\) quantitatem definitam. Ponamus terminos summos in \(X^{\prime\prime}\) esse \(K^{\prime}\cos\frac{1}{2}\mu x+L^{\prime}\sin\frac{1}{2}\mu x\); in \(X^{\prime\prime\prime}\) autem \(K^{\prime\prime}\cos\frac{1}{2}\mu x+L^{\prime\prime}\sin\frac{1}{2}\mu x\), ita ut sit \(K^{\prime\prime}=K^{\prime}+hk\), \(L^{\prime\prime}=L^{\prime}+hl\). Iam non difficile est, ex art. 11 vel ex art. 12 demonstrare, si aggregatum \(a+b+c+d+\text{etc.}\) designetur per \(s\), esse \(K^{\prime\prime}\cos\frac{1}{2}s+L^{\prime\prime}\sin\frac{1}{2}s=0\), unde deducitur
\[
\begin{aligned}
h&=-\frac{K^{\prime}\cos\frac{1}{2}s+L^{\prime}\sin\frac{1}{2}s}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\\[5pt]
K^{\prime\prime}&=\phantom{-}\frac{K^{\prime}l-L^{\prime}k}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\sin\tfrac{1}{2}s\\[5pt]
L^{\prime\prime}&=-\frac{K^{\prime}l-L^{\prime}k}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\cos\tfrac{1}{2}s
\end{aligned}
\]
Haud difficilius demonstratur, esse
\[
k=\pm\frac{\cos\frac{1}{2}s}{2^{\mu-1}},\quad
l=\pm\frac{\sin\frac{1}{2}s}{2^{\mu-1}}
\]
ubi signum superius valet, quando \(\frac{1}{2}\mu\) est par, inferius, quando est impar. Quare in valoribus modo traditis pro \(K^{\prime\prime}\) et \(L^{\prime\prime}\) denominator fit \(=\pm\frac{1}{2^{\mu-1}}\) adeoque
\[
\begin{aligned}
K^{\prime\prime}&=\phantom{-}(K^{\prime}\sin\tfrac{1}{2}s-L^{\prime}\cos\tfrac{1}{2}s)\sin\tfrac{1}{2}s\\[5pt]
L^{\prime\prime}&=-(K^{\prime}\sin\tfrac{1}{2}s-L^{\prime}\cos\tfrac{1}{2}s)\cos\tfrac{1}{2}s
\end{aligned}
\]

\InterpolationArticle{16}

Hactenus tales functiones consideravimus, in quibus tum cosinus tum sinus adsunt: saepissime vero aut hi aut illi absunt, quae functionum genera seorsim tractare conveniet. Utrumque quidem casum ad casum generalem hucusque consideratum reducere liceret; attamen etiam magis e re esse videtur, hanc disquisitionem ad problema art. 3 reducere.

\textit{Primo}, si constat, omnes coëfficientes \(\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}\) etc. in functione \(X\) (art. 10) esse \(=0\), multitudo incognitarum ad \(m+1\) diminuitur, et proin pro tot valoribus diversis ipsius \(x\) valores respondentes functionis \(X\) novisse sufficit. Quoniam vero in hoc casu valor functionis \(X\) non mutatur, si pro \(x\) substituitur \(-x\), manifestum est, non solum tales valores ipsius \(x\), quorum differentia peripheriae vel multiplo peripheriae aequalis est, sed tales quoque, quorum summa est \(0\) vel peripheriae vel multiplo peripheriae aequalis, pro diversis non esse habendos. Aut generaliter, ut duos valores ipsius \(x\) pro diversis habere liceat, cosinus inaequa\SourceLeaf{300}%
les habere debent. Quibus ita intellectis sint \(m+1\) valores dati functionis \(X\)
hi \(A, B, C, D\) etc., valoribus ipsius \(x\) his \(a, b, c, d\) etc. respondentes, quaeriturque expressio generalis pro valore \(T\), quem functio pro \(x=0\) adipiscitur.
Quum functionem \(X\) in casu nostro etiam sub formam
\[
\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}(\cos x)^2+\gamma^{\prime\prime\prime}(\cos x)^3+\text{etc.}+\gamma^m(\cos x)^m
\]
reducere liceat, habebimus per art. 3
\[
\begin{aligned}
T={}&\frac{(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\mathinner{.\,.\,.}}\,A\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos b-\cos a)(\cos b-\cos c)(\cos b-\cos d)\mathinner{.\,.\,.}}\,B\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos c-\cos a)(\cos c-\cos b)(\cos c-\cos d)\mathinner{.\,.\,.}}\,C\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)\mathinner{.\,.\,.}}{(\cos d-\cos a)(\cos d-\cos b)(\cos d-\cos c)\mathinner{.\,.\,.}}\,D\\[5pt]
&+\text{etc.}
\end{aligned}
\]

\textit{Secundo}, si omnes coëfficientes \(\alpha,\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}\) etc. evanescunt, multitudo incognitarum erit \(m\), sufficitque adeo, valores functionis \(X\) pro totidem valoribus
diversis ipsius \(x\) novisse. Quum valor functionis \(X\) pro \(x=-t\) ex valore pro
\(x=+t\) sponte sequatur (per solam mutationem signi in oppositum), etiam hic
tales valores pro diversis haberi nequeunt, unde facile colligitur, hic perinde ut
in casu praec. eos tantummodo valores ipsius \(x\) pro diversis agnosci, quorum cosinus sunt inaequales. Praeterea quum valor functionis \(X\) pro \(x=0,180^{0},360^{0}\)
etc. et generaliter pro tali valore ipsius \(x\), cuius sinus est \(=0\), sponte fiat \(=0\),
adeoque iam ex natura problematis datus sit, talem valorem inter \(m\) datos non
numerari supponimus. Iam quum constet, esse
\[
\frac{\sin nx}{\sin x}=2\cos(n-1)x+2\cos(n-3)x+2\cos(n-5)x+\mathinner{.\,.\,.}+2\cos x
\]
pro valore pari ipsius \(n\), atque
\[
=2\cos(n-1)x+2\cos(n-3)x+2\cos(n-5)x+\mathinner{.\,.}+2\cos 2x+1
\]
pro valore impari ipsius \(n\), facile concluditur \(\frac{X}{\sin x}\) ad formam
\[
\delta+\delta^{\prime}\cos x+\delta^{\prime\prime}(\cos x)^2+\delta^{\prime\prime\prime}(\cos x)^3+\text{etc.}+\delta^{m-1}(\cos x)^{m-1}
\]
\SourceLeaf{301}
reduci posse, adeoque, quum valores functionis \(\frac{X}{\sin x}\) pro \(x=a,b,c,d\mathinner{.\,.\,.}\) fiant
\(=\frac{A}{\sin a},\frac{B}{\sin b},\frac{C}{\sin c},\frac{D}{\sin d}\mathinner{.\,.\,.\,.}\), haberi per eundem art. 3
\[
\begin{aligned}
T={}&\frac{\sin t(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin a(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\mathinner{.\,.\,.}}\,A\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin b(\cos b-\cos a)(\cos b-\cos c)(\cos b-\cos d)\mathinner{.\,.\,.}}\,B\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin c(\cos c-\cos a)(\cos c-\cos b)(\cos c-\cos d)\mathinner{.\,.\,.}}\,C\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)\mathinner{.\,.\,.}}{\sin d(\cos d-\cos a)(\cos d-\cos b)(\cos d-\cos c)\mathinner{.\,.\,.}}\,D\\[5pt]
&+\text{etc.}
\end{aligned}
\]
Ceterum in utroque casu formula pro \(T\) cum functione \(X\) identica erit, mutando
\(t\) in \(x\), quoniam illa indefinite pro valore quocunque ipsius \(t\) valet.

\InterpolationArticle{17}
E principiis algebraicis facile conclusio petitur, si, pro casu priore art. praec.
productum
\[
(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\text{ etc.}
\]
pro posteriore autem productum
\[
\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\text{ etc.}
\]
per \(P\) designetur, quamvis functionem ipsi \(X\) similem, quae iisdem valoribus
\(A,B,C,D\) etc. pro \(x=a,b,c,d\) etc. satisfacit, necessario sub forma \(X+PY\)
contentam esse debere, ubi \(Y\) est functio indefinita arcus \(x\) formae
\[
\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\gamma^{\prime\prime\prime}\cos 3x+\text{etc.}
\]
Theorema inversum, scilicet quamlibet functionem sub forma \(X+PY\) contentam illis valoribus satisfacere, sponte patet. Porro manifestum est, productum
\(P\) esse ordinis \(m+1^{\mathrm{ti}}\), adeoque proxime altioris quam \(X\); quamobrem alia functio
ipsi \(X\) similis quae iisdem valoribus satisfaciat non datur, nisi ex ordine altiore
quam \(X\).

Vice versa, si quae functio \(X^{\prime}\), ipsi \(X\) similis quidem, sed altioris ordinis,
aliunde innotuit, quae valoribus datis \(A,B,C,D\) etc. satisfacit. functionem \(Y\),
eius quam tradidimus formae, ita determinare licet, ut \(X^{\prime}+PY\) ad ordinem
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{302}
\noindent
\(m^{\mathrm{tum}}\) deprimatur, unde necessario functio \(X\) ipsa, quae e valoribus \(A,B,C,D\) etc. 
per methodum art. praec. eruitur, prodire debebit. Quum methodus terminum 
summum functionis \(Y\) atque inde deinceps inferiores evolvendi, tamquam casus 
specialis e methodo in art. 15, II tradita peti possit, non opus est, huic rei hic 
diutius inhaerere.

\InterpolationArticle{18}
Omnes disquisitiones praecedentes superstructae sunt conditioni, \(X\) esse progressionem cum cosinu sinuque arcus \(mx\) abruptam. Quae conditio si locum non 
habet, tot valores ipsius \(X\), quot cognitos esse hactenus assumsimus, manifesto non 
sufficiunt ad determinationem completam, expressioque pro \(T\) in variis quos consideravimus casibus tradita, correctione opus habebit, a co\"efficientibus sequentibus 
in \(X\) pendente et per summationes artt. 1 et 2 facile assignabili. Quodsi autem 
series \(X\), sive in infinitum excurrat sive uspiam abrumpatur, tantopere convergit, 
ut partes post \(\cos mx\) et \(\sin mx\) sequentes pro evanescentibus haberi possint, 
etiam illam correctionem negligere licebit, adeoque valorem \(T\) saltem proxime 
verum nacti erimus. Quomodocunque vero haec se habeant, \(T\) certo functionem 
verae similem simplicissimam exhibet, per quam omnibus valoribus propositis satisfieri potest.

\InterpolationArticle{19}
Imprimis frequens, maximaque adeo attentione dignus est casus iste, ubi 
valores arcus \(x\), pro quibus valores functionis \(X\) dati sunt, progressionem arithmeticam constituunt, in qua terminorum differentia aequalis est co\"efficienti, ex 
divisione peripheriae integrae in totidem partes quot sunt termini orto, ita ut si 
progressio ultra terminum postremum continuaretur, termini primi peripheria integra aucti rursus deinceps prodituri essent. Postquam itaque disquisitionis generalis praecipua momenta in praecedentibus absolvimus, huncce casum, ubi 
termini dati quasi \emph{periodum} completam constituunt, coronidis loco seorsim copiosius tractabimus. Antequam vero hanc disquisitionem ipsam aggrediamur, duo 
lemmata erunt praemittenda.

\textsc{Lemma Primum.} \emph{Si arcus \(a,b,c,d\) etc., quorum multitudo est \(\mu\), constituunt 
progressionem arithmeticam, in qua terminorum differentia \(b-a=c-b=d-c\) 
etc. est \(=\frac{360^{0}}{\mu}\), productum ex \(\mu\) factoribus \(P=\)}
\SourceLeaf{303}
\[
\begin{aligned}
&\sin\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\ \mathrm{etc.}
\end{aligned}
\]
\noindent\emph{fit \(=\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\), ubi signum superius vel inferius valet, prout \(\mu\) par est vel impar.}

\emph{Demonstr.} Potest quidem hoc theorema facile ex alio ab ill. \textsc{Eulero} in \emph{Introd. in Anal. Infin.} I, \S. 240 tradito derivari; ne quid vero hic desiderari videatur, demonstrationem aliam paucis hic explicabimus.

I. Si productum \(P\) primo ponitur sub formam
\[
\begin{aligned}
&\cos\frac12(t-a-180^{0})\cos\frac12(t-b-180^{0})\\[5pt]&\qquad\cos\frac12(t-c-180^{0})\cos\frac12(t-d-180^{0})\mathinner{.\,.\,.}
\end{aligned}
\]
\noindent atque tunc secundum algorithmum sinuum notum in aggregatum cosinuum evolvitur, facile perspicietur, inde prodire functionem vel formae \(F\) vel formae \(G\) 
(art. 13) ad ordinem \(\frac12\mu^{\mathrm{tum}}\) ascendentem, terminumque \emph{summum} fieri
\[
\begin{aligned}
&=\frac{1}{2^{\mu-1}}\cos\frac12(\mu t-a-b-c-d-\mathrm{etc.}-\mu\times180^{0})\\[5pt]
&=\frac{1}{2^{\mu-1}}\cos\bigl(\frac12\mu(t-a-360^{0})+90^{0}\bigr)\\[5pt]
&=-\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a-360^{0})\\[5pt]
&=-\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a)\cos\mu\times180^{0}\\[5pt]
&=\mp\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a)
\end{aligned}
\]
\noindent signo superiore pro valore pari ipsius \(\mu\) valente, inferiore pro impari.

II. Quum \(\sin\frac12\mu(t-a)\) fiat \(=0\), si ipsi \(t\) aliquis valorum \(a.\ b,c,d\) etc. 
tribuitur, per theorema art. 14 erit \(\sin\frac12\mu(t-a)\) per productum \(P\) divisibilis; 
quotiens autem necessario erit quantitas definita \(=h\), quoniam \(\sin\frac12\mu(t-a)\) et \(P\) 
eiusdem sunt ordinis. Manifesto autem (per I) ex aequatione \(P=\frac1h\sin\frac12\mu(t-a)\) 
sequitur esse \(h=\mp2^{\mu-1}\), adeoque \(P=\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\)\quad Q.~E.~D.

\textsc{Lemma Secundum.} \emph{Si arcus \(a,b,c,d\mathinner{.\,.\,.}\) eodem modo se habent, ut in lemmate primo, productum ex \(\mu\) factoribus}
\[
\begin{aligned}
&(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}
\end{aligned}
\]
\noindent\emph{fit \(=\frac{\cos\mu t-\cos\mu a}{2^{\mu-1}}\)}

\emph{Demonstr.} Quum fiat
\SourceLeaf{304}
\[
\begin{aligned}
&\cos t-\cos a=2\sin\frac12(t-a)\sin\frac12(-t-a)\\[5pt]
&\cos t-\cos b=2\sin\frac12(t-b)\sin\frac12(-t-b)\\[5pt]
&\cos t-\cos c=2\sin\frac12(t-c)\sin\frac12(-t-c)\\[5pt]
&\cos t-\cos d=2\sin\frac12(t-d)\sin\frac12(-t-d)\\[5pt]
&\mathrm{etc.}
\end{aligned}
\]
\noindent productum ex his factoribus fit, per lemma primum
\[
\begin{aligned}
&=2^{\mu}\times\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\times\mp\frac{\sin\frac12\mu(-t-a)}{2^{\mu-1}}\\[5pt]
&=\frac{\sin\frac12\mu(t-a)\sin\frac12\mu(-t-a)}{2^{\mu-2}}=\frac{\cos\mu t-\cos\mu a}{2^{\mu-1}}\quad\mathrm{Q.\ E.\ D.}
\end{aligned}
\]

Quum habeatur
\[
\begin{aligned}
&\sin\frac12\mu(t-a)=-\sin\frac12\mu(t-b)\\[5pt]&=\sin\frac12\mu(t-c)=-\sin\frac12\mu(t-d)\ \mathrm{etc.}
\end{aligned}
\]
\noindent nec non \(\cos\mu a=\cos\mu b=\cos\mu c=\cos\mu d\) etc.: manifestum est, productum 
in lemmate primo fieri etiam
\[
\begin{aligned}
&=\pm\frac{\sin\frac12\mu(t-b)}{2^{\mu-1}}\\[5pt]&=\mp\frac{\sin\frac12\mu(t-c)}{2^{\mu-1}}=\pm\frac{\sin\frac12\mu(t-d)}{2^{\mu-1}}\ \mathrm{etc.}
\end{aligned}
\]
\noindent nec non productum in lemmate secundo fieri etiam
\[
\begin{aligned}
&=\frac{\cos\mu t-\cos\mu b}{2^{\mu-1}}=\frac{\cos\mu t-\cos\mu c}{2^{\mu-1}}\\[5pt]&=\frac{\cos\mu t-\cos\mu d}{2^{\mu-1}}\ \mathrm{etc.}
\end{aligned}
\]

\InterpolationArticle{20}
Consideremus primo casum generalem art. 10, ubi \(X\) est formae
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos2x+\alpha^{\prime\prime\prime}\cos3x+\mathinner{.\,.\,.}+\alpha^{(m)}\cos mx\\[5pt]
&\quad+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin2x+\beta^{\prime\prime\prime}\sin3x+\mathinner{.\,.\,.}+\beta^{(m)}\sin mx
\end{aligned}
\]
\noindent atque \(\mu=2m+1\). Hic igitur erit
\[
\begin{aligned}
&\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}=\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}\sin\frac12(t-a)}\\[5pt]
&=\frac{1}{2^{\mu-1}}\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos m(t-a)\bigr)
\end{aligned}
\]
\noindent unde substituendo \(a\) pro \(t\)
\[
\begin{aligned}
&\sin\frac12(a-b)\sin\frac12(a-c)\sin\frac12(a-d)\mathinner{.\,.\,.}=\frac{\mu}{2^{\mu-1}}
\end{aligned}
\]
\SourceLeaf{305}
Hinc in formula art. 10 pro \(T\), fit co\"efficiens ipsius \(A\)
\[
\begin{aligned}
&=\frac{1}{\mu}(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos m(t-a))
\end{aligned}
\]
Simili modo fit
\[
\begin{aligned}
&\sin\frac12(t-a)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}
=-\frac{\sin\frac12\mu(t-b)}{2^{\mu-1}\sin\frac12(t-b)}\\[5pt]
&=-\frac{1}{2^{\mu-1}}(1+2\cos(t-b)+2\cos2(t-b)\\[5pt]&\qquad{}+2\cos3(t-b)+\mathinner{.\,.\,.}+2\cos m(t-b))
\end{aligned}
\]
atque
\[
\begin{aligned}
&\sin\frac12(b-a)\sin\frac12(b-c)\sin\frac12(b-d)\mathinner{.\,.\,.}=-\frac{\mu}{2^{\mu-1}}
\end{aligned}
\]
Hinc co\"efficiens ipsius \(B\) in formula pro \(T\) fit
\[
\begin{aligned}
&=\frac{1}{\mu}(1+2\cos(t-b)+2\cos2(t-b)\\[5pt]&\qquad{}+2\cos3(t-b)+\mathinner{.\,.\,.}+2\cos m(t-b))
\end{aligned}
\]
Prorsus similes erunt co\"efficientes ipsorum \(C,D\) etc., unde tandem concluditur,
fieri
\[
\begin{aligned}
&T=\frac{1}{\mu}(A+B+C+D+\mathinner{.\,.\,.})\\[5pt]
&+\frac{2}{\mu}(A\cos a+B\cos b+C\cos c+D\cos d+\mathinner{.\,.\,.})\cos t\\[5pt]
&+\frac{2}{\mu}(A\sin a+B\sin b+C\sin c+D\sin d+\mathinner{.\,.\,.})\sin t\\[5pt]
&+\frac{2}{\mu}(A\cos2a+B\cos2b+C\cos2c+D\cos2d+\mathinner{.\,.\,.})\cos2t\\[5pt]
&+\frac{2}{\mu}(A\sin2a+B\sin2b+C\sin2c+D\sin2d+\mathinner{.\,.\,.})\sin2t\\[5pt]
&+\mathrm{etc.}\\[5pt]
&+\frac{2}{\mu}(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathinner{.\,.\,.})\cos mt\\[5pt]
&+\frac{2}{\mu}(A\sin ma+B\sin mb+C\sin mc+D\sin md+\mathinner{.\,.\,.})\sin mt
\end{aligned}
\]
Quum haec formula cum
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\beta^{\prime}\sin t+\alpha^{\prime\prime}\cos2t+\beta^{\prime\prime}\sin2t+\mathrm{etc.}\\[5pt]&\qquad{}+\alpha^{(m)}\cos mt+\beta^{(m)}\sin mt
\end{aligned}
\]
identica esse debeat, valores co\"efficientium \(\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\) etc. hinc protinus
habentur.
\InterpolationArticle{21}
Si progressio pro \(X\) cum terminis \(\cos mx\) et \(\sin mx\) non abrumpitur, sive
in infinitum excurrat, sive finita sit, valor pro \(T\) in art. praec. inventus incom\SourceLeaf{306}%
pletus erit, itemque valores singulorum co\"efficientium \(\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\) etc. ibi
traditi correctione opus habebunt. Haec autem commodius per methodum sequentem quam per summationem art. 2 determinatur. Ante omnia observamus, esse
\[
\begin{aligned}
&\cos na+\cos nb+\cos nc+\cos nd+\mathinner{.\,.\,.}=\mu\cos na\\[5pt]
&\sin na+\sin nb+\sin nc+\sin nd+\mathinner{.\,.\,.}=\mu\sin na
\end{aligned}
\]
quoties \(n\) est integer per \(\mu\) divisibilis; contra
\[
\begin{aligned}
&\cos na+\cos nb+\cos nc+\cos nd+\mathinner{.\,.\,.}=0\\[5pt]
&\sin na+\sin nb+\sin nc+\sin nd+\mathinner{.\,.\,.}=0
\end{aligned}
\]
quoties \(n\) est integer per \(\mu\) non divisibilis. Pro casu priore res per se clara est;
pro posteriore sit summa prima \(=P\), secunda \(=Q\), unde facile deducitur
\[
\begin{aligned}
&P\cos n(b-a)-Q\sin n(b-a)=P\\[5pt]
&P\sin n(b-a)+Q\cos n(b-a)=Q
\end{aligned}
\]
Multiplicando aequationem primam per \(\cos n(b-a)-1\), secundam per \(\sin n(b-a)\),
fit addendo delendoque quae mutuo se destruunt
\[
\begin{aligned}
&2P(1-\cos n(b-a))=0
\end{aligned}
\]
Similiter multiplicando aequationem primam per \(\sin n(b-a)\), secundam per
\(1-\cos n(b-a)\), provenit addendo
\[
\begin{aligned}
&2Q(1-\cos n(b-a))=0
\end{aligned}
\]
Iam pro casu quidem priore (ubi \(n\) per \(\mu\) divisibilis est, et proin \(\cos n(b-a)=1\))
hae aequationes identicae sunt, pro posteriore autem (ubi \(n\) per \(\mu\) non est divisibilis, adeoque \(\cos n(b-a)=\cos\frac{n}{\mu}\times360^{0}\) non potest esse \(=1\)) consistere nequeunt, nisi fuerit \(P=0\) et \(Q=0\).

Iam ponamus, post terminos \(\alpha^m\cos mx+\varbeta^m\sin mx\) in expressione functionis \(X\) sequi
\[
\begin{aligned}
&\phantom{{}+{}}\alpha^{m+1}\cos(m+1)x+\alpha^{m+2}\cos(m+2)x+\mathrm{etc}\\[5pt]
&+\beta^{m+1}\sin(m+1)x+\beta^{m+2}\sin(m+2)x+\mathrm{etc.}
\end{aligned}
\]
valorem vero (incompletum), in suppositione, has partes non adesse, pro \(T\) in
art. praec. inventum, esse
\SourceLeaf{307}
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos t+\gamma^{\prime\prime}\cos2t+\gamma^{\prime\prime\prime}\cos3t+\mathinner{.\,.\,.}+\gamma^m\cos mt\\[5pt]
&\phantom{\gamma}\;+\delta^{\prime}\sin t+\delta^{\prime\prime}\sin2t+\delta^{\prime\prime\prime}\sin3t+\mathinner{.\,.\,.}+\delta^m\sin mt
\end{aligned}
\]
ita ut habeatur \(\gamma=\frac{1}{\mu}(A+B+C+D+\mathrm{etc.})\) etc. Substituantur pro \(A,B,C,D\)
etc. valores sui, puta
\[
\begin{aligned}
&A=\alpha+\alpha^{\prime}\cos a+\alpha^{\prime\prime}\cos2a+\mathinner{.\,.\,.}+\alpha^m\cos ma\\[5pt]&\qquad{}+\alpha^{m+1}\cos(m+1)a\mathinner{.\,.\,.}\\[5pt]
&+\beta^{\prime}\sin a+\beta^{\prime\prime}\sin2a+\mathinner{.\,.\,.}+\beta^m\sin ma\\[5pt]&\qquad{}+\beta^{m+1}\sin(m+1)a\mathinner{.\,.\,.}\\[5pt]
&\mathrm{etc.}
\end{aligned}
\]
fietque (per summationem modo traditam)
\[
\begin{aligned}
&\gamma=\alpha+\alpha^{\mu}\cos\mu a+\alpha^{2\mu}\cos2\mu a+\alpha^{3\mu}\cos3\mu a+\mathrm{etc.}\\[5pt]
&+\beta^{\mu}\sin\mu a+\beta^{2\mu}\sin2\mu a+\beta^{3\mu}\sin3\mu a+\mathrm{etc.}\\[5pt]
&\gamma^{\prime}=\alpha^{\prime}+(\alpha^{\mu-1}+\alpha^{\mu+1})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-1}+\alpha^{2\mu+1})\cos2\mu a+\mathrm{etc.}\\[5pt]
&+(\beta^{\mu-1}+\beta^{\mu+1})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-1}+\beta^{2\mu+1})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^{\prime}=\beta^{\prime}-(\beta^{\mu-1}-\beta^{\mu+1})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-1}-\beta^{2\mu+1})\cos2\mu a-\mathrm{etc.}\\[5pt]
&-(\alpha^{\mu-1}-\alpha^{\mu+1})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-1}-\alpha^{2\mu+1})\sin2\mu a-\mathrm{etc.}\\[5pt]
&\gamma^{\prime\prime}=\alpha^{\prime\prime}+(\alpha^{\mu-2}+\alpha^{\mu+2})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-2}+\alpha^{2\mu+2})\cos2\mu a+\mathrm{etc.}\\[5pt]
&+(\beta^{\mu-2}+\beta^{\mu+2})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-2}+\beta^{2\mu+2})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^{\prime\prime}=\beta^{\prime\prime}-(\beta^{\mu-2}-\beta^{\mu+2})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-2}-\beta^{2\mu+2})\cos2\mu a-\mathrm{etc.}\\[5pt]
&-(\alpha^{\mu-2}-\alpha^{\mu+2})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-2}-\alpha^{2\mu+2})\sin2\mu a-\mathrm{etc.}
\end{aligned}
\]
etc. usque ad
\[
\begin{aligned}
&\gamma^m=\alpha^m+(\alpha^{\mu-m}+\alpha^{\mu+m})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-m}+\alpha^{2\mu+m})\cos2\mu a+\mathrm{etc.}\\[5pt]
&+(\beta^{\mu-m}+\beta^{\mu+m})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-m}+\beta^{2\mu+m})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^m=\beta^m-(\beta^{\mu-m}-\beta^{\mu+m})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-m}-\beta^{2\mu+m})\cos2\mu a-\mathrm{etc.}\\[5pt]
&-(\alpha^{\mu-m}-\alpha^{\mu+m})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-m}-\alpha^{2\mu+m})\sin2\mu a-\mathrm{etc.}
\end{aligned}
\]
Si itaque progressio tantopere convergit. ut \(\alpha^{m+1},\beta^{m+1},\alpha^{m+2},\beta^{m+2}\) etc. negligi
possint, valores \(\gamma,\gamma^{\prime},\delta^{\prime}\) etc. pro veris \(\alpha,\alpha^{\prime},\beta^{\prime}\) etc. accipere licebit.
\InterpolationArticle{22}
Transimus ad casum alterum art. 11, ubi progressio \(X\) quidem eadem manet ut in art. 20, multitudo valorum datorum autem unitate minor est, quam
multitudo co\"efficientium incognitorum, puta \(=2m=\mu\). Hic habetur
\SourceLeaf{308}
\[
\begin{aligned}
&\cos\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}\\[5pt]
&=-\frac{\sin\frac12\mu(t-a)\cos\frac12(t-a)}{2^{\mu-1}\sin\frac12(t-a)}\\[5pt]
&=-\frac{\cos\frac12(t-a)}{2^{\mu-2}}\bigl(\cos\frac12(t-a)+\cos\frac32(t-a)\\[5pt]&\qquad{}+\cos\frac52(t-a)+\mathinner{.\,.\,.}+\cos\frac{\mu-1}{2}(t-a)\bigr)\\[5pt]
&=-\frac{1}{2^{\mu-1}}\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos(m-1)(t-a)\\[5pt]
&\qquad +\cos m(t-a)\bigr)
\end{aligned}
\]
Quare in formula art. 11 pro $T$ co\"efficiens ipsius $A$ fit
\[
\begin{aligned}
&=\frac1\mu\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}\\[5pt]
&\qquad +2\cos(m-1)(t-a)+\cos m(t-a)\bigr)
\end{aligned}
\]
Et prorsus similes expressiones (mutato tantummodo $a$ in $b,c,d$ etc.) pro co\"efficientibus ipsorum $B,C,D$ etc. inveniuntur. Denique pars ultima ipsius $T$
\[
\begin{aligned}
&2^{2m-1}i^{2m}\sin\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}\\[5pt]&\qquad\times\{\alpha^m\cos\frac12s+\varbeta^m\sin\frac12s\}
\end{aligned}
\]
fit
\[
\begin{aligned}
&=-i^{2m}\sin m(t-a)\{\alpha^m\cos(ma+(2m-1)90^{0})\\[5pt]&\qquad{}+\varbeta^m\sin(ma+(2m-1)90^{0})\}\\[5pt]
&=-\sin m(t-a)(\alpha^m\sin ma-\varbeta^m\cos ma)
\end{aligned}
\]
Hinc tandem colligitur
\[
\begin{aligned}
&T=\frac1\mu(A+B+C+D+\mathrm{etc.})\\[5pt]
&\quad+\frac2\mu(A\cos a+B\cos b+C\cos c+D\cos d+\mathrm{etc.})\cos t\\[5pt]
&\quad+\frac2\mu(A\sin a+B\sin b+C\sin c+D\sin d+\mathrm{etc.})\sin t\\[5pt]
&\quad+\frac2\mu(A\cos2a+B\cos2b+C\cos2c+D\cos2d+\mathrm{etc.})\cos2t\\[5pt]
&\quad+\frac2\mu(A\sin2a+B\sin2b+C\sin2c+D\sin2d+\mathrm{etc.})\sin2t\\[5pt]
&\quad+\mathrm{etc.}\\[5pt]
&\quad+\frac1\mu(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathrm{etc.})\cos mt\\[5pt]
&\quad+\frac1\mu(A\sin ma+B\sin mb+C\sin mc+D\sin md+\mathrm{etc.})\sin mt\\[5pt]
&\quad+(\alpha^m\sin ma-\beta^m\cos ma)\\[5pt]&\qquad(\sin ma\cos mt-\cos ma\sin mt)
\end{aligned}
\]
Quae expressio, si, rescissa parte ultima, per
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos t+\gamma^{\prime\prime}\cos2t+\mathrm{etc.}+\gamma^m\cos mt\\[5pt]
&\quad+\delta^{\prime}\sin t+\delta^{\prime\prime}\sin2t+\mathrm{etc.}+\delta^m\sin mt
\end{aligned}
\]
\SourceLeaf{309}
exhibetur, omnes co\"efficientes $\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc. praecise eosdem valores habere patet, ut in art. praec., ubi erat $\mu=2m+1$, exceptis duobus ultimis $\gamma^m,\delta^m$, qui illic duplo erant maiores. Porro liquet, omnes co\"efficientes
$\alpha,\alpha^{\prime},\alpha^{\prime\prime}\mathinner{.\,.\,.}\alpha^{m-1},\beta^{\prime},\beta^{\prime\prime}\mathinner{.\,.\,.}\beta^{m-1}$ illis $\gamma,\gamma^{\prime},\gamma^{\prime\prime}\mathinner{.\,.\,.}\gamma^{m-1},\delta^{\prime},\delta^{\prime\prime}\mathinner{.\,.\,.}\delta^{m-1}$ resp. aequales adeoque cognitos fieri, inter ultimos $\alpha^m,\beta^m$ autem haberi aequationes
\[
\begin{aligned}
&\alpha^m=\gamma^m+(\alpha^m\sin ma-\beta^m\cos ma)\sin ma\\[5pt]
&\beta^m=\delta^m-(\alpha^m\sin ma-\beta^m\cos ma)\cos ma
\end{aligned}
\]
quae tamen (ut ex natura problematis praevidere licebat) non sufficiunt ad determinationem completam co\"efficientium $\alpha^m,\beta^m$. Scilicet quum fiat
\[
\begin{aligned}
&\cos ma=-\cos mb=\cos mc=-\cos md\ \mathrm{etc.}
\end{aligned}
\]
atque
\[
\begin{aligned}
&\sin ma=-\sin mb=\sin mc=-\sin md\ \mathrm{etc.}
\end{aligned}
\]
adeoque
\[
\begin{aligned}
&\gamma^m=\frac{\cos ma}{\mu}(A-B+C-D+\mathrm{etc.})\\[5pt]
&\delta^m=\frac{\sin ma}{\mu}(A-B+C-D+\mathrm{etc.})
\end{aligned}
\]
facile perspicitur, utramque aequationem contentam esse sub unica
\[
\begin{aligned}
&\alpha^m\cos ma+\beta^m\sin ma=\frac1\mu(A-B+C-D+\mathrm{etc.})
\end{aligned}
\]
Aliam itaque insuper relationem inter $\alpha^m$ et $\beta^m$ datam esse oportet, ut utrumque co\"efficientem penitus assignare liceat.

\InterpolationArticle{23}
Si progressio $X$ cum $\cos mx$ et $\sin mx$ non abrumpitur, valor ipsius $T$
in art. praec. inventus incompletus erit, co\"efficientesque $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. a veris
$\alpha,\alpha^{\prime},\beta^{\prime}$ etc. diversi erunt. Et quidem facile perspicitur, si co\"efficientes terminorum sequentium in $X$ per eosdem characteres denotentur, quibus in art. 21
usi sumus, pro $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. usque ad $\gamma^{m-1},\delta^{m-1}$ prorsus eosdem valores prodire,
quos illic eruimus; duos ultimos autem fieri
\[
\begin{aligned}
&\gamma^m=\frac12\alpha^m+\frac12(\alpha^m+\alpha^{3m})\cos\mu a\\[5pt]&\qquad{}+\frac12(\alpha^{3m}+\alpha^{5m})\cos2\mu a+\mathrm{etc.}\\[5pt]
&\qquad +\frac12(\beta^m+\beta^{3m})\sin\mu a+\frac12(\beta^{3m}+\beta^{5m})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^m=\frac12\beta^m-\frac12(\beta^m-\beta^{3m})\cos\mu a\\[5pt]&\qquad{}-\frac12(\beta^{3m}-\beta^{5m})\cos2\mu a-\mathrm{etc.}\\[5pt]
&\qquad -\frac12(\alpha^m-\alpha^{3m})\sin\mu a-\frac12(\alpha^{3m}-\alpha^{5m})\sin2\mu a-\mathrm{etc.}
\end{aligned}
\]
\SourceLeaf{310}
In hoc itaque casu co\"efficientes $\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}\mathinner{.\,.\,.}\gamma^{m-1},\delta^{m-1}$ pro veris
$\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\mathinner{.\,.\,.}\alpha^{m-1},\beta^{m-1}$ adoptare licet. quatenus sequentes $\alpha^{m+1},\beta^{m+1}$ etc.
negligi possunt; ad ultimos vero $\gamma^m,\delta^m$ nisi ipsi pro negligendis haberi possunt,
haec conclusio non est extendenda.

\InterpolationArticle{24}
Per disquisitionem inde ab art. 20 traditam eo pervenimus. ut propositis $\mu$
valoribus functionis $X$ arcus indeterminati $x$, periodum completam formantibus, functionem $(X^{\prime})=$
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathinner{.\,.\,.}+\gamma^m\cos mx\\[5pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\mathinner{.\,.\,.}+\delta^m\sin mx
\end{aligned}
\]
quae illis omnibus satisfaciat, assignare possimus, ita, ut numerus $m$, ordinem
huius functionis exprimens sit vel $=\frac12\mu-\frac12$ vel $=\frac12\mu$, prout $\mu$ impar est vel
par. Ex artt. 15, 19 concluditur, quamvis aliam similem functionem, quae iisdem valoribus satisfacit, sub forma $X^{\prime}+Y\sin\frac12\mu(x-a)$ contentam esse debere,
ubi $Y$ functionem indefinitam arcus $x$ exhibet formae $G$ vel $F$ (art. 13), prout $\mu$
impar est vel par. In casu priore praeter $X^{\prime}$ functio alia similis non datur, iisdem
valoribus satisfaciens, nisi ex ordine altiore, unde $X^{\prime}$ cum $X$ identica erit, si
constat $X$ ordinem $m^{\mathrm{tum}}$ non egredi. In casu posteriore autem infinitae quidem
aliae similes functiones ordinis $m^{\mathrm{ti}}$ iisdem valoribus satisfaciunt, omnes tamen in
eo convenient, quod sub forma $X^{\prime}+h\sin m(x-a)$ contenti erunt, designante
$h$ quantitatem definitam: quamobrem, si constat $X$ ordinem $m^{\mathrm{tum}}$ non egredi,
saltem $X$ et $X^{\prime}$ aliter quam in co\"efficientibus ipsorum $\cos mx$ et $\sin mx$
non discrepabunt; in functione $X^{\prime}$ autem inter hos co\"efficientes aequatio
$\gamma^m\sin ma-\delta^m\cos ma=0$ locum habebit. Porro patet, si qua functio $X^{\prime\prime}$ similis formae ut $X^{\prime}$, quae iisdem valoribus satisfaciat, aliunde constet, iisdem satisfieri per functionem quamcunque $X^{\prime\prime}+Y\sin\frac12\mu(x-a)$, atque $Y$ ita determinari posse, ut haec functio ordinem $m^{\mathrm{tum}}$ non egrediatur. Ad hunc finem observamus, si qua pars ipsius $Y$ exhibeatur per $K\cos(\kappa x+k)$, designante $K$
co\"efficientem definitum, $k$ arcum definitum, $\kappa$ numerum vel integrum vel fractione
$\frac12$ affectum (prout $\mu$ par vel impar) --- ad quam formam singulae partes reduci
possunt, si cosinus et sinus eiusdem arcus contrahuntur --- pars respondens producti $Y\sin\frac12\mu(x-a)$ exhibebitur per
\SourceLeaf{311}
\[
\begin{aligned}
&\frac12K\sin((\kappa+\frac12\mu)x+k-\frac12\mu a)\\[5pt]&\qquad{}-\frac12K\sin((\kappa-\frac12\mu)x+k+\frac12\mu a)
\end{aligned}
\]
sive quod eodem redit per
\[
\begin{aligned}
&L\sin(\lambda x+l)-L\sin((\lambda-\mu)x+l+\mu a)
\end{aligned}
\]
designante $\lambda$ integrum. Quocirca in $X^{\prime\prime}$ pro quavis parte $L\sin(\lambda x+l)$ substituere licebit hanc $L\sin((\lambda-\mu)x+l+\mu a)$ et simili ratione pro hac rursus
$L\sin((\lambda-2\mu)x+l+2\mu a)$ porroque $L\sin((\lambda-3\mu)x+l+3\mu a)$ etc. Ut similis
conclusio ad cosinus extendatur. sufficit observatio, cosinus pro sinubus prodire,
si modo pro $l$ scribatur $l+90^{0}$. Hinc colligitur, si in $X^{\prime\prime}$ occurrat terminus
$L\cos\lambda x$, designante $\lambda$ integrum maiorem quam $\frac12\mu$, qui proin sub formam
$\lambda=\nu\mu\pm\lambda^{\prime}$ poni potest, ita ut $\nu$ sit integer atque $\lambda^{\prime}$ non maior quam $\frac12\mu$, pro
isto termino substitui posse
\[
\begin{aligned}
&L\cos(\pm\lambda^{\prime}x+\nu\mu a)=L\cos\nu\mu a\cos\lambda^{\prime}x\mp L\sin\nu\mu a\sin\lambda^{\prime}x
\end{aligned}
\]
et similiter pro termino tali $L\sin\lambda x$ substitui poterit
\[
\begin{aligned}
&L\sin(\pm\lambda^{\prime}x+\nu\mu a)=L\sin\nu\mu a\cos\lambda^{\prime}x\pm L\cos\nu\mu a\sin\lambda^{\prime}x
\end{aligned}
\]
Hoc modo manifesto functio $X^{\prime\prime}$ deprimetur ad aliam, ordinis certo non maioris
quam $\frac12\mu^{\mathrm{ti}}$.

Per hanc itaque operationem $X^{\prime\prime}$ semper transibit in ipsam $X^{\prime}$, quoties $\mu$
impar est; in casu altero autem, ubi $\mu$ par est, certo in functionem talem, quae
tantummodo in co\"efficientibus ipsorum $\cos mx$ et $\sin mx$ a functione $X^{\prime}$ diversa
esse potest. Ut ex illis co\"efficientibus co\"efficientes respondentes in $X^{\prime}$ deducantur, methodus generalis art. 15 adhiberi potest, ex qua sine negotio sequitur, si
in illa functione termini ultimi sint $K\cos mx+L\sin mx$, pro his substitui debere, ut functio $X^{\prime}$ prodeat,
\[
\begin{aligned}
&\quad(K\cos ma+L\sin ma)\cos ma\cos mx\\[5pt]
&+(K\cos ma+L\sin ma)\sin ma\sin mx
\end{aligned}
\]
Hi termini fiunt $=K\cos mx+L\sin mx$, si inter $K$ et $L$ aequatio $K\sin ma=L\cos ma$
locum habet, ut per calculum facile confirmatur: tunc igitur illa functio cum $X^{\prime}$
omnino iam identica est.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.4}
\SourceLeaf{312}
\InterpolationArticle{25}
Si functio $X$ cum terminis $\cos mx$, $\sin mx$ non abrumpitur, sed ulterius excurrit, coëfficientesque terminorum sequentium adhuc nimis considerabiles sunt, ita ut ipsos negligere non liceat, coëfficientes $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. in functione $X^{\prime}$, quae $\mu$ valoribus functionis $X$ periodum completam formantibus, pro $x=a,b,c,d$ etc. satisfacit, notabiliter a coëfficientibus respondentibus $\alpha,\alpha^{\prime},\beta^{\prime}$ etc. discrepabunt. Quodsi itaque pro periodo $x=a,b,c,d$ etc. periodum aliam $\mu$ terminorum, puta pro $x=a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ etc. simili modo tractamus, functionemque $m^{\mathrm{ti}}$ ordinis, his novis valoribus functionis $X$ satisfacientem evolvimus, et perinde ut $X^{\prime}$ per expressionem
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+.\,.\,.+\gamma^m\cos mx\\[5pt]
&\phantom{\gamma}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+.\,.\,.+\delta^m\sin mx
\end{aligned}
\]
exhibemus: pro coëfficientibus $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. iam valores nanciscemur, ab iis, quos ante invenimus, notabiliter diversos. Hinc intelligitur, quo pacto hos coëfficientes tamquam \textit{variabiles} spectare liceat, et quidem, quum ex artt. 21, 23 singulos perinde per arcum $\mu a^{\prime}$ determinari pateat, ut valores priores per arcum $\mu a$, singuli coëfficientes considerari poterunt tamquam functiones arcus indeterminati $y$, similiter ut $X$ est functio arcus $x$. Iam supponamus, $\mu\nu=\pi$ valores functionis $X$ periodum integram formantes, pro
\[
\begin{aligned}
&x=a,a^{\prime},a^{\prime\prime},.\,.\,.b,b^{\prime},b^{\prime\prime},.\,.\,.c,c^{\prime},c^{\prime\prime},.\,.\,.d,d^{\prime},d^{\prime\prime}.\,.\,.\text{ etc.}
\end{aligned}
\]
cognitos esse, ita ut sit
\[
\begin{aligned}
&a^{\prime}=a+\tfrac1\pi360^{0}.\\[5pt]
&a^{\prime\prime}=a+\tfrac2\pi360^{0}\text{ etc.}\\[5pt]
&b=a+\tfrac\nu\pi360^{0}=a+\tfrac1\mu360^{0},\\[5pt]
&b^{\prime}=a+\tfrac{\nu+1}\pi360^{0}=a^{\prime}+\tfrac1\mu360^{0}\text{ etc.}\\[5pt]
&c=a+\tfrac{2\nu}\pi360^{0}=a+\tfrac2\mu360^{0}\text{ etc.}
\end{aligned}
\]
pateatque, hanc periodum $\pi$ terminorum in $\nu$ periodos $\mu$ terminorum pro
\[
\begin{aligned}
&x=a,\ b,\ c,\ d\text{ etc.}\\[5pt]
&x=a^{\prime},\ b^{\prime},\ c^{\prime},\ d^{\prime}\text{ etc.}\\[5pt]
&x=a^{\prime\prime},\ b^{\prime\prime},\ c^{\prime\prime},\ d^{\prime\prime}\text{ etc.}\\[5pt]
&\text{etc.}
\end{aligned}
\]
discerpi posse. Quodsi itaque eo quo docuimus modo pro singulis periodis functio
\SourceLeaf{313}
$X^{\prime}$ evolvitur, nanciscimur $\nu$ valores singulorum coëfficientium $\gamma,\gamma^{\prime},\delta^{\prime}$ etc., qui hisce deinceps valoribus ipsius $y$ respondent
\[
\begin{aligned}
&y=\mu a,\\[5pt]
& y=\mu a^{\prime}=\mu a+\tfrac1\nu360^{0},\\[5pt]
& y=\mu a^{\prime\prime}=\mu a+\tfrac2\nu360^{0}\text{ etc.}
\end{aligned}
\]
\textit{adeoque periodos completas $\nu$ terminorum formant}. Quocirca, per methodum nostram, singuli coëfficientes $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. per expressionem talem
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos y+\varepsilon^{\prime\prime}\cos2y+.\,.\,.\,.+\varepsilon^n\cos ny\\[5pt]
&\phantom{\varepsilon}+\zeta^{\prime}\sin y+\zeta^{\prime\prime}\sin2y+.\,.\,.\,.+\zeta^n\sin ny
\end{aligned}
\]
exhiberi poterunt, ita ut sit $n$ vel $=\tfrac12\nu-\tfrac12$ vel $=\tfrac12\nu$, prout $\nu$ impar est vel par. Manifestum est, talem expressionem eundem valorem ex substitutione $y=\mu b,\mu c,\mu d$ etc. obtinere, quem obtinet ex $y=\mu a$; nec non eundem ex $y=\mu b^{\prime},\mu c^{\prime},\mu d^{\prime}$ etc., quem obtinet ex $y=\mu a^{\prime}$ et sic porro. Quamobrem si in
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\text{ etc.}\\[5pt]
&\phantom{\gamma}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\text{ etc.}
\end{aligned}
\]
pro singulis coëfficientibus $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. hae functiones arcus indeterminati $y$ substituuntur, prodit functio $Z$, duos arcus $x,y$ involvens, transibitque $Z$ in eam functionem $X^{\prime}$, quae e periodo prima deducta est, si pro $y$ aliquis valorum $\mu a,\mu b,\mu c,\mu d$ etc. substituitur; si vero pro $y$ aliquis valorum $\mu a^{\prime},\mu b^{\prime},\mu c^{\prime},\mu d^{\prime}$ etc. accipitur, transibit $Z$ in eam functionem, quae eruta est e periodo secunda. Hinc tandem colligitur, si in $Z$ pro $y$ statim scribatur $\mu x$, ita ut functio solius $x$ prodeat ($X^{\prime\prime}$), hanc ita comparatam fore, ut pro omnibus $\pi$ valoribus ipsius $x$, valoribus propositis functionis $X$ satisfaciat.

\InterpolationArticle{26}
Si methodus artt. 20, 22 ad omnes $\pi$ valores propositos immediate sine praevia discerptione in $\nu$ periodos minores applicata esset, prodiisset functio ($X^{\prime\prime\prime}$) ordinis $\tfrac12\pi-\tfrac12^{\mathrm{ti}}$ vel $\tfrac12\pi^{\mathrm{ti}}$, prout $\pi$ impar vel par, quam cum functione $X^{\prime\prime}$ iam comparabimus. Quum haec posterior, si rite reducta est, manifesto ad ordinem $\mu n+m^{\mathrm{tum}}$ ascendat, tres casus distinguemus.

I. Quando tum $\mu$ tum $\nu$ est impar, erit $\mu n+m=\tfrac12\mu\nu-\tfrac12=\tfrac12\pi-\tfrac12$. unde patet, $X^{\prime\prime}$ cum $X^{\prime\prime\prime}$ prorsus identicam esse debere.

II. Quando $\mu$ par est, $\nu$ impar, fit $\mu n+m=\tfrac12\mu\nu=\tfrac12\pi$, adeoque $X^{\prime\prime}$ eius\SourceLeaf{314}%
dem ordinis ut $X^{\prime\prime\prime}$. Sufficit itaque utriusque functionis terminos ultimos comparare. Haud difficile perspicitur, hos terminos ultimos in $X^{\prime\prime}$ prodire unice ex terminis $\gamma^m\cos mx+\delta^m\sin mx$, et quidem ex iis terminis coëfficientium $\gamma^m,\delta^m$, qui continent $\cos ny$ et $\sin ny$ sive $\cos\mu nx$ et $\sin\mu nx$. Sint hi termini
\[
\begin{aligned}
&\text{in }\gamma^m\quad.\,.\,.\,.\quad k\cos\mu nx+l\sin\mu nx\\[5pt]
&\text{in }\delta^m\quad.\,.\,.\,.\quad k^{\prime}\cos\mu nx+l^{\prime}\sin\mu nx
\end{aligned}
\]
produceturque hinc in $X^{\prime\prime}$
\[
\begin{aligned}
&(k\cos\mu nx+l\sin\mu nx)\cos mx\\[5pt]
&\qquad{}+(k^{\prime}\cos\mu nx+l^{\prime}\sin\mu nx)\sin mx
\end{aligned}
\]
unde prodeunt termini ordinis $\mu n+m^{\mathrm{ti}}$ sequentes
\[
\begin{aligned}
&\tfrac12(k-l^{\prime})\cos(\mu n+m)x+\tfrac12(l+k^{\prime})\sin(\mu n+m)x
\end{aligned}
\]
Iam haud difficile quidem \textit{ex formatione coëfficientium} demonstrari potest, esse
\[
\begin{aligned}
&(k-l^{\prime})\sin(\mu n+m)a=(l+k^{\prime})\cos(\mu n+m)a
\end{aligned}
\]
praeferimus tamen methodum sequentem, quae concinnior videtur. Ex art. 24 sequitur, esse
\[
\begin{aligned}
&\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y=0
\end{aligned}
\]
\textit{tum} si pro $y$ substituitur $\mu a$, atque pro $\gamma^m,\delta^m$ valores ex periodo prima deducti;
\textit{tum} si pro $y$ substituitur $\mu a^{\prime}$, atque pro $\gamma^m,\delta^m$ valores ex periodo secunda deducti etc. Quodsi itaque pro $\gamma^m,\delta^m$ expressiones, quae erutae sunt indefinitae substituuntur, ita ut $\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y$ fiat functio arcus $y$ formae $G$ ad ordinem $n+\tfrac12=\tfrac12\nu$ ascendens, haec pro omnibus $\nu$ valoribus ipsius $y$ his $\mu a,\mu a^{\prime},\mu a^{\prime\prime}$ etc. fiet $=0$, adeoque per art. 14 per
\[
\begin{aligned}
&\sin\tfrac12(y-\mu a)\sin\tfrac12(y-\mu a^{\prime})\sin\tfrac12(y-\mu a^{\prime\prime})\text{ etc.}
\end{aligned}
\]
divisibilis, hinc etiam per $\sin\tfrac12\nu(y-\mu a)$ et proin formae $h\sin\tfrac12\nu(y-\mu a)$, ita ut $h$ sit quantitas definita. Quamobrem termini ultimi functionis $\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y$ evolutae esse debebunt
\[
\begin{aligned}
&-h\sin\tfrac12\pi a\cos\tfrac12\nu y+h\cos\tfrac12\pi a\sin\tfrac12\nu y
\end{aligned}
\]
omnes vero antecedentes evanescere: illos vero fieri patet
\SourceLeaf{315}
\[
\begin{aligned}
&=-\tfrac12(l+k^{\prime})\cos(n+\tfrac12)y+\tfrac12(k-l^{\prime})\sin(n+\tfrac12)y
\end{aligned}
\]
Quocirca erit
\[
\begin{aligned}
&\tfrac12(k-l^{\prime})=h\cos\tfrac12\pi a=h\cos\tfrac12(\mu n+m)a\\[5pt]
&\tfrac12(l+k^{\prime})=h\sin\tfrac12\pi a=h\sin\tfrac12(\mu n+m)a\qquad\text{Q.~E.~D.}
\end{aligned}
\]
Haec vero aequatio ipsissimum erit criterium coëfficientium ultimorum functionis
$X^{\prime\prime\prime}$, ut in art. 24 ostentum est: quare in hoc quoque casu functio $X^{\prime\prime}$ cum $X^{\prime\prime\prime}$
prorsus identica erit.

III. Quando $\nu$ par est, fit $\mu n+m=\tfrac12\pi+m$, adeoque $X^{\prime\prime}$ ordinis altioris
quam $X^{\prime\prime\prime}$. Facile autem perspicitur, omnes terminos in $X^{\prime\prime}$, qui ordinem
$\tfrac12\pi^{\mathrm{tum}}$ transcendunt, provenire unice ex iis terminis singulorum
coëfficientium $\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc., qui continent $\cos ny$ et
$\sin ny$ sive $\cos\mu nx$ et $\sin\mu nx$. Sint hi termini, in expressione pro
coëfficiente aliquo $\gamma^\lambda$ vel $\delta^\lambda$ $k\cos\mu nx+l\sin\mu nx$,
ex quibus producitur in $X^{\prime\prime}$
\[
\begin{aligned}
&(k\cos\mu nx+l\sin\mu nx)\cos\lambda x\quad\text{in casu primo}\\[5pt]
&\text{vel}\quad(k\cos\mu nx+l\sin\mu nx)\sin\lambda x\quad\text{in casu secundo}
\end{aligned}
\]
unde
\[
\begin{aligned}
&\tfrac12k\cos(\mu n+\lambda)x+\tfrac12l\sin(\mu n+\lambda)x\\[5pt]
&+\tfrac12k\cos(\mu n-\lambda)x+\tfrac12l\sin(\mu n-\lambda)x
\end{aligned}
\]
in casu primo atque
\[
\begin{aligned}
&-\tfrac12l\cos(\mu n+\lambda)x+\tfrac12k\sin(\mu n+\lambda)x\\[5pt]
&+\tfrac12l\cos(\mu n-\lambda)x-\tfrac12k\sin(\mu n-\lambda)x
\end{aligned}
\]
in casu secundo. Per art. 24 autem substituere oportet pro $\cos(\mu n+\lambda)x$
sive $\cos(\tfrac12\pi+\lambda)x$, $\cos\pi a\cos(\tfrac12\pi-\lambda)x+\sin\pi a\sin(\tfrac12\pi-\lambda)x$;
atque pro $\sin(\mu n+\lambda)x$ sive $\sin(\tfrac12\pi+\lambda)x$,
$\sin\pi a\cos(\tfrac12\pi-\lambda)x-\cos\pi a\sin(\tfrac12\pi-\lambda)x$.
Quare habebimus in casu primo
\[
\begin{aligned}
&\tfrac12(k+k\cos\pi a+l\sin\pi a)\cos(\tfrac12\pi-\lambda)x\\[5pt]
&+\tfrac12(l+k\sin\pi a-l\cos\pi a)\sin(\tfrac12\pi-\lambda)x
\end{aligned}
\]
in casu secundo autem
\[
\begin{aligned}
&\tfrac12(l-l\cos\pi a+k\sin\pi a)\cos(\tfrac12\pi-\lambda)x\\[5pt]
&-\tfrac12(k+l\sin\pi a+k\cos\pi a)\sin(\tfrac12\pi-\lambda)x
\end{aligned}
\]
\SourceLeaf{316}
Sed ex aequatione $k\sin\tfrac12\pi a=l\cos\tfrac12\pi a$, quae in utroque casu
inter $k$ et $l$ locum habere debet (art. 24), nullo negotio deducitur
\[
\begin{aligned}
&\tfrac12(k+k\cos\pi a+l\sin\pi a)=k\\[5pt]
&\tfrac12(l+k\sin\pi a-l\cos\pi a)=l
\end{aligned}
\]
Hinc tandem colligitur, pro iis partibus in $X^{\prime\prime}$, quae ex terminis ultimis
\[
\begin{aligned}
&k\cos ny+l\sin ny
\end{aligned}
\]
cuiusvis coëfficientis $\gamma^\lambda$ vel $\delta^\lambda$ producerentur,
designante $\lambda$ indicem maiorem quam 0, statim substitui posse
\[
\begin{aligned}
&k\cos(\tfrac12\pi-\lambda)x+l\sin(\tfrac12\pi-\lambda)x\\[5pt]
&\qquad\text{in casu priore vel}\\[5pt]
&l\cos(\tfrac12\pi-\lambda)x-k\sin(\tfrac12\pi-\lambda)x\\[5pt]
&\qquad\text{in casu posteriore}
\end{aligned}
\]
Hoc modo loco functionis $X^{\prime\prime}$, quae ad ordinem $\tfrac12\pi+m^{\mathrm{tum}}$
ascenderet, aliam $X^{\prime\prime\prime\prime}$ nanciscimur, quae ordinem $\tfrac12\pi^{\mathrm{tum}}$
non egreditur. Nihil itaque superest, nisi ut coëfficientes cosinus et sinus arcus
$\tfrac12\pi x$, qui manifesto in hac functione iidem manserunt ut in $X^{\prime\prime}$, cum
coëfficientibus respondentibus in $X^{\prime\prime\prime}$ comparemus. Levi attentione autem
perspicitur, hosce terminos unice produci ex coëfficiente primo $\gamma$, et quidem
ex ultimis eius terminis; qui si per $k\cos ny+l\sin ny$ exhibentur, illi erunt
$k\cos\tfrac12\pi x+l\sin\tfrac12\pi x$, adeoque necessario identici cum
respondentibus in $X^{\prime\prime\prime}$. Hinc itaque colligitur, functionem $X^{\prime\prime\prime\prime}$, quae per
praecepta modo tradita loco functionis $X^{\prime\prime}$ obtinetur, cum functione $X^{\prime\prime\prime}$
prorsus identicam fieri.

\InterpolationArticle{27}
Pro eo itaque casu, ubi multitudo valorum propositorum functionis $X$, periodum
integram formantium, numerus compositus est $=\pi=\mu\nu$, per partitionem illius
periodi in $\nu$ periodos $\mu$ terminorum eandem functionem cunctis valoribus
datis satisfacientem eruere in artt. 25, 26 didicimus, quae per applicationem
immediatam theoriae generalis ad periodum totam prodiret: illam vero methodum
calculi mechanici taedium magis minuere, praxis tentantem docebit. Nulla iam
amplius explicatione opus erit, quomodo illa partitio adhuc ulterius extendi et ad
eum casum applicari possit, ubi multitudo omnium valorum propositorum numerus
e tribus pluribusve factoribus compositus est, e. g. si numerus $\mu$
\SourceLeaf{317}
rursus esset, compositus, in quo casu manifesto quaevis periodus $\mu$ terminorum
in plures periodos minores subdividi potest. Ceterum ex pluribus aliis
annotationibus applicationi practicae inservientibus hic sequentes tantummodo
attingemus. Valores talium aggregatorum
\[
\begin{aligned}
&A\cos\lambda a+B\cos\lambda b+C\cos\lambda c\\[5pt]
&\qquad{}+D\cos\lambda d+\text{etc.}=p\\[5pt]
&A\sin\lambda a+B\sin\lambda b+C\sin\lambda c\\[5pt]
&\qquad{}+D\sin\lambda d+\text{etc.}=q
\end{aligned}
\]
(ubi ut in praecedentibus, supponimus $b-a=c-b=d\quad c\ \text{etc.}=\tfrac1\mu360^{\mathord{0}}=\Delta$)
saepius, siquidem nondum est $a=0$, commodius determinantur per formulas
\[
\begin{aligned}
&A+B\cos\lambda\Delta+C\cos2\lambda\Delta\\[5pt]
&\qquad{}+D\cos3\lambda\Delta+\text{etc.}=P\\[5pt]
&B\sin\lambda\Delta+C\sin2\lambda\Delta\\[5pt]
&\qquad{}+D\sin3\lambda\Delta+\text{etc.}=Q
\end{aligned}
\]
$p=P\cos a-Q\sin a$, $q=P\sin a+Q\cos a$, sive etiam faciendo
$\frac QP=\operatorname{tang}\varphi$, atque $\frac P{\cos\varphi}=\frac Q{\sin\varphi}=R$,
per has $p=R\cos(\varphi+a)$, $q=R\sin(\varphi+a)$.

\InterpolationArticle{28}
\textit{Exemplum.} In commercio literario a clar. barone \textsc{de Zach} edito,
vol. X p. 188 invenitur tabula, limitem borealem et australem zodiaci
\textit{Palladis} exhibens. Utriusque limites declinatio tamquam functio periodica
ascensionis rectae spectatur, quae in tabula illa per singulos quinque gradus
progreditur. Ad illustrationem disquisitionum praecedentium applicationem ad
limitem borealem hic faciemus, cuius itaque declinatio nobis erit $X$, ascensio
recta $x$. Excerpimus ex tabula illa periodum sequentem 12 terminorum
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{r|r r l c r}
x&\multicolumn{5}{c}{X}\\ \hline
0^{\mathord{0}}&6^{\mathord{0}}&48^{\prime}&\text{Bor.}&=+&408^{\prime}\\
30&1&29&.\,.\,.\,.\,.\,.\,.&+&89\\
60&1&6&\text{Austr.}\,.\,.&-&66\\
90&0&10&\text{Bor.}\,.\,.\,.&+&10\\
120&5&38&.\,.\,.\,.\,.\,.\,.&+&338\\
150&13&27&.\,.\,.\,.\,.\,.\,.&+&807\\
180&20&38&.\,.\,.\,.\,.\,.\,.&+&1238\\
210&25&11&.\,.\,.\,.\,.\,.\,.&+&1511\\
240&26&23&.\,.\,.\,.\,.\,.\,.&+&1583\\
270&24&22&.\,.\,.\,.\,.\,.\,.&+&1462\\
300&19&43&.\,.\,.\,.\,.\,.\,.&+&1183\\
330&13&24&.\,.\,.\,.\,.\,.\,.&+&804
\end{array}
\]}
\SourceLeaf{318}
Distribuamus hanc periodum primo in tres periodos quaternorum terminorum
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{r r|r r|r r}
a=0^{\mathord{0}}&A=+408&a^{\prime}=30^{\mathord{0}}&A^{\prime}=+89&a^{\prime\prime}=60^{\mathord{0}}&A^{\prime\prime}=-66\\
b=90^{\mathord{0}}&B=+10&b^{\prime}=120^{\mathord{0}}&B^{\prime}=+338&b^{\prime\prime}=150^{\mathord{0}}&B^{\prime\prime}=+807\\
c=180^{\mathord{0}}&C=+1238&c^{\prime}=210^{\mathord{0}}&C^{\prime}=+1511&c^{\prime\prime}=240^{\mathord{0}}&C^{\prime\prime}=+1583\\
d=270^{\mathord{0}}&D=+1462&d^{\prime}=300^{\mathord{0}}&D^{\prime}=+1183&d^{\prime\prime}=330^{\mathord{0}}&D^{\prime\prime}=+804
\end{array}
\]}
In formula
\[
\begin{aligned}
&X^{\prime}={}\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x\\[5pt]
&+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x
\end{aligned}
\]
fit itaque
\[
\begin{aligned}
&\gamma=\tfrac14(A+B+C+D)=779^{\prime}{,}5\\[5pt]
&\gamma^{\prime}=\tfrac12(A\cos a+B\cos b+C\cos c+D\cos d)\\[5pt]
&=\tfrac12(A-C)=-415^{\prime}{,}0\\[5pt]
&\delta^{\prime}=\tfrac12(A\sin a+B\sin b+C\sin c+D\sin d)\\[5pt]
&=\tfrac12(B-D)=-726^{\prime}{,}0\\[5pt]
&\gamma^{\prime\prime}=\tfrac14(A\cos2a+B\cos2b+C\cos2c+D\cos2d)\\[5pt]
&=\tfrac14(A-B+C-D)\\[5pt]
&=+43^{\prime}{,}5\\[5pt]
&\delta^{\prime\prime}=\tfrac14(A\sin2a+B\sin2b+C\sin2c+D\sin2d)=0
\end{aligned}
\]
et similiter pro periodo secunda ac tertia. Hoc modo emergit
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{l|r|r|r|r|r|r}
\text{Pro periodo}&\text{ubi }y=4x&\gamma&\gamma^{\prime}&\delta^{\prime}&\gamma^{\prime\prime}&\delta^{\prime\prime}\\ \hline
\text{prima}&0^{\mathord{0}}&+779{,}5&-415{,}0&-726{,}0&+43{,}5&0\\
\text{secunda}&120^{\mathord{0}}&+780{,}2&-404{,}5&-721{,}4&+9{,}9&+17{,}1\\
\text{tertia}&240^{\mathord{0}}&+782{,}0&-413{,}5&-713{,}3&+11{,}7&-20{,}3
\end{array}
\]}
Hic porro exhibetur $\gamma$ per formulam
\[
\begin{aligned}
&\tfrac13(779^{\prime}{,}5+780{,}2+782{,}0)\\[5pt]
&+\tfrac23(779{,}5+780{,}2\cos120^{\mathord{0}}+782{,}0\cos240^{\mathord{0}})\cos4x\\[5pt]
&+\tfrac23(780{,}2\sin120^{\mathord{0}}+782{,}0\sin240^{\mathord{0}})\sin4x
\end{aligned}
\]
sive per
\[
\begin{aligned}
&780{,}6-1{,}1\cos4x-1{,}0\sin4x,\quad\text{et perinde}
\end{aligned}
\]
\[
\begin{aligned}
&\gamma^{\prime}\quad\text{per}\quad-411{,}0-4{,}0\cos4x+5{,}2\sin4x\\[5pt]
&\delta^{\prime}\quad\text{per}\quad-720{,}2-5{,}8\cos4x-4{,}7\sin4x\\[5pt]
&\gamma^{\prime\prime}\quad\text{per}\quad+21{,}7+21{,}8\cos4x-1{,}1\sin4x\\[5pt]
&\delta^{\prime\prime}\quad\text{per}\quad-1{,}1+1{,}1\cos4x+21{,}6\sin4x
\end{aligned}
\]
Quibus valoribus in $X^{\prime}$ substitutis prodit formula 12 valores propositos exhibens
\SourceLeaf{319}
\[
\begin{aligned}
&+780{,}6\\[5pt]
&-411{,}0\cos x-720{,}2\sin x\\[5pt]
&+43{,}4\cos2x-2{,}2\sin2x\\[5pt]
&-4{,}3\cos3x+5{,}5\sin3x\\[5pt]
&-1{,}1\cos4x-1.0\sin4x\\[5pt]
&+0{,}3\cos5x-0{,}3\sin5x\\[5pt]
&+0{,}1\cos6x
\end{aligned}
\]
Distribuamus secundo eandem periodum in quatuor periodos ternorum terminorum, quibus singulis itaque per formulam primi ordinis
\[
\begin{aligned}
&X^{\prime}=\gamma+\gamma^{\prime}\cos x+\delta^{\prime}\sin x
\end{aligned}
\]
satisfaciendum erit. Hic invenitur
\begin{center}
\begin{tabular}{r|c|r|r|r}
Pro periodo & ubi $y=3x$ & $\gamma$ & $\gamma^{\prime}$ & $\delta^{\prime}$\\\hline
prima & $0^{0}$ & $+776{,}3$ & $-368{,}3$ & $-718{,}8$\\
secunda & $90^{0}$ & $+786{,}0$ & $-414{,}5$ & $-676{,}0$\\
tertia & $180^{0}$ & $+785{,}0$ & $-453{,}0$ & $-721{,}1$\\
quarta & $270^{0}$ & $+775{,}0$ & $-408{,}2$ & $-765{,}0$
\end{tabular}
\end{center}
unde deducuntur formulae, sub quibus $\gamma,\gamma^{\prime},\delta^{\prime}$ exhibentur sequentes:
\[
\begin{aligned}
&\gamma\quad.\,.\,.\,.\quad+780{,}6-4{,}3\cos3x+5{,}5\sin3x\\[5pt]
&\qquad{}+0{,}1\cos6x\\[5pt]
&\gamma^{\prime}\quad.\,.\,.\,.\quad-411{,}0+42{,}3\cos3x-3{,}2\sin3x\\[5pt]
&\qquad{}+0{,}3\cos6x\\[5pt]
&\delta^{\prime}\quad.\,.\,.\,.\quad-720{,}2+1{,}2\cos3x+44{,}5\sin3x\\[5pt]
&\qquad{}+0{,}3\cos6x
\end{aligned}
\]
His valoribus in $\gamma+\gamma^{\prime}\cos x+\delta^{\prime}\sin x$ substitutis, partibusque ultimis in $\gamma,\gamma^{\prime},\delta^{\prime}$, quae $\cos6x$ continent, secundum praecepta art. 26 tractatis, prorsus eadem formula eruitur, ad quam supra pervenimus.
\InterpolationArticle{29}
Supersunt casus, ubi in functione $X$ vel cosinus vel sinus soli adsunt, quos in artt. 16, 17 generaliter tractavimus. Supponemus, ut in praecc., datam esse periodum $\mu$ terminorum, puta $X=A,B,C,D$ etc. pro $x=a,b,c,d$ etc. Duo vero casus hic probe distinguendi sunt. Aliter enim tractari debet

$1^{\mathrm{mo}}$ casus, ubi $a$ est complementum alicuius valorum sequentium $b,c,d$ etc. ad $360^{0}$ vel ad $0$ vel ad multiplum peripheriae. Sit hic terminus $a+\frac{k}{\mu}360^{0}$,
\SourceLeaf{320}
atque $a+\frac{k}{\mu}360^{0}+a=l\times360^{0}$, sive $a=(\mu l-k)\frac{180}{\mu}$. Quare in hoc casu $a$ per $\frac{180}{\mu}$ divisibilis erit, adeoque $\sin\mu a=0$; porro habetur $b=(\mu l-k+2)\frac{180^{0}}{\mu}$, atque $\sin\mu b=0$, et perinde de sequentibus $c,d$ etc. Supponendo itaque, $a$ esse minorem quam $\frac{360^{0}}{\mu}$, sed non negativum (quod permissum est, quum ab omnibus $a,b,c,d$ etc. multiplum proxime minus totius peripheriae subtrahere et ex residuis minimum, quod proprietate illa praeditum erit pro periodi initio accipere liceat), erit vel $a=0$, atque $b=\frac1\mu360^{0}$, $c=\frac2\mu360^{0}$, $d=\frac3\mu360^{0}$ etc.; vel $a=\frac1\mu180^{0}$, $b=\frac3\mu180^{0}$, $c=\frac5\mu180^{0}$, $d=\frac7\mu180^{0}$ etc.

aliter $2^{\mathrm{do}}$ casus, ubi non est complementum ullius valorum sequentium $b,c,d$ etc. ad $360^{0}$ vel $0$ vel multiplum peripheriae. Hic $a$ non erit divisibilis per $\frac{180^{0}}{\mu}$, adeoque $\sin\mu a=\sin\mu b=\sin\mu c=\sin\mu d$ etc. non $=0$.

In casu posteriore methodus generalis art. 16 statim applicari potest. In priore autem ex valoribus $a,b,c,d$ etc. (quos infra $360^{0}$ reductos esse supponimus), omnes antea reiicere oportet, qui sunt maiores quam $180^{0}$, quippe quorum complementa ad $360^{0}$ inter reliquos reperiuntur; insuperque, quando adsunt, valores $0$ et $180^{0}$, si in functione $X$ sinus soli occurrunt: sed quoniam applicatio methodi generalis hac ratione minus concinna evaderet, hunc casum alio modo infra absolvemus. Initium iam ab illo casu faciemus, ubi $\sin\mu a$ non est $=0$.
\InterpolationArticle{30}
Sit primo $X$ functio formae
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos2x+\alpha^{\prime\prime\prime}\cos3x+.\,.\,.+\alpha^{n}\cos nx
\end{aligned}
\]
unde esse debebit $\mu=n+1$. Hic habetur per lemma secundum art. 19
\[
\begin{aligned}
&(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\ \text{etc.}
\\[5pt]
&=\frac1{2^{\mu-1}}\times\frac{\cos\mu t-\cos\mu a}{\cos t-\cos a}\\[5pt]
&=\frac1{2^{\mu-1}\sin a}\{\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{etc.}+2\sin a\cos(\mu-1)t\}
\end{aligned}
\]
Facile scilicet confirmatur, productum ex aggregato secundae partis huius aequationis per $\cos t-\cos a$ fieri $=\sin a(\cos\mu t-\cos\mu a)$. Quare fit quoque, scribendo $a$ pro $t$
\[
\begin{aligned}
&(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\ \text{etc.}
\\[5pt]
&=\frac1{2^{\mu-1}\sin a}\{\sin\mu a+2\sin(\mu-1)a\cos a\\[5pt]
&\qquad+2\sin(\mu-2)a\cos2a+\text{etc.}+2\sin a\cos(\mu-1)a\}
\end{aligned}
\]
Aggregatum in hac expressione fit $=\mu\sin\mu a$, ut inde manifestum est, quod
\SourceLeaf{321}
\[
\begin{aligned}
&\text{terminus secundus}=\sin\mu a+\sin(\mu-2)a\\[5pt]
&\text{ultimus}=\sin\mu a-\sin(\mu-2)a\\[5pt]
&\text{porro terminus tertius}=\sin\mu a+\sin(\mu-4)a\\[5pt]
&\text{terminus penultimus}=\sin\mu a-\sin(\mu-4)a\\[5pt]
&\text{etc.}
\end{aligned}
\]
Hinc colligitur, coëfficientem ipsius $A$ in formula art. 16 pro $T$ fieri
\[
\begin{aligned}
&\frac1{\mu\sin\mu a}\{\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{etc.}+2\sin a\sin(\mu-1)t\}
\end{aligned}
\]
Prorsus similes expressiones proveniunt pro coëfficientibus ipsorum $B,C,D$ etc., mutando tantummodo $a$ in $b,c,d$ etc. Quamobrem statuendo
\[
\begin{aligned}
&\varepsilon=\frac1\mu(A+B+C+D+\text{etc.})\\[5pt]
&\varepsilon^{\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-1)a+B\sin(\mu-1)b\\[5pt]
&\qquad{}+C\sin(\mu-1)c+D\sin(\mu-1)d+\text{etc.}\}\\[5pt]
&\varepsilon^{\prime\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-2)a+B\sin(\mu-2)b\\[5pt]
&\qquad{}+C\sin(\mu-2)c+D\sin(\mu-2)d+\text{etc.}\}\\[5pt]
&\varepsilon^{\prime\prime\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-3)a+B\sin(\mu-3)b\\[5pt]
&\qquad{}+C\sin(\mu-3)c+D\sin(\mu-3)d+\text{etc.}\}\\[5pt]
&\text{etc.}\\[5pt]
&\varepsilon^{n}=\frac2{\mu\sin\mu a}(A\sin a+B\sin b\\[5pt]
&\qquad{}+C\sin c+D\sin d+\text{etc.})
\end{aligned}
\]
erit
\[
\begin{aligned}
&T=\varepsilon+\varepsilon^{\prime}\cos t+\varepsilon^{\prime\prime}\cos2t+\varepsilon^{\prime\prime\prime}\cos3t+\text{etc.}\\[5pt]
&\qquad{}+\varepsilon^{n}\cos nt
\end{aligned}
\]
Quum haec formula generaliter pro valore quocunque ipsius $t$ valere debeat, necessario cum $X$ identica fiet, mutata $t$ in $x$, adeoque coëfficientes $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. ipsis $\alpha^{\prime},\alpha^{\prime},\alpha^{\prime\prime}$ etc. resp. aequales.
\InterpolationArticle{31}
Quum per praecepta supra explicata functio $X^{\prime}$ formae
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+.\,.\,.+\gamma^{m}\cos mx\\[5pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+.\,.\,.\,.+\delta^{m}\sin mx
\end{aligned}
\]
quae omnibus $\mu$ valoribus propositis satisfaciat, et in qua sit $m=\frac12\mu-\frac12$ vel $\frac12\mu$, prout $\mu$ impar est vel par: operae pretium est, hanc functionem cum functione modo inventa
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos x+\varepsilon^{\prime\prime}\cos2x+\varepsilon^{\prime\prime\prime}\cos3x+.\,.\,.\\[5pt]
&\qquad{}+\varepsilon^{\mu-1}\cos(\mu-1)x
\end{aligned}
\]
\endgroup

\SourceLeaf{322}
comparare, quam per $X^{\prime\prime}$ exprimemus. Comparando valores coëfficientium
$\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc. in artt. 20, 22 traditos cum valoribus coëfficientium
$\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. modo inventis, invenitur
\[
\begin{aligned}
&\varepsilon=\gamma\\[5pt]
&\varepsilon^{\prime}=\gamma^{\prime}-\delta^{\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-1}=\delta^{\prime}\operatorname{cosec}\mu a\\[5pt]
&\varepsilon^{\prime\prime}=\gamma^{\prime\prime}-\delta^{\prime\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-2}=\delta^{\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\varepsilon^{\prime\prime\prime}=\gamma^{\prime\prime\prime}-\delta^{\prime\prime\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-3}=\delta^{\prime\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\text{etc. usque ad}\\[5pt]
&\left(\tfrac12\right)\varepsilon^m=\gamma^m-\delta^m\operatorname{cotang}\mu a,
\\[5pt]
&\left(\tfrac12\right)\varepsilon^{\mu-m}=\delta^m\operatorname{cosec}\mu a
\end{aligned}
\]
Factor $\tfrac12$ ipsis $\varepsilon^m$ et $\varepsilon^{\mu-m}$ praepositus tunc tantummodo valet, quando $\mu$ par
est, omittique debet, quando $\mu$ est impar. Quo pacto, in casu posteriore, ubi
$\mu-m=m+1$ manifesto omnes $\mu$ coëfficientes $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. per $\gamma,\gamma^{\prime},\delta^{\prime}$ etc.
determinati sunt; in priore vero, ubi $m=\mu-m$, pro coëfficiente $\varepsilon^{\frac12\mu}$ valores
duos $2\gamma^{\frac12\mu}-2\delta^{\frac12\mu}\cot\mu a$, $2\delta^{\frac12\mu}\operatorname{cosec}\mu a$ habemus, quorum aequalitatem ex aequatione
$\gamma^{\frac12\mu}\sin\tfrac12\mu a=\delta^{\frac12\mu}\cos\tfrac12\mu a$ facile perspicere, et pro quibus igitur etiam
hunc $\gamma^{\frac12\mu}-\delta^{\frac12\mu}\operatorname{cotg}\mu a+\delta^{\frac12\mu}\operatorname{cosec}\mu a$ adoptare possumus.

Hinc facile deducitur, esse in utroque casu
\[
\begin{aligned}
&X^{\prime\prime}-(X^{\prime}-\delta^{\prime}\sin x-\delta^{\prime\prime}\sin2x-\delta^m\sin3x-\text{etc.}-\delta^m\sin mx)\\[5pt]
&=-\operatorname{cotg}\mu a(\delta^{\prime}\cos x+\delta^{\prime\prime}\cos2x+\delta^{\prime\prime\prime}\cos3x+\mathinner{.\,.\,.}+\delta^m\cos mx)\\[5pt]
&\quad+\operatorname{cosec}\mu a(\delta^{\prime}\cos(\mu-1)x+\delta^{\prime\prime}\cos(\mu-2)x+\mathinner{.\,.\,.}+\delta^m\cos(\mu-m)x)
\end{aligned}
\]
Hinc patet, $X^{\prime\prime}$ ex $X^{\prime}$ deduci, si pro quovis termino $\delta^\lambda\sin\lambda x$ substituatur
\[
\begin{aligned}
&-\operatorname{cotg}\mu a\,\delta^\lambda\cos\lambda x+\operatorname{cosec}\mu a\,\delta^\lambda\cos(\mu-\lambda)x
\end{aligned}
\]
sive
\[
\begin{aligned}
&\frac{-\delta^\lambda\cos\mu a\cos\lambda x+\delta^\lambda\cos(\mu-\lambda)x}{\sin\mu a}
\end{aligned}
\]
cuius praecepti comparationem cum iis, quae in art. 24 explicata sunt, lectoribus
linquimus.

\InterpolationArticle{32}
Si functio $X$ cum $\cos nx$ non abrumpitur, sed ulterius excurrit, terminis
sequentibus per $\alpha^\mu\cos\mu x+\alpha^{\mu+1}\cos(\mu+1)x+\text{etc.}$ expressis, habebimus
\SourceLeaf{323}
\[
\begin{aligned}
&\varepsilon=\alpha+\alpha^\mu\cos\mu a+\alpha^{2\mu}\cos2\mu a+\text{etc.}\\[5pt]
&\varepsilon^{\prime}=\frac{1}{\sin\mu a}\{\alpha^{\prime}\sin\mu a+\alpha^{\mu+1}\sin2\mu a+\alpha^{2\mu+1}\sin3\mu a+\text{etc.}\\[5pt]
&\qquad-\alpha^{2\mu-1}\sin\mu a-\alpha^{3\mu-1}\sin2\mu a-\alpha^{4\mu-1}\sin3\mu a-\text{etc.}\}\\[5pt]
&\varepsilon^{\prime\prime}=\frac{1}{\sin\mu a}\{\alpha^{\prime\prime}\sin\mu a+\alpha^{\mu+2}\sin2\mu a+\alpha^{2\mu+2}\sin3\mu+\text{etc.}\\[5pt]
&\qquad-\alpha^{2\mu-2}\sin\mu a-\alpha^{3\mu-2}\sin2\mu a-\alpha^{4\mu-2}\sin3\mu a-\text{etc.}\}\\[5pt]
&\text{etc.}\\[5pt]
&\varepsilon^{\rho-1}=\frac{1}{\sin\mu a}\{\alpha^{\mu-1}\sin\mu a+\alpha^{2\mu-1}\sin2\mu a+\alpha^{3\mu-1}\sin3\mu a+\text{etc.}\\[5pt]
&\qquad-\alpha^{\mu+1}\sin\mu a-\alpha^{2\mu+1}\sin2\mu a-\alpha^{3\mu+1}\sin3\mu a-\text{etc.}\}
\end{aligned}
\]
ex quibus formulis iudicari potest, quatenus differentiam coëfficientium $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc.
a veris $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. negligere liceat. In hoc itaque casu functio $X^{\prime\prime}$ non erit
$X$ ipsa, cum qua tamen in eo convenit, quod omnibus $\mu$ valoribus propositis satisfacit.
Omnes autem similes functiones his valoribus satisfacientes sub forma
$X^{\prime\prime}+Y(\cos\mu x-\cos\mu a)$ contenti erunt, designante $Y$ functionem indefinitam
arcus $x$ eiusdem formae ut $X$, scilicet a sinubus liberam. Functio $X^{\prime\prime}$ erit
unica ordinis $\mu-1^{\mathrm{ti}}$: quaevis alia similis valoribus datis satisfaciens ad ordinem
altiorem ascendet. Quodsi talis functio $X^{\prime\prime\prime}$ aliunde constaret, omnes
similes functiones, per quos valores dati repraesentantur, in hac quoque forma
$X^{\prime\prime\prime}+Y(\cos\mu x-\cos\mu a)$ contenti erunt, poteritque $Y$ ita determinari, ut functio
ad ordinem $\mu-1^{\mathrm{tum}}$ depressa prodeat, quae erit ipsa $X^{\prime\prime}$. Methodus vero facillima
ad hunc finem videtur esse, si primo ex $X^{\prime\prime\prime}$ derivetur $X^{\prime}$ per art. 24 atque
hinc $X^{\prime\prime}$ per art. 31. Sit itaque terminus quicunque in $X^{\prime\prime\prime}$ $L\cos\lambda x$, ponaturque
$\lambda=k\mu+\lambda^{\prime}$, ita ut sit $\lambda^{\prime}<\mu$ atque $k$ integer. Tunc per art. 24 pro
illo termino scribi debebit in $X^{\prime}$
\[
\begin{aligned}
&L\cos k\mu a\cos\lambda^{\prime}x-L\sin k\mu a\sin\lambda^{\prime}x,
\\[5pt]
&\qquad\text{si }\lambda^{\prime}<\tfrac12\mu,\quad\text{neque vero }\lambda^{\prime}=0\\[5pt]
&L\cos(k+1)\mu a\cos(\mu-\lambda^{\prime})x+L\sin(k+1)\mu a\sin(\mu-\lambda^{\prime})x.
\\[5pt]
&\qquad\text{si }\lambda^{\prime}>\tfrac12\mu\\[5pt]
&L\cos\tfrac12\mu a\cos(k+\tfrac12)\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad{}+L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\sin\tfrac12\mu x,
\\[5pt]
&\qquad\text{si }\lambda^{\prime}=\tfrac12\mu
\end{aligned}
\]
Hinc autem prodit in $X^{\prime\prime}$, per art. praec. in casu primo
\[
\begin{aligned}
&L\cos k\mu a\cos\lambda^{\prime}x+L\sin k\mu a\operatorname{cotang}\mu a\cos\lambda^{\prime}x\\[5pt]
&\qquad{}-L\sin k\mu a\operatorname{cosec}\mu a\cos(\mu-\lambda^{\prime})x
\end{aligned}
\]
in casu secundo
\[
\begin{aligned}
&L\cos(k+1)\mu a\cos(\mu-\lambda^{\prime})x-L\sin(k+1)\mu a\operatorname{cotg}\mu a\cos(\mu-\lambda^{\prime})x\\[5pt]
&\qquad+L\sin(k+1)\mu a\operatorname{cosec}\mu a\cos\lambda^{\prime}x
\end{aligned}
\]
\SourceLeaf{324}
in casu tertio
\[
\begin{aligned}
&L\cos\tfrac12\mu a\cos(k+\tfrac12)\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad{}-L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\operatorname{cotg}\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad+L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\operatorname{cosec}\mu a\cos\tfrac12\mu x
\end{aligned}
\]
quae expressio in omnibus tribus casibus reducitur ad
\[
\begin{aligned}
&\frac{L\sin(k+1)\mu a\cos\lambda^{\prime}x-L\sin k\mu a\cos(\mu-\lambda^{\prime})x}{\sin\mu a}
\end{aligned}
\]
Quoties autem $\lambda^{\prime}=0$, habemus in $X^{\prime}$ simpliciter $L\cos k\mu a$, qui terminus
sine variatione in $X^{\prime\prime}$ retinetur.

\InterpolationArticle{33}
Sit secundo $X$ functio formae
\[
\begin{aligned}
&\beta^{\prime}\sin x+\beta^{\prime\prime}\sin2x+\beta^{\prime\prime\prime}\sin3x+\text{etc.}+\beta^n\sin nx
\end{aligned}
\]
unde esse debebit $\mu=n$. Hic fit, ex art. 30, coëfficiens ipsius $A$ in formula
secunda art. 16 pro $T$
\[
\begin{aligned}
&=\frac{1}{\mu\sin\mu a}\times\frac{\sin t}{\sin a}(\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{etc.}\\[5pt]
&\qquad+2\sin a\cos(\mu-1)t)\\[5pt]
&=\frac{1}{\mu\sin\mu a}(2\cos(\mu-1)a\sin t+2\cos(\mu-2)a\sin2t\\[5pt]
&\qquad{}+2\cos(\mu-3)a\sin3t+\text{etc.}\\[5pt]
&\qquad+2\cos a\sin(\mu-1)t+\sin\mu t)
\end{aligned}
\]
Prorsus similes expressiones pro coëfficientibus ipsorum $B,C,D$ etc. prodeunt,
mutato tantummodo arcu $a$ in $b,c,d$ etc. Quamobrem faciendo
\[
\begin{aligned}
&\zeta^{\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-1)a+B\cos(\mu-1)b\\[5pt]
&\qquad{}+C\cos(\mu-1)c+D\cos(\mu-1)d+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-2)a+B\cos(\mu-2)b\\[5pt]
&\qquad{}+C\cos(\mu-2)c+D\cos(\mu-2)d+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-3)a+B\cos(\mu-3)b\\[5pt]
&\qquad{}+C\cos(\mu-3)c+D\cos(\mu-3)d+\text{etc.}\}\\[5pt]
&\text{etc.}\\[5pt]
&\zeta^{\mu-1}=\frac{2}{\mu\sin\mu a}\{A\cos a+B\cos b+C\cos c+D\cos d+\text{etc.}\}\\[5pt]
&\zeta^\mu=\frac{1}{\mu\sin\mu a}\{A+B+C+D+\text{etc.}\}
\end{aligned}
\]
erit
\[
\begin{aligned}
&T=\zeta^{\prime}\sin t+\zeta^{\prime\prime}\sin2t+\zeta^{\prime\prime\prime}\sin3t+\text{etc.}+\zeta^\mu\sin\mu t
\end{aligned}
\]
Quum haec formula generaliter pro valore quocunque ipsius $t$ valeat, necessario
\SourceLeaf{325}
cum $X$ identica erit. mutando $t$ in $x$, unde coëfficientes $\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}$ etc. ipsis $\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}$ etc. resp. aequales erunt.

\InterpolationArticle{34}
Si ut in art. 31 omnibus valoribus propositis per functionem talem
\[
\begin{aligned}
&X^{\prime}={}\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\text{etc.}+\gamma^{m}\cos mx\\[5pt]
&+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\text{etc.}+\delta^{m}\sin mx
\end{aligned}
\]
satisfactum est, existente $m=\tfrac{1}{2}\mu-\tfrac{1}{2}$ vel $=\tfrac{1}{2}\mu$, prout $\mu$ impar vel par est, comparatio huius functionis cum hac
\[
\begin{aligned}
&X^{\prime\prime}=\zeta^{\prime}\sin x+\zeta^{\prime\prime}\sin 2x+\zeta^{\prime\prime\prime}\sin 3x+\text{etc.}+\zeta^{\mu}\sin\mu x
\end{aligned}
\]
quam in art. praec. eruimus, hasce aequationes suppeditant:
\[
\begin{aligned}
&\zeta^{\mu}=\gamma\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime}=\delta^{\prime}+\gamma^{\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-1}=\gamma^{\prime}\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime\prime}=\delta^{\prime\prime}+\gamma^{\prime\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-2}=\gamma^{\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime\prime\prime}=\delta^{\prime\prime\prime}+\gamma^{\prime\prime\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-3}=\gamma^{\prime\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\text{etc. usque ad}\\[5pt]
&(\tfrac{1}{2})\zeta^{m}=\delta^{m}+\gamma^{m}\operatorname{cotg}\mu a,\\[5pt]
&(\tfrac{1}{2})\zeta^{\mu-m}=\gamma^{m}\operatorname{cosec}\mu a
\end{aligned}
\]
ubi factor $\tfrac{1}{2}$ coëfficientibus $\zeta^{m},\zeta^{\mu-m}$ praepositus pro eo tantum casu valet, ubi $\mu$ par est, pro altero vero, ubi $\mu$ impar est, omitti debet. In casu itaque posteriore ubi $\mu-m=m+1$, pro quovis coëfficiente $\zeta^{\prime},\zeta^{\prime\prime}$ etc. valorem unum per $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ etc. et $\delta^{\prime},\delta^{\prime\prime}$ etc. habemus; in priore vero, ubi $\mu-m=m$, pro coëfficiente $\zeta^{\frac{1}{2}\mu}$ duos aequales, pro quibus etiam valor $\delta^{\frac{1}{2}\mu}+\gamma^{\frac{1}{2}\mu}\operatorname{cotg}\mu a+\gamma^{\frac{1}{2}\mu}\operatorname{cosec}\mu a$ adoptari potest. Hinc colligitur
\[
\begin{aligned}
&X^{\prime\prime}={}X^{\prime}-\gamma-\gamma^{\prime}\cos x-\gamma^{\prime\prime}\cos 2x-\text{etc.}-\gamma^{m}\cos mx\\[5pt]
&+\operatorname{cotg}\mu a(\gamma^{\prime}\sin x+\gamma^{\prime\prime}\sin 2x+\gamma^{\prime\prime\prime}\sin 3x+\text{etc.}+\gamma^{m}\sin mx)\\[5pt]
&+\operatorname{cosec}\mu a(\gamma\sin\mu x+\gamma^{\prime}\sin(\mu-1)x\\[5pt]
&\qquad{}+\gamma^{\prime\prime}\sin(\mu-2)x+\text{etc.}+\gamma^{\mu-m}\sin(\mu-m)x).
\end{aligned}
\]
Quamobrem ex $X^{\prime}$ producitur $X^{\prime\prime}$, scribendo pro $\gamma$, $\gamma\operatorname{cosec}\mu a\sin\mu x=\frac{\gamma\sin\mu x}{\sin\mu a}$ et, pro quovis termino $\gamma^{\lambda}\cos\lambda x$
\SourceLeaf{326}
\[
\begin{aligned}
&\gamma^{\lambda}\operatorname{cotg}\mu a\sin\lambda x\\[5pt]
&\qquad{}+\gamma^{\lambda}\operatorname{cosec}\mu a\sin(\mu-\lambda)x
\\[5pt]
&\text{sive}\quad
\frac{\gamma^{\lambda}\cos\mu a\sin\lambda x+\gamma^{\lambda}\sin(\mu-\lambda)x}{\sin\mu a}
\end{aligned}
\]
quod praeceptum lectores cum iis, quae in art. 24 tradidimus, ipsi comparent.

\InterpolationArticle{35}
Si functio $X$ cum $\sin nx$ non abrumpitur, sed ulterius excurrit, terminis sequentibus per $\delta^{\mu+1}\sin(\mu+1)x+\delta^{\mu+2}\sin(\mu+2)x$ etc. expressis, habebimus:
\[
\begin{aligned}
&\zeta^{\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime}\sin\mu a+\delta^{\mu+1}\sin 2\mu a+\delta^{2\mu+1}\sin 3\mu a+\text{etc.}\\[5pt]
&\qquad+\delta^{2\mu-1}\sin\mu a+\delta^{3\mu-1}\sin 2\mu a+\delta^{4\mu-1}\sin 3\mu a+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime\prime}\sin\mu a+\delta^{\mu+2}\sin 2\mu a+\delta^{2\mu+2}\sin 3\mu a+\text{etc.}\\[5pt]
&\qquad+\delta^{2\mu-2}\sin\mu a+\delta^{3\mu-2}\sin 2\mu a+\delta^{4\mu-2}\sin 3\mu a+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime\prime\prime}\sin\mu a+\delta^{\mu+3}\sin 2\mu a+\delta^{2\mu+3}\sin 3\mu a+\text{etc.}\\[5pt]
&\qquad+\delta^{2\mu-3}\sin\mu a+\delta^{3\mu-3}\sin 2\mu a+\delta^{4\mu-3}\sin 3\mu a+\text{etc.}\}
\end{aligned}
\]
etc. Pro coëfficiente ultimo autem
\[
\begin{aligned}
&\zeta^{\mu}=\frac{1}{\sin\mu a}(\delta^{\mu}\sin\mu a+\delta^{2\mu}\sin 2\mu a+\delta^{3\mu}\sin 3\mu a+\text{etc.})
\end{aligned}
\]
Hae formulae ostendunt, quatenus differentia inter $X$ et $X^{\prime\prime}$ negligi possit. Haec posterior formula simplicissima erit inter omnes similes, per quas $\mu$ valoribus propositis satisfit; hae vero omnes in formula $X^{\prime\prime}+Y\sin x(\cos\mu x-\cos\mu a)$ contentae erunt, designante $Y$, ut in art. 32 functionem indefinitam arcus $x$ a sinubus liberam. Et generaliter, si $X^{\prime\prime\prime}$ est functio quaecunque eiusdem formae ut $X$, i. e. solos sinus continens, per quam $\mu$ valoribus datis satisfit, formula $X^{\prime\prime\prime}+Y\sin x(\cos\mu x-\cos\mu a)$ omnes huiusmodi functiones continebit, quae si $Y$ rite determinatur, ad ordinem $\mu^{\mathrm{tum}}$ deprimi potest, quo pacto necessario functio $X^{\prime\prime}$ ipsa prodire debet. Prorsus simili modo ut in art. 32 regula generalis sequens ad hunc finem eruitur: Pro quovis termino in $X^{\prime\prime\prime}$ tali $L\sin\lambda x$, ubi $\lambda$ est maior quam $\mu$, substituere oportet in $X^{\prime\prime}$, faciendo $\lambda=k\mu+\lambda^{\prime}$, ita ut $k\mu$ sit multiplum ipsius $\mu$ proxime minus quam $\lambda$ adeoque $\lambda^{\prime}$ inter limites $1$ et $\mu$ incl. situs, terminos
\[
\begin{aligned}
&L\frac{\sin(k+1)\mu a}{\sin\mu a}\sin\lambda^{\prime}x+L\frac{\sin k\mu a}{\sin\mu a}\sin(\mu-\lambda^{\prime})x
\end{aligned}
\]
qui, quoties fit $\lambda^{\prime}=\mu$, ad unum $L\frac{\sin\lambda a}{\sin\mu a}\sin\mu x$ reducuntur.
\SourceLeaf{327}
\InterpolationArticle{36}
Transformationes in art. praec. atque in art. 32 traditae concinnius ex theoremate quodam generali deduci possunt, quod quum per se quoque satis elegans sit, paucis hic adhuc attingemus.

\textsc{Theorema.} \textit{Designantibus $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ numeros integros quoscunque. $\mu$ numerum integrum, qui differentias inter illos, $\lambda^{\prime}-\lambda,\lambda^{\prime\prime}-\lambda^{\prime},\lambda-\lambda^{\prime\prime}$ metitur (e. g. unitatem), $x$ arcum indefinitum, $a$ arcum definitum: functiones}
\[
\begin{aligned}
&P=\sin(\lambda^{\prime}-\lambda^{\prime\prime})a\cos\lambda x+\sin(\lambda^{\prime\prime}-\lambda)a\cos\lambda^{\prime}x+\sin(\lambda-\lambda^{\prime})a\cos\lambda^{\prime\prime}x\\[5pt]
&Q=\sin(\lambda^{\prime}-\lambda^{\prime\prime})a\sin\lambda x+\sin(\lambda^{\prime\prime}-\lambda)a\sin\lambda^{\prime}x+\sin(\lambda-\lambda^{\prime})a\cos\lambda^{\prime\prime}x
\end{aligned}
\]
\textit{per} $\cos\mu x-\cos\mu a$ \textit{erunt divisibiles.}

\textit{Demonstr.} Quando $\lambda$ per $\mu$ divisibilis est, ideoque etiam $\lambda^{\prime},\lambda^{\prime\prime}$ per $\mu$ divisibiles erunt, facile confirmatur, valorem ipsarum $P,Q$, si substituatur $x=a$, esse identice $=0$; quare $P$ non mutabitur, si pro
\[
\begin{array}{lll}
\cos\lambda x&\text{substituitur}&\cos\lambda x-\cos\lambda a\\
\cos\lambda^{\prime}x&&\cos\lambda^{\prime}x-\cos\lambda^{\prime}a\\
\cos\lambda^{\prime\prime}x&&\cos\lambda^{\prime\prime}x-\cos\lambda^{\prime\prime}a
\end{array}
\]
neque $Q$, si pro
\[
\begin{array}{lll}
\sin\lambda x&\text{substituitur}&\displaystyle\sin\lambda x-\frac{\sin\lambda a\sin\mu x}{\sin\mu a}\\[6pt]
\sin\lambda^{\prime}x&&\displaystyle\sin\lambda^{\prime}x-\frac{\sin\lambda^{\prime}a\sin\mu x}{\sin\mu a}\\[6pt]
\sin\lambda^{\prime\prime}x&&\displaystyle\sin\lambda^{\prime\prime}x-\frac{\sin\lambda^{\prime\prime}a\sin\mu x}{\sin\mu a}
\end{array}
\]
Sed hae sex expressiones per $\cos\mu x-\cos\mu a$ divisibiles sunt, quod pro valore positivo ipsius $\lambda$ de prima et quarta ostendisse sufficit. Scilicet facile per multiplicationem confirmatur, esse
\[
\begin{aligned}
&\sin\mu a(\cos\lambda x-\cos\lambda a)\\[5pt]
&=(\cos\mu x-\cos\mu a)\{2\sin\mu a\cos(\lambda-\mu)x+2\sin 2\mu a\cos(\lambda-2\mu)x\\[5pt]
&\quad \qquad+2\sin 3\mu a\cos(\lambda-3\mu)x+\text{etc.}+2\sin(\lambda-\mu)a\cos\mu x+\sin\lambda a\}
\end{aligned}
\]
\[
\begin{aligned}
&\sin\mu a\sin\lambda x-\sin\lambda a\sin\mu x\\[5pt]
&=(\cos\mu x-\cos\mu a)\{2\sin\mu a\sin(\lambda-\mu)x+2\sin 2\mu a\sin(\lambda-2\mu)x\\[5pt]
&\quad \qquad+2\sin 3\mu a\sin(\lambda-3\mu)x+\text{etc.}+2\sin(\lambda-\mu)a\sin\mu x\}
\end{aligned}
\]
Casus, ubi $\lambda$ est negativus, ad hunc sponte reducitur. Hinc patet, functiones
\SourceLeaf{328}
$P$, $Q$ ex partibus per $\cos\mu x-\cos\mu a$ divisibiles compositas, ideoque ipsas quoque per hunc divisorem divisibiles esse.

II. Quando $\lambda$ per $\mu$ non est divisibilis, sit $l$ numerus integer arbitrarius per $\mu$ divisibilis, ponaturque $\lambda=l+\theta$, $\lambda^{\prime}=l^{\prime}+\theta$, $\lambda^{\prime\prime}=l^{\prime\prime}+\theta$, unde etiam $l^{\prime}$, $l^{\prime\prime}$ per $\mu$ divisibiles erunt. Iam patet, si ponatur
\[
\begin{aligned}
&\sin(l^{\prime}-l^{\prime\prime})a\cos lx+\sin(l^{\prime\prime}-l)a\cos l^{\prime}x+\sin(l-l^{\prime})a\cos l^{\prime\prime}x=P^{\prime}\\[5pt]
&\sin(l^{\prime}-l^{\prime\prime})a\sin lx+\sin(l^{\prime\prime}-l)a\sin l^{\prime}x+\sin(l-l^{\prime})a\sin l^{\prime\prime}x=Q^{\prime}
\end{aligned}
\]
fieri
\[
\begin{aligned}
&P=P^{\prime}\cos\theta x-\theta^{\prime}\sin\theta x,\quad Q=P^{\prime}\sin\theta x+Q^{\prime}\cos\theta x,
\end{aligned}
\]
atque functiones $P^{\prime}$, $Q^{\prime}$, quippe quae sub casum primum iam absolutum pertinent, per $\cos\mu x-\cos\mu a$ divisibiles: hinc manifesto etiam $P$ et $Q$ per $\cos\mu x-\cos\mu a$ divisibiles erunt. Q.~E.~D. Ceterum demonstratio casus primi ita perfecta est, ut non sine quibusdam explicationibus applicari possit, quoties $\sin\mu a=0$; tunc vero fit $P=0$, $Q=0$, ita ut demonstratione omnino non opus sit.

Quodsi itaque ponitur $\lambda-\lambda^{\prime}=k\mu$, $\lambda-\lambda^{\prime\prime}=(k+1)\mu$, patet, per $\cos\mu x-\cos\mu a$ divisibiles esse
\[
\begin{aligned}
&\sin\mu a\cos\lambda x-\sin(k+1)\mu a\cos\lambda^{\prime}x+\sin k\mu a\cos(\lambda^{\prime}-\mu)x\\[5pt]
&\sin\mu a\sin\lambda x-\sin(k+1)\mu a\sin\lambda^{\prime}x+\sin k\mu a\sin(\lambda^{\prime}-\mu)x
\end{aligned}
\]
adeoque etiam
\[
\begin{aligned}
&\displaystyle\cos\lambda x-\frac{\sin(k+1)\mu a\cos\lambda^{\prime}x-\sin k\mu a\cos(\mu-\lambda^{\prime})x}{\sin\mu a}\\[5pt]
&\displaystyle\sin\lambda x-\frac{\sin(k+1)\mu a\sin\lambda^{\prime}x+\sin k\mu a\sin(\mu-\lambda^{\prime})x}{\sin\mu a}
\end{aligned}
\]
unde ratio substitutionum in artt. 32, 35 statim elucet: quotiens enim ex divisione posteriore e solis sinubus constabit, adeoque manifesto denuo per $\sin x$ divisibilis erit.

\InterpolationArticle{37}

In artt. 30---36 supposuimus, $\sin\mu a$ non esse $=0$: superest itaque, ut easdem disquisitiones pro eo casu resumamus, ubi $\sin\mu a=0$. Hic statim supponemus, esse $a=0$, vel $a=\frac{180^{\mathord{0}}}{\mu}$.
\SourceLeaf{329}
\par Sit primo $X$ functio formae
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{etc.}+\gamma^n\cos nx
\end{aligned}
\]
adeoque multitudo coëfficientium incognitorum $=1+n$. Iam scimus, ex omnibus valoribus propositis functionis $X$ eos reiici debere, qui respondent valori ipsius maiori quam $180^{\mathord{0}}$: quatuor itaque casus hic sunt distinguendi:

1) quando $\mu$ par, atque $a=0$, erit $180^{\mathord{0}}$ valor $\frac12\mu+1^{\mathrm{tus}}$ ipsius $x$; quare quum sequentes reiici debeant, remanent valores $\frac12\mu+1$. Hinc esse debebit $n=\frac12\mu$.

2) quando $\mu$ par, atque $a=\frac{180^{\mathord{0}}}{\mu}$. valor $\frac12\mu^{\mathrm{tus}}$ ipsius $x$ erit $180^{\mathord{0}}-\frac{180^{\mathord{0}}}{\mu}$; sequentes, qui fiunt maiores quam $180^{\mathord{0}}$, reiiciendi sunt. Hinc esse debebit $n=\frac12\mu-1$.

3) quando $\mu$ impar est, atque $a=0$, fit valor $\frac12\mu+\frac12^{\mathrm{tus}}=180^{\mathord{0}}-\frac{180^{\mathord{0}}}{\mu}$, et

4) quando $\mu$ impar est, atque $a=\frac{180^{\mathord{0}}}{\mu}$, fit valor $\frac12\mu+\frac12^{\mathrm{tus}}=180^{\mathord{0}}$: sequentes in utroque casu reici debent, adeoque erit $n=\frac12\mu-\frac12$.

Iam quoniam methodus in praecc. adhibita ad casum praesentem, ubi pars valorum datorum a periodo completa antea rescindenda esset, non sine quibusdam ambagibus applicari posset, methodum sequentem praeferimus.

Si per praecepta artt. 20, 22 functio formae
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{etc.}+\gamma^m\cos mx\\[5pt]
&{}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\mathrm{etc.}+\delta^m\sin mx
\end{aligned}
\]
investigatur, per quam omnibus $\mu$ valoribus datis satisfit. et in qua $m=\frac12\mu-\frac12$ vel $=\frac12\mu$, prout $\mu$ impar est vel par, coëfficientes $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ etc. sponte fient $=0$. Nullo enim negotio patet, in expressione tali
\[
\begin{aligned}
&A\sin\lambda a+B\sin\lambda b+C\sin\lambda c+D\sin\lambda d+\mathrm{etc.}
\end{aligned}
\]
fieri vel partem primam $=0$, atque ultimam $=-B\sin\lambda b$, penultimam $=-C\sin\lambda c$, antepenultimam $=-D\sin\lambda d$ etc. puta quando $a=0$; vel ultimam $=-A\sin\lambda a$, penultimam $=-B\sin\lambda b$, antepenultimam $=-C\sin\lambda c$ etc., quando $a=\frac{180^{\mathord{0}}}{\mu}$, quum pro talibus valoribus ipsius $x$, quorum alter alterius complementum ad $360^{\mathord{0}}$ est, valores functionis $X$ aequales sint. Quamobrem functio
\[
\begin{aligned}
&X^{\prime}=\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{etc,}+\gamma^m\cos mx
\end{aligned}
\]
\SourceLeaf{330}
in qua coëfficientes $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ etc. determinantur per formulas
\[
\begin{aligned}
&\gamma = \frac{1}{\mu}(A+B+C+D+\mathrm{etc.})\\[5pt]
&\gamma^{\prime} = \frac{2}{\mu}(A\cos a+B\cos b+C\cos c+D\cos d+\mathrm{etc.})\\[5pt]
&\gamma^{\prime\prime} = \frac{2}{\mu}(A\cos 2a+B\cos 2b+C\cos 2c+D\cos 2d+\mathrm{etc.})
\end{aligned}
\]
etc., ultimus autem, quando $\mu$ par est atque adeo $m=\frac12\mu$, per hanc
\[
\begin{aligned}
&\gamma^m=\frac{1}{\mu}(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathrm{etc.})
\end{aligned}
\]
necessario cum functione $X$ identica erit, siquidem haec non est gradus altioris
quam supra definivimus. Namque in casibus $3$ et $4$ $X$ est ordinis
$\frac12\mu-\frac12{}^{\mathrm{ti}}$, i. e.
eiusdem ut $X^{\prime}$ et proin per art. 24 cum $X^{\prime}$ identica. In casu primo $X$ est eiusdem ordinis ut $X^{\prime}$ et in casu secundo non maioris, quare tum hic tum illic omnes
termini saltem usque ad ordinem $\frac12\mu-1^{\mathrm{tum}}$ in utraque functione convenient
(art. 24). Terminos ordinis $\frac12\mu^{\mathrm{ti}}$ in his functionibus quoque convenire debere.
inde per eundem art.24 patet, quod in $X$ aequatio conditionalis $K\sin ma=L\cos ma$
locum habet; scilicet fit $L=0$, atque in casu primo $\sin ma=0$, in secundo,
ubi $X$ ad ordinem $\frac12\mu-1$ tantummodo ascendit, $K=0$. Ceterum in casu
secundo $X^{\prime}$ ordinis altioris esse videtur quam $X$, sed in hoc casu terminus ordinis $\frac12\mu^{\mathrm{ti}}$ in $X^{\prime}$ quoque evanescit, quum fiat
\[
\begin{aligned}
&\gamma^{\frac12\mu}=\frac{1}{\mu}(A\cos 90^{{\mathord{0}}}+B\cos 270^{{\mathord{0}}}+C\cos 450^{{\mathord{0}}}+D\cos 630^{{\mathord{0}}}+\mathrm{etc.})=0
\end{aligned}
\]
ita ut in hoc quoque casu $X^{\prime}$ revera sit ordinis $m-1^{\mathrm{ti}}$ sive $\frac12\mu-1^{\mathrm{ti}}$.

\InterpolationArticle{38}

Si functio $X$ cum termino $\cos nx$ non abrumpitur, sed ulterius excurrit:
denotatis terminis sequentibus per $\alpha^{n+1}\cos(n+1)x+\alpha^{n+2}\cos(n+2)x+\mathrm{etc.}$ erit
per artt. 21, 23
\[
\begin{aligned}
&\gamma = \alpha\pm\alpha^{\mu}+\alpha^{2\mu}\pm\mathrm{etc.}\\[5pt]
&\gamma^{\prime} = \alpha^{\prime}\pm\alpha^{\mu-1}\pm\alpha^{\mu+1}+\alpha^{2\mu-1}+\alpha^{2\mu+1}\pm\mathrm{etc.}\\[5pt]
&\gamma^{\prime\prime} = \alpha^{\prime\prime}\pm\alpha^{\mu-2}\pm\alpha^{\mu+2}+\alpha^{2\mu-2}+\alpha^{2\mu+2}\pm\mathrm{etc.}\\[5pt]
&\gamma^{\prime\prime\prime} = \alpha^{\prime\prime\prime}\pm\alpha^{\mu-3}\pm\alpha^{\mu+3}+\alpha^{2\mu-3}+\alpha^{2\mu+3}\pm\mathrm{etc.}
\end{aligned}
\]
et sic porro usque ad ultimum $\gamma^m$, quando $\mu$ impar est, vel ad penultimum
$\gamma^{m-1}$, quando $\mu$ par est; signum inferius hic valet, quoties $a=\frac{180^{{\mathord{0}}}}{\mu}$, adeoque
\SourceLeaf{331}
in casu $2$ et $4$. superius in casu $1$ et $2$; denique pro ultimo habebitur in casu
primo
\[
\begin{aligned}
&\gamma^m=\alpha^m+\alpha^{3m}+\alpha^{5m}+\mathrm{etc.}
\end{aligned}
\]
in casu secundo autem $\gamma^m=0$. Hae aequationes ostendunt, quatenus differentiam inter functiones $X$ et $X^{\prime}$ negligere permissum esse possit. Haec posterior
functio inter omnes, quae $\mu$ valoribus propositis satisfaciunt, simplicissima erit,
quae omnes sub forma $X^{\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$ contenti erunt, quae in casu
$1$ et $3$ ad $X^{\prime}+Y\sin\frac12\mu x$, in casibus $2$ et $4$ vero ad $X^{\prime}+Y\cos\frac12\mu x$ reducitur.
Manifesto autem, si haec expressio eiusdem formae esse debet ut $X$ i. e. a sinubus libera, $Y$ esse debet
\[
\begin{aligned}
&\text{in casu primo formae} \quad  g\sin x+g^{\prime}\sin 2x+g^{\prime\prime}\sin 3x+\mathrm{etc.}\\[5pt]
&\text{in casu secundo formae} \quad  g+g^{\prime}\cos x+g^{\prime\prime}\cos 2x+\mathrm{etc.}\\[5pt]
&\text{in casu tertio formae} \quad  g\sin\frac12 x+g^{\prime}\sin\frac32 x+g^{\prime\prime}\sin\frac52 x+\mathrm{etc.}\\[5pt]
&\text{in casu quarto formae} \quad  g\cos\frac12 x+g^{\prime}\cos\frac32 x+g^{\prime\prime}\cos\frac52 x+\mathrm{etc.}
\end{aligned}
\]
Et generalius, designante $X^{\prime\prime}$ functionem quamcunque ipsi $X$ similem. quae $\mu$ valoribus propositis satisfacit, omnes huiusmodi formae sub formula $X^{\prime\prime}+Y\sin\frac12\mu x$
vel $X^{\prime\prime}+Y\cos\frac12\mu x$ contentae erunt, ubi $Y$ functionem indefinitam eius, quam
modo docuimus formae designat. Hoc ita perficere licet, ut sic functio ad ordinem $\frac12\mu$, $\frac12\mu-1$, $\frac12\mu-\frac12$, $\frac12\mu-\frac12$ depressa prodeat, quae manifesto cum $X^{\prime}$
identica erit. Regula autem generalis pro reductione talis functionis $X^{\prime\prime}$ ad $X^{\prime}$
ex art. 24 facile deducitur. Pro quovis termino $L\cos\lambda x$ in $X^{\prime\prime}$ substitui debet
in $X^{\prime}$, facto $\lambda=k\mu\pm\lambda^{\prime}$, ita ut $\lambda^{\prime}$ non sit maior quam $\frac12\mu$, terminus $\pm L\cos\lambda^{\prime}x$,
ubi signum inferius accipiendum est, quoties simul $a=\frac{180^{{\mathord{0}}}}{\mu}$ atque $k$ par, superius in casibus reliquis; denique quoties in casu secundo, i. e. pro $a=\frac{180^{{\mathord{0}}}}{\mu}$
et valore pari ipsius $\mu$, evadit $\lambda^{\prime}=\frac12\mu$, pro $L\cos\lambda x$ statim poni debet $0$ in
$X^{\prime}$, sive terminus ille omnino negligi.

\InterpolationArticle{39}

Si secundo functio $X$ est formae
\[
\begin{aligned}
&\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\mathrm{etc.}+\beta^n\sin nx
\end{aligned}
\]
adeoque multitudo coëfficientium incognitorum $=n$, etiam multitudo valorum

\SourceLeaf{332}
datorum, subductis superfluis. esse debebit $=n$, ut ad coëfficientium
determinationem completam sufficiant. Iam quum ut superflui in hoc casu
reiiciendi sint valores functionis $X$ ii, qui respondent valori ipsius $x$
maiori quam $180^{0}$ nec non valori $0$ et $180^{0}$, habebimus pro quatuor
casibus supra distinctis:
\[
\begin{array}{rllcl}
1.&\text{quando }\mu\text{ par},&a=0,&\text{erit}&n=\frac12\mu-1\\
2.&\text{quando }\mu\text{ par},&a=\frac{180^{0}}{\mu},&\text{erit}&n=\frac12\mu\\
3.&\text{quando }\mu\text{ impar},&a=0.&\text{erit}&n=\frac12\mu-\frac12\\
4.&\text{quando }\mu\text{ impar},&a=\frac{180^{0}}{\mu},&\text{erit}&n=\frac12\mu-\frac12
\end{array}
\]
Iam prorsus simili modo ut in art. 37, in functione
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\text{etc.}+\gamma^m\cos mx\\[6pt]
&{}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\text{etc.}+\delta^m\sin mx
\end{aligned}
\]
ad normam artt. 20, 22 eruta, quae omnibus $\mu$ valoribus satisfacit,
et in qua $m$ vel $=\frac12\mu-\frac12$, vel $=\frac12\mu$,
coëfficientes $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ etc. sponte evanescent.
Quum enim in serie $A,B,C,D$ etc. vel termini ultimi ordine retrogrado
in casu praesenti vel fiant $=-B,-C,-D$ etc. vel $=-A,-B,-C$ etc.,
prout $a=0$, vel $=\frac{180^{0}}{\mu}$, insuperque pro illo casu $A=0$,
manifesto
\[
\begin{aligned}
&A\cos\lambda a+B\cos\lambda b+C\cos\lambda c+D\cos\lambda d+\text{etc.}
\end{aligned}
\]
pro quovis valore ipsius $x$ erit $=0$. Quamobrem functio $X^{\prime}=$
\[
\begin{aligned}
&\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\delta^{\prime\prime\prime}\sin 3x+\text{etc.}+\delta^m\sin mx
\end{aligned}
\]
in qua coëfficientes $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ etc. determinantur
per aequationes
\[
\begin{aligned}
&\delta^{\prime}=\frac2\mu(A\sin a+B\sin b+C\sin c+D\sin d+\text{etc.})\\[6pt]
&\delta^{\prime\prime}=\frac2\mu(A\sin 2a+B\sin 2b+C\sin 2c+D\sin 2d+\text{etc.})\\[6pt]
&\delta^{\prime\prime\prime}=\frac2\mu(A\sin 3a+B\sin 3b+C\sin 3c+D\sin 3d+\text{etc.})
\end{aligned}
\]
etc., ultimus autem. quando $\mu$ par est, adeoque $m=\frac12\mu$,
per hanc
\[
\begin{aligned}
&\delta^m=\frac1\mu(A\sin ma+B\sin mb+C\sin mc+D\sin md+\text{etc.})
\end{aligned}
\]
necessario cum $X$ identica erit, quod eodem modo, ut in art. 37,
facile demonstratur. Ceterum functio $X^{\prime}$ in casu primo, ubi $a=0$,
$\mu$ par, revera ad or\SourceLeaf{333}%
dinem $\frac12\mu-1$ tantum ascendit, quum fiat
\[
\begin{aligned}
&\delta^m=\frac1\mu(A\sin 0+B\sin 180^{0}+C\sin 360^{0}+D\sin 540^{0}+\text{etc.})\\[6pt]
&=0
\end{aligned}
\]
\InterpolationArticle{40}
Si functio $X$ non est ordinis $n^{\mathrm{ti}}$, ut supposuimus,
sed ulterius excurrit, aequationes sequentes docebunt, quomodo differentia
inter $X^{\prime}$ et $X$ a coëfficientibus sequentibus pendeat (v. artt. 21, 23)
\[
\begin{aligned}
&\delta^{\prime}=\varbeta^{\prime}\mp\varbeta^{\mu-1}\pm\varbeta^{\mu+1}-\varbeta^{2\mu-1}+\varbeta^{2\mu+1}\mp\text{etc.}\\[6pt]
&\delta^{\prime\prime}=\varbeta^{\prime\prime}\mp\varbeta^{\mu-2}\pm\varbeta^{\mu+2}-\varbeta^{2\mu-2}+\varbeta^{2\mu+2}\mp\text{etc.}\\[6pt]
&\delta^{\prime\prime\prime}=\varbeta^{\prime\prime\prime}\mp\varbeta^{\mu-3}\pm\varbeta^{\mu+3}-\varbeta^{2\mu-3}+\varbeta^{2\mu+3}\mp\text{etc.}
\end{aligned}
\]
et sic porro usque ad ultimum $\delta^m$ vel penultimum $\delta^{m-1}$,
prout $\mu$ impar est vel par; signa superiora hic valent, quando $a=0$,
inferiora, quando $a=\frac{180^{0}}{\mu}$: denique pro ultimo habetur
in casu (1) $\delta^m=0$, in casu (2) vero
$\delta^m=\varbeta^m-\varbeta^{3m}+\varbeta^{5m}-\varbeta^{7m}+\text{etc.}$
Omnes functiones periodicae, per quas $\mu$ valoribus propositis satisfit,
et ex quibus $X^{\prime}$ est simplicissima, sub forma
$X^{\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$ sive generalius sub forma
$X^{\prime\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$ contentae erunt, designante
$X^{\prime\prime}$ functionem talem quamcunque, quae formula pro casu 1 et 3 ad
$X^{\prime\prime}+Y\sin\frac12\mu x$, pro casu 2 et 4 autem ad
$X^{\prime\prime}+Y\cos\frac12\mu x$ reducitur; $Y$ vero, siquidem alias functiones
non consideramus, nisi quae ipsi $X$ sunt similes, i. e. e solis sinubus
compositae, necessario debet esse:
\[
\begin{array}{ll}
\text{in casu 1 formae}&g+g^{\prime}\cos x+g^{\prime\prime}\cos 2x+\text{etc.}\\
\text{in casu 2 formae}&g\sin x+g^{\prime}\sin 2x+g^{\prime\prime}\sin 3x+\text{etc.}\\
\text{in casu 3 formae}&g\cos\frac12x+g^{\prime}\cos\frac32x+g^{\prime\prime}\cos\frac52x+\text{etc.}\\
\text{in casu 4 formae}&g\sin\frac12x+g^{\prime}\sin\frac32x+g^{\prime\prime}\sin\frac52x+\text{etc.}
\end{array}
\]
Functionem $Y$ hic ita determinare licebit, ut prodeat functio ad ordinem
$\frac12\mu-1$, $\frac12\mu$, $\frac12\mu-\frac12$,
$\frac12\mu-\frac12$ depressa, quae cum $X^{\prime}$ necessario identica erit.
Pro reductione functionis $X^{\prime\prime}$ ad $X^{\prime}$ regula generalis sequens habetur:

Quivis terminus in $X^{\prime\prime}$ talis $L\sin\lambda x=L\sin(k\mu\pm\lambda^{\prime})x$,
transmutetur aut in $\pm L\sin\lambda^{\prime}x$ (quoties $a=0$, vel $k$ par),
aut in $\mp L\sin\lambda^{\prime}x$ (quoties nec $a=0$, nec $k$ par,
i. e. quoties simul $a=\frac{180^{0}}{\mu}$ atque $k$ impar):
denique quoties in casu
\SourceLeaf{334}
primo i. e. pro \(a=0\), et valore pari ipsius \(\mu\) evadit \(\lambda^{\prime}=\frac12\mu\), terminus \(L\sin\lambda x\) omnino destruatur.

\InterpolationArticle{41}

Quum omnes casus speciales in artt. 29---40 considerati ad casum generalem in artt. 20---28 absolute reducti sint, omnia artificia, per quae in hoc casu calculus abbreviatur, qualia in artt. 25, 26, 27 explicavimus, etiam ad illos applicari poterunt. Quamobrem non opus erit, huic disquisitioni immorari, cui sequens exemplum ad artt. 39, 40 pertinens, finem imponet.

Aequatio centri pro novo planeta \textit{Iunone}, adhibita excentricitate \(0{,}254236\), calculata est per methodum indirectam per singulos denos gradus, ut sequitur

\[
\begin{array}{r|r|rrrcr}
\multicolumn{2}{c|}{}&
\multicolumn{5}{c}{\text{Aequatio Centri}=X}\\
\multicolumn{2}{r|}{\text{Anomalia media}=x}&-&+&&&\\ \hline
0^{\mathord{0}}&360^{\mathord{0}}&0&&&&0\\
10&350&3^{\mathord{0}}&50^{\prime}&38^{\prime\prime}30&\cdot\ \cdot\ \cdot\ \cdot&13838^{\prime\prime}30\\
20&340&7&38&21{,}47&\cdot\ \cdot\ \cdot\ \cdot&27501{,}47\\
30&330&11&20&8{,}79&\cdot\ \cdot\ \cdot\ \cdot&40808{,}79\\
40&320&14&52&48{,}06&\cdot\ \cdot\ \cdot\ \cdot&53568{,}06\\
50&310&18&12&49{,}21&\cdot\ \cdot\ \cdot\ \cdot&65569{,}21\\
60&300&21&16&17{,}02&\cdot\ \cdot\ \cdot\ \cdot&76577{,}02\\
70&290&23&58&42{,}92&\cdot\ \cdot\ \cdot\ \cdot&86322{,}92\\
80&280&26&14&55{,}85&\cdot\ \cdot\ \cdot\ \cdot&94495{,}85\\
90&270&27&58&52{,}36&\cdot\ \cdot\ \cdot\ \cdot&100732{,}36\\
100&260&29&3&28{,}13&\cdot\ \cdot\ \cdot\ \cdot&104608{,}13\\
110&250&29&20&33{,}68&\cdot\ \cdot\ \cdot\ \cdot&105633{,}68\\
120&240&28&41&2{,}10&\cdot\ \cdot\ \cdot\ \cdot&103262{,}10\\
130&230&26&55&22{,}77&\cdot\ \cdot\ \cdot\ \cdot&96922{,}77\\
140&220&23&55&2{,}70&\cdot\ \cdot\ \cdot\ \cdot&86102{,}70\\
150&210&19&35&0{,}79&\cdot\ \cdot\ \cdot\ \cdot&70500{,}79\\
160&200&13&57&40{,}52&\cdot\ \cdot\ \cdot\ \cdot&50260{,}52\\
170&190&7&16&58{,}33&\cdot\ \cdot\ \cdot\ \cdot&26218{,}33\\
180&180&0&&&&0
\end{array}
\]

Discerpimus hanc periodum \(36\) terminorum in sex minores senorum terminorum; valores seni functionis \(X\) in singulis periodis contenti exhibebuntur per formulam talem
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\gamma^{\prime\prime\prime}\cos 3x\\[6pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\delta^{\prime\prime\prime}\sin 3x
\end{aligned}
\]
\SourceLeaf{335}
ubi pro coëfficientibus \(\gamma,\gamma^{\prime},\delta^{\prime}\) etc. valores sequentes invenimus:

\begin{landscape}\thispagestyle{empty}\begingroup\fontsize{9}{12}\selectfont\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\[
\begin{array}{l|r|r|r|r|r|r|r|r}
\text{Periodus}&y=6x&\gamma&\gamma^{\prime}&\gamma^{\prime\prime}&\gamma^{\prime\prime\prime}&\delta^{\prime}&\delta^{\prime\prime}&\delta^{\prime\prime\prime}\\ \hline
\text{prima}&0^{\mathord{0}}&0&0&0&0&
-103830{,}165&
+15406{,}638&0\\
\text{secunda}&60&+56^{\prime\prime}205&-217^{\prime\prime}757&+761^{\prime\prime}671&-1528{,}825&-103937{,}346&+15841{,}387&-882{,}667\\
\text{tertia}&120&+56{,}115&-217{,}467&+760{,}805&-1527{,}397&-104151{,}314&+16709{,}402&-2645{,}530\\
\text{quarta}&180&0&0&0&0&-104258{,}100&+17142{,}684&-3525{,}740\\
\text{quinta}&240&-56{,}115&-217{,}467&-760{,}805&+1527{,}397&-104151{,}314&+16709{,}402&-2645{,}530\\
\text{sexta}&300&-56{,}205&-217{,}757&-761{,}671&+1528{,}825&-103937{,}346&+15841{,}387&-882{,}667
\end{array}
\]
\endgroup\end{landscape}

Singuli coëfficientes \(\gamma,\gamma^{\prime},\gamma^{\prime\prime},\gamma^{\prime\prime\prime},\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}\) rursus sub formam talem
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos 6x+\varepsilon^{\prime\prime}\cos 12x+\varepsilon^{\prime\prime\prime}\cos 18x\\[6pt]
&\quad+\zeta^{\prime}\sin 6x+\zeta^{\prime\prime}\sin 12x+\zeta^{\prime\prime\prime}\sin 18x
\end{aligned}
\]
reducentur: nullo vero negotio perspicitur, pro quatuor prioribus evanescere debere \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime},\varepsilon^{\prime\prime\prime}\); et pro tribus posterioribus, \(\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}\). Hoc modo invenitur
\[
\begin{aligned}
&\gamma=+64^{\prime\prime}{,}848\sin 6x+0^{\prime\prime}{,}052\sin 12x\\[6pt]
&\gamma^{\prime}=-251^{\prime\prime}{,}277\sin 6x-0^{\prime\prime}{,}167\sin 12x\\[6pt]
&\gamma^{\prime\prime}=+879^{\prime\prime}{,}002\sin 6x+0^{\prime\prime}{,}500\sin 12x\\[6pt]
&\gamma^{\prime\prime\prime}=-1764^{\prime\prime}{,}511\sin 6x-0^{\prime\prime}{,}824\sin 12x\\[6pt]
&\delta^{\prime}=-104044^{\prime\prime}{,}264+213^{\prime\prime}{,}968\cos 6x+0^{\prime\prime}{,}132\cos 12x\\[6pt]
&\qquad{}+0^{\prime\prime}{,}000\cos 18x\\[6pt]
&\delta^{\prime\prime}=+16275^{\prime\prime}{,}150-868^{\prime\prime}{,}020\cos 6x-0^{\prime\prime}{,}489\cos 12x\\[6pt]
&\qquad{}-0^{\prime\prime}{,}003\cos 18x\\[6pt]
&\delta^{\prime\prime\prime}=-1763^{\prime\prime}{,}689+1762^{\prime\prime}{,}868\cos 6x+0^{\prime\prime}{,}819\cos 12x\\[6pt]
&\qquad{}+0^{\prime\prime}{,}002\cos 18x
\end{aligned}
\]

His valoribus pro \(\gamma,\gamma^{\prime}\) etc. substitutis, praeceptisque art. praec. observatis, prodit functio sequens pro aequatione centri, in qua singuli coëfficientes intra centesimam minuti secundi partem exacti sunt.

\[
\begin{array}{r|r}
-104044^{\prime\prime}264\sin x&-1^{\prime\prime}643\sin 9x\\
+16275{,}150\sin 2x&+0{,}494\sin 10x\\
-3527{,}378\sin 3x&-0{,}149\sin 11x\\
+873{,}511\sin 4x&+0{,}052\sin 12x\\
-232{,}622\sin 5x&-0{,}017\sin 13x\\
+64{,}848\sin 6x&+0{,}006\sin 14x\\
-18{,}655\sin 7x&-0{,}004\sin 15x\\
+5{,}491\sin 8x&+0{,}003\sin 16x
\end{array}
\]

\SourceLeaf{336}
Hoc modo manifesto calculus ita se habet, ac si pro arcu \(x\) alius \(x^{\prime}=x-a\) introduceretur. Saepenumero etiam calculus magnopere sublevari potest, si pro functione \(X\) alia \(X-\mathfrak{x}\) adhibetur, ubi pro \(\mathfrak{x}\) functio quaelibet ipsi \(X\) similis assumi potest, modo ordinem \(\frac12\mu-\frac12{}^{\mathrm{tum}}\) pro valore impari vel ordinem \(\frac12\mu^{\mathrm{tum}}\) pro valore pari ipsius \(\mu\) non egrediatur, et in casu posteriori coëfficientes terminorum \(\cos\frac12\mu x\) et \(\sin\frac12\mu x\) (siquidem eo ascendit) teneant debitam rationem \((\cos\frac12\mu a:\sin\frac12\mu a)\). Manifestum est, si valores functionis \(\mathfrak{x}\) pro \(x=a.b,c,d\) etc. sint resp. \(\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}\) etc., fore valores functionis \(X-\mathfrak{x}\) pro iisdem valoribus resp. \(A-\mathfrak{A},B-\mathfrak{B},C-\mathfrak{C},D-\mathfrak{D}\) etc.; si porro functio \(Z\) hisce valoribus satisfaciens per praecepta praecedentia investigatur, functio \(\mathfrak{x}+Z\) identica erit cum ea, quae ex applicatione directa horum praeceptorum ad valores ipsius functionis \(X\) prodiret. Semper autem functionem \(\mathfrak{x}\) ita determinare oportet, ut valores propositi functionis \(X\) prope per illam exhibeantur, quo pacto quantitates \(A-\mathfrak{A},B-\mathfrak{B},C-\mathfrak{C},D-\mathfrak{D}\) etc. parvae et ad calculum magis tractabiles evadent. Ceterum pro \(\mathfrak{x}\) etiam quantitas constans assumi potest, e. g. haec \(\frac1\mu(A+B+C+D+\text{etc.})\), quae functionis quaesitae partem invariabilem constituit.

\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}
\clearpage\fancyhead[L]{\small BEMERKUNGEN.}\pdfbookmark[0]{Bemerkungen zur Interpolation}{orig-interpolation-bemerkungen}\hypertarget{orig-interpolation-bemerkungen}{}\zlabel{orig-interpolation-bemerkungen}\SourceLeaf{337}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begin{center}\rule{3em}{0.3pt}\end{center}

Die vorliegende Abhandlung über Interpolation ist die wiederholte Ausarbeitung einer Untersuchung,
von welcher ein früherer Entwurf im October 1805 begonnen zu sein scheint. Sie enthält die Methoden, die
bei der Berechnung der Ausdrücke für die durch Störungskräfte hervorgebrachten Aenderungen der Elemente
einer Planetenbahn vielfach angewandt worden sind. Dieser Ausmittelung der Störungen steht ein anderes
Verfahren zur Seite, das direct die Werthe der Bahnelemente für einzelne Zeitpunkte ergiebt und das,
wie aus den im vorgefundenen handschriftlichen Nachlasse aufgezeichneten schliesslichen Formeln hervorgeht,
auf folgenden Principien beruht.

Bilden die Werthe des Arguments, für welche die Werthe der Function gegeben sind, eine arithmetische
Reihe, und hat man ein Argument $x$ eingeführt, das bei jenen Werthen wie die ganzen Zahlen
fortschreitet, bezeichnet die gegebenen Werthe mit $fx$, führt deren aufeinanderfolgende Differenzenreihen
ein:
\[
\begin{aligned}
&f(x+1)-fx=f^{1}(x+\frac12),\\[6pt]
&f^{1}(x+\frac12)-f^{1}(x-\frac12)=f^{2}x,\\[6pt]
&f^{2}(x+1)-f^{2}x=f^{3}(x+\frac12)\ \mbox{u.\,s.\,f.}
\end{aligned}
\]
ferner deren mit beliebigen Anfangsgliedern beginnende Summenreihen
$f^{-1}(x+\tfrac12),\ f^{-2}x,\ f^{-3}(x+\tfrac12)$ u.\,s.\,f.
für welche
\[
\begin{aligned}
&fx=f^{-1}(x+\frac12)-f^{-1}(x-\frac12),\\[6pt]
&f^{-1}(x+\frac12)=f^{-2}(x+1)-f^{-2}x\ \mbox{u.\,s.\,f.}
\end{aligned}
\]
endlich die Mittelwerthe der aufeinander folgenden Glieder der so entstandenen Reihen nemlich
\[
\begin{aligned}
&\mathinner{.\,.\,.} f^{-1}x=\frac12f^{-1}(x+\frac12)+\frac12f^{-1}(x-\frac12),\\[6pt]
&f(x+\frac12)=\frac12f(x+1)+\frac12fx,\\[6pt]
&f^{1}x=\frac12f^{1}(x+\frac12)+\frac12f^{1}(x-\frac12)\mathinner{.\,.\,.}
\end{aligned}
\]
also in übersichtlicher Anordnung zusammengestellt folgendes System von gegebenen und daraus zunächst
berechneten Werthen
\SourceLeaf{338}

\begin{landscape}\thispagestyle{empty}\begingroup\fontsize{9}{12}\selectfont\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\[
\begin{array}{ccc|cc||cc||cc|ccc}
 & \mbox{M. W.} & \mbox{II. Summe.} & \mbox{M. W.} & \mbox{I. Summe} & \mbox{gegeb. W.} & \mbox{M. W.} & \mbox{I. Differ.} & \mbox{M. W.} & \mbox{II. Differ.} & \mbox{M. W.} & \\
 & & \cdot & \cdot & & \cdot & & & \cdot & \cdot & & \\
 & \cdot & & & \cdot & & \cdot & \cdot & & & \cdot & \cdot \\
 & & f^{-2}(x-1) & f^{-1}(x-1) & & f(x-1) & & & f^{1}(x-1) & f^{2}(x-1) & & \\
\cdot & f^{-2}(x-\tfrac12) & & & f^{-1}(x-\tfrac12) & & f(x-\tfrac12) & f^{1}(x-\tfrac12) & & & f^{2}(x-\tfrac12) & \cdot \\
 & & f^{-2}x & f^{-1}x & & fx & & & f^{1}x & f^{2}x & & \\
\cdot & f^{-2}(x+\tfrac12) & & & f^{-1}(x+\tfrac12) & & f(x+\tfrac12) & f^{1}(x+\tfrac12) & & & f^{2}(x+\tfrac12) & \cdot \\
 & & f^{-2}(x+1) & f^{-1}(x+1) & & f(x+1) & & & f^{1}(x+1) & f^{2}(x+1) & & \\
\cdot & \cdot & & & \cdot & & \cdot & \cdot & & & \cdot & \cdot \\
 & & \cdot & \cdot & & \cdot & & & \cdot & \cdot & &
\end{array}
\]
\endgroup\end{landscape}

so gibt Art.\ 4, wenn man $1^{\mathrm{s}}$ für $t,\ a,\ b,\ c,\ d,\ e\ldotp\ldotp$
resp.\ $x+t,\ x,\ x+1,\ x-1,\ x+2,\ x-2$ $2^{\mathrm{s}}$ für
$t,\ a,\ b,\ c,\ d,\ e\ldotp\ldotp$ resp.\ $x+t,\ x,\ x-1,\ x+1,\ x-2,\ x+2\mathinner{.\,.\,.}$ setzt,
$3^{\mathrm{s}}$ aus den entsprechenden Seiten der beiden so erhaltenen Gleichungen die halbe Summe bildet,
$4^{\mathrm{s}}$ aus denselben Gleichungen, nachdem zuvor in der zweiten $x+1$ und $t-1$ resp.\ für $x$ und $t$ gesetzt ist,
die halbe Summe bildet und $5^{\mathrm{s}}$ in der zuletzt erhaltenen Gleichung $t=\tfrac12$ macht,
folgende Gleichungen für die durch Interpolation zu bestimmenden Werthe $\varphi(x+t)$ und
$\varphi(x+\tfrac12)$ derjenigen Function $\varphi x$, die bei jedem ganzzahligen Werthe
von $x$ der gegebenen Grösse $fx$ gleich wird:
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}(x+\frac12)+\frac{t\cdot t-1}{1\cdot2}f^{2}x
\\[6pt]
&\qquad{}+\frac{t\cdot t-1\cdot t+1}{1\cdot2\cdot3}f^{3}(x+\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n-1)}f^{2n}x
\\[6pt]
&\qquad{}+\frac{\Pi(t+n)}{\Pi(2n+1)\cdot\Pi(t-n-1)}f^{2n+1}(x+\frac12)\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}(x-\frac12)+\frac{t\cdot t+1}{1\cdot2}f^{2}x
\\[6pt]
&\qquad{}+\frac{t\cdot t+1\cdot t-1}{1\cdot2\cdot3}f^{3}(x-\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n)}{\Pi 2n\cdot\Pi(t-n)}f^{2n}x
\\[6pt]
&\qquad{}+\frac{\Pi(t+n)}{\Pi(2n+1)\cdot\Pi(t-n-1)}f^{2n+1}(x-\frac12)\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}x+\frac{t\cdot t}{1\cdot2}f^{2}x
+\frac{t\cdot t-1\cdot t+1}{1\cdot2\cdot3}f^{3}x+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n)}t f^{2n}x
+\frac{\Pi(t+n)}{\Pi(2n+1)\Pi(t-n-1)}f^{2n+1}x\\[6pt]
&\qquad{}+\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+t)={}f(x+\frac12)+(t-\frac12)f^{1}(x+\frac12)
+\frac{t\cdot t-1}{1\cdot2}f^{2}(x+\frac12)
\\[6pt]
&\qquad{}+\frac{t\cdot t-1}{1\cdot2}(t-\frac12)f^{3}(x+\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n-1)}f^{2n}(x+\frac12)
\\[6pt]
&\qquad{}+\frac{\Pi(t+n-1)}{\Pi(2n+1)\cdot\Pi(t-n-1)}(t-\frac12)f^{2n+1}(x+\frac12)+\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+\frac12)={}f(x+\frac12)-\frac18f^{2}(x+\frac12)
+\frac{3}{128}f^{4}(x+\frac12)\\[6pt]
&\qquad{}-\frac{5}{1024}f^{6}(x+\frac12)
+\frac{35}{32768}f^{8}(x+\frac12)\mathinner{.\,.\,.}\\[6pt]
&+(-1)^n\frac{\Pi 2n}{\Pi n\cdot\Pi n}\,2^{-4n}\cdot f^{2n}(x+\frac12)+\mathinner{.\,.\,.}
\end{aligned}
\]
Die Coëfficienten von $f^m$ in der dritten, vierten und fünften Gleichung sind gleich den Coëfficienten von
$(2i\sin\omega)^m$ in den Reihenentwicklungen resp.\ für
$\cos 2t\omega+i\dfrac{\sin 2t\omega}{\cos\omega},\allowbreak \quad
\dfrac{\cos(2t-1)\omega}{\cos\omega}+i\sin(2t-1)\omega$
und $\dfrac{1}{\cos\omega}$ nach Potenzen der Grösse $2i\sin\omega$.
\par\SourceLeaf{339}
Setzt man nun
\[
\begin{aligned}
&\Phi(x+\frac12)={}f^{-1}(x+\frac12)+\frac{1}{24}f^{1}(x+\frac12)
-\frac{17}{5760}f^{3}(x+\frac12)\\[6pt]
&\qquad{}+\frac{367}{967680}f^{5}(x+\frac12)
-\frac{27859}{164486400}f^{7}(x+\frac12)\\[6pt]
&+\frac{1295803}{122624409600}f^{9}(x+\frac12)-\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\Phi x={}f^{-1}x-\frac{1}{12}f^{1}x+\frac{11}{720}f^{3}x
-\frac{191}{60480}f^{5}x+\frac{2497}{3628800}f^{7}x\\[6pt]
&-\frac{14797}{95800320}f^{9}x+\frac{92427157}{2615348736000}f^{11}x-\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\Psi x={}f^{-2}x+\frac{1}{12}fx-\frac{1}{240}f^{2}x
+\frac{31}{60480}f^{4}x-\frac{289}{3628800}f^{6}x\\[6pt]
&+\frac{317}{22809600}f^{8}x-\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\Psi(x+\frac12)=f^{-2}(x+\frac12)-\frac{1}{24}f(x+\frac12)
+\frac{17}{1920}f^{2}(x+\frac12)\\[6pt]
&\qquad{}-\frac{367}{193536}f^{4}(x+\frac12)+\ldotp-\ldotp\ldotp
\end{aligned}
\]
indem man als Coëfficienten von $f^m$ in diesen vier Gleichungen die Coëfficienten nimmt, die bei den
Entwicklungen resp.\ für
$\dfrac{1}{2i\omega},\allowbreak \ \dfrac{1}{2i\omega\cos\omega},\allowbreak \ -\dfrac{1}{4\omega\omega},\allowbreak \ -\dfrac{1}{4\omega\omega\cos\omega}$
noch Potenzen von $2i\sin\omega$ entstehen,
so sind $\Phi(x+\tfrac12),\ \Phi x,\ \Psi x,\ \Psi(x+\tfrac12)$ die besonderen Werthe solcher Functionen
$\Phi(x+t),\ \Psi(x+t)$,
für welche die Gleichungen
\[
\begin{aligned}
&\Phi(x+t)-\Phi(x+t_0)=\int_{t_0}^{t}\varphi(x+t)\,dt),\\[6pt]
&\Psi(x+t)-\Psi(x+t_1)=\int_{t_1}^{t}\Phi(x+t)\,dt
\end{aligned}
\]
Statt haben, sie werden also bestimmten Integralen von $\varphi(x+t)\,dt$ und
$\varphi(x+t)\cdot dt\cdot dt$ gleich, wenn
man die Anfangswerthe der Summenreihen
$f^{-1}(x-\tfrac12),\ f^{-1}(x+\tfrac12)\ldotp\ldotp,\ f^{-2}x,\ f^{-2}(x+1)\ldotp\ldotp$
auf geeignete Weise ausgewählt.

Die Ableitung der Reihen für $\Phi$ und $\Psi$ aus der dritten und vierten der obigen Gleichungen für
$\varphi(x+t)$ erhält man unmittelbar, wenn man die Integrationen so ausführt, dass zunächst die Ausdrücke für
$\Phi(x+\tfrac12)-\Phi(x-\tfrac12),\quad \Phi(x+1)-\Phi x,\quad
\Psi(x+1)-2\Psi x+\Psi(x-1)$ und
$\Psi(x+\tfrac32)-2\Psi(x+\tfrac12)+\Psi(x-\tfrac12)$
entstehen.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{9em}{0.3pt}\end{center}
\clearpage\fancyhead[L]{\small DETERMINATIO ATTRACTIONIS}\thispagestyle{empty}\pdfbookmark[0]{Determinatio attractionis}{orig-attraction-title}\hypertarget{orig-attraction-title}{}\zlabel{orig-attraction-title}\SourceLeaf{340}
\vspace*{1.5em}
\begin{center}
\textbf{DETERMINATIO ATTRACTIONIS}

QUAM IN PUNCTUM QUODVIS POSITIONIS DATAE

\textbf{EXERCERET PLANETA SI EIUS MASSA}

PER TOTAM ORBITAM

\textbf{RATIONE TEMPORIS QUO SINGULAE PARTES DESCRIBUNTUR}

UNIFORMITER ESSET DISPERTITA

\bigskip
AUCTORE

\bigskip
CAROLO FRIDERICO GAUSS

\bigskip
SOCIETATI REGIAE SCIENTIARUM EXHIBITA 1818. IAN. 17.

\bigskip
\rule{0.7\linewidth}{0.4pt}

Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iv}.

Gottingae \textsc{mdcccxviii}.

\rule{0.7\linewidth}{0.4pt}
\end{center}

\clearpage\fancyhead[L]{\small DETERMINATIO ATTRACTIONIS}\SourceLeaf{342}
{\small\begin{center}
DETERMINATIO ATTRACTIONIS\\
QUAM IN PUNCTUM QUODVIS POSITIONIS DATAE\\
EXERCERET PLANETA SI EIUS MASSA\\
PER TOTAM ORBITAM\\
RATIONE TEMPORIS QUO SINGULAE PARTES DESCRIBUNTUR\\
UNIFORMITER ESSET DISPERTITA.
\end{center}}

\begin{center}\rule{2cm}{0.3pt}\end{center}
\AttractionArticle{1}
Variationes saeculares, quas elementa orbitae planetariae a perturbatione
alius planetae patiuntur, ab huius positione in orbita sunt independentes, atque
eaedem forent, sive planeta perturbans in orbita elliptica secundum \textsc{Kepleri} leges
incedat, sive ipsius massa per orbitam eatenus aequabiliter dispertita concipiatur,
ut orbitae partibus, alias aequali temporis intervallo descriptis, iam aequales massae partes tribuantur, siquidem tempora revolutionum planetae perturbati et perturbantis non sint commensurabilia. Theorema hoc elegans, si a nemine hucusque disertis verbis propositum est, saltem perfacile ex astronomiae physicae principiis demonstratur. Problema itaque se offert tum per se, tum propter plura artificia, quae eius solutio requirit, attentione perdignum: attractionem orbitae planetariae, aut si mavis. annuli elliptici, cuius crassities infinite parva, atque secundum legem modo explicatam variabilis, in punctum quodlibet positione datum
exacte determinare.

\AttractionArticle{2}
Denotando excentricitatem orbitae per $e$, atque puncti cuiusvis in ipsa anomaliam excentricam per $E$, huius elemento $\mathrm{d}E$ respondebit elementum anomaliae mediae $(1-e\cos E)\mathrm{d}E$; quamobrem elementum massae ei orbitae portiunculae, cui respondent illa elementa, tribuendum, erit ad massam integram, quam
pro unitate accipiemus, ut $(1-e\cos E)\mathrm{d}E$ ad $2\pi$, exprimente $\pi$ semicircumfe\SourceLeaf{343}%
rentiam circuli pro radio 1. Statuendo itaque distantiam puncti attracti a puncto
orbitae $=\rho$, attractio ab orbitae elemento producta erit
\[
\begin{aligned}
&=\frac{(1-e\cos E)\mathrm{d}E}{2\pi\rho\rho}
\end{aligned}
\]
Designabimus semiaxem maiorem per $a$, semiaxem minorem per $b$, atque
illum tamquam lineam abscissarum, centrumque ellipsis tamquam initium adoptabimus. Hinc erit $aa-bb=aaee$, abscissa puncti orbitae $=a\cos E$, ordinata $=b\sin E$. Denique distantiam puncti attracti a plano orbitae denotabimus
per $C$, atque coordinatas reliquas axi maiori et minori parallelas per $A$ et $B$. His
ita praeparatis, attractio elementi orbitae decomponetur in duas axi maiori et minori parallelas atque tertiam plano orbitae normalem, puta
\[
\begin{aligned}
&\frac{(A-a\cos E)(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\xi\\[6pt]
&\frac{(B-b\sin E)(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\eta\\[6pt]
&\frac{C(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\zeta
\end{aligned}
\]
ubi $\rho=\surd\bigl((A-a\cos E)^2+(B-b\sin E)^2+CC\bigr)$.

Integratis hisce differentialibus ab $E=0$ usque ad $E=360^{0}$, prodibunt
attractiones partiales $\xi,\eta,\zeta$ secundum directiones, directionibus coordinatarum
oppositas, e quibus attractio integra composita erit. et quas per methodum notam ad quaslibet alias directiones referre licebit.

\AttractionArticle{3}
Rei summa iam in eo versatur, ut introducta loco ipsius $E$ alia variabili,
quantitas radicalis in formam simpliciorem redigatur. Ad hunc finem statuemus
\[
\begin{aligned}
&\cos E=\frac{\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T},\\[6pt]
&
\sin E=\frac{\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T}
\end{aligned}
\]
ubi autem novem coëfficientes $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. manifesto non sunt penitus arbitrarii,
sed certis conditionibus satisfacere debent, quas ante omnia perscrutari oportet.
Primo observamus, substitutionem eandem manere, si omnes coëfficientes per
eundem factorem multiplicentur, ita ut absque generalitatis detrimento uni ex ipsis
valorem determinatum tribuere, e. g. statuere liceret $\gamma=1$: attamen concinnitatis caussa omnes novem aliquantisper indefiniti maneant. Porro monemus, ex\SourceLeaf{344}%
cludi debere valores tales, ubi $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ vel $\beta,\beta^{\prime},\beta^{\prime\prime}$ ipsis $\gamma,\gamma^{\prime}.\gamma^{\prime\prime}$ resp. proportionales essent: alioquin enim $E$ haud amplius indeterminata maneret. Nequeunt igitur $\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime},\gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime},\gamma\alpha^{\prime}-\gamma^{\prime}\alpha$ simul evanescere.

Manifesto coëfficientes $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. ita comparati esse debent, ut fiat indefinite
\[
\left.\begin{aligned}
 &(\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T)^2\\[5pt]
+&(\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T)^2\\[5pt]
-&(\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)^2
\end{aligned}\right\}=0
\]
unde necessario haec functio habere debet formam
\[
\begin{aligned}
&k(\cos T^2+\sin T^2-1)
\end{aligned}
\]
Hinc colligimus sex aequationes conditionales
\[
\left.\begin{aligned}
-\alpha\alpha-\beta\beta+\gamma\gamma&=k\\[5pt]
-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime}&=-k\\[5pt]
-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}&=-k\\[5pt]
-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime}&=0\\[5pt]
-\alpha^{\prime\prime}\alpha-\beta^{\prime\prime}\beta+\gamma^{\prime\prime}\gamma&=0\\[5pt]
-\alpha\alpha^{\prime}-\beta\beta^{\prime}+\gamma\gamma^{\prime}&=0
\end{aligned}\right\}\quad\mathrm{(I)}
\]
Ab his aequationibus pendent plures aliae, quas evolvere operae pretium
erit. Statuendo brevitatis caussa
\[
\begin{aligned}
&\alpha\beta^{\prime}\gamma^{\prime\prime}+\alpha^{\prime}\beta^{\prime\prime}\gamma+\alpha^{\prime\prime}\beta\gamma^{\prime}
-\alpha\beta^{\prime\prime}\gamma^{\prime}-\alpha^{\prime}\beta\gamma^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}\gamma
\\[6pt]
&\qquad{}=\varepsilon\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad\text{(II)}
\end{aligned}
\]
e combinatione aequationum (I) facile derivantur novem sequentes:
\[
\left.\begin{aligned}
\varepsilon\alpha&=-k(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})\\[5pt]
\varepsilon\beta&=-k(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})\\[5pt]
\varepsilon\gamma&=+k(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\\[5pt]
\varepsilon\alpha^{\prime}&=+k(\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta)\\[5pt]
\varepsilon\beta^{\prime}&=+k(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)\\[5pt]
\varepsilon\gamma^{\prime}&=-k(\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha)\\[5pt]
\varepsilon\alpha^{\prime\prime}&=+k(\beta\gamma^{\prime}-\gamma\beta^{\prime})\\[5pt]
\varepsilon\beta^{\prime\prime}&=+k(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})\\[5pt]
\varepsilon\gamma^{\prime\prime}&=-k(\alpha\beta^{\prime}-\beta\alpha^{\prime})
\end{aligned}\right\}\quad\mathrm{(III)}
\]
\SourceLeaf{345}
E tribus primis harum aequationum rursus deducimus hanc:
\[
\begin{aligned}
&\varepsilon\alpha(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})+\varepsilon\beta(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})+\varepsilon\gamma(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\\[6pt]
&=-k(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})^2-k(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})^2\\[6pt]
&\qquad{}+k(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})^2
\end{aligned}
\]
cui aequivalens est haec:
\[
\begin{aligned}
&\varepsilon\varepsilon=k(-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime})(-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[6pt]
&\qquad{}-k(-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime})^2
\end{aligned}
\]
quae adiumento aequationum 2, 3, 4 in (I) mutatur in hanc:
\[
\begin{aligned}
&\varepsilon\varepsilon=k^3\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\text{(IV)}
\end{aligned}
\]
Aeque facile ex aequationibus (I) derivantur hae:
\[
\left.\begin{aligned}
(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})^2&=-k(k-\alpha^{\prime}\alpha^{\prime}-\alpha^{\prime\prime}\alpha^{\prime\prime})\\[5pt]
(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})^2&=-k(k-\beta^{\prime}\beta^{\prime}-\beta^{\prime\prime}\beta^{\prime\prime})\\[5pt]
(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})^2&=+k(k+\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[5pt]
(\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta)^2&=+k(k+\alpha\alpha-\alpha^{\prime\prime}\alpha^{\prime\prime})\\[5pt]
(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)^2&=+k(k+\beta\beta-\beta^{\prime\prime}\beta^{\prime\prime})\\[5pt]
(\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha)^2&=-k(k-\gamma\gamma+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[5pt]
(\beta\gamma^{\prime}-\gamma\beta^{\prime})^2&=+k(k+\alpha\alpha-\alpha^{\prime}\alpha^{\prime})\\[5pt]
(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})^2&=+k(k+\beta\beta-\beta^{\prime}\beta^{\prime})\\[5pt]
(\alpha\beta^{\prime}-\beta\alpha^{\prime})^2&=-k(k-\gamma\gamma+\gamma^{\prime}\gamma^{\prime})
\end{aligned}\right\}\quad\text{(V)}
\]

Exempli caussa evolutionem primae adscribimus, ad cuius instar reliquae
facile formabuntur. Aequationes 4, 2, 3 in (I) scilicet suppeditant
\[
\begin{aligned}
&(\gamma^{\prime}\gamma^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime})^2-(\gamma^{\prime}\gamma^{\prime}-\beta^{\prime}\beta^{\prime})(\gamma^{\prime\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime})\\[6pt]
&\qquad{}=\alpha^{\prime}\alpha^{\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}-(\alpha^{\prime}\alpha^{\prime}-k)(\alpha^{\prime\prime}\alpha^{\prime\prime}-k)
\end{aligned}
\]
quae aequatio evoluta protinus ipsam primam in (V) sistit.

Ex his aequationibus (V) concludimus, valorem $k=0$ in disquisitione
nostra haud admissibilem esse; hinc enim omnes novem quantitates $\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}$ etc.
necessario evanescerent, i. e. coëfficientes $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ tum ipsis $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$, tum ipsis
$\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ proportionales evaderent. Hinc etiam, propter aequationem IV, quantitas $\varepsilon$ evanescere nequit; quamobrem $k$ necessario debet esse quantitas positiva,
siquidem omnes coëfficientes $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc. debent esse reales. Combinatis tribus
aequationibus primis in (III) cum tribus primis in (V), hae novae prodeunt, quae
manifesto a valore ipsius $k$ non evanescente pendent:
\SourceLeaf{346}
\[
\left.\begin{aligned}
\alpha\alpha-\alpha^{\prime}\alpha^{\prime}-\alpha^{\prime\prime}\alpha^{\prime\prime}&=-k\\[5pt]
\beta\beta-\beta^{\prime}\beta^{\prime}-\beta^{\prime\prime}\beta^{\prime\prime}&=-k\\[5pt]
\gamma\gamma-\gamma^{\prime}\gamma^{\prime}-\gamma^{\prime\prime}\gamma^{\prime\prime}&=+k
\end{aligned}\right\}\quad\text{(VI)}
\]
Combinatio reliquarum easdem produceret. His denique adiungimus tres sequentes:
\[
\left.\begin{aligned}
\beta\gamma-\beta^{\prime}\gamma^{\prime}-\beta^{\prime\prime}\gamma^{\prime\prime}&=0\\[5pt]
\gamma\alpha-\gamma^{\prime}\alpha^{\prime}-\gamma^{\prime\prime}\alpha^{\prime\prime}&=0\\[5pt]
\alpha\beta-\alpha^{\prime}\beta^{\prime}-\alpha^{\prime\prime}\beta^{\prime\prime}&=0
\end{aligned}\right\}\quad\text{(VII)}
\]
quae facile ex aequationibus III derivantur; e. g. secunda, quinta et octava suppeditant:
\[
\begin{aligned}
&\varepsilon\beta\gamma-\varepsilon\beta^{\prime}\gamma^{\prime}-\varepsilon\beta^{\prime\prime}\gamma^{\prime\prime}=-k\gamma(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})\\[6pt]
&\qquad{}-k\gamma^{\prime}(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)-k\gamma^{\prime\prime}(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})=0
\end{aligned}
\]
Manifesto hae quoque aequationes ab exclusione valoris $k=0$ sunt dependentes\HistoricalNote{25}.

Quoniam, ut iam supra monuimus, omnes coëfficientes $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc. per
eundem factorem multiplicare licet, unde valor ipsius $k$ per quadratum eiusdem
factoris multiplicatus prodibit, abhinc semper supponemus
\[
\begin{aligned}
&k=1
\end{aligned}
\]
quo pacto necessario quoque erit vel $\varepsilon=+1$ vel $\varepsilon=-1$. Patet itaque, novem coëfficientes $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc., inter quos sex aequationes conditionales adsunt,
ad tres quantitates ab invicem independentes reducibiles esse debere, quod quidem commodissime per tres angulos sequenti modo efficitur:
\[
\begin{aligned}
&\alpha=\cos L\operatorname{tang}N\\[6pt]
&\beta=\sin L\operatorname{tang}N\\[6pt]
&\gamma=\sec N\\[6pt]
&\alpha^{\prime}=\cos L\cos M\sec N\pm\sin L\sin M\\[6pt]
&\beta^{\prime}=\sin L\cos M\sec N\mp\cos L\sin M\\[6pt]
&\gamma^{\prime}=\cos M\operatorname{tang}N\\[6pt]
&\alpha^{\prime\prime}=\cos L\sin M\sec N\mp\sin L\cos M\\[6pt]
&\beta^{\prime\prime}=\sin L\sin M\sec N\pm\cos L\cos M\\[6pt]
&\gamma^{\prime\prime}=\sin M\operatorname{tang}N
\end{aligned}
\]

\SourceLeaf{347}\noindent ubi signorum ambiguorum superiora referuntur ad casum $\varepsilon=+1$, inferiora ad
casum $\varepsilon=-1$. Attamen tractatio analytica ad maximam partem elegantius
sine usu horum angulorum absolvitur. Ceterum haud difficile foret, significationem geometricam tum horum angulorum, tum reliquarum quantitatum auxiliarium in hac disquisitione occurrentium assignare; hanc vero interpretationem ad
institutum nostrum haud necessariam lectori perito explicandam linquimus.

\AttractionArticle{4}

Si iam in expressione distantiae $\rho$ pro $\cos E$ et $\sin E$ valores supra assumti
substituuntur, illa in hanc formam transibit:
\[
\rho=\frac{\surd\left(\begin{gathered}G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2\\[5pt]
+2H\cos T\sin T+2H^{\prime}\sin T+2H^{\prime\prime}\cos T\end{gathered}\right)}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T}
\]
ubi coëfficientes $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc. ita determinabimus, ut salvis sex aequationibus
conditionalibus
\[
\left.\begin{aligned}
-\alpha\alpha-\beta\beta+\gamma\gamma&=1\\[5pt]
-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime}&=-1\\[5pt]
-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}&=-1\\[5pt]
-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime}&=0\\[5pt]
-\alpha^{\prime\prime}\alpha-\beta^{\prime\prime}\beta+\gamma^{\prime\prime}\gamma&=0\\[5pt]
-\alpha\alpha^{\prime}-\beta\beta^{\prime}+\gamma\gamma^{\prime}&=0
\end{aligned}\right\}\quad\text{[1]}
\]
adeoque etiam reliquis inde demanantibus, fiat
\[
\begin{aligned}
&H=0,\quad H^{\prime}=0,\quad H^{\prime\prime}=0
\end{aligned}
\]
quo pacto problema generaliter loquendo erit determinatum. Quodsi itaque denominatorem ipsius $\rho$ per $t$ denotamus, transire debet functio trium quantitatum $t$, $t\cos E$, $t\sin E$ haec
\[
\begin{aligned}
&(AA+BB+CC)tt+aa(t\cos E)^2+bb(t\sin E)^2-2aAt\, .\, t\cos E\\[6pt]
&\qquad{}-2bBt\, .\, t\sin E
\end{aligned}
\]
per substitutionem
\[
\begin{aligned}
&t\cos E=\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T\\[6pt]
&t\sin E=\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T\\[6pt]
&t=\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T
\end{aligned}
\]
\SourceLeaf{348}
in
\[
\begin{aligned}
&G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2
\end{aligned}
\]
Manifesto hoc idem est, ac si dicas, functionem trium indeterminatarum $x,y,z$
hanc $(W)$
\[
\begin{aligned}
&aaxx+bbyy+(AA+BB+CC)zz-2aAxz-2bByz
\end{aligned}
\]
per substitutionem
\[
\begin{aligned}
&x=\alpha u+\alpha^{\prime}u^{\prime}+\alpha^{\prime\prime}u^{\prime\prime}\\[6pt]
&y=\beta u+\beta^{\prime}u^{\prime}+\beta^{\prime\prime}u^{\prime\prime}\\[6pt]
&z=\gamma u+\gamma^{\prime}u^{\prime}+\gamma^{\prime\prime}u^{\prime\prime}
\end{aligned}
\]
in functionem indeterminatarum $u,u^{\prime},u^{\prime\prime}$ hanc
\[
\begin{aligned}
&Guu+G^{\prime}u^{\prime}u^{\prime}+G^{\prime\prime}u^{\prime\prime}u^{\prime\prime}
\end{aligned}
\]
transire debere. At quum ex his formulis, adiumento aequationum [1], facile
sequatur
\[
\begin{aligned}
&u=-\alpha x-\beta y+\gamma z\\[6pt]
&u^{\prime}=\alpha^{\prime}x+\beta^{\prime}y-\gamma^{\prime}z\\[6pt]
&u^{\prime\prime}=\alpha^{\prime\prime}x+\beta^{\prime\prime}y-\gamma^{\prime\prime}z
\end{aligned}
\]
manifesto functio $W$ identica esse debebit cum hac
\[
\begin{aligned}
&G(-\alpha x-\beta y+\gamma z)^2
+G^{\prime}(\alpha^{\prime}x+\beta^{\prime}y-\gamma^{\prime}z)^2
\\[6pt]
&\qquad{}+G^{\prime\prime}(\alpha^{\prime\prime}x+\beta^{\prime\prime}y-\gamma^{\prime\prime}z)^2
\end{aligned}
\]
unde habemus sex aequationes
\[
\left.
\begin{aligned}
aa&=G\alpha\alpha+G^{\prime}\alpha^{\prime}\alpha^{\prime}+G^{\prime\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}\\[5pt]
bb&=G\beta\beta+G^{\prime}\beta^{\prime}\beta^{\prime}+G^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}\\[5pt]
AA+BB+CC&=G\gamma\gamma+G^{\prime}\gamma^{\prime}\gamma^{\prime}+G^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}\\[5pt]
bB&=G\beta\gamma+G^{\prime}\beta^{\prime}\gamma^{\prime}+G^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}\\[5pt]
aA&=G\gamma\alpha+G^{\prime}\gamma^{\prime}\alpha^{\prime}+G^{\prime\prime}\gamma^{\prime\prime}\alpha^{\prime\prime}\\[5pt]
0&=G\alpha\beta+G^{\prime}\alpha^{\prime}\beta^{\prime}+G^{\prime\prime}\alpha^{\prime\prime}\beta^{\prime\prime}
\end{aligned}
\right\}\quad [2]
\]

Ex his duodecim aequationibus [1] et [2] incognitas nostras $G,\allowbreak G^{\prime},\allowbreak G^{\prime\prime},\allowbreak \alpha,\allowbreak \alpha^{\prime},\allowbreak \alpha^{\prime\prime}$
etc., determinare oportebit.
\SourceLeaf{349}
\AttractionArticle{5}

E combinatione aequationum [1] et [2] facile derivantur sequentes:
\[
\begin{aligned}
&-\alpha aa+\gamma aA=\alpha G\\[6pt]
&-\beta bb+\gamma bB=\beta G\\[6pt]
&\gamma(AA+BB+CC)-\alpha aA-\beta bB=\gamma G
\end{aligned}
\]
unde fit porro
\[
\begin{aligned}
&\alpha=\frac{\gamma aA}{aa+G}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[3]}\\[6pt]
&\beta=\frac{\gamma bB}{bb+G}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\quad.\,.\,.\,.\,.\,.}\quad\text{[4]}\\[6pt]
&AA+BB+CC-\frac{aaAA}{aa+G}-\frac{bbBB}{bb+G}=G
\end{aligned}
\]
Ultimam sic quoque exhibere possumus
\[
\begin{aligned}
&\frac{AA}{aa+G}+\frac{BB}{bb+G}+\frac{CC}{G}=1\quad\mathinner{.\,.\,.\,.\,.\,.}\quad\text{[5]}
\end{aligned}
\]

Perinde e combinatione aequationum [1] et [2] deducimus
\[
\begin{aligned}
&\alpha^{\prime}aa-\gamma^{\prime}aA=\alpha^{\prime}G^{\prime}\\[6pt]
&\beta^{\prime}bb-\gamma^{\prime}bB=\beta^{\prime}G^{\prime}\\[6pt]
&-\gamma^{\prime}(AA+BB+CC)+\alpha^{\prime}aA+\beta^{\prime}bB=\gamma^{\prime}G^{\prime}
\end{aligned}
\]
atque hinc
\[
\begin{aligned}
&\alpha^{\prime}{}=\frac{\gamma^{\prime}aA}{aa-G^{\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.}\quad\text{[6]}\\[6pt]
&\beta^{\prime}{}=\frac{\gamma^{\prime}bB}{bb-G^{\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[7]}\\[6pt]
&\frac{AA}{aa-G^{\prime}}+\frac{BB}{bb-G^{\prime}}-\frac{CC}{G^{\prime}}=1\quad\mathinner{.\,.\,.\,.\quad.\,.}\quad\text{[8]}
\end{aligned}
\]
et prorsus simili modo
\[
\begin{aligned}
&\alpha^{\prime\prime}{}=\frac{\gamma^{\prime\prime}aA}{aa-G^{\prime\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[9]}\\[6pt]
&\beta^{\prime\prime}{}=\frac{\gamma^{\prime\prime}bB}{bb-G^{\prime\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[10]}\\[6pt]
&\frac{AA}{aa-G^{\prime\prime}}+\frac{BB}{bb-G^{\prime\prime}}-\frac{CC}{G^{\prime\prime}}=1\quad\mathinner{.\,.\,.\,.\,.\,.}\quad\text{[11]}
\end{aligned}
\]
Patet itaque, $G,-G^{\prime},-G^{\prime\prime}$ esse radices aequationis
\[
\begin{aligned}
&\frac{AA}{aa+x}+\frac{BB}{bb+x}+\frac{CC}{x}=1\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[12]}
\end{aligned}
\]
\SourceLeaf{350}
quae rite evoluta ita se habet
\[
\begin{aligned}
&x^3-(AA+BB+CC-aa-bb)xx\\[6pt]
&\qquad{}+(aabb-aaBB-aaCC-bbAA-bbCC)x\\[6pt]
&-aabbCC=0\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[13]}
\end{aligned}
\]

\AttractionArticle{6}

Iam de indole huius aequationis cubicae sequentia sunt notanda.

I.\quad Ex aequationis termino ultimo \(-aabbCC\) concluditur, eam certe habere radicem unam realem, et quidem vel positivam, vel, si \(C=0\), cifrae aequalem. Denotemus hanc radicem realem non negativam per \(g\).

II.\quad Subtrahendo ab aequatione 12, ita exhibita
\[
\begin{aligned}
&x=\frac{AAx}{aa+x}+\frac{BBx}{bb+x}+CC
\end{aligned}
\]
hanc\textperiodcentered
\[
\begin{aligned}
&g=\frac{AAg}{aa+g}+\frac{BBg}{bb+g}+CC
\end{aligned}
\]
et dividendo per \(x-g\), oritur nova, duas reliquas radices complectens
\[
\begin{aligned}
&1=\frac{aaAA}{(aa+x)(aa+g)}+\frac{bbBB}{(bb+x)(bb+g)}
\end{aligned}
\]
quae rite ordinata et soluta suppeditat \([14]\)
\[
\begin{aligned}
&2x=\frac{aaAA}{aa+g}+\frac{bbBB}{bb+g}-aa-bb\\[6pt]
&\qquad{}\pm\surd\!\left(\begin{gathered}\left(aa-bb-\frac{aaAA}{aa+g}+\frac{bbBB}{bb+g}\right)^2
\\[6pt]+\frac{4aabbAABB}{(aa+g)(bb+g)}\end{gathered}\right)
\end{aligned}
\]
Haec expressio, quum quantitas sub signo radicali natura sua sit positiva, vel
saltem non negativa, monstrat, etiam duas reliquas radices semper fieri reales.

III.\quad Subtrahendo autem ab invicem aequationes istas sic exhibitas
\[
\begin{aligned}
&gx=\frac{AAgx}{aa+x}+\frac{BBgx}{bb+x}+gCC\\[6pt]
&gx=\frac{AAgx}{aa+g}+\frac{BBgx}{bb+g}+xCC
\end{aligned}
\]
et dividendo per \(g-x\), prodit aequatio duas reliquas radices continens in hacce
forma:
\[
\begin{aligned}
&0=\frac{AAgx}{(aa+g)(aa+x)}+\frac{BBgx}{(bb+g)(bb+x)}+CC
\end{aligned}
\]
cui manifesto, si \(g\) est quantitas positiva, per valorem positivum ipsius \(x\) satisfieri nequit. Unde concludimus, aequationem nostram cubicam radices positivas
plures quam unam habere non posse.
\SourceLeaf{351}\par
IV.\quad Quoties itaque \(0\) non est inter radices aequationis nostrae, aderunt
necessario radix una positiva cum duabus negativis. Quoties vero \(C=0\), adeoque \(0\) una radicum, reliquas complectetur aequatio
\[
\begin{aligned}
&xx-(AA+BB-aa-bb)x+aabb-aaBB-bbAA=0
\end{aligned}
\]
unde hae radices exprimentur per
\[
\begin{aligned}
&\frac12(AA+BB-aa-bb)\pm\frac12\surd\!\left((AA-BB-aa+bb)^2+4AABB\right)
\end{aligned}
\]
Tres casus hic iterum distinguere oportebit.

\textit{Primo} si terminus ultimus \(aabb-aaBB-bbAA\) est positivus (i.\ e.\ si
punctum attractum in plano ellipsis attrahentis \textit{intra} curvam iacet), ambae radices, quum reales esse debeant, eodem signo affectae erunt, adeoque quum simul
positivae esse nequeant, necessario erunt negativae. Ceterum hoc etiam independenter ab iis, quae iam demonstrata sunt, inde concludi potest, quod co\"efficiens medius, quem ita exhibere licet
\[
\begin{aligned}
&(aabb-aaBB-bbAA)\left(\frac1{aa}+\frac1{bb}\right)+\frac{bbAA}{aa}+\frac{aaBB}{bb}
\end{aligned}
\]
manifesto in hoc casu sit positivus.

\textit{Secundo}, si terminus ultimus est negativus, sive punctum attractum in plano
ellipsis \textit{extra} curvam situm, necessario altera radix positiva erit, altera negativa.

\textit{Tertio} autem, si terminus ultimus ipse evanesceret, sive punctum attractum
in ipsa ellipsis circumferentia iaceret, etiam radix secunda fieret \(=0\), atque tertia
\[
\begin{aligned}
&=-\frac{bbAA}{aa}-\frac{aaBB}{bb}
\end{aligned}
\]
i.\ e.\ negativa. Ceterum hunc casum, physice impossibilem, et in quo attractio
ipsa infinite magna evaderet, a disquisitione nostra, hocce saltem loco, excludemus.

\AttractionArticle{7}

Ad determinandos co\"efficientes \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\), ex aequationibus \(1,3,4,6,7,9,10\)
invenimus 

\SourceLeaf{352}
\[
\left.\begin{aligned}
\gamma&=\frac{1}{\surd{\bigl(1-(\frac{aA}{aa+G})^2-(\frac{bB}{bb+G})^2\bigr)}}\\[9pt]
\gamma^{\prime}&=\frac{1}{\surd{\bigl((\frac{aA}{aa-G^{\prime}})^2+(\frac{bB}{bb-G^{\prime}})^2-1\bigr)}}\\[9pt]
\gamma^{\prime\prime}&=\frac{1}{\surd{\bigl((\frac{aA}{aa-G^{\prime\prime}})^2+(\frac{bB}{bb-G^{\prime\prime}})^2-1\bigr)}}
\end{aligned}\right\}\quad[15]
\]
Ex his aequationibus rite cum 5, 8, 11 combinatis etiam sequitur:
\[
\left.\begin{aligned}
\gamma&=\surd{\frac{G}{(\frac{AG}{aa+G})^2+(\frac{BG}{bb+G})^2+CC}}\\[9pt]
\gamma^{\prime}&=\surd{\frac{G^{\prime}}{(\frac{AG^{\prime}}{aa-G^{\prime}})^2+(\frac{BG^{\prime}}{bb-G^{\prime}})^2+CC}}\\[9pt]
\gamma^{\prime\prime}&=\surd{\frac{G^{\prime\prime}}{(\frac{AG^{\prime\prime}}{aa-G^{\prime\prime}})^2+(\frac{BG^{\prime\prime}}{bb-G^{\prime\prime}})^2+CC}}
\end{aligned}\right\}\quad[16]
\]
Hae posteriores expressiones ostendunt, nullam quantitatum $G,G^{\prime},G^{\prime\prime}$ negativam esse posse, siquidem $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ debent esse reales.

In casu itaque eo, ubi non est $C=0$, necessario $G$ aequalis statui debet radici positivae aequationis $B$, patetque adeo, $-G^{\prime}$ aequalem esse debere
alteri radici negativae, atque $-G^{\prime\prime}$ aequalem alteri\HistoricalNote{26}; utram vero radicem pro
$-G^{\prime}$, utram pro $-G^{\prime\prime}$ adoptemus, prorsus arbitrarium erit.

Quoties $C=0$, punctumque attractum intra curvam situm, duas radices
negativas aequationis 13 necessario pro $-G^{\prime}$ et $-G^{\prime\prime}$ adoptare et proin $G=0$
statuere oportet. Quoniam vero in hoc casu formula prima in 16 fit indeterminata, formulam primam in 15 eius loco retinebimus, quae suppeditat
\[
\begin{aligned}
&\gamma=\frac{1}{\surd{\bigl(1-\frac{AA}{aa}-\frac{BB}{bb}\bigr)}}
\end{aligned}
\]
Quoties autem pro $C=0$ punctum attractum extra ellipsin iacet. aequa\SourceLeaf{353}%
tionis 13 radix positiva statuenda est $=G$, atque vel negativa $=-G^{\prime}$, et
$G^{\prime\prime}=0$, vel radix negativa $=-G^{\prime\prime}$, et $G^{\prime}=0$; coëfficientem $\gamma^{\prime\prime}$ vel $\gamma^{\prime}$ vero
inveniemus per formulam
\[
\begin{aligned}
&\frac{1}{\surd{\bigl(\frac{AA}{aa}+\frac{BB}{bb}-1\bigr)}}
\end{aligned}
\]
Ceterum in casu iam excluso, ubi punctum attractum in ipsa circumferentia ellipsis situm supponeretur, coëfficientes $\gamma$ et $\gamma^{\prime}$, vel $\gamma$ et $\gamma^{\prime\prime}$ evaderent infiniti,
quod indicat, transformationem nostram ad hunc casum omnino non esse applicabilem.

\AttractionArticle{8}
Quamquam formulae 15, 16 ad determinationem coëfficientium $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$
sufficere possent, tamen etiam elegantiores assignare licet. Ad hunc finem multiplicabimus aequationem [5] per $aabb-GG$, unde prodit, levi reductione facta,
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}-AAG+\frac{bbBB(aa+G)}{bb+G}-BBG+\frac{aabbCC}{G}-CCG\\[6pt]
&\qquad{}=aabb-GG
\end{aligned}
\]
Sed e natura aequationis cubicae fit
\[
\begin{aligned}
&\text{summa radicum}\quad G-G^{\prime}-G^{\prime\prime}=AA+BB+CC-aa-bb\\[8pt]
&\text{productum radicum}\quad GG^{\prime}G^{\prime\prime}=aabbCC
\end{aligned}
\]
Hinc aequatio praecedens transit in sequentem:
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}+\frac{bbBB(aa+G)}{bb+G}+G^{\prime}G^{\prime\prime}-G(G-G^{\prime}-G^{\prime\prime}+aa+bb)\\[6pt]
&\qquad{}=aabb-GG
\end{aligned}
\]
quam etiam sic exhibere licet
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}+\frac{bbBB(aa+G)}{bb+G}-(aa+G)(bb+G)\\[6pt]
&\qquad{}+(G+G^{\prime})(G+G^{\prime\prime})=0
\end{aligned}
\]
Hinc valor coëfficientis $\gamma$ e formula prima in [15] transmutatur in sequentem:
\[
\begin{aligned}
&\gamma=\surd{\frac{(aa+G)(bb+G)}{(G+G^{\prime})(G+G^{\prime\prime})}}\quad.\,.\,.\,.\,.\,.\,.\,.\quad[17]
\end{aligned}
\]
Per analysin prorsus similem invenitur
\[
\begin{aligned}
&\gamma^{\prime}=\surd{\frac{(aa-G^{\prime})(bb-G^{\prime})}{(G+G^{\prime})(G^{\prime\prime}-G^{\prime})}}\quad.\,.\,.\,.\,.\,.\,.\,.\quad[18]
\end{aligned}
\]
\[
\begin{aligned}
&\gamma^{\prime\prime}=\surd{\frac{(aa-G^{\prime\prime})(bb-G^{\prime\prime})}{(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}}\quad.\,.\,.\,.\,.\,.\,.\quad[19]
\end{aligned}
\]
\SourceLeaf{354}
\par Postquam coëfficientes $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ inventi sunt, reliqui $\alpha,\beta,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$
inde per formulas 3, 4, 6, 7, 9, 10 derivabuntur.

\AttractionArticle{9}
Signa expressionum radicalium, per quas $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ determinavimus, ad lubitum accipi posse facile perspicitur. Operae autem pretium est, inquirere, quomodo signum quantitatis $\varepsilon$ cum signis istis nexum sit. Ad hunc finem consideremus aequationem tertiam in III art. 3.
\[
\begin{aligned}
&\varepsilon\gamma=\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime}
\end{aligned}
\]
quae per formulas 6, 7, 9, 10 transmutatur in hanc:
\[
\begin{aligned}
&\varepsilon\gamma=\frac{abAB\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime})(bb-G^{\prime\prime})}-\frac{abAB\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime\prime})(bb-G^{\prime})}\\[8pt]
&=\frac{ab(aa-bb)AB(G^{\prime\prime}-G^{\prime})\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime})(aa-G^{\prime\prime})(bb-G^{\prime})(bb-G^{\prime\prime})}
\end{aligned}
\]
Sed e consideratione aequationis 13 facile deducimus
\[
\begin{aligned}
&(aa+G)(aa-G^{\prime})(aa-G^{\prime\prime})=aa(aa-bb)AA\\[8pt]
&(bb+G)(bb-G^{\prime})(bb-G^{\prime\prime})=-bb(aa-bb)BB
\end{aligned}
\]
Hinc aequatio praecedens fit
\[
\begin{aligned}
&\varepsilon\gamma=\frac{(aa+G)(bb+G)(G^{\prime}-G^{\prime\prime})\gamma^{\prime}\gamma^{\prime\prime}}{ab(aa-bb)AB}
\end{aligned}
\]
quae combinata cum aequatione 17 suppeditat
\[
\begin{aligned}
&\gamma\gamma^{\prime}\gamma^{\prime\prime}=\frac{\varepsilon ab(aa-bb)AB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}
\end{aligned}
\]
Hinc patet, si pro $-G^{\prime}$ electa sit aequationis cubicae radix negativa absolute maior, simulque coëfficientes $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ omnes positive accepti sint, $\varepsilon$ idem
signum nancisci, quod habet $AB$, idemque evenire, si his quatuor conditionibus, vel omnibus vel duabus ex ipsis, contraria acta sint, oppositum vero, si uni
vel tribus conditionibus adversatus fueris. Ceterum sequentes adhuc relationes
notare convenit, e praecedentibus facile derivandas:
\SourceLeaf{355}
\[
\begin{aligned}
&\alpha\alpha^{\prime}\alpha^{\prime\prime}=\frac{\varepsilon aabAAB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\beta\beta^{\prime}\beta^{\prime\prime}=-\frac{\varepsilon abbABB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\alpha\beta=\frac{abAB}{(G+G^{\prime})(G+G^{\prime\prime})}\\[8pt]
&\alpha^{\prime}\beta^{\prime}=-\frac{abAB}{(G+G^{\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\alpha^{\prime\prime}\beta^{\prime\prime}=\frac{abAB}{(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}
\end{aligned}
\]

\AttractionArticle{10}

Formulae nostrae quibusdam casibus indeterminatae fieri possunt, quos
seorsim considerare oportet. Ac primo quidem discutiamus casum eum, ubi aequationis
cubicae radices negativae $-G^{\prime}$, $-G^{\prime\prime}$ aequales fiunt, unde, per formulas
18, 19, coëfficientes $\gamma^{\prime}$, $\gamma^{\prime\prime}$ valores infinitos nancisci videntur, qui autem
revera sunt indeterminati.

Statuendo in formula 14, $g=G$, patet, ut duo valores ipsius $x$, i.\,e. ut
$-G^{\prime}$ et $-G^{\prime\prime}$ fiant aequales, necessario esse debere
\[
\begin{aligned}
&AB=0,\quad aa-bb-\frac{aaAA}{aa+G}+\frac{bbBB}{bb+G}=0
\end{aligned}
\]
\par Hinc facile intelligitur, quum $aa-bb$ natura sua sit vel quantitas positiva,
vel $=0$, esse debere
\[
\begin{aligned}
&B=0
\end{aligned}
\]
\[
\begin{aligned}
&aa-bb=\frac{aaAA}{aa+G},\quad\text{sive}\quad aa+G=\frac{aaAA}{aa-bb}
\end{aligned}
\]
Substituendo hos valores in aequatione 14, fit
\[
\begin{aligned}
&G^{\prime}=G^{\prime\prime}=bb
\end{aligned}
\]
Substituendo porro valorem $x=-bb$ in aequatione cubica 13, prodit
\[
\begin{aligned}
&(aa-bb)(CC+bb)=bbAA
\end{aligned}
\]
Quoties haec aequatio conditionalis simul cum aequatione $B=0$ locum habet,
casus, quem hic tractamus, adducitur. Et quum fiat
\[
\begin{aligned}
&G=\frac{aaAA}{aa-bb}-aa=\frac{aaCC}{bb}
\end{aligned}
\]
\noindent\SourceLeaf{356}
formula 17 suppeditat
\[
\begin{aligned}
&\gamma=\surd{\frac{aabbAA}{(aa-bb)(aaCC+b^4)}}
=\surd{\frac{aaCC+aabb}{aaCC+b^4}}
\end{aligned}
\]
ac dein formulae 3, 4
\[
\begin{aligned}
&\alpha=\frac{\gamma(aa-bb)}{aA}=\frac{\gamma bbA}{a(CC+bb)}
=\surd{\frac{bb(aa-bb)}{aaCC+b^4}}
\\[6pt]
&\qquad{}=\surd{\frac{b^4AA}{(CC+bb)(aaCC+b^4)}}
\end{aligned}
\]
\[
\begin{aligned}
&\beta=0
\end{aligned}
\]
\par Valores coëfficientium $\gamma^{\prime}$, $\gamma^{\prime\prime}$ per formulas 18, 19 in hoc casu indeterminati
manent, atque sic etiam valores coëfficientium reliquorum $\alpha^{\prime}$, $\beta^{\prime}$, $\alpha^{\prime\prime}$, $\beta^{\prime\prime}$. Nihilominus
per unum horum coëfficientium omnes quinque reliqui exprimi possunt,
e.\,g. fit per formulam 6
\[
\begin{aligned}
&\alpha^{\prime}=\frac{\gamma^{\prime}aA}{aa-bb}
\end{aligned}
\]
ac dein
\[
\begin{aligned}
&\beta^{\prime}=\surd{(1-\alpha^{\prime}\alpha^{\prime}+\gamma^{\prime}\gamma^{\prime})},\\[6pt]
&
\gamma^{\prime\prime}=\surd{(\gamma\gamma-1-\gamma^{\prime}\gamma^{\prime})},\\[6pt]
&
\alpha^{\prime\prime}=\frac{\gamma^{\prime\prime}aA}{aa-bb},\\[6pt]
&
\beta^{\prime\prime}{}=\surd{(1-\alpha^{\prime\prime}\alpha^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})}
\end{aligned}
\]
Sed concinnius hoc ita perficitur. Ex
\[
\begin{aligned}
&\gamma\gamma=1+\alpha\alpha,\quad
\alpha\alpha^{\prime}=\gamma\gamma^{\prime},\quad
1=\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime}
\end{aligned}
\]
sequitur
\[
\begin{aligned}
&\beta^{\prime}\beta^{\prime}+\frac{\gamma^{\prime}\gamma^{\prime}}{\alpha\alpha}
=1-\alpha^{\prime}\alpha^{\prime}+\frac{\gamma\gamma\gamma^{\prime}\gamma^{\prime}}{\alpha\alpha}=1
\end{aligned}
\]
\par Quapropter statuere possumus
\[
\begin{aligned}
&\beta^{\prime}=\cos f,\quad\gamma^{\prime}=\alpha\sin f,\quad\alpha^{\prime}=\gamma\sin f
\end{aligned}
\]
Dein vero e formulis
\[
\begin{aligned}
&\varepsilon\alpha^{\prime\prime}=\beta\gamma^{\prime}-\gamma\beta^{\prime},\quad
\varepsilon\beta^{\prime\prime}=\gamma\alpha^{\prime}-\alpha\gamma^{\prime},\quad
\varepsilon\gamma^{\prime\prime}=\beta\alpha^{\prime}-\alpha\beta^{\prime},\quad
\varepsilon\varepsilon=1
\end{aligned}
\]
invenimus
\[
\begin{aligned}
&\alpha^{\prime\prime}=-\varepsilon\gamma\cos f,\quad
\beta^{\prime\prime}=\varepsilon\sin f,\quad
\gamma^{\prime\prime}=-\varepsilon\alpha\cos f
\end{aligned}
\]
Valor anguli $f$ hic arbitrarius est, nec non pro lubitu statui poterit vel $\varepsilon=+1$
vel $\varepsilon=-1$.

\AttractionArticle{11}

Si $G^{\prime}$, $G^{\prime\prime}$ sunt inaequales, valores coëfficientium $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ per formulas
17, 18, 19 indeterminati esse nequeunt, sed quoties aliqua quantitatum
\noindent\SourceLeaf{357}
$aa-G^{\prime}$, $bb-G^{\prime}$, $aa-G^{\prime\prime}$, $bb-G^{\prime\prime}$ evanescit, valor coëfficientis $\alpha^{\prime}$, $\beta^{\prime}$, $\alpha^{\prime\prime}$, $\gamma^{\prime\prime}$
per formulam 6, 7, 9, 10 resp. indeterminatus manere primo aspectu videtur,
quod tamen secus se habere levis attentio docebit.

Supponamus e.\,g., esse $aa-G^{\prime}=0$, fietque, per aequationem 18, $\gamma^{\prime}=0$,
nec non per aequationem 7, $\beta^{\prime}=0$ (siquidem non fuerit simul $aa=bb$)
unde necessario esse debet $\alpha^{\prime}=\pm1$. Si vero simul $aa=bb$, formula, quae
praecedit sextam in art. 5, suppeditat $\alpha^{\prime}A+\beta^{\prime}B=0$, quae aequatio cum
$\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}=1$ iuncta, producit
\[
\begin{aligned}
&\alpha^{\prime}=\frac{B}{\surd{(AA+BB)}},\quad
\beta^{\prime}=\frac{-A}{\surd{(AA+BB)}}
\end{aligned}
\]
\par Hae expressiones manifesto indeterminatae esse nequeunt, nisi simul fuerit
$A=0$, $B=0$; tunc vero ad casum in art. praec. iam consideratum delabemur.

\AttractionArticle{12}

Postquam duodecim quantitates $G$, $G^{\prime}$, $G^{\prime\prime}$, $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$, $\beta$. $\beta^{\prime}$, $\beta^{\prime\prime}$, $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ complete
determinare docuimus, ad evolutionem differentialis $\mathrm dE$ progredimur.
Statuamus
\[
\begin{aligned}
&t=\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[20]
\end{aligned}
\]
ita ut fiat
\[
\begin{aligned}
&t\cos E=\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[21]
\end{aligned}
\]
\[
\begin{aligned}
&t\sin E=\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[22]
\end{aligned}
\]
Hinc deducimus
\[
\begin{aligned}
&t\,\mathrm dE=\cos E\,\mathrm d.\,t\sin E-\sin E\,\mathrm d.\,t\cos E\\[8pt]
&=\cos E(\beta^{\prime\prime}\cos T-\beta^{\prime}\sin T)\mathrm dT
-\sin E(\alpha^{\prime\prime}\cos T-\alpha^{\prime}\sin T)\mathrm dT
\end{aligned}
\]
adeoque
\[
\begin{aligned}
&tt\,\mathrm dE=(\alpha\beta^{\prime\prime}-\alpha^{\prime\prime}\beta)\cos T\,\mathrm dT
+(\alpha^{\prime}\beta-\beta^{\prime}\alpha)\sin T\,\mathrm dT
\\[6pt]
&\qquad{}+(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\mathrm dT\\[8pt]
&=\varepsilon\gamma^{\prime}\cos T\,\mathrm dT
+\varepsilon\gamma^{\prime\prime}\sin T\,\mathrm dT
+\varepsilon\gamma\,\mathrm dT=\varepsilon t\,\mathrm dT
\end{aligned}
\]
sive
\[
\begin{aligned}
&t\,\mathrm dE{}=\varepsilon\,\mathrm dT\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[23]
\end{aligned}
\]
\par Observare convenit, quantitatem $t$ natura sua semper positivam esse, si
coëfficiens $\gamma$ sit positivus, vel semper negativam, si $\gamma$ sit negativus. Quum enim
sit $(\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)^2+(\gamma^{\prime\prime}\cos T-\gamma^{\prime}\sin T)^2=\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}=\gamma\gamma-1$, erit semper
\noindent\SourceLeaf{358}
$\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T$, sine respectu signi, minor quam $\gamma$. Hinc concludimus, quoties
$\varepsilon\gamma$ sit quantitas positiva, variables $E$ et $T$ semper simul crescere; quoties
autem $\varepsilon\gamma$ sit quantitas negativa, necessario alteram variabilem semper decrescere,
dum altera augeatur.

\AttractionArticle{13}

Nexus inter variables $E$ et $T$ adhuc melius illustratur per ratiocinia sequentia.
Statuendo $\surd{(\gamma\gamma-1)}=\delta$, ita ut fiat $\delta\delta=\alpha\alpha+\beta\beta=\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}$, ex
aequationibus 20, 21, 22 deducimus
\[
\begin{aligned}
&t(\delta+\alpha\cos E+\beta\sin E)\\[8pt]
&\quad=\gamma\delta+\alpha\alpha+\beta\beta
+(\gamma^{\prime}\delta+\alpha\alpha^{\prime}+\beta\beta^{\prime})\cos T
+(\gamma^{\prime\prime}\delta+\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime})\sin T\\[8pt]
&\quad=(\gamma+\delta)(\delta+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)
\end{aligned}
\]
\par Perinde ex aequationibus 21, 22 sequitur
\[
\begin{aligned}
&t(\alpha\sin E-\beta\cos E)=\varepsilon(\gamma^{\prime}\sin T-\gamma^{\prime\prime}\cos T)
\end{aligned}
\]
Hae aequationes, statuendo
\[
\begin{aligned}
&\frac{\alpha}{\delta}=\cos L,\quad
\frac{\beta}{\delta}=\sin L,\quad
\frac{\gamma^{\prime}}{\delta}=\cos M,\quad
\frac{\gamma^{\prime\prime}}{\delta}=\sin M
\end{aligned}
\]
nanciscuntur formam sequentem:
\[
\begin{aligned}
&t(1+\cos(E-L))=(\gamma+\delta)(1+\cos(T-M))
\end{aligned}
\]
\[
\begin{aligned}
&t\sin(E-L)=\varepsilon\sin(T-M)
\end{aligned}
\]
unde fit per divisionem, propter $(\gamma+\delta)(\gamma-\delta)=1$,
\[
\begin{aligned}
&\mathrm{tang}\,\frac12(E-L)=\varepsilon(\gamma-\delta)\mathrm{tang}\,\frac12(T-M)
\end{aligned}
\]
\[
\begin{aligned}
&\mathrm{tang}\,\frac12(T-M)=\varepsilon(\gamma+\delta)\mathrm{tang}\,\frac12(E-L)
\end{aligned}
\]
\par Hinc non solum eadem conclusio derivatur, ad quam in fine art. praec. deducti
sumus, sed insuper etiam patet, si valor ipsius $E$ crescat 360 gradibus, valorem
ipsius $T$ tantundem vel crescere vel diminui, prout $\varepsilon\gamma$ sit vel quantitas
positiva vel negativa. Ceterum statuendo $\delta=\mathrm{tang}\,N$, $\gamma=\sec N$, manifesto erit
\[
\begin{aligned}
&\gamma-\delta=\mathrm{tang}(45^{0}-\frac12N),\quad
\gamma+\delta=\mathrm{tang}(45^{0}+\frac12N)
\end{aligned}
\]
\SourceLeaf{359}
\AttractionArticle{14}

E combinatione aequationum 20, 21, 22 cum aequationibus art. 5 obtinemus:
\[
\begin{aligned}
&at(A-a\cos E)=\alpha G-\alpha^{\prime}G^{\prime}\cos T-\alpha^{\prime\prime}G^{\prime\prime}\sin T\\[8pt]
&bt(B-b\sin E)=\beta G-\beta^{\prime}G^{\prime}\cos T-\beta^{\prime\prime}G^{\prime\prime}\sin T
\end{aligned}
\]
\par Statuendo itaque brevitatis gratia
\[
\begin{aligned}
&(\alpha G-\alpha^{\prime}G^{\prime}\cos T-\alpha^{\prime\prime}G^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=aX\\[8pt]
&(\beta G-\beta^{\prime}G^{\prime}\cos T-\beta^{\prime\prime}G^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=bY\\[8pt]
&C(\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=Z
\end{aligned}
\]
fit
\[
\begin{aligned}
&\mathrm d\xi=\frac{\varepsilon X\,\mathrm dT}{2\pi t^3\rho^3},\qquad
\mathrm d\eta=\frac{\varepsilon Y\,\mathrm dT}{2\pi t^3\rho^3},\qquad
\mathrm d\zeta=\frac{\varepsilon Z\,\mathrm dT}{2\pi t^3\rho^3}
\end{aligned}
\]
\par Sed habetur
\[
\begin{aligned}
&t\rho=\pm\surd{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)}
\end{aligned}
\]
signo superiore vel inferiore valente, prout $t$ est quantitas positiva vel negativa
($\rho$ enim natura sua semper positive accipitur), i. e. prout coëfficiens $\gamma$ est positivus vel negativus. Hinc
\[
\begin{aligned}
&\frac{\varepsilon\,\mathrm dT}{2\pi t^3\rho^3}
=\pm\frac{\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
ubi signum ambiguum a signo quantitatis $\gamma\varepsilon$ pendet.

Ut iam valores ipsarum $\xi,\eta,\zeta$ obtineamus, integrationes differentialium exsequi oportet,
a valore ipsius $T$, cui respondet $E=0$, usque ad valorem, cui respondet $E=360^{0}$,
sive etiam (quod manifesto eodem redit) a valore ipsius $T$, cui respondet valor arbitrarius ipsius $E$,
usque ad valorem, cui respondet valor ipsius $E$ auctus $360^{0}$;
licebit itaque integrare a $T=0$ usque ad $T=360^{0}$, quoties $\varepsilon\gamma$ est quantitas positiva,
vel a $T=360^{0}$ usque ad $T=0$, quoties $\varepsilon\gamma$ est negativa.
Manifesto itaque, independenter a signo ipsius $\varepsilon\gamma$, erit:
\[
\begin{aligned}
&\xi=\int\frac{X\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\eta=\int\frac{Y\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\zeta=\int\frac{Z\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
integrationibus a $T=0$ usque ad $T=360^{0}$ extensis.
\SourceLeaf{360}
\AttractionArticle{15}

Nullo negotio perspicitur, integralia
\[
\begin{aligned}
&\int\frac{\cos T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\sin T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\cos T\sin T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
a $T=180^{0}$ usque ad $T=360^{0}$ extensa obtinere valores aequales iis, quos nanciscuntur,
si a $T=0$ usque ad $T=180^{0}$ extendantur, sed signis oppositis affectos;
quapropter ista integralia a $T=0$ usque ad $T=360^{0}$ extensa manifesto fiunt $=0$.
Hinc colligimus. esse
\[
\begin{aligned}
&\xi{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\alpha G-(\gamma^{\prime}-e\alpha^{\prime})\alpha^{\prime}G^{\prime}\cos T^2\\-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\alpha^{\prime\prime}G^{\prime\prime}\sin T^2)\,\mathrm dT\end{gathered}}{2\pi a(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\eta{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\beta G-(\gamma^{\prime}-e\alpha^{\prime})\beta^{\prime}G^{\prime}\cos T^2\\-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\beta^{\prime\prime}G^{\prime\prime}\sin T^2)\,\mathrm dT\end{gathered}}{2\pi b(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\zeta{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\gamma+(\gamma^{\prime}-e\alpha^{\prime})\gamma^{\prime}\cos T^2\\+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\gamma^{\prime\prime}\sin T^2)C\,\mathrm dT\end{gathered}}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
integralibus a $T=0$ usque ad $T=360^{0}$ extensis.
Quodsi itaque valores integralium, eadem extensione acceptorum,
\[
\begin{aligned}
&\int\frac{\cos T^2\,\mathrm dT}{2\pi((G+G^{\prime})\cos T^2+(G+G^{\prime\prime})\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\sin T^2\,\mathrm dT}{2\pi((G+G^{\prime})\cos T^2+(G+G^{\prime\prime})\sin T^2)^{\frac32}}
\end{aligned}
\]
per $P,Q$ denotamus, erit
\[
\begin{aligned}
&a\xi=((\gamma-e\alpha)\alpha G-(\gamma^{\prime}-e\alpha^{\prime})\alpha^{\prime}G^{\prime})P\\[6pt]
&\qquad{}+((\gamma-e\alpha)\alpha G-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\alpha^{\prime\prime}G^{\prime\prime})Q\\[8pt]
&b\eta=((\gamma-e\alpha)\beta G-(\gamma^{\prime}-e\alpha^{\prime})\beta^{\prime}G^{\prime})P\\[6pt]
&\qquad{}+((\gamma-e\alpha)\beta G-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\beta^{\prime\prime}G^{\prime\prime})Q\\[8pt]
&\zeta=((\gamma-e\alpha)\gamma+(\gamma^{\prime}-e\alpha^{\prime})\gamma^{\prime})CP\\[6pt]
&\qquad{}+((\gamma-e\alpha)\gamma+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\gamma^{\prime\prime})CQ
\end{aligned}
\]
quo pacto problema nostrum complete solutum est.
\SourceLeaf{361}
\AttractionArticle{16}

Quod attinet ad quantitates $P,Q$, manifesto quidem utraque fit
\[
\begin{aligned}
&=\frac{1}{2(G+G^{\prime})^{\frac32}}
\end{aligned}
\]
quoties $G^{\prime}=G^{\prime\prime}$, in omnibus vero reliquis casibus ad transscendentes sunt referendae.
Quas quomodo per series exprimere liceat, abunde constat.
Lectoribus autem gratum fore speramus, si hacce occasione determinationem harum aliarumque transscendentium
per algorithmum peculiarem expeditissimum explicemus, quo per multos iam abhinc annos frequenter usi sumus,
et de quo alio loco copiosius agere propositum est.

Sint $m,n$ duae quantitates positivae, statuamusque
\[
\begin{aligned}
&m^{\prime}=\frac12(m+n),\qquad n^{\prime}=\surd{mn}
\end{aligned}
\]
ita ut $m^{\prime},n^{\prime}$ resp. sit medium arithmeticum et geometricum inter $m$ et $n$.
Medium geometricum semper positive accipi supponemus. Perinde fiat
\[
\begin{aligned}
&m^{\prime\prime}=\frac12(m^{\prime}+n^{\prime}),\qquad n^{\prime\prime}=\surd{m^{\prime}n^{\prime}}\\[8pt]
&m^{\prime\prime\prime}=\frac12(m^{\prime\prime}+n^{\prime\prime}),\qquad n^{\prime\prime\prime}=\surd{m^{\prime\prime}n^{\prime\prime}}
\end{aligned}
\]
et sic porro, quo pacto series $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ etc., atque $n,n^{\prime},n^{\prime\prime},n^{\prime\prime\prime}$ etc.
versus \emph{limitem communem} rapidissime convergent, quem per $\mu$ designabimus,
atque simpliciter \emph{medium arithmetico-geometricum} inter $m$ et $n$ vocabimus.
Iam demonstrabimus, $\frac1\mu$ esse valorem integralis
\[
\begin{aligned}
&\int\frac{\mathrm dT}{2\pi\surd{(mm\cos T^2+nn\sin T^2)}}
\end{aligned}
\]
a $T=0$ usque ad $T=360^{0}$ extensi.

\emph{Demonstr.} Supponamus, variabilem $T$ ita per aliam $T^{\prime}$ exprimi, ut fiat
\[
\begin{aligned}
&\sin T=\frac{2m\sin T^{\prime}}{(m+n)\cos T^{\prime 2}+2m\sin T^{\prime 2}}
\end{aligned}
\]
perspicieturque facile, dum $T^{\prime}$ a valore $0$ usque ad $90^{0},180^{0},270^{0},360^{0}$ augeatur,
etiam $T$ (etsi inaequalibus intervallis) a $0$ usque ad $90^{0},180^{0},270^{0},360^{0}$ crescere.
Evolutione autem rite facta, invenitur esse
\[
\begin{aligned}
&\frac{\mathrm dT}{\surd{(mm\cos T^2+nn\sin T^2)}}
=\frac{\mathrm dT^{\prime}}{\surd{(m^{\prime}m^{\prime}\cos T^{\prime 2}+n^{\prime}n^{\prime}\sin T^{\prime 2})}}
\end{aligned}
\]

\SourceLeaf{362}
adeoque valores integralium
\[
\begin{gathered}\int\frac{\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)},\\[7pt]
\int\frac{\mathrm{d}T^{\prime}}{2\pi\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}\end{gathered}
\]
si utriusque variabilis a valore $0$ usque ad valorem $360^{0}$ extenditur, inter se aequales. Et quum perinde ulterius continuare liceat, patet, his valoribus etiam
aequalem esse valorem integralis
\[
\int\frac{\mathrm{d}\Theta}{2\pi\surd(\mu\mu\cos\Theta^2+\mu\mu\sin\Theta^2)}
\]
a $\Theta=0$ usque ad $\Theta=360^{0}$, qui manifesto fit $=\frac{1}{\mu}$. Q.~E.~D.

\AttractionArticle{17}
Ex aequatione, relationem inter $T$ et $T^{\prime}$ exhibente,
\[
(m-n)\sin T.\sin T^{\prime2}=2m\sin T^{\prime}-(m+n)\sin T
\]
facile deducitur
\[
\begin{aligned}
\surd(mm\cos T^2+nn\sin T^2)&=m-(m-n)\sin T.\sin T^{\prime}\\[6pt]
\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})&=m\mathop{\mathrm{cotang}}T.\mathop{\mathrm{tang}}T^{\prime}
\end{aligned}
\]
atque hinc, adiumento eiusdem aequationis,
\[
\begin{aligned}
&\sin T.\sin T^{\prime}.\surd(mm\cos T^2+nn\sin T^2)+m^{\prime}(\cos T^2-\sin T^2)\\[6pt]
&=\cos T.\cos T^{\prime}.\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})-\tfrac12(m-n)\sin T^{\prime2}
\end{aligned}
\]
\par Multiplicata hac aequatione per
\[
\frac{\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}
=\frac{\mathrm{d}T^{\prime}}{\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}
\]
prodit
\[
\begin{aligned}&\frac{m^{\prime}(\cos T^2-\sin T^2)\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&=-\frac{\tfrac12(m-n)\sin T^{\prime2}\mathrm{d}T^{\prime}}{\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}+\mathrm{d}.\sin T^{\prime}\cos T\end{aligned}
\]
\par Multiplicando hanc aequationem per $\frac{m-n}{\pi}$, substituendo
$m^{\prime}(m-n)=\tfrac12(mm-nn)$,
$(m-n)^2=4(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})$,
$\sin T^{\prime2}=\tfrac12-\tfrac12(\cos T^{\prime2}-\sin T^{\prime2})$, et integrando, a valoribus $T$ et $T^{\prime}=0$ usque ad $360^{0}$, habemus:
\[
\begin{aligned}
&(mm-nn)\int\frac{(\cos T^2-\sin T^2).\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}\\[6pt]
&=-\frac{2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})}{\mu}\\[7pt]&\quad+2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})\int\frac{(\cos T^{\prime2}-\sin T^{\prime2})\mathrm{d}T^{\prime}}{2\pi\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}
\end{aligned}
\]
\SourceLeaf{363}
Et quum integrale definitum ad dextram perinde transformare liceat, manifesto
integrale
\[
\int\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}
\]
exprimetur per seriem infinitam citissime convergentem
\[
-\frac{\begin{gathered}2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})+4(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})\\+8(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})+\mathrm{etc.}\end{gathered}}{(mm-nn)\mu}
=-\frac{\nu}{\mu}
\]
\par Calculus numericus commodissime per logarithmos perficitur, si statuimus
\[
\begin{gathered}\tfrac14\surd(mm-nn)=\lambda,\quad\tfrac14\surd(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})=\lambda^{\prime},\\[6pt]\tfrac14\surd(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})=\lambda^{\prime\prime}\ \mathrm{etc.}\end{gathered}
\]
unde erit
\[
\lambda^{\prime}=\frac{\lambda\lambda}{m^{\prime}},\quad
\lambda^{\prime\prime}=\frac{\lambda^{\prime}\lambda^{\prime}}{m^{\prime\prime}},\quad
\lambda^{\prime\prime\prime}=\frac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{m^{\prime\prime\prime}}\ \mathrm{etc.}\quad\text{atque}
\]
\[
\nu=\frac{2\lambda^{\prime}\lambda^{\prime}+4\lambda^{\prime\prime}\lambda^{\prime\prime}+8\lambda^{\prime\prime\prime}\lambda^{\prime\prime\prime}+\mathrm{etc.}}{\lambda\lambda}
\]

\AttractionArticle{18}
Per methodum hic explicatam etiam integralia \textit{indefinita} (a valore variabilis
$=0$ inchoantia) maxima concinnitate assignare licet. Scilicet, si $T^{\prime\prime}$ perinde
per $m^{\prime},\ n^{\prime},\ T^{\prime}$ determinari supponitur, uti $T^{\prime}$ per $m.\ n,\ T$, ac perinde rursus
$T^{\prime\prime\prime}$ per $m^{\prime\prime},\ n^{\prime\prime},\ T^{\prime\prime}$ et sic porro, etiam pro quovis valore determinato ipsius $T$,
valores terminorum serie $T,\ T^{\prime},\ T^{\prime\prime},\ T^{\prime\prime\prime}$ etc. ad limitem $\Theta$ citissime convergent,
eritque
\[
\int\frac{\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}=\frac{\Theta}{\mu}
\]
\[
\begin{aligned}&\int\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&=-\frac{\nu\Theta}{\mu}\\[7pt]&\quad+\frac{\begin{gathered}\lambda^{\prime}\cos T\sin T^{\prime}+2\lambda^{\prime\prime}\cos T^{\prime}\sin T^{\prime\prime}\\+4\lambda^{\prime\prime\prime}\cos T^{\prime}\sin T^{\prime\prime\prime}+\mathrm{etc.}\end{gathered}}{\lambda\lambda}\end{aligned}
\]
\par Sed haec obiter hic addigitavisse sufficiat, quum ad institutum nostrum non
sint necessaria.

\AttractionArticle{19}
Quodsi iam statuimus $m=\surd(G+G^{\prime})$, $n=\surd(G+G^{\prime\prime})$, valores quantitatum $P,\ Q$ facile ad transscendentes $\mu,\ \nu$ reducentur. Quum enim $P,\ Q$ sint
valores integralium
\SourceLeaf{364}
\[
\begin{gathered}\int\frac{\cos T^2\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}},\\[7pt]\int\frac{\sin T^2\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\end{gathered}
\]
a $T=0$ usque ad $T=360^{0}$ extensorum, primo statim obvium est, haberi
\[
mmP+nnQ=\frac{1}{\mu}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\quad[24]
\]
\par Porro fit
\[
\begin{aligned}
&\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&\quad+\frac{(mm\cos T^2-nn\sin T^2)\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\\[6pt]
&\qquad=\frac{(mm\cos T^4-nn\sin T^4)\mathrm{d}T}{\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\\[6pt]
&\qquad=\mathrm{d}.\frac{\cos T\sin T}{\pi\surd(mm\cos T^2+nn\sin T^2)}
\end{aligned}
\]
\par Integrando hanc aequationem a $T=0$ usque ad $T=360^{0}$, prodit
\[
-\frac{\nu}{\mu}+mmP-nnQ=0\quad .\, .\, .\, .\, .\, .\, .\, .\, .\quad[25]
\]
\par E combinatione aequationum 24, 25 denique colligimus
\[
P=\frac{1+\nu}{2mm\mu},\qquad Q=\frac{1-\nu}{2nn\mu}
\]
\begin{center}\rule{0.22\textwidth}{0.4pt}\end{center}
\clearpage\fancyhead[L]{\small ANZEIGE. DETERMINATIO ATTRACTIONIS}
\pdfbookmark[0]{ANZEIGE. DETERMINATIO ATTRACTIONIS}{orig-work-native366}\hypertarget{orig-work-native366}{}\zlabel{orig-work-native366}
\SourceLeaf{366}
\selectlanguage{german}
\begin{center}
\textbf{ANZEIGE.}
\end{center}
\begin{center}
\rule{0.62\linewidth}{0.4pt}\\[6pt]
Göttingische gelehrte Anzeigen.\quad 1818 Februar 9.\\[6pt]
\rule{0.62\linewidth}{0.4pt}
\end{center}

Am $17^{\mathrm{ten}}$ Januar übergab Hr. Hofr. \textsc{Gauss} der Königl. Societät eine Vorlesung:

\begin{center}
\textit{Determinatio attractionis, quam in punctum quodlibet positionis datae exerceret
planeta, cuius massa per totam eius orbitam, ratione temporis, quo singulae partes
describuntur, uniformiter esset dispertita.}
\end{center}

Vermöge eines, vielleicht bis jetzt noch von niemand ausdrücklich ausgesprochenen, aber aus den Gründen der physischen Astronomie leicht zu beweisenden Lehrsatzes, sind die Säcularveränderungen einer Planetenbahn durch die
Störung eines andern Planeten dieselben, der störende Planet mag seine elliptische Bahn nach Keplers Gesetzen wirklich beschreiben, oder seine Masse mag
auf den Umfang der Ellipse in dem Masse vertheilt angenommen werden, dass
auf Stücke der Ellipse, die sonst in gleich grossen Zeiten beschrieben werden.
gleich grosse Antheile an der ganzen Masse kommen: vorausgesetzt, dass die Umlaufszeiten des gestörten und des störenden Planeten nicht in rationalem Verhältnisse zu einander stehen. Die Aufgabe, welche den Gegenstand dieser Abhandlung ausmacht, nemlich die nicht genäherte, sondern genaue, nicht von mässiger Excentricität der Ellipse abhängige. sondern allgemeine, Bestimmung der Anziehung, welche ein elliptischer Ring von unendlich kleiner und nach obigem
\SourceLeaf{367}
Gesetze unveränderlicher Dicke gegen einen jeden Punkt im Raume ausübt, ist
daher für die physische Astronomie von hohem Interesse. Inzwischen ist sie nicht
weniger auch in rein mathematischer Hinsicht merkwürdig, wegen der mancherlei Kunstgriffe, welche ihre vollständige Auflösung erfordert.

Von der Auflösung selbst ist es nicht wohl thunlich, hier einen Auszug zu
geben. Der Verf. hat eine rein analytische Behandlung gewählt; Kenner, welche
ihr mit Aufmerksamkeit folgen, werden leicht die geometrischen Correlate der
einzelnen in der Untersuchung vorkommenden Grössen, und die Umschmelzbarkeit in eine geometrische Form wahrnehmen. Hier mag es genügen, nur das
Endresultat anzuführen. Drei unbekannte Grössen $G,\ G^{\prime},\ G^{\prime\prime}$ werden durch
die Wurzeln einer cubischen Gleichung bestimmt, aus deren Beschaffenheit sich
beweisen lässt, dass sie alle Mal drei reelle Wurzeln habe. Die nach einer beliebigen Richtung zerlegte Anziehung des elliptischen Ringes wird sodann durch
einen Ausdruck von der Form $pP+qQ$ dargestellt, wo $p$ und $q$ algebraisch
von $G,\ G^{\prime},\ G^{\prime\prime}$ abhängen, $P$ und $Q$ hingegen die bestimmten Werthe der Integrale
\[
\int\frac{\cos T^{2}\,.\,\mathrm{d}T}
{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}
\]
\[
\int\frac{\sin T^{2}\,.\,\mathrm{d}T}
{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}
\]
bedeuten, wenn die Integrationen von $T=0$ bis $T=360^{0}=2\pi$ ausgedehnt
werden, und wo
\[
m=\surd(G+G^{\prime}),\quad n=\surd(G+G^{\prime\prime})
\]
\par Da diese Integrale ($m=n$ ausgenommen) transscendenter Natur sind. und bekannter Massen mit andern in der Perturbationsrechnung vorkommenden vielbehandelten Transscendenten zusammenhängen, so konnte die Auflösung, nachdem
sie bis auf diesen Punkt geführt war, als vollendet angesehen werden. Der Verfasser hat indessen diese erste sich ihm darbietende Gelegenheit benutzt, um die
ersten Linien eines \textit{neuen Algorithmus} zu geben, dessen er sich schon seit einer
langen Reihe von Jahren zur Bestimmung dieser Transscendenten bedient hat, und
worüber er in Zukunft eine ausgedehnte zu vielen merkwürdigen Resultaten führende Untersuchung bekannt machen wird. Hier können nur die Hauptsätze,
mit Uebergehung der Beweise angeführt werden. Wenn man aus zwei gegebe\SourceLeaf{368}%
nen positiven Grössen $m$ und $n$, andere $m^{\prime},\ m^{\prime\prime},\ m^{\prime\prime\prime}$ u. s. w., $n^{\prime},\ n^{\prime\prime},\ n^{\prime\prime\prime}$ u. s. w. nach
folgenden Gesetzen ableitet:
\[
\begin{array}{ll}
m^{\prime}=\frac{1}{2}(m+n),&n^{\prime}=\surd mn\\[0.4em]
m^{\prime\prime}=\frac{1}{2}(m^{\prime}+n^{\prime}),&n^{\prime\prime}=\surd m^{\prime}n^{\prime}\\[0.4em]
m^{\prime\prime\prime}=\frac{1}{2}(m^{\prime\prime}+n^{\prime\prime}),&n^{\prime\prime\prime}=\surd m^{\prime\prime}n^{\prime\prime}\ \mbox{u. s. w.}
\end{array}
\]
d. i. wenn $m^{\prime},\ n^{\prime}$ resp. das arithmetische und geometrische Mittel zwischen $m$
und $n$ ist; eben so $m^{\prime\prime},\ n^{\prime\prime}$ das arithmetische und geometrische Mittel zwischen
$m^{\prime}$ und $n^{\prime}$ u. s. f.: so nähern sich die Glieder sowohl der Reihe $m,\ m^{\prime},\ m^{\prime\prime},\ m^{\prime\prime\prime}$ u. s. w.,
als die der Reihe $n,\ n^{\prime},\ n^{\prime\prime},\ n^{\prime\prime\prime}$ u. s. w. äusserst schnell einer gemeinschaftlichen
Grenze $=\mu$, welche der Verfasser das arithmetisch-geometrische Mittel von
$m$ und $n$ nennt. Offenbar ist $\mu$ zugleich das arithmetisch-geometrische Mittel
von $m^{\prime}$ und $n^{\prime}$, oder überhaupt von je zweien zusammengehörigen Gliedern der
beiden Reihen. Der Verfasser beweist nun, dass $\frac{1}{\mu}$ der Werth des Integrals
\[
\int\frac{\mathrm{d}T}{2\pi\surd(mm\cos T^{2}+nn\sin T^{2})}
\]
ist, wenn die Integration von $T=0$ bis $T=360^{0}$ ausgedehnt wird. Man
wird leicht sehen, dass diess auch auf folgende Art hätte ausgesprochen werden
können: Wenn die Entwicklung der Function
\[
\frac{1}{\surd(\alpha+\beta\cos\psi)}
\]
die Reihe
\[
A+B\cos\psi+C\cos2\psi+D\cos3\psi+\mathrm{etc.}
\]
gibt, so ist allezeit $\frac{1}{A}$ das arithmetisch-geometrische Mittel der beiden Grössen
$\surd(\alpha+\beta)$ und $\surd(\alpha-\beta)$.

Ein zweites eben so wichtiges Theorem ist, dass wenn man die Summe der
unendlichen jederzeit sehr schnell convergirenden Reihe
\[
2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})+4(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})+8(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})+\mbox{u. s. w.}
\]
wo die Zahlencoëfficienten eine geometrische Progression bilden, $=(mm-nn)\nu$
setzt, der Werth des Integrals
\[
\int\frac{\cos2T\,.\,\mathrm{d}T}
{2\pi\surd(mm\cos T^{2}+nn\sin T^{2})}
\]
\SourceLeaf{369}
von $T=0$ bis $T=360^{0}$ erstreckt, $=-\frac{\nu}{\mu}$ wird. Offenbar ist denn hierdurch auch der zweite Coëfficient obiger Reihe bekannt, nemlich $B=-\frac{\nu}{2\mu}$
wenn man $m=\surd(\alpha+\varbeta)$, $n=\surd(\alpha-\varbeta)$ gesetzt hat. Alle folgenden Coëfficienten $C$, $D$, u.\,s.\,w. aber werden bekanntlich durch die beiden ersten $A$ und $B$
algebraisch und einfach bestimmt. Für die numerische Berechnung der Grössen
$m^{\prime}m^{\prime}-n^{\prime}n^{\prime}$, $m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime}$ u.\,s.\,w. wird in der Abhandlung selbst noch ein besonderes
sehr bequemes Verfahren gelehrt.
\par
Die Anwendung auf die Transscendenten der gegenwärtigen Untersuchung
gibt endlich noch die einfachen Ausdrücke
\[
P=\frac{1+\nu}{2mm\mu},\qquad Q=\frac{1-\nu}{2nn\mu}
\]
\par Aufmerksamen Lesern wird es nicht entgehen, wie viele interessante Aufgaben, die mit den hier betrachteten Transscendenten zusammenhangen, durch
den erklärten Algorithmus mit grösster Leichtigkeit aufgelöst werden. Als ein
Beispiel führen wir hier die Rectification der Ellipse an. Setzt man ihre halbe
grosse Axe $=m$, die halbe kleine Axe $=n$, so wird die Peripherie
\[
\begin{aligned}&=\frac{2\pi}{\mu}\bigl\{m^{\prime}m^{\prime}-2(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})\bigr.\\[5pt]&\qquad\bigl.-4(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})-8(m^{\prime\prime\prime\prime}m^{\prime\prime\prime\prime}-n^{\prime\prime\prime\prime}n^{\prime\prime\prime\prime})-\mathrm{u.\,s.\,w.}\bigr\}\end{aligned}
\]
Ein anderes Beispiel gibt die Dauer der Pendelschwingungen bei endlichen Bogen, welche sich zu der Dauer der unendlich kleinen Schwingungen verhält, wie
die Einheit zu dem arithmetisch-geometrischen Mittel zwischen $1$ und dem Cosinus von einem Viertel des ganzen Schwingungsbogens.
\par
Schliesslich mus noch bemerkt werden, dass der Verf. diese Resultate, so
wie er sie schon vor vielen Jahren unabhängig von ähnlichen Untersuchungen
\textsc{Lagrange}'s und \textsc{Legendre}'s gefunden hat, in ihrer ursprünglichen Form darstellen
zu müssen geglaubt hat, obgleich sie zum Theil aus den Entdeckungen dieser Geometer leicht hätten abgeleitet werden können, theils weil jene Form ihm wesentliche Vorzüge zu haben schien, theils weil sie gerade so den Anfang einer viel
ausgedehntern Theorie ausmachen, wo seine Arbeit eine ganz verschiedene Richtung von der der genannten Geometer genommen hat.
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\clearpage\fancyhead[L]{\small ARITHMETISCH GEOMETRISCHES MITTEL}
\pdfbookmark[0]{ARITHMETISCH GEOMETRISCHES MITTEL}{orig-work-native370}\hypertarget{orig-work-native370}{}\zlabel{orig-work-native370}
\SourceLeaf{370}
\selectlanguage{english}
\begin{center}
\textbf{NACHLASS.}\par
\textbf{[ARITHMETISCH GEOMETRISCHES MITTEL.]}\par
\textbf{PARS I.}\par
\textbf{DE ORIGINE PROPRIETATIBUSQUE}\\\textbf{GENERALIBUS NUMERORUM}\par
\textbf{MEDIORUM ARITHM. GEOMETRICORUM.}\par
\rule{0.09\linewidth}{0.4pt}\par
\end{center}
\AGMArticle{1}
Sint $\left\{\begin{array}{l}a,\allowbreak \ a^{\prime},\allowbreak \ a^{\prime\prime},\allowbreak \ a^{\prime\prime\prime}\ .\,\allowbreak .\,\allowbreak .\,\allowbreak .\\ b,\allowbreak \ b^{\prime},\allowbreak \ b^{\prime\prime},\allowbreak \ b^{\prime\prime\prime}\ .\,\allowbreak .\,\allowbreak .\,\allowbreak .\end{array}\right\}$ duae progressiones quantitatum ea lege formatae, ut
quilibet ipsarum termini correspondentes sint \textit{media} inter terminos antecedentes,
et quidem termini progressionis superioris media arithmetica, progressionis inferioris geometrica, puta
\[
\begin{aligned}&a^{\prime}=\tfrac12(a+b),\quad b^{\prime}=\surd ab,\\[6pt]&a^{\prime\prime}=\tfrac12(a^{\prime}+b^{\prime}),\quad b^{\prime\prime}=\surd a^{\prime}b^{\prime},\\[6pt]&a^{\prime\prime\prime}=\tfrac12(a^{\prime\prime}+b^{\prime\prime}),\quad b^{\prime\prime\prime}=\surd a^{\prime\prime}b^{\prime\prime}\ \mathrm{etc.}\end{aligned}
\]
Supponemus autem, ipsos $a$, $b$ esse reales positivos, et pro radicibus quadraticis
ubique accipi valores positivos; quo pacto progressiones quousque libuerit produci
poterunt, omnes ipsarum termini erunt plene determinati valoresque positivos reales nanciscentur. Porro prima hic se fronte offerunt observationes sequentes:
\par
I. Si $a=b$, omnes utriusque seriei termini erunt $=a=b$.
\par
II. Si vero $a$, $b$ sunt inaequales, erit $(a^{\prime}-b^{\prime})(a^{\prime}+b^{\prime})=\tfrac14(a-b)^2$, unde
concluditur $b^{\prime}<a^{\prime}$, et perinde erit $b^{\prime\prime}<a^{\prime\prime}$, $b^{\prime\prime\prime}<a^{\prime\prime\prime}$ etc., i.\,e. quivis terminus seriei inferioris minor erit quam correspondens superioris. Quocirca in hoc casu
supponemus, esse etiam $b<a$.
\par
III. Eadem suppositione erit $a^{\prime}<a$, $b^{\prime}>b$; $a^{\prime\prime}<a^{\prime}$, $b^{\prime\prime}>b^{\prime}$ etc.; progressio
itaque superior continuo decrescit, inferior continuo crescit; hinc manifestum est,
utramque habere limitem; hi limites commode exprimuntur per $a^{\infty}$, $b^{\infty}$.
\par
IV. Denique ex $\frac{a^{\prime}-b^{\prime}}{a-b}=\frac{(a-b)}{4(a^{\prime}+b^{\prime})}=\frac{a-b}{2(a+b)+4b^{\prime}}$ sequitur $a^{\prime}-b^{\prime}<\tfrac12(a-b)$,
eodemque modo erit $a^{\prime\prime}-b^{\prime\prime}<\tfrac12(a^{\prime}-b^{\prime})$ etc. Hinc concluditur, $a-b$, $a^{\prime}-b^{\prime}$,
\SourceLeaf{371}
$a^{\prime\prime}-b^{\prime\prime}$, $a^{\prime\prime\prime}-b^{\prime\prime\prime}$ etc. constituere progressionem continuo decrescentem atque ipsius
limitem esse $=0$. Hinc $a^{\infty}=b^{\infty}$, i.\,e. progressio superior et inferior eundem
limitem habebunt, quo illa semper manet maior, haec minor.
\par
Hunc limitem vocamus \textit{numerum medium arithmetico-geometricum inter $a$ et $b$},
et per $\mathrm{M}(a,b)$ designamus.
\AGMArticle{2}
Radices aequationis $xx-2ax+bb=0$ erunt reales positivi, siquidem
$a\geqq b$; medium arithmeticum inter has radices erit $a$, geometricum $b$; designata
itaque una radice (et quidem maiore si sunt inaequales) per ${}^{\prime}\!a$, altera per ${}^{\prime}\!b$, poterit ${}^{\prime}\!a$ spectari tamquam terminus progressionis superioris terminum $a$ praecedens, eodemque modo ${}^{\prime}\!b$ tamquam terminus progressionis inferioris ante $b$. Similiter designando
\begingroup\setlength{\arraycolsep}{2pt}
\[
\begin{array}{@{}lllll@{}}
\mathrm{aequationis}&xx-2\,{}^{\prime}\!ax+{}^{\prime}\!b\,{}^{\prime}\!b=0&\mathrm{radicem\ maiorem\ per}&{}^{\prime\prime}\!a&\mathrm{minorem\ per}\ {}^{\prime\prime}\!b\\[6pt]
&xx-2\,{}^{\prime\prime}\!ax+{}^{\prime\prime}\!b\,{}^{\prime\prime}\!b=0&&{}^{\prime\prime\prime}\!a&\hfill{}^{\prime\prime\prime}\!b\\[6pt]
&xx-2\,{}^{\prime\prime\prime}\!ax+{}^{\prime\prime\prime}\!b\,{}^{\prime\prime\prime}\!b=0&&{}^{\prime\prime\prime\prime}\!a&\hfill{}^{\prime\prime\prime\prime}\!b
\end{array}
\]\endgroup
poterunt ${}^{\prime}\!a$, ${}^{\prime\prime}\!a$, ${}^{\prime\prime\prime}\!a$ etc. spectari tamquam continuatio progressionis superioris versus laevam, atque ${}^{\prime}\!b$, ${}^{\prime\prime}\!b$, ${}^{\prime\prime\prime}\!b$ etc. tamquam continuatio progressionis inferioris, ita
ut iam habeantur duae progressiones utrimque in infinitum continuabiles
\[
\begin{array}{@{}ll@{}}
.\,.\,.\,.\ {}^{\prime\prime\prime\prime}\!a,\;{}^{\prime\prime\prime}\!a,\;{}^{\prime\prime}\!a,\;{}^{\prime}\!a,\; a,\; a^{\prime},\; a^{\prime\prime},\; a^{\prime\prime\prime},\; a^{\prime\prime\prime\prime}\ .\,.\,.\,.\,.&\mathrm{(I)}\\[6pt]
.\,.\,.\,.\ {}^{\prime\prime\prime\prime}\!b,\;{}^{\prime\prime\prime}\!b,\;{}^{\prime\prime}\!b,\;{}^{\prime}\!b,\; b,\; b^{\prime},\; b^{\prime\prime},\; b^{\prime\prime\prime},\; b^{\prime\prime\prime\prime}\ .\,.\,.\,.\,.&\mathrm{(II)}
\end{array}
\]
\par Quivis itaque terminus progressionis (I) erit maior quam correspondens seriei (II); series illa a laeva ad dextram continuo decrescit, a dextra ad laevam
crescit: haec a laeva ad dextram continuo crescit sensuque contrario decrescit.
Versus dextram utraque series eundem limitem habet; versus laevam autem (I)
super omnes limites crescit, (II) habet limitem $0$ (nisi omnes utriusque progressionis termini sunt aequales). Nam ${}^{\prime}\!a=a+\surd(aa-bb)$; ${}^{\prime}\!b=a-\surd(aa-bb)$;
hinc ${}^{\prime}\!a\,{}^{\prime}\!a-{}^{\prime}\!b\,{}^{\prime}\!b=4a\surd(aa-bb)>4(aa-bb)$, similiterque ${}^{\prime\prime}\!a\,\allowbreak {}^{\prime\prime}\!a-{}^{\prime\prime}\!b\,\allowbreak {}^{\prime\prime}\!b>4({}^{\prime}\!a\,\allowbreak {}^{\prime}\!a-{}^{\prime}\!b\,\allowbreak {}^{\prime}\!b)$
etc., unde patet, seriem $aa-bb$, ${}^{\prime}\!a\,{}^{\prime}\!a-{}^{\prime}\!b\,{}^{\prime}\!b$, ${}^{\prime\prime}\!a\,{}^{\prime\prime}\!a-{}^{\prime\prime}\!b\,{}^{\prime\prime}\!b$ etc. et proin etiam hanc
$a$, ${}^{\prime}\!a$, ${}^{\prime\prime}\!a$ etc. quemvis limitem superare posse; $\frac{{}^{\prime}\!b}{b}=\frac{b}{{}^{\prime}\!a}<\frac{b}{a}$ similiterque $\frac{{}^{\prime\prime}\!b}{{}^{\prime}\!b}<\frac{{}^{\prime}\!b}{{}^{\prime}\!a}$ etc.
i.\,e. $\frac{{}^{n+1}\!b}{{}^{n}\!b}$ infra quemvis limitem deprimi potest augendo ipsum $n$, adeoque limes
seriei $b$, ${}^{\prime}\!b$, ${}^{\prime\prime}\!b$ etc. $=0$.

\SourceLeaf{372}
\par 
Ex definitione numeri medii arithmetico-geometrici tam manifestum est, ut
explicatione ampliore iam non opus sit, sequens

\textsc{Theorema.}\quad \textit{Numerus medius inter terminos quoscunque correspondentes progressionum I, II idem est atque inter $a$ et $b$.}

\AGMArticle{3}

Quo clarius perspiciatur, quanta rapiditate series (I) et (II) ad dextram
versus limitem suum approximent, et quomodo versus laevam illa crescat, haec
decrescat, exempla quaedam hic sistimus:

\Needspace{20\baselineskip}\begin{center}\textit{Exemplum} 1.\quad $a=1,\ b=0{,}2$\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[
\begin{array}{r@{\,=\,}l@{\quad}r@{\,=\,}l}
{}^{\prime\prime\prime\prime}a&15{,}83795\,47919\,02&{}^{\prime\prime\prime\prime}b&0{,}00000\,00000\,00000\,00005\,7\\[6pt]
{}^{\prime\prime\prime}a&7{,}91897\,73959\,512&{}^{\prime\prime\prime}b&0{,}00000\,00013\,481\\[6pt]
{}^{\prime\prime}a&3{,}95948\,86986\,4971&{}^{\prime\prime}b&0{,}00010\,30955\,7682\\[6pt]
{}^{\prime}a&1{,}97979\,58971\,13271\,23927\,9&{}^{\prime}b&0{,}02020\,41028\,86728\,76072\,1\\[6pt]
a&1{,}00000\,00000\,00000\,00000\,0&b&0{,}20000\,00000\,00000\,00000\,0\\[6pt]
a^{\prime}&0{,}60000\,00000\,00000\,00000\,0&b^{\prime}&0{,}44721\,35954\,99957\,93928\,2\\[6pt]
a^{\prime\prime}&0{,}52360\,67977\,49978\,96964\,1&b^{\prime\prime}&0{,}51800\,40128\,22268\,36005\,0\\[6pt]
a^{\prime\prime\prime}&0{,}52080\,54052\,86123\,66484\,5&b^{\prime\prime\prime}&0{,}52079\,78709\,39876\,24344\,0\\[6pt]
a^{\prime\prime\prime\prime}&0{,}52080\,16381\,12999\,95414\,3&b^{\prime\prime\prime\prime}&0{,}52080\,16380\,99375\\[6pt]
a^{\mathrm V}&0{,}52080\,16381\,06187&b^{\mathrm V}&0{,}52080\,16381\,06187
\end{array}
\]\endgroup

Hic $a^{\mathrm V}$, $b^{\mathrm V}$ in $23^{\mathrm a}$ demum figura discrepant;
${}^{\mathrm V}b$ est minor quam $(\frac{1}{10})^{40}$;
${}^{\prime\prime\prime\prime}a$, ${}^{\mathrm V}a$, ${}^{\mathrm{VI}}a$ etc.
sensibiliter formant progressionem geometricam, cuius exponens $=2$.

\Needspace{20\baselineskip}\begin{center}\textit{Exemplum} 2.\quad $a=1,\ b=0{,}6$.\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[\begin{array}{r@{\,=\,}l@{\quad}r@{\,=\,}l}
{}^{\prime\prime\prime\prime}a&14{,}35538\,2913&{}^{\prime\prime\prime\prime}b&0{,}00000\,00000\\[6pt]
{}^{\prime\prime\prime}a&7{,}17769\,14569\,307&{}^{\prime\prime\prime}b&0{,}00001\,73070\\[6pt]
{}^{\prime\prime}a&3{,}58885\,43819\,99831\,75712\,7&{}^{\prime\prime}b&0{,}01114\,56180\,00168\,24287\,3\\[6pt]
{}^{\prime}a&1{,}80000\,00000\,00000\,00000\,0&{}^{\prime}b&0{,}20000\,00000\,00000\,00000\,0\\[6pt]
a&1{,}00000\,00000\,00000\,00000\,0&b&0{,}60000\,00000\,00000\,00000\,0\\[6pt]
a^{\prime}&0{,}80000\,00000\,00000\,00000\,0&b^{\prime}&0{,}77459\,66692\,41483\,37703\,6\\[6pt]
a^{\prime\prime}&0{,}78729\,83346\,20741\,68851\,8&b^{\prime\prime}&0{,}78719\,58685\,06172\,16741\,6\\[6pt]
a^{\prime\prime\prime}&0{,}78724\,71015\,63456\,92796\,7&b^{\prime\prime\prime}&0{,}78724\,70999\\[6pt]
a^{\prime\prime\prime\prime}&0{,}78724\,71007\,8&b^{\prime\prime\prime\prime}&0.78724\,71007\,8
\end{array}
\]\endgroup
\SourceLeaf{373}
\Needspace{20\baselineskip}\begin{center}\textit{Exemplum} 3.\quad $a=1,\ b=0{,}8$.\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[\begin{array}{r@{\,=\,}l@{\quad}r@{\,=\,}l}
{}^{\mathrm V}a&25{,}19190\,722&{}^{\mathrm V}b&0{,}00000\,00000\,0\\[6pt]
{}^{\prime\prime\prime\prime}a&12{,}59595\,36116\,78&{}^{\prime\prime\prime\prime}b&0{,}00000\,00133\,367\\[6pt]
{}^{\prime\prime\prime}a&6{,}29797\,68125\,07655\,42373\,4&{}^{\prime\prime\prime}b&0{,}00040\,98644\,58278\,08440\,9\\[6pt]
{}^{\prime\prime}a&3{,}14919\,33384\,82966\,75407\,2&{}^{\prime\prime}b&0{,}05080\,66615\,17033\,24592\,8\\[6pt]
{}^{\prime}a&1{,}60000\,00000\,00000\,00000\,0&{}^{\prime}b&0{,}40000\,00000\,00000\,00000\,0\\[6pt]
a&1{,}00000\,00000\,00000\,00000\,0&b&0{,}80000\,00000\,00000\,00000\,0\\[6pt]
a^{\prime}&0{,}90000\,00000\,00000\,00000\,0&b^{\prime}&0{,}89442\,71909\,99915\,87856\,4\\[6pt]
a^{\prime\prime}&0{,}89721\,35954\,99957\,93928\,2&b^{\prime\prime}&0{,}89720\,92687\,32734\\[6pt]
a^{\prime\prime\prime}&0{,}89721\,14321\,16346&b^{\prime\prime\prime}&0{,}89721\,14321\,13738\\[6pt]
a^{\prime\prime\prime\prime}&0{,}89721\,14321\,15042&b^{\prime\prime\prime\prime}&0{,}89721\,14321\,15042
\end{array}
\]\endgroup

\Needspace{20\baselineskip}\begin{center}\textit{Exemplum} 4.\quad $a=\surd 2,\ b=1$.\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[\begin{array}{r@{\,=\,}l@{\quad}r@{\,=\,}l}
{}^{\prime\prime\prime\prime}a&19{,}17024\,37557\,69475\,31905\,0&{}^{\prime\prime\prime\prime}b&0{,}00000\,00009\,32560\,02627\,6\\[6pt]
{}^{\prime\prime\prime}a&9{,}58512\,18783\,51017\,67266\,3&{}^{\prime\prime\prime}b&0{,}00013\,37064\,06056\,69181\,0\\[6pt]
{}^{\prime\prime}a&4{,}79262\,77923\,78537\,18223\,7&{}^{\prime\prime}b&0{,}03579\,93323\,67652\,95745\,7\\[6pt]
{}^{\prime}a&2{,}41421\,35623\,73095\,04880\,2&{}^{\prime}b&0{,}41421\,35623\,73095\,04880\,2\\[6pt]
a&1{,}41421\,35623\,73095\,04880\,2&b&1{,}00000\,00000\,00000\,00000\,0\\[6pt]
a^{\prime}&1{,}20710\,67811\,86547\,52440\,1&b^{\prime}&1{,}18920\,71150\,02721\,06671\,7\\[6pt]
a^{\prime\prime}&1{,}19815\,69480\,94634\,29555\,9&b^{\prime\prime}&1{,}19812\,35214\,93120\,12260\,7\\[6pt]
a^{\prime\prime\prime}&1{,}19814\,02347\,93877\,20908\,3&b^{\prime\prime\prime}&1{,}19814\,02346\,77307\,20579\,8\\[6pt]
a^{\prime\prime\prime\prime}&1{,}19814\,02347\,35592\,20744\,1&b^{\prime\prime\prime\prime}&1{,}19814\,02347\,35592\,20743\,9
\end{array}
\]\endgroup

\AGMArticle{4}

Habeantur praeter progressiones
\[
\begin{array}{l}
.\;.\;.{}^{\prime\prime\prime}a,\;{}^{\prime\prime}a,\;{}^{\prime}a,\; a,\; a^{\prime},\; a^{\prime\prime},\; a^{\prime\prime\prime}.\;.\;.\\[6pt]
.\;.\;.{}^{\prime\prime\prime}b,\;{}^{\prime\prime}b,\;{}^{\prime}b,\; b,\; b^{\prime},\; b^{\prime\prime},\; b^{\prime\prime\prime}.\;.\;.
\end{array}
\]
duae aliae
\[
\begin{array}{l}
.\;.\;.{}^{\prime\prime\prime}c,\;{}^{\prime\prime}c,\;{}^{\prime}c,\; c,\; c^{\prime},\; c^{\prime\prime},\; c^{\prime\prime\prime}.\;.\;.\\[6pt]
.\;.\;.{}^{\prime\prime\prime}d,\;{}^{\prime\prime}d,\;{}^{\prime}d,\; d,\; d^{\prime},\; d^{\prime\prime},\; d^{\prime\prime\prime}.\;.\;.
\end{array}
\]
simili modo formatae; supponamusque, duos terminos in posterioribus duobus in
prioribus \textit{proportionales} esse, e.\ g. $a:b=c:d$, sive $a:c=b:d=1:n$.
Tunc omnes termini in I ad terminos in III, omnesque in II ad terminos in IV
(similiter relative ad $a$, $b$, $c$, $d$ siti ac sitos) in eadem ratione erunt, puta
\SourceLeaf{374}
\[
\begin{gathered}c^{\prime}=na^{\prime},\quad c^{\prime\prime}=na^{\prime\prime},\quad c^{\prime\prime\prime}=na^{\prime\prime\prime},\\ {}^{\prime}c={}^{\prime}an,\quad d^{\mathrm V}=nb^{\mathrm V},\quad{}^{\mathrm V}d={}^{\mathrm V}bn\end{gathered}
\]
Hinc facile deducitur, etiam limitem serierum I, II, fore ad limitem serierum
III, IV ut $1$ ad $n$, sive generaliter $\mathrm M(na,nb)=n\mathrm M(a,b)$.
Erit itaque generaliter $\mathrm M(a,b)=a\mathrm M(1,\frac{b}{a})=b\mathrm M(\frac{a}{b},1)$.

\AGMArticle{5}

\textsc{Problema.}\quad \textit{Exprimere medium arithmetico-geometricum inter numerum unitate maiorem $1+x$ et unitatem, per seriem secundum potestates ipsius $x$ progredientem.}

\textit{Sol.}\quad Quum $\mathrm M(1,1)=1$, supponamus
\[
\mathrm M(1+x,1)=1+h^{\prime}x+h^{\prime\prime}x^2+h^{\prime\prime\prime}x^3+h^{\prime\prime\prime\prime}x^4+\text{etc.}
\]
ita ut $h^{\prime}$, $h^{\prime\prime}$, $h^{\prime\prime\prime}$, $h^{\prime\prime\prime\prime}$ sint coëfficientes constantes ab $x$ non pendentes.
Sit $x=2t+tt$, eritque
\[
\begin{aligned}&\mathrm M(1+x,1)=\mathrm M(1+t+\tfrac12tt,\ 1+t)\\&=(1+t)\mathrm M(1+\frac{\tfrac12tt}{1+t},1).\end{aligned}
\]
Quare habebitur
\[
\begin{aligned}
&1+h^{\prime}(2t+tt)+h^{\prime\prime}(2t+tt)^2+h^{\prime\prime\prime}(2t+tt)^3+\text{etc.}\\[6pt]
={}&1+t+h^{\prime}(\tfrac12tt)+h^{\prime\prime}\frac{\tfrac14t^4}{1+t}+h^{\prime\prime\prime}\frac{\tfrac18t^6}{(1+t)^2}+\text{etc.}
\end{aligned}
\]
Hinc prodeunt aequationes
\[
\begin{aligned}
2h^{\prime}&=1\\[6pt]
4h^{\prime\prime}+h^{\prime}&=\tfrac12h^{\prime}\\[6pt]
8h^{\prime\prime\prime}+4h^{\prime\prime}&=0\\[6pt]
16h^{\prime\prime\prime\prime}+12h^{\prime\prime\prime}+h^{\prime\prime}&=\tfrac14h^{\prime\prime}\\[6pt]
32h^{\mathrm V}+32h^{\prime\prime\prime\prime}+6h^{\prime\prime\prime}&=-\tfrac14h^{\prime\prime}\\[6pt]
64h^{\mathrm{VI}}+80h^{\mathrm V}+24h^{\prime\prime\prime\prime}+h^{\prime\prime\prime}&=\tfrac14h^{\prime\prime}+\tfrac18h^{\prime\prime\prime}\\[6pt]
128h^{\mathrm{VII}}+192h^{\mathrm{VI}}+80h^{\mathrm V}+8h^{\prime\prime\prime\prime}&=-\tfrac14h^{\prime\prime}-\tfrac28h^{\prime\prime\prime}\\[6pt]
256h^{\mathrm{VIII}}+448h^{\mathrm{VII}}+240h^{\mathrm{VI}}+40h^{\mathrm V}+h^{\prime\prime\prime\prime}&=\tfrac14h^{\prime\prime}+\tfrac38h^{\prime\prime\prime}+\tfrac1{16}h^{\prime\prime\prime\prime}
\end{aligned}
\]
etc.\quad unde fit
\[
\begin{gathered}h^{\prime}=\tfrac12,\quad h^{\prime\prime}=-\tfrac1{16},\quad h^{\prime\prime\prime}=\tfrac1{32},\\ h^{\prime\prime\prime\prime}=-\tfrac{21}{1024},\quad h^{\mathrm V}=\tfrac{31}{2048},\quad h^{\mathrm{VI}}=-\tfrac{195}{16384}\end{gathered}
\]
Quare
\[
\begin{aligned}&\mathrm M(1+x,1)=1+\tfrac12x-\tfrac1{16}xx+\tfrac1{32}x^3\\&\quad-\tfrac{21}{1024}x^4+\tfrac{31}{2048}x^5-\tfrac{195}{16384}x^6\ \text{etc.}\end{aligned}
\]
Ceterum nullo negotio perspicitur, medium inter $1$ et numerum unitate minorem
\SourceLeaf{375}
\(1-x\) fore \(1-h^{\prime}x+h^{\prime\prime}xx-h^{\prime\prime\prime}x^3+\text{etc.}=1-\frac12x-\frac1{16}xx-\frac1{32}x^3-\frac{21}{1024}x^4-\text{etc.}\)
Quum hi co\"efficientes legem obviam non exhibeant, has series praetergredimur,
aliamque viam tentamus, quae successum feliciorem praestabit.

\AGMArticle{6}

\textsc{Problema.} \textit{Exprimere medium ar. g. inter \(1+x\) et \(1-x\) per seriem secundum potestates ipsius \(x\) progredientem.}

\textit{Sol.} Quum habeatur
\[
\mathrm{M}(1+x,1-x)=(1-x)\mathrm{M}(1+\frac{2x}{1-x},1)
\]
statim habetur e serie art. praec. substituendo ibi \(\frac{2x}{1-x}\) pro \(x\)
\[
\begin{aligned}&\mathrm{M}(1+\frac{2x}{1-x},1)=1+x+\frac34xx+\frac34x^3\\&\quad+\frac{43}{64}x^4+\frac{43}{64}x^5+\frac{161}{256}x^6+\text{etc.}\end{aligned}
\]
atque hinc
\[
\mathrm{M}(1+x,1-x)=1-\frac14xx-\frac5{64}x^4-\frac{11}{256}x^6+\text{etc.}
\]

Co\"efficientes huius seriei etiam independenter a serie art. praec. per methodum sequentem erui possunt. Ponatur \(x=\frac{2t}{1+tt}\) eritque
\[
\begin{aligned}&\mathrm{M}(1+x,1-x)=\mathrm{M}(\frac{1-tt}{1+tt},1)\\&=\frac1{1+tt}\mathrm{M}(1+tt,1-tt)\end{aligned}
\]
Quare statuendo
\[
\mathrm{M}(1+x,1-x)=1+\alpha xx+\beta x^4+\gamma x^6+\delta x^8+\text{etc.}
\]
(nam potestates ipsius \(x\) cum exponente impari non adesse sponte patet) habebitur
\[
\begin{aligned}
&(1+tt)\{1+\alpha(\frac{2t}{1+tt})^2+\beta(\frac{2t}{1+tt})^4\\&\quad+\gamma(\frac{2t}{1+tt})^6+\delta(\frac{2t}{1+tt})^8+\text{etc.}\}\\[6pt]
&\qquad=1+\alpha t^4+\beta t^8+\gamma t^{12}+\delta t^{16}+\text{etc.}
\end{aligned}
\]
Hinc prodeunt aequationes
\[
\begin{aligned}
1+4\alpha&=0\\&\qquad\text{unde }\alpha=-\frac14\\[6pt]
-4\alpha+16\beta&=\alpha\\&\qquad\beta=-\frac5{64}\\[6pt]
4\alpha-48\beta+64\gamma&=0\\&\qquad\gamma=-\frac{11}{256}\\[6pt]
-4\alpha+96\beta-320\gamma+256\delta&=\beta\\&\qquad\delta=-\frac{29}{1024}-\frac5{16384}=-\frac{469}{16384}\\[6pt]
&\text{etc.}\qquad\text{etc.}
\end{aligned}
\]
In hac quoque serie co\"efficientes legi simplici non subiecti sunt: at si unitas per
illam seriem dividitur, prodit
\SourceLeaf{376}
\[
\begin{aligned}&\frac1{\mathrm{M}(1+x,1-x)}=1+\frac14xx+\frac9{64}x^4+\frac{25}{256}x^6\\&\quad+\frac{1225}{16384}x^8+\text{etc.}\end{aligned}
\]
ubi primo aspectu videmus, co\"efficientes esse quadrata radicum
\(\frac12,\allowbreak \ \frac12.\frac34,\allowbreak \ \frac12.\frac34.\frac56,\allowbreak \ \frac12.\frac34.\frac56.\frac78\),
adeoque secundum legem persimplicem progredi. Sed methodus, per
quam ad hanc conclusionem pulcherrimam pervenimus, inductionis tantummodo
vim habet; quam ad certitudinis gradum evehere in disquisitionibus sqq. nobis
proponimus.

\AGMArticle{7}

Supponendo
\[
\frac1{\mathrm{M}(1+x,1-x)}=1+Axx+Bx^4+Cx^6+\text{etc.}
\]
atque ut in art. praec. \(x=\frac{2t}{1+tt}\) habemus
\[
\begin{aligned}
&1+A(\frac{2t}{1+tt})^2+B(\frac{2t}{1+tt})^4\\&\quad+C(\frac{2t}{1+tt})^6+D(\frac{2t}{1+tt})^8+\text{etc.}\\[6pt]
&=1+tt+At^4+At^6+Bt^8+Bt^{10}\\&\quad+Ct^{12}+Ct^{14}+Dt^{16}+Dt^{18}+\text{etc.}
\end{aligned}
\]
unde emergunt aequationes
\[
\begin{aligned}
4A&=1\\[6pt]
-8A+16B&=A\\[6pt]
12A-64B+64C&=A\\[6pt]
-16A+160B-384C+256D&=B\qquad\text{etc.}
\end{aligned}
\]
atque hinc \(A=\frac14,\allowbreak \ B=\frac14.\frac9{16},\allowbreak \ C=\frac14.\frac9{16}.\frac{25}{36},\allowbreak \ D=\frac14.\frac9{16}.\frac{25}{36}.\frac{49}{64}\), ut supra:
sed legis ratio hinc operosius deduceretur: quare methodum sequentem praeferimus. Ex aequatione
\[
\begin{aligned}&\frac{2t}{1+tt}+A(\frac{2t}{1+tt})^3+B(\frac{2t}{1+tt})^5+\text{etc.}\\&=2t(1+At^4+Bt^8.\;.\;.)\end{aligned}
\]
demanant aequationes sequentes:
\[
\begin{array}{@{}rcl@{\quad}r@{}}
1&=&1&[1]\\[6pt]
0&=&1-4A&[2]\\[6pt]
A.&=&1-12A+16B&[3]\\[6pt]
0&=&1-24A+80B-64C&[4]\\[6pt]
B&=&1-40A+240B-448C+256D&[5]\\[6pt]
0&=&1-60A+560B-1792C+2304D-1024E&[6]
\end{array}
\]
\SourceLeaf{377}
ubi co\"efficientes facile subiiciuntur formulae generali: scilicet aequatio \(n^{\mathrm{ta}}\) erit
\[
\begin{aligned}
M={}&1-4A\times\frac{n.n-1}{1.2}\\&\quad+16B\times\frac{n+1.n.n-1.n-2}{1.2.3.4}\\&\quad-64C\times\frac{n+2.n+1.n.n-1.n-2.n-3}{1.2.3.4.5.6}\\[6pt]
&+256D\times\frac{n+3.n+2.n+1.n.n-1.n-2.n-3.n-4}{1.2.3.4.5.6.7.8}-\text{etc.}
\end{aligned}
\]
ubi \(M\) erit vel \(=0\) (quando \(n\) par), vel aequalis termino \(\frac12(n+1)^{\mathrm{to}}\) seriei
\(1,\ A,\ B,\ C,\ D\) etc. (quando \(n\) impar). Iam ex his aequationibus sequentes novas deducimus\HistoricalNote{27}.
\[
\begin{aligned}
\relax [2],\quad&0=1-4A\\[6pt]
4[3]-[1],\quad&4A-1=3-48A+64B\\[6pt]
9[4]-4[2],\quad&0=5-200A+720B-576C\\[6pt]
16[5]-9[3],\quad&16B-9A=7-532A+3696B-7168C\\&\quad+4096D\\[6pt]
25[6]-16[4],\quad&0=9-1116A+12720B\\&\quad-43776C+57600D-25600E
\end{aligned}
\]
etc., ubi co\"efficientes legi generali facile subiiciuntur. Scilicet aequatio \(n^{\mathrm{ta}}\) erit
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]&=(2n-1)(1-4A\times\frac{3nn-3n+2}{1.2}
\\&\quad+16B\times\frac{n.n-1.5nn-5n+6}{1.2.3.4}\\[6pt]
&-16C\times\frac{n+1.n.n-1.n-2.7nn-7n+12}{1.2.3.4.5.6}\\[6pt]
&+64D\times\frac{n+2.n+1.n.n-1.n-2.n-3.9nn-9n+20}{1.2.3.4.5.6.7.8}-\text{etc.})\quad\text{\textsuperscript{**)}}
\end{aligned}
\]\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{\csname HistoricalNoteText28\endcsname}\endgroup
ubi factorum progressio obvia est (puta praeter factores simplices in singulos co\"efficientes ingreditur factor duplex talis \(knn-kn+\frac14(kk-1)\)). Hae aequationes
simplicius sequenti modo exhibentur, singularum membris ad dextram in binas
partes discerptis (praeter aequ. primam, quae immutata retinetur):
\[
\begin{aligned}
0&=1-4A\\[6pt]
4A-1&=\{3-36A\\[6pt]
&\phantom{=\{}-12A+64B\}\\[6pt]
0&=\{5-180A+400B\\[6pt]
&\phantom{=\{}-20A+320B-576C\}\\[6pt]
16B-9A&=\{7-504A+2800B-3136C\\[6pt]
&\phantom{=\{}-28A+896B-4032C+4096D\}\\[6pt]
0&=\{9-1080A+10800B-28224C+20736D\\[6pt]
&\phantom{=\{}-36A+1920B-15552C+36864D-25600E\}
\end{aligned}
\]
\SourceLeaf{378}
scilicet generaliter aequatio \(n^{\mathrm{ta}}\)
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]
&=(2n-1)\Biggl\{\begin{aligned}
1&-3.4A\frac{n. n-1}{1.2}
\\&\quad+5.16B\frac{n+1. n. n-1. n-2}{1.2.3.4}
\\&\quad-7.64C\frac{n+2. n+1.\;.\;.\;. n-3}{1.2.\;.\;.6}\\[6pt]
&-4A\frac{2}{1.2}
\\&\quad+16B\frac{n. n-1.16}{1.2.3.4}
\\&\quad-64C\frac{n+1. n. n-1. n-2.54}{1.2.3.4.5.6}
\end{aligned}\\[6pt]
&\qquad\begin{aligned}
&.\;.\;.\;.\;.\pm k.2^{k-1}K
\frac{n+\frac{k-3}{2}. n+\frac{k-5}{2}. n+\frac{k-7}{2}.\;.\;. n-\frac{k-1}{2}}
{1.2.3.\;.\;.\;. k-1}.\;.\;.\\[6pt]
&.\;.\;.\;.\;.\pm 2^{k-1}K
\frac{n+\frac{k-5}{2}. n+\frac{k-7}{2}.\;.\;.\;. n-\frac{k-3}{2}.\frac14(k-1)^3}
{1.2.\;.\;.\;.\;.\;.\;.\;.\;. k-1}.\;.\;.
\end{aligned}\Biggr\}
\end{aligned}
\]
designante \(k\) indefinite quemvis imparem, sint ita
\[
\begin{aligned}
0&=1-4A\\[6pt]
4A-1&=3(1-4A)-4(9A-16B)\\[6pt]
0&=5(1-4A)-20(9A-16B)+16(25B-36C)\\[6pt]
16B-9A&=7(1-4A)-56(9A-16B)+112(25B-36C)\\&\quad-64(49C-64D)\\[6pt]
0&=9(1-4A)-120(9A-16B)\\&\quad+432(25B-36C)-576(49C-64D)\\[6pt]
&\qquad+256(81D-100E)
\end{aligned}
\]
etc. et generaliter aequ. \(n^{\mathrm{ta}}\)
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]
&=(2n-1)(1-4A)\\&\quad-4\frac{2n-1. n. n-1}{1.2.3}(9A-16B)\\&\quad+16\frac{2n-1. n+1. n. n-1. n-2}{1.2.3.4.5}(25B-36C)\\[6pt]
&\qquad-64\frac{2n-1. n+2. n+1. n. n-1. n-2. n-3}{1.2.3.4.5.6.7}(49C-64D)+\text{etc.}
\end{aligned}
\]
ubi legis obviae universalitas e calculo sponte demanat. Hinc vero perspicuum
est, fieri necessario
\[
\begin{gathered}0=1-4A,\quad 0=9A-16B,\quad 0=25B-36C,\\[6pt]
0=49C-64D,\quad 0=81D-100E\end{gathered}
\]
\textit{etc. in inf.} adeoque
\[
\begin{gathered}A=\tfrac14,\\ B=\tfrac14.\tfrac9{16},\\[6pt]
C=\tfrac14.\tfrac9{16}.\tfrac{25}{36},\\[6pt]
D=\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{64},\\[6pt]
E=\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{64}.\tfrac{81}{100}\end{gathered}
\]
\textit{et sic porro in infinitum.} Q.~E.~D.
\SourceLeaf{379}
\AGMArticle{8}
Si statuimus
\[
1+\tfrac14xx+\tfrac14.\tfrac9{16}x^4
+\tfrac14.\tfrac9{16}.\tfrac{25}{36}x^6+\text{etc.}=y
\]
fit
\[
\begin{aligned}&\tfrac12xx+\tfrac14.\tfrac94x^4\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{6}x^6\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{8}x^8
+\text{etc.}=\frac{x\mathrm{d}y}{\mathrm{d}x}\end{aligned}
\]
atque
\[
\begin{aligned}&xx+\tfrac14.9x^4+\tfrac14.\tfrac9{16}.25x^6\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{36}.49x^8+\text{etc.}\\&=\frac{xx\mathrm{dd}y}{\mathrm{d}x^2}+\frac{x\mathrm{d}y}{\mathrm{d}x}\end{aligned}
\]
unde sponte sequitur
\[
\frac{xx\mathrm{dd}y}{\mathrm{d}x^2}+3\frac{x\mathrm{d}y}{\mathrm{d}x}+y
=\frac1{xx}\left(xx\frac{\mathrm{dd}y}{\mathrm{d}x^2}+\frac{x\mathrm{d}y}{\mathrm{d}x}\right)
\]
sive
\[
(x^3-x)\frac{\mathrm{dd}y}{\mathrm{d}x^2}
+(3xx-1)\frac{\mathrm{d}y}{\mathrm{d}x}+xy=0
\]
Hoc itaque modo media nostra arithmetico-grometrica ad quantitates integrales
revocata sunt, solutionemque particularem huiusce aequationis differentio-differentialis subministrant.

Eiusdem aequationis int. compl. est
\(\dfrac{\mathfrak{A}}{\mathrm{M}(1+x,\,1-x)}+\dfrac{\mathfrak{B}}{\mathrm{M}(1,x)}\).

Sit \(\varphi\) angulus indefinitus, eritque valor integralis
\(\int\cos\varphi^2\mathrm{d}\varphi\), a \(\varphi=0\) usque ad
\(\varphi=\pi\), ut vulgo notum est, \(=\tfrac12\pi\); eodem modo fit
valor integralis \(\int\cos\varphi^4\mathrm{d}\varphi\) inter eosdem limites
\(=\tfrac12.\tfrac34\pi\); valor integralis
\(\int\cos\varphi^6\mathrm{d}\varphi=\tfrac12.\tfrac34.\tfrac56\pi\)
etc. --- denique, ut sponte patet, \(\int\mathrm{d}\varphi=\pi\).
Hinc perspicuum est, valorem integralis
\[
\begin{aligned}&\int\mathrm{d}\varphi\times
\bigl(1+\tfrac12x^2\cos\varphi^2\\&\quad+\tfrac12.\tfrac34x^4\cos\varphi^4\\&\quad+\tfrac12.\tfrac34.\tfrac56x^6\cos\varphi^6+\text{etc.}\bigr)\end{aligned}
\]
sive huius \(\int\dfrac{\mathrm{d}\varphi}{\surd(1-xx\cos\varphi^2)}\),
fieri \(=\pi y\), si sumatur a \(\varphi=0\) usque ad \(\varphi=\pi\),
spectando quantitatem \(x\) tamquam constantem.

Quodsi functio \(\dfrac1{\surd(1-xx\cos\varphi^2)}\) in seriem talem
evolvi supponatur,
\[
P+2Q\cos2\varphi+2R\cos4\varphi+2S\cos6\varphi+\text{etc.}
\]
ita ut co\"efficientes \(P,Q,R,S\) etc. a sola \(x\) pendeant: valor
integralis supra traditi completus erit
\[
P\varphi+Q\sin2\varphi+\tfrac12R\sin4\varphi+\tfrac13S\sin6\varphi
+\text{etc.}+\text{Const.}
\]
\SourceLeaf{380}
adeoque valor intra limites ante allatos, $=P\varphi$, unde $y=P$. Iam observamus,
quum sit $\frac{1}{y}=\mathrm{M}(1+x,1-x)$ fieri quoque
$\frac{1}{y}=\mathrm{M}(1,\surd(1-xx))$. Hinc facillime derivatur sequens
theorema generalius: Si expressio talis
$\frac{\alpha}{\surd(\beta-\gamma\cos\varphi^{2})}=W$
in seriem secundum cosinus angulorum $2\varphi$, $4\varphi$, $6\varphi$ etc.
progredientem evolvatur, cuius terminus constans designetur per $P$; valores maximus
et minimus ipsius $W$ autem (puta $\frac{\alpha}{\surd(\beta-\gamma)}$ et
$\frac{\alpha}{\surd\beta}$) denotentur per $v,v^{\prime}$: erit $\frac{1}{P}$ medium arithmetico-geometricum inter $\frac{1}{v}$ et $\frac{1}{v^{\prime}}$. Proxime quidem
ratiocinia praecedentia pro eo tantummodo casu valent, ubi $\gamma$ est quantitas
positiva: sed facillime ad eum quoque casum extenduntur, ubi $\gamma$ est negativus.
In hocce enim casu fit $W=\frac{\alpha}{\surd(\beta-\gamma+\gamma\cos\psi^{2})}$
ponendo $\psi=90-\varphi$; unde $\frac{1}{P}$ med. inter
$\frac{\surd\beta}{\alpha}$ et $\frac{\surd(\beta-\gamma)}{\alpha}$. Ut supra.
Ceterum nullo negotio patet, idem theorema sine ulla mutatione etiam ad expressiones tales $\frac{\alpha}{\surd(\beta+\gamma\cos\varphi)}$ extendi, puta ut
$\frac{1}{\text{Term. Const.}}$ fiat
\[
\begin{gathered}\\=\mathrm{M}\left(\frac{1}{\text{valor max.}},\frac{1}{\text{valor minim.}}\right)\\=\mathrm{M}\left(\frac{\surd(\beta-\gamma)}{\alpha},
                 \frac{\surd(\beta+\gamma)}{\alpha}\right)\end{gathered}
\]
huiusmodi enim functiones reducentur ad formam
$\frac{\alpha}{\surd(\beta-\gamma+2\gamma\cos\psi^{2})}$, ei de qua modo diximus
prorsus similem, si scribatur $\varphi=2\psi$\HistoricalNote{29}.

Denique monemus, in sequentibus demonstrationem multo generaliorem eorundem
theorematum ex principiis magis genuinis datum iri; praetereaque mox etiam omnes
reliquos coëfficientes $Q,R,S$ etc. per methodos aeque expeditas eruere docebimus.
Hoc loco haec disquisitio eam quoque utilitatem praestabit, ut iis, qui dum
veritatum aeternarum sublimitatem atque divinam venustatem non sapiunt, earum
pretium ex solo usu, qui inde in partes matheseos applicatae redundare potest
aestimare noverunt,---hasce investigationes cariores reddat. Quantae enim utilitatis
sit evolutio coëfficientium $P,Q,R,S$ etc. tam rapida, ut ea quae ex his principiis
promanat, in astronomia physica sive theoria perturbationum planetarum, nemo ignorat.

\par\begin{center}\rule{.15\linewidth}{.4pt}\end{center}
\clearpage\fancyhead[L]{\small DE FUNCTIONIBUS TRANSSCENDENTIBUS}
\pdfbookmark[0]{PARS II. DE FUNCTIONIBUS TRANSSCENDENTIBUS}{orig-agm-pars2}\hypertarget{orig-agm-pars2}{}\zlabel{orig-agm-pars2}
\SourceLeaf{381}
\begin{center}
\textbf{PARS II.}\par
\textbf{DE FUNCTIONIBUS TRANSSCENDENTIBUS QUAE EX DIFFERENTIATIONE}\par
\textbf{MEDIORUM ARITHMETICO-GEOMETRICORUM ORIUNTUR.}
\end{center}
\par\begin{center}\rule{.15\linewidth}{.4pt}\end{center}
\AGMArticle{9}
Sint
\[
\left\{\begin{array}{llllll}
x,&x^{\prime},&x^{\prime\prime},&x^{\prime\prime\prime}\; .\; .\; .\; .&&\text{(I)}\\[6pt]
y,&y^{\prime},&y^{\prime\prime},&y^{\prime\prime\prime}\; .\; .\; .\; .&&\text{(II)}
\end{array}\right.
\]
series perinde formatae ut series in art. 1., puta ut quivis terminus in
$\left\{\begin{array}{c}\mathrm{I}\\\mathrm{II}\end{array}\right\}$ sit medium
$\left\{\begin{array}{c}\text{arithmeticum}\\\text{geometricum}\end{array}\right\}$
inter duos terminos praecedentes, adeoque $x^{\infty}=y^{\infty}=\mathrm{M}(x,y)$:
patetque, omnes has quantitates et proin etiam ipsarum limitem esse functiones
duarum variabilium $x,y$, atque variari, simulacque harum alteruter aut uterque
mutationem patiatur. Hic nobis de solis mutationibus infinite parvis sermo erit.
Fit itaque
\[
\begin{aligned}&\mathrm{d}x^{\prime}=\tfrac12\mathrm{d}x+\tfrac12\mathrm{d}y,\\&
\mathrm{d}y^{\prime}=\tfrac12\surd\frac{y}{x}. \mathrm{d}x
+\tfrac12\surd\frac{x}{y}. \mathrm{d}y\\&=\tfrac12\frac{y^{\prime}}{x}\mathrm{d}x+\tfrac12\frac{y^{\prime}}{y}\mathrm{d}y\end{aligned}
\]
et. perinde
\[
\begin{aligned}&\mathrm{d}x^{\prime\prime}=\tfrac12\mathrm{d}x^{\prime}+\tfrac12\mathrm{d}y^{\prime},\\&
\mathrm{d}y^{\prime\prime}=\tfrac12\frac{y^{\prime\prime}}{x^{\prime}}. \mathrm{d}x^{\prime}
+\tfrac12\frac{y^{\prime\prime}}{y^{\prime}}\mathrm{d}y^{\prime}\quad\text{etc.}\end{aligned}
\]
Hoc modo differentialia omnium terminorum in I et II per differentialia ipsarum
$x,y$ adiumento substitutionum exhiberi possent: sed lex progressiones magnopere
obscura hinc prodiret. Quam ut clarissime ob oculos producamus, sequentibus
scribendi compendiis utemur: Scribemus

\SourceLeaf{382}
\[
\begin{array}{lll}
\dfrac{\mathrm{d}x}{x}+\dfrac{\mathrm{d}y}{y}=f,&
\dfrac{\mathrm{d}x^{\prime}}{x^{\prime}}+\dfrac{\mathrm{d}y^{\prime}}{y^{\prime}}=f^{\prime},&
\dfrac{\mathrm{d}x^{\prime\prime}}{x^{\prime\prime}}+\dfrac{\mathrm{d}y^{\prime\prime}}{y^{\prime\prime}}=f^{\prime\prime}\quad\mathrm{etc.}\\[7pt]
\dfrac{\mathrm{d}x}{x}-\dfrac{\mathrm{d}y}{y}=g,&
\dfrac{\mathrm{d}x^{\prime}}{x^{\prime}}-\dfrac{\mathrm{d}y^{\prime}}{y^{\prime}}=g^{\prime},&
\dfrac{\mathrm{d}x^{\prime\prime}}{x^{\prime\prime}}-\dfrac{\mathrm{d}y^{\prime\prime}}{y^{\prime\prime}}=g^{\prime\prime}\quad\mathrm{etc.}
\end{array}
\]
unde statim prodit
\[
\begin{aligned}
f^{\prime}&=\tfrac12\left(\frac{\mathrm{d}x}{x^{\prime}}+\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{x^{\prime}}+\frac{\mathrm{d}y}{y}\right)\\&=f+\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})+\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(y-x^{\prime})\\[7pt]
&=f+\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})-\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(x-x^{\prime})\\&=f+\tfrac12 g\frac{x-x^{\prime}}{x^{\prime}}
\end{aligned}
\]
et prorsus simili modo
\[
f^{\prime\prime}=f^{\prime}+\tfrac12 g^{\prime}\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}},\quad
f^{\prime\prime\prime}=f^{\prime\prime}+\tfrac12 g^{\prime\prime}\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}\quad\mathrm{etc.}
\]
Perinde fit
\[
\begin{aligned}&g^{\prime}=\tfrac12\left(\frac{\mathrm{d}x}{x^{\prime}}-\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{x^{\prime}}-\frac{\mathrm{d}y}{y}\right)\\&=\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})+\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(y-x^{\prime})\\&=\tfrac12 g\left(\frac{x-x^{\prime}}{x^{\prime}}\right)\end{aligned}
\]
eodemque modo \(g^{\prime\prime}=\tfrac12 g^{\prime}\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}},\quad
g^{\prime\prime\prime}=\tfrac12 g^{\prime\prime}\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}\) etc.
Nec non hinc patet esse
\(f^{\prime}=f+g^{\prime},\ f^{\prime\prime}=f+g^{\prime}+g^{\prime\prime},\ f^{\prime\prime\prime}=f+g^{\prime}+g^{\prime\prime}+g^{\prime\prime\prime}\) etc.
Nullo negotio perspicitur, seriem
\(\frac{g^{\prime}}{g},\frac{g^{\prime\prime}}{g},\frac{g^{\prime\prime\prime}}{g}\) etc.
celerrime infra omnes limites decrescere, quamobrem habebimus per seriem infinitam rapidissime convergentem
\[
\begin{aligned}&f^\infty=f+g\Bigl\{\tfrac12\frac{x-x^{\prime}}{x^{\prime}}
+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}\\&\qquad+\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}\cdot\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}
+\mathrm{etc.}\Bigr\},\\&g^\infty=0\end{aligned}
\]
hinc
\[
\begin{aligned}
\frac{2\mathrm{d}x^\infty}{x^\infty}
&=\frac{2\mathrm{d}y^\infty}{y^\infty}
=\frac{2\mathrm{d}\mathrm{M}(x,y)}{\mathrm{M}(x,y)}\\[7pt]
&=\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{y}\\&\quad+\left\{\frac{\mathrm{d}x}{x}-\frac{\mathrm{d}y}{y}\right\}\times
\left\{\tfrac12\frac{x-x^{\prime}}{x}+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}+\mathrm{etc.}\right\}
\end{aligned}
\]
sive
\[
\begin{aligned}
&\mathrm{d}\mathrm{M}(x,y)=\mathrm{M}(x,y)\times\Bigl\{\\&\quad\frac{\mathrm{d}x}{x}\times\left(\tfrac12+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}+\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}+\mathrm{etc.}\right)\\&\quad+\frac{\mathrm{d}y}{y}\times\left(\tfrac12-\tfrac14\frac{x-x^{\prime}}{x^{\prime}}-\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}-\mathrm{etc.}\right)\Bigr\}
\end{aligned}
\]
\par Calculum aliquantum commodiorem nanciscimur sequenti modo: Fit
\[
\begin{aligned}&\frac{x-x^{\prime}}{x^{\prime}}=\frac{x-y}{x+y}=\frac{(x-y)^2}{xx-yy}\\&=\frac{(x+y)^2-4xy}{xx-yy}=4\frac{x^{\prime}x^{\prime}-y^{\prime}y^{\prime}}{xx-yy}\text{\textsuperscript{*)}}\end{aligned}
\]\footnotetext{\csname HistoricalNoteText30\endcsname}
unde promanat
\[
\begin{aligned}
&\mathrm{d}\mathrm{M}(x,y)=\frac{\mathrm{M}(x,y)}{2(xx-yy)}\times\Bigl\{\\&\quad\frac{\mathrm{d}x}{x}\times\bigl(xx-yy+2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})\\&\qquad+4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})+8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}).\;.\;.\bigr)\\&\quad+\frac{\mathrm{d}y}{y}\times\bigl(xx-yy-2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})\\&\qquad-4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})-8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}).\;.\;.\bigr)\Bigr\}
\end{aligned}
\]
\SourceLeaf{383}
\par 
Ut computus maxima facilitate per logarithmos confici possit, sequentes formulas adiicimus, ex algorithmo serierum I. II sponte demanantes:
\[
(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})=\frac{(xx-yy)^2}{16x^{\prime}x^{\prime}},\quad
x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}=\frac{(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})^2}{16x^{\prime\prime}x^{\prime\prime}}\quad\mathrm{etc.}
\]
quae simul protinus ostendunt, quanta velocitate series nostrae convergere debeant.

\par Si magis arridet, etiam sequentes formulae poterunt adhiberi:
\[
x^{\prime}x^{\prime}-y^{\prime}y^{\prime}=\tfrac14(x-y)^2,\quad
x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}=\tfrac14(x^{\prime}-y^{\prime})^2\quad\mathrm{etc.}
\]

\AGMArticle{10}
Rapiditatem convergentiae harum serierum monstrabunt exempla sequentia:

\Needspace{13\baselineskip}\par I. Sit \(x=\surd 2,\ y=1\) (Conf. art. 3). Hic habetur \(xx-yy=1\)
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rcll}
2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})&=\tfrac12(x-y)^2=&0{,}0857864376&2690\\[7pt]
4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})&=(x^{\prime}-y^{\prime})^2=&0{,}\mathord{.}\mathord{.}\mathord{.}3203980&4927\\[7pt]
8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime})&=2(x^{\prime\prime}-y^{\prime\prime})^2=&0{,}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}22&3462\\[7pt]
16(x^{\prime\prime\prime\prime}x^{\prime\prime\prime\prime}-y^{\prime\prime\prime\prime}y^{\prime\prime\prime\prime})&=4(x^{\prime\prime\prime}-y^{\prime\prime\prime})=&0{,}&\\[7pt]
\cline{2-4}
&\mathrm{Summa}\quad=&0{,}0861068379&10
\end{array}
\]
\endgroup
Hinc fit
\[
\begin{aligned}&\mathrm{d}\mathrm{M}(x,y)=\mathrm{M}(x,y)\times
\Bigl\{\frac{\mathrm{d}x}{2\surd 2}\times1{,}0861068379.\;.\;.\\&\quad+\frac{\mathrm{d}y}{2}\times0{,}9138931621.\;.\;.\Bigr\}\end{aligned}
\]
sive in numeris
\[
=\mathrm{d}x\times0{,}460082\mathord{.}\mathord{.}\mathord{.}\mathord{.}
+\mathrm{d}y\times0{,}5474860839
\]
\Needspace{8\baselineskip}\par II. Sit
\[
\begin{gathered}x=5{,}202778+2{,}784072=7{,}986850,\\[7pt]
y=5{,}202778-2{,}784072=2{,}418706\end{gathered}
\]
ubi \(x,y\) sunt distantiae maximae et minimae Iovis et Cereris (neglecta excentricitate planorumque inclinatione). Quare
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{lll}
x=7{,}9868500&y=2{,}4187060&xx-y^{\prime}y^{\prime}=59{,}\\[7pt]
x^{\prime}=5{,}2027780&y^{\prime}=4{,}395207&2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})=1{,}28\\[7pt]
x^{\prime\prime}=4{,}7989925&y^{\prime\prime}=4{,}781975&4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})=\\[7pt]
x^{\prime\prime\prime}=4{,}7904838&y^{\prime\prime\prime}=4{,}790476&8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime})=\\[7pt]
x^{\prime\prime\prime\prime}=4{,}790480&&
\end{array}
\]
\endgroup

\AGMArticle{11}
Facile iam etiam coëfficientes sequentes serie

\par\noindent\hfill\rule{0.25\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage\selectlanguage{german}\fancyhead[L]{\small ARITHMETISCH GEOMETRISCHES MITTEL.}
\pdfbookmark[0]{FORTSETZUNG DER UNTERSUCHUNGEN ÜBER DAS ARITHMETISCH GEOMETRISCHE MITTEL}{orig-agm-fortsetzung}\hypertarget{orig-agm-fortsetzung}{}\zlabel{orig-agm-fortsetzung}
\SourceLeaf{384}
\begin{center}\bfseries
FORTSETZUNG DER UNTERSUCHUNGEN

ÜBER DAS ARITHMETISCH GEOMETRISCHE MITTEL.

\rule{0.08\linewidth}{0.3pt}
\end{center}
[Die weiteren Untersuchungen von \textsc{Gauss} über das Arithmetisch geometrische Mittel sind so unvollständig, nur in den Endformeln, und mit so wechselnder Bezeichnung niedergeschrieben, dass fast alle Übersicht fehlen würde, wenn der Abdruck nur jene Formeln ohne nebenhergehende Erläuterung wiedergäbe. In den folgenden Artikeln habe ich die im Nachlasse gefundenen Stellen hervorgehoben und durch solchen Gedankengang verbunden, wie er vielleicht die Veranlassung gewesen ist, dass \textsc{Gauss} die betreffenden Resultate unter einem erkennbaren gemeinsamen Gesichtspunkte aufgestellt hat.]

\AGMArticle{12}
[An mehren Stellen bedient sich \textsc{Gauss} neben den in den vorhergehenden Artikeln betrachteten beiden ursprünglichen Reihen von Grössen $(a,b)$, welche sich auf dasselbe arithmetisch geometrische Mittel beziehen, auch noch einer dritten Reihe von Grössen $(c)$, die mit jenen durch die Gleichung $aa=bb+cc$, welche für jeden gemeinsamen Index der drei Glieder $(a,b,c)$ gilt, zusammenhängt. Nach den Festsetzungen in Art. 2 können die Gleichungen zur Berechnung der rück- und vorwärts folgenden aus $a,b,c$ abgeleiteten Grössen in die Form gebracht werden:
\SourceLeaf{385}
\[
\begin{aligned}&.\ .\quad{}^{\prime\prime}a={}^{\prime} a+{}^{\prime} c,\quad{}^{\prime} a=a+c,\quad a,\\&\qquad2a^{\prime}=a+b,\quad2a^{\prime\prime}=a^{\prime}+b^{\prime},\quad.\ .\\[9pt]&.\ .\quad{}^{\prime\prime}b={}^{\prime} a-{}^{\prime} c,\quad{}^{\prime} b=a-c,\quad b,\\&\qquad b^{\prime}b^{\prime}=ab; \quad b^{\prime\prime}b^{\prime\prime}=a^{\prime}b^{\prime},\quad.\ .\\[9pt]&.\ .\quad{}^{\prime\prime}c{}^{\prime\prime}c=4{}^{\prime} a{}^{\prime} c,\quad{}^{\prime} c{}^{\prime} c=4ac,\quad c,\\&\qquad2c^{\prime}=a-b,\quad2c^{\prime\prime}=a^{\prime}-b^{\prime},\quad.\ .\end{aligned}
\]
Hieraus ergibt sich unmittelbar dass, während
\[
\begin{aligned}&\mathrm{M}(a,b)=\mathrm{M}(a^{\mathrm{n}},b^{\mathrm{n}})=\mathrm{M}({}^{\mathrm{n}}a,{}^{\mathrm{n}}b)\\&=\lim a^{\mathrm{m}}=\lim b^{\mathrm{m}}\quad\hbox{für}\quad m=\infty\end{aligned}
\]
ist,
\[
\begin{aligned}&\mathrm{M}(a,c)=2^n\mathrm{M}(a^{\mathrm{n}},c^{\mathrm{n}})=2^{-n}\mathrm{M}({}^{\mathrm{n}}a,{}^{\mathrm{n}}c)\\&=\lim\frac{{}^{\mathrm{m}}a}{2^m}=\lim\frac{{}^{\mathrm{m}}c}{2^m}\quad\hbox{für}\quad m=\infty\end{aligned}
\]
wird und sich damit die dem ersten Beispiel in Art. 3 angefügte Bemerkung, dass die ${}^{\mathrm{n}}a,{}^{\mathrm{n}+1}a,{}^{\mathrm{n}+2}a$ etwa wie die Glieder einer geometrischen Reihe mit dem Quotienten $2$ zunehmen als allgemein gültig erweist, ferner dass für den im Beispiel 4 Art. 3 berechneten Fall $a=b\surd2=c\surd2$ bei jedem $n$: ${}^{\mathrm{n}}a=2^n.a^{\mathrm{n}}$, ${}^{\mathrm{n}}b=2^n.c^{\mathrm{n}}$, ${}^{\mathrm{n}}c=2^n.b^{\mathrm{n}}$ ist.

\par Die Art der Annäherung jener Grössen an ihre Grenzwerthe ergibt sich aus den folgenden Reihenentwicklungen
\[
\begin{aligned}\mathrm{M}(a,b)&=a^{\mathrm{n}}-c^{\mathrm{n}+1}-c^{\mathrm{n}+2}\\&\quad-.\;.\;.-c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,b)&=b^{\mathrm{n}}+c^{\mathrm{n}+1}-c^{\mathrm{n}+2}\\&\quad-.\;.\;.-c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,c)&=2^{-n}.{}^{\mathrm{n}}a-2^{-n-1}.{}^{\mathrm{n}+1}b-2^{-n-2}.{}^{\mathrm{n}+2}b\\&\quad-.\;.\;.-2^{-n-m}.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,c)&=2^{-n}.{}^{\mathrm{n}}c+2^{-n-1}.{}^{\mathrm{n}+1}b-2^{-n-2}.{}^{\mathrm{n}+2}b\\&\quad-.\;.\;.-2^{-n-m}.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,b)^2&=a^{\mathrm{n}}.a^{\mathrm{n}}-\frac12c^{\mathrm{n}}.c^{\mathrm{n}}-\frac32c^{\mathrm{n}+1}.c^{\mathrm{n}+1}\\&\quad-.\;.\;.-\frac32c^{\mathrm{n}+\mathrm{m}}.c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,b)^2&=b^{\mathrm{n}}.b^{\mathrm{n}}+\frac12c^{\mathrm{n}}.c^{\mathrm{n}}-\frac32c^{\mathrm{n}+1}.c^{\mathrm{n}+1}\\&\quad-.\;.\;.-\frac32c^{\mathrm{n}+\mathrm{m}}.c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,c)^2&=2^{-2n}.{}^{\mathrm{n}}c.{}^{\mathrm{n}}c+\frac12 2^{-2n}.{}^{\mathrm{n}}b.{}^{\mathrm{n}}b-\frac32 2^{-2n-2}.{}^{\mathrm{n}+1}b.{}^{\mathrm{n}+1}b\\&\quad-.\;.\;.\qquad-\frac32 2^{-2n-2m}.{}^{\mathrm{n}+\mathrm{m}}b.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\mathrm{M}(a,c)^2&=2^{-2n}.{}^{\mathrm{n}}a.{}^{\mathrm{n}}a-\frac12 2^{-2n}.{}^{\mathrm{n}}b.{}^{\mathrm{n}}b-\frac32 2^{-2n-2}.{}^{\mathrm{n}+1}b.{}^{\mathrm{n}+1}b\\&\quad-.\;.\;.\qquad-\frac32 2^{-2n-2m}.{}^{\mathrm{n}+\mathrm{m}}b.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\surd\mathrm{M}(a,b)&=\surd a^{\mathrm{n}}-\surd c^{\mathrm{n}+2}-\surd c^{\mathrm{n}+4}\\&\quad-.\;.\;.-\surd c^{\mathrm{n}+2\mathrm{m}}-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\surd\mathrm{M}(a,b)&=\surd b^{\mathrm{n}}+\surd c^{\mathrm{n}+2}-\surd c^{\mathrm{n}+4}\\&\quad-.\;.\;.-\surd c^{\mathrm{n}+2\mathrm{m}}-.\;.\;.\end{aligned}
\]
\SourceLeaf{386}
\[
\begin{aligned}\surd\mathrm{M}(a,c)&=\surd2^{-n}.{}^{\mathrm{n}}a-\surd2^{-n-2}.{}^{\mathrm{n}+2}b-\surd2^{-n-4}.{}^{\mathrm{n}+4}b\\&\quad-.\;.\;.-\surd2^{-n-2m}.{}^{\mathrm{n}+2\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\surd\mathrm{M}(a,c)&=\surd2^{-n}.{}^{\mathrm{n}}c+\surd2^{-n-2}.{}^{\mathrm{n}+2}b-\surd2^{-n-4}.{}^{\mathrm{n}+4}b\\&\quad-.\;.\;.-\surd2^{-n-2m}.{}^{\mathrm{n}+2\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}&\displaystyle=\frac1{2^n}\log4\frac{a^{\mathrm{n}}}{c^{\mathrm{n}}}-\frac1{2^n}\log\frac{a^{\mathrm{n}}}{a^{\mathrm{n}+1}}\\&\quad-.\;.\;.-\frac1{2^{n+m}}\log\frac{a^{\mathrm{n}+\mathrm{m}}}{a^{\mathrm{n}+\mathrm{m}+1}}-.\;.\end{aligned}
\]
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}&\displaystyle=\frac1{2^n}\log4\frac{b^{\mathrm{n}+1}}{c^{\mathrm{n}}}+\frac3{2^{n+1}}\log\frac{b^{\mathrm{n}+2}}{b^{\mathrm{n}+1}}\\&\quad+.\;.\;.+\frac3{2^{n+m}}\log\frac{b^{\mathrm{n}+\mathrm{m}+1}}{b^{\mathrm{n}+\mathrm{m}}}+.\;.\end{aligned}
\]
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}&\displaystyle=\frac1{2^n}\log2\frac{{}^{\mathrm{n}}a}{{}^{\mathrm{n}}b}-\frac1{2^n}\log2\frac{{}^{\mathrm{n}}a}{{}^{\mathrm{n}+1}a}\\&\quad-.\;.\;.-\frac1{2^{n+m}}\log2\frac{{}^{\mathrm{n}+\mathrm{m}}a}{{}^{\mathrm{n}+\mathrm{m}+1}a}-.\;.\end{aligned}
\]
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}&\displaystyle=\frac1{2^n}\log2\frac{{}^{\mathrm{n}+1}c}{{}^{\mathrm{n}}b}+\frac3{2^{n+1}}\log\frac12\frac{{}^{\mathrm{n}+2}c}{{}^{\mathrm{n}+1}c}\\&\quad+.\;.\;.+\frac3{2^{n+m}}\log\frac12\frac{{}^{\mathrm{n}+\mathrm{m}+1}c}{{}^{\mathrm{n}+\mathrm{m}}c}+.\;.\end{aligned}
\]
\par In den vier letzten Gleichungen ist $\frac\pi2$ statt der für beständig wachsendes $m$ geltenden Grenzwerthe beziehungsweise von
\[
\begin{gathered}\frac{\mathrm{M}(a^{\mathrm{m}},c^{\mathrm{m}})}{\mathrm{M}(a^{\mathrm{m}},b^{\mathrm{m}})}.\log4\frac{a^{\mathrm{m}}}{c^{\mathrm{m}}};\\[9pt]
\frac{\mathrm{M}(a^{\mathrm{m}},c^{\mathrm{m}})}{\mathrm{M}(a^{\mathrm{m}},b^{\mathrm{m}})}.\log4\frac{b^{\mathrm{m}+1}}{c^{\mathrm{m}}},\\[9pt]
\frac{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}b)}{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}c)}.\log4\frac{{}^{\mathrm{m}}a}{{}^{\mathrm{m}}b},\\[9pt]
\frac{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}b)}{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}c)}.\log2\frac{{}^{\mathrm{m}+1}c}{{}^{\mathrm{m}}b}\end{gathered}
\]
das ist statt des Grenzwerthes von $\mathrm{M}(1,\varepsilon)\log\frac4\varepsilon$ für bis zur Null abnehmende positive Werthe des $\varepsilon$ gesetzt. Es folgt nämlich zunächst aus jenen Gleichungen, in welchen, wie die Relationen
\[
\begin{gathered}\frac{a^{\prime}}a=1-\frac{c^{\prime}}a,\\[7pt]
\left(\frac{b^{\prime}}b\right)^4=1+\frac{cc}{bb},\\[7pt]
\frac{{}^{\prime} a}a=2-\frac{{}^{\prime} b}a,\\[7pt]
\left(\frac12\frac{{}^{\prime} c}c\right)^4=1+\frac{bb}{cc}\end{gathered}
\]
leicht erkennen lassen, die zu logarithmirenden Werthe, so bald sie alle reell sind, vom zweiten Gliede der Reihe an beständig bis zur Einheit hin abnehmen, dass die gesuchte Grösse eine völlig bestimmte und z. B., wenn man $a=b\surd2=c\surd2$ setzt, eine zwischen den Grenzen $\frac94\log2$ und $\frac{10}4\log2$ eingeschlossene Grösse ist. Die obigen Gleichungen gelten auch für complexe Werthe der Veränderlichen, wenn man $n=0$ setzt und diejenigen Werthe der $\log{}^{\mathrm{m}}a$, $\log{}^{\mathrm{m}}c$, $\log a$, $\log b$, $\log c$, $\log a^{\mathrm{m}}$, $\log b^{\mathrm{m}}$ zu Grunde legt, welche durch stetige Änderung derselben aus den reellen Grössen folgen. Nimmt man nun als ein System $(a,b,c)$ das der Bedingung $a=b\surd2=c\surd2$ unterworfene und aus reellen Grössen bestehende, ferner als anderes System $(\alpha,\beta,\gamma)$ dasjenige, für welches $\alpha=c$, $\beta=b\surd{-1}$, $\gamma=a=b\surd2=c\surd2$ ist und die durch Wurzel-Ausziehung zu bestimmenden Werthe von $\beta^{\mathrm{m}}$ und ${}^{\mathrm{m}}\gamma$ positive reelle Theile erhalten, so kann man ein drittes veränderliches System $(A,B,C)$ aufstellen, welches von dem einen $(a,b,c)$ zu dem andern $(\alpha,\beta,\gamma)$ stetig übergeht, und zwar
\SourceLeaf{387}
so, dass bei diesem Übergang keine der Veränderlichen ${}^{\mathrm{m}}A$, ${}^{\mathrm{m}}C$, $A$, $B$, $C$, $A^{\mathrm{m}}$, $B^{\mathrm{m}}$ den Werth Null berührt oder einen negativen reellen Theil erhält. Die letzte jener Gleichungen, $n$ gleich Null gesetzt, gilt also sowohl für das System $(a,b,c)$ wie für $(\alpha,\beta,\gamma)$ und da
\[
\begin{gathered}\mathrm{M}(\alpha,\beta)=\tfrac12(1+\surd{-1})\mathrm{M}(a,b),\\[7pt]
\mathrm{M}(\alpha,\gamma)=\mathrm{M}(a,c)=\mathrm{M}(a,b)\end{gathered}
\]
ist, wird $\frac{\pi}{2}\surd{-1}=\log\surd{-1}$; es hat also $\pi$ die gebräuchliche Bedeutung als Verhältniss-Zahl der Länge des Umfangs eines Kreises zu dessen Durchmesser.

\par Mit Hülfe dieser Betrachtung lässt sich auch die Richtigkeit der folgenden von \textsc{Gauss} aufgezeichneten Bemerkung erweisen, der ich die hier benutzte Bezeichnungsweise zu Grunde lege und ein von \textsc{Gauss} berechnetes Beispiel folgen lasse:]
\par \textit{Die Arithmetisch-Geometrischen Mittel gestalten sich anders, wenn man für ein $b^{\prime}, b^{\prime\prime}, b^{\prime\prime\prime}\ .\ .$ den negativen Werth wählt: doch sind alle Resultate in folgender Form begriffen:}
\[
\frac{1}{\mathfrak{M}(a,b)}=\frac{1}{\mathrm{M}(a,b)}+\frac{4ik}{\mathrm{M}(a,c)}
\]
[wo $k$ eine ganze reelle Zahl bedeutet.]

\par \textit{Beispiel für einen imaginären Werth des A. G. Mittels}
\[
\begin{array}[t]{r@{\,=\,}r l r}
a&3.0000000&\log\ .\ .&0.4771213\\
b&1.0000000&&0.0000000\\[6pt]
a^{\prime}&2.0000000&&0.3010300\\
b^{\prime}&1.7320508&&0.2385606\\[6pt]
a^{\prime\prime}&1.8660254&&0.2709175\\
b^{\prime\prime}&1.8612098&&0.2697953\\[6pt]
a^{\prime\prime\prime}&1.8636176&&0.2703568\\
b^{\prime\prime\prime}&1.8636159&&0.2703564\\[6pt]
a^{\prime\prime\prime\prime}&1.8636167&&0.2703566\\\hline
\end{array}
\]
\[
\begin{array}[t]{r@{\,=\,}l l r}
a&3.0000000&\log\ .\ .&0.4771213\\
c&2.8284270&&0.4515450\\[6pt]
\frac12\mathbin{.}{}^{\prime}a&2.9142\mathrm{i}35&&0.4645214\\[6pt]
\frac12\mathbin{.}{}^{\prime}c&2.9129510&&0.4643332\\[6pt]
\frac14\mathbin{.}{}^{\prime\prime}a&2.9135822&&0.4644273\\[4pt]\hline
\end{array}
\]
\SourceLeaf{388}
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r@{\,=\,}r@{}l r r r r}
a&3.0000000&&\log\ .\ .\ 0.4771213&0&&\\
b&1.0000000&&0.0000000&360^{0}&&\\[6pt]
a^{\prime}&2.0000000&&0.3010300&0&&\\
b^{\prime}&-1.7320508&&0.2385606&180^{0}&&\\[6pt]
a^{\prime\prime}&0.1339746&&9.1270225&0&&\\
b^{\prime\prime}&&{}+1.8612098\,i&0.2697953&90^{0}&&\\[6pt]
a^{\prime\prime\prime}&0.0669873&{}+0.9306049\,i&9.9698876&85^{0}&52^{\prime}&58^{\prime\prime}10\\
b^{\prime\prime\prime}&0.3530969&{}+0.3530969\,i&9.6984089&45&0&0\\[6pt]
a^{\prime\prime\prime\prime}&0.2100421&{}+0.6418509\,i&9.8295254&\SourceUncertain{71^{0}}{71}&52&46.58\\
b^{\prime\prime\prime\prime}&0.2836930&{}+0.6208239\,i&9.8341482&65&26&29.05\\[6pt]
a^{\mathrm{V}}&0.2468676&{}+0.6313374\,i&9.8311572&68&38&36.05\\
b^{\mathrm{V}}&0.2470649&{}+0.6324002\,i&9.8318368&68&39&37.82\\[6pt]
a^{\mathrm{VI}}&0.24699625&{}+0.6318688\,i&9.8314971&68&39&6.95\\
b^{\mathrm{VI}}&0.24699625&{}+0.6318685\,i&9.8314970&68&39&6.93\\[6pt]
a^{\mathrm{VII}}&0.24699625&{}+0.63186865\,i&9.83149705&68&39&6.94\\\hline
\end{array}
\]
\endgroup
\[
\begin{aligned}&\frac{1}{\mathfrak{M}(a,b)}=+0.5365910-1.3728774\,i\\&=\frac{1}{\mathrm{M}(a,b)}+\frac{4i}{\mathrm{M}(a,c)}\end{aligned}
\]
\AGMArticle{13}
[Die Differentiale erster Ordnung der einzelnen Glieder des vollständigen Algorithmus eines arithmetisch geometrischen Mittels sind in Artikel 9 auf zweierlei Weise zu einander in Beziehung gesetzt. Die eine umfasst nur die Differentiale der Logarithmen der Quotienten jener Grössen, sie ergibt sich aus der wiederholten Anwendung der beiden Relationen $aa=bb+cc$, $\frac{a^{\prime}}{c^{\prime}}=\frac{a+b}{a-b}$, und kann durch Benutzung der im vorhergehenden Artikel gewonnenen Resultate zu einer Werthbestimmung des Differentials vom Quotienten zweier zusammengehöriger arithmetisch geometrischer Mittel erweitert und so dargestellt werden, dass $\frac{1}{cc}\,\mathrm{d}\log\frac{a}{b}$, welches mit $\Delta$ bezeichnet werden mag, für jedes positive und negative $n$, wenn nemlich ein negativer nachstehender Index $n$ als gleichbedeutend mit einem voranstehenden positiven Index von gleicher absoluter Grösse gedeutet wird,
\SourceLeaf{389}
\[
\begin{aligned}&\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{a^{\mathrm{n}}a^{\mathrm{n}}}\,\mathrm{d}\log\frac{c^{\mathrm{n}}}{b^{\mathrm{n}}}\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{b^{\mathrm{n}}b^{\mathrm{n}}}\,\mathrm{d}\log\frac{c^{\mathrm{n}}}{a^{\mathrm{n}}}\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{c^{\mathrm{n}}c^{\mathrm{n}}}\,\mathrm{d}\log\frac{a^{\mathrm{n}}}{b^{\mathrm{n}}}\\&=\frac{\pi}{2}\mathbin{.}\frac{1}{\mathrm{M}(a,b)\mathbin{.}\mathrm{M}(a,c)}\,\mathrm{d}\log\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}\end{aligned}
\]
ist. Die andere Beziehung erstreckt sich auch mit auf die Differentiale der Logarithmen von zweigliedrigen Producten, sie folgt aus $b^{\prime}b^{\prime}=ab$ und ${}^{\prime}c{}^{\prime}c=4ac$ in der Form
\[
\begin{aligned}
\mathrm{d}\log(a^{\mathrm{m}}\mathbin{.} b^{\mathrm{m}})&=\mathrm{d}\log(a^{\mathrm{m}+1}\mathbin{.} b^{\mathrm{m}+1})\\&\quad-\Delta\mathbin{.}2^{m+1}\mathbin{.} c^{\mathrm{m}+1}\mathbin{.} c^{\mathrm{m}+1}\\[3pt]
\mathrm{d}\log({}^{\mathrm{m}}a\mathbin{.}{}^{\mathrm{m}}c)&=\mathrm{d}\log({}^{\mathrm{m}+1}a\mathbin{.}{}^{\mathrm{m}+1}c)\\&\quad+\Delta\mathbin{.}\frac{1}{2^{m+1}}\mathbin{.}{}^{\mathrm{m}+1}b\mathbin{.}{}^{\mathrm{m}+1}b
\end{aligned}
\]
und ergibt, wenn man $m$ bis zur unendlichen Grenze wachsen lässt, die in Artikel 9 aufgestellte Gleichung und die dieser entsprechende nemlich:
\[
\begin{aligned}
2\,\mathrm{d}\log\mathrm{M}(a,b)&=\mathrm{d}\log(a^{\mathrm{n}}\mathbin{.} b^{\mathrm{n}})\\&\quad+\Delta\{2^{n+1}\mathbin{.} c^{\mathrm{n}+1}\mathbin{.} c^{\mathrm{n}+1}+\ .\ +2^{n+m}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}+\ .\}\\[3pt]
2\,\mathrm{d}\log\mathrm{M}(a,c)&=\mathrm{d}\log({}^{\mathrm{n}}a\mathbin{.}{}^{\mathrm{n}}c)\\&\quad-\Delta\{2^{-n-1}\mathbin{.}{}^{\mathrm{n}+1}b\mathbin{.}{}^{\mathrm{n}+1}b+\ .\ +2^{-n-m}\mathbin{.}{}^{\mathrm{n}+\mathrm{m}}b\mathbin{.}{}^{\mathrm{n}+\mathrm{m}}b+\ .\}
\end{aligned}
\]
\par Hieraus kann durch Elimination der Differentiale mit Hülfe des oben gefundenen Ausdrucks für $\Delta$ die Gleichung
\[
\begin{aligned}
\frac{4}{\pi}\mathrm{M}(a,b)\,\mathrm{M}(a,c)&=.\ .-2^{-\mu+n}\mathbin{.}{}^{\mu-\mathrm{n}}b\mathbin{.}{}^{\mu-\mathrm{n}}b\\&\quad-.\ .-2^{n-1}\mathbin{.} b^{\mathrm{n}-1}\mathbin{.} b^{\mathrm{n}-1}\\
&{}+2^{n}\mathbin{.} a^{\mathrm{n}}\mathbin{.} a^{\mathrm{n}}-2^{n+1}\mathbin{.} c^{\mathrm{n}+1}\mathbin{.} c^{\mathrm{n}+1}\\&\quad-.\ .-2^{n+m}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}-.\ .
\end{aligned}
\]
abgeleitet werden, welche \textsc{Gauss} neben der im vorigen Artikel wiedergegebenen ersten Gleichung für $\frac{\pi}{2}\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}$ aufgezeichnet hat, ohne den Weg, auf welchem sie gefunden waren, anzudeuten.]
\AGMArticle{14}
\par [Für die vollständigen Differentiale zweiter Ordnung findet man unmittelbar aus den Ausdrücken für $\Delta$, dass jedes mit gemeinsamem Index behaftete System von Gliedern $a,b,c$ die drei Gleichungen
\[
\begin{aligned}
\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{b}\mathbin{.}\mathrm{d}\log a&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{b}\right)\\[4pt]
\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{a}\mathbin{.}\mathrm{d}\log b&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{a}\right)\\[4pt]
\frac{1}{\Delta}\,\mathrm{d}\log\frac{a}{b}\mathbin{.}\mathrm{d}\log c&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{a}{b}\right)
\end{aligned}
\]
 erfüllt. Multiplicirt man darin die Zähler und Nenner unter den zweimal zu differentiirenden Logarithmen der Reihe nach mit $a,b,c$ und löst alle Logarith\SourceLeaf{390}men
von Quotienten in Differenzen von Logarithmen auf, so ersieht man leicht,
dass der Ausdruck
\[
\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}\mathbin{.}\mathrm d\log b^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}b^{\mathrm n}\right)
\]
der mit $D$ bezeichnet werden soll, seinen Werth nicht ändert, wenn man statt
$a^{\mathrm n}$ und $b^{\mathrm n}$ setzt: $a^{\mathrm n}$ und $c^{\mathrm n}$ oder:
$b^{\mathrm n}$ und $c^{\mathrm n}$. Nimmt man das Mittel der beiden letzten so
entstandenen Ausdrücke und berücksichtigt, dass
\[
\mathrm d\log a^{\mathrm n}+\mathrm d\log b^{\mathrm n}
=2\mathrm d\log b^{\mathrm n+1}
\]
ist, so folgt, dass man in jenem Ausdruck ohne dessen Werth zu ändern statt
der beiden genannten Grössen auch $c^{\mathrm n}$ und $b^{\mathrm n+1}$ setzen kann
und ferner, wenn man in diesem wieder $\mathrm d\log c^{\mathrm n}$ durch
$\frac12\mathrm d\log a^{\mathrm n+1}+\frac12\mathrm d\log c^{\mathrm n+1}$ ersetzt,
dass man mit demselben Erfolge $a^{\mathrm n+1}$ und $b^{\mathrm n+1}$ statt
$a^{\mathrm n}$ und $b^{\mathrm n}$ setzen kann. Es ist also der Werth jenes
Differential-Ausdrucks unabhängig von $n$ und demnach gleich
\[
\begin{aligned}
D&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log b^{\mathrm n}\mathbin{.}\mathrm d\log c^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log b^{\mathrm n}c^{\mathrm n}\right)\\[6pt]
&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log c^{\mathrm n}\mathbin{.}\mathrm d\log a^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log c^{\mathrm n}a^{\mathrm n}\right)\\[6pt]
&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}\mathbin{.}\mathrm d\log b^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}b^{\mathrm n}\right)\\[6pt]
&=\displaystyle\mathrm M(a,b)\,\mathrm d\left\{\frac{1}{\Delta}\,\mathrm d\frac{1}{\mathrm M(a,b)}\right\}\\&=\mathrm M(a,c)\,\mathrm d\left\{\frac{1}{\Delta}\,\mathrm d\frac{1}{\mathrm M(a,c)}\right\}
\end{aligned}
\]
\par Setzt man $a$ als unveränderlich voraus, so wird
\[
D=\Delta bbcc=-bb\,\mathrm d\log b=cc\,\mathrm d\log c
\]
und es entsteht die in Artikel 8 aus der Reihenentwickelung abgeleitete für
$\frac{a}{\mathrm M(a,c)}$ und $\frac{a}{\mathrm M(a,b)}$ als Werthe von $\mu$
geltende Differentialgleichung
\[
\mathrm{dd}\mu-\frac{\mathrm d\Delta}{\Delta}\mathbin{.}\mathrm d\mu
-\Delta\Delta bbcc\mathbin{.}\mu=0
\]
aus welcher sich nach den Untersuchungen in der Abhandlung
`\textit{Determinatio seriei nostrae per aequationem differentialem secundi ordinis}'
auch wieder die Darstellung durch die \textsc{Gauss}ischen Reihen:
\[
\begin{gathered}\frac{a}{\mathrm M(a,b)}=F\left(\frac12,\frac12,1,\frac{cc}{aa}\right),\\[7pt]
\frac{a}{\mathrm M(a,c)}=F\left(\frac12,\frac12,1,\frac{bb}{aa}\right)\end{gathered}
\]
\SourceLeaf{391}
und als specielle Fälle der dortigen Gleichungen [90] und [96] der oben Art. 12
gefundene Grenzwerth von $\mathrm M(1,\varepsilon)\log\frac{4}{\varepsilon}$ und die
im vorigen Artikel aufgestellte Differentialgleichung erster Ordnung zwischen
$\mathrm M(a,b)$ und $\mathrm M(a,c)$ ergeben.]

\AGMArticle{15}
[Die Differentialgleichung zweiter Ordnung für die Glieder der Reihe des
arithmetisch geometrischen Mittels nimmt eine Form an, in welcher sie
Differentiale nur von Quotienten der Veränderlichen enthält, wenn man mit einer
beliebigen Grösse $e$ den Ausdruck
$D+\mathrm d(\frac{1}{\Delta}\,\allowbreak \mathrm d\log e)+\frac{1}{\Delta}(\mathrm d\log e)^2$
bildet, dieser wird nemlich
\[
\begin{aligned}&-\surd(eea^{\mathrm n}b^{\mathrm n})\mathbin{.}\mathrm d
\left(\frac{1}{\Delta a^{\mathrm n}b^{\mathrm n}}\mathbin{.}\mathrm d
\surd\frac{a^{\mathrm n}b^{\mathrm n}}{ee}\right)\\&\quad-\frac{1}{4\Delta}\left(\mathrm d\log\frac{a^{\mathrm n}}{b^{\mathrm n}}\right)^2\end{aligned}
\]
ein Ausdruck, dessen Werth also unabhängig von $n$ ist und sich auch nicht
ändert, wenn man $b^{\mathrm n}$ und $c^{\mathrm n}$ oder $c^{\mathrm n}$ und
$a^{\mathrm n}$ statt $a^{\mathrm n}$ und $b^{\mathrm n}$ setzt. Derselbe verwandelt
sich für beständig wachsende positive und für negative $n$ in
\[
\begin{gathered}-e\mathrm M(a,b)\mathbin{.}\mathrm d
\left\{\frac{1}{\Delta\mathrm M(a,b)^2}\,\mathrm d\frac{\mathrm M(a,b)}{e}\right\}
\\[7pt]\mbox{und in}\\[7pt]
-e\mathrm M(a,c)\mathbin{.}\mathrm d
\left\{\frac{1}{\Delta\mathrm M(a,c)^2}\,\mathrm d\frac{\mathrm M(a,c)}{e}\right\}\end{gathered}
\]
dagegen für $n$ gleich Null und für $a$, $b$, $c$ als besondere Werthe von $e$
beziehungsweise in $+\Delta bbcc,\quad-\Delta ccaa,\quad-\Delta aabb.$

\par Setzt man also zur Abkürzung
\[
\begin{gathered}\surd\frac{a}{\mathrm M(a,b)}=p,\\[7pt]
\surd\frac{b}{\mathrm M(a,b)}=q,\\[7pt]
\surd\frac{c}{\mathrm M(a,b)}=r,\\[7pt]
-\pi\frac{\mathrm M(a,b)}{\mathrm M(a,c)}=\log y\end{gathered}
\]
so wird mit Rücksicht auf die Gleichung für $\Delta$ in Art. 13:
\[
\begin{aligned}
\displaystyle\frac{\Delta}{2}\mathrm M(a,b)^2
&=\displaystyle\frac14\mathrm d\log y\\&=\frac{1}{p^4}\,\mathrm d\log\frac{r}{q}\\&=\frac{1}{q^4}\,\mathrm d\log\frac{r}{p}\\&=\frac{1}{r^4}\,\mathrm d\log\frac{p}{q}\\[8pt]
&=\displaystyle-\frac{pp}{q^4r^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)\\&=\frac{qq}{r^4p^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{qq}\right)\\&=\frac{rr}{p^4q^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{rr}\right)
\end{aligned}
\]
und von gleicher Form werden die Ausdrücke des $-\frac{\Delta}{2}\mathrm M(a,c)^2$ in
\[
\begin{gathered}\surd\frac{a}{\mathrm M(a,c)},\\[7pt]
\surd\frac{c}{\mathrm M(a,c)},\\[7pt]
\surd\frac{b}{\mathrm M(a,c)},\\[7pt]
-\pi\frac{\mathrm M(a,c)}{\mathrm M(a,b)}\end{gathered}
\]
\par Die Elimination von je zwei der drei Grössen $p,q,r$ ergibt
\[
\begin{aligned}&\left\{\frac{1}{p^4}\frac{1}{\mathrm d\log y}\,\mathrm d\log
\left[\frac{16}{p^6}\frac{1}{\mathrm d\log y}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)\right]\right\}^{2}\\&\quad-\frac{16}{p^6}\frac{1}{\mathrm d\log y}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)-1=0\end{aligned}
\]

\SourceLeaf{392}%
als Differentialgleichung sowohl für $p$ als auch für $q$ und für $r$, das ist für
$\surd{\frac{a}{\mathrm M(a,b)}}$, $\surd{\frac{b}{\mathrm M(a,b)}}$ und
$\surd{\frac{c}{\mathrm M(a,b)}}$ und ebenso auch, wenn man
$-\pi\frac{\mathrm M(a,c)}{\mathrm M(a,b)}=\log z$ statt $\log y$ darin gesetzt denkt,
als Differentialgleichung für $\surd{\frac{a}{\mathrm M(a,c)}}$,
$\surd{\frac{c}{\mathrm M(a,c)}}$ und $\surd{\frac{b}{\mathrm M(a,c)}}$.]

\AGMArticle{16}
[Die Darstellung der Quotienten der Grössen $a,b,c,\mathrm M(a,b),\mathrm M(a,c)$ durch
Reihen, die nach Potenzen von $y^{\frac14}$ oder $z^{\frac14}$ fortschreiten, lässt sich mit Hülfe
der Fundamentalsätze des hier zu untersuchenden Algorithmus z.\,B. in folgender
Weise ausführen.

Nach der Definition von $y$ und dem in Art.\,12 für den rückwärts verlängerten Algorithmus aufgestellten Satze wird:
\[
-\pi\frac{\mathrm M(a,b)}{\mathrm M(a,c)}
=-\pi\frac{\mathrm M(a^{\mathrm n},b^{\mathrm n})}{2^n\mathrm M(a^{\mathrm n},c^{\mathrm n})}=\log y
\]
also nach den Gleichungen in Art.\,12 der Grenzwerth von
$\frac12y^{-2^{n-2}}\cdot\surd{\frac{c^{\mathrm n}}{\mathrm M(a^{\mathrm n},b^{\mathrm n})}}$ für ein
immer wachsendes $n$, oder was dasselbe ist, der Grenzwerth von $\frac12y^{-\frac14}r(y)$,
wo $r(y)$ statt $\surd{\frac{c}{\mathrm M(a,b)}}$ gesetzt ist, für bis zur Null abnehmendes positives $y^{\frac14}$
gleich der Einheit.

Bezeichnen wir noch $\surd{\frac{a}{\mathrm M(a,b)}}$ und $\surd{\frac{b}{\mathrm M(a,b)}}$ durch $p(y)$ und $q(y)$, so folgt
aus $aa=bb+cc$ und den beiden Gleichungen für $\surd{\mathrm M(a,b)}$ in Art.\,12
\[
\begin{aligned}p(y)&=1+r(y^4)+r(y^{16})+r(y^{64})\\&\quad+.\;.+r(y^{2^{2n}})+.\;.\end{aligned}
\]
\[
\begin{aligned}q(y)&=1-r(y^4)+r(y^{16})+r(y^{64})\\&\quad+.\;.+r(y^{2^{2n}})+.\;.\end{aligned}
\]
\[
\begin{aligned}r(y)^4&=p(y)^4-q(y)^4\end{aligned}
\]
Die Reihen für $p,q,r$, welche nach ganzen Potenzen von $y^{\frac14}$ fortschreiten und diesen Bedingungen genügen, findet man, so weit man die Entwickelung ausführt von der Form:
\[
\begin{aligned}p(y)&=1+2y+2y^4+2y^9\\&\quad+.\;.+2y^{nn}+.\;.\;.\end{aligned}
\]
\[
\begin{aligned}q(y)&=1-2y+2y^4-2y^9\\&\quad+.\;.\pm2y^{nn}\mp.\;.\;.\end{aligned}
\]
\[
\begin{aligned}r(y)&=2y^{\frac14}+2y^{\frac94}+2y^{\frac{25}4}+2y^{\frac{49}4}\\&\quad+.\;.+2y^{(n+\frac12)^2}+.\;.\;.\end{aligned}
\]

\SourceLeaf{393}%
Dass das hier angedeutete Gesetz für die Bildung der Glieder das allgemein gültige ist, scheint \textsc{Gauss} unter Anderem auch auf folgende Art bewiesen
zu haben. Neben den entsprechenden Gleichungen, welche sich auf Reihen mit
zwei Argumenten beziehen und weiter unten in Art.\,23 und 25 Platz finden werden, hat \textsc{Gauss} sich die Aufzeichnung gemacht:]

\begingroup\itshape
Zur Theorie der Zerlegung der Zahlen in vier Quadrate.

Das Theorem: das Product zweier Summen von vier Quadraten ist selbst eine
Summe von vier Quadraten, wird am einfachsten so dargestellt:

es seien $l,m,\lambda,\mu,\lambda^{\prime},\mu^{\prime}$ sechs complexe Zahlen, so dass $\lambda,\lambda^{\prime}$ und $\mu,\mu^{\prime}$ sociirt sind.
Durch $\mathrm N$ bezeichne man die Norm. Es ist dann
\[
(\mathrm Nl+\mathrm Nm)(\mathrm N\lambda+\mathrm N\mu)
=\mathrm N(l\lambda+m\mu)+\mathrm N(l\mu^{\prime}-m\lambda^{\prime})
\]
\par\endgroup
[und also auch
\[
\begin{aligned}
&\{\mathrm N(n+in_{\prime})+\mathrm N(n_{\prime\prime}+in_{\prime\prime\prime})\}
\\&\quad\{\mathrm N(1-i)+\mathrm N(1+i)\}\\
&\qquad=\mathrm N\{(n+n_{\prime}+n_{\prime\prime}-n_{\prime\prime\prime})
\\&\qquad\quad+i(-n+n_{\prime}+n_{\prime\prime}+n_{\prime\prime\prime})\}\\
&\qquad\quad+\mathrm N\{(n+n_{\prime}-n_{\prime\prime}+n_{\prime\prime\prime})
\\&\qquad\quad-i(+n-n_{\prime}+n_{\prime\prime}+n_{\prime\prime\prime})\}
\end{aligned}
\]
Hieraus lassen sich leicht die beiden folgenden Sätze ableiten, in welchen
verschiedene Darstellungen einer Zahl durch eine Summe von vier Quadratzahlen
sich beziehen auf die verschiedenen Werthensysteme der vier Wurzeln mit Berücksichtigung sowohl der Zeichen als auch der Reihenfolge der Wurzeln, worin
ferner unter den geraden Zahlen auch die Null mit begriffen wird.

Ist das Vierfache einer Zahl von der Form $4k+1$ durch vier ungerade
Quadratzahlen darstellbar, so ist sie selbst halb so oft durch eine ungerade und
drei gerade Quadratzahlen darstellbar, und umgekehrt, ist eine Zahl in der letzten Weise darstellbar, so ist ihr Vierfaches doppelt so oft in der ersten Weise
darstellbar.

Ist das Vierfache einer Zahl von der Form $4k+3$ durch vier ungerade
Quadratzahlen darstellbar, so ist sie selbst halb so oft durch eine gerade und
drei ungerade Quadratzahlen darstellbar und umgekehrt, ist eine Zahl in der letzten Weise darstellbar, so ist ihr Vierfaches doppelt so oft in der ersten Weise
darstellbar.

Mit Hülfe dieser beiden Sätze lässt sich unmittelbar beweisen, dass die
obigen Reihen der Gleichung $r(y)^4=p(y)^4-q(y)^4$ genügen, und ferner durch \SourceLeaf{394}%
die wiederholte Anwendung dieser Relation, dass, wenn man nach dem Schema
\[
p+q=2p^{\prime\prime},\quad p-q=2r^{\prime\prime},\quad(p^{\prime\prime})^4-(r^{\prime\prime})^4=(q^{\prime\prime})^4
\]
aus den Werthen der Quadrate der beiden ersten Reihen, nemlich $pp$ und $qq$,
als Anfangsglieder die Glieder des Algorithmus eines arithmetisch geometrischen
Mittels für positive gerade Indices bildet, auch
\[
p^{2\mathrm n}=p(y^{2^{2n}}),\quad q^{2\mathrm n}=q(y^{2^{2n}}),\quad r^{2\mathrm n}=r(y^{2^{2n}})
\]
wird. Durch Übergang zu dem Grenzwerthe von $n$ entsteht also nach Art.\,12:
\[
\mathrm M(pp,qq)=1,\qquad
\frac\pi2\frac{\mathrm M(pp,qq)}{\mathrm M(pp,rr)}=-\tfrac12\log y\ ]
\]

\AGMArticle{17}
[Aus den im vorhergehenden Artikel abgeleiteten Eigenschaften der durch
die dort aufgestellten Reihen definirten Functionen $p,q,r$ folgt, dass, wenn
$a,b,c$ drei die Gleichung $aa=bb+cc$ erfüllende Grössen sind, sie in die Form
gesetzt werden können
\[
\begin{gathered}a=\mathrm M(a,b)\cdot(py)^2,\\[5pt] b=\mathrm M(a,b)\cdot(qy)^2,\\[5pt] c=\mathrm M(a,b)\cdot(ry)^2\end{gathered}
\]
und dass dann $\frac{\log y}{\pi}=-\frac{\mathrm M(a,b)}{\mathrm M(a,c)}$ sein muss. Setzt man nun noch
\[
\begin{gathered}a=\mathrm M(a,c)\cdot(pz)^2,\\[5pt] c=\mathrm M(a,c)\cdot(qz)^2,\\[5pt] b=\mathrm M(a,b)\cdot(rz)^2\end{gathered}
\]
so wird
\[
\frac{\log z}{\pi}=-\frac{\mathrm M(a,c)}{\mathrm M(a,b)}=\frac{\pi}{\log y}.
\]
Der durch die Vereinigung dieser beiden Darstellungen sich ergebende Satz
ist von \textsc{Gauss} so ausgesprochen, dass die Functionen
\[
\begin{aligned}\mathfrak P t&=1+2e^{-\pi t}+2e^{-4\pi t}+2e^{-9\pi t}\\&\quad+.\;.+2e^{-nn\pi t}+.\;.\end{aligned}
\]
\[
\begin{aligned}\mathfrak Q t&=1-2e^{-\pi t}+2e^{-4\pi t}-2e^{-9\pi t}\\&\quad+.\;.\pm2e^{-nn\pi t}\mp.\;.\end{aligned}
\]
\[
\begin{aligned}\mathfrak R t&=2e^{-\frac14\pi t}+2e^{-\frac94\pi t}+2e^{-\frac{25}4\pi t}\\&\quad+.\;.+2e^{-(n+\frac12)^2\pi t}+.\;.\end{aligned}
\]
den Gleichungen

\SourceLeaf{395}
\[
\begin{gathered}\mathfrak{P}t=\frac1{\surd t}\mathfrak{P}\frac1t,\\[5pt]
\mathfrak{Q}t=\frac1{\surd t}\mathfrak{R}\frac1t,\\[5pt]
\mathfrak{R}t=\frac1{\surd t}\mathfrak{Q}\frac1t\end{gathered}
\]
genügen, worin die Quadratwurzeln mit solchen Zeichen zu nehmen sind, dass
der reelle Theil positiv ist.

Aus dieser und der anderen von ihm aufgezeichneten Eigenschaft derselben
Functionen, dass nämlich
\[
\begin{gathered}\mathfrak{P}t=\mathfrak{Q}(t+i),\\[5pt]
\mathfrak{Q}t=\mathfrak{P}(t+i),\\[5pt]
\mathfrak{R}t=\surd i.\mathfrak{R}(t+i)\end{gathered}
\]
ist, scheint \textsc{Gauss} den folgenden Satz abgeleitet zu haben:]

\begin{itshape}
Es seien $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ ganze reelle Zahlen, $\alpha\delta-\beta\gamma=1$,
$\dfrac{\alpha t-\beta i}{\delta+\gamma ti}=t^{\prime}$.

Wir unterscheiden 6 Fälle, jenachdem nach dem Modulus 2
\[
\begin{array}{r@{\;}c@{\quad}cccccc}
\alpha&\equiv&1&1&1&0&1&0\\
\beta&\equiv&0&1&0&1&1&1\\
\gamma&\equiv&0&0&1&1&1&1\\
\delta&\equiv&1&1&1&1&0&0
\end{array}
\]
Es ist dann
\[
\begin{array}{r@{\;}c@{\quad}cccccc}
h\mathfrak{P}t^{\prime}&=&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{R}t&\mathfrak{R}t&\mathfrak{Q}t&\mathfrak{P}t\\
h\mathfrak{Q}t^{\prime}&=&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{R}t&\mathfrak{R}t\\
h\mathfrak{R}t^{\prime}&=&\mathfrak{R}t&\mathfrak{R}t&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{Q}t
\end{array}
\]
\[
h=\surd i^\lambda(\delta+\gamma ti)
\]
\end{itshape}

[worin $\lambda$ für die Factoren der drei Functionen $\mathfrak{P},\allowbreak \mathfrak{Q},\allowbreak \mathfrak{R}$ im Allgemeinen verschiedene
Werthe hat.]

\begin{itshape}
Ist hier $t=\dfrac{\surd d+bi}{a}$, $t^{\prime}=\dfrac{\surd d+b^{\prime}i}{a^{\prime}}$,
$-d=bb-ac=b^{\prime}b^{\prime}-a^{\prime}c^{\prime}$, so geht die Form $(a,\allowbreak b,\allowbreak c)$ in $(a^{\prime},\allowbreak b^{\prime},\allowbreak c^{\prime})$ über durch die Transformation
$\left(\begin{smallmatrix}\delta,\allowbreak &-\beta\\-\gamma,\allowbreak &\alpha\end{smallmatrix}\right)$.

Zusammenhang zwischen den Formen des negativen Determinanten $-p$ und
den summatorischen Functionen.

Sind nämlich die Formen $(a,\allowbreak b,\allowbreak c)$ $(A,\allowbreak B,\allowbreak C)$ aequivalent, so ist die Function $f$
in Betracht zu ziehen wo $ft\equiv fu$ so wol wenn $\dfrac{t-u}{i}$ ganze Zahl als wenn
$t=\dfrac1u$.
\par
Jeder Classe entspricht dann ein bestimmter Werth von $f\dfrac{\surd p+bi}{a}$.
\end{itshape}

\SourceLeaf{396}
\AGMArticle{18}

[Mit dem Algorithmus des arithmetisch-geometrischen Mittels hat \textsc{Gauss}
einen andern in Verbindung gebracht, welcher ebenfalls wie jener von zwei gegebenen
Grössen, die hier $\alpha$ und $\beta$ bezeichnet werden sollen, ausgeht und auf
eine solche Form zurückgeführt werden kann, dass viele Analogien mit jenem
sich zeigen, wenn nämlich
\[
\begin{aligned}
4a^{\prime}a^{\prime}&=(a+b)^2,\quad b^{\prime}b^{\prime}=ab,\quad\text{u.\,s.\,f.}\\
4\alpha^{\prime}\alpha^{\prime}&=(\alpha+\beta)^2,\quad\beta^{\prime}\beta^{\prime}=\alpha\beta,\quad\text{u.\,s.\,f.}
\end{aligned}
\]
gesetzt wird. Ebenso wie die bisherigen Untersuchungen durch Einführung der
die Gleichung $aa=bb+cc$ erfüllenden Grösse $c$ bedeutend übersichtlicher
wurden, wird hier eine entsprechende Vereinfachung der Formeln erreicht, wenn
man $\gamma$ durch die Gleichung $\alpha\alpha=\beta\beta+\gamma\gamma$ und $\delta$ durch
\[
\begin{aligned}bc(b\gamma-c\beta)&=ca(a\gamma-c\alpha)\\&=ab(b\alpha-a\beta)\\&=abc\delta\end{aligned}
\]
so wie $\gamma^{\mathrm n}$, $\delta^{\mathrm n}$ durch dieselben Gleichungen, nachdem allen Zeichen der Index $n$
gegeben ist, einführt. Unter den zwischen diesen Grössen bestehenden Relationen
finden die folgenden bei der Untersuchung dieses Algorithmus vielfache Anwendung:
\[
\begin{gathered}\frac{\alpha+\beta}{a+b}=\frac{\gamma-\delta}{c},\\[5pt]
\frac{\alpha-\beta}{a-b}=\frac{\gamma+\delta}{c},\\[5pt]
\frac{\alpha+\gamma}{a+c}=\frac{\beta+\delta}{b},\\[5pt]
\frac{\alpha-\gamma}{a-c}=\frac{\beta-\delta}{c},\end{gathered}
\]
\[
\begin{aligned}
\alpha^{\prime}&=\frac1{a^{\prime}}\left(\frac{\alpha+\beta}{2}\right)^2
=\frac1{c^{\prime}}\left(\frac{\gamma-\delta}{2}\right)^2,\quad
\beta^{\prime}=\frac1{b^{\prime}}\alpha\beta\\
\gamma^{\prime}&=\frac1{c^{\prime}}\left(\frac{\alpha-\beta}{2}\right)^2
=\frac1{a^{\prime}}\left(\frac{\gamma+\delta}{2}\right)^2,\quad
\delta^{\prime}=\frac1{b^{\prime}}\gamma\delta
\end{aligned}
\]
\[
\begin{aligned}\alpha\alpha+\delta\delta&=\beta\beta+\gamma\gamma
\\&=\frac ab(\alpha\beta+\gamma\delta)\\&=\frac ac(\alpha\gamma-\beta\delta)
\\&=a(\alpha^{\prime}+\gamma^{\prime})\end{aligned}
\]
\[
\begin{aligned}\alpha\alpha-\gamma\gamma&=\beta\beta-\delta\delta
\\&=\frac bc(\beta\gamma-\alpha\delta)\\&=\frac ba(\alpha\beta-\gamma\delta)
\\&=b(\alpha^{\prime}-\gamma^{\prime})\end{aligned}
\]
\[
\begin{aligned}\alpha\alpha-\beta\beta&=\gamma\gamma-\delta\delta
\\&=\frac ca(\alpha\gamma+\beta\delta)\\&=\frac cb(\beta\gamma+\alpha\delta)
\\&=2c\surd{\alpha^{\prime}\gamma^{\prime}}\end{aligned}
\]
Die Grenzwerthe der Glieder in den sieben Reihen von Grössen $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$
lassen sich auf diese vier zurückführen:

\SourceLeaf{397}
\[
k=\mathrm M(a,b)=\lim a^{\mathrm n}=\lim b^{\mathrm n}
\]
\[
\begin{aligned}
\surd y&=e^{-\frac\pi2\frac{\mathrm M(a,b)}{\mathrm M(a,c)}}
=\lim{}^{2^n}\!\surd{\frac{c^{\mathrm n}}{4a^{\mathrm n}}}\\
&=\frac{c}{4a}\cdot\frac a{a^{\prime}}\cdot\surd{\frac{a^{\prime}}{a^{\prime\prime}}}
\cdot{}^{2^2}\!\surd{\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}}\\&\quad\cdot{}^{2^3}\!\surd{\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}}
.\;.{}^{2^{n-1}}\!\surd{\frac{a^{\mathrm n-1}}{a^{\mathrm n}}}.\;.
\end{aligned}
\]
\[
\begin{aligned}
\frac xk&=\lim{}^{2^n}\!\surd{\frac{\alpha^{\mathrm n}}{k}}
=\lim{}^{2^n}\!\surd{\frac{\beta^{\mathrm n}}{k}}\\
&=\frac\beta b\cdot\surd{\frac ba\frac\alpha\beta}
\cdot{}^{2^2}\!\surd{\frac{b^{\prime}}{a^{\prime}}\frac{\alpha^{\prime}}{\beta^{\prime}}}
\\&\quad\cdot{}^{2^3}\!\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}\frac{\alpha^{\prime\prime}}{\beta^{\prime\prime}}}
.\;.\;.{}^{2^n}\!\surd{\frac{b^{\mathrm n-1}}{a^{\mathrm n-1}}\frac{\alpha^{\mathrm n-1}}{\beta^{\mathrm n-1}}}.\;.
\end{aligned}
\]
\[
\frac xk\surd y.\eta^{\pm1}
=\lim{}^{2^{n-1}}\!\surd{\left[\surd{\frac{\gamma^{\mathrm n}}{4k}}\pm\surd{\frac{\delta^{\mathrm n}}{4k}}\right]}
\]
Wenn $\alpha$ und $\beta$ und alle Grössen $a^{\mathrm n}$, $b^{\mathrm n}$, positiv sind, so nehmen
$\dfrac{a^{\mathrm n}}{b^{\mathrm n}}$ und $\dfrac{a^{\mathrm n}a^{\mathrm n}}{b^{\mathrm n}\beta^{\mathrm n}}$ von den Werthen
$\dfrac{a^{\prime}}{b^{\prime}}$ und $\dfrac{a^{\prime}a^{\prime}}{b^{\prime}\beta^{\prime}}$ beständig bis zur Einheit ab;
es ergeben also die vorstehenden Ausdrücke einen bestimmten Werth für $x$.
Das Gleiche folgt für $\eta$, wenn $\gamma$, $\delta$ und alle $c^{\mathrm n}$ und $b^{\mathrm n}$ positiv sind, aus
\[
\begin{aligned}
\frac xk y^{\frac12}\eta&=\lim{}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{k}}
=\lim{}^{2^n}\!\surd{\frac{\delta^{\mathrm n}}{k}}\\
&=\frac\delta b\cdot\surd{\frac ba\frac\gamma\delta}
\cdot{}^{2^2}\!\surd{\frac{b^{\prime}}{a^{\prime}}\frac{\gamma^{\prime}}{\delta^{\prime}}}
\\&\quad\cdot{}^{2^3}\!\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}\frac{\gamma^{\prime\prime}}{\delta^{\prime\prime}}}
.\;.\;.{}^{2^n}\!\surd{\frac{b^{\mathrm n-1}}{a^{\mathrm n-1}}\frac{\gamma^{\mathrm n-1}}{\delta^{\mathrm n-1}}}.\;.\;.
\end{aligned}
\]
wenn aber $\delta$ negativ ist aus der von \textsc{Gauss} angewandten Substitution
\[
\begin{gathered}
\surd{\frac{-\delta}{\gamma}}
=\mathrm{tang}\,U\cdot\surd{\frac ab}
=\mathrm{tang}\,V\cdot\surd{\frac ba}
\\=\surd{(\mathrm{tang}\,U\cdot\mathrm{tang}\,V)}
=\mathrm{tang}\,U^{\prime}\\
U+V=2V^{\prime}
\end{gathered}
\]
\[
\begin{gathered}
\surd{\frac{-\delta^{\prime}}{\gamma^{\prime}}}
=\mathrm{tang}\,2U^{\prime}\cdot\surd{\frac{a^{\prime}}{b^{\prime}}}
=\mathrm{tang}\,2V^{\prime}\cdot\surd{\frac{b^{\prime}}{a^{\prime}}}
\\=\surd{(\mathrm{tang}\,2U^{\prime}\cdot\mathrm{tang}\,2V^{\prime})}
=\mathrm{tang}\,2U^{\prime\prime}\\
U^{\prime}+V^{\prime}=2V^{\prime\prime}
\end{gathered}
\]
\[
\begin{gathered}
\surd{\frac{-\delta^{\prime\prime}}{\gamma^{\prime\prime}}}
=\mathrm{tang}\,4U^{\prime\prime}\cdot\surd{\frac{a^{\prime\prime}}{b^{\prime\prime}}}
=\mathrm{tang}\,4V^{\prime\prime}\cdot\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}}
\\=\surd{(\mathrm{tang}\,4U^{\prime\prime}\cdot\mathrm{tang}\,4V^{\prime\prime})}
=\mathrm{tang}\,4U^{\prime\prime\prime}\\
U^{\prime\prime}+V^{\prime\prime}=2V^{\prime\prime\prime}
\end{gathered}
\]
\[
\begin{gathered}
\surd{\frac{-\delta^{\mathrm n}}{\gamma^{\mathrm n}}}
=\mathrm{tang}\,2^nU^{\mathrm n}\cdot\surd{\frac{a^{\mathrm n}}{b^{\mathrm n}}}
=\mathrm{tang}\,2^nV^{\mathrm n}\cdot\surd{\frac{b^{\mathrm n}}{a^{\mathrm n}}}
\\=\surd{(\mathrm{tang}\,2^nU^{\mathrm n}\cdot\mathrm{tang}\,2^nV^{\mathrm n})}
=\mathrm{tang}\,2^nU^{\mathrm n+1}\\
U^{\mathrm n}+V^{\mathrm n}=2V^{\mathrm n+1}
\end{gathered}
\]
weil dann
\[
\begin{aligned}
\sin U^2&=\frac bc\frac{-\delta}{\alpha},\\[4pt]&\quad
\cos U^2=\frac ac\frac\gamma\alpha,\\[4pt]&\quad
aa\sin U^2+bb\cos U^2=ab\frac\beta\alpha\\[4pt]
\sin V^2&=\frac ac\frac{-\delta}{\beta},\\[4pt]&\quad
\cos V^2=\frac bc\frac\gamma\beta,\\[4pt]&\quad
aa\cos V^2+bb\sin V^2=ab\frac\alpha\beta
\end{aligned}
\]
ist, und diese Gleichungen auch gelten, wenn $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n},\allowbreak \alpha^{\mathrm n},\allowbreak \beta^{\mathrm n},\allowbreak \gamma^{\mathrm n},\allowbreak \delta^{\mathrm n},\allowbreak 2^nU^{\mathrm n},\allowbreak 2^nV^{\mathrm n}$
statt $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak U,\allowbreak V$ gesetzt werden, so dass also
\[
\eta^{\pm\frac12}
=\lim e^{\pm iU^{\mathrm n}}=\lim e^{\pm iV^{\mathrm n}}=e^{\pm iu}
\]
sich ergibt.

\SourceLeaf{398}
Für $\delta=0$ verschwinden alle $\delta^{\mathrm n}$ und es wird
\[
\begin{gathered}\frac\alpha a=\frac\beta b=\frac\gamma c=.\;.
\\={}^{2^n}\!\surd{\frac{\alpha^{\mathrm n}}{a^{\mathrm n}}}
={}^{2^n}\!\surd{\frac{\beta^{\mathrm n}}{b^{\mathrm n}}}
={}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{c^{\mathrm n}}}=\frac xk,\\[5pt]
{}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{\alpha^{\mathrm n}}\frac{a^{\mathrm n}}{c^{\mathrm n}}}=\eta=1,\\[5pt] u=0\end{gathered}
\]
Vergleicht man die Grenzwerthe $k,\allowbreak y,\allowbreak x,\allowbreak \eta,\allowbreak u$, zu denen man gelangt, wenn
man bei der Bildung des combinirten Algorithmus von den Grössen $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$
ausgegangen ist, mit den Grenzwerthen $k^{\prime},\allowbreak y^{\prime},\allowbreak x^{\prime},\allowbreak \eta^{\prime},\allowbreak u^{\prime}$, zu denen man gelangt,
wenn man bei solchem Algorithmus von den bestimmten zuvor erhaltenen Grössen
$a^{\prime},\allowbreak b^{\prime},\allowbreak \alpha^{\prime},\allowbreak \beta^{\prime}$ als Anfangsglieder ausginge, so ersieht man unmittelbar, dass
\[
\begin{gathered}k^{\prime}=k,\\[5pt] y^{\prime}=yy,\\[5pt]\frac{x^{\prime}}{k^{\prime}}=\frac{xx}{kk},\\[5pt]
\eta^{\prime}=\eta\eta,\\[5pt] u^{\prime}=2u\end{gathered}
\]
sein muss und dass durch die nach diesem Gesetze gebildeten Gleichungen die
den $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak \alpha^{\mathrm n},\allowbreak \beta^{\mathrm n}$ entsprechenden Grenzwerthe $k^{\mathrm n},\allowbreak y^{\mathrm n},\allowbreak x^{\mathrm n},\allowbreak \eta^{\mathrm n},\allowbreak u^{\mathrm n}$ sich ergeben.

Aus den Gleichungen von der Form:
\[
\begin{gathered}\frac{c^{\prime}}{a^{\prime}}=\frac{a-b}{a+b},\\[5pt]
\frac{c^{\prime}}{a^{\prime}}\frac{\gamma^{\prime}}{\alpha^{\prime}}=\left(\frac{\alpha-\beta}{\alpha+\beta}\right)^2,\\[5pt]
\frac{c^{\prime}}{a^{\prime}}\frac{\alpha^{\prime}}{\gamma^{\prime}}=\left(\frac{\gamma-\delta}{\gamma+\delta}\right)^2\end{gathered}
\]
folgt, dass, wenn alle Glieder des Algorithmus positiv werden, $y$, $y\eta$ und
$\dfrac1\eta$ kleiner als die Einheit sind.

Die von \textsc{Gauss} angegebene Methode zur Bestimmung des Grenzwerthes für
$U^{\mathrm n}$ und $V^{\mathrm n}$ und ebenso die Bestimmung von $\dfrac xk$ mit Zuhülfenahme jener Winkel
führt bei Rechnungen mit Zahlen sehr rasch zum Ziele. Weniger bequem
für Zahlenrechnungen sind die obigen Formeln zur Bestimmung eines reellen $\eta$
und des zugehörigen $\dfrac xk$. Dieser Umstand wird die Veranlassung gewesen sein,
wesshalb \textsc{Gauss} den Algorithmus:]
\[
\begin{aligned}
A^{\prime}&=\frac{A+B}{2},\quad B^{\prime}=\frac{2ABa^{\prime}}{b^{\prime}(A+B)}\\
A^{\prime\prime}&=\frac{A^{\prime}+B^{\prime}}{2},\quad B^{\prime\prime}=\frac{2A^{\prime}B^{\prime}a^{\prime\prime}}{b^{\prime}(A^{\prime}+B^{\prime})}
\end{aligned}
\]
u.\,s.\,f. [mit dem Grenzwerthe]
\[
\begin{aligned}\frac Hk&=\frac Bb\surd{\frac{bA}{aB}}
\cdot{}^{4}\!\surd{\frac{b^{\prime}A^{\prime}}{a^{\prime}B^{\prime}}}
\\&\quad\cdot{}^{8}\!\surd{\frac{b^{\prime\prime}A^{\prime\prime}}{a^{\prime\prime}B^{\prime\prime}}}
\cdot{}^{16}\!\surd{\frac{b^{\prime\prime\prime}A^{\prime\prime\prime}}{a^{\prime\prime\prime}B^{\prime\prime\prime}}}.\;.\end{aligned}
\]
[aufgestellt hat, welcher sich auf den obigen zurückführen lässt, wenn man
$A=\alpha$, $B=\beta$ setzt, weil dann

\SourceLeaf{399}
\[
\begin{gathered}A^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\alpha^{\mathrm n}}{\beta^{\mathrm n}}}\cdot\surd{\alpha\beta},\\[9pt]
B^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\beta_{\mathrm n}}{\alpha^{\mathrm n}}}\cdot\surd{\alpha\beta},\\[9pt] H=x\end{gathered}
\]
wird. Die Bestimmung eines reellen $\eta$ ist in \textsc{Gauss} Aufzeichnungen durch eine Lücke unvollendet gelassen,
sie ergibt sich aber, wenn man aus $C=\gamma$, und $D=\delta$ denselben Algorithmus wie eben aus $A$ und $B$ bildet, denn dann sind:
\[
\begin{gathered}
C^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\gamma^{\mathrm n}}{\delta^{\mathrm n}}}\surd{\gamma\delta},\\[7pt]
D^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\delta^{\mathrm n}}{\gamma^{\mathrm n}}}\surd{\gamma\delta}\\
\begin{aligned}\dfrac{H}{k}y^{\frac12}\eta&=\dfrac{D}{b}\cdot\surd{\dfrac{bC}{aD}}\cdot
{}^{4}\!\surd{\dfrac{b^{\prime}C^{\prime}}{a^{\prime}D^{\prime}}}\\&\quad\cdot{}^{8}\!\surd{\dfrac{b^{\prime\prime}C^{\prime\prime}}{a^{\prime\prime}D^{\prime\prime}}}\cdot
{}^{16}\!\surd{\dfrac{b^{\prime\prime\prime}C^{\prime\prime\prime}}{a^{\prime\prime\prime}D^{\prime\prime\prime}}}.\;.\;.\end{aligned}\end{gathered}
\]
und diese Grössen $C,\allowbreak D$ nähern sich rasch dem Werthe $\frac{k}{b^{\prime}}\surd{\gamma\delta}$,
während $\gamma^{\mathrm n}$ und $\delta^{\mathrm n}$ zugleich entweder bedeutend wachsen oder abnehmen,
sobald $\frac{x}{k}y^{\frac12}\eta$ sich von der Einheit unterscheidet.]

\AGMArticle{19}

[Die Beziehungen zwischen den Differentialen der zu untersuchenden Grössen sind besonders einfach,
wenn $a$ und $b$ ungeändert bleiben; es ergibt sich dann unmittelbar aus den Bedingungsgleichungen
zwischen Gliedern mit gleichem Index, dass der Ausdruck
$\frac{1}{2^n}\frac{1}{b^{\mathrm n}}\surd{\frac{\beta^{\mathrm n}\delta_{\mathrm n}}{\alpha^{\mathrm n}\gamma^{\mathrm n}}}\cdot\mathrm{d}\log\frac{\delta^{\mathrm n}}{\beta^{\mathrm n}}$
seinen Werth nicht ändert, wenn darin der Reihe nach $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ statt $\beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak \alpha$ gesetzt wird.
Die beiden so erhaltenen Ausdrücke können zu einem dem erstern entsprechenden Ausdruck für den Index $n+1$ vereinigt werden,
der Werth dieses Ausdrucks ist also auch unabhängig vom Index $n$.
Durch Übergang zur Grenze und durch Vergleichung mit den Differentialen der auf verschiedene Weise gebildeten Quotienten ergibt sich
\[
\begin{aligned}\dfrac{1}{k}\mathrm{d}\log\eta
&=\dfrac{1}{a}\surd{\dfrac{\alpha\delta}{\beta\gamma}}\cdot\mathrm{d}\log\dfrac{\delta}{\alpha}
\\[7pt]&=\dfrac{1}{b}\surd{\dfrac{\beta\delta}{\alpha\gamma}}\cdot\mathrm{d}\log\dfrac{\delta}{\beta}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\gamma\delta}{\alpha\beta}}\cdot\mathrm{d}\log\dfrac{\delta}{\gamma}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\delta^{\prime}}{\beta^{\prime}}}\cdot\mathrm{d}\log\dfrac{\delta\delta}{\delta^{\prime}}
\\[7pt]&=\dfrac{1}{a}\surd{\dfrac{\beta\gamma}{\alpha\delta}}\cdot\mathrm{d}\log\dfrac{\gamma}{\beta}
\\[7pt]&=\dfrac{1}{b}\surd{\dfrac{\alpha\gamma}{\beta\delta}}\cdot\mathrm{d}\log\dfrac{\gamma}{\alpha}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\alpha\beta}{\gamma\delta}}\cdot\mathrm{d}\log\dfrac{\alpha}{\beta}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\beta^{\prime}}{\delta^{\prime}}}\cdot\mathrm{d}\log\dfrac{\beta^{\prime}}{\beta\beta}\end{aligned}
\]
eine Relation, welche also immer gilt, wenn die Indices der $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak \eta$
um gleich viel Einheiten vermehrt werden. Hieraus folgt der von \textsc{Gauss} aufgezeichnete Satz:]
\[
\begin{aligned}\int\dfrac{\mathrm{d}U}{\surd{(aa\sin U^2+bb\cos U^2)}}
&=\int\dfrac{\mathrm{d}V}{\surd{(aa\cos V^2+bb\sin V^2)}}\\[6pt]&=\dfrac{u}{k}\end{aligned}
\]

\SourceLeaf{400}
[Mit Hülfe der Gleichung für $\mathrm{d}\log\frac{\beta^{\prime}}{\beta\beta}$ lassen sich durch wiederholte Anwendung
derselben unmittelbar die Reihen für die Differentiale der einzelnen Grössen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ aufstellen,
für ein negatives $\delta$ entsteht:
\[
\begin{aligned}\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\alpha}{x}}{\mathrm{d}u}+2c^{\prime}\sin 2V^{\prime}
&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\beta}{x}}{\mathrm{d}u}
\\[7pt]&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\gamma}{x}}{\mathrm{d}u}+a\dfrac{\sin V}{\cos U}
\\[7pt]&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\delta}{x}}{\mathrm{d}u}-b\dfrac{\cos V}{\sin U}
\\[7pt]&=c^{\prime}\sin 2V^{\prime}+c^{\prime\prime}\sin 2^2V^{\prime\prime}+c^{\prime\prime\prime}\sin 2^3V^{\prime\prime\prime}+.\;.\;.\text{]}\end{aligned}
\]

\AGMArticle{20}

[Die Differentiale zweiter Ordnung, welche auf die Grösse $\eta$ als einzige unabhängig Veränderliche sich beziehen,
können unmittelbar durch Differentiation der Differentialgleichung erster Ordnung hergeleitet
und die Bestimmung ihrer Werthe in der Weise dargestellt werden, dass die Ausdrücke von der Form
\[
\dfrac{\mathrm{d}}{\mathrm{d}\log\eta}
\left[\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}\right]
+\tfrac12\dfrac{\mathrm{d}\log\dfrac{\alpha\beta}{\gamma\delta}}{\mathrm{d}\log\eta}
\cdot\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}
\]
für die mit irgend welchem gemeinsamen Index behafteten $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ verschwinden,
in welcher Reihenfolge die $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ auch darin eingesetzt sein mögen.
Multiplicirt man Zähler und Nenner unter dem zweimal zu differentiirenden Logarithmus mit $\beta$,
ersetzt $\alpha\beta$ durch $b^{\prime}\beta^{\prime}$ und die Derivirten erster Ordnung durch ihre Werthe
so erhält man für zwei aufeinander folgende Indices:
\[
\dfrac{\mathrm{dd}\log\dfrac{\beta^{\prime}}{\beta\beta}}{(\mathrm{d}\log\eta)^2}
+2\dfrac{a^{\prime}c^{\prime}}{kk}\dfrac{\delta^{\prime}}{\beta^{\prime}}
-2\dfrac{ac}{kk}\dfrac{\delta}{\beta}-\tfrac12\dfrac{cc}{kk}=0
\]
und hieraus durch wiederholte Anwendung dieser Gleichung und mit Zuhülfenahme
der in Art. 13 für $\mathrm{d}\log\mathrm{M}(a,\allowbreak b)$ gefundenen Reihe die Gleichung
\[
\begin{aligned}\dfrac{\mathrm{d}\log\dfrac{b}{k}}{\mathrm{d}\log y}
&=\dfrac{\mathrm{dd}\log\dfrac{\alpha}{x}}{(\mathrm{d}\log\eta)^2}-\tfrac12\dfrac{ac}{kk}\dfrac{\gamma}{\alpha}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\beta}{x}}{(\mathrm{d}\log\eta)^2}+\tfrac12\dfrac{ac}{kk}\dfrac{\delta}{\beta}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\gamma}{x}}{(\mathrm{d}\log\eta)^2}-\tfrac12\dfrac{ac}{kk}\dfrac{\alpha}{\gamma}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\delta}{x}}{(\mathrm{d}\log\eta)^2}+\tfrac12\dfrac{ac}{kk}\dfrac{\beta}{\delta}\end{aligned}
\]
welche ihre Gültigkeit behält, wenn $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$
mit irgend einem gemeinsamen von Null verschiedenen Index behaftet werden.

\SourceLeaf{401}
Durch die Vereinigung dieses Resultats mit der im vorigen Artikel gefundenen Entwicklung von
$\mathrm{d}\log\frac{\alpha}{x}$ ergibt sich die von \textsc{Gauss} gefundene Werthausmittelung des Integrals:]
\[
\begin{aligned}
\int\surd{(aa\sin U^2+bb\cos U^2)}\,\mathrm{d}U
\\[7pt]&=\int\dfrac{aabb\,\mathrm{d}V}{(aa\cos V^2+bb\sin V^2)^{\frac32}}\\
&=\dfrac{u}{k}\{a^{\prime}a^{\prime}-2c^{\prime\prime}c^{\prime\prime}-4c^{\prime\prime\prime}c^{\prime\prime\prime}-8c^{\prime\prime\prime\prime}c^{\prime\prime\prime\prime}-.\;.\}\\
&\quad+c^{\prime}\sin 2V^{\prime}-c^{\prime\prime}\sin 4V^{\prime\prime}\\&\quad-c^{\prime\prime\prime}\sin 8V^{\prime\prime\prime}-c^{\prime\prime\prime\prime}\sin 16V^{\prime\prime\prime\prime}-.\;.\;.\end{aligned}
\]

\AGMArticle{21}

[Bildet man die Gleichungen zwischen den Derivirten der $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$
nach der Grösse $y$ als unabhängig Veränderliche, so müssen dieselben Coëfficienten dieser Derivirten entstehen,
wie in den Gleichungen für die Differentiale nach $\eta$ und da die letztern Gleichungen in solche Form gebracht werden können,
dass die Verhältnisse zwischen den Derivirten von Quotienten bestimmt werden,
so müssen die erwähnten Coëfficienten auch diesen Derivirten umgekehrt proportional sein.
Ersetzt man sie durch deren reciproken Werthe, so ersieht man, dass auch die übrigen Glieder jener Gleichungen
durch solche Derivirten dargestellt werden können und zwar so, dass der Ausdruck von der Form
\[
\dfrac{\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\beta}}{\mathrm{d}\log y}\right]}
{\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\beta}}{\mathrm{d}\log\eta}\right]}
-\tfrac12\dfrac{\mathrm{d}\log\dfrac{\alpha\beta}{xx}}{\mathrm{d}\log\eta}
\]
für einen beliebigen gemeinsamen Index der Zeichen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$
seinen Werth nicht ändert, in welcher Reihenfolge man auch die Grössen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ mit einander vertauscht.
Vergleicht man diesen Ausdruck, welcher sich auf $\frac{\delta}{\beta},\allowbreak \frac{\alpha\gamma}{xx},\allowbreak \eta,\allowbreak y$ bezieht,
mit demjenigen für $\frac{\delta^{\prime}}{\beta^{\prime}}=\frac{\gamma\delta}{\alpha\beta},\allowbreak \frac{\alpha^{\prime}\gamma^{\prime}}{x^{\prime}x^{\prime}},\allowbreak \eta^{\prime}=\eta\eta,\allowbreak y^{\prime}=yy$
und beachtet, dass nach Art. 19
\[
\begin{gathered}\left[\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}\right]^2
=\dfrac{\mathrm{d}\log\dfrac{\gamma^{\prime}}{\beta^{\prime}}}{\mathrm{d}\log\eta}\cdot
\dfrac{\mathrm{d}\log\dfrac{\alpha^{\prime}}{\beta^{\prime}}}{\mathrm{d}\log\eta},\\[9pt]
\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\gamma}}{\mathrm{d}\log\eta}\right]^2
=\dfrac{\mathrm{d}\log\dfrac{\delta^{\prime}}{\alpha^{\prime}}}{\mathrm{d}\log\eta}\cdot
\dfrac{\mathrm{d}\log\dfrac{\delta^{\prime}}{\gamma^{\prime}}}{\mathrm{d}\log\eta}\end{gathered}
\]
ist, so ergibt sich, dass der Werth jenes Ausdrucks auch unabhängig von dem Index der Zeichen
$\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ und, wie aus den Grenzwerthen folgt, gleich Null sein muss.

\SourceLeaf{402}

Um die Derivirte nach $y$ von jeder einzelnen der vier Grössen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ zu bestimmen, wird zunächst erforderlich sein, jenen Ausdruck so zu verwandeln, dass er nur zwei der Grössen enthält. Dies kann z.\ B. mit Hülfe der im vorhergehenden Artikel bestimmten nach $\eta$ genommenen zweiten Derivirten der Quotienten geschehen, so dass also alle Ausdrücke
\[
\begin{aligned}&\dfrac{\mathrm d\log\dfrac{\alpha}{\beta}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\log\dfrac{\alpha}{\beta}}{(\mathrm d\log\eta)^2}
\\[8pt]&{}-\dfrac12\dfrac{\mathrm d\log\dfrac{\alpha\beta}{xx}}{\mathrm d\log\eta}
\cdot\dfrac{\mathrm d\log\dfrac{\alpha}{\beta}}{\mathrm d\log\eta}\end{aligned}
\]
verschwinden, in welcher Reihenfolge $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ mit einander auch vertauscht werden und welcher gemeinsame Index ihnen und den Zeichen $y,\allowbreak x,\allowbreak \eta$ gegeben werde. Ersetzt man $\frac{\alpha}{\beta}$ durch $\frac{b^{\prime}\beta^{\prime}}{\beta\beta}$, $\alpha\beta$ durch $b^{\prime}\beta^{\prime}$ und nach dem vorhergehenden Artikel
\[
\begin{gathered}\dfrac{\mathrm d\log\dfrac{b^{\prime}}{k}}{2\mathrm d\log y}
\quad\text{durch}\\[9pt]
\dfrac{\mathrm d\mathrm d\log\dfrac{\beta^{\prime}}{x}}{(2\mathrm d\log\eta)^2}
+\dfrac12\left[\dfrac{\mathrm d\log\dfrac{\beta\beta}{\beta^{\prime}}}{\mathrm d\log\eta}\right]^2\end{gathered}
\]
so ersieht man, dass der Ausdruck
\[
\begin{aligned}&\dfrac{\mathrm d\log\dfrac{\beta}{x}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\log\dfrac{\beta}{x}}{(\mathrm d\log\eta)^2}
\\[8pt]&{}-\dfrac12\left[\dfrac{\mathrm d\log\dfrac{\beta}{x}}{\mathrm d\log\eta}\right]^2\end{aligned}
\]
seinem Werthe nach ungeändert bleibt, nicht nur, wie eben gefunden, wenn $\beta$ mit $\alpha$ oder $\gamma$ oder $\delta$ vertauscht wird, sondern auch wenn diesen Grössen zugleich mit $y,\allowbreak x,\allowbreak \eta$ ein beliebiger gemeinsamer Index gegeben wird. Für einen beständig wachsenden Index verschwindet der Werth des Ausdrucks und durch Multiplication mit $\frac12\surd {\frac{\beta}{x}}$ entsteht demnach
\[
\dfrac{\mathrm d\surd {\dfrac{\alpha}{x}}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\surd {\dfrac{\alpha}{x}}}{(\mathrm d\log\eta)^2}=0
\]
als partielle Differentialgleichung für jede der Grössen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$.]

\AGMArticle{22}
[Alle Glieder des Algorithmus sind ihrem Werthe nach abhängig von vier Grössen, als solche dürfen $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$ angenommen werden, aber auch $k,\allowbreak y,\allowbreak x,\allowbreak \eta$ weil diese unabhängig von einander sich ändern können. Sämmtliche Gleichungen zwischen den Gliedern der Reihen lassen sich in solche Form bringen, dass sie sowol in Bezug auf $a,\allowbreak b,\allowbreak c,\allowbreak .\;. a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n},\allowbreak k$ als auch in Bezug auf

\SourceLeaf{403}

\[
\begin{gathered}\dfrac{\alpha}{k},\ \dfrac{\beta}{k},\ \dfrac{\gamma}{k},\ \dfrac{\delta}{k}\ .\;.\;.\\[8pt]\
{}^{2^n}\!\surd {\dfrac{\alpha^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\beta^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\gamma^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\delta^{\mathrm n}}{k}},\ \dfrac{x}{k}\end{gathered}
\]
homogen sind. Die Verhältnisse zwischen diesen letzteren hangen also nicht von $k$ und $x$, sondern allein von $y$ und $\eta$ ab, wir können also
\[
\begin{gathered}\alpha=x P(y,\eta)^2,\\[5pt]
\beta=x Q(y,\eta)^2,\\[5pt]
\gamma=x R(y,\eta)^2,\\[5pt]
\delta=x S(y,\eta)^2\end{gathered}
\]
setzen und aus den Betrachtungen in Art.\ 18 folgt dann, dass diese Functionen $P,\allowbreak \ Q,\allowbreak \ R,\allowbreak \ S$ dieselben bleiben, wenn $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ mit einem beliebigen Index versehen werden. Aus demselben Artikel folgt auch, mit Benutzung der in Artikel 15 gebrauchten Bezeichnung, für die mit einem gleichen Index behafteten $a,\allowbreak b. c,\allowbreak y$
\[
\begin{aligned}
P(y,1)&=py=\surd {\dfrac ak}=\surd {\dfrac a{\mathrm M(a,b)}}\\
Q(y,1)&=qy=\surd {\dfrac bk}\\
R(y,1)&=ry=\surd {\dfrac ck}\\
S(y,1)&=0
\end{aligned}
\]
ferner als Gleichungen, welche denjenigen entsprechen, durch die die Grössen $\gamma$ und $\delta$ bestimmt wurden:
\[
\begin{gathered}
qqrr(qqRR-rrQQ)\\[4pt]=rrpp(ppRR-rrPP)\\
=ppqq(qqPP-ppQQ)\\[4pt]=ppqqrrSS\\[4pt]
\dfrac{PP+QQ}{p(yy)}=\dfrac{RR-SS}{r(yy)}.\\[9pt]
\dfrac{PP-QQ}{r(yy)}=\dfrac{RR+SS}{p(yy)}\\[4pt]
\dfrac{PP+RR}{p(\surd  y)}=\dfrac{QQ+SS}{q(\surd  y)},\\[9pt]
\dfrac{PP-RR}{q(\surd  y)}=\dfrac{QQ-SS}{p(\surd  y)}
\end{gathered}
\]
und als Gleichungen, die das Bildungsgesetz des Algorithmus darstellen:
\[
\begin{aligned}
2p(yy)\cdot P(yy,\eta\eta)&=PP+QQ,\\[5pt]
2p(yy)\cdot R(yy,\eta\eta)&=RR+SS\\[5pt]
2r(yy)\cdot R(yy,\eta\eta)&=PP-QQ,\\[5pt]
2r(yy)\cdot P(yy,\eta\eta)&=RR-SS\\[5pt]
q(yy)\cdot Q(yy,\eta\eta)&=PQ,\\[5pt]
q(yy)\cdot S(yy,\eta\eta)&=RS
\end{aligned}
\]
worin alle Functionen, neben denen kein Argument geschrieben ist, sich auf die einfachen $y$ und $\eta$ beziehen.

\SourceLeaf{404}

Zur Berechnung der Werthe der Functionen, welche gegebenen Werthen von $\frac ab=\frac{pp}{qq}$ und $U$ oder $V$ zugehören, erhält man aus der \textsc{Gauss}ischen Formel für $H$ oder $x$, wenn man zur Abkürzung
\[
\begin{aligned}&(a^{\mathrm n}\sin 2^{\mathrm n} U^{\mathrm n})^2+(b^{\mathrm n}\cos 2^{\mathrm n} U^{\mathrm n})^2\\[5pt]&=b^{\mathrm n} b^{\mathrm n}\Delta^{\mathrm n}\Delta^{\mathrm n}\end{aligned}
\]
setzt, die Gleichungen:
\[
\begin{aligned}
Q&=q\cdot\surd \Delta\cdot{}^{4}\!\surd {\Delta^{\prime}}\cdot{}^{8}\!\surd {\Delta^{\prime\prime}}\cdot{}^{16}\!\surd {\Delta^{\prime\prime\prime}}.\;.\;.\\[9pt]
P&=\dfrac pq Q\dfrac1\Delta\\[9pt]
R&=\dfrac rq Q\dfrac{\cos U}{\Delta}\\[9pt]
S&=\dfrac pr Q\dfrac{\sin U}{\Delta}i
\end{aligned}
\]

Die Bestimmung der Grössen $k,\allowbreak y,\allowbreak x,\allowbreak \eta$ als Grenzwerthe lässt erkennen, dass, bei geeigneter hier noch zulässiger Wahl der Vorzeichen der Functionen $P,\allowbreak Q,\allowbreak R,\allowbreak S$, für bis zur Null abnehmende Werthe von $y,\allowbreak y\eta,\allowbreak \frac1\eta$ die Ausdrücke
\[
\begin{gathered}P(y,\eta),\\[6pt] Q(y,\eta).\\[6pt]
\dfrac{R(y,\eta)}{y^{\frac14}\eta^{\frac12}},\\[6pt]
\dfrac{S(y,\eta)}{y^{\frac14}\eta^{\frac12}}\end{gathered}
\]
sich dem Grenzwerthe Eins nähern, dass aber für ein beständig abnehmendes $y$ und ein endliches reelles $u$ die Ausdrücke
\[
\begin{gathered}P(y,e^{2iu}),\\[6pt] Q(y,e^{2iu}),\\[6pt]
\dfrac{R(y,e^{2iu})}{2y^{\frac14}\cos u},\\[6pt]
\dfrac{S(y,e^{2iu})}{i2y^{\frac14}\sin u}\end{gathered}
\]
jenen Grenzwerth haben.

Die Functionen $P,\allowbreak Q,\allowbreak R,\allowbreak iS$ haben reelle Werthe für ein complexes $\eta^{\frac12}$ von der Form $e^{iu}$ und bleiben bis auf $iS$, welches nur sein Zeichen wechselt, ungeändert, wenn man $u$ in $-u$ verwandelt, es ist also
\[
\begin{aligned}\dfrac{P(y,\dfrac1\eta)}P
&=\dfrac{Q(y,\dfrac1\eta)}Q
\\[7pt]&=\dfrac{R(y,\dfrac1\eta)}R
\\[7pt]&=\dfrac{-S(y,\dfrac1\eta)}S=1
\text{]}\end{aligned}
\]

\AGMArticle{23}
[Bildet man denselben Algorithmus wie vorher für $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$, jetzt für $A,\allowbreak B,\allowbreak C,\allowbreak D$ und macht $A=\gamma,\allowbreak \ B=\delta$, so wird offenbar für jedes $n$, $A^{\mathrm n}=\gamma^{\mathrm n},\allowbreak \ B^{\mathrm n}=\delta^{\mathrm n},\allowbreak \ C^{\mathrm n}=\alpha^{\mathrm n},\allowbreak \ D^{\mathrm n}=\beta^{\mathrm n}$ und also für die Grenzwerthe $K,\allowbreak H$, welche den

\SourceLeaf{405}
$x,\allowbreak \eta$ entsprechen: $\frac{x}k=\frac Kk\cdot y^{\frac12}\cdot H,\allowbreak \ \frac{x}k y^{\frac12}\eta=\frac Kk$, demnach bestehen die Functionalgleichungen
\[
\begin{aligned}\dfrac{R(y,\dfrac1{y\eta})}P
&=\dfrac{S(y,\dfrac1{y\eta})}Q
\\[7pt]&=\dfrac{P(y,\dfrac1{y\eta})}R
\\[7pt]&=\dfrac{Q(y,\dfrac1{y\eta})}S
\\[7pt]&=y^{-\frac14}\eta^{-\frac12}\end{aligned}
\]

Macht man aber $A=\beta,\allowbreak \ B=\alpha$, so wird $C=-\delta,\allowbreak \ D=-\gamma$ und für jedes $n$, welches gleich oder grösser als Eins ist: $A^{\mathrm n}=\alpha^{\mathrm n},\allowbreak \ B^{\mathrm n}=\beta^{\mathrm n},\allowbreak \ C^{\mathrm n}=\gamma^{\mathrm n},\allowbreak \ D=\delta^{\mathrm n}$, man erhält also:
\[
\begin{aligned}\dfrac{Q(y,-\eta)}P
&=\dfrac{P(y,-\eta)}Q
\\[7pt]&=-\dfrac{iS(y,-\eta)}R
\\[7pt]&=-\dfrac{iR(y,-\eta)}S\\[7pt]&=1\end{aligned}
\]

Setzt man endlich $2\surd {A^{\prime\prime}}=\surd \alpha+\surd \beta,\allowbreak \ 2\surd {C^{\prime\prime}}=\surd \alpha-\surd \beta$, so wird für jedes $n\geqq1$
\[
\begin{gathered}
2A^{\mathrm n+1}=\surd {a^{\mathrm n}\alpha^{\mathrm n}}+\surd {b^{\mathrm n}\beta^{\mathrm n}},\\[7pt]
2C^{\mathrm n+1}=\surd {a^{\mathrm n}\alpha^{\mathrm n}}-\surd {b^{\mathrm n}\beta^{\mathrm n}}\\[7pt]
2B^{\mathrm n+1}=\surd {b^{\mathrm n}\alpha^{\mathrm n}}+\surd {a^{\mathrm n}\beta^{\mathrm n}},\\[7pt]
2D^{\mathrm n+1}=\surd {b^{\mathrm n}\alpha^{\mathrm n}}-\surd {a^{\mathrm n}\beta^{\mathrm n}}\\[7pt]
2\surd {A^{\mathrm n+2}}=\surd {\alpha^{\mathrm n}}+\surd {\beta^{\mathrm n}},\\[7pt]
2\surd {C^{\mathrm n+2}}=\surd {\alpha^{\mathrm n}}-\surd {\beta^{\mathrm n}},\\[7pt]
4A^{\mathrm n+1}C^{\mathrm n+1}=c^{\mathrm n}\gamma^{\mathrm n}\\[7pt]
\left(\dfrac Kk\right)^4=\dfrac{x}k,\\[7pt] HH=\eta
\end{gathered}
\]
also:
\[
\begin{aligned}
2P(y^4,\eta\eta)&=P+Q,\\[6pt]2R(y^4,\eta\eta)&=P-Q\\[6pt]
2P(yy,\eta)^2&=pP+qQ,\\[6pt]2R(yy,\eta)^2&=pP-qQ\\[6pt]
2Q(yy,\eta)^2&=qP+pQ.\\[6pt]2S(yy,\eta)^2&=qP-pQ
\end{aligned}
\]
\[
\begin{aligned}
p(\surd  y)\cdot P(\surd  y,\eta)&=PP+RR,\\[6pt]
q(\surd  y)\cdot P(\surd  y,\eta)&=QQ-SS,\\[6pt]
r(\surd  y)\cdot R(\surd  y,\eta&=2PR\\[6pt]
q(\surd  y)\cdot Q(\surd  y,\eta)&=PP-RR,\\[6pt]
p(\surd  y)\cdot Q(\surd  y,\eta)&=QQ+SS,\\[6pt]
r(\surd  y)\cdot S(\surd  y,\eta&=2QS
\end{aligned}
\]
wo wieder diejenigen Functionen, denen keine Argumente beigefügt sind, sich auf die einfachen $y$ und $\eta$ beziehen.

Der so erhaltene neue Algorithmus, bei welchem man von den Functionen $P,\allowbreak Q,\allowbreak R,\allowbreak S$ mit den Argumenten $y,\allowbreak \eta$ übergeht zu den Functionen mit den Argumenten $yy,\allowbreak \eta$, ist offenbar der von \textsc{Gauss} in Art.\ 16 der \textit{Determinatio attractionis quam in punctum quodvis positionis datae exerceret planeta etc.}\ angewandte.

Die Relationen zwischen den Functionen, welche sich auf die beiden beliebigen Werthe $\xi,\allowbreak \eta$ des zweiten Arguments beziehen, und denjenigen Functionen mit den zweiten Argumenten $\xi\eta$ und $\frac\xi\eta$ lassen sich auf verschiedene Weise mit
\SourceLeaf{406}
Hülfe des für $\alpha,\allowbreak \beta$ aufgestellten Algorithmus ableiten. Die Methode, für welche die Entwickelungen am wenigsten weitläufig sind, ist wol diejenige, welche sich auf Functionen bezieht, in denen neben den zweiten Argumenten $\xi\eta$ und $\frac{\xi}{\eta}$ als erstes Argument auftritt das Quadrat von dem ersten Argument der Functionen, welche $\xi,\allowbreak \eta$ als zweites Argument haben.]

\AGMArticle{24}
[Bei dem Algorithmus des arithmetisch-geometrischen Mittels ergeben die durch Rückwärts-Verlängerung entstehenden Glieder mit Hülfe der Gleichungen
\[
\begin{aligned}\dfrac{a_{\mathrm n}}{{}^{\mathrm n}\!a}&=\dfrac{c_{\mathrm n}}{{}^{\mathrm n}\!c}\\[7pt]&=\dfrac{b_{\mathrm n}}{{}^{\mathrm n}\!b}\\[7pt]&=\dfrac{1}{2^{\mathrm n}}\end{aligned}
\]
die Glieder $a_{\mathrm n},\allowbreak c_{\mathrm n},\allowbreak b_{\mathrm n}$ die ebenso von $a,\allowbreak c$ abhängen, wie $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n}$ von $a,\allowbreak b$. Vertauscht man dem entsprechend bei dem combinirten Algorithmus gleichzeitig $b$ mit $c$ und $\beta$ mit $\gamma$, lässt $\alpha$ ungeändert, so wechselt $\delta$ nur sein Zeichen, wir erhalten also einen Algorithmus, der ebenso von $a,\allowbreak c,\allowbreak \alpha,\allowbreak \gamma$ abhängt wie der bisher betrachtete von $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$ wenn wir setzen
\[
\begin{gathered}
\alpha_0=\alpha,\\[7pt]\gamma_0=\beta,\\[7pt]\beta_0=\gamma,\\[7pt]\delta_0=-\delta\\[8pt]
\begin{aligned}
\alpha_1&=\dfrac{1}{a_1}\left(\dfrac{\alpha_0+\gamma_0}{2}\right)^2
\\[6pt]&=\dfrac{1}{b_1}\left(\dfrac{\beta_0-\delta_0}{2}\right)^2,
\\[7pt]\gamma_1&=\dfrac{1}{c_1}\alpha_0\gamma_0\\[8pt]
\beta_1&=\dfrac{1}{b_1}\left(\dfrac{\alpha_0-\gamma_0}{2}\right)^2
\\[6pt]&=\dfrac{1}{a_1}\left(\dfrac{\beta_0+\delta_0}{2}\right)^2,
\\[7pt]\delta_1&=\dfrac{1}{c_1}\beta_0\delta_0
\end{aligned}
\end{gathered}
\]
und so fort bis zu den Grenzwerthen:
\[
\begin{gathered}
\lim a_{\mathrm n}=\lim c_{\mathrm n}=\mathrm{M}(a,c)=l\\[7pt]
\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{b_{\mathrm n}}{4l}}=e^{-\dfrac{\pi}{2}\dfrac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}}=\surd  z\\[7pt]
\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{\alpha_{\mathrm n}}{l}}=\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{\gamma_{\mathrm n}}{l}}=\dfrac{\lambda}{l}\\[7pt]
{}^{2^{n-1}}\!\surd {\left[\surd {\dfrac{\beta_{\mathrm n}}{4l}}\mathbin{\pm}\surd {\dfrac{\delta_{\mathrm n}}{4l}}\right]}=\dfrac{\lambda}{l}z^{\frac12}\zeta^{\pm1}
\end{gathered}
\]
Es sind also $\alpha,\allowbreak \gamma,\allowbreak \beta,\allowbreak -\delta$ ebensolche Functionen von $l,\allowbreak z,\allowbreak \lambda,\allowbreak \zeta$, wie $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ von $k,\allowbreak y,\allowbreak x,\allowbreak \eta$ und da $\frac{l}{\lambda}$ allein von $y$ und $\eta$ abhängt und zwar auf dieselbe Weise wie $\frac{\lambda}{l}$ von $\eta$ und $y$, so muss für $\frac{\log y}{\pi}=\frac{\pi}{\log z}$,

\SourceLeaf{407}

\[
\begin{aligned}\dfrac{P(z,\zeta)}{P(y,\eta)}&=\dfrac{R(z,\zeta)}{Q(y,\eta)}\\[7pt]&=\dfrac{Q(z,\zeta)}{R(y,\eta)}\\[7pt]&=\dfrac{iS(z,\zeta)}{S(y,\eta)}\\[7pt]&=T(y,\eta)\\[7pt]&=\dfrac{1}{T(z,\zeta)}\end{aligned}
\]
sein, wobei ausser $T$ auch noch $\zeta$ als Function von $y,\allowbreak \eta$ zu bestimmen ist und zwar $\zeta$ so, dass $y,\allowbreak \eta,\allowbreak \zeta$ der Reihe nach mit $z,\allowbreak \zeta,\allowbreak \eta$ vertauscht werden können, also so, dass
\[
\begin{aligned}\dfrac{\log y}{\pi}&=\dfrac{\pi}{\log z}\\[7pt]&=\varphi[(\log\eta)^2,(\log\zeta)^2]\\[7pt]&=\dfrac{1}{\varphi[(\log\zeta)^2,(\log\eta)^2]}\end{aligned}
\]
wird.

Für die $P,\allowbreak Q,\allowbreak R$ als Quadratwurzeln aus $\frac{\alpha}{x},\allowbreak \frac{\beta}{x},\allowbreak \frac{\gamma}{x}$ sind hier gleiche Vorzeichen genommen, weil nach Art.~18 $\eta$ und $\zeta$ zugleich den Werth $1$ annehmen und also nach Art.~22 und 17
\[
\begin{aligned}\dfrac{P(z,1)}{P(y,1)}&=\dfrac{R(z,1)}{Q(y,1)}\\[7pt]&=\dfrac{Q(z,1)}{R(y,1)}\\[7pt]&=T(y,1)\\[7pt]&=\dfrac{1}{T(z,1)}\\[7pt]&=\dfrac{pz}{py}\\[7pt]&=\dfrac{rz}{qy}\\[7pt]&=\dfrac{qz}{ry}\\[7pt]&=\surd {\dfrac{-\log y}{\pi}}\\[7pt]&=\surd {\dfrac{\pi}{-\log z}}\end{aligned}
\]
wird und hier dasjenige Vorzeichen der Quadratwurzel gilt, für welches der reelle Theil positiv wird.

Lässt man die zweiten Argumente $\zeta,\allowbreak \eta$ sich in ihre reciproken Werthe verwandeln, so bleiben $P,\allowbreak Q,\allowbreak R$ ungeändert und $S$ wechselt nur sein Zeichen, es ist also
\[
T(y,\eta)=T(y,\tfrac{1}{\eta})
\]
und eine entsprechende Bedingung gilt für $y$ als Function von $\eta,\allowbreak \zeta$, was durch die oben aufgestellte Form der $\varphi$ Function angedeutet sein soll.

Transformirt man in der Gleichung, durch welche $T$ eingeführt ist, die $P,\allowbreak Q,\allowbreak R,\allowbreak S$ in der Weise, dass die Argumente $z,\allowbreak \zeta,\allowbreak y,\allowbreak \eta$ einmal in $z,\allowbreak -\zeta,\allowbreak y,\allowbreak \frac{1}{y\eta}$ dann in $\surd  z,\allowbreak \zeta,\allowbreak yy,\allowbreak \eta\eta$ übergehen, und berücksichtigt, dass
\[
\begin{aligned}\dfrac{p\surd  z}{pyy}&=\dfrac{r\surd  z}{qyy}\\[7pt]&=\dfrac{q\surd  z}{ryy}\\[7pt]&=\surd {\dfrac{-\log yy}{\pi}}\\[7pt]&=\surd {\dfrac{\pi}{-\log\surd  z}}\end{aligned}
\]
ist, so erhält man
\[
\begin{gathered}\begin{aligned}\dfrac{Q(z,-\zeta)}{R(y,\dfrac{1}{y\eta})}&=\dfrac{iS(z,-\zeta)}{S(y,\dfrac{1}{y\eta})}\\[7pt]&=\dfrac{P(z,-\zeta)}{R(y,\dfrac{1}{y\eta})}\\[7pt]&=\dfrac{R(z,-\zeta)}{Q(y,\dfrac{1}{y\eta})}\\[7pt]&=y^{\frac14}\eta^{\frac12}T(y,\eta)\\[7pt]&=T(y,\tfrac{1}{y\eta})\end{aligned}\\[10pt]\begin{aligned}\dfrac{P(\surd  z,\zeta)}{P(yy,\eta\eta)}&=\dfrac{R(\surd  z,\zeta)}{Q(yy,\eta\eta)}\\[7pt]&=\dfrac{Q(\surd  z,\zeta)}{R(yy,\eta\eta)}\\[7pt]&=\dfrac{iS(\surd  z,\zeta)}{S(yy,\eta\eta)}\\[7pt]&=2\surd {\dfrac{\pi}{-\log yy}}\cdot T(y,\eta)^2\\[7pt]&=T(yy,\eta\eta)\end{aligned}\end{gathered}
\]

\SourceLeaf{408}

\[
\begin{gathered}\begin{aligned}\dfrac{\log y}{\pi}&=\dfrac{\pi}{\log z}\\[7pt]&=\varphi[(\log\eta)^2,(\log\zeta)^2]\\[7pt]&=\varphi[(\log\eta)^2,(\pi i+\log\zeta)^2]\end{aligned}\\[10pt]\begin{aligned}\dfrac{\log yy}{\pi}&=\dfrac{\pi}{\log\surd  z}\\[7pt]&=2\varphi[(\log\eta)^2,\log\zeta)^2]\\[7pt]&=\varphi[(\log\eta\eta)^2,(\log\zeta)^2]\end{aligned}\end{gathered}
\]
und daher
\[
\begin{gathered}
T(y,\eta)=\surd {\dfrac{-\log y}{\pi}}\cdot e^{\frac{(\log\eta)^2}{4\log y}}\\[7pt]
\dfrac{\log y}{\pi}=\dfrac{\pi}{\log z}=\mathbin{\pm}i\cdot\dfrac{\log\eta}{\log\zeta}
\end{gathered}
\]
Worin das Vorzeichen der Quadratwurzel so zu nehmen, dass der reelle Theil derselben positiv wird, das Vorzeichen von $\mathbin{\pm}i\frac{\log\eta}{\log\zeta}$ aber so, dass der reelle Theil dieses Ausdrucks negativ wird.]

\AGMArticle{25}
[Aus den Functionalgleichungen für $P,\allowbreak Q,\allowbreak R,\allowbreak S$, welche bei der Verwandlung des zweiten Arguments $\eta$ in seinen reciproken Werth, bei der Zeichenänderung desselben und bei der Multiplication desselben mit dem ersten Argument $y$ Statt finden, so wie aus den bekannten Werthen der Functionen für $\eta=1$ oder auch aus der in Art.~21 für die allgemeinen Functionen aufgestellten partiellen Differentialgleichung folgt, dass wenn $P,\allowbreak Q,\allowbreak R,\allowbreak S$ sich in Reihen nach ganzen wachsenden Potenzen von $y^{\frac14}$ und $\eta^{\frac12}$ entwickeln lassen, diese
\[
\begin{aligned}
P(y,\eta)&=1+y(\eta+\eta^{-1})\\[4pt]&\quad{}+y^4(\eta^2+\eta^{-2})\\[4pt]&\quad{}+y^9(\eta^3+\eta^{-3})\\[4pt]&\quad{}+y^{16}(\eta^4+\eta^{-4})+\,+\,.\\[10pt]
Q(y,\eta)&=1-y(\eta+\eta^{-1})\\[4pt]&\quad{}+y^4(\eta^2+\eta^{-2})\\[4pt]&\quad{}-y^9(\eta^3+\eta^{-3})\\[4pt]&\quad{}+y^{16}(\eta^4+\eta^{-4})-\,+\,.\\[10pt]
R(y,\eta)&=y^{\frac14}(\eta^{\frac12}+\eta^{-\frac12})+y^{\frac94}(\eta^{\frac32}+\eta^{-\frac32})\\[4pt]&\quad{}+y^{\frac{25}4}(\eta^{\frac52}+\eta^{-\frac52})\\[4pt]&\quad{}+y^{\frac{49}4}(\eta^{\frac72}+\eta^{-\frac72})+\,+\,.\\[10pt]
S(y,\eta)&=y^{\frac14}(\eta^{\frac12}-\eta^{-\frac12})-y^{\frac94}(\eta^{\frac32}-\eta^{-\frac32})\\[4pt]&\quad{}+y^{\frac{25}4}(\eta^{\frac52}-\eta^{-\frac52})\\[4pt]&\quad{}-y^{\frac{49}4}(\eta^{\frac72}-\eta^{-\frac72})+\,-\,.
\end{aligned}
\]
sein müssen.

Dass durch die Reihen $P,\allowbreak Q$ multiplicirt in den Grenzwerth $\surd  H$ die Grössen $\surd  A,\allowbreak \surd  B$ dargestellt werden, auf welche der von \textsc{Gauss} benutzte am Schluss des Art.~18 wiedergegebene Algorithmus sich bezieht, ist im handschriftlichen Nachlasse als besonderer Lehrsatz ausgesprochen und zugleich bemerkt, dass]

\SourceLeaf{409}

\[
\begin{aligned}
\operatorname{tang}\tfrac12 U
 &=\dfrac{\begin{gathered}y^{\frac18}\sin\dfrac12u-y^{\frac98}\sin\dfrac32u\\[3pt]+y^{\frac{25}8}\sin\dfrac52u-y^{\frac{49}8}\sin\dfrac72u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac18}\cos\dfrac12u+y^{\frac98}\cos\dfrac32u\\[3pt]+y^{\frac{25}8}\cos\dfrac52u+y^{\frac{49}8}\cos\dfrac72u+\mathord{.}\,\mathord{.}\end{gathered}}\\[14pt]
\operatorname{tang} U^{\prime}
 &=\dfrac{\begin{gathered}y^{\frac14}\sin u-y^{\frac94}\sin3u\\[3pt]+y^{\frac{25}4}\sin5u-y^{\frac{49}4}\sin7u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac14}\cos u+y^{\frac94}\cos3u\\[3pt]+y^{\frac{25}4}\cos5u+y^{\frac{49}4}\cos7u+\mathord{.}\,\mathord{.}\end{gathered}}\\[14pt]
\operatorname{tang}2U^{\prime\prime}
 &=\dfrac{\begin{gathered}y^{\frac12}\sin2u-y^{\frac92}\sin6u\\[3pt]+y^{\frac{25}2}\sin10u-y^{\frac{49}2}\sin14u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac12}\cos2u+y^{\frac92}\cos6u\\[3pt]+y^{\frac{25}2}\cos10u+y^{\frac{49}2}\cos14u+\mathord{.}\,\mathord{.}\end{gathered}}
\end{aligned}
\]
[wird. Für den Satz, dass die Reihen $P$, $Q$ den Functionalgleichungen genügen,
welche den besprochenen Algorithmus bestimmen, und welche oben in Art.~22
zusammengestellt sind, hat \textsc{Gauss} ausser dem Beweise, der sich auf die
Verwandlung jener Reihen in unendliche Producte stützt und der in der unten
folgenden Abhandlung `hundert Theoreme über die neue Transscendente' enthalten
ist, wahrscheinlich auch noch einen andern Beweis geführt, wie er sich leicht
aus den oben in Art.~16 gemachten Andeutungen ergibt.]

\AGMArticle{26}
[Bezeichnen wir, abweichend von der in den vorhergehenden Artikeln befolgten
Weise, die ersten Derivirten der Functionen $P(y,\allowbreak \eta)$, $Q(y,\allowbreak \eta)$, $R(y,\allowbreak \eta)$,
$S(y,\allowbreak \eta)$ nach der Grösse $\log\eta$ als unabhängige Veränderliche mit
$P^{\prime}$, $Q^{\prime}$, $R^{\prime}$, $S^{\prime}$ und die zweiten Derivirten nach derselben Grösse mit
$P^{\prime\prime}$, $Q^{\prime\prime}$, $R^{\prime\prime}$, $S^{\prime\prime}$, ferner die ersten Derivirten der Functionen
$py$, $qy$, $ry$ nach $\log y$ als unabhängige Veränderliche mit $p^{\prime}$, $q^{\prime}$, $r^{\prime}$,
so folgt aus den für $a$, $b$, $c$, $\alpha$, $\beta$, $\gamma$, $\delta$ gefundenen
Differentialgleichungen:
\[
\begin{aligned}\dfrac{qr^{\prime}-rq^{\prime}}{qrp^4}&=\dfrac{pr^{\prime}-rp^{\prime}}{rpq^4}
 \\[7pt]&=\dfrac{qp^{\prime}-pq^{\prime}}{pqr^4}\\[7pt]&=\tfrac14\end{aligned}
\]
\[
\begin{aligned}\dfrac{PS^{\prime}-SP^{\prime}}{ppQR}&=\dfrac{QS^{\prime}-SQ^{\prime}}{qqPR}
 \\[7pt]&=\dfrac{RS^{\prime}-SR^{\prime}}{rrPQ}\\[7pt]&=\dfrac{QR^{\prime}-RQ^{\prime}}{ppPS}
 \\[7pt]&=\dfrac{PR^{\prime}-RP^{\prime}}{qqQS}\\[7pt]&=\dfrac{QP^{\prime}-PQ^{\prime}}{rrRS}\\[7pt]&=1\end{aligned}
\]
\[
\begin{aligned}-4\dfrac{Q^{\prime}}Q&=(ry)^2\mathbin{.}\dfrac{S(yy,\eta\eta)}{Q(yy,\eta\eta)}\\[6pt]&\quad{}+
(ryy)^2\mathbin{.}\dfrac{S(y^4,\eta^4)}{Q(y^4,\eta^4)}\\[6pt]&\quad{}+
(ry^4)^2\mathbin{.}\dfrac{S(y^8,\eta^8)}{Q(y^8,\eta^8)}+\mathord{.}\,\mathord{.}\end{aligned}
\]
\[
\begin{aligned}
\dfrac{P^{\prime}P^{\prime}-PP^{\prime\prime}}{PP}+\tfrac14pprr\dfrac{RR}{PP}
 &=\dfrac{Q^{\prime}Q^{\prime}-QQ^{\prime\prime}}{QQ}-\tfrac14pprr\dfrac{SS}{QQ}
\\[8pt]&=\dfrac{R^{\prime}R^{\prime}-RR^{\prime\prime}}{RR}+\tfrac14pprr\dfrac{PP}{RR}
 \\[8pt]&=\dfrac{S^{\prime}S^{\prime}-SS^{\prime\prime}}{SS}-\tfrac14pprr\dfrac{QQ}{SS}
\\[8pt]&=-\dfrac{q^{\prime}}q\\[8pt]&=\tfrac18\{(ry)^4+2(ryy)^4+4(ry^4)^4+8(ry^8)^4+\mathord{.}\,\mathord{.}\}
\end{aligned}
\]

\SourceLeaf{410}

\[
\dfrac{\mathrm d\mathrm dP}{(\mathrm d\log\eta)^2}
 =\dfrac{\mathrm dP}{\mathrm d\log y},
\]
welch letzterer Gleichung jede der Functionen $P$, $Q$, $R$, $S$ genügt.
Die vorhergehende mehrfache Gleichung zwischen den ersten und zweiten
Derivirten der Functionen nach der Grösse $\log\eta$ findet sich, soweit sie
sich auf $P$ und $S$ bezieht, in \textsc{Gauss} handschriftlichem Nachlasse an
einer von den übrigen Untersuchungen dieser Functionen getrennten Stelle.
Es sind dort $P$, $S$, $p$, $r$ in einer für diese specielle Entwickelung etwas
bequemeren Form als die hier benutzte durch ihre Reihen definirt, und es
heisst dann,] \textit{so wird}
\[
\begin{aligned}
P^{\prime}P^{\prime}-PP^{\prime\prime}&=-\dfrac{\mathrm dp(yy)}{\mathrm d\log y}\mathbin{.}P(yy,\eta\eta)\\[5pt]&\quad{}-
\dfrac{\mathrm dr(yy)}{\mathrm d\log y}\mathbin{.}R(yy,\eta\eta)\\[9pt]
S^{\prime}S^{\prime}-SS^{\prime\prime}&=+\dfrac{\mathrm dr(yy)}{\mathrm d\log y}\mathbin{.}P(yy,\eta\eta)\\[5pt]&\quad{}-
\dfrac{\mathrm dp(yy)}{\mathrm d\log y}\mathbin{.}R(yy,\eta\eta)
\end{aligned}
\]
\[
\begin{aligned}
PP&=+p(yy)\mathbin{.}P(yy,\eta\eta)+r(yy)\mathbin{.}R(yy,\eta\eta)\\
SS&=-r(yy)\mathbin{.}P(yy,\eta\eta)+p(yy)\mathbin{.}R(yy,\eta\eta)
\end{aligned}
\]
\textit{hier ist noch zu bemerken (wovon jedoch der Beweis tiefer liegt)}
\[
\begin{aligned}&p(yy)\mathbin{.}\dfrac{\mathrm dr(yy)}{\mathrm d\log y}
-r(yy)\mathbin{.}\dfrac{\mathrm dp(yy)}{\mathrm d\log y}
\\[6pt]&=\tfrac12p(yy)\mathbin{.}r(yy)\mathbin{.}\{p(yy)^4-r(yy)^4\}\end{aligned}
\]
\textit{also}
\[
\begin{aligned}&\dfrac{P^{\prime}P^{\prime}-PP^{\prime\prime}}{PP}-\dfrac{S^{\prime}S^{\prime}-SS^{\prime\prime}}{SS}
\\[6pt]&=-\tfrac12\left(\dfrac{PP}{SS}+\dfrac{SS}{PP}\right)
\mathbin{.}p(yy)\mathbin{.}r(yy)\mathbin{.}\{p(yy)^2-r(yy)^2\}\end{aligned}
\]
\textit{noch findet man}
\[
\begin{aligned}
PS^{\prime}-SP^{\prime}={}&\tfrac12\left\{\begin{gathered}y^{\frac18}+3y^{\frac98}\\[3pt]-5y^{\frac{25}8}
 -7y^{\frac{49}8}+9y^{\frac{81}8}+\mathord{.}-\mathord{.}-\mathord{.}\end{gathered}\right\}\times\\[10pt]
&\times\left\{\begin{gathered}y^{\frac18}(\eta^{\frac12}+\eta^{-\frac12})
\\[3pt]-y^{\frac98}(\eta^{\frac32}+\eta^{-\frac32})
\\[3pt]-y^{\frac{25}8}(\eta^{\frac52}+\eta^{-\frac52})
 +\mathord{.}+\mathord{.}-\mathord{.}-\end{gathered}\right\}
\end{aligned}
\]
\textit{Das Quadrat des zweiten Factors im andern Theile der vorstehenden Gleichung wird}
\[
=r\mathbin{.}Q(y,\eta\eta)+q\mathbin{.}R(y,\eta\eta)
\]
\textit{Der erste Factor wird}
\[
=\{p(yy)^2+r(yy)^2\}{}^4\!\surd \tfrac12
 \{p(yy)^2-r(yy)^2\}p(yy)ryy)\ ?
\]
\textit{Zusammen wird, reductis reducendis}

\SourceLeaf{411}

\[
\begin{aligned}
(PS^{\prime}-SP^{\prime})^2={}&\tfrac14\{p(yy)^2+r(yy)^2\}\\[6pt]&\quad\{p(yy)P(yy,\eta\eta)-r(yy)R(yy,\eta\eta)\}\times\\
&\times\{r(yy)P(yy,\eta\eta)+p(yy)R(yy,\eta\eta)\}\\[10pt]
={}&\tfrac14\{[p(yy)^2-r(yy)^2]PP+2p(yy)r(yy)SS\}\times\\
&\times\{2p(yy)r(yy)PP-[p(yy)^2-r(yy)^2]SS\}
\end{aligned}
\]
\Needspace{16\baselineskip}
\textit{Setzt man also}
\[
\eta=e^{i\varphi}
\]
\[
\dfrac{-iS}{P}\surd {\dfrac{p(yy)^2-r(yy)^2}{2p(yy)r(yy)}}=\sin\theta
\]
\textit{so wird}
\[
\mathrm d\varphi=
\dfrac{2\,\mathrm d\theta}
 {\surd {\left(\begin{gathered}{}[p(yy)^2-r(yy)^2]\cos\theta^2\\[3pt]{}+
[p(yy)^2+r(yy)^2]\sin\theta^2\end{gathered}\right)}}
\]
\[
\cos\theta=\dfrac RP\surd {\dfrac{p(yy)^2+r(yy)^2}{2p(yy)r(yy)}}
\]
\begin{center}\rule{0.23\textwidth}{0.3pt}\end{center}

\clearpage
\SourceLeaf{412}
\pdfbookmark[1]{Media Arithmetico-Geometrica}{orig-agm-numerical-table}
\begin{center}
\textit{Media Arithmetico-Geometrica inter unitatem et sinus singulorum semigrandum.}\par
\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{||r|r|r||r|r|r||}\hline\hline
 &  &  & 45 & 0.6544727 & 9.8158914 \\
1 & 0.2563402 & 9.4088168 & 46 & 0.6597572 & 9.8193842 \\
2 & 0.2890201 & 9.4609280 & 47 & 0.6649867 & 9.8228129 \\
3 & 0.3122942 & 9.4945639 & 48 & 0.6701622 & 9.8261799 \\
4 & 0.3312018 & 9.5200926 & 49 & 0.6752849 & 9.8294870 \\
5 & 0.3475041 & 9.5409599 & 50 & 0.6803558 & 9.8327361 \\[3pt]
6 & 0.3620469 & 9.5587648 & 51 & 0.6853757 & 9.8359287 \\
7 & 0.3753082 & 9.5743881 & 52 & 0.6903457 & 9.8390666 \\
\hline\hline\end{tabular}\endgroup\end{center}
\clearpage
\begin{center}
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.0}
\begin{tabular}{||r|r|r||r|r|r||}\hline\hline
90 & 0.8472131 & 9.9279927 & 135 & 0.9615631 & 9.9829778 \\
91 & 0.8505727 & 9.9297114 & 136 & 0.9632479 & 9.9837381 \\
92 & 0.8538947 & 9.9314043 & 137 & 0.9648951 & 9.9844801 \\
93 & 0.8571793 & 9.9330717 & 138 & 0.9665049 & 9.9852041 \\
94 & 0.8604265 & 9.9347138 & 139 & 0.9680772 & 9.9859100 \\
95 & 0.8636364 & 9.9363309 & 140 & 0.9696119 & 9.9865979 \\[3pt]
96 & 0.8668089 & 9.9379234 & 141 & 0.9711090 & 9.9872680 \\
97 & 0.8699442 & 9.9394914 & 142 & 0.9725685 & 9.9879202 \\
\hline\hline\end{tabular}\endgroup\end{center}

\clearpage\SourceLeaf{413}\fancyhead[L]{\small LEMNISCATISCHE FUNCTIONEN I.}\pdfbookmark[0]{Elegantiores integralis proprietates}{orig-lemniscatic-i}\hypertarget{orig-lemniscatic-i}{}\zlabel{orig-lemniscatic-i}

\begin{center}
\textbf{ELEGANTIORES INTEGRALIS $\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^4)}$ PROPRIETATES.}
\end{center}
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\LemnArticle{1}
Valorem huius integralis ab $x=0$ usque ad $x=1$ semper per $\frac12\varpi$ designamus. Variabilem $x$ respectu integralis per signum sin lemn denotamus, respectu vero complementi integralis ad $\frac12\varpi$ per cos lemn. Ita ut
\[
\begin{gathered}\slemn\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}=x,\\[8pt]
\clemn\left(\tfrac12\varpi-\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}\right)=x\end{gathered}
\]
Variabilis $x$ tamquam radius vector curvae, integrale autem tamquam curvae arcus respondens considerari potest, curva vero erit ea quam Lemniscatam dixerunt. Haec sufficiunt ad intelligenda quae sequuntur.
\LemnArticle{2}
\[
\begin{gathered}1=ss+cc+sscc\\[6pt]\text{sive}\quad
2=(1+ss)(1+cc)=\left(\dfrac1{ss}-1\right)\left(\dfrac1{cc}-1\right)\end{gathered}
\]
\[
s=\surd\dfrac{1-cc}{1+cc},\qquad c=\surd\dfrac{1-ss}{1+ss}
\]
\[
\begin{aligned}
\slemn(a\pm b)&=\dfrac{sc^{\prime}\pm s^{\prime}c}{1\mp scs^{\prime}c^{\prime}}\\[10pt]
\clemn(a\pm b)&=\dfrac{cc^{\prime}\mp ss^{\prime}}{1\pm ss^{\prime}cc^{\prime}}
\end{aligned}
\]
\[
\slemn(-a)=-\slemn a,\qquad \clemn(-a)=\clemn a
\]
\[
\begin{array}{ll}
\slemn k\varpi=0&\slemn(k+\dfrac12)\varpi=\pm1\\[10pt]
\clemn k\varpi=\pm1&\clemn(k+\dfrac12)\varpi=0
\end{array}
\]

\SourceLeaf{414}

$k$ denotante numerum integrum quemcunque positivum seu negativum, signum superius sumendum quoties $k$ est par, inferius quoties est impar.
\LemnArticle{3}
\[
\begin{aligned}\slemn\varphi&=s\end{aligned}
\]
\[
\begin{aligned}\slemn2\varphi&=sc(1+ss)\dfrac2{1+s^4}=sc(1+cc)\dfrac2{1+c^4}\end{aligned}
\]
\[
\begin{aligned}\slemn3\varphi&=s\dfrac{3-6s^4-s^8}{1+6s^4-3s^8}\end{aligned}
\]
\[
\begin{aligned}\slemn4\varphi\\[3pt]&=4sc(1+ss)\dfrac{1-5s^4-5s^8+s^{12}}{1+20s^4-26s^8+20s^{12}+s^{16}}\end{aligned}
\]
\[
\begin{aligned}\slemn5\varphi&=s.\dfrac{5-2s^4+s^8}{1-2s^4+5s^8}\\[5pt]&\quad .\dfrac{1-12s^4-26s^8+52s^{12}+s^{16}}{1+52s^4-26s^8+12s^{12}+s^{16}}\end{aligned}
\]
\[
\slemn n\varphi=s.\dfrac{\begin{gathered}n-\dfrac{n.nn-1.nn+6}{60}s^4\\[5pt]{}-\dfrac{n^6-13n^4+36nn+420.n.nn+1}{10080}s^8\mathord{.}\mathord{.}\mathord{.}\end{gathered}}{\begin{gathered}1+\dfrac{n.n.nn-1}{12}s^4\\[5pt]{}-\dfrac{nn.nn-1.nn-4.nn+75}{10080}s^8\mathord{.}\mathord{.}\mathord{.}\end{gathered}}
\]
\[
\begin{aligned}\clemn\varphi&=c\end{aligned}
\]
\[
\begin{aligned}\clemn2\varphi&=-\dfrac{1-2cc-c^4}{1+2cc-c^4}=\dfrac{1-2ss-s^4}{1+2ss+s^4}\end{aligned}
\]
\[
\begin{aligned}\clemn3\varphi&=c\dfrac{1-4ss-6s^4-4s^6+s^8}{1+4ss-6s^4+4s^6+s^8}\end{aligned}
\]
\[
\begin{aligned}\clemn4\varphi\\[3pt]&=\dfrac{\begin{gathered}1-8ss-12s^4+8s^6-38s^8\\[3pt]{}-8s^{10}-12s^{12}+8s^{14}+s^{16}\end{gathered}}{\begin{gathered}1+8ss-12s^4-8s^6-38s^8\\[3pt]{}+8s^{10}-12s^{12}-8s^{14}+s^{16}\end{gathered}}\end{aligned}
\]
\LemnArticle{4}
\[
\begin{aligned}\operatorname{arc\,sin\,lemn}x&=x+\dfrac12.\dfrac15x^5+\dfrac{1.3}{2.4}\dfrac19x^9\\[6pt]&\quad{}+\dfrac{1.3.5}{2.4.6}\dfrac1{13}x^{13}+\dfrac{1.3.5.7}{2.4.6.8}\dfrac1{17}x^{17}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}\slemn\varphi&=\varphi-\dfrac1{10}\varphi^5+\dfrac1{120}\varphi^9-\dfrac{11}{15600}\varphi^{13}\\[6pt]&\quad{}+\dfrac{211}{3536000}\varphi^{17}-\dfrac{1607}{318240000}\varphi^{21}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}
P\varphi&=\varphi-\dfrac1{60}\varphi^5-\dfrac1{10080}\varphi^9\\[6pt]&\quad{}+\dfrac{23}{259459200}\varphi^{13}+\dfrac{107}{207484333056000}\varphi^{17}+\mathord{.}\mathord{.}\mathord{.}\\[12pt]
&=\varphi-\dfrac2{1.2.3.4.5}\varphi^5-\dfrac{36}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}9}\varphi^9\\[6pt]&\quad{}+\dfrac{552}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}13}\varphi^{13}+\dfrac{5136}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}17}\varphi^{17}+\dfrac{5146848}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}21}\varphi^{21}\mathord{.}\mathord{.}
\end{aligned}
\]
\[
\begin{aligned}
Q\varphi&=1+\dfrac1{12}\varphi^4-\dfrac1{10080}\varphi^8\\[6pt]&\quad{}+\dfrac{17}{19958400}\varphi^{12}+\dfrac{283}{435891456000}\varphi^{16}\mathord{.}\mathord{.}\\[12pt]
&=1+\dfrac2{1.2.3.4}\varphi^4-\dfrac4{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}8}\varphi^8\\[6pt]&\quad{}+\dfrac{408}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}12}\varphi^{12}+\dfrac{13584}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}16}\varphi^{16}\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]

\SourceLeaf{415}
\[
\begin{aligned}\clemn\varphi&=1-\varphi\varphi+\dfrac12\varphi^4-\dfrac3{10}\varphi^6\\[6pt]&\quad{}+\dfrac7{40}\varphi^8-\dfrac{61}{600}\varphi^{10}+\dfrac{71}{1200}\varphi^{12}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}
\left.\begin{matrix}p\varphi\\q\varphi\end{matrix}\right\}
&=1\mp\dfrac12\varphi\varphi-\dfrac1{24}\varphi^4\mp\dfrac1{240}\varphi^6\\[6pt]&\quad{}+\dfrac{17}{40320}\varphi^8\mp\dfrac1{403200}\varphi^{10}+\dfrac{37}{159667200}\varphi^{12}\\[6pt]
&\quad\pm\dfrac{113}{4151347200}\varphi^{14}+\dfrac{4171}{6974263296000}\varphi^{16}\mathord{.}\mathord{.}
\end{aligned}
\]
Formulae pro $P$, $Q$, $p$, $q$ in infinitum continuatae quavis convergentia data citius convergunt, formula autem pro $\slemn\varphi$ diverget, si $\varphi$ ponetur $>\frac{\varpi}{\surd2}$ sive $\varphi^4>\frac{\varpi^4}{4}$, formula autem pro $\clemn\varphi$ diverget, si $\varphi>\varpi$
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\par\Needspace{8\baselineskip}\pdfbookmark[0]{Einige neue Formeln die Lemniscatischen Functionen betreffend}{orig-lemn-new-formulas}\hypertarget{orig-lemn-new-formulas}{}\zlabel{orig-lemn-new-formulas}\begin{center}\textit{Einige neue Formeln die Lemniscatischen Functionen betreffend.}\end{center}\selectlanguage{german}
Es sei $\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^4)}=\varphi$, oder
\[
\begin{aligned}\varphi&=x+\dfrac12.\dfrac15x^5+\dfrac{1.3}{2.4}.\dfrac19x^9\\[6pt]&\quad{}+\dfrac{1.3.5}{2.4.6}\dfrac1{13}x^{13}\mathord{.}\mathord{.}\end{aligned}
\]

Man hat dann
\[
\begin{aligned}\varphi\varphi&=xx+\dfrac35.\dfrac13x^6+\dfrac{3.7}{5.9}.\dfrac15x^{10}\\[6pt]&\quad{}+\dfrac{3.7.11}{5.9.13}.\dfrac17x^{14}.\end{aligned}
\]
Es sei $x=\slemn\varphi$, $y=\slemn\psi$, $z=\slemn(\varphi+\psi)$

so hat man
\[
\begin{aligned}z&=\dfrac{x\surd(1-y^4)+y\surd(1-x^4)}{1+xxyy}\\[6pt]&=\dfrac{xx-yy}{x\surd(1-y^4)-y\surd(1-x^4)}\end{aligned}
\]
\[
\begin{aligned}\surd\dfrac{1-zz}{1+zz}&=\dfrac{-2xy+\surd(1-x^4)\surd(1-y^4)}{1+xx+yy-xxyy}\\[6pt]&=\dfrac{1-xx-yy-xxyy}{2xy+\surd(1-x^4)\surd(1-y^4)}\end{aligned}
\]
\[
\begin{aligned}\surd\dfrac{1-z^4}{zz}&=\dfrac{\begin{gathered}x(1+y^4)\surd(1-x^4)\\[3pt]{}-y(1+x^4)\surd(1-y^4)\end{gathered}}{(1+xxyy)(xx-yy)}\end{aligned}
\]
\[
\begin{aligned}\surd(1-z^4)&=\dfrac{\begin{gathered}(1-xxyy)\surd(1-x^4)\surd(1-y^4)\\[3pt]{}-2xy(xx+yy)\end{gathered}}{(1+xxyy)^2}\end{aligned}
\]
\[
\begin{aligned}\surd(1-zz)&=\dfrac{\begin{gathered}\surd(1-xx)\surd(1-yy)\\[3pt]{}-xy\surd(1+xx)\surd(1+yy)\end{gathered}}{1+xxyy}\end{aligned}
\]
\[
\begin{aligned}\surd(1+zz)&=\dfrac{\begin{gathered}\surd1+xx)\surd(1+yy)\\[3pt]{}+xy\surd(1-xx)\surd(1-yy)\end{gathered}}{1+xxyy}\end{aligned}
\]

\SourceLeaf{416}
Die einfachste Manier $\slemn\varphi$ in eine Reihe nach Potenzen von $\varphi$ zu entwickeln scheint folgende zu sein: man hat
\[
\slemn(1+i)\varphi=\dfrac{(1+i)\slemn\varphi}{\surd(1-\slemn\varphi^4)}
\]
setzt man also
\[
(\slemn\varphi)^{-2}=\varphi^{-2}(1+\alpha\varphi^4+\beta\varphi^8+\gamma\varphi^{12}\mathord{.}\mathord{.}\mathord{.}\mathord{.})
\]
und folglich
\[
\begin{aligned}(\slemn(1+i)\varphi)^{-2}&=-\tfrac12i\varphi^{-2}(1-4\alpha\varphi^4+16\beta\varphi^8\\[6pt]&\quad{}-64\gamma\varphi^{12}\mathord{.}\mathord{.}\mathord{.})\end{aligned}
\]
also
\[
\begin{aligned}
\slemn\varphi^2&=-2i(\slemn(1+i)\varphi)^{-2}+(\slemn\varphi)^{-2}\\[6pt]
&=5\alpha\varphi\varphi-15\beta\varphi^6+65\gamma\varphi^{10}-255\delta\varphi^{14}\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
man hat also
\[
\begin{aligned}(1+\alpha t+\beta t^2+\gamma t^3+\delta t^4+\mathord{.}\mathord{.}\mathord{.})\\[6pt]&\quad(5\alpha-15\beta t+65\gamma t^2-255\delta t^3\\[5pt]&\quad{}+1025\varepsilon t^4\mathord{.}\mathord{.}\mathord{.})=1\end{aligned}
\]
hieraus
\[
\begin{aligned}5\alpha=1\\[5pt]&\alpha=\dfrac15\\[5pt]&\quad=\dfrac15\end{aligned}
\]
\[
\begin{aligned}3\beta=\alpha\alpha\\[5pt]&\beta=\dfrac1{75}\\[5pt]&\quad=\dfrac1{3.25}\\[5pt]&\quad=\dfrac1{15}\alpha\end{aligned}
\]
\[
\begin{aligned}13\gamma=2\alpha\beta\\[5pt]&\gamma=\dfrac2{4875}\\[5pt]&\quad=\dfrac2{3.5^3.13}\\[5pt]&\quad=\dfrac2{65}\beta\end{aligned}
\]
\[
\begin{aligned}51\delta=14\alpha\gamma-3\beta\beta\\[5pt]&\delta=\dfrac1{82875}\\[5pt]&\quad=\dfrac1{3.5^3.13.17}\\[5pt]&\quad=\dfrac1{34}\gamma\end{aligned}
\]
\[
\begin{aligned}205\varepsilon=50\alpha\delta-10\beta\gamma\\[5pt]&\varepsilon=\dfrac2{6215625}\\[5pt]&\quad=\dfrac2{9.5^5.13.17}\\[5pt]&\quad=\dfrac2{75}\delta\end{aligned}
\]
\[
\begin{aligned}819\zeta=206\alpha\varepsilon-54\beta\delta+13\gamma\gamma\\[5pt]&\zeta=\dfrac2{242409375}\\[5pt]&\quad=\dfrac2{3^3.5^5.13^2.17}\\[5pt]&\quad=\dfrac1{39}\varepsilon\end{aligned}
\]
\[
\begin{aligned}3277\eta=818\alpha\zeta-202\beta\varepsilon+38\gamma\delta\\[5pt]&\eta=\dfrac4{19527421875}\\[5pt]&\quad=\dfrac4{3.5^7.13^2.17.29}\\[5pt]&\quad=\dfrac{18}{725}\zeta\end{aligned}
\]
\[
\begin{aligned}13107\theta=3278\alpha\eta-822\beta\zeta+218\gamma\varepsilon-51\delta\delta,\\[5pt]&\theta=\dfrac{223}{44815433203125}\\[5pt]&\quad=\dfrac{223}{3^4.5^8.13^2.17^2.29}\\[5pt]&\quad=\dfrac{223}{9180}\eta\end{aligned}
\]
Die Grenze des Verhältnisses zweier aufeinander folgender Glieder ist
\[
(2{,}6220\mathord{.}\mathord{.})^4:1=47{,}27:1
\]

\SourceLeaf{417}

Sehr nahe ist
\[
\zeta=\dfrac{92}{(2\varpi)^{24}},\qquad
\eta=\dfrac{108}{(2\varpi)^{28}},\qquad
\theta=\dfrac{124}{(2\varpi)^{32}}
\]
\[
\begin{aligned}
\log P&=\log\varphi-\dfrac1{12}\alpha\varphi^4-\dfrac1{56}\beta\varphi^8
\\[6pt]&\quad{}-\dfrac1{132}\gamma\varphi^{12}-\dfrac1{240}\delta\varphi^{16}
\\[6pt]&\quad{}-\dfrac1{380}\varepsilon\varphi^{20}-\dfrac1{552}\zeta\varphi^{24}\mathord{.}\mathord{.}\mathord{.}\\[6pt]
&=\log\varphi-\dfrac1{60}\varphi^4-\dfrac1{4200}\varphi^8
\\[6pt]&\quad{}-\dfrac1{321750}\varphi^{12}-\dfrac1{19890000}\varphi^{16}
-\dfrac1{1180968750}\varphi^{20}\\[6pt]
&\quad-\dfrac{22}{1756255921875}\varphi^{24}-\mathord{.}\mathord{.}
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{sin\,lemn}\varphi
&=\log\varphi-\dfrac36\alpha\varphi^4+\dfrac7{28}\beta\varphi^8
\\[6pt]&\quad{}-\dfrac{33}{66}\gamma\varphi^{12}+\dfrac{127}{120}\delta\varphi^{16}
\\[6pt]&\quad{}-\dfrac{513}{190}\varepsilon\varphi^{20}+\dfrac{2047}{276}\zeta\varphi^{24}\mathord{.}\mathord{.}\\[6pt]
&=\log\varphi-\dfrac1{10}\varphi^4+\dfrac1{300}\varphi^8
\\[6pt]&\quad{}-\dfrac1{4875}\varphi^{12}+\dfrac{127}{9945000}\varphi^{16}
-\dfrac3{3453125}\varphi^{20}\\[6pt]
&\quad+\dfrac{89}{1454456250}\varphi^{24}-\mathord{.}\mathord{.}
\end{aligned}
\]
Die Coëfficienten $\alpha$, $\beta$, $\gamma$ u.\,s.\,f. lassen sich auch vermittelst folgender Gleichung bestimmen
\[
\begin{aligned}1+\alpha t+\beta tt+\gamma t^3+\mathord{.}\mathord{.}\mathord{.}
\\[6pt]&=\left(\begin{gathered}1+\dfrac3{2.3}\alpha t+\dfrac7{8.7}\beta tt
\\[4pt]{}+\dfrac{33}{32.11}\gamma t^3+\dfrac{127}{128.15}\delta t^4\mathord{.}\mathord{.}\mathord{.}\end{gathered}\right)^2\end{aligned}
\]
Die bequemste Art $\log\operatorname{cos\,lemn}\varphi$ in eine Reihe zu entwickeln ist folgende. Es ist
\[
\begin{aligned}\dfrac{\mathrm d\log\operatorname{cos\,lemn}\varphi}{\mathrm d\varphi}
&=-\dfrac{2\mathrm d\varphi^{\prime}}{\mathrm d\log\operatorname{sin\,lemn}\varphi}
\\[7pt]&=-(1-i)\operatorname{sin\,lemn}(1+i)\varphi\end{aligned}
\]
hieraus ergibt sich
\[
\begin{aligned}
\log\operatorname{cos\,lemn}\varphi
&=-\varphi\varphi-\dfrac2{15}\varphi^6-\dfrac2{75}\varphi^{10}
\\[6pt]&\quad{}-\dfrac{44}{6825}\varphi^{14}-\dfrac{422}{248625}\varphi^{18}
\\[6pt]&\quad{}-\dfrac{6428}{13673375}\varphi^{22}\\[6pt]
&\quad-\dfrac{6044}{44890625}\varphi^{26}
-\dfrac{20824792}{527240390625}\varphi^{30}-\mathord{.}\mathord{.}
\end{aligned}
\]
\[
P\dfrac{\mathrm d^4P}{\mathrm d\varphi^4}
-4\dfrac{\mathrm dP}{\mathrm d\varphi}\, .\,\dfrac{\mathrm d^3P}{\mathrm d\varphi^3}
+3\left(\dfrac{\mathrm d\mathrm dP}{\mathrm d\varphi^2}\right)^2=2PP
\]
\[
\begin{aligned}
P\varphi&=\varphi-\dfrac2{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}5}\varphi^5
-\dfrac{36}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}9}\varphi^9
\\[6pt]&\quad{}+\dfrac{552}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}13}\varphi^{13}
+\dfrac{5136}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}17}\varphi^{17}
\\[6pt]&\quad{}+\dfrac{5146848}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}21}\varphi^{21}-\mathord{.}\mathord{.}\\[6pt]
&=\varphi-\dfrac1{4.3.5}\varphi^5-\dfrac1{32.9.5.7}\varphi^9
\\[6pt]&\quad{}+\dfrac{23}{128.81.25.7.11.13}\varphi^{13}
\\[6pt]&\quad{}+\dfrac{107}{2048.243.125.49.11.13.17}\varphi^{17}\\[6pt]
&\quad+\dfrac{23.37}{8192.729.625.49.11.13.17.19}\varphi^{21}-\mathord{.}\mathord{.}
\end{aligned}
\]
\SourceLeaf{418}
\[
\begin{aligned}
P\psi\varpi&=+2.6220575\,\psi\\
&\phantom{{}={}}-2.0656648\,\psi^5\\
&\phantom{{}={}}-0.5811918\,\psi^9\\
&\phantom{{}={}}+0.0245475\,\psi^{13}\\
&\phantom{{}={}}+0.0001890\,\psi^{17}\\
&\phantom{{}={}}+0.0000620\,\psi^{21}
\end{aligned}
\]
\[
P\tfrac12\varpi=+1.2453446
={}^{4}\!\surd\tfrac12\, .\,e^{\dfrac18\pi}
\]
\[
\dfrac{\mathrm d\mathrm d\log Q}{\mathrm d\varphi^2}=\dfrac{PP}{QQ}
\]
Die Halbirung geschieht sehr bequem so
\[
\begin{aligned}
\operatorname{cos\,lemn}\varphi&=\operatorname{tang}u\\[8pt]
\operatorname{sin\,lemn}\varphi&=\surd\cos2u\\[8pt]
\operatorname{cos\,lemn}\varphi&=\surd\operatorname{tang}\tfrac12(45^{0}+u)\\[8pt]
\operatorname{sin\,lemn}\varphi&=\surd\operatorname{tang}\tfrac12(45^{0}-u)
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{sin\,lemn}(\varphi+i\psi)&=r(\cos v+i\sin v)\\[8pt]
\operatorname{sin\,lemn}\varphi^2&=\operatorname{tang}\Phi\\[8pt]
\operatorname{sin\,lemn}\psi^2&=\operatorname{tang}\Psi\\[8pt]
r&=\surd\operatorname{tang}(\Phi+\Psi)\\[8pt]
\operatorname{tang}v&=\surd\dfrac{\operatorname{tang}2\Psi}{\operatorname{tang}2\Phi}
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{sin\,lemn}(\varphi+\psi)
&=\dfrac{\surd(\cos2\Phi\sin2\Psi)+\surd(\sin2\Phi\cos2\Psi)}{\cos(\Phi-\Psi)\, .\,\surd2}\\[8pt]
&=\dfrac{\sin(\Psi-\Phi)\, .\,\surd2}{\surd(\cos2\Phi\sin2\Psi)-\surd(\sin2\Phi\cos2\Psi)}
\end{aligned}
\]
Es sei
\[
\operatorname{sin\,lemn}A=x,\qquad
\operatorname{sin\,lemn}B=y,\qquad
\operatorname{sin\,lemn}\dfrac{A+B}{1+i}=z
\]
so ist
\[
\begin{aligned}(1+i)z&=\dfrac{\begin{gathered}\surd(1+xx)(1-yy)\\[3pt]{}-\surd(1-xx)(1+yy)\end{gathered}}{x-y}\end{aligned}
\]
\[
\begin{aligned}\dfrac{1-i}{z}&=\dfrac{\begin{gathered}\surd1+xx)(1-yy)\\[3pt]{}+\surd(1-xx)(1+yy)\end{gathered}}{x+y}\end{aligned}
\]

\SourceLeaf{419}
\[
\dfrac{\operatorname{sin\,lemn}\dfrac{A-B}{1+i}}
{\operatorname{sin\,lemn}\dfrac{A+B}{1+i}}
=\dfrac{\operatorname{sin\,lemn}A-\operatorname{sin\,lemn}B}
{\operatorname{sin\,lemn}A+\operatorname{sin\,lemn}B}
\]
\[
pp=QQ-PP,\qquad qq=QQ+PP
\]
\[
\begin{aligned}P(a-b)\, .\,Q(a+b)&=Pa\, .\,Qa\, .\,\surd(Qb^4-Pb^4)\\[5pt]&\quad{}-Pb\, .\,Qb\, .\,\surd(Qa^4-Pa^4)\end{aligned}
\]
\[
\begin{aligned}P(a-b)\, .\,P(a+b)&=Pa^2\, .\,Qb^2-Qa^2\, .\,Pb^2\end{aligned}
\]
\[
\begin{aligned}Q(a-b)\, .\,Q(a+b)&=Pa^2\, .\,Pb^2+Qa^2\, .\,Qb^2\end{aligned}
\]
\[
\begin{aligned}
q(a-b)\, .\,q(a+b)&=pa^2\, .\,Pb^2+qa^2\, .\,Qb^2\\
&=pb^2\, .\,Pa^2+qb^2\, .\,Qa^2
\end{aligned}
\]
\[
\begin{aligned}q(a-b)\, .\,Q(a+b)&=qa\, .\,qb\, .\,Qa\, .\,Qb\\[5pt]&\quad{}-pa\, .\,pb:Pa\, .\,Pb\end{aligned}
\]
\[
\begin{aligned}q(a-b)\, .\,P(a+b)&=qa\, .\,pb\, .\,Pa\, .\,Qb\\[5pt]&\quad{}+pa\, .\,qb\, .\,Qa\, .\,Pb\end{aligned}
\]
\[
\begin{aligned}
P\varphi&=P\\[4pt]
Q\varphi&=Q\\[4pt]
p\varphi&=\surd(QQ-PP)\\[4pt]
q\varphi&=\surd(QQ+PP)
\end{aligned}
\]
\[
\begin{aligned}
P2\varphi&=2PQ\surd(Q^4-P^4)\\[4pt]
Q2\varphi&=Q^4+P^4\\[4pt]
p2\varphi&=Q^4-2QQPP-P^4\\[4pt]
q2\varphi&=Q^4+2QQPP+P^4
\end{aligned}
\]
\[
\begin{aligned}P3\varphi&=3Q^8P-6Q^4P^5-P^9\end{aligned}
\]
\[
\begin{aligned}Q3\varphi&=Q^9+6Q^5P^4-3QP^8\end{aligned}
\]
\[
\begin{aligned}p3\varphi&=\surd(QQ-PP)\, .\,(Q^8-4Q^6PP\\[5pt]&\quad{}-6Q^4P^4-4QQP^6+P^8)\end{aligned}
\]
\[
\begin{aligned}q3\varphi&=\surd(QQ+PP)\, .\,(Q^4+4Q^6PP\\[5pt]&\quad{}-6Q^4P^4+4QQP^6+P^8)\end{aligned}
\]
\[
\begin{aligned}P4\varphi&=4PQ\surd(Q^4-P^4)\\[5pt]&\quad{}\, .\,(Q^{12}-5Q^8P^4-5Q^4P^8+P^{12})\end{aligned}
\]
\[
\begin{aligned}Q4\varphi&=Q^{16}+20Q^{12}P^4-26Q^8P^8\\[5pt]&\quad{}+20Q^4P^{12}+P^{16}\end{aligned}
\]
\[
\begin{aligned}p4\varphi&=Q^{16}-8Q^{14}PP-12Q^{12}P^4\\[5pt]&\quad{}-8Q^{10}P^6+38Q^8P^8+8Q^6P^{10}\\[5pt]&\quad{}-12Q^4P^{12}+8QQP^4+P^{16}\end{aligned}
\]
\[
\begin{aligned}q4\varphi&=Q^{16}+8Q^{14}PP-12Q^{12}P^4\\[5pt]&\quad{}+8Q^{10}P^6+38Q^8P^8-8Q^6P^{10}\\[5pt]&\quad{}-12Q^4P^{12}-8QQP^4+P^{16}\end{aligned}
\]

\SourceLeaf{420}
\[
\begin{aligned}
\dfrac{Qn\varphi}{Q\varphi^{nn}}
&=1+\dfrac1{12}(n^4-nn)\left(\dfrac{P\varphi}{Q\varphi}\right)^4
\\[5pt]&\quad{}-\dfrac1{10080}(n^8+70n^6\\[5pt]&\quad{}-371n^4+300nn)\left(\dfrac{P\varphi}{Q\varphi}\right)^8\\[7pt]
&\quad+\dfrac1{19958400}(17n^{12}+165n^{10}\\[5pt]&\quad{}+4191n^8-106865n^6+426492n^4\\[7pt]
&\quad-324000nn)\, .\,\left(\dfrac{P\varphi}{Q\varphi}\right)^{12}\\[7pt]
&=1+\dfrac1{12}nn(n-1)\left(\dfrac{P\varphi}{Q\varphi}\right)^4
\\[5pt]&\quad{}-\dfrac1{10080}nn(nn-1)(nn-4)(nn+75)\left(\dfrac{P\varphi}{Q\varphi}\right)^8\\[7pt]
&\quad+\dfrac1{19958400}nn(nn-1)(nn-4)(nn-9)\\[5pt]&\quad{}(17n^4+403nn+9000)\, .\,\left(\dfrac{P\varphi}{Q\varphi}\right)^{12}
\end{aligned}
\]
\[
\begin{aligned}
Pi\varphi&=iP\varphi\\[4pt]
Qi\varphi&=Q\varphi\\[4pt]
pi\varphi&=q\varphi\\[4pt]
qi\varphi&=p\varphi
\end{aligned}
\]
\[
\begin{aligned}
P(1+i)\varphi&=(1+i)PQ\\[4pt]
Q(1+i)\varphi&=\surd(Q^4-P^4)=pq\\[4pt]
p(1+i)\varphi&=QQ-iPP\\[4pt]
q(1+i)\varphi&=QQ+iPP
\end{aligned}
\]
\[
\begin{aligned}P(2+i)\varphi&=(2+i)PQ^4-iP^5\end{aligned}
\]
\[
\begin{aligned}Q(2+i)\varphi&=Q^5-(1-2i)QP^4\end{aligned}
\]
\[
\begin{aligned}p(2+i)\varphi&=\surd(QQ+PP)\\[5pt]&\quad{}\, .\,\{Q^4-(2+2i)QQPP+P^4\}\end{aligned}
\]
\[
\begin{aligned}q(2+i)\varphi&=\surd(QQ-PP)\\[5pt]&\quad{}\, .\,\{Q^4+(2+2i)QQPP+P^4\}\end{aligned}
\]
\[
\begin{aligned}P(3+i)\varphi&=(3+i)PQ^3-(2+6i)P^5Q^5\\[5pt]&\quad{}+(3+i)P^9Q\end{aligned}
\]
\[
\begin{aligned}Q(3+i)\varphi&=\surd(Q^4-P^4)\\[5pt]&\quad{}\, .\,\{Q^8+(2+8i)P^4Q^4+P^8\}\end{aligned}
\]
\[
\begin{aligned}p(3+i)\varphi&=Q^{10}-(4-3i)Q^8PP\\[5pt]&\quad{}-(2-4i)Q^6P^4+(4+2i)Q^4P^6\\[5pt]&\quad{}-(3+4i)QQP^8-iP^{10}\end{aligned}
\]
\[
\begin{aligned}q(3+i)\varphi&=Q^{10}+(4-3i)Q^8PP\\[5pt]&\quad{}-(2-4i)Q^6P^4-(4+2i)Q^4P^6\\[5pt]&\quad{}-(3+4i)QQP^8+iP^{10}\end{aligned}
\]
\[
\begin{aligned}P(1+2i)\varphi&=(1+2i)PQ^4-P^5\end{aligned}
\]
\[
\begin{aligned}Q(1+2i)\varphi&=Q^5-(1+2i)QP^4\end{aligned}
\]
\[
\begin{aligned}P(1+3i)\varphi&=(1+3i)PQ^9-(6+2i)P^5Q^5\\[5pt]&\quad{}+(1+3i)P^9Q\end{aligned}
\]
\[
\begin{aligned}Q(1+3i)\varphi&=Q^{10}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}P(1+4i)\varphi&=(1+4i)PQ^{16}-(20+12i)P^5Q^{12}\\[5pt]&\quad{}-(10-28i)P^9Q^8\\[5pt]&\quad{}+(12-20i)P^{13}Q^4+P^{17}\end{aligned}
\]
\[
\begin{aligned}Q(1+4i)\varphi&=\end{aligned}
\]

\SourceLeaf{421}
\[
\begin{aligned}
P(1+ni)\varphi
 &= (1+in)PQ^{nn}
 \\[5pt]&\quad{}-\left(\dfrac{nn.nn-1}{12}+\dfrac{n.nn-1.nn-4}{60}i\right)P^5Q^{nn-4}+{}\\[7pt]
 &= (1+in)PQ^{nn}\\[5pt]&\quad{}-\dfrac{n.nn-1.1+in.n-4i}{60}P^5Q^{nn-4}
\end{aligned}
\]
Unter den Zahlen $y=x,\ 2x+1,\ 2x+i,\ 2x-1,\ 2x-i$ ist immer wenigstens eine (oder drei oder alle), die die Auflösung der Congruenz $1-y^4\equiv zz$ nach irgend einem Modulus möglich macht.
\[
\slemn X=x,\qquad \slemn Y=y,\qquad \slemn Z=z
\]
\[
\begin{gathered}\slemn(X+Y+Z)=\\[7pt]
\dfrac{\begin{aligned}
 &-2xyz(xx+yy+zz-xxyyzz)\\[4pt]&\quad{}+x\surd(1-y^4).\surd(1-z^4)\\[3pt]&\quad{}.(1-yyzz+xxzz+xxyy)\\
 &+y\surd(1-x^4).\surd(1-z^4)\\[3pt]&\quad{}.(1+yyzz-xxzz+xxyy)\\
 &+z\surd(1-x^4).\surd(1-y^4)\\[3pt]&\quad{}.(1+yyzz+xxzz-xxyy)
\end{aligned}}{\begin{gathered}1+2yyzz+2xxzz+2xxyy+y^4z^4\\[4pt]{}+x^4z^4+x^4y^4-2x^4yyzz\\[4pt]{}-2xxy^4zz-2xxyyz^4\end{gathered}}\end{gathered}
\]

Ist
\[
\begin{array}{rll}
\varphi+\varphi^{\prime}+\varphi^{\prime\prime}=0,\\[5pt]&\slemn\varphi=x&\clemn\varphi=y\\[4pt]
&\slemn\varphi^{\prime}=x^{\prime}&\clemn\varphi^{\prime}=y^{\prime}\\[4pt]
&\slemn\varphi^{\prime\prime}=x^{\prime\prime}&\clemn\varphi^{\prime}=y^{\prime\prime}
\end{array}
\]
so ist
\[
\begin{aligned}x(y-y^{\prime}y^{\prime\prime})&=x^{\prime}(y^{\prime}-yy^{\prime\prime})=x^{\prime\prime}(y^{\prime\prime}-yy^{\prime}),\\[7pt]&\qquad
y^{\prime\prime}=\dfrac{xy-x^{\prime}y^{\prime}}{xy^{\prime}-x^{\prime}y}\end{aligned}
\]
\begin{center}
\small
\begin{tabular}{r|r|l}
\multicolumn{1}{c}{$Q$}&\multicolumn{1}{c}{}&\multicolumn{1}{c}{}\\
$-1+2i$&$5$&$1+(-1+2i)x^4$\\[9pt]
$-3$&$9$&$1+6x^4-3x^8$\\[9pt]
$+3+2i$&$13$&$\begin{aligned}[t]1+(-11+10i)x^4\\[3pt]{}+(7-4i)x^8+(3+2i)x^{12}\end{aligned}$\\[9pt]
$+1+4i$&$17$&$\begin{aligned}[t]1+(+12-20i)x^4\\[3pt]{}+(-10+28i)x^8-(20+12i)x^{12}\\[3pt]{}+(1+4i)x^{16}\end{aligned}$\\[9pt]
$5$&$25$&$\begin{aligned}[t]1+50x^4-125x^8\\[3pt]{}+300x^{12}-105x^{16}\\[3pt]{}-62x^{20}+5x^{24}\end{aligned}$
\end{tabular}
\end{center}

für \hfill $x^4=+1$\quad und\quad $x^4=-1$\hfill\mbox{}

werden diese Functionen respective den Quadraten und Würfeln
\[
\begin{array}{rccccc}
\text{von}&1-i&-2&-2-2i&-4i&+8\\
\text{gleich für }M=&5&9&13&17&25
\end{array}
\]
\[
\begin{aligned}
Q(a+bi)\varphi={}&Q^{aa+bb}+\dfrac1{12}\{(a+bi)^4-(aa+bb)\}Q^{aa+bb-4}P^4\\[7pt]
&-\dfrac1{10080}\{(a+bi)^8+70(a+bi)^4(aa+bb)\\[5pt]&\quad{}-35(aa+bb)^2-336(a+bi)^4\\[5pt]&\quad{}+300(aa+bb)\}.\\[7pt]
&\quad.Q^{aa+bb-8}P^8\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}

\clearpage\fancyhead[L]{\small LEMNISCATISCHE FUNCTIONEN II.}\pdfbookmark[0]{De curva lemniscata}{orig-de-curva-lemniscata}\hypertarget{orig-de-curva-lemniscata}{}\zlabel{orig-de-curva-lemniscata}\SourceLeaf{422}

\begin{center}
\textbf{DE CURVA LEMNISCATA.}\par\medskip
\rule{2cm}{0.3pt}
\end{center}

\CurvaArticle{1}{\textbf{1.}}
Posito integrali $\int\frac{\mathrm{d}x}{\surd(1-x^4)}$, a $x=0$ usque ad $x=s$, $=\varphi$, dicimus $s$ sinum lemniscaticum ipsius $\varphi$, $s=\sin\operatorname{lemn}\varphi$.

\CurvaArticle{2}{\textbf{2.}}
Valor integralis ab $x=0$ usque ad $x=1$ est $=1.3110287771\;4605987$ secundum \textsc{Stirling}, qui valor a nobis usque ad figuram undecimam verus in ventus est, utentibus formula: $\operatorname{arc}\sin\operatorname{lemn}\frac{7}{23}+2\operatorname{arc}\sin\operatorname{lemn}\frac12$ (\textsc{Euler} habet $1.311031$). Potestates huius numeri, cuius duplum semper per $\varpi$ designabimus, has invenimus
\[
\begin{array}{r@{\quad}c@{\quad}r@{\quad}l@{\quad}l}
1& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &1.3110287771&4605990680&320.7\\[5pt]
2& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &1.7187964545&0509311.7&\\[5pt]
4& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &2.9542612520&1927863.4&\\[5pt]
5& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &3.8731215170&0712625\;4&\\[5pt]
6& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &5.0777737656&5251025.3&\\[5pt]
8& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &8.7276595451&8251569.0&\\[5pt]
9& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &11.4422128208&59&\\[5pt]
12& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &25.7837864151&41749&\\[5pt]
13& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &33.8032859402&5&
\end{array}
\]

\SourceLeaf{423}
\[
\begin{aligned}
\operatorname{log}\operatorname{brigg}\dfrac12\varpi&=0.1176122226\quad9692.2\\[5pt]
\operatorname{log}\operatorname{hyp}\dfrac12\varpi&=0.2708121550\quad7159155410\quad6425\\[5pt]
\operatorname{log}\operatorname{hyp}\varpi&=0.9639593356\quad3153686352\quad36577
\end{aligned}
\]
Sinum lemniscaticum ipsius $(\tfrac12\varpi-a)$ cosinum lemniscaticum ipsius $a$ dicemus.

\CurvaArticle{3}{\textbf{3.}}
Aequationis
\[
\dfrac{\mathrm{d}x}{\surd(1-x^4)}+\dfrac{\mathrm{d}y}{\surd(1-y^4)}=0
\]
integrale completum invenitur hoc
\[
\dfrac{x\surd\dfrac{1-yy}{1+yy}+y\surd\dfrac{1-xx}{1+xx}}
{1-xy\surd\dfrac{1-xx}{1+xx}\,\dfrac{1-yy}{1+yy}}=C
\]

Sed eiusdem aequat. integrale est
\[
\operatorname{arc}\sin\operatorname{lemn}x+\operatorname{arc}\sin\operatorname{lemn}y=c
\]
unde sequitur $C$ esse functionem ipsius $c$. Ut appareat qualis, ponamus $y=0$, tum fit $C=x$, $c=\operatorname{arc}\sin\operatorname{lemn}x$, quare erit $c=\operatorname{arc}\sin\operatorname{lemn}C$, sive $C=\sin\operatorname{lemn}c$. Hinc si $\sin\operatorname{lemn}p=x$, $\sin\operatorname{lemn}q=y$, erit
\[
\sin\operatorname{lemn}(p+q)=
\dfrac{x\surd\dfrac{1-yy}{1+yy}+y\surd\dfrac{1-xx}{1+xx}}
{1-xy\surd\dfrac{1-xx}{1+xx}\,\dfrac{1-yy}{1+yy}}
\]

Hinc posito $p=\tfrac12\varpi$, $q=-a$, fit propter
\[
\sin\operatorname{lemn}(-a)=-\sin\operatorname{lemn}a,\quad
\sin\operatorname{lemn}\dfrac12\varpi=1
\]
\[
\cos\operatorname{lemn}a=\surd\dfrac{1-\sin\operatorname{lemn}a^2}{1+\sin\operatorname{lemn}a^2}
\]
Forma autem praecedens transit in hanc

\SourceLeaf{424}
\[
\begin{aligned}\sin\operatorname{lemn}(p\pm q)&=\\[7pt]&\quad{}
\dfrac{\sin\operatorname{lemn}p\,\cos\operatorname{lemn}q\pm\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p}
{1\mp\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q}\end{aligned}
\]
\[
\begin{aligned}\cos\operatorname{lemn}(p\pm q)&=\\[7pt]&\quad{}
\dfrac{\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q\mp\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q}
{1\pm\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q}\end{aligned}
\]

\noindent[Spätere Bemerkung:]

\noindent I.\hfill $\alpha+\varbeta+\gamma=180^{0}\;[=\varpi]$\hfill\mbox{}

Setzt
\[
\begin{array}{ll}
\sin\operatorname{lemn}\alpha=\operatorname{tang}a,&\cos\operatorname{lemn}\alpha=\cos A\\[5pt]
\sin\operatorname{lemn}\varbeta=\operatorname{tang}b,&\cos\operatorname{lemn}\varbeta=\cos B\\[5pt]
\sin\operatorname{lemn}\gamma=\operatorname{tang}c,&\cos\operatorname{lemn}\gamma=\cos C
\end{array}
\]
so sind $a,\ b,\ c,\ A,\ B,\ C$ Seiten und Winkel eines sphärischen Dreiecks, wo
\[
\dfrac{\sin A}{\sin a}=\dfrac{\sin B}{\sin b}=\dfrac{\sin C}{\sin c}=\surd2
\]

\par\Needspace{7\baselineskip}\noindent II.\hfill $\alpha+\varbeta+\gamma=90^{0}\;[=\tfrac12\varpi]$\hfill\mbox{}

Setzt
\[
\begin{array}{ll}
\sin\operatorname{lemn}\alpha=\cos a,&\cos\operatorname{lemn}\alpha=-\operatorname{tang}A\\[5pt]
\sin\operatorname{lemn}\varbeta=\cos b,&\cos\operatorname{lemn}\varbeta=-\operatorname{tang}B\\[5pt]
\sin\operatorname{lemn}\gamma=\cos c,&\cos\operatorname{lemn}\gamma=-\operatorname{tang}C
\end{array}
\]
so sind wieder $a,\ b,\ c,\ A,\ B,\ C$ Seiten und Winkel eines sphärischen Dreiecks, in welchem
\[
\dfrac{\sin A}{\sin a}=\dfrac{\sin B}{\sin b}=\dfrac{\sin C}{\sin c}=\surd\dfrac12
\]

\CurvaArticle{4}{[4.]}
Si valores $s\;[=\sin\frac{\pi}{\varpi}\varphi]$, qui reddunt ipsum $\sin\operatorname{lemn}\varphi=0$ secundum regulas notas productum infinitum generare concipiuntur, nec non valores ipsius $s$, qui reddunt ipsum $\sin\operatorname{lemn}\varphi=\infty$, quorum primum sit $P\varphi$, secundum $Q\varphi$, permissum erit (id quod rigorose demonstrare possumus) ponere
\[
\sin\operatorname{lemn}\varphi=\dfrac{P\varphi}{Q\varphi}
\]

\SourceLeaf{425}
\noindent erit vero
\[
\begin{aligned}P\varphi &=\alpha s
 \Bigl(1+\dfrac{4ss}{(e^{\pi}-e^{-\pi})^{2}}\Bigr)
 \Bigl(1+\dfrac{4ss}{(e^{2\pi}-e^{-2\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1+\dfrac{4ss}{(e^{3\pi}-e^{-3\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}Q\varphi &=
 \Bigl(1-\dfrac{4ss}{(e^{\frac12\pi}+e^{-\frac12\pi})^{2}}\Bigr)
 \Bigl(1-\dfrac{4ss}{(e^{\frac32\pi}+e^{-\frac32\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1-\dfrac{4ss}{(e^{\frac52\pi}+e^{-\frac52\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}\alpha &=\dfrac{\varpi}{\pi}\end{aligned}
\]
Simili modo positis
\[
\begin{aligned}p\varphi &=c
 \Bigl(1-\dfrac{4ss}{(e^{\pi}+e^{-\pi})^{2}}\Bigr)
 \Bigl(1-\dfrac{4ss}{(e^{2\pi}+e^{-2\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1-\dfrac{4ss}{(e^{3\pi}+e^{-3\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}q\varphi &=
 \Bigl(1+\dfrac{4ss}{(e^{\frac12\pi}-e^{-\frac12\pi})^{2}}\Bigr)
 \Bigl(1+\dfrac{4ss}{(e^{\frac32\pi}-e^{-\frac32\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1+\dfrac{4ss^{\prime}}{(e^{\frac52\pi}-e^{-\frac52\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\noindent erit
\[
\cos\operatorname{lemn}\varphi=\dfrac{p\varphi}{q\varphi}
\]
\CurvaArticle{5}{[5.]}
\[
\begin{aligned}
{}^{4}\!\surd 2\, .\,P(\varphi+\dfrac12\varpi)&=p\varphi\\[5pt]
{}^{4}\!\surd 2\, .\,Q(\varphi+\dfrac12\varpi)&=q\varphi
\end{aligned}
\]
\[
\begin{aligned}
p(\varphi+\dfrac12\varpi)&=-{}^{4}\!\surd 2\, .\,P\varphi\\[5pt]
q(\varphi+\dfrac12\varpi)&=\phantom{-}{}^{4}\!\surd 2\, .\,Q\varphi
\end{aligned}
\]
\[
\begin{aligned}
Pi\psi\varpi&=ie^{\pi\psi\psi}P\psi\varpi\\[5pt]
Qi\psi\varpi&=e^{\pi\psi\psi}Q\psi\varpi\\[5pt]
pi\psi\varpi&=e^{\pi\psi\psi}q\psi\varpi\\[5pt]
qi\psi\varpi&=e^{\pi\psi\psi}p\psi\varpi
\end{aligned}
\]
\noindent [werden die an einem andern Orte untersuchten Reihen Seite 405 d.\ B.
\[
\begin{aligned}
&\varphi-\dfrac1{60}\varphi^{5}-\dfrac1{10080}\varphi^{9}+\mathord{.}\mathord{.}\\[5pt]
&1+\dfrac1{12}\varphi^{4}-\dfrac1{10080}\varphi^{8}+\mathord{.}\mathord{.}\\[5pt]
&1-\dfrac12\varphi\varphi-\dfrac1{24}\varphi^{4}-\mathord{.}\mathord{.}\mathord{.}\\[5pt]
&1+\dfrac12\varphi\varphi-\dfrac1{24}\varphi^{4}+\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\noindent resp.\ mit $\mathfrak{P}\varphi$, $\mathfrak{Q}\varphi$, $\mathfrak{p}\varphi$, $\mathfrak{q}\varphi$ bezeichnet, so ist:]
\[
\begin{aligned}
\mathfrak{P}\psi\varpi&=e^{\frac12\pi\psi\psi}P\psi\varpi
\\[5pt] \mathfrak{p}\psi\varpi&=e^{\frac12\pi\psi\psi}p\psi\varpi\\[5pt]
\mathfrak{Q}\psi\varpi&=e^{\frac12\pi\psi\psi}Q\psi\varpi
\\[5pt] \mathfrak{q}\psi\varpi&=e^{\frac12\pi\psi\psi}q\psi\varpi
\end{aligned}
\]

\SourceLeaf{426}
\CurvaArticle{6}{[6.]}
Ex expressionibus supra allatis sequitur
\[
\begin{aligned}
\sin\operatorname{lemn}\varphi
&=\dfrac{\dfrac{\pi}{\varpi}(e^{\frac12\pi}-e^{-\frac12\pi})}
        {e^{\frac12\pi}-2s+e^{-\frac12\pi}}
 -\dfrac{\dfrac{\pi}{\varpi}(e^{\frac12\pi}-e^{-\frac12\pi})}
        {e^{\frac12\pi}+2s+e^{-\frac12\pi}}\\[5pt]
&\quad-\dfrac{\dfrac{\pi}{\varpi}(e^{\frac32\pi}-e^{-\frac32\pi})}
        {e^{\frac32\pi}-2s+e^{-\frac32\pi}}
 +\dfrac{\dfrac{\pi}{\varpi}(e^{\frac32\pi}-e^{-\frac32\pi})}
        {e^{\frac32\pi}+2s+e^{-\frac32\pi}}\\[5pt]
&\quad+\text{etc.}\\[5pt]
\cos\operatorname{lemn}\varphi&= 
\end{aligned}
\]
Hinc vero sequitur
\[
\begin{aligned}\sin\operatorname{lemn}\psi\varpi
&=\dfrac{\pi}{\varpi}\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\sin\psi\pi
\\[7pt]&\quad{}-\dfrac{\pi}{\varpi}\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3\psi\pi
+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\CurvaArticle{7}{[7.]}
\[
\begin{aligned}\log(1+\mu\cos\varphi)
&=2\Bigl\{\dfrac{\mu}{1+\surd(1-\mu\mu)}\cos\varphi
\\[7pt]&\quad{}-\Bigl(\dfrac{\mu}{1+\surd(1-\mu\mu)}\Bigr)^{2}\dfrac{\cos2\varphi}{2}
\\[7pt]&\quad{}+\Bigl(\dfrac{\mu}{1+\surd(1-\mu\mu)}\Bigr)^{3}\dfrac{\cos3\varphi}{3}\end{aligned}
\]
\[
\begin{aligned}
\log Q\psi\varpi&=-\dfrac12\log2+\dfrac1{12}\pi\\[5pt]
&\quad+\dfrac{2}{e^{\pi}-e^{-\pi}}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{2\pi}-e^{-2\pi}}\cos4\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{2}{e^{3\pi}-e^{-3\pi}}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\[
\begin{aligned}
\log P\psi\varpi&=\dfrac12\log2-\dfrac16\pi+\log\sin\psi\pi\\[5pt]
&\quad-\dfrac{2}{e^{2\pi}-1}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{4\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{6\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\[
\begin{aligned}
\log q\psi\varpi&=-\dfrac14\log2+\dfrac1{12}\pi\\[5pt]
&\quad-\dfrac{2}{e^{\pi}-e^{-\pi}}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{2\pi}-e^{-2\pi}}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{3\pi}-e^{-3\pi}}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\[
\begin{aligned}
\log p\psi\varpi&=\dfrac34\log2-\dfrac16\pi+\log\cos\psi\pi\\[5pt]
&\quad+\dfrac{2}{e^{2\pi}-1}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{4\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{2}{e^{6\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\[
\begin{aligned}
\log\sin\operatorname{lemn}\psi\varpi&=\log2-\dfrac14\pi+\log\sin\psi\pi\\[5pt]
&\quad-\dfrac{2}{e^{\pi}-1}\cos2\psi\pi
+\dfrac12\dfrac{2}{e^{2\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{3\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]

\SourceLeaf{427}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}l@{\quad}l}
\log Q\psi\pi={}&-&0.0847742372&7&\\[5pt]
&+&0.0865895371&57&\cos2\psi\pi\\[5pt]
&-&0.0018674144&52&\cos4\psi\pi\\[5pt]
&+&0.0000537996&86&\cos6\psi\pi\\[5pt]
&-&17436&71&\cos8\psi\pi\\[5pt]
&+&602&81&\cos10\psi\pi\\[5pt]
&-&21&71&\cos12\psi\pi\\[5pt]
&+&&81&\cos14\psi\pi\\[5pt]
&-&&\phantom{0}3&\cos16\psi\pi
\end{array}
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\;}l@{\quad}l}
\log P\psi\varpi={}&\multicolumn{4}{l}{\log\sin\psi\pi}\\[5pt]
&-&0.1770251853&2&\\[5pt]
&-&0.0037418731&98&\cos2\psi\pi\\[5pt]
&-&34873&54&\cos4\psi\pi\\[5pt]
&-&43&42&\cos6\psi\pi\\[5pt]
&-&&\phantom{0}6&\cos8\psi\pi
\end{array}
\]
\CurvaArticle{8}{[8.]}
\[
\begin{aligned}\sin\operatorname{lemn}\psi\varpi
&=\\[8pt]&\quad{}\surd\dfrac{4}{e^{\frac12\pi}}\, .\,
\dfrac{\sin\psi\pi-e^{-2\pi}\sin3\psi\pi+e^{-6\pi}\sin5\psi\pi-\mathord{.}\mathord{.}}
{1+2e^{-\pi}\cos2\psi\pi+2e^{-4\pi}\cos4\psi\pi-\mathord{.}\mathord{.}}\end{aligned}
\]
\[
\begin{aligned}P\psi\varpi&=2^{\frac34}\surd\dfrac{\pi}{\varpi}\, .\,
\\[7pt]&\quad{}\bigl\{e^{-\frac14\pi}\sin\psi\pi-e^{-\frac94\pi}\sin3\psi\pi
+e^{-\frac{25}{4}\pi}\sin5\psi\pi-\mathord{.}\mathord{.}\bigr\}\end{aligned}
\]
\[
\begin{aligned}Q\psi\varpi&=\dfrac{1}{2^{\frac14}}\surd\dfrac{\pi}{\varpi}\, .\,
\\[7pt]&\quad{}\bigl\{1+2e^{-\pi}\cos2\psi\pi+2e^{-4\pi}\cos4\psi\pi-\mathord{.}\mathord{.}\bigr\}\end{aligned}
\]
\[
\begin{aligned}
1-2e^{-\pi}+2e^{-4\pi}-2e^{-9\pi}+\mathord{.}\mathord{.}\mathord{.}\mathord{.}
&=\surd\dfrac{\varpi}{\pi}\\[5pt]
e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}{4}\pi}+\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}
&=\dfrac12\surd\dfrac{\varpi}{\pi}
\end{aligned}
\]
\[
\begin{aligned}
\surd\dfrac{\varpi}{\pi}&=0.9135791381\;5611682140\;724259\\[5pt]
2e^{-\frac14\pi}&=0.9118762555\;3199247353\;1842589456\;058838833\\[5pt]
2e^{-\frac94\pi}&=0.0017028766\;8561031607\;1704906\\[5pt]
2e^{-\frac{25}{4}\pi}&=.\,.\,.\,.\,.\,.\,.\,.\,.59\;3851399312\;9644497731\;18\\[5pt]
2e^{-\frac{49}{4}\pi}&=.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\;.\,.\,.\,.\,.\,.3867\;40505991
\end{aligned}
\]

\SourceLeaf{428}
\[
\begin{aligned}
2e^{-\pi}&=0.0864278365\ 2754449954\ 8835474343\ 4560225514\\[5pt]
2e^{-4\pi}&=0.0000069746\ 8471241799\ 0983550387\ 96535\\[5pt]
2e^{-9\pi}&=\text{. .......... .105109703 5201288}\\[5pt]
2e^{-16\pi}&=\text{. .......... .......... .295807}
\end{aligned}
\]
\CurvaArticle{9}{[9.]}
\[
\begin{aligned}\dfrac{1}{\sin\operatorname{lemn}\psi\varpi}
&=\dfrac{\pi}{\varpi}\biggl(\dfrac{1}{\sin\psi\pi}
-\dfrac{4}{e^{\pi}+1}\sin\psi\pi
\\[7pt]&\quad{}-\dfrac{4}{e^{3\pi}+1}\sin3\psi\pi
-\dfrac{4}{e^{5\pi}+1}\sin5\psi\pi-.\,.\biggr).\end{aligned}
\]
\[
\begin{aligned}
\dfrac{1}{P\psi\varpi}
&=\dfrac{\pi}{\varpi}\biggl[\dfrac{1}{\sin\psi\pi}
\\[7pt]&\quad{}-4(e^{-2\pi}-e^{-6\pi}+e^{-12\pi}-\mathord{.}\mathord{.}\mathord{.})\sin\psi\pi\\[5pt]
&-4(e^{-4\pi}-e^{-10\pi}+e^{-18\pi}-\mathord{.}\mathord{.}\mathord{.})\sin3\psi\pi\\[5pt]
&-4(e^{-6\pi}-e^{-14\pi}+e^{-24\pi}-\mathord{.}\mathord{.}\mathord{.})\sin5\psi\pi\\[5pt]
&-.\,.
\end{aligned}
\]
\CurvaArticle{10}{[10].}
\[
\begin{aligned}
\sin\operatorname{lemn}\psi\varpi&=\operatorname{tang}u\pi\\[5pt]
\pi\,\mathrm{d}u&=\varpi\cos\operatorname{lemn}\psi\varpi.\mathrm{d}\psi
\end{aligned}
\]
\[
\begin{aligned}\cos\operatorname{lemn}\psi\varpi
&=\dfrac{\pi}{\varpi}\biggl(
\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\cos\psi\pi
\\[7pt]&\quad{}+\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\cos3\psi\pi+\mathord{.}\mathord{.}\mathord{.}\biggr)\end{aligned}
\]
\[
\begin{aligned}u\pi&=\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\sin\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3\psi\pi+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
1+2p\cos\varphi+2pp\cos2\varphi+\mathord{.}\mathord{.}\mathord{.}
=\dfrac{\dfrac1p-p}{\dfrac1p+p-2\cos\varphi}
\]
\[
1-2p\cos\varphi+2pp\cos2\varphi-\mathord{.}\mathord{.}\mathord{.}
=\dfrac{\dfrac1p-p}{\dfrac1p+p+2\cos\varphi}
\]
\[
p\cos\varphi+p^3\cos3\varphi+\mathord{.}\mathord{.}\mathord{.}
=\dfrac{(\dfrac1p-p)\cos\varphi}{(\dfrac1p+p)^2-4\cos\varphi^2}
\]
\[
2p\sin\varphi+\dfrac23p^3\sin3\varphi+\mathord{.}\mathord{.}\mathord{.}
=\operatorname{arc\,tang}\dfrac{2\sin\varphi}{\dfrac1p-p}
\]
\[
\begin{aligned}\dfrac12u\pi
&=\operatorname{arc\,tang}\dfrac{2\sin\psi\pi}{e^{\frac12\pi}-e^{-\frac12\pi}}
\\[7pt]&\quad{}-\operatorname{arc\,tang}\dfrac{2\sin\psi\pi}{e^{\frac32\pi}-e^{-\frac32\pi}}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]

\SourceLeaf{429}
\CurvaArticle{11}{[11.]}
\[
\begin{aligned}
(P\psi\varpi)^2
&=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\cos\dfrac18\pi}
\\[6pt]&\quad{}(1+2e^{-2\pi}\cos4\psi\pi+2e^{-8\pi}\cos8\psi\pi+\mathord{.}\mathord{.}\mathord{.})\\[4pt]
&\quad-\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\sin\dfrac18\pi}
\\[7pt]&\quad{}(2e^{-\frac12\pi}\cos2\psi\pi+2e^{-\frac92\pi}\cos6\psi\pi
+2e^{-\frac{25}2\pi}\cos10\psi\pi+\mathord{.}\mathord{.}\mathord{.})
\end{aligned}
\]
\[
\begin{aligned}
(Q\psi\varpi)^2
&=2^{\frac34}\cos\dfrac18\pi.\surd\dfrac\pi\varpi.
(1+2e^{-2\pi}\cos4\psi\pi+\mathord{.}\mathord{.}\mathord{.}\\[5pt]
&\quad+2^{\frac34}\sin\dfrac18\pi.\surd\dfrac\pi\varpi.
(2e^{-\frac12\pi}\cos2\psi\pi+\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\[
A=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac72}\cos\dfrac18\pi},
\qquad
B=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\sin\dfrac18\pi}
\]
\[
\begin{aligned}
0.3522376226\ 6118372314&=A\\[5pt]
0.3535519576\ 3585935635&=2Be^{-\frac12\pi}\\[5pt]
0.0013155679\ 2352259042&=2Ae^{-2\pi}\\[5pt]
0.0000012329\ 5741446398&=2Be^{-\frac92\pi}\\[5pt]
\text{. .......... 0856752170}&=2Ae^{-8\pi}\\[5pt]
\text{. .......... ......1494}&=2Be^{-\frac{25}2\pi}
\end{aligned}
\]
\CurvaArticle{12}{[12.]}
\begin{center}Variae Summationes serierum absconditae.\end{center}
\[
\begin{aligned}1^{0}\quad&
\biggl[\dfrac{2}{e^\pi+e^{-\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{2\pi}+e^{-2\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{3\pi}+e^{-3\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac{\varpi\varpi}{\pi\pi}-\dfrac{1}{2\pi}-\dfrac12\end{aligned}
\]
\[
\begin{aligned}2^{0}\quad&
\biggl[\dfrac{2}{e^{\frac12\pi}-e^{-\frac12\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac32\pi}-e^{-\frac32\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac52\pi}-e^{-\frac52\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac{\varpi\varpi}{\pi\pi}-\dfrac{1}{2\pi}\end{aligned}
\]
\[
\begin{aligned}3^{0}\quad&
\biggl[\dfrac{2}{e^\pi-e^{-\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{2\pi}-e^{-2\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{3\pi}-e^{-3\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac16-\dfrac{1}{2\pi}\end{aligned}
\]
\[
\begin{aligned}4^{0}\quad&
\biggl[\dfrac{2}{e^{\frac12\pi}+e^{-\frac12\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac32\pi}+e^{-\frac32\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac52\pi}+e^{-\frac52\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac{1}{2\pi}\end{aligned}
\]
\[
\begin{aligned}5^{0}\quad&
\dfrac{2}{e^{\frac12\pi}+e^{-\frac12\pi}}
+\dfrac{2}{e^{\frac32\pi}+e^{-\frac32\pi}}+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac\varpi\pi\end{aligned}
\]
\nopagebreak[4]
\[
\begin{aligned}6^{0}\quad&\end{aligned}
\]

\SourceLeaf{430}
\CurvaArticle{13}{[13.]}
\begin{center}\textit{Rechnungen zur Lemniscata gehörig.}\end{center}
\[
\begin{aligned}
\{(\sin\operatorname{lemn}\dfrac25\varpi)^2
+(\sin\operatorname{lemn}\dfrac45\varpi)^2\}^2&=14\surd5-30\\[5pt]
\{(\sin\operatorname{lemn}\dfrac25\varpi)^2
-(\sin\operatorname{lemn}\dfrac45\varpi)^2\}^2&=10\surd5-22
\end{aligned}
\]
\[
\begin{gathered}
\dfrac12(\sin\operatorname{lemn}\dfrac25\varpi)^4
+\dfrac12(\sin\operatorname{lemn}\dfrac45\varpi)^4
\\[5pt]=6\surd5-13\\[5pt]
=0.4164078649\ 9873817845\ 5042012387\ 65741
\end{gathered}
\]
\[
\begin{gathered}
\{\dfrac12(\sin\operatorname{lemn}\dfrac25\varpi)^4
-\dfrac12(\sin\operatorname{lemn}\dfrac45\varpi)^4\}^4
\\[5pt]=340-152\surd5\\[5pt]
=0.1176674200\ 3196614580\ 5602352846\ 01228
\end{gathered}
\]
\noindent daraus Radix
\[
0.3430268503\ 0761971797\ 7310507555\ 85731
\]
\noindent also
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac45\varpi)^4
&=\\[5pt]&\quad{}0.0733810146\ 9111846047\ 7731504831\ 80010\end{aligned}
\]
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac25\varpi)^4
&=\\[5pt]&\quad{}0.7594347153\ 0635789643\ 2352519943\ 51472\end{aligned}
\]
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac45\varpi)^2
&=\\[5pt]&\quad{}0.2708893033\ 8999814497\ 30710\end{aligned}
\]
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac25\varpi)^2
&=\\[5pt]&\quad{}0.8714555153\ 9155336074\ 646029\end{aligned}
\]
\[
\begin{aligned}
Q\dfrac1{10}\varpi
&={}^{5}\!\surd(\dfrac34\cos\dfrac1{10}\pi+\dfrac14\sin\dfrac1{10}\pi)\\[5pt]
Q\dfrac2{10}\varpi
&={}^{5}\!\surd(\dfrac34\cos\dfrac1{10}\pi-\dfrac14\sin\dfrac1{10}\pi)
\end{aligned}
\]
\CurvaArticle{14}{[14.]}
\begin{center}\textit{Lemniscatische Function.}\end{center}
\[
\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}=\varphi,
\qquad
\int\dfrac{\mathrm{d}X}{\surd(1-X^4)}=\Phi
\]
\[
\begin{array}{rcccc}
\text{Es verhalte sich}&1&x&\surd(1-xx)&\surd(1+xx)\\[5pt]
\text{wie}&p&q&r&s\\[7pt]
\text{und}&1&X&\surd(1-XX)&\surd(1+XX)\\[5pt]
\text{wie}&P&Q&R&S\quad.
\end{array}
\]
\noindent so verhalten sich die $\varphi+\Phi$ entsprechenden Grössen

\SourceLeaf{431}
\begingroup\small\setlength{\arraycolsep}{4pt}\[
\begin{array}{@{}ll|l|l|l@{}}
\text{wie}&ppPP+qqQQ&pqRS+rsPQ&prPR-qsQS&psPS+qrQR\\
\text{oder}&pqRS-rsPQ&qqPP-ppQQ&qrPS-psQR&qsPR-prQS\\
\text{oder}&prPR+qsQS&qrPS+psQR&ppRR-qqSS&2pqPQ+rsRS\\
&&&=rrPP-ssQQ&\\
\text{oder}&psPS-qrQR&qsRR+prQS&rsRS-2pqPQ&ssPP+rrQQ\\
&&&&=ppSS+qqRR
\end{array}
\]\endgroup
\noindent Es sei
\[
\begin{aligned}
\sin\operatorname{lemn}X&=x\\[5pt]
\sin\operatorname{lemn}Y&=y\\[5pt]
\sin\operatorname{lemn}Z&=z
\end{aligned}
\]
\noindent und $X,\ Y,\ Z$ so von einander abhängig, dass
\[
X+Y+Z=0
\]
\noindent Man setze
\[
\int xx\,\mathrm{d}X=FX
\]
\noindent und
\[
FX+FY+FZ=u
\]
\noindent Aus früher vorgekommenen Formeln folgt
\[
\begin{aligned}
xx-zz&=yz\surd(1-x^4)-xy\surd(1-z^4)\\[5pt]
yy-zz&=xz\surd(1-y^4)-xy\surd(1-z^4)\\[5pt]
xx-yy&=yz\surd(1-x^4)-xz\surd(1-y^4)
\end{aligned}
\]
\noindent Aus
\[
\begin{aligned}
\mathrm{d}u&=\dfrac{xx\,\mathrm{d}x}{\surd(1-x^4)}
+\dfrac{yy\,\mathrm{d}y}{\surd(1-y^4)}
+\dfrac{zz\,\mathrm{d}z}{\surd(1-z^4)}\\[5pt]
0&=\dfrac{\mathrm{d}x}{\surd(1-x^4)}
+\dfrac{\mathrm{d}y}{\surd(1-y^4)}
+\dfrac{\mathrm{d}z}{\surd(1-z^4)}
\end{aligned}
\]
\noindent folgt
\[
\begin{aligned}
\mathrm{d}u&=(yy-xx)\dfrac{\mathrm{d}y}{\surd(1-y^4)}
+(zz-xx)\dfrac{\mathrm{d}z}{\surd(1-z^4)}\\[5pt]
&=xz\,\mathrm{d}y+xy\,\mathrm{d}z-yz.\surd(1-x^4).
\\[7pt]&\quad{}\biggl[\dfrac{\mathrm{d}y}{\surd(1-y^4)}+\dfrac{\mathrm{d}z}{\surd(1-z^4)}\biggr]\\[5pt]
&=xz\,\mathrm{d}y+xy\,\mathrm{d}z+yz\,\mathrm{d}x=\mathrm{d}.xyz
\end{aligned}
\]

\SourceLeaf{432}

also
\[
u=xyz
\]
Es ist folglich
\[
\begin{aligned}F(a+b)&=Fa+Fb\\[7pt]&\quad{}-\sin\operatorname{lemn}a.\sin\operatorname{lemn}b.\sin\operatorname{lemn}(a+b)\end{aligned}
\]
Setzt man
\[
Fa-\frac{a}{90^{0}}F90^{0}=Ga
\]
so ist
\[
\begin{aligned}G(a+b)&=Ga+Gb\\[7pt]&\quad{}-\sin\operatorname{lemn}a.\sin\operatorname{lemn}b.\sin\operatorname{lemn}(a+b)\end{aligned}
\]
\[
Ga=\frac{\mathrm dQa}{Qa.\mathrm da}
\]

\CurvaArticle{15}{[15.]}
\[
\begin{aligned}\frac{\varpi}{\pi}&=\Bigl\{1+\Bigl(\frac12\Bigr)^2.\frac12+
\Bigl(\frac{1.3}{2.4}\Bigr)^2.\frac14+
\\[7pt]&\quad{}\Bigl(\frac{1.3.5}{2.4.6}\Bigr)^2\frac18+..\Bigr\}\surd {\frac12}\end{aligned}
\]
\[
\begin{aligned}\frac{\varpi}{\pi}&=\Bigl(1+\frac{1.3}{4.4}.\frac19+
\frac{1.3.5.7}{4.4.8.8}.\frac1{81}+
\\[7pt]&\quad{}\frac{1.3.5.7.9.11}{4.4.8.8.12.12}.\frac1{729}+..\Bigr)\surd {\frac23}\end{aligned}
\]
\[
\begin{aligned}\frac{\varpi}{\pi}-\frac2{\varpi}&=\Bigl(\frac14.\frac13+\frac{1.3.5}{4.4.8}.\frac1{27}+
\\[7pt]&\quad{}\frac{1.3.5.7.9}{4.4.8.8.12}.\frac1{243}+
\frac{1.3.5.7.9.11.13}{4.4.8.8.12.12.16}.\frac1{2187}+..\Bigr)\surd {\frac23}\end{aligned}
\]

\CurvaArticle{16}{[16.]}
Ponendo
\[
\frac1{\mathrm M(1,\cos\varphi)}=N+a\cos2\varphi+b\cos4\varphi+\ .\ .\ .
\]
erit
\begingroup\small\[
\begin{array}{rl@{\hspace{12pt}}rl}
N&=1.393203&-\frac1\pi\log(1-\cos2\varphi)&=+0.220635\\
a&=0.581803&&+0.636620\cos2\varphi\\
b&=0.309601&&+0.318310\cos4\varphi\\
c&=0.209449&&+0.212207\cos6\varphi\\
d&=0.157960&&+0.159155\cos8\varphi\\
e&=0.126704.&&+0.127324\cos10\varphi
\end{array}
\]\endgroup

\SourceLeaf{433}

\[
N=\left(\frac{3.3.7.7.11.11.15}{2.4.6.8.10.12.14}\ .\ .\ .\right)^2
=2\frac{\varpi\varpi}{\pi\pi}
\]
\[
a=\frac12\left(\frac{5.5}{4.6}.\frac{9.9}{8.10}.\frac{13.13}{12.14}\ .\ .\ .\right)^2
=\frac4{\varpi\varpi}
\]
\[
b=\frac29N
\]
\[
\frac{\varpi}{\surd 8}=\frac{4.6.8.10.12.14}{5.5.9.9.13.13}\ .\ .\ .
\]
\[
\frac{\varpi}{2}=\frac32.\frac45.\frac76.\frac89.\frac{11}{10}.\frac{12}{13}\ .\ .\ .
\]

\CurvaArticle{17}{[17.]}
\[
\begin{aligned}
&1+\Bigl(\frac12\Bigr)^3x^4+\Bigl(\frac12.\frac34\Bigr)^3x^8+
\\[7pt]&\quad{}\Bigl(\frac12.\frac34.\frac56\Bigr)^3x^{12}+\ .\ .\ .\\[5pt]
&=\Bigl\{1+\Bigl(\frac14\Bigr)^2x^4+\Bigl(\frac14.\frac58\Bigr)^2x^8+
\\[7pt]&\quad{}\Bigl(\frac14.\frac58.\frac9{12}\Bigr)^2x^{12}+\ .\ .\Bigr\}^2
\end{aligned}
\]
\textit{Demonstratio.} Ponatur
\[
1+\left(\frac14\right)^2x^4+\left(\frac14.\frac58\right)^2x^8+\ .\ .\ .=t
\]
eritque, posito
\[
x(x^4-1)\frac{\mathrm{dd}t}{\mathrm dx^2}-(3x^4-1)\frac{\mathrm dt}{\mathrm dx}+x^3t=R,\quad R=0
\]
Hinc etiam
\[
\begin{aligned}&0=x\frac{\mathrm dR}{\mathrm dx}+R;\\[7pt]&\text{nec non}\quad
0=2xt\frac{\mathrm dR}{\mathrm dx}+2\left(t+3x\frac{\mathrm dt}{\mathrm dx}\right)R\end{aligned}
\]
unde fit, evolutione facta
\[
\begin{aligned}
0={}&xx(x^4-1)\left(2t\frac{\mathrm d^3t}{\mathrm dx^3}+6\frac{\mathrm dt}{\mathrm dx}\frac{\mathrm{dd}t}{\mathrm dx^2}\right)
\\[7pt]&\quad{}+3x(3x^4-1)\left(2t\frac{\mathrm{dd}t}{\mathrm dx^2}+2\frac{\mathrm dt}{\mathrm dx}\frac{\mathrm dt}{\mathrm dx}\right)\\[5pt]
&+(19x^4-1)2t\frac{\mathrm dt}{\mathrm dx}+8x^3tt
\end{aligned}
\]
sive ponendo $tt=u$
\[
\begin{aligned}0&=xx(x^4-1)\frac{\mathrm d^3u}{\mathrm dx^3}+3x(3x^4-1)\frac{\mathrm{dd}u}{\mathrm dx^2}
\\[7pt]&\quad{}+(19x^4-1)\frac{\mathrm du}{\mathrm dx}+8x^3u\end{aligned}
\]
cui aequationi invenitur respondere
\[
u=1+\left(\frac12\right)^3x^4+\left(\frac{1.3}{2.4}\right)^3x^8+\ .\ .
\]

\SourceLeaf{434}

Iam quum
\[
t=\frac{\surd 8}{\pi}\int\frac{\mathrm dz}{{}^{4}\!\surd{(1-z^4)(1-x^4z^4)}}
\]
$z=0$ usque ad $z=1$, fit, pro $x=1$,
\[
t=\frac{\surd 8}{\pi}.\frac{\varpi}{2}=\frac{\varpi}{\pi}\surd 2
\]
adeoque
\[
1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+
\left(\frac{1.3.5}{2.4.6}\right)^3+\ .\ .\ .=2\frac{\varpi\varpi}{\pi\pi}
\]
\begin{center}\textit{Idem alio modo}\end{center}
Valor seriei
\[
1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+
\left(\frac{1.3.5}{2.4.6}\right)^3+\ .\ .
\]
fit
\[
=\frac4{\pi\pi}\iint\frac{\mathrm d\varphi\,\mathrm d\psi}{\surd {(1-\cos\varphi^2\cos\psi^2)}}
\]
a $\varphi=0$ usque ad $\varphi=90^{0}$ et a $\psi=0$ usque ad $\psi=90^{0}$.
Faciendo itaque $\cos\varphi\cos\psi=\cos\upsilon$, idem valor fit
\[
=\frac4{\pi\pi}\iint\frac{\mathrm d\varphi\,\mathrm d\upsilon}{\surd {(\cos\varphi^2-\cos\upsilon^2)}}
\]
et quidem ab $\upsilon=0$ usque ad $\upsilon=90^{0}$ et a $\varphi=0$ usque ad $\varphi=\upsilon$.
Denique statuendo $\varphi+\upsilon=f$, $\upsilon-\varphi=g$, erit expressio nostra
\[
=\frac2{\pi\pi}\iint\frac{\mathrm df.\mathrm dg}{\surd {\sin f\sin g}}
\]
ab $g=0$ usque ad $g=90^{0}$ et a $f=g$ usque ad $f=180^{0}-g$.
Sed haud difficulter probatur integrale eundem valorem nancisci, si sumatur
ab $f=0$ usque ad $f=90^{0}$ et a $g=0$ usque ad $g=90^{0}$, unde ipsius valor deducitur
\[
=2\frac{\varpi\varpi}{\pi\pi}
\]
uti supra.

\SourceLeaf{435}

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[0]{Sammlung von Rechnungen}{orig-sammlung-rechnungen}\hypertarget{orig-sammlung-rechnungen}{}\zlabel{orig-sammlung-rechnungen}\centerline{[17.]}

\begin{center}\textit{Sammlung von Rechnungen,}\end{center}
vornehmlich solchen, bei denen von meinen Methoden, die Factoren grosser
Zahlen zu finden, und von den \textsc{Wolframschen} Logarithmentafeln Gebrauch gemacht
ist.

\begin{center}\textit{Erste Rechnung für $e^{-\pi}=A$}\end{center}

Durch eine vorläufige Näherung war schon bekannt, dass $A$ bis auf die
$14^{\mathrm{te}}$ Figur $0,0432139182\ 6377$ sei, folglich $11.10^{10}A$ sehr genau $4753531008$
$=128.243.152827$. Es fragte sich also, ob die Zahl $152827$ sich noch in einfache
Factoren zerlegen lasse.

Die Division mit kleinen Primzahlen gelang nicht; man musste also zu
künstlichen Methoden seine Zuflucht nehmen. Hier fand sich nun, indem man
die Zahl selbst sowohl als verschiedene ihrer Vielfache mit den nächsten Quadraten
verglich, unter andern, dass
\[
552^2\equiv950,\quad677^2\equiv152\quad\mathrm{mod.}\ 152827
\]
woraus man sogleich schloss, dass
\[
1104^2\equiv3800,\quad3385^2\equiv3800
\]
und mithin die Zahl $152827$ keine Primzahl sei, weil sonst die Quadrate zweier
Zahlen, die beide kleiner als die Hälfte von jener sind, unmöglich congruent
sein könnten (\textit{Disqu. Arr. art.}\quad.). Durch die in diesem Werke gelehrte Methode
(\textit{art.}\quad) fanden sich nun die Factoren der Zahl $152827$, nemlich $67.2281$.

Man war also gewiss, dass sich der hyperbolische Logarithme von
\[
N=128.243.67.2281.11^{-1}.10^{-10}
\]
aus den vorhandenen Tafeln bestimmen lasse und zugleich dass derselbe von dem
gegebenen Logarithmen, $-\pi$, nur in der $10^{\mathrm{ten}}$ Decimalstelle abweichen könne.
Die zu dieser Differenz gehörige Absolutzahl brauchte also blos berechnet und
mit $N$ multiplicirt zu werden, um $A$ zu erhalten,
\[
A=Ne^{\log11+10\log10-\log2281-\log2144-\log972-\pi}=Ne^\delta
\]

\SourceLeaf{436}

Durch die \textsc{Wolframsche} Tafel war:

[Zur Abkürzung $\delta-\log(1+2135.10^{-13})=\delta^{\prime}$,
$\delta^{\prime}-\log(1+1443.10^{-17})=\delta^{\prime\prime}$ gesetzt.]

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{rcrlllll}
10\log10&&&&&&&\\[5pt]
&=&\GaussIIITranscriptionDigits{23,0258509299}&\GaussIIITranscriptionDigits{4045684017}&\GaussIIITranscriptionDigits{9914546843}&\GaussIIITranscriptionDigits{6420760110}&\GaussIIITranscriptionDigits{14886288}&\\[5pt]
\log11&=&\GaussIIITranscriptionDigits{2,3978952727}&\GaussIIITranscriptionDigits{9837054406}&\GaussIIITranscriptionDigits{1943577965}&\GaussIIITranscriptionDigits{1292998217}&\GaussIIITranscriptionDigits{06853937}&\\[5pt]
&&\GaussIIITranscriptionDigits{25,4237462027}&\GaussIIITranscriptionDigits{3882738424}&\GaussIIITranscriptionDigits{1858124808}&\GaussIIITranscriptionDigits{7713758327}&\GaussIIITranscriptionDigits{21740225}&\\[5pt]
l.2281&=&\GaussIIITranscriptionDigits{7,7323692222}&\GaussIIITranscriptionDigits{8438803081}&\GaussIIITranscriptionDigits{0466064812}&\GaussIIITranscriptionDigits{2168095619}&\GaussIIITranscriptionDigits{53159812}&\\[5pt]
l.2144&=&\GaussIIITranscriptionDigits{7,6704285221}&\GaussIIITranscriptionDigits{9069260675}&\GaussIIITranscriptionDigits{6232603654}&\GaussIIITranscriptionDigits{6055909444}&\GaussIIITranscriptionDigits{33575023}&\\[5pt]
l.972&=&\GaussIIITranscriptionDigits{6,8793558044}&\GaussIIITranscriptionDigits{6043907581}&\GaussIIITranscriptionDigits{0690427528}&\GaussIIITranscriptionDigits{9816593884}&\GaussIIITranscriptionDigits{53057834}&\\[5pt]
\pi&=&\GaussIIITranscriptionDigits{3,1415926535}&\GaussIIITranscriptionDigits{8979323846}&\GaussIIITranscriptionDigits{2643383279}&\GaussIIITranscriptionDigits{5028841971}&\GaussIIITranscriptionDigits{69399375}&\\
\end{array}
\]\endgroup

Um sich von der Richtigkeit dieses Resultats durch eine zweite Rechnung
zu versichern, multiplicirte man die Zahl $A$ durch $599.10^8$, wodurch sich ergab
$2588513703,999957..$, so dass man also eine sehr leichte Rechnung übrig hatte,
wenn die Zahl $2588513704$ sich in Factoren kleiner als $10000$ zerlegen liess.
Nach angestelltem Versuch fand sich $2588513704=8.7.17.2719027$. Es kam
also darauf an, ob $2719027$ eine Primzahl sei. Man fand, dass $-1848$ gewiss
ein quadratischer Rest von $2719027$ sein müsse, wenn diese Zahl eine Primzahl
sei, und dass sie in diesem Fall \textit{einmal} unter der Form $3xx+616yy$ enthalten
sein müsse und umgekehrt, dass sie durch diese Form entweder gar nicht oder
\textit{mehr als einmal} müsse dargestellt werden können, wenn sie zusammengesetzt sei.
Allein die Exclusionsmethode lehrte, dass jene Zahl wirklich nur einmal unter
der Form $3xx+616yy$ enthalten sei, nemlich $2719027=3.197^2+616.65^2$,
\SourceLeaf{437}
woraus also mit Gewissheit folgte, dass $2719027$ eine Primzahl und folglich die
versuchte Methode diesmal nicht anwendbar sei.

Nach einigen andern vergeblichen Versuchen kam man endlich auf folgenden,
der besser gelang. Die Zahl $A$ multiplicirt mit $10^{14}$ gab $4321391826377,25$
und die Zahl $4321391826375$ zerfiel in die Factoren $125.81.13.32831087$. Dass
die Zahl $32831087$ keine Primzahl sei, folgte daraus, dass sie nicht unter der
Form $xx+190yy$ enthalten war; man wandte also die erste der in den \textit{Disqui. Arr.}
gelehrten Methoden darauf an, wodurch sich entdeckte, dass sie das Product
aus $373.8819$ sei.

\begin{center}\textit{Zweite Rechnung für $e^{-\pi}=A$}\end{center}

$59.10^9A$ fand sich sehr genau $=2549621178=54.13.3631939$. Die Zahl
$3631939$ zerfiel in die Factoren $1091.3329$ (welche aus
\[
3631939=40.232^2+19.279^2=40.300^2+19.41^2
\]
gefunden waren). Also
\[
\begin{aligned}59A&=702.1091.3329.10^{-9}\\[7pt]&\quad{}e^{9\log10+\log59-\log702-\log1091-\log3329-\pi}=Ne^\delta\end{aligned}
\]
Aus \textsc{Wolframs} Tafel fand sich [$\delta-\log(1-17157.10^{-14})=\delta^{\prime}$,
$\frac12\delta^{\prime}\delta^{\prime}+\frac16\delta^{\prime3}=\varepsilon$ gesetzt]
\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{rcrlllll}
C9l.10&=&\GaussIIITranscriptionDigits{21,2767341630}&\GaussIIITranscriptionDigits{5358884383}&\GaussIIITranscriptionDigits{8076907840}&\GaussIIITranscriptionDigits{7221315900}&\GaussIIITranscriptionDigits{86602341}&\\[5pt]
C.l.59&=&\GaussIIITranscriptionDigits{5,9224625560}&\GaussIIITranscriptionDigits{9428054938}&\GaussIIITranscriptionDigits{3949626280}&\GaussIIITranscriptionDigits{3023759366}&\GaussIIITranscriptionDigits{53210670}&\\[5pt]
l.702&=&\GaussIIITranscriptionDigits{6,5539334040}&\GaussIIITranscriptionDigits{2581111965}&\GaussIIITranscriptionDigits{6455273791}&\GaussIIITranscriptionDigits{0722868232}&\GaussIIITranscriptionDigits{39752589}&\\[5pt]
l.1091&=&\GaussIIITranscriptionDigits{6,9948499858}&\GaussIIITranscriptionDigits{3307081851}&\GaussIIITranscriptionDigits{1895817110}&\GaussIIITranscriptionDigits{3840806982}&\GaussIIITranscriptionDigits{08318537}&\\[5pt]
l.3329&=&\GaussIIITranscriptionDigits{8,1104272375}&\GaussIIITranscriptionDigits{7502494295}&\GaussIIITranscriptionDigits{2021653586}&\GaussIIITranscriptionDigits{1576658324}&\GaussIIITranscriptionDigits{67001597}&\\[5pt]
\pi&=&\GaussIIITranscriptionDigits{3,1415926535}&\GaussIIITranscriptionDigits{8979323846}&\GaussIIITranscriptionDigits{2643383279}&\GaussIIITranscriptionDigits{5028841971}&\GaussIIITranscriptionDigits{69399375}&\\[5pt]
-\delta&=&\GaussIIITranscriptionDigits{0,.........1}&\GaussIIITranscriptionDigits{7156951280}&\GaussIIITranscriptionDigits{5042661888}&\GaussIIITranscriptionDigits{1414250778}&\GaussIIITranscriptionDigits{24285109}&\\[5pt]
\delta^{\prime}&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.....48720}&\GaussIIITranscriptionDigits{9675470563}&\GaussIIITranscriptionDigits{5420349120}&\GaussIIITranscriptionDigits{2333831382}&\\
\end{array}
\]\endgroup

\SourceLeaf{438}

Zugleich kann man aus der Übereinstimmung beider Rechnungen schliessen,
dass die Logarithmen von $2,3,5,11,13,59,67,1091,2281,3329$ in der
\textsc{Wolframschen} Tafel bis auf die letzte Figur richtig sind.

\begin{center}\textit{Doppelte Berechnung von $e^{-\frac14\pi}=A$.}\end{center}
\begin{center}Erste Rechnung.\end{center}

Da man durch eine schon vorher angestellte Rechnung wusste, dass der
Werth von $A$ bis auf die letzte Zifer $=0,4559381277\ 6599$ sei, so war
$19.131.A$ oder $2489A=1134,8300000095$ oder $248900A$ sehr genau $=113483$.
Man fand $113483=283.401$ aus
\[
113483=311^2+58.17^2=79^2+58.43^2
\]
und hiemit
\[
\begin{aligned}2489A&=113483.10^{-2}.\\[7pt]&\quad{}e^{2\log10-\log283-\log401+\log2489-\frac14\pi}=Ne^\delta\end{aligned}
\]
Aus \textsc{Wolframs} Tafeln erhielt man

[wenn zur Abkürzung
\[
\delta-\log(1+8428.10^{-15})=\delta^{\prime}
\]
gesetzt wird]:
\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{rcrlllll}
\delta&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.842825208}&\GaussIIITranscriptionDigits{2107272461}&\GaussIIITranscriptionDigits{7421888198}&\GaussIIITranscriptionDigits{29069513}&\\[5pt]
\delta^{\prime}&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.....25208}&\GaussIIITranscriptionDigits{2142788053}&\GaussIIITranscriptionDigits{7419892695}&\GaussIIITranscriptionDigits{5615344103}&\\[5pt]
\frac12\delta^{\prime}\delta^{\prime}&=&&&&\GaussIIITranscriptionDigits{\phantom{0}317727033}&\GaussIIITranscriptionDigits{5630835760}&\\[5pt]
\frac12\delta^{\prime3}&=&&&&&\GaussIIITranscriptionDigits{\phantom{0000000}267}&\\[5pt]
e^{\delta^{\prime}}&=&\GaussIIITranscriptionDigits{1,..........}&\GaussIIITranscriptionDigits{.....25208}&\GaussIIITranscriptionDigits{2142788053}&\GaussIIITranscriptionDigits{7737619729}&\GaussIIITranscriptionDigits{1246180130}&\\[5pt]
e^\delta&=&\GaussIIITranscriptionDigits{1,..........}&\GaussIIITranscriptionDigits{.842825208}&\GaussIIITranscriptionDigits{2142790178}&\GaussIIITranscriptionDigits{3220163906}&\GaussIIITranscriptionDigits{2965706721}&\\[5pt]
2489A&&&&&&&\\[5pt]
&=&\GaussIIITranscriptionDigits{1134,8300000095}&\GaussIIITranscriptionDigits{6463331037}&\GaussIIITranscriptionDigits{8102578065}&\GaussIIITranscriptionDigits{2249279282}&\GaussIIITranscriptionDigits{5372958193}&\\[5pt]
A&=&\GaussIIITranscriptionDigits{0,4559381277}&\GaussIIITranscriptionDigits{6599623676}&\GaussIIITranscriptionDigits{5921294728}&\GaussIIITranscriptionDigits{0294194166}&\GaussIIITranscriptionDigits{04366}&
\end{array}
\]\endgroup

\SourceLeaf{439}

\begin{center}\emph{Zweite Rechnung für $e^{-\frac14\pi}=A$}\end{center}

$113A$ wurde gefunden $51{,}52100843755$. Die Zahl $515210084352$ zerfiel in die Factoren $27.131072.145583$.
Endlich erhielt man aus
\[
4.145583=437^2+163.49^2=763^2+163
\]
$145583=197.739$ mithin
\[
\begin{aligned}113A&=96^3.788.739.10^{-10}.\\[7pt]&\quad{}e^{10\log10+\log113-3\log96-\log788-\log739-\frac14\pi}=Ne^\delta\end{aligned}
\]
[und wenn $\delta-\log(1+4576.10^{-15})=\delta^{\prime}$ gesetzt wird]

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4575948387 & 0747214839 & 8399455217 & 14190720 & \\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,.\,.\,51612 & 8205796360 & 1919946163 & 4337976121 & \\[5pt]
+\tfrac12\delta^{\prime}\delta^{\prime} & 0{,} &  &  &  & 1331941624 & 0928492341 & \\[5pt]
1-e^{\delta^{\prime}} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,.\,.\,51612 & 8205796360 & 0588043539 & 3409483780 & \\[5pt]
e^\delta & 1{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4575978387 & 1794180021 & 9145023046 & 2961445343 & \\[5pt]
113A & 51{,} & 5210084375 & 5757475454 & 9106304267 & 3243940900 & 3220627240 & 5\\[5pt]
A & 0{,} & 4559381277 & 6599623676 & 5921294728 & 0294194166 & 0436523820 & \\[5pt]
\end{array}
\]\endgroup

\[
e^{-\frac14\pi}=0{,}4559382=3671.54.23.10^{-7}
\]

\begin{center}\emph{Dritte Rechnung für $e^{-\frac14\pi}=A$.}\end{center}

$455938128=144.3166237$ Die Divisoren der Zahl $3166237$ fand man, indem man die Periode der reducirten Form
$(1,1779,-1396)$ entwickelte, in welcher die Form $(-1897,530,1521)$ die sechste war. Hieraus
\[
\begin{aligned}(11+28.1779)^2\equiv1521&=39^2,\\[6pt]&\text{und }3166237=107.127.233\end{aligned}
\]
\[
\begin{aligned}A&=455938128.10^{-9}.\\[7pt]&\quad{}e^{9\log10-\frac14\pi-\log455938128}=Ne^\delta\end{aligned}
\]
[und $\delta-\log(1-513.10^{-12})=\delta^{\prime}$ gesetzt]:

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
-\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,5 & 1323578556 & 7221212746 & 8124092623 & 9185579000 & \\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,23578543 & 5636712701 & 8105102450 & 7737514264 & \\[5pt]
+\tfrac12\delta^{\prime}\delta^{\prime} &  &  &  & \phantom{00000}27797 & 3858291971 & 9406911797 & \\[5pt]
-\tfrac16\delta^{\prime3} &  &  &  &  & \phantom{00000000}21 & 8473957577 & \\[5pt]
1-e^{\delta^{\prime}} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,23578543 & 5636684904 & 4246810500 & 6804560044 & \\[5pt]
1-e^\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,5 & 1323578543 & 5515726975 & 9436016940 & 9818422176 & \\[5pt]
\end{array}
\]\endgroup

\par\Needspace{8\baselineskip}\SourceLeaf{440}

\begin{center}\emph{Berechnung von $e^{-\frac94\pi}=A$.}\end{center}

Durch Näherung war bereits gefunden $A=0{,}0008514383\ 42805$. Nun fand sich
$8514383436=4.9.13.19.307.3119$, mithin sehr genau
\[
A=4.9.13.19.307.3119.10^{-13}
\]
aus \textsc{Wolframs} Tafel
\[
13\log10-\log3119-\log1842-\log1482-\frac94\pi=\delta
\]
[und
\[
\begin{aligned}\delta-\log(1-9335.10^{-13})&=\delta^{\prime},\\[7pt]&
\delta^{\prime}-\log(1-285.10^{-16})=\delta^{\prime\prime}\end{aligned}
\]
gesetzt]:

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
-\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,9 & 3352850560 & 8342583868 & 5326823995 & 3184946898 & 8\\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,2850517 & 2631458732 & 9539039720 & 5781872612 & 0\\[5pt]
-\delta^{\prime\prime} & 0{,} &  & .\,.\,.\,.\,.\,.\,.\,517 & 2631458326 & 8289039720 & 5396053412 & 0\\[5pt]
\tfrac12\delta^{\prime\prime}\delta^{\prime\prime} & 0{,} &  &  &  & \phantom{0000}133780 & 5810183616 & 8\\[5pt]
1-e^{\delta^{\prime\prime}} & 0{,} &  & .\,.\,.\,.\,.\,.\,.\,517 & 2631458326 & 8288905939 & 9585869795 & 2\\[5pt]
1-e^{\delta^{\prime}} & 0{,} &  & .\,.\,.\,2850517 & 2631458326 & 6814705974 & 3354407457 & 0\\[5pt]
1-e^\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,9 & 3352850517 & 2604848748 & 0300042494 & 7639127186 & 6\\[5pt]
A & 0{,} & 0008514383 & 4280515803 & 5852453295 & 4846487994 & 1872486024 & \\[5pt]
\multicolumn{2}{c}{}&\multicolumn{6}{r}{8176915}\\[5pt]
\end{array}
\]\endgroup

\[
e^{-\frac94\pi}\quad\text{satis exacte}\quad=4.11.13.29.3593.7^{-1}.10^{-10}
\]

\begin{center}\emph{Ecce iam computatum pro $e^{\frac12\pi}$.}\end{center}

Per logarithmos brigg. invenimus praeter propter $e^{\frac12\pi}=4{,}810484$.
Est vero $48104847=2293.37.7.81$ et
\[
\begin{gathered}
-\log81.259.2293+7\log10+\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,15214\ 7666454820\ 0537824776\ 3190\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,15214\ 7550690316\ 7468363738\ 6798\\[5pt]
e^{\frac12\pi}=4{,}8104773809\ 6535165547\ 3044648993\ 1536
\end{gathered}
\]

\par\Needspace{8\baselineskip}\SourceLeaf{441}

\begin{center}\emph{Computus secundus pro $e^{\frac12\pi}$.}\end{center}

Invenimus $48104773808=195497.13^3.7.16$ superest itaque ut utrum sit $195497$ numerus non primus investigetur.
Tentamus itaque aequationem
\[
195497=16xx+\square
\]
Lim $x=111$, Excl. valores $x=\text{---\ ---\ ---}$
\[
\begin{aligned}
195497&=44^2+193561=76^2+189721\\[6pt]&=356^2+68761=364^2+63001\\[5pt]
&=364^2+251^2\quad\text{quare }195497\text{ est prim.}
\end{aligned}
\]
\[
\frac{26905}{5593}=3+\tfrac47+\tfrac{16}{17}+\tfrac{14}{47}=4{,}8104773824\ 4\ .\ .
\]
\[
\begin{gathered}
\log\frac{7.799}{5.5381}+\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,3\ 0703542806\ 9410475204\ 9155\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,3\ 0703542802\ 2275098164\ 7660
\end{gathered}
\]

\begin{center}\emph{Computus pro $e^{-\frac12\pi}$}\end{center}

\[
\begin{aligned}e^{-\frac12\pi}\quad\text{praeter propter}&=0{,}20787957\\[6pt]&=7151.19.17.9.10^{-8}\end{aligned}
\]
\[
\begin{gathered}
-\log51.57.7151+8\log10-\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,305\ 5019697961\ 8740193606\ 8277\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,.\,.\,305\ 5019651296\ 1477199011\ 4138
\end{gathered}
\]
Investigatio divisorum numeri $2078795763=99.20997937{,}005$
\begin{center}---\quad---\quad---\end{center}
\[
20997937=1848.34^2+4343^2\quad\text{numerus primus}
\]

\begin{center}\emph{Computus secundus pro $e^{-\frac12\pi}$}\end{center}

\[
11.e^{-\frac12\pi}=2{,}286675339858378
\]
\[
228667536=81.16.176441
\]
\[
176441=880xx+yy=73.2417
\]
\[
\begin{gathered}
\log\frac{11}{144.657.2417}+8\log10-\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,.\,88\ 0825474705\ 3269478285\ 7110
\end{gathered}
\]
\par\nobreak\medskip\centerline{\rule{.44\linewidth}{.3pt}}

\clearpage\selectlanguage{english}\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSSCENDENTEN. I.}\pdfbookmark[0]{Varia imprimis de integrali}{orig-transscendentes-i}\hypertarget{orig-transscendentes-i}{}\zlabel{orig-transscendentes-i}\SourceLeaf{442}
\begin{center}
[I.]\par\medskip
\textbf{VARIA IMPRIMIS DE INTEGRALI}
\[
\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}
\]
\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}
\end{center}
\[
\begin{gathered}\mu=\operatorname{tang}v,\\[7pt]
\frac{\pi}{\mathrm{M}\surd(1+\mu\mu)}
=\frac{\pi\cos v}{\mathrm{M}\cos v}=\varpi,\\[7pt]
\frac{\pi}{\mu\mathrm{M}\surd(1+\frac{1}{\mu\mu})}
=\frac{\pi\cos v}{\mathrm{M}\sin v}=\varpi^{\prime}\end{gathered}
\]
\[
\begin{gathered}S\psi\varpi=\frac{\pi}{\mu\varpi}
\Bigl[
\frac{4\sin\psi\pi}{e^{\frac12\frac{\varpi^{\prime}}{\varpi}\pi}+e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}-\frac{4\sin3\psi\pi}{e^{\frac32\frac{\varpi^{\prime}}{\varpi}\pi}+e^{-\frac32\frac{\varpi^{\prime}}{\varpi}\pi}}
+ .\,.
\Bigr]=\frac{T\psi\varpi}{W\psi\varpi}\end{gathered}
\]
\[
\begin{gathered}W\psi\varpi=\surd\mathrm{M}\cos v\,.
\Bigl[1+e^{-\frac{\varpi^{\prime}}{\varpi}\pi}\,2\cos2\psi\pi
\\[7pt]\quad{}+e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}\,2\cos4\psi\pi+ .\,.\Bigr]\end{gathered}
\]
\[
\begin{gathered}
T\psi\varpi=\surd\operatorname{cotg}v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[e^{-\frac14\frac{\varpi^{\prime}}{\varpi}\pi}\,2\sin\psi\pi
\\[7pt]\quad{}-e^{-\frac94\frac{\varpi^{\prime}}{\varpi}\pi}\,2\sin3\psi\pi+ .\,.\Bigr]
\\[7pt]
T\tfrac12\varpi=\surd\cos v
\end{gathered}
\]
\[
\left[\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}
=\varphi=\psi\varpi,\qquad S\varphi=\sin u\right]
\]
\[
\begin{gathered}(S\psi\varpi)^{2}=A+2B\Bigl[
\frac{\cos2\psi\pi}{e^{\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}-\frac{2\cos4\psi\pi}{e^{2\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}+\frac{3\cos6\psi\pi}{e^{3\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-3\frac{\varpi^{\prime}}{\varpi}\pi}}
- .\,.\Bigr]\end{gathered}
\]
\[
\begin{gathered}\text{Terminus constans}\quad
\\[7pt]\quad{}(S\varphi)^{2}=\frac{8\pi\pi}{\mu\mu\varpi\varpi}\,.
\frac{e^{-\frac{\varpi^{\prime}}{\varpi}\pi}+4e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+9e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+ .\,.}
{1+2e^{-\frac{\varpi^{\prime}}{\varpi}\pi}+2e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+ .\,.}\end{gathered}
\]

\SourceLeaf{443}
\noindent Problema.\quad Summare seriem
\[
\begin{gathered}\Bigl[\frac{1}{x+\frac1x}\Bigr]^{2}
+\Bigl[\frac{1}{x^{3}+\frac1{x^{3}}}\Bigr]^{2}
+\Bigl[\frac{1}{x^{5}+\frac1{x^{5}}}\Bigr]^{2}+ .\,.
\\[7pt]\quad{}=\frac{\frac1{xx}+\frac4{x^{8}}+\frac9{x^{18}}+\frac{16}{x^{32}}+ .\,.}
{1+\frac2{xx}+\frac2{x^{8}}+\frac2{x^{18}}+ .\,.}\end{gathered}
\]
\[
\begin{gathered}
(T\psi\varpi)^{2}
=\frac{\cos v\surd\mathrm{M}\cos v}{2\cos\frac12v}
\\[7pt]\quad{}\Bigl[1+2e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\cos4\psi\pi
+2e^{-8\frac{\varpi^{\prime}}{\varpi}\pi}\cos8\psi\pi+ .\,.\Bigr]
\\[7pt]
\quad-\frac{\cos v\surd\mathrm{M}\cos v}{2\sin\frac12v}
\\[7pt]\quad{}\Bigl[2e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}\cos2\psi\pi
+2e^{-\frac92\frac{\varpi^{\prime}\pi}{\varpi}}\cos6\psi\pi+ .\,.\Bigr]
\end{gathered}
\]
\[
\begin{gathered}
(W\psi\varpi)^{2}
=\cos\tfrac12v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[1+2e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\cos4\psi\pi
+2e^{-8\frac{\varpi^{\prime}}{\varpi}\pi}\cos8\psi\pi+ .\,.\Bigr]
\\[7pt]
\quad+\sin\tfrac12v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[2e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}\cos2\psi\pi
+2e^{-\frac92\frac{\varpi^{\prime}}{\varpi}\pi}\cos6\psi\pi+ .\,.\Bigr]
\end{gathered}
\]
\[
\begin{gathered}
T(\tfrac12\varpi-\varphi)^{2}=\cos v\,.(W\varphi^{2}-T\varphi^{2})
\\[7pt]
W(\tfrac12\varpi-\varphi)^{2}=\frac1{\cos v}\,.(\sin v^{2}\,T\varphi^{2}+\cos v^{2}\,W\varphi^{2})
\end{gathered}
\]
\[
\begin{gathered}T\psi\varpi\,.W(\tfrac12-\psi)\varpi
\\[7pt]\quad{}=\frac{\surd2\cos v\,.\surd\mathrm{M}\cos v}{{}^{4}\!\surd\sin v}
\\[7pt]\quad{}\Bigl[e^{-\frac{\varpi^{\prime}\pi}{8\varpi}}\sin\psi\pi
-e^{-\frac{9\varpi^{\prime}\pi}{8\varpi}}\sin3\psi\pi
+e^{-\frac{25\varpi^{\prime}\pi}{8\varpi}}\sin5\psi\pi- .\,.\Bigr]\end{gathered}
\]
\noindent Si
\[
\begin{gathered}(1+\alpha x)(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})(1+\tfrac{x^{5}}{\alpha})\ .\,.\,.=k\end{gathered}
\]
\noindent supponitur producere
\[
.\,.+\frac{R}{\alpha\alpha}+\frac{Q}{\alpha}+P+Q\alpha+R\alpha\alpha+ .\,.
\]
\noindent producet
\[
\begin{gathered}(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac1{\alpha x})(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})\ .\,.\,.
\\[7pt]\quad{}=k\,.\frac{1+\frac1{\alpha x}}{1+\alpha x}\end{gathered}
\]
\[
\begin{gathered}
.\,.\,.+\frac{R}{x^{4}}\frac1{\alpha\alpha}
+\frac{Q}{xx}\frac1\alpha+P+Qxx\alpha+Rx^{4}\alpha\alpha+ .\,.
\\[7pt]
=.\,.\,.+\frac{Q}{x}\frac1{\alpha\alpha}+\frac{P}{x}\frac1\alpha
+\frac{Q}{x}+\frac{R}{x}\alpha+\frac{S}{x}\alpha\alpha+ .\,.
\end{gathered}
\]
\[
\begin{gathered}
(1+\alpha x)(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})(1+\tfrac{x^{5}}{\alpha})\ .\,.\,.
\\[7pt]
=P\{1+x(\alpha+\tfrac1\alpha)
+x^{4}(\alpha\alpha+\tfrac1{\alpha\alpha})
+x^{9}(\alpha^{3}+\tfrac1{\alpha^{3}})+ .\,.\}
\end{gathered}
\]

\SourceLeaf{444}
\noindent Si ex quadrato prodit
\[
.\,.+\frac{Q}{\alpha}+P+Q\alpha+ .\,.\,.
\]
\noindent erit
\[
\begin{gathered}
.\,.\,.+\frac{R}{x^{4}}\frac1{\alpha\alpha}+\frac{Q}{xx}\frac1\alpha
+P+Qxx\alpha+Rx^{4}\alpha\alpha+ .\,.\,.
\\[7pt]
=.\,.\,.+\frac{P}{xx}\frac1{\alpha\alpha}+\frac{Q}{xx}\frac1\alpha
+\frac{R}{xx}+\frac{S}{xx}\alpha+\frac{T}{xx}\alpha\alpha+ .\,.\,.
\end{gathered}
\]
\[
\begin{gathered}
(1+\alpha x)^{2}(1+\alpha x^{3})^{2}(1+\alpha x^{5})^{2}\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})^{2}(1+\tfrac{x^{3}}{\alpha})^{2}(1+\tfrac{x^{5}}{\alpha})^{2}\ .\,.\,.
\\[7pt]
=P\{1+xx(\alpha\alpha+\tfrac1{\alpha\alpha})
+x^{8}(\alpha^{4}+\tfrac1{\alpha^{4}})
+x^{18}(\alpha^{6}+\tfrac1{\alpha^{6}})+ .\,.\}
\\[7pt]
\quad+Q\{(\alpha+\tfrac1\alpha)
+x^{4}(\alpha^{3}+\tfrac1{\alpha^{3}})
+x^{12}(\alpha^{5}+\tfrac1{\alpha^{5}})
+x^{24}(\alpha^{7}+\tfrac1{\alpha^{7}})+ .\,.\}
\end{gathered}
\]
\[
\begin{gathered}
T\varphi=0,\quad \varphi=k\varpi+l\varpi^{\prime}\surd-1
\\[7pt]
W\varphi=0, \varphi=(k+\tfrac12)\varpi+(l+\tfrac12)\varpi^{\prime}\surd-1
\end{gathered}
\]
\[
\begin{gathered}T\psi\varpi=\frac{\varpi}{\pi}\sin\psi\pi
\\[7pt]\quad{}\Bigl[1+\frac{4\sin\psi\pi^{2}}
{\Bigl[e^{\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-\frac{\varpi^{\prime}}{\varpi}\pi}\Bigr]^{2}}\Bigr]
\\[7pt]\quad{}\Bigl[1+\frac{4\sin\psi\pi^{2}}
{\Bigl[e^{2\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\Bigr]^{2}}\Bigr]\ .\,.\,.\end{gathered}
\]
\[
x=e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi};\qquad
\alpha=\cos\psi\pi+\varepsilon\sin\psi\pi
\]
\[
\begin{gathered}T\psi\varpi=\frac{\varpi}{\pi}\sin\psi\pi\,.
\frac{\begin{gathered}(1-x^{4}\alpha^{2})(1-x^{8}\alpha^{2})(1-x^{12}\alpha^{2})\ .\,.\,.
\\[5pt](1-\frac{x^{4}}{\alpha^{2}})(1-\frac{x^{8}}{\alpha^{2}})(1-\frac{x^{12}}{\alpha^{2}})\ .\,.\,.\end{gathered}}
{(1-x^{4})^{2}(1-x^{8})^{2}(1-x^{12})^{2}\ .\,.\,.}\end{gathered}
\]
\[
\begin{gathered}W\psi\varpi=
\frac{\begin{gathered}(1+xx\alpha\alpha)(1+x^{6}\alpha\alpha)(1+x^{10}\alpha\alpha)\ .\,.\,.
\\[5pt](1+\frac{x^{2}}{\alpha\alpha})(1+\frac{x^{6}}{\alpha\alpha})(1+\frac{x^{8}}{\alpha\alpha})\ .\,.\,.\end{gathered}}
{(1+xx)^{2}(1+x^{6})^{2}(1+x^{10})^{2}\ .\,.\,.}\end{gathered}
\]
\noindent Observatio
\[
\frac{\text{Med. inter }1\text{ et }\surd2-1}
{\text{Med. inter }1\text{ et }\surd(2\surd2-2)}=\surd\tfrac12
\]
\[
\frac{\mathrm{M}\sin75^{0}}{\mathrm{M}\sin15^{0}}=\surd3
\]
\begin{center}\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}\end{center}
\clearpage\selectlanguage{german}\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSSCENDENTEN. II.}\pdfbookmark[0]{Zur Theorie der transscendenten Functionen}{orig-transscendentes-ii}\hypertarget{orig-transscendentes-ii}{}\zlabel{orig-transscendentes-ii}\SourceLeaf{445}
\begin{center}[II.]\end{center}
\begin{center}\textbf{ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN GEHÖRIG.}\end{center}
\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}
\TransscendentArticle{1}
Es sei $\sum e^{-\alpha(k+\omega)^2}=T$, indem für $k$ alle ganzen positiven und negativen 
Zahlen gesetzt werden, und
\[
T=A+2B\cos\omega P+2C\cos2\omega P+2D\cos3\omega P+\text{ etc.}
\]
so ist
\[
\begin{gathered}
A=\int T\,\mathrm{d}\omega,\qquad B=\int T\cos\omega P\mathbin{.}\mathrm{d}\omega,\qquad
\\[7pt]\quad{}C=\int T\cos2\omega P\mathbin{.}\mathrm{d}\omega,\\[7pt]
D=\int T\cos3\omega P\mathbin{.}\mathrm{d}\omega,\quad\text{u.\,s.\,w.}
\end{gathered}
\]
alle Integrale von $\omega=0$ bis $\omega=1$ ausgedehnt. Es ist aber klar, dass jene 
Integrale zwischen diesen Grenzen mit den Integralen
\[
\begin{gathered}\int e^{-\alpha\omega\omega}\,\mathrm{d}\omega,\quad
\int e^{-\alpha\omega\omega}\cos\omega P\mathbin{.}\mathrm{d}\omega,\quad
\\[7pt]\quad{}\int e^{-\alpha\omega\omega}\cos2\omega P\mathbin{.}\mathrm{d}\omega,\quad
\int e^{-\alpha\omega\omega}\cos3\omega P\mathbin{.}\mathrm{d}\omega,\text{ etc.}\end{gathered}
\]
übereinkommen, wenn diese von $\omega=-\infty$ bis $\omega=+\infty$ ausgedehnt werden. Da nun allgemein
\[
\begin{gathered}
e^{-\alpha\omega\omega}\cos n\omega P\\[7pt]
=\tfrac12e^{-\alpha\omega\omega+in\omega P}+\tfrac12e^{-\alpha\omega\omega-in\omega P}
\\[7pt]\quad{}=\tfrac12e^{-\frac{nnPP}{4\alpha}}
\Bigl\{e^{-\alpha\Bigl(\omega-\frac{inP}{2\alpha}\Bigr)^2}
+e^{-\alpha\Bigl(\omega+\frac{inP}{2\alpha}\Bigr)^2}\Bigr\}
\end{gathered}
\]

\SourceLeaf{446}
so folgt leicht, dass
\[
\int e^{-\alpha\omega\omega}\cos n\omega P\mathbin{.}\mathrm{d}\omega
=e^{-\frac{nn\pi\pi}{\alpha}}\surd\frac{\pi}{\alpha}
\]
folglich
\[
\begin{gathered}T=\surd\frac{\pi}{\alpha}\mathbin{.}
\Bigl\{1+2e^{-\frac{\pi\pi}{\alpha}}\cos\omega P
\\[7pt]\quad{}+2e^{-4\frac{\pi\pi}{\alpha}}\cos2\omega P
+2e^{-9\frac{\pi\pi}{\alpha}}\cos3\omega P+\text{ etc.}\Bigr\}\end{gathered}
\]
In einer andern Form so:
\[
\sum e^{-\alpha(k+\omega)^2}
=\surd\frac{\pi}{\alpha}\mathbin{.}e^{-\alpha\omega\omega}\mathbin{.}
\sum e^{-\frac{\pi\pi}{\alpha}\left(k+\frac{\alpha\omega i}{\pi}\right)^2}
\]
Allgemeiner:
\[
\begin{gathered}
\sum e^{-\alpha(k+\omega)^2}\\[7pt]\quad{}\{\cos2(k+\omega)\alpha\psi-i\sin2(k+\omega)\alpha\psi\}\\[7pt]
=\surd\frac{\pi}{\alpha}\mathbin{.}
\sum e^{-\frac{\pi\pi}{\alpha}\Bigl(k-\frac{\alpha\psi}{\pi}\Bigr)^2}
\{\cos2k\omega\pi-i\sin2k\omega\pi\}
\end{gathered}
\]
Oder, $\alpha\alpha^{\prime}=\pi\pi$ und $-\alpha\psi=\omega^{\prime}\pi$ gesetzt,
\[
\begin{gathered}
\sum e^{-\alpha(k+\omega)^2}\\[7pt]\quad{}\{\cos(2k+2\omega)\omega^{\prime}\pi-i\sin(2k+2\omega)\omega^{\prime}\pi\}\\[7pt]
=\surd\frac{\pi}{\alpha}\mathbin{.}\sum e^{-\alpha^{\prime}(k+\omega^{\prime})^2}
\{\cos2k\omega\pi-i\sin2k\omega\pi\}
\end{gathered}
\]
\[
\begin{gathered}\sum e^{-\alpha(k+\omega-\frac14)^2}-\sum e^{-\alpha(k+\omega+\frac14)^2}
\\[7pt]\quad{}=4\surd\frac{\pi}{\alpha}\mathbin{.}
\Bigl\{e^{-\frac{\pi\pi}{\alpha}}\sin\omega P
-3e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P+\text{ etc.}\Bigr\}\end{gathered}
\]
Man kann den Lehrsatz auch so ausdrücken:
\[
\sum t e^{-\pi t^{4}kk-2\pi ttk\surd u-\frac12\pi u}
\]
ändert den Werth nicht, wenn $t$ in $\dfrac1t$ und $u$ in $-u$ verwandelt wird.
\TransscendentArticle{2}
Man setze
\[
\begin{gathered}P=1+\frac{x^n\mathbin{.}1-x^{2n+1}}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\mathbin{.}1-x^{2n+2}\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^{2n+3}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
+\text{ etc.}\end{gathered}
\]
\[
\begin{gathered}Q=\frac{x^n}{1+x^n}
+\frac{x^{2n}\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
+\text{ etc.}\end{gathered}
\]
\[
R=P-Q
\]

\SourceLeaf{447}
Man suche zuerst diese Differenz, indem man das erste, zweite, dritte Glied 
u.\,s.\,w. der Reihe $Q$ von dem ersten, zweiten, dritten Gliede der Reihe $P$ abzieht, so kommt
\[
\begin{gathered}R=\frac1{1+x^n}
\\[7pt]\quad{}+\frac{x^n\mathbin{.}1-x^n}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\mathbin{.}1-x^n\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^n\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
+\text{etc.}\end{gathered}
\]
Wir bezeichnen diese Reihe durch $\varphi(x,n)$.

Man suche ferner jene Differenz $R$, indem man das erste, zweite, dritte 
Glied u.\,s.\,w. der Reihe $Q$ von dem zweiten, dritten, vierten u.\,s.\,w. der Reihe 
$P$ abzieht, so wird
\[
\begin{gathered}R=1-\frac{x^{2n+1}}{1+x^{n+1}}
\\[7pt]\quad{}-\frac{x^{3n+2}\mathbin{.}1-x^{n+1}}{1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}-\frac{x^{4n+3}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
-\text{ u.\,s.\,w.}\end{gathered}
\]
oder offenbar
\[
R=1-x^{2n+1}\mathbin{.}\varphi(x,n+1)
\]
folglich
\[
\varphi(x,n)=1-x^{2n+1}\mathbin{.}\varphi(x,n+1)
\]
Dieser Schluss ist allgemein, so lange $n>1$, man hat demnach unter dieser Einschränkung
\[
\varphi(x,n)=1-x^{2n+1}+x^{4n+4}-x^{6n+9}+x^{8n+16}-\text{ etc.}
\]
hingegen ist für den Fall $n=0$ das letzte Glied von $Q$ nicht als verschwindend zu betrachten. Setzt man es $=T$, so wird der erste Werth von $R$ um 
$T$ kleiner sein als der zweite, also
\[
T=1-x\varphi(x,1)-\varphi(x,0)
\]
oder
\[
\begin{gathered}\varphi(x,0)=1-x\varphi(x,1)-T\\[7pt]\quad{}=1-x+x^4-x^9+x^{16}-\ .\ .\ -T\end{gathered}
\]
also da
\[
\varphi(x,0)=\tfrac12
\]
und
\[
2T=\frac{1-x}{1+x}\mathbin{.}\frac{1-xx}{1+xx}\mathbin{.}\frac{1-x^3}{1+x^3}\mathbin{.}\frac{1-x^4}{1+x^4}\quad\text{etc.}
\]
so wird
\SourceLeaf{448}
\[
\begin{gathered}\frac{1-x}{1+x}\,.\,\frac{1-xx}{1+xx}\,.\,\frac{1-x^3}{1+x^3}\,.\,\frac{1-x^4}{1+x^4}\ \text{etc.}
\\[7pt]\quad{}=1-2x+2x^4-2x^9+2x^{16}-\text{etc.}\end{gathered}
\]
der erste Theil ist hier
\[
\begin{gathered}
=1-x\,.\,1-x^3\,.\,1-x^5\,.\,1-x^7\ \text{etc.}\quad
\\[7pt]\quad{}\frac{1-xx}{1+x}\,.\,\frac{1-x^4}{1+xx}\,.\,\frac{1-x^6}{1+x^3}\ \text{etc.}\\[7pt]
=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)(1-x^5)^2(1-x^6)\ \text{etc.}
\end{gathered}
\]
Bezeichnen wir noch
\[
1-2x+2x^4-2x^9+2x^{16}\ \text{etc.}\quad\text{mit }Fx
\]
so wird offenbar
\[
Fx\,.\,F(-x)=(Fxx)^2
\]
\TransscendentArticle{3}
Zieht man auf ähnliche Weise von der Reihe
\[
\begin{gathered}\frac{1-x^{2n+2}}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^n\,.\,1-x^{2n+4}\,.\,1-x^{n+2}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^{2n+6}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{etc.}\end{gathered}
\]
die Reihe
\[
\begin{gathered}\frac{x^n\,.\,1-x^{n+2}}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{3n}\,.\,1-x^{n+2}\,.\,1-x^{n+4}\,.\,1-x^{n+6}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{etc.}\end{gathered}
\]
ab, so erhält man einmal
\[
\begin{gathered}\frac{1-x^n}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^n\,.\,1-x^n\,.\,1-x^{n+2}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^n\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{etc.}=\psi(x,n)\end{gathered}
\]
und zweitens
\[
\begin{gathered}
1+x^{n+1}+\frac{x^{2n+3}\,.\,1-x^{n+2}}{1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n+3}\,.\,x^{n+2}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+3}\,.\,1-x^{n+5}}+\text{etc.}\\[7pt]
=1+x^{n+1}+x^{2n+3}\psi(x,n+2)
\end{gathered}
\]
Man hat also, den Fall \(n=0\) ausgenommen,
\[
\psi(x,n)=1+x^{n+1}+x^{2n+3}\psi(x,n+2)
\]
folglich
\[
\psi(x,n)=1+x^{n+1}+x^{2n+3}+x^{3n+6}+x^{4n+10}+\text{etc.}
\]
dagegen hat man für den Fall \(n=0\)
\[
\begin{gathered}\psi(x,0)=1+x+x^3\psi(x,2)\\[7pt]\quad{}-\frac{1-x^2\,.\,1-x^4\,.\,1-x^6}{1-x\,.\,1-x^3\,.\,1-x^5}\ \text{etc.}\end{gathered}
\]

\SourceLeaf{449}
folglich
\[
\frac{1-x^2\,.\,1-x^4\,.\,1-x^6\ .\ .\ .}{1-x\,.\,1-x^3\,.\,1-x^5\ .\ .\ .}
=1+x+x^3+x^6+x^{10}+\text{etc.}
\]
\TransscendentArticle{4}
Wir bezeichnen
\[
1-x\,.\,1-xx\,.\,1-x^3\ \text{etc.}\qquad\text{mit }[x]
\]
so ist:
\[
\begin{gathered}
1+x+x^3+x^6+\text{etc.}
\\[7pt]\quad{}=\frac{1-xx\,.\,1-x^4\,.\,1-x^6\ .\ .\ .}{1-x\,.\,1-x^3\,.\,1-x^5\ .\ .\ .}\\[7pt]\quad{}=\frac{[xx]^2}{[x]}\\[7pt]
=1+x\,.\,1+xx\,.\,1+x^3\,.\,1+x^4\,.\,1+x^5\ .\ .\ .\\[7pt]\quad{}1-x^2\,.\,1-x^4\,.\,1-x^{16}\ .\ .\ .
\end{gathered}
\]
\[
\begin{gathered}1-2x+2x^4-2x^9+\text{etc.}
\\[7pt]\quad{}=\frac{1-x\,.\,1-xx\,.\,1-x^3\ .\ .\ .}{1+x\,.\,1+xx\,.\,1+x^3\ .\ .\ .}\\[7pt]\quad{}=\frac{[x]^2}{[xx]}\end{gathered}
\]
\[
\begin{gathered}
1+2x+2x^4+2x^9+\text{etc.}
\\[7pt]\quad{}=\frac{1+x\,.\,1-xx\,.\,1+x^3\ .\ .\ .}{1-x\,.\,1+xx\,.\,1-x^3\ .\ .\ .}\\[7pt]\quad{}=\frac{[xx]^5}{[x]^2[x^4]^2}\\[7pt]
=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)(1+x^5)^2\ .\ .\ .
\end{gathered}
\]
\[
[-x]=\frac{[xx]^3}{[x][x^4]}
\]
\[
\begin{gathered}
(1+xy)(1+x^3y)(1+x^5y)\ .\ .\ .
\\[7pt]\quad{}\Bigl(1+\frac{x}{y}\Bigr)\Bigl(1+\frac{x^3}{y}\Bigr)\Bigl(1+\frac{x^5}{y}\Bigr)\ .\ .\ .\\[7pt]
\qquad=\frac{1}{[xx]}\Bigl\{1+x\Bigl(y+\frac{1}{y}\Bigr)+x^4\Bigl(yy+\frac{1}{yy}\Bigr)+x^9\Bigl(y^3+\frac{1}{y^3}\Bigr)+\,.\Bigr\}
\end{gathered}
\]
\[
\begin{gathered}\text{etc.}+x^{(\omega-1)^2}+x^{\omega\omega}+x^{(\omega+1)^2}+\text{etc.}
\\[7pt]\quad{}=[xx]\frac{\ .\ .\ .1+x^{2\omega+3}\,.\,1+x^{2\omega+1}\,.\,1+x^{2\omega-1}\,.\,1+x^{2\omega-3}\ .\ .\ .}{x^{-\omega\omega}\,.\,x^{2\omega-1}\,.\,x^{2\omega-3}\ .\ .\ .}\end{gathered}
\]
\[
[x]^3=1-3x+5x^3-7x^6+9x^{10}-\text{etc.}
\]
folgt leicht aus
\[
\begin{gathered}
\Bigl\{\Bigl(y-\frac{1}{y}\Bigr)x-\Bigl(y^3-\frac{1}{y^3}\Bigr)x^9+\Bigl(y^5-\frac{1}{y^5}\Bigr)x^{25}-\,.\,.\Bigr\}
\\[7pt]\quad{}\Bigl\{\Bigl(y+\frac{1}{y}\Bigr)x+\Bigl(y^3+\frac{1}{y^3}\Bigr)x^9+\Bigl(y^5+\frac{1}{y^5}\Bigr)x^{25}+\,.\,.\Bigr\}\\[7pt]
\qquad=\Bigl\{1-2x^8+2x^{32}-\,.\,.\Bigr\}
\\[7pt]\quad{}\Bigl\{\Bigl(yy-\frac{1}{yy}\Bigr)xx-\Bigl(y^6-\frac{1}{y^6}\Bigr)x^{18}+\text{etc.}\Bigr\}
\end{gathered}
\]
wenn man \(y=1+\omega\) setzt und daraus die Bedingungsgleichungen bildet.
\SourceLeaf{450}
\TransscendentArticle{5}
Zu den Hauptsätzen in dieser Theorie gehört folgendes Theorem. 
Bezeichnet man
\[
\begin{gathered}\{e^{-\frac{P\alpha}{24}}-e^{-\frac{25P\alpha}{24}}
-e^{-\frac{49P\alpha}{24}}\\[7pt]\quad{}+e^{-\frac{121P\alpha}{24}}
+e^{-\frac{169P\alpha}{24}}+\mathinner{..}\}\mathbin{.}{}^{4}\!\surd\alpha
\quad\text{durch }\varphi\alpha\end{gathered}
\]
so ist
\[
\varphi\alpha=\varphi\frac{1}{\alpha}
\]
Diese Function ist ein Maximum für $\alpha=1$, wo ihr Werth
\[
=0{,}7682255=\frac{1}{{}^{4}\!\surd2\mathbin{.}\surd1{,}19814\mathinner{..}}
={}^{4}\!\surd\tfrac12\mathbin{.}\surd\frac{\varpi}{\pi}
\]
ferner ist
\[
(\varphi 2\lambda)^{24}=4(\varphi\lambda)^8(\varphi 4\lambda)^8
\{(\varphi\lambda)^8+(\varphi 4\lambda)^8\}
\]
\[
\varphi\alpha=e^{-\frac{\alpha}{24}P}{}^{4}\!\surd\alpha\mathbin{.}
(1-e^{-aP})(1-e^{-2\alpha P})(1-e^{-3\alpha P})\ .\ .\ .
\]
oder
\[
[x]=\frac{\varphi\frac{-\log x}{P}\mathbin{.}{}^{24}\!\surd\frac1x}
{{}^{4}\!\surd\frac{-\log x}{P}}
\]

Es sei
\[
\begin{gathered}(1+xy)(1+x^3y)(1+x^5y)\ .\ .\ .
\\[7pt]\quad{}(1+\tfrac{x}{y})(1+\tfrac{x^3}{y})(1+\tfrac{x^5}{y})\ .\ .\ .=F(x,y)\end{gathered}
\]
so ist
\[
\begin{gathered}F\bigl[e^{-\frac12\alpha P},\quad e^{P\omega\surd\alpha}\bigr]
\mathbin{.}e^{-\frac{P}{24\alpha}}
\\[7pt]\quad{}=F\bigl[e^{-\frac12\frac{P}{\alpha}},\quad
e^{iP\omega\surd\frac1\alpha}\bigr]
\mathbin{.}e^{-\frac{P\alpha}{24}}\mathbin{.}e^{\frac12P\omega\omega},\end{gathered}
\]

\TransscendentArticle{6}
Die Siebentheilung führt auf folgende Gleichung
\[
\begin{gathered}
b=\Bigl[\frac{1-2x+2x^4-\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2\\[7pt]
A=\Bigl[\frac{1+2x^7+2x^{28}+\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2\\[7pt]
B=\Bigl[\frac{1-2x^7+2x^{28}+\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2
\end{gathered}
\]

\SourceLeaf{451}
\[
\begin{gathered}
A^8-\tfrac47A^6+\frac{16-32bb}{49}A^5-\frac{30}{343}A^4
\\[7pt]\quad{}+\frac{32-64bb}{2401}A^3
\\[7pt]\quad{}-\frac{20+768bb-768b^4}{16807}A^2\\[7pt]
+\frac{48-2144bb+6144b^4-4096\mathbin{.}b^6}{823543}A
-\frac1{823543}=0
\end{gathered}
\]
\[
\begin{gathered}
B^8-\tfrac47bbB^6+\frac{16b^3-32b}{49}B^5-\frac{30b^4}{343}B^4
\\[7pt]\quad{}+\frac{32b^5-64b^3}{2401}B^3
\\[7pt]\quad{}-\frac{20b^6+768b^4-768b^2}{16807}B^2\\[7pt]
+\frac{48b^7-2144b^5+6144b^3-4096b}{823543}B
-\frac1{823543}=0
\end{gathered}
\]
Wenn man in der ersten Gleichung statt $bb$, $1-bb$ und statt $A$, $-A$ 
setzt, so wird sie nicht geändert.

\TransscendentArticle{7}
Für die Dreitheilung hat man
\[
\begin{array}{ccc}
a&b&\dfrac ba=t\\[5pt]
A&B&\dfrac BA=T
\end{array}
\]
\[
\begin{gathered}T^4+(12t-16t^3)T^3+6ttT^3\\[7pt]\quad{}-(16t-12t^3)T+t^4=0\end{gathered}
\]
oder
\[
(T-t)^4=16(t-t^3)(T-T^3)
\]
\[
\frac Aa=\frac{3t-t^3+T(1-3tt)}{3[T(1-tt)+t(1-TT)]}
\]
Setzt man $T=\operatorname{tang}N$, $t=\operatorname{tang}n$, so ist
\[
\begin{gathered}
3\sin(2N-2n)^2=4\sin(N+3n)\mathbin{.}\sin(3N+n)\\[7pt]
\sin(N-n)^4=\sin4n\mathbin{.}\sin4N
\end{gathered}
\]
\[
\begin{gathered}\frac{A\cos n}{a\cos N}=\frac{B\sin n}{b\sin N}
\\[7pt]\quad{}=\frac{2\sin(N+3n)}{3\sin(2N-2n)}
=\frac{\sin(2N-2n)}{2\sin(3N+n)}\end{gathered}
\]

\TransscendentArticle{8}
Zum Beweise der schönen Lehrsätze der Reciprocität wird folgendes dienen: 
I.\quad Das Product aus allen
\[
1-\frac{\eta}{ak+N}
\]
ist das Product aus allen

\SourceLeaf{452}
\[
\frac{1-\dfrac{\eta-N}{ak}}{1+\dfrac{N}{ak}}
\]
\noindent also
\[
\begin{gathered}=\frac{\sin\dfrac{N-\eta}{a}\pi}{\sin\dfrac{N}{a}\pi}\\[9pt]=e^{-\frac{\eta\pi i}{a}}\mathbin{.}
 \frac{1-e^{-\frac{2(N-\eta)}{a}\pi i}}{1-e^{-\frac{2N}{a}\pi i}}\\[9pt]=e^{\frac{\eta\pi i}{a}}\mathbin{.}
 \frac{1-e^{\frac{2(N-\eta)}{a}\pi i}}{1-e^{\frac{2N}{a}\pi i}}\end{gathered}
\]

II. Sollen aber blos für $k$ die ungeraden Zahlen gesetzt werden, so ist
jenes Product
\[
\begin{gathered}=\frac{\cos\dfrac{N-\eta}{a}\dfrac{\pi}{2}}{\cos\dfrac{N}{a}\dfrac{\pi}{2}}\\[9pt]=e^{-\frac{\eta\pi i}{2a}}\mathbin{.}
 \frac{1+e^{-\frac{N-\eta}{a}\pi i}}{1+e^{-\frac{N}{a}\pi i}}\\[9pt]=e^{\frac{\eta\pi i}{2a}}\mathbin{.}
 \frac{1+e^{\frac{N-\eta}{a}\pi i}}{1+e^{\frac{N}{a}\pi i}}\end{gathered}
\]
Setzt man also $N=k^{\prime}\alpha^{\prime}$, so wird der Werth jenes Products, wenn man
\[
e^{-\frac{\alpha^{\prime}\pi i}{a}}=x\quad\text{und}\quad
e^{\frac{\eta\pi i}{a}}=y
\]
setzt,
\[
=y^{-\frac12}\mathbin{.}\frac{1+x^k y}{1+x^k}
=y^{\frac12}\mathbin{.}\frac{1+x^{-k}\mathbin{.}\dfrac1y}{1+x^{-k}}
\]
folglich das Product aus allen Werthen für $k^{\prime}$ alle ungeraden Zahlen gesetzt
\[
=(x,y)\frac{[x]^2[x^4]^2}{[xx]^4}
\]
Es seien $m,n$ zwei beliebige, positive reelle Grössen und $\lambda$ reell oder
imaginär, man setze
\[
e^{-\frac mn\pi}=x,\qquad e^{\frac\lambda n\pi}=y
\]
so ist das Product aus allen
\[
1-\frac{\lambda}{km+k^{\prime}ni}
\]
für $k$ und $k^{\prime}$ alle ungeraden ganzen Zahlen gesetzt, obigem zu Folge

\SourceLeaf{453}
\[
=(x,y)\frac{[x]^2[x^4]^2}{[xx]^4}
\]
\noindent Offenbar ist aber obiges Product auch das Product aus allen
\[
1-\frac{\lambda i}{kmi+k^{\prime}n}
\]
also, wenn man
\[
e^{-\frac nm\pi}=x^{\prime},\qquad e^{\frac\lambda m\pi i}=y^{\prime}
\]
setzt, so ist jenes Product
\[
=(x^{\prime},y^{\prime})\frac{[x^{\prime}]^2[x^{\prime4}]^2}{[x^{\prime}x^{\prime}]^4}
\]
folglich diese beiden Ausdrücke einander gleich, oder
\[
\begin{gathered}\frac{1+xy\mathbin{.}1+\dfrac xy\mathbin{.}1+x^3y\mathbin{.}1+\dfrac{x^3}y\mathinner{.\,.\,.}}
 {1+x\mathbin{.}1+x\mathbin{.}1+x^3\mathbin{.}1+x^3\mathinner{.\,.\,.}}\\[9pt]=
\frac{1+x^{\prime}y^{\prime}\mathbin{.}1+\dfrac{x^{\prime}}{y^{\prime}}\mathbin{.}1+x^{\prime3}y^{\prime}\mathbin{.}1+\dfrac{x^{\prime3}}{y^{\prime}}\mathinner{.\,.\,.}}
 {1+x^{\prime}\mathbin{.}1+x^{\prime}\mathbin{.}1+x^{\prime3}\mathbin{.}1+x^{\prime3}\mathinner{.\,.\,.}}\end{gathered}
\]
Diese Schlüsse bedürfen einer Verbesserung (alle geradezu noch einen constanten Theil im Nenner).

\TransscendentArticle{9}
\[
\begin{gathered}
\frac{x+4x^4+9x^9+16x^{16}+\mathinner{.\,.}}{1+2x+2x^4+2x^9+\mathinner{.\,.}}
\\[9pt]=\frac{x}{1-xx}-\frac{2xx}{1-x^4}+\frac{3x^3}{1-x^6}-\mathinner{.\,.\,.}
\qquad \mathrm{I}\\[9pt]=\frac{x}{(1+x)^2}+\frac{x^3}{(1+x^3)^2}+\frac{x^5}{(1+x^5)^2}+\mathinner{.\,.\,.}
\qquad \mathrm{II}
\end{gathered}
\]
also
\[
\begin{gathered}\tfrac12\log(1+2x+2x^4+2x^9+\mathinner{.\,.})\\[9pt]=\frac{x}{1+x}+\frac{x^3}{3(1+x^3)}+\frac{x^5}{5(1+x^5)}+\mathinner{.\,.\,.}\end{gathered}
\]
I. aus der Differentiation des Logarithmen des Ausdrucks durchs Product.

Wird I. entwickelt in
\[
\begin{array}{rrrrl}
x&+x^3&+x^5&+x^7&+\mathinner{.\,.\,.}\\
-2xx&-2x^6&-2x^{10}&-2x^{14}&-\mathinner{.\,.\,.}\\
+3x^3&+3x^9&+3x^{15}&+3x^{21}&+\mathinner{.\,.\,.}\\
-4x^4&-4x^{12}&-4x^{20}&-4x^{28}&-\mathinner{.\,.\,.}\\
\multicolumn{5}{c}{.\quad .\quad .\quad .\quad .\quad .}
\end{array}
\]
und die verticalen Reihen einzeln summirt, so entsteht II.

\SourceLeaf{454}
\[
\begin{gathered}(1+2x+2x^4+2x^9+\mathinner{.\,.})^4\\[7pt]=1+\frac{8x}{1-x}+\frac{16xx}{1+xx}+\frac{24x^3}{1-x^3}+\frac{32x^4}{1+x^4}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1-2x+2x^4-2x^9+\mathinner{.\,.})^4\\[7pt]=1-\frac{8x}{1+x}+\frac{16xx}{1+xx}-\frac{24x^3}{1+x^3}+\frac{32x^4}{1+x^4}-\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathinner{.\,.})^4\\[7pt]=\frac{16x}{1-xx}+\frac{48x^3}{1-x^6}+\frac{80x^5}{1-x^{10}}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1+2x+2x^4+2x^9+\mathinner{.\,.})^4\\[7pt]=1+\frac{8x}{(1-x)^2}+\frac{8xx}{(1+xx)^2}+\frac{8x^3}{(1-x^3)^2}+\frac{8x^4}{(1+x^4)^2}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1-2x+2x^4-2x^9+\mathinner{.\,.})^4\\[7pt]=1-\frac{8x}{(1+x)^2}+\frac{8xx}{(1+xx)^2}-\frac{8x^3}{(1+x^3)^2}+\frac{8x^4}{(1+x^4)^2}-\mathinner{.\,.}\end{gathered}
\]
\[
\begin{gathered}(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathinner{.\,.})^4\\[7pt]=\frac{16(1+xx)x}{(1-xx)^2}+\frac{16(1+x^6)x^3}{(1-x^6)^2}+\frac{16(1+x^{10})x^5}{(1-x^{10})^2}+\mathinner{.\,.\,.}\end{gathered}
\]
Die Reihen
\[
\begin{aligned}
p&=1+2x+2x^4+\mathrm{etc.},&\quad\frac1{pp}&=t\\
q&=1-2x+2x^4-\mathrm{etc.},&\quad\frac1{qq}&=u
\end{aligned}
\]
werden durch Differentialgleichungen am einfachsten auf folgende Art ausgedrückt
\[
\begin{array}{lll}
\dfrac{x\,\mathrm{d}t}{\mathrm{d}x}=t^{\prime},&
\dfrac{x\,\mathrm{d}t^{\prime}}{\mathrm{d}x}=t^{\prime\prime},&
\dfrac{x\,\mathrm{d}t^{\prime\prime}}{\mathrm{d}x}=t^{\prime\prime\prime}\\[9pt]
\dfrac{x\,\mathrm{d}u}{\mathrm{d}x}=u^{\prime},&
\dfrac{x\,\mathrm{d}u^{\prime}}{\mathrm{d}x}=u^{\prime\prime},&
\dfrac{x\,\mathrm{d}u^{\prime\prime}}{\mathrm{d}x}=u^{\prime\prime\prime}
\end{array}
\]
\[
\frac ut-\frac tu=2(tu^{\prime}-ut^{\prime})=-4u^3t^{\prime\prime}=+4t^3u^{\prime\prime}
\]
\[
\frac{t^{\prime\prime\prime}}{t^{\prime\prime}}+3\frac{t^{\prime}}t
=\surd\bigl(\frac1{t^4}+16\frac{t^{\prime\prime}}t\bigr)
\]
\par\nobreak\medskip\centerline{\rule{.28\textwidth}{.3pt}}

\clearpage\selectlanguage{german}\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSSCENDENTEN. III.}\pdfbookmark[0]{Zur Theorie der neuen Transscendenten III}{orig-transscendentes-iii}\hypertarget{orig-transscendentes-iii}{}\zlabel{orig-transscendentes-iii}\SourceLeaf{455}
\begin{center}
[III.]\par
\textbf{[ZUR THEORIE DER NEUEN TRANSSCENDENTEN.]}\par
\rule{13mm}{0.3pt}
\end{center}
Die Theoreme in Beziehung auf diejenigen Reihen und unendlichen Producte, welche zu der Theorie der Arithmetisch Geometrischen Mittel gehören,
ordnen wir so:
\[
\begin{array}{r@{\qquad}l}
1.&1-x\mathbin{.}1-xx\mathbin{.}1-x^3\mathbin{.}1-x^4\mathinner{.\,.\,.}=[x]\\[7pt]
2.&1+x\mathbin{.}1+xx\mathbin{.}1+x^3\mathbin{.}1+x^4\mathinner{.\,.\,.}=\dfrac{[xx]}{[x]}\\[11pt]
3.&1-x\mathbin{.}1-x^3\mathbin{.}1-x^5\mathbin{.}1-x^7\mathinner{.\,.\,.}=\dfrac{[x]}{[xx]}\\[11pt]
4.&1+x\mathbin{.}1+x^3\mathbin{.}1+x^5\mathbin{.}1+x^7\mathinner{.\,.\,.}=\dfrac{[xx]^2}{[x][x^4]}\\[7pt]
5.&[-x]=\dfrac{[xx]^3}{[x][x^4]}
\end{array}
\]
\[
\begin{gathered}6.\quad1+xy\mathbin{.}1+x^3y\mathbin{.}1+x^5y\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xy^{-1}\mathbin{.}1+x^3y^{-1}\mathbin{.}1+x^5y^{-1}\mathinner{.\,.\,.}\end{gathered}
\]
evolvitur in seriem
\[
\begin{gathered}Fx\mathbin{.}\{1+(y+y^{-1})x+(y^2+y^{-2})x^4\\[8pt]\quad{}+(y^3+y^{-3})x^9+\mathinner{.\,.\,.}\}\end{gathered}
\]
\[
\begin{gathered}7.\quad\text{also}\quad
Fx=\frac{(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}}
{1-2x+2x^4-2x^9+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{[x]^2}{[xx]^2}\mathbin{.}
\frac{1}{1-2x+2x^4-2x^9+\mathinner{.\,.\,.}}\end{gathered}
\]
\SourceLeaf{456}
\[
\begin{gathered}8.\quad Fx=
\frac{1+xx\mathbin{.}1+x^6\mathbin{.}1+x^{10}\mathinner{.\,.\,.}}
{1-2x^4+2x^{16}-2x^{36}+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{[x^4]^2}{[xx][x^8]}\mathbin{.}
\frac{1}{1-2x^4+2x^{16}-\mathinner{.\,.\,.}}\end{gathered}
\]
\[
\begin{gathered}9.\quad [xx]Fx=[x^8]Fx^4=[x^{32}]Fx^{16}\\[8pt]\quad{}=[x^{128}]Fx^{64}=\mathrm{etc.}=1\end{gathered}
\]
\[
\begin{gathered}10.\quad1-2x+2x^4-\mathinner{.\,.}
=\frac{[x]^2}{[xx]}
\\[8pt]\quad{}=\frac{1-x\mathbin{.}1-xx\mathbin{.}1-x^3\mathinner{.\,.}}
{1+x\mathbin{.}1+xx\mathbin{.}1+x^3\mathinner{.\,.}}\end{gathered}
\]
\[
\begin{gathered}11.\quad1+2x+2x^4+\mathinner{.\,.}
=\frac{[xx]^5}{[x]^2[x^4]^2}
\\[8pt]\quad{}=\frac{1+x\mathbin{.}1-xx\mathbin{.}1+x^3\mathbin{.}1-x^4\mathinner{.\,.}}
{1-x\mathbin{.}1+xx\mathbin{.}1-x^3\mathbin{.}1+x^4\mathinner{.\,.}}\end{gathered}
\]
Andere Beweise dieser Sätze.

Wenn man in 6 statt $y$, $xy$ schreibt, so wird
\[
\begin{gathered}
1+\frac{1}{yy}\mathbin{.}1+xxyy\mathbin{.}1+x^4yy\mathbin{.}1+x^6yy\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xxy^{-2}\mathbin{.}1+x^4y^{-2}\mathbin{.}1+x^6y^{-2}\mathinner{.\,.}\\[8pt]
\qquad=\frac{1}{[xx]}\{(1+y^{-2})+(y^2+y^{-4})xx+(y^4+y^{-6})x^6+\mathinner{.\,.}\}
\end{gathered}
\]
oder
\[
\begin{gathered}
12.\quad{}y+\frac{1}{y}\mathbin{.}1+xxyy\mathbin{.}1+x^4yy\mathbin{.}1+x^6yy\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xxy^{-2}\mathbin{.}1+x^4y^{-2}\mathbin{.}1+x^6y^{-2}\mathinner{.\,.}\\[8pt]
\qquad=\frac{1}{[xx]x^{\frac14}}\{(y+y^{-1})x^{\frac14}+(y^3+y^{-3})x^{\frac94}+\mathinner{.\,.}\}
\end{gathered}
\]
Anderer Beweis
\[
13.\quad x^{\frac14}\frac{[x^4]^2}{[xx]}=x^{\frac14}+x^{\frac94}+\mathinner{.\,.\,.}
\]
oder
\[
\begin{gathered}14.\quad\frac{[xx]^2}{[x]}=1+x+x^3+x^6+x^{10}+\mathinner{.\,.}
\\[8pt]\quad{}=\frac{1-xx\mathbin{.}1-x^4\mathinner{.\,.}}{1-x\mathbin{.}1-x^3\mathinner{.\,.}}\end{gathered}
\]
Anderer Beweis.
\[
\begin{gathered}15.\quad(1-2x+2x^4-\mathinner{.\,.})\quad(1+2x+2x^4+\mathinner{.\,.})
\\[8pt]=(1-2xx+2x^8-\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}16.\quad(1-2x+2x^4-\mathinner{.\,.})^2+(1+2x+2x^4+\mathinner{.\,.})
\\[8pt]=2(1+2xx+2x^8+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}17.\quad(1+2x+2x^4+\mathinner{.\,.})^2(x^{\frac14}+x^{\frac94}+\mathinner{.\,.})
\\[8pt]=(x^{\frac18}+x^{\frac98}+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}18.\quad(1+2x+2x^4+\mathinner{.\,.})^2+(2x^{\frac14}+2x^{\frac94}+\mathinner{.\,.})^2
\\[8pt]=(1+2x^{\frac12}+2x^2+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}19.\quad(1+2x+2x^4+\mathinner{.\,.})^4
\\[8pt]=(1-2x+2x^4-\mathinner{.\,.})^4+(2x^{\frac14}+2x^{\frac14}+\mathinner{.\,.})^4\end{gathered}
\]
\SourceLeaf{457}
Anwendung auf arithm.\ geom.\ Mittel.
\[
\begin{gathered}
20.\quad a=h(1+2x+2x^4+\mathinner{.\,.})^2\\[6pt]b=h(1-2x+2x^4-\mathinner{.\,.})^2\\[7pt]
a^{\prime}=h(1+2xx+2x^8+\mathinner{.\,.})^2\\[6pt]b^{\prime}=h(1-2xx+2x^8-\mathinner{.\,.})^2\\[7pt]
a^{\prime\prime}=h(1+2x^4+2x^{16}+\mathinner{.\,.})^2\\[6pt]b^{\prime\prime}=h(1-2x^4+2x^{16}-\mathinner{.\,.})^2\\[7pt]
a^{\prime\prime\prime}=h(1+2x^8+2x^{32}+\mathinner{.\,.})^2\\[6pt]b^{\prime\prime\prime}=h(1-2x^8+2x^{32}-\mathinner{.\,.})^2\\[5pt]
\qquad\mathrm{etc.}\qquad\mathrm{etc.}
\end{gathered}
\]
\[
\begin{gathered}
c=\surd(aa-bb)\\[8pt]
c^{\prime}=\surd(a^{\prime}a^{\prime}-b^{\prime}b^{\prime})\\[7pt]=\tfrac12(a-b)=\dfrac{cc}{4a^{\prime}}=\dfrac{cc}{4a^{\prime}},
\\[7pt]\surd\dfrac{c^{\prime}}{4h}=\dfrac{c}{4}\dfrac{1}{\surd a^{\prime}h}\\[12pt]
c^{\prime\prime}=\surd(a^{\prime\prime}a^{\prime\prime}-b^{\prime\prime}b^{\prime\prime})\\[7pt]=\tfrac12(a^{\prime}-b^{\prime})=\dfrac{c^{\prime}c^{\prime}}{4a^{\prime\prime}}=\dfrac{c^4}{64a^{\prime}a^{\prime}a^{\prime\prime}},
\\[7pt]{}^{4}\!\surd\dfrac{c^{\prime\prime}}{4h}=\dfrac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}h^{\frac14}}\\[12pt]
c^{\prime\prime\prime}=\surd(a^{\prime\prime\prime}a^{\prime\prime\prime}-b^{\prime\prime\prime}b^{\prime\prime\prime})\\[7pt]=\tfrac12(a^{\prime\prime}-b^{\prime\prime})=\dfrac{c^{\prime\prime}c^{\prime\prime}}{4a^{\prime\prime\prime}}=\dfrac{c^8}{2^{14}{a^{\prime}}^4{a^{\prime\prime}}^2a^{\prime\prime\prime}},
\\[7pt]{}^{8}\!\surd\dfrac{c^{\prime\prime\prime}}{4h}=\dfrac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}{a^{\prime\prime\prime}}^{\frac18}h^{\frac18}}\\[7pt]
\qquad\mathrm{etc.}\\[7pt]\mathrm{etc.}
\end{gathered}
\]
\[
\begin{gathered}21.\quad x^{\frac12}=\frac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}{a^{\prime\prime\prime}}^{\frac18}\mathinner{.\,.}}
\\[8pt]\quad{}=\frac{c}{4a^{\prime}}\Bigl[\frac{a^{\prime}}{a^{\prime\prime}}\Bigr]^{\frac12}
\Bigl[\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}\Bigr]^{\frac14}
\Bigl[\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}\Bigr]^{\frac18}\ \mathrm{etc.}\end{gathered}
\]
\[
22.\quad x=\frac{a-b}{8a^{\prime\prime}}\left[\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}\right]^{\frac12}
\left[\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}\right]^{\frac14}\ \mathrm{etc.}
\]
Setzt man in 6 statt $x$, $x^3$ und statt $y$, $-x$, so wird
\[
\begin{gathered}
1-x^4\mathbin{.}1-x^{10}\mathbin{.}1-x^{16}\mathinner{.\,.\,.}
\\[8pt]\quad{}1-x^2\mathbin{.}1-x^8\mathbin{.}1-x^{14}\mathinner{.\,.\,.}\\[8pt]
\qquad=\frac{1}{[x^6]}\{1-xx-x^4+x^{10}+x^{14}-x^{24}-x^{30}+\mathinner{.\,.}\}
\end{gathered}
\]
oder
\[
23.\quad[x]=1-x-xx+x^5+x^7-x^{12}-x^{15}+\mathrm{etc.}
\]
Anderer Beweis.

Man setze in 6 statt $x$, $x^3$ und statt $y$, $+x$, so wird

\SourceLeaf{458}
\[
\begin{gathered}
24.\quad 1+x+xx+x^{5}+x^{7}+x^{12}+x^{15}+\mathrm{etc.}
 \\[8pt]\quad{}= [x^{3}]\mathbin{.}1+x\mathbin{.}1+xx\mathbin{.}1+x^{4}\mathbin{.}1+x^{5}\mathinner{.\,.}\\[8pt]
 \\[8pt]\quad{}=\frac{[xx][x^{3}]^{2}}{[x][x^{6}]}
\end{gathered}
\]
Man setze in 6 statt $x$, $x^{3}$ und statt $y$, $xxy$, so wird
\[
\begin{gathered}
1+\frac{x}{y}+x^{5}y+\frac{x^{8}}{yy}+x^{16}yy+\mathrm{etc.}\\[8pt]
\qquad=1+\frac{x}{y}\mathbin{.}1+\frac{x^{7}}{y}\mathbin{.}1+\frac{x^{13}}{y}\mathinner{.\,.\,.}
  \\[8pt]\quad{}1+x^{5}y\mathbin{.}1+x^{11}y\mathbin{.}1+x^{17}y\mathinner{.\,.\,.}[x^{6}]
\end{gathered}
\]
oder statt $x$, $x^{3}$ gesetzt
\[
\begin{gathered}
x+\frac{x^{4}}{y}+x^{16}y+\frac{x^{25}}{yy}+x^{49}yy+\mathrm{etc.}\\[8pt]
\qquad=x\mathbin{.}1+\frac{x^{3}}{y}\mathbin{.}1+\frac{x^{21}}{y}\mathbin{.}1+\frac{x^{39}}{y}\mathinner{.\,.\,.}
  \\[8pt]\quad{}1+x^{15}y\mathbin{.}1+x^{33}y\mathbin{.}1+x^{51}y\mathinner{.\,.\,.}[x^{18}]
\end{gathered}
\]
also
\[
\begin{gathered}
25.\quad x+x^{4}+x^{16}+x^{25}+x^{49}+\mathinner{.\,.}\\[8pt]
 =x\mathbin{.}1+x^{3}\mathbin{.}1+x^{15}\mathbin{.}1+x^{21}\\[8pt]\quad{}\mathbin{.}1+x^{33}\mathbin{.}1+x^{39}\mathinner{.\,.\,.}[x^{18}]
 \\[8pt]\quad{}=x\frac{[x^{6}]^{2}[x^{9}][x^{36}]}{[x^{3}][x^{12}][x^{18}]}
\end{gathered}
\]
\[
\begin{gathered}
26.\quad x-x^{4}-x^{16}+x^{25}+x^{49}-\mathrm{etc.}
 \\[8pt]\quad{}=x\mathbin{.}1-x^{3}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{33}\mathinner{.\,.}[x^{18}]\\[8pt]
 \\[8pt]\quad{}=x\frac{[x^{3}][x^{18}]^{2}}{[x^{6}][x^{9}]}
\end{gathered}
\]
Da nun
\[
\begin{gathered}\frac{x\mathbin{.}1-x^{3}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{33}\mathinner{.\,.\,.}[x^{18}]}
     {x\mathbin{.}1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathinner{.\,.\,.}}
 \\[8pt]\quad{}=\frac{[x^{18}]^{2}}{[x^{9}]}
\\[8pt]\quad{} =1+x^{9}+x^{27}+x^{54}+\mathinner{.\,.}\end{gathered}
\]
so ist
\[
\begin{gathered}
27.\quad x-x^{4}-x^{16}+x^{25}+x^{29}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac98}+x^{\frac{81}{8}}+x^{\frac{225}{8}}+x^{\frac{441}{8}}+\mathrm{etc.}\}
\end{gathered}
\]
ferner folgt aus 24, wenn man statt $x$, $x^{3}$ setzt, weil
\[
\begin{gathered}\frac{1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.\,.}}
     {1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}}
 \\[8pt]\quad{}=\frac{[x^{6}][x^{9}]^{2}}{[x^{3}][x^{18}]}
\\[8pt]\quad{} =1+x^{3}+x^{6}+x^{15}+x^{21}+\mathinner{.\,.}\end{gathered}
\]
\[
\begin{gathered}28.\quad 1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.}
\\[8pt]\quad{} =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}+x^{\frac{25}{8}}+x^{\frac{49}{8}}+\mathrm{etc.}\}\end{gathered}
\]
also aus der Verbindung von 27 und 28
\SourceLeaf{459}
\[
\begin{gathered}
29.\quad 1-2x+2x^{4}-2x^{9}+2x^{16}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-2x^{\frac98}+x^{\frac{25}{8}}+x^{\frac{49}{8}}-2x^{\frac{81}{8}}-\mathrm{etc.}\}
\end{gathered}
\]
ferner folgt aus 23
\[
x^{\frac18}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{121}{8}}+\mathinner{.\,.}
 =x^{\frac18}[x^{3}]
\]
also
\[
\begin{gathered}
30.\quad 1-2x^{3}+2x^{12}-2x^{27}+2x^{48}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{121}{8}}+x^{\frac{169}{8}}-\mathinner{.\,.}\}
\end{gathered}
\]
Aus der Summation von 29 und 30
\[
\begin{gathered}
31.\quad \{1-2x+2x^{4}-2x^{9}+\mathinner{.\,.}\}\\[8pt]\quad{}+\{1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.}\}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{2}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-x^{\frac98}-x^{\frac{81}{8}}+x^{\frac{121}{8}}+x^{\frac{169}{8}}-\mathinner{.\,.}\}
\end{gathered}
\]
Aus der Summation von 28 und 30
\[
\begin{gathered}
32.\quad \{1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.}\}\\[8pt]\quad{}+\{1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.}\}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{2}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}+x^{\frac{121}{8}}+x^{\frac{169}{8}}+x^{\frac{529}{8}}+\mathinner{.\,.}\}
\end{gathered}
\]
Setzt man in 6 statt $x$, $x^{6}$ und statt $y$, $xy$, so wird
\[
\begin{gathered}
1+x^{7}y\mathbin{.}1+x^{19}y\mathbin{.}1+x^{31}y\mathinner{.\,.\,.}\\[8pt]\quad{}1+\frac{x^{5}}{y}\mathbin{.}1+\frac{x^{17}}{y}\mathinner{.\,.\,.}[x^{12}]\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{x^{5}}{y}+x^{7}y+\frac{x^{22}}{yy}+x^{26}yy+\mathinner{.\,.}
\end{gathered}
\]
Man hat demnach die Zerlegungen in Factoren
\[
\begin{gathered}
33.\quad (1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.})\\[8pt]\quad{}+(1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.})\\[8pt]
 =2[x^{36}]\mathbin{.}1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1+x^{15}\mathbin{.}1+x^{21}\mathbin{.}1+x^{51}\mathbin{.}1+x^{57}\mathinner{.\,.\,.}
\end{gathered}
\]
\[
\begin{gathered}
34.\quad (1-2x+2x^{4}-2x^{9}+\mathinner{.\,.})\\[8pt]\quad{}+(1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.})\\[8pt]
 =2[x^{12}]\mathbin{.}1-x\mathbin{.}1-x^{3}\mathbin{.}1-x^{5}\mathbin{.}1-x^{7}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1+x^{5}\mathbin{.}1+x^{7}\mathbin{.}1+x^{17}\mathbin{.}1+x^{19}\mathinner{.\,.\,.}
\end{gathered}
\]
\[
\begin{gathered}
35.\quad (1+2x^{3}+2x^{12}+2x^{27}+\mathinner{.\,.})\\[8pt]\quad{}+(1+2x^{9}+2x^{36}+2x^{81}+\mathinner{.\,.})\\[8pt]
 =2[x^{36}]\mathbin{.}1+x^{3}\mathbin{.}1+x^{9}\mathbin{.}1+x^{15}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{51}\mathinner{.\,.\,.}
\end{gathered}
\]
\[
\begin{gathered}
36.\quad (1+2x+2x^{4}+2x^{9}+\mathinner{.\,.})\\[8pt]\quad{}+(1+2x^{3}+2x^{12}+2x^{27}+\mathinner{.\,.})\\[8pt]
 =2[x^{12}]\mathbin{.}1+x\mathbin{.}1+x^{3}\mathbin{.}1+x^{5}\mathbin{.}1+x^{7}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1-x^{5}\mathbin{.}1-x^{7}\mathbin{.}1-x^{17}\mathbin{.}1-x^{19}\mathinner{.\,.\,.}
\end{gathered}
\]

\SourceLeaf{460}

Hieraus ergeben sich zugleich die Factoren des letzten Theils in 31.

Aus der Subtraction von 28 und 30
\[
\begin{gathered}
37.\quad (1-2x^9+2x^{36}-2x^{81}+ .\,.)\\[8pt]\quad{}-(1-2x^3+2x^{12}- .\,.)\\[8pt]
\qquad=2\,.\,1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,
\\[8pt]\quad{}\frac{1}{x^{\frac18}}\bigl(x^{\frac{25}{8}}+x^{\frac{49}{8}}+x^{\frac{289}{8}}+x^{\frac{361}{8}}+ .\,.\bigr)
\end{gathered}
\]
Setzt man in 6 statt $x$, $x^6$ und statt $y$, $x^5y$, so wird
\[
\begin{gathered}
1+x^{11}y\,.\,1+x^{23}y\,.\,1+x^{35}y\,.\,.\,.\,
\\[8pt]\quad{}1+\frac{x}{y}\,.\,1+\frac{x^{13}}{y}\,.\,1+\frac{x^{25}}{y}\,.\,.\,.\,.\,[x^{12}]\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{x}{y}+x^{11}y+\frac{x^{14}}{yy}+x^{34}yy+ .\,.\,.
\end{gathered}
\]
Also die Zerlegung in Factoren
\[
\begin{gathered}
38.\quad (1-2x^5+2x^{36}-2x^{81}+ .\,.)\\[8pt]\quad{}-(1-2x^3+2x^{12}- .\,.)\\[8pt]
=2x^3[x^{36}]\,.\,1+x^3\,.\,1+x^{33}\,.\,1+x^{39}\,.\,1+x^{69}\,.\,.\,.\,\\[8pt]\quad{}
1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.
\end{gathered}
\]
\[
\begin{gathered}
39.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)\\[8pt]\quad{}-(1-2x+2x^4- .\,.)\\[8pt]
=2x[x^{12}]\,.\,1+x\,.\,1+x^{11}\,.\,1+x^{13}\,.\,1+x^{23}\,.\,.\,.\,\\[8pt]\quad{}
1-x\,.\,1-x^3\,.\,1-x^5\,.\,.\,.
\end{gathered}
\]
\[
\begin{gathered}
40.\quad (1+2x^3+2x^{12}+2x^{27}+ .\,.)\\[8pt]\quad{}-(1+2x^9+2x^{36}+ .\,.)\\[8pt]
=2x^3[x^{36}]\,.\,1-x^3\,.\,1-x^{33}\,.\,1-x^{39}\,.\,1-x^{69}\,.\,.\,.\,\\[8pt]\quad{}
1+x^3\,.\,1+x^9\,.\,1+x^{15}\,.\,.\,.
\end{gathered}
\]
\[
\begin{gathered}
41.\quad (1+2x+2x^4+2x^9+ .\,.)\\[8pt]\quad{}-(1+2x^3+2x^{12}+ .\,.)\\[8pt]
=2x[x^{12}]\,.\,1-x\,.\,1-x^{11}\,.\,1-x^{13}\,.\,1-x^{23}\,.\,.\,.\,\\[8pt]\quad{}
1+x\,.\,1+x^3\,.\,1+x^5\,.\,.\,.
\end{gathered}
\]
Aus der Subtraction von 29 und 30 folgt
\[
\begin{gathered}
42.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)\\[8pt]\quad{}-(1-2x+2x^4- .\,.)\\[8pt]
\qquad=2\,.\,1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.\,
\\[8pt]\quad{}\frac{1}{x^{\frac18}}\bigl(x^{\frac98}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{81}{8}}+x^{\frac{225}{8}}- .\,.\bigr)
\end{gathered}
\]
Woraus die Zerlegung des letzten Gliedes dieser Gleichung in Factoren folgt.

Aus der Multiplication von 34 und 39 folgt
\[
\begin{gathered}
43.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)^2\\[8pt]\quad{}-(1-2x+2x^4- .\,.)^2\\[8pt]
\quad=4x[x^{12}]^2\,.\,(1-x)^2(1-x^3)^2(1-x^5)^2\,.\,.\,.\,\\[8pt]\quad{}
1+x\,.\,1+x^5\,.\,1+x^7\,.\,1+x^{11}\,.\,.\,.\\[8pt]
\quad=4x\frac{[x^{12}]^2[x]^2}{[xx]^2}\,.\,
\frac{[xx]^2[x^3][x^{12}]}{[x][x^4][x^6]^2}
\\[8pt]\quad{}=4x\frac{[x][x^3][x^{12}]^3}{[x^4][x^6]^2}
\end{gathered}
\]
Ebenso aus der Multiplication von 36 und 41

\SourceLeaf{461}
\[
\begin{gathered}
44.\quad (1+2x+2x^4+ .\,.)^2\\[8pt]\quad{}-(1+2x^3+2x^{12}+2x^{27}+ .\,.)^2\\[8pt]
\quad=4x[x^{12}]^2\,.\,(1+x)^2(1+x^3)^2(1+x^5)^2\,.\,.\,.\,\\[8pt]\quad{}
1-x\,.\,1-x^5\,.\,1-x^7\,.\,1-x^{11}\,.\,.\,.\\[8pt]
\quad=4x\frac{[x^{12}]^2[xx]^4}{[x]^2[x^4]^2}\,.\,
\frac{[x][x^6]}{[xx][x^3]}
\\[8pt]\quad{}=4x\frac{[xx]^3[x^6][x^{12}]^2}{[x][x^3][x^4]^2}
\end{gathered}
\]
Also der Quotient
\[
\begin{gathered}
45.\quad \frac{(1-2x^3+2x^{12}-2x^{27}+ .\,.)^2-(1-2x+2x^4- .\,.)^2}
{(1+2x^3+2x^{12}+2x^{27}+ .\,.)^2-(1+2x+2x^4+ .\,.)^2}\\[8pt]
\qquad=-\Bigl(\frac{1-x}{1+x}\Bigr)^3
\Bigl(\frac{1-x^3}{1+x^3}\Bigr)
\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^3
\\[8pt]\quad{}\Bigl(\frac{1-x^7}{1+x^7}\Bigr)^3
\Bigl(\frac{1-x^9}{1+x^9}\Bigr)\,.\,.\,.\\[8pt]
\qquad=\frac{[x]^2[x^3]^2[x^4][x^{12}]}{[xx]^3[x^6]^3}
\end{gathered}
\]
und das Product
\[
\begin{gathered}
45^{\mathrm b}.\quad \bigl\{(1-2x^3+2x^{12}- .\,.)^2-(1-2x+2x^4- .\,.)^2\bigr\}\\[8pt]
\quad\times\bigl\{(1+2x^3+2x^{12}+ .\,.)^2-(1+2x+2x^4+ .\,.)^2\bigr\}\\[8pt]
\qquad=-16xx\frac{[xx]^3[x^{12}]^5}{[x^4]^3[x^6]}
\end{gathered}
\]
Aus $28+i\,30$ folgt
\[
\begin{gathered}
46.\quad (1-2x^9+2x^{36}- .\,.)\\[8pt]\quad{}-i(1-2x^3+2x^{12}- .\,.)\\[8pt]
\qquad=1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.\,
\\[8pt]\quad{}\frac{1-i}{x^{\frac18}}\bigl(x^{\frac18}+ix^{\frac{25}{8}}+ix^{\frac{49}{8}}+x^{\frac{121}{8}}+ .\,.\bigr)
\end{gathered}
\]
Nun findet man aus 6 nach dem, was zwischen 22 und 23 gezeigt ist
\[
\begin{gathered}
1+x^4y\,.\,1+x^{10}y\,.\,1+x^{16}y\,.\,.\,.\,
\\[8pt]\quad{}1+\frac{xx}{y}\,.\,1+\frac{x^8}{y}\,.\,1+\frac{x^{14}}{y}\,.\,.\,.\,\\[8pt]\quad{}
1-x^6\,.\,1-x^{12}\,.\,.\,.\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{xx}{y}+x^4y+\frac{x^{10}}{yy}+x^{14}yy+ .\,.\,.
\end{gathered}
\]
Also
\[
\begin{gathered}
1+x^4i\,.\,1-x^{10}i\,.\,1+x^{16}i\,.\,.\,.\,
\\[8pt]\quad{}1-\frac{xx}{i}\,.\,1+\frac{x^8}{i}\,.\,1-\frac{x^{14}}{i}\,.\,.\,.\,\\[8pt]\quad{}
1+x^6\,.\,1-x^{12}\,.\,1+x^{18}\,.\,.\,.\\[8pt]
\qquad=1+ixx+ix^4+x^{10}+x^{14}+ .\,.\,.
\end{gathered}
\]
Daher die Zerlegung in Factoren
\[
\begin{gathered}
47.\quad (1-2x^3+2x^{12}- .\,.)\\[8pt]\quad{}-i(1-2x+2x^4- .\,.)\\[8pt]
\qquad=1-x\,.\,1-x^3\,.\,1-x^5\,.\,.\,.\,\\[8pt]\quad{}
1-i\,.\,1+x^3\,.\,1-x^6\,.\,1+x^9\,.\,.\,.\\[8pt]
\qquad\quad\times1+ix\,.\,1+ixx\,.\,1-ix^4\,.\,1-ix^5\,.\,1+ix^7\,.\,1+ix^8\,.\,.\,.
\end{gathered}
\]

\par \SourceLeaf{462}

und ferner
\[
\begin{gathered}
48.\quad{}
(1-2x^3+2x^{12}- .\,. )+i(1-2x+2x^4- .\,. )\\[8pt]
\quad=1-x\,.\,1-x^3\,.\,1-x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1+i\,.\,1+x^3\,.\,1-x^6\,.\,1+x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times1-ix\,.\,1-ixx\,.\,\\[8pt]\quad{}1+ix^4\,.\,\\[8pt]\quad{}1+ix^5\,.\,1-ix^7\,.\,1-ix^8\mathinner{.\,.\,.}
\end{gathered}
\]
\[
\begin{gathered}
49.\quad{}
(1+2x^3+2x^{12}+ .\,. )-i(1+2x+2x^4+ .\,. )\\[8pt]
\quad=1+x\,.\,1+x^3\,.\,1+x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1-i\,.\,1-x^3\,.\,1-x^6\,.\,1-x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times\\[8pt]\quad{}1-ix\,.\,1+ixx\,.\,\\[8pt]\quad{}1-ix^4\,.\,1+ix^5\mathinner{.\,.\,.}
\end{gathered}
\]
\[
\begin{gathered}
50.\quad{}
(1+2x^3+2x^{12}+ .\,. )+i(1+2x+2x^4+ .\,. )\\[8pt]
\quad=1+x\,.\,1+x^3\,.\,1+x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1+i\,.\,1-x^3\,.\,1-x^6\,.\,1-x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times\\[8pt]\quad{}1+ix\,.\,1-ixx\,.\,\\[8pt]\quad{}1+ix^4\,.\,1-ix^5\mathinner{.\,.\,.}
\end{gathered}
\]

Also aus der Multiplication von 47 und 48
\[
\begin{gathered}
51.\quad{}
(1-2x^3+2x^{12}-\mathinner{.\,.\,.})^2+(1-2x+2x^4-\mathinner{.\,.\,.})^2\\[8pt]
\quad=2(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^3)^2(1-x^6)^2(1+x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+xx\,.\,1+x^4\,.\,1+x^8\,.\,1+x^{10}\mathinner{.\,.\,.}\\[8pt]
\quad=2(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^3)^2 1+x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times(1-x^6)^3(1-x^{12})^2\\[8pt]\quad{}\mathinner{.\,.\,.} 1+xx\,.\,1+x^4\,.\,1+x^6\,.\,1+x^8\mathinner{.\,.\,.}\\[8pt]
\quad=2\frac{[x]^2[x^6]^4}{[xx]^2[x^3]^2[x^{12}]^2}\,.\,\frac{[x^6]^3}{[x^{12}]}\,.\,\frac{[x^4]}{[xx]}
\\[8pt]\quad{}=\frac{2[x]^2[x^4][x^6]^7}{[x^2]^3[x^3]^2[x^{12}]^3}
\end{gathered}
\]

und aus der Multiplication von 49 und 50
\[
\begin{gathered}
52.\quad{}
(1+2x^3+2x^{12}+ .\,. )^2+(1+2x+2x^4+\mathinner{.\,.\,.})^2\\[8pt]
\quad=2(1+x)^2(1+x^3)^2(1+x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1-x^3)^2(1-x^6)^2(1-x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+xx\,.\,1+x^4\,.\,1+x^8\,.\,1+x^{10}\mathinner{.\,.\,.}\\[8pt]
\quad=2\frac{[xx]^4}{[x]^2[x^4]^2}[x^3]^2\frac{[x^4][x^6]}{[xx][x^{12}]}
\\[8pt]\quad{}=\frac{2[xx]^3[x^3]^2[x^6]}{[x]^2[x^4][x^{12}]}
\end{gathered}
\]

und der Quotient
\[
\begin{gathered}
53.\quad{}
\frac{(1-2x^3+2x^{12}- .\,. )^2+(1-2x+2x^4- .\,. )^2}
{(1+2x^3+2x^{12}+ .\,. )^2+(1+2x+2x^4+ .\,. )^2}\\[8pt]
\quad=\Bigl(\frac{1-x}{1+x}\Bigr)^2\Bigl(\frac{1-x^3}{1+x^3}\Bigr)^2\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^2\mathinner{.\,.\,.}
\\[8pt]\quad{}\Bigl(\frac{1+x^3}{1-x^3}\Bigr)^2\Bigl(\frac{1+x^9}{1-x^9}\Bigr)^2\mathinner{.\,.\,.}\\[8pt]
\quad=\Bigl(\frac{1-x}{1+x}\Bigr)^2\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^2\Bigl(\frac{1-x^7}{1+x^7}\Bigr)^2\mathinner{.\,.\,.}
\\[8pt]\quad{}=\frac{[x]^4[x^4]^2[x^6]^6}{[x^2]^6[x^3]^4[x^{12}]^2}
\end{gathered}
\]
\SourceLeaf{463}

und das Product
\[
\begin{gathered}
54.\quad{}
\{(1-2x^3+ .\,. )^2+(1-2x+ .\,. )^2\}\\[8pt]\quad{}\ \{(1+2x^3+ .\,. )^2-(1+2x+ .\,. )^2\}\\[8pt]
\quad=4\frac{[x^6]^8}{[x^{12}]^4}=4(1-2x^6+2x^{24}- .\,. )^2
\end{gathered}
\]

Aus Formel 23 folgt
\[
\begin{gathered}55.\quad{}
x+x^9+x^{25}+ .\,. \\[8pt]\quad{}=x\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}(1-x^{16}-x^{32}+x^{80}+x^{112}- .\,. )\end{gathered}
\]
\[
\frac32\ \text{Exponent}=\square-1
\]

Aus Formel 26 folgt
\[
\begin{gathered}56.\quad{}
x^3+x^{27}+x^{75}+ .\,. \\[8pt]\quad{}=x\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}(x^2-x^{10}-x^{42}+x^{66}+x^{130}- .\,. )\end{gathered}
\]
\[
\begin{gathered}\text{oder}\quad x^{\frac13}\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}=A,\quad x^2=t^3\quad\text{gesetzt}\end{gathered}
\]
\[
\begin{gathered}55.\quad{}
x+x^9+x^{25}+ .\,. \\[8pt]\quad{}=A(t-t^{25}-t^{49}+t^{121}+t^{169}-\mathinner{.\,.\,.})\end{gathered}
\]
\[
\begin{gathered}56.\quad{}
x^3+x^{27}+x^{75}+ .\,. \\[8pt]\quad{}=A(t^4-t^{16}-t^{64}+t^{100}+t^{196}-\mathinner{.\,.\,.})\end{gathered}
\]

Nun folgt aus der Factorenzerlegung in 24 sehr leicht, wenn man statt \(x\), \(it\)
statt \(y\), \(i\) setzt
\[
\begin{gathered}
it-it^4+it^{16}-it^{25}-it^{49}+ .\,.\\[8pt]
\quad=it\,.\,1-t^3\,.\,1+t^{15}\,.\,1+t^{21}\,.\,1-t^{33}\mathinner{.\,.\,.}\\[8pt]\quad{}1+t^{18}\,.\,1-t^{36}\,.\,1+t^{54}\mathinner{.\,.\,.}
\end{gathered}
\]

Also aus 55---56
\[
\begin{gathered}
57.\quad{}
(x+x^9+x^{25}+ .\,. )-(x^3+x^{27}+x^{75}+ .\,. )\\[8pt]
\quad=x\,.\,1-xx\,.\,1+x^{10}\,.\,1+x^{14}\,.\,1-x^{22}\,.\,1-x^{26}\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+x^{12}\,.\,1-x^{24}\,.\,1+x^{36}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

Und so sehr leicht
\[
\begin{gathered}
58.\quad{}
(x+x^9+x^{25}+ .\,. )+(x^3+x^{27}+x^{75}+ .\,. )\\[8pt]
\quad=x\,.\,1+xx\,.\,1-x^{10}\,.\,1-x^{14}\,.\,1+x^{22}\,.\,1+x^{26}\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+x^{12}\,.\,1-x^{24}\,.\,1+x^{36}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

Also durch Multiplication
\SourceLeaf{464}

\[
\begin{gathered}
59.\quad{}
(x+x^9+x^{25}+ .\,. )^2-(x^3+x^{27}+x^{75}+ .\,. )^2\\[8pt]
\quad=xx\,.\,1-x^4\,.\,1-x^{20}\,.\,1-x^{28}\,.\,1-x^{44}\,.\,1-x^{52}\mathinner{.\,.\,.}\\[8pt]
\qquad\times(1+x^{12})^2(1-x^{24})^2(1+x^{36})^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^8)^2(1+x^{16})^2\mathinner{.\,.\,.}\\[8pt]
\quad=xx\frac{[x^4][x^{16}]^2[x^{24}]^7}{[x^8]^3[x^{12}]^3[x^{48}]^2}
\end{gathered}
\]

Eben so folgt aus der Factorenzerlegung in 24, wenn man statt \(x\), \(t\) und
statt \(y\), \(-i\) setzt
\[
\begin{gathered}t+it^4-it^{16}-t^{25}-t^{49}\mathinner{.\,.\,.}\\[8pt]\quad{}=t\,.\,1+it^3\,.\,1-it^{15}\,.\,1+it^{21}\,.\,1-it^{33}\mathinner{.\,.\,.}[t^{18}]\end{gathered}
\]

also
\[
\begin{gathered}
60.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})+i(x^3+x^{27}+x^{75}+\mathinner{.\,.})\\[8pt]
=x\,.\,1+ixx\,.\,1-ix^{10}\,.\,1+ix^{14}\,.\,1-ix^{22}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\mathinner{.\,.\,.}\\[8pt]\quad{}1-x^{12}\,.\,1-x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

und eben so
\[
\begin{gathered}
61.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})-i(x^3+x^{27}+x^{75}+\mathinner{.\,.})\\[8pt]
=x\,.\,1-ixx\,.\,1+ix^{10}\,.\,1-ix^{14}\,.\,1+ix^{22}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\mathinner{.\,.\,.}\\[8pt]\quad{}1-x^{12}\,.\,1-x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

Also durch Multiplication
\[
\begin{gathered}
62.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})^2+(x^3+x^{27}+ .\,. )^2\\[8pt]
\quad=xx\frac{[x^8]^2}{[x^4][x^{16}]}\,.\,\frac{[x^{12}][x^{48}]}{[x^{24}]^2}\,.\,\frac{[x^{16}]^2}{[x^8]^2}\,.\,[x^{12}]^2
\\[8pt]\quad{}=xx\frac{[x^{12}]^3[x^{16}][x^{48}]}{[x^4][x^{24}]^2}
\end{gathered}
\]

Also Product von 59 und 62
\[
\begin{gathered}63.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})^4-(x^3+x^{27}+x^{75}+\mathinner{.\,.})^4
\\[8pt]\quad{}=x^4\frac{[x^{16}]^3[x^{24}]^5}{[x^8]^3[x^{48}]}\end{gathered}
\]

Durch Multiplication von 62 und 44 folgt
\[
\begin{gathered}
64.\quad{}
\{(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+ .\,. )^2+(x^{\frac32}+x^{\frac{27}2}+ .\,. )^2\}\\[8pt]
\quad\times\{(1+2x^2+2x^8+ .\,. )^2-(1+2x^6+2x^{24}+ .\,. )^2\}\\[8pt]
\quad=4xx\frac{[x^4]^3[x^{12}][x^{24}]^2}{[x^2][x^6][x^8]^2}\,.\,x\frac{[x^6]^3[x^8][x^{24}]}{[x^2][x^{12}]^2}
\\[8pt]\quad{}=4x^3\frac{[x^4]^3[x^6]^2[x^{24}]^3}{[x^2]^2[x^{12}][x^8]}
\end{gathered}
\]

Durch Multiplication von 59 und 44

\SourceLeaf{465}

\[
\begin{gathered}
65.\quad{}
\{(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+\mathinner{.\,.})^2
 -(x^{\frac32}+x^{\frac{27}2}+\mathinner{.\,.})^2\}\\[8pt]
\quad\times\{(1+2x^2+2x^8+\mathinner{.\,.})^2
 -(1+2x^6+2x^{24}+\mathinner{.\,.})^2\}\\[8pt]
\qquad=4x^3\frac{[xx][x^8]^2[x^{12}]^7}{[x^4]^3[x^6]^3[x^{24}]^2}
 \cdot\frac{[x^4]^3[x^{12}][x^{24}]^2}{[x^2][x^6][x^8]^2}\\[8pt]
\qquad=4x^3\frac{[x^{12}]^8}{[x^6]^4}
 \\[8pt]\quad{}=4(x^{\frac32}+x^{\frac{27}2}+x^{\frac{75}2}+\mathinner{.\,.})^4
\end{gathered}
\]
Man hat ferner
\[
\begin{gathered}66.\quad{}
[x]=\frac{a^{\frac1{12}}b^{\frac13}(aa-bb)^{\frac1{24}}}
 {2^{\frac13}x^{\frac1{24}}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac ah=\frac{[x^2]^{10}}{[x]^4[x^4]^4}\end{gathered}
\]
\[
\begin{gathered}67.\quad{}
[xx]=\frac{a^{\frac16}b^{\frac16}(aa-bb)^{\frac1{12}}}
 {2^{\frac23}x^{\frac1{12}}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac bh=\frac{[x]^4}{[xx]^2}\end{gathered}
\]
\[
\begin{gathered}68.\quad{}
[x^4]=\frac{a^{\frac1{12}}b^{\frac1{12}}(aa-bb)^{\frac16}}
 {2^{\frac43}x^{\frac16}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac{aa-bb}{hh}=16x\frac{[x^4]^8}{[xx]^4}\end{gathered}
\]

\textit{Für die Fünf-Theilung}\quad
$\left\{\begin{array}{cc}a&b\\A&B\end{array}\right\}$
\[
\begin{gathered}
\Bigl(\frac{a-A}{5A-a}\Bigr)^4=\frac{AA-BB}{aa-bb}\cdot\frac{BB}{bb}\\[8pt]
\Bigl(\frac{B-b}{5B-b}\Bigr)^4=\frac{AA-BB}{aa-bb}\cdot\frac{AA}{aa}\\[8pt]
\frac{a-A}{B-b}=\frac{5B-b}{5A-a}=\mathord{{}^{4}\!\surd}{\frac{aB}{bA}}
\end{gathered}
\]
\[
\begin{gathered}
(a-A)(5A-a)^5=256Aabb(aa-bb)\\[8pt]
(B-b)(5B-b)^5=256Baab(aa-bb)
\end{gathered}
\]
\[
\begin{gathered}
(a-A)^5(5A-a)=256AaBB(AA-BB)\\[8pt]
(B-b)^5(5B-b)=256AAbB(AA-BB)
\end{gathered}
\]
\[
\begin{gathered}
a-A=\frac{4x[xx]^2[x^5][x^{20}]}{[x][x^4]}
 \\[8pt]\quad{}=2^{\frac43}\frac{a^{\frac16}A^{\frac16}B^{\frac5{12}}(AA-BB)^{\frac5{24}}}
 {b^{\frac1{12}}(aa-bb)^{\frac1{24}}}\\[1ex]
5A-a=4\frac{[x][x^4][x^{10}]^2}{[x^5][x^{20}]}
 \\[8pt]\quad{}=2^{\frac43}\frac{a^{\frac16}A^{\frac16}b^{\frac5{12}}(aa-bb)^{\frac5{24}}}
 {B^{\frac1{12}}(AA-BB)^{\frac1{24}}}
\end{gathered}
\]

\SourceLeaf{466}

Zu der Theorie der Fünftheilung gehören folgende Theoreme. Wir bezeichnen
$1+xy\,.\,1+x^3y\,.\,1+x^5y\mathinner{.\,.\,.}1+\frac xy\,.\,1+\frac{x^3}y\,.\,1+\frac{x^5}y\mathinner{.\,.\,.}$
durch $(x,y)$, so ist
\[
\begin{gathered}
[69]\quad{}
(x,\alpha y).(x,\tfrac ya)
\\[8pt]\quad{}=P\{1+xx(yy+\tfrac1{yy})+x^8(y^4+\tfrac1{y^4})+\mathinner{.\,.}\}\\[8pt]
\quad+Q\{y+\tfrac1y+x^4(y^3+\tfrac1{y^3})+x^{12}(y^5+\tfrac1{y^5})+\mathinner{.\,.}\}
\end{gathered}
\]
wo $P$, $Q$ von $y$ unabhängig.

Also
\[
\begin{gathered}(x,\alpha i)(x,\tfrac ai)=(xx,\alpha\alpha)
 \\[8pt]\quad{}=P(1-2xx+2x^8-\mathinner{.\,.})=\frac{[xx]^2}{[x^4]}P\end{gathered}
\]
oder
\[
P=(xx,\alpha\alpha)\frac{[x^4]}{[xx]^2}
\]
Ferner für $y=-\alpha x$
\[
\begin{gathered}
(x,-\alpha\alpha x).(x,-x)=0\\[8pt]
=P(1+\tfrac1{aa}+\alpha\alpha x^4+\tfrac{x^4}{a^4}+\mathinner{.\,.})
 \\[8pt]\quad{}-Q(\alpha x+\tfrac1{ax}+\tfrac x{a^3}+\alpha^3x^7+\tfrac{x^7}{a^5}+\mathinner{.\,.\,.})
\end{gathered}
\]
d.\ i.
\[
\begin{gathered}
P\{\alpha+\tfrac1a+x^4(\alpha^3+\tfrac1{a^3})+x^{12}(\alpha^5+\tfrac1{a^5})+\mathinner{.\,.}\}\\[8pt]
\quad=\frac Qx\{1+xx(\alpha\alpha+\tfrac1{aa})+x^8(\alpha^4+\tfrac1{a^4})+\mathinner{.\,.}\}
\end{gathered}
\]
Nun ist
\[
P=\frac1{[xx]^2}\{1+xx(\alpha\alpha+\tfrac1{aa})+\mathinner{.\,.}\}
\]
Also
\[
Q=\frac x{[xx]}\{(\alpha+\tfrac1a)+x^4(\alpha^3+\tfrac1{a^3})+\mathinner{.\,.\,.}\}
\]
und unser Theorem
\[
\begin{gathered}
70.\quad{}
(x,\alpha y).(x,\tfrac ya)\\[8pt]
=\frac1{[xx]^2}\left\{\begin{gathered}
\phantom{{}+x}\{1+xx(\alpha\alpha+\tfrac1{aa})+x^8(\alpha^4+\tfrac1{a^4})+\mathinner{.\,.}\}\\[8pt]
\quad\times\{1+xx(yy+\tfrac1{yy})+x^8(y^4+\tfrac1{y^4})+\mathinner{.\,.}\}\\[1ex]
+x\{\alpha+\tfrac1a+x^4(\alpha^3+\tfrac1{a^3})+x^{12}(\alpha^5+\tfrac1{a^5})+\mathinner{.\,.}\}\\[8pt]
\quad\times\{y+\tfrac1y+x^4(y^3+\tfrac1{y^3})+x^{12}(y^5+\tfrac1{y^5})+\mathinner{.\,.}\}
\end{gathered}\right\}
\end{gathered}
\]

\SourceLeaf{467}

oder
\[
\begin{gathered}(x,\alpha y).(x,\tfrac ya)
 =\frac{[x^4]^2}{[xx]^2}\{(xx,\alpha\alpha).(xx,yy)
 \\[8pt]\quad{}+x\alpha y(xx,\alpha\alpha xx).(xx,xxyy)\}\end{gathered}
\]
(Man kann auch leicht die Reihe, wodurch $P$ multiplicirt ist, $=0$ machen,
durch $y=ix$)
\[
71.\quad{}
(x,y)+(x,\tfrac xy)\mathord{{}^{4}\!\surd}{\frac x{yy}}
 =(x^{\frac14},y^{\frac12})\frac{[x^{\frac12}]}{[xx]}
\]
\[
\begin{gathered}(x,\alpha x)=\frac1a(x,\tfrac xa),
\\[8pt]\quad{}\qquad
(x,\alpha xx)=\frac1{ax}(x,\alpha)\end{gathered}
\]
Den Satz 70 kann man auch so enonciren
\[
\begin{gathered}72.\quad{}
(x,\alpha).(x,\beta)=\frac{[x^4]^2}{[xx]^2}
 \{(xx,\alpha\beta).(xx,\tfrac a\beta)
 \\[8pt]\quad{}+x\alpha(xx,\alpha\beta xx).(xx,\tfrac{axx}\beta)\}\end{gathered}
\]
Hieraus folgt
\[
\begin{gathered}(x,\tfrac xa).(x,\tfrac x\beta)=\frac{[x^4]^2}{[xx]^2}
 \{(xx,\tfrac{xx}{a\beta}).(xx,\tfrac a\beta)
 \\[8pt]\quad{}+\alpha(xx,\alpha\beta).(xx,\tfrac{axx}\beta)\}\end{gathered}
\]
hieraus ferner
\[
\begin{gathered}73.\quad{}
(x,\alpha).(x,\beta)+(x,\tfrac xa).(x,\tfrac x\beta)\mathord{\surd}{\frac x{a\beta}}
 \\[8pt]\quad{}=\frac{[x]^2}{[xx]^2}.(x^{\frac12},\mathord{\surd}{\alpha\beta}).(x^{\frac12},\mathord{\surd}{\tfrac\beta a})\end{gathered}
\]
Nun ist
\[
\begin{gathered}
\frac{1+2x+2x^4+\mathinner{.\,.\,.}}{1+2x^5+2x^{20}+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{(ix^{\frac52},ix^{\frac32}).(ix^{\frac52},-ix^{\frac12})}
 {(ix^{\frac52},-ix^{\frac32}).(ix^{\frac52},ix^{\frac12})}\\[1ex]
\\[8pt]\quad{}=\frac{(-x^5,xx)(-x^5,-x)+x(-x^5,-x^3)(-x^5,x^4)}
 {(-x^5,xx)(-x^5,-x)-x(-x^5,-x^3)(-x^5,x^4)}
\end{gathered}
\]
Woraus der erste zu beweisende Satz von selbst folgt. Ebenso ist
\[
\begin{gathered}
\frac{1+2x+2x^4+\mathinner{.\,.\,.}}{1+2x^5+2x^{20}+\mathinner{.\,.\,.}}\\[8pt]
\quad=\dfrac{\begin{gathered}1-\varepsilon x\,.\,1-\varepsilon\varepsilon x\,.\,1-\varepsilon^3x\,.\,1-\varepsilon^4x\,.\,\\[6pt]1+\varepsilon xx\,.\,1+\varepsilon\varepsilon xx\,.\,1+\varepsilon^3xx\,.\,1+\varepsilon^4xx\mathinner{.\,.\,.}\end{gathered}}
 {\begin{gathered}1+\varepsilon x\,.\,1+\varepsilon\varepsilon x\,.\,1+\varepsilon^3x\,.\,1+\varepsilon^4x\,.\,\\[6pt]1-\varepsilon xx\,.\,1-\varepsilon\varepsilon xx\,.\,1-\varepsilon^3xx\,.\,1-\varepsilon^4xx\mathinner{.\,.\,.}\end{gathered}}\\[1ex]
\quad=\frac{1-\varepsilon^4\,.\,1-\varepsilon^3}{1+\varepsilon^4\,.\,1+\varepsilon}
 \cdot\frac{(ix^{\frac12},i\varepsilon x^{\frac12}).(ix^{\frac12},i\varepsilon\varepsilon x^{\frac12})}
 {(ix^{\frac12},-i\varepsilon x^{\frac12}).(ix^{\frac12},i\varepsilon\varepsilon x^{\frac12})}\\[1ex]
\quad=\frac{\varepsilon\varepsilon-\varepsilon^3\,.\,\varepsilon-\varepsilon^4}
 {\varepsilon\varepsilon+\varepsilon^3\,.\,\varepsilon+\varepsilon^4}
 \cdot\frac{(-x,-\varepsilon^3x).(-x,\varepsilon)-\varepsilon x(-x,\varepsilon^3xx)(-x,-\varepsilon x)}
 {(-x,-\varepsilon^3x).(-x,\varepsilon)+\varepsilon x(-x,\varepsilon^3xx)(-x,-\varepsilon x)}\\[1ex]
\quad=\frac{-\varepsilon+\varepsilon\varepsilon+\varepsilon^3-\varepsilon^4}
 {+\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4}
 \cdot\frac{(x,\varepsilon^3x).(x,-\varepsilon)+\varepsilon^3(x,-\varepsilon^3)(x,\varepsilon x)}
 {(x,\varepsilon^3x).(x,-\varepsilon)-\varepsilon^3(x,-\varepsilon^3)(x,\varepsilon x)}
\end{gathered}
\]
Woraus der zweite zu beweisende Satz von selbst folgt.

\SourceLeaf{468}

\[
\begin{gathered}
(x,x)=2(1+xx)^2(1+x^4)^2\mathinner{.\,.\,.}
       =2\frac{[x^4]^2}{[xx]^2}\\[8pt]
(x,1)=(1+x)^2\ (1+x^3)^2\mathinner{.\,.\,.}
       =\frac{[xx]^4}{[x]^2[x^4]^2}
\end{gathered}
\]
Man hat also
\[
\begin{gathered}(x,\alpha)^2=\frac{[x^4]^2}{[xx]^2}
\Bigl\{(xx,\alpha\alpha)\frac{[x^4]^4}{[xx]^2[x^8]^2}
\\[8pt]\quad{}+2x\alpha(xx,\alpha\alpha xx)\frac{[x^8]^2}{[x^4]^2}\Bigr\}\end{gathered}
\]

Durch die Entwickelung von $(x,y)^3$ erhält man
\[
\begin{gathered}P\Bigl\{1+x^3\Bigl(y^3+\frac{1}{y^3}\Bigr)+.\,.\Bigr\}
\\[8pt]\quad{}+Q\Bigl\{x^{\frac13}\Bigl(y+\frac1y\Bigr)
\\[8pt]\quad{}+x^{\frac43}\Bigl(yy+\frac1{yy}\Bigr)
+x^{\frac{16}3}\Bigl(y^4+\frac1{y^4}\Bigr)+.\,.\Bigr\}\end{gathered}
\]
also für $y=-\varepsilon x$
\[
\begin{gathered}(1-\varepsilon\varepsilon)^3\frac{[x^6]^3}{[x^2]^3}
\\[8pt]\quad{}=Qx^{-\frac23}\{\varepsilon-\varepsilon\varepsilon
-(\varepsilon-\varepsilon\varepsilon)xx-\mathinner{.\,.\,.}\}\end{gathered}
\]
oder
\[
\begin{gathered}3x^{\frac23}.\frac{[x^6]^3}{[x^2]^3}
\\[8pt]\quad{}=Q(1-xx-x^4+x^{10}+x^{14}-\mathinner{.\,.\,.})=[xx]Q\end{gathered}
\]
also
\[
Q=3x^{\frac23}.\frac{[x^6]^3}{[xx]^4}
\]

Durch Entwickelung von $(x,y).(x,-y)^2$ erhält man
\[
\begin{gathered}P^{\prime}\Bigl\{1+x^3\Bigl(y^3+\frac1{y^3}\Bigr)+\mathinner{.\,.\,.}\Bigr\}
\\[8pt]\quad{}+Q^{\prime}\Bigl\{x^{\frac13}\Bigl(y+\frac1y\Bigr)
+x^{\frac43}\Bigl(yy+\frac1{yy}\Bigr)+.\,.\Bigr\}\end{gathered}
\]
\[
\begin{gathered}(1-\varepsilon\varepsilon)(1+\varepsilon\varepsilon)^2
\frac{[x^6][x^8][x^{12}]^3}{[xx][x^4]^3[x^{24}]}
\\[8pt]\quad{}=Q^{\prime}x^{-\frac23}(\varepsilon-\varepsilon\varepsilon)[xx]\end{gathered}
\]
\[
Q^{\prime}=-x^{\frac23}.\frac{[x^6][x^8][x^{12}]^3}{[xx]^2[x^4]^3[x^{24}]}
\]

Man folgert hieraus leicht, dass man setzen darf
\[
T(x,y)^3+U(x,y)(x,-y)^2=(x^3,y^3)
\]
so dass $T$ und $U$ Functionen von $x$. Um sie zu bestimmen setzen wir

\SourceLeaf{469}

\[
\begin{gathered}1)\qquad y=x\qquad\text{so wird}\qquad
T(x,x)^3=(x^3,x^3)\\[8pt]\quad{}\quad\text{oder}\quad
T=\tfrac14\frac{[x^{12}]^2[xx]^6}{[x^6]^2[x^4]^6}\end{gathered}
\]
\[
2)\qquad y=-\varepsilon x\quad\text{so wird}\quad
T(x,-\varepsilon x)^2=U(x,+\varepsilon x)^2
\]
oder
\[
T\frac{(1-\varepsilon\varepsilon)^2[x^6]^2}{[xx]^2}
=\frac{[x^{12}]^2[xx]^2}{[x^6]^2[x^4]^2}U(1+\varepsilon\varepsilon)^2
\]
oder
\[
T=-\tfrac13 U\frac{[xx]^4[x^{12}]^2}{[x^6]^4[x^4]^2}
\]
oder
\[
U=-\tfrac34\frac{[x^6]^2[xx]^2}{[x^4]^4}
\]
folglich
\[
\begin{gathered}\frac{T\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^3
+U\dfrac{(x,-y)}{(x,y)}}
{T+U\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^2}
=\frac{(x^3,-y^3)}{(x^3,y^3)}\end{gathered}
\]
also
\[
\begin{gathered}\frac{\dfrac{[xx]^4}{[x^4]^2}
\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^3
-3\dfrac{[x^6]^4}{[x^{12}]^2}\dfrac{(x,-y)}{(x,y)}}
{\dfrac{[xx]^4}{[x^4]^2}
-3\dfrac{[x^6]^4}{[x^{12}]^2}
\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^2}
=\frac{(x^3,-y^3)}{(x^3,y^3)}\end{gathered}
\]
\begin{center}\rule{.23\textwidth}{.3pt}\end{center}

\clearpage\selectlanguage{german}\fancyhead[L]{\small HUNDERT THEOREME ÜBER DIE NEUEN TRANSSCENDENTEN.}\pdfbookmark[0]{Hundert Theoreme über die neuen Transscendenten IV}{orig-transscendentes-iv}\hypertarget{orig-transscendentes-iv}{}\zlabel{orig-transscendentes-iv}\SourceLeaf{470}

\begin{center}
[IV.]\par
\bigskip
\textbf{HUNDERT THEOREME ÜBER DIE NEUEN TRANSSCENDENTEN.}\par
\medskip
\rule{.09\textwidth}{.3pt}\par
\bigskip
\pdfbookmark[1]{Art. 1}{orig-transscendentes-iv-art-1}1.
\end{center}
Es sei
\[
\begin{gathered}
T={}1+\frac{a^n-1}{a-1}.t
+\frac{a^n-1.a^n-a}{a-1.aa-1}.tt
\\[8pt]\quad{}+\frac{a^n-1.a^n-a.a^n-aa}{a-1.aa-1.a^3-1}.t^3\\[8pt]
+\frac{a^n-1.a^n-a.a^n-aa.a^n-a^3}
{a-1.aa-1.a^3-1.a^4-1}.t^4+\text{u.\,s.\,w.}
\end{gathered}
\]
indem wir $n,a,t$ ganz unbestimmt lassen. So oft $n$ eine ganze nicht negative
Zahl ist, bricht die Reihe offenbar ab und besteht aus $n+1$ Gliedern, auch sind
dann, wie wir in der Abhandlung \textit{Summatio quarundam serierum singularium} gezeigt haben, alle Coëfficienten ungebrochene Functionen von $a$. Ist aber $n$ gebrochen oder negativ, so findet beides nicht Statt.

Indem man $T$ mit $1+a^n t$ multiplicirt erhält man
\[
\begin{gathered}T.(1+a^n t)=1+\frac{a^{n+1}-1}{a-1}.t
+\frac{a^{n+1}-1.a^{n+1}-a}{a-1.aa-1}.tt
\\[8pt]\quad{}+\frac{a^{n+1}-1.a^{n+1}-a.a^{n+1}-aa}{a-1.aa-1.a^3-1}.t^3
+\text{etc.}\end{gathered}
\]

Indem man also in $T$ das Element $n$ als veränderlich ansieht, und sich
des Functionalzeichens $\Theta$ bedient, dass
\[
T=\Theta n
\]
wird man haben
\[
\Theta(n+1)=(1+a^n t)\Theta n
\]
Hieraus folgt das 1.\ \textsc{Theorem.}

\SourceLeaf{471}

\begin{center}
\textit{Wenn $n$ eine ganze positive Zahl bedeutet, ist}
\end{center}
\[
\begin{gathered}
1+\frac{a^n-1}{a-1}\,t
 +\frac{a^n-1.a^n-a}{a-1.aa-1}\,tt
 \\[8pt]\quad{}+\frac{a^n-1.a^n-a.a^n-aa}{a-1.aa-1.a^3-1}\,t^3
 +\text{etc.}\ .\ .
\\[8pt]
\qquad=(1+t)(1+at)(1+aat)(1+a^3t)\mathinner{.\,.\,.}(1+a^{n-1}t)
\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{orig-transscendentes-iv-art-2}\centerline{2.}\nobreak\smallskip
Wenn wir $T$ auf folgende Art schreiben
\[
\begin{gathered}
1+\frac{1-a^n}{1-a}\,t
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.att
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.
  \frac{1-a^{n-2}}{1-a^3}\,a^3t^3
\\[8pt]
\qquad\\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.
  \frac{1-a^{n-2}}{1-a^3}.\frac{1-a^{n-3}}{1-a^4}.a^6.t^4
 +\text{etc.}
\end{gathered}
\]
wo die Exponenten von $a$ die Trigonalzahlen sein werden, so erhellet,
dass das letzte Glied sein wird
\[
a^{\frac12(nn-n)}t^n=y^n
\]
wenn wir $a^{\frac12(n-1)}t=y$ setzen. Die ganze Reihe wird dann,
indem wir das letzte Glied mit dem ersten, das vorletzte mit dem zweiten
etc. zusammenfassen, für ein gerades $n$
\[
\begin{gathered}
(1+y^n)+\frac{1-a^n}{1-a}\,t(1+y^{n-2})
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\,at(1+y^{n-4})+.\ .
\\[8pt]
\qquad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}..\frac{1-a^{\frac12n+3}}{1-a^{\frac12n-1}}
 a^{\frac12(\frac12n-1)(\frac12n-2)}t^{\frac12n-1}(1+yy)
\\[8pt]
\qquad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}..\frac{1-a^{\frac12n+1}}{1-a^{\frac12n}}
 a^{\frac12.\frac12n.\frac12n-1}t^{\frac12n}
\end{gathered}
\]
indem das mittelste Glied isolirt stehen bleibt. Bezeichnen wir dasselbe
durch $A$ und setzen $a=xx$, so wird die Reihe
\[
\begin{gathered}
A\bigl\{1+\frac{1-x^n}{1-x^{n+2}}\,x(y+y^{-1})
 \\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}\,x^4(yy+y^{-2})
\\[8pt]
+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.
 \frac{1-x^{n-4}}{1-x^{n+6}}\,x^9(y^3+y^{-3})+\mathinner{.\,.}\bigr\}
\end{gathered}
\]
u.\,s.\,w. welche Reihe aus $\frac12(n+2)$ Gliedern besteht und dann abbricht.

Unser Product $(1+t)(1+at)(1+aat)..(1+a^{n-1}t)$ hingegen verwandelt sich


\SourceLeaf{472}

\[
(1+\frac{y}{x^{n-1}})(1+\frac{y}{x^{n-3}})(1+\frac{y}{x^{n-5}})\mathinner{.\,.\,.}(1+x^{n-1}y)
\]
Das Product der ersten Hälfte der Factoren
\[
\begin{gathered}=\frac{y^{\frac12n}}{x^{\frac14nn}}.(1+\frac{x^{n-1}}y)(1+\frac{x^{n-3}}y)\\[8pt]\quad{}(1+\frac{x^{n-5}}y)\mathinner{.\,.}(1+\frac{x^3}y)(1+\frac{2}{y}\end{gathered}
\]
wozu noch die übrigen kommen
\[
(1+xy)(1+x^3y(1+x^5y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\]
Da nun
\[
\begin{gathered}A=\frac{1-x^{n+2}}{1-xx}.\frac{1-x^{n+4}}{1-x^4}.\frac{1-x^{n+6}}{1-x^6}\mathinner{.\,.}\frac{1-x^{2n}}{1-x^n}\\[8pt]\quad{}.\frac{y^{\frac12n}}{x^{\frac14nn}}\end{gathered}
\]
wird, so verwandelt sich das erste \textsc{Theorem} in folgendes \textsc{zweite}: \textit{für ein gerades $n$ wird:}
\[
\begin{gathered}
1+\frac{1-x^n}{1-x^{n+2}}.x(y+\frac1y)
\\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.x^4(yy+\frac1{yy})\\[8pt]
\quad\\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.\frac{1-x^{n-4}}{1-x^{n+6}}.x^9(y^3+y^{-3})+\text{etc.}\\[8pt]
=(1+xy)(1+x^3y(1+x^5y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\\[8pt]\quad{}(1+\frac xy)(1+\frac{x^3}y)(1+\frac{x^5}y)\mathinner{.\,.\,.}(1+\frac{x^{n-1}}y)\\[8pt]
\quad\times\frac{1-xx}{1-x^{n+2}}.\frac{1-x^4}{1-x^{n+4}}.\frac{1-x^6}{1-x^{n+6}}\mathinner{.\,.}\frac{1-x^n}{1-x^{2n}}
\end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{orig-transscendentes-iv-art-3}\centerline{3.}\nobreak\smallskip
Ist $n$ ungerade, so stellt sich die Reihe so dar:
\[
\begin{gathered}
(1+y^n)+\frac{1-a^n}{1-a}t(1+y^{n-2})
\\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}att(1+y^{n-4})+\mathinner{.\,.}\\[8pt]
\quad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\mathinner{.\,.}\frac{1-a^{\frac12(n+3)}}{1-a^{\frac12(n-3)}}\\[8pt]\quad{}a^{\frac18(n-3)(n-5)}t^{\frac12(n-3)}(1+y^3)\\[8pt]
\quad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\mathinner{.\,.}\frac{1-a^{\frac12(n+3)}}{1-a^{\frac12(n-1)}}\\[8pt]\quad{}a^{\frac12.\frac12(n-1)\frac12(n-3)}t^{\frac12(n-1)}(1+y)
\end{gathered}
\]
Machen wir wie vorher $a=xx$ und setzen das Glied, welches hier das letzte ist, $=Bx^{\frac14}.(y^{\frac12}+y^{-\frac12})$, so wird die Reihe
\[
\begin{gathered}
=B\{x^{\frac14}(y^{\frac12}+y^{-\frac12})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]
+\frac{1-x^{n-1}}{1-x^{n+3}}.\frac{1-x^{n-3}}{1-x^{n+5}}x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\}
\end{gathered}
\]

\SourceLeaf{473}

welche Reihe aus $\frac12(n+1)$ Gliedern besteht und dann abbricht. Von unserm Product stellen wir die ersten $\frac12(n-1)$ Factoren so dar
\[
\begin{gathered}\frac{y^{\frac12(n-1)}}{x^{\frac14(nn-1)}}.(1+\frac{x^{n-1}}y)(1+\frac{x^{n-3}}y)\\[8pt]\quad{}(1+\frac{x^{n-5}}y)\mathinner{.\,.}(1+\frac{xx}y)\end{gathered}
\]
wozu noch kommt
\[
(1+y)(1+xxy)(1+x^4y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\]
Da nun
\[
\begin{gathered}
B=\frac{1-x^{n+3}}{1-xx}.\frac{1-x^{n+5}}{1-x^4}.\frac{1-x^{n+7}}{1-x^6}\mathinner{.\,.}\frac{1-x^{2n}}{1-x^{n-1}}.
\\[8pt]\quad{}\frac{x^{\frac14nn-n+\frac34}.y^{\frac12(n-1)}y^{\frac12}}{x^{\frac12nn-n+\frac12}.x^{\frac14}}\\[8pt]
=\frac{1-x^{n+3}}{1-xx}\mathinner{.\,.\,.}\frac{1-x^{2n}}{1-x^{n-1}}.\frac{y^{\frac12n}}{x^{\frac14nn}}
\end{gathered}
\]
so ergibt das erste \textsc{Theorem} folgendes \textsc{dritte}: \textit{für ein ungerades $n$ ist}
\[
\begin{gathered}
x^{\frac14}(y^{\frac12}+y^{-\frac12})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}.x^{\frac94}(y^{\frac32}+y^{-\frac32})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}.x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\\[8pt]
=x^{\frac14}(y^{\frac12}+y^{-\frac12})(1+xxy)(1+x^4y)(1+x^6y)\mathinner{.\,.\,.}(1+x^{n-1}y)\\[8pt]
\quad\times(1+\frac{xx}y)\quad(1+\frac{x^4}y)\quad(1+\frac{x^6}y)\mathinner{.\,.\,.\,.}(1+\frac{x^{n-1}}y)\\[8pt]
\quad\times\frac{1-xx}{1-x^{n+3}}.\frac{1-x^4}{1-x^{n+5}}.\frac{1-x^6}{1-x^{n+7}}\mathinner{.\,.\,.\,.\,.}\frac{1-x^{n-1}}{1-x^{2n}}
\end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{orig-transscendentes-iv-art-4}\centerline{4.}\nobreak\smallskip
Wenn man $n$ ins unendliche wachsen lässt, so verwandeln sich die Reihen und Producte des zweiten und dritten Theorems in unendliche Reihen und Producte. In dieser Gestalt ist das \textsc{vierte Theorem}
\[
\begin{gathered}
1+x(y+\frac1y)+x^4(yy+\frac1{yy})+x^9(y^3+\frac1{y^3})+\text{etc. in inf.}\\[8pt]
=(1+xy)(1+\frac xy)(1+x^3y)(1+\frac{x^3}y)\\[8pt]\quad{}(1+x^5y)(1+\frac{x^5}y)\mathinner{.\,.\,.}\\[8pt]
\quad\times(1-xx)(1-x^4)(1-x^6)(1-x^8)\mathinner{.\,.}
\end{gathered}
\]
und \textsc{das fünfte}
\[
\begin{gathered}
x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]\quad{}+x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc. in inf.}\\[8pt]
=x^{\frac14}(y^{\frac12}+y^{-\frac12}).(1+xxy)(1+x^4y)(1+x^6y)\mathinner{.\,.}\\[8pt]
\quad\times(1+\frac{xx}y)\quad(1+\frac{x^4}y)\quad(1+\frac{x^6}y)\mathinner{.\,.}\\[8pt]
\quad\times(1-xx)\quad(1-x^4)\quad(1-x^6)\mathinner{.\,.}
\end{gathered}
\]

\SourceLeaf{474}

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{orig-transscendentes-iv-art-5}\centerline{5.}\nobreak\smallskip
Die Functionen, welche durch das vierte und fünfte Theorem in unendliche Producte entwickelt werden, sind von grosser Wichtigkeit, und es wird gut sein sie hier durch besondere Functionalzeichen zu bezeichnen. Wir schreiben daher
\[
P(x,y)=1+x(y+y^{-1})+x^4(yy+y^{-2})+x^9(y^3+y^{-3})+\text{etc.}
\]
\[
\begin{gathered}R(x,y)=x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]\quad{}+x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\end{gathered}
\]
zugleich auch
\[
Q(x,y)=1-x(y+y^{-1})+x^4(yy+y^{-2})-x^9(y^3+y^{-3})+\text{etc.}
\]
wo also $Q(x,y)=P(-x,y)=P(x,-y)$ wird. Der einfachste Werth, welcher $y$ beigelegt werden kann, ist $1$ und da die demselben entsprechenden Werthe unserer Function von besonders grosser Wichtigkeit sind und häufig vorkommen werden, so schreiben wir der Kürze wegen statt $P(x,1),Q(x,1),R(x,1)$ schlechtweg $Px,Qx,Rx$. Wir bemerken noch, dass wo ein Exponent sich blos auf das Argument einer Function bezieht, dieses durch Klammern bezeichnet wird wie $P(x^3)$, ohne Klammern ist immer vorauszusetzen, dass es sich auf die Function bezieht, also $Px^3$ so viel bedeutet wie $(Px)^3$. Also
\[
\begin{gathered}
Px=1+2x+2x^4+\mathord{.}\\[8pt]
Qx=1-2x+2x^4-\mathord{.}\\[8pt]
Rx=2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathord{.}
\end{gathered}
\]
Endlich wollen wir durch das Functionalzeichen $F$ in dieser Abhandlung das unendliche Product ausdrücken
\[
Fx=(1-x)(1-xx)(1-x^3)(1-x^4)\mathinner{.\,.\,.}
\]
In diesen Zeichen erscheinen die beiden letzten Theoreme so
\[
\begin{gathered}\text{4.}\qquad P(x,y)=(1+xy)(1+\frac xy)(1+x^3y)(1+\frac{x^3}y)\\[8pt]\quad{}(1+x^5y)(1+\frac{x^5}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]
\[
\begin{gathered}\text{5.}\qquad R(x,y)=x^{\frac14}(y^{\frac12}+y^{-\frac12})(1+xxy)(1+\frac{xx}y)\\[8pt]\quad{}(1+x^4y)(1+\frac{x^4}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]
Und so ist offenbar
\[
\begin{gathered}\text{6.}\qquad Q(x,y)=(1-xy)(1-\frac xy)(1-x^3y)(1-\frac{x^3}y)\\[8pt]\quad{}(1-x^5y)(1-\frac{x^5}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]

\SourceLeaf{475}

ferner indem man $y=1$ setzt
\[
\begin{gathered}
7.\quad Px=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)\\[8pt]\quad{}(1+x^5)^2(1-x^6)\mathinner{.\,.\,.}\\[8pt]
8.\quad Qx=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)\\[8pt]\quad{}(1-x^5)^2(1-x^6)\mathinner{.\,.\,.}\\[8pt]
9.\quad Rx=2x^{\frac14}(1+xx)^2(1-xx)\\[8pt]\quad{}(1+x^4)^2(1-x^4)(1+x^6)^2(1-x^6)\mathinner{.\,.}
\end{gathered}
\]
Substituirt man hier $1+x=\dfrac{1-xx}{1-x}$, $1+x^3=\dfrac{1-x^6}{1-x^3}$ u.\,s.\,w. so verwandeln diese Ausdrücke sich in folgende
\[
\begin{gathered}
10.\quad Px=\frac{(Fxx)^5}{(Fx)^2(Fx^4)^2}\\[8pt]
11.\quad Qx=\frac{(Fx)^2}{Fxx}\\[8pt]
12.\quad Rx=2x^{\frac14}\frac{(Fx^4)^2}{Fxx}
\end{gathered}
\]
hieraus ergibt sich ferner
\[
\begin{gathered}
13.\quad Px.Qx=(Qxx)^2\\[8pt]
14.\quad Px.Rx=\tfrac12(R\mathord{\surd}{x})^2\qquad\text{oder was dasselbe ist}
\end{gathered}
\]
\[
Pxx.Rxx=\tfrac12(Rx)^2,\qquad Rxx=\frac{(Rx)^2}{2Pxx}
\]
\[
Qxx(Rx)^2=4x^{\frac12}.(Fx^4)^3\qquad\text{also}
\]
\[
\begin{gathered}15.\quad Fx\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{Q(x^{\frac12})(Rx^{\frac14})^2}{4x^{\frac18}}}
\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{P(x^{\frac12})Q(x^{\frac12})R(x^{\frac12})}{2x^{\frac18}}}
\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{(Qx)^2R(x^{\frac12})}{2x^{\frac18}}}\end{gathered}
\]
ferner
\[
\begin{gathered}
16.\quad Px+Qx=2P(x^4)\\[8pt]
17.\quad Px-Qx=2R(x^4)
\end{gathered}
\]
Also durch Multiplication nach 14
\[
18.\quad (Px)^2-(Qx)^2=2(Rxx)^2
\]
Bedeutet ferner $i$ die imaginäre Grösse $\mathord{\surd}{-1}$, so wird
\[
\begin{gathered}
19.\quad Px+iQx=(1+i)Q(ix)\\[8pt]
20.\quad Px-iQx=(1-i)P(ix)
\end{gathered}
\]
Also durch Multiplication

\SourceLeaf{476}

\[
21.\quad (Px)^2+(Qx)^2=2(Pxx)^2
\]
und aus der Multiplication von 18 und 21 mit Zuziehung von 14
\[
22.\quad (Px)^4-(Qx)^4=(Rx)^4
\]
Man sieht also, dass $(Pxx)^2$ das arithmetische Mittel zwischen $(Px)^2$ und $(Qx)^2$ ist, und da nach 13. die Grösse $(Qxx)^2$ das geometrische Mittel zwischen denselben Grössen vorstellt und da (\textit{Theor. attract. el. p.}) wenn zwei Grössenreihen
\[
\begin{array}{llll}
m,&m^{\prime},&m^{\prime\prime},&m^{\prime\prime\prime}\mathinner{.\,.\,.}\\[8pt]
n,&n^{\prime},&n^{\prime\prime},&n^{\prime\prime\prime}\mathinner{.\,.\,.}
\end{array}
\]
so verbunden sind, dass $m^{(\lambda)}$ immer das arithmetische $n^{(\lambda)}$ das geometrische Mittel zwischen $m^{(\lambda-1)}$ und $n^{(\lambda-1)}$ ist, man die gemeinschaftliche Grenze das arithmetisch geometrische Mittel von $m$, $n$ oder von irgend ein Paar zusammengehörigen Grössen der beiden Reihen nennt, so ergibt sich das höchst wichtige \textsc{Theorem} (23):

\textit{Das Arithmetisch Geometrische Mittel zwischen $(Px)^2$ und $(Qx)^2$ ist allemal $=1$.}

Nach dem, was wir am angezeigten Orte bewiesen haben, ist also auch
\[
24.\quad\text{\textit{das Integral}}\qquad
\int\frac{\mathrm{d}\varphi}{\mathord{\surd}{((Px)^4\cos\varphi^2+(Qx)^4\sin\varphi^2)}}
\]
\textit{von $\varphi=0$ bis $\varphi=2\pi$ ausgedehnt $=2\pi$ oder auch von $\varphi=0$ bis $\varphi=\tfrac12k\pi$, wenn $k$ irgend eine ganze Zahl bedeutet, $=\tfrac12k\pi$.}

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{orig-transscendentes-iv-art-6}\centerline{6.}\nobreak\smallskip
Um den Zusammenhang des Algorithmus des arithmetisch geometrischen Mittels mit unsern Functionen noch weiter zu entwickeln, bemerken wir zuvörderst, dass wenn
\[
\begin{gathered}\frac{n}{m}=\frac{(Qx)^2}{(Px)^2}\ \text{und}\ m=\mu Px^2,\\[8pt]\quad{}\qquad n=\mu Qx^2,\\[8pt]\quad{}\qquad mm-nn=\mu\mu(R)^4\end{gathered}
\]
gesetzt wird, man hat

\SourceLeaf{477}

\[
\begin{gathered}
m^{\prime}=\mu(Pxx)^2, n^{\prime}=\mu(Qxx)^2,\\[6pt]m^{\prime}m^{\prime}-n^{\prime}n^{\prime}=\mu\mu(Rxx)^4\\[8pt]
m^{\prime\prime}=\mu(Px^4)^2,n^{\prime\prime}=\mu(Qx^4)^2,\\[6pt]m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime}=\mu\mu(Rx^4)^4\\[8pt]
m^{\prime\prime\prime}=\mu(Px^8)^2,n^{\prime\prime\prime}=\mu(Qx^8)^2,\\[6pt]m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime}=\mu\mu(Rx^8)^4\\[8pt]
m^{\prime\prime\prime\prime}=\mu(Px^{16})^2,n^{\prime\prime\prime\prime}=\mu(Qx^{16})^2,\\[6pt]m^{\prime\prime\prime\prime}m^{\prime\prime\prime\prime}-n^{\prime\prime\prime\prime}n^{\prime\prime\prime\prime}=\mu\mu(Rx^{16})^4
\end{gathered}
\]
u.\,s.\,w. oder allgemein
\[
\begin{gathered}m^{(\lambda)}=\mu(Px^{2^\lambda})^2,\\[8pt]\quad{}\qquad
n^{(\lambda)}=\mu(Qx^{2^\lambda})^2,\\[8pt]\quad{}\qquad
m^\lambda m^\lambda-n^\lambda n^\lambda=\mu\mu(Rx^{2^\lambda})^4\end{gathered}
\]
und dass offenbar $\mu$ das arithmetisch geometrische Mittel zwischen $m$ und $n$ selbst ist. So bald wir also den Werth von $x$, welcher vorgegebenen Werthen von $m$ und $n$ entspricht, zu bestimmen im Stande sind, werden wir jedes Glied der Reihen
\[
\begin{array}{lll}
m,&m^{\prime},&m^{\prime\prime}\mathinner{.\,.}\\[8pt]
n,&n^{\prime},&n^{\prime\prime}\mathinner{.\,.}
\end{array}
\]
unmittelbar darstellen, auch die Reihen interpoliren und rückwärts fortsetzen können. Das nächstliegende Mittel $x$ zu bestimmen ist folgendes.

Man sieht leicht, dass die Glieder der Reihe
\[
\begin{gathered}
h=\Bigl(\frac{Rx}{2}\Bigr)^4,\qquad
h^{\prime}=\Bigl(\frac{Rxx}{2}\Bigr)^2,\qquad
h^{\prime\prime}=\frac{Rx^4}{2},\qquad
\\[8pt]\quad{}h^{\prime\prime\prime}=\Bigl(\frac{Rx^8}{2}\Bigr)^{\frac12},\\[8pt]
h^{\prime\prime\prime\prime}=\Bigl(\frac{Rx^{16}}{2}\Bigr)^{\frac14},\qquad
h^{\mathrm{v}}=\Bigl(\frac{Rx^{32}}{2}\Bigr)^{\frac18}\mathinner{.\,.\,.}
\end{gathered}
\]
sich dem $x$ immer mehr nähern, so dass $x$ die Grenze derselben ist. Man hat also
\[
x=h.\frac{h^{\prime}}{h}.\frac{h^{\prime\prime}}{h^{\prime}}.\frac{h^{\prime\prime\prime}}{h^{\prime\prime}}.\frac{h^{\prime\prime\prime\prime}}{h^{\prime\prime\prime}}\mathinner{.\,.\,.}
\]
Nun ist aber nach 14
\[
\begin{gathered}\frac{h}{h^{\prime}}=(Pxx)^2\ \text{und so}\ \frac{h^{\prime}}{h^{\prime\prime}}=Px^4,\\[8pt]\quad{}\qquad
\frac{h^{\prime\prime}}{h^{\prime\prime\prime}}=(Px^8)^{\frac12},\\[8pt]\quad{}\qquad
\frac{h^{\prime\prime\prime}}{h^{\prime\prime\prime\prime}}=(Px^{16})^{\frac14}\end{gathered}
\]
Also
\[
\begin{gathered}
x=\frac{h}{(Pxx)^2.Px^4.(Px^2)^{\frac12}.(Px^{16})^{\frac14}\mathinner{.\,.}}\\[8pt]
=\frac{h}{\dfrac{m^{\prime}}{\mu}.\Bigl(\dfrac{m^{\prime\prime}}{\mu}\Bigr)^{\frac12}.\Bigl(\dfrac{m^{\prime\prime\prime}}{\mu}\Bigr)^{\frac14}.\Bigl(\dfrac{m^{\prime\prime\prime\prime}}{\mu}\Bigr)^{\frac18}\mathinner{.\,.\,.}}
\end{gathered}
\]

\SourceLeaf{478}

wir haben folglich
\[
\begin{gathered}25.\quad x=\frac{mm-nn}{16m^{\prime}\mu\Bigl(\dfrac{m^{\prime\prime}}{\mu}\Bigr)^{\frac12}.\Bigl(\dfrac{m^{\prime\prime\prime}}{\mu}\Bigr)^{\frac14}.\Bigl(\dfrac{m^{\prime\prime\prime\prime}}{\mu}\Bigr)^{\frac18}\mathinner{.\,.}}\end{gathered}
\]
wofür man auch schreiben kann
\[
\begin{gathered}x=\frac{mm-nn}{16m^{\prime}m^{\prime\prime}}.\Bigl(\frac{m^{\prime\prime}}{m^{\prime\prime\prime}}\Bigr)^{\frac12}.\Bigl(\frac{m^{\prime\prime\prime}}{m^{\prime\prime\prime\prime}}\Bigr)^{\frac14}.\Bigl(\frac{m^{\prime\prime\prime\prime}}{m^{\mathrm{v}}}\Bigr)^{\frac18}\mathinner{.\,.\,.}\end{gathered}
\]
Da die Glieder $m^{\prime}$, $m^{\prime\prime}$, $m^{\prime\prime\prime}$ sich äusserst schnell der Gleichheit nähern so erhält man $x$ mit grösster Bequemlichkeit.
\begin{center}\rule{0.25\textwidth}{0.3pt}\end{center}

\clearpage\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSSCENDENTEN. V.}\pdfbookmark[0]{Zur Theorie der neuen Transscendenten V}{orig-transscendentes-v}\hypertarget{orig-transscendentes-v}{}\zlabel{orig-transscendentes-v}\SourceLeaf{479}

\begin{center}[V.]\par\rule{.10\linewidth}{.3pt}\end{center}

\pdfbookmark[1]{Art. 1}{orig-transscendentes-v-art-1}\begin{center}[1.]\par\emph{Allgemeines Theorem} (1827 Aug. 6)\end{center}
\[
\begin{gathered}P(x,ty).P\Bigl(x,\frac yt\Bigr)=P(xx,tt).P(xx,yy)\\[8pt]\quad{}+R(xx,tt).R(xx,yy)\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{orig-transscendentes-v-art-2}\centerline{[2.]}\nobreak\smallskip
Durch Zerlegung in Factoren bestätigt sich leicht,
\[
(1+x)(1+x^3)(1+x^5)(1+x^7)\ .\ .\ .\ .=M
\]
gesetzt:
\[
\begin{gathered}
P(ix^{\frac32},\quad ix^{\frac12})=\frac{P(x,1)}{M}\\[8pt]
P(ix^{\frac32},-ix^{\frac12})=\frac{P(x^3,1)}{M}
\end{gathered}
\]
also durch Addition
\[
\begin{gathered}
P(x,1)+P(x^3,1)=2M.P(x^6,-x)\\[8pt]
P(x,1)-P(x^3,1)=2Mx.P(x^6,-x^5)
\end{gathered}
\]
also
\[
\begin{gathered}
P(x,1)^2-P(x^3,1)^2
\\[8pt]\quad{}=4MMx.F(x^{12}).(1-x)(1-x^5)\\[8pt]\quad{}(1-x^7)(1-x^{11})(1-x^{13})\ .\ .\ .\\[8pt]
\\[8pt]\quad{}=4MMx.\frac{Fx.F(x^6).F(x^{12})}{Fxx.F(x^3)}
\\[8pt]\quad{}=2\surd\frac{pP}{r}\ R^{\frac32}
\end{gathered}
\]

\SourceLeaf{480}

\[
\begin{gathered}
P(x,xt)=\frac{1}{x^{\frac14}\surd t}R(x,t)\\[8pt]
R(x,xt)=\frac{1}{x^{\frac14}\surd t}P(x,t)
\end{gathered}
\]
\[
\begin{gathered}P(x,1)^2.P(x,y)^2=Q(x,1)^2.Q(x,y)^2\\[8pt]\quad{}+R(x,1)^2.R(x,y)^2\end{gathered}
\]
\[
\begin{gathered}
P(x,y).Q(x,y)=Q(xx,1).Q(xx,yy)\\[8pt]
P(x,y)^2+Q(x,y)^2=2P(xx,1).P(xx,yy)\\[8pt]
P(x,y)^2-Q(x,y)^2=2R(xx,1).R(xx,yy)
\end{gathered}
\]
\[
\begin{gathered}P(x,y).P(xx,yy)=P(x^6,1).P(x^3,y^3)
\\[8pt]\quad{}+\tfrac12\{P(x^{\frac23},1)-P(x^6,1)\}.
\{P(x^{\frac13},y)-P(x^3,y^3)\}\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{orig-transscendentes-v-art-3}\centerline{[3.]}\nobreak\smallskip
\[
\begin{gathered}
P(x^3,1)=P,\qquad Q(x^3,1)=Q,\qquad R(x^3,1)=R\\[8pt]
P(x,1)=p,\qquad Q(x,1)=q,\qquad R(x,1)=r
\end{gathered}
\]
\[
\begin{gathered}
pqr^3.P(x^3,y^3)=pqR.P(x,y)^3\\[8pt]\quad{}+3PQR.P(x,y).Q(x,y)^2\\[8pt]
pq^3r.P(x^3,y^3)=prQ.P(x,y)^3\\[8pt]\quad{}-3PQR.P(x,y).R(x,y)^2
\end{gathered}
\]
\[
\begin{gathered}
3pPQR=r^3Q-q^3R\\[8pt]
3qPQR=r^3P-p^3R\\[8pt]
3rPQR=p^3Q-q^3P
\end{gathered}
\]
\[
3PPQQ=PPqq+ppQQ+ppqq
\]
\[
\begin{gathered}
3pP=\frac{r^3}{R}-\frac{q^3}{Q}=\frac{3Q^3}{q}-\frac{3R^3}{r}\\[8pt]
3qQ=\frac{r^3}{R}-\frac{p^3}{P}=\frac{3P^3}{p}-\frac{3R^3}{r}\\[8pt]
3rR=\frac{p^3}{P}-\frac{q^3}{Q}=\frac{3Q^3}{q}-\frac{3P^3}{p}
\end{gathered}
\]
\[
\begin{gathered}
\frac{r^4+3R^4}{rR}=\frac{q^4+3Q^4}{qQ}=\frac{p^4+3P^4}{pP}\\[8pt]
=4+24xx+24x^6+24x^8\\[8pt]\quad{}+48x^{14}+24x^{18}+24x^{24}+48x^{26}\\[8pt]
=8P(xx,1)P(x^6,1)-4Q(xx,1)Q(x^6,1)\\[8pt]\quad{}\ ?\quad\text{würde dann sein}\\[8pt]
=4\surd(pp+qq)(PP+QQ)-4\surd pqPQ\\[8pt]
=2\surd(pp+qq)(PP+QQ)+2\surd(pp-qq)(PP-QQ)
\end{gathered}
\]

\SourceLeaf{481}

\[
\begin{gathered}
\frac{dp}{p}-\frac{dP}{P}=+\tfrac12qrQR.\frac{dx}{x}\\[8pt]
\frac{dq}{q}-\frac{dQ}{Q}=-\tfrac12prPR.\frac{dx}{x}\\[8pt]
\frac{dr}{r}-\frac{dR}{R}=+\tfrac12pqPQ.\frac{dx}{x}
\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{orig-transscendentes-v-art-4}\centerline{[4.]}\nobreak\smallskip
So wie
\[
x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})+.\ +\ .\ .\ .
\]
durch $R(x,y)$ bezeichnet ist, so wollen wir noch
\[
x^{\frac14}(y^{\frac12}-y^{-\frac12})-x^{\frac94}(y^{\frac32}-y^{-\frac32})+.\ -\ .\ .\ .
\]
durch $S(x,y)$ bezeichnen. Man hat dann
\[
iS(x,y)=R(x,-y)
\]
\[
\begin{gathered}
S(x,y)=\frac{\surd[Q(x,1)^2.P(x,y)^2-P(x,1)^2.Q(x,y)^2]}{R(x,1)}\\[8pt]
=\frac{\surd[P(x,1)^2.R(x,y)^2-R(x,1)^2.P(x,y)^2]}{Q(x,1)}
\end{gathered}
\]
\[
\begin{gathered}
R(x,y).S(x,y)=Q(xx,1).S(xx,yy)\\[8pt]
R(x,y)^2+S(x,y)^2=2P(xx,1).R(xx,yy)\\[8pt]
R(x,y)^2-S(x,y)^2=2R(xx,1).P(xx,yy)
\end{gathered}
\]
\[
\begin{gathered}
R(x,y).R(x,z)+S(x,y).S(x,z)\\[8pt]\quad{}=2R(xx,yz).P\Bigl(xx,\frac yz\Bigr)\\[8pt]
R(x,y).R(x,z)-S(x,y).S(x,z)\\[8pt]\quad{}=2R\Bigl(xx,\frac yz\Bigr).P(xx,yz)\\[8pt]
R(x,y).S(x,z)+S(x,y).R(x,z)\\[8pt]\quad{}=2S(xx,yz).Q\Bigl(xx,\frac yz\Bigr)\\[8pt]
R(x,y).S(x,z)-S(x,y).R(x,z)\\[8pt]\quad{}=2S\Bigl(xx,\frac zy\Bigr).Q(xx,yz)
\end{gathered}
\]
Setzt man
\[
\Sigma e^{-\theta(k+\alpha)^2}=(\theta,\alpha)
\]
wo $k$ alle ganzen Zahlen bedeutet, so sind die Theoreme enthalten in
\[
\begin{gathered}(\theta,2\alpha).(\theta,2\beta)
\\[8pt]\quad{}=(2\theta,\alpha+\beta).(2\theta,\alpha-\beta)
\\[8pt]\quad{}+(2\theta,\alpha+\beta+\tfrac12).(2\theta,\alpha-\beta+\tfrac12)\end{gathered}
\]

\providecommand{\GaussCircleArrow}{\ensuremath{\mathord{\vcenter{\hbox{\setlength{\unitlength}{1pt}\begin{picture}(10,11)\linethickness{.55pt}\put(3.3,3.3){\circle{5.2}}\put(5.1,5.1){\line(1,1){3.2}}\put(5.6,8.3){\line(1,0){2.7}}\put(8.3,5.6){\line(0,1){2.7}}\end{picture}}}}}}
\SourceLeaf{482}
auch ist
\[
(\theta,\alpha)=(\theta,-\alpha)
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{orig-transscendentes-v-art-5}\centerline{[5.]}\nobreak\smallskip
Man setze
\[
\begin{gathered}
\cos\theta=\frac{R(x,y)}{P(x,y)}\,.\,\frac{p}{r},
\\[8pt]\quad{}\qquad i\sin\theta=\frac{S(x,y)}{P(x,y)}\,.\,\frac{q}{r}
\\[8pt]
\cos\tfrac12\theta=\frac{R(x^{\frac12},y^{\frac12})}{\surd 2rP(x,y)},
\\[8pt]\quad{}\qquad i\sin\tfrac12\theta=\frac{S(x^{\frac12},y^{\frac12})}{\surd 2rP(x,y)}
\\[8pt]
y=\cos u+i\sin u
\end{gathered}
\]
dann ist
\[
\begin{gathered}
P(x,y)\,\mathrm{d}\theta=pqQ(x,y)\,\mathrm{d}u
\\[8pt]
\mathrm{d}u=\frac{\mathrm{d}\theta}{\surd(p^4-r^4\cos\theta^2)}
=\frac{\mathrm{d}\theta}{\surd(p^4\sin\theta^2+q^4\cos\theta^2)}
\end{gathered}
\]
\[
\begin{gathered}R(x,y)=x^{\frac14}y^{\frac12}P(x,xy),
\\[8pt]\quad{}\qquad S(x,y)=x^{\frac14}y^{\frac12}Q(x,xy)\end{gathered}
\]
Setzt man
\[
\sin\psi=\frac{rr}{pp}\cos\theta
\]
so wird
\[
\begin{gathered}
\cos\psi=\frac{q}{p}\,.\,\frac{Q(x,y)}{P(x,y)},
\qquad \sin\psi=\frac{r}{p}\,.\,\frac{R(x,y)}{P(x,y)}
\\[8pt]
\mathrm{d}u=-\frac{\mathrm{d}\psi}{\surd(r^4-p^4\sin\psi^2)}
\end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{orig-transscendentes-v-art-6}\centerline{[6.]}\nobreak\smallskip
\[
\begin{gathered}
P(x,y)\,.\,P(x,z)=P(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}+R(xx,yz)\,.\,R(xx,\tfrac{y}{z})\\[8pt]
Q(x,y)\,.\,Q(x,z)=P(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}-R(xx,yz)\,.\,R(xx,\tfrac{y}{z})\\[8pt]
P(x,y)\,.\,Q(x,z)=Q(xx,yz)\,.\,Q(xx,\tfrac{y}{z})\\[8pt]\quad{}+S(xx,yz)\,.\,S(xx,\tfrac{y}{z})\\[8pt]
R(x,y)\,.\,R(x,z)=R(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}+P(xx,yz)\,.\,R(xx,\tfrac{y}{z})
\end{gathered}
\]
\[
\begin{gathered}P(x,y)^2\,.\,P(x,z)^2+S(x,y)^2\,.\,S(x,z)^2
\\[8pt]\quad{}=Q(x,y)^2\,.\,Q(x,z)^2+R(x,y)^2\,.\,R(x,z)^2\end{gathered}
\]

\SourceLeaf{483}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 7}{orig-transscendentes-v-art-7}\centerline{[7.]}\nobreak\smallskip
\[
\begin{gathered}
R(x,1)^7\,.\,P(x^7,y^7)=\text{Product aus}\quad\frac{Fx^{14}}{(Fx^2)^7}\\[8pt]
\quad .\ R(x,1)\,.\,P(x,y)\\[8pt]
\quad .\ \{R(x,\varepsilon)\,.\,P(x,y)-S(x,\varepsilon)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon\varepsilon)\,.\,P(x,y)-S(x,\varepsilon\varepsilon)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^3)\,.\,P(x,y)-S(x,\varepsilon^3)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^4)\,.\,P(x,y)-S(x,\varepsilon^4)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^5)\,.\,P(x,y)-S(x,\varepsilon^5)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^6)\,.\,P(x,y)-S(x,\varepsilon^6)\,.\,Q(x,y)\}\\[8pt]
=R(x^7,1)\,.\,P(x,y)^7-\ .\ .\ .\ .\ .\ .\ .\ .\ \\[8pt]\quad{}+7\frac{PQR}{pq}\,.\,P(x,y)\,.\,Q(x,y)^6
\end{gathered}
\]
worin $\varepsilon^7=1$. Zum Beweise dient, was sich leicht nachweisen lässt:
\[
\begin{gathered}
P(x,\varepsilon y)\,.\,P(x,\tfrac{y}{\varepsilon})
=P(xx,yy)\,.\,P(xx,\varepsilon\varepsilon)\\[8pt]\quad{}+R(xx,yy)\,.\,R(xx,\varepsilon\varepsilon)\\[8pt]
=\frac{P(x,y)^2+Q(x,y)^2}{2P(xx,1)}\,.\,P(xx,\varepsilon\varepsilon)
\\[8pt]\quad{}+\frac{P(x,y)^2-Q(x,y)^2}{2R(xx,1)}\,.\,R(xx,\varepsilon\varepsilon)\\[8pt]
=P(x,y)^2\,.\,\frac{R(x,\varepsilon)^2}{R(x,1)^2}
-Q(x,y)^2\,.\,\frac{S(x,\varepsilon)^2}{R(x,1)^2}
\end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 8}{orig-transscendentes-v-art-8}\centerline{[8.]}\nobreak\smallskip
\[
\begin{aligned}
P(x,1)&=p, & \frac{x\,\mathrm{d}p}{p\,\mathrm{d}x}&=p^{\prime}\\[8pt]
Q(x,1)&=q, & \frac{x\,\mathrm{d}q}{q\,\mathrm{d}x}&=q^{\prime}\\[8pt]
R(x,1)&=r, & \frac{x\,\mathrm{d}r}{r\,\mathrm{d}x}&=r^{\prime}
\end{aligned}
\]
\[
\begin{gathered}
\tfrac12p^{\prime}=x-2xx+4x^3-4x^4+6x^5-8x^6\\[8pt]\quad{}+8x^7-8x^8+13x^9-12x^{10}\ .\ .\\[8pt]
\tfrac12q^{\prime}=-x-2xx-4x^3-4x^4-6x^5-8x^6\\[8pt]\quad{}-8x^7-8x^8-13x^9-12x^{10}\ .\ .\\[8pt]
4r^{\prime}=1+8xx-8x^4+32x^6-40x^8+48x^{10}\\[8pt]\quad{}-32x^{12}+64x^{14}-104x^{16}+104x^{18}\ .\ .
\end{gathered}
\]
Coëfficient von $x^{2^\mu a^\alpha b^{\beta}c^\gamma\ .\ .}$ wenn $a,b,c\ .\ .$ Primzahlen, wird
\[
A\frac{a^{\alpha+1}-1}{a-1}\,.\,\frac{b^{\beta+1}-1}{b-1}\,.\,\frac{c^{\gamma+1}-1}{c-1}\ .\ .
\]
[worin für jene drei Reihen folgeweise]
$A=2^\mu(-1)^{\mu+1},\ A=2^\mu,\ A=8(3-2^\mu)$

\SourceLeaf{484}
\[
\begin{gathered}
4p^{\prime}-4q^{\prime}=r^4\\[8pt]
4r^{\prime}-4p^{\prime}=q^4\\[8pt]
4r^{\prime}-4q^{\prime}=p^4
\end{gathered}
\]
\[
\begin{gathered}
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^2}{px^2}
=\frac{\mathrm{d}x}{x}\,.\,\tfrac12(qx)^2\,.\,(rx^2)^2\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^3}{px^3}
=\frac{\mathrm{d}x}{x}\,.\,\tfrac12(qx)\,.\,(rx)\,.\,(qx^3)\,.\,(rx^3)\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^4}{px^4}
=\frac{\mathrm{d}x}{x}\,.\,(qx)\,.\,(px^2)^2\,.\,(rx^4)\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^5}{px^5}
=\frac{\mathrm{d}x}{4x}\,.\,
\frac{r^4qq(pp-3PP)+R^4QQ(25PP-15pp)}{ppqq-5PPQQ}
\end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 9}{orig-transscendentes-v-art-9}\centerline{[9.]}\nobreak\smallskip
Bei der $5^{\mathrm{plic.}}$ ist (Aug. 29)
\[
\begin{aligned}
pp-PP&= A\,.\,\surd\frac{p}{P}, &5PP-pp&=B\surd\frac{P}{p}\\[8pt]
qq-QQ&=-A\,.\,\surd\frac{q}{Q}, &5QQ-qq&=B\surd\frac{Q}{q}\\[8pt]
\GaussCircleArrow\quad rr-RR&=A\,.\,\surd\frac{r}{R},
&5RR-rr&=-B\surd\frac{R}{r}
\end{aligned}
\]
\[
\begin{gathered}AB=-2ppPP+2qqQQ+2rrRR=[16pqrPQR]^{\frac23},
\\[8pt]\quad{}\qquad\frac{A}{B}=\frac{PQR}{pqr}\end{gathered}
\]
\[
A=2^{\frac43}\,.\,\frac{(PQR)^{\frac56}}{(pqr)^{\frac16}},
\qquad B=2^{\frac43}\,.\,\frac{(pqr)^{\frac56}}{(PQR)^{\frac16}}
\]
also
\[
pp=(QR+qr)\,.\,\mathord{{}^{6}\!\surd}\frac{ppPP}{16qrQR}\quad\text{etc.}
\]
\[
5=-\frac{qr}{QR}+\frac{pr}{PR}+\frac{pq}{PQ}
\]
Siehe weiter unten [Art. 11.]

Für die Ableitung dient u. a.
\[
\begin{gathered}
P(x^5,x^4)\,.\,P(x^5,-xx)
=P(x^{10},-xx)\,.\,P(x^{10},-x^6)\\[8pt]\quad{}+xP(x^{10},-x^4)\,.\,P(x^{10},-x^8)\\[8pt]
P(x^5,-x^4)\,.\,P(x^5,xx)
=P(x^{10},-xx)\,.\,P(x^{10},-x^6)\\[8pt]\quad{}-xP(x^{10},-x^4)\,.\,
P(x^{10},-x^8)
\end{gathered}
\]

\SourceLeaf{485}
also durch Multiplication
\[
\begin{gathered}
Q(x^{10},1)^2\, .\,P(x^{10},-x^8)\, .\,P(x^{10},-x^4)\\[8pt]
\quad=P(x^{10},-xx)^2\, .\,P(x^{10},-x^6)^2\\[8pt]\quad{}-xxP(x^{10},-x^4)^2\, .\,P(x^{10},-x^8)^2
\end{gathered}
\]
\[
\frac{(Fx^{10})^4}{(Fx^{20})^2}
=\frac{(Fx^4)^3(Fx^{10})^2}{Fx^2\, .\,Fx^{20}}
-xx\frac{Fx^2\, .\,(Fx^{20})^3}{Fx^4\, .\,Fx^{10}}
\]
was mit \GaussCircleArrow{} identisch ist, nemlich
\[
p^{\frac16}q^{\frac16}(\tfrac12r)^{\frac23}
P^{\frac{1}{3}}
Q^{\frac{1}{3}}
(\tfrac12R)^{\frac23}=
\]
Auch beweist man leicht
\[
\begin{gathered}
pp=PP+4\{x^{\frac15}+x^{\frac{16}5}+x^{\frac{36}5}+x^{\frac{81}5}+\, .\,.\}
\\[8pt]\quad{}\{x^{\frac45}+x^{\frac95}+x^{\frac{49}5}+x^{\frac{64}5}+\, .\,.\}\\[8pt]
=PP+4xP(x^5,x^4)\, .\,P(x^5,xx)\\[8pt]
=PP+4x\surd\{\tfrac pP\, .\,\tfrac{(Fx^{10})^5}{Fxx}\}\\[8pt]
=PP+4\surd\frac pP\, .\,\frac{\left(\frac{PQR}{2}\right)^{\frac56}}{\left(\frac{pqr}{2}\right)^{\frac16}}
\end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 10}{orig-transscendentes-v-art-10}\centerline{[10.]}\nobreak\smallskip
Bei der Trisection ist noch, \(p,P\) etc.\ in voriger Bedeutung genommen
und \(P(x^{\frac13},1)=P^{0}\) gesetzt
\[
\begin{gathered}
\left(\frac{3PP-P^{0}P^{0}}{2}\right)^2=p^4-4\left(\frac{pqr}{2}\right)^{\frac43}\\[8pt]
\left(\frac{3QQ-Q^{0}Q^{0}}{2}\right)^2=q^4+4\left(\frac{pqr}{2}\right)^{\frac43}
\end{gathered}
\]
Allgemein wenn \(P(x,1),Q(x,1)\) gegeben sind und \(P(x^n,1),Q(x^n,1)\) gesucht werden,
wo \(n\) ungerade, sind dem \(P(x^n,1)\) coordinirt
\(\pm\surd\frac1n\, .\,P(x^{\frac1n},1)\)
oder \(\pm i\surd\frac1n\, .\,P(x^{\frac1n},1)\), je nachdem \(n\) von der Form
\(4k+1\) oder \(4k-1\) ist.
Die Gleichung findet sich leicht aus Entwickelung der Summe der geraden Potenzen
der \(n+1\) Wurzeln.
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 11}{orig-transscendentes-v-art-11}\centerline{[11.]}\nobreak\smallskip
Setzt man
\[
\begin{gathered}P(x^5,y^5)=\frac{R}{r^5}\, .\,P(x,y)^5
\\[8pt]\quad{}+A\, .\,P(x,y)^3Q(x,y)^2
+\frac{5PQR}{pqr^5}\, .\,P(x,y)Q(x,y)^4\end{gathered}
\]

\SourceLeaf{486}
so ist auch
\[
\begin{gathered}
Q(x^5,y^5)
=\frac{5PQR}{pqr^5}\, .\,P(x,y)^4\, .\,Q(x,y)\\[8pt]
\quad+A\, .\,P(x,y)^2\, .\,Q(x,y)^3
+\frac{R}{r^5}Q(x,y)^5
\end{gathered}
\]
Setzt man hier \(y=1\), so erhält man
\[
\begin{gathered}
Ap^3q^3=Pq-\frac{R}{r^5}\, .\,p^5q
-\frac{5PQR}{r^5}\, .\,q^4\\[8pt]
=Qp-\frac{R}{r^5}\, .\,q^5p
-\frac{5PQR}{r^5}\, .\,p^4
\end{gathered}
\]
woraus die Gleichung weiter zurück [Art.\ 9] folgt
\[
0=pQr-Pqr+pqR-5PQR
\]
daraus
\[
A=\frac{r(p^3P-q^3Q)-(p^4+q^4)R}{ppqqr^5}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 12}{orig-transscendentes-v-art-12}\centerline{[12.]}\nobreak\smallskip
\textsc{Theorem.} Wenn der imaginäre Theil von \(t\) und \(\frac1t\) zwischen \(-i\) und
\(+i\) liegt, so ist der reelle Theil von
\[
\left(\frac{Qt}{Pt}\right)^2
\]
positiv.

\noindent\begin{minipage}{.45\linewidth}
Geometrisch zu beweisen
\end{minipage}\hfill
\resizebox{.47\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (770,270);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (85,73) -- (727,73);
\draw[line width=2.5bp] (86,221) -- (728,221);
\draw[line width=2.5bp] (92,81) -- (91,213);
\draw[line width=2bp] (101,85) .. controls (112,109) and (115,129.0) .. (100,141.0);
\draw[line width=2bp] (100,151.0) .. controls (115,168.0) and (112,187) .. (101,208);
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (72,52) {\scalebox{4}{\ensuremath{i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (247,38) {\scalebox{4}{\ensuremath{1+i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (62,140) {\scalebox{4}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (386,147) {\scalebox{3.65}{\textbf{Raum für }$t$\textbf{ und }$\dfrac1t$}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}

Unter dieser Bedingung ist also das arithmetisch geometrische Mittel zwischen
\[
\mu P(\tfrac12t)^2\qquad\qquad\mu Q(\tfrac12t)^2
\]
indem man immer das geometrische Mittel zwischen \(m,n\) so nimmt, dass
\(\frac{\surd mn}{m}\) einen positiven reellen Theil hat,
\[
=\mu
\]
Ein solches Mittel nennen wir das einfachste Mittel.

Ist das einfachste AG.\ Mittel zwischen \(m,n,=\mu\), das zwischen
\(m,\surd(mm-nn),=\frac\mu t\), so ist \(t\) der Canon des Verhältnisses
\(\frac nm\), nemlich

\SourceLeaf{487}
\[
\frac mn=\left(\frac{Qt}{Pt}\right)^2
\]
dann ist das einfachste AG.\ Mittel zwischen \(m\) und \(-n\)
\[
=\frac\mu{1+2it}
\]
und der dazu gehörige Canon
\[
=\frac t{1+2it}=\frac1{\frac1t+2i}
\]

Die Gleichung
\[
\left(\frac{Qt}{Pt}\right)^2=A
\]
hat immer Eine und nur Eine Auflösung in dem Raume
\begin{center}
\resizebox{.48\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (800,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (110,56) -- (757,56);
\draw[line width=2.5bp] (110,204) -- (755,205);
\draw[line width=2.5bp] (117,64) -- (116,196);
\draw[line width=2bp] (126,68) .. controls (137,92) and (140,112.0) .. (125,124.0);
\draw[line width=2bp] (125,134.0) .. controls (140,151.0) and (137,170) .. (126,191);
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (76,37) {\scalebox{3.9}{\ensuremath{\frac12 i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (90,132) {\scalebox{4}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (415,132) {\scalebox{4}{\ensuremath{t}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}

Es sei \(\alpha\delta-\beta\gamma=1,\)
\(\alpha\equiv\delta\equiv1\ (\mathrm{mod.}\,4),\)
\(\beta,\gamma\) gerade
\[
t^{\prime}=i\frac{\alpha t+\beta i}{\gamma t+\delta i}
\]
dann ist
\[
\left(\frac{Qt^{\prime}}{Pt^{\prime}}\right)^2=i^\gamma\left(\frac{Qt}{Pt}\right)^2
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 13}{orig-transscendentes-v-art-13}\centerline{[13.]}\nobreak\smallskip
Fünftheilung
\[
\begin{array}{ll}
a&A\\[8pt]
b&B\\[8pt]
c=\surd(aa-bb)&C=\surd(AA-BB)
\end{array}
\]
\[
2v=-aA+bB+cC
\]
\[
4v=aa-6aA+5AA=-(bb-6bB+5BB)=-(cc-6cC+5CC)
\]
\[
v=-A\surd(AA+v)+B\surd(BB-v)+C\surd(CC-v)
\]

\SourceLeaf{488}

Die Elimination auf eine Gleichung
\[
\surd a+\surd b+\surd c+\surd d=0
\]
angewandt, gibt
\[
0=\Sigma(a^4-4a^3b-2aabb+4aabc-24abcd)
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 14}{orig-transscendentes-v-art-14}\centerline{[14.]}\nobreak\smallskip
Die $7^{\mathrm{plication}}$ beruht auf
\[
\begin{gathered}
\relax[a\sin(\varphi+A)+b\sin(3\varphi+B)]^2\sin(\varphi+k)\\[8pt]
=\alpha\sin(\varphi+l)
 +\beta\sin(3\varphi+l)
 \\[8pt]\quad{}+\gamma\sin(5\varphi+l)+\delta\sin(7\varphi+l)
\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 15}{orig-transscendentes-v-art-15}\centerline{[15.]}\nobreak\smallskip
Bei der Trisection hat man
\[
\surd\frac{q}{p}=n,\qquad \surd\frac{Q}{P}=N
\]
gesetzt,
\[
\frac{N^{4}
 -n^{4}}{1-nnNN}
 =2nN,\qquad
\frac{ppQQ-qqPP}{pP-qQ}=2\surd pPqQ
\]

proportional
\begingroup\small\setlength{\arraycolsep}{1.5pt}\[
\begin{array}{c|l||c|l||c|l}
p^4&3\cos\varphi\sin\varphi^3
&q^4&3\cos(60^{0}-\varphi)\sin(60^{0}-\varphi)^3
&r^4&3\cos(120^{0}-\varphi)\sin(120^{0}-\varphi)^3\\[8pt]
P^4&\cos\varphi^3\sin\varphi
&Q^4&\cos(60^{0}-\varphi)^3\sin(60^{0}-\varphi)
&R^4&\cos(120^{0}-\varphi)^3\sin(120^{0}-\varphi)
\end{array}
\]\endgroup

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 16}{orig-transscendentes-v-art-16}\centerline{[16.]}\nobreak\smallskip
Wenn innerhalb einer begrenzten Figur überall
\[
\frac{\mathrm{dd}V}{\mathrm{d}x^2}
+\frac{\mathrm{dd}V}{\mathrm{d}y^2}=0
\]
an der Grenze hingegen $V$ constant $=A$ ist, so ist nothwendig auch im ganzen Raume $V=A$

Beweis. Es sei $\mathrm{d}M$ ein Element der Fläche und
\[
\begin{gathered}\int\Bigl\{
\Bigl(\frac{\mathrm{d}V}{\mathrm{d}x}\Bigr)^2
+\Bigl(\frac{\mathrm{d}V}{\mathrm{d}y}\Bigr)^2
\\[8pt]\quad{}+\Bigl(\frac{\mathrm{dd}V}{\mathrm{d}x^2}
+\frac{\mathrm{dd}V}{\mathrm{d}y^2}\Bigr)(V-A)
\Bigr\}\mathrm{d}M=\Omega\end{gathered}
\]

\SourceLeaf{489}

Wäre $V$ nicht constant, so wäre offenbar das Integral \emph{positiv}. Allein das Integral ist auch
\[
\int(V-A)\left(\frac{\mathrm{d}V}{\mathrm{d}x}\mathrm{d}y
-\frac{\mathrm{d}V}{\mathrm{d}y}\mathrm{d}x\right)
\]
durch den Umfang der Figur ausgedehnt, also $=0$. Da dies mit dem Vorigen
im Widerspruch steht, so ist die Voraussetzung unzulässig.

Ähnliches findet mit drei Unbestimmten Statt.

Es lassen sich hieraus manche schöne Folgerungen ziehen.

Ein Punkt kann innerhalb eines hohlen Raumes nicht im stabilen Gleichgewicht sein, wenn nicht innerhalb des ganzen Raums gar keine Wirkung Statt
findet, weder im Fall der Abstossung, noch der Anziehung.

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 17}{orig-transscendentes-v-art-17}\centerline{[17.]}\nobreak\smallskip
Dass in der Peripherie einer Gleichgewichtsfigur keine \emph{negative} Theile sein
können, beweist sich so. Gesetzt $AB$ wäre negativ, so wäre $V-A$ ($A$ Werth
von $V$ in der Peripherie) auswendig neben $AB$ positiv, neben den andern Theilen negativ. Es wird daher einen endlichen Raum geben, wo dies positive gilt;
er sei innerhalb $ABCDE$; dann wäre er aber, da er an der Grenze $0$ ist, in
diesem Raume constant, welches ein Widerspruch.

Dieselbe Schlussart lässt sich auf drei Dimensionen anwenden.

Bei drei Dimensionen findet, für die Fläche $s$, wo $V=\mathrm{Const.}$, noch das
schöne Theorem statt, dass $\int\frac{\mathrm{d}V}{\mathrm{d}\rho}\mathrm{d}s$,
wenn $\rho$ normal gegen $s$, $=4\pi M$, wo $M$
ganze Masse (vermuthlich allemal die in einer solchen Fläche eingeschlossene
Masse, also ungerechnet die draussen liegende).

Vermuthlich ist der Satz für \emph{jede} einhüllende Fläche gültig, ohne dass $V$
constant zu sein braucht.

Es seien zwei einander einschliessende Flächen, in denen $V$ constant ist,
nemlich resp. $V=A$, $V=B$, $\mathrm{d}W$ ein Element des Raumes zwischen beiden,
$p$ die Anziehungskraft in jedem Punkte, dann ist
\[
\int pp\,\mathrm{d}W=(B-A)\, .\,4\pi M
\]
wenn $M$ die Masse im innern Raume, wobei angenommen ist, dass im Raume
$W$ keine anziehende Masse ist.

\par\nopagebreak\begin{center}\rule{93.96bp}{0.35pt}\end{center}

\clearpage\fancyhead[L]{\small PENTAGRAMMA MIRIFICUM.}\pdfbookmark[0]{Pentagramma mirificum}{orig-pentagramma}\hypertarget{orig-pentagramma}{}\zlabel{orig-pentagramma}\SourceLeaf{490}

\begin{center}
\textbf{PENTAGRAMMA MIRIFICUM.}

\rule{39.96bp}{0.35pt}
\end{center}

\begin{center}
\resizebox{.94\linewidth}{!}{

}
\end{center}

\SourceLeaf{491}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 1}{orig-pentagramma-art-1}\centerline{[1.]}\nobreak\smallskip
\[
\begin{gathered}
\cos 1=\sin 2\, .\,\sin 5\\[8pt]
\cos 2=\sin 3\, .\,\sin 1\\[8pt]
\cos 3=\sin 4\, .\,\sin 2\\[8pt]
\cos 4=\sin 5\, .\,\sin 3\\[8pt]
\cos 5=\sin 1\, .\,\sin 4
\end{gathered}
\]
\[
\begin{gathered}
1=\cos 1\, .\,\operatorname{tang}3\, .\,\operatorname{tang}4\\[8pt]
 =\cos 2\, .\,\operatorname{tang}4\, .\,\operatorname{tang}5\\[8pt]
 =\cos 3\, .\,\operatorname{tang}5\, .\,\operatorname{tang}1\\[8pt]
 =\cos 4\, .\,\operatorname{tang}1\, .\,\operatorname{tang}2\\[8pt]
 =\cos 5\, .\,\operatorname{tang}2\, .\,\operatorname{tang}3
\end{gathered}
\]
\[
\begin{array}{r@{\qquad}rcl}
8.&-\mathrm{d}1&=&\mathrm{d}2\, .\,\cos 4+\mathrm{d}5\, .\,\cos 3\\[8pt]
9.&-\mathrm{d}2&=&\mathrm{d}3\, .\,\cos 5+\mathrm{d}1\, .\,\cos 4\\[8pt]
10.&-\mathrm{d}3&=&\mathrm{d}4\, .\,\cos 1+\mathrm{d}2\, .\,\cos 5\\[8pt]
11.&-\mathrm{d}4&=&\mathrm{d}5\, .\,\cos 2+\mathrm{d}3\, .\,\cos 1\\[8pt]
12.&-\mathrm{d}5&=&\mathrm{d}1\, .\,\cos 3+\mathrm{d}4\, .\,\cos 2
\end{array}
\]
Die Elimination von $\mathrm{d}5$ aus $8$ und $12$ gibt
\[
\mathrm{d}1\, .\,\sin 3^2=-\mathrm{d}2\, .\,\cos 4+\mathrm{d}4\, .\,\cos 2\, .\,\cos 3
\]
Die Elimination von $\mathrm{d}3$ aus $9$ und $10$ hingegen
\[
\mathrm{d}2\, .\,\sin 5^2=-\mathrm{d}1\, .\,\cos 4+\mathrm{d}4\, .\,\cos 1\, .\,\cos 5
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{orig-pentagramma-art-2}\centerline{[2.]}\nobreak\smallskip
Das ebne Fünfeck, welches die Centralprojection jenes sphaerischen auf
eine beliebige Ebene bildet, hat die Eigenschaft, dass die von den einzelnen Winkelpunkten zur gegenüberstehenden Seite gezogenen Normalen sich in Einem
Punkte schneiden (im Augenpunkte). Zugleich sind die Producte der beiden
Stücke, in welche jener gemeinschaftliche Durchschnittspunkt jede Normale
theilt, für alle gleich.

\providecommand{\EqOverGt}{\mathrel{\substack{=\\>}}}
\SourceLeaf{492}

\begin{center}
\resizebox{.60\linewidth}{!}{

}
\end{center}
\[
\begin{gathered}\cos A=\alpha,\quad \cos B=\varbeta,\quad \cos C=\gamma,\\[9pt]\quad{}\quad \cos D=\delta,\quad \cos E=\varepsilon\end{gathered}
\]

Um die Eckpunkte in ganzen complexen Zahlen ausgedrückt zu erhalten,
seien $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime},p^{\prime\prime\prime\prime}$ fünf complexe ganze Zahlen, und zwar
\[
p=a+bi,\quad p^{\prime}=a^{\prime}+b^{\prime}i,\quad\text{etc.}
\]
Man setze
\[
a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime}=(1,3),\quad a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime}=(2,4)\quad\text{u.\,s.\,w.}
\]
und nehme für die Eckpunkte
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\begin{array}{rccccc} & (1,3)(2,4)p, & (2,4)(3,0)p^{\prime}, & (3,0)(4,1)p^{\prime\prime}, & (4,1)(0,2)p^{\prime\prime\prime}, & (0,2)(1,3)p^{\prime\prime\prime\prime}\\[9pt] = & q, & q^{\prime}, & q^{\prime\prime}, & q^{\prime\prime\prime}, & q^{\prime\prime\prime\prime} \end{array}
\]\endgroup\par

also
\[
\begin{gathered} q=(a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime})(a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime})a \\[9pt]\quad{}+(a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime})(a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime})bi\\[9pt] \qquad\text{u.\,s.\,f.} \end{gathered}
\]
Es ist dann
\[
\begin{gathered} q^{\prime}-q=(ba^{\prime}-ab^{\prime})(2,4)(b^{\prime\prime\prime}-a^{\prime\prime\prime}i)\\[9pt]\quad{}=-(ba^{\prime}-ab^{\prime})(2,4)p^{\prime\prime\prime}i\\[9pt] \qquad\text{u.\,s.\,f.} \end{gathered}
\]

\SourceLeaf{493}

Der Schnitt von $qq^{\prime}$ mit $oq^{\prime\prime\prime}$ hat die complexe Zahl $=$
\[
Q^{\prime\prime\prime}=\frac{(1,3)(2,4)(3,0)}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}}p^{\prime\prime\prime} \quad\text{u.\,s.\,w.}
\]
Das oben erwähnte Product wird
\[
\begin{gathered}  =-(0,2)(1,3)(2,4)(3,0)(4,1)\\[9pt] Q^{\prime\prime\prime}-q=\frac{(1,3)(2,4)(ba^{\prime\prime\prime}-ab^{\prime\prime\prime})}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}} (b^{\prime\prime\prime}-a^{\prime\prime\prime}i)\\[9pt] q^{\prime}-Q^{\prime\prime\prime}=\frac{(2,4)(3,0)(a^{\prime}b^{\prime\prime\prime}-b^{\prime}a^{\prime\prime\prime})}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}} (b^{\prime\prime\prime}-a^{\prime\prime\prime}i) \end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{orig-pentagramma-art-3}\centerline{[3.]}\nobreak\smallskip
Die Relationen zwischen den Seiten des sphärischen Fünfecks so
\begingroup\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{cccc} \multicolumn{3}{c}{\text{Quadrate der}}&\text{Gleichungen}\\[9pt] \text{Tangenten}&\text{Secanten}&\text{Cosecanten}&\\[9pt] \alpha&\gamma\delta&\frac{\gamma\delta}{\alpha}&1+\alpha=\gamma\delta\\[9pt] \beta&\delta\varepsilon&\frac{\delta\varepsilon}{\beta}&1+\beta=\delta\varepsilon\\[9pt] \gamma&\varepsilon\alpha&\frac{\varepsilon\alpha}{\gamma}&1+\gamma=\varepsilon\alpha\\[9pt] \delta&\alpha\beta&\frac{\alpha\beta}{\delta}&1+\delta=\alpha\beta\\[9pt] \varepsilon&\beta\gamma&\frac{\beta\gamma}{\varepsilon}&1+\varepsilon=\beta\gamma \end{array}
\]\endgroup
Diese Gleichungen sind nicht unabhängig, es ist nemlich identisch:
\[
\begin{gathered} (1+\gamma)(1+\beta-\delta\varepsilon) -(1+\beta)(1+\gamma-\varepsilon\alpha) \\[9pt]\quad{}=\varepsilon\{(1+\beta)\alpha-(1+\gamma)\delta\}\\[9pt] \\[9pt]\quad{}=\varepsilon\{(\alpha\beta-\delta-1)-(\gamma\delta-\alpha-1)\} \end{gathered}
\]
und auf ähnliche Weise wird die fünfte aus dreien der übrigen abgeleitet.
Aus zweien der Grössen $\alpha,\beta,\gamma,\delta,\varepsilon$ folgen die übrigen
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\begin{array}{llll} \beta=\frac{1+\alpha+\gamma}{\alpha\gamma}, &\beta=\frac{1+\delta}{\alpha}, &\gamma=\frac{1+\alpha}{\alpha\beta-1}, &\beta=\frac{1+\varepsilon}{\alpha\varepsilon-1}\\[9pt] \delta=\frac{1+\alpha}{\gamma}, &\gamma=\frac{1+\alpha}{\delta}, &\delta=\alpha\beta-1, &\gamma=\alpha\varepsilon-1\\[9pt] \varepsilon=\frac{1+\gamma}{\alpha}, &\varepsilon=\frac{1+\alpha+\delta}{\alpha\delta}, &\varepsilon=\frac{1+\beta}{\alpha\beta-1}, &\delta=\frac{1+\alpha}{\alpha\varepsilon-1} \end{array}
\]\endgroup\par

Beispiel

\SourceLeaf{494}

\[
\begin{array}{lccrrr} &\cos^{2}&\sin^{2}&&&\\[9pt] \alpha=9&\frac{1}{10}&\frac{9}{10}&71^{0}&33^{\prime}&56^{\prime\prime}\\[9pt] \beta=\frac{3}{2}&\frac{3}{5}&\frac{2}{5}&39&13&54\\[9pt] \gamma=2&\frac{1}{3}&\frac{2}{3}&54&44&7\\[9pt] \delta=5&\frac{1}{6}&\frac{5}{6}&65&54&19\\[9pt] \varepsilon=\frac{1}{3}&\frac{3}{4}&\frac{1}{4}&30&0&0 \end{array}
\]
Schöne Gleichung
\[
\begin{gathered}3+\alpha+\beta+\gamma+\delta+\varepsilon =\alpha\beta\gamma\delta\varepsilon \\[9pt]\quad{}=\surd(1+\alpha)(1+\beta)(1+\gamma)(1+\delta)(1+\varepsilon)\end{gathered}
\]
\par Der Inhalt des sphärischen Pentagons ist $360^{0}$ weniger Summe der Seiten.
Setzt man die Summe $=S$ und
\[
(1+i\surd\alpha)(1+i\surd\beta)(1+i\surd\gamma) (1+i\surd\delta)(1+i\surd\varepsilon)=A+Bi
\]
so wird:
\[
\begin{gathered} A=\alpha\beta\gamma\delta\varepsilon.\cos S\\[9pt] B=\alpha\beta\gamma\delta\varepsilon.\sin S \end{gathered}
\]
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{orig-pentagramma-art-4}\centerline{[4.]}\nobreak\smallskip
\[
\begin{gathered} G(\alpha x+\beta y+\gamma z)^2 +G^{\prime}(\alpha^{\prime}x+\beta^{\prime}y+\gamma^{\prime}z)^2 \\[9pt]\quad{}+G^{\prime\prime}(\alpha^{\prime\prime}x+\beta^{\prime\prime}y+\gamma^{\prime\prime}z)^2\\[9pt] \quad=Axx+Byy+Czz+2ayz+2bxz+2cxy \end{gathered}
\]
\[
\begin{array}{rrrr} (A-G)\alpha+&c\beta+&b\gamma&=0\\[9pt] c\alpha+&(B-G)\beta+&a\gamma&=0\\[9pt] b\alpha+&a\beta+&(C-G)\gamma&=0 \end{array}
\]
\[
\begin{gathered}\{a(A-G)-bc\}\alpha\\[9pt]\quad{}=\{b(B-G)-ac\}\beta\\[9pt]\quad{}=\{c(C-G)-ab\}\gamma\end{gathered}
\]
\[
\frac{bc}{a(A-G)-bc}+\frac{ac}{b(B-G)-ac} +\frac{ab}{c(C-G)-ab}+1=0
\]
\[
\begin{gathered}(A-G)(B-G)(C-G)+2abc\\[9pt]\quad{}=aa(A-G)+bb(B-G)+cc(C-G)\end{gathered}
\]
\[
\alpha\alpha=\frac{1}{1+ \left(\frac{a(A-G)-bc}{b(B-G)-ac}\right)^2+ \left(\frac{a(A-G)-bc}{c(C-G)-ab}\right)^2}
\]

\SourceLeaf{495}

Setzt man
\[
\frac{bc}{a(A-x)-bc}+\frac{ac}{b(B-x)-ac}+\frac{ab}{c(C-x)-ab}+1=\Omega
\]
so wird indefinite
\[
\begin{gathered} \{a(A-x)-bc\}\,\{b(B-x)-ac\}\,\{c(C-x)-ab\}\,\Omega\\[9pt] =-abc(x-G)(x-G^{\prime})(x-G^{\prime\prime}) \end{gathered}
\]

Differentiirt man und setzt nach der Differentiation $x=G$, so wird
\[
\begin{gathered} \{a(A-G)-bc\}\,\{b(B-G)-ac\}\{c(C-G)-ab\}\\[9pt] \times abc\Bigl\{\frac{1}{(a(A-G)-bc)^2}+\frac{1}{(b(B-G)-ac)^2}\\[9pt]\quad{}+\frac{1}{(c(C-G)-ab)^2}\Bigr\}\\[9pt] =abc(G-G^{\prime})(G-G^{\prime\prime}) \end{gathered}
\]
woraus
\[
\alpha=\surd{\frac{[b(B-G)-ac][c(C-G)-ab]}{[a(A-G)-bc](G-G^{\prime})(G-G^{\prime\prime})}}
\]

Die Schlüsse bedürfen einer Abänderung, wenn eine der Grössen $a,b,c$
verschwindet. Die obige erste Gleichung für $G$ wäre dann eine identische.

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{orig-pentagramma-art-5}\centerline{[5.]}\nobreak\smallskip
Gleichung der Punkte der Kegelfläche, in welcher die Punkte $(1)(2)(3)(4)(5)$
liegen, Spitze des Kegels im Mittelpunkt der Kugel zugleich Anfangspunkt der
Coordinaten. Achse der $x$ geht durch den Punkt $(3)$, also Ebene der $yz$ geht
durch $(1)$ und $(5)$, Achse der $y$ geht durch $(1)$
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c} &x&y&z\\[9pt] (3)&1&0&0\\[9pt] (4)&\cos1&0&\sin1\\[9pt] (5)&0&\cos3&\sin3\\[9pt] (1)&0&1&0\\[9pt] (2)&\cos5&\cos4&-\cos3\mathord{.}\sin5 \end{array}
\]
Gleichung
\[
(z\mathord{.}\cos1-x\mathord{.}\sin1)(z\mathord{.}\cos3-y\mathord{.}\sin3)\cos2=xy
\]

\SourceLeaf{496}

oder
\[
zz=xz\surd{\alpha}+yz\surd{\gamma}+\frac{1+\alpha+\gamma}{\surd{\alpha\gamma}}xy
\]
Durch Veränderung der Coordinatenflächen lässt sich dieselbe in die Form
bringen
\[
z^{\prime}z^{\prime}=Lx^{\prime}x^{\prime}+My^{\prime}y^{\prime}
\]
Löst man die Gleichung auf
\[
t(2t-1)^2=\alpha\beta\gamma\delta\varepsilon(t-1)
\]
welche eine negative $(G)$ und zwei positive Wurzeln $(G^{\prime},G^{\prime\prime})$ hat, so wird
\[
\begin{gathered} Gz^{\prime}z^{\prime}+G^{\prime}x^{\prime}x^{\prime}+G^{\prime\prime}y^{\prime}y^{\prime}=0\\[9pt] GG^{\prime}G^{\prime\prime}=-\tfrac14\alpha\beta\gamma\delta\varepsilon\\[9pt] \qquad(G-1)(G^{\prime}-1)(G^{\prime\prime}-1)=-\tfrac14\\[9pt] (2G-1)(2G^{\prime}-1)(2G^{\prime\prime}-1)=-\alpha\beta\gamma\delta\varepsilon \end{gathered}
\]
Für obiges Beispiel
\[
t(2t-1)^2=20(t-1)
\]
Wurzeln\quad
$-2{,}1973145,\quad+1{,}06931815,\quad+2{,}1279965$

Setzt man
\[
\alpha\beta\gamma\delta\varepsilon=\omega\quad\text{und}\quad \surd{\frac{(18\omega+1)^2}{(3\omega+1)^{3}}}=\cos3\psi
\]
so wird
\[
t=\tfrac13-\tfrac13\cos\psi\mathord{.}\surd{(3\omega+1)}
\]

Das Verhalten der cubischen Gleichung
\[
\frac{t(2t-1)^2}{t-1}=\alpha\beta\gamma\delta\varepsilon
\]
(welche man am bequemsten mit \textsc{Weidenbach}'s Tafel auflöst, wo für
$\frac{1-x}{1+x}=y$
gesucht werden muss $\frac{1}{yxx}=\alpha\beta\gamma\delta\varepsilon$, wonach dann
$2t-1=\frac1x$ wird) übersieht man durch folgende Tafel

\SourceLeaf{497}

\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\begin{array}{r@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\quad}r} t&\alpha\beta\gamma\delta\varepsilon&t&\alpha\beta\gamma\delta\varepsilon&t&\alpha\beta\gamma\delta\varepsilon\\[9pt] \infty&\infty&+1.9&+16.6&+1.0&\infty\\[9pt] +10&+400.9&+1.8&+15.2&\mathord{.}\ \mathord{.}\ \mathord{.}\ \mathord{.}\ \mathord{.}&\text{negativ}\\[9pt] +9&+325.1&+1.7&+14.0&-1.0&\infty\\[9pt] +8&+257.1&+1.6&+12.9&-1.618034&+11.0901699\\[9pt] +7&+197.2&+1.5&+12.0&-2&+16.7\\[9pt] +6&+145.2&+1.4&+11.34&-3&+36.7\\[9pt] +5&+101.2&+1.309017&+11.0901699&-4&+64.8\\[9pt] +4&+65.3&+1.3&+11.09&-5&+100.8\\[9pt] +3&+37.5&+1.2&+11.76&-\infty&\infty\\[9pt] +2&+18&+1.1&+15.84&& \end{array}
\]\endgroup\par

Damit also drei reelle Wurzeln Statt finden, muss
$\alpha\beta\gamma\delta\varepsilon\EqOverGt11.0901699$
oder $\frac{11}{2}+\frac{\surd{125}}{2}$ sein, die Grenzwerthe für $t$ sind also:
$+1.309017=\frac{3+\surd5}{4}$ und $-1.618034=-\frac{1+\surd5}{2}$.

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{orig-pentagramma-art-6}\centerline{[6].}\nobreak\smallskip
\noindent\hspace*{2em}$A,\,B,\,C,\,D,\,E$\quad die Winkelpunkte des Polygons\par
\noindent\hspace*{2em}$a,\quad b,\quad c,\quad d,\quad e$\quad Pole der Diagonalen\par
\noindent\hspace*{2em}$0,\quad1,\quad2$\quad die drei Hauptachsen entsprechend den Wurzeln
$G,G^{\prime},G^{\prime\prime}$ der Gleichung
\[
\begin{gathered}\frac{t(2t-1)^2}{t-1}\\[9pt]\quad{}=(\operatorname{tang}AB\mathord{.}\operatorname{tang}BC\mathord{.}\operatorname{tang}CD\mathord{.}\operatorname{tang}DE\mathord{.}\operatorname{tang}EA)^2\end{gathered}
\]
wo für $G$ die negative Wurzel genommen werden mag; so dass
\[
Guu++G^{\prime}u^{\prime}u^{\prime}+G^{\prime\prime}u^{\prime\prime}u^{\prime\prime}=0
\]
wenn $u$ die Coordinaten irgend eines der Punkte $A,B,C,D,E$ bedeuten,
also zugleich $uu+u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime\prime}=1$.

Die Quelle der Hauptsätze ist in den zwei Gleichungen enthalten
\[
\begin{gathered} \text{I.}\qquad\cos0A\mathord{.}\cos0b=-\frac{\operatorname{tang}EA\mathord{.}(2G-1-\operatorname{tang}AB^2)}{4(G-G^{\prime})(G-G^{\prime\prime})}\\[9pt] \text{II.}\qquad\cos0A\mathord{.}\cos0C=-\frac{2G-1-\frac{1}{\sin DE^2}}{4\cos BC\mathord{.}\cos AB(G-G^{\prime})(G-G^{\prime\prime})} \end{gathered}
\]

\SourceLeaf{498}

Die Gleichung I. repräsentirt 30 Gleichungen, die II. hingegen 15 da alle
Permutationen der Achsen und der Winkelpunkte erlaubt sind. Noch zierlicher
(in den anfänglichen Bezeichnungen, wo $\alpha=\operatorname{tang}CD^2$ u.\,s.\,w.)
\begingroup\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{ll} \mathrm{I.}&\left\{\begin{aligned} \cos 0C\mathbin{.}\cos 0d&=\frac{1+\alpha-2G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\varepsilon=\mathfrak{A}\mathbin{.}\surd\varepsilon\\[9pt] \cos 0D\mathbin{.}\cos 0c&=\frac{1+\alpha-2G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\beta=\mathfrak{A}\mathbin{.}\surd\beta \end{aligned}\right.\\[18pt] \mathrm{II.}&\displaystyle \cos 0B\mathbin{.}\cos 0E=\frac{2\alpha+1-2\alpha G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\beta\varepsilon=\mathfrak{a}\mathbin{.}\surd\beta\varepsilon \end{array}
\]\endgroup
Die zehn Gleichungen I. können nur für neun gelten, weil die Multiplication von fünfen dasselbe Resultat gibt wie die Multiplication der fünf übrigen.
Es muss also zwischen den 10 Grössen $\mathfrak{A},\mathfrak{a},\mathfrak{B},\mathfrak{b}$ etc. vier Bedingungsgleichungen geben, welche am zierlichsten so dargestellt werden
\[
\begin{gathered} \beta\mathfrak{b}\mathfrak{c}\mathfrak{C}=\varepsilon\mathfrak{e}\mathfrak{d}\mathfrak{D},\\[9pt] \gamma\mathfrak{c}\mathfrak{d}\mathfrak{D}=\alpha\mathfrak{a}\mathfrak{e}\mathfrak{E}\quad\text{u.\,s.\,w. oder auch}\\[9pt] \beta\mathfrak{a}\mathfrak{A}\mathfrak{C}=\gamma\mathfrak{d}\mathfrak{B}\mathfrak{D},\\[9pt] \gamma\mathfrak{b}\mathfrak{B}\mathfrak{D}=\delta\mathfrak{e}\mathfrak{C}\mathfrak{E}\quad\text{u.\,s.\,w.} \end{gathered}
\]
Es ist aber
\[
\begin{gathered}\cos 0A^2=\frac{\mathfrak{e}\mathfrak{a}\mathfrak{b}}{\mathfrak{c}\mathfrak{d}}\mathbin{.}\alpha =\frac{\mathfrak{D}\mathfrak{b}\gamma}{\mathfrak{E}} =\frac{\mathfrak{C}\mathfrak{c}\delta}{\mathfrak{B}}\quad\text{u.\,s.\,w.,} \\[9pt]\quad{}\qquad\cos 0a^2=\frac{\mathfrak{C}\mathfrak{D}}{\mathfrak{a}}\quad\text{u.\,s.\,w.}\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 7}{orig-pentagramma-art-7}\centerline{[7.]}\nobreak\smallskip
1843. April 20. Die excentrischen Anomalien $\varphi,\varphi^{\prime},\varphi^{\prime\prime},\varphi^{\prime\prime\prime},\varphi^{\prime\prime\prime\prime}$ der Punkte
$A,B,C,D,E$ sind durch die Gleichungen verbunden ($G$ als negativ betrachtet)
\[
\begin{gathered} \frac{\sin\frac12(\varphi^{\prime\prime\prime}+\varphi^{\prime\prime})}{\cos\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} =\frac{G}{G^{\prime\prime}}\mathbin{.}\sin\varphi,\\[9pt]\quad{}\qquad \frac{\cos\frac12(\varphi^{\prime\prime\prime}+\varphi^{\prime\prime})}{\operatorname{cso}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} =\frac{G}{G^{\prime\prime}}\mathbin{.}\cos\varphi\\[9pt] \frac{\sin\frac12(\varphi^{\prime}+\varphi^{\prime\prime\prime\prime})}{\cos\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})} =\surd\frac{G(G-1)}{G^{\prime\prime}(G^{\prime\prime}-1)}\mathbin{.}\sin\varphi \\[9pt]\quad{}=\frac{G(2G-1}{G^{\prime\prime}(2G^{\prime\prime}-1)}\sin\varphi\\[9pt] \frac{\cos\frac12(\varphi^{\prime}+\varphi^{\prime\prime\prime\prime})}{\cos\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})} =\surd\frac{G(G-1)}{G^{\prime}(G^{\prime}-1)}\mathbin{.}\cos\varphi \\[9pt]\quad{}=\frac{G(2G-1)}{G^{\prime}(2G^{\prime}-1)}\cos\varphi \end{gathered}
\]
Die Relationen zwischen den Winkeln $\varphi^{0},\varphi^{\prime},\varphi^{\prime\prime}$ sind am einfachsten auf
folgende Art darzustellen, $\surd\frac{G^{\prime}}{G^{\prime}-1}=\xi$, $\surd\frac{G^{\prime\prime}}{G^{\prime\prime}-1}=\eta$ gesetzt, wird $\xi\eta=$
\[
\begin{gathered}\frac{\operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{0})}{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime})}{\operatorname{tang}\frac12(\varphi^{0}-\varphi^{\prime\prime\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{0})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{0}-\varphi^{\prime\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{\prime})}\end{gathered}
\]
für $\frac{\xi\eta+1}{\xi\eta-1}$ gibt es einen ähnlichen Ausdruck, der sich hieraus leicht ableiten lässt.

\SourceLeaf{499}

In Zahlen
\par\nopagebreak
\begingroup\small\relax\setlength{\arraycolsep}{2pt}\[
\begin{array}{r@{\;}c@{\;}rrr@{\quad}rrr@{\quad}rrr@{\quad}rrr} &&&&&&&&&&&\log\operatorname{tang}&\log\operatorname{tang}&\log\Delta\\[9pt] \varphi^{0}&=&50^{0}&29^{\prime}&20^{\prime\prime}&80^{0}&54^{\prime}&55^{\prime\prime}&49^{0}&13^{\prime}&4^{\prime\prime}&0.79616&0.06418&9.81007\\[9pt] \varphi^{\prime}&=&92&56&38&55&49&27&15&16&12.5&0.16814&9.43617&9.182\\[9pt] \varphi^{\prime\prime}&=&162&8&14&83&48&52&59&41&16.5&0.96505&0.23313&9.97901\\[9pt] \varphi^{\prime\prime\prime}&=&260&34&22&64&29&16.5&21&13&39&0.32127&9.58931&9.33515\\[9pt] \varphi^{\prime\prime\prime\prime}&=&291&6&47&74&57&29&34&35&48&0.57068&9.83871&9. \end{array}
\]\endgroup\par

\hfill $0.73196=\log\xi\eta$\hspace*{.12\textwidth}\par

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 8}{orig-pentagramma-art-8}\centerline{[8.]}\nobreak\smallskip
Die $\varphi,\varphi^{\prime},\varphi^{\prime\prime},\varphi^{\prime\prime\prime},\varphi^{\prime\prime\prime\prime}$ sind nichts anders als die Amplituden zu fünf transscendenten Argumenten, welche um $\frac45K$ zunehmen (in der Bedeutung von \textsc{Jacobi}
p.\,31) und wo der Modulus $k$
\[
\begin{gathered}=\surd\frac{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{G^{\prime\prime}G^{\prime\prime}}}{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}} =\sin\mu,\\[9pt]\quad{}\qquad \cos\mu=\surd\frac{\frac{1}{G^{\prime\prime}G^{\prime\prime}}-\frac{1}{GG}}{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}}\end{gathered}
\]
Das transcendente Argument selbst, unbestimmt genommen, ist
\[
=\int\frac{x\,\mathrm{d}y-y\,\mathrm{d}x}{\surd(xx+yy)}\mathbin{.} \surd\frac{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}} {\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)xx+\left(\frac{1}{G^{\prime\prime}G^{\prime\prime}}-\frac{1}{GG}\right)yy}
\]
$\Delta$ in der Bezeichnung von \textsc{Jacobi} gebraucht so dass $\Delta\varphi=\surd(1-kk\sin\varphi^2)$,
es sind
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\begin{array}{c|c|c|c|c} & & &\text{propositional}&\\[9pt] \text{die drei Grössen}&\text{ebenso}&&\text{den Zahlen}&\text{oder}\\[9pt] \operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})& \operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{0})&\text{u.\,s.\,w.}& G(2G-1)\surd\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)& \operatorname{tang}\operatorname{am}\frac45K\\[9pt] \operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})& \operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime\prime})&& -G\surd\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)& \operatorname{tang}\operatorname{am}\frac25K\\[9pt] \Delta\varphi^{0}&\Delta\varphi^{\prime}&&1&1 \end{array}
\]\endgroup\par

\par\nopagebreak\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage\fancyhead[L]{\small BEMERKUNGEN.}\pdfbookmark[0]{Bemerkungen}{orig-final-bemerkungen}\hypertarget{orig-final-bemerkungen}{}\zlabel{orig-final-bemerkungen}\SourceLeaf{500}
\begin{center}\Large\textbf{BEMERKUNGEN.}\end{center}
\begin{center}\rule{.09\textwidth}{.4pt}\end{center}

In diesem dritten Bande von \textsc{Gauss} Werken habe ich alle Abhandlungen und Aufsätze aus dem
Gebiete der allgemeinen Analysis und zwar speciell aus der Theorie der algebraischen Functionen, der
\textsc{Gauss}sischen Reihen und der Elliptischen Functionen, so wie einige Mittheilungen das \textsc{Pfaff}sche Theorem
und die Construction von Logarithmentafeln betreffend vereinigt. Sie bestehen aus einer Doctordissertation
(früher in Quart gedruckt); aus früher veröffentlichten Abhandlungen: fünf in den \textit{‘Commentationes societatis regiae scientiarum Gottingensis’} (Quart), einer in den \textit{‘Abhandlungen der Königlichen Gesellschaft der}
\textit{Wissenschaften zu Göttingen’} (Quart) und einer im \textsc{Crelle}schen \textit{‘Journal für reine und angewandte Mathematik’} (Quart); ferner aus sechs Anzeigen eigner Abhandlungen in den \textit{‘Göttingischen Gelehrten Anzeigen}
\textit{und Nachrichten’} (Octav); aus zwölf Mittheilungen über nicht eigne Schriften in den \textit{‘Göttingischen gelehrten Anzeigen’} (Octav) (von \textsc{Gauss} nicht unterzeichnet aber in Betreff seiner Autorschaft durch die Acten
der Göttinger Universitäts-Bibliothek verificirt), in der \textit{‘Monatlichen Correspondenz zur Beförderung der Erd-}
\textit{und Himmels-Kunde herausgegeben vom Freiherrn \textsc{von Zach}’} (Octav), in den \textit{‘Astronomischen Nachrichten}
\textit{herausgegeben von \textsc{Schumacher}’} (Quart); und auch aus zwei Erläuterungen in der \textit{‘Monatlichen Correspondenz’}
und in \textsc{Vega}’s \textit{‘Sammlung von Hülfstafeln’} (Quart) zu den \textsc{Gauss}ischen Additions- und Subtractions-Logarithmentafeln. Diese Tafeln selbst habe ich hier nicht abdrucken lassen, weil sie sehr verbreitet sind und
das Format dieser Werke zum Gebrauche solcher Tafeln unbequem sein würde.

Bei der Redaction habe ich dieselben Grundsätze befolgt wie in den frühern Bänden. Zur bessern
Übersicht der Gegenstände in einem so umfangreichen Bande sind die Hauptlehrsätze auf gleiche Weise
durch den Druck ausgezeichnet. Zum leichtern Gebrauch sowohl der ältern Ausgaben als der vorliegenden
habe ich bei den Verweisungen auf Schriften, die nicht in diesem Bande selbst sich finden, statt des Ortes der
Veröffentlichungen die eignen Titel so wie statt der Nummer der Seite die der Artikel angegeben. Auf
Seite 20 in Zeile 15 und 16 ist gemäss einer handschriftlichen Bemerkung \textit{‘objectionem secundam et quar\SourceLeaf{501}%
tam’} statt \textit{‘objectionem tertiam et quartam’} und in Zeile 19 ebenso \textit{‘objectionem tertiam’} statt \textit{‘objectionem}
\textit{primam’} gesetzt. Ausserdem unterscheidet sich die vorliegende Ausgabe von den frühern derselben Schriften nur durch die Berichtigung einiger Druckfehler, wobei ich zum Theil die \textsc{Gauss}ischen’ Original-Manuscripte benutzen konnte.

Aus dem Handschriftlichen Nachlasse habe ich aufgenommen: die den Seiten 30 und 112 beigefügten Noten, den zweiten Theil der Abhandlung \textit{‘Disquisitiones generales circa seriem infinitam etc.’}, eine
ausführliche Abhandlung über Interpolation mit einigen in meinen Bemerkungen Seite 328 u.\,f. erläuterten
Zusätzen, und eine Reihe von Abhandlungen, die sich auf die Elliptischen Functionen beziehen.

Die Handschriftlichen Aufzeichnungen habe ich hier wie auch früher bis auf Berichtigung von unerheblichen Schreibfehlern unverändert abdrucken lassen und meine Einschaltungen, die mit Ausnahme der
\textit{‘Fortsetzung der Untersuchungen über das arithmetisch-geometrische Mittel’} nur in kurzen Sätzen bestehen,
durch [Einklammerung] abgesondert. Die geschichtlichen Angaben und erforderlichen Zusätze für den Nachlass über hypergeometrische Reihen und Interpolation habe ich in den jenen Abhandlungen unmittelbar
folgenden Bemerkungen zusammengestellt.

\bigskip
Die Redaction der \textsc{Gauss}ischen Arbeiten über Elliptische Functionen wurde Seitens der Königlichen
Gesellschaft der Wissenschaften zu Göttingen von \textsc{Riemann} gewünscht und ihm zu dem Zwecke die Handschriften übergeben. Leider hat er weder eine schriftliche noch mündliche Mittheilung aus diesen seinen
Studien hinterlassen. Erst nach dem bedauernswerthen allzufrühen Tode \textsc{Riemann}s und nachdem der vorliegende dritte Band bis auf jenen Theil gedruckt war, konnte ich die \textsc{Gauss}ischen Handschriften zu meiner Bearbeitung übernehmen.

\bigskip
\textsc{Gauss} hat von seinen Untersuchungen der Functionen, die wir jetzt die Elliptischen nennen, nur einen Theil veröffentlicht: eine Anwendung dieser Theorie auf die höhere Arithmetik in der \textit{Summatio quarundam serierum singularium} 1808 \textit{September} und eine Anwendung auf die Bestimmung der Säcularstörungen
der Planeten in der \textit{Determinatio attractionis, quam in punctum quodvis positionis datae exerceret planeta, si}
\textit{ejus massa per totam orbitam ratione temporis, quo singulae partes describuntur, uniformiter esset dipertita,} 1818
\textit{Januar.} Den grössern Theil hat er niedergelegt in einigen unvollständigen Entwürfen zu Anfängen verschiedener Abhandlungen und in zahlreichen zwischen andern Arbeiten sehr zerstreuten Aufzeichnungen einzelner
Formeln. Diese im handschriftlichen Nachlasse befindlichen Untersuchungen habe ich hier in einzelnen
Gruppen zusammengestellt jenachdem sie vom Algorithmus des Aritmetisch-Geometrischen Mittels oder einem anderen diesem analogen und mit diesem in Verbindung gesetzten Algorithmus ausgehen oder aber
sich auf die speciellen Lemniscatischen Functionen beziehen oder endlich die Darstellungen der allgemeinen
Functionen durch Producte als wesentliches Hülfsmittel gebrauchen. Die Untersuchung des \textit{Pentagramma}
\textit{mirificum} bildet eine Anwendung der Fünftheilung der ganzen Elliptischen Integrale.

\bigskip
Die Abhandlung mit den beiden Abschnitten \textit{de origine proprietatibusque generalibus numerorum mediorum arithmetico-geometricorum} und \textit{de functionibus transcendentibus quae ex differentiatione mediorum}

\providecommand{\TStart}{\hspace*{.5em}}\providecommand{\TCont}{\hspace*{1em}}\providecommand{\TD}{\hspace{.3em}.\hspace{.3em}.}
\SourceLeaf{502}
\textit{arithmetico-geometricorum oriuntur} bildet die erste und zwar eine sehr sorgfältig geschriebene Aufzeichnung in einem Handbuche, welches, wie der Titel besagt, von dem Jahre 1800 an benutzt ist. Die Beschäftigung mit diesem Gegenstande wird aber schon in einer viel frühern Zeit begonnen haben; nach Mittheilungen über eine mündliche Äusserung von \textsc{Gauss}, scheint er im Jahre 1794 die Beziehungen zwischen den arithmetisch-geometrischen Mitteln und den Potenzreihen, in denen die Exponenten mit den Quadrat-Zahlen fortschreiten, gekannt zu haben.

Die Formeln für den in Art. 18. Seite 389. aufgenommenen Algorithmus, der die von \textsc{Gauss} eingeführten neuen Transscendenten mit den Quadrat-Werthen der beiden Argumente zurückführt auf die Transscendenten mit den einfachen Argument-Werthen, folgen in einem Handbuche unmittelbar auf eine astronomische Rechnung an deren Schlusse steht `\textit{geendigt d. 2. May} 1809'. Die Aufzeichnungen der anderen Untersuchungen über das Arithmetisch-Geometrische Mittel befinden sich theils auf einzelnen nicht datirten Blättern, theils erscheinen sie in den Handbüchern wegen ihrer Kürze an einigen, früher zu grösserer Übersichtlichkeit zwischen verschiedenartigen Arbeiten leer gelassenen, Stellen niedergeschrieben und erlauben keine sichere Zeitangabe.

Wie schon in Art. 12 bemerkt, habe ich geglaubt zur Annehmlichkeit für den Leser diese sehr zerstückelten Untersuchungen durch eine zusammenhängende Darstellung vereinigen zu müssen selbst auf die Gefahr hin, hier einige Entwickelungen hinzustellen, die von \textsc{Gauss} nicht ausgeführt worden sind, wie z. B. die Ableitung der Differentialgleichung für das Arithmetisch-Geometrische Mittel ohne die Reihen-Entwickelung und die Darstellung durch bestimmte Integrale vorauszusetzen, eine Ableitung, die sich an die in Art. 10. ausgeführte Untersuchung anschliesst und sich von der von Herrn \textsc{Borchardt} gegebenen ersten derartigen Ableitung unterscheidet. Die in Art. 17. angeregte Frage über den Zusammenhang zwischen den binaren quadratischen Formen mit negativen Determinanten und den von \textsc{Gauss} gefundenen neuen Transscendenten findet ihre vollständigste Erledigung durch die Untersuchungen des Herrn \textsc{Kronecker} über diesen Gegenstand.

\medskip
Für die \textit{Lemniscatischen Functionen} besitzen wir die von \textsc{Gauss} in einem Handbuche verzeichnete Zeitbestimmung `\textit{Functiones Lemniscaticas considerare coeperamus} 1797. \textit{Januar.} 8.' Von den im Nachlasse vorhandenen Aufzeichnungen scheint nach Papier und Form der Handschrift zu urtheilen, die auf einem besonderen Blatte stehenden und hier von mir mit 1, 2, 3, 4 bezeichneten Artikel der \textit{ersten Gruppe} der Untersuchungen über die Lemniscatischen Functionen die früheste zu sein. Die folgenden hier auf Seite 406--412 unter der gemeinsamen von \textsc{Gauss} an mehreren Stellen gebrauchten Überschrift: `\textit{Einige neue Formeln die Lemniscatischen Functionen betreffend}' zusammengestellten Aufzeichnungen derselben ersten Gruppe gehören einer ungleich spätern Zeit an, die darin enthaltenen Resultate sind auch wohl viel früher gefunden und theils zur Gedächtnissprobe, theils in dem Streben recht elegante Formeln zu erhalten von Neuem niedergeschrieben und zwar in zwei Handbüchern, von denen das eine im `\textit{November} 1801' das andere `\textit{im Mai} 1809 \textit{angefangen}' ist. Die Functionen sin. lemn. so wie cos. lemn. bezeichnet \textsc{Gauss} überall durch die aus der Zusammenziehung von \(s\) und \(l\) so wie von \(c\) und \(l\) gebildeten Schriftzüge. Da diese bis jetzt nicht in Druckzeichen vorhanden sind, so habe ich sie hier durch die Worte selbst ersetzt.

\SourceLeaf{503}

Von den Untersuchungen, welche sich vorzugsweise auf die Darstellung der Lemniscatischen Functionen durch unendliche Producte und durch trigonometrische Reihen beziehen und welche ich als eine \textit{zweite Gruppe} zusammengestellt habe, bilden die ersten vier Artikel die \textit{Scheda prima} eines nach der Angabe des Titelblattes im Juli 1798 begonnenen Notizbuches. Die Artikel 1, 2, 3 sind von \textsc{Gauss} selbst nummerirt, dann folgt im selben Hefte unmittelbar der Inhalt von Art. [4.] [5.] Seite 415, und hienach mit vielfachen Unterbrechungen durch Astronomische Untersuchungen der Theil der in Art. [17.] Seite 431 aufgenommenen Rechnungen, der mit lateinischem Text erläutert ist, und die einzelnen Theile des Inhalts von Art. [6.] [7.] Seite 417,418. Der Inhalt von Art. [8.] [9.] [10.] Seite 418, 419, Art. [15.] [16.] Seite 423--425 findet sich zerstreut in einem 1799 November angefangenen Notizbuche. Die Aufzeichnungen der übrigen Untersuchungen gehören, vielleicht mit Ausschluss der Fünftheilung des ganzen lemniscatischen Bogens Art. [13.], wohl einer spätern Zeit an und befinden sich, ausser den in Art. [14.] wiedergegebenen und in ein Handbuch nach dem 20. Febr. 1817 eingetragenen Summationsformeln für das Lemniscatische Integral der zweiten Art, alle auf einzelnen Blättern.

\medskip
Die der Zeit nach erste unter den im Handschriftlichen Nachlasse erhaltenen die allgemeinen Elliptischen Functionen betreffenden Aufzeichnungen ist wohl die im November 1799 begonnene auf Seite 433--435 abgedruckte Abhandlung \textit{Zur Theorie der neuen Transscendenten} I. die sich in einem Notizbuche dessen Titelblatt die Aufschrift `\textit{Varia, imprimis de Integrali} \(\displaystyle\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}\), \textit{Novembr.} 1799' trägt, zwischen Untersuchungen über ganz verschiedenartige Gegenstände zerstreut befindet.

\medskip
Die Abhandlung II. mit der Überschrift `\textit{Zur Theorie der transscendenten Functionen gehörig}' folgt in einem Handbuche unmittelbar nach den in der \textit{Theoria motus corporum coelestium} wiedergegebenen Hülfstafeln. Diese Untersuchungen, insbesondere die auf die Siebentheilung bezüglichen, werden wohl dem Jahre 1808 angehören und die Veranlassung zu einer Mittheilung an \textsc{Schumacher} gewesen sein.

\medskip
Die Abhandlung III. mit den Eingangs-Worten `Die Theoreme in Bezug auf diejenigen Reihen und unendlichen Producte, welche zu der Theorie der Arithmetisch-Geometrischen Mittel gehören, ordnen wir so:' Seite 446--460 folgt in einem Handbuche unmittelbar nach einer astronomischen Rechnung, der die Bemerkung beigefügt ist `geendigt den 28. April 1809'.

\medskip
Die Abhandlung IV. `Hundert Theoreme über die neue Transscendente' Seite 461--469 steht auf einzelnen Blättern ohne irgend eine Zeitangabe.

\medskip
Die Abhandlung V. Seite 470--480 mit den Eingangsworten `Allgemeines Theorem' enthält die beiden Zeitangaben 1827 Aug. 6. und Aug. 29. Der letzte Theil dieses Aufsatzes bildet wohl eine der frühesten Vorarbeiten von \textsc{Gauss} für seine `Allgemeinen Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte' und lassen vermuthen, dass. er den Zusammenhang dieses Gebietes mit einem anderen Gebiete der Analysis, nemlich der \SourceLeaf{504}Theorie der Functionen mit complexen Argumenten erkannt habe, ein Zusammenhang welcher \textsc{Riemann} auf ein so fruchtbares Gebiet der Forschung geführt hat.

\medskip
Die Untersuchung des \textit{Pentagramma mirificum}, eines sphärischen Fünfecks, dessen fünf Diagonalen Quadranten sind, befindet sich an zwei getrennten Stellen in einem Handbuche, auf einem besonderen Blatte der Art.\,[4.]. Das, was ich hier als Art.\,[1.] und [2.] bezeichnet habe, ist vor dem 23. Januar 1836 geschrieben, das andere enthält in Art.\,[7.] die Zeitangabe 1843 April 20.

\medskip
Zwischen den unter Nr.\ I. zusammengestellten Untersuchungen über die neuen Transscendenten befindet sich auch der Anfang einer Abhandlung mit der Überschrift ‘\textit{Motus solidi a nullis viribus sollicitati}’. Das Problem ist dort bis zu dem bei der bekannten Auflösung auftretenden elliptischen Integral geführt, so dass zu vermuthen steht, \textsc{Gauss} habe erkannt, dass die Gleichungen zur Bestimmung dieser Bewegung mit Hülfe der neuen Transscendenten in endlicher Form erscheinen.

Die Aufzeichnung der hier unter V. zusammengestellten Untersuchungen über die neuen Transscendenten, mit den Zeitangaben 1827 August 6 und August 29 ist wohl durch die \textsc{Jacobi}schen Briefe an \textsc{Schumacher} datirt aus Königsberg von 1827 Juni 13 und Aug.\ 2 deren ersterer die algebraischen Gleichungen für die Dreitheilung und Fünftheilung elliptischer Integrale der andere die Gleichung zwischen den trigonometrischen Tangenten der Argumente für die Transformation beliebigen Grades gibt, veranlasst worden. Diese beiden Briefe sind in der im Monat September 1827 ausgegebenen Nr.\ 123 der ‘Astronomischen Nachrichten’ veröffentlicht, aber im Original zuvor an \textsc{Gauss} mitgetheilt worden, wie aus den \textsc{Gauss}schen Briefen an \textsc{Schumacher} vom 4. und 19. Aug.\ 1827 hervorgeht. Die Beweise jener \textsc{Jacobi}schen Lehrsätze hat dieser selbst durch einen aus Königsberg vom 13. November 1827 datirten in der im Monat December 1827 ausgegebenen Nr.\ 127 der ‘Astronomischen Nachrichten’ abgedruckten Briefe an \textsc{Schumacher} veröffentlicht.

Zu dieser Zeit war noch nicht, aber doch im selben Jahre, durch das zweite Heft des zweiten Bandes des \textsc{Crelle}schen Journals für reine und angewandte Mathematik die Abhandlung von \textsc{Abel} ‘\textit{Recherches sur les fonctions elliptiques} \S.\ I.\,---\,\S.\ VII.’ erschienen, und dieses war wohl diejenige Arbeit \textsc{Abel}s, von der \textsc{Gauss} am 30. Mai 1828 an \textsc{Schumacher} schreibt, ‘die, Ihnen gesagt, mir von meinen eignen Untersuchungen wol \(\frac{1}{3}\) vorweggenommen hat, und mit diesen zum Theil selbst bis auf die gewählten bezeichnenden Buchstaben übereinstimmt’.

Auf dieselbe Arbeit bezieht sich wohl die folgende Stelle eines Briefs von \textsc{Crelle} an \textsc{Abel} vom 15. Mai 1828: --- --- Voici ce que m’écrit Mr.\ \textsc{Gauss} de Goettingue que j’avais également prié de m’envoyer quelque chose sur les fonctions elliptiques dont il s’occupe, comme j’ai appris, plus de 30 ans. ‘D’autres occupations m’empêchent pour le moment de rédiger ces recherches. Mr.\ \textsc{Abel} m’a prévenu au moins d’un tiers. Il vient d’enfiler précisément la même route dont je suis sorti en 1798. Ainsi je ne m’étonne nullement de ce que, pour la majeure partie, il en soit venu aux mêmes résultats. Comme d’ailleurs dans sa déduction il a mis tant de sagacité de pénétration et d’élégance, je me crois par cela même dispensé de la rédaction de mes propres recherches.’ --- ---

\SourceLeaf{505}

Auch über \textsc{Legendre} besitzen wir einen Ausspruch von \textsc{Gauss}. In einem Briefe ohne Datum schreibt er an \textsc{Olbers} ‘Sie verlangten in Ihrem letzten Briefe [wahrscheinlich derjenige ‘Bremen d.\ 16. Aug.\ 1817, \textit{Empfangen den 25. Aug.}’ bezeichnete; die Briefe aus jenen Monaten sind: O. an G. Juli 17. --- G. an O. Aug.\ 2. --- G. an O. der hier im Auszuge mitgetheilte ohne Datum --- O. an G. Nov.\ 2. --- G. an O. Dec.\ 2.], allertheuerster Freund, mein Urtheil über \textsc{Mossotti}s in den Mailänder Ephemeriden gegebene Methode die Bahnen von H. K. zu berechnen. Als ich Ihnen neulich schrieb, war mir der Gegenstand nicht gegenwärtig genug, ob ich gleich jenen Aufsatz früher so weit gelesen hatte, dass ich ein Urtheil darüber vorläufig gefasst hatte. In jenem Augenblicke erlaubte mir meine Zeit nicht, mich gleich wieder gehörig in die Sache hineinzustudiren, und ich überging daher Ihre Anfrage. Seitdem habe ich nun wieder Anlass genommen, jenen Aufsatz noch einmal zu lesen, und in den eigentlichen Geist weiter einzudringen, und ich will heute eine Stunde dazu anwenden mich mit Ihnen über diesen Gegenstand zu unterhalten.’

‘Geneigt, wie ich von jeher gewesen bin, jeden neuen originellen oder genialen Gedanken mit Liebe aufzunehmen\HistoricalNote{31}, wurde ich von der wirklich neuen Idee in \textsc{Mossotti}s Aufsatz bei meiner ersten Lecture frappirt.’ --- ---

\medskip

\medskip
Es verdient noch besonders ausgesprochen zu werden, dass in Bezug auf die Theorie der Theilung des Lemniscaten-Bogens der Handschriftliche Nachlass nichts enthält, als was der vorliegende Abdruck an Hülfssätzen dazu darbietet, während in dem Werke ‘\textit{Disquisitiones arithmeticae}’, welches Juli 1801 ausgegeben worden, Art.\ 335 der Sectio septima, de aequationibus circuli sectiones definientibus, gesagt wird --- ‘Ceterum principia theoriae, quam exponere aggredimur, multo latius patent, quam hic extenduntur. Namque non solum ad functiones circulares, sed pari successu ad multas alias functiones transscendentes applicari possunt, e. g. ad eas quae ab integrali \(\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^{4})}\) pendent, praetereaque etiam ad varia congruentiarum genera: sed quoniam de illis functionibus transscendentibus amplum opus peculiare paramus, de congruentiis autem in continuatione disquisitionum arithmeticarum copiose tractabitur, hoc loco solas functiones circulares considerare visum est.’ ---

\textsc{Abel} und \textsc{Jacobi} haben \textsc{Gauss}’ Untersuchungen über die Elliptischen Functionen nicht vorgefunden, sie mussten dieses Gebiet der Wissenschaft von Neuem entdecken.

Die speciellen Beziehungen zwischen den Arbeiten von \textsc{Gauss} in diesem Gebiete der reinen Analysis und den Arbeiten von Anderen werde ich in einer besondern Schrift im Zusammenhange mit einer Geschichte der gesammten wissenschaftlichen Thätigkeit von \textsc{Gauss} darzustellen versuchen, während ich in diesen seinen eignen Werken angeschlossenen Bemerkungen nur die betreffenden actenmässigen Thatsachen aufgenommen habe.

\par Göttingen im Juni 1865.
\begin{flushright}
\textsc{Schering}.
\end{flushright}
\begin{center}
\rule{0.27\linewidth}{0.2pt}
\end{center}

\clearpage\fancyhead[L]{\small INHALT.}\pdfbookmark[0]{Inhalt}{orig-original-inhalt}\hypertarget{orig-original-inhalt}{}\zlabel{orig-original-inhalt}\SourceLeaf{506}

\begin{center}
\textbf{INHALT.}\par
\medskip
\textbf{GAUSS WERKE BAND III.\quad ANALYSIS.}\par
\medskip
\rule{2em}{0.4pt}
\end{center}
\begingroup\small
\setlength{\tabcolsep}{0pt}
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}
\begin{longtable}{@{}l@{\hspace{.01\linewidth}}p{.19\linewidth}@{\hspace{.01\linewidth}}p{.075\linewidth}@{\hspace{.005\linewidth}}p{.05\linewidth}@{}}
\multicolumn{4}{c}{\textbf{ALGEBRAISCHE FUNCTIONEN.}}\\*[.3em]
\multicolumn{4}{@{}l@{}}{\textit{Abhandlungen.}}\\*
\parbox[b]{.64\linewidth}{\raggedright Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & 1799 & Seite & 1\\
\parbox[b]{.64\linewidth}{\raggedright Demonstratio nova altera theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & 1815 Dec.\TD & --- & 31\\
\parbox[b]{.64\linewidth}{\raggedright Theorematis de resolubilitate functionum algebraicarum integrarum in factores reales demonstratio tertia. Supplementum commentationis praecedentis\par} & 1816 Jan.\TD & --- & 57\\
\parbox[b]{.64\linewidth}{\raggedright Beweis eines algebraischen Lehrsatzes ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & 1828 & --- & 65\\
\parbox[b]{.64\linewidth}{\raggedright Beiträge zur Theorie der algebraischen Gleichungen ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & 1849 Juli\TD & --- & 71\\
\multicolumn{4}{@{}l@{}}{\textit{Anzeigen eigner Abhandlungen.}}\\
\end{longtable}
\endgroup

\SourceLeaf{507}

\begingroup\small
\setlength{\tabcolsep}{0pt}
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}
\begin{longtable}{@{}l@{\hspace{.01\linewidth}}p{.19\linewidth}@{\hspace{.01\linewidth}}p{.075\linewidth}@{\hspace{.005\linewidth}}p{.05\linewidth}@{}}
\parbox[b]{.64\linewidth}{\raggedright Methodus nova integralium valores per approximationem inveniendi ~\hfill\mbox{.\kern.08em .\kern.08em .}\par} & 1814 Sept.\TD & Seite & 163\\
\multicolumn{4}{@{}l@{}}{\textit{Anzeigen eigner Abhandlungen.}}\\*
\parbox[b]{.64\linewidth}{\raggedright Disquisitiones generales circa seriem infinitam etc. Pars prior. ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & 1812 Febr.\TD & --- & 197\\
\parbox[b]{.64\linewidth}{\raggedright Methodus nova integralium valores per approximationem inveniendi ~\hfill\mbox{.\kern.08em .\kern.08em .}\par} & 1814 Sept.\TD & --- & 202\\
\multicolumn{4}{@{}l@{}}{\textit{Nachlass.}}\\*
\parbox[b]{.64\linewidth}{\raggedright Determinatio seriei nostrae per aequationem differentialem secundi ordinis ~\hfill\mbox{.}\par} & & --- & 207\\
\parbox[b]{.64\linewidth}{\raggedright Bemerkungen zu dieser Abhandlung ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & & --- & 230\\[1em]
\multicolumn{4}{@{}p{.98\linewidth}@{}}{\centering\textbf{MITTHEILUNGEN ÜBER VERSCHIEDENE SCHRIFTEN.}}\\
\end{longtable}
\endgroup

\SourceLeaf{508}

\begingroup\small
\setlength{\tabcolsep}{0pt}
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}
\begin{longtable}{@{}l@{\hspace{.015\linewidth}}p{.075\linewidth}@{\hspace{.005\linewidth}}p{.05\linewidth}@{}}
\parbox[b]{.855\linewidth}{\raggedright De functionibus transcendentibus quae ex differentiatione mediorum arithmetico-geometricorum oriuntur. Art.\ 9\textemdash 11.~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & Seite & 372\\
\parbox[b]{.855\linewidth}{\raggedright Fortsetzung der Untersuchungen über das arithmetisch-geometrische Mittel. Art.\ 12\textemdash 26.~\hfill\mbox{.}\par} & --- & 375\\
\parbox[b]{.855\linewidth}{\raggedright Tabula. Media arithmetico-geometrica inter unitatem et sinus singulorum semigraduum ~\hfill\mbox{.\kern.08em .}\par} & --- & 403\\
\parbox[b]{.855\linewidth}{\raggedright Lemniscatische Functionen (I.) dargestellt durch Potenz-Reihen ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & --- & 404\\
\parbox[b]{.855\linewidth}{\raggedright Lemniscatische Functionen (II.) dargestellt durch unendliche Producte und durch trigonometrische Reihen ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & --- & 413\\
\multicolumn{3}{@{}l@{}}{Zur Theorie der neuen Transscendenten}\\*
\parbox[b]{.855\linewidth}{\raggedright I.\quad Anfänge der der Untersuchungen über die neuen Transscendenten ~\hfill\mbox{.\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .\kern.08em .}\par} & --- & 433\\
\end{longtable}
\endgroup
\begin{center}\rule{7em}{0.4pt}\end{center}

\clearpage\fancyhead[L]{}\pdfbookmark[0]{Druckvermerk}{orig-original-colophon}\hypertarget{orig-original-colophon}{}\zlabel{orig-original-colophon}\SourceLeaf{509}

\vspace*{0.24\textheight}
\begin{center}
{\large GÖTTINGEN,}\par
\medskip
\textbf{GEDRUCKT IN DER DIETERICHSCHEN\\UNIVERSITÄTS-DRUCKEREI}\par
\smallskip
\textsc{W. Fr. Kaestner.}
\end{center}

\clearpage\begingroup\raggedright\small
\section*{References}
\pdfbookmark[0]{References}{orig-editorial-references}\hypertarget{orig-editorial-references}{}\zlabel{orig-editorial-references}
\begin{description}
\item[{\normalfont [WIII]}] Carl Friedrich Gauss. \emph{Werke. Dritter Band}. Issued by the K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen. Dieterichsche Universit\"ats-Druckerei, W.~Fr.~Kaestner, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [DG1866]}] Carl Friedrich Gauss. \emph{Disquisitiones generales circa seriem infinitam \ldots\ Pars prior}. In \emph{Werke. Dritter Band}, pp.~123--162. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [MN1866]}] Carl Friedrich Gauss. \emph{Methodus nova integralium valores per approximationem inveniendi}. In \emph{Werke. Dritter Band}, pp.~163--196. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [M1889]}] Carl Friedrich Gauss. \emph{Carl Friedrich Gauss' Untersuchungen \"uber h\"ohere Arithmetik}. German translation and edition by H.~Maser. Julius Springer, Berlin, 1889. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN373456743}.

\item[{\normalfont [MH1902]}] Carl Friedrich Gauss. \emph{General Investigations of Curved Surfaces of 1827 and 1825}. Translated with notes and a bibliography by James Caddall Morehead and Adam Miller Hiltebeitel. Princeton University Library, Princeton, New Jersey, 1902. Project Gutenberg eBook~36856. \nolinkurl{https://www.gutenberg.org/ebooks/36856}.

\item[{\normalfont [TL1983]}] Carl Friedrich Gauss. \emph{Another new proof of the theorem that every integral rational algebraic function of one variable can be resolved into real factors of the first or second degree} (1815). English translation by Paul Taylor, corrected by Bernard Leak, December 1983. Online edition: August 2003; revision 8~June 2007. \nolinkurl{https://www.paultaylor.eu/misc/gauss.html}.

\item[{\normalfont [GA2025]}] Ulrich G\"ortz. \emph{Algebra, Wintersemester 2021/22}. Lecture notes, Universit\"at Duisburg-Essen, Fakult\"at f\"ur Mathematik, Essen. Version 20~February 2025. Section~3.1, \emph{Ringe, Ringhomomorphismen und Ideale}. \nolinkurl{https://math.ug/a-ws2122/sect0006.html}.

\item[{\normalfont [GL2025]}] Ulrich G\"ortz. \emph{Lineare Algebra~II, Sommersemester 2021}. Lecture notes, Universit\"at Duisburg-Essen, Fakult\"at f\"ur Mathematik, Essen. Version 21~February 2025. Section~18.4, \emph{Quotienten von Ringen nach Idealen}. \nolinkurl{https://math.ug/la2-ss21/sec-quotient-ring.html}.

\item[{\normalfont [M2016]}] Nikolay Moshchevitin. \emph{Eine Bemerkung \"uber positiv definite quadratische Formen und rationale Punkte}. arXiv:1510.06214v3 [math.NT], 9~January 2016. DOI: \nolinkurl{10.48550/arXiv.1510.06214}. \nolinkurl{https://arxiv.org/abs/1510.06214v3}.

\item[{\normalfont [CC0]}] Creative Commons. \emph{CC0~1.0 Universal}. Version~1.0, 2009. \nolinkurl{https://creativecommons.org/publicdomain/zero/1.0/}.

\item[{\normalfont [PDM]}] Creative Commons. \emph{Public Domain Mark~1.0 Universal}. Version~1.0, 2010. \nolinkurl{https://creativecommons.org/publicdomain/mark/1.0/}.

\item[{\normalfont [AR2026]}] R. A. Askey and R. Roy. \emph{Gamma Function}. Chapter 5 in \emph{NIST Digital Library of Mathematical Functions}, F. W. J. Olver, A. B. Olde Daalhuis, D. W. Lozier, B. I. Schneider, R. F. Boisvert, C. W. Clark, B. R. Miller, B. V. Saunders, H. S. Cohl and M. A. McClain (eds.). National Institute of Standards and Technology, Gaithersburg, Maryland. Release 1.2.8, 15 September 2026. \nolinkurl{https://dlmf.nist.gov/5}.

\item[{\normalfont [D1964]}] Philip J. Davis. \emph{Gamma Function and Related Functions}. In Milton Abramowitz and Irene A. Stegun (eds.), \emph{Handbook of Mathematical Functions with Formulas, Graphs, and Mathematical Tables}, Chapter 6, pp. 253--293. National Bureau of Standards Applied Mathematics Series 55. U.S. Government Printing Office, Washington, D.C., 1964. \nolinkurl{https://www.nist.gov/mathematics-statistics/handbook-mathematical-functions-abramowitz-and-stegun}.

\item[{\normalfont [AS1964]}] Milton Abramowitz and Irene A. Stegun (eds.). \emph{Handbook of Mathematical Functions with Formulas, Graphs, and Mathematical Tables}. National Bureau of Standards Applied Mathematics Series 55. U.S. Government Printing Office, Washington, D.C., 1964. \nolinkurl{https://www.nist.gov/mathematics-statistics/handbook-mathematical-functions-abramowitz-and-stegun}.

\item[{\normalfont [W1]}] Carl Friedrich Gauss. \emph{Werke. Erster Band}. Zweiter Abdruck. Herausgegeben von der K\"oniglichen Gesellschaft der Wissenschaften zu G\"ottingen. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1870. \nolinkurl{https://archive.org/details/werkecarlf01gausrich}.
\end{description}\endgroup

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small A New Proof}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{first-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\GaussNewcommand{\SecondArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{second-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\ThirdArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{third-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\FifthArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{fifth-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\SixthArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{sixth-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\SeventhArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{seventh-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\InterpolationArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{interpolation-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\AttractionArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{attraction-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\AGMArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{agm-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\slemn}{\operatorname{sin\,lemn}}
\GaussNewcommand{\clemn}{\operatorname{cos\,lemn}}
\GaussNewcommand{\LemnArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{lemn-i-art-#1}\centerline{\textbf{[#1.]}}\nobreak\smallskip}
\GaussNewcommand{\CurvaArticle}[2]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{lemn-ii-art-#1}\centerline{#2}\nobreak\smallskip}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\expandafter\def\csname HistoricalNoteText1\endcsname{Here I always understand an imaginary quantity to mean a quantity of the form $a+b\sqrt{-1}$, as long as $b$ is not $=0$. All mathematicians of the first rank have always understood the expression in this sense. I do not think we should listen to those who have wished to call a quantity $a+b\sqrt{-1}$ imaginary only when $a=0$, but impossible when $a=0$ is not the case, since this distinction is neither necessary nor of any use. --- If imaginary quantities are to be retained in analysis at all (which, for several reasons, seems more advisable than abolishing them, provided they are established on a sufficiently sound basis), they must necessarily be regarded as just as possible as real quantities. I would therefore prefer to include real and imaginary quantities under the common name \textit{possible quantities}. In contrast, I would call a quantity \textit{impossible} if it were required to satisfy conditions that cannot be satisfied even when imaginary quantities are admitted, but in such a way that this \textit{wording} means the same as saying that no such quantity exists anywhere in the range of magnitudes. I would by no means allow a special kind of quantity to be formed from this. If someone says that a rectilinear equilateral right-angled triangle is impossible, no one will deny it. But if he wished to regard such an impossible triangle as a new kind of triangle and apply other properties of triangles to it, who could keep from laughing? This would be playing with words, or rather abusing them. --- Even the greatest mathematicians have quite often applied truths that clearly presuppose the possibility of the quantities concerned to quantities whose possibility was still doubtful. Nor would I deny that such liberties generally concern only the form and, as it were, the covering of the reasoning, which a true mathematician’s sharp eye can soon penetrate. Yet it seems more advisable, and more worthy of the eminence of a science rightly celebrated as the most perfect model of clarity and certainty, either to banish such freedoms altogether, or at least to use them more sparingly and only where even the less practised can see that the matter could have been completed without their help, perhaps less briefly, but just as rigorously. --- I would not, moreover, deny that what I have said here against the misuse of impossible quantities could in a certain respect also be objected against imaginary quantities; but I reserve their defence, together with a fuller account of this entire matter, for another occasion.}
\expandafter\def\csname HistoricalNoteText2\endcsname{It should be noted that, in his own account of this proof, the distinguished \textsc{d'Alembert} used geometrical considerations, regarding $X$ as the abscissa and $x$ as the ordinate of a curve (following the practice of all mathematicians in the first part of this century, among whom the notion of functions was less familiar). Since, however, all his reasoning, considered only in its substance, rests on no geometrical principles but on purely analytical ones, and the expressions imaginary curves and imaginary ordinates seem rather harsh and more liable to offend the present-day reader, I have preferred a purely analytical presentation here. I added this note so that no one comparing \textsc{d'Alembert}'s own proof with this brief account should suspect that anything essential has been changed.}
\expandafter\def\csname HistoricalNoteText3\endcsname{I note in passing on this occasion that many of these series seem at first sight extremely convergent: for example, most of those that the distinguished \textsc{Euler} uses in the latter part of the \textit{Inst. Calc. Diff.}, Chapter VI, pp. 441--474, to assign as closely as possible the sums of other series (the remaining series on pp. 475--478 can indeed converge). As far as I know, no one has observed this before. It would therefore be very desirable to show clearly and rigorously why series of this kind, which at first converge very rapidly, then gradually more and more slowly, and finally diverge more and more, nevertheless give a nearly true sum provided not too many terms are taken, and how far such a sum can safely be regarded as exact?}
\expandafter\def\csname HistoricalNoteText4\endcsname{This whole matter will be greatly clarified by another investigation already in the press, where, on a subject very different but nevertheless analogous, I could have used a similar freedom with exactly the same right as all analysts have done here with equations. Although, with the help of such fictions, I could have completed in a few words the proofs of several truths that without them became very difficult and require the most subtle devices, I nevertheless preferred to refrain from them altogether, and I hope that few would have been satisfied had I imitated the analysts' method.}
\expandafter\def\csname HistoricalNoteText5\endcsname{Euler has $C$ in error, and hence also later wrongly puts $pqr=C$.}
\expandafter\def\csname HistoricalNoteText6\endcsname{An error seems to have crept into this account: namely, on p. 118, line 5, instead of the symbol $p$ (``one chose only those in which $p$ occurred'', etc.), one must necessarily read \textit{one and the same arbitrary root of the proposed equation}, or something similar, since the former makes no sense.}
\expandafter\def\csname HistoricalNoteText7\endcsname{The second volume of the same \textit{Miscellanea}, p. 337, contains elucidations of this paper; these do not, however, concern the present investigation, but the logarithms of negative quantities, which had been discussed in the same paper.}
\expandafter\def\csname HistoricalNoteText8\endcsname{The fourth figure was drawn on the assumption $X=x^4-2xx+3x+10$, so that readers less accustomed to general and abstract investigations can see in a concrete case the relative positions of the two curves. The length of the line $CG$ was taken as $=10$ ($CN=1{,}26255$.)}
\expandafter\def\csname HistoricalNoteText9\endcsname{When $S>\BareRoot{\frac12}$, the first condition implies the second; but when $S<\BareRoot{\frac12}$, the second implies the first.}
\expandafter\def\csname HistoricalNoteText10\endcsname{It certainly seems to have been demonstrated well enough that an algebraic curve can neither suddenly break off anywhere (as happens, for example, with the transcendental curve whose equation is $y=\frac1{\mathrm{log}\,x}$), nor, after infinitely many windings, as it were lose itself at some point (like the logarithmic spiral); and, as far as I know, no one has raised a doubt on this matter. Nevertheless, if anyone demands it, I shall undertake to give a proof free from all doubt on another occasion. In the present case, however, it is clear that if some branch, for example 2, never left the circle anywhere (Fig. 3), you could enter the circle between 0 and 2, then go around the whole of this branch (which would have to lose itself in the region of the circle), and finally leave the circle again between 2 and 4, without encountering the first line anywhere along the entire path. That this is absurd is clear from the fact that, at the point where you entered the circle, the first surface was above you, and at your exit it was below you. You must therefore necessarily have encountered the first surface itself somewhere, or a point of the first line. --- This reasoning, which rests on principles of the geometry of position that are no less valid than those of the geometry of magnitude, implies only that, if you enter the circle along some branch of the first line, you can leave it again at another place while always remaining on the first line; it does not imply that your path is a continuous line in the sense accepted in higher geometry. But here it is enough for the path to be a continuous line in the ordinary sense, that is, nowhere interrupted but connected everywhere.}
\expandafter\def\csname HistoricalNoteText11\endcsname{In fact, only the factor which is that common divisor can have determinant 0. But a proof of this proposition would lead us into some detours here; nor is it needed here, since the other factor, even if its determinant could also vanish, could be treated in the same way and resolved into factors.}
\expandafter\def\csname HistoricalNoteText12\endcsname{Every reader will see, even without our pointing it out, that the symbols introduced in the preceding article are confined to that article alone, and that the present meaning of the symbols $\varphi,w$ must therefore not be confused with their former meaning.}
\expandafter\def\csname HistoricalNoteText13\endcsname{As is already evident in itself. Moreover, the indefinite integral is readily found to be $=m\varphi+45^{0}-\mathrm{arc.tang}\frac UT$, and it can be proved \textit{by another argument} (for it is not yet evident in itself which of the infinitely many values belonging to the multivalued function $\mathrm{arc.\ tang.}\frac UT$ should be chosen for $\varphi=360^{0}$) that its value, extended to $\varphi=360^{0}$, must be put equal to $=m\times360^{0}$, or $=2m\pi$. But this is not necessary for our purpose.}
\expandafter\def\csname HistoricalNoteText14\endcsname{It is easy to show that the same order remains valid even for the value $r=R$ itself, with only the restriction that, in quite special cases, a transition value of $\rho$ (that is, one at which $T$ is zero or $U=0$) may coincide with one of the quantities $-\omega,\ \omega,\ 3\omega,\ 5\omega$, etc., whereas for all greater values of $r$, every transition value of $\rho$ must lie \emph{between} two of these quantities. I shall not dwell on this, however, since for our purpose it is enough to have established that this order holds from some value of $r$ onwards.}
\expandafter\def\csname HistoricalNoteText15\endcsname{That it always has a completely definite course rests on its being part of the outer boundary of a region in which $T$ has a definite sign. I have chosen the positive sign, which in itself is entirely arbitrary. Understood in this way, for example, the line entering at $1$ continues through $11$ to $10$. As part of the boundary of a region in which $T$ is negative, the line $1.11$ would have to be continued to $2$. If, on the other hand, one speaks only of a line on which $T=0$, without regarding it as part of the boundary of a particular region, $11.9$ could more readily be considered the natural continuation of $1.11$. The point of view chosen here distinguishes my present procedure from that of $1799$, and contributes substantially to simplifying the proof.}
\expandafter\def\csname HistoricalNoteText25\endcsname{Perhaps it will not be superfluous to point out that we deliberately chose the preceding analysis and preferred it to another derivation of relations III---VII, which, although it seemed somewhat more elegant, was found on careful examination to be open to certain doubts that could not have been removed without circuitous arguments.}
\expandafter\def\csname HistoricalNoteText26\endcsname{Strictly speaking, only this follows from the preceding analysis: $-G^{\prime}$ and $-G^{\prime\prime}$ must satisfy equation 13; hence a doubt seems to arise whether it might not be permissible to set both $-G^{\prime}$ and $-G^{\prime\prime}$ equal to \textit{the same} negative root, entirely neglecting the third root. But it will readily be seen, provided the second and third roots of the equation are unequal, that $-G^{\prime}=\allowbreak -G^{\prime\prime}$ implies $\gamma^{\prime}=\gamma^{\prime\prime}$, $\alpha^{\prime}=\alpha^{\prime\prime}$, $\varbeta^{\prime}=\varbeta^{\prime\prime}$, and hence
$-\alpha^{\prime}\alpha^{\prime\prime}-\varbeta^{\prime}\varbeta^{\prime\prime}+\allowbreak \gamma^{\prime}\gamma^{\prime\prime}=\allowbreak -\alpha^{\prime}\alpha^{\prime}-\varbeta^{\prime}\varbeta^{\prime}+\allowbreak \gamma^{\prime}\gamma^{\prime}=1$, which contradicts the fourth equation in [1]. Compare what will be said below about the case of two equal roots of equation 13.}
\expandafter\def\csname HistoricalNoteText27\endcsname{The signs used in the derivation are explained in the \textit{Disquisitionibus Arithmeticis}, Article 162.}
\expandafter\def\csname HistoricalNoteText28\endcsname{Here \(L\) and \(N\) are either both \(=0\) (when \(n\) is odd), or respectively equal to the \(\frac12n^{\mathrm{th}},\ \frac12n+\nobreak{}1^{\mathrm{th}}\) terms of the series
\(1,\ A,\ B,\ C,\ D,\ E\) etc.}
\expandafter\def\csname HistoricalNoteText29\endcsname{Moreover, it follows directly from what precedes that, if several expressions of the form
$\frac{\alpha}{\surd(\beta+\gamma\cos\varphi)}$ are so constituted that their
extreme values are equal, the constant terms resulting from their expansions must necessarily be equal, even if all the other coefficients differ greatly.}
\expandafter\def\csname HistoricalNoteText30\endcsname{and similarly
\(\dfrac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}=4\dfrac{x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}}{x^{\prime}x^{\prime}-y^{\prime}y^{\prime}},\quad
\dfrac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}=4\dfrac{x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}}{x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}}\) etc.
}
\expandafter\def\csname HistoricalNoteText31\endcsname{‘I need hardly tell you that the recent strange review of \textsc{Legendre}’s \textit{Exercices de calcul Intégral} in our G. A. [Göttingische gelehrte Anzeigen 1817 August 14.] is not by me, since this work contains many things of the kind mentioned above.’}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\begin{titlepage}\centering
{\Large Carl Friedrich Gauss\par}\bigskip
{\LARGE\bfseries Collected Works\par}\bigskip
{\Large Volume III\par}\bigskip
{\large A New Proof of the Theorem That Every Polynomial in One Variable Can Be Resolved into Real Factors of the First or Second Degree\par}\bigskip
{\large Algebraic works, infinite series and integrals\par}\bigskip
Modern English translation\par\bigskip
\end{titlepage}
\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Scope of this volume\par}\medskip
\begingroup\fontsize{9.5}{10.2}\selectfont\raggedright
The historical title matter and the complete 1799 dissertation, Articles 1–24, follow, with Gauss’s ten historical footnotes and all four figures. The complete second proof, Articles 1–20 with both historical footnotes, follows with its title matter. It was presented in 1815 and published in 1816. The complete third proof, presented on 30 January 1816 and published that year, follows with its title matter, introduction, Articles 1–4 and historical footnote. The complete 1828 paper Proof of an Algebraic Theorem follows, on positive and negative roots and changes and continuations of coefficient signs, including missing terms. The complete Contributions to the Theory of Algebraic Equations, read on 16 July 1849 and published in 1850, follow with their title, introduction, Articles 1–20, two historical footnotes and figure. The complete reviews of 23 December 1815, 2 March 1816 and 30 July 1849 follow under Reviews, including the handwritten remarks accompanying the review of 1816. The complete reviews of Coytier of 6 March 1813 and Fourier of 25 February 1833 follow. The complete First Part of the General Investigations of the Infinite Series (1812/1813) follows with its title, introduction, Articles 1–37, both authorial footnotes and the historical numerical table. The complete A New Method for Finding the Values of Integrals by Approximation (presented in 1814, published in 1816) follows with its title, Articles 1–23, both authorial footnotes, coefficient tables and seven numerical examples. The complete reviews of 10 February 1812 and 26 September 1814 follow under Reviews. The complete posthumous Determination of Our Series by a Differential Equation of the Second Order follows with its heading, Articles 38–57 and Schering’s historical editorial remarks. The complete review of 1 July 1815 of Pfaff’s Methodus generalis follows, including the reductions of differential expressions, the three integration problems and the concluding exceptional case. The complete available division Remarks on logarithm tables begins with the complete errata notice of November 1802 and the complete reviews of Prasse’s tables of 25 May 1811 and 19 December 1814. These are followed by the complete available explanatory text of 1812 on logarithms of sums and differences, with its three examples, and the complete review of Pasquich’s tables of 4 October 1817. The complete reviews of Matthiessen (30 January 1819), Babbage (19 January 1828) and Hassler (31 March 1831), and Gauss’s letter to Schumacher of 25 November 1822, follow in their historical order. The complete application to quadratic equations from Vega and Hülsse’s tables (1840) follows, with its rules and example. The division closes with the complete remarks of 1851 on Vega’s Thesaurus Logarithmorum, including Gauss’s footnote. The posthumous Theory of Interpolation Treated by a New Method follows with its title, Articles 1–41, all three historical footnotes and Schering’s subsequent editorial remarks. The work of 1818 on the attraction of a planetary orbit follows with its formal and repeated titles, Articles 1–19 and both historical footnotes. The complete review of 9 February 1818 follows, translated from its German original. \par\endgroup\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Scope of this volume (continued)\par}\medskip
\begingroup\fontsize{9.5}{10.2}\selectfont\raggedright
The posthumous Arithmetic–Geometric Mean follows with its heading, the complete Part I, Articles 1–8 and all three historical footnotes, and the title of Part II, Articles 9–10 and the historical footnote to Article 9. The surviving opening of Article 11 and the complete title, introduction and Articles 12–26 of the historical editorial continuation follow, including Gauss’s quoted remarks and numerical tables. The complete numerical table of arithmetic–geometric means follows. More Elegant Properties of the Integral follows, translated from Latin, with its title and Articles 1–4. The complete Some New Formulas Concerning Lemniscatic Functions follows, translated from its German original. The complete On the Lemniscate follows with its title and Articles 1–17. Articles 13–14 are translated from German. The complete historical later remark I–II and the bracketed passage in Article 5 are translated from German. The complete Collection of Calculations follows with its title, introduction and all ten calculations, translated from German and Latin. Its originally German passages are rendered in modern German in the German reader; their historical originals are retained separately. The complete Miscellaneous Topics, Chiefly on the Integral follows, translated from Latin, with its title, series, product identities, observation and closing rule. Concerning the Theory of Transcendental Functions follows in full, with its title, all Articles 1--9 on historical pages 445--454 and the closing rule. The complete Part III follows with its title, all numbered theorems 1--73, including 45b and the repeated numbers 55 and 56, and the subsequent formulas and arguments through historical page 469 and the closing rule. This German original is rendered in modern English; its original text is kept separately. One Hundred Theorems on the New Transcendental Functions [IV.] follows with its title and all six available articles on historical pages 470--478, the numbered formulas through 25 and the closing rule. This German original is AI-translated into English; its historical text is retained separately. Part V follows with its title and the complete Articles 1--17 on historical pages 479--489, both editable diagrams and the closing rule, AI-translated from German. The Wonderful Pentagram follows with its title, both complete editable diagrams and complete Articles 1--8 and the closing rule on historical pages 490--499, AI-translated from the Latin title and German text. Schering’s complete final editorial Remarks follow on historical pages 500--505, including the quoted letters, Gauss’s Note 31, the Göttingen June 1865 signature and the closing rule. The German original and its Latin and French quotations are AI-translated into English; the historical text is retained separately. The original contents on historical pages 506--508 and the complete printer’s imprint on page 509 follow in translation, with all three editable contents tables and the historical page references. Other Volume-III works are outside this reader. Schering’s remarks on interpolation are translated from their German original. The historical German editorial continuation is translated from its German original. Historical references retain the source numbering.
\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Historical source and translation\par}\medskip
\par\medskip Historical source: Carl Friedrich Gauss, \emph{Werke}, Volume III, Göttingen, 1866; dissertation first published at Helmstedt by C. G. Fleckeisen, 1799. The original German title matter and the papers of 1828 and 1849 and the reviews of 1815, 1816 and 1849 and the reviews of Coytier and Fourier and the reviews of 10 February 1812 and 26 September 1814 and Schering’s editorial remarks and the review of Pfaff of 1 July 1815 and the logarithm-table notices of 1802, 1811 and 1814 and the texts of 1812, 1817, 1819, 1822, 1828, 1831, 1840 and 1851 are rendered in modern German in the German reader; their historical originals are retained separately.
\par\medskip AI-translated into English using OpenAI GPT-6.1 Sol at reasoning effort max; AI-produced typesetting.
\par\endgroup\clearpage

\clearpage\thispagestyle{empty}\begingroup\small\raggedright
\noindent{\Large\bfseries Translation sources and terminology\par}\medskip
Historical text: Carl Friedrich Gauss, \emph{Werke}, Volume III, Göttingen, 1866. These English and German texts are AI-translated from the original-language edition. The following human translations and writings are consulted for the stated terminology and usage; their running text is not reproduced. Gauss’s original mathematical formulations remain controlling. [WIII]
\par\medskip\textbf{Paul Taylor; Bernard Leak.} Taylor’s English translation of Gauss’s second proof of the fundamental theorem of algebra, with corrections by Leak, 1983. The corresponding passages of the 1815 second proof were consulted for English polynomial, divisor, degree, symmetric-function and proof terminology. Related terminology was also consulted for the 1799 dissertation, the 1828 sign-rule paper, the 1849 introduction and Articles 1 and 10, the reviews of 1815 and 1849, the reviews of Coytier and Fourier, Articles 7–17 of the series work of 1812/1813, and the English title and Articles 1–2, 11–12 and 19–21 of the work on approximate integral values of 1814/1816 and the reviews of 10 February 1812 and 26 September 1814; this is not a parallel translation of those works. No running text from this human translation is adopted. Its later use of complex quantities does not replace Gauss’s definition of imaginary quantities here. The consulted online edition identifies the translation as December 1983, its LaTeX version as August 2003, and the underlying source as last modified on 8 June 2007. Its acknowledgements credit Mark Wainwright for returning Taylor’s notes and Nikita Danilov for typo corrections. [TL1983]\par
\url{https://www.paultaylor.eu/misc/gauss.html}
\par\medskip\textbf{H. Maser.} German translator and editor, \emph{Carl Friedrich Gauss’ Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Related German terminology for algebraic functions, roots, divisibility, quotients, degrees, powers, series, infinite products, continued fractions, logarithms, tables, limits, diminishing quantities, proof and existence usage; not a parallel translation of these works. [M1889]\par
\url{https://archive.org/details/carlfriedrichga00gausgoog}
\par\medskip\textbf{James Caddall Morehead and Adam Miller Hiltebeitel.} Translators of Gauss’s \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856, TeX edition. Related English geometrical, trigonometric, series, coordinate, continuity, integration, signed-area and infinitely small quantity terminology, and differential-equation and general-solution usage for Articles 38–57 of the posthumous Determination of Our Series; not a parallel translation of these works. [MH1902]\par
 Related English mathematical usage was also consulted for Schering’s historical editorial remarks. Related usage for partial and ordinary differential equations, general integration, arbitrary functions, differentiation and combining equations was also consulted for the review of Pfaff of 1 July 1815. Related English angle, calculation and decimal-place usage was consulted for the logarithm-table notices of 1802, 1811 and 1814.
\url{https://www.gutenberg.org/ebooks/36856}
\par\endgroup\clearpage\thispagestyle{empty}\begingroup\fontsize{9}{9.8}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip

\par\medskip\textbf{Logarithm calculations.} Related English angle, calculation and decimal-place usage in Morehead and Hiltebeitel’s translation, and related German logarithm, table and calculation usage in Maser’s translation, were consulted for the explanatory text of 1812 and the review of Pasquich of 1817. [M1889; MH1902]

\par\medskip\textbf{Logarithm tables and correspondence.} Related English calculation and decimal-place usage in Morehead and Hiltebeitel’s translation, and related German logarithm, table and calculation usage in Maser’s translation, were consulted for the reviews of Matthiessen (1819), Babbage (1828) and Hassler (1831) and the letter to Schumacher (1822). [M1889; MH1902]

\par\medskip\textbf{Quadratic equations.} Related English calculation and decimal-place usage in Morehead and Hiltebeitel’s translation, and related German logarithm, table and calculation usage in Maser’s translation, were consulted for the application of 1840 and the remarks on Vega of 1851. [M1889; MH1902]
\par\medskip\textbf{Interpolation.} Related English substitution, algebraic-expression, mathematical argument, angle-calculation and decimal-place usage in Morehead and Hiltebeitel’s translation, and related German indeterminate, rational integral function, coefficient, root, product, logarithm, table and calculation usage in Maser’s translation, were consulted for Articles 1–41, all three historical footnotes and Schering’s subsequent editorial remarks in the posthumous Theory of Interpolation. These are not parallel translations of this paper. [M1889; MH1902]
\par\medskip\textbf{Attraction of a planetary orbit.} Related English mathematical formulation, differential-expression, algebraic-argument, expression and substitution usage in Morehead and Hiltebeitel’s translation, and related German usage for denoting mathematical quantities, indeterminates, coefficients, substitution and products in Maser’s translation, were consulted for the titles, Articles 1–19 and both historical footnotes of the work of 1818 and the review of 9 February 1818. These are not parallel translations of this work. [M1889; MH1902]
\par\medskip\textbf{Arithmetic–geometric mean.} Related English algebraic argument and designation in Morehead and Hiltebeitel’s translation, and related German usage for mathematical quantities, roots and algebraic argument in Maser’s translation, were consulted for Articles 1–10 and all four historical footnotes of the posthumous work, the surviving opening of Article 11, and the title, introduction and Articles 12–26 of the historical editorial continuation, and the heading of the following numerical table. These are not parallel translations of this work. [M1889; MH1902]
\par\medskip\textbf{Lemniscatic functions.} Related English mathematical argument, designation and geometrical-representation usage in Morehead and Hiltebeitel’s translation, and related German mathematical-quantity, root and algebraic-argument usage in Maser’s translation, were consulted for the title and Articles 1–4 of More Elegant Properties of the Integral. These are not parallel translations of this text. [M1889; MH1902]
 Related English mathematical-argument and algebraic-expression usage and related German coefficient, root, quantity and substitution usage were also consulted for Some New Formulas Concerning Lemniscatic Functions. These are not parallel translations of that text.
 Related English differential-expression and mathematical-argument usage and related German quantity, root and substitution usage were also consulted for the title and Articles 1–3 of On the Lemniscate and its historical later remark I–II. These are not parallel translations of that text.
 Related English expression, algebraic-argument and designation usage and related German quantity, root, product and substitution usage were consulted for Articles 4–6, including the German bracketed passage in Article 5. These are not parallel translations of these articles. Articles 7–11 consist of mathematical expressions and historical numerical entries, retained in the source notation.

\par\endgroup\clearpage\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip

\par\medskip\textbf{Ulrich Görtz.} \emph{Algebra}, Wintersemester 2021/22, section 3.1.1, Examples 3.1–3.2. Related contemporary German usage for polynomials, indeterminates, sums, numerators and denominators, and mathematical argument. This is a terminology reference, not a parallel translation of these proofs. No running text or modern ring-theoretic argument is adopted. [GA2025, §3.1.1]\par
\url{https://math.ug/a-ws2122/sect0006.html}
\par\medskip\textbf{R. A. Askey and R. Roy.} Authors of Chapter 5 of the \emph{NIST Digital Library of Mathematical Functions}, section 5.2(iii), version 1.2.8, 15 September 2026; online text and TeX formula encodings. Related English factorial-function terminology for the 1812/1813 work and its review of 10 February 1812; not a parallel translation of either. No running prose, modern notation or formulas are adopted. The chapter acknowledges P. J. Davis’s Chapter 6 in Abramowitz and Stegun (1964) as part of its basis. [AR2026, §5.2(iii); D1964, ch.6; AS1964]\par
\url{https://dlmf.nist.gov/5.2.iii}
\par\medskip\textbf{Historical calculations.} In his note to Article 31, Gauss credits Fridericus Bernhardus Gothofredus Nicolai for repeating and extending the calculation reported there, and for the second part of his numerical table. Mascheroni\textquoteright s earlier calculation is cited in the same historical note. Gauss cites Bessel’s calculation of the integral in Article 23 of A New Method for Finding the Values of Integrals by Approximation. [DG1866, art.31, p.154; MN1866, art.23, p.196]
\par\medskip\textbf{On the Lemniscate, Articles 12–14.} Related English expression, mathematical-argument and ratio usage in Morehead and Hiltebeitel’s translation, and related German quantity, root, product, substitution and ratio usage in Maser’s translation, were consulted. These are not parallel translations of these articles. The historical German text in Articles 13–14 is translated into modern German in the German reader; its original is retained separately. Related English setting and designation usage in Morehead and Hiltebeitel’s translation, and related German substitution, quantity and product usage in Maser’s translation, were consulted for Articles 15–16. These are not parallel translations of these articles. Related English differential-expression and algebraic-argument usage in Morehead and Hiltebeitel’s translation, and related German substitution, expression, coefficient and product usage in Maser’s translation, were consulted for Article 17. These are not parallel translations of this article. [M1889; MH1902]
\par\medskip\textbf{Collection of Calculations.} Related English expression and mathematical-argument usage in Morehead and Hiltebeitel’s translation, and related German quantity, product and factor usage in Maser’s translation, were consulted for the title, introduction and first two calculations. These are not parallel translations of this text. [M1889; MH1902]
 Related English expression, mathematical-argument and setting usage in Morehead and Hiltebeitel’s translation, and related German quantity, product, factor and substitution usage in Maser’s translation, were consulted for the following three calculations of the exponential of minus one quarter pi. These are not parallel translations of these calculations. [M1889; MH1902]
 These same named translations were consulted for related English expression and setting usage and German quantity, product and factor usage in the remaining five calculations; they are not parallel translations of this collection.
 For the initial formulas of Miscellaneous Topics, Chiefly on the Integral, related expression usage in Morehead and Hiltebeitel and related coefficient, quantity and root usage in Maser were considered. They are not parallel translations of this text. The Latin title and constant-term label are translated independently. [M1889; MH1902]
 For the remaining formulas and observations, related English expression and argument usage in Morehead and Hiltebeitel and related German coefficient, product, quantity and substitution usage in Maser were consulted. These are not parallel translations or authority for the historical identities; no human running prose or modern formulas are adopted. [M1889; MH1902]
 For Articles 1--9 of Concerning the Theory of Transcendental Functions, related English expression and argument usage in Morehead and Hiltebeitel and related German quantity, substitution and coefficient usage in Maser were consulted. These are not parallel translations or authority for the integral and transformation claims; no human running prose or modern formulas are adopted. [M1889; MH1902]
\par\medskip\textbf{AI authorship and sources.} AI-translated using OpenAI GPT-6.1 Sol at reasoning effort max, with AI-produced typesetting. Gauss is the author of the historical mathematical text. The named human translations are credited for their stated terminology and usage roles.
\par\medskip Scholarly citation metadata: \texttt{CITATIONS.bib}.
\par\endgroup\clearpage

\clearpage\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip
\par\medskip\textbf{Concerning the Theory of the New Transcendental Functions, Part III.} For the complete Part III, including its title, all numbered theorems and the subsequent formulas and arguments, related English expression, argument and designation usage in James Caddall Morehead and Adam Miller Hiltebeitel’s 1902 translation, and related German theorem, proof, coefficient, product, quantity and substitution usage in H. Maser’s 1889 translation and edition, were consulted. These are not parallel translations, attestations of the historical wording or authority for the formulas. No human running prose or modern formulas are adopted. The historical German text is AI-translated into English and rendered in modern German; the original is retained separately. The exact source versions and URLs appear in the preceding credits and in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\medskip\textbf{One Hundred Theorems on the New Transcendental Functions [IV.].} For the complete available work, including its title and Articles 1--6, related English expression, setting, function notation and conclusion usage in James Caddall Morehead and Adam Miller Hiltebeitel’s 1902 translation, and related German coefficient, function and substitution usage in H. Maser’s 1889 translation and edition, were consulted. These are not parallel translations, attestations of the historical wording or authority for the formulas. No human running prose or modern formulas are adopted. The historical German text is AI-translated into English and rendered in modern German; the original is retained separately. The exact source versions and URLs appear in the preceding credits and in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip
\textbf{Concerning the Theory of the New Transcendental Functions [V.].} For the title and Articles 1--17, related English function, expression, substitution and argument usage in James Caddall Morehead and Adam Miller Hiltebeitel’s 1902 translation, and related German quantity, coefficient, product and substitution usage in H. Maser’s 1889 translation and edition, were consulted. These are not parallel translations or authority for the historical formulas. No human running prose or modern formulas are adopted. The German original is AI-translated into English and rendered in modern German; its historical text is retained separately. Exact source versions and URLs appear in the preceding credits and in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip
\textbf{The Wonderful Pentagram.} For the title and Articles 1--8, related English elimination and geometrical mathematical-argument usage in James Caddall Morehead and Adam Miller Hiltebeitel’s 1902 translation, and related German expression and mathematical-argument usage in H. Maser’s 1889 translation and edition, were consulted. These are not parallel translations, attestations of the historical title or authority for the diagram or formulas. No human running prose or modern formulas are adopted. The Latin title is AI-translated; the German prose is AI-translated into English and rendered in modern German. The historical originals and editable diagram are retained separately. Exact source versions and URLs appear in the preceding credits and in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip
\textbf{Schering’s final editorial Remarks.} Related English expression and mathematical-argument usage in James Caddall Morehead and Adam Miller Hiltebeitel’s 1902 translation, and related German expression and equation usage in H. Maser’s 1889 translation and edition, were consulted. These are not parallel translations of Schering’s Remarks or Gauss’s quoted Note 31, and supply no authority for the historical chronology or manuscript accounts. No human running prose or modern formulas are adopted. Schering’s editorial voice and the voices in the quoted letters are retained. The German original is AI-translated into English and rendered in modern German; running Latin and French quotations are AI-translated into both languages. Original quoted publication titles are retained. The historical originals are kept separately. Exact source versions and URLs appear in the preceding credits and in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Translation sources and terminology (continued)\par}\medskip
\textbf{Original contents and printer’s imprint.} The German, Latin and French titles and headings are AI-translated into English and modern German; the English title is retained in English and AI-translated into German. The source page references, date entries and three editable tables are retained. The historical originals are kept separately. Related English expression and mathematical-argument usage in Morehead and Hiltebeitel’s 1902 translation, and related German expression and equation usage in Maser’s 1889 translation and edition, were consulted. They are not parallel translations or attestations of these historical titles, dates or printing details. No human running prose or modern formulas are adopted. Exact versions and URLs appear in the preceding credits and in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\medskip\noindent The unsigned title vignette is from the \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{1870 second printing of \textit{Werke} I}, digitized from the University of California Libraries copy. The same design appears on the \href{https://gdz.sub.uni-goettingen.de/id/PPN235999628}{1866 Göttingen title leaf}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}. [W1; WIII; PDM]
\par\endgroup\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{002}
\vspace*{1cm}
\begin{center}\small
\textbf{CARL FRIEDRICH GAUSS: WORKS}\\[1em]
\textbf{VOLUME III.}
\end{center}
\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{004}
\vspace*{1cm}
\begin{center}\small
\textbf{CARL FRIEDRICH GAUSS}\\[0.5em]
\textbf{WORKS}\\[1em]
\textbf{THIRD VOLUME}\\[2em]
\includegraphics[height=2.08421in]{en_gauss_title_vignette_1870.jpg}\\[2em]
\textbf{EDITED}\\[0.5em]
\textbf{BY THE}\\[0.5em]
\textbf{ROYAL SOCIETY OF SCIENCES}\\[0.5em]
\textbf{AT GÖTTINGEN}\\[1em]
\textbf{1866.}
\end{center}
\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{006}
\vspace*{1cm}
\begin{center}\small
\textbf{A NEW PROOF}\\[0.75em]
\textbf{OF THE THEOREM}\\[0.75em]
\textbf{THAT EVERY POLYNOMIAL}\\[0.5em]
\textbf{}\\[0.75em]
\textbf{IN ONE VARIABLE}\\[0.75em]
\textbf{CAN BE RESOLVED INTO REAL FACTORS}\\[0.75em]
\textbf{OF THE FIRST OR SECOND DEGREE}\\[1.5em]
\textbf{SUBMITTED FOR}\\[0.5em]
\textbf{THE HIGHEST HONOURS IN PHILOSOPHY}\\[0.5em]
\textbf{TO THE ILLUSTRIOUS FACULTY OF PHILOSOPHY}\\[0.75em]
\textbf{OF THE ACADEMIA JULIA CAROLINA}\\[1.5em]
\textbf{BY}\\[0.75em]
\textbf{CARL FRIEDRICH GAUSS}\\[1.5em]
\rule{0.65\linewidth}{0.4pt}\\[0.75em]
\textbf{HELMSTEDT}\\[0.5em]
\textbf{AT C. G. FLECKEISEN. MDCCLXXXXIX.}
\end{center}

\clearpage

\mainmatter
\SourceLeaf{008}
\begin{center}\small
A NEW PROOF OF THE THEOREM\\[5pt]
\textbf{THAT EVERY POLYNOMIAL}\\[5pt]
IN ONE VARIABLE\\[5pt]
CAN BE RESOLVED INTO REAL FACTORS OF THE FIRST OR SECOND DEGREE.\\[8pt]
\rule{1.5cm}{0.3pt}
\end{center}
\Article{1}
Every determinate algebraic equation can be reduced to the form
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M=0
\]
where $m$ is a positive integer. If we denote the left-hand side of this equation by $X$ and suppose that the equation $X=0$ is satisfied by several unequal values of $x$, say by setting $x=\alpha$, $x=\beta$, $x=\gamma$, etc., then the function $X$ will be divisible by the product of the factors $x-\alpha$, $x-\beta$, $x-\gamma$, etc. Conversely, if the product of several linear factors $x-\alpha$, $x-\beta$, $x-\gamma$, etc. divides the function $X$, then the equation $X=0$ will be satisfied by setting $x$ equal to any of the quantities $\alpha$, $\beta$, $\gamma$, etc. Finally, if $X$ equals a product of $m$ such linear factors (whether they are all different or some of them are identical), no linear factors other than these can divide the function $X$. An equation of degree $m$ therefore cannot have more than $m$ roots. At the same time, however, it is evident that an equation of degree $m$ can have \textit{fewer} roots even if $X$ can be resolved into $m$ linear factors: for if some of these factors are identical, the number of different ways of satisfying the equation will necessarily be smaller than $m$. Yet, for the sake of uniformity, mathematicians have preferred to say that the equation has $m$ roots in this case too, with only some of them being equal to one another; which they may certainly allow themselves to do.

\SourceLeaf{009}
\Article{2}
What has been set out so far is adequately proved in books on algebra and nowhere offends geometric rigour. But analysts seem to have adopted too hastily, and without a prior sound proof, the theorem on which almost the entire theory of equations rests: \textit{every function such as $X$ can always be resolved into $m$ linear factors}, or, what agrees with this completely, \textit{every equation of degree $m$ actually has $m$ roots}. Since even quadratic equations very often lead to cases that contradict this theorem, algebraists, in order to bring these cases under it, were forced to invent an imaginary quantity whose square is $-1$. They then recognized that, if quantities of the form $a+b\sqrt{-1}$ are admitted in the same way as real quantities, the theorem holds not only for quadratic equations but also for cubic and biquadratic equations. Yet this by no means justified concluding that, once quantities of the form $a+b\sqrt{-1}$ are admitted, every equation of the fifth or a higher degree can be satisfied, or, as it is usually expressed (though I would not favour this slippery wording), that the roots of every equation can be reduced to the form $a+b\sqrt{-1}$. In substance, this theorem differs in no respect from the one stated in the title of this work; giving a new rigorous proof of it is the aim of the present dissertation.

Moreover, ever since analysts discovered that there are infinitely many equations that would have no root at all unless quantities of the form $a+b\sqrt{-1}$ were admitted, such fictitious quantities have been regarded as a special kind of quantity, called \textit{imaginary} to distinguish them from \textit{real} quantities, and have been introduced throughout analysis. By what right? I do not discuss that here. --- I shall complete my proof without any help from imaginary quantities, although I too would be entitled to use the same freedom that all recent analysts have used.

\Article{3}
Although what most elementary books offer as a proof of our theorem is so flimsy and so far removed from geometric rigour as scarcely to deserve mention, I shall nevertheless touch on it briefly so that nothing is left out. `To show that every equation
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M=0
\]
\SourceLeaf{010}
or $X=0$ actually has $m$ roots, they undertake to prove that $X$ can be resolved into $m$ linear factors. For this purpose they assume $m$ linear factors $x-\alpha$, $x-\beta$, $x-\gamma$, etc., where $\alpha$, $\beta$, $\gamma$, etc. are still unknown, and set their product equal to the function $X$. Then, by comparing coefficients, they obtain $m$ equations from which, they say, the unknowns $\alpha$, $\beta$, $\gamma$, etc. can be determined, since their number is also $m$. Namely, $m-1$ unknowns can be eliminated, leaving an equation containing only whichever unknown one wishes.' Passing over the other objections that could be made to such reasoning, I ask only: how can we be certain that this final equation actually has any root? Why could it not happen that no magnitude in the entire range of real and imaginary quantities satisfies either this final equation or the proposed one? --- Experts will, moreover, readily see that this final equation must be \textit{entirely identical} with the proposed one if the calculation has been carried out correctly: namely, eliminating the unknowns $\beta$, $\gamma$, etc. must give the equation
\[
\alpha^m+A\alpha^{m-1}+B\alpha^{m-2}+\text{etc.}+M=0
\]
There is no need to say more about this reasoning.

Some authors who seem to have noticed the weakness of this method assume as an \textit{axiom} that every equation actually has roots: if not possible roots, then impossible ones. They do not seem to have made sufficiently clear what they mean by possible and impossible quantities. If possible quantities are to mean the same as real quantities, and impossible quantities the same as imaginary ones, that axiom can by no means be admitted: it necessarily requires a proof. Yet the expressions do not seem intended in that sense; rather, the axiom seems to mean this: `Although we are not yet certain that there must be $m$ real or imaginary quantities satisfying a given equation of degree $m$, we shall nevertheless suppose this for a while; for if it should happen that so many real and imaginary quantities cannot be found, we shall certainly have a way out by saying that the remaining ones are impossible.' If someone prefers this wording to saying simply that the equation would not have so many roots in this case, I have no objection. But if he then uses these impossible roots as though they were something real, and says, for example, that the sum of all the roots of the equation $x^m+Ax^{m-1}+\text{etc.}=0$ is $=-A$, even if there are impossible roots among them (an expression that properly means \textit{even if some are missing}), I cannot approve of this at all. For impossible roots\SourceLeaf{011}, understood in this sense, are still roots; that axiom therefore cannot possibly be admitted without proof, and would it be unreasonable to wonder whether there might be equations that do not even have impossible roots?\HistoricalNote{1}

\Article{4}
Before reviewing other mathematicians’ proofs of our theorem and setting out what seems objectionable to me in each, I note that it is enough to show only that every equation of any degree
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M=0
\]
or $X=0$ (where the coefficients $A,B$, etc. are supposed real) can be satisfied in at least one way by a value of $x$ of the form $a+b\sqrt{-1}$. For it is known that $X$ will then be divisible by the real quadratic factor $xx-2ax+aa+bb$ if $b$ is not $=0$, and by the real linear factor $x-a$ if $b=0$. In either case the quotient will be real and of lower degree than $X$; and since, by the same reasoning, this quotient must have a real factor of the first or second degree\SourceLeaf{012}, it is evident that continuing this operation will ultimately resolve the function $X$ into real linear or quadratic factors, or, if one prefers to use two imaginary linear factors in place of each real quadratic factor, into $m$ linear factors.

\Article{5}
The first proof of the theorem is due to the distinguished mathematician \textsc{d'Alembert}, \textit{Recherches sur le calcul intégral, Histoire de l'Acad. de Berlin, Année} 1746, p. 182 ff. It is also found in \textsc{Bougainville}, \textit{Traité du calcul intégral, à Paris} 1754, p. 47 ff. The principal steps of this method are as follows.

First he shows that, if any function $X$ of the variable $x$ becomes $=0$ either for $x=0$ or for $x=\infty$, and can attain an infinitely small positive real value by assigning a real value to $x$, this function can also attain an infinitely small negative real value through a value of $x$ that is either real or of the imaginary form $p+q\sqrt{-1}$. Namely, if $\Omega$ denotes an infinitely small value of $X$, and $\omega$ the corresponding value of $x$, he asserts that $\omega$ can be expressed by a rapidly convergent series $a\Omega^\alpha+b\Omega^\beta+c\Omega^\gamma$, etc., where the exponents $\alpha$, $\beta$, $\gamma$, etc. are continually increasing rational quantities, which therefore, at least beyond some fixed distance from the beginning, become positive and make the terms in which they occur infinitely small. Now, if none of these exponents is a fraction with an even denominator, all the terms of the series become real for both positive and negative values of $\Omega$. If, however, there are fractions with even denominators among these exponents, then for a negative value of $\Omega$ the corresponding terms are known to have the form $p+q\sqrt{-1}$. But because of the infinite convergence of the series, in the former case it is enough to retain only the first (that is, the largest) term; in the latter there is no need to proceed beyond the term that first produces an imaginary part.

By similar reasoning it can be shown that, if $X$ can attain an infinitely small negative value from a real value of $x$, this function can attain an infinitely small positive real value from a real value of $x$ or an imaginary one of the form $p+q\sqrt{-1}$.

From this he concludes, secondly, that there is also some finite real value of $X$, negative in the former case and positive in the latter, that can be produced by an imaginary value of $x$ of the form $p+q\sqrt{-1}$.

\SourceLeaf{013}
It follows that, if $X$ is a function of $x$ that attains a real value $V$ from a real value $v$ of $x$, and also attains from a real value of $x$ a real value greater or smaller by an infinitely small quantity, it can also take a real value smaller or greater, respectively, than $V$ by an infinitely small and hence by a finite quantity, by assigning to $x$ a value of the form $p+q\sqrt{-1}$. This is readily derived from what precedes by conceiving $V+Y$ substituted for $X$, and $v+y$ for $x$.

Finally, the distinguished \textsc{d'Alembert} asserts that, if $X$ is supposed capable of traversing an entire interval between two real values $R,S$ (that is, of becoming equal both to $R$ and to $S$, and to all intermediate real values), by assigning to $x$ values always of the form $p+q\sqrt{-1}$, the function $X$ can be increased or decreased still further by any finite real quantity (according as $S>R$ or $S<R$), while $x$ always remains of the form $p+q\sqrt{-1}$. For if there were a real quantity $U$ (with $S$ supposed to lie between it and $R$) to which $X$ could not become equal through such a value of $x$, there must be a \textit{maximum} value of $X$ (when $S>R$; a minimum when $S<R$), say $T$, attained from a value $p+q\sqrt{-1}$ of $x$, such that no value of the same form could be assigned to $x$ that would bring the function $X$ any closer to $U$, even by the smallest amount. Now, if in this equation between $X$ and $x$ we substitute $p+q\sqrt{-1}$ everywhere for $x$ and then set equal to zero both the real part and the part containing the factor $\sqrt{-1}$, after omitting that factor, two other equations can be obtained by elimination from the two resulting equations (which contain $p,q$ and $X$ together with constants). One contains $p,X$ and constants; the other, free of $p$, contains only $q,X$ and constants. Thus, since $X$ has traversed all values from $R$ to $T$ through real values of $p,q$, what precedes shows that $X$ can approach $U$ still more closely by assigning to $p,q$ values of the forms $\alpha+\gamma\sqrt{-1}$, $\beta+\delta\sqrt{-1}$, respectively. But then $x=\alpha-\delta+(\gamma+\beta)\sqrt{-1}$, that is, it is still of the form $p+q\sqrt{-1}$, contrary to the hypothesis.

Now, if $X$ is supposed to denote a function such as $x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+M$, it is readily seen that real values can be assigned to $x$ such that $X$ traverses an entire interval between two real values. Hence $x$ can attain some value of the form $p+q\sqrt{-1}$ from which $X$ becomes $=0$. Q. E. D.\HistoricalNote{2}
\SourceLeaf{014}
\Article{6}
The objections that seem possible against \textsc{d'Alembert}'s proof come down chiefly to the following.

1. The distinguished d'A. raises no doubt about the \textit{existence} of values of $x$ corresponding to given values of $X$, but assumes it and investigates only the \textit{form} of those values.

Although this objection is in itself very serious, here it concerns only the form of expression, which can easily be corrected so as to remove it entirely.

2. The assertion that $\omega$ can always be expressed by a series of the kind he gives is certainly false if $X$ is also to designate any transcendental function (as d'A. suggests in several places). This is evident, for example, if we put $X=e^{\frac1x}$, or $x=\frac1{\log X}$. Yet if we restrict the proof to the case in which $X$ is an algebraic function of $x$ (which suffices for the present purpose), the proposition is indeed true. --- d'A., moreover, has offered nothing to support his supposition. The celebrated \textsc{Bougainville} supposes $X$ to be an algebraic function of $x$ and recommends \textsc{Newton}'s parallelogram for finding the series.

3. He uses infinitely small quantities more freely than is consistent with geometric rigour, or than a careful analyst would allow, at least in our own time (when they have a deservedly bad reputation). Nor does he make the leap from an infinitely small value of $\Omega$ to a finite one sufficiently clear. He seems to infer his proposition that $\Omega$ can also attain some finite value, less from the possibility of an infinitely small value of $\Omega$ than from this: if $\Omega$ denotes a very small quantity, then because of the rapid convergence of the series, the more terms of the series are taken, the closer one comes to the true value of $\omega$; or, the more terms are included in the sum taken for $\omega$, the more accurately the equation expressing the relation between $\omega$ and $\Omega$, or $x$ and $X$, will be satisfied. Apart from the fact that this entire argument seems too vague to yield any rigorous conclusion, I note that there are indeed series that, however small a value is assigned to the quantity
\SourceLeaf{015}
in whose powers they proceed, nevertheless always diverge, so that, if only they are continued far enough, one can reach terms greater than any given quantity\HistoricalNote{3}. This happens when the coefficients of the series form a hypergeometric progression. It was therefore necessary to prove that such a hypergeometric series could not arise in the present case.

Moreover, it seems to me that the distinguished d'A. was wrong to resort to infinite series here, and that they are unsuitable for establishing this fundamental theorem of the theory of equations.

4. From the supposition that $X$ can attain the value $S$, but not the value $U$, it does not yet follow that between $S$ and $U$ there must lie a value $T$ that $X$ can reach but cannot exceed. Another case still remains: there could be a limit between $S$ and $U$ that $X$ can approach as closely as one wishes, yet never reach. From the arguments given by the distinguished d'A. it follows only that $X$ can exceed every value it has reached by a further finite quantity. For instance, once it has become $=S$, it can be increased by some further finite quantity $\Omega$; after this a new increment $\Omega^{\prime}$ can be added, then another increment $\Omega^{\prime\prime}$, etc., so that however many increments have already been added, none should be regarded as the last, but a new one can always be added. Yet although the \textit{number} of possible increments is bounded by no limits, it could certainly happen that, if the increments $\Omega,\Omega^{\prime},\Omega^{\prime\prime}$, etc. continually decreased, the sum $S+\Omega+\Omega^{\prime}+\Omega^{\prime\prime}$, etc. would nevertheless never attain some limit, however many terms were considered.

Although this case cannot occur when $X$ denotes a polynomial in $x$, without a proof that it cannot happen the method must nevertheless be regarded as incomplete. When, however, $X$ is a transcendental function, or even an algebraic fractional function, that case can indeed occur: for example, whenever an infinitely large value of $x$ corresponds to some value of $X$\SourceLeaf{016}. Then \textsc{d'Alembert}'s method seems incapable of being reduced to unquestionable principles without many complications, and perhaps in some cases not at all.

For these reasons I cannot regard \textsc{d'Alembert}'s proof as satisfactory. Nevertheless, it seems to me that its real force is by no means broken by all these objections. I believe that on the same foundation (though in a very different way, and at least with greater circumspection) not only can a rigorous proof of our theorem be built, but everything one could wish for in the theory of \textit{transcendental} equations can be obtained from it. I shall discuss this very important matter more fully on another occasion; meanwhile, compare Article 24 below.

\Article{7}
After \textsc{d'Alembert}, the distinguished \textsc{Euler} published his investigations on the same subject in \textit{Recherches sur les racines imaginaires des équations, Hist. de l'Acad. de Berlin A.} 1749, p. 223 ff. He gave two methods there; the substance of the first is as follows.

First the distinguished Euler undertakes to prove that, if $m$ denotes any power of the number 2, the function $x^{2m}+Bx^{2m-2}+Cx^{2m-3}+\text{etc.}+M=X$ (in which the coefficient of the second term is $=0$) can always be resolved into two real factors in which $x$ rises to degree $m$. For this purpose he assumes two factors,
\[
x^m-ux^{m-1}+\alpha x^{m-2}+\beta x^{m-3}+\text{etc.},\quad\text{and}\quad x^m+ux^{m-1}+\lambda x^{m-2}+\mu x^{m-3}\ \text{etc.}
\]
where the coefficients $u,\alpha,\beta$, etc., $\lambda,\mu$, etc. are still unknown, and sets their product equal to the function $X$. Comparing coefficients then gives $2m-1$ equations, and evidently all that must be proved is that real values satisfying these equations can be assigned to the unknowns $u,\alpha,\beta$, etc., $\lambda,\mu$, etc. (whose number is also $2m-1$). Euler now asserts that, if $u$ is first regarded as known, so that the number of unknowns is one less than the number of equations, then by suitably combining the equations according to known algebraic methods, all of $\alpha,\beta$, etc., $\lambda,\mu$, etc. can be determined rationally, without any extraction of roots, from $u$ and the coefficients $B,C$, etc., and thus attain real values as soon as $u$ becomes real. Moreover, all of $\alpha,\beta$, etc., $\lambda,\mu$, etc. can be eliminated to give an equation $U=0$, where $U$ is a polynomial in $u$ alone and the known coefficients. Expanding this equation itself by the usual method of elimination would be an immense task when the proposed equation $X=0$ is of a rather\SourceLeaf{017} high degree, and completely impossible for an unspecified degree (according to Euler himself, p. 239). Yet here it is enough to know one property of this equation: the constant term in $U$ (which does not involve the unknown $u$) is necessarily negative. From this it is known to follow that the equation has at least one real root, or that $u$, and therefore also $\alpha,\beta$, etc., $\lambda,\mu$, etc., can be determined as real quantities in at least one way. That property can be established by the following considerations. Since $x^m-ux^{m-1}+\alpha x^{m-2}+\text{etc.}$ is supposed to be a factor of the function $X$, $u$ must be the sum of $m$ roots of the equation $X=0$, and must therefore have as many values as there are different ways of choosing $m$ out of $2m$ roots; that is, by the principles of combinatorics, $\frac{2m\mathbin{.}\overline{2m-1}\mathbin{.}\overline{2m-2}.\,.\,.\,.\,.\overline{m+1}}{1\mathbin{.}2\mathbin{.}3\ldots m}$ values. This number is always twice an odd number (I omit the proof, which is not difficult); if it is put $=2k$, its half $k$ is therefore odd, while the equation $U=0$ has degree $2k$. Now, since the second term is absent in the equation $X=0$, the sum of all $2m$ roots is 0. Thus, if the sum of any $m$ roots is $+p$, the sum of the remaining ones is $-p$: that is, if $+p$ is among the values of $u$, then $-p$ is among them too. From this Euler concludes that $U$ is the product of $k$ quadratic factors such as $uu-pp$, $uu-qq$, $uu-rr$, etc., where $+p$, $-p$, $+q$, $-q$, etc. denote all $2k$ roots of the equation $U=0$. Because the number of these factors is odd, the constant term in $U$ is therefore the square of the product $pqr$, etc., with a negative sign. But the product $pqr$, etc. can always be determined rationally from the coefficients $B,C$, etc., and must therefore be a real quantity. Its square with a negative sign is thus certainly a negative quantity. Q. E. D.

Since these two real factors of $X$ have degree $m$, and $m$ is a power of the number 2, each can in the same way be resolved again into two real factors of degree $\frac12m$. Repeated halving of the number $m$ must eventually lead to two; hence continuing the operation evidently gives the function $X$ resolved into real quadratic factors.

If, however, a function is proposed in which the second term is not absent, say $x^{2m}+Ax^{2m-1}+Bx^{2m-2}+\text{etc.}+M$, where $2m$ still denotes a power of two, the substitution $x=y-\frac{A}{2m}$ transforms it into a similar function without a second term. It readily follows that this function too can be resolved into real quadratic factors.

Finally, given a function of degree $n$, where $n$ denotes a number that is not
\SourceLeaf{018}
a power of two, let the next larger power of two than $n$ be put $=2m$, and multiply the proposed function by any $2m-n$ real linear factors. From the fact that the product can be resolved into real quadratic factors, it readily follows that the proposed function too must be resolvable into real factors of the second or first degree.

\Article{8}
The following objections can be made to this proof.

1. The rule by which Euler concludes that all $2m-2$ unknowns $\alpha,\beta$, etc., $\lambda,\mu$, etc. can be determined rationally from $2m-1$ equations is by no means general, but very often admits exceptions. If, for example, in Article 3 one regards one of the unknowns as known and tries to express the others rationally in terms of it and the given coefficients, one readily finds that this is impossible, and that no unknown quantity can be determined except by an equation of degree $m-1$. Although here one can immediately see a priori that this must necessarily happen, one might nevertheless reasonably doubt whether, in the present case too, matters stand in the same way for some values of $m$, so that the unknowns $\alpha,\beta$, etc., $\lambda,\mu$, etc. cannot be determined from $u,B,C$, etc. except by an equation of degree perhaps higher than $2m$. For the case where the equation \mbox{$X=0$} is of the fourth degree, Euler derives rational values of the coefficients in terms of $u$ and the given coefficients; but that this can also be done for all higher equations certainly needed a fuller explanation. --- It seems worthwhile, moreover, to investigate more deeply and in the greatest generality those formulas that express $\alpha,\beta$, etc. rationally in terms of $u,B,C$, etc. I shall undertake a fuller treatment of this and other matters belonging to the theory of elimination (a subject by no means exhausted) on another occasion.

2. Even if it has been proved that, whatever the degree of the equation \mbox{$X=0$}, formulas can always be found that express $\alpha,\beta$, etc., $\lambda,\mu$, etc. rationally in terms of $u,B,C$, etc., it is nevertheless certain that for some particular values of the coefficients $B,C$, etc. these formulas can become \textit{indeterminate}, so that not only is it impossible to determine these unknowns rationally from $u,B,C$, etc., but in some cases there are actually no real values of $\alpha,\beta$, etc., $\lambda,\mu$, etc. corresponding to a real value of $u$. To confirm this, for brevity I refer the reader to Euler's paper itself, where the equation of the fourth degree is discussed more fully on p. 236. Everyone will immediately see that the formulas for the coefficients $\alpha,\beta$ become indeterminate\SourceLeaf{019} if $C=0$ and the value $0$ is taken for $u$, and that their values not only cannot be assigned without extracting roots, but are not even real if $BB-4D$ is a negative quantity. Although in this case one can readily see that $u$ has other real values to which real values of $\alpha,\beta$ correspond, one might nevertheless fear that unraveling this difficulty (which Euler did not touch on at all) could require much greater effort in higher equations. Certainly this matter must by no means be passed over in silence in an exact proof.

3. The distinguished Euler tacitly supposes that the equation \mbox{$X=0$} has $2m$ roots, and puts their sum $=0$ because the second term is absent in $X$. I have already stated above, in Article 3, what I think of this freedom (which all authors on this subject use). The proposition that the sum of all the roots of an equation equals its first coefficient with its sign changed seems applicable only to equations that have roots. Since this very proof is meant to establish that the equation \mbox{$X=0$} actually has roots, it seems inadmissible to suppose their existence. No doubt those who have not yet seen through the fallacy in this reasoning will reply that \textit{what is proved here is not that the equation \mbox{$X=0$} can be satisfied} (for that is what the expression that it has roots means), \textit{but only that it can be satisfied by values of $x$ contained in the form $a+b\sqrt{-1}$; the former is supposed as an axiom}. But since no forms of quantities other than the real and the imaginary $a+b\sqrt{-1}$ can be conceived, it is not sufficiently clear how what is to be proved differs from what is supposed as an axiom. Indeed, even if it were possible to devise still other forms of quantities, say the form $F,F^{\prime},F^{\prime\prime}$, etc., it should nevertheless not be admitted without proof that an equation can be satisfied by some value of $x$ that is either real, or contained in the form $a+b\sqrt{-1}$, or in the form $F$, or in $F^{\prime}$, etc. That axiom can therefore have no other meaning than this: any equation can be satisfied \textit{either} by a real value of the unknown, \textit{or} by an imaginary value contained in the form $a+b\sqrt{-1}$, \textit{or} perhaps by a value contained in some other form hitherto unknown, \textit{or} by a value contained in no form at all. But how quantities of this kind, of which you cannot even form an idea --- a true shadow of a shadow --- can be added or multiplied is certainly not understood with the clarity always required in mathematics\HistoricalNote{4}.

\SourceLeaf{020}
I do not, however, wish these objections to cast any doubt on the conclusions Euler drew from his supposition. On the contrary, I am certain that they can be established by a method neither difficult nor very different from \textsc{Euler's}, in such a way that not even the slightest doubt should remain for anyone. I criticize only the \textit{form}, which, although it can be very useful in \textit{discovering} new truths, nevertheless seems quite unacceptable in \textit{proving} them before the public.

4. The distinguished Euler offered nothing at all to prove the assertion that the product $pqr$, etc. can be determined \textit{rationally} from the coefficients in $X$. Everything he says about this for equations of the \textit{fourth degree} is as follows (where $a,b,c,d$ are the roots of the proposed equation $x^4+Bxx+Cx+D=0$):

\lq No doubt it will be objected that I have supposed here that the quantity $pqr$ was a real quantity and that its square $ppqqrr$ was positive; this was still doubtful, since, the roots $a,b,c,d$ being imaginary, it could well happen that the square of the quantity $pqr$ formed from them was negative. To this I reply that this case can never occur; for however imaginary the roots $a,b,c,d$ may be, we nevertheless know that there must be $a+b+c+d=0$: $ab+ac+ad+bc+bd+cd=B$; $abc+abd+acd+bcd=-C$\HistoricalNote{5}; $abcd=D$, these quantities $B,C,D$ being real. But since $p=a+b$, $q=a+c$, $r=a+d$, their product $pqr=(a+b)(a+c)(a+d)$ can be determined, \textit{as we know}, from the quantities $B,C,D$, and will consequently be real, just as we have seen that in fact $pqr=-C$ and $ppqqrr=CC$. It will readily be recognized in the same way that this same circumstance must occur in higher equations, and that no objections can be made to me on this ground.\rq{}
Euler nowhere added the condition that the product $pqr$, etc. can be determined \textit{rationally} in terms of $B,C$, etc.; nevertheless, he seems always to have understood it, since without it the proof can have no force. Now it is indeed true for equations of the fourth degree that expanding the product $(a+b)(a+c)(a+d)$ gives $aa(a+b+c+d)+abc+abd+acd+bcd=-C$; yet it does not seem sufficiently clear how in all higher equations the product can be determined rationally\SourceLeaf{021} from the coefficients. The celebrated \textsc{de Foncenex}, who first observed this (\textit{Miscell. phil. math. soc. Taurin.}, Vol. I, p. 117), rightly maintains that without a rigorous proof of this proposition the method loses all its force; he confesses, however, that this proof seems rather difficult to him, and describes the path he tried in vain\HistoricalNote{6}. Nevertheless, the matter can be settled without much difficulty by the following method (whose substance I can only indicate here). Although in equations of the fourth degree it is not sufficiently clear that the product $(a+b)(a+c)(a+d)$ can be determined in terms of the coefficients $B,C,D$, one can readily see that the same product is also $=(b+a)(b+c)(b+d)$, as well as $=(c+a)(c+b)(c+d)$, and finally also $=(d+a)(d+b)(d+c)$. The product $pqr$ will therefore be one quarter of the sum $(a+b)(a+c)(a+d)+(b+a)(b+c)(b+d)+(c+a)(c+b)(c+d)+(d+a)(d+b)(d+c)$, which, when expanded, can readily be foreseen a priori to be a polynomial in the roots $a,b,c,d$ in which they all enter in the same way. Such functions can always be expressed rationally in terms of the coefficients of the equation whose roots are $a,b,c,d$. --- The same thing is also evident if the product $pqr$ is put into the form
\[
\tfrac12(a+b-c-d)\times\tfrac12(a+c-b-d)\times\tfrac12(a+d-b-c)
\]
for one can readily foresee that this product, when expanded, will involve all of $a,b,c,d$ in the same way. Those familiar with the subject will also readily gather from this how it must be applied to higher equations. --- A complete account of the proof, which brevity does not allow me to include here, together with a fuller investigation of functions involving several variables in the same way, I reserve for another occasion.

I observe, moreover, that besides these four objections there are still some other points in Euler's proof that could be criticized; I pass over them in silence, however, lest I seem too severe a critic, especially since the foregoing seems sufficiently to show that the proof, at least in the form Euler proposed it, can by no means be regarded as complete.

After this proof Euler showed another way of reducing the theorem for equations whose degree is not a power of two to the solution of equations of that kind. But since this method teaches nothing for equations whose
\SourceLeaf{022}
degree is a power of two, and is moreover open to all the preceding objections (except the fourth) just as the first general proof is, there is no need to discuss it more fully here.

\Needspace{13\baselineskip}
\Article{9}
In the same paper, on p. 263, the distinguished Euler tried to establish our theorem in yet another way, whose substance is as follows. Given an equation $x^n+Ax^{n-1}+Bx^{n-2}\ \text{etc.}=0$, no analytical expression representing its roots has yet been found if the exponent $n>4$; nevertheless it seems certain (as Euler asserts) that it can contain nothing but arithmetical operations and extractions of roots, combined more intricately the greater $n$ is. If this is granted, Euler shows very well that, however intricately the radical signs are combined, the value of the formula can always be represented in the form $M+N\BareRoot{-1}$, where $M,N$ are real quantities.

Against this reasoning one can object that, after the efforts of so many great mathematicians, very little hope remains of ever arriving at the general solution of algebraic equations, so that it becomes more and more probable that such a solution is altogether impossible and contradictory. This should seem all the less paradoxical \textit{since what is commonly called the solution of an equation is, strictly speaking, nothing but its reduction to pure equations}. For the solution of pure equations is not taught by this, but supposed; and if you express a root of the equation $x^m=H$ by $\BareRoot[m]{H}$, you have by no means solved it, nor have you done more than if you devised some sign to denote a root of the equation $x^n+Ax^{n-1}+\text{etc.}=0$ and put the root equal to it. It is true that pure equations far surpass all others because of the ease of finding their roots by approximation and because of the elegant connection all their roots have with one another. It is therefore by no means to be criticized that analysts have denoted their roots by a special sign. Yet from the fact that they have included this sign, just like the arithmetical signs of addition, subtraction, multiplication, division and raising to a power, under the name of \textit{analytical expressions}, it by no means follows that a root of any equation can be represented by them. Or, putting words aside, it is supposed without sufficient reason that the solution of any equation can be reduced to the solution of pure equations. Perhaps it would not be so difficult to prove this impossibility with full rigor already for the fifth degree; I shall present my investigations on this matter more fully elsewhere.
\SourceLeaf{023}
Here it is enough that the general solvability of equations, understood in that sense, is still very doubtful, and that therefore a proof whose entire force depends on that supposition carries no weight in the present state of the subject.

\Needspace{10\baselineskip}
\Article{10}
Later, the celebrated \textsc{de Foncenex} too, having noticed a defect in \textsc{Euler's} first proof (above, Article 8, objection 4) that he could not remove, tried another path and presented it on p. 120 of the paper cited\HistoricalNote{7}. It consists in the following.

Let an equation $Z=0$ be proposed, where $Z$ denotes a function of degree $m$ in the unknown $z$. If $m$ is an odd number, it is already known that this equation has a real root; if $m$ is even, however, the celebrated Foncenex tries in the following way to prove that the equation has at least one root of the form $p+q\BareRoot{-1}$. Let $m=2^n i$, where $i$ denotes an odd number, and suppose that $zz+uz+M$ is a divisor of the function $Z$. Then the individual values of $u$ will be the sums of pairs of roots of the equation $Z=0$, with their sign changed; hence $u$ will have $\frac{m\mathbin{.}m-1}{1\mathbin{.}2}=m^{\prime}$ values. If $u$ is supposed to be determined by an equation $U=0$ (where $U$ denotes a polynomial in $u$ and the known coefficients in $Z$), this equation will have degree $m^{\prime}$. One readily sees that $m^{\prime}$ will be a number of the form $2^{n-1}i^{\prime}$, where $i^{\prime}$ denotes an odd number. Now, unless $m^{\prime}$ is odd, suppose again that $uu+u^{\prime}u+M^{\prime}$ is a divisor of $U$; similar reasoning will show that $u^{\prime}$ is determined by an equation $U^{\prime}=0$, where $U^{\prime}$ is a function of degree $\frac{m^{\prime}\mathbin{.}m^{\prime}-1}{1\mathbin{.}2}$ in $u^{\prime}$. Putting $\frac{m^{\prime}\mathbin{.}m^{\prime}-1}{1\mathbin{.}2}=m^{\prime\prime}$, we have that $m^{\prime\prime}$ is a number of the form $2^{n-2}i^{\prime\prime}$, where $i^{\prime\prime}$ denotes an odd number. Now, unless $m^{\prime\prime}$ is odd, let $u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime}+M^{\prime\prime}$ be a divisor of the function $U^{\prime}$; then $u^{\prime\prime}$ will be determined by an equation $U^{\prime\prime}=0$, which, if it is supposed to have degree $m^{\prime\prime\prime}$, gives $m^{\prime\prime\prime}$ as a number of the form $2^{n-3}i^{\prime\prime\prime}$. It is evident that in the sequence of equations $U=0$, $U^{\prime}=0$, $U^{\prime\prime}=0$, etc., the one in position $n$ will have odd degree and therefore a real root. For brevity we shall put $n=3$, so that the equation $U^{\prime\prime}=0$ has a real root $u^{\prime\prime}$, for one readily sees that the same reasoning holds for any other value of $n$. The celebrated de Foncenex then asserts that the coefficient $M^{\prime\prime}$ can be determined rationally from $u^{\prime\prime}$ and the coefficients in $U^{\prime}$ (which are readily understood to be polynomials in the coefficients in $Z$), or from $u^{\prime\prime}$ and the coefficients in
\SourceLeaf{024}
$Z$, and is therefore real. It follows that the roots of the equation $u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime}+M^{\prime\prime}=0$ will be contained in the form $p+q\BareRoot{-1}$; but they will evidently satisfy the equation $U^{\prime}=0$ as well. There will therefore be some value of $u^{\prime}$ contained in the form $p+q\BareRoot{-1}$. Now the coefficient $M^{\prime}$ can, in the same way as before, be determined rationally from $u^{\prime}$ and the coefficients in $Z$, and will therefore also be contained in the form $p+q\BareRoot{-1}$. Hence the roots of the equation $uu+u^{\prime}u+M^{\prime}$ will be contained in the same form, and will at the same time satisfy the equation $U=0$; that is, this equation will have a root contained in the form $p+q\BareRoot{-1}$. Finally, it follows from this in a similar way that $M$ too is contained in the same form, as is a root of the equation $zz+uz+M=0$, which will evidently also satisfy the proposed equation $Z=0$. Thus any equation will have at least one root of the form $p+q\BareRoot{-1}$.

\Article{11}
Objections 1, 2 and 3 that I made against \textsc{Euler's} first proof (Article 8) have the same force against this method, with this difference, however: the second objection, to which \textsc{Euler's} proof was open only in some special cases, must affect the present one in every case. Namely, one can prove a priori that, even if a formula is given that expresses the coefficient $M^{\prime}$ rationally in terms of $u^{\prime}$ and the coefficients in $Z$, this formula must necessarily become indeterminate for several values of $u^{\prime}$; similarly, the formula that expresses the coefficient $M^{\prime\prime}$ in terms of $u^{\prime\prime}$ becomes indeterminate for some values of $u^{\prime\prime}$, etc. This is seen most clearly if we take an equation of the fourth degree as an example. Let us therefore put $m=4$, and let the roots of the equation $Z=0$ be $\alpha$, $\beta$, $\gamma$, $\delta$. Then it is evident that the equation $U=0$ will be of the sixth degree and its roots $-(\alpha+\beta)$, $-(\alpha+\gamma)$, $-(\alpha+\delta)$, $-(\beta+\gamma)$, $-(\beta+\delta)$, $-(\gamma+\delta)$. The equation $U^{\prime}=0$, however, will be of the fifteenth degree, and the values of $u^{\prime}$ will be
\[
\begin{gathered}
2\alpha+\beta+\gamma,\quad 2\alpha+\beta+\delta,\quad 2\alpha+\gamma+\delta,\\
2\beta+\alpha+\gamma,\quad 2\beta+\alpha+\delta,\quad 2\beta+\gamma+\delta,\\
2\gamma+\alpha+\beta,\quad 2\gamma+\alpha+\delta,\quad 2\gamma+\beta+\delta,\\
2\delta+\alpha+\beta,\quad 2\delta+\alpha+\gamma,\quad 2\delta+\beta+\gamma,\\
\alpha+\beta+\gamma+\delta,\quad\alpha+\beta+\gamma+\delta,\quad\alpha+\beta+\gamma+\delta
\end{gathered}
\]
Now we must stop at this equation, since its degree is odd, and it will in fact have the real root $\alpha+\beta+\gamma+\delta$ (which equals the first coefficient in $Z$ with its sign changed and will therefore be not only real but also rational if the coeffi\SourceLeaf{025}cients in $Z$ are rational). But one can readily see that, if a formula is given that expresses the value of $M^{\prime}$ rationally in terms of the corresponding value of $u^{\prime}$, it necessarily becomes indeterminate for $u^{\prime}=\alpha+\beta+\gamma+\delta$. For this value will be a root of the equation $U^{\prime}=0$ \textit{three times}, and three values of $M^{\prime}$ will correspond to it, namely $(\alpha+\beta)(\gamma+\delta)$, $(\alpha+\gamma)(\beta+\delta)$ and $(\alpha+\delta)(\beta+\gamma)$, which can all be irrational. Evidently a rational formula could in this case produce neither an irrational value of $M^{\prime}$ nor three different values. From this example one can sufficiently gather that the celebrated \textsc{de Foncenex's} method is by no means satisfactory; if it is to be made complete in every respect, the theory of elimination must be investigated much more deeply.

\Needspace{16\baselineskip}
\Article{12}
Finally, the distinguished \textsc{La Grange} treated our theorem in the paper \textit{Sur la forme des racines imaginaires des équations, Nouv. Mém. de l'Acad. de Berlin} 1772, p. 222 ff. This great mathematician took particular pains to supply the defects in \textsc{Euler's} first proof, and in fact investigated especially those matters that constitute the second and fourth objections above (Article 8) so deeply that nothing further remains to be desired, except perhaps that some doubts seem to remain in the earlier investigation concerning the theory of elimination, on which this whole investigation rests. --- Yet he did not touch on the third objection at all; indeed, the whole investigation is built on the supposition that any equation of degree $m$ actually has $m$ roots.

Thus, after carefully weighing what has been set out so far, I hope that those familiar with the subject will welcome a new proof of this most important theorem drawn from entirely different principles. I now proceed to give it.

\Article{13}
\textsc{Lemma.} \textit{If $m$ denotes any positive integer, the function $\sin\varphi\mathbin{.}x^m-\sin m\varphi\mathbin{.}r^{m-1}x+\sin(m-1)\varphi\mathbin{.}r^m$ will be divisible by $xx-2\cos\varphi\mathbin{.}rx+rr$.}

\textit{Proof.} For $m=1$ this function becomes $=0$ and is therefore divisible by any factor; for $m=2$ the quotient becomes $\sin\varphi$, and for any greater value the quotient will be $\sin\varphi\mathbin{.}x^{m-2}+\sin2\varphi\mathbin{.}rx^{m-3}+\sin3\varphi\mathbin{.}rrx^{m-4}+\text{etc.}+\sin(m-1)\varphi\mathbin{.}r^{m-2}$. For one readily verifies that, when this function is multiplied by $xx-2\cos\varphi\mathbin{.}rx+rr$, the product equals the proposed function.

\SourceLeaf{026}
\Article{14}
\textsc{Lemma.} \textit{If the quantity $r$ and the angle $\varphi$ are determined so that the equations}
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi+Br^{m-2}\cos(m-2)\varphi+\text{etc.}\\
&\hspace{3em}+Krr\cos2\varphi+Lr\cos\varphi+M=0\quad.\quad.\quad[1]\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi+Br^{m-2}\sin(m-2)\varphi+\text{etc.}\\
&\hspace{3em}+Krr\sin2\varphi+Lr\sin\varphi=0\quad.\quad.\quad[2]
\end{aligned}
\]
\textit{hold, the polynomial $x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+Kxx+Lx+M=X$ will be divisible by the quadratic factor $xx-2\cos\varphi\mathbin{.}rx+rr$, provided we do not have $r\sin\varphi$ $=0$; but if $r\sin\varphi=0$, the same polynomial will be divisible by the linear factor $x-r\cos\varphi$.}

\textit{Proof.} I. By the preceding article, all the following quantities will be divisible by $xx-2\cos\varphi\mathbin{.}rx+rr$:
{\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{rll}
\sin\varphi\mathbin{.}rx^m&-\sin m\varphi\mathbin{.}r^m x&+\sin(m-1)\varphi\mathbin{.}r^{m+1}\\
A\sin\varphi\mathbin{.}rx^{m-1}&-A\sin(m-1)\varphi\mathbin{.}r^{m-1}x&+A\sin(m-2)\varphi\mathbin{.}r^m\\
B\sin\varphi\mathbin{.}rx^{m-2}&-B\sin(m-2)\varphi\mathbin{.}r^{m-2}x&+B\sin(m-3)\varphi\mathbin{.}r^{m-1}\\
&\text{etc.}&\text{etc.}\\
K\sin\varphi\mathbin{.}rxx&-K\sin2\varphi\mathbin{.}rrx&+K\sin\varphi\mathbin{.}r^3\\
L\sin\varphi\mathbin{.}rx&-L\sin\varphi\mathbin{.}rx&\qquad *\\
M\sin\varphi\mathbin{.}r&\qquad *&+M\sin(-\varphi)\mathbin{.}r
\end{array}
\]
}
Their sum will therefore also be divisible by $xx-2\cos\varphi\mathbin{.}rx+rr$. Now the first parts of these quantities form the sum $\sin\varphi\mathbin{.}rX$; the second parts, added together, give $0$ by $[2]$; and it is easy to see that the sum of the third parts also vanishes if we multiply $[1]$ by $\sin\varphi$ and $[2]$ by $\cos\varphi$, and subtract the former product from the latter. It follows that the polynomial $\sin\varphi\mathbin{.}rX$ is divisible by $xx-2\cos\varphi\mathbin{.}rx+rr$, and hence, unless $r\sin\varphi=0$, so is the polynomial $X$. Q. E. P.

II. But if $r\sin\varphi=0$, either $r=0$ or $\sin\varphi=0$. In the first case, $M=0$ by $[1]$, and thus $X$ is divisible by $x$, or by $x-r\cos\varphi$; in the second case, $\cos\varphi=\pm1$, $\cos2\varphi=+1$, $\cos3\varphi=\pm1$, and in general $\cos n\varphi=\cos\varphi^n$. Thus, by $[1]$, we obtain $X=0$ on setting $x=r\cos\varphi$, and consequently the polynomial $X$ will be divisible by $x-r\cos\varphi$. Q. E. S.

\SourceLeaf{027}
\Article{15}
The preceding theorem is usually proved with the aid of imaginary quantities; see \textsc{Euler}, \textit{Introd. in Anal. Inf.}, Vol. I, p. 110. I thought it worth showing how it can be obtained just as easily without their aid. It is now clear that proving our theorem requires nothing more than showing the following: \textit{Given any polynomial $X$ of the form $x^m+Ax^{m-1}+Bx^{m-2}+\text{etc.}+Lx+M$, $r$ and $\varphi$ can be determined so that equations $[1]$ and $[2]$ hold.} For it follows that $X$ has a real factor of the first or second degree; division will necessarily produce a real quotient of lower degree, which, for the same reason, will also have a factor of the first or second degree. By continuing this operation, $X$ will eventually be resolved into real linear or quadratic factors. The purpose of the following investigations is therefore to prove that theorem.

\Article{16}
Imagine a fixed infinite plane (the plane of the plate, Fig. 1), and in it a fixed infinite straight line $GC$ passing through a fixed point $C$. Take some length as the unit, so that all lengths of straight lines can be expressed by numbers. At any point $P$ of the plane whose distance from the centre $C$ is $r$ and whose angle is $GCP=\varphi$, erect a perpendicular equal to the value of the expression
\[
r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi+\text{etc.}+Lr\sin\varphi
\]
which, for brevity, I shall always denote by $T$ in what follows. I always regard the distance $r$ as positive; for points lying on the other side of the axis, the angle $\varphi$ must be regarded either as greater than two right angles or as negative (which here amounts to the same thing). The endpoints of these perpendiculars (which must be taken above the plane for a positive value of $T$, below it for a negative value, and in the plane itself for a vanishing value) will lie on a continuous curved surface extending infinitely in every direction, which, for brevity, I shall call the \textit{first surface} in what follows. In exactly the same way, refer another surface to the same plane and centre and the same axis, with its height above any point of the plane equal to
\[
r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi+\text{etc.}+Lr\cos\varphi+M
\]
an expression which, for brevity, I shall always denote by $U$. I shall distinguish this surface, which will likewise be continuous and extend infinitely in every direction, from the former by calling it the
\SourceLeaf{028}
\textit{second surface}. It is then clear that the whole task is to show that there is at least one point lying in the plane, in the first surface and in the second surface at the same time.

\Article{17}
It is easy to see that the first surface lies partly above and partly below the plane. For the distance $r$ from the centre can clearly be taken so large that the remaining terms in $T$ vanish in comparison with the first term $r^m\sin m\varphi$; and, by choosing the angle $\varphi$ appropriately, this term can be made either positive or negative. The fixed plane will therefore necessarily be cut by the first surface. I shall call this intersection of the plane with the first surface the \textit{first line}; it will thus be determined by the equation $T=0$. For the same reason, the plane will be cut by the second surface; the intersection will form a curve determined by the equation $U=0$, which I shall call the \textit{second line}. Strictly speaking, each curve will consist of several branches, which may be entirely separate, though each will be a continuous line. Indeed, the first line will always be what is called a compound curve, and the axis $GC$ must be regarded as part of this curve: whatever value is assigned to $r$, we always have $T$ $=0$ whenever $\varphi$ $=0$ or $=180^{0}$. But it is better to regard the collection of all branches passing through all points where $T=0$ as a single curve (following the usage generally accepted in higher geometry), and likewise all branches passing through all points where $U=0$. It is now clear that the task has been reduced to showing that there is at least one point in the plane where some branch of the first line is cut by a branch of the second line. For this purpose, we must examine the nature of these lines more closely.

\Article{18}
First of all, I observe that both curves are algebraic and, when referred to orthogonal coordinates, of degree $m$. For if the origin of abscissas is taken at $C$, the abscissas $x$ towards $G$, and the ordinates $y$ towards $P$, we have $x=r\cos\varphi$, $y=r\sin\varphi$, and thus in general, whatever $n$ may be,
\[
\begin{aligned}
r^n\sin n\varphi={}&nx^{n-1}y-\frac{n\mathbin{.}n-1\mathbin{.}n-2}{1\mathbin{.}2\mathbin{.}3}x^{n-3}y^3\\
&+\frac{n\mathbin{.}\mathbin{.}\mathbin{.}n-4}{1\mathbin{.}\mathbin{.}\mathbin{.}\mathbin{.}5}x^{n-5}y^5-\text{etc.},\\
r^n\cos n\varphi={}&x^n-\frac{n\mathbin{.}n-1}{1\mathbin{.}2}x^{n-2}yy\\
&+\frac{n\mathbin{.}n-1\mathbin{.}n-2\mathbin{.}n-3}{1\mathbin{.}2\mathbin{.}3\mathbin{.}4}x^{n-4}y^4-\text{etc.}
\end{aligned}
\]
Both $T$ and $U$ will therefore consist of several terms of the form $ax^{\alpha}y^{\beta}$,
\SourceLeaf{029}
where $\alpha$ and $\beta$ denote positive integers whose sum, at its greatest, is $=m$. It can also readily be foreseen that all terms of $T$ contain the factor $y$, and thus that the first line is, strictly speaking, composed of a straight line (whose equation is $y=0$) and a curve of degree $m-1$; but we need not take this distinction into account here.

It will be more important to investigate whether the first and second lines have arms extending to infinity, and how many and of what kind. At an infinite distance from the point $C$, the first line, whose equation is $\sin m\varphi+\frac{A}{r}\sin(m-1)\varphi+\frac{B}{rr}\sin(m-2)\varphi\ \text{etc.}=0$, will coincide with the line whose equation is $\sin m\varphi=0$. This represents $m$ straight lines intersecting at the point $C$, the first of which is the axis $GCG^{\prime}$, while the others are inclined to it at angles of $\frac{1}{m}180$, $\frac{2}{m}180$, $\frac{3}{m}180$ etc. degrees. The first line therefore has $2m$ infinite branches, which divide the circumference of a circle drawn with infinite radius into $2m$ equal parts: the first branch cuts the circumference at the intersection of the circle and the axis, the second at a distance of $\frac{1}{m}180^{0}$, the third at a distance of $\frac{2}{m}180^{0}$, etc. In the same way, at an infinite distance from the centre the second line will have an asymptote expressed by the equation $\cos m\varphi=0$. This is a collection of $m$ straight lines likewise intersecting at the point $C$ at equal angles, but in such a way that the first forms an angle of $\frac{1}{m}90^{0}$ with the axis $CG$, the second an angle of $\frac{3}{m}90^{0}$, the third an angle of $\frac{5}{m}90^{0}$, etc. The second line will therefore also have $2m$ infinite branches, each occupying the middle position between two neighbouring branches of the first line, so that they cut the circumference of a circle drawn with an infinitely large radius at points whose angular distances from the axis are $\frac{1}{m}90^{0}$, $\frac{3}{m}90^{0}$, $\frac{5}{m}90^{0}$, etc. It is also clear that the axis itself always forms two infinite branches of the first line, namely the first and the one in position $m+1$. This arrangement of the branches is shown very clearly in Fig. 2, drawn for the case $m=4$; the branches of the second line are dotted to distinguish them from those of the first line, and the same applies to the fourth figure\HistoricalNote{8}. --- Since these conclusions are of the greatest importance, however, and infinitely large quantities may trouble some readers, I shall also show in the next article how to obtain them without the aid of infinities.

\Article{19}
\textsc{Theorem.} \textit{With everything as above, a circle can be drawn with centre $C$,}
\SourceLeaf{030}
\textit{on whose circumference there are $2m$ points where $T=0$ and as many where $U=0$, arranged so that each of the latter lies between two of the former.}

Let the sum of all the coefficients $A,B$ etc. $K,L,M$, taken positively, be \mbox{$=S$}, and take $R$ to be both $>S\BareRoot{2}$ and $>1$\HistoricalNote{9}. I then say that what the theorem states necessarily holds for the circle drawn with radius $R$. For brevity, label the point of this circumference that is $\frac1m45$ degrees from its intersection with the left part of the axis, or for which $\varphi=\frac1m45^{0}$, by (1); similarly, the point that is $\frac3m45^{0}$ from that intersection, or for which $\varphi=\frac3m45^{0}$, by (3); then the point where $\varphi=\frac5m45^{0}$ by (5), and so on up to $(8m-1)$, which is $\frac{8m-1}m45$ degrees from that intersection if one always proceeds in the same direction (or $\frac1m45^{0}$ in the opposite direction). Thus there are altogether $4m$ points on the circumference at equal intervals. Between $(8m-1)$ and (1) there will be one point where $T=0$; likewise, one such point will lie between (3) and (5), between (7) and (9), between (11) and (13), etc., so that their number is $2m$. In the same way, one point where $U=0$ will lie between (1) and (3), between (5) and (7), and between (9) and (11), so that their number is also $=2m$. Finally, apart from these $4m$ points, there will be no others anywhere on the circumference where either $T$ or $U$ is $=0$.

\textit{Proof.} I. At the point (1), $m\varphi=45^{0}$, and thus
\[ T=R^{m-1}(R\BareRoot{\tfrac12}+A\sin(m-1)\varphi+\tfrac BR\sin(m-2)\varphi+\text{etc.}+\tfrac L{R^{m-2}}\sin\varphi)
\]
But the sum $A\sin(m-1)\varphi+\frac BR\sin(m-2)\varphi$ etc. certainly cannot be greater than $S$, and must therefore be less than $R\BareRoot{\frac12}$. It follows that at this point the value of $T$ is certainly positive. All the more, then, $T$ will have a positive value when $m\varphi$ lies between $45^{0}$ and $135^{0}$; that is, the value of $T$ will always be positive from the point (1) to (3). For the same reason, $T$ will be positive everywhere from the point (9) to (11), and in general from any point $(8k+1)$ to $(8k+3)$, where $k$ denotes any integer. Similarly, $T$ will be negative everywhere between (5) and (7), between (13) and (15), etc., and in general between $(8k+5)$ and $(8k+7)$; thus it cannot be $=0$ anywhere in any of these intervals. But since its value is positive at (3) and negative at (5), it must be $=0$ somewhere between (3) and (5); likewise somewhere between (7) and (9), between (11) and (13), etc.,
\SourceLeaf{031}
up to and including the interval between $(8m-1)$ and (1). Thus we have $T=0$ at altogether $2m$ points. Q. E. P.

II. That there are no other points with this property apart from these $2m$ points is seen as follows. Since there are none between (1) and (3), between (5) and (7), etc., there could be more such points only if at least two lay in some interval between (3) and (5), or between (7) and (9), etc. Then, however, $T$ would necessarily be a \textit{maximum} or \textit{minimum} somewhere in the same interval, and hence $\frac{\mathrm dT}{\mathrm d\varphi}=0$. But $\frac{\mathrm dT}{\mathrm d\varphi}=mR^{m-2}(R\cos m\varphi+\frac{m-1}mA\cos(m-1)\varphi+\text{etc.})$, and between (3) and (5), $\cos m\varphi$ is always negative and $>\BareRoot{\frac12}$. It is therefore easy to see that $\frac{\mathrm dT}{\mathrm d\varphi}$ is negative throughout this interval; in the same way, it is positive everywhere between (7) and (9), negative between (11) and (13), etc. Thus it cannot be 0 in any of these intervals, and the supposition cannot stand. Therefore etc. Q. E. S.

III. In exactly the same way, it is proved that $U$ has a negative value everywhere between (3) and (5), between (11) and (13), etc., and in general between $(8k+3)$ and $(8k+5)$; but a positive value between (7) and (9), between (15) and (17), etc., and in general between $(8k+7)$ and $(8k+9)$. It follows at once that $U=0$ must hold somewhere between (1) and (3), between (5) and (7), etc., that is, at $2m$ points. But $\frac{\mathrm dU}{\mathrm d\varphi}=0$ cannot hold in any of these intervals (which is easily proved in the same way as above). There will therefore be no more than those $2m$ points on the circumference of the circle where $U=0$. Q. E. T. and Q.

The part of the theorem stating that there are no more than $2m$ points where $T=0$, and no more than $2m$ where $U=0$, can also be proved from the fact that equations $T=0$, $U=0$ represent curves of degree $m$. For it is known from higher geometry that such curves cannot be cut in more than $2m$ points by a circle, as a curve of the second degree.

\Article{20} If another circle is drawn from the same centre with a radius greater than $R$ and divided in the same way, then on this circle too there will be one point between (3) and (5) where $T=0$, and likewise between (7) and (9), etc. It is easy to see that the less the radius of this circle differs from the radius $R$, the nearer such points lying between (3) and (5) on the two circumferences must be to each other. The same will hold if a circle is drawn with a radius somewhat smaller than $R$, but still greater than $S\BareRoot{2}$ and 1. From this it is readily understood that the circumference of the circle drawn with radius $R$
\SourceLeaf{032}
is actually \textit{cut} by some branch of the first line at the point between (3) and (5) where $T=0$; and the same holds for the remaining points where $T=0$. In the same way, it is clear that the circumference of this circle is cut by some branch of the second line at all $2m$ points where $U=0$. These conclusions may also be expressed as follows: if a circle of the appropriate size is drawn with centre $C$, $2m$ branches of the first line and as many branches of the second line will enter it, in such a way that each pair of neighbouring branches of the first line is separated by some branch of the second line. See Fig. 2, where the circle will now be of finite rather than infinite size. The numbers attached to the individual branches must not be confused with the numbers by which, for brevity, I designated certain boundaries on the circumference in this and the preceding article.

\Article{21} From this relative arrangement of the branches entering the circle, the necessary existence of an intersection of some branch of the first line with a branch of the second line inside the circle can now be deduced in so many different ways that I almost do not know which method to choose in preference to the others. The following seems the clearest. Let us label (Fig. 2) the point on the circumference where it is cut by the left part of the axis (which is itself one of the $2m$ branches of the first line) by 0; the next point, where a branch of the second line enters, by 1; the point next to this, where the second branch of the first line enters, by 2; and so on up to $4m-1$. Thus a branch of the second line enters the circle at every point marked with an even number, while a branch of the second line enters at every point marked with an odd number. Now it is known from higher geometry that every algebraic curve (or each individual part of any algebraic curve, if it happens to consist of several parts) either returns into itself or extends to infinity in both directions. Hence, if a branch of an algebraic curve enters a bounded region, it must necessarily leave that region again somewhere\HistoricalNote{10}. From this it is easily concluded that every point marked with an even number\SourceLeaf{033}
 (or, for brevity, \textit{every even point}) must be joined within the circle to another even point by a branch of the first line; similarly, every point marked with an odd number must be joined to another such point by a branch of the second line. Although this connection of pairs of points may vary greatly with the nature of the polynomial $X$, so that it cannot be determined in general, it is nevertheless easy to prove that \textit{whatever it may be, an intersection of the first line with the second line always results.}

\Article{22} It seems that this necessity can most conveniently be proved by contradiction. Suppose, then, that each pair of even points and each pair of odd points can be joined in such a way that no intersection of a branch of the first line with a branch of the second line results. Since the axis is part of the first line, the point 0 will clearly be joined to the point $2m$. The point 1 therefore cannot be joined to any point lying beyond the axis, that is, to any point designated by a number greater than $2m$; for otherwise the joining line would necessarily cut the axis. Thus, if 1 is supposed to be joined to the point $n$, we shall have $n<2m$. For a similar reason, if 2 is taken to be joined to $n^{\prime}$, we shall have $n^{\prime}<n$; for otherwise the branch $2\ldots n^{\prime}$ would necessarily cut the branch $1\ldots n$. For the same reason, the point 3 will be joined to one of the points lying between 4 and $n^{\prime}$. It is clear that if 3, 4, 5, etc. are supposed to be joined to $n^{\prime\prime}$, $n^{\prime\prime\prime}$, $n^{\prime\prime\prime\prime}$, etc., then $n^{\prime\prime\prime}$ lies between 5 and $n^{\prime\prime}$, $n^{\prime\prime\prime\prime}$ between 6 and $n^{\prime\prime\prime}$, etc. It is therefore evident that we shall eventually reach some point $h$ joined to the point $h+2$. Then the branch entering the circle at the point $h+1$ will necessarily cut the branch joining the points $h$ and $h+2$. Since one of these two branches belongs to the first line and the other to the second, it is now clear that the supposition is contradictory, and hence that an intersection of the first line with the second line must occur somewhere.
\SourceLeaf{034}
Combining this with what precedes, we conclude from all the investigations set out above that the theorem \textit{that every polynomial in one variable can be resolved into real factors of the first or second degree} has been proved with full rigour.

\Article{23} It is also not difficult to deduce from the same principles that there is not merely one intersection of the first line with the second, but at least $m$. It may, however, happen that the first line is cut by several branches of the second line at the same point, in which case the polynomial $X$ will have several equal factors. But since it is enough here to have proved the necessity of one intersection, I shall not dwell on this further, for brevity. For the same reason, I shall not pursue other properties of these lines in more detail here: for example, that their intersections always occur at right angles; or that, if several arms of both curves meet at the same point, there will be as many arms of the first line as of the second, arranged alternately and intersecting at equal angles, etc.

Finally, I observe that it is by no means impossible to present the preceding proof, which I have here built on geometric principles, in a purely analytic form as well. But I thought that the presentation set out here would be less abstract, and that the true force of the proof is brought much more clearly before the eyes here than could be expected from an analytic proof.

To finish, I shall also indicate another method of proving our theorem. At first sight it will seem very different, not only from the preceding proof, but also from all the other proofs described above; yet, if one looks at its essence, it is in fact the same as \textsc{d'Alembert}'s. I leave it to the experts to compare it with his and to examine the parallel between the two; it is added solely for their sake.

\Article{24} Above the plane of Fig. 4, I suppose the first and second surfaces to be drawn in the same way as above, relative to the axis $CG$ and the fixed point $C$. Take any point on some branch of the first line, that is, where $T=0$ (for example, any point $M$ lying on the axis). Unless $U=0$ holds there too, proceed from this point along the first line in the direction in which the absolute\SourceLeaf{035}
 value of $U$ decreases. If at the point $M$ the absolute value of $U$ happens to decrease in both directions, it is immaterial which way you proceed; I shall show at once what is to be done if $U$ increases in both directions. It is therefore clear that, as you continue along the first line, you must eventually reach either a point where $U=0$, or one where the value of $U$ becomes a minimum, for example the point $N$. In the former case, what was sought has been found. In the latter, it can be proved that several branches of the first line intersect at this point (an even number of branches, in fact), half of which are such that, if you turn into one of them (in either direction), the value of $U$ continues to decrease. (For brevity, I must omit the proof of this theorem, which is more lengthy than difficult.) You can therefore proceed again along this branch until $U$ either becomes $=0$ (as happens at $P$ in Fig. 4) or again becomes a minimum. Then you will turn aside again, and must eventually reach a point where $U=0$.

\Needspace{13\baselineskip}
One might raise against this proof the doubt whether it is possible that, however far you proceed and although the value of $U$ always decreases, these decreases nevertheless become continually slower, and that value never reaches some limit. This objection would correspond to the fourth in Article 6. But it would not be difficult to assign a boundary beyond which the value of $U$ must not only change ever more rapidly, but can no longer \textit{decrease}, so that the value 0 must necessarily already have occurred before you reach this boundary. I reserve for another occasion a fuller treatment of this and the remaining matters that I have only been able to indicate in this proof.

\begin{center}
\rule{8cm}{0.3pt}\\[8pt]
\textit{We discovered the principles on which this proof rests at the beginning of October} 1797.\\[8pt]
\rule{5cm}{0.3pt}
\end{center}

\clearpage
\SourceLeaf{036}
\pdfbookmark[1]{Figures 1–4}{en-first-paper-figures}
\thispagestyle{empty}
\begin{center}
\resizebox{\linewidth}{!}{

}

\small\textit{Gauss, Works, Volume III, page 30}
\end{center}
\clearpage

\clearpage
\SourceLeaf{038}
\pdfbookmark[0]{Another New Proof}{en-second-paper}\hypertarget{en-second-paper}{}\zlabel{en-second-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.25in}
{\large\bfseries ANOTHER NEW PROOF}\par
\vspace{.18in}
OF THE THEOREM\par
\vspace{.35in}
{\Large\bfseries THAT EVERY POLYNOMIAL\par
\medskip }\par
\vspace{.25in}
IN ONE VARIABLE\par
\vspace{.25in}
{\bfseries CAN BE RESOLVED INTO REAL FACTORS}\par
\vspace{.25in}
OF THE FIRST OR SECOND DEGREE\par
\vspace{.6in}
B Y\par
\vspace{.3in}
{\large CARL FRIEDRICH GAUSS}\par
\vspace{.35in}
SUBMITTED TO THE ROYAL SOCIETY OF SCIENCES, 1815, DECEMBER 7.\par
\vspace{.65in}
\rule{.88\linewidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.\par}
\medskip
Göttingen \textsc{mdcccxvi}.\par
\medskip
\rule{.88\linewidth}{.3pt}
\end{center}
\clearpage

\SourceLeaf{040}
\fancyhead[L]{\small Another New Proof}
\begin{center}
\textbf{ANOTHER NEW PROOF OF THE THEOREM}\\[12pt]
\textbf{THAT EVERY POLYNOMIAL}\\[12pt]
IN ONE VARIABLE\\[12pt]
\textbf{\parbox{.95\linewidth}{\centering CAN BE RESOLVED INTO REAL FACTORS\\OF THE FIRST OR SECOND DEGREE.}}\\[12pt]
\rule{3cm}{0.3pt}
\end{center}

\SecondArticle{1} Although the proof of the theorem on resolving polynomials into factors that I gave in a paper published sixteen years ago seems to leave nothing to be desired either in rigour or in simplicity, I hope that mathematicians will not find it unwelcome if I return to this most important question and attempt to establish another proof, no less rigorous, from entirely different principles. That earlier proof depends, at least in part, on geometric considerations; the one I now undertake to set out, by contrast, will rest on purely analytic principles. In the work cited, I reviewed the more notable analytic methods by which other mathematicians had tried to prove our theorem up to that time, and gave a detailed account of the defects they suffer from. The most serious and truly fundamental of these is common to all those attempts, as well as to the more recent ones that have come to my attention; yet even then I declared that it seemed by no means unavoidable in an analytic proof. Let the experts now judge whether these further efforts have fully redeemed the pledge I gave at that time.

\SecondArticle{2} Some preliminary investigations will precede the main discussion, both so that nothing may seem to be lacking and because their treatment may perhaps shed some fresh light even on matters that others have already\SourceLeaf{041}
 touched upon. We shall first consider the greatest common divisor of two polynomials in one indeterminate. It should be stated at the outset that we are always speaking here only of polynomials: if a product is formed from two of them, each is called a \textit{divisor} of that product. The \textit{degree} of a divisor is determined by the exponent of the highest power of the indeterminate it contains, without any regard at all to the numerical coefficients. We can deal with the remaining matters concerning common divisors of polynomials more briefly, since they are entirely analogous to the corresponding properties of common divisors of numbers.

Given two polynomials $Y,Y^{\prime}$ in the indeterminate $x$, of which the former has a higher degree than the latter, or at least not a lower one, we shall form the following equations:
\[
\begin{gathered} Y=qY^{\prime}+Y^{\prime\prime}\\ Y^{\prime}=q^{\prime}Y^{\prime\prime}+Y^{\prime\prime\prime}\\ Y^{\prime\prime}=q^{\prime\prime}Y^{\prime\prime\prime}+Y^{\prime\prime\prime\prime}\\ \text{etc., up to}\\ Y^{(\mu-1)}=q^{(\mu-1)}Y^{(\mu)}
\end{gathered}
\]
The rule is to divide $Y$ first by $Y^{\prime}$ in the usual way; then $Y^{\prime}$ by the remainder $Y^{\prime\prime}$ of the first division, which has lower degree than $Y^{\prime}$; then again the first remainder by the second, $Y^{\prime\prime\prime}$; and so on until a division without remainder is reached. That this must eventually happen follows from the continually decreasing degrees of the polynomials $Y^{\prime},Y^{\prime\prime},Y^{\prime\prime\prime}$ etc. There is hardly any need to point out that these functions, as well as the quotients $q,q^{\prime},q^{\prime\prime}$ etc., are \textit{polynomials} in $x$. With this established, it is clear that:

I. Going backwards from the last of these equations to the first, the polynomial $Y^{(\mu)}$ is seen to divide each of the preceding ones, and is therefore certainly a common divisor of the given polynomials $Y,Y^{\prime}$.

II. Going forwards from the first equation to the last, we see that every common divisor of the polynomials $Y,Y^{\prime}$ also divides each of the following ones, and hence the last, $Y^{(\mu)}$. Thus the polynomials $Y,Y^{\prime}$ cannot have any common divisor of higher degree than $Y^{(\mu)}$. Every common divisor of the same degree as $Y^{(\mu)}$ will stand to it in the ratio of a number to a number; hence it must itself be taken as the greatest common divisor.
\par
\SourceLeaf{042}
III. If $Y^{(\mu)}$ has degree 0, that is, is a number, no function of the indeterminate $x$ in the proper sense can divide $Y,Y^{\prime}$. In this case, therefore, these polynomials are said to have no common divisor.

\Needspace{18\baselineskip}IV. Take the equation immediately before the last one; then eliminate $Y^{(\mu-1)}$ from it with the aid of the equation immediately before that; then again eliminate $Y^{(\mu-2)}$ with the aid of the preceding equation, and so on. In this way we obtain
\[
\begin{aligned}
Y^{(\mu)}&=+kY^{(\mu-2)}-k^{\prime}Y^{(\mu-1)}\\
&=-k^{\prime}Y^{(\mu-3)}+k^{\prime\prime}Y^{(\mu-2)}\\
&=+k^{\prime\prime}Y^{(\mu-4)}-k^{\prime\prime\prime}Y^{(\mu-3)}\\
&=-k^{\prime\prime\prime}Y^{(\mu-5)}+k^{\prime\prime\prime\prime}Y^{(\mu-4)}\\
&\quad\text{etc.}
\end{aligned}
\]
if we suppose the polynomials $k,k^{\prime},k^{\prime\prime}$ etc. to be formed by the following rule:
\[
\begin{aligned}
k&=1\\
k^{\prime}&=q^{(\mu-2)}\\
k^{\prime\prime}&=q^{(\mu-3)}k^{\prime}+k\\
k^{\prime\prime\prime}&=q^{(\mu-4)}k^{\prime\prime}+k^{\prime}\\
k^{\prime\prime\prime\prime}&=q^{(\mu-5)}k^{\prime\prime\prime}+k^{\prime\prime}\\
&\quad\text{etc.}
\end{aligned}
\]
We shall therefore have
\[
\pm k^{(\mu-2)}Y\mp k^{(\mu-1)}Y^{\prime}=Y^{(\mu)}
\]
with the upper signs applying when $\mu$ is even and the lower when it is odd. Thus, when $Y$ and $Y^{\prime}$ have no common divisor, we can in this way find two polynomials $Z,Z^{\prime}$ in the indeterminate $x$ such that
\[
ZY+Z^{\prime}Y^{\prime}=1
\]
V. The converse of this proposition clearly holds as well: if the equation
\[
ZY+Z^{\prime}Y^{\prime}=1
\]
can be satisfied with $Z,Z^{\prime}$ polynomials in the indeterminate $x$, then $Y$ and $Y^{\prime}$ certainly cannot have a common divisor.

\SourceLeaf{043}
\Needspace{16\baselineskip}\SecondArticle{3}
The second preliminary investigation will concern the transformation of symmetric functions. Let $a,b,c$ etc. be indeterminate quantities, $m$ in number. Denote their sum by $\lambda^{\prime}$, the sum of their products in pairs by $\lambda^{\prime\prime}$, the sum of their products in threes by $\lambda^{\prime\prime\prime}$, etc., so that expanding the product
\[
(x-a)(x-b)(x-c)\, .\, .\, .\, .
\]
gives
\[
x^m-\lambda^{\prime}x^{m-1}+\lambda^{\prime\prime}x^{m-2}-\lambda^{\prime\prime\prime}x^{m-3}+\text{etc.}
\]
Thus $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. are symmetric functions of the indeterminates $a,b,c$ etc.: that is, functions in which these indeterminates occur in the same way, or more explicitly, functions unchanged by any permutation of these indeterminates among themselves. More generally, every polynomial in $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. (whether it contains only these indeterminates or also others independent of $a,b,c$ etc.) will clearly be a symmetric polynomial in the indeterminates $a,b,c$ etc.

\SecondArticle{4}
The converse theorem is somewhat less evident. Let $\rho$ be a symmetric function of the indeterminates $a,b,c$ etc.; it will thus consist of a certain number of terms of the form
\[
Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .
\]
where $\alpha,\beta,\gamma$ etc. denote nonnegative integers, and $M$ is a coefficient either fixed or at least independent of $a,b,c$ etc. (if the function $\rho$ happens to contain other indeterminates besides $a,b,c$ etc.). First we shall establish a definite ordering of these individual terms. For this purpose, we first arrange the indeterminates $a,b,c$ etc. in a definite order, which is itself entirely arbitrary: for example, with $a$ in the first place, $b$ in the second, $c$ in the third, etc. Then, of the two terms
\[
Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\quad\text{and}\quad Ma^{\alpha^{\prime}}b^{\beta^{\prime}}c^{\gamma^{\prime}}\, .\, .\, .\, .
\]
we shall place the former higher in the ordering than the latter if
\[
\begin{gathered}\text{or}\quad\alpha>\alpha^{\prime},\quad\text{or}\quad\alpha=\alpha^{\prime}\text{ and }\beta>\beta^{\prime},\\\text{or}\quad\alpha=\alpha^{\prime},\ \beta=\beta^{\prime}\text{ and }\gamma>\gamma^{\prime},\quad\text{or etc.}\end{gathered}
\]

\SourceLeaf{044}
that is, if the first nonvanishing one among the differences $\alpha-\alpha^{\prime},\beta-\beta^{\prime},\gamma-\gamma^{\prime}$ etc. is positive. Terms in the same place in this ordering therefore differ only in their coefficient $M$, and can be combined into one term. We shall accordingly suppose the individual terms of the function $\rho$ to occupy different places in the ordering.

Now observe that, if $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$ is the highest of all the terms of the function $\rho$ in this ordering, $\alpha$ must be greater than, or at least not less than, $\beta$. For if $\beta>\alpha$, the term $Ma^\beta b^\alpha c^\gamma\, .\, .\, .\, .\, .$, which the function $\rho$ must also contain since it is symmetric, would stand higher than $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$, contrary to the hypothesis. In the same way, $\beta$ will be greater than, or at least not less than, $\gamma$; further, $\gamma$ will not be less than the next exponent $\delta$, etc. Hence each of the differences $\alpha-\beta$, $\beta-\gamma,\gamma-\delta$ etc. is a nonnegative integer.

\Needspace{15\baselineskip}Secondly, consider a product formed from any number of polynomials in the indeterminates $a,b,c$ etc. Its highest term must be the product of the highest terms of those factors. It is equally clear that the highest terms of the functions $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. are respectively $a,ab,abc$ etc. It follows that the highest term arising from the product
\[
p=M{\lambda^{\prime}}^{\alpha-\beta}{\lambda^{\prime\prime}}^{\beta-\gamma}{\lambda^{\prime\prime\prime}}^{\gamma-\delta}\, .\, .\, .\, .\, .
\]
is $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$. Thus, on setting $\rho-p=\rho^{\prime}$, the highest term of the function $\rho^{\prime}$ will certainly stand lower in the ordering than the highest term of the function $\rho$. But $p$, and therefore also $\rho^{\prime}$, are clearly symmetric polynomials in $a,b,c$ etc. Treating $\rho^{\prime}$ in the same way as $\rho$ before it, we can therefore split it into $p^{\prime}+\rho^{\prime\prime}$, where $p^{\prime}$ is a product of powers of $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. multiplied by a coefficient either fixed or at least independent of $a,b,c$ etc., while $\rho^{\prime\prime}$ is a symmetric polynomial in $a,b,c$ etc. whose highest term stands lower in the ordering than the highest term of $\rho^{\prime}$. Continuing in the same way, $\rho$ will clearly at last be reduced to the form $p+p^{\prime}+p^{\prime\prime}+p^{\prime\prime\prime}$ etc., that is, transformed into a polynomial in $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc.

\SecondArticle{5}
We can also state the theorem proved in the preceding article as follows. Given any symmetric polynomial $\rho$ in the indeterminates $a,b,c$ etc., we can specify a polynomial in as many other indeterminates $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. which becomes
\SourceLeaf{045}
$\rho$ under the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. It is also easy to show that \textit{this can be done in only one way.} For suppose that two different functions of the indeterminates $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., namely $r$ and $r^{\prime}$, yield the same function of $a,b,c$ etc. after the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. Then $r-r^{\prime}$ will be a function of $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. which does not vanish in itself, but vanishes identically after those substitutions. We shall readily see that this is absurd if we consider that $r-r^{\prime}$ must consist of a certain number of parts of the form
\[
M{l^{\prime}}^\alpha{l^{\prime\prime}}^\beta{l^{\prime\prime\prime}}^\gamma\, .\, .\, .\, .\, .
\]
whose coefficients $M$ do not vanish and which all differ from one another in their exponents. \Needspace{8\baselineskip}The highest terms arising from these individual parts are therefore given by
\[
Ma^{\alpha+\beta+\gamma+\text{etc.}}b^{\beta+\gamma+\text{etc.}}c^{\gamma+\text{etc.}}\, .\, .\, .\, .\, .
\]
and must consequently occupy different places in the ordering, so that the highest term of all cannot possibly cancel.

The actual calculation for transformations of this kind could, moreover, be greatly shortened by various shortcuts. We do not dwell on them here, since the mere possibility of the transformation already suffices for our purpose.

\SecondArticle{6}
Consider the product of $m(m-1)$ factors
\[
\begin{aligned}
&(a-b)(a-c)(a-d)\, .\, .\, .\, .\, .\\
\times{}&(b-a)(b-c)(b-d)\, .\, .\, .\, .\, .\\
\times{}&(c-a)(c-b)(c-d)\, .\, .\, .\, .\, .\\
\times{}&(d-a)(d-b)(d-c)\, .\, .\, .\, .\, .\\
&\text{etc.}
\end{aligned}
\]
which we shall denote by $\pi$. Since it involves the indeterminates $a,b,c$ etc. symmetrically, we shall suppose it reduced to the form of a polynomial in $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. Let this polynomial become $p$ when $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. are substituted respectively for $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. With this established, we shall call $p$ the \textit{determinant} of the polynomial
\[
y=x^m-l^{\prime}x^{m-1}+l^{\prime\prime}x^{m-2}-l^{\prime\prime\prime}x^{m-3}+\text{etc.}
\]
\SourceLeaf{046}
Thus, for example, for $m=2$ we have
\[
p=-{l^{\prime}}^2+4l^{\prime\prime}
\]
Likewise, for $m=3$ we find
\[
p=-{l^{\prime}}^2{l^{\prime\prime}}^2+4{l^{\prime}}^3l^{\prime\prime\prime}+4{l^{\prime\prime}}^3-18l^{\prime}l^{\prime\prime}l^{\prime\prime\prime}+27{l^{\prime\prime\prime}}^2
\]
The determinant of the polynomial $y$ is therefore a polynomial in the coefficients $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. which, under the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc., becomes the product of all the differences between pairs of the quantities $a,b,c$ etc. In the case $m=1$, that is, when there is only one indeterminate $a$ and hence no differences at all, it will be convenient to take the number 1 itself as the determinant of the polynomial $y$.

\Needspace{8\baselineskip}In establishing the notion of the determinant, we had to regard the coefficients of the polynomial $y$ as indeterminate quantities. The determinant of a polynomial with fixed coefficients,
\[
Y=x^m-L^{\prime}x^{m-1}+L^{\prime\prime}x^{m-2}-L^{\prime\prime\prime}x^{m-3}+\text{etc.}
\]
will be a fixed number $P$, namely the value of the polynomial $p$ for $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime}$, $l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. Thus, if we suppose that $Y$ can be resolved into linear factors,
\[
Y=(x-A)(x-B)(x-C)\, .\, .\, .\, .\, .
\]
or that $Y$ arises from
\[
\upsilon=(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .
\]
by setting $a=A,b=B,c=C$ etc., so that the same substitutions turn $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. respectively into $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ etc., then $P$ will clearly equal the product of the factors
\[
\begin{aligned}
&(A-B)(A-C)(A-D)\, .\, .\, .\, .\, .\\
\times{}&(B-A)(B-C)(B-D)\, .\, .\, .\, .\, .\\
\times{}&(C-A)(C-B)(C-D)\, .\, .\, .\, .\, .\\
\times{}&(D-A)(D-B)(D-C)\, .\, .\, .\, .\, .\\
&\text{etc.}
\end{aligned}
\]
It follows that, if $P=0$, at least two of the quantities $A,B,C$ etc. must be equal; conversely, if it is not the case that $P=0$, all the quantities $A,B,C$ etc. must be unequal. We now observe that, on setting $\frac{\mathrm dY}{\mathrm dx}=Y^{\prime}$, or

\SourceLeaf{047}
\[
\begin{gathered}Y^{\prime}=mx^{m-1}-(m-1)L^{\prime}x^{m-2}+(m-2)L^{\prime\prime}x^{m-3}\\-(m-3)L^{\prime\prime\prime}x^{m-4}+\text{etc.}\end{gathered}
\]
we have
\[
\begin{aligned}
Y^{\prime}={}&(x-B)(x-C)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-C)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-B)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-B)(x-C)\, .\, .\, .\, .\, .\\
&+\text{etc.}
\end{aligned}
\]
\Needspace{16\baselineskip}Thus, if two of the quantities $A,B,C$ etc. are equal, for example $A=B$, then $Y^{\prime}$ will be divisible by $x-A$; in other words, $Y$ and $Y^{\prime}$ will have the common divisor $x-A$. Conversely, if $Y^{\prime}$ is supposed to have any common divisor with $Y$, then $Y^{\prime}$ must contain one of the linear factors $x-A,x-B,x-C$ etc., for example the first, $x-A$. This clearly cannot happen unless $A$ equals one of the remaining quantities $B,C,D$ etc. From all this we therefore obtain two \textsc{Theorems}:

I. \textit{If the determinant of the polynomial $Y$ is $=0$, then $Y$ certainly has a common divisor with $Y^{\prime}$; hence, if $Y$ and $Y^{\prime}$ have no common divisor, the determinant of the polynomial $Y$ cannot be $=0$.}

II. \textit{If the determinant of the polynomial $Y$ is not $=0$, then $Y$ and $Y^{\prime}$ certainly cannot have a common divisor; or, if $Y$ and $Y^{\prime}$ have a common divisor, the determinant of the polynomial $Y$ must necessarily be $=0$.}

\SecondArticle{7}
But it must be carefully noted that the whole force of this very simple proof rests on the supposition that the polynomial $Y$ can be resolved into linear factors. At this very point, where the general possibility of such a resolution is to be proved, that supposition would be nothing but begging the question. Yet not all those who have attempted analytic proofs of the main theorem have guarded against fallacies exactly like this. We have already pointed out the origin of this plausible illusion in the very statement of the inquiry: all of them investigated only the \textit{form} of the roots of equations, whereas they ought to have proved their \textit{existence}, which they rashly assumed. But enough has already been said in the paper cited above about this way of proceeding, which departs too far from rigour and clarity. We shall therefore now place the theorems of the preceding article,
\SourceLeaf{048}
at least one of which we cannot do without for our purpose, on a firmer foundation. We shall begin with the second, as the easier one.

\Needspace{18\baselineskip}\SecondArticle{8}
Denote by $\rho$ the function
\[
\begin{aligned}
&\frac{\pi(x-b)(x-c)(x-d)\, .\, .\, .\, .\, .}{(a-b)^2(a-c)^2(a-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-c)(x-d)\, .\, .\, .\, .\, .}{(b-a)^2(b-c)^2(b-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-b)(x-d)\, .\, .\, .\, .\, .}{(c-a)^2(c-b)^2(c-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .}{(d-a)^2(d-b)^2(d-c)^2\, .\, .\, .\, .\, .}\\
&+\text{etc.}
\end{aligned}
\]
which, since $\pi$ is divisible by each denominator, is a polynomial in the indeterminates $x,a,b,c$ etc. Further, set $\frac{\mathrm d\upsilon}{\mathrm dx}=\upsilon^{\prime}$, so that we have
\[
\begin{aligned}
\upsilon^{\prime}={}&(x-b)(x-c)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-c)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-b)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .\\
&+\text{etc.}
\end{aligned}
\]
For $x=a$ we clearly have $\rho\upsilon^{\prime}=\pi$. Hence we conclude that the polynomial $\pi-\rho\upsilon^{\prime}$ is identically divisible by $x-a$, and likewise by $x-b,x-c$ etc., as well as by their product $\upsilon$. Thus, setting
\[
\frac{\pi-\rho\upsilon^{\prime}}{\upsilon}=\sigma
\]
we obtain for $\sigma$ a polynomial in the indeterminates $x,a,b,c$ etc. which, like $\rho$, is symmetric with respect to the indeterminates $a,b,c$ etc. We can therefore find two polynomials $r,s$ in the indeterminates $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. which, under the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc., become $\rho,\sigma$ respectively. Following the analogy, let us denote the polynomial
\[
\begin{gathered}mx^{m-1}-(m-1)l^{\prime}x^{m-2}+(m-2)l^{\prime\prime}x^{m-3}\\-(m-3)l^{\prime\prime\prime}x^{m-4}+\text{etc.}\end{gathered}
\]
that is, the derivative $\frac{\mathrm dy}{\mathrm dx}$, by $y^{\prime}$, so that $y^{\prime}$ becomes $\upsilon^{\prime}$ under those same
\SourceLeaf{049}
substitutions. Then $p-sy-ry^{\prime}$ clearly becomes $\pi-\sigma\upsilon-\rho\upsilon^{\prime}$ under the same substitutions, that is, 0, and must therefore already vanish identically in itself (Article 5). We thus have the identity
\[
p=sy+ry^{\prime}
\]
Hence, if we suppose that substituting $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. gives $r=R,s=S$, we also have identically
\[
P=SY+RY^{\prime}
\]
Here $S,R$ are polynomials in $x$, while $P$ is a fixed quantity or number. It follows at once that $Y$ and $Y^{\prime}$ cannot have a common divisor unless $P=0$. This is precisely the second theorem of Article 6.

\SecondArticle{9}
We shall complete the proof of the first theorem by showing that, when $Y$ and $Y^{\prime}$ have no common divisor, $P=0$ certainly cannot hold. For this purpose, first suppose that two polynomials in the indeterminate $x$, namely $fx$ and $\varphi x$, have been found by the rules of Article 2, such that the identity
\[
fx\, .\,Y+\varphi x\, .\,Y^{\prime}=1
\]
holds. We write it here as
\[
fx\, .\,\upsilon+\varphi x\, .\,\upsilon^{\prime}=1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}
\]
or, since we have
\[
\begin{aligned}
\upsilon^{\prime}={}&(x-b)(x-c)(x-d)\, .\, .\, .\, .\\
&+(x-a)\, .\,\frac{\mathrm d[(x-b)(x-c)(x-d)\, .\, .\, .\, .]}{\mathrm dx}
\end{aligned}
\]
in the following form:
\[
\begin{aligned}
&\varphi x\, .\,(x-b)(x-c)(x-d)\, .\, .\, .\, .\\
&+\varphi x\, .\,(x-a)\, .\,\frac{\mathrm d[(x-b)(x-c)(x-d)\, .\, .\, .\, .]}{\mathrm dx}\\
&+fx\, .\,(x-a)(x-b)(x-c)(x-d)\, .\, .\, .\, .\\&=1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}
\end{aligned}
\]
For brevity, we shall denote
\[
fx\, .\,(y-Y)+\varphi x\, .\,\frac{\mathrm d(y-Y)}{\mathrm dx}
\]
\SourceLeaf{050}
which is a polynomial in the indeterminates $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc.,
\[
\text{by}\quad F(x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\]
Thus we have identically
\[
\begin{gathered}1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}\\=1+F(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\end{gathered}
\]
We shall therefore have the identities [1]
\[
\begin{aligned}
&\varphi a\, .\,(a-b)(a-c)(a-d)\, .\, .\, .\, .\\&=1+F(a,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&\varphi b\, .\,(b-a)(b-c)(b-d)\, .\, .\, .\, .\\&=1+F(b,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&\varphi c\, .\,(c-a)(c-b)(c-d)\, .\, .\, .\, .\\&=1+F(c,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&\text{etc.}
\end{aligned}
\]
Now suppose the product of all the expressions
\[
\begin{gathered}
1+F(a,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
1+F(b,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
1+F(c,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
which is a polynomial in the indeterminates $a,b,c$ etc., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., and is symmetric with respect to $a,b,c$ etc., to be represented by
\[
\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\]
Multiplying all the equations [1] then gives the new identity [2]
\[
\pi\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .=\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
Further, since the product $\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .$ involves the indeterminates $a,b,c$ etc. symmetrically, we can clearly find a polynomial in the indeterminates $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. which, under the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc., becomes $\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .$. Let $t$ be this polynomial. We then also have \mbox{identically [3]}
\[
pt=\psi(l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime})
\]
since these same substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc. turn this equation into the identity [2].

Now the very definition of the function $F$ gives the identity
\SourceLeaf{051}
\[
F(x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=0
\]
Hence we also have identically
\[
\begin{gathered}
1+F(a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1\\
1+F(b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1\\
1+F(c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1\\
\text{etc.}
\end{gathered}
\]
and therefore also identically
\[
\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1
\]
and thus identically [4]
\[
\psi(l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.},\ L^{\prime}.\,L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=1
\]
Combining equations [3] and [4], and substituting $l^{\prime}=L^{\prime}$, $l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc., we shall therefore have [5]
\[
PT=1
\]
where $T$ denotes the value of the polynomial $t$ corresponding to those substitutions. Since this value must be a finite quantity, $P$ certainly cannot be $=0$. Q. E. D.

\SecondArticle{10}
It is now clear from the preceding results that any polynomial $Y$ in one indeterminate $x$ whose determinant is $=0$ can be decomposed into factors none of which has determinant 0. For, once the greatest common divisor of the polynomials $Y$ and $\frac{\mathrm dY}{\mathrm dx}$ has been found, the former is resolved into two factors. If one of these factors\HistoricalNote{11} again has determinant 0, it will be resolved into two factors in the same way. We shall continue in this manner until $Y$ is finally resolved into factors none of which has determinant 0.

It is also easy to see that among these factors into which $Y$ is resolved, at
\SourceLeaf{052}
least one must have the following property: among the factors of the number expressing its degree, the number two occurs no more often than among the factors of the number $m$ expressing the degree of the polynomial $Y$. That is, if we set $m=k\, .\,2^\mu$, with $k$ denoting an odd number, then among the factors of the polynomial $Y$ there is at least one of degree $k^{\prime}\, .\,2^\nu$, where $k^{\prime}$ is also odd, and either $\nu=\mu$ or $\nu<\mu$. This assertion follows at once from the fact that $m$ is the sum of the numbers expressing the degrees of the individual factors of $Y$.

\SecondArticle{11}
Before proceeding further, we shall explain an expression whose introduction is of great use in all investigations of symmetric functions, and which will also be very convenient for us. Suppose $M$ is a function of some of the indeterminates $a,b,c$ etc., and let $\mu$ be the number of them entering the expression $M$, without regard to any other indeterminates that $M$ may also involve. Permuting those $\mu$ indeterminates in every possible way, both among themselves and with the remaining $m-\mu$ of $a,b,c$ etc., produces from $M$ other expressions similar to $M$. In all there are
\[
m(m-1)(m-2)(m-3)\, .\, .\, .\, .\, .\,(m-\mu+1)
\]
expressions, including $M$ itself; we shall call their collection simply the \textit{collection of all $M$.} It is then clear what is meant by the sum of all $M$, the product of all $M$, etc. Thus, for example, $\pi$ is called the product of all $a-b$, $\upsilon$ the product of all $x-a$, and $\upsilon^{\prime}$ the sum of all $\frac{\upsilon}{x-a}$, etc.

If $M$ is symmetric with respect to some of the $\mu$ indeterminates it contains, permutations of these among themselves do not change the function $M$. Thus every term occurs several times in the collection of all $M$: namely, $1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu$ times, if $\nu$ is the number of indeterminates with respect to which $M$ is symmetric. If $M$ is symmetric not only with respect to $\nu$ indeterminates, but also with respect to $\nu^{\prime}$ others, and again with respect to $\nu^{\prime\prime}$ others, etc., then $M$ remains unchanged whether two of the first $\nu$ indeterminates are interchanged, or two of the second $\nu^{\prime}$, or two of the third $\nu^{\prime\prime}$, etc. Thus
\[
1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu\, .\quad1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime}\, .\quad1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime\prime}\text{ etc.}
\]
\SourceLeaf{053}
permutations always give identical terms. If we retain only one of these identical terms each time, we therefore obtain in all
\[
\frac{m(m-1)(m-2)(m-3)\, .\, .\, .\, .\, .\,(m-\mu+1)}{1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu\, .\,1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime}\, .\,1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime\prime}\text{ etc.}}
\]
terms, whose collection we shall call the \textit{collection of all $M$ with repetitions excluded}, to distinguish it from the \textit{collection of all $M$ with repetitions included}. Unless an explicit qualification is given, we shall always understand repetitions to be included.

It is also easy to see that the sum of all $M$, or the product of all $M$, or more generally any symmetric function of all $M$, is always a symmetric function of the indeterminates $a,b,c$ etc., whether repetitions are included or excluded.

\SecondArticle{12}
With $u,x$ denoting indeterminates, consider now the product of all \mbox{$u-(a+b)x+ab$}, with repetitions excluded, and denote it by $\zeta$. Thus $\zeta$ is the product of the following \mbox{$\frac12m(m-1)$} factors:
\[
\begin{gathered}
u-(a+b)x+ab\\
u-(a+c)x+ac\\
u-(a+d)x+ad\\
\text{etc.}\\
u-(b+c)x+bc\\
u-(b+d)x+bd\\
\text{etc.}\\
u-(c+d)x+cd\\
\text{etc. etc.}
\end{gathered}
\]
Since this function involves the indeterminates $a,b,c$ etc. symmetrically, we can find a polynomial in the indeterminates $u,x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., to be denoted by $z$, which becomes $\zeta$ when $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. are substituted for the indeterminates $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. Finally, denote by $Z$ the function of the indeterminates $u,x$ alone into which $z$ passes when the indeterminates $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. are assigned the fixed values $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ etc.

These three functions $\zeta,z,Z$ can be regarded as polynomials of degree \mbox{$\frac12m(m-1)$} in the indeterminate $u$ with indeterminate coefficients. These
\SourceLeaf{054}
coefficients are
\[
\begin{aligned}
&\text{for }\zeta,\quad\text{functions of the indeterminates }x,a,b,c\text{ etc.}\\
&\text{for }z,\quad\text{functions of the indeterminates }x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.}\\
&\text{for }Z,\quad\text{functions only of the indeterminate }x.
\end{aligned}
\]
The individual coefficients of $z$ become those of $\zeta$ under the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc., and those of $Z$ under the substitutions $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. What we have just said about the coefficients also holds for the determinants of the functions $\zeta,z,Z$. We shall now examine these more closely, with the aim of proving the following

\textsc{Theorem.} \textit{Whenever $P=0$ does not hold, the determinant of the function $Z$ certainly cannot be identically $=0$.}

\Needspace{20\baselineskip}\SecondArticle{13}
The proof of this theorem would indeed be very easy if we were allowed to suppose that $Y$ could be resolved into linear factors
\[
(x-A)(x-B)(x-C)(x-D)\, .\, .\, .\, .\, .
\]
For it would then also be certain that $Z$ is the product of all $u-(A+B)x+AB$, and that the determinant of the function $Z$ is the product of the differences between pairs of the quantities
\[
\begin{gathered}
(A+B)x-AB\\
(A+C)x-AC\\
(A+D)x-AD\\
\text{etc.}\\
(B+C)x-BC\\
(B+D)x-BD\\
\text{etc.}\\
(C+D)x-CD\\
\text{etc. etc}
\end{gathered}
\]
But this product cannot vanish identically unless one of its factors itself becomes identically $=0$. This would imply that two of the quantities $A,B,C$ etc. are equal, and thus that the determinant $P$ of the polynomial $Y$ becomes $=0$, contrary to the hypothesis.

\SourceLeaf{055}
Setting aside this argument, which clearly starts by begging the question just as in Article 6, we now proceed directly to give a sound proof of the theorem of Article 12.

\SecondArticle{14}
The determinant of the function $\zeta$ will be the product of all the differences between pairs of $(a+b)x-ab$. The number of these differences is
\[
\frac12m(m-1)(\tfrac12m(m-1)-1)=\frac14(m+1)m(m-1)(m-2)
\]
This number therefore gives the degree of the determinant of the function $\zeta$ with respect to the indeterminate $x$. The determinant of the function $z$ will have the same degree. The determinant of the function $Z$, however, may have a lower degree, whenever some coefficients, starting from the highest power of $x$, vanish. Our task is now to prove that \textit{all} the coefficients in the determinant of the function $Z$ certainly cannot vanish.

On examining more closely the differences whose product is the determinant of the function $\zeta$, we find that some of them---the differences between pairs of $(a+b)x-ab$ having an element in common---give
\[
\text{the product of all}\quad(a-b)(x-c)
\]
while the remaining ones---the differences between pairs of $(a+b)x-ab$ whose elements are distinct---give
\[
\text{the product of all}\quad(a+b-c-d)x-ab+cd,\quad\text{with repetitions excluded.}
\]
The first product clearly contains each factor $a-b$ exactly $m-2$ times, and each factor $x-c$ exactly $(m-1)(m-2)$ times. We therefore readily conclude that this product is
\[
=\pi^{m-2}\upsilon^{(m-1)(m-2)}
\]
If we denote the second product by $\rho$, the determinant of the function $\zeta$ is thus
\[
=\pi^{m-2}\upsilon^{(m-1)(m-2)}\rho
\]
Further, let $r$ denote the function of the indeterminates $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc. which becomes $\rho$ under the substitutions $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ etc., and let $R$ denote
\SourceLeaf{056}
the function of $x$ alone into which $r$ passes under the substitutions $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime}$, $l^{\prime\prime\prime}=L^{\prime\prime\prime}$ etc. It is then clear that the determinant of the function $z$ is
\[
=p^{m-2}y^{(m-1)(m-2)}r
\]
and that the determinant of the function $Z$ is
\[
=P^{m-2}Y^{(m-1)(m-2)}R
\]
Since, by hypothesis, $P$ is not $=0$, it now remains to prove that $R$ certainly cannot vanish identically.

\SecondArticle{15}
For this purpose we shall introduce one more indeterminate $w$ and consider the product of all
\[
(a+b-c-d)w+(a-c)(a-d)
\]
with repetitions excluded. Since it involves $a,b,c$ etc. symmetrically, it can be represented as a polynomial in the indeterminates $w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc. We shall denote this function by $f(w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})$. The number of the factors $(a+b-c-d)w+(a-c)(a-d)$ is
\[
=\frac12m(m-1)(m-2)(m-3)
\]
from which we readily conclude that
\[
f(0,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})=\pi^{(m-2)(m-3)}
\]
and hence also
\[
f(0,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})=p^{(m-2)(m-3)}
\]
as well as
\[
f(0,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=P^{(m-2)(m-3)}
\]
In general, the polynomial $f(w,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.})$ will have degree
\[
\frac12m(m-1)(m-2)(m-3)
\]
but in special cases it may have a lower degree, if some coefficients, starting from the highest power of $w$, happen to vanish. It is impossible, however, for the entire function to be identically $=0$, since
\SourceLeaf{057}
the equation just found shows that at least its last term does not vanish. Suppose that the highest term of the polynomial $f(w,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.})$ having a nonvanishing coefficient is $Nw^\nu$. If we substitute $w=x-a$, then $f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ is clearly a polynomial in the indeterminates $x,a$, or, equivalently, a polynomial in $x$ with coefficients depending on the indeterminate $a$. Its highest term is nevertheless $Nx^\nu$, and thus has a fixed coefficient, independent of $a$, which is not $=0$. Likewise, $f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.}),f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ are polynomials in the indeterminate $x$, each with highest term $Nx^\nu$, while the coefficients of the following terms depend respectively on $b,c$ etc. Hence the product of the $m$ factors
\[
\begin{gathered}
f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
is a polynomial in $x$ whose highest term is $N^mx^{m\nu}$, while the coefficients of the following terms depend on the indeterminates $a,b,c$ etc.

Next consider the product of these $m$ factors:
\[
\begin{gathered}
f(x-a,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
f(x-b,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
f(x-c,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
As a function of the indeterminates $x,a,b,c$ etc., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., symmetric with respect to $a,b,c$ etc., it can be represented as a function of the indeterminates $x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ etc., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ etc., which we shall denote by
\[
\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\]
Thus
\[
\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
is the product of the factors
\[
\begin{gathered}
f(x-a,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
f(x-b,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
f(x-c,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
\SourceLeaf{058}
and is therefore identically divisible by $\rho$, since it is easy to see that every factor of $\rho$ occurs in one of those factors. We therefore set
\[
\begin{aligned}
&\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})\\
&=\rho\psi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
where the symbol $\psi$ represents a polynomial. It follows readily that we also have identically
\[
\begin{aligned}
&\varphi(x,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.},\allowbreak \ L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.})\\
&=R\psi(x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
But we have proved above that the product of the factors
\[
\begin{gathered}
f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
\text{etc.}
\end{gathered}
\]
which is $=\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$, has highest term $N^mx^{m\nu}$. The function $\varphi(x,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ etc.},\allowbreak $
$L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})$ therefore has the same highest term, and is certainly not identically $=0$. Hence $R$ cannot be identically $=0$ either, and neither can the determinant of the function $Z$. Q. E. D.

\Needspace{20\baselineskip}\SecondArticle{16}
\textsc{Theorem.} \textit{Let $\varphi(u,x)$}\HistoricalNote{12}\textit{ denote a product of any number of factors in which the indeterminates $u,x$ enter only linearly, that is, factors of the form}
\[
\begin{gathered}
\alpha+\beta u+\gamma x\\
\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x\\
\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x\\
\text{etc.}
\end{gathered}
\]
\textit{and let $w$ be another indeterminate. Then the function}
\[
\varphi(u+w\, .\,\tfrac{\mathrm d\varphi(u,x)}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm d\varphi(u,x)}{\mathrm du})=\Omega
\]
\textit{is identically divisible by $\varphi(u,x)$.}

\SourceLeaf{059}
\textit{Proof.} Setting
\[
\begin{aligned}
\varphi(u,x)&=(\alpha+\beta u+\gamma x)Q\\
&=(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)Q^{\prime}\\
&=(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)Q^{\prime\prime}\\
&\quad\text{etc.}
\end{aligned}
\]
we obtain for $Q,Q^{\prime},Q^{\prime\prime}$ etc. polynomials in the indeterminates $u,\allowbreak x,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \alpha^{\prime},\allowbreak \beta^{\prime},\allowbreak \gamma^{\prime}$, $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}$ etc., and
\[
\begin{aligned}
\frac{\mathrm d\varphi(u,x)}{\mathrm dx}&=\gamma Q+(\alpha+\beta u+\gamma x)\, .\,\frac{\mathrm dQ}{\mathrm dx}\\
&=\gamma^{\prime}Q^{\prime}+(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm dx}\\
&=\gamma^{\prime\prime}Q^{\prime\prime}+(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm dx}\\
&\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm d\varphi(u,x)}{\mathrm du}&=\beta Q+(\alpha+\beta u+\gamma x)\, .\,\frac{\mathrm dQ}{\mathrm du}\\
&=\beta^{\prime}Q^{\prime}+(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm du}\\
&=\beta^{\prime\prime}Q^{\prime\prime}+(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm du}\\
&\quad\text{etc.}
\end{aligned}
\]
When these values are substituted in the factors whose product is $\Omega$, namely in
\[
\begin{gathered}
\alpha+\beta u+\gamma x+\beta w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x+\beta^{\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma^{\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x+\beta^{\prime\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\text{etc., respectively}
\end{gathered}
\]
these take the following values:
\[
\begin{gathered}
(\alpha+\beta u+\gamma x)(1+\beta w\, .\,\tfrac{\mathrm dQ}{\mathrm dx}-\gamma w\, .\,\tfrac{\mathrm dQ}{\mathrm du})\\
(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)(1+\beta^{\prime}w\, .\,\tfrac{\mathrm dQ^{\prime}}{\mathrm dx}-\gamma^{\prime}w\, .\,\tfrac{\mathrm dQ^{\prime}}{\mathrm du})\\
(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)(1+\beta^{\prime\prime}w\, .\,\tfrac{\mathrm dQ^{\prime\prime}}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\tfrac{\mathrm dQ^{\prime\prime}}{\mathrm du})\\
\text{etc.}
\end{gathered}
\]
\SourceLeaf{060}
Thus $\Omega$ is the product of $\varphi(u,x)$ and the factors
\[
\begin{gathered}
1+\beta w\, .\,\frac{\mathrm dQ}{\mathrm dx}-\gamma w\, .\,\frac{\mathrm dQ}{\mathrm du}\\
1+\beta^{\prime}w\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm dx}-\gamma^{\prime}w\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm du}\\
1+\beta^{\prime\prime}w\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm du}
\end{gathered}
\]
etc., that is, of $\varphi(u,x)$ and a polynomial in the indeterminates $u,x,w,\alpha,\beta,\gamma$, $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}$ etc. Q. E. D.

\SecondArticle{17}
The theorem of the preceding article clearly applies to the function $\zeta$, which we shall now represent by
\[
f(u,x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
so that
\[
f(u+w\, .\,\tfrac{\mathrm d\zeta}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm d\zeta}{\mathrm du},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
is identically divisible by $\zeta$. The quotient is a polynomial in the indeterminates $u,x,w,a,b,c$ etc., symmetric with respect to $a,b,c$ etc.; we shall represent it by
\[
\psi(u,x,w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})
\]
We conclude that we also have identically
\[
\begin{aligned}
&f(u+w\, .\,\tfrac{\mathrm dz}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dz}{\mathrm du},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})\\
&=z\psi(u,x,w,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
and likewise
\[
\begin{aligned}
&f(u+w\, .\,\tfrac{\mathrm dZ}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dZ}{\mathrm du},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})\\
&=Z\psi(u,x,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
Thus, if we represent the function $Z$ simply by $F(u,x)$, so that
\[
f(u,x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})=F(u,x)
\]
holds, we have identically
\[
\begin{aligned}
&F(u+w\, .\,\tfrac{\mathrm dZ}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dZ}{\mathrm du})\\
&=Z\psi(u,x,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]

\SourceLeaf{061}
\SecondArticle{18}
Suppose, then, that fixed values of $u,x$, namely $u=U,x=X$, give
\[
\frac{\mathrm dZ}{\mathrm dx}=X^{\prime},\quad\frac{\mathrm dZ}{\mathrm du}=U^{\prime}
\]
We have identically
\[
\begin{aligned}
&F(U+wX^{\prime},\ X-wU^{\prime})\\
&=F(U,X)\, .\,\psi(U,X,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
Whenever $U^{\prime}$ does not vanish, we may set
\[
w=\frac{X-x}{U^{\prime}}
\]
which gives
\[
\begin{aligned}
&F(U+\tfrac{XX^{\prime}}{U^{\prime}}-\tfrac{X^{\prime}x}{U^{\prime}},\ x)\\
&=F(U,X)\, .\,\psi(U,X,\tfrac{X-x}{U^{\prime}},L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\end{aligned}
\]
This can also be stated as follows:

If in the function $Z$ we set $u=U+\frac{XX^{\prime}}{U^{\prime}}-\frac{X^{\prime}x}{U^{\prime}}$, it becomes
\[
F(U,X)\, .\,\psi(U,X,\tfrac{X-x}{U^{\prime}},L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})
\]

\SecondArticle{19}
In the case where $P=0$ does not hold, the determinant of the function $Z$ is a function of the indeterminate $x$ that does not vanish in itself. The number of fixed values of $x$ for which this determinant can take the value 0 is therefore clearly finite. Thus infinitely many fixed values of $x$ can be specified which give this determinant a value different from 0. Let $X$ be such a value of $x$, which we may also suppose to be \textit{real}. The determinant of the function $F(u,X)$ is then not $=0$. By Theorem II of Article 6, the functions
\[
F(u,X)\quad\text{and}\quad\frac{\mathrm dF(u,X)}{\mathrm du}
\]
can therefore have no common divisor. Suppose further that there is a fixed value of $u$, namely $U$, either real or imaginary, that is, of the form $g+h\BareRoot{-1}$, which makes $F(u,X)=0$, so that $F(U,X)=0$. Then $u-U$ is a factor of the polynomial $F(u,X)$, and the function $\frac{\mathrm dF(u,X)}{\mathrm du}$ is consequently certainly not divisible by $u-U$. Suppose this function,
\SourceLeaf{062}
$\frac{\mathrm dF(u,X)}{\mathrm du}$, takes the value $U^{\prime}$ when $u=U$ is set. It certainly cannot be the case that $U^{\prime}=0$. Now $U^{\prime}$ is clearly the value of the partial derivative $\frac{\mathrm dZ}{\mathrm du}$ for $u=U,x=X$. If we also denote by $X^{\prime}$ the value of the partial derivative $\frac{\mathrm dZ}{\mathrm dx}$ for the same values of $u,x$, the preceding article shows that the function $Z$ vanishes identically under the substitution
\[
u=U+\frac{XX^{\prime}}{U^{\prime}}-\frac{X^{\prime}x}{U^{\prime}}
\]
and is therefore identically divisible by the factor
\[
u+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})
\]
Hence, on setting $u=xx$, we see that $F(xx,x)$ is divisible by
\[
xx+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})
\]
and thus takes the value 0 when $x$ is taken to be a root of the equation
\[
xx+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})=0
\]
that is, when we set
\[
x=\frac{-X^{\prime}\pm\BareRoot{(4UU^{\prime}U^{\prime}+4XX^{\prime}U^{\prime}+X^{\prime}X^{\prime})}}{2U^{\prime}}
\]
These values are known to be either real or of the form $g+h\BareRoot{-1}$.

It is now easy to prove that the function $Y$ must also vanish for these same values of $x$. For $f(xx,x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ etc.})$ is clearly the product of all $(x-a)(x-b)$, with repetitions excluded, and thus is $=\upsilon^{m-1}$. It follows at once that
\[
\begin{aligned}
f(xx,x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ etc.})&=y^{m-1}\\
f(xx,x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ etc.})&=Y^{m-1}
\end{aligned}
\]
or $F(xx,x)=Y^{m-1}$, whose fixed value therefore cannot vanish unless the value of $Y$ vanishes at the same time.

\SecondArticle{20}
The preceding investigations have reduced the \textit{solution} of the equation $Y=0$, that is, the finding of a fixed value of $x$, either real or of the form $g+h\BareRoot{-1}$, which satisfies it, to the solution of the equation $F(u,X)=0$,
\SourceLeaf{063}
provided that the determinant of the function $Y$ is not $=0$. It should be observed that, if all the coefficients in $Y$, that is, the numbers $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ etc., are real quantities, all the coefficients in $F(u,X)$ are also real, provided that a real quantity is taken for $X$, as is allowed. The degree of the secondary equation $F(u,X)=0$ is given by the number $\frac12m(m-1)$. Whenever $m$ is an even number of the form $2^\mu k$, with $k$ denoting an undetermined odd number, the degree of the secondary equation is therefore given by a number of the form $2^{\mu-1}k$.

If the determinant of the function $Y$ becomes $=0$, Article 10 gives another polynomial $\mathfrak{Y}$ dividing it, whose determinant is not $=0$ and whose degree is given by a number of the form $2^\nu k$, with either $\nu<\mu$ or $\nu=\mu$. Every solution of the equation $\mathfrak{Y}=0$ also satisfies the equation $Y=0$. The solution of the equation $\mathfrak{Y}=0$ is again reduced to the solution of another equation whose degree is given by a number of the form $2^{\nu-1}k$.

We therefore conclude that, in general, the solution of any equation whose degree is an even number of the form $2^\mu k$ can be reduced to the solution of another equation whose degree is of the form $2^{\mu^{\prime}}k$, with $\mu^{\prime}<\mu$. Whenever this number is still even, that is, $\mu^{\prime}$ is not $=0$, the same method is applied again. We shall continue in this way until we reach an equation of odd degree. All its coefficients will be real if all the coefficients of the original equation were real. Such an equation of odd degree is known to have a solution, indeed a real root. Each of the preceding equations will therefore also have a solution, either through real roots or through roots of the form $g+h\BareRoot{-1}$.

It has thus been established that any polynomial $Y$ of the form $x^m-L^{\prime}x^{m-1}+L^{\prime\prime}x^{m-2}-$ etc., where $L^{\prime},L^{\prime\prime}$ etc. are fixed real quantities, contains a factor $x-A$, where $A$ is a quantity either real or of the form $g+h\BareRoot{-1}$. In the latter case it is easy to see that $Y$ also takes the value 0 under the substitution $x=g-h\BareRoot{-1}$, and is therefore divisible by $x-(g-h\BareRoot{-1})$, hence also by the product $xx-2gx+gg+hh$. Every polynomial $Y$ therefore certainly contains a real factor of the first or second degree. Since the same holds again for the quotient, $Y$ can clearly be resolved into real factors of the first or second degree. This was what the present paper set out to prove.
\begin{center}\rule{3cm}{0.3pt}\end{center}

\clearpage
\clearpage
\SourceLeaf{064}
\pdfbookmark[0]{Third Proof}{en-third-paper}\hypertarget{en-third-paper}{}\zlabel{en-third-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.25in}
{\large\bfseries THIRD PROOF}\par
\vspace{.35in}
{\Large\bfseries OF THE THEOREM\par
\medskip ON THE FACTORIZATION}\par
\vspace{.35in}
{\bfseries OF POLYNOMIALS}\par
\vspace{.35in}
{\large\bfseries INTO REAL FACTORS}\par
\vspace{.5in}
SUPPLEMENT TO THE PRECEDING PAPER\par
\vspace{.5in}
B Y\par
\vspace{.3in}
{\large CARL FRIEDRICH GAUSS}\par
\vspace{.4in}
PRESENTED TO THE ROYAL SOCIETY OF SCIENCES ON 30 JANUARY 1816.\par
\vspace{.65in}
\rule{.88\linewidth}{.3pt}\par
\medskip
{\small New Memoirs of the Royal Society of Sciences at Göttingen. Vol.~\textsc{iii}.\par}
\medskip
Göttingen \textsc{mdcccxvi}.\par
\medskip
\rule{.88\linewidth}{.3pt}
\end{center}
\clearpage

\fancyhead[L]{\small Third Proof}
\SourceLeaf{066}
\begin{center}
\textbf{THEOREM ON THE FACTORIZATION}\\[8pt]
\textbf{OF POLYNOMIALS}\\[8pt]
\textbf{INTO REAL FACTORS.}\\[8pt]
THIRD PROOF.\\[8pt]
SUPPLEMENT TO THE PRECEDING PAPER.\\[12pt]
\rule{3cm}{0.3pt}
\end{center}
After the preceding paper had already been printed, further reflection on the same subject led to a new proof of the theorem. Like the preceding proof, it is purely analytic, but it rests on entirely different principles and seems far preferable to it in simplicity. These few pages shall therefore be devoted to this \textit{third} proof.

\ThirdArticle{1}
Let the following function of the indeterminate $x$ be given:
\[
X=x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\text{etc.}+Lx+M
\]
where the coefficients $A,B,C$ etc. are fixed real quantities. Let $r,\varphi$ be other indeterminates, and put
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+Br^{m-2}\cos(m-2)\varphi\\
&\qquad+Cr^{m-3}\cos(m-3)\varphi+\text{etc.}+Lr\cos\varphi+M=t\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+Br^{m-2}\sin(m-2)\varphi\\
&\qquad+Cr^{m-3}\sin(m-3)\varphi+\text{etc.}+Lr\sin\varphi=u
\end{aligned}
\]
\SourceLeaf{067}
\[
\begin{aligned}
&mr^m\cos m\varphi+(m-1)Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+(m-2)Br^{m-2}\cos(m-2)\varphi\\
&\qquad+(m-3)Cr^{m-3}\cos(m-3)\varphi+\text{etc.}+Lr\cos\varphi=t^{\prime}\\
&mr^m\sin m\varphi+(m-1)Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+(m-2)Br^{m-2}\sin(m-2)\varphi\\
&\qquad+(m-3)Cr^{m-3}\sin(m-3)\varphi+\text{etc.}+Lr\sin\varphi=u^{\prime}\\[6pt]
&mmr^m\cos m\varphi+(m-1)^2Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+(m-2)^2Br^{m-2}\cos(m-2)\varphi\\
&\qquad+(m-3)^2Cr^{m-3}\cos(m-3)\varphi+\text{etc.}+Lr\cos\varphi=t^{\prime\prime}\\
&mmr^m\sin m\varphi+(m-1)^2Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+(m-2)^2Br^{m-2}\sin(m-2)\varphi\\
&\qquad+(m-3)^2Cr^{m-3}\sin(m-3)\varphi+\text{etc.}+Lr\sin\varphi=u^{\prime\prime}
\end{aligned}
\]
\[
\frac{(tt+uu)(tt^{\prime\prime}+uu^{\prime\prime})+(tu^{\prime}-ut^{\prime})^2-(tt^{\prime}+uu^{\prime})^2}{r(tt+uu)^2}=y
\]
The factor $r$ can evidently be cancelled from the denominator of the last formula, since $t^{\prime},u^{\prime},t^{\prime\prime},u^{\prime\prime}$ are divisible by it. Finally, let $R$ be a fixed positive quantity, arbitrary except that it must exceed the largest of the quantities
\[
mA\BareRoot{2},\quad\BareRoot{(mB\BareRoot{2})},\quad\BareRoot[3]{(mC\BareRoot{2})},\quad\BareRoot[4]{(mD\BareRoot{2})}\quad\text{etc.}
\]
disregarding the signs of the quantities $A,B,C$ etc., that is, replacing any negative quantities among them by positive ones. With these preparations, I assert that $tt^{\prime}+uu^{\prime}$ certainly takes a positive value when we put $r=R$, whatever (real) value is assigned to $\varphi$.

\textit{Proof.} Put
\[
\begin{aligned}
&R^m\cos45^{0}+AR^{m-1}\cos(45^{0}+\varphi)\\
&\qquad+BR^{m-2}\cos(45^{0}+2\varphi)\\
&\quad+CR^{m-3}\cos(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\cos(45^{0}+(m-1)\varphi)+M\cos(45^{0}+m\varphi)=T\\
&R^m\sin45^{0}+AR^{m-1}\sin(45^{0}+\varphi)\\
&\qquad+BR^{m-2}\sin(45^{0}+2\varphi)\\
&\quad+CR^{m-3}\sin(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\sin(45^{0}+(m-1)\varphi)+M\sin(45^{0}+m\varphi)=U\\
&mR^m\cos45^{0}+(m-1)AR^{m-1}\cos(45^{0}+\varphi)\\
&\qquad+(m-2)BR^{m-2}\cos(45^{0}+2\varphi)\\
&\quad+(m-3)CR^{m-3}\cos(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\cos(45^{0}+(m-1)\varphi)=T^{\prime}\\
&mR^m\sin45^{0}+(m-1)AR^{m-1}\sin(45^{0}+\varphi)\\
&\qquad+(m-2)BR^{m-2}\sin(45^{0}+2\varphi)\\
&\quad+(m-3)CR^{m-3}\sin(45^{0}+3\varphi)+\text{etc.}\\
&\qquad+LR\sin(45^{0}+(m-1)\varphi)=U^{\prime}
\end{aligned}
\]
It is evident that

I. $T$ is composed of the parts
\SourceLeaf{068}
\[
\begin{aligned}
&\frac{R^{m-1}}{m\BareRoot{2}}[R+mA\BareRoot{2}\, .\,\cos(45^{0}+\varphi)]\\
&+\frac{R^{m-2}}{m\BareRoot{2}}[RR+mB\BareRoot{2}\, .\,\cos(45^{0}+2\varphi)]\\
&+\frac{R^{m-3}}{m\BareRoot{2}}[R^3+mC\BareRoot{2}\, .\,\cos(45^{0}+3\varphi)]\\
&+\frac{R^{m-4}}{m\BareRoot{2}}[R^4+mD\BareRoot{2}\, .\,\cos(45^{0}+4\varphi)]\\
&+\text{etc.}
\end{aligned}
\]
each of which is readily seen to be positive for any fixed real value of $\varphi$. Hence $T$ necessarily takes a positive value. Similarly, it is proved that $U,T^{\prime},U^{\prime}$ are also positive, so that $TT^{\prime}+UU^{\prime}$ is necessarily a positive quantity as well.

II. For $r=R$, the functions $t,u,t^{\prime},u^{\prime}$ become, respectively,
\[
\begin{gathered}
T\cos(45^{0}+m\varphi)+U\sin(45^{0}+m\varphi)\\
T\sin(45^{0}+m\varphi)-U\cos(45^{0}+m\varphi)\\
T^{\prime}\cos(45^{0}+m\varphi)+U^{\prime}\sin(45^{0}+m\varphi)\\
T^{\prime}\sin(45^{0}+m\varphi)-U^{\prime}\cos(45^{0}+m\varphi)
\end{gathered}
\]
as is readily proved by expansion. Hence the value of the function $tt^{\prime}+uu^{\prime}$, for $r=R$, is found to be $=TT^{\prime}+UU^{\prime}$, and is therefore a positive quantity. Q. E. D.

The same formulas also show that the value of the function $tt+uu$, for $r=R$, is $TT+UU$, and is therefore positive. We conclude that for no value of $r$ greater than each of $mA\BareRoot{2},\BareRoot{(mB\BareRoot{2})},\BareRoot[3]{(mC\BareRoot{2})}$ etc. can $t=0,u=0$ hold simultaneously.

\ThirdArticle{2}
\textsc{Theorem.} \textit{Within the limits $r=0$ and $r=R$, and $\varphi=0$ and $\varphi=360^{0}$, there certainly exist values of the indeterminates $r,\varphi$ for which $t=0$ and $u=0$ hold simultaneously.}

\textit{Proof.} Suppose the theorem is false. Evidently, the value of $tt+uu$ must then be a positive quantity for all values of the indeterminates within the stated limits, and the value of $y$ must therefore always be finite. Consider the double integral
\[
\iint y\,\mathrm dr\,\mathrm d\varphi
\]
extended from $r=0$ to $r=R$, and from $\varphi=0$ to $\varphi=360^{0}$, which therefore takes a finite, fully determined value. This value, which
\SourceLeaf{069}
we shall denote by $\Omega$, must be the same whether we integrate first with respect to $\varphi$ and then with respect to $r$, or in the reverse order. But, treating $r$ as constant, we have the \textit{indefinite integral}
\[
\int y\,\mathrm d\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}
\]
as is readily confirmed by differentiation with respect to $\varphi$. No constant is to be added if we suppose the integral to begin at $\varphi=0$, since for $\varphi=0$ we have $\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}=0$. Thus, since $\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}$ evidently also vanishes for $\varphi=360^{0}$, the integral $\int y\,\mathrm d\varphi$ from $\varphi=0$ to $\varphi=360^{0}$ is $=0$, while $r$ remains indeterminate. It follows that $\Omega=0$.

\Needspace{20\baselineskip}
Likewise, treating $\varphi$ as constant, we have the indefinite integral
\[
\int y\,\mathrm dr=\frac{tt^{\prime}+uu^{\prime}}{tt+uu}
\]
as is just as readily confirmed by differentiation with respect to $r$. Here too no constant is to be added when the integral begins at $r=0$. Thus, by what was proved in the preceding article, the integral extended from $r=0$ to $r=R$ is $=\frac{TT^{\prime}+UU^{\prime}}{TT+UU}$, and so, by the theorem of that article, is always a positive quantity for every real value of $\varphi$. Hence $\Omega$ too, that is, the value of the integral
\[
\int\frac{TT^{\prime}+UU^{\prime}}{TT+UU}\,\mathrm d\varphi
\]
from $\varphi=0$ to $\varphi=360^{0}$, is necessarily a positive quantity\HistoricalNote{13}. This is absurd, since we previously found the same quantity to be $=0$. The supposition therefore cannot stand, and the truth of the theorem is established.

\ThirdArticle{3}
The function $X$ becomes $t+u\BareRoot{-1}$ under the substitution $x=r(\cos\varphi+\sin\varphi\, .\,\BareRoot{-1})$, and $t-u\BareRoot{-1}$ under the substitution $x=r(\cos\varphi-\sin\varphi\, .\,\BareRoot{-1})$. Thus, if for fixed values of $r,\varphi$, say $r=g,\varphi=G$, we have $t=0,u=0$ simultaneously (such values were proved to exist in the preceding article), $X$ takes the value 0 under each substitution
\SourceLeaf{070}
\[
x=g(\cos G+\sin G\, .\,\BareRoot{-1}),\quad x=g(\cos G-\sin G\, .\,\BareRoot{-1})
\]
and is therefore identically divisible by
\[
x-g(\cos G+\sin G\, .\,\BareRoot{-1}),\quad\text{and also by}\quad x-g(\cos G-\sin G\, .\,\BareRoot{-1})
\]
Whenever neither $\sin G=0$ nor $g=0$ holds, these divisors are unequal, and $X$ is therefore also divisible by their product
\[
xx-2g\cos G\, .\,x+gg
\]
But whenever either $\sin G=0$, and hence $\cos G=\pm1$, or $g=0$ holds, those factors are identical, namely $=x\mp g$. Thus the function $X$ certainly contains a real divisor of the second or first degree. Since the same conclusion applies again to the quotient, $X$ can be completely resolved into such factors. Q.~E.~D.

\Needspace{25\baselineskip}
\ThirdArticle{4}
Although we have already fully accomplished the task before us, it will not be superfluous to add a few further remarks on the reasoning of Article 2. From the supposition that $t$ and $u$ do not vanish simultaneously for any values of the indeterminates $r,\varphi$ within the limits stated there, we arrived at an unavoidable contradiction, from which we concluded that the supposition was false. This contradiction must therefore disappear if there really are values of $r,\varphi$ for which $t$ and $u$ simultaneously become $=0$. To clarify this further, we observe that for such values $tt+uu=0$, so that $y$ itself becomes infinite. We may therefore no longer treat the double integral $\iint y\,\mathrm dr\,\mathrm d\varphi$ as a quantity with a definite value. Generally speaking, if $\xi,\eta,\zeta$ denote indeterminate coordinates of points in space, the integral $\iint y\,\mathrm dr\,\mathrm d\varphi$ represents the volume of the solid contained between the five planes whose equations are
\[
\xi=0,\quad\eta=0,\quad\zeta=0,\quad\xi=R,\quad\eta=360^{0}
\]
and the surface whose equation is $\zeta=y$, taking as negative those parts in which the coordinates $\zeta$ are negative. But it is tacitly understood here that the sixth surface is \textit{continuous}. When this condition fails as $y$ becomes infinite, it may well happen that this concept has no meaning. In such a case there can be no question of summing the integral $\iint y\,\mathrm dr\,\mathrm d\varphi$, and it is therefore no wonder that analytic operations applied by blind calculation to empty concepts lead to absurdities.

\SourceLeaf{071}
The integration $\int y\,\mathrm d\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}$ is a true integration, that is, a summation, only insofar as $y$ is finite everywhere between the limits over which it extends; it is absurd if $y$ becomes infinite anywhere between those limits. If we evaluate an integral such as $\int\eta\,\mathrm d\xi$, which generally represents the area between the axis of abscissas and the curve whose ordinate is $=\eta$ for the abscissa $\xi$, by the usual rules, without regard to continuity, we very often become entangled in contradictions. For example, putting $\eta=\frac1{\xi\xi}$, analysis gives the integral $=C-\frac1\xi$, which correctly determines the area as long as the curve remains continuous. But continuity is interrupted at $\xi=0$, and if someone inappropriately asks for the magnitude of the area from a negative abscissa to a positive one, the formula will give the absurd answer that it is negative. We shall discuss more fully on another occasion what these and similar paradoxes of analysis mean.

\Needspace{22\baselineskip}
One more observation may be added here. When questions that may become absurd in certain cases are posed \textit{without restriction}, analysis very often provides for itself by making the answer partly indeterminate. Thus, for the value of the integral $\iint y\,\mathrm dr\,\mathrm d\varphi$ extended from $r=e$ to $r=f$, and from $\varphi=E$ to $\varphi=F$, if the value of $\frac ut$
\[
\begin{aligned}
&\text{for }r=e,\ \varphi=E\quad\text{is denoted by}\quad\theta\\
&\qquad r=e,\ \varphi=F\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime}\\
&\qquad r=f,\ \varphi=E\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime\prime}\\
&\qquad r=f,\ \varphi=F\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime\prime\prime}
\end{aligned}
\]
analytic operations readily give
\[
\mathrm{Arc.\ tang}\,\theta-\mathrm{Arc.\ tang}\,\theta^{\prime}-\mathrm{Arc.\ tang}\,\theta^{\prime\prime}+\mathrm{Arc.\ tang}\,\theta^{\prime\prime\prime}
\]
In fact, the integral can have a definite value only when $y$ always remains finite within the stated limits. This value is certainly contained in the formula given, but is not yet completely determined by it, since Arc. tang. is a multivalued function. It will be necessary to decide separately, by other considerations (which are not difficult), precisely which values of the function are to be used in a given case. On the other hand, whenever $y$ becomes infinite anywhere within the stated limits, the question of the value of the integral $\iint y\,\mathrm dr\,\mathrm d\varphi$ is absurd. If, despite this, you insist on forcing an answer from analysis, it will give now one answer, now another, according to the different methods; nevertheless, every one of these answers will be contained in the general formula given above.
\begin{center}\rule{3cm}{0.3pt}\end{center}

\clearpage
\clearpage
\selectlanguage{english}
\SourceLeaf{072}
\pdfbookmark[0]{Proof of an Algebraic Theorem}{en-fourth-paper}\hypertarget{en-fourth-paper}{}\zlabel{en-fourth-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{2cm}
{\Large\bfseries PROOF}\par
\vspace{1cm}
\textsc{Of an}\par
\vspace{1cm}
{\Large\bfseries ALGEBRAIC THEOREM.}\par
\vspace{3cm}
\rule{0.85\linewidth}{0.4pt}\par\medskip
Journal für die reine und ang. Mathematik edited by \textsc{Crelle}. Volume III.\par
\medskip Berlin 1828.\par\medskip
\rule{0.85\linewidth}{0.4pt}
\end{center}
\clearpage

\fancyhead[L]{\small Proof of an Algebraic Theorem}
\SourceLeaf{074}
\begin{center}
\textsc{Proof}\par\medskip
{\large\bfseries OF AN ALGEBRAIC THEOREM.}\par\medskip
\rule{0.28\linewidth}{0.4pt}
\end{center}
The subject of this paper is the theorem of \textsc{Cartes}, usually named after \textsc{Harriot}, concerning the relation between the number of positive and negative roots of an algebraic equation and the number of alternations and continuations in the signs of its coefficients. The proofs of this theorem attempted by various writers lack the clarity, brevity and comprehensive generality that one may rightly demand of so elementary a subject. A new treatment of it therefore seems not superfluous.

Let $X$ be a polynomial in $x$ of degree $m$, arranged in descending powers of $x$. We assume, without loss of generality, that its leading term is $x^m$ and that the constant term, which is independent of $x$, is not missing. Only the terms actually present are to be written down; any missing terms are therefore not to be inserted with coefficient $0$.

If the coefficients are not all positive, they will exhibit one or more changes of sign. Let $-Nx^n$ be the first negative term, $+Px^p$ the first positive term after it, $-Qx^q$ the first negative term after that, and so on. Thus $m,n,p,q$ etc. are decreasing integers, and $N,P,Q$ etc. are positive, and $X$ is represented as follows:
\[
X=x^m+\,+\, .\, .\,-Nx^n-\,-\, .\, .\,+Px^p+\,+\, .\, .\,-Qx^q-\text{etc.}
\]
\SourceLeaf{075}
Multiply $X$ by the linear factor $x-\alpha$, where $\alpha$ is assumed positive. It is easy to see that in the product $x^{n+1}$ has a negative coefficient, $x^{p+1}$ a positive one, $x^{q+1}$ a negative one, and so on, so that the product has the form
\[
X(x-\alpha)=x^{m+1}\ldots-N^{\prime}x^{n+1}\ldots
+P^{\prime}x^{p+1}\, .\, .\,-Q^{\prime}x^{q+1}\ldots
\]
where $N^{\prime},P^{\prime},Q^{\prime}$ etc. are positive. The signs between the displayed terms remain undetermined. But it is clear that from the leading term to the power $x^{n+1}$ there is at least one change of sign, to $x^{p+1}$ at least two, to $x^{q+1}$ at least three, and so on. If the last change of sign in $X$ occurs at the term $\pm Ux^u$, and the coefficient of $x^{u+1}$ in $X(x-\alpha)$ is denoted by $\pm U^{\prime}$, then $U^{\prime}$ is positive, and by the term $\pm U^{\prime}x^{u+1}$ at least as many changes of sign have occurred as there are in $X$. But the last term of $X(x-\alpha)$ has the sign $\mp$, so at least one further change of sign must have occurred by then. We conclude that $X(x-\alpha)$ has at least one more change of sign than $X$.

Now let $X$ be the product of all the linear factors corresponding to the negative and imaginary roots of an equation $y=0$. Thus, if $\alpha,\beta,\gamma$ etc. are the positive roots of the same equation,
\[
y=X(x-\alpha)(x-\beta)(x-\gamma)\ldots
\]
By the preceding proposition, $X(x-\alpha)$ has at least one more change of sign than $X$, $X(x-\alpha)(x-\beta)$ at least two more, $X(x-\alpha)(x-\beta)(x-\gamma)$ at least three more, and so on. Hence, even if $X$ has no change of sign at all, $y$ has at least as many changes of sign as there are positive roots. It is evident that when the equation has neither negative nor imaginary roots we must put $X=1$, and this conclusion remains valid.

Let $y$ become $y^{\prime}$ when the signs of the coefficients of the powers $x^{m-1}$, $x^{m-3}$, $x^{m-5}$ etc. are reversed. All the roots of the equation $y^{\prime}=0$ are then the opposites of the roots of $y=0$. Hence $y^{\prime}$ has at least as many changes of sign as the equation $y=0$ has negative roots.
\par
\SourceLeaf{076}
We therefore have the following theorem:

\emph{The equation $y=0$ cannot have more positive roots than there are changes of sign in $y$, or more negative roots than there are changes of sign in $y^{\prime}$.}

This formulation of the theorem seems the most suitable, since it combines the greatest simplicity with the most comprehensive generality, and all the forms of the theorem that hold only under special conditions follow from it of themselves.

To read the bound on the number of negative roots directly from the signs of the coefficients of $y$, we must distinguish \emph{direct} sign changes and sign continuations, between terms whose exponents of $x$ differ by one, from those \emph{interrupted} by missing terms. Evidently, every direct sign change in $y^{\prime}$, and every sign change interrupted by an even number of missing terms, corresponds to a sign continuation of the same kind in $y$, whereas a sign change in $y^{\prime}$ interrupted by an odd number of missing terms remains a sign change of the same kind in $y$. The second part of the theorem can therefore also be expressed as follows:

The number of negative roots of the equation $y=0$ cannot exceed the number of direct sign continuations and those interrupted by an even number of missing terms, added to the number of sign changes in $y$ interrupted by an odd number of missing terms.

If no term is missing from $y$, the number of negative roots does not exceed the number of sign continuations.

If $A$ denotes the number of direct sign changes, and $B$ the number of direct sign continuations in $y$, then, when no term is missing, $A+B=m$, the number of all the roots. Since these signs tell us only that the number of positive roots cannot exceed $A$, and the number of negative roots cannot exceed $B$, it remains undecided whether there are imaginary roots, or how many. But if we know from another source that the equation has no imaginary. roots, then $A$ must necessarily equal the number of positive roots, and $B$ the number of negative roots.

\Needspace{18\baselineskip}
The situation is different when terms are missing from $y$. To see clearly
\SourceLeaf{077}
what can be concluded from this about the imaginary roots, let $a$ denote the number of sign changes interrupted by an even number of missing terms, and $c$ the number interrupted by an odd number; let $b$ and $d$ denote, respectively, the numbers of sign continuations in $y$ interrupted by an even and an odd number of missing terms. It is easy to see that $m-A-B-a-b-c-d$ equals the total number of missing terms, which we shall denote by $e$. Now, by our theorem, the number of positive roots is at most $A+a+c$, and the number of negative roots at most $B+b+c$, so the number of all the real roots is at most
\[
A+B+a+b+2c=m+c-d-e
\]
Hence the number of imaginary roots must be at least $e-c+d$.

Thus, count all the missing terms, except that in each gap with an odd number of missing terms, count one fewer at a sign change and one more at a sign continuation. The number obtained cannot exceed the number of imaginary roots.
\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}

\clearpage
\clearpage
\SourceLeaf{078}
\pdfbookmark[0]{Contributions to the Theory of Algebraic Equations}{en-fifth-paper}\hypertarget{en-fifth-paper}{}\zlabel{en-fifth-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.45in}
{\Large\bfseries CONTRIBUTIONS TO THE THEORY\par}
\bigskip
OF\par
\bigskip
{\Large\bfseries ALGEBRAIC EQUATIONS\par}
\bigskip\bigskip
BY\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
Read at the meeting of the Royal Society of Sciences
on 16 July 1849.\par
\bigskip
\rule{0.6\linewidth}{0.4pt}\par
Memoirs of the Royal Society of Sciences at Göttingen.
Volume \textsc{iv}.\par
Göttingen, 1850.\par
\rule{0.6\linewidth}{0.4pt}
\end{center}
\clearpage

\fancyhead[L]{\small Contributions to the Theory}
\SourceLeaf{080}
\begin{center}
{\large\bfseries CONTRIBUTIONS TO THE THEORY\par}
\medskip
{\Large\bfseries OF ALGEBRAIC EQUATIONS.\par}
\medskip
\rule{0.18\linewidth}{0.4pt}
\end{center}

This memoir treats two different subjects concerning algebraic equations. First, I present the proof of the fundamental theorem of the theory of algebraic equations that I gave fifty years ago, in a modified form and with substantial additions. The second part is devoted to a special treatment of algebraic equations with three terms and contains methods for easily determining not only their real but also their imaginary roots.

\begin{center}
\rule{0.18\linewidth}{0.4pt}\par
\medskip
\textbf{FIRST DIVISION.}
\end{center}

The memoir published in 1799, \emph{A New Proof of the Theorem That Every Polynomial in One Variable Can Be Resolved into Real Factors of the First or Second Degree}, had two aims: first, to show that all the proofs previously attempted of this most important theorem of the theory of algebraic equations were insufficient and illusory, and second, to give a new, fully rigorous proof. There is no need to return to the first subject. I myself later followed the new proof given there with two others, and a fourth was first given by \textsc{Cauchy}. These four proofs \SourceLeaf{081}all rest on as many different foundations. They agree, however, in that each initially proves only the existence of \emph{one} factor of the function in question. This certainly does not detract from the rigour of the proofs. For it is clear that removing this one factor from the given function leaves a similar function of lower degree, to which the theorem can be applied again, and that repeating the procedure must ultimately give a complete factorization of the original function into factors of the specified kind. Nevertheless, every proof undoubtedly attains a higher degree of completeness if it can be shown to make the existence of all the factors directly evident. I already indicated in that memoir, Article 23, that the first proof does this, without developing the point further there. This shall now be supplied, and I take the opportunity to repeat the main points of the entire proof in a modified form that, I believe, offers greater clarity. As for the outward formulation of the theorem itself, the form used in 1799, that the function $x^n+Ax^{n-1}+Bx^{n-2}+\mathrm{etc.}$ can be resolved into real factors of the first or second degree, was chosen then because all use of imaginary quantities was to be avoided. Now that the concept of complex quantities is familiar to everyone, it seems more appropriate to abandon that form and state the theorem by saying that the function can be resolved into $n$ \emph{linear} factors. The constant parts of these factors need not be real quantities; any complex values must also be allowed for them. With this formulation the theorem itself gains in generality, since the restriction to real values need not be imposed on the coefficients $A,B$ etc. either; any values remain admissible for them.

\FifthArticle{1}
We therefore consider the function of the indeterminate $x$
\[
x^n+Ax^{n-1}+Bx^{n-2}+\mathrm{etc.}+Mx+N=X
\]
where $A,B\,.\,.\,.\,.\,M,N$ denote fixed real or imaginary coefficients.
\par
\SourceLeaf{082}
The relation between the roots of the equation $X=0$ and the linear factors of $X$ is known from elementary algebra. Namely, if the substitution $x=p$ satisfies that equation, then $x-p$ is a factor of $X$. If there are $n$ different ways of satisfying it, namely $x=p$, $x=p^{\prime}$, $x=p^{\prime\prime}$ etc., then the product $(x-p)$ $(x-p^{\prime})(x-p^{\prime\prime})\, .\, .\, .\, .$ is identical to $X$. Under special circumstances, however, a solution such as $x=p$ may also give the factor $(x-p)^2$, or $(x-p)^3$, or some higher power in $X$. In these cases the root $p$ is counted as occurring twice, three times, and so on.

Thus, if only a proof that the function $X$ certainly admits \textit{one} linear factor is required, it suffices to establish the existence of any root of the equation $X=0$. But if the complete factorization of the function into linear factors is to be proved all at once, it must be shown that the equation $X=0$ can be satisfied either by $n$ unequal values of $x$, or by a smaller number of unequal solutions, some of which have the characteristics of equal roots counted more than once, in such a way that counting all the unequal and equal roots gives the total $=n$.

\FifthArticle{2}
The entire domain of complex quantities, in which the values of $x$ satisfying the equation $X=0$ are to be sought, is an infinite domain of two dimensions. For if such a value is put in the form $x=t+iu$, where $i$ always denotes the imaginary unit $\surd{-1}$, all real values from $-\infty$ to $+\infty$ are admissible for $t$ and $u$. We must first delimit within this infinite domain a finite one outside which no root of the given equation $X=0$ can possibly lie. This can be done in more than one way; the following seems best suited to our purpose.

Instead of the form $t+iu$, use
\[
x=r(\cos\rho+i\sin\rho)
\]
To cover the entire infinite domain of complex quantities, $r$ must then range over all positive values from $0$ to $+\infty$, and $\rho$ from $0$ to $360^{0}$, or, what
\SourceLeaf{083}
is the same, from any initial value to a final value greater by $360^{0}$.

To obtain a bound for $r$ beyond which no value can correspond to a root of the equation $X=0$, I first put the coefficients of the individual terms of $X$ into a form similar to that of $x$, namely
\[
\begin{array}{l}
A=a(\cos\alpha+i\sin\alpha)\\
B=b(\cos\beta+i\sin\beta)\\
C=c(\cos\gamma+i\sin\gamma)\quad\mbox{etc.}
\end{array}
\]
Here $a,b,c$ are to denote fixed positive quantities, except that one or another of them may also be $=0$. I then consider the equation
\[
r^n-\surd2\,.(ar^{n-1}+br^{n-2}+cr^{n-3}+\mbox{etc.})=0
\]
which, as is readily seen, has a positive root, and indeed, by \textsc{Harriot}'s theorem, only one such root. Let $R$ be this root. It is then evident that for every positive value of $r$ greater than $R$, the value of
$r^n-\surd2\,.(ar^{n-1}+br^{n-2}+cr^{n-3}+\mbox{etc.})$
is positive, and the same also holds for the function
\[
nr^n-\surd2\,.((n-1)ar^{n-1}+(n-2)br^{n-2}+(n-3)cr^{n-3}+\mbox{etc.})
\]
since it exceeds $n$ times the first function by
\[
\surd2\,.(ar^{n-1}+2br^{n-2}+3cr^{n-3}+\mbox{etc.})
\]
and thus by a positive difference.

\FifthArticle{3}
I now assert that the quantity $R$ can serve as a bound for the values of $r$ of the kind required in the preceding article. The proposition is to be proved as follows.

\Needspace{10\baselineskip}In general I put $X=T+iU$, where $T$ and $U$ of course denote real quantities. In fact,
\[
\begin{array}{r@{}l}
T={}&r^n\cos n\rho+ar^{n-1}\cos((n-1)\rho+\alpha)+br^{n-2}\cos((n-2)\rho+\beta)\\
&{}+cr^{n-3}\cos((n-3)\rho+\gamma)+\mbox{etc.}
\end{array}
\]
\SourceLeaf{084}
\[
\begin{array}{r@{}l}
U={}&r^n\sin n\rho+ar^{n-1}\sin((n-1)\rho+\alpha)+br^{n-2}\sin((n-2)\rho+\beta)\\
&{}+cr^{n-3}\sin((n-3)\rho+\gamma)+\mbox{etc.}
\end{array}
\]
\Needspace{15\baselineskip}It is easy to see that when any positive value greater than $R$ is chosen for $r$, $T$ necessarily has the same sign as $\cos n\rho$ whenever the absolute value of this cosine is not less than $\surd\frac12$. For this it is enough to put $T$ into the form
\[
\begin{array}{r@{}l}
\pm T={}&\surd\frac12\,.r^n-ar^{n-1}-br^{n-2}-cr^{n-3}-\mbox{etc.}\\
&{}+[\pm\cos n\rho-\surd\frac12]r^n\\
&{}+[1\pm\cos((n-1)\rho+\alpha)]ar^{n-1}\\
&{}+[1\pm\cos((n-2)\rho+\beta)]br^{n-2}\\
&{}+[1\pm\cos((n-3)\rho+\gamma)]cr^{n-3}\\
&{}+\mbox{etc.}
\end{array}
\]
The upper signs are to apply when $\cos n\rho$ is positive, and the lower signs when it is negative. The first part of the expression on the right is positive by the proposition of the preceding article, while all the remaining parts are at least nonnegative. In much the same way, by writing $U$ in place of $T$ in the above formula and replacing cosines by sines throughout, it follows that under the same assumption about $r$, $U$ always has the same sign as $\sin n\rho$ whenever the absolute value of this sine is not less than $\surd\frac12$. Thus, in every case, at least one of the two quantities $T,U$ has a predetermined positive or negative sign. Consequently, for no value of $\rho$ can the function satisfy $X=0$. Q.~E.~D.

\Needspace{16\baselineskip}\FifthArticle{4}
To clarify further the behaviour of $T$ and $U$ with regard to their signs and changes of sign, for a fixed value of $r$ exceeding $R$, let $\rho$ run through all values between two limits differing by $360^{0}$. Instead of $0$ and $360^{0}$, however, taking for brevity
\[
\frac{45^{0}}{n}=\omega
\]
\SourceLeaf{085}
the limits $-\omega$ and $(8n-1)\omega$ are to be chosen. I divide the entire range into $4n$ equal parts, the first extending from $-\omega$ to $\omega$, the second from $\omega$ to $3\omega$, the third from $3\omega$ to $5\omega$, and so on. First the values of the derivatives $\frac{\mathrm{d}T}{\mathrm{d}\rho}$, $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ must also be considered. They are given by
\[
\begin{array}{rl}
\frac{\mathrm{d}T}{\mathrm{d}\rho}
&=-nr^n\sin n\rho-(n-1)ar^{n-1}\sin\bigl((n-1)\rho+\alpha\bigr)\\
&\qquad -(n-2)br^{n-2}\sin\bigl((n-2)\rho+\beta)\bigr)\\
&\qquad -(n-3)cr^{n-3}\sin\bigl((n-3)\rho+\gamma\bigr)-\mathrm{etc.}\\
\frac{\mathrm{d}U}{\mathrm{d}\rho}
&=nr^n\cos n\rho+(n-1)ar^{n-1}\cos\bigl((n-1)\rho+\alpha\bigr)\\
&\qquad +(n-2)br^{n-2}\cos\bigl((n-2)\rho+\beta)\bigr)\\
&\qquad +(n-3)cr^{n-3}\cos\bigl((n-3)\rho+\gamma\bigr)+\mathrm{etc.}
\end{array}
\]
\Needspace{6\baselineskip}By reasoning similar to that of the preceding article, and using the proposition at the end of Article 2, it is easy to see from these formulas that $\frac{\mathrm{d}T}{\mathrm{d}\rho}$ always has the opposite sign to $\sin n\rho$ whenever the absolute value of this sine is not less than $\surd\frac{1}{2}$, whereas $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ always has the same sign as $\cos n\rho$ whenever the absolute value of this cosine is not less than $\surd\frac{1}{2}$. The following conclusions result.

\Needspace{14\baselineskip}In the first interval, that is, from $\rho=-\omega$ to $\rho=+\omega$, $T$ is always positive, whereas $U$ is negative at the initial value and positive at the final value. It is therefore certainly $=0$ once in between, and \emph{only} once, since $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ is positive throughout the interval.

In the second interval, $U$ is always positive, while $T$ is positive at the beginning and negative at the end. In between, $T=0$ holds once, and only once, since $\frac{\mathrm{d}T}{\mathrm{d}\rho}$ is negative throughout the interval.

In the third interval, $T$ is always negative, while $U$ undergoes a change of sign, so that $U=0$ holds \emph{once}.

In the fourth interval, $U$ is always negative, and $T$ is $=0$ \emph{once}.

In the following intervals these relations repeat in the same order, so that the fifth corresponds to the first, the sixth to the second, and so on.

\FifthArticle{5}
From the order of the positive and negative values of $T$ and $U$ discussed in the preceding article, which holds for every value of $r$ greater than $R$\SourceLeaf{086}\HistoricalNote{14}, it can now be inferred that within the domain of smaller values of $r$ there must be certain crossings in these arrangements which contain the essence of the theorem we are to prove. I shall present the proof in a form drawn from the geometry of position, because this gives it the greatest clarity and simplicity. At bottom, however, the actual content of the whole argument belongs to a higher domain of the general abstract theory of magnitudes, independent of spatial considerations, whose subject is combinations of magnitudes connected through continuity. This domain has so far been little cultivated, and one cannot move within it without a language borrowed from spatial images.

\FifthArticle{6}
The entire domain of complex quantities is represented by an unbounded plane, in which each point whose coordinates relative to two mutually perpendicular axes are $t,u$ is regarded as corresponding to the complex quantity $x=t+iu$. If this complex quantity is put in the form $x=r(\cos\rho+i\sin\rho)$, then $r,\rho$ denote the polar coordinates of the corresponding point. The collection of all complex quantities for which $r$ has one fixed value is therefore represented by a circle whose radius is this value and whose centre is the origin of coordinates. I shall denote by $K$ that circle for which $r$ exceeds $R$ by a difference chosen at will, and by $(1),\,(2),\,(3)\,.\,.\,.\,.\,(2n)$ those points on it corresponding to the values of $\rho$ lying respectively between $\omega$ and $3\omega$, between $5\omega$ and $7\omega$, between $9\omega$ and $11\omega$, and so on, up to between $(8n-3)\omega$ and $(8n-1)\omega$, for which, by Article 4, $T=0$. Notice that $U$ will be positive at the points $(1),\,(3),\,(5)$, etc., and negative at the points $(2),\,(4),\,(6)$, etc.
\SourceLeaf{087}
\FifthArticle{7}
The collection of points in our plane for which $T$ is positive forms connected regions, as is evident on considering that, in a continuous passage from one point to another, $T$ changes continuously. Likewise, all the points for which $T$ is negative form connected regions. Between the regions of the first kind and those of the second lie points at which $T=0$; by the nature of the function $T$, these points cannot themselves form areas, but only lines bounding regions of the one kind on one side and regions of the other kind on the other.

The space outside $K$ contains $n$ regions of the first kind alternating with just as many of the second kind, each extending continuously to infinity from a portion of the circumference $K$. At the same time, it is clear that each of these regions continues beyond the circumference into the interior, and that the following cases can occur as regards its further shape.

1) The region in question, beginning at a portion of $K$, ends in isolation within the disk. Its peripheral boundary then consists of only two connected pieces, one of which is part of $K$, while the other lies within the circle. In the accompanying figure, which concerns an equation of the fifth degree and in which the signs of $T$ are written in the various regions, three of the regions with positive $T$ fall into this case. One has the boundary lines $10.1$ and $1.11.10$, the second has $4.5$ and $5.12.4$, and the third $6.7$ and $7.13.6$. There are two similar regions with negative $T$.

2) The region simply crosses the disk so as to form one connected region with another entering at a different place. The entire peripheral boundary will then consist of four pieces, two belonging to the circumference $K$ and the other two to the interior. In our figure this case occurs in the region bounded by $2.3;$ $3.0.8;\ 8.9;\ 9.11.2$.

3) The region branches once or several times within the circle, so as to form one connected region with two or more others entering at other places. Its entire peripheral \SourceLeaf{088}boundary will then consist of six, eight, or more pieces in an even number, belonging alternately to the circumference and to the interior. In our figure this occurs in a region whose boundary is formed by the six pieces $3.4;\ 4.12.5;\ 5.6;\ 6.13.7;\ 7.8;\ 8.0.3$, but in which $T$ is negative.

\FifthArticle{8}

A complete enumeration of all conceivable shapes of the regions entering the circle would require further modifications of the cases given. For example, if such a region divides into two branches which join again in the interior, this could be included in the first or second case of the preceding article, according as, after they join, the region ends in the interior or continues (without dividing again) to another place on the circumference. Its shape would be modified only by enclosing an island that does not belong to it. Moreover, it would not be difficult to prove rigorously that, owing to the special nature of the function $T$, modifications of this kind are \emph{not possible at all}. For our purpose, however, this is unnecessary, since only the succession of pieces of the \emph{outer} boundary of each region in question matters (that is, of those in which $T$ is positive).

We have already observed that the number of these pieces is always even (two in the first case of the preceding article, four in the second, six or more in the third), one belonging to the circumference $K$ and one to the interior, alternately. Further, it is clear that if this outer boundary is traversed always in the same direction, here chosen as that in which the numbers of the points of $K$ increase (thus, for example, in our figure, so that the region always lies to the right of the boundary), the initial and final points of a piece belonging to the circumference will be designated respectively by an even number and the odd number greater by one. Thus the initial and final points of every piece passing through the interior are always designated respectively by an odd and an even number.

It is therefore established that each of the $n$ lines which enter the interior at a point of $K$ designated by an odd number\SourceLeaf{089}, and on which $T=0$ everywhere, passes continuously through this space in a completely definite way\HistoricalNote{15}, until it emerges at another place designated by an even number. Now, as already observed above (at the end of Article 6), the value of $U$ is positive at its initial point and negative at its final point. By continuity of the change in value, $U=0$ must therefore hold at an intermediate point. This point then represents a root of the equation $X=0$; and since the number of such lines $=n$, $n$ roots of that equation always result in this way.

\FifthArticle{9}

If the lines in question pass through the circle without meeting one another, it is clear that the $n$ roots obtained in this way are necessarily distinct. Such an unobstructed passage occurs in our figure for the lines from $3$ to $8$, from $5$ to $4$, and from $7$ to $6$, to which belong the roots represented by the points $0,\ 12,\ 13$. If, however, two or more such lines have a point in common, it is not thereby necessary, but is nevertheless possible, that this point is also the one at which $U=0$. In that case two or more roots coincide in one, or, as is usually expressed, are equal to one another. In our figure the lines $1.10$ and $9.2$ meet at the point $11$, and at this point $U=0$ also holds. Thus, besides the three distinct roots already listed, the equation has two equal roots.

\FifthArticle{10}

It remains only to show that, if the point $P$ representing a root $=p$\SourceLeaf{090} lies on two or more lines $T=0$ at once, the square of $x-p$, or the higher power corresponding to the number of these concurrent lines, will be contained in $X$ as a factor. The proof rests on the following propositions.

Introduce another indeterminate quantity $z$ in place of $x$ by putting \mbox{$x=z+p$}. Let this substitution turn $X$ into $Z$, so that $Z$ is a function of $z$ of the same degree as $X$ in $x$, but without a constant term. Arrange it in ascending powers of $z$, and let its lowest nonvanishing term be
\[
=Kz^m\quad\mbox{and}\quad Z=Kz^m(1+\zeta)
\]
where $\zeta$ will have the form $Lz+L^{\prime}zz+L^{\prime\prime}z^3+\mbox{etc.}+\frac{1}{K}z^{n-m}$. Finally put
\[
z=s(\cos\psi+i\sin\psi)
\]

The real and imaginary parts of $z$ express the position of any indeterminate point of the plane as rectangular coordinates, and the quantities $s$, $\psi$ as polar coordinates, relative to the point $P$, in exactly the same way as the parts of $x$ and the quantities $r$, $\varphi$ designate the relative position with respect to the original origin. The combination of a fixed value of $s$ with all values of $\psi$ over a range of $360^{0}$ thus represents the points of a circumference with centre $P$ and radius $=s$.

If one now puts $K=k(\cos\kappa+i\sin\kappa)$, and consequently
\[
Kz^m=ks^m(\cos(m\psi+\kappa)+i\sin(m\psi+\kappa))
\]
then, for an infinitely small $s$, the quantity $\zeta$, which is of at least the same order as $s$, may be neglected beside $1$, and it is therefore permissible to put
\[
T=ks^m\cos(m\psi+\kappa)
\]
It follows that, as $\psi$ increases by $360^{0}$, the sign of $T$ is positive on $m$ pieces of the circumference and negative on just as many alternating with them; or that $T$ takes the value $=0$ at $2m$ points, namely for $\psi=\frac{1}{m}(\kappa-90^{0})$, $\frac{1}{m}(\kappa+90^{0})$, $\frac{1}{m}(\kappa+270^{0})$, etc. Thus a total of $2m$ lines on which $T=0$ issue from $P$\SourceLeaf{091}. Or, if they are joined in pairs so that each line at which, as $\psi$ increases, the sign passes from $-$ to $+$ is regarded, together with the next one at which the opposite transition occurs, as the boundary of a region with positive $T$, then in all $m$ such boundary lines meet at $P$.

On the other hand, it is clear that, just as $Z$ is identically divisible by $z^m$ and by no higher power of $z$, $X$ will contain the factor $(x-p)^m$, but no higher power of $x-p$. Thus, whenever $p$ denotes any root of the equation $X=0$, the exponent of the highest power of $x-p$ by which $X$ is divisible is equal to the number of boundary lines of regions with positive $T$ meeting \emph{at} $P$, or, what is the same, to the number of such regions meeting \emph{at} $P$.

Moreover, it is easy to give the proof a form entirely independent of any introduction of infinitely small quantities, and quite analogous to the chain of reasoning in Articles 3 and 4. Namely, one can establish a value of $s$ for which, as for every smaller value, the entire cycle of all values of $\psi$ presents the same alternating succession of $m$ pieces with positive $T$ and just as many with a negative value. The positive root of the equation
\[
0=m\surd\frac{1}{2}-(m+1)ls-(m+2)l^{\prime}ss-(m+3)l^{\prime\prime}s^3-\mbox{etc.}
\]
has this property. Here $l$, $l^{\prime}$, $l^{\prime\prime}$, etc. denote the positive square roots of the norms of the complex quantities $L$, $L^{\prime}$, $L^{\prime\prime}$, etc.; alternatively, put
\[
\begin{array}{rl}
L&=l\,(\cos\lambda+i\sin\lambda)\\
L^{\prime}&=l^{\prime}(\cos\lambda^{\prime}+i\sin\lambda^{\prime})\\
L^{\prime\prime}&=l^{\prime\prime}(\cos\lambda^{\prime\prime}+i\sin\lambda^{\prime\prime})\ \mbox{etc.}
\end{array}
\]
I believe, however, that I may pass over the very easy development of this proposition here.

Finally, it may be observed that the proof in the paper of 1799 required the consideration of \emph{two} systems of lines, one containing the lines where $T=0$, the other those where $U=0$, whereas in our present procedure the consideration of one system\SourceLeaf{092} has sufficed. For this I chose the system of boundary lines of the regions with positive $T$, but consideration of the boundary lines of the regions with positive (or negative) $U$ could have served the same purpose equally well.

\begin{center}\rule{0.16\linewidth}{0.4pt}\end{center}
\Needspace{8\baselineskip}
\begin{center}SECOND DIVISION.\end{center}

\FifthArticle{11}
Various methods can be used to determine numerically the roots of algebraic equations consisting of only three terms. Here these methods admit an elegance and convenience far beyond the laborious operations unavoidable for equations of a less simple form. Such methods therefore deserve a separate exposition, especially since equations of this form occur often enough.

This applies first to the expansion of the roots into infinite series. In fact, \textit{every} root of an equation with three terms, whether real or imaginary, can be expressed by a convergent series with a simple law of progression. For several reasons, however, I shall exclude \textit{this} mode of solution entirely from the present discussion. I only observe here that the rate of convergence depends on the relation between the coefficients: the closer this relation comes to that for which the equation has two equal roots, the slower the convergence; and in this limiting case itself it is slower than that of any decreasing geometric progression. However noteworthy these series may be from a general theoretical point of view, in practice one will always prefer the \textit{indirect} methods to be developed in the following articles, except when the series converge very rapidly.

\FifthArticle{12}
To find the \textit{real} roots I use my auxiliary table for logarithms of sums and differences, first printed in 1810, or, when greater accuracy is required than logarithms of five digits can give,\SourceLeaf{093} the similar but extended table of \textsc{Matthiessen}. I have already published a few special applications of this procedure: to the solution of quadratic equations, in the twentieth edition of \textsc{Vega}'s logarithmic handbook, published in 1840; and to the solution of the cubic equation used to determine the true anomaly in parabolic motion, in No. 474 of the Astronomische Nachrichten. In the latter place the general applicability of the procedure to all algebraic equations with three terms was also pointed out. Although the treatment of this entirely elementary subject presents no difficulty, the considerable variety of cases will make a clear division of them and a collection of rules ready for use welcome enough to justify a few pages.

Instead of these auxiliary logarithmic tables one can also use the ordinary tables of trigonometric logarithms. The former, however, are generally more convenient for the present purpose and give twice the accuracy of the latter. I would therefore restrict the use of trigonometric tables for this task to the rare case in which one wishes to exceed even the accuracy attainable with logarithms of seven digits, and can use for this purpose the well-known logarithms of ten digits in \textsc{Vlacq}'s or \textsc{Vega}'s Thesaurus. Moreover, when auxiliary logarithms are used, twice as many cases must be distinguished as when trigonometric logarithms are used. This must not be regarded as a disadvantage: once the complete general classification is available, it is easy to assign each particular case to its class, and the actual indirect task is much easier when the whole class has only half the extent. But for precisely this reason the general classification is shorter and more convenient to present for solution by trigonometric logarithms. I shall therefore give it first, since the classification for the other mode of solution then follows of itself.

\FifthArticle{13}
The method is applied directly only to determining the \textit{positive} roots of a given equation. The negative roots\SourceLeaf{094} are obtained by applying the same procedure to the equation resulting from the given one on introducing the quantity opposite to the original unknown.

I put the equation in the form
\[
x^{m+n}\pm e x^m\pm f=0
\]
where $m$, $n$, $e$, $f$ denote given \textit{positive} quantities. Depending on the combination of signs, this form actually comprises four different cases; but the first, in which the upper signs are chosen both times, is excluded, since the equation
\[
x^{m+n}+e x^m+f=0
\]
clearly cannot have a positive root. Moreover, it is permissible to assume that $m$ and $n$ (which are understood to be integers, although the applicability of the method itself is independent of this) have no common divisor, since every other case is easily reduced to this one. Finally, for brevity I shall write
\[
\frac{f^n}{e^{m+n}}=\lambda
\]

\Needspace{6\baselineskip}\begin{center}\textit{First Form.}\end{center}
\[
x^{m+n}+e x^m-f=0
\]
Introduce an angle $\theta$, always to be taken in the first quadrant, so that
\[
\frac{x^{m+n}}{f}=\sin\theta^2,\quad
\frac{e x^m}{f}=\cos\theta^2
\]
and hence (I)
\[
x^{m+n}=f\sin\theta^2,\quad
x^m=\frac{f\cos\theta^2}{e},\quad
x^n=e\mathrm{tang}\theta^2
\]
Eliminating $x$ gives the equation
\[
\lambda=\frac{\sin\theta^{2m}}{\cos\theta^{2m+2n}}
\]
from which $\theta$ must be determined. It is easy to see that the right-hand side of this equation, regarded as a function of an indeterminate quantity $\theta$, increases from $0$\SourceLeaf{095} to $\infty$ as $\theta$ passes through all values from $0$ to $90^{0}$, and that there is therefore one, and only one, value of $\theta$ satisfying the equation. Once it has been found, $x$ is obtained from one of the formulas I. Notice that $\theta=45^{0}$ when $\lambda=2^n$, and consequently $\theta$ is to be sought in the first octant when $\lambda$ is smaller, and in the second when $\lambda$ is greater than $2^n$.

\Needspace{6\baselineskip}\begin{center}\textit{Second Form.}\end{center}
\[
x^{m+n}-ex^m-f=0
\]
Here put
\[
fx^{-m-n}=\sin\theta^2,\quad ex^{-n}=\cos\theta^2
\]
or (I)
\[
x^{m+n}=\frac{f}{\sin\theta^2},\quad
x^n=\frac{e}{\cos\theta^2},\quad
x^m=\frac{f\mathrm{cotang}\theta^2}{e}
\]
Thus $\theta$ is to be determined from the equation
\[
\lambda=\frac{\sin\theta^{2n}}{\cos\theta^{2m+2n}}
\]
which can be done in one and only one way. The value of $x$ is then found from one of the equations I. The angle $\theta$ lies in the first or second octant according as $\lambda$ is smaller or greater than $2^m$.

\Needspace{6\baselineskip}\begin{center}\textit{Third Form.}\end{center}
\[
x^{m+n}-ex^m+f=0
\]
Here put
\[
\frac{x^n}{e}=\sin\theta^2,\quad
\frac{fx^{-m}}{e}=\cos\theta^2
\]
or (I)
\[
x^{m+n}=f\mathrm{tang}\theta^2,\quad
x^m=\frac{f}{e\cos\theta^2},\quad
x^n=e\sin\theta^2
\]
One of these formulas will serve to determine $x$ as soon as the value of $\theta$ has been found. This is obtained by solving the equation
\[
\lambda=\cos\theta^{2n}\sin\theta^{2m}
\]
Since the right-hand side of this equation, regarded as a function of an indeterminate quantity $\theta$, vanishes both for $\theta=0$ and for $\theta=90^{0}$, there must be a greatest value between them. Since the differential of the\SourceLeaf{096} logarithm of this function $=(2m\mathrm{cotg}\theta-2n\mathrm{tang}\theta)\,\mathrm{d}\theta$, the greatest value occurs for $\theta=\theta^*$, on putting $\surd\frac{m}{n}=\mathrm{tang}\theta^*$. The function therefore increases from $0$ to its greatest value, evidently
\[
=\frac{m^m n^n}{(m+n)^{m+n}}
\]
and then decreases to $0$, as $\theta$ increases from $0$ to $\theta^*$ and thence to $90^{0}$. Thus the maximum value is always greater than the value for $\theta=45^{0}$, that is, greater than $\frac{1}{2^{m+n}}$, except when $m=n$, in which case $\frac{1}{2^{m+n}}$ itself is the maximum value.

It follows that, according as $\lambda$ is greater than
\[
\frac{m^m n^n}{(m+n)^{m+n}}
\]
or smaller, the equation $\lambda=\cos\theta^{2n}\sin\theta^{2m}$ cannot be satisfied at all, or can be satisfied by two distinct values of $\theta$. In the former case the equation $x^{m+n}-ex^m+f=0$ has no (positive) root; in the latter it has two. In the special case where
\[
\lambda=\frac{m^m n^n}{(m+n)^{m+n}}
\]
the two solutions coincide and the equation has two equal roots, for which any of the three formulas may be used at will:
\[
x^{m+n}=\frac{fm}{n},\quad
x^m=\frac{f(m+n)}{en},\quad
x^n=\frac{em}{m+n}
\]

As for the octants in which the values of $\theta$ fall when two solutions actually exist, it is easy to see that, if $\lambda$ is greater than $\frac{1}{2^{m+n}}$, both values of $\theta$ lie in the same octant as $\theta^*$, namely in the first or second according as $m$ is smaller or greater than $n$. If, however, $\lambda$ is smaller than $\frac{1}{2^{m+n}}$, one value of $\theta$ is to be sought in the first octant and the other in the second. In the special case where $\lambda=\frac{1}{2^{m+n}}$, $45^{0}$ itself is one value of $\theta$, and the other lies in the same octant as $\theta^*$.

One may also note the consequence, easily obtained from this analysis of all three forms, that our equation (insofar as we assume that $m$ and $n$ have no common divisor) cannot have more than three real roots, as is also known on other grounds.
\SourceLeaf{097}

\FifthArticle{14}
The preceding rules can now easily be recast as rules for the use of auxiliary logarithms, since these $A=\log a$.
$B=\log b$, $C=\log c$, can be regarded as the logarithms of the squares of the tangents, cosecants and secants of angles increasing from $45^{0}$ to $90^{0}$, or, equivalently, as the logarithms of the squares of the cotangents,
secants and cosecants of angles decreasing from $45^{0}$ to $0$. Thus
\[
a=\mathrm{tang}\theta^2,\quad \frac{1}{b}=\sin\theta^2,\quad
\frac{1}{c}=\cos\theta^2
\]
for values of $\theta$ in the second octant, or
\[
\frac{1}{a}=\mathrm{tang}\theta^2,\quad
\frac{1}{c}=\sin\theta^2,\quad
\frac{1}{b}=\cos\theta^2
\]
for values of $\theta$ in the first octant.

I combine the complete rules in the following scheme, where, as above,
\[
\lambda=\frac{f^n}{e^{m+n}}
\]
is put.

\Needspace{6\baselineskip}\begin{center}\textit{First Form.}\end{center}
\[
x^{m+n}+ex^m-f=0
\]
\textit{First Case.} $\lambda>2^n$
\[
\lambda=a^{m+n}b^n=a^m c^n=\frac{c^{m+n}}{b^m}
\]
\[
x^{m+n}=\frac{f}{b},\quad x^m=\frac{f}{ec},\quad x^n=ea
\]
\textit{Second Case.} $\lambda<2^n$
\[
\lambda=\frac{b^n}{a^m}=\frac{c^n}{a^{m+n}}=\frac{b^{m+n}}{c^m}
\]
\[
x^{m+n}=\frac{f}{c},\quad x^m=\frac{f}{eb},\quad x^n=\frac{e}{a}
\]

\Needspace{6\baselineskip}\begin{center}\textit{Second Form.}\end{center}
\[
x^{m+n}-ex^m-f=0
\]
\textit{First Case.} $\lambda>2^m$
\SourceLeaf{098}
\[
\lambda=a^{m+n}b^m=a^nc^m=\frac{c^{m+n}}{b^n}
\]
\[
x^{m+n}=fb,\quad x^m=\frac{f}{ea},\quad x^n=ec
\]
\textit{Second Case.}\quad $\lambda<2^m$
\[
\lambda=\frac{b^m}{a^n}=\frac{c^m}{a^{m+n}}=\frac{b^{m+n}}{c^n}
\]
\[
x^{m+n}=fc,\quad x^m=\frac{fa}{e},\quad x^n=eb
\]
\Needspace{6\baselineskip}\begin{center}\textit{Third Form.}\end{center}
\[
x^{m+n}-ex^m+f=0
\]
\textit{First Case.}\quad $\frac{1}{\lambda}<\frac{(m+n)^{m+n}}{m^mn^n}$

No solution at all.

\textit{Second Case.}\quad $\frac{1}{\lambda}=\frac{(m+n)^{m+n}}{m^mn^n}$

Two equal roots, for whose determination one of the equations
\[
x^{m+n}=\frac{fm}{n},\quad x^m=\frac{f(m+n)}{en},\quad x^n=\frac{em}{m+n}
\]
is used.

\textit{Third Case.}\quad $\frac{1}{\lambda}$ greater than $\frac{(m+n)^{m+n}}{m^mn^n}$ but not greater than $2^{m+n}$, and at the same time
$m$ greater than $n$.

Two roots, for which
\[
\frac{1}{\lambda}=a^nb^{m+n}=\frac{c^{m+n}}{a^m}=b^mc^n
\]
\[
x^{m+n}=fa,\quad x^m=\frac{fc}{e},\quad x^n=\frac{e}{b}
\]
\textit{Fourth Case.}\quad The same bounds for $\frac{1}{\lambda}$ as in the third case, but $m$ smaller
than $n$.

Two roots, for which
\[
\frac{1}{\lambda}=a^mb^{m+n}=\frac{c^{m+n}}{a^n}=b^nc^m
\]
\[
x^{m+n}=\frac{f}{a},\quad x^m=\frac{fb}{e},\quad x^n=\frac{e}{c}
\]
\textit{Fifth Case.}\quad $\frac{1}{\lambda}$ greater than $2^{m+n}$.

Two roots, one determined by the formulas of the third case and
the other by those of the fourth.
\SourceLeaf{099}
It may also be noted that in the third case the value of $a$ corresponding to one root is smaller than $\frac{m}{n}$, while that corresponding to the other is greater than $\frac{m}{n}$; in the fourth case the two values of
$a$ stand in a similar relation to $\frac{n}{m}$.

\FifthArticle{15}
The following remarks on the use of these rules should be added.

To determine each root, two operations must be performed: first, derive from $\lambda$ the corresponding value of $a$ (and hence at the same time that of $b$ or $c$); then calculate from this the value of $x$. For each of these two operations there is a choice of three formulas; in most cases I prefer those listed first. In all these calculations one deals with the logarithms alone, and never with the quantities $\lambda$, $a$, $b$, $c$ themselves. The first operation is indirect and therefore generally involves several successive approximations. It will be convenient to begin with tables having fewer digits. \textsc{Matthiessen}'s table has seven decimal places, as is well known; mine has five; \textsc{Encke} and \textsc{Ursin} have had it printed with four digits. If, at the start of the work, one has no knowledge even of an initial rough approximation, it may be advantageous to have before one, on a separate small sheet, a still shorter extract from the tables with only three digits, for example:
\[
\begin{array}[t]{c|c|}
A&B\\\hline
0&0{,}301\\
0{,}1&0{,}254\\
0{,}2&0{,}212\\
0{,}3&0{,}176\\
0{,}4&0{,}146\\
0{,}5&0{,}119\\
0{,}6&0{,}097\\
0{,}7&0{,}079\\
0{,}8&0{,}064\\
0{,}9&0{,}051\\
1{,}0&0{,}041
\end{array}
\begin{array}[t]{c|c|}
A&B\\\hline
1{,}0&0{,}041\\
1{,}1&0{,}033\\
1{,}2&0{,}027\\
1{,}3&0{,}021\\
1{,}4&0{,}017\\
1{,}5&0{,}014\\
1{,}6&0{,}011\\
1{,}7&0{,}009\\
1{,}8&0{,}007\\
1{,}9&0{,}005\\
2{,}0&0{,}004
\end{array}
\begin{array}[t]{c|c}
A&B\\\hline
2{,}0&0{,}004\\
2{,}1&0{,}003\\
2{,}2&0{,}003\\
2{,}3&0{,}002\\
2{,}4&0{,}002\\
2{,}5&0{,}001\\
2{,}9&0{,}001\\
3{,}0&0{,}000
\end{array}
\]
\SourceLeaf{100}

\FifthArticle{16}
As an example, take the equation
\[
x^7+28x^4-480=0
\]
for which
\[
\lambda=\frac{6750}{823543},\quad \log\frac{1}{\lambda}=2{,}0863825
\]
The equation has the first form and hence \textit{one} positive root; since $\lambda$ is smaller than $8$, it belongs to the second case. The first operation consists in satisfying the equation $\log\frac{1}{\lambda}=4A-3B$, or, if the calculation is begun with three decimal places, the equation
\[
2{,}086=4A-3B
\]
Even a quick glance at the table above shows that $A$ is to be sought between $0{,}5$ and $0{,}6$. For
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Error}\\\hline
0{,}5&1{,}643&-0{,}443\\
0{,}6&2{,}109&+0{,}023
\end{array}
\]
which suggests the more accurate value $0{,}595$. A new calculation with the tables of five decimal places, thus putting $\log\frac{1}{\lambda}=2{,}08638$, gives
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Error}\\\hline
0{,}595&2{,}08501&-0{,}00137\\
0{,}596&2{,}08961&+0{,}00323
\end{array}
\]
from which the still more accurate value $0{,}5953$ is found. Finally, for seven decimal places,
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Error}\\\hline
0{,}5952&2{,}0859279&-0{,}0004546\\
0{,}5953&2{,}0863885&+0{,}0000060
\end{array}
\]
The value $A=0{,}5953$ therefore still requires the correction $-\frac{60}{4606}$ units in the fourth decimal place. I retain it in this form, since, if $x$ is to be determined by the first formula
\SourceLeaf{101}
\[
x^{7}=\frac{f}{c}
\]
all that is needed is to find the corresponding value of $C$. This is obtained by adding to the value listed beside $A=0{,}5953$, namely $C=0{,}6935705$, the correction $-\frac{60}{4606}\times798$, the latter being understood in units of the seventh decimal place. Thus
\[
\begin{array}{rcl}
C&=&0{,}6935695\\
\log f&=&2{,}6812412\\ \hline
7\log x&=&1{,}9876717\\
\log x&=&0{,}2839531\\
x&=&1{,}9228841
\end{array}
\]

To find the negative roots, put $x=-y$ and seek the positive roots of the equation
\[
y^{7}-28y^{4}+480=0
\]
This has the third form. Since $\frac{1}{\lambda}=\frac{823543}{6750}$ is greater than $\frac{7^{7}}{3^{3}4^{4}}=\frac{823543}{6912}$ but smaller than $2^{7}=128$, and at the same time $m$ is greater than $n$, the third case applies: there are two roots, to find which the equation
\[
2{,}0863825=3A+7B
\]
must be satisfied. From the closing remark of Article 14 it is known that one value of $A$ must be smaller and the other greater than $\log\frac{4}{3}=0{,}12494$. Bounds for the values of $A$ also follow at once from the table above with logarithms of three digits, which gives:
\[
\begin{array}{c|c|r}
A&3A+7B&\mbox{Error}\\ \hline
0{,}0&2{,}107&+0{,}021\\
0{,}1&2{,}078&-0{,}008\\
0{,}2&2{,}084&-0{,}002\\
0{,}3&2{,}132&+0{,}046
\end{array}
\]
If logarithms of four digits are to be used first for a more accurate determination, then for the first solution one initially has
\SourceLeaf{102}
\[
\begin{array}{r|r|r}
A&3A+7B&\mathrm{Error}\\\hline
0{,}05&2{,}0869&+0{,}0005\\
0{,}06&2{,}0847&-0{,}0017
\end{array}
\]
The tables of five digits then give
\[
\begin{array}{r|r|r}
0{,}052&2{,}08667&+0{,}00029\\
0{,}053&2{,}08638&0
\end{array}
\]
and finally those of seven digits
\[
\begin{array}{r|r|r}
0{,}0529&2{,}0863943&+0{,}0000118\\
0{,}0530&2{,}0863660&-0{,}0000165
\end{array}
\]
Hence
\[
\begin{array}{rcl}
A&=&0{,}0529417\\
\log f&=&2{,}6812412\\
7\log y&=&2{,}7341829\\
\log y&=&0{,}3905976\\
-y&=x=&-2{,}4580892
\end{array}
\]
For the second solution, the calculation, carried out in a similar way, is as follows:
\[
\begin{array}{r|r|r}
A&3A+7B&\mathrm{Error}\\\hline
0{,}19&2{,}0843&-0{,}0021\\
0{,}20&2{,}0868&+0{,}0004
\end{array}
\]
\[
\begin{array}{r|r|r}
0{,}197&2{,}08627&-0{,}00011\\
0{,}198&2{,}08654&+0{,}00016
\end{array}
\]
\[
\begin{array}{r|r|r}
0{,}1975&2{,}0863805&-0{,}0000020\\
0{,}1976&2{,}0864082&+0{,}0000257
\end{array}
\]
\[
\begin{array}{rcl}
A&=&0{,}1975072\\
\log f&=&2.6812412\\\hline
7\log y&=&2{,}8787484\\
\log y&=&0{,}4112498\\
x&=&-2{,}5778036
\end{array}
\]
\SourceLeaf{103}
The equation used here as our example was deliberately chosen so that two of its roots differ little. In such a case, as already observed in Article\ 11 above, the series are of little use because of their very slow convergence. At least a weak analogy can also be seen in the indirect solution: the successive approximations progress a little more slowly for the two negative roots, which are precisely the two that differ little, than for the positive root. There is, however, an essential difference: the very slow convergence of the series occurs for all the roots, whereas in the indirect procedure the slower approximation, noticeable even then only to a small degree, occurs solely for the two roots that differ little.

\FifthArticle{17}
The procedure that must be used to determine the imaginary roots is quite different from that taught in the preceding articles. In general, finding imaginary roots by an indirect method is far more difficult than finding real roots, because the former must be sought in an infinite region of two dimensions, the latter in an infinity of only one dimension. Precisely for this reason, a very broad special case in which that difficulty can be avoided and the question brought into the same domain as the search for real roots deserves a separate treatment. Equations with three terms provide such a case.

Since the method can be applied with equal ease whether the coefficients of the equation are real or imaginary, I take at once the general form of the equation as my starting point:
\[
\mathrm{X}=x^{m+n}+e(\cos\varepsilon+i\sin\varepsilon)x^m+f(\cos\varphi+i\sin\varphi)=0
\]
where $e$ and $f$ denote positive quantities. For a real coefficient, positive or negative, the corresponding angle ($\varepsilon$ or $\varphi$) is then either $0$ or $180^{0}$. Here too the assumption that $m$ and $n$ have no common divisor can be retained without loss of generality. An imaginary root $x=t+iu$ satisfying the equation is put in the form $r(\cos\rho+i\sin\rho)$. For our present purpose
\SourceLeaf{104}
it is more advantageous to omit the usual condition that $r$ be positive and require instead that $\rho$ always be taken between the limits $0$ and $180^{0}$. When both coefficients of the equation are real, the range of values of $\rho$ can be further reduced by half. For, as is known, the imaginary roots of such an equation belong together in pairs, such as $t+iu$ and $t-iu$. It is then evident that, for one root of each pair, the value of $\rho$ falls between $0$ and $90^{0}$, and only these need be determined by the indirect procedure: the other follows of itself by exchanging $\rho$ for $180^{0}-\rho$ and $r$ for $-r$.

\FifthArticle{18}
The essence of the method is to set up an equation containing only $\rho$, without $r$. To obtain it, divide the equation $\mathrm{X}=0$ by its first term, putting it in the form
\[
1+e(\cos\varepsilon+i\sin\varepsilon)x^{-n}+f(\cos\varphi+i\sin\varphi)x^{-m-n}=0
\]
or
\[
\begin{aligned}&1+er^{-n}(\cos(n\rho-\varepsilon)-i\sin(n\rho-\varepsilon))\\
&\quad+fr^{-m-n}(\cos[(m+n)\rho-\varphi]-i\sin[(m+n)\rho-\varphi])=0\end{aligned}
\]
Since the imaginary parts here must cancel, one has\nobreak\hspace{.5em}(I)
\[
r^m=-\frac{f\sin((m+n)\rho-\varphi)}{e\sin(n\rho-\varepsilon)}
\]
Similarly, dividing the equation $\mathrm{X}=0$ by its second or third term and observing that in both cases the imaginary parts of the new equations must cancel gives the equations
\[
\left.
\begin{array}{rcl}
r^{m+n}&=&\displaystyle\frac{f\sin(m\rho+\varepsilon-\varphi)}{\sin(n\rho-\varepsilon)}\\[1.2ex]
r^n&=&\displaystyle-\frac{e\sin(m\rho+\varepsilon-\varphi)}{\sin((m+n)\rho-\varphi)}
\end{array}
\right\}\quad\mathrm{(I)}
\]
Each of the three equations (I) can evidently also be derived by combining the other two. But eliminating $r$ from a combination of two gives (II)
\SourceLeaf{105}
\[
\lambda=(-1)^{m+n}\frac{\sin(m\rho+\varepsilon-\varphi)^m\sin(n\rho-\varepsilon)^n}{\sin((m+n)\rho-\varphi)^{m+n}}
\]
where, for brevity, as above,
\[
\frac{f^n}{e^{m+n}}=\lambda
\]
is put. The various values of $\rho$ must be determined from this equation. The value of $r$ corresponding to each value of $\rho$ is then found from one of the equations (I), most conveniently from the second as regards its absolute value. If $m+n$ is even, however, one of the other two equations must also be used to decide the sign.

\FifthArticle{19}
The indirect solution of equation II can always be carried out easily. Taking the following observations into account will help further.

1) The values of $\rho$ lie between $0$ and $180^{0}$. When the coefficients of the given equation are real, only half the number need be sought individually, namely those lying between $0$ and $90^{0}$.

2) In either case, first divide the relevant interval into the subdivisions formed by changes of sign in the values of the function of $\rho$ on the right-hand side of equation II. The transition values of $\rho$ can evidently occur only where one of the angles $m\rho+\varepsilon-\varphi,\ n\rho-\varepsilon,\ (m+n)\rho-\varphi$ is divisible by $180^{0}$, so that the function itself becomes either $0$ or infinite. Those subdivisions in which the value of the function becomes negative are then excluded of themselves from further investigation.

3) Unless approximate values of $\rho$ can already be obtained in other ways, the indirect search through the appropriate intervals will be made much easier by carrying out the first trials with shortened tables having few digits, as illustrated by the examples of Article 16. In some cases it may be convenient
\SourceLeaf{106}
to begin by using only logarithms of sines with three digits, written on a small sheet, say at intervals of one degree.

\FifthArticle{20}
For further illustration, the calculation of the imaginary roots of the equation treated above,
\[
x^7+28x^4-480=0
\]
may serve as an example. In the notation of Article 17 we first have, as above, $m=4,\ n=3,\ e=28,\ f=480$, and further $\varepsilon=0,\ \varphi=180^{0}$. The formulas I of Article 18 therefore become
\[
\begin{aligned}
r^4&=\frac{480\sin7\rho}{28\sin3\rho}\\
r^7&=-\frac{480\sin4\rho}{\sin3\rho}\\
r^3&=-\frac{28\sin4\rho}{\sin7\rho}
\end{aligned}
\]
and formula II becomes
\[
\frac{1}{\lambda}=\frac{823543}{6750}=\frac{\sin7\rho^7}{\sin3\rho^3\sin4\rho^4}
\]
From this equation two values lying between $0$ and $90^{0}$ must be determined for $\rho$, since the equation $\mathrm{X}=0$, besides its three real roots already found, has two pairs of imaginary roots belonging together. Within these limits, $\sin7\rho$ $=0$ at three values, namely $\rho=25\frac57$ degrees, $51\frac37$ degrees and $77\frac17$ degrees; $\sin7\rho^7$ changes sign each time. Likewise, $\sin3\rho$ $=0$ once, for $\rho=60^{0}$, with a change of sign in $\sin3\rho^3$. Finally, $\sin4\rho$ $=0$ once, for $\rho=45^{0}$, but without a change of sign in $\sin4\rho^4$. Taking into account also that the value of $\frac{\sin7\rho^7}{\sin3\rho^3\sin4\rho^4}$ for $\rho=0$ is to be set equal to the limiting value $\frac{7^7}{3^3 4^4}$, the behaviour of this function in the six subdivisions of the interval from $0$ to $90^{0}$ is summarized in the following table:
\SourceLeaf{107}
\[
\begin{array}{c|c}
\rho=0\ \text{degrees}&\frac{823543}{6912}\\
&+\\
25\frac57&0\\
&-\\
45&\infty\\
&-\\
51\frac37&0\\
&+\\
60&\infty\,.\\
&-\\
77\frac17&0\\
&+\\
90^{0}&\infty
\end{array}
\]
It follows that a value of $\rho$ satisfying formula II must lie in each of the fourth and sixth intervals. Nothing further is needed for our purpose, since it is already known from the outset that there are only two such values. I put equation II in the form
\[
7\log\sin7\rho-3\log\sin3\rho-4\log\sin4\rho=S=2{,}0863825
\]
The following scheme shows how the value lying between $51\frac37$ and $60$ degrees is found by successive approximation with tables of $3,\ 4,\ 5,\ 7$ digits:
\[
\begin{array}{c|c|c}
\rho&S&\text{Error}\\
57^{0}&1{,}527&-0{,}559\\
58&2{,}354&+0{,}268
\end{array}
\]
\[
\begin{array}{c|c|c}
57^{0}40^{\prime}&2{,}0624&-0{,}0240\\
57\ 50&2{,}2057&+0{,}1193
\end{array}
\]
\[
\begin{array}{c|c|c}
57^{0}41^{\prime}&2{,}07658&-0{,}00980\\
57\ 42&2{,}09074&+0{,}00436
\end{array}
\]
\[
\begin{array}{c|c|c}
57^{0}41^{\prime}41^{\prime\prime}&2{,}0862962&-0{,}0000863\\
57\ 41\ 42&2{,}0865320&+0{,}0001495
\end{array}
\]
This gives $\rho=57^{0}41^{\prime}41^{\prime\prime}366$, and then, from the second of the formulas I,
\SourceLeaf{108}
\[
\begin{array}{lrcl}
\log\sin4\rho&&=&9{,}8891425\,n\\
\mathrm{Compl.}\,\log\sin3\rho&&=&0{,}9193523\\
\log(-480)&&=&2{,}6812412\,n\\\hline
7\log r&&=&3{,}4897360\\
\log r&&=&0{,}4985337
\end{array}
\]
and hence
\[
x=+1{,}6843159+2{,}6637914\,i
\]
as well as the other root belonging to it,
\[
x=+1{,}6843159-2{,}6637914\,i
\]

The other value lying between $77\frac{1}{7}$ and $90^{0}$ for $\rho$ is found, by using tables of three decimal places, to lie between $86^{0}$ and $87^{0}$. The calculation, in the same form as in the preceding case, is:
\[
\begin{array}{c|r|r}
\rho&S&\mathrm{Error}\\
86^{0}&1{,}885&-0{,}201\\
87&2{,}533&+0{,}447\\
\end{array}
\]
\[
\begin{array}{c|r|r}
86^{0}10^{\prime}&1{,}9907&-0{,}0957\\
86\;20&2{,}0946&+0{,}0082\\
\end{array}
\]
\[
\begin{array}{c|r|r}
86\;19&2{,}08409&-0{,}00229\\
86\;20&2{,}09447&+0{,}00809\\
\end{array}
\]
\[
\begin{array}{c|r|r}
86^{0}19^{\prime}13^{\prime\prime}&2{,}0863229&-0{,}0000596\\
86\;19\;14&2{,}0864970&+0{,}0001145
\end{array}
\]
\[
\rho=86^{0}19^{\prime}13^{\prime\prime}342
\]
\[
\begin{array}{lrcl}
\log\sin4\rho&&=&9{,}4049540\,n\\
\mathrm{Compl.}\,\log\sin3\rho&&=&0{,}0081108\,n\\
\log(-480)&&=&2{,}6812412\,n\\\hline
7\log r&&=&2{,}0943060\,n\\
\log r&&=&0{,}2991866\,n
\end{array}
\]
If one prefers $r$ to be positive, it is only necessary at the same time to give $\rho$ the value increased by $180^{0}$, namely $266^{0}19^{\prime}13^{\prime\prime}342$. The root itself is
\[
x=-0{,}1278113-1{,}9874234\,i
\]
and the other root belonging to it differs only in the sign of its imaginary part.
\par\SourceLeaf{109}
All the roots of the equation $x^7+28x^4-480=0$ are therefore
\[
\begin{array}{l}
+1{,}9228841\\
-2{,}4580892\\
-2{,}5778036\\
+1{,}6843159+2{,}6637914\,i\\
+1{,}6843159-2{,}6637914\,i\\
-0{,}1278113+1{,}9874234\,i\\
-0{,}1278113-1{,}9874234\,i
\end{array}
\]
The sum of the roots, $+0{,}0000005$, agrees with the true value $0$ as accurately as could be expected from the use of logarithms of seven digits. In the other form one has
\[
\begin{array}{r|r}
\log r&\rho\\\hline
0{,}2839531&0\\
0{,}3905976&180^{0}\\
0{,}4112498&180\\
0{,}4985337&57\;41^{\prime}41^{\prime\prime}366\\
0{,}4985337&302\;18\;18{,}634\\
0{,}2991866&93\;40\;46{,}658\\
0{,}2991866&266\;19\;13{,}342
\end{array}
\]
The sum of the logarithms of the values of $r$ is found to be $=2{,}6812411$, likewise agreeing with satisfactory accuracy with the logarithm of $480$.

It is hardly necessary to recall that the calculations set out in this article and in Article 16 are intended only to illustrate the main stages of the work, and are by no means to prescribe the form of the minor mechanics of the operations. Those with more experience in calculation will usually prefer fewer intermediate stages than were used in those examples. In general, anyone with some experience in such work will readily arrange the details in the form best suited to the circumstances of each case and to their own individual habits. This is not the place to enter further into such details.
\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\SourceLeaf{110}
\pdfbookmark[1]{Figure}{en-fifth-paper-figure}
\thispagestyle{empty}
\begin{center}
\resizebox{\linewidth}{!}{

}

\small\textit{Gauss, Works, Volume III, page 102}
\end{center}
\clearpage

\clearpage
\thispagestyle{empty}
\SourceLeaf{112}
\pdfbookmark[0]{Reviews}{en-anzeigen}\hypertarget{en-anzeigen}{}\zlabel{en-anzeigen}
\fancyhead[L]{\small REVIEWS.}
\vspace*{.3\textheight}
\begin{center}{\Large\bfseries\addfontfeatures{LetterSpace=12}REVIEWS.}\end{center}
\vfill
\clearpage

\SourceLeaf{114}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 23 December 1815.}{en-anzeige1815}
\begin{center}
\rule{0.65\linewidth}{0.4pt}\par
Göttingische gelehrte Anzeigen. 23 December 1815.\par
\rule{0.65\linewidth}{0.4pt}
\end{center}

On 7 December, Professor \textsc{Gauss} submitted a lecture to the Royal Society, entitled:

\begin{center}
\emph{Another new proof of the theorem that every polynomial in one variable can be resolved into real factors of the first or second degree.}
\end{center}

The theorem stated here, the most important in the theory of equations, has, as is well known, received extensive attention from several of the foremost mathematicians. The principal attempts to give a fully rigorous proof of it, by \textsc{d'Alembert}, \textsc{Euler}, \textsc{Foncenex} and \textsc{Lagrange}, were already brought together and examined by the author of the present paper in a work published sixteen years ago. However much the ingenuity that distinguishes those works deserves recognition, it cannot be denied that they all leave more or fewer gaps that destroy their force as proofs. Although \textsc{Lagrange}'s penetrating investigations have remedied most of those defects, neither the efforts of this great mathematician nor the ingenious way in which \textsc{Laplace} later treated the subject can be exempted from the principal criticism that applies to all those attempted proofs. This is that the matter was treated as though only the \emph{form} of the roots had to be determined, while their \emph{existence} was assumed without proof,
\SourceLeaf{115}
a way of reasoning that is illusory in precisely this case and is in fact a true \emph{petitio principii}. All the proofs mentioned are purely analytic, including that of \textsc{d'Alembert}, although it appears in geometric clothing that is entirely irrelevant to the matter itself. One might therefore almost be tempted to conclude that this assumption, whose inadmissibility incidentally escaped the notice of that analyst himself, could not have been avoided in an analytic treatment.

In the work mentioned above, the author of the present paper had treated the subject in an entirely different way and given a very simple new proof, whose distinctive feature is that it rests in part on the geometry of position and otherwise seems to leave nothing to be desired in respect of rigour. At the same time, however, he had already declared that he by no means considered it impossible to arrive at a fully rigorous proof by purely analytic means, and had reserved a detailed development of his ideas for another time. Other occupations had until now drawn him away from this subject: the present paper is intended to fulfil that promise.

As for this new proof itself, it is certainly far inferior to the earlier one in simplicity and brevity; but this circumstance lies in the nature of the subtle investigation itself. It is always gratifying, alongside a very simple proof of the important theorem that rests in part on material from another field, to have a second proof that is admittedly longer and more elaborate, but entirely independent in itself. An account of the main ideas of the new proof, if it were to be even moderately satisfactory, would take up far more space than the purpose of these pages allows. We must therefore refer those who find a principal charm of mathematics in the perfect clarity of its truths and the utmost rigour of its proofs to the third volume of the Society's Commentationes, which will appear shortly.
\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}

\clearpage\SourceLeaf{116}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 2 March 1816.}{en-anzeige1816}
\begin{center}
\rule{0.45\linewidth}{0.4pt}\par
\textbf{Göttingische gelehrte Anzeigen.\quad 2 March 1816.}\par
\rule{0.45\linewidth}{0.4pt}
\end{center}

After Professor \textsc{Gauss}'s lecture, reported in these Reviews last year, had already been printed, his continued work on the same subject brought him the good fortune of reaching the same goal by an entirely new path. On 30 January he submitted a short paper on this to the Royal Society, entitled:

\begin{center}
\emph{Third proof of the theorem on the factorization of polynomials into real factors.}
\end{center}

The two earlier proofs of the most important theorem in the theory of equations differed in that the first was very short and simple, but rested in part on geometric considerations, whereas the other was purely analytic but much more complicated, so that it was impossible to give an adequate account of it in the limited space of these pages. The present third proof, based on entirely different principles, is likewise purely analytic, but surpasses even the first so greatly in simplicity and brevity that we can quite readily communicate all its essentials here in a few pages.

Let $X$ denote the algebraic function of the indeterminate $x$,
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\mathrm{etc.}
\]
\SourceLeaf{117}
where the coefficients $A,B,C$, etc., are fixed real quantities. Let $r$ and $\varphi$ also be two new indeterminates, and put
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+Br^{m-2}\cos(m-2)\varphi+Cr^{m-3}\cos(m-3)\varphi
+\mathrm{etc.}=t\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+Br^{m-2}\sin(m-2)\varphi+Cr^{m-3}\sin(m-3)\varphi
+\mathrm{etc.}=u\\
&mr^m\cos m\varphi+(m-1)Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+(m-2)Br^{m-2}\cos(m-2)\varphi+(m-3)Cr^{m-3}\cos(m-3)\varphi
+\mathrm{etc.}=t^{\prime}\\
&mr^m\sin m\varphi+(m-1)Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+(m-2)Br^{m-2}\sin(m-2)\varphi+(m-3)Cr^{m-3}\sin(m-3)\varphi
+\mathrm{etc.}=u^{\prime}\\
&mmr^m\cos m\varphi+(m-1)^2Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+(m-2)^2Br^{m-2}\cos(m-2)\varphi\\
&\quad+(m-3)^2Cr^{m-3}\cos(m-3)\varphi
+\mathrm{etc.}=t^{\prime\prime}\\
&mmr^m\sin m\varphi+(m-1)^2Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+(m-2)^2Br^{m-2}\sin(m-2)\varphi\\
&\quad+(m-3)^2Cr^{m-3}\sin(m-3)\varphi
+\mathrm{etc.}=u^{\prime\prime}\\
&\frac{(tt+uu)(tt^{\prime\prime}+uu^{\prime\prime})+(tu^{\prime}-ut^{\prime})^2-(tt^{\prime}+uu^{\prime})^2}
{r(tt+uu)^2}=y
\end{aligned}
\]

The factor $r$ can evidently be removed from the denominator of the expression for $y$, since $t^{\prime},u^{\prime},t^{\prime\prime},u^{\prime\prime}$ are divisible by $r$.

Further, let $R$ be any fixed positive quantity, subject only to the restriction that it be greater than the greatest of the following:
\[
mA\surd2,\quad\surd(mB\surd2),\quad
{}^3\!\surd(mC\surd2),\quad{}^4\!\surd(mD\surd2)\ \mathrm{etc.}
\]
disregarding the signs of $A,B,C$, etc., or treating them all as positive.

Finally, let the following notation also be used:
\[
\begin{aligned}
&R^m\cos45^{0}+AR^{m-1}\cos(45^{0}+\varphi)
\\
&\quad+BR^{m-2}\cos(45^{0}+2\varphi)+CR^{m-3}\cos(45^{0}+3\varphi)
+\mathrm{etc.}=T\\
&R^m\sin45^{0}+AR^{m-1}\sin(45^{0}+\varphi)
\\
&\quad+BR^{m-2}\sin(45^{0}+2\varphi)+CR^{m-3}\sin(45^{0}+3\varphi)
+\mathrm{etc.}=U\\
&mR^m\cos45^{0}+(m-1)AR^{m-1}\cos(45^{0}+\varphi)
\\
&\quad+(m-2)BR^{m-2}\cos(45^{0}+2\varphi)
\\
&\quad+(m-3)CR^{m-3}\cos(45^{0}+3\varphi)+\mathrm{etc.}=T^{\prime}\\
&mR^m\sin45^{0}+(m-1)AR^{m-1}\sin(45^{0}+\varphi)
\\
&\quad+(m-2)BR^{m-2}\sin(45^{0}+2\varphi)
\\
&\quad+(m-3)CR^{m-3}\sin(45^{0}+3\varphi)+\mathrm{etc.}=U^{\prime}
\end{aligned}
\]

After all these preliminaries, which we have collected together for ease of reference, the following conclusions are readily obtained:

I. The quantity $T$ is necessarily positive, whatever value is assigned to $\varphi$. This is easily seen by putting $T$ into the following form:
\[
\begin{aligned}
&\frac{R^{m-1}}{m\surd2}(R+mA\surd2.\cos(45^{\mathrm{a}}+\varphi))\\
&\quad+\frac{R^{m-2}}{m\surd2}(RR+mB\surd2.\cos(45^{0}+2\varphi))\\
&\quad+\frac{R^{m-3}}{m\surd2}(R^3+mC\surd2.\cos(45^{0}+3\varphi))\\
&\quad+\frac{R^{m-4}}{m\surd2}(R^4+mD\surd2.\cos(45^{0}+4\varphi))\\
&\quad+\mathrm{etc.}
\end{aligned}
\]
\SourceLeaf{118}
since each part, taken separately, is necessarily positive. In a similar way it is easy to prove that for every value of $\varphi$, $U,T^{\prime},U^{\prime}$ too are necessarily positive.

II. For $r=R$ the functions $t,u,t^{\prime},u^{\prime}$ take the following values, respectively:
\[
\begin{gathered}
T\cos(45^{0}+m\varphi)+U\sin(45^{0}+m\varphi)\\
T\sin(45^{0}+m\varphi)-U\cos(45^{0}+m\varphi)\\
T^{\prime}\cos(45^{0}+m\varphi)+U^{\prime}\sin(45^{0}+m\varphi)\\
T^{\prime}\sin(45^{0}+m\varphi)-U^{\prime}\cos(45^{0}+m\varphi)
\end{gathered}
\]
It follows that for $r=R$, $tt+uu=TT+UU$, $tt^{\prime}+uu^{\prime}=TT^{\prime}+UU^{\prime}$, so both are necessarily positive.

III. Thus, for no value of $r$ greater than each of the quantities $mA\surd2$, $\surd(mB\surd2)$, ${}^3\!\surd(mC\surd2)$, etc., can $t=0$ and $u=0$ hold simultaneously.

The main theorem is now as follows:

\emph{Within the limits $r=0$, $r=R$, and $\varphi=0$, $\varphi=360^{0}$ (inclusive), there certainly exist values of $r$ and $\varphi$ that give $t=0$ and $u=0$ simultaneously.}

The proof is given as follows. If the theorem is assumed to be false, it follows that $tt+uu$ must always be positive for all values of $r$ and $\varphi$ between the stated limits, and hence $y$ must always be \emph{finite}. Let us now consider the value of the double integral
\[
\iint y\,\mathrm{d}r\,\mathrm{d}\varphi
\]
taken from $r=0$ to $r=R$ and from $\varphi=0$ to $\varphi=360^{0}$, which will therefore have a fully determined finite magnitude. This value, to be denoted by $\Omega$, can be found in two ways: by integrating first with respect to $\varphi$ and then with respect to $r$, or in the reverse order. Both ways must necessarily lead to the same result.

Now, however, when $r$ is regarded as constant, the indefinite integral is
\[
\int y\,\mathrm{d}\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}
\]
as can easily be checked by differentiation. No constant quantity
\SourceLeaf{119}
is to be added in the integration, insofar as it is to begin at $\varphi=0$, since for this value evidently
\[
\frac{tu^{\prime}-ut^{\prime}}{tt+uu}=0
\]
holds. Since the same holds for $\varphi=360^{0}$, the value of $\int y\,d\varphi$, taken from $\varphi=0$ to $\varphi=360^{0}$, is $=0$ for every value of $r$. Thus we conclude that $\Omega=0$.

On the other hand, when $\varphi$ is regarded as constant, the indefinite integral is
\[
\int y\,dr=\frac{tt^{\prime}+uu^{\prime}}{tt+uu}
\]
as is likewise easily confirmed by differentiation with respect to $r$. Here too no constant quantity is to be added, insofar as the integration is to begin at $r=0$. The integral $\int y\,dr$, taken from $r=0$ to $r=R$, is therefore, by II,
\[
=\frac{TT^{\prime}+UU^{\prime}}{TT+UU}
\]
and hence certainly positive for every value of $\varphi$. It follows that $\Omega$ too, that is, the value of the integral
\[
\int\frac{TT^{\prime}+UU^{\prime}}{TT+UU}\,d\varphi
\]
taken from $\varphi=0$ to $\varphi=360^{0}$, must necessarily be positive, which contradicts the first result. The assumption was therefore inadmissible, and the truth of the theorem itself is thereby proved.

It is well enough known, and need not be developed further here, that for all values of $r$ and $\varphi$ giving $t=0$ and $u=0$ simultaneously,
\[
r(\cos\varphi+\sin\varphi\surd(-1))\quad\hbox{and}\quad
r(\cos\varphi-\sin\varphi\surd(-1))
\]
are roots of the equation $X=0$, or that the function $X$ then contains either the factor of the second degree
\[
xx-2r\cos\varphi.x+rr
\]
(when neither $r$ nor $\sin\varphi$ vanishes), or the factor of the first degree
\[
x\mp r
\]
\SourceLeaf{120}
(when either $\sin\varphi=0$, and hence $\cos\varphi=\pm1$, or $r=0$). What has just been proved of $X$ applies again to the quotient after $X$ has been divided by that factor, and so on; from this the complete factorization of the function $X$ into such factors is evident.

This short sequence of deductions fully achieves the actual goal. An explanation could still be desired, though not required, of how the above contradiction---which was unavoidable if the theorem was regarded as false---disappears when the truth of the theorem is taken as the starting point. The author has given some hints on this, which can only be touched on briefly here. If the theorem is true, not all values of $y$ are finite any longer; it is therefore no longer permissible without further consideration to regard $\iint y\,dr\,d\varphi$ as an actual determined quantity. There is thus no reason to be surprised that the mere blind mechanism of the calculus yields contradictory results by different paths. Analysis very often helps itself in this way: to questions put to it without restriction, even though they may be absurd in certain cases, it gives only partly determined answers. Such is the case in determining the value of the integral $\iint y\,dr\,d\varphi$. If, in general, it is to be taken from $r=k$ to $r=l$ and from $\varphi=K$ to $\varphi=L$, and the value of $\frac{u}{t}$ is denoted
\[
\begin{array}{rcl}
\hbox{for }r=k,\quad\varphi=K&\hbox{by}&\theta\\
r=k,\quad\varphi=L&\hbox{by}&\theta^{\prime}\\
r=l,\quad\varphi=K&\hbox{by}&\theta^{\prime\prime}\\
r=l,\quad\varphi=L&\hbox{by}&\theta^{\prime\prime\prime}
\end{array}
\]
then the analytic operations give the following expression for that integral:
\[
\mathrm{Arc\,tg}\,\theta-\mathrm{Arc\,tg}\,\theta^{\prime}
-\mathrm{Arc\,tg}\,\theta^{\prime\prime}+\mathrm{Arc\,tg}\,\theta^{\prime\prime\prime}
\]

The integral in fact has a true value only when $y$ remains finite throughout the stated limits. This true value is indeed included in the expression above, but is not yet fully determined by that expression alone, since the function Arc. tg. is multivalued. Further considerations, which are not difficult, must decide \emph{which}
\SourceLeaf{121}
values of this function are to be taken in the particular case. Whenever, on the other hand, $y$ becomes infinite anywhere within the stated limits, the question of the value of $\iint y\,dr\,d\varphi$ is, strictly speaking, absurd. If, ignoring this absurdity, one nevertheless ventures to answer it, there is no reason to be surprised at obtaining one answer by one path and another by other paths; these different answers are, however, always included in the partly determined expression above.

\par\medskip\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
\begingroup\small
\emph{Handwritten remarks.}

The \emph{condition} on $R$ can also be stated by requiring it to be greater than $1$ and than the absolute sum of the quantities $A,B,C$, etc., multiplied by $\surd2$. Let this absolute sum be $=\alpha A+\beta B+\gamma C+\delta D+\mathrm{etc.}$, so that each of the coefficients $\alpha,\beta,\gamma$, etc., is either $+1$ or $-1$. The positive value of $T$, etc., is then clear from the following form:
\[
\begin{aligned}&T=R^{m-1}\cos45^{0}\bigl(R-\surd2.(\alpha A+\varbeta B+\gamma C+\mathrm{etc.})\bigr)\\
&\quad+R^{m-1}\bigl(\alpha A+A\cos(45^{0}+\varphi)\bigr)\\
&\quad+R^{m-2}\bigl(\varbeta BR+B\cos(45^{0}+2\varphi)\bigr)+\mathrm{etc.}
\end{aligned}
\]

\emph{Theorem.} If $a,b,c\,.\,.\,.\,m,n$ are the roots of the equation $fx=0$, and $a^{\prime},b^{\prime},c^{\prime}\,.\,.\,.\,m^{\prime}$ the roots of the equation $f^{\prime}x=0$, where $f^{\prime}x=\frac{dfx}{dx}$, and the corresponding points in the plane are denoted by the same letters, then, if equal repelling or attracting masses acting inversely as the distance are imagined at $a,b,c\,.\,.\,.\,m,n$, there is equilibrium at $a^{\prime},b^{\prime},c^{\prime}\,.\,.\,.\,m^{\prime}$.
\endgroup

\par\medskip\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}

\clearpage
\pdfbookmark[1]{Reports. 30 July 1849.}{en-anzeige_1849_122_124}
\SourceLeaf{122}
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
\begin{center}
\textbf{Reports of the Royal Society of Sciences at Göttingen. 30 July 1849.}
\end{center}

\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

The lecture given by Privy Court Councillor \textsc{Gauss} at the meeting of the Royal Society of Sciences on 16 July concerned the
\begin{center}
\textit{Theory of algebraic equations.}
\end{center}
We give here only the following report of the detailed memoir, which will shortly appear in print.

It consists of two divisions, each devoted to a separate subject.

The first division deals with the fundamental theorem in the theory of algebraic equations, namely the factorization of every polynomial in one variable, on which the author had already published a memoir in 1799 under the title \textit{A new proof of the theorem that every polynomial} \textit{in one variable can be resolved into real factors of the first or second degree.} This memoir had a twofold purpose: first, to show that all the proofs of the stated theorem attempted up to that time were inadequate and illusory; and second, to give a fully rigorous new proof. It would be unnecessary to return to the first subject. It must, however, be noted that the author later followed that first new proof with two others, which are found in the 3rd volume
\SourceLeaf{123}
of our Society's \textit{Commentationes recentiores}, and that a fourth was first put forward by \textsc{Cauchy}. All four of these fully rigorous proofs rest on as many different foundations, but agree in that they all \textit{directly} establish only the existence of one factor of the function in question. This does not detract from the rigour of the proofs. For it is clear that, after this one factor has been removed from the given function, a similar function of lower degree remains, to which the theorem can be applied again, and that continued repetition of the procedure will finally yield a complete factorization of the original function into factors of the stated kind. Nevertheless, every proof evidently attains greater completeness if it is shown to be capable of making the existence of all the individual factors directly evident at once. The first proof does indeed have this property, as was already indicated, though not developed further, in the memoir mentioned above (Art. 23). The present paper now gives this extension, but as part of a reworking of the memoir of 1799 rather than as an addition to it. The proof is presented here afresh, independently, but with some essential changes in its course that yield a considerable simplification. Its whole clothing has also been changed. In the earlier work this had deliberately been chosen so that any involvement of imaginary quantities could be avoided entirely. The argument, however, is most closely connected with the conception of complex quantities, both in its \textit{origin} and in its true nature. Attentive readers of that memoir have not failed to notice this since the conception became established in mathematics. The author has therefore considered it appropriate now to abandon that first clothing and return the argument to its proper field, whose basic concepts are now familiar to everyone, especially since this yields not only greater simplicity but also somewhat greater generality.

The second division is devoted to algebraic equations with three terms. These have the distinctive feature that some of the methods for the numerical solution of equations can achieve a flexibility and elegance in their case far beyond what their application to equations of less simple form allows. This applies in particular to solution
\SourceLeaf{124}
by infinite series and to the indirect method. The development of these methods for equations of that form therefore seems to deserve a separate treatment all the more because such equations in fact occur very frequently.

The author has, however, entirely excluded solution by infinite series from his present purpose, remarking only that for \textit{every} root of such an equation, whether real or imaginary, a convergent series proceeding according to an easily recognized law can be found. Beautiful as this manner of solution is from a general theoretical standpoint, in actual practical applications the indirect methods will nevertheless be preferred in all cases where that convergence is not very rapid.

These indirect methods are the subject of the second division. There are \textit{two} methods here, since the procedure required to determine the imaginary roots differs entirely from that to be used for the real roots. On other occasions the author has already given a few examples of the latter in particular cases, while also indicating the general applicability of the procedure. Although this generalization presents no difficulty at all, the author nevertheless believed that readers would welcome a collection of instructions ready for use, especially since the number of cases to be distinguished and treated individually is considerable.

Finding the imaginary roots by an indirect method is much more difficult than finding the real roots, unless somewhat approximate values are already known from elsewhere: the former must be sought in an infinite region of two dimensions, the latter only in an infinite region of one dimension. For equations with three terms, this difficulty can be avoided by a simple and very natural device that, however, seems not to have been used before. For this problem too, the instructions required for its solution are given in full and ready for use.
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage
\pdfbookmark[1]{Coytier. 6 March 1813.}{en-anzeige_coytier_125_127}
\SourceLeaf{125}
\begin{center}
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
Göttingische gelehrte Anzeigen. 6 March 1813.
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
\end{center}

\textit{Mathematical investigations, or various questions that remain unsolved or whose solution} \textit{leaves something to be desired.} By P. L. \textsc{Coytier.} \textit{First memoir, containing} \textit{general observations on algebraic equations.} Paris 1813. \textit{Published by Eberhardt.} (16 pages in quarto.)\par

If we understand the wordy, bombastic preface correctly, the purpose of the present essay, and of others intended to follow it, is to use the weapons of synthesis to combat and overturn various results that, in the author's opinion, analysis has usurped. The work as a whole shows, however, that the author attaches notions of his own to the words analysis and synthesis: by the former he means mere blind juggling with symbols, by the latter a real, intuitive understanding. Such an undertaking certainly deserves praise if there is such blind juggling with symbols that presumes to call itself analysis. In most attempts of this kind, however, made on this side of the Rhine and beyond it, we find that the blindness lay in the attacker rather than in what was attacked. The contents, which we shall briefly describe, may serve to judge where the present work belongs.\par

The present work is chiefly directed against the factorization of algebraic equations into simple factors (this very expression already contains an error of which, admittedly, some other writers have also
\SourceLeaf{126}
been guilty). The author also often calls it the theorem of 1746, no doubt because \textsc{d’Alembert} first attempted a rigorous proof around that time. We expressed our judgement elsewhere 14 years ago that this proof of \textsc{d’Alembert}, like those of \textsc{Euler}, \textsc{Foncenex} and \textsc{Lagrange}, is by no means satisfactory; and, according to our conviction, we must of course judge the later work of \textsc{Laplace} and \textsc{Lagrange} on the same subject in the same way. Our author, however, does not enter into these proofs themselves at all: his remarks are of an entirely different kind and are directed against the theorem itself rather than against the proofs. He contends, for example (to keep only to the simplest case of a quadratic equation $xx-2ax+b=0$), that $x-[a+\surd(aa-b)]$ is not a simple factor at all, because $x-[a+\surd(aa-b)]=0$ is not an equation of the first degree at all, but a true quadratic equation. Whether the sign $+$ or the double sign $\pm$ is written before the radical quantity, he says, it always expresses both roots at once. Every equation, he maintains, actually represents the relation between two variable linear quantities and one constant linear quantity; the classification of equations and that of curves by degree must correspond most closely; the equation $x-[a+\surd(aa-b)]=0$ must be regarded as identical with the equation $xx-2ax+b=0$, and the former must therefore be counted as of the second degree just as much as the latter. These assertions make up the contents of the work and show us only the confusion of the author's notions. Ordinary algebra knows no variable quantities at all, only unknown and known ones. The radical sign $\surd$ actually has a double meaning in mathematical notation (and this is admittedly a small imperfection): $\surd A$ is to be defined either as \textit{a} quantity whose square $=A$, or as \textit{the} positive quantity whose square $=A$, insofar as $A$ is positive. It is up to the analyst how he wishes to use the sign; a thoughtful, careful analyst will always be clearly aware of this and will always express himself so that the reader too is left in no doubt whether the sign is used in an indeterminate or a determinate sense. As we already indicated above, \textit{equations} are not factorized at all, but functions of \textit{one} variable quantity. Thus it is not the equation $xx-2ax+b=0$ but the function $xx-2ax+b$ that is resolved into the factors $x-[a+\surd(aa-b)]$, $x-[a-\surd(aa-b)]$, and inso\SourceLeaf{127}%
far as only $x$ is regarded as variable in them, they are \textit{called} factors of the first degree. The author is welcome, when he regards the equation $xx-2ax+b=0$ as the expression of a curve and $a$ or $b$ as variable, to call the factor $x-[a+\surd(aa-b)]$ an expression of the second degree. In doing so he disputes no \textit{truth}, but only the appropriateness of a \textit{name} in a case where it is not used and never has been used.\par

Most mathematical readers of these pages will, of course, find these discussions unnecessary. We nevertheless believe that we must develop the author's notions a little, so that no one is led by the work's title to expect new insights for which the author seems to lack the very rudiments.\par
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage
\pdfbookmark[1]{Fourier. 25 February 1833.}{en-anzeige_fourier_128_130}
\SourceLeaf{128}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen.\quad 25 February 1833.\par \rule{0.55\linewidth}{0.4pt}
\end{center}
\textit{Analysis of determinate equations, by} \textsc{Fourier}.\quad\textit{First part.}\quad Paris 1831. \textit{Published by Firmin Didot Brothers.}\quad (XXIV and 258 pages in quarto.)

According to the author's plan, this work was to consist of two divisions. The first was to contain a general survey of the whole and the first two sections, while the second division was to contain the remaining five sections. Death tore the author away from the sciences just as printing had begun. The whole first division, however, which we receive here through the efforts of Mr \textsc{Navier}, was found almost fully worked out, whereas the rest was still far from completion. This is all the more regrettable because the general survey shows that several interesting investigations were intended for it. Passing over what we might have expected had the author been granted a longer life, we must here confine our account to what we have actually received.

The purpose of the work is to give the numerical solution of determinate algebraic equations an entirely reliable and as simple a course as possible: in particular, to ascertain the number of real and imaginary roots with complete certainty, to enclose the former individually within fixed bounds, and to arrange entirely methodically the successive approximation to their values, which can be carried to any desired accuracy. The principal foundation of the whole is a theorem of the author's own,
\SourceLeaf{129}
which is to be regarded as a successful generalization of \textsc{Descartes}' theorem (usually named after \textsc{Harriot}) and consists essentially in the following. Let $X$ be an ordered polynomial in $x$ (with all its numerical coefficients real). Further, let $a,a^{\prime}$ be any two fixed, unequal real quantities, with $a^{\prime}-a$ positive. Under the substitutions $x=y+a,\ x=y+a^{\prime}$, let $X$ become the likewise ordered functions $Y,Y^{\prime}$, whose coefficients contain $g,g^{\prime}$ sign continuations, respectively. The exceptional case in which one or more coefficients vanish is set aside here for brevity. Under these assumptions, the equation $X=0$ cannot, within the bounds $x=a,\ x=a^{\prime}$, contain more than $g^{\prime}-g$ real roots; or, more precisely, if the number of real roots between those bounds is $=\lambda$, then $g^{\prime}-g-\lambda$ is always either $=0$ or a positive even number. Consequently, if the difference $g^{\prime}-g$, which can never be negative, is $=0$, there is no real root at all between those bounds; if $g^{\prime}-g=1$, the bounds contain one real root and no more; finally, if $g^{\prime}-g=2$, it remains uncertain for the time being whether two real roots lie between the bounds or none at all. Instead of two bounds $a,a^{\prime}$, a larger number can be treated in a very similar way and chosen so that, first, the smallest corresponds to a function $Y$ with sign changes only, and the largest to one with sign continuations only. Thus, if the corresponding numbers of sign continuations are denoted in order by $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$, and so on, the first of these numbers will be $=0$ and the last equal to the degree of the equation. Second, all the individual differences $g^{\prime}-g,\ g^{\prime\prime}-g^{\prime},\ g^{\prime\prime\prime}-g^{\prime\prime}$, etc., are to be either $=1$ or $=2$ only. All the real roots are thereby enclosed between bounds so that each individual interval must contain one root or may contain two. How, in the latter case, an entirely methodical decision is reached, if necessary by further narrowing the bounds, as to whether the two real roots are actually present or absent cannot be explained further here because of the limited space. We note only that whenever this last case occurs, there is always an intermediate value within such bounds for which a coefficient before the last in the function $Y$ vanishes, while the preceding and following coefficients have the same sign. \textsc{Fourier} calls such positions critical. Each such critical
\SourceLeaf{130}
position therefore entails the absence of two real roots. When, however, \textsc{Fourier} also expresses himself by saying that two such absent real roots become \textit{imaginary} each time, we cannot entirely approve this expression, since it could easily give rise to a misinterpretation. It is indeed true that, \textit{counted together}, the equation $X=0$ contains exactly as many pairs of imaginary roots as there are such absences or critical positions. But the values of all the imaginary roots are in themselves just as determinate as the real ones. That expression can therefore easily be interpreted as saying that each \textit{particular} gap has a \textit{particular} pair of imaginary roots belonging to it. Not only has \textsc{Fourier} \textit{not} demonstrated this; it must remain in doubt until deeper investigations have shed light on this interesting point. This is not meant to say that \textsc{Fourier} himself understood the expression in that way. We would rather assume the opposite and almost suspect that he remained uncertain whether such a definite connection exists or not, and deliberately avoided an open declaration about the potentially misleading expression. In general, \textsc{Fourier} has not entered into the nature and calculation of imaginary roots at all in this work, and a wide field therefore remains to be worked.\par
For so skilled a mathematician as \textsc{Fourier}, once in possession of that beautiful theorem---and, according to the notes communicated by Mr \textsc{Navier}, he had been in possession of it for a very long time---it could not have been difficult to base the organization of the technique for the numerical solution of equations on it. This development is given with great completeness and detail. More practised readers might perhaps prefer a somewhat more condensed presentation and the removal of some repetitions; the less practised will welcome the many well-chosen and fully treated examples. In any case, this work secures \textsc{Fourier}'s name an honourable place in this branch of mathematics too, such as he has long held in others.\par
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage\SourceLeaf{132}\pdfbookmark[0]{General Investigations of the Infinite Series}{en-sixth-paper}\hypertarget{en-sixth-paper}{}\zlabel{en-sixth-paper}\thispagestyle{empty}
\begin{center}
GENERAL INVESTIGATIONS

\medskip
OF THE INFINITE SERIES
\[
\begin{aligned}&1+\frac{\alpha\beta}{1\mathbin{.}\gamma}x\\
&{}+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\mathbin{.}2\mathbin{.}\gamma(\gamma+1)}xx\\
&{}+\frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\mathbin{.}2\mathbin{.}3\mathbin{.}\gamma(\gamma+1)(\gamma+2)}x^3+\mathrm{etc.}
\end{aligned}
\]
\bigskip
FIRST PART

\bigskip
B Y

\bigskip
CARL FRIEDRICH GAUSS

\bigskip
PRESENTED TO THE ROYAL SOCIETY OF SCIENCES ON 30 JANUARY 1812.

\bigskip
\rule{0.7\linewidth}{0.4pt}

Recent Commentaries of the Royal Society of Sciences at Göttingen. Vol.~\textsc{ii}.

Göttingen \textsc{mdcccxiii}.

\rule{0.7\linewidth}{0.4pt}
\end{center}

\clearpage\selectlanguage{english}\fancyhead[L]{\small GENERAL INVESTIGATIONS}
\SourceLeaf{134}
\begin{center}
GENERAL INVESTIGATIONS

\medskip
OF THE INFINITE SERIES
\[
\begin{aligned}&1+\frac{\alpha\beta}{1\mathbin{.}\gamma}x\\
&{}+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\mathbin{.}2\mathbin{.}\gamma(\gamma+1)}xx\\
&{}+\frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\mathbin{.}2\mathbin{.}3\mathbin{.}\gamma(\gamma+1)(\gamma+2)}x^3+\mathrm{etc.}
\end{aligned}
\]
FIRST PART.

\medskip
\rule{0.13\linewidth}{0.4pt}

\medskip
\textit{INTRODUCTION.}

\end{center}
\SixthArticle{1}
The series that we undertake to investigate in this paper can be regarded as a function of four quantities $\alpha,\beta,\gamma,x$, which we shall call its \textit{elements}, distinguishing them in order as the first element $\alpha$, the second $\beta$, the third $\gamma$ and the fourth $x$. Clearly, the first element can be interchanged with the second. Thus, if for brevity we denote our series by $F(\alpha,\beta,\gamma,x)$, we shall have $F(\beta,\alpha,\gamma,x)=F(\alpha,\beta,\gamma,x)$.

\SixthArticle{2}
When definite values are assigned to the elements $\alpha,\beta,\gamma$, our series becomes a function of the single variable $x$. It clearly terminates after the $1-\alpha^{\mathrm{th}}$ or $1-\beta^{\mathrm{th}}$ term if $\alpha-1$ or $\beta-1$ is a negative integer, but in the remaining cases it continues to infinity. In the former case the series represents a rational algebraic function; in the latter it usually represents a transcendental function. The third element $\gamma$ must be neither a negative integer nor $=0$, so that we do not encounter infinitely large terms.
\SourceLeaf{135}
\SixthArticle{3}
The coefficients of the powers $x^m$, $x^{m+1}$ in our series are in the ratio
\[
1+\frac{\gamma+1}{m}+\frac{\gamma}{mm}:1+\frac{\alpha+\beta}{m}+\frac{\alpha\beta}{mm}
\]
and therefore their ratio comes closer to unity as $m$ is taken larger. Thus, if a definite value is also assigned to the fourth element $x$, convergence or divergence will depend on its nature. Whenever $x$ is assigned a real value, positive or negative, smaller than unity, the series will certainly converge, if not from the very beginning, then after a certain interval, and will lead to a finite, completely determined sum. The same will happen for an imaginary value of $x$ of the form $a+b\BareRoot{-1}$ whenever $aa+bb<1$. Conversely, for a real value of $x$ greater than unity, or an imaginary value of the form $a+b\BareRoot{-1}$ whenever $aa+bb>1$, the series will necessarily diverge, if not at once, then after a certain interval, so that there can be no question of its \textit{sum}. Finally, for the value $x=1$ (or, more generally, a value of the form $a+b\BareRoot{-1}$ whenever $aa+bb=1$), the convergence or divergence of the series will depend on the nature of $\alpha,\beta,\gamma$ themselves. We shall discuss this, and in particular the sum of the series for $x=1$, in the third Section.

It is therefore clear that, insofar as our function is defined as the sum of a series, the investigation is by its nature restricted to those cases in which the series actually converges. Thus it is a senseless question to ask what the value of the series is for a value of $x$ greater than unity. Below, however, from the fourth Section onward, we shall base our function on a higher principle that allows the most general application.

\SixthArticle{4}
Differentiating our series, with only the fourth element $x$ regarded as variable, leads to a similar function, since clearly
\[
\frac{\mathrm{d}F(\alpha,\beta,\gamma,x)}{\mathrm{d}x}
=\frac{\alpha\beta}{\gamma}F(\alpha+1,\beta+1,\gamma+1,x)
\]
The same holds for repeated differentiation.

\SixthArticle{5}
It will be worthwhile to set down here some functions that can be reduced to our series and are used very frequently throughout analysis.
\SourceLeaf{136}
\[
\begin{array}{rl}
\mathrm{I.}&(t+u)^n=t^nF(-n,\beta,\beta,-\frac{u}{t})
\end{array}
\]
where the element $\beta$ is arbitrary.
\[
\begin{array}{rl}
\mathrm{II.}&(t+u)^n+(t-u)^n=2t^nF(-\frac{1}{2}n,-\frac{1}{2}n+\frac{1}{2},\frac{1}{2},\frac{uu}{tt})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{III.}&(t+u)^n+t^n=2t^nF(-n,\omega,2\omega,-\frac{u}{t})
\end{array}
\]
where $\omega$ denotes an infinitely small quantity.
\[
\begin{array}{rl}
\mathrm{IV.}&(t+u)^n-(t-u)^n=2nt^{n-1}uF(-\frac{1}{2}n+\frac{1}{2},-\frac{1}{2}n+1,\frac{3}{2},\frac{uu}{tt})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{V.}&(t+u)^n-t^n=nt^{n-1}uF(1-n,1.\ 2,-\frac{u}{t})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{VI.}&\log(1+t)=tF(1,1,2,-t)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{VII.}&\log\frac{1+t}{1-t}=2tF(\frac{1}{2},1,\frac{3}{2},tt)
\end{array}
\]
\Needspace{6\baselineskip}
\[
\begin{array}{rl}
\mathrm{VIII.}&e^t=F(1,k,1,\frac{t}{k})=1+tF(1,k,2,\frac{t}{k})=1+t+\frac{1}{2}ttF(1,k,3,\frac{t}{k})\ \mbox{etc.}
\end{array}
\]
where $e$ denotes the base of the natural logarithms and $k$ an infinitely large number.
\[
\begin{array}{rl}
\mathrm{IX.}&e^t+e^{-t}=2F(k,k^{\prime},\frac{1}{2},\frac{tt}{4kk^{\prime}})
\end{array}
\]
where $k$, $k^{\prime}$ denote infinitely large numbers.
\[
\begin{array}{rl}
\mathrm{X.}&e^t-e^{-t}=2tF(k,k^{\prime},\frac{3}{2},\frac{tt}{4kk^{\prime}})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XI.}&\sin t=tF(k,k^{\prime},\frac{3}{2},-\frac{tt}{4kk^{\prime}})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XII.}&\cos t=F(k,k^{\prime},\frac{1}{2},-\frac{tt}{4kk^{\prime}})
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XIII.}&t=\sin t.\ F(\frac{1}{2},\frac{1}{2},\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XIV.}&t=\sin t.\ \cos t.\ F(1,1,\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XV.}&t=\mathrm{tang}\,t.\ F(\frac{1}{2},1,\frac{3}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XVI.}&\sin nt=n\sin t.\ F(\frac{1}{2}n+\frac{1}{2},-\frac{1}{2}n+\frac{1}{2},\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XVII.}&\sin nt=n\sin t.\ \cos t.\ F(\frac{1}{2}n+1,-\frac{1}{2}n+1,\frac{3}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XVIII.}&\sin nt=n\sin t.\ \cos t^{n-1}F(-\frac{1}{2}n+1,-\frac{1}{2}n+\frac{1}{2},\frac{3}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XIX.}&\sin nt=n\sin t.\ \cos t^{-n-1}F(\frac{1}{2}n+1,\frac{1}{2}n+\frac{1}{2},\frac{3}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XX.}&\cos nt=F(\frac{1}{2}n,-\frac{1}{2}n,\frac{1}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XXI.}&\cos nt=\cos t.\ F(\frac{1}{2}n+\frac{1}{2},-\frac{1}{2}n+\frac{1}{2},\frac{1}{2},\sin t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XXII.}&\cos nt=\cos t^nF(-\frac{1}{2}n,-\frac{1}{2}n+\frac{1}{2},\frac{1}{2},-\mathrm{tang}\,t^2)
\end{array}
\]
\[
\begin{array}{rl}
\mathrm{XXIII.}&\cos nt=\cos t^{-n}F(\frac{1}{2}n+\frac{1}{2},\frac{1}{2}n,\frac{1}{2},-\mathrm{tang}\,t^2)
\end{array}
\]

\SourceLeaf{137}
\SixthArticle{6}
The preceding functions are algebraic functions and transcendental functions depending on logarithms and the circle. We do not undertake our \textit{general} investigation for the sake of \textit{these}, however, but rather to advance the theory of higher transcendental functions, of which our series embraces a very extensive class. Among infinitely many others, this class includes the coefficients obtained by expanding the function $(aa+bb-2ab\cos\varphi)^{-n}$ into a series proceeding according to the cosines of the angles $\varphi$, $2\varphi$, $3\varphi$ etc. We shall discuss these \textit{in particular} more fully on another occasion. These coefficients can be reduced to the form of our series in several ways. Namely, setting
\[
(aa+bb-2ab\cos\varphi)^{-n}=\Omega=A+2A^{\prime}\cos\varphi+2A^{\prime\prime}\cos2\varphi+2A^{\prime\prime\prime}\cos3\varphi+\mbox{etc.}
\]
\Needspace{10\baselineskip}
we have, \textit{first},
\[
\begin{array}{rl}
A&=a^{-2n}F(n,n,1,\frac{bb}{aa})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=na^{-2n-1}bF(n,n+1,2,\frac{bb}{aa})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}a^{-2n-2}bbF(n,n+2,3,\frac{bb}{aa})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}a^{-2n-3}b^3F(n,n+3,4.\ \frac{bb}{aa})
\end{array}
\]
\begin{center}etc.\end{center}
For if $aa+bb-2ab\cos\varphi$ is regarded as the product of $a-br$ and $a-br^{-1}$ (where $r$ denotes the quantity $\cos\varphi+\sin\varphi.\BareRoot{-1}$), then $\Omega$ becomes equal to the product
\[
\begin{array}{rl}
\mbox{of}&a^{-2n}
\end{array}
\]
\[
\begin{array}{rl}
\mbox{and}&1+n\frac{br}{a}+\frac{n(n+1)}{1\mathbin{.}2}.\ \frac{bbrr}{aa}+\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}.\ \frac{b^3r^3}{a^3}+\mbox{etc.}
\end{array}
\]
\[
\begin{array}{rl}
\mbox{and}&1+n\frac{br^{-1}}{a}+\frac{n(n+1)}{1\mathbin{.}2}.\ \frac{bbr^{-2}}{aa}+\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}.\ \frac{b^3r^{-3}}{a^3}+\mbox{etc.}
\end{array}
\]
Since this product must be identical with
\[
A+A^{\prime}(r+r^{-1})+A^{\prime\prime}(rr+r^{-2})+A^{\prime\prime\prime}(r^3+r^{-3})
\]
the values given above follow at once.

Further, we have, \textit{second},
\SourceLeaf{138}
\[
\begin{array}{rl}
A&=(aa+bb)^{-n}F(\frac12 n,\frac12 n+\frac12 .\,1,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=n(aa+bb)^{-n-1}abF(\frac12 n+\frac12,\frac12 n+1,2,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}(aa+bb)^{-n-2}aabbF(\frac12 n+1,\frac12 n+\frac32,3,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}(aa+bb)^{-n-3}a^3b^3F(\frac12 n+\frac32,\frac12 n+2,4,\frac{4aabb}{(aa+bb)^2})
\end{array}
\]
\begin{center}etc.\end{center}
These values are readily deduced from
\[
\Omega(aa+bb)^n=1+n(r+r^{-1})\frac{ab}{aa+bb}+\frac{n(n+1)}{1\mathbin{.}2}(r+r^{-1})^2\frac{aabb}{(aa+bb)^2}+\mathrm{etc.}
\]
\Needspace{10\baselineskip}
\textit{Third},
\[
\begin{array}{rl}
A&=(a+b)^{-2n}F(n,\frac12,1,\frac{4ab}{(a+b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=n(a+b)^{-2n-2}abF(n+1,\frac32,3,\frac{4ab}{(a+b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}(a+b)^{-2n-4}aabbF(n+2,\frac52,5,\frac{4ab}{(a+b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}(a+b)^{-2n-6}a^3b^3F(n+3,\frac72,7,\frac{4ab}{(a+b)^2})
\end{array}
\]
\begin{center}etc.\end{center}
Finally, \textit{fourth},
\[
\begin{array}{rl}
A&=(a-b)^{-2n}F(n,\frac12,1,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime}&=n(a-b)^{-2n-2}abF(n+1,\frac32,3,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime}&=\frac{n(n+1)}{1\mathbin{.}2}(a-b)^{-2n-4}aabbF(n+2,\frac52,5,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\[
\begin{array}{rl}
A^{\prime\prime\prime}&=\frac{n(n+1)(n+2)}{1\mathbin{.}2\mathbin{.}3}(a-b)^{2n-6}a^3b^3F(n+3,\frac72,7,-\frac{4ab}{(a-b)^2})
\end{array}
\]
\begin{center}etc.\end{center}
Both those values and these are readily obtained from
\[
\begin{array}{rl}
\Omega(a+b)^{2n}&=(1-\frac{4ab\cos\frac12\varphi^2}{(a+b)^2})^{-n}
\end{array}
\]
\[
\begin{array}{rl}
&=1+n\frac{ab}{(a+b)^2}(r^{\frac12}+r^{-\frac12})^2+\frac{n(n+1)}{1\mathbin{.}2}\mathbin{.}\frac{aabb}{(a+b)^4}(r^{\frac12}+r^{-\frac12})^4+\mathrm{etc.}
\end{array}
\]
\[
\begin{array}{rl}
\Omega(a-b)^{2n}&=(1+\frac{4ab\sin\frac12\varphi^2}{(a-b)^2})^{-n}
\end{array}
\]
\[
\begin{array}{rl}
&=1+n\frac{ab}{(a-b)^2}(r^{\frac12}-r^{-\frac12})^2+\frac{n(n+1)}{1\mathbin{.}2}\mathbin{.}\frac{aabb}{(a-b)^4}(r^{\frac12}-r^{-\frac12})^4+\mathrm{etc.}
\end{array}
\]
\begin{center}\rule{.23\linewidth}{.4pt}\end{center}

\par\Needspace{14\baselineskip}
\SourceLeaf{139}
\begin{center}\textit{FIRST SECTION.}\\[4pt]
\textit{Relations between contiguous functions:}\end{center}
\SixthArticle{7}
We call a \textit{function} \textit{contiguous} to $F(\alpha,\beta,\gamma,x)$ if it arises from that function by increasing or decreasing the first, second or third element by unity, while the other three elements remain unchanged. Thus the primary function $F(\alpha,\beta,\gamma,x)$ gives six contiguous functions, and between any two of these and the primary function itself there is a very simple linear equation. We set out these fifteen equations here, omitting for brevity the fourth element, which is always understood to be $=x$, and denoting the primary function simply by $F$.
\[
\begin{array}{rcl}
{[1]}&0=&(\gamma-2\alpha-(\beta-\alpha)x)F+\alpha(1-x)F(\alpha+1,\beta,\gamma)\\
&&{}-(\gamma-\alpha)F(\alpha-1,\beta,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[2]}&0=&(\beta-\alpha)F+\alpha F(\alpha+1,\beta,\gamma)-\beta F(\alpha,\beta+1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[3]}&0=&(\gamma-\alpha-\beta)F+\alpha(1-x)F(\alpha+1,\beta,\gamma)-(\gamma-\beta)F(\alpha,\beta-1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[4]}&0=&\gamma(\alpha-(\gamma-\beta)x)F-\alpha\gamma(1-x)F(\alpha+1,\beta,\gamma)\\
&&{}+(\gamma-\alpha)(\gamma-\beta)xF(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[5]}&0=&(\gamma-\alpha-1)F+\alpha F(\alpha+1,\beta,\gamma)-(\gamma-1)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[6]}&0=&(\gamma-\alpha-\beta)F-(\gamma-\alpha)F(\alpha-1,\beta,\gamma)+\beta(1-x)F(\alpha,\beta+1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[7]}&0=&(\beta-\alpha)(1-x)F-(\gamma-\alpha)F(\alpha-1,\beta,\gamma)+(\gamma-\beta)F(\alpha,\beta-1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[8]}&0=&\gamma(1-x)F-\gamma F(\alpha-1,\beta,\gamma)+(\gamma-\beta)xF(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[9]}&0=&(\alpha-1-(\gamma-\beta-1)x)F+(\gamma-\alpha)F(\alpha-1,\beta,\gamma)\\
&&{}-(\gamma-1)(1-x)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[10]}&0=&(\gamma-2\beta+(\beta-\alpha)x)F+\beta(1-x)F(\alpha,\beta+1,\gamma)\\
&&{}-(\gamma-\beta)F(\alpha,\beta-1,\gamma)
\end{array}
\]
\[
\begin{array}{rcl}
{[11]}&0=&\gamma(\beta-(\gamma-\alpha)x)F-\beta\gamma(1-x)F(\alpha,\beta+1,\gamma)\\
&&{}-(\gamma-\alpha)(\gamma-\beta)F(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[12]}&0=&(\gamma-\beta-1)F+\beta F(\alpha,\beta+1,\gamma)-(\gamma-1)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[13]}&0=&\gamma(1-x)F-\gamma F(\alpha,\beta-1,\gamma)+(\gamma-\alpha)xF(\alpha,\beta,\gamma+1)
\end{array}
\]
\[
\begin{array}{rcl}
{[14]}&0=&(\beta-1-(\gamma-\alpha-1)x)F+(\gamma-\beta)F(\alpha,\beta-1,\gamma)\\
&&{}-(\gamma-1)(1-x)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\[
\begin{array}{rcl}
{[15]}&0=&\gamma(\gamma-1-(2\gamma-\alpha-\beta-1)x)F\\
&&{}+(\gamma-\alpha)(\gamma-\beta)xF(\alpha,\beta,\gamma+1)\\
&&{}-\gamma(\gamma-1)(1-x)F(\alpha,\beta,\gamma-1)
\end{array}
\]
\SixthArticle{8}
Now for the proof of these formulas. Let
\[
\frac{(\alpha+1)(\alpha+2)\mathinner{.\,.\,.}(\alpha+m-1)\beta(\beta+1)\mathinner{.\,.\,.\,.\,.}(\beta+m-2)}{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}m\mathbin{.}\gamma(\gamma+1)\mathinner{.\,.\,.\,.\,.}(\gamma+m-1)}=M
\].
\SourceLeaf{140}
Then the coefficient of the power $x^m$ is
\[
\begin{array}{lll}
\mbox{in }F&.\quad.\quad.\quad.\quad.\quad.&\alpha(\beta+m-1)M\\
\mbox{in }F(\alpha,\beta-1,\gamma)&.\quad.&\alpha(\beta-1)M\\
\mbox{in }F(\alpha+1,\beta,\gamma)&.\quad.&(\alpha+m)(\beta+m-1)M\\
\mbox{in }F(\alpha,\beta,\gamma-1)&.\quad.&\frac{\alpha(\beta+m-1)(\gamma+m-1)M}{\gamma-1}
\end{array}
\]
while the coefficient of the power $x^{m-1}$ in $F(\alpha+1,\beta,\gamma)$, or the coefficient of the power $x^m$ in $xF(\alpha+1,\beta,\gamma)$,
\[
=m(\gamma+m-1)M
\]
The truth of formulas 5 and 3 follows at once. Interchanging $\alpha$ and $\beta$ gives formula 12 from 5, and elimination between these two gives 2. In the same way, the same interchange gives 6 from 3; combining 6 and 12 gives 9, and interchange then gives 14; combining these gives 7. Finally, 2 and 6 give 1, and interchange then gives 10. Formula 8 can be derived by considering the coefficients, as formulas 5 and 3 were above (and, if desired, \textit{all} 15 formulas could be obtained in the same way), or more elegantly from those already known, as follows. Replacing the element $\alpha$ by $\alpha-1$ and $\gamma$ by $\gamma+1$ in formula 5 gives
\[
0=(\gamma-\alpha+1)F(\alpha-1,\beta,\gamma+1)+(\alpha-1)F(\alpha,\beta,\gamma+1)-\gamma F(\alpha-1,\beta,\gamma)
\]
Replacing only $\gamma$ by $\gamma+1$ in formula 9, however, gives
\[
\begin{aligned}0={}&(\alpha-1-(\gamma-\beta)x)F(\alpha,\beta,\gamma+1)\\
&{}+(\gamma-\alpha+1)F(\alpha-1,\beta,\gamma+1)-\gamma(1-x)F(\alpha,\beta,\gamma)\end{aligned}
\]
Subtracting these formulas immediately gives 8, and interchange then gives 13. From 1 and 8 comes 4, and interchange then gives 11. Finally, 8 and 9 give 15.
\SixthArticle{9}
If $\alpha^{\prime}-\alpha$, $\beta^{\prime}-\beta$, $\gamma^{\prime}-\gamma$, as well as $\alpha^{\prime\prime}-\alpha$, $\beta^{\prime\prime}-\beta$, $\gamma^{\prime\prime}-\gamma$, are integers (positive or negative), it is possible to pass from the function $F(\alpha,\beta,\gamma)$ to the function $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$, and likewise from this to the function $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$, through a sequence of similar functions, each contiguous to the preceding and following one. Namely, first one element, for example $\alpha$, is repeatedly changed by unity until $F(\alpha,\beta,\gamma)$ becomes $F(\alpha^{\prime},\beta,\gamma)$; then the second element is changed until\SourceLeaf{141}
$F(\alpha^{\prime},\beta^{\prime},\gamma)$ is reached, and finally the third element is changed until $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$ is reached; and likewise from this to $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$. Since Article 7 gives linear equations between the first, second and third functions, and in general between any three successive functions of this sequence, it is easy to see that elimination can yield a linear equation between the functions $F(\alpha,\beta,\gamma)$, $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$, $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$. Thus, generally speaking, from two functions whose first three elements differ by integers, any other function with the same property can be derived, provided the fourth element remains the same. Here, however, it is enough for us to have established this remarkable truth in general; we do not dwell here on shortcuts by which the operations needed for this purpose can be made as brief as possible.
\SixthArticle{10}
Suppose, for example, that the functions
\[
F(\alpha,\beta,\gamma),\ F(\alpha+1,\beta+1,\gamma+1),\ F(\alpha+2,\beta+2,\gamma+2)
\]
are given, and a linear equation between them is required. Let us connect them by contiguous functions as follows:
\[
\begin{array}{rl}
F(\alpha,\varbeta,\gamma)&=F
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta,\gamma)&=F^{\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta+1,\gamma)&=F^{\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta+1,\gamma+1)&=F^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+1,\gamma+1)&=F^{\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+2,\gamma+1)&=F^{\prime\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+2,\gamma+2)&=F^{\prime\prime\prime\prime\prime\prime}
\end{array}
\]
We thus have five linear equations (from formulas 6, 13, 5 of Article 7):
\[
\begin{array}{rcl}
\mathrm{I.}&0=&(\gamma-\alpha-1)F-(\gamma-\alpha-1-\varbeta)F^{\prime}-\varbeta(1-x)F^{\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{II.}&0=&\gamma F^{\prime}-\gamma(1-x)F^{\prime\prime}-(\gamma-\alpha-1)xF^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{III.}&0=&\gamma F^{\prime\prime}-(\gamma-\alpha-1)F^{\prime\prime\prime}-(\alpha+1)F^{\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{IV.}&0=&(\gamma-\alpha-1)F^{\prime\prime\prime}-(\gamma-\alpha-2-\varbeta)F^{\prime\prime\prime\prime}-(\varbeta+1)(1-x)F^{\prime\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{V.}&0=&(\gamma+1)F^{\prime\prime\prime\prime}-(\gamma+1)(1-x)F^{\prime\prime\prime\prime\prime}-(\gamma-\alpha-1)xF^{\prime\prime\prime\prime\prime\prime}
\end{array}
\]
Eliminating $F^{\prime}$ from I and II gives

\SourceLeaf{142}
\[
\mathrm{VI.}\quad 0=\gamma F-\gamma(1-x)F^{\prime\prime}-(\gamma-\alpha-\varbeta-1)xF^{\prime\prime\prime}
\]
Eliminating $F^{\prime\prime}$ from this and III gives
\[
\mathrm{VII.}\quad 0=\gamma F-(\gamma-\alpha-1-\varbeta x)F^{\prime\prime\prime}-(\alpha+1)(1-x)F^{\prime\prime\prime\prime}
\]
Further, eliminating $F^{\prime\prime\prime\prime\prime}$ from IV and V gives
\[
\mathrm{VIII.}\quad 0=(\gamma+1)F^{\prime\prime\prime}-(\gamma+1)F^{\prime\prime\prime\prime}+(\varbeta+1)xF^{\prime\prime\prime\prime\prime\prime}
\]
Eliminating $F^{\prime\prime\prime\prime}$ from this and VII gives
\[
\begin{aligned}&\mathrm{IX.}\quad 0=\gamma(\gamma+1)F\\&{}-(\gamma+1)(\gamma-(\alpha+\varbeta+1)x)F^{\prime\prime\prime}\\&{}-(\alpha+1)(\varbeta+1)x(1-x)F^{\prime\prime\prime\prime\prime\prime}\end{aligned}
\]

\SixthArticle{11}
If we wished to exhaust all relations between three functions $F(\alpha,\beta,\gamma)$, $F(\alpha+\lambda,\beta+\mu,\gamma+\nu)$, $F(\alpha+\lambda^{\prime},\beta+\mu^{\prime},\gamma+\nu^{\prime})$, in which $\lambda,\mu,\nu,\lambda^{\prime},\mu^{\prime},\nu^{\prime}$ are either $=0$, $=+1$ or $=-1$, the number of formulas would rise to 325. Such a collection, at least of the simpler among these formulas, would not be useless. Here, however, it may suffice to have included just a few, which anyone will be able to prove for themselves without difficulty, either from the formulas of Article 7 or, if they prefer, in the same way as the first two of those were obtained in Article 8.
\[
\begin{aligned}&[16]\quad F(\alpha,\beta,\gamma)-F(\alpha,\beta,\gamma-1)\\&{}=-\frac{\alpha\beta x}{\gamma(\gamma-1)}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[17]\quad F(\alpha,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{\alpha x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[18]\quad F(\alpha+1,\beta,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{\beta x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[19]\quad F(\alpha,\beta+1,\gamma+1)-F(\alpha,\beta,\gamma)\\&{}=\frac{\alpha(\gamma-\beta)x}{\gamma(\gamma+1)}F(\alpha+1,\beta+1,\gamma+2)
\end{aligned}
\]
\[
\begin{aligned}&[20]\quad F(\alpha+1,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\&{}=\frac{\beta(\gamma-\alpha)x}{\gamma(\gamma+1)}F(\alpha+1,\beta+1,\gamma+2)
\end{aligned}
\]
\[
\begin{aligned}&[21]\quad F(\alpha-1,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{(\alpha-\beta-1)x}{\gamma}F(\alpha,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[22]\quad F(\alpha+1,\beta-1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{(\beta-\alpha-1)x}{\gamma}F(\alpha+1,\beta,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[23]\quad F(\alpha-1,\beta+1,\gamma)-F(\alpha+1,\beta-1,\gamma)\\&{}=\frac{(\alpha-\beta)x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\SourceLeaf{143}
\par\Needspace{9\baselineskip}\pdfbookmark[1]{Continued fractions}{en-sixth-section-2}\begin{center}\textbf{\textit{SECOND SECTION.}}\\[6pt]\textbf{\textit{Continued fractions.}}\end{center}
\SixthArticle{12}
Denote
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}\quad\hbox{by}\quad G(\alpha,\beta,\gamma,x)
\]
Then
\[
\frac{F(\alpha+1,\beta,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}=\frac{F(\beta,\alpha+1,\gamma+1,x)}{F(\beta,\alpha,\gamma,x)}=G(\beta,\alpha,\gamma,x)
\]
and hence dividing equation 19 by $F(\alpha,\beta+1,\gamma+1,x)$ gives
\[
1-\frac{1}{G(\alpha,\beta,\gamma,x)}=\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,G(\beta+1,\alpha,\gamma+1,x)
\]
or
\[
[24]\qquad G(\alpha,\beta,\gamma,x)=\cfrac{1}{1-\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,G(\beta+1,\alpha,\gamma+1,x)}
\]
and since likewise
\[
G(\beta+1,\alpha,\gamma+1,x)=\cfrac{1}{1-\frac{(\beta+1)(\gamma+1-\alpha)}{(\gamma+1)(\gamma+2)}x\,G(\alpha+1,\beta+1,\gamma+2,x)}
\]
etc., the following continued fraction results for $G(\alpha,\beta,\gamma,x)$:
\[
[25]\qquad\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\cfrac{ax}{1-\cfrac{bx}{1-\cfrac{cx}{1-\cfrac{dx}{1-\hbox{etc.}}}}}}
\]
where
\[
\begin{array}{ll}
a=\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}&b=\frac{(\beta+1)(\gamma+1-\alpha)}{(\gamma+1)(\gamma+2)}\\[6pt]
c=\frac{(\alpha+1)(\gamma+1-\beta)}{(\gamma+2)(\gamma+3)}&d=\frac{(\beta+2)(\gamma+2-\alpha)}{(\gamma+3)(\gamma+4)}\\[6pt]
e=\frac{(\alpha+2)(\gamma+2-\beta)}{(\gamma+4)(\gamma+5)}&f=\frac{(\beta+3)(\gamma+3-\alpha)}{(\gamma+5)(\gamma+6)}
\end{array}
\]
etc.; its law of progression is evident.

Further, equations 17, 18, 21, 22 give
\SourceLeaf{144}
\[
\begin{array}{rl}
[26]&\frac{F(\alpha,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{\alpha x}{\gamma}G(\beta+1,\alpha,\gamma,x)}\\[12pt]
[27]&\frac{F(\alpha+1,\beta,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{\beta x}{\gamma}G(\alpha+1,\beta,\gamma,x)}\\[12pt]
[28]&\frac{F(\alpha-1,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{(\alpha-\beta-1)x}{\gamma}G(\beta+1,\alpha-1,\gamma,x)}\\[12pt]
[29]&\frac{F(\alpha+1,\beta-1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{(\beta-\alpha-1)x}{\gamma}G(\alpha+1,\beta-1,\gamma,x)}
\end{array}
\]
Thus, substituting for the function $G$ its values as continued fractions gives as many new continued fractions.

Moreover, it is evident that the continued fraction in formula 25 terminates if any of the numbers $\alpha,\beta,\gamma-\alpha,\gamma-\beta$ is a negative integer, but otherwise continues indefinitely.
\SixthArticle{13}
The continued fractions obtained in the preceding article are of the greatest importance, and it can be asserted that hardly any continued fractions following an evident law have so far been found by analysts which are not included in ours as special cases. Particularly noteworthy is the case in which $\beta=0$ is set in formula 25. This gives $F(\alpha,\beta,\gamma,x)=1$, and so, on writing $\gamma-1$ for $\gamma$,
\[
\begin{aligned}
{}[30]\quad F(\alpha,1,\gamma)&=1+\frac{\alpha}{\gamma}x+\frac{\alpha(\alpha+1)}{\gamma(\gamma+1)}xx\\&{}+\frac{\alpha(\alpha+1)(\alpha+2)}{\gamma(\gamma+1)(\gamma+2)}x^3+\hbox{etc.}\\[9pt]
&=\cfrac{1}{1-\cfrac{ax}{1-\cfrac{bx}{1-\cfrac{cx}{1-\cfrac{dx}{1-\hbox{etc.}}}}}}
\end{aligned}
\]
where
\[
\begin{array}{ll}
a=\frac{\alpha}{\gamma}&b=\frac{\gamma-\alpha}{\gamma(\gamma+1)}\\[6pt]
c=\frac{(\alpha+1)\gamma}{(\gamma+1)(\gamma+2)}&d=\frac{2(\gamma+1-\alpha)}{(\gamma+2)(\gamma+3)}\\[6pt]
e=\frac{(\alpha+2)(\gamma+1)}{(\gamma+3)(\gamma+4)}&f=\frac{3(\gamma+2-\alpha)}{(\gamma+4)(\gamma+5)}
\end{array}
\]
\begin{center}etc.\end{center}

\SourceLeaf{145}
\SixthArticle{14}

It will be worth adding a few special cases here. Setting $t=1$, $\beta=1$ in formula I of Article 5 gives
\[
[31]\qquad
(1+u)^n=
\cfrac{1}{1-\cfrac{nu}{1+\cfrac{\frac{n+1}{2}u}{1-\cfrac{\frac{n-1}{2\cdot3}u}{1+\cfrac{\frac{2(n+2)}{3\cdot4}u}{1-\cfrac{\frac{2(n-2)}{4\cdot5}u}{1+\mathrm{etc.}}}}}}}
\]

Formulas VI, VII of Article 5 give
\[
[32]\qquad
\log(1+t)=
\cfrac{t}{1+\cfrac{\frac12t}{1+\cfrac{\frac16t}{1+\cfrac{\frac26t}{1+\cfrac{\frac2{10}t}{1+\cfrac{\frac3{10}t}{1+\cfrac{\frac3{14}t}{1+\mathrm{etc.}}}}}}}}
\]
\[
[33]\qquad
\log\cfrac{1+t}{1-t}=
\cfrac{2t}{1-\cfrac{\frac13tt}{1-\cfrac{\frac{2\cdot2}{3\cdot5}tt}{1-\cfrac{\frac{3\cdot3}{5\cdot7}tt}{1-\cfrac{\frac{4\cdot4}{7\cdot9}tt}{1-\mathrm{etc.}}}}}}
\]
Changing the signs $-$ here to $+$ gives a continued fraction for the arctangent of $t$.
\par
Further, we have
\[
[34]\qquad
e^t=
\cfrac{1}{1-\cfrac{t}{1+\cfrac{\frac13t}{1-\cfrac{\frac16t}{1+\cfrac{\frac16t}{1-\cfrac{\frac1{10}t}{1+\cfrac{\frac1{10}t}{1-\mathrm{etc.}}}}}}}}
\]
\SourceLeaf{146}
\[
[35]\qquad
t=
\cfrac{\sin t\cos t}{1-\cfrac{\frac{1\cdot2}{1\cdot3}\sin t^2}{1-\cfrac{\frac{1\cdot2}{3\cdot5}\sin t^2}{1-\cfrac{\frac{3\cdot4}{5\cdot7}\sin t^2}{1-\cfrac{\frac{3\cdot4}{7\cdot9}\sin t^2}{1-\cfrac{\frac{5\cdot6}{9\cdot11}\sin t^2}{1-\mathrm{etc.}}}}}}}
\]

Setting $\alpha=3$, $\gamma=\frac52$ in formula 30 immediately gives the continued fraction proposed in Article 90 of the \textit{Theoria motus corporum coelestium}. Two other continued fractions were given there, and it seemed appropriate to supply their derivation on this occasion. With
\[
Q=1-\cfrac{\frac{5\cdot8}{7\cdot9}x}{1-\cfrac{\frac{1\cdot4}{9\cdot11}x}{1-\frac{7\cdot10}{11\cdot13}x\ \mathrm{etc.}}}
\]
the cited passage gives $\displaystyle x-\xi=\cfrac{x}{1+\frac{2x}{35Q}}=\frac{xQ}{Q+\frac2{35}x}$, and hence
\[
\xi=\frac{\frac2{35}xx}{Q+\frac2{35}x}
\]
\Needspace{17\baselineskip}
which is the first formula. The second is obtained as follows. With
\[
R=1-\cfrac{\frac{1\cdot4}{7\cdot9}x}{1-\cfrac{\frac{5\cdot8}{9\cdot11}x}{1-\cfrac{\frac{3\cdot6}{11\cdot13}x}{1-\frac{7\cdot10}{13\cdot15}x\ \mathrm{etc.}}}}
\]
formula 25 gives
\[
\frac1R=G(\frac12,\frac32,\frac72,x),
\qquad\mbox{and}\qquad
\frac1Q=G(\frac52,-\frac12,\frac72,x)
\]
Hence
\SourceLeaf{147}
\[
\begin{array}{rcl}
RF(\frac12,\frac52,\frac92,x)&=&F(\frac12,\frac32,\frac72,x)\\[4pt]
QF(\frac52,\frac12,\frac92,x)&=&F(\frac52,-\frac12,\frac72,x)
\end{array}
\]
or, interchanging the first element with the second,
\[
QF(\frac12,\frac52,\frac92,x)=F(-\frac12,\frac52,\frac72,x)
\]
\par
But by equation 21 we have
\[
F(-\frac12,\frac52,\frac72,x)-F(\frac12,\frac32,\frac72,x)
=-\frac47xF(\frac12,\frac52,\frac92,x)
\]
which gives $Q=R-\frac47x$. Substituting this value into the formula given above yields
\[
\xi=\frac{\frac2{35}xx}{R-\frac{18}{35}x}
\]
which is the second formula.
\par
Setting $\alpha=\frac mn$, $x=-\gamma nt$ in formula 30 gives, for an infinitely large value of $\gamma$,
\[
\begin{aligned}
{}[36]\qquad F(\frac mn,1,\gamma,-\gamma nt)
&=1-mt+m(m+n)tt\\&{}-m(m+n)(m+2n)t^3+\mathrm{etc.}\\[8pt]
&=\displaystyle\cfrac{1}{1+\cfrac{mt}{1+\cfrac{nt}{1+\cfrac{(m+n)t}{1+\cfrac{2nt}{1+\cfrac{(m+2n)t}{1+3nt\ \mathrm{etc.}}}}}}}
\end{aligned}
\]
\begin{center}\rule{0.27\textwidth}{0.4pt}\end{center}

\par\Needspace{9\baselineskip}\pdfbookmark[1]{On the sum of the series}{en-sixth-section-3}\begin{center}
\textit{THIRD SECTION.}\\[6pt]
\textit{On the sum of our series when the fourth element is set $=1$, with a discussion of certain other}\\
\textit{transcendental functions at the same time.}\\[6pt]
\end{center}
\SixthArticle{15}

Whenever the elements $\alpha,\beta,\gamma$ are all positive quantities, all the coefficients of powers of the fourth element $x$ are positive. If, however, one or another of those elements is negative, all the coefficients will have the same sign at least from some power $x^m$ onwards, provided $m$ is taken greater than the absolute value of the largest negative element. It also follows at once that the sum of the series for
\SourceLeaf{148}
$x=1$ cannot be finite unless the coefficients, at least after a certain term, diminish towards zero, or, to speak in the customary language of analysts, unless the coefficient of the term $x^{\infty}$ is $=0$. We shall show, with full rigour for the benefit of those who favour the rigorous methods of the ancient geometers,

\textit{first}, that the coefficients (unless the series terminates) grow without bound whenever $\alpha+\beta-\gamma-1$ is a positive quantity;

\textit{second}, that the coefficients steadily converge towards a finite limit whenever $\alpha+\beta-\gamma-1=0$;

\textit{third}, that the coefficients diminish towards zero whenever $\alpha+\beta-\gamma-1$ is a negative quantity;

\textit{fourth}, that the sum of our series for $x=1$, despite the convergence in the third case, is infinite whenever $\alpha+\beta-\gamma$ is a positive quantity or $=0$;

\textit{fifth}, that the sum is \textit{finite} whenever $\alpha+\beta-\gamma$ is a negative quantity.

\SixthArticle{16}
We shall apply this investigation more generally to an infinite series $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ etc. formed so that the quotients $\frac{M^{\prime}}{M},\frac{M^{\prime\prime}}{M^{\prime}},\frac{M^{\prime\prime\prime}}{M^{\prime\prime}}$ etc. are respectively the values of the fraction
\[
\frac{t^{\lambda}+At^{\lambda-1}+Bt^{\lambda-2}+Ct^{\lambda-3}+\mathrm{etc.}}
{t^{\lambda}+at^{\lambda-1}+bt^{\lambda-2}+ct^{\lambda-3}+\mathrm{etc.}}
\]
for $t=m$, $t=m+1$, $t=m+2$ etc. For brevity we shall denote the numerator of this fraction by $P$ and its denominator by $p$. We shall also suppose that $P,p$ are not identical, or that the differences $A-a,B-b,C-c$ etc. do not all vanish together.

I. Whenever the first nonvanishing one of the differences $A-a,B-b,C-c$ etc. is positive, a bound $l$ can be assigned such that, as soon as the value of $t$ exceeds it, the values of the functions $P$ and $p$ will certainly always be positive, with $P>p$. This evidently occurs if $l$ is taken to be the largest real root of the equation $p(P-p)=0$; if that equation has no real roots at all, the property holds for all values of $t$. Thus, in the series $\frac{M^{\prime}}{M},\frac{M^{\prime\prime}}{M^{\prime}},\frac{M^{\prime\prime\prime}}{M^{\prime\prime}}$ etc., all the terms will be positive and greater than unity at least after a certain interval, if not from the start. Hence, if none becomes either $=0$ or infinitely large, it is clear that
\SourceLeaf{149}
\textit{all the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. will have the same sign and steadily increase, if not from the start, at least after a certain interval.}

In the same way, if the first nonvanishing one of the differences $A-a,B-b,C-c$ etc. is negative, all the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. will have the same sign and steadily decrease, if not from the start, at least after a certain interval.

II. If the coefficients $A,a$ are unequal, the terms of the series $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ etc. will either grow without bound or diminish towards zero, according as the difference $A-a$ is positive or negative. We prove this as follows. If $A-a$ is a positive quantity, take an integer $h$ such that $h(A-a)>1$, and set $\frac{M^h}{m}=N$, $\frac{M^{\prime h}}{m+1}=N^{\prime}$, $\frac{M^{\prime\prime h}}{m+2}=N^{\prime\prime}$, $\frac{M^{\prime\prime\prime h}}{m+3}=N^{\prime\prime\prime}$ etc., and also $tP^h=Q$, $(t+1)p^h=q$. Then $\frac{N^{\prime}}{N},\frac{N^{\prime\prime}}{N^{\prime}},\frac{N^{\prime\prime\prime}}{N^{\prime\prime}}$ etc. are evidently the values of the fraction $\frac{Q}{q}$ on setting $t=m$, $t=m+1$, $t=m+2$ etc., while $Q,q$ are algebraic functions of the following form:
\[
\begin{array}{l}
Q=t^{\lambda h+1}+hAt^{\lambda h}+\mathrm{etc.}\\
q=t^{\lambda h+1}+(ha+1)t^{\lambda h}+\mathrm{etc.}
\end{array}
\]
Since, by hypothesis, the difference $hA-(ha+1)$ is a positive quantity, the terms of the series $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ etc. will steadily increase, if not from the start, at least after a certain interval (by \textsc{i}). Hence the terms of the series $mN,(m+1)N^{\prime},(m+2)N^{\prime\prime}$, $(m+3)N^{\prime\prime\prime}$ etc. must grow without bound, and so must the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., whose powers with exponent $h$ equal those terms. Q.~E.~P.

If $A-a$ is a negative quantity, an integer $h$ must be taken so that $h(a-A)$ becomes greater than $1$. Then, by similar reasoning, the terms of the series
\[
mM^h,\quad (m+1)M^{\prime h},\quad (m+2)M^{\prime\prime h},\quad (m+3)M^{\prime\prime\prime h}\quad\mathrm{etc.}
\]
will steadily decrease after a certain interval. Thus the terms of the series $M^h$, $M^{\prime h},M^{\prime\prime h}$ etc., and therefore also the terms of $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., must diminish towards zero. Q.~E.~S.

III. If, however, the first coefficients $A,a$ are equal, the terms of the series $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ etc. will steadily converge towards a finite limit. We prove this as follows. First we suppose that the terms of the series steadily increase after a certain interval, or that the first nonvanishing one of the differences $B-b,C-c$ etc.
\SourceLeaf{150}
is positive. Let $h$ be an integer such that $h+b-B$ becomes a positive quantity, and set
\[
M\left(\frac{m}{m-1}\right)^h=N,\quad
M^{\prime}\left(\frac{m+1}{m}\right)^h=N^{\prime},\quad
M^{\prime\prime}\left(\frac{m+2}{m+1}\right)^h=N^{\prime\prime}\quad\mathrm{etc.}
\]
and $(tt-1)^hP=Q,\ t^{2h}p=q$, so that $\frac{N^{\prime}}{N},\frac{N^{\prime\prime}}{N^{\prime}}$ etc. are the values of the fraction $\frac{Q}{q}$ on setting $t=m,\ t=m+1$ etc. Since we then have
\[
\begin{array}{l}
Q=t^{\lambda+2h}+At^{\lambda+2h-1}+(B-h)t^{\lambda+2h-2}\quad\mathrm{etc.}\\
q=t^{\lambda+2h}+At^{\lambda+2h-1}+bt^{\lambda+2h-2}\quad\mathrm{etc.}
\end{array}
\]
and, by hypothesis, $B-h-b$ is a negative quantity, the terms of the series $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ etc. will steadily decrease at least after a certain interval. Thus the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc., which are always respectively smaller than those terms, can only converge towards a finite limit as they steadily increase. Q.~E.~P.

If the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. steadily decrease after a certain interval, an integer must be taken for $h$ such that $h+B-b$ is a positive quantity. Entirely similar reasoning will show that the terms of the series
\[
M\left(\frac{m-1}{m}\right)^h,\quad
M^{\prime}\left(\frac{m}{m+1}\right)^h,\quad
M^{\prime\prime}\left(\frac{m+1}{m+2}\right)^h\quad\mathrm{etc.}
\]
steadily increase after a certain interval. Hence the terms of the series $M,M^{\prime},M^{\prime\prime}$ etc., which are always respectively greater than those terms, can only decrease towards a finite limit as they steadily decrease. Q.~E.~S.

IV. Finally, as regards the \textit{sum} of the series whose terms are $M,M^{\prime},$ $M^{\prime\prime},M^{\prime\prime\prime}$ etc., in the case where they diminish towards zero, we first suppose that $A-a$ lies between $0$ and $-1$, or that $A+1-a$ is either a positive quantity or $=0$. Let $h$ be a positive integer, arbitrary when $A+1-a$ is a positive quantity, or such that it makes the quantity $h+m+A+B-b$ positive when $A+1-a=0$. Then
\[
\begin{array}{l}
P(t-(m+h-1))=t^{\lambda+1}+(A+1-m-h)t^\lambda\\\qquad{}+(B-A(m+h-1))t^{\lambda-1}\quad\mathrm{etc.}\\
p(t-(m+h))=t^{\lambda+1}+(a-m-h)t^\lambda\\\qquad{}+(b-a(m+h))t^{\lambda-1}\quad\mathrm{etc.}
\end{array}
\]
where either $A+1-m-h-(a-m-h)$ will be a positive quantity, or, if it becomes $=0$, at least $B-A(m+h-1)-(b-a(m+h))$ will be positive. Hence (by \textsc{i}) for the quantity $t$ a value $l$ can be assigned such that, as soon as it exceeds that value, the values of the fraction $\frac{P(t-(m+h-1))}{p(t-(m+h))}$ will always become positive and greater than unity. Let $n$ be an integer
\SourceLeaf{151}
greater than $l$ and also greater than $h$, and let the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. corresponding to the values $t=m+n,\ t=m+n+1,\ t=m+n+2$ etc. be $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ etc. Then
\[
\frac{(n+1-h)N^{\prime}}{(n-h)N},\quad
\frac{(n+2-h)N^{\prime\prime}}{(n+1-h)N^{\prime}},\quad
\frac{(n+3-h)N^{\prime\prime\prime}}{(n+2-h)N^{\prime\prime}}\quad\mathrm{etc.}
\]
are positive quantities greater than unity, whence
\[
N^{\prime}>\frac{(n-h)N}{n+1-h},\quad
N^{\prime\prime}>\frac{(n-h)N}{n+2-h},\quad
N^{\prime\prime\prime}>\frac{(n-h)N}{n+3-h}\quad\mathrm{etc.}
\]
and hence the sum of the series $N+N^{\prime}+N^{\prime\prime}+N^{\prime\prime\prime}+$ etc. is greater than the sum of the series
\[
(n-h)N\left(\frac{1}{n-h}+\frac{1}{n+1-h}+\frac{1}{n+2-h}+\frac{1}{n+3-h}+\mathrm{etc.}\right)
\]
however many terms are collected. But the latter series exceeds every bound as the number of terms grows to infinity, since the sum of the series $1+\frac12+\frac13+\frac14+$ etc., which is known to be infinite, remains infinite even if the initial terms $1+\frac12+\frac13+\mathrm{etc.}$ $+\frac{1}{n-1-h}$ are removed. Thus the sum of the series $N+N^{\prime}+N^{\prime\prime}+N^{\prime\prime\prime}+$ etc., and therefore also the sum of $M+M^{\prime}+M^{\prime\prime}+M^{\prime\prime\prime}+$ etc., of which it is a part, grows without bound.

V. Whenever $A-a$ is a negative quantity greater than unity in absolute value, the sum of the series $M+M^{\prime}+M^{\prime\prime}+M^{\prime\prime\prime}+$ etc. continued to infinity will certainly be finite. For let $h$ be a positive quantity smaller than $a-A-1$. Similar reasoning will show that a value $l$ of the quantity $t$ can be assigned beyond which the fraction $\frac{Pt}{p(t-h-1)}$ always takes positive values smaller than unity. If $n$ is now taken to be an integer greater than $l,m,h+1$, and the terms of the series $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ etc. corresponding to the values $t=n,\ t=n+1,\ t=n+2$ etc. are denoted by $N,N^{\prime},N^{\prime\prime}$ etc., then
\[
N^{\prime}<\frac{n-h-1}{n}\cdot N,\quad
N^{\prime\prime}<\frac{(n-h-1)(n-h)}{n(n+1)}\cdot N^{\prime}\quad\mathrm{etc.}
\]
and hence the sum of the series $N+N^{\prime}+N^{\prime\prime}+$ etc., however many terms are collected, is smaller than the product of $N$ and the sum of the same number of terms of the series
\[
1+\frac{n-h-1}{n}+\frac{(n-h-1)(n-h)}{n(n+1)}+
\frac{(n-h-1)(n-h)(n-h+1)}{n(n+1)(n+2)}\quad\mathrm{etc.}
\]
Its sum can readily be given for any number of terms, namely
\[
\begin{array}{lr}
\mathrm{first\ term}&=\displaystyle\frac{n-1}{h}-\frac{n-h-1}{h}
\end{array}
\]
\SourceLeaf{152}
\[
\begin{array}{@{}l@{\;}l@{}}
\text{sum of two terms}&=\displaystyle\frac{n-1}{h}-\frac{(n-h-1)(n-h)}{hn}\\[7pt]
\text{sum of three terms}&=\displaystyle\frac{n-1}{h}-\frac{(n-h-1)(n-h)(n-h+1)}{hn(n+1)}\quad\text{etc.}
\end{array}
\]
and since the second part (by II) forms a series diminishing towards zero, that sum continued to infinity must be set $=\frac{n-1}{h}$. Thus $N+N^{\prime}+N^{\prime\prime}$ etc. continued to infinity will always remain smaller than $\frac{N(n-1)}{h}$, and therefore $M+M^{\prime}+M^{\prime\prime}$ etc. will certainly converge to a finite sum. Q.~E.~D.

VI. To apply what we have proved in general about the series $M,M^{\prime},M^{\prime\prime}$ etc. to the coefficients of the powers $x^m,x^{m+1},x^{m+2}$ etc. in the series $F(\alpha,\beta,\gamma,x)$, it will be necessary to set $\lambda=2$, $A=\alpha+\beta$, $B=\alpha\beta$, $a=\gamma+1$, $b=\gamma$. The five assertions proposed in the preceding article then follow at once.

\SixthArticle{17}
The investigation of the nature of the sum of the series $F(\alpha,\beta,\gamma,1)$ is thus naturally restricted to the case where $\gamma-\alpha-\beta$ is a positive quantity; the sum then always represents a finite quantity. We begin with the following observation. If the coefficients of the series $1+ax+bxx+cx^3+$ etc. $=S$ diminish towards zero from a certain term onwards, the product
\[
(1-x)S=1+(a-1)x+(b-a)xx+(c-b)x^3+\quad\text{etc.}
\]
for $x=1$ must be set $=0$, even if the sum of the series $S$ itself becomes infinitely large. For the sum of two terms is $=a$, of three $=b$, of four $=c$ etc., and so the limit of the sum continued to infinity is $=0$. Thus, whenever $\gamma-\alpha-\beta$ is a positive quantity, $(1-x)F(\alpha,\beta,\gamma-1,x)=0$ must be set for $x=1$. Hence, by equation 15 of Article 7, we have
\[
0=\gamma(\alpha+\beta-\gamma)F(\alpha,\beta,\gamma,1)+(\gamma-\alpha)(\gamma-\beta)F(\alpha,\beta,\gamma+1,1),\quad\text{or}
\]
\[
[37]\qquad F(\alpha,\beta,\gamma,1)=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma(\gamma-\alpha-\beta)}F(\alpha,\beta,\gamma+1,1)
\]
Since, in the same way,
\[
\begin{aligned}
F(\alpha,\beta,\gamma+1,1)&=\frac{(\gamma+1-\alpha)(\gamma+1-\beta)}{(\gamma+1)(\gamma+1-\alpha-\beta)}F(\alpha,\beta,\gamma+2,1)\\[6pt]
F(\alpha,\beta,\gamma+2,1)&=\frac{(\gamma+2-\alpha)(\gamma+2-\beta)}{(\gamma+2)(\gamma+2-\alpha-\beta)}F(\alpha,\beta,\gamma+3,1)
\end{aligned}
\]
and so on, we have in general, with $k$ denoting any positive integer,
\SourceLeaf{153}
\[
\begin{array}{@{}ll@{}}
&F(\alpha.\beta,\gamma,1)\quad\text{is equal to the product of}\quad F(\alpha,\beta,\gamma+k,1)\\[6pt]
\text{and}&(\gamma-\alpha)(\gamma+1-\alpha)(\gamma+2-\alpha)\mathinner{.\,.\,.\,.}(\gamma+k-1-\alpha)\\[5pt]
\text{and}&(\gamma-\beta)(\gamma+1-\beta)(\gamma+2-\beta)\mathinner{.\,.\,.\,.}(\gamma+k-1-\beta)\\[8pt]
\multicolumn{2}{@{}l@{}}{\text{divided by the product}}\\[6pt]
\text{of}&\gamma(\gamma+1)(\gamma+2)\mathinner{.\,.\,.\,.}(\gamma+k-1)\\[5pt]
\text{and}&(\gamma-\alpha-\beta)(\gamma+1-\alpha-\beta)(\gamma+2-\alpha-\beta)\mathinner{.\,.\,.}(\gamma+k-1-\alpha-\beta)
\end{array}
\]

\SixthArticle{18}
We now introduce the following notation:
\[
[38]\qquad \Pi(k,z)=\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}k}{(z+1)(z+2)(z+3)\mathinner{.\,.\,.\,.}(z+k)}k^z
\]
where $k$ is naturally understood to denote a positive integer; with this restriction, $\Pi(k,z)$ represents a completely determined function of the two quantities $k,z$. It is then easy to see that the theorem proposed at the end of the preceding article can be written as follows:
\[
[39]\qquad F(\alpha,\beta,\gamma,1)=\frac{\Pi(k,\gamma-1)\mathbin{.}\Pi(k,\gamma-\alpha-\beta-1)}{\Pi(k,\gamma-\alpha-1)\mathbin{.}\Pi(k,\gamma-\beta-1)}\mathbin{.}F(\alpha,\beta,\gamma+k,1)
\]
\SixthArticle{19}
It will be worth examining the nature of the function $\Pi(k,z)$ more closely. Whenever $z$ is a negative integer, the function evidently takes an infinitely large value as soon as a sufficiently large value is assigned to $k$. For nonnegative integer values of $z$, however, we have
\[
\begin{aligned}
\Pi(k,0)&=1\\[5pt]
\Pi(k,1)&=\frac{1}{1+\frac1k}\\[5pt]
\Pi(k,2)&=\frac{1\mathbin{.}2}{(1+\frac1k)(1+\frac2k)}\\[5pt]
\Pi(k,3)&=\frac{1\mathbin{.}2\mathbin{.}3}{(1+\frac1k)(1+\frac2k)(1+\frac3k)}
\end{aligned}
\]
etc., or in general
\[
[40]\qquad \Pi(k,z)=\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.\,.}z}{(1+\frac1k)(1+\frac2k)(1+\frac3k)\mathinner{.\,.\,.\,.}(1+\frac zk)}
\]
\SourceLeaf{154}
In general, however, for \textit{any} value of $z$ we have
\[
[41]\qquad \Pi(k,z+1)=\Pi(k,z)\mathbin{.}\frac{1+z}{1+\frac{1+z}{k}}
\]
\[
[42]\qquad \Pi(k+1,z)=\Pi(k,z)\mathbin{.}\left\{\frac{(1+\frac1k)^{z+1}}{1+\frac{1+z}{k}}\right\}
\]
and hence, since $\Pi(1,z)=\frac1{z+1}$,
\[
[43]\qquad \Pi(k,z)=\frac1{z+1}\mathbin{.}\frac{2^{z+1}}{1^z\mathbin{.}(2+z)}\mathbin{.}\frac{3^{z+1}}{2^z(3+z)}\mathbin{.}\frac{4^{z+1}}{3^z(4+z)}\mathinner{.\,.\,.\,.}\frac{k^{z+1}}{(k-1)^z(k+z)}
\]
\SixthArticle{20}
The \textit{limit} towards which, for a given value of $z$, the function $\Pi(k,z)$ steadily converges as $k$ grows to infinity deserves particular attention. First let $h$ be a finite value of $k$ greater than $z$. It is then clear that, if $k$ is supposed to pass from $h$ to $h+1$, the logarithm of $\Pi(k,z)$ receives an increment expressed by the following convergent series:
\[
\frac{z(1+z)}{2(h+1)^2}+\frac{z(1-zz)}{3(h+1)^3}+\frac{z(1+z^3)}{4(h+1)^4}+\frac{z(1-z^4)}{5(h+1)^5}+\quad\text{etc.}
\]
Thus, if $k$ passes from the value $h$ to $h+n$, the logarithm of $\Pi(k,z)$ will receive the increment
\[
\begin{aligned}
&\tfrac12 z(1+z)\left(\frac1{(h+1)^2}+\frac1{(h+2)^2}+\frac1{(h+3)^2}+\text{etc.}+\frac1{(h+n)^2}\right)\\[5pt]
&+\tfrac13 z(1-zz)\left(\frac1{(h+1)^3}+\frac1{(h+2)^3}+\frac1{(h+3)^3}+\text{etc.}+\frac1{(h+n)^3}\right)\\[5pt]
&+\tfrac14 z(1+z^3)\left(\frac1{(h+1)^4}+\frac1{(h+2)^4}+\frac1{(h+3)^4}+\text{etc.}+\frac1{(h+n)^4}\right)\\[5pt]
&+\text{etc.}
\end{aligned}
\]
which can readily be shown to remain finite even if $n$ grows to infinity. Thus, unless an infinite factor was already present in $\Pi(h,z)$, that is, unless $z$ is a negative integer, the limit of $\Pi(k,z)$ for $k=\infty$ will certainly be a finite quantity. Hence $\Pi(\infty,z)$ evidently depends only on $z$, or represents a fully determined function of $z$, which from now on will be denoted simply by $\Pi z$. We therefore define the function $\Pi z$ by the value of the product
\[
\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}k\mathbin{.}k^z}{(z+1)(z+2)(z+3)\mathinner{.\,.\,.\,.}(z+k)}
\]
\SourceLeaf{155}
for $k=\infty$, or, if you prefer, by the limit of the infinite product
\[
\frac{1}{z+1}.\frac{2^{z+1}}{1^z(2+z)}.
\frac{3^{z+1}}{2^z(3+z)}.\frac{4^{z+1}}{3^z(4+z)}\quad\mathrm{etc.}
\]

\Needspace{24\baselineskip}
\SixthArticle{21}
Equation 41 immediately gives the fundamental equation
\[
\begin{array}{@{}ll@{}}
[44]&\displaystyle\Pi(z+1)=(z+1)\Pi z
\end{array}
\]
and hence in general, with $n$ denoting any positive integer,
\[
\begin{array}{@{}ll@{}}
[45]&\displaystyle\Pi(z+n)=(z+1)(z+2)(z+3)\,.\,.\,.\,.(z+n)\Pi z
\end{array}
\]
For a negative integer value of $z$ the value of the function $\Pi z$ will be infinitely large; for nonnegative integer values we have
\[
\begin{array}{rcl}
\Pi0&=&1\\
\Pi1&=&1\\
\Pi2&=&2\\
\Pi3&=&6\\
\Pi4&=&24\quad\mathrm{etc.}
\end{array}
\]
and in general
\[
\begin{array}{@{}ll@{}}
[46]&\displaystyle\Pi z=1.2.3\,.\,.\,.\,.z
\end{array}
\]
But this property of our function is wrongly passed off as its definition: it is by its nature restricted to integer values, and is shared by infinitely many other functions besides ours (for example, $\cos2\pi z.\Pi z$, $\cos\pi z^{2n}\Pi z$ etc., where $\pi$ denotes half the circumference of a circle whose radius $=1$).

\SixthArticle{22}
Although the function $\Pi(k,z)$ may seem more general than $\Pi z$, it will from now on be unnecessary for us, since it is readily reduced to the latter. Combining equations 38, 45, 46 gives
\[
\begin{array}{@{}ll@{}}
[47]&\displaystyle\Pi(k,z)=\frac{k^z\Pi k.\Pi z}{\Pi(k+z)}
\end{array}
\]
Moreover, the connection of these functions with those that the celebrated \textsc{Kramp} called \emph{numerical\SourceLeaf{156} factorials} is evident in itself. Namely, the numerical factorial that this author denotes by
$a^{bIc}$
is, in our notation,

\[
=\frac{c^b b^{\frac{a}{c}-1}\Pi b}{\Pi(b,\frac{a}{c}-1)}
=\frac{c^b\Pi(\frac{a}{c}+b-1)}{\Pi(\frac{a}{c}-1)}
\]
But it seems more advisable to introduce a function of \emph{one} variable into analysis than a function of three variables, especially since the latter can be reduced to the former.

\SixthArticle{23}
The continuity of the function $\Pi z$ is interrupted whenever its value becomes infinitely large, that is, for negative integer values of $z$. Thus it will be positive from $z=-1$ to $z=\infty$, and since $\Pi z$ takes an infinitely large value at both limits, there will be a minimum value between them, which we have found to be $=0{,}8856024$, corresponding to the value $z=0{,}4616321$. Between the limits $z=-1$ and $z=-2$ the value of the function $\Pi z$ becomes negative, between $z=-2$ and $z=-3$ positive again, and so on, as follows at once from equation 44. Further, if all the values of the function $\Pi z$ between any two limits differing by unity, for example from $z=0$ to $z=1$, may be regarded as known, the value of the function for any other real value of $z$ can evidently be deduced from them with the aid of equation 45. For this purpose we have constructed a \emph{table}, appended at the end of this section, giving to twenty figures the Briggsian logarithms of the function $\Pi z$ for $z=0$ to $z=1$ at steps of one hundredth, calculated with the greatest care. It must nevertheless be noted that the last, twentieth figure may sometimes be in error by one or two units.

\SixthArticle{24}
Since the limit of the function $F(\alpha,\beta,\gamma+k,1)$, as $k$ grows to infinity, is evidently unity, equation 39 becomes
\[
\begin{array}{@{}ll@{}}
[48]&\displaystyle F(\alpha,\beta,\gamma,1)=
\frac{\Pi(\gamma-1).\Pi(\gamma-\alpha-\beta-1)}
{\Pi(\gamma-\alpha-1).\Pi(\gamma-\beta-1)}
\end{array}
\]
This formula gives the complete solution of the problem that forms the subject of this section. The elegant equations below follow at once:
\SourceLeaf{157}
\[
\begin{array}{@{}ll@{}}
[49]&\displaystyle F(\alpha,\beta,\gamma,1)=F(-\alpha,-\beta,\gamma-\alpha-\beta,1)\\[3pt]
[50]&\displaystyle F(\alpha,\beta,\gamma,1).F(-\alpha,\beta,\gamma-\alpha,1)=1\\[3pt]
[51]&\displaystyle F(\alpha,\beta,\gamma,1).F(\alpha,-\beta,\gamma-\beta,1)=1
\end{array}
\]
where $\gamma$ in the first, $\gamma-\beta$ in the second, and $\gamma-\alpha$ in the third must be a positive quantity.

\SixthArticle{25}
Let us apply formula 48 to some of the equations of Article 5. On setting $t=90^{0}=\frac12\pi$, formula XIII becomes $\frac12\pi=F(\frac12,\frac12,\frac32,1)$, or is equivalent to the known equation
\[
\frac12\pi=1+\frac{1.1}{2.3}+\frac{1.1.3}{2.4.5}
+\frac{1.1.3.5}{2.4.6.7}+\mathrm{etc.}
\]
Thus, since formula 48 gives $F(\frac12,\frac12,\frac32,1)=\frac{\Pi\frac12.\Pi(-\frac12)}{\Pi0.\Pi0}$, and since $\Pi0=1$, $\Pi\frac12=\frac12\Pi(-\frac12)$, it follows that $\pi=(\Pi(-\frac12))^2$, or
\[
\begin{array}{@{}ll@{}}
[52]&\displaystyle\Pi(-\tfrac12)=\BareRoot{\pi}\\[3pt]
[53]&\displaystyle\Pi\tfrac12=\tfrac12\BareRoot{\pi}
\end{array}
\]
Formula XVI of Article 5, which is equivalent to the known equation
\[
\sin nt=n\sin t-\frac{n(nn-1)}{2.3}\sin t^3
+\frac{n(nn-1)(nn-9)}{2.3.4.5}\sin t^5-\mathrm{etc.}
\]
and holds in general for any value of $n$, provided $t$ remains within the limits $-90^{0}$ and $+90^{0}$, gives for $t=\frac12\pi$
\[
\sin\frac{n\pi}{2}=
\frac{n\Pi\frac12.\Pi(-\frac12)}{\Pi(-\frac12n).\Pi\frac12n}
\]
from which the elegant formula follows:
\[
\Pi\frac12n.\Pi(-\frac12n)=\frac{\frac12n\pi}{\sin\frac12n\pi},
\quad\hbox{or, on setting }n=2z
\]
\[
\begin{array}{@{}ll@{}}
[54]&\displaystyle\Pi(-z).\Pi(+z)=\frac{z\pi}{\sin z\pi}\\[3pt]
[55]&\displaystyle\Pi(-z).\Pi(z-1)=\frac{\pi}{\sin z\pi}
\end{array}
\]
and also, on writing $z+\frac12$ for $z$,
\[
\begin{array}{@{}ll@{}}
[56]&\displaystyle\Pi(-\tfrac12+z).\Pi(-\tfrac12-z)=\frac{\pi}{\cos z\pi}
\end{array}
\]
\SourceLeaf{158}
Combining formula 54 with the definition of the function $\Pi$ shows that $\frac{z\pi}{\sin z\pi}$ is the limit of the infinite product
\[
\frac{(1.2.3.4\,.\,.\,.\,.k)^2}
{(1-zz)(4-zz)(9-zz)\,.\,.\,.\,.(kk-zz)}
\]
as $k$ grows to infinity, and hence
\[
\sin z\pi=z\pi(1-zz)(1-\frac{zz}{4})(1-\frac{zz}{9})\quad
\mathrm{etc.\ to\ infinity}
\]
Similarly, from 56 follows
\[
\cos z\pi=(1-4zz)(1-\frac{4zz}{9})(1-\frac{4zz}{25})\quad
\mathrm{etc.\ to\ infinity}
\]
These are very well-known formulas, which analysts usually derive by entirely different methods.

\SixthArticle{26}
With $n$ denoting an integer, the value of the expression
\[
\frac{n^{nz}\Pi(k,z).\Pi(k,z-\frac1n).\Pi(k,z-\frac2n)
\,.\,.\,.\,.\Pi(k,z-\frac{n-1}{n})}{\Pi(nk,nz)}
\]
when properly collected is found to be
\[
=\frac{(1.2.3\,.\,.\,.\,.k)^n n^{nk}}
{1.2.3\,.\,.\,.\,.nk.k^{\frac12(n-1)}}
\]
and is therefore independent of $z$, or will remain the same whatever value is assigned to $z$. Thus, since $\Pi(k,0)=\Pi(nk,0)=1$, it can be represented by the product
\[
\Pi(k,-\frac1n).\Pi(k,-\frac2n).\Pi(k,-\frac3n)
\,.\,.\,.\,.\Pi(k,-\frac{n-1}{n})
\]
Hence, as $k$ grows to infinity, we obtain
\[
\begin{gathered}
\frac{n^{nz}\Pi z.\Pi(z-\frac1n).\Pi(z-\frac2n)
\,.\,.\,.\,.\Pi(z-\frac{n-1}{n})}{\Pi nz}\\[4pt]
=\Pi(-\frac1n).\Pi(-\frac2n).\Pi(-\frac3n)
\,.\,.\,.\,.\Pi(-\frac{n-1}{n})
\end{gathered}
\]
The product on the right, multiplied by itself with the order of its factors reversed, gives, by formula 55,
\[
\frac{\pi}{\sin\frac1n\pi}.\frac{\pi}{\sin\frac2n\pi}.
\frac{\pi}{\sin\frac3n\pi}\,.\,.\,.\,.
\frac{\pi}{\sin\frac{n-1}{n}\pi}=\frac{(2\pi)^{n-1}}{n}
\]
Thus we have the elegant theorem
\SourceLeaf{159}
\[
\begin{aligned}
{}\text{[57]}\quad &
\frac{n^{nz}\Pi z.\Pi(z-\frac1n).\Pi(z-\frac2n).\,.\,.\,.
\Pi(z-\frac{n-1}{n})}{\Pi nz}
=\frac{(2\pi)^{\frac12(n-1)}}{\BareRoot n}
\end{aligned}
\]

\expandafter\def\csname HistoricalNoteText17\endcsname{If we introduce logarithms in place of the quantities themselves, this elimination will have to be applied only to linear equations.}

\SixthArticle{27}
The integral $\int x^{\lambda-1}(1-x^\mu)^\nu\,\mathrm{d}x$, chosen so that it vanishes for $x=0$, is expressed by the following series, provided $\lambda,\mu$ are positive quantities:
\[
\frac{x^\lambda}{\lambda}
-\frac{\nu x^{\mu+\lambda}}{\mu+\lambda}
+\frac{\nu(\nu-1)x^{2\mu+\lambda}}{1.2.(2\mu+\lambda)}
-\mathrm{etc.}
=\frac{x^\lambda}{\lambda}F(-\nu,\frac\lambda\mu,
\frac\lambda\mu+1,x^\mu)
\]
Hence its value for $x=1$ will be
\[
=\frac{\Pi\frac\lambda\mu.\Pi\nu}
{\lambda\Pi(\frac\lambda\mu+\nu)}.
\]
All the relations that the distinguished \textsc{Euler} once worked out with much labour follow of themselves from this theorem. Thus, for example, on setting
\[
\int\frac{\mathrm{d}x}{\BareRoot{(1-x^4)}}=A,\qquad
\int\frac{xx\,\mathrm{d}x}{\BareRoot{(1-x^4)}}=B
\]
the result is $A=\frac{\Pi\frac14.\Pi(-\frac12)}{\Pi(-\frac14)}$, $B=\frac{\Pi\frac34.\Pi(-\frac12)}{3\Pi\frac14}
=\frac{\Pi(-\frac14).\Pi(-\frac12)}{4\Pi\frac14}$, and therefore $AB=\frac14\pi$. At the same time it follows, since $\Pi\frac14.\Pi(-\frac14)=\frac{\frac14\pi}{\sin\frac14\pi}
=\frac\pi{\BareRoot{8}}$, that
\[
\Pi\frac14=\BareRoot[4]{(\frac18\pi AA)}
=\BareRoot[4]{\frac{\pi^3}{128BB}},\qquad
\Pi(-\frac14)=\BareRoot[4]{\frac{\pi^3}{8AA}}
=\BareRoot[4]{(2\pi BB)}
\]
The numerical value of $A$, as calculated by \textsc{Stirling}, is $=1{,}3110287771\;\allowbreak 4605987$; the value of $B$, according to the same author, is $=0{,}5990701173\;\allowbreak 6779611$, and according to our calculation, based on a special device, $=0{,}5990701173\;\allowbreak 6779610372$.

In general, it is easy to show that the value of the function $\Pi z$, if $z$ is a rational quantity $=\frac m\mu$, with $m,\mu$ denoting integers, can be deduced from $\mu-1$ determined values of such integrals for $x=1$, and indeed in very many different ways. For if an integer is taken for $\lambda$ and for $\nu$ a fraction whose denominator is $=\mu$, the value of that integral always reduces to three $\Pi z$, where $z$ is a fraction with denominator $=\mu$; any such $\Pi z$, however, can be reduced by formula 45 either to $\Pi(-\frac1\mu)$, or to $\Pi(-\frac2\mu)$, or to $\Pi(-\frac3\mu)$ etc., or to $\Pi(-\frac{\mu-1}{\mu})$, provided $z$ is actually a fraction; for if $z$ is an integer, $\Pi z$ is known in itself. From those values of the integrals, however, generally speaking, any $\Pi(-\frac m\mu)$,
\SourceLeaf{160}
if $m<\mu$, can be obtained by elimination\HistoricalNote{17}.
Indeed, even half as many such integrals will suffice if we also call on formula 54 for help. Thus, for example, on setting
\[
\begin{gathered}
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)}}=C,\quad
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^2}}=D,\quad
\\\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^3}}=E,\quad
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^4}}=F,
\end{gathered}
\]
the result is
\[
\begin{gathered}
C=\Pi\frac15.\Pi(-\frac15),\quad
D=\frac{\Pi\frac15.\Pi(-\frac25)}{\Pi(-\frac15)},\quad
\\E=\frac{\Pi\frac15.\Pi(-\frac35)}{\Pi(-\frac25)},\quad
F=\frac{\Pi\frac15.\Pi(-\frac45)}{\Pi(-\frac35)}
\end{gathered}
\]
Hence, since $\Pi\frac15=\frac15\Pi(-\frac45)$, we have
\[
\begin{gathered}
\Pi(-\frac15)=\BareRoot[5]{\frac{5C^4}{DEF}},\quad
\Pi(-\frac25)=\BareRoot[5]{\frac{25C^3D^3}{EEFF}},\quad
\\\Pi(-\frac35)=\BareRoot[5]{\frac{125CCDDEE}{F^3}},\\
\Pi(-\frac45)=\BareRoot[5]{(625CDEF)}
\end{gathered}
\]
Formulas 54 and 55 further give
\[
C=\frac\pi{\sin\frac15\pi},\qquad
\frac DF=\frac{\sin\frac15\pi}{\sin\frac25\pi}
\]
so that the two integrals $D,E$, or $E$ and $F$, suffice to calculate all the values $\Pi(-\frac15)$, $\Pi(-\frac25)$ etc.

\SixthArticle{28}
On setting $y=\nu x$ and $\mu=1$, $\frac{\Pi\lambda.\Pi\nu}{\lambda\Pi(\lambda+\nu)}$ will be the value of the integral $\int\frac{y^{\lambda-1}(1-\frac y\nu)^\nu\,\mathrm{d}y}{\nu^\lambda}$ from $y=0$ to $y=\nu$, or the value of the integral $\int y^{\lambda-1}(1-\frac y\nu)^\nu\,\mathrm{d}y$ between the same limits will be $=\frac{\nu^\lambda\Pi\lambda.\Pi\nu}{\lambda\Pi(\lambda+\nu)}
=\frac{\Pi(\nu,\lambda)}\lambda$ (form. 47), provided $\nu$ denotes an integer. Now, as $\nu$ grows to infinity, the limit of $\Pi(\nu,\lambda)$ will be $=\Pi\lambda$, while the limit of $(1-\frac y\nu)^\nu$ will be $e^{-y}$, with $e$ denoting the base of natural logarithms. Therefore, if $\lambda$ is positive, $\frac{\Pi\lambda}\lambda$ or $\Pi(\lambda-1)$ will express the integral $\int y^{\lambda-1}e^{-y}\,\mathrm{d}y$ from $y=0$ to $y=\infty$; or, writing $\lambda$ for $\lambda-1$, $\Pi\lambda$ is the value of the integral $\int y^\lambda e^{-y}\,\mathrm{d}y$ from $y=0$ to $y=\infty$, if $\lambda+1$ is a positive quantity.

More generally, on setting $y=z^\alpha$, $\alpha\lambda+\alpha-1=\beta$, the integral $\int y^\lambda e^{-y}\,\mathrm{d}y$ becomes $\int\alpha z^\beta e^{-z^\alpha}\,\mathrm{d}z$, which, taken between the limits $z=0$ and $z=\infty$, will therefore be expressed by $\Pi(\frac{\beta+1}\alpha-1)$

\noindent or

The value of the integral $\int z^\beta e^{-z^\alpha}\,\mathrm{d}z$ from $z=0$ to $z=\infty$ is $=\frac{\Pi(\frac{\beta+1}\alpha-1)}\alpha
=\frac{\Pi\frac{\beta+1}\alpha}{\beta+1}$, provided $\alpha$ and $\beta+1$ are positive quantities (if both are negative, the\SourceLeaf{161} integral will be expressed by $-\frac{\Pi\frac{\beta+1}\alpha}{\beta+1}$). Thus, for example, for $\beta=0$, $\alpha=2$, the value of the integral $\int e^{-zz}\,\mathrm{d}z$ is found to be $=\Pi\frac12=\frac12\BareRoot\pi$.

\SixthArticle{29}
For the sum of logarithms $\log1+\log2+\log3+\mathrm{etc.}+\log z$, the distinguished \textsc{Euler} obtained the series $(z+\frac12)\log z-z+\frac12\log2\pi
+\frac{\mathfrak A}{1.2z}-\frac{\mathfrak B}{3.4z^3}
+\frac{\mathfrak C}{5.6z^5}-\mathrm{etc.}$, where $\mathfrak A=\frac16$, $\mathfrak B=\frac1{30}$, $\mathfrak C=\frac1{42}$ etc. are the \textsc{Bernoulli} numbers. Thus $\log\Pi z$ is expressed by this series; for although at first sight this conclusion may seem restricted to integer values, closer consideration shows that the expansion used by \textsc{Euler} (Instit. Calc. Diff. Cap.\,\textsc{vi}. 159) can be applied at least to positive fractional values with the same right as to integers: it assumes only that the function of $z$ to be expanded into a series is such that its decrease, when $z$ passes to $z-1$, can be expressed by \textsc{Taylor}'s theorem, and at the same time that this decrease is $=\log z$. The first condition rests on the \emph{continuity} of the function, and therefore does not hold for negative values of $z$, to which that series must consequently not be extended; the second condition, however, holds for the function $\log\Pi z$ in general, without restriction to integer values of $z$. Let us therefore set
\[
\begin{aligned}
{}\text{[58]}\quad &\log\Pi z=(z+\frac12)\log z-z+\frac12\log2\pi\\[4pt]
&+\frac{\mathfrak A}{1.2z}-\frac{\mathfrak B}{3.4z^3}
+\frac{\mathfrak C}{5.6z^5}-\frac{\mathfrak D}{7.8z^7}
+\mathrm{etc.}
\end{aligned}
\]
Since this also gives
\[
\begin{aligned}
&\log\Pi2z=(2z+\frac12)\log2z-2z+\frac12\log2\pi\\[4pt]
&+\frac{\mathfrak A}{1.2.2z}-\frac{\mathfrak B}{3.4.8z^3}
+\frac{\mathfrak C}{5.6.32z^5}-\frac{\mathfrak D}{7.8.128z^7}
+\mathrm{etc.}
\end{aligned}
\]
and, by formula 57, on setting $n=2$,
\[
\log\Pi(z-\frac12)=\log\Pi2z-\log\Pi z
-(2z+\frac12)\log2+\frac12\log2\pi,\quad\text{the result is}
\]
\[
\begin{aligned}
{}\text{[59]}\quad &\log\Pi(z-\frac12)=z\log z-z+\frac12\log2\pi\\[4pt]
&-\frac{\mathfrak A}{1.2.2z}+\frac{7\mathfrak B}{3.4.8z^3}
-\frac{31\mathfrak C}{5.6.32z^5}+\frac{127\mathfrak D}{7.8.128z^7}
-\mathrm{etc.}
\end{aligned}
\]
For large values of $z$, these two series initially converge quite rapidly, so that an approximate sum can be obtained conveniently and with sufficient accuracy. Yet it must be carefully noted that for any given value of $z$, however large, only a limited precision can be obtained, since the \textsc{Bernoulli} numbers form a hypergeometric series, and therefore those series, if only extended far enough, certainly pass from convergence to divergence. Besides, it cannot be denied that the theory of such divergent series is still burdened by certain difficulties, which we may perhaps discuss at greater length on another occasion.

\expandafter\def\csname HistoricalNoteText18\endcsname{Since this value differs, from the twentieth digit onward, from that calculated by the distinguished \textsc{Mascheroni} in Adnotat. ad \textsc{Euleri} \textit{Calculum Integr.}, I urged \textsc{Fridericus Bernhardus Gothofredus Nicolai}, a young man tireless in calculation, to repeat that calculation and extend it further. He thus found, by two calculations, namely working down both from $z=50$ and from $z=100$,
\[
\Psi0=-0{,}5772156649\ 0153286060\ 6512090082\ 4024310421
\]
The second part of the table appended at the end of this section is also due to the same very practised calculator; it gives the values of the function $\Psi z$ to 18 digits (the last of which is uncertain), for all values of $z$ from 0 to 1 at steps of one hundredth. The methods by which both tables were constructed rest partly on the theorems given here, partly on special devices of calculation, which we shall present on another occasion.}

\SourceLeaf{162}
\SixthArticle{30}
From formula 38 it follows that
\[
\frac{\Pi(k,z+\omega)}{\Pi(k,z)}
=\frac{z+1}{z+1+\omega}\cdot\frac{z+2}{z+2+\omega}\cdot\frac{z+3}{z+3+\omega}
\mathinner{.\,.\,.\,.}\frac{z+k}{z+k+\omega}\cdot k^{\omega}
\]
Taking logarithms and expanding them into infinite series gives
\[
\begin{aligned}
{}\text{[60]}\quad&\log\Pi(k,z+\omega)=\log\Pi(k,z)\\
&+\omega\left(\log k-\frac{1}{z+1}-\frac{1}{z+2}-\frac{1}{z+3}-\text{etc.}-\frac{1}{z+k}\right)\\
&+\tfrac12\omega\omega\left(\frac{1}{(z+1)^2}+\frac{1}{(z+2)^2}+\frac{1}{(z+3)^2}+\text{etc.}+\frac{1}{(z+k)^2}\right)\\
&-\tfrac13\omega^3\left(\frac{1}{(z+1)^3}+\frac{1}{(z+2)^3}+\frac{1}{(z+3)^3}+\text{etc.}+\frac{1}{(z+k)^3}\right)\\
&+\text{etc. to infinity}
\end{aligned}
\]
The series multiplied here by $\omega$, which may also be written, if preferred, as
\[
\begin{aligned}
&-\frac{1}{z+1}+\log 2-\frac{1}{z+2}+\log\tfrac32-\frac{1}{z+3}\\[4pt]
&+\log\tfrac43-\frac{1}{z+4}+\log\tfrac54-\text{etc.}
+\log\frac{k}{k-1}-\frac{1}{z+k}
\end{aligned}
\]
consists of a finite number of terms; but as $k$ grows to infinity it will converge to a definite limit, which presents us with a new kind of transcendental function, to be denoted henceforth by $\Psi z$.

Further, denoting the sums of the following series, extended to \textit{infinity},
\[
\begin{array}{l}
\dfrac{1}{(z+1)^2}+\dfrac{1}{(z+2)^2}+\dfrac{1}{(z+3)^2}+\text{etc.}\\[10pt]
\dfrac{1}{(z+1)^3}+\dfrac{1}{(z+2)^3}+\dfrac{1}{(z+3)^3}+\text{etc.}\\[10pt]
\dfrac{1}{(z+1)^4}+\dfrac{1}{(z+2)^4}+\dfrac{1}{(z+3)^4}+\text{etc.}\\[10pt]
\text{etc.}
\end{array}
\]
by $P,Q,R$ etc. respectively (for which it seems less necessary to introduce functional symbols), we shall have
\[
\begin{aligned}
{}\text{[61]}\quad&\log\Pi(z+\omega)=\log\Pi z+\omega\Psi z\\[4pt]
&+\tfrac12\omega\omega P-\tfrac13\omega^3Q+\tfrac14\omega^4R-\text{etc.}
\end{aligned}
\]
Evidently the function $\Psi z$ will be the first derivative of the function $\log\Pi z$, and therefore
\[
{}\text{[62]}\qquad \frac{\mathrm{d}\Pi z}{\mathrm{d}z}=\Pi z\cdot\Psi z
\]
Similarly, $P=\dfrac{\mathrm{d}\Psi z}{\mathrm{d}z}$, $Q=-\dfrac{\mathrm{dd}\Psi z}{2\mathrm{d}z^2}$, $R=+\dfrac{\mathrm{d}^3\Psi z}{2.3\mathrm{d}z^3}$ etc.
\SourceLeaf{163}
\SixthArticle{31}
The function $\Psi z$ is almost as remarkable as the function $\Pi z$; we shall therefore collect its more notable relations here. Differentiating equation 44 gives
\[
\Psi(z+1)=\Psi z+\frac{1}{z+1}\tag*{[63]}
\]
whence
\[
\Psi(z+n)=\Psi z+\frac{1}{z+1}+\frac{1}{z+2}+\frac{1}{z+3}+\text{etc.}+\frac{1}{z+n}\tag*{[64]}
\]
With its help it is possible to proceed from smaller values of $z$ to larger ones, or to work back from larger ones to smaller ones. For larger positive values of $z$, the numerical values of the function can be calculated quite conveniently by the following formulas, obtained by differentiating equations 58 and 59; the same cautions must, however, be kept in mind as those we gave in Article 29 concerning formulas 58 and 59:
\[
\Psi z=\log z+\frac{1}{2z}-\frac{\mathfrak{A}}{2zz}+\frac{\mathfrak{B}}{4z^4}-\frac{\mathfrak{C}}{6z^6}+\text{etc.}\tag*{[65]}
\]
\[
\Psi\left(z-\tfrac12\right)=\log z+\frac{\mathfrak{A}}{2\cdot2zz}-\frac{7\mathfrak{B}}{4\cdot8z^4}+\frac{31\mathfrak{C}}{6\cdot32z^6}-\text{etc.}\tag*{[66]}
\]
Thus, for $z=10$ we calculated
\[
\Psi z=2{,}3517525890\ 6672110764\ 743
\]
from which we work back to
\[
\Psi0=-0{,}5772156649\ 0153286060\ 653\HistoricalNote{18}
\]
For a positive integer value of $z$, in general,
\[
\Psi z=\Psi0+1+\tfrac12+\tfrac13+\text{etc.}+\frac1z\tag*{[67]}
\]
For a negative integer value, however, $\Psi z$ evidently becomes an infinitely large quantity.
\SourceLeaf{164}
\SixthArticle{32}
Formula 55 gives us $\log\Pi(-z)+\log\Pi(z-1)=\log\pi-\log\sin z\pi$, from which differentiation gives
\[
\Psi(-z)-\Psi(z-1)=\pi\operatorname{cotang}z\pi\tag*{[68]}
\]
And since the definition of the function $\Psi$ gives, in general,
\[
\Psi x-\Psi y=-\frac1{x+1}+\frac1{y+1}-\frac1{x+2}+\frac1{y+2}-\frac1{x+3}+\text{etc.}\tag*{[69]}
\]
the known series follows:
\[
\pi\operatorname{cotang}z\pi=\frac1z-\frac1{1-z}+\frac1{1+z}-\frac1{2-z}+\frac1{2+z}-\frac1{3-z}+\text{etc.}
\]
Similarly, differentiating formula 57 gives
\[
\begin{aligned}
&\Psi z+\Psi\left(z-\frac1n\right)+\Psi\left(z-\frac2n\right)+\text{etc.}+\Psi\left(z-\frac{n-1}{n}\right)\\[4pt]
&=n\Psi nz-n\log n
\end{aligned}
\tag*{[70]}\]
and hence, on setting $z=0$,
\[
\begin{aligned}
&\Psi\left(-\frac1n\right)+\Psi\left(-\frac2n\right)+\Psi\left(-\frac3n\right)+\text{etc.}+\Psi\left(-\frac{n-1}{n}\right)\\[4pt]
&=(n-1)\Psi0-n\log n
\end{aligned}
\tag*{[71]}\]
Thus, for example,
\[
\begin{aligned}
&\Psi\left(-\tfrac12\right)=\Psi0-2\log2=-1{,}9635100260\ 2142347944\ 099,\\[4pt]
&\quad\text{and hence further}
\end{aligned}
\]
\[
\Psi\tfrac12=+0{,}0364899739\ 7857652055\ 901.
\]

\SixthArticle{33}
Just as in the preceding article we reduced $\Psi\left(-\tfrac12\right)$ to $\Psi0$ and a logarithm, so in general we shall reduce $\Psi\left(-\frac mn\right)$, with $m,n$ denoting integers of which $m$ is the smaller, to $\Psi0$ and logarithms. Let us set $\frac{2\pi}{n}=\omega$, and let $\varphi$ equal one of the angles $\omega,2\omega,3\omega\ .\ .\ .\ .\ (n-1)\omega$; hence $1=\cos n\varphi=\cos2n\varphi=\cos3n\varphi$ etc., $\cos\varphi=\cos(n+1)\varphi=\cos(n+2)\varphi$ etc., $\cos2\varphi=\cos(n+2)\varphi$ etc., and also $\cos\varphi+\cos2\varphi+\cos3\varphi+\text{etc.}+\cos(n-1)\varphi+1=0$. We therefore have
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}=-n\cos\varphi+\cos\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+1}\cos(n+1)\varphi+\cos\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
&\cos2\varphi\cdot\Psi\frac{2-n}{n}=-\frac n2\cos2\varphi+\cos2\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+2}\cos(n+2)\varphi+\cos2\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
&\cos3\varphi\cdot\Psi\frac{3-n}{n}=-\frac n3\cos3\varphi+\cos3\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+3}\cos(n+3)\varphi+\cos3\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
etc. up to
\SourceLeaf{165}
\[
\begin{aligned}
&\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)
\\[4pt]
&=-\frac{n}{n-1}\cos(n-1)\varphi+\cos(n-1)\varphi\cdot\log2\\[4pt]
&-\frac{n}{2n-1}\cos(2n-1)\varphi
+\cos(n-1)\varphi\cdot\log\tfrac32-\text{etc.}
\end{aligned}
\]
\[
\Psi0=-\frac nn\cos n\varphi+\log2-\frac{n}{2n}\cos2n\varphi+\log\tfrac32-\text{etc.}
\]
and by \textit{summation}
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}+\cos2\varphi\cdot\Psi\frac{2-n}{n}\\[4pt]
&+\cos3\varphi\cdot\Psi\frac{3-n}{n}+\text{etc.}\\[4pt]
&+\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)+\Psi0
\\[4pt]
&=-n(\cos\varphi+\tfrac12\cos2\varphi+\tfrac13\cos3\varphi+\tfrac14\cos4\varphi+\text{etc. to infinity})
\end{aligned}
\]
But in general, for a value of $x$ no greater than unity,
\[
\begin{aligned}
&\log(1-2x\cos\varphi+xx)\\[4pt]
&=-2(x\cos\varphi+\tfrac12xx\cos2\varphi+\tfrac13x^3\cos3\varphi+\text{etc.})
\end{aligned}
\]
This series follows easily from the expansion of $\log(1-rx)+\log\left(1-\frac xr\right)$, where $r$ denotes the quantity $\cos\varphi+\BareRoot{-1}\cdot\sin\varphi$. Thus the preceding equation becomes
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}+\cos2\varphi\cdot\Psi\frac{2-n}{n}\\[4pt]
&+\cos3\varphi\cdot\Psi\frac{3-n}{n}+\text{etc.}\\[4pt]
&+\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)
\\[4pt]
&=-\Psi0+\tfrac12n\log(2-2\cos\varphi)
\end{aligned}
\tag*{[72]}\]
In this equation let $\varphi=\omega$, $\varphi=2\omega$, $\varphi=3\omega$ etc. up to $\varphi=(n-1)\omega$ be set successively; let these equations be multiplied in their order by $\cos m\omega$, $\cos2m\omega$, $\cos3m\omega$ etc. up to $\cos(n-1)m\omega$, and let equation 71 be added to the sum of the products:
\[
\begin{aligned}
&\Psi\frac{1-n}{n}+\Psi\frac{2-n}{n}+\Psi\frac{3-n}{n}+\text{etc.}+\Psi\left(-\frac1n\right)\\[4pt]
&=(n-1)\Psi0-n\log n
\end{aligned}
\]
Now, on considering that
\[
\begin{aligned}
&1+\cos m\omega\cdot\cos k\omega+\cos2m\omega\cdot\cos2k\omega\\[4pt]
&+\cos3m\omega\cdot\cos3k\omega
+\text{etc.}+\cos(n-1)m\omega\cdot\cos(n-1)k\omega=0
\end{aligned}
\]
where $k$ denotes any of the numbers $1,2,3\ .\ .\ .\ .\ (n-1)$ except the two $m$ and $n-m$, for which that sum is $=\tfrac12n$, it will be clear that summing those equations and dividing by $\frac n2$ gives
\[
\begin{aligned}
&\Psi\left(-\frac mn\right)+\Psi\left(-\frac{n-m}{m}\right)=
\\[4pt]
&2\Psi0-2\log n+\cos m\omega\cdot\log(2-2\cos\omega)\\[4pt]
&+\cos2m\omega\cdot\log(2-2\cos2\omega)
\\[4pt]
&+\cos3m\omega\cdot\log(2-2\cos3\omega)+\text{etc.}\\[4pt]
&+\cos(n-1)m\omega\cdot\log(2-2\cos(n-1)\omega)
\end{aligned}
\tag*{[73]}\]
Evidently the last term of this equation is $=\cos m\omega\cdot\log(2-2\cos\omega)$, the\SourceLeaf{166} next to last $=\cos 2m\omega.\log(2-2\cos 2\omega)$ etc., so that the terms are always equal in pairs, except, if $n$ is even, for the single term $\cos\frac{n}{2}.m\omega\log(2-2\cos\frac{n}{2}\omega)$, which is $=+2\log 2$ for even $m$, or $=-2\log 2$ for odd $m$. Combining with equation 73 the equation
\[
\Psi\left(-\frac{m}{n}\right)-\Psi\left(-\frac{n-m}{n}\right)=\pi\operatorname{cotang}\frac{m}{n}\pi
\]
we have, for an odd value of $n$, provided $m$ is a positive integer smaller \mbox{than $n$},
\[
\begin{aligned}
&{}\text{[74]}\qquad \Psi\left(-\frac{m}{n}\right)
\\[4pt]
&=\Psi 0+\tfrac12\pi\operatorname{cotang}\frac{m\pi}{n}-\log n\\[4pt]
&+\cos\frac{2m\pi}{n}.\log\left(2-2\cos\frac{2\pi}{n}\right)
\\[4pt]
&+\cos\frac{4m\pi}{n}.\log\left(2-2\cos\frac{4\pi}{n}\right)\\[4pt]
&+\cos\frac{6m\pi}{n}.\log\left(2-2\cos\frac{6\pi}{n}\right)+\text{etc.}
\\[4pt]
&+\cos\frac{(n-1)m\pi}{n}.\log\left(2-2\cos\frac{(n-1)\pi}{n}\right)
\end{aligned}
\]
For an even value of $n$, however,
\[
\begin{aligned}
&{}\text{[75]}\qquad \Psi\left(-\frac{m}{n}\right)
\\[4pt]
&=\Psi 0+\tfrac12\pi\operatorname{cotang}\frac{m\pi}{n}-\log n\\[4pt]
&+\cos\frac{2m\pi}{n}\log\left(2-2\cos\frac{2\pi}{n}\right)
\\[4pt]
&+\cos\frac{4m\pi}{n}\log\left(2-2\cos\frac{4\pi}{n}\right)+\text{etc.}\\[4pt]
&+\cos\frac{(n-2)m\pi}{n}\log\left(2-2\cos\frac{(n-2)\pi}{n}\right)
\pm\log 2
\end{aligned}
\]
where the upper sign holds for even $m$, the lower for odd. Thus, for example,
\[
\begin{aligned}
&\Psi\left(-\tfrac14\right)=\Psi 0+\tfrac12\pi-3\log 2, 
\\[4pt]
&\Psi\left(-\tfrac34\right)=\Psi 0-\tfrac12\pi-3\log 2
\\[4pt]
&\Psi\left(-\tfrac13\right)=\Psi 0+\tfrac12\pi\BareRoot{\tfrac13}-\tfrac32\log 3, 
\\[4pt]
&\Psi\left(-\tfrac23\right)=\Psi 0-\tfrac12\pi\BareRoot{\tfrac13}-\tfrac22\log 3
\end{aligned}
\]
Moreover, combining these equations with equation 64 shows of itself that, in general, $\Psi z$ can be determined for \emph{any rational value} of $z$, positive or negative, by $\Psi 0$ and logarithms; this theorem is certainly most remarkable.

\SixthArticle{34}
Since, by Article 28, $\Pi\lambda$ is the value of the integral $\int y^\lambda e^{-y}\mathrm{d}y$ from $y=0$ to $y=\infty$, provided $\lambda+1$ is a positive quantity, differentiation with respect to $\lambda$ gives
\[
\frac{\mathrm{d}\Pi\lambda}{\mathrm{d}\lambda}
=\frac{\mathrm{d}\int y^\lambda e^{-y}\mathrm{d}y}{\mathrm{d}\lambda}
=\int y^\lambda e^{-y}\log y\,\mathrm{d}y
\]
or
\[
\begin{aligned}
&[76]\qquad \Pi\lambda.\Psi\lambda=\int y^\lambda e^{-y}\log y.\mathrm{d}y,\\[4pt]
&\quad\text{from }y=0\text{ to }y=\infty
\end{aligned}
\]
\par\SourceLeaf{167}
{\raggedright\parindent=1.2em More generally, on setting $y=z^\alpha$, $\alpha\lambda+\alpha-1=\beta$, the value of the integral $\int z^\beta e^{-z^\alpha}\log z\,\mathrm{d}z$ from $z=0$ to $z=\infty$ is\par}
\[
\begin{aligned}
&=\frac{1}{\alpha\alpha}\Pi\left(\frac{\beta+1}{\alpha}-1\right).\Psi\left(\frac{\beta+1}{\alpha}-1\right)
\\[4pt]
&=\frac{1}{\alpha(\beta+1)}\Pi\frac{\beta+1}{\alpha}.\Psi\frac{\beta+1}{\alpha}
-\frac{1}{(\beta+1)^2}\Pi\frac{\beta+1}{\alpha}
\end{aligned}
\]
provided $\beta+1$ and $\alpha$ are both positive quantities; or it equals the same quantity with the opposite sign if both $\beta+1$ and $\alpha$ are negative.

\SixthArticle{35}
But not only the product $\Pi\lambda.\Psi\lambda$, but also the function $\Psi\lambda$ itself, can be represented by a definite integral. With $k$ denoting a positive integer, it is clear that the value of the integral $\int\frac{x^\lambda-x^{\lambda+k}}{1-x}.\mathrm{d}x$ from $x=0$ to $x=1$ is
\[
=\frac{1}{\lambda+1}+\frac{1}{\lambda+2}+\frac{1}{\lambda+3}+\text{etc.}+\frac{1}{\lambda+k}
\]
Further, since the value of the integral $\int\left(\frac{1}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x$ is in general $=\mathrm{Const.}+\log\frac{1-x^k}{1-x}$, its value between the limits $x=0$ and $x=1$ will be $=\log k$; hence it is clear that the value of the integral $S=\int\left(\frac{1-x^\lambda+x^{\lambda+k}}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x$ between the same limits is
\[
=\log k-\frac{1}{\lambda+1}-\frac{1}{\lambda+2}-\frac{1}{\lambda+3}-\text{etc.}-\frac{1}{\lambda+k}
\]
an expression which we shall denote by $\Omega$. Let us split the integral $S$ into two parts:
\[
\int\left(\frac{1-x^\lambda}{1-x}\right)\mathrm{d}x+\int\left(\frac{x^{\lambda+k}}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x
\]
The first part, $\int\frac{1-x^\lambda}{1-x}.\mathrm{d}x$, becomes, on setting $x=y^k$,
\[
\int\frac{ky^{k-1}-ky^{\lambda k+k-1}}{1-y^k}\mathrm{d}y
\]
from which it follows of itself that its value from $x=0$ to $x=1$ equals the value of the integral
\[
\int\frac{kx^{k-1}-kx^{\lambda k+k-1}}{1-x^k}\mathrm{d}x
\]
between the same limits, since evidently the letter $y$ may be changed to $x$ under this restriction. Thus the integral $S$, between the same limits, becomes
\[
=\int\left(\frac{x^{\lambda+k}}{1-x}-\frac{kx^{\lambda k+k-1}}{1-x^k}\right)\mathrm{d}x
\]
This integral, however, on setting $x^k=z$, becomes
\SourceLeaf{168}
\[
\int\left(\frac{z^{\frac{\lambda+1}{k}}}{k(1-z)^{\frac{1}{k}}}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
\]
which, taken between the limits $z=0$ and $z=1$, therefore equals $\Omega$. But as $k$ grows to infinity, the limit of $\Omega$ is $\Psi\lambda$, the limit of $\frac{\lambda+1}{k}$ is $0$, while the limit of $k(1-z)^{\frac{1}{k}}$ is $\log\frac{1}{z}$ or $-\log z$. We therefore have
\[
\begin{aligned}
&[77]\qquad \Psi\lambda\\[4pt]
&=\int\left(\frac{1}{\log\frac{1}{z}}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
=\int\left(-\frac{1}{\log z}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
\end{aligned}
\]
from $z=0$ to $z=1$.

\SixthArticle{36}
The definite integrals by which the functions $\Pi\lambda$, $\Pi\lambda.\Psi\lambda$ were expressed above had to be restricted to values of $\lambda$ such that $\lambda+1$ is a positive quantity. This restriction followed from the derivation itself; indeed, it is easy to see that for other values of $\lambda$ those integrals always become infinite, even though the functions $\Pi\lambda$, $\Pi\lambda.\Psi\lambda$ may remain finite. For formula 77 to be true, the same condition, that $\lambda+1$ be a positive quantity, must certainly hold (otherwise the integral certainly becomes infinite, even though the function $\Psi\lambda$ remains finite); yet at first sight the derivation of the formula seems general and subject to no restriction. Closer attention, however, readily shows that this restriction is already present in the analysis by which the formula was obtained. For we tacitly assumed that the integral $\int\frac{1-x^\lambda}{1-x}\mathrm{d}x$, for which we substituted the equal integral $\int\frac{kx^{k-1}-kx^{\lambda k+k-1}}{1-x^k}\mathrm{d}x$, has a \emph{finite} value; this condition requires $\lambda+1$ to be a positive quantity. Our analysis does indeed show that these two integrals are always equal if the latter is taken from $x=0$ to $x=1-\omega$, the former from $x=0$ to $x=(1-\omega)^k$, however small the quantity $\omega$ may be, provided it is not $=0$. Nevertheless, when $\lambda+1$ is not a positive quantity, the two integrals, taken from $x=0$ to the \emph{same} endpoint $x=1-\omega$, do not approach equality at all; rather, their difference will then grow without bound as $\omega$ diminishes towards zero. This example shows how much circumspection is needed in dealing with infinite quantities, which in our judgment should be admitted into analytical reasoning only insofar as they can be reduced to the theory of limits.
\SourceLeaf{169}
\SixthArticle{37}
On setting $z=e^{-u}$ in formula 77, it is clear that it can also be written as follows:
\[
\begin{aligned}
&\Psi\lambda=-\int\left(\frac{e^{-u}}{u}-\frac{e^{-u\lambda-u}}{1-e^{-u}}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{from }u=\infty\text{ to }u=0,\text{ i.e.}
\end{aligned}
\]
\[
\begin{aligned}
&\text{[78]}\qquad
\Psi\lambda=\int\left(\frac{e^{-u}}{u}-\frac{e^{-\lambda u}}{e^u-1}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{from }u=0\text{ to }u=\infty.
\end{aligned}
\]
(Similarly, the value of $\Pi\lambda$ given in Article 28 becomes, on setting $e^{-y}=\upsilon$, the following:
\[
\Pi\lambda=\int\left(\log\frac{1}{\upsilon}\right)^\lambda\mathrm{d}\upsilon,
\quad\text{from }\upsilon=0\text{ to }\upsilon=1)
\]
Further, it follows from formula 77 that
\[
\text{[79]}\qquad
\Psi\lambda-\Psi\mu=\int\frac{z^\mu-z^\lambda}{1-z}\mathrm{d}z,
\quad\text{from }z=0\text{ to }z=1
\]
where, besides $\lambda+1$, $\mu+1$ must also be a positive quantity.

On setting $z=u^\alpha$ in the same formula 77, with $\alpha$ denoting a positive quantity, the result is
\[
\begin{aligned}
&\Psi\lambda=\int\left(-\frac{u^{\alpha-1}}{\log u}
-\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{from }u=0\text{ to }u=1
\end{aligned}
\]
and since, similarly, for a positive value of $\beta$ it is possible to set
\[
\Psi\lambda=\int\left(-\frac{u^{\beta-1}}{\log u}
-\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}\right)\mathrm{d}u
\]
it is clear that
\[
0=\int\left(\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}
+\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}
-\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}\right)\mathrm{d}u
\]
or
\[
\int\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}\mathrm{d}u
=\int\left(\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}
-\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}\right)\mathrm{d}u
\]
with the integrals always taken from $u=0$ to $u=1$. But on setting $\lambda=0$, the latter integral can be given \emph{indefinitely}; namely, it is $=\log\frac{1-u^\alpha}{1-u^\beta}$, if it is to vanish for $u=0$. Thus, since for $u=1$ it is necessary to set $\frac{1-u^\alpha}{1-u^\beta}=\frac{\alpha}{\beta}$, the integral will be $\log\frac{\alpha}{\beta}=\int\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}\mathrm{d}u$, from $u=0$ to $u=1$, a theorem which the distinguished \textsc{Euler} once obtained by other methods.
\par\medskip\noindent\hfill\rule{.25\linewidth}{.4pt}\hfill\par

\clearpage\SourceLeaf{170}
\begingroup\fontsize{9}{10}\selectfont
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1}
\begin{center}
\fbox{\fbox{$
\begin{array}{r|r||r}
z&\log\Pi z&\Psi z\\ \hline
0.00&0.0000000000\ 0000000000&-0.5772156649\ 01532861\\
0.01&9.9975287306\ 5869172624&0.5608854578\ 68674498\\
0.02&9.9951278719\ 8879034144&0.5447893104\ 56179789\\
0.03&9.9927964208\ 8883589748&0.5289210872\ 85430502\\
0.04&9.9905334004\ 0842900595&0.5132748789\ 16830312\\
0.05&9.9883378587\ 9012046216&0.4978449912\ 99870371\\[.5ex]
0.06&9.9862088685\ 5581945437&0.4826259358\ 14825705\\
\end{array}$}}
\end{center}
\endgroup
\clearpage\SourceLeaf{171}
\begingroup\fontsize{9}{10}\selectfont
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1}
\begin{center}
\fbox{\fbox{$\begin{array}{r|r||r}
z&\log\Pi z&\Psi z\\ \hline
0.50&9.9475449406\ 8308573196&+0.0364899739\ 78576520\\
0.51&9.9477236538\ 6182228429&0.0457967895\ 61914496\\
0.52&9.9479426085\ 7494550351&0.0550221145\ 79551622\\
0.53&9.9482014538\ 7500065798&0.0641673073\ 66077154\\
0.54&9.9484998446\ 4251966174&0.0732336936\ 45365776\\
0.55&9.9488374414\ 4659973817&0.0822225675\ 39644344\\[.5ex]
0.56&9.9492139104\ 0978143536&0.0911351925\ 40635189\\
\end{array}$}}
\end{center}
\endgroup

\clearpage\SourceLeaf{172}\pdfbookmark[0]{A New Method for Finding the Values of Integrals by Approximation}{en-seventh-paper}\hypertarget{en-seventh-paper}{}\zlabel{en-seventh-paper}\thispagestyle{empty}
\begin{center}
A NEW METHOD

\medskip
FOR FINDING THE VALUES OF INTEGRALS

BY APPROXIMATION

BY

CARL FRIEDRICH GAUSS

PRESENTED TO THE ROYAL SOCIETY OF SCIENCES ON 16 SEPTEMBER 1814.

\par\bigskip\rule{.7\linewidth}{.4pt}\par\medskip
Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.

Gottingae \textsc{mdcccxvi}.
\par\medskip\rule{.7\linewidth}{.4pt}
\end{center}
\clearpage\fancyhead[L]{\small APPROXIMATE VALUES OF INTEGRALS}
\SourceLeaf{174}
\begin{center}
A NEW METHOD

FOR FINDING THE VALUES OF INTEGRALS

BY APPROXIMATION.

\medskip\rule{.1\linewidth}{.4pt}
\end{center}
\SeventhArticle{1}
Among the methods proposed for the approximate numerical determination of integrals, a prominent place is held by the rules developed by \textsc{Cotes}, following the lead of the great \textsc{Newton}. Namely, if the value of the integral $\int y\,\mathrm{d}x$ is required from $x=g$ to $x=h$, the values of $y$ at these extreme values of $x$ and at any number of intermediate values proceeding from the first to the last in equal increments must be multiplied by certain numerical coefficients. The sum of the products, multiplied by $h-g$, will then give the required integral, with greater accuracy the more terms are used in this operation. Since the principles of this method, which seems to be used by geometers less often than it deserves, have nowhere, as far as I know, been explained more fully, it will be consistent with our purpose to begin with a few remarks about them.

\SeventhArticle{2}
Let $n+1$ be the number of terms chosen for use, and let us set $h-g=\Delta$, so that the values of $x$ are $g$, $g+\frac{\Delta}{n}$, $g+\frac{2\Delta}{n}$, $g+\frac{3\Delta}{n}$, etc., up to $g+\Delta$, with the respective corresponding values of $y$ being $A$, $A^{\prime}$, $A^{\prime\prime}$, $A^{\prime\prime\prime}$, etc., up to $A^{(n)}$. Finally, set $x=g+\Delta t$ in general, so that $y$ can also be regarded as a function of $t$. Let us denote by $Y$ the following function
\SourceLeaf{175}
\[
\begin{aligned}
&A.\;\frac{(nt-1)(nt-2)(nt-3)\ldotp\ldotp\ldotp\ldotp(nt-n)}{(-1)\quad(-2)\, .\,(-3)\ldotp\ldotp\ldotp\ldotp(-n)}\\
{}+{}&A^{\prime}.\;\frac{nt\, .\,(nt-2)\, .\,(nt-3)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{1\, .\,(-1)\quad(-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(1-n)}\\
{}+{}&A^{\prime\prime}.\;\frac{nt\, .\,(nt-1)\, .\,(nt-3)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{2.\quad1.\quad(-1)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(2-n)}\\
{}+{}&A^{\prime\prime\prime}.\;\frac{nt\, .\,(nt-1)\, .\,(nt-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{3.\quad2.\quad1\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(3-n)}\\
{}+{}&\text{etc.}\\
{}+{}&A^{(n)}.\;\frac{nt(nt-1)\, .\,(nt-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n+1)}{n\, .\,(n-1)\quad(n-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp1}
\end{aligned}
\]
\Needspace{10\baselineskip}or $\sum\dfrac{A^{(\mu)}T^{(\mu)}}{M^{(\mu)}}$, where $\mu$ represents each of the integers $0,1,2,3\ldotp\ldotp\ldotp n$,
\[
T^{(\mu)}=\frac{nt(nt-1)(nt-2)(nt-3)\ldotp\ldotp\ldotp\ldotp(nt-n)}{nt-\mu}
\]
\[
M^{(\mu)}\quad\text{value of }T\text{ for }nt=\mu.
\]
It is evident that $Y$ is a polynomial in $t$ of degree $n$, and that its values at each of the $n+1$ values of $t$, namely $0,\frac1n,\frac2n,\frac3n\ldotp\ldotp\ldotp\ldotp1$, are equal to the values of $y$. It is also clear that if $Y^{\prime}$ is another polynomial agreeing with $y$ at the same values, $Y^{\prime}-Y$ vanishes at those values and is therefore divisible by the factors $t,t-\frac1n,t-\frac2n,t-\frac3n\ldotp\ldotp\ldotp\ldotp t-1$, and consequently also by their product (which has degree $n+1$). Hence it is clear that $Y^{\prime}$, unless it is entirely identical with $Y$, must certainly have a higher degree; in other words, $Y$ is the unique polynomial of degree not exceeding $n$ that, at those $n+1$ values, agrees with $y$. Thus, if $y$, when expanded in a series in powers of $t$, terminates entirely before the term involving $t^{n+1}$, it will be identical with $Y$. If, however, it at least converges so rapidly that the subsequent terms may be neglected, the function $Y$, between the limits $t=0,t=1$, or $x=g,x=h$, can take the place of $y$.

\SeventhArticle{3}
Now our integral $\int y\,\mathrm{d}x$ becomes $\Delta\int y\,\mathrm{d}t$, to be taken from $t=0$ to $t=1$. In its place, according to what we have just remarked, we shall use $\Delta\int Y\,\mathrm{d}t$. Thus, if $T^{(\mu)}$ is expanded as
\[
\alpha t^n+\beta t^{n-1}+\gamma t^{n-2}+\delta t^{n-3}+\text{etc.}
\]
one obtains for $\int T^{(\mu)}\,\mathrm{d}t$, from $t=0$ to $t=1$,
\SourceLeaf{176}
\[
=\frac{\alpha}{n+1}+\frac{\beta}{n}+\frac{\gamma}{n-1}+\frac{\delta}{n-2}+\text{etc.}
\]
Setting this quantity $=M^{(\mu)}R^{(\mu)}$ gives for the required integral
\[
=\Delta(AR+A^{\prime}R^{\prime}+A^{\prime\prime}R^{\prime\prime}+A^{\prime\prime\prime}R^{\prime\prime\prime}+\text{etc.}+A^{(n)}R^{(n)})
\]
As an example, we shall give the calculation of the coefficient $R^{\prime\prime}$ for $n=5$. Here one obtains
\[
\begin{aligned}
T^{\prime\prime}&=5^5t^5-13\, .\,5^4t^4+59\, .\,5^3t^3-107\, .\,5^2tt+60\, .\,5\, .\,t\\[5pt]
M^{\prime\prime}&=2\times1\times(-1)\times(-2)\times(-3)=-12
\end{aligned}
\]
Hence $-12R^{\prime\prime}=\allowbreak \frac{3125}{6}-1625+\allowbreak \frac{7375}{4}-\frac{2675}{3}+\allowbreak 150=\allowbreak -\frac{25}{12}$, and therefore $R^{\prime\prime}=\frac{25}{144}$.

The calculation becomes somewhat shorter on setting $2t-1=u$. Then one obtains
\[
T^{(\mu)}=\frac{\begin{gathered}(nu+n)(nu+n-2)(nu+n-4)\ldotp\ldotp\ldotp\\(nu-n+4)(nu-n+2)(nu-n)\end{gathered}}{2^n(nu+n-2\mu)}
\]
Let us set
\[
\frac{\begin{gathered}(nnuu-nn)\, .\,(nnuu-(n-2)^2)\, .\,(nnuu-(n-4)^2)\\\, .\,(nnuu-(n-6)^2)\ldotp\ldotp\ldotp\ldotp\end{gathered}}{nnuu-(n-2\mu)^2}=U^{(\mu)}
\]
where the numerator must end in $\ldotp\ldotp\ldotp(nnuu-9)(nnuu-1)$ if $n$ is odd, or in $\ldotp\ldotp\ldotp(nnuu-4)nu$ if $n$ is even; then
\[
T^{(\mu)}=\frac{(nu-n+2\mu)U^{(\mu)}}{2^n}
\]
Now the integral $\int T^{(\mu)}\,\mathrm{d}t$, taken from $t=0$ to $t=1$, is equal to the integral
\[
\int\tfrac12 T^{(\mu)}\,\mathrm{d}u=\int\frac{nuU^{(\mu)}\,\mathrm{d}u}{2^{n+1}}+\int\frac{(2\mu-n)U^{(\mu)}\,\mathrm{d}u}{2^{n+1}}
\]
from $u=-1$ to $u=+1$.

Thus, if
\[
U^{(\mu)}=\alpha u^{n-1}+\beta u^{n-3}+\gamma u^{n-5}+\delta u^{n-7}+\text{etc.}
\]
\begingroup\rightskip=0pt plus1fil\relax\noindent (for it is immediately evident that the powers $u^{n-2},\allowbreak u^{n-4},\allowbreak u^{n-6}$, etc., are absent), the part $\int\dfrac{nuU^{(n)}\,\mathrm{d}u}{2^{n+1}}$ of the integral vanishes for an odd value of $n$, whereas the other part $\int\dfrac{(2\mu-n)U^{(\mu)}\,\mathrm{d}u}{2^{n+1}}$ vanishes for an even value. Hence the integral $\int T^{(\mu)}\,\mathrm{d}t$ becomes, for even $n$,\par\endgroup
\[
=\frac{n}{2^n}\left(\frac{\alpha}{n+1}+\frac{\beta}{n-1}+\frac{\gamma}{n-3}+\frac{\delta}{n-5}+\text{etc.}\right)
\]
\SourceLeaf{177}
but for odd $n$,
\[
=\frac{2\mu-n}{2^n}\left(\frac{\alpha}{n}+\frac{\beta}{n-2}+\frac{\gamma}{n-4}+\frac{\delta}{n-6}+\text{etc.}\right)
\]
\Needspace{8\baselineskip}In our example, the result is
\[
U^{\prime\prime}=(25uu-25)(25uu-9)=625u^4-850uu+225,\quad\text{therefore}
\]
\[
-12R^{\prime\prime}=-\tfrac1{32}\left(125-\tfrac{850}{3}+225\right)=-\tfrac{25}{12}\quad\text{as above.}
\]
It should be observed that $U^{(n-\mu)}=U^{(\mu)}$, and hence $\int T^{(n-\mu)}\,\mathrm{d}t=\pm\int T^{(\mu)}\,\mathrm{d}t$. The upper sign applies when $n$ is even, and the lower when it is odd. Thus, since it is easy to see that likewise $M^{(n-\mu)}=\pm M^{(\mu)}$, one always has $R^{(n-\mu)}=R^{(\mu)}$; that is, among the coefficients $R,R^{\prime},R^{\prime\prime}\ldotp\ldotp\ldotp\ldotp R^{(n)}$, the last equals the first, the next to last the second, and so on.

\SeventhArticle{4}
We transcribe here from \textit{Harmonia Mensurarum} the numerical values of these coefficients computed by \textsc{Cotes} up to $n=10$.

For $n=1$, that is, with two terms.
\[
R=R^{\prime}=\tfrac12
\]
For $n=2$, that is, with three terms.
\[
R=R^{\prime\prime}=\tfrac16,\ R^{\prime}=\tfrac23
\]
For $n=3$, that is, with four terms.
\[
R=R^{\prime\prime\prime}=\tfrac18,\ R^{\prime}=R^{\prime\prime}=\tfrac38
\]
For $n=4$, that is, with five terms.
\[
\begin{gathered}
R=R^{\prime\prime\prime\prime}=\tfrac7{90},\quad R^{\prime}=R^{\prime\prime\prime}=\tfrac{16}{45},\\[5pt]
R^{\prime\prime}=\tfrac2{15}
\end{gathered}
\]
For $n=5$, that is, with six terms.
\[
\begin{gathered}
R=R^{\mathrm{V}}=\tfrac{19}{288},\quad R^{\prime}=R^{\prime\prime\prime\prime}=\tfrac{25}{96},\\[5pt]
R^{\prime\prime}=R^{\prime\prime\prime}=\tfrac{25}{144}
\end{gathered}
\]
For $n=6$, that is, with seven terms.
\[
\begin{gathered}
R=R^{\mathrm{VI}}=\tfrac{41}{840},\quad R^{\prime}=R^{\mathrm{V}}=\tfrac9{35},\\[5pt]
R^{\prime\prime}=R^{\mathrm{IV}}=\tfrac9{280},\quad R^{\prime\prime\prime}=\tfrac{34}{105}
\end{gathered}
\]
For $n=7$, that is, with eight terms.
\[
\begin{gathered}
R=R^{\mathrm{VII}}=\tfrac{751}{17280},\quad R^{\prime}=R^{\mathrm{VI}}=\tfrac{3577}{17280},\\[5pt]
R^{\prime\prime}=R^{\mathrm{V}}=\tfrac{49}{640},\quad R^{\prime\prime\prime}=R^{\prime\prime\prime\prime}=\tfrac{2989}{17280}
\end{gathered}
\]
For $n=8$, that is, with nine terms.
\[
\begin{gathered}
R=R^{\mathrm{VIII}}=\tfrac{989}{28350},\quad R^{\prime}=R^{\mathrm{VII}}=\tfrac{2944}{14175},\\[5pt]
R^{\prime\prime}=R^{\mathrm{VI}}=-\tfrac{464}{14175},\quad R^{\prime\prime\prime}=R^{\mathrm{V}}=\tfrac{5248}{14175},\\[5pt]
R^{\mathrm{IV}}=-\tfrac{454}{2835}
\end{gathered}
\]
\SourceLeaf{178}
For $n=9$, that is, with ten terms.
\[
\begin{gathered}
R=R^{\mathrm{IX}}=\frac{2857}{89600},\quad R^{\prime}=R^{\mathrm{VIII}}=\frac{15741}{89600},\\[5pt]
R^{\prime\prime}=R^{\mathrm{VII}}=\frac{27}{2240},\quad R^{\prime\prime\prime}=R^{\mathrm{VI}}=\frac{1209}{5600},\\[5pt]
R^{\mathrm{IV}}=R^{\mathrm{V}}=\frac{2889}{44800}
\end{gathered}
\]
For $n=10$, that is, with eleven terms.
\[
\begin{gathered}
R=R^{\mathrm{X}}=\frac{16067}{598752},\quad R^{\prime}=R^{\mathrm{IX}}=\frac{26575}{149688}.\quad
R^{\prime\prime}=R^{\mathrm{VIII}}=-\frac{16175}{199584},\\[5pt]
R^{\prime\prime\prime}=R^{\mathrm{VII}}=\frac{5675}{12474},\quad R^{\mathrm{IV}}=R^{\mathrm{VI}}=-\frac{4825}{11088},\\[5pt]
R^{\mathrm{V}}=\frac{17807}{24948}.
\end{gathered}
\]

\SeventhArticle{5}

Since the formula $\Delta(AR+\allowbreak A^{\prime}R^{\prime}+\allowbreak A^{\prime}R^{\prime}+\allowbreak A^{\prime\prime}R^{\prime\prime}+\allowbreak \text{etc.}+\allowbreak A^{(n)}R^{(n)})$ gives the integral $\int y\,\mathrm{d}x$ from $x=g$ to $x=g+\Delta$, or the integral $\Delta\int y\,\mathrm{d}t$ from $t=0$ to $t=1$, exactly whenever $y$, expanded in a series, does not go beyond the power $t^n$, but only approximately whenever $y$ goes further, we still have to show how to determine the error introduced by the immediately following terms. Let us denote in general by $k^{(m)}$ the difference between the true value of the integral $\int t^m\,\mathrm{d}t$ from $t=0$ to $t=1$ and the value yielded by the formula, so that
\[
\begin{aligned}
k&=1-R-R^{\prime}-R^{\prime\prime}-R^{\prime\prime\prime}-\text{etc.}-R^{(n)}\\
k^{\prime}&=\frac12-\frac1n(R^{\prime}+2R^{\prime\prime}+3R^{\prime\prime\prime}+\text{etc.}+nR^{(n)})\\
k^{\prime\prime}&=\frac13-\frac1{nn}(R^{\prime}+4R^{\prime\prime}+9R^{\prime\prime\prime}+\text{etc.}+nnR^{(n)})\\
k^{\prime\prime\prime}&=\frac14-\frac1{n^2}(R^{\prime}+8R^{\prime\prime}+27R^{\prime\prime\prime}+\text{etc.}\ n^3R^{(n)})
\end{aligned}
\]
etc. It is therefore clear that if $y$ is expanded in the series
\[
K+K^{\prime}t+K^{\prime\prime}tt+K^{\prime\prime\prime}t^3+\text{etc.}
\]
the difference between the true value of the integral $\int y\,\mathrm{d}t$ and the approximate value supplied by the formula is expressed by
\[
Kk+K^{\prime}k^{\prime}+K^{\prime\prime}k^{\prime\prime}+K^{\prime\prime\prime}k^{\prime\prime\prime}+\text{etc.}
\]
But $k$, $k^{\prime}$, $k^{\prime\prime}$, etc., up to $k^{(n)}$, evidently vanish automatically ($=0$); the correction to the approximate formula will therefore be
\[
K^{(n+1)}k^{(n+1)}+K^{(n+2)}k^{(n+2)}+K^{(n+3)}k^{(n+3)}+\text{etc.}
\]

We shall investigate the nature of the quantities $k^{(n+1}$, $k^{(n+2)}$, etc., more closely below. Here it is enough to give the numerical values of the first or the second for each value of $n$, so that the degree of accuracy supplied by the approximate formula can be estimated from them.
\SourceLeaf{179}

\begin{longtable}{@{}l@{\quad}l@{}}
$\text{For }n=1\ \text{we have }$ & $k^{\prime\prime}=-\frac16,\quad k^{\prime\prime\prime}=-\frac14,\quad k^{\prime\prime\prime\prime}=-\frac3{10}$ \\[16pt]
$\text{For }n=2\ \text{we find }$ & $k^{\prime\prime\prime}=0,\quad k^{\prime\prime\prime\prime}=-\frac1{120},\quad k^{\mathrm{V}}=-\frac1{48}$ \\[16pt]
$\text{For }n=3\ \text{one obtains }$ & $k^{\prime\prime\prime\prime}=-\frac1{270},\quad k^{\mathrm{V}}=-\frac1{108}$ \\[16pt]
$\text{For }n=4\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{V}}=0,\quad k^{\mathrm{VI}}=-\frac1{2688},\quad k^{\mathrm{VII}}=-\frac1{768}$ \\[16pt]
$\text{For }n=5\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VI}}=-\frac{11}{52500},\quad k^{\mathrm{VII}}=-\frac{11}{15000}$ \\[16pt]
$\text{For }n=6\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VII}}=0,\quad k^{\mathrm{VIII}}=-\frac1{38880},\quad k^{\mathrm{IX}}=-\frac1{8640}$ \\[16pt]
$\text{For }n=7\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VIII}}=-\frac{167}{10588410},\quad k^{\mathrm{IX}}=-\frac{167}{2352980}$ \\[16pt]
$\text{For }n=8\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{IX}}=0,\quad k^{\mathrm{X}}=-\frac{37}{17301504},\\[3pt]&k^{\mathrm{XI}}=-\frac{37}{3145728}\end{aligned}$ \\[16pt]\noalign{\vskip 8pt}
$\text{For }n=9\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{X}}=-\frac{865}{631351908},\\[3pt]&k^{\mathrm{XI}}=-\frac{865}{114791256}\end{aligned}$ \\[16pt]\noalign{\vskip 8pt}
$\text{For }n=10\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{XI}}=0,\quad k^{\mathrm{XII}}=-\frac{26927}{136500000000},\\[3pt]&k^{\mathrm{XIII}}=-\frac{26927}{21000000000}\end{aligned}$ \\[16pt]
\end{longtable}

Here, for an even value of $n$, we observe in every case that $k^{(n+1)}=0$, and also $k^{(n+3)}=\frac{n+3}{2}k^{(n+2)}$; for an odd value of $n$, however, one obtains in every case $k^{(n+2)}=\frac{n+2}{2}k^{(n+1)}$. The reason for these results is easily drawn from the following considerations.

Let us denote in general by $l^{(m)}$ the difference between the true value of the integral $\int(t-\frac12)^m\,\mathrm{d}t$ from $t=0$ to $t=1$ and the value yielded by the approximate formula, so that
\[
\begin{aligned}
l^{(m)}={}&\int(t-\tfrac12)^m\,\mathrm{d}t
-\bigl[(-\tfrac12)^mR+(\tfrac1n-\tfrac12)^mR^{\prime}
\\ &\qquad +(\tfrac2n-\tfrac12)^mR^{\prime\prime}+(\tfrac3n-\tfrac12)^mR^{\prime\prime\prime}+\text{etc.}\\
&\qquad +(\tfrac12-\tfrac1n)^mR^{(n-1)}+(\tfrac12)^mR^{(n)}\bigr]
\end{aligned}
\]
the integral being taken from $t=0$ to $t=1$. Evidently, for an odd value of $m$, both the true and the approximate values of the integral vanish. Thus $l^{\prime}=0$, $l^{\prime\prime\prime}=0$, $l^{\mathrm{V}}=0$, $l^{\mathrm{VII}}=0$, etc.; or, in general, $l^{(m)}=0$ for an odd value of $m$. For an even value of $m$, however, we give the formula the following form
\[
\begin{aligned}
l^{(m)}={}&\frac1{2^m(m+1)}-\frac2{n^m}\bigl((\tfrac12n)^mR
+(\tfrac12n-1)^mR^{\prime}\\ &\qquad +(\tfrac12n-2)^mR^{\prime\prime}+\text{etc.}\\
&\qquad +2^mR^{(\frac12n-2)}+R^{(\frac12n-1)}\bigr)
\end{aligned}
\]
if $n$ is also even; or the following form
\[
\begin{aligned}
l^{(m)}={}&\frac1{2^m}\bigl(\frac1{m+1}-\frac2{n^m}\bigl(n^mR
+(n-2)^mR^{\prime}\\ &\qquad +(n-4)^mR^{\prime\prime}+\text{etc.}\\
&\qquad +3^mR^{(\frac12n-\frac32)}+R^{(\frac12n-\frac12)}\bigr)\bigr)
\end{aligned}
\]
if $n$ is also odd.
\par\SourceLeaf{180}
Thus, if the expansion of $y$ in a series in powers of $t-\frac12$ gives
\[
y=L+L^{\prime}(t-\tfrac12)+L^{\prime\prime}(t-\tfrac12)^2+L^{\prime\prime\prime}(t-\tfrac12)^3+\text{etc.}
\]
the correction to be applied to the approximate value of the integral $\int y\,\mathrm{d}t$ from $t=0$ to $t=1$ will be
\[
Ll+L^{\prime\prime}l^{\prime\prime}+L^{\prime\prime\prime\prime}l^{\prime\prime\prime\prime}+L^{\mathrm{VI}}l^{\mathrm{VI}}+\text{etc.}
\]
\Needspace{14\baselineskip}or rather, since $l^{(m)}$ necessarily vanishes for any integer value of $m$ not greater than $n$, the correction will be
\[
L^{(n+2)}l^{(n+2)}+L^{(n+4)}l^{(n+4)}+L^{(n+6)}l^{(n+6)}+\text{etc.}
\]
for even $n$, or
\[
L^{(n+1)}l^{(n+1)}+L^{(n+3)}l^{(n+3)}+L^{(n+5)}l^{(n+5)}+\text{etc.}
\]
for odd $n$.

The corrections $l^{(m)}$ are now very easily expressed in terms of $k^{(m)}$, and conversely. For, since
\[
(t-\tfrac12)^m=t^m-\tfrac12m\mathbin{.}t^{m-1}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}t^{m-2}+\text{etc.}
\]
one obtains
\[
l^{(m)}=k^{(m)}-\tfrac12m k^{(m-1)}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}k^{(m-2)}+\text{etc.}
\]
Likewise one obtains
\[
k^{(m)}=l^{(m)}+\tfrac12m l^{(m-1)}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}l^{(m-1)}+\text{etc.}
\]

From the latter formula, the terms in which $l$ has an odd index will be removed; both formulas, however, need be continued only as far as the index $n+1$, inclusive. We shall therefore evidently have
\[
\begin{aligned}
&\textit{for $n$ even}\\
&\qquad k^{(n+1)}=0\\
&\qquad k^{(n+2)}=l^{(n+2)}\\
&\qquad k^{(n+3)}=\frac{n+3}{2}\mathbin{.}l^{(n+2)}\\
&\textit{for $n$ odd}\\
&\qquad k^{(n+1)}=l^{(n+1)}\\
&\qquad k^{(n+2)}=\frac{n+2}{2}\mathbin{.}l^{(n+1)}
\end{aligned}
\]
from which follow the observations stated above.
\SourceLeaf{181}
\SeventhArticle{6}

Generally speaking, therefore, when applying the method of Cotes, it will be preferable to give $n$ an even value, that is, to use an odd number of terms. Accuracy increases very little if we advance from an even value of $n$ to the next higher odd value, since the error remains of the same order, though its coefficient is somewhat smaller. Conversely, in passing from an odd value of $n$ to the next even value, the order of the error increases by two, and a more considerable reduction of the coefficient increases the accuracy further. Thus, if five terms are used, or for $n=4$, the error is approximately expressed by $-\frac{1}{2688}K^6$ or by $-\frac{1}{2688}L^6$. If $n=5$ is set, the error will be approximately $-\frac{11}{52500}K^6$ or $-\frac{11}{52500}L^6$, and is thus not even reduced to half the former error. By contrast, putting $n=6$ gives for the error approximately $=-\frac{1}{38880}K^8$ or $=-\frac{1}{38880}L^8$; the accuracy is increased all the more, the faster the series in which the function is expanded already converges on its own.

\SeventhArticle{7}

After these preliminary remarks on the method of Cotes, we proceed to a general investigation, abandoning the condition that the values of $x$ form an arithmetic progression. We therefore undertake the problem of determining the value of the integral $\int y\,\mathrm{d}x$ between given limits from a number of given values of $y$, either exactly or as closely as possible. Let us suppose that the integral is to be taken from $x=g$ to $x=g+\Delta$, and let us introduce, in place of $x$, another variable $t=\frac{x-g}{\Delta}$, so that we must investigate the integral $\Delta\int y\,\mathrm{d}t$ from $t=0$ to $t=1$. Let the $n+1$ given values of $y$, namely $A,\ A^{\prime},\ A^{\prime\prime},\ A^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp A^{(n)}$, correspond to the distinct values of $t$, namely $a,\ a^{\prime},\ a^{\prime\prime},\ a^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp a^{(n)}$; and let us denote by $Y$ the following polynomial of degree $n$:
\[
\begin{aligned}
& A\;\frac{(t-a^{\prime})(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a-a^{\prime})(a-a^{\prime\prime})(a-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a-a^{(n)})}\\[6pt]
&{}+A^{\prime}\;\frac{(t-a)(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a^{\prime}-a)(a^{\prime}-a^{\prime\prime})(a^{\prime}-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{\prime}-a^{(n)})}\\[6pt]
&{}+A^{\prime\prime}\;\frac{(t-a)(t-a^{\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a^{\prime\prime}-a)(a^{\prime\prime}-a^{\prime})(a^{\prime\prime}-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{\prime\prime}-a^{(n)})}\\[6pt]
&{}+\text{etc.}\\[6pt]
&{}+A^{(n)}\;\frac{(t-a)(t-a^{\prime})(t-a^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n-1)})}
{(a^{(n)}-a)(a^{(n)}-a^{\prime})(a^{(n)}-a^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{(n)}-a^{(n-1)})}
\end{aligned}
\]
The values of this function, when $t$ is set equal to one of the quantities $a,\allowbreak \ a^{\prime},\allowbreak \ a^{\prime\prime},\allowbreak \ a^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp a^{(m)}$, evidently coincide with the corresponding values of the function $y$. Hence,\SourceLeaf{182} just as in Article 2, we conclude that $Y$ is identical with $y$ whenever $y$ is also a polynomial of degree not exceeding $n$, or that it can at least take the place of $y$ if $y$, when expanded in a series in powers of $t$, converges so rapidly that terms of higher orders may be neglected.

\expandafter\def\csname HistoricalNoteText19\endcsname{It will scarcely be necessary to point out that the symbols $T,T^{\prime},T^{\prime\prime}$ are used here in a different sense from that in Article 2.}

\SeventhArticle{8}
Now, to find the integral $\int Y\,\mathrm{d}t$, let us consider the individual parts of $Y$. Let us denote the product
\[
(t-a)(t-a^{\prime})(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})
\]
by $T$. Expanding this product gives
\[
T=t^{n+1}+\alpha t^n+\alpha^{\prime}t^{n-1}+\alpha^{\prime\prime}t^{n-2}+\text{etc.}+\alpha^{(n)}
\]
The numerator of the fraction by which, in the first part of $Y$, $A$ is multiplied is $=\frac{T}{t-a}$; the numerators in the following parts are likewise $\frac{T}{t-a^{\prime}},\frac{T}{t-a^{\prime\prime}},\frac{T}{t-a^{\prime\prime\prime}}$, etc. The denominators, however, are simply the values of these numerators obtained by setting $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$, etc., respectively. Let us denote these denominators respectively by $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$, etc., so that
\[
\begin{aligned}&Y=\frac{AT}{M(t-a)}+\frac{A^{\prime}T}{M^{\prime}(t-a^{\prime})}+\frac{A^{\prime\prime}T}{M^{\prime\prime}(t-a^{\prime\prime})}\\ &+\text{etc.}+\frac{A^{(n)}T}{M^{(n)}(t-a^{(n)})}\end{aligned}
\]
Since $T=0$ for $t=a$, we have the identity
\[
a^{n+1}+\alpha a^n+\alpha^{\prime}a^{n-1}+\alpha^{\prime\prime}a^{n-2}+\text{etc.}+\alpha^{(n)}=0
\]
and therefore
\[
\begin{aligned}
T={}&t^{n+1}-a^{n+1}+\alpha(t^n-a^n)+\alpha^{\prime}(t^{n-1}-a^{n-1})
\\ &+\alpha^{\prime\prime}(t^{n-2}-a^{n-2})+\text{etc.}\\
&+\alpha^{(n-1)}(t-a)
\end{aligned}
\]
Dividing by $t-a$ now gives
\[
\begin{aligned}
\frac{T}{t-a}={}&t^n+at^{n-1}+aat^{n-2}+a^3t^{n-3}+\text{etc.}+a^n\\[4pt]
&+\alpha t^{n-1}+\alpha at^{(n-2)}+\alpha aat^{n-3}+\text{etc.}+\alpha a^{n-1}\\[4pt]
&\hspace{1.01em}+\alpha^{\prime}t^{n-2}+\alpha^{\prime}at^{n-3}+\text{etc.}+\alpha^{\prime}a^{n-2}\\[4pt]
&\hspace{2.01em}+\alpha^{\prime\prime}t^{n-3}+\text{etc.}+\alpha^{\prime\prime}a^{n-3}\\[4pt]
&\hspace{3.01em}+\text{etc. etc.}\\[4pt]
&\hspace{4.01em}+\alpha^{(n-1)}
\end{aligned}
\]
\SourceLeaf{183}The value of this function for $t=a$ is found to be
\[
\begin{aligned}&=(n+1)a^n+n\alpha a^{n-1}+(n-1)\alpha^{\prime}a^{n-2}\\ &+(n-2)\alpha^{\prime\prime}a^{n-3}
+\text{etc.}+\alpha^{(n-1)}\end{aligned}
\]
Hence $M$ is equal to the value of $\frac{\mathrm{d}T}{\mathrm{d}t}$ for $t=a$, as is also known from another consideration. Likewise, $M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$, etc., will be the values of $\frac{\mathrm{d}T}{\mathrm{d}t}$ for $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$, etc.

Furthermore, we find the value of the integral $\int\frac{T\,\mathrm{d}t}{t-a}$, from $t=0$ to $t=1$, to be
\[
\begin{aligned}
={}&\frac{1}{n+1}+\frac{a}{n}+\frac{aa}{n-1}+\frac{a^3}{n-2}+\text{etc.}+a^n\\[4pt]
&+\frac{\alpha}{n}+\frac{\alpha a}{n-1}+\frac{\alpha aa}{n-2}+\text{etc.}+\alpha a^{n-1}\\[4pt]
&\hspace{5.01em}+\frac{\alpha^{\prime}}{n-1}+\frac{\alpha^{\prime}a}{n-2}+\text{etc.}+\alpha^{\prime}a^{n-2}\\[4pt]
&\hspace{6.01em}+\frac{\alpha^{\prime\prime}}{n-2}+\text{etc.}+\alpha^{\prime\prime}a^{n-3}\\[4pt]
&\hspace{7.01em}+\text{etc. etc.}\\[4pt]
&\hspace{8.01em}+\alpha^{(n-1)}
\end{aligned}
\]
We shall arrange these terms in the following order:
\[
\begin{aligned}
&a^n+\alpha a^{n-1}+\alpha^{\prime}a^{n-2}+\alpha^{\prime\prime}a^{n-3}+\text{etc.}+\alpha^{(n-1)}\\[4pt]
&\quad+\tfrac12(a^{n-1}+\alpha a^{n-2}+\alpha^{\prime}a^{n-3}+\text{etc.}+\alpha^{(n-2)})\\[4pt]
&\quad+\tfrac13(a^{n-2}+\alpha a^{n-3}+\alpha^{\prime}a^{n-4}+\text{etc.}+\alpha^{(n-3)})\\[4pt]
&\quad+\tfrac14(a^{n-3}+\alpha a^{n-4}+\alpha^{\prime}a^{n-5}+\text{etc.}+\alpha^{(n-4)})\\[4pt]
&\quad+\text{etc.}\\[4pt]
&\quad+\frac{1}{n-1}(aa+\alpha a+\alpha^{\prime})\\[4pt]
&\quad+\frac{1}{n}(a+\alpha)\\[4pt]
&\quad+\frac{1}{n+1}
\end{aligned}
\]
But the same quantity evidently results if, in the product obtained by multiplying the function $T$ by the infinite series
\[
t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}\ \text{etc.}
\]
after all terms involving powers of $t$ with negative exponents have been discarded (or, more briefly, in the part of the product that is a polynomial in $t$), $t$ is replaced by $a$. Let us therefore set\HistoricalNote{19}
\[
T(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.})=T^{\prime}+T^{\prime\prime}
\]
\SourceLeaf{184}where $T^{\prime}$ is the polynomial in $t$ contained in this product, while $T^{\prime\prime}$ is the other part, namely a descending infinite series. This done, the value of the integral $\int\frac{T\,\mathrm{d}t}{t-a}$ from $t=0$ to $t=1$ will be equal to the value of the function $T^{\prime}$ for $t=a$. Thus, if we denote the values taken by the function
\[
\frac{T^{\prime}}{\left(\dfrac{\mathrm{d}T}{\mathrm{d}t}\right)}
\]
for $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$, etc., up to $t=a^{(n)}$, respectively by $R,R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp R^{(n)}$, the integral $\int Y\,\mathrm{d}t$ from $t=0$ to $t=1$ becomes
\[
=RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{etc.}+R^{(n)}A^{(n)}
\]
which, multiplied by $\Delta$, will give either the true or the approximate value of the integral $\int y\,\mathrm{d}x$ from $x=g$ to $x=g+\Delta$.

\SeventhArticle{9}
These operations are performed somewhat more easily if the indeterminate $t$ is replaced by another, $u=2t-1$. For brevity, we also write $b=2a-1$, $b^{\prime}=2a^{\prime}-1$, $b^{\prime\prime}=2a^{\prime\prime}-1$, etc. Let $T$, on replacing $t$ by $\tfrac12u+\tfrac12$, become $\frac{U}{2^{n+1}}$; that is, let
\[
U=(u-b)(u-b^{\prime})(u-b^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(u-b^n)
\]
We shall therefore have $\frac{\mathrm{d}T}{\mathrm{d}t}=\frac{1}{2^n}\cdot\frac{\mathrm{d}U}{\mathrm{d}u}$, so that $M,M^{\prime},M^{\prime\prime}$, etc., are the values of $\frac{1}{2^n}\cdot\frac{\mathrm{d}U}{\mathrm{d}u}$ obtained by setting successively $u=b$, $u=b^{\prime}$, $u=b^{\prime\prime}$, etc.

Since the series $t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.}$ is simply $\log.\frac{1}{1-t^{-1}}=\log\frac{1+u^{-1}}{1-u^{-1}}$, the substitution $t=\tfrac12u+\tfrac12$ necessarily transforms it into $2u^{-1}+\tfrac23u^{-3}+\tfrac25u^{-5}+\tfrac27u^{-7}+\text{etc.}$ Thus, if we set
\[
U(u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{etc.})=U^{\prime}+U^{\prime\prime}
\]
where $U^{\prime}$ is the polynomial in $u$ contained in this product, and $U^{\prime\prime}$ the other part, namely a descending infinite series, it is clear that
\[
T^{\prime}+T^{\prime\prime}=\frac{1}{2^n}(U^{\prime}+U^{\prime\prime})
\]
But $T^{\prime}$, being a polynomial in $t$, evidently must, under the substitution $t=\tfrac12u+\tfrac12$, yield a polynomial in $u$. By contrast, $T^{\prime\prime}$, which contains only negative powers of $t$, will yield only negative powers\SourceLeaf{185} of $u$ under the same substitution. Thus $U^{\prime}$ will simply be $2^nT^{\prime}$ transformed by this substitution, and likewise $U^{\prime\prime}$ will be obtained from $2^nT^{\prime\prime}$. It will therefore make no difference whether in $\dfrac{T^{\prime}}{\left(\dfrac{\mathrm{d}T}{\mathrm{d}t}\right)}$ we substitute $t=a$, or in $\dfrac{U^{\prime}}{\left(\dfrac{\mathrm{d}U}{\mathrm{d}u}\right)}$ we set $u=b$. We conclude that $R, R^{\prime}, R^{\prime\prime}, R^{\prime\prime\prime}$, etc., are also the values of the function $\dfrac{U^{\prime}}{\left(\dfrac{\mathrm{d}U}{\mathrm{d}u}\right)}$ for $u=b$. $u=b^{\prime},\ u=b^{\prime\prime},\ u=b^{\prime\prime\prime}$, etc.

\SeventhArticle{10}
Before going further, we shall illustrate these rules by an example. Let $n=5$, and let us set $a=0,\ a^{\prime}=\frac15,\ a^{\prime\prime}=\frac25,\ a^{\prime\prime\prime}=\frac35,\ a^{\prime\prime\prime\prime}=\frac45,\ a^{\prime\prime\prime\prime\prime}=1$. This gives
\[
T=t^6-3t^5+\tfrac{17}{5}t^4-\tfrac95t^3+\tfrac{274}{625}tt-\tfrac{24}{625}t
\]
Multiplying by $t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\frac14t^{-4}+$ etc., we obtain
\[
T^{\prime}=t^5-\tfrac52t^4+\tfrac{67}{30}t^3-\tfrac{17}{20}tt+\tfrac{913}{7500}t-\tfrac{19}{7500}
\]
The values of the coefficients $R, R^{\prime}, R^{\prime\prime}, R^{\prime\prime\prime}, R^{\prime\prime\prime\prime}, R^{\prime\prime\prime\prime\prime}$ are therefore expressed by the rational function
\[
\frac{\begin{gathered}t^5-\frac25t^4+\frac{67}{30}t^3\\-\frac{17}{20}tt+\frac{913}{7500}t-\frac{19}{7500}\end{gathered}}
{\begin{gathered}6t^5-15t^4+\frac{68}{5}t^3\\-\frac{27}{5}tt+\frac{548}{625}t-\frac{24}{625}\end{gathered}}
\]
in which the successive values to be substituted for $t$ are $0,\ \frac15,\ \frac25,\ \frac35,\ \frac45,\ 1$. The other method is somewhat shorter and gives $b=-1,\ b^{\prime}=-\frac35,\ b^{\prime\prime}=-\frac15,\ b^{\prime\prime\prime}=\frac15,\ b^{\prime\prime\prime\prime}=\frac35,\ b^{\prime\prime\prime\prime\prime}=1$
\[
\begin{aligned}
U&=u^6-\tfrac75u^4+\tfrac{259}{625}uu-\tfrac9{625}\\
U^{\prime}&=u^5-\tfrac{16}{15}u^3+\tfrac{277}{1875}u
\end{aligned}
\]
\Needspace{10\baselineskip}from which $R.\ R^{\prime},\ R^{\prime\prime}$, etc., will be the values of the rational function
\[
\frac{u^4-\frac{16}{15}uu+\frac{277}{1875}}
{6u^4-\frac{28}{5}uu+\frac{518}{625}}
\]
for $u=-1,\ u=-\frac35,\ u=-\frac15$, etc. Both methods give the same numbers that we presented in Article 4 from Harmonia Mensurarum. Furthermore, in a case such as this example, where $a, a^{\prime}, a^{\prime\prime}$, etc., are rational quantities, the values of the denominator $\frac{\mathrm{d}T}{\mathrm{d}t}$ are calculated more conveniently in its original form, namely $(a-a^{\prime})(a-a^{\prime\prime}).(a-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a-a^{(n)})$ for $t=a$, and likewise for the others. The same holds for the denominator $\frac{\mathrm{d}U}{\mathrm{d}u}$, which for $u=b$ becomes $=(b-b^{\prime})(b-b^{\prime\prime})(b-b^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(b-b^{(n)})$.

\SourceLeaf{186}
\SeventhArticle{11}
Whenever some or all of $a, a^{\prime}, a^{\prime\prime}$, etc., are irrational, it will be useful to transform the rational function from which we derive the numbers $R, R^{\prime}, R^{\prime\prime}$, etc., into a polynomial. Since the principles of such a transformation are not found in algebraic textbooks, we shall explain them briefly here. Given three polynomials $Z,\zeta,\zeta^{\prime}$ in the indeterminate $z$, we seek a polynomial that can take the place of the fraction $\frac Z\zeta$ when $z$ is taken as any root of the equation $\zeta^{\prime}=0$. We shall assume, however, that $\zeta$ vanishes for none of these values of $z$, or equivalently, that $\zeta$ and $\zeta^{\prime}$ have no common nonconstant divisor. We shall denote the exponents of the highest powers of $z$ in $\zeta$ and $\zeta^{\prime}$ by $k,k^{\prime}$.

Divide $\zeta$ by $\zeta^{\prime}$ in the usual way until the degree of the remainder is less than $k^{\prime}$. Let the remainder be $=\frac{\zeta^{\prime\prime}}{\lambda}$ and its degree $=k^{\prime\prime}$, so that $\frac1\lambda z^{k^{\prime\prime}}$ is its highest term; we shall put the quotient of the division $=\frac p\lambda$. Likewise, let the division of the function $\zeta^{\prime}$ by $\zeta^{\prime\prime}$ give the remainder $\frac{\zeta^{\prime\prime\prime}}{\lambda^{\prime}}$ of degree $k^{\prime\prime\prime}$ and the quotient $\frac{p^{\prime}}{\lambda^{\prime}}$; then let the division of the function $\zeta^{\prime\prime}$ by $\zeta^{\prime\prime\prime}$ give the remainder $\frac{\zeta^{\prime\prime\prime\prime}}{\lambda^{\prime\prime}}$ of degree $k^{\prime\prime\prime\prime}$ and the quotient $\frac{p^{\prime\prime}}{\lambda^{\prime\prime}}$, and so on, until in the sequence of functions $\zeta^{\prime\prime},\ \zeta^{\prime\prime\prime}.\ \zeta^{\prime\prime\prime\prime}$, etc., each of which has $1$ as the coefficient of its highest term, we reach $\zeta^{(m)}=1$. It is easy to see that this must eventually happen, since none of the functions $\zeta,\ \zeta^{\prime}\ \zeta^{\prime\prime},\ \zeta^{\prime\prime\prime}$, etc., can have a common nonconstant divisor with the preceding one. Thus division without a remainder certainly cannot occur while the degree of the divisor is greater than $0$. We shall therefore have the sequence of equations
\[
\begin{aligned}
\zeta^{\prime\prime}&=\lambda\zeta-p\zeta^{\prime}\\
\zeta^{\prime\prime\prime}&=\lambda^{\prime}\zeta^{\prime}-p^{\prime}\zeta^{\prime\prime}\\
\zeta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}\zeta^{\prime\prime}-p^{\prime\prime}\zeta^{\prime\prime\prime}\\
\zeta^{\prime\prime\prime\prime\prime}&=\lambda^{\prime\prime\prime}\zeta^{\prime\prime\prime}-p^{\prime\prime\prime}\zeta^{\prime\prime\prime\prime}\\
&\text{etc., up to}\\
\zeta^{(m)}&=\lambda^{(m-2)}\zeta^{(m-2)}-p^{(m-2)}\zeta^{(m-1)}
\end{aligned}
\]
where $\zeta^{\prime\prime},\allowbreak \ \zeta^{\prime\prime\prime},\allowbreak \ \zeta^{\prime\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\zeta^{(m)}$ are polynomials in $z$ of degrees $k^{\prime\prime},\allowbreak \ k^{\prime\prime\prime},\allowbreak \ k^{\prime\prime\prime\prime}\allowbreak\ldotp\ldotp\ldotp\ldotp k^{(m)}$; the numbers $k^{\prime},\allowbreak \ k^{\prime\prime},\allowbreak \ k^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp k^{(m)}$ decrease steadily down to the last, $k^{(m)}=0$; and $p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime}$, etc., are also polynomials in $z$, of degrees $k-k^{\prime},\allowbreak \ k^{\prime}-k^{\prime\prime},\allowbreak \ k^{\prime\prime}-k^{\prime\prime\prime},\allowbreak \ k^{\prime\prime\prime}-k^{\prime\prime\prime\prime}$, etc. (except when $k<k^{\prime}$, in which case $p=0$ must evidently be set).

With these preparations, we form a \textit{second} sequence of polynomials in $z$, namely $\eta,\ \eta^{\prime},\ \eta^{\prime\prime},\ \eta^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\eta^{(m)}$. We shall set $\eta=1,\ \eta^{\prime}=0$, and derive each of the remaining terms\SourceLeaf{187} from the two preceding ones by the same rule that connects the functions $\zeta,\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}$, etc., namely by the equations
\[
\begin{aligned}
\eta^{\prime\prime}&=\lambda\eta-p\eta^{\prime}\\
\eta^{\prime\prime\prime}&=\lambda^{\prime}\eta^{\prime}-p^{\prime}\eta^{\prime\prime}\\
\eta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}\eta^{\prime\prime}-p^{\prime\prime}\eta^{\prime\prime\prime}\\
\eta^{\prime\prime\prime\prime\prime}&=\lambda^{\prime\prime\prime}\eta^{\prime\prime\prime}-p^{\prime\prime\prime}\eta^{\prime\prime\prime\prime}\quad\text{etc., up to}\\
\eta^{(m)}&=\lambda^{(m-2)}\eta^{(m-2)}-p^{(m-2)}\eta^{(m-1)}
\end{aligned}
\]
Evidently $\eta^{\prime\prime}=\lambda$ here has degree $0$; $\eta^{\prime\prime\prime}=-\lambda p^{\prime}$ has degree $k^{\prime}-k^{\prime\prime}$; and likewise the following functions $\eta^{\prime\prime\prime\prime},\eta^{\prime\prime\prime\prime\prime}$, etc., have degrees $k^{\prime}-k^{\prime\prime\prime},\ k^{\prime}-k^{\prime\prime\prime\prime}$, etc., respectively, so that the last, $\eta^{(m)}$, reaches degree $k^{\prime}-k^{(m-1)}$.

Let us further consider the \textit{third} sequence of functions, $\zeta-\zeta\eta,\ \zeta^{\prime}-\zeta\eta^{\prime},\ \zeta^{\prime\prime}-\zeta\eta^{\prime\prime},\ \zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime}$, etc. A similar relation evidently holds between any three successive terms of this sequence, namely
\[
\begin{aligned}
\zeta^{\prime\prime}-\zeta\eta^{\prime\prime}&=\lambda(\zeta-\zeta\eta)-p(\zeta^{\prime}-\zeta\eta^{\prime})\\
\zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime}&=\lambda^{\prime}(\zeta^{\prime}-\zeta\eta^{\prime})-p^{\prime}(\zeta^{\prime\prime}-\zeta\eta^{\prime\prime})\\
\zeta^{\prime\prime\prime\prime}-\zeta\eta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}(\zeta^{\prime\prime}-\zeta\eta^{\prime\prime})-p^{\prime\prime}(\zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime})
\end{aligned}
\]
The first of these functions gives $=0$, the second $=\zeta^{\prime}$; hence it is easily inferred that each is divisible by $\zeta^{\prime}$.

It now follows without difficulty that the fraction $\frac Z\zeta$ can be replaced by the polynomial $Z\eta^{(m)}$, provided that $z$ is assigned only values that are roots of the equation $\zeta^{\prime}=0$. Indeed, the difference $\frac{Z(1-\zeta\eta^{(m)})}{\zeta}$ must vanish for such a value of $z$, since $1-\zeta\eta^{(m)}=\zeta^{(m)}-\zeta\eta^{(m)}$ is divisible by $\zeta^{\prime}$.

In place of the function $Z\eta^{(m)}$, one may also take its remainder on division by $\zeta^{\prime}$; the degree of this remainder will be less than the degree of the \mbox{function $\zeta^{\prime}$}.

This remainder, however, can be obtained directly and more conveniently by the following algorithm. Form the equations
\[
\begin{aligned}
Z&=q^{\prime}\zeta^{\prime}+Z^{\prime}\\
Z^{\prime}&=q^{\prime\prime}\zeta^{\prime\prime}+Z^{\prime\prime}\\
Z^{\prime\prime}&=q^{\prime\prime\prime}\zeta^{\prime\prime\prime}+Z^{\prime\prime\prime}\\
Z^{\prime\prime\prime}&=q^{\prime\prime\prime\prime}\zeta^{\prime\prime\prime\prime}+Z^{\prime\prime\prime\prime}\quad\text{etc., up to}\\
Z^{(m-1)}&=q^{(m)}\zeta^{(m)}+Z^{(m)}
\end{aligned}
\]
\SourceLeaf{188}by dividing $Z$ successively by $\zeta^{\prime}$, then the remainder of the first division, $Z^{\prime}$, by $\zeta^{\prime\prime}$, then the remainder of the second division by $\zeta^{\prime\prime\prime}$, and so on. Since the remainder always has a lower degree than the divisor, the degrees of the functions $Z^{\prime},Z^{\prime\prime},Z^{\prime\prime\prime},Z^{\prime\prime\prime\prime}$, etc., will be less than $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}$, etc., respectively. The last, $Z^{(m)}$, necessarily becomes $=0$, since the divisor $\zeta^{(m)}$ $=1$. We therefore have
\[
Z=q^{\prime}\zeta^{\prime}+q^{\prime\prime}\zeta^{\prime\prime}+q^{\prime\prime\prime}\zeta^{\prime\prime\prime}+q^{\prime\prime\prime\prime}\zeta^{\prime\prime\prime\prime}+\text{etc.}+q^{(m)}\zeta^{(m)}
\]
When $z$ is taken only as a root of the equation $\zeta^{\prime}=0$, we have $\zeta^{\prime}=0$, $\zeta^{\prime\prime}=\zeta\eta^{\prime\prime}$, $\zeta^{\prime\prime\prime}=\zeta\eta^{\prime\prime\prime}$, $\zeta^{\prime\prime\prime\prime}=\zeta\eta^{\prime\prime\prime\prime}$, etc.; hence, under the same restriction,
\[
\frac{Z}{\zeta}=q^{\prime\prime}\eta^{\prime\prime}+q^{\prime\prime\prime}\eta^{\prime\prime\prime}+q^{\prime\prime\prime\prime}\eta^{\prime\prime\prime\prime}+\text{etc.}+q^{(m)}\eta^{(m)}
\]
The degree of this expression must be less than $k^{\prime}$. For, since the degrees of the quotients $q^{\prime\prime},q^{\prime\prime\prime},q^{\prime\prime\prime\prime}$, etc., must be less than $k^{\prime}-k^{\prime\prime}$, $k^{\prime\prime}-k^{\prime\prime\prime}$, $k^{\prime\prime\prime}-k^{\prime\prime\prime\prime}$, etc., the degrees of the individual parts $q^{\prime\prime}\eta^{\prime\prime}$, $q^{\prime\prime\prime}\eta^{\prime\prime\prime}$, $q^{\prime\prime\prime\prime}\eta^{\prime\prime\prime\prime}$, etc., will be less than $k^{\prime}-k^{\prime\prime}$, $k^{\prime}-k^{\prime\prime\prime}$, $k^{\prime}-k^{\prime\prime\prime\prime}$, etc.

Finally, we observe that if, among the values of the indeterminate $z$ to be substituted in the fraction $\frac{Z}{\zeta}$, rational values happen to occur together with irrational ones, it will be more advantageous to separate the former from the latter and include only the latter in the equation $\zeta^{\prime}=0$. For rational values, such a shortcut in the calculation will not be needed; for irrational values, however, the calculation will be simpler, the lower the degree of the polynomial to which the rational function can be reduced.

\SeventhArticle{12}
Here is an example of the transformation explained in the preceding article. Let the rational function be
\[
\frac{z^6-\frac{50}{39}z^4+\frac{283}{715}zz-\frac{256}{15015}}{7z^6-\frac{105}{13}z^4+\frac{315}{143}zz-\frac{35}{429}}
\]
where $z$ stands for any root of the equation
\[
z^7-\frac{21}{13}z^5+\frac{105}{143}z^3-\frac{35}{429}z=0
\]
If we wished to include all seven roots here, we would arrive at a polynomial of degree six. But for the rational value $z=0$, the calculation of the fraction is evidently immediate and gives the value $\frac{256}{1225}$. Thus, setting this root aside, we shall confine ourselves to the equation of degree six:\SourceLeaf{189}
\[
z^6-\frac{21}{13}z^4+\frac{105}{143}zz-\frac{35}{429}=0
\]
In this way, we can readily foresee that a polynomial of degree four will result. Applying the preceding rules now gives the following:
\[
\begin{aligned}
\zeta&=7z^6-\frac{105}{13}z^4+\frac{315}{143}zz-\frac{35}{429}\\[5pt]
\zeta^{\prime}&=z^6-\frac{21}{13}z^4+\frac{105}{143}zz-\frac{35}{429}\\[5pt]
\zeta^{\prime\prime}&=z^4-\frac{10}{11}zz+\frac{5}{33}\\[5pt]
\zeta^{\prime\prime\prime}&=zz-\frac{3}{7}\\[5pt]
\zeta^{\prime\prime\prime\prime}&=1
\end{aligned}\]
\[\begin{aligned}
\lambda&=\frac{13}{42}&p&=\frac{13}{6}\\[5pt]
\lambda^{\prime}&=-\frac{4719}{280}&p^{\prime}&=-\frac{4719}{280}zz+\frac{3333}{280}\\[5pt]
\lambda^{\prime\prime}&=-\frac{147}{8}&p^{\prime\prime}&=-\frac{147}{8}zz+\frac{777}{88}
\end{aligned}\]
\[\begin{aligned}
\eta&=1\\[5pt]
\eta^{\prime}&=0\\[5pt]
\eta^{\prime\prime}&=\frac{13}{42}\\[5pt]
\eta^{\prime\prime\prime}&=\frac{20449}{3920}zz-\frac{14443}{3920}\\[5pt]
\eta^{\prime\prime\prime\prime}&=\frac{61347}{640}z^4-\frac{127413}{1120}zz+\frac{120263}{4480}
\end{aligned}\]
\[\begin{aligned}
Z&=z^6-\frac{50}{39}z^4+\frac{283}{715}zz-\frac{256}{15015};&q^{\prime}&=1\\[5pt]
Z^{\prime}&=\frac{1}{3}z^4-\frac{22}{65}zz+\frac{323}{5005}&q^{\prime\prime}&=\frac{1}{3}\\[5pt]
Z^{\prime\prime}&=-\frac{76}{2145}zz+\frac{632}{45045}&q^{\prime\prime\prime}&=-\frac{76}{2145}\\[5pt]
Z^{\prime\prime\prime}&=-\frac{4}{3465}&q^{\prime\prime\prime\prime}&=-\frac{4}{3465}
\end{aligned}
\]
Finally, the following polynomial, equivalent to the given fraction, is obtained:
\[
-\frac{1859}{16800}z^4-\frac{1573}{29400}zz+\frac{7947}{39200}
\]

\SeventhArticle{13}
To determine the degree of accuracy of our formula for the integral, $RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{etc.}+R^{(n)}A^{(n)}$, let us set in general
\[
Ra^m+R^{\prime}a^{\prime}{}^m+R^{\prime\prime}a^{\prime\prime}{}^m+\text{etc.}+R^{(n)}a^{(n)m}=\frac{1}{m+1}-k^{(m)}
\]
so that $k^{(m)}$ is the difference between the true and the approximate value of the integral $\int t^m\,\mathrm{d}t$ taken from $t=0$ to $t=1$. Thus, on expanding each fraction into a series, we shall have\SourceLeaf{190}
\[
\begin{aligned}
&\frac{R}{t-a}+\frac{R^{\prime}}{t-a^{\prime}}+\frac{R^{\prime\prime}}{t-a^{\prime\prime}}+\text{etc.}+\frac{R^{(n)}}{t-a^{(n)}}\\
&\quad=(1-k)t^{-1}+(\tfrac12-k^{\prime})t^{-2}+(\tfrac13-k^{\prime\prime})t^{-3}\\ &\qquad+(\tfrac14-k^{\prime\prime\prime})t^{-4}+\text{etc.}\\
&\quad=t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.}-\theta
\end{aligned}
\]
if we set
\[
\theta=kt^{-1}+k^{\prime}t^{-2}+k^{\prime\prime}t^{-3}+k^{\prime\prime\prime}t^{-4}+\text{etc.}
\]
or rather (since we already know that $k$, $k^{\prime}$, $k^{\prime\prime}$, $k^{\prime\prime\prime}$, etc., up to $k^{(n)}$, must vanish automatically)
\[
\theta=k^{(n+1)}t^{-(n+2)}+k^{(n+2)}t^{-(n+3)}+k^{(n+3)}t^{-(n+4)}+\text{etc.}
\]

Multiplication by $T$ gives
\[
\begin{aligned}&T\left(\frac{R}{t-a}+\frac{R^{\prime}}{t-a^{\prime}}+\frac{R^{\prime\prime}}{t-a^{\prime\prime}}+\text{etc.}+\frac{R^{(n)}}{t-a^{(n)}}\right)\\ &=T^{\prime}+T^{\prime\prime}-T\theta\end{aligned}
\]
The left side of this equation is a polynomial in $t$ of degree $n$, and its values for $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, etc., are respectively $MR$, $M^{\prime}R^{\prime}$, $M^{\prime\prime}R^{\prime\prime}$, etc. The same holds for the function $T^{\prime}$, as is evident from the very way in which the numbers $R$, $R^{\prime}$, $R^{\prime\prime}$, etc., are determined. Thus the left side of the equation must be identical with $T^{\prime}$, and hence $T^{\prime\prime}=T\theta$. Therefore $\theta$ is obtained by expanding the fraction $\frac{T^{\prime\prime}}{T}$; in this way the coefficients $k^{(n+1)}$, $k^{(n+2)}$, etc., can be determined as far as desired. Once these are found, the correction to our approximate value of the integral $\int y\,\mathrm{d}t$ will be
\[
=k^{(n+1)}K^{(n+1)}+k^{(n+2)}K^{(n+2)}+\text{etc.}
\]
if the series into which $y$ is expanded is
\[
y=K+K^{\prime}t+K^{\prime\prime}tt+K^{\prime\prime\prime}t^3+\text{etc.}
\]

\SeventhArticle{14}
If one prefers to express the correction in terms of the coefficients of the series in powers of $t-\tfrac12$,
\[
y=L+L^{\prime}(t-\tfrac12)+L^{\prime\prime}(t-\tfrac12)^2+L^{\prime\prime\prime}(t-\tfrac12)^3+\text{etc.}
\]
it will be\SourceLeaf{191}
\[
=l^{(n+1)}L^{(n+1)}+l^{(n+2)}L^{(n+2)}+l^{(n+3)}L^{(n+3)}+\text{etc.}
\]
if, in general, $l^{(m)}$ denotes the correction to the approximate value of the integral $\int(t-\tfrac12)^m\,\mathrm{d}t$. These corrections $l^{(m)}$ will be connected with the corrections $k^{(m)}$ by the equation
\[
\begin{aligned}&l^{(m)}=k^{(m)}-\tfrac12mk^{(m-1)}+\tfrac14\cdot\frac{m\cdot m-1}{1\cdot2}k^{(m-2)}\\ &-\tfrac18\cdot\frac{m\cdot m-1\cdot m-2}{1\cdot2\cdot3}k^{(m-3)}+\text{etc.}\end{aligned}
\]
To find them independently, however, let us consider that the function $\theta$, under the substitution $t=\tfrac12u+\tfrac12$, becomes
\[
\begin{aligned}
&\phantom{{}+{}}2k(u^{-1}-u^{-2}+u^{-3}-u^{-4}+\text{etc.})\\
&+4k^{\prime}(u^{-2}-2u^{-3}+3u^{-4}-4u^{-5}+\text{etc.})\\
&+8k^{\prime\prime}(u^{-3}-3u^{-4}+6u^{-5}-10u^{-6}+\text{etc.})\\
&+16k^{\prime\prime\prime}(u^{-4}-4u^{-5}+10u^{-6}-20u^{-7}+\text{etc.})\\
&+\text{etc.}
\end{aligned}
\]
or
\[
\begin{aligned}
&2ku^{-1}+4(k^{\prime}-\tfrac12)u^{-2}+8(k^{\prime\prime}-\tfrac12\cdot2k^{\prime}+\tfrac14k)u^{-3}\\
&\qquad+16(k^{\prime\prime\prime}-\tfrac12\cdot3k^{\prime\prime}+\tfrac14\cdot3k^{\prime}-\tfrac18k)u^{-4}+\text{etc.}
\end{aligned}
\]
or
\[
2lu^{-1}+4l^{\prime}u^{-2}+8l^{\prime\prime}u^{-3}+16l^{\prime\prime\prime}u^{-4}+\text{etc.}
\]
or finally, since we know in advance that $l$, $l^{\prime}$, $l^{\prime\prime}$, $l^{\prime\prime\prime}$, etc., up to $l^{(n)}$, vanish automatically,
\[
\begin{aligned}&2^{n+2}l^{(n+1)}u^{-(n+2)}+2^{n+3}l^{(n+2)}u^{-(n+3)}\\ &+2^{n+4}l^{(n+4)}u^{-(n+4)}+\text{etc.}\end{aligned}
\]
But $\theta=\frac{T^{\prime\prime}}{T}$. Since $T$, $T^{\prime\prime}$, under the substitution $t=\tfrac12u+\tfrac12$, become $\frac{U}{2^{n+1}}$, $\frac{U^{\prime\prime}}{2^n}$ (Article 9), the function $\theta$ becomes $\frac{2U^{\prime\prime}}{U}$ under the same substitution. Thus, if we denote the series obtained by expanding the fraction $\frac{U^{\prime\prime}}{U}$ by $\Omega$, we shall have
\[
\begin{aligned}&\Omega=2^{n+1}l^{(n+1)}u^{-(n+2)}+2^{n+2}l^{(n+2)}u^{-(n+3)}\\ &+2^{n+3}l^{(n+3)}u^{-(n+4)}+\text{etc.}\end{aligned}
\]
In this way the coefficients $l^{(n+1)}$, $l^{(n+2)}$, etc., can be found as far as desired.

Thus, in the example of Article 10, we find
\[
\begin{aligned}
U^{\prime\prime}&=-\tfrac{176}{13125}u^{-1}-\tfrac{304}{28125}u^{-3}-\tfrac{2576}{309375}u^{-5}-\text{etc.}\\
\Omega&=-\tfrac{176}{13125}u^{-7}-\tfrac{832}{28125}u^{-9}-\tfrac{189856}{4296875}u^{-11}-\text{etc.}
\end{aligned}
\]
\SourceLeaf{192}and therefore the correction to the approximate value of the integral is
\[
=-\frac{11}{52500}L^{\mathrm{VI}}-\frac{13}{112500}L^{\mathrm{VIII}}-\frac{5933}{137500000}L^{\mathrm{X}}-\text{etc.}
\]
\SeventhArticle{15}
The coefficient $K^{(m)}$ in the series expansion of the function $y$ is, by \mbox{\textsc{Taylor}}’s theorem, equal to the value of
\[
\frac{1}{1.2.3\mathinner{.\,.\,.\,.}m}\mathbin{.}\frac{\mathrm{d}^m y}{\mathrm{d}t^m}
\quad\text{or}\quad
\frac{\Delta^m}{1.2.3\mathinner{.\,.\,.\,.}m}\mathbin{.}\frac{\mathrm{d}^m y}{\mathrm{d}x^m}
\]
for $t=0$, or $x=g$. Likewise, the coefficient $L^{(m)}$ is the value of the same expression for $t=\frac12$, or $u=0$, or $x=g+\frac12\Delta$. We shall assign \textit{order} $m$ to each coefficient. Generally speaking, therefore, our integration will be exact through order $n$, inclusive, whatever values are taken for $a,a^{\prime},a^{\prime\prime}\mathinner{.\,.\,.\,.}a^{(n)}$. This, however, does not prevent a higher degree of accuracy from being attained by a suitable choice of these values. Thus we have already seen above that in the method of \textsc{Cotes}, that is, for $a=0,a^{\prime}=\frac1n,a^{\prime\prime}=\frac2n,a^{\prime\prime\prime}=\frac3n$, etc., the accuracy automatically extends through order $n+1$, inclusive, whenever $n$ is an even number. In general, it is clear that if the values $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$, etc., are chosen so that one or more initial terms of the function $T^{\prime\prime}$ or $U^{\prime\prime}$ vanish, the accuracy will advance beyond order $n$ by as many orders as there are terms that vanish. Hence it is easily inferred that, since the number of quantities we are free to choose is $n+1$, their suitable determination can always raise the accuracy through order $2n+1$, inclusive. In this way, with the aid of $n+1$ terms, it will be possible to attain the same order of accuracy that would require $2n+1$ or $2n+2$ terms if we followed the method of \textsc{Cotes}.

\SeventhArticle{16}
The whole task requires us to find, for any given value of $n$, a function $T$ of the form $t^{n+1}+\alpha t^n+\alpha^{\prime}t^{n-1}+\alpha^{\prime\prime}t^{n-2}$, etc., so constructed that, when the product
\[
T(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{etc.})
\]
is expanded, the powers $t^{-1},t^{-2},t^{-3}\mathinner{.\,.\,.\,.}t^{-(n+1)}$ all have the coefficient $0$; or, if one prefers, a function $U$ of the form $u^{n+1}+\beta u^n+\beta^{\prime}u^{n-1}+\beta^{\prime\prime}u^{n-2}+$, etc., whose product with $u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\frac17u^{-7}+$, etc., is free of the powers \SourceLeaf{193}%
$u^{-1},u^{-2},u^{-3},u^{-4}\mathinner{.\,.\,.\,.}u^{-(n+1)}$. The latter method will be somewhat simpler: for it is readily seen that, to satisfy the prescribed condition, the coefficients of $U$ must vanish alternately, or that $\beta=0,\beta^{\prime\prime}=0,\beta^{\prime\prime\prime\prime}=0$, etc., must be set; hence nearly half the work may be considered done already. Let us work out some of the simpler cases.

I. For $n=0$, the single coefficient of $t^{-1}$ in the product
\[
(t+\alpha)(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\text{etc.})
\]
must vanish. Since it becomes $=\frac12+\alpha$, we have $\alpha=-\frac12$, or $T=t-\frac12$. Likewise, $U=u$.

II. For $n=1$, the determination of $T$ depends on two equations
\[
\begin{aligned}
0&=\tfrac13+\tfrac12\alpha+\alpha^{\prime}\\
0&=\tfrac14+\tfrac13\alpha+\tfrac12\alpha^{\prime}
\end{aligned}
\]
from which we deduce $\alpha=-1,\alpha^{\prime}=+\frac16$, or $T=tt-t+\frac16$. The determination of the function $U$ gives just one equation
\[
0=\tfrac13+\beta^{\prime}
\]
from which $\beta^{\prime}=-\frac13$, or $U=uu-\frac13$.

III. For $n=2$, the function $T$ is determined with the aid of three equations
\[
\begin{aligned}
0&=\tfrac14+\tfrac13\alpha+\tfrac12\alpha^{\prime}+\alpha^{\prime\prime}\\
0&=\tfrac15+\tfrac14\alpha+\tfrac13\alpha^{\prime}+\tfrac12\alpha^{\prime\prime}\\
0&=\tfrac16+\tfrac15\alpha+\tfrac14\alpha^{\prime}+\tfrac13\alpha^{\prime\prime}
\end{aligned}
\]
from which we obtain $\alpha=-\frac32,\alpha^{\prime}=\frac35,\alpha^{\prime\prime}=-\frac1{20}$, and therefore $T=t^3-\frac32tt+\frac35t-\frac1{20}$. To determine $U$, a single equation suffices
\[
0=\tfrac15+\tfrac13\beta^{\prime}
\]
from which $\beta^{\prime}=-\frac35$, or $U=u^3-\frac35u$.

However, we shall not pursue this method further here, since it leads to increasingly troublesome calculations, but shall proceed to the true source of the general solution.
\SourceLeaf{194}
\SeventhArticle{17}
Given a continued fraction
\[
\varphi=\cfrac{v}{w+\cfrac{v^{\prime}}{w^{\prime}+\cfrac{v^{\prime\prime}}{w^{\prime\prime}+\cfrac{v^{\prime\prime\prime}}{w^{\prime\prime\prime}+\text{etc.}}}}}
\]
it is known that successively closer approximating fractions are found by the following algorithm. Form two series of quantities, $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$, etc., $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$, etc., by these formulas
\[
\begin{array}{ll}
V=0&W=1\\[4pt]
V^{\prime}=v&W^{\prime}=wW\\[4pt]
V^{\prime\prime}=w^{\prime}V^{\prime}+v^{\prime}V&W^{\prime\prime}=w^{\prime}W^{\prime}+v^{\prime}W\\[4pt]
V^{\prime\prime\prime}=w^{\prime\prime}V^{\prime\prime}+v^{\prime\prime}V^{\prime}&W^{\prime\prime\prime}=w^{\prime\prime}W^{\prime\prime}+v^{\prime\prime}W^{\prime}\\[4pt]
V^{\prime\prime\prime\prime}=w^{\prime\prime\prime}V^{\prime\prime\prime}+v^{\prime\prime\prime}V^{\prime\prime}&W^{\prime\prime\prime\prime}=w^{\prime\prime\prime}W^{\prime\prime\prime}+v^{\prime\prime\prime}W^{\prime\prime}
\end{array}
\]
etc.; then we shall have
\[
\begin{aligned}
\cfrac VW&=0\\[9pt]
\cfrac{V^{\prime}}{W^{\prime}}&=\cfrac vw\\[9pt]
\cfrac{V^{\prime\prime}}{W^{\prime\prime}}&=\cfrac v{w+\cfrac{v^{\prime}}{w^{\prime}}}\\[9pt]
\cfrac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}&=\cfrac v{w+\cfrac{v^{\prime}}{w^{\prime}+\cfrac{v^{\prime\prime}}{w^{\prime\prime}}}}
\end{aligned}
\]
and so on. Further, it is known, or is easily confirmed from the preceding equations themselves, that
\[
\begin{aligned}
VW^{\prime}-V^{\prime}W&=-v\\
V^{\prime}W^{\prime\prime}-V^{\prime\prime}W^{\prime}&=+vv^{\prime}\\
V^{\prime\prime}W^{\prime\prime\prime}-V^{\prime\prime\prime}W^{\prime\prime}&=-vv^{\prime}v^{\prime\prime}\\
V^{\prime\prime\prime}W^{\prime\prime\prime\prime}-V^{\prime\prime\prime\prime}W^{\prime\prime\prime}&=+vv^{\prime}v^{\prime\prime}v^{\prime\prime\prime}
\end{aligned}
\]
etc. Hence the following holds for the series
\[
\frac v{WW^{\prime}}-\frac{vv^{\prime}}{W^{\prime}W^{\prime\prime}}+\frac{vv^{\prime}v^{\prime\prime}}{W^{\prime\prime}W^{\prime\prime\prime}}-\frac{vv^{\prime}v^{\prime\prime}v^{\prime\prime\prime}}{W^{\prime\prime\prime}W^{\prime\prime\prime\prime}}+\text{etc.}
\]
\SourceLeaf{195}
\[
\begin{array}{ll}
\text{first term}&=\dfrac{V^{\prime}}{W^{\prime}}\\[10pt]
\text{sum of the first two terms}&=\dfrac{V^{\prime\prime}}{W^{\prime\prime}}\\[10pt]
\text{sum of the first three terms}&=\dfrac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}\\[10pt]
\text{sum of the first four terms}&=\dfrac{V^{\prime\prime\prime\prime}}{W^{\prime\prime\prime\prime}}
\end{array}
\]
and so on; therefore the series itself, continued either to infinity or until it terminates, will express the continued fraction $\varphi$ itself. This also gives the difference between $\varphi$ and each of the approximating fractions $\frac{V^{\prime}}{W^{\prime}},\frac{V^{\prime\prime}}{W^{\prime\prime}},\frac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}$, etc.

From formula 33 of Article 14 of the \textit{General Investigations of the Infinite Series}, by changing $t$ to $\frac1u$, we easily obtain the transformation of the series
\[
\varphi=u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{etc.}
\]
into the following continued fraction
\[
\cfrac{1}{u-\cfrac{\cfrac13}{u-\cfrac{\cfrac{2\mathbin{.}2}{3\mathbin{.}5}}{u-\cfrac{\cfrac{3\mathbin{.}3}{5\mathbin{.}7}}{u-\cfrac{\cfrac{4\mathbin{.}4}{7\mathbin{.}9}}{u-\text{etc.}}}}}}
\]
so that we have
\[
\begin{aligned}
v&=1,\ v^{\prime}=-\tfrac13,\ v^{\prime\prime}=-\tfrac4{15},\ v^{\prime\prime\prime}=-\tfrac9{35},\ v^{\prime\prime\prime\prime}=-\tfrac{16}{63}\ \text{etc.}\\
w&=w^{\prime}=w^{\prime\prime}=w^{\prime\prime\prime}=w^{\prime\prime\prime\prime}\ \text{etc.}=u.
\end{aligned}
\]
Hence for $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$, etc., $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$, etc., we obtain the following values
\[
\begin{aligned}&V=0,\\[5pt]&\qquad W=1\\[5pt]&V^{\prime}=1,\\[5pt]&\qquad W^{\prime}=u\\[5pt]&V^{\prime\prime}=u,\\[5pt]&\qquad W^{\prime\prime}=uu-\tfrac13\\[5pt]&V^{\prime\prime\prime}=uu-\tfrac4{15},\\[5pt]&\qquad W^{\prime\prime\prime}=u^3-\tfrac35u\end{aligned}\]
\[\begin{aligned}&V^{\prime\prime\prime\prime}=u^3-\tfrac{11}{21}u,\\[5pt]&\qquad W^{\prime\prime\prime\prime}=u^4-\tfrac67uu+\tfrac3{35}\\[5pt]&V^{\mathrm{V}}=u^4-\tfrac79uu+\tfrac{64}{945},\\[5pt]&\qquad W^{\mathrm{V}}=u^5-\tfrac{10}{9}u^3+\tfrac5{21}u\\[5pt]&V^{\mathrm{VI}}=u^5-\tfrac{34}{33}u^3+\tfrac15u,\\[5pt]&\qquad W^{\mathrm{VI}}=u^6-\tfrac{15}{11}u^4+\tfrac5{11}uu-\tfrac5{231}\\[5pt]&V^{\mathrm{VII}}=u^6-\tfrac{50}{39}u^4+\tfrac{283}{715}uu-\tfrac{256}{15015},\\[5pt]&\qquad W^{\mathrm{VII}}=u^7-\tfrac{21}{13}u^5+\tfrac{105}{143}u^3-\tfrac{35}{429}u\ \text{etc.}\end{aligned}
\]
\SourceLeaf{196}
With a little attention, it becomes clear that each of $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$, etc., $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$, etc., is a polynomial in the indeterminate $u$; that the highest term in $V^{(m)}$ is $u^{m-1}$, and the powers $u^{m-2},u^{m-4},u^{m-6}$, etc., are absent; whereas the highest term in $W^{(m)}$ is $u^m$, and the powers $u^{m-1},u^{m-3},u^{m-5}$, etc., are absent. By what we have proved above, however, we shall have
\[
\begin{aligned}&\varphi=\frac1{WW^{\prime}}+\frac1{3W^{\prime}W^{\prime\prime}}+\frac{2\mathbin{.}2}{3\mathbin{.}3\mathbin{.}5W^{\prime\prime}W^{\prime\prime\prime}}\\[5pt]&+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7W^{\prime\prime\prime}W^{\prime\prime\prime\prime}}+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathbin{.}4\mathbin{.}4}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7\mathbin{.}7\mathbin{.}9W^{\prime\prime\prime\prime}W^{\prime\prime\prime\prime\prime}}+\text{etc.}\end{aligned}
\]
and hence, in general,
\[
\begin{aligned}
\varphi-\frac{V^{(m)}}{W^{(m)}}&=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.} m\mathbin{.}m}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.}(2m-1)(2m+1)W^{(m)}W^{(m+1)}}\\[5pt]
&\quad+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(m+1)(m+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2m+1)(2m+3)W^{(m+1)}W^{(m+2)}}\\[5pt]
&\quad+\text{etc.}
\end{aligned}
\]
If, therefore, $\varphi-\frac{V^{(m)}}{W^{(m)}}$ is expanded into a descending series, its first term will be
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.} m\mathbin{.}m u^{-(2m+1)}}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.}(2m-1)(2m+1)}
\]
The product $\varphi W^{(m)}$, however, will consist of the polynomial $V^{(m)}$ and an infinite series whose first term is
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.} mmu^{-(m+1)}}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2m-1)(2m+1)}
\]
Thus the function $U$ of degree $n+1$, satisfying the condition established in the preceding article, has been found automatically: namely, that the product $\varphi U$ is free of the powers $u^{-1},u^{-2},u^{-3}\mathinner{.\,.\,.\,.\,.} u^{-(n+1)}$. It is precisely $W^{(n+1)}$; at the same time, it is clear that $U^{\prime}$ is equal to $V^{(m+1)}$, and also that the first term of $U^{\prime\prime}$ is
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}\mathbin{.}u^{-(n+2)}
\]
If, therefore, for $b,b^{\prime},b^{\prime\prime}\mathinner{.\,.\,.\,.\,.} b^{(n)}$ we take the roots of the equation $W^{(n+1)}=0$, and the values of the coefficients $R,R^{\prime},R^{\prime\prime}\mathinner{.\,.\,.\,.\,.} R^{(n)}$ are found by the rules given above, our formula for the integral will have accuracy extending to order $2n+1$, and its correction will be expressed approximately by
\[
\begin{aligned}&\frac1{2^{2n+2}}\mathbin{.}\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}L^{(2n+2)}\\[5pt]&=\frac{1\mathbin{.}1\mathbin{.}2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{2\mathbin{.}6\mathbin{.}6\mathbin{.}10\mathbin{.}10\mathbin{.}14\mathinner{.\,.\,.\,.\,.}(4n+2)(4n+6)}L^{(2n+2)}\end{aligned}
\]
\SourceLeaf{197}

\Needspace{14\baselineskip}
\SeventhArticle{18}
The investigations of the preceding article do show how to find suitable functions $U$ for each value of the number $n$, but only successively, since one must pass from smaller values to larger ones. We readily observe, however, that these functions are expressed in general by
\[
\begin{aligned}&
u^{n+1}-\frac{(n+1)n}{2\mathbin{.}(2n+1)}u^{n-1}
\\[5pt]&+\frac{(n+1)n(n-1)(n-2)}{2\mathbin{.}4(2n+1)(2n-1)}u^{n-3}
\\[5pt]&-\frac{(n+1)n(n-1)(n-2)(n-3)(n-4)}{2\mathbin{.}4\mathbin{.}6\mathbin{.}(2n+1)(2n-1)(2n-3)}u^{n-5}\\ &
+\text{etc.}
\end{aligned}
\]
or also, if we use the symbol $F$ as in the paper cited above, by
\[
u^{n+1}F(-\tfrac12n,\ -\tfrac12(n+1),\ -(n+\tfrac12),\ u^{-2})
\]
This induction can easily be turned into a rigorous proof by the well-known method, or, if one prefers, with the aid of formula 19 in the cited paper. The function $U$, if one prefers, can also be expressed with the order of the terms reversed, by
\[
\pm\frac{3\mathbin{.}5\mathbin{.}7\mathinner{.\,.\,.\,.}(n+1)}{(n+3)(n+5)\mathinner{.\,.\,.\,.}(2n+1)}\mathbin{.}uF(-\tfrac12n,\ \tfrac12(n+3),\ \tfrac32,\ uu)
\]
for even $n$, with the upper or lower sign according as $\frac12n$ is even or odd; or by
\[
\pm\frac{1\mathbin{.}3\mathbin{.}5\mathinner{.\,.\,.\,.} n}{(n+2)(n+4)\mathinner{.\,.\,.\,.}(2n+1)}F(-\tfrac12(n+1),\ \tfrac12n+1,\ \tfrac12,\ uu)
\]
for odd $n$, with the upper or lower sign according as $\frac12(n+1)$ is even or odd.

The function $U^{\prime}$ does not admit an equally simple general expression. It is nevertheless easily inferred from the very way the quantities $V,V^{\prime},V^{\prime\prime}$, etc., are generated that the last term of $U^{\prime}$, for even $n$, is
\[
=\pm\frac{2\mathbin{.}2\mathbin{.}4\mathbin{.}4\mathbin{.}6\mathbin{.}6\mathinner{.\,.\,.\,.\,.} n\mathbin{.}n}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9\mathbin{.}11\mathbin{.}13\mathinner{.\,.\,.\,.\,.}(2n-1)(2n+1)}
\]
with the upper or lower sign according as $\frac12n$ is even or odd.

The function $U^{\prime\prime}=\varphi W^{(n+1)}-V^{(n+1)}$, whose first term we have already shown how to determine in the preceding article, can also be expanded by a recurrence algorithm, since in general we evidently have
\[
\begin{aligned}
\varphi W^{\prime\prime}-V^{\prime\prime}&=w^{\prime}(\varphi W^{\prime}-V^{\prime})+v^{\prime}(\varphi W-V)\\
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=w^{\prime\prime}(\varphi W^{\prime\prime}-V^{\prime\prime})+v^{\prime\prime}(\varphi W^{\prime}-V^{\prime})\\
\varphi W^{\prime\prime\prime\prime}-V^{\prime\prime\prime\prime}&=w^{\prime\prime\prime}(\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime})+v^{\prime\prime\prime}(\varphi W^{\prime\prime}-V^{\prime\prime})
\end{aligned}
\]
\SourceLeaf{198}
etc., and hence, in the case we are considering,
\[
\begin{aligned}&\varphi W^{(m+2)}-V^{(m+2)}=u(\varphi W^{(m+1)}-V^{(m+1)})\\[5pt]&-\frac{(m+1)^2}{(2m-1)(2m+1)}(\varphi W^{(m)}-V^{(m)})\end{aligned}
\]
Thus we find
\[
\begin{aligned}
\varphi W-V&=u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{etc.}\\
\varphi W^{\prime}-V^{\prime}&=\tfrac13u^{-2}+\tfrac15u^{-4}+\tfrac17u^{-6}+\tfrac19u^{-8}+\text{etc.}\\
\varphi W^{\prime\prime}-V^{\prime\prime}&=\tfrac4{45}u^{-3}+\tfrac8{105}u^{-5}+\tfrac4{63}u^{-7}+\tfrac{112}{2079}u^{-9}+\text{etc.}\\
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=\tfrac4{175}u^{-4}+\tfrac8{315}u^{-6}+\tfrac4{165}u^{-8}+\tfrac{16}{715}u^{-10}+\text{etc.}
\end{aligned}
\]
etc. These series can also be presented as follows:
\[
\begin{aligned}
\varphi W-V&=u^{-1}\left(1+\frac{1\mathbin{.}2}{2\mathbin{.}3}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{1\mathbin{.}2\mathbin{.}3\mathbin{.}4}{2\mathbin{.}4\mathbin{.}3\mathbin{.}5}u^{-4}+\frac{1\mathbin{.}2\mathbin{.}3\mathbin{.}4\mathbin{.}5\mathbin{.}6}{2\mathbin{.}4\mathbin{.}6\mathbin{.}3\mathbin{.}5\mathbin{.}7}u^{-6}+\text{etc.}\right)\\[4pt]
\varphi W^{\prime}-V^{\prime}&=\tfrac13u^{-2}\left(1+\frac{2\mathbin{.}3}{2\mathbin{.}5}u^{-4}\right.\\[3pt]&\qquad\left.+\frac{2\mathbin{.}3\mathbin{.}4\mathbin{.}5}{2\mathbin{.}4\mathbin{.}5\mathbin{.}7}u^{-4}+\frac{2\mathbin{.}3\mathbin{.}4\mathbin{.}5\mathbin{.}6\mathbin{.}7}{2\mathbin{.}4\mathbin{.}6\mathbin{.}5\mathbin{.}7\mathbin{.}9}u^{-6}+\text{etc.}\right)\\[4pt]
\varphi W^{\prime\prime}-V^{\prime\prime}&=\tfrac4{45}u^{-3}\left(1+\frac{3\mathbin{.}4}{2\mathbin{.}7}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{3\mathbin{.}4\mathbin{.}5\mathbin{.}6}{2\mathbin{.}4\mathbin{.}7\mathbin{.}9}u^{-4}+\frac{3\mathbin{.}4\mathbin{.}5\mathbin{.}6\mathbin{.}7\mathbin{.}8}{2\mathbin{.}4\mathbin{.}6\mathbin{.}7\mathbin{.}9\mathbin{.}11}u^{-6}+\text{etc.}\right)\\[4pt]
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=\tfrac4{175}u^{-4}\left(1+\frac{4\mathbin{.}5}{2\mathbin{.}9}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{4\mathbin{.}5\mathbin{.}6\mathbin{.}7}{2\mathbin{.}4\mathbin{.}9\mathbin{.}11}u^{-4}+\frac{4\mathbin{.}5\mathbin{.}6\mathbin{.}7\mathbin{.}8\mathbin{.}9}{2\mathbin{.}4\mathbin{.}6\mathbin{.}9\mathbin{.}11\mathbin{.}13}u^{-6}+\text{etc.}\right)
\end{aligned}
\]
\Needspace{19\baselineskip}
etc. Following this induction, we shall have in general
\[
U^{\prime\prime}=\varphi W^{(n+1)}-V^{(n+1)}\quad\text{equal to the product of}
\]
\[
\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathbin{.}4\mathbin{.}4\mathinner{.\,.\,.\,.\,.}(n+1)\mathbin{.}(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7\mathbin{.}7\mathbin{.}9\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}u^{-(n+2)}
\]
and the infinite series
\[
1+\frac{(n+2)(n+3)}{2(2n+5)}u^{-2}+\frac{(n+2)(n+3)(n+4)(n+5)}{2\mathbin{.}4\mathbin{.}(2n+5)(2n+7)}u^{-4}+\text{etc.}
\]
or, if one prefers, $F(\frac12n+1,\ \frac12n+\frac32,\ n+\frac52,\ u^{-2})$. This induction too can very easily be established with complete certainty, either by the well-known method or with the aid of formula 19 in the paper cited several times.

\expandafter\def\csname HistoricalNoteText20\endcsname{At the same time this gives a proof that $U$ and $\frac{\mathrm{d}U}{\mathrm{d}u}$ cannot have a nonconstant common divisor, and hence that the equation $U=0$ cannot have \emph{equal} roots.}

\SeventhArticle{19}
Since it suffices to know either of the functions $T,U$, we preferred the determination of the latter as the simpler course. Just as this is based on expanding the series $u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\text{etc.}$ into a continued fraction, by similar reasoning we could have used the expansion of the series $t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\frac14t^{-4}+\text{etc.}$ into the continued fraction
\SourceLeaf{199}
\[
\cfrac1{t-\cfrac{\frac12}{1-\cfrac{\frac16}
{t-\cfrac{\frac26}{1-\cfrac{\frac2{10}}
{t-\cfrac{\frac3{10}}{1-\mathrm{etc.}}}}}}}
\]
to derive an algorithm for determining the function $T$ for successive values of the number $n$. We reach the same conclusion, however, by considering that $T$ is nothing other than $\frac U{2^{n+1}}$, or $\frac{W^{(n+1)}}{2^{n+1}}$, if $u$ is replaced by $2t-1$. In this way the functions to be taken successively for $T$ are obtained by the following algorithm:
\[
\begin{aligned}
W&=1\\
\tfrac12W^{\prime}&=t-\tfrac12\\
\tfrac14W^{\prime\prime}&=(t-\tfrac12).\tfrac12W^{\prime}-\frac{1.1}{2.6}W
\\[3pt]&\qquad=tt-t+\tfrac16\\
\tfrac18W^{\prime\prime\prime}&=(t-\tfrac12).\tfrac14W^{\prime\prime}-\frac{2.2}{6.10}.\tfrac12W^{\prime}
\\[3pt]&\qquad=t^3-\tfrac32tt+\tfrac35t-\tfrac1{20}\\
\tfrac1{10}W^{\prime\prime\prime\prime}&=(t-\tfrac12).\tfrac18W^{\prime\prime\prime}-\frac{3.3}{10.14}.\tfrac14W^{\prime\prime}
\\[3pt]&\qquad=t^4-2t^3+\tfrac97tt-\tfrac27t+\tfrac1{70}
\end{aligned}
\]
etc. By induction, this gives in general
\[
\begin{aligned}
T={}&t^{n+1}-\frac{(n+1)^2}{1.(2n+2)}t^n
+\frac{(n+1)^2.nn}{1.2.(2n+2)(2n+1)}t^{n-1}\\
&-\frac{(n+1)^2.nn.(n-1)^2}{1.2.3.(2n+2)(2n+1).2n}t^{n-2}
+\mathrm{etc.}
\end{aligned}
\]
or $T=t^{n+1}F(-(n+1),-(n+1),-2(n+1),t^{-1})$; this induction can easily be given the force of a proof. If one prefers, $T$ can also be expressed with the order of the terms reversed, by
\[
\pm\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{2.6.10.14\mathinner{.\,.\,.\,.\,.}(4n+2)}
F(n+2,-(n+1),1,t)
\]
where the upper sign holds for odd $n$, the lower for even. Finally, in a similar way, $T^{\prime\prime}$ is found in general to be equal to the product of
\[
\frac{1.1.2.2.3.3\mathinner{.\,.\,.\,.\,.}(n+1).(n+1)}
{2.6.6.10.10.14\mathinner{.\,.\,.\,.\,.}(4n+2).(4n+6)}t^{-(n+2)}
\]
and the infinite series
\[
\begin{aligned}
1&+\frac{(n+2)^2}{1.(2n+4)}t^{-1}
+\frac{(n+2)^2(n+3)^2}{1.2.(2n+4)(2n+5)}t^{-2}\\
&+\frac{(n+2)^2.(n+3)^2(n+4)^2}
{1.2.3.(2n+4)(2n+5)(2n+6)}t^{-3}+\mathrm{etc.}
\end{aligned}
\]
or $F(n+2,n+2,2n+4,t^{-1})$
\SourceLeaf{200}
\SeventhArticle{20}
Since in the function $U$ the powers $u^n$, $u^{n-2}$, $u^{n-4}$, etc., are absent, the roots of the equation $U=0$ will always occur in pairs of equal magnitude and opposite sign; for an even value of $n$, the single root $0$ must also be added. Once the roots have been found, the values of the coefficients $R,R^{\prime},R^{\prime\prime}$, etc., will be given, by the method of Article 11, by a polynomial in $u$, which, for an odd value of $n$, will have the form
\[
\gamma u^{n-1}+\gamma^{\prime}u^{n-3}+\gamma^{\prime\prime}u^{n-5}+\mathrm{etc.}
\]
but for an even value, if the coefficient corresponding to the root $u=0$ is excluded, the form
\[
\gamma u^{n-2}+\gamma^{\prime}u^{n-4}+\gamma^{\prime\prime}u^{n-6}+\mathrm{etc.}
\]
The example of Article 12 shows this very reduction for $n=6$. Evidently, therefore, opposite values of $u$ always correspond to equal coefficients. Further, in the case where $n$ is even, the coefficient corresponding to the root $u=0$ can easily be assigned in general a priori. This coefficient is obtained by substituting in $\frac{U^{\prime}}{(\frac{\mathrm{d}U}{\mathrm{d}u})}$ the value $u=0$. We have already given the value of the numerator $U^{\prime}$ for $u=0$ in Article 18; the value of the denominator, however, will be given by the same article as
\[
\begin{aligned}&=\pm\frac{3.5.7\mathinner{.\,.\,.\,.\,.}(n+1)}
{(n+3)(n+5)\mathinner{.\,.\,.\,.\,.}(2n+1)}\\[5pt]&=\pm\frac{3.3.5.5.7.7\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}
{3.5.7.9.11\mathinner{.\,.\,.\,.\,.}(2n+1)}\end{aligned}
\]
and hence the required coefficient is
\[
=\left(\frac{2.4.6.8\mathinner{.\,.\,.\,.\,.} n}
{3.5.7.9\mathinner{.\,.\,.\,.\,.}(n+1)}\right)^2
\]

\SeventhArticle{21}
The polynomial in $u$ that represents the coefficients $R,R^{\prime},R^{\prime\prime}$, etc., in the case we are considering can also be found independently of the general method of Article 11, as follows. By differentiating the equation
\[
\varphi-\frac{U^{\prime}}U=\frac{U^{\prime\prime}}U
\]
then substituting $\frac{\mathrm{d}\varphi}{\mathrm{d}u}
=\frac1{1-uu}$, and multiplying by $UU(uu-1)$, we obtain
\[
\begin{aligned}&(uu-1)U^{\prime}\frac{\mathrm{d}U}{\mathrm{d}u}
-U\left(\frac{\mathrm{d}U^{\prime}}{\mathrm{d}u}.(uu-1)+U\right)\\[5pt]&=(uu-1)UU\frac{\mathrm{d}(\frac{U^{\prime\prime}}U)}{\mathrm{d}u}\end{aligned}
\]
\SourceLeaf{201}
The terms on the left of this equation evidently form a polynomial in $u$; therefore, on the right, the coefficients of powers of $u$ with negative exponents must necessarily cancel one another.

But $\frac{\mathrm{d}\frac{U^{\prime\prime}}U}{\mathrm{d}u}$ gives an infinite series beginning with the term
\[
-\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2u^{-(2n+4)}
\]
and hence, when this series is multiplied by $(uu-1)UU$, nothing can result except the constant quantity
\[
-\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2
\]
Hence we conclude\HistoricalNote{20} that
\[
(uu-1)U^{\prime}\frac{\mathrm{d}U}{\mathrm{d}u}
+\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2
\]
is divisible by $U$; therefore, to the rational function $\frac{U^{\prime}}{(\frac{\mathrm{d}U}{\mathrm{d}u})}$, which supplies the coefficients $R,R^{\prime},R^{\prime\prime}$, etc., the following polynomial will be equivalent:
\[
-\left(\frac{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}
{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}U^{\prime}\right)^2.(uu-1)
\]
Instead of this function, which has degree $2n+2$ and evidently involves only even powers of $u$, the remainder from its division by $U$ may be taken; this will have degree $n$ or $n-1$, according as $n$ is even or odd. If, however, in the former case we prefer to exclude the coefficient corresponding to the root $u=0$, we shall take, instead of that function, its remainder from division by $\frac Uu$, which will rise only to degree $n-2$.

\SeventhArticle{22}
To have at hand what is needed for applying the method explained so far, it seemed appropriate to append, for successive values of the number $n$, the numerical values both of the quantities $a,a^{\prime},a^{\prime\prime}$, etc., and of the coefficients $R,R^{\prime}.R^{\prime\prime}$, etc., computed to sixteen figures, together with their logarithms to ten figures.
\SourceLeaf{202}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\par\Needspace{12\baselineskip}\begin{center}I.\quad\textit{One term}, \(n=0\).\end{center}
\[
\begin{array}{l}
U=u,\quad U^{\prime}=1,\quad T=t-\frac{1}{2},\quad T^{\prime}=1.\\
a=0{,}5\\
R=1
\end{array}
\]
\noindent Approximate correction to the formula for the integral \(=\frac{1}{12}L^{\prime\prime}\).

\par\Needspace{12\baselineskip}\begin{center}II.\quad\textit{Two terms}, \(n=1\).\end{center}
\[
\begin{array}{l}
U=uu-\frac{1}{2},\quad U^{\prime}=u\\
T=tt-t+\frac{1}{6},\quad T^{\prime}=t-\frac{1}{2}\\
a=0{,}2113248654\ 051871\\
a^{\prime}=0{,}7886751345\ 948129\\
R=R^{\prime}=\frac{1}{2}
\end{array}
\]
\noindent Approximate correction \(=\frac{1}{180}L^{\prime\prime\prime\prime}\)

\par\Needspace{12\baselineskip}\begin{center}III.\quad\textit{Three terms}, \(n=2\).\end{center}
\[
\begin{array}{l}
U=u^3-\frac{3}{5}u,\quad U^{\prime}=uu-\frac{4}{15}\\
T=t^3-\frac{3}{2}tt+\frac{3}{5}t-\frac{1}{20},\quad T^{\prime}=tt-t+\frac{11}{60}\\
a=0{,}1127016653\ 792583\\
a^{\prime}=0{,}5\\
a^{\prime\prime}=0{,}8872983346\ 207417\\
R=R^{\prime\prime}=\frac{5}{18}\\
R^{\prime}=\frac{4}{9}
\end{array}
\]
\noindent Approximate correction \(=\frac{1}{2800}L^{\mathrm{VI}}\).

\par\Needspace{12\baselineskip}\begin{center}IV.\quad\textit{Four terms}, \(n=3\).\end{center}
\[
\begin{array}{l}
U=u^4-\frac{6}{7}uu+\frac{3}{35}\\
U^{\prime}=u^3-\frac{11}{21}u\\
T=t^4-2t^3+\frac{9}{7}tt-\frac{2}{7}t+\frac{1}{70}\\
T^{\prime}=t^3-\frac{3}{2}tt+\frac{13}{21}t-\frac{5}{84}\\
\qquad a=0{,}0694318442\ 029754\\
\qquad a^{\prime}=0{,}3300094782\ 075677\\
\qquad a^{\prime\prime}=0{,}6699905217\ 924323\\
\qquad a^{\prime\prime\prime}=0{,}9305681557\ 970246
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime}=0{,}1739274225\ 687284&\mathrm{log.}=&9{,}2403680612\\
R^{\prime}=R^{\prime\prime}=0{,}3260725774\ 312716&\mathrm{log.}=&9{,}5133142764
\end{array}
\]
\noindent General expression for these coefficients \(-\frac{35}{144}uu+\frac{17}{48}\)

\noindent Approximate correction \(=\frac{1}{44100}L^{\mathrm{VIII}}\)
\endgroup
\SourceLeaf{203}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\par\Needspace{36\baselineskip}\begin{center}V.\quad\textit{Five terms}, \(n=4\).\end{center}
\[
\begin{array}{l}
U=u^5-\frac{10}{9}u^3+\frac{5}{21}u\\
U^{\prime}=u^4-\frac{7}{9}uu+\frac{64}{945}\\
T=t^5-\frac{5}{2}t^4+\frac{20}{9}t^3-\frac{5}{6}tt+\frac{5}{42}t-\frac{1}{252}\\
T^{\prime}=t^4-2t^3+\frac{47}{36}tt-\frac{11}{36}t+\frac{137}{75600}\\
\qquad a=0{,}0469100770\ 306680\\
\qquad a^{\prime}=0{,}2307653449\ 471585\\
\qquad a^{\prime\prime}=0{,}5\\
\qquad a^{\prime\prime\prime}=0{,}7692346550\ 528415\\
\qquad a^{\prime\prime\prime\prime}=0{,}9530899229\ 693320
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime\prime}=0{,}1184634425\ 280945&\mathrm{log.}=&9{,}0735843490\\
R^{\prime}=R^{\prime\prime\prime}=0{,}2393143352\ 496832&&9{,}3789687142\\
R^{\prime\prime}=\frac{64}{225}=0{,}2844444444\ 444444&&9{,}4539974559
\end{array}
\]
\noindent General expression for these coefficients, excluding \(R^{\prime\prime}\),
\[
-\frac{91}{400}uu+\frac{1099}{3600}
\]
\noindent Approximate correction \(=\frac{1}{698544}L^{\mathrm{X}}\)

\clearpage\begin{center}VI.\quad\textit{Six terms}, \(n=5\).\end{center}
\[
\begin{array}{l}
U=u^6-\frac{15}{11}u^4+\frac{5}{11}uu-\frac{5}{231}\\
U^{\prime}=u^5-\frac{34}{33}u^3+\frac{1}{5}u\\
T=t^6-3t^5+\frac{75}{22}t^4-\frac{20}{11}t^3\\\qquad+\frac{5}{11}tt-\frac{1}{22}t+\frac{1}{924}\\
T^{\prime}=t^5-\frac{5}{2}t^4+\frac{74}{33}t^3-\frac{19}{22}tt+\frac{29}{220}t-\frac{7}{1320}\\
\qquad a=0{,}0337652428\ 984240\\
\qquad a^{\prime}=0{,}1693953067\ 668678\\
\qquad a^{\prime\prime}=0{,}3806904069\ 584015\\
\qquad a^{\prime\prime\prime}=0{,}6193095930\ 415985\\
\qquad a^{\prime\prime\prime\prime}=0{,}8306046932\ 331322\\
\qquad a^{\prime\prime\prime\prime\prime}=0{,}9662347571\ 015760
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime\prime\prime}=0{,}0856622461\ 895852&\mathrm{log.}=&8{,}9327894580\\
R^{\prime}=R^{\prime\prime\prime\prime}=0{,}1803807865\ 240693&&9{,}2561902763\\
R^{\prime\prime}=R^{\prime\prime\prime}=0{,}2339569672\ 863455&&9{,}3691359831
\end{array}
\]
\noindent General expression for the coefficients
\[
-\frac{77}{800}u^4-\frac{7}{75}uu+\frac{23}{96}
\]
\noindent Approximate correction \(=\frac{1}{11099088}L^{\mathrm{XII}}\)
\endgroup
\SourceLeaf{204}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\clearpage\begin{center}VII.\quad\textit{Seven terms}, \(n=6\).\end{center}
\[
\begin{array}{l}
U=u^7-\frac{21}{13}u^5+\frac{105}{143}u^3-\frac{35}{429}u\\
U^{\prime}=u^6-\frac{50}{39}u^4+\frac{283}{715}uu-\frac{256}{15015}\\
T=t^7-\frac{7}{2}t^6+\frac{63}{13}t^5-\frac{175}{52}t^4\\\qquad+\frac{175}{143}t^3-\frac{63}{286}tt+\frac{7}{429}t-\frac{1}{3432}\\
T^{\prime}=t^6-3t^5+\frac{535}{156}t^4-\frac{145}{78}t^3+\frac{1377}{2860}tt-\frac{223}{4290}t+\frac{323}{240240}\\
\qquad a=0{,}0254460438\ 286202\\
\qquad a^{\prime}=0{,}1292344072\ 003028\\
\qquad a^{\prime\prime}=0{,}2970774243\ 113015\\
\qquad a^{\prime\prime\prime}=0{,}5\\
\qquad a^{\prime\prime\prime\prime}=0{,}7029225756\ 886985\\
\qquad a^{\prime\prime\prime\prime\prime}=0{,}8707655927\ 996972\\
\qquad a^{\prime\prime\prime\prime\prime\prime}=0{,}9745539561\ 713798
\end{array}
\]
\[
\begin{array}{lll}
R=R^{\prime\prime\prime\prime\prime\prime}=0{,}0647424830\ 844348&\mathrm{log.}=&8{,}8111893529\\
R^{\prime}=R^{\prime\prime\prime\prime\prime}=0{,}1398526957\ 446384&&9{,}1456708421\\
R^{\prime\prime}=R^{\prime\prime\prime\prime}=0{,}1909150252\ 525595&&9{,}2808401093\\
R^{\prime\prime\prime}=\frac{256}{1225}=0{,}2089795918\ 367347.&&9{,}3201038766
\end{array}
\]
\noindent For these coefficients, with \(R^{\prime\prime\prime}\) excluded, the general expression
\[
-\frac{1859}{16800}u^4-\frac{1373}{29400}uu+\frac{7947}{39200}
\]
\noindent Approximate correction \(=\frac{1}{176679360}L^{\mathrm{XIV}}\)

\Needspace{14\baselineskip}\SeventhArticle{23}
As a finishing touch, we shall show the effectiveness of our method by computing the value of the integral
\[
\int\frac{\mathrm{d}x}{\log x}
\]
from \(x=100000\) to \(x=200000\).
\[
%
\]
\endgroup
\SourceLeaf{205}
\[
\begin{gathered}\mbox{IV.\quad From four terms . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&1501{,}957053\\
\Delta R^{\prime}A^{\prime}&=&2763{,}769240\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&2711{,}454637\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1429{,}062040\\ \hline
\mbox{Sum}&=&8406{,}242970
\end{array}\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{V.\quad From five terms . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&1024{,}879445\\
\Delta R^{\prime}A^{\prime}&=&2041{,}833335\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&2386{,}601133\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1980{,}509616\\
\Delta R^{\prime\prime\prime\prime}A^{\prime\prime\prime\prime}&=&972{,}419588\\ \hline
\mbox{Sum}&=&8406{,}243117
\end{array}\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{VI.\quad From six terms . . . . . . . .}\\[3pt]
\left\{\begin{array}{rcl}
\Delta RA&=&741{,}912854\\
\Delta R^{\prime}A^{\prime}&=&1545{,}757256\\
\Delta R^{\prime\prime}A^{\prime\prime}&=&1976{,}737668\\
\Delta R^{\prime\prime\prime}A^{\prime\prime\prime}&=&1950{,}466223\\
\Delta R^{\prime\prime\prime\prime}A^{\prime\prime\prime\prime}&=&1488{,}588550\\
\Delta R^{\mathrm{V}}A^{\mathrm{V}}&=&702{,}780570\\ \hline
\mbox{Sum}&=&8406{,}243121
\end{array}\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{VII.\quad From seven terms . . . . .}\\[3pt]
\left\{%
\right.\end{gathered}
\]

From the calculations of the distinguished \textsc{Bessel}, the value of the same integral was found $=8406{,}24312$.

\begin{center}\rule{0.24\linewidth}{0.3pt}\end{center}

\clearpage\SourceLeaf{206}
\selectlanguage{english}\fancyhead[L]{\small REVIEW.}\pdfbookmark[0]{Reviews.}{en-anzeigen206}\hypertarget{en-anzeigen206}{}\zlabel{en-anzeigen206}
\begin{center}\textbf{R E V I E W S.}\end{center}
\par\Needspace{9\baselineskip}\begin{center}
\rule{0.52\linewidth}{0.3pt}\par\medskip
Göttingische gelehrte Anzeigen.\quad 1812 February 10.\par\medskip
\rule{0.52\linewidth}{0.3pt}
\end{center}

Logarithmic and circular functions, as the simplest kinds of transcendental functions, are those with which analysts have occupied themselves most. They deserved this honour both because they constantly enter into almost all mathematical investigations, theoretical and practical, and because of the almost inexhaustible wealth of interesting truths offered by their theory.\quad Far less work has so far been done on other transcendental functions which cannot be reduced to these, but must be regarded as distinct higher kinds, connected with them only in particular cases. Yet some such functions are no less fruitful in interesting relations, and therefore no less important to anyone who esteems analysis for its own sake; their frequent occurrence in various other investigations must likewise recommend them to anyone who prefers to ask first about practical use. Professor \textsc{Gauss} has for many years been engaged in investigations of such higher transcendental functions, whose far-reaching results confirm what has been said. A part of these investigations, admittedly a very small one in proportion, which may be regarded as an introduction, as it were, to a series of papers to be supplied in the future, he submitted on 30 January under the title

\begin{center}\emph{Disquisitiones generales circa seriem infinitam}\end{center}
\[
\begin{aligned}&1+\frac{\alpha.\beta}{1.\gamma}x
+\frac{\alpha.\alpha+1.\beta.\beta+1}{1.2.\gamma.\gamma+1}xx
\\[5pt]&+\frac{\alpha.\alpha+1.\alpha+2.\beta.\beta+1.\beta+2}{1.2.3.\gamma.\gamma+1.\gamma+2}x^3+\mathit{etc.}\end{aligned}
\]
\begin{center}\emph{Pars prior,}\end{center}
\SourceLeaf{207}
as a lecture to the Royal Society of Sciences; we wish to report here the main features of its contents.

Transcendental functions always have their true source, openly or in a hidden way, in the infinite. The operations of integration, summation of infinite series, expansion of infinite products, continued fractions extending to infinity, or, in general, the approach to a limit by operations continued without end according to definite laws --- this is the proper ground on which transcendental functions are generated; or, if one prefers another image, these are the proper paths by which they are reached. Several such paths usually lead to \emph{one} goal: the circumstances and the purposes one sets oneself must determine which to choose first or in preference to the others. The series that forms the subject of the present paper has a very wide generality. According as the quantities $\alpha$, $\beta$, $\gamma$ (which, together with $x$, the author distinguishes by the names first, second, third and fourth \emph{element}, while, for brevity, he denotes the entire function represented by the series by the symbols $F(\alpha,\beta,\gamma,x)$) are determined in one way or another, it represents algebraic, logarithmic, trigonometric or higher transcendental functions; and it may be asserted that scarcely any transcendental function has so far been investigated by analysts which could not be reduced to this series. A great many truths already discovered concerning such functions as have been considered can be derived from the general nature of the function represented by our series, and for this reason alone investigations of it would deserve the attention of geometers, although this is to be regarded only as a secondary matter, and opening access to new truths as the principal aim. The present paper contains only the first half of the author's general investigations, whose excessive extent made a division necessary. Here the series itself serves as the origin of transcendental functions, which, in the further course of the work, will be derived from a source of wider application and considered from a higher point of view. The former way of generating them, by its nature, requires restriction to the cases where the series converges, thus where the fourth element $x$, positive or negative,
\SourceLeaf{208}
does not exceed the value $1$: the other way of generating them will remove this restriction. Yet the former way already leads to a multitude of remarkable truths by a more convenient and, as it were, more elementary path, and for this reason the author has begun with it.

This first half of the investigations is divided into three sections, preceded by some general remarks. To give a sample of the wide applicability of the series, $23$ different series expansions of algebraic, logarithmic and trigonometric functions are first reduced to it, as are, as an example of higher transcendental functions, the coefficients of the series arising from the expansion of $(aa+bb-2ab\cos\varphi)^n$ and proceeding according to the cosines of multiples of $\varphi$; the latter are reduced in three different ways.

The \textit{first section} deals with the relations between series of the above form in which the values of one of the first three elements differ by one unit, while those of the remaining three are the same. The author calls such series \textit{series contiguae}; in German one might perhaps call them \textit{verwandte Reihen}. Thus each series $F(\alpha,\beta,\gamma,x)$ has six contiguous series beside it, namely $F(\alpha+1,\beta,\gamma,x)$, $F(\alpha-1,\beta,\gamma,x)$, $F(\alpha,\beta+1,\gamma,x)$, $F(\alpha,\beta-1,\gamma,x)$, $F(\alpha,\beta,\gamma+1,x)$, $F(\alpha,\beta,\gamma-1,x)$, and it is shown here that there is a linear equation between the first and any two of its contiguous series. Fifteen equations arise in this way. From this follows the important theorem that, if $\alpha^{\prime}-\alpha$, $\alpha^{\prime\prime}-\alpha$, $\varbeta^{\prime}-\varbeta$, $\varbeta^{\prime\prime}-\varbeta$, $\gamma^{\prime}-\gamma$, $\gamma^{\prime\prime}-\gamma$ are integers, there is also a linear equation between $F(\alpha,\varbeta,\gamma,x)$, $F(\alpha^{\prime},\varbeta^{\prime},\gamma^{\prime},x)$, $F(\alpha^{\prime\prime},\varbeta^{\prime\prime},\gamma^{\prime\prime},x)$, and thus, generally speaking, the value of the third of these functions can be derived from the values of two of them. Some of the simplest or otherwise remarkable cases have also been collected separately here by the author.

The \textit{second section} gives transformations into continued fractions, namely for the quotients
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)},\quad
\frac{F(\alpha,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)},\quad
\frac{F(\alpha-1,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}
\]
to which three others can be reduced by the evidently permissible interchange of the first two elements. Almost all expansions into continued fractions known so far are only particular cases of these theorems.
\SourceLeaf{209}
Especially remarkable is the case in which $\beta=0$ is set in the second expansion. From it follows a theorem which we append here because of its wide applicability. The function $F(\alpha,1,\gamma.x)$, or, what amounts to the same thing, the series
\[
1+\frac{\alpha}{\gamma}x
+\frac{\alpha\,.\,\alpha+1}{\gamma\,.\,\gamma+1}xx
+\frac{\alpha\,.\,\alpha+1\,.\,\alpha+2}{\gamma\,.\,\gamma+1\,.\,\gamma+2}x^3+\mathrm{etc.}
\]
gives the continued fraction
\[
\dfrac{1}{\displaystyle 1-\dfrac{ax}{\displaystyle 1-\dfrac{bx}{\displaystyle 1-\dfrac{cx}{\displaystyle 1-\dfrac{dx}{1-\mathrm{etc.}}}}}}
\]
where the coefficients $a,b,c,d$, etc., proceed according to the following law:
\[
\begin{array}{ll}
a=\dfrac{\alpha}{\gamma}&b=\dfrac{\gamma-\alpha}{\gamma(\gamma+1)}\\[6pt]
c=\dfrac{(\alpha+1)\gamma}{(\gamma+1)(\gamma+2)}&d=\dfrac{2(\gamma+1-\alpha)}{(\gamma+2)(\gamma+3)}\\[6pt]
e=\dfrac{(\alpha+2)(\gamma+1)}{(\gamma+3)(\gamma+4)}&f=\dfrac{3(\gamma+2-\alpha)}{(\gamma+4)(\gamma+5)}\quad\mbox{etc.}
\end{array}
\]
Accordingly, for example, the power of a binomial, the series for $\log(1+x)$, $\log\dfrac{1+x}{1-x}$, for exponential quantities, for the arc in terms of its tangent or its sine, and others can be transformed into infinite continued fractions. The transformations into such fractions given in the \textit{Theoria motus corporum coelestium} also rest on this; their proofs are supplied here by the author.

By far the greatest part of the paper is occupied by the \textit{third section}, which deals with the value of the series when the fourth element is set $=1$. After first proving with geometrical rigour that the series for $x=1$ converges to a finite sum only when $\gamma-\alpha-\beta$ is a positive quantity, the author reduces this sum, or $F(\alpha,\beta,\gamma,1)$, to the expression $\dfrac{\Pi(\gamma-1)\,.\,\Pi(\gamma-\alpha-\beta-1)}{\Pi(\gamma-\alpha-1)\,.\,\Pi(\gamma-\beta-1)}$, where the symbol $\Pi$ indicates a distinct kind of transcendental function, whose generation the author bases on an infinite product. This function, of the greatest importance throughout analysis, is at bottom nothing other than \textsc{Euler}'s inexplicable function
\[
\Pi z=1\,.\,2\,.\,3\,.\,4\,.\,.\,.\,.\,.\,z
\]
\SourceLeaf{210}
but \textit{this} way of generating it, or definition, is, in the author's judgement, entirely inadmissible, since it has a clear meaning only for positive integer values of $z$. The foundation chosen by the author is generally applicable and gives a meaning just as clear for imaginary values of $z$ as for real ones; there is no danger whatever of falling into such paradoxes and contradictions as Mr.\ \textsc{Kramp} formerly encountered with his numerical factorials. These, as can easily be shown, can be reduced to the above function, but seem less suitable for admission into analysis than it, since they depend on three quantities, while it depends on only one and must nevertheless be regarded as just as general. The author wishes to see this transcendental function $\Pi z$ granted citizenship in analysis; perhaps choosing a name of its own for it would do most to promote this. The right to do so may be reserved for whoever makes the most important discoveries in the theory of this function, which is highly worthy of the efforts of geometers. The author has already collected here a considerable number of remarkable theorems concerning it, some of which are to be regarded as new. Space does not permit us to enter into their details here: we single out only this one, that the value of the integral $\int x^{\lambda-1}(1-x^\mu)^\nu\,\mathrm{d}x$ from $x=0$ to $x=1$ can easily be reduced to the function $\Pi$, and that all the relations found by \textsc{Euler}, in part laboriously, for such integrals can be derived with the greatest ease from the general properties of those functions; conversely, $\Pi z$, whenever $z$ is a rational quantity, can be represented by some such definite integrals.

\Needspace{20\baselineskip}No less remarkable is the function arising from the differentiation of $\Pi z$, likewise transcendental, or rather
\[
\frac{\mathrm{d}\log\Pi z}{\mathrm{d}z}=\frac{\mathrm{d}\Pi z}{\Pi z\,.\,\mathrm{d}z}
\]
which the author has denoted by $\Psi z$, and which would likewise deserve a special \textit{name}. Of the numerous remarkable properties of this function established in the paper, we mention here only the one that, in general, $\Psi z-\Psi 0$, when $z$ is a rational quantity, can be reduced to logarithms and circular functions; $\Psi 0$ itself, however, is the familiar number $0{,}5772156649\,.\,.\,.\,.$, taken negatively, investigated by \textsc{Euler} and others. The author gives it here, from a calculation of his own\SourceLeaf{211}%
, to 23 decimal places, the last of which differ somewhat from \textsc{Mascheroni}'s determination. Moreover, both $\Pi z$ and $\Psi z$ are connected with several remarkable integrals for definite values of the variable quantity.

To this third section is also appended a table, calculated under the supervision of Professor \textsc{Gauss} by Mr.\ \textsc{Nicolai} with the greatest care, for $\log\Pi z$ and for $\Psi z$, in which the argument $z$ proceeds through every hundredth from 0 to 1; it is clear from the theory of these functions that all other values can easily be reduced to these values of $z$.

\par\Needspace{9\baselineskip}\begin{center}
\rule{0.6\linewidth}{0.4pt}\par\medskip
Göttingische gelehrte Anzeigen.\quad 1814 September 26.\par\medskip
\rule{0.6\linewidth}{0.4pt}
\end{center}\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1814 September 26.}{en-anzeige1814}

A lecture was submitted to the Royal Society on 16 September by Professor \textsc{Gauss}, entitled:

\begin{center}
\textit{Methodus nova integralium valores per approximationem inveniendi.}
\end{center}

Among the various methods for finding approximate values of integrals, or, as the older analysts put it, for the approximate quadrature of curvilinear figures, the \textsc{Newton}-\textsc{Cotes} method, which rests on interpolation, is one of the most useful. \textsc{Newton} had given a solution to the problem of drawing a parabolic curve through any number of given points; its quadrature, which can always be carried out easily, can then serve approximately in place of the quadrature of the curve actually given through those points, and the more points are used, the more accurately it does so. \textsc{Newton}, however, had left the matter at this general indication and had merely given, as an example, for four equally spaced ordinates $A$, $B$, $C$, $D$, the approximate area between the first and last, when their distance is $=R$, as $(\frac{1}{8}A+\frac{3}{8}B+\frac{3}{8}C+\frac{1}{8}D)R$. \textsc{Cotes}, who had independently undertaken similar investigations as early as 1707, even before \textsc{Newton}'s \textit{Methodus differentialis} had appeared, was prompted by the elegant form in which \textsc{Newton} had presented the final result in the above example (\textit{pulcherrima et}
\SourceLeaf{212}
\textit{utilissima regula}, as \textsc{Cotes} calls it) to extend these rules further, up to the case of 11 ordinates. The required area thus always appears as the product of the base, or distance between the outermost ordinates, and the sum of the ordinates multiplied by definite numerical coefficients; two ordinates equally distant from the beginning and the end always have equal coefficients. \textsc{Cotes} gives these quadrature coefficients up to the case of 11 ordinates at the end of the paper \textit{de methodo differentiali}, which forms part of the \textit{Harmonia mensurarum}, without further explanation of how he computed them. Perhaps this unassuming brevity, which presents only the final result, accounts for this beautiful and useful method seeming to be less known and used by analysts than it deserves.

This method rests throughout on the assumption of equal distances between the ordinates. At first sight this assumption certainly seems the simplest and most natural, and the question had not yet been raised whether, despite this, it might be more advantageous to take ordinates at unequal distances. To decide this question, the theory of the quadrature coefficients first had to be developed in unrestricted generality, and the degree of accuracy of the result determined. It appeared that the conditions on which this degree of accuracy depends are such that it can indeed be doubled by suitably choosing ordinates at unequal distances, so that any number of appropriately chosen ordinates goes as far as twice that number at equal distances. These investigations, together with the complete theory of the most suitable choice of ordinates, the quadrature coefficients to be used with them and the determination of the degree of accuracy afforded by this procedure, form the main contents of the present paper.

From the brief development of the theory of the \textsc{Cotes} quadrature coefficients, which the author thought it necessary to put first, we touch here only on what concerns the degree of accuracy of the approximate integrals found by it. Above all, it must be noted that the applicability of this method, like that of interpolation, rests on the assumption that the ordinates within the region whose quadrature is required
\SourceLeaf{213}
can be represented by a convergent series. Let \(x\) be the abscissa, \(y\) the ordinate, and let the integral \(\int y\,\mathrm{d}x\) be required from \(x=g\) to \(x=h\). Introduce another variable in place of \(x\) by setting, for example, \(x=g+(h-g)t\), or alternatively \(x=\frac12(g+h)+\frac12(h-g)u\). Here, then, \(y\) must be representable by series such as
\[
\alpha+\alpha^{\prime}t+\alpha^{\prime\prime}tt+\alpha^{\prime\prime\prime}t^3+\text{etc.}
\]
or
\[
\varbeta+\varbeta^{\prime}u+\varbeta^{\prime\prime}uu+\varbeta^{\prime\prime\prime}u^3+\text{etc.}
\]
which converge as long as \(t\) in the former case, at least, and \(u\) in the latter do not become greater than 1. For brevity, the coefficients \(\alpha^{\prime}\) and \(\beta^{\prime}\) may therefore be assigned order 1, the coefficients \(\alpha^{\prime\prime}\) and \(\beta^{\prime\prime}\) order 2, and so on. This being assumed, it is shown that the errors incurred in the \textsc{Cotes} method are always of higher order as the number of values of \(y\) used increases, but in such a way that an odd number and the next larger even number always produce errors of the same order. Thus, for three ordinates the error is very nearly \(=\frac{1}{120}(h-g)\alpha^{\prime\prime\prime\prime}\), for four ordinates nearly \(=\frac{1}{270}(h-g)\alpha^{\prime\prime\prime\prime}\); then, for five ordinates nearly \(=\frac{1}{2688}(h-g)\alpha^{\mathrm{VI}}\) and for six ordinates nearly \(=\frac{11}{52500}(h-g)\alpha^{\mathrm{VI}}\), and so on. From this one sees that, in general, it will be advantageous to use an odd number of ordinates when applying the \textsc{Cotes} method.

The author then turns to the general investigation in which the restriction that the ordinates be equally spaced is removed. If \(A,A^{\prime},A^{\prime\prime}\), etc., are the values of \(y\), while the corresponding values of \(t\) are \(a,a^{\prime},a^{\prime\prime}\), etc., or \(b,b^{\prime},b^{\prime\prime}\), etc., are the corresponding values of \(u\), and their number is \(n+1\), the approximate integral will again have the form
\[
(h-g)(RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{etc.})
\]
where \(R,R^{\prime},R^{\prime\prime}\), etc., are numerical coefficients which, independently of the function \(y\), are determined solely by \(a,a^{\prime},a^{\prime\prime}\), etc., or by \(b,b^{\prime},b^{\prime\prime}\), etc. The author's investigations give the following result for determining them. Let
\[
T=(t-a)(t-a^{\prime})(t-a^{\prime\prime})\,\ldotp\,\ldotp\,\ldotp\,\ldotp
\]
\SourceLeaf{214}
Multiplication of this polynomial in \(t\), which rises to degree \(n+1\), by the infinite series representing the logarithm of \(\frac{t}{t-1}\), namely
\[
t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\text{etc.}
\]
is to give the product \(T^{\prime}+T^{\prime\prime}\), so that \(T^{\prime}\) denotes the polynomial in \(t\) contained in it, and \(T^{\prime\prime}\) the remaining series extending to infinity in negative powers of \(t\). This being assumed, the quadrature coefficients \(R,R^{\prime},R^{\prime\prime}\), etc., are obtained by substituting in \(\frac{T^{\prime}\mathrm{d}t}{\mathrm{d}T}\), for \(t\), successively the values \(a,a^{\prime},a^{\prime\prime}\), etc. In a similar and somewhat more convenient way these coefficients are derived from \(b,b^{\prime},b^{\prime\prime}\), etc., by denoting the function
\[
(u-b)(u-b^{\prime})(u-b^{\prime\prime})\,\ldotp\,\ldotp\,\ldotp\,\ldotp
\]
by \(U\), its product with the infinite series
\[
u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\text{etc.}
\]
by \(U^{\prime}+U^{\prime\prime}\) (so that \(U^{\prime}\) represents the polynomial in \(u\) contained in it), and then substituting in \(\frac{U^{\prime}\mathrm{d}u}{\mathrm{d}U}\), for \(u\), successively the values \(b,b^{\prime},b^{\prime\prime}\), etc. In place of the rational functions \(\frac{T^{\prime}\mathrm{d}t}{\mathrm{d}T},\frac{U^{\prime}\mathrm{d}u}{\mathrm{d}U}\), polynomials in \(t\) and \(u\) can also be found which can replace them, and for whose determination the author develops a general method.

The degree of accuracy of the integration formula now depends on the nature of the series \(T^{\prime\prime}\) or \(U^{\prime\prime}\). In general the error is indeed of order \(n+1\); but if some of the first terms of these series vanish, the error is of higher order, so that, if \(T^{\prime\prime}\) begins only with the power \(t^{-m}\), or \(U^{\prime\prime}\) with the power \(u^{-m}\), the error is of order \(n+m\).

It followed that, insofar as the values \(a,a^{\prime},a^{\prime\prime}\), etc., or \(b,b^{\prime},b^{\prime\prime}\), etc., can be chosen arbitrarily, it must be possible to determine them so that the first \(n+1\) terms of \(T^{\prime\prime}\) or \(U^{\prime\prime}\) actually vanish; the consequence will be that the error of the integration formula is of order \(2n+2\). The investigation therefore proceeds to determine those functions \(T\) and \(U\), for each value of \(n\), which satisfy the stated condition. Limited space does not permit
\SourceLeaf{215}
us to enter into the details of this investigation here: we therefore remark only that these functions follow a very simple law of progression and are closely connected with the expansion of the series
\[
\begin{aligned}
&t^{-1}+\tfrac{1}{2}t^{-2}+\tfrac{1}{3}t^{-3}+\tfrac{1}{4}t^{-4}+\mathit{etc.}\\
&u^{-1}+\tfrac{1}{3}u^{-3}+\tfrac{1}{5}u^{-5}+\tfrac{1}{7}u^{-7}+\mathit{etc.}
\end{aligned}
\]
into continued fractions, which the author gave in an earlier paper [\textit{Disquisitiones generales circa seriem infinitam}
\(1+\frac{\alpha.\beta}{1.\gamma}x+\mathit{etc.}\)].\,---
Solving the equation \(T=0\) or \(U=0\) then evidently gives the values of \(a,a^{\prime},a^{\prime\prime}\), etc., or \(b,b^{\prime},b^{\prime\prime}\), etc., and the quadrature coefficients are determined by the general rules, which admit further special simplifications in this case. In most cases, however, both the values of \(a,a^{\prime},a^{\prime\prime}\), etc., and the quadrature coefficients will indeed be irrational quantities. This is in itself quite immaterial, provided only that their numerical values have been computed once and for all to an appropriate degree of accuracy. Once this is done, applying this method to any number of ordinates will require little or no more effort than applying the \textsc{Cotes} method to the same number; the latter, however, would have to be applied to twice as many to give approximately the same accuracy of the result as the former.

\Needspace{17\baselineskip}To leave nothing to be desired for the application of this new method, the author has also supplied the numerical values of \(a,a^{\prime},a^{\prime\prime}\), etc., and of \(R,R^{\prime},R^{\prime\prime}\), etc., computed to 16 decimal places, together with the \textsc{Brigg}sian logarithms of the latter to 10 decimal places, all up to the case of seven ordinates. In this last case the error of the integration formula will be nearly \(=\frac{1}{176679360}\alpha^{\mathrm{XIV}}\), from which one may judge that, in most cases occurring in practice, a smaller number will suffice. To make the application of the rules and their relative accuracy still more evident, the computation of \(\int\frac{\mathrm{d}x}{\log x}\) from \(x=100000\) to \(x=200000\) is appended as an example. Even with four values, the error is only \(\frac{1}{56000000}\) of the whole; with a larger number it is lost among the unavoidable errors still left even by the larger logarithm tables.
\par\begin{center}\rule{0.22\linewidth}{0.3pt}\end{center}

\clearpage\selectlanguage{english}\fancyhead[L]{\small POSTHUMOUS WRITINGS.}\pdfbookmark[0]{DETERMINATION OF OUR SERIES BY A DIFFERENTIAL EQUATION OF THE SECOND ORDER.}{en-nachlass216}\hypertarget{en-nachlass216}{}\zlabel{en-nachlass216}
\SourceLeaf{216}
\begin{center}
\textbf{POSTHUMOUS WRITINGS.}\par\medskip
\textbf{DETERMINATION OF OUR SERIES}\par\medskip
\textbf{BY A DIFFERENTIAL EQUATION OF THE SECOND ORDER.}\par\medskip
\rule{0.08\linewidth}{0.3pt}\par\bigskip
\end{center}
\SixthArticle{38}
Setting \(F(\alpha,\beta,\gamma,x)=P\) for brevity, we have, by Article 4,
\[
\frac{\mathrm{d}P}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}
F(\alpha+1,\beta+1,\gamma+1,x)
\]
and hence, differentiating again,
\[
\frac{\mathrm{dd}P}{\mathrm{d}x^2}
=\frac{\alpha\beta(\alpha+1)(\beta+1)}{\gamma(\gamma+1)}
F(\alpha+2,\beta+2,\gamma+2,x)
\]
Equation IX of Article 10 therefore gives
\[
\text{[80]}\qquad
0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)
\frac{\mathrm{d}P}{\mathrm{d}x}-(x-xx)\frac{\mathrm{dd}P}{\mathrm{d}x^2}
\]
This differential equation of the second order may be regarded as a more precise definition of our function; but since \(P=F(\alpha,\beta,\gamma,x)\) is only a particular solution, rather than the general solution (as no constants have been introduced), the condition must be added that \(P\) begin with the value 1 for \(x=0\), and that, for the same value of \(x\), one also set
\(\frac{\mathrm{d}P}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}\)
and
\(\frac{\mathrm{dd}P}{\mathrm{d}x^2}
=\frac{\alpha\beta(\alpha+1)(\beta+1)}{\gamma(\gamma+1)}\).

Thus, for every value of \(x\) reached from the value \(x=0\) by continuous steps, without, however, reaching the value \(x=1\), for which \(x-xx=0\), \(P\) will be a completely determined quantity. But it is evident that \emph{in this way} one cannot reach positive real values of \(x\) greater than unity without passing through imaginary values.\SourceLeaf{217} Since this can be done in infinitely many different ways without violating continuity, it is not yet clear whether the same value of \(x\) may have several, or even infinitely many, distinct values of \(P\) corresponding to it, as is known to occur with several more familiar transcendental functions. We reserve a fuller discussion of this subject for later, since here we chiefly treat the case in which \(x\) is taken below, or at least not above, positive unity, and \(P\) is equal to the sum of the series \(F(\alpha,\beta,\gamma,x)\).

\SixthArticle{39}
In equation 80, writing \(1-y\) in place of \(x\) transforms it into
\[
\begin{aligned}&0=\alpha\beta P-(\alpha+\beta+1-\gamma-(\alpha+\beta+1)y)
\frac{\mathrm{d}P}{\mathrm{d}y}\\&-(y-yy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}\end{aligned}
\]
which has a form similar to the former. Another particular solution follows at once:
\[
\begin{aligned}&P=F(\alpha,\beta,\alpha+\beta+1-\gamma,y)\\&=F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
From this, by known principles, follows the general solution of equation 80,
\[
\begin{aligned}&\text{[81]}\qquad
P=MF(\alpha,\beta,\gamma,x)\\&+NF(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
where \(M,N\) denote arbitrary constants.

We also observe here in passing that it is easy to reduce to the form of equation 80 the following more general equation:
\[
0=AP+(B+Cy)\frac{\mathrm{d}P}{\mathrm{d}y}
+(D+Ey+Fyy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}
\]
For let the roots of the equation \(0=D+Ey+Fyy\) be \(y=a,y=b\), or let \(D+Ey+Fyy\) be identically equal to the product \(F(y-a)(y-b)\). It is then evident that setting \(\frac{y-a}{b-a}=x\) and determining \(\alpha,\beta,\gamma\) so that
\[
\alpha\beta=\frac{A}{F},\quad
\alpha+\beta+1=\frac{C}{F},\quad
\gamma=-\frac{B+aC}{F(b-a)}
\]
transforms it into equation 80.

\SixthArticle{40}
With the aid of differential equation 80, several very remarkable theorems about our series can be derived, some general and some more special; and we do not doubt that many more, and more substantial ones, still lie hidden, reserved for further investigation. Let us present here those that we have so far been able to uncover.
\par\SourceLeaf{218}
Let us set $P=(1-x)^\mu P^{\prime}$; then
\[
\begin{aligned}
\frac{\mathrm{d}P}{\mathrm{d}x}&=-\mu(1-x)^{\mu-1}P^{\prime}+(1-x)^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\
\frac{\mathrm{dd}P}{\mathrm{d}x^2}&=\mu(\mu-1)(1-x)^{\mu-2}P^{\prime}-2\mu(1-x)^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\&\qquad+(1-x)^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}
\end{aligned}
\]
Substituting these values in equation 80 and dividing by $(1-x)^{\mu-1}$ gives
\[
\begin{aligned}
0={}&P^{\prime}\{\alpha\beta(1-x)+(\gamma-(\alpha+\beta+1)x)\mu-x(\mu\mu-\mu)\}\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{(\gamma-(\alpha+\beta+1)x)-2\mu x\}(1-x)\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}\{x-xx\}(1-x)
\end{aligned}
\]
Let us determine $\mu$ so that the multiplier of $P^{\prime}$ is divisible by $1-x$. This is achieved by setting either $\mu=0$ or $\mu=\gamma-\alpha-\beta$. The first assumption would teach us nothing new, but substitution of the latter value gives
\[
\begin{aligned}&0=P^{\prime}\{\alpha\beta-\alpha\gamma-\beta\gamma+\gamma\gamma\}-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-(2\gamma-\alpha-\beta+1)x\}\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}\{x-xx\}\end{aligned}
\]
or
\[
\begin{aligned}&0=P^{\prime}(\gamma-\alpha)(\gamma-\beta)-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-((\gamma-\alpha)+(\gamma-\beta)+1)x\}\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(x-xx)\end{aligned}
\]
which has exactly the same form as equation 80. Thus, since for $x=0$ we evidently have $P^{\prime}=1$ and $\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}-\mu=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma}$, it is clear that its solution is $P^{\prime}=F(\gamma-\alpha,\gamma-\beta,\gamma,x)$, so that in general
\[
\text{[82]}\qquad F(\gamma-\alpha,\gamma-\beta,\gamma,x)=(1-x)^{\alpha+\beta-\gamma}F(\alpha,\beta,\gamma,x)
\]
This is the source of the transformation of the series
\[
1+\frac{2\,.\,8}{9}x+\frac{3\,.\,8\,.\,10}{9\,.\,11}xx+\frac{4\,.\,8\,.\,10\,.\,12}{9\,.\,11\,.\,13}x^3+\text{etc.}=F(2,4,\tfrac{9}{2},x)
\]
into
\[
\begin{aligned}&(1-x)^{-\frac{3}{2}}\left(1+\frac{1\,.\,5}{2\,.\,9}x+\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,9\,.\,11}xx+\text{etc.}\right)\\&=(1-x)^{-\frac{3}{2}}F(\tfrac{5}{2},\tfrac{1}{2},\tfrac{9}{2},x)\end{aligned}
\]
which we had stated without proof in the Berlin Astronomical Ephemerides for 1814, p. 257 [Supplement to Articles 90 and 100 of the Theoria motus].

\SixthArticle{41}

Let us next set $P=x^\mu P^{\prime}$, so that
\[
\begin{aligned}
\frac{\mathrm{d}P}{\mathrm{d}x}&=\mu x^{\mu-1}P^{\prime}+x^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\
\frac{\mathrm{dd}P}{\mathrm{d}x^2}&=(\mu\mu-\mu)x^{\mu-2}P^{\prime}+2\mu x^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}+x^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}
\end{aligned}
\]
\SourceLeaf{219}
Substituting these values in 80 and dividing by $x^{\mu-1}$ gives
\[
\begin{aligned}
0={}&P^{\prime}\{\alpha\beta x-(\gamma-(\alpha+\beta+1)x)\mu-(1-x)(\mu\mu-\mu)\}\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-(\alpha+\beta+1)x+2\mu(1-x)\}x\\
&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(xx-x^3)
\end{aligned}
\]
The multiplier of $P^{\prime}$ in this formula becomes divisible by $x$ on setting $\mu=0$ or $\mu=1-\gamma$; the latter value gives
\[
\begin{aligned}
0={}&P^{\prime}(\alpha\beta+\alpha+\beta+1-2\gamma-\alpha\gamma-\beta\gamma+\gamma\gamma)\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}(2-\gamma-(\alpha+\beta+3-2\gamma)x)\\
&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(x-xx)
\end{aligned}
\]
Comparing this equation with 80, whose form is exactly similar, shows that what were $P$, $\alpha$, $\beta$, $\gamma$ there are $P^{\prime}$, $\alpha+1-\gamma$, $\beta+1-\gamma$, $2-\gamma$ here. Since we have given the general solution of that equation, it is evident that $P^{\prime}$ will have the form
\[
\begin{aligned}
P^{\prime}={}&MF(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&+NF(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
where $M$, $N$ denote constant quantities, or
\[
\begin{aligned}
&\text{[83]}\qquad F(\alpha,\beta,\gamma,x)\\&=Mx^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&+Nx^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
where the constants $M$, $N$ will depend on the elements $\alpha$, $\beta$, $\gamma$.

\SixthArticle{42}

From equation 82 follows
\[
\begin{aligned}
&F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\&=(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)\\[5pt]
&F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)\\&=x^{\gamma-1}F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
\Needspace{16\baselineskip}
Thus, setting
\[
\frac{1}{N}=f(\alpha,\beta,\gamma),\qquad-\frac{M}{N}=g(\alpha,\beta,\gamma)
\]
\SourceLeaf{220}
equation 83 becomes
\[
\begin{aligned}
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&=f(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma,x)\\
&\quad+g(\alpha,\beta,\gamma)(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
With the aid of formula 82, the same equation can also be given the form
\[
\begin{aligned}
&x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)=\\
&f(\alpha,\beta.\gamma)(1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha,\gamma-\beta,\gamma,x)
\\&+g(\alpha,\beta,\gamma)x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)
\end{aligned}
\]
or, dividing by \(x^{1-\gamma}\) and replacing \(\alpha,\beta,\gamma\) respectively by \(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma\),
\[
\begin{aligned}
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&\quad=g(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)F(\alpha,\beta,\gamma,x)\\
&\qquad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
Since this must be identical with the preceding formula, we have
\[
g(\alpha,\beta,\gamma)=f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)
\]
and therefore
\[
\begin{aligned}
\text{[84]}\quad &F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=f(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma,x)\\
&\quad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
\SixthArticle{43}
Now, to determine the nature of the function \(f(\alpha,\beta,\gamma)\), let us set \(x=0\). It is then evident that \(F(\alpha,\beta,\gamma,x)=1.\ x^{1-\gamma}=0\) whenever \(1-\gamma\) is a positive quantity. But by equation 48 we have
\[
F(\alpha,\beta,\alpha+\beta+1-\gamma,1)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Thus, under the same restriction, it has been proved that
\[
\text{[85]}\qquad f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
\Needspace{19\baselineskip}
We prove that this formula is general as follows.
\par\SourceLeaf{221}
Differentiating equation 84 gives
\[
\begin{aligned}
&-\frac{\alpha\beta}{\alpha+\beta+1-\gamma}F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&=\frac{\alpha\beta}{\gamma}f(\alpha,\beta,\gamma)F(\alpha+1,\beta+1,\gamma+1.\ x)\\
&\quad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}\\&\qquad\Bigl\{((1-\gamma)(1-x)-(\gamma-\alpha-\beta)x)F(1-\alpha,1-\beta,2-\gamma,x)\\
&\qquad+\frac{(1-\alpha)(1-\beta)}{2-\gamma}(x-xx)F(2-\alpha,2-\beta,3-\gamma,x)\Bigr\}
\end{aligned}
\]
But by formula IX of Article 10, replacing \(\alpha,\beta,\gamma\) by \(-\alpha,-\beta,1-\gamma\) gives
\[
\begin{aligned}
&(1-\gamma)(2-\gamma)F(-\alpha,-\beta,1-\gamma,x)\\&=(2-\gamma)(1-\gamma+(\alpha+\beta-1)x)F(1-\alpha,1-\beta,2-\gamma,x)\\
&\quad+(1-\alpha)(1-\beta)(x-xx)F(2-\alpha,2-\beta,3-\gamma,x)
\end{aligned}
\]
and the preceding equation consequently becomes
\[
\begin{aligned}
&F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&=-\frac{\alpha+\beta+1-\gamma}{\gamma}f(\alpha,\beta,\gamma)F(\alpha+1,\beta+1,\gamma+1.\ x)\\
&\quad-\frac{(\alpha+\beta+1-\gamma)(1-\gamma)}{\alpha\beta}f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}F(-\alpha,-\beta,1-\gamma,x)
\end{aligned}
\]
On the other hand, in equation 84, replacing \(\alpha,\beta,\gamma\) by \(\alpha+1,\beta+1,\gamma+1\) gives
\[
\begin{aligned}
&F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&\quad=f(\alpha+1,\beta+1,\gamma+1)F(\alpha+1,\beta+1,\gamma+1,x)\\
&\qquad+f(\alpha+1-\gamma,\beta+1-\gamma,1-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}F(-\alpha,-\beta,1-\gamma,x)
\end{aligned}
\]
Since it is readily seen that these two equations must be identical, we have in general
\[
f(\alpha+1,\beta+1,\gamma+1)=\frac{\alpha+\beta+1-\gamma}{-\gamma}f(\alpha,\beta,\gamma)
\]
or, replacing \(\alpha,\beta,\gamma\) by \(\alpha-1,\beta-1,\gamma-1\),
\[
\begin{aligned}
f(\alpha,\beta,\gamma)&=\frac{\alpha+\beta-\gamma}{1-\gamma}f(\alpha-1,\beta-1,\gamma-1)\\
&=\frac{\alpha+\beta-\gamma\,.\,\alpha+\beta-\gamma-1}{1-\gamma\,.\,2-\gamma}f(\alpha-2,\beta-2,\gamma-2)
\end{aligned}
\]
etc. From this it is easy to conclude that, in general, for any integer value of \(k\),
\[
f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha+\beta-\gamma-k)\Pi(k-\gamma)}.f(\alpha-k,\beta-k,\gamma-k)
\]
\par\SourceLeaf{222}
But whenever $1-(\gamma-k)$, or $k+1-\gamma$, is a positive quantity, we have proved (formula 85) that
\[
f(\alpha-k,\beta-k,\gamma-k)
=\frac{\Pi(\alpha+\beta-\gamma-k)\Pi(k-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Thus, since $k$ can always be taken large enough, whatever $\gamma$ may be, to make $k+1-\gamma$ a positive quantity, we have \textit{in general}
\[
f(\alpha,\beta,\gamma)
=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
and hence
\[
f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)
=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}
\]
so that our formula becomes
\[
\begin{aligned}[c]
[86]\quad &F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}F(\alpha,\beta,\gamma,x)\\
&\quad+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{1-\gamma}\\&\qquad(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
or, replacing $\gamma$ by $\alpha+\beta+1-\gamma$,
\[
\begin{aligned}[c]
[87]\quad &F(\alpha,\beta,\gamma,1-x)\\
&=\frac{\Pi(\gamma-1)\Pi(\gamma-\alpha-\beta-1)}{\Pi(\gamma-\alpha-1)\Pi(\gamma-\beta-1)}F(\alpha,\beta,\alpha+\beta+1-\gamma,x)\\
&\quad+\frac{\Pi(\gamma-1)\Pi(\alpha+\beta-\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{\gamma-\alpha-\beta}\\&\qquad(1-x)^{1-\gamma}F(1-\alpha,1-\beta,\gamma+1-\alpha-\beta,x)
\end{aligned}
\]

If preferred, one may write

in formula 86
\[
\begin{aligned}&\text{for }(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)\\&\ .\ .\ .\ .\ F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\end{aligned}
\]
in formula 87
\[
\begin{aligned}&\text{for }(1-x)^{1-\gamma}F(1-\alpha,1-\beta,\gamma+1-\alpha-\beta,x)\\&\ .\ .\ .\ .\ F(\gamma-\alpha,\gamma-\beta,\gamma+1-\alpha-\beta,x)\end{aligned}
\]

\SixthArticle{44}

Thus, whenever the fourth element in a series of our form is assigned a value between $0{,}5$ and $1$, its slower convergence can be remedied by the preceding formulas: they split it into two other similar series,
\SourceLeaf{223}
which converge the more rapidly, the more slowly the original series converged. But the special cases in which this transformation fails must be excepted, namely whenever, in the series to be transformed, the difference between the third element and the sum of the first two elements is an integer. For if, in formula 86, $\gamma$ $=0$ or is equal to a negative integer, $F(\alpha,\beta,\gamma,x)$ evidently becomes an unusable series (Article 2), and the factor $\Pi(\gamma-2)$ infinite. If, however, $\gamma$ is a positive integer greater than unity, $F(1-\alpha,1-\beta,2-\gamma,x)$ and $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$ become unusable series, and $\Pi(-\gamma)$ infinite. Finally, if $\gamma=1$, the two transformed series $F(\alpha,\beta,\gamma,x)$ and $F(1-\alpha,1-\beta,2-\gamma,x)$, or $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$, which therefore becomes identical with $F(\alpha,\beta,\gamma,x)$, do not suffer from this difficulty; nevertheless, the transformation is of no use, since each of the two transformed series is multiplied by the infinite coefficient $\Pi(-1)$. It will therefore be worthwhile to show how, in these cases too, slower convergence can be changed into more rapid convergence.

\SixthArticle{45}

Let $k$ be a positive integer (or also $=0$), and let us denote the first $k+1$ terms of the series $F(\alpha,\beta,\gamma,x)$ by $X$. The next term will be
\[
=\frac{\alpha.\alpha+1.\alpha+2\ .\ .\ .\ .\ \alpha+k.\beta.\beta+1.\beta+2\ .\ .\ .\ .\ \beta+k}
{1\ .\ 2\ .\ 3\ .\ .\ .\ .\ k+1.\gamma.\gamma+1.\gamma+2\ .\ .\ .\ .\ \gamma+k}x^{k+1}
\]
which can also be written as
\[
\frac{\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}\ .\
\frac{\Pi(\alpha+k)\Pi(\beta+k)}{\Pi(k+1)\Pi(\gamma+k)}x^{k+1}
\]
and similarly for the following terms. Hence it follows that
\[
\mathrm{I.}\qquad
\frac{\Pi(\alpha+\beta-\gamma)(\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\ .\ F(\alpha,\beta,\gamma,x)
\quad\text{can be expressed by}
\]
\[
\begin{aligned}&\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\ .\ X\\&+\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\\&\qquad\Sigma\left\{\frac{\Pi(\alpha+k+t)\Pi(\beta+k+t)}{\Pi(k+t+1)\Pi(\gamma+k+t)}x^{k+1+t}\right\}\end{aligned}
\]
if $t$ is understood to take all the values $0,1,2,3$ etc. to infinity.

Similarly, $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$ can be expressed by
\[
\frac{\Pi(1-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\Sigma\left(\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi t\,\Pi(1-\gamma+t)}x^t\right)
\]
with $t$ determined as before; and since $\Pi(1-\gamma)=(1-\gamma)\Pi(-\gamma)$ and $\Pi(\gamma-1)=-(1-\gamma)\Pi(\gamma-2)$, it is evident that
\SourceLeaf{224}
\[
\begin{aligned}[c]
\mathrm{II.}\qquad&\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&=-\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\\&\qquad\Sigma\left\{\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi t\,\Pi(1-\gamma+t)}x^{1+t-\gamma}\right\}
\end{aligned}
\]
Hence formula 86 can also be written as follows:
\[
\begin{aligned}[c]
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}X\\
&\quad+\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\\&\qquad\Sigma\Bigl\{\frac{\Pi(\alpha+k+t)\Pi(\beta+k+t)}{\Pi(k+t+1)\Pi(\gamma+k+t)}x^{k+1+t}
\\&\qquad-\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi t}x^{1+t-\gamma}\Bigr\}
\end{aligned}
\]
This expression immediately shows that each difference under the sign $\Sigma$ becomes $=0$ if $\gamma=-k$ is assumed. But since $\Pi(\gamma-1)$ also becomes an infinitely large quantity here, it is evident that the product can be finite. To express its value by finite quantities, let us first set $\gamma+k=\omega$, which gives
\[
\Pi(\gamma-1).\gamma.(\gamma+1)(\gamma+2)\ .\ .\ .\ .\ (\gamma+k-1)\omega=\Pi\omega
\]
or
\[
\Pi(\gamma-1)=\frac{\Pi\omega}{\omega(\omega-1)(\omega-2)\ .\ .\ .\ .\ (\omega-k)}
\]
\Needspace{15\baselineskip}
The essential point is therefore for us to see what
\[
\begin{aligned}&\frac{1}{\omega}\Bigl\{\frac{\Pi(\alpha-\gamma+t+\omega)\Pi(\beta-\gamma+t+\omega)}{\Pi(t-\gamma+1+\omega)\Pi(t+\omega)}x^{1+t-\gamma+\omega}\\&\qquad-\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi t}x^{1+t-\gamma}\Bigr\}\end{aligned}
\]
becomes as $\omega$ decreases towards zero. By known principles, however, this gives
\[
-\frac{\mathrm{d}U}{\mathrm{d}\gamma}
\]
if, for brevity, we set
\[
\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi(t-k-\gamma)}x^{1+t-\gamma}=U
\]
and regard $\gamma$ alone as variable. But this gives
\[
\begin{aligned}&\frac{\mathrm{d}U}{U\mathrm{d}\gamma}
=-\Psi(\alpha-\gamma+t)-\Psi(\beta-\gamma+t)\\&\qquad+\Psi(t-\gamma+1)+\Psi(t-k-\gamma)-\log x\end{aligned}
\]
Hence, for $\gamma=-k$, it follows that
\SourceLeaf{225}
\[
\begin{aligned}[c]
[88]\quad &F(\alpha,\beta,\alpha+\beta+1+k,1-x)\\
&=\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha+k)\Pi(\beta+k)}X\\
&\quad+\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha+k)\Pi(\beta+k)(-1)(-2)\ldotp\ldotp\ldotp\ldotp(-k)}\\&\qquad\Sigma\{(\log x\\
&\qquad+\Psi(\alpha+t+k)+\Psi(\beta+t+k)-\Psi(t+k+1)-\Psi t)
\\&\qquad\frac{\Pi(\alpha+t+k)\Pi(\beta+t+k)}{\Pi(t+k+1)\Pi t}x^{1+t+k}\}\\
&=\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha+k)\Pi(\beta+k)}X
\pm\frac{\Pi(\alpha+\beta+k)x^{1+k}}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(k+1)}Y
\end{aligned}
\]
where
\[
\begin{aligned}[c]
&Y=\{\log x+\Psi(\alpha+k)+\Psi(\beta+k)-\Psi(k+1)-\Psi(0)\}\\&\qquad F(\alpha+k+1,\beta+k+1,k+2,x)\\
&+A\frac{\alpha+k+1.\beta+k+1}{1. k+2}x\\
&+(A+B)\frac{\alpha+k+1.\alpha+k+2.\beta+k+1.\beta+k+2}{1.2. k+2. k+3}xx\\
&+(A+B+C)\\&\qquad\frac{\alpha+k+1.\alpha+k+2.\alpha+k+3.\beta+k+1.\beta+k+2.\beta+k+3}{1.2.3. k+2. k+3. k+4}x^3\\
&+\text{etc.}
\end{aligned}
\]
and
\[
\begin{aligned}[c]
A&=\frac{1}{\alpha+k+1}+\frac{1}{\beta+k+1}-\frac{1}{k+2}-1\\
B&=\frac{1}{\alpha+k+2}+\frac{1}{\beta+k+2}-\frac{1}{k+3}-\frac12\\
C&=\frac{1}{\alpha+k+3}+\frac{1}{\beta+k+3}-\frac{1}{k+4}-\frac13,\\
&\text{etc.}
\end{aligned}
\]
and the upper or lower sign is to be taken according as $k$ is an even or an odd number.

\SixthArticle{46}
Thus, this is how $F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)$ is transformed if $\gamma$ is $0$ or a negative integer. We can treat the case $\gamma=+1$ in exactly the same way; or, more briefly, we can set $k=-1$ in the preceding reasoning, whereby $X$ disappears entirely and we obtain:
\SourceLeaf{226}
\[
\begin{aligned}[c]
[89]\quad &F(\alpha,\beta,\alpha+\beta,1-x)\\
&=-\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)}
\\&\qquad\{\log x+\Psi(\alpha-1)+\Psi(\beta-1)-2\Psi(0)\}F(\alpha,\beta,1,x)\\
&\quad-\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)}
\{A\frac{\alpha.\beta}{1}x\\
&\quad+(A+B)\frac{\alpha.\alpha+1.\beta.\beta+1}{1.2.1.2}xx\\
&\quad+(A+B+C)\frac{\alpha.\alpha+1.\alpha+2.\beta.\beta+1.\beta+2}{1.2.3.1.2.3}x^3\\
&\quad+\text{etc.}\}
\end{aligned}
\]
where
\[
\begin{aligned}&A=\frac1\alpha+\frac1\beta-2,\\&
B=\frac1{\alpha+1}+\frac1{\beta+1}-\frac22.\\&
C=\frac1{\alpha+2}+\frac1{\beta+2}-\frac23,\\&\text{etc.}\end{aligned}
\]
Thus, for example, for $\alpha=\frac12$, $\beta=\frac12$, we obtain (compare formulas 52, 71)
\[
\begin{aligned}[c]
[90]\quad &F(\tfrac12,\tfrac12,1,1-x)\\
&=-\frac1\pi\log\tfrac1{16}x. F(\tfrac12,\tfrac12,1,x)\\
&\quad-\frac1\pi\{2.\frac{1.1}{2.2}x
\\&\qquad+(2+\tfrac13)\frac{1.1.3.3}{2.2.4.4}xx
\\&\qquad+(2+\tfrac13+\tfrac2{15})\frac{1.1.3.3.5.5}{2.2.4.4.6.6}x^3\\
&\qquad+(2+\tfrac4{3.4}+\tfrac4{5.6}+\tfrac4{7.8})
\frac{1.1.3.3.5.5.7.7}{2.2.4.4.6.6.8.8}x^4+\text{etc.}\}\\
&=-\frac1\pi\{\log\tfrac1{16}xF(\tfrac12,\tfrac12,1,x)
\\&\qquad+\tfrac12x+\tfrac{21}{64}xx+\tfrac{185}{768}x^3+\tfrac{18655}{98304}x^4\\
&\qquad+\tfrac{102501}{655360}x^5+\tfrac{1394239}{10485760}x^6+\text{etc.}\}
\end{aligned}
\]
Finally, the third case, where $\gamma$ is a positive integer greater than unity, need not be treated separately, since
\[
\begin{aligned}&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&=x^{\gamma-1}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
and the transformation of the series $F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)$ for $\gamma>1$ reduces of itself to the first case.

\Needspace{18\baselineskip}
\SixthArticle{47}
We turn to other transformations, among which the substitution $x=\frac{y}{y-1}$ shall take first place. This gives $\mathrm{d}x=-\frac{\mathrm{d}y}{(y-1)^2}$, and therefore
\[
\frac{\mathrm{d}P}{\mathrm{d}x}=-\frac{\mathrm{d}P}{\mathrm{d}y}(1-y)^2,
\quad\text{differentiating again gives}
\]
\[
\mathrm{d}\frac{\mathrm{d}P}{\mathrm{d}x}=-(1-y)^2\mathrm{d}\frac{\mathrm{d}P}{\mathrm{d}y}
+2(1-y)\mathrm{d}P,\quad\text{therefore}
\]
\[
\frac{\mathrm{dd}P}{\mathrm{d}x^2}=+(1-y)^4\frac{\mathrm{dd}P}{\mathrm{d}y^2}
-2(1-y)^3\frac{\mathrm{d}P}{\mathrm{d}y}
\]
\SourceLeaf{227}
On substituting these values, equation 80 becomes
\[
\begin{aligned}&0=\alpha\beta P+(1-y)(\gamma+(\alpha+\beta-1-\gamma)y)\frac{\mathrm{d}P}{\mathrm{d}y}\\&+(1-y)(y-yy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}\end{aligned}
\]
But to obtain an equation similar to 80, let us set $P=(1-y)^\mu P^{\prime}$, which gives
\[
\begin{aligned}[c]
\frac{\mathrm{d}P}{\mathrm{d}y}
&=-\mu(1-y)^{\mu-1}P^{\prime}+(1-y)^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\
\frac{\mathrm{dd}P}{\mathrm{d}y^2}
&=(\mu\mu-\mu)(1-y)^{\mu-2}P^{\prime}-2\mu(1-y)^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}
\\&\qquad+(1-y)^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}
\end{aligned}
\]
On substituting these expressions and dividing by $(1-y)^\mu$, this gives
\[
\begin{aligned}[c]
&0=P^{\prime}\{\alpha\beta-\mu(\gamma+(\alpha+\beta-1-\gamma)y+y(\mu\mu-\mu)\}\\
&+\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\{\gamma+(\alpha+\beta-1-\gamma)y-2\mu y\}(1-y)\\
&+\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\{y-yy\}(1-y)
\end{aligned}
\]
Let us determine $\mu$ so that the multiplier of $P^{\prime}$ becomes divisible by $1-y$. This is achieved by setting either $\mu=\alpha$ or $\mu=\beta$. The former value changes the preceding equation into
\[
\begin{aligned}&0=\alpha(\beta-\gamma)P^{\prime}+(\gamma-(\gamma+\alpha+1-\beta)y)\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\&+(y-yy)\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
or
\[
\begin{aligned}&0=\alpha(\gamma-\beta)P^{\prime}-(\gamma-(\gamma-\beta+\alpha+1)y)\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\&-(y-yy)\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
which must be satisfied so that, for $y=0$, $P^{\prime}=1$ and $\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}=\frac{\alpha(\gamma-\beta)}{\gamma}$. From this, however, $P^{\prime}=F(\alpha,\gamma-\beta,\gamma,y)$ is deduced, and therefore
\[
\begin{aligned}&[91]\quad F(\alpha,\beta,\gamma,x)=(1-y)^\alpha F(\alpha,\gamma-\beta,\gamma,y)\\&=(1-x)^{-\alpha}F(\alpha,\gamma-\beta,\gamma,-\tfrac{x}{1-x})\end{aligned}
\]
Had we adopted for $\mu$ the other value $\beta$, exactly the same procedure would have given
\[
[92]\quad F(\alpha,\beta,\gamma,x)=(1-x)^{-\beta}F(\beta,\gamma-\alpha,\gamma,-\tfrac{x}{1-x})
\]
\Needspace{11\baselineskip}
which formula also follows of itself from the preceding one merely by interchanging the elements $\alpha$, $\beta$. With the aid of the formula just found, the values of our series for negative values of the fourth element are always reduced to the values of similar series for positive values of the fourth element lying between $0$ and $1$, since
\[
F(\alpha,\beta,\gamma,-x)=(1+x)^{-\alpha}F(\alpha,\gamma-\beta,\gamma,\tfrac{x}{1+x})
\]
\SourceLeaf{228}

\SixthArticle{48}

It will be worthwhile to show how, with the aid of transformations 82,91, all the formulas collected in Article 5 can be deduced very easily from the binomial theorem alone. Formulas I---IV follow from it immediately. Formulas VI---IX follow of themselves if \(e^x\) is regarded as the limit of the power \(\left(1+\frac{x}{i}\right)^i\) or \(\left(1-\frac{x}{i}\right)^{-i}\), and \(\log x\) as the limit of \(i(x^{\frac{1}{i}}-1)\), as \(i\) increases to infinity. Further, from
\[
\begin{aligned}[c]
\cos n\varphi+\BareRoot{-1}.\sin n\varphi&=(\cos\varphi+\BareRoot{-1}.\sin\varphi)^n\\
\cos n\varphi-\BareRoot{-1}.\sin n\varphi&=(\cos\varphi-\BareRoot{-1}.\sin\varphi)^n
\end{aligned}
\]
formulas XVIII and XXII follow by subtraction and addition, and from these, by formula 82, XIX and XXIII immediately; from these again, by formula 91, XVI, XVII, XX and XXI are deduced. Setting \(t\) in place of \(nt\) and taking \(n\) infinite gives XI and XII from XVI and XX; taking \(n\) infinitely small gives XIII---XV from XVI---XVIII.

\SixthArticle{49}

The substitution \(x=\frac{1}{y}\) similarly gives
\[
\begin{aligned}&0=\alpha\beta P-(\alpha+\beta-1-(\gamma-2)y)y\frac{\mathrm{d}P}{\mathrm{d}y}\\&+(yy-y^3)\frac{\mathrm{d}\mathrm{d}P}{\mathrm{d}y^2}\end{aligned}
\]
Then setting \(P=y^\mu P^{\prime}\) gives
\[
\begin{aligned}[c]
&\mathrm{I.}\qquad 0=P^{\prime}(\alpha\beta-\mu(\alpha+\beta-1)\\&\qquad+\mu(\gamma-2)y+(\mu\mu-\mu)(1-y))\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}(\alpha+\beta-1-(\gamma-2)y-2\mu(1-y))y\\
&+(yy-y^3)\frac{\mathrm{d}\mathrm{d}P^{\prime}}{\mathrm{d}y^2}
\end{aligned}
\]
For the multiplier of \(P^{\prime}\) to become divisible by \(y\), either \(\mu=\alpha\) or \(\mu=\beta\) must be set; the former value produces
\[
\begin{aligned}&\mathrm{II.}\qquad
0=P^{\prime}\alpha(\gamma-\alpha-1)-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}(\beta-\alpha-1-(\gamma-2\alpha-2)y)\\&+(y-yy)\frac{\mathrm{d}\mathrm{d}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
whose \textit{particular} solution is
\[
P^{\prime}=F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y)
\]
\par\SourceLeaf{229}
Thus equation I is satisfied by the particular solution
\[
P=y^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y).
\]
and in the same way the other value \(\mu=\beta\) supplies another particular solution
\[
P=y^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,y)
\]
from which the general solution is obtained:
\[
\begin{aligned}&P=Ay^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y)\\&+By^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,y)\end{aligned}
\]
\Needspace{11\baselineskip}
where \(A,B\) denote constants, which, however, are not arbitrary but fully determined, since \(P\) is not the general solution of equation 80, but only a particular one. But so that determining the values of the constants \(A,B\) does not lead us into useless detours, we shall deduce the same equation in another way from what we have already developed.

In equation 91, setting \(-\frac{x}{1-x}=1-z\), and replacing in equation 86 \(\beta\) by \(\gamma-\beta\), \(\gamma\) by \(\alpha+1-\beta\), and \(x\) by \(z\), gives
\[
\begin{aligned}[c]
&(1-x)^\alpha F(\alpha,\beta,\gamma,x)\\&=
\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}F(\alpha,\gamma-\beta,\alpha+1-\beta,z)\\
&+\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}z^{\beta-\alpha}F(\beta,\gamma-\alpha,\beta+1-\alpha,z)
\end{aligned}
\]
But by equations 91, 92,
\[
\begin{aligned}[c]
&F(\alpha,\gamma-\beta,\alpha+1-\beta,z)\\&=(1-z)^{-\alpha}F\left(\alpha,\alpha+1-\gamma,\alpha+1-\beta,-\frac{z}{1-z}\right)\\[5pt]
&F(\beta,\gamma-\alpha,\beta+1-\alpha,z)\\&=(1-z)^{-\beta}F\left(\beta,\beta+1-\gamma,\beta+1-\alpha,-\frac{z}{1-z}\right)
\end{aligned}
\]
On substituting these, as well as \(z=\frac{1}{1-x}\), \(1-z=-\frac{x}{1-x}\), \(-\frac{z}{1-z}=\frac{1}{x}\), we have
\[
\begin{aligned}[c]
&[93]\qquad F(\alpha,\beta,\gamma,x)\\&=
\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}(-x)^{-\alpha}F\left(\alpha,\alpha+1-\gamma,\alpha+1-\beta,\frac{1}{x}\right)\\
&+\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}(-x)^{-\beta}F\left(\beta,\beta+1-\gamma,\beta+1-\alpha,\frac{1}{x}\right)
\end{aligned}
\]
which agrees with the equation found above on setting
\[
\begin{aligned}[c]
A&=\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}(-1)^\alpha\\
B&=\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}(-1)^\beta
\end{aligned}
\]
\SourceLeaf{230}
where it should be noted that
\[
\begin{array}{rcl}
(-1)^\alpha&=&\cos\alpha k\pi+\BareRoot{-1}\,.\sin\alpha k\pi\\
(-1)^\beta&=&\cos\beta k\pi+\BareRoot{-1}\,.\sin\beta k\pi
\end{array}
\]
with \(k\) denoting any odd integer without further specification.

\SixthArticle{50}
By equation 93, the value of our function for values of the fourth element greater than unity is reduced to the case where the fourth element is less than unity. At the same time, it is evident that \textit{negative} values of the fourth element greater than unity always correspond to one real value of the function \(F\), whereas positive values can correspond to a real value of the function only when \(\alpha\) and \(\beta\) are either integers or rational fractions whose denominators are odd; in the remaining cases, \(F(\alpha,\beta,\gamma,x)\) admits only imaginary values for a positive value of \(x\) greater than unity.

\SixthArticle{51}
The relations among several functions \(F\) developed so far have all been linear: we add another of a different kind. Let
\[
\begin{array}{rcl}
P&=&F(\alpha,\beta,\gamma,x)\\
Q&=&x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
R&=&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)
\end{array}
\]
so that \(P,\ Q.\ R\) are three particular solutions of equation 80, or
\[
\begin{aligned}
\mathrm{I.}\quad&0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dP}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}P}{\mathrm dx^2}\\[4pt]
\mathrm{II.}\quad&0=\alpha\beta Q-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dQ}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}Q}{\mathrm dx^2}\\[4pt]
\mathrm{III.}\quad&0=\alpha\beta R-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dR}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}R}{\mathrm dx^2}
\end{aligned}
\]
Multiplying the first equation by \(Q\) and the second by \(P\), and subtracting, gives
\[
\begin{aligned}&0=(\gamma-(\alpha+\beta+1)x)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}\\&+(x-xx)\frac{Q\mathrm{dd}P-P\mathrm{dd}Q}{\mathrm dx^2}\end{aligned}
\]
This equation, when multiplied by \(x^{\gamma-1}(1-x)^{\alpha+\beta-\gamma}\), becomes integrable and yields
\SourceLeaf{231}
\[
[94]\qquad A=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}
\]
Exactly the same procedure gives
\[
\begin{array}{rl}
[95]&B=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\dfrac{R\mathrm dQ-Q\mathrm dR}{\mathrm dx}\\[11pt]
[96]&C=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\dfrac{R\mathrm dP-P\mathrm dR}{\mathrm dx}
\end{array}
\]
The constants \(A,\ B,\ C\) are easily determined by the following method.

For \(x=0\), \(P=1\); further, \(x^\gamma Q=xF(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\) becomes \(=0\) for \(x=0\); its differential divided by \(\mathrm dx\), namely \(\gamma x^{\gamma-1}Q+x^\gamma\frac{\mathrm dQ}{\mathrm dx}\), however, becomes \(=1\); hence \(\frac{x^\gamma\mathrm dQ}{\mathrm dx}=1-\gamma\) follows for \(x=0\), and therefore
\[
A=\gamma-1
\]
To determine \(B\) and \(C\) as well, let us return to the equation
\[
R=f(\alpha,\beta,\gamma)P+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)Q
\]
which, on differentiation, gives
\[
\frac{\mathrm dR}{\mathrm dx}=f(\alpha,\beta,\gamma)\frac{\mathrm dP}{\mathrm dx}+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\frac{\mathrm dQ}{\mathrm dx}
\]
Multiplying the first by \(\frac{\mathrm dQ}{\mathrm dx}\) and the second by \(Q\), and subtracting, gives
\[
\frac{Q\mathrm dR-R\mathrm dQ}{\mathrm dx}=f(\alpha,\beta,\gamma)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}\quad\mbox{therefore}
\]
\[
B=(1-\gamma)f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(1-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Similarly, multiplying the former equation by \(\frac{\mathrm dP}{\mathrm dx}\) and the latter by \(P\), subtraction gives
\[
\frac{R\mathrm dP-P\mathrm dR}{\mathrm dx}=f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}
\]
and therefore
\[
\begin{aligned}&C=(\gamma-1)f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}\end{aligned}
\]
If preferred, these three equations can also be written so that the derivatives \(\frac{\mathrm dP}{\mathrm dx},\ \frac{\mathrm dQ}{\mathrm dx},\ \frac{\mathrm dR}{\mathrm dx}\) are expressed by finite functions; thus, for example, formula 96 becomes
\SourceLeaf{232}
\[
\begin{aligned}
{}[97]\quad&\frac1\gamma F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&\qquad F(\alpha+1,\beta+1,\gamma+1,x)\\
&+\frac1{\alpha+\beta+1-\gamma}F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\&\qquad F(\alpha,\beta,\gamma,x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-1)}{\Pi\alpha\Pi\beta}x^{-\gamma}(1-x)^{\gamma-\alpha-\beta-1}
\end{aligned}
\]
\SixthArticle{52}
Denoting the function $F(-\alpha,-\beta,1-\gamma,x)$ by $S$ will give
\[
0=\alpha\beta S-(1-\gamma+(\alpha+\beta-1)x)\frac{\mathrm dS}{\mathrm dx}-(x-xx)\frac{\mathrm{dd}S}{\mathrm dx^2}
\]
Combining this equation with I of the preceding article gives
\[
0=\alpha\beta\left(\frac{S\mathrm dP+P\mathrm dS}{\mathrm dx}\right)
-(1-2x)\frac{\mathrm dP}{\mathrm dx}\mathbin{.}\frac{\mathrm dS}{\mathrm dx}
-(x-xx)\frac{\mathrm dS\mathrm{dd}P+\mathrm dP\mathrm{dd}S}{\mathrm dx^2}
\]
which is integrable and yields
\[
\mathrm{Const.}=\alpha\beta PS-(x-xx)\frac{\mathrm dP}{\mathrm dx}\mathbin{.}\frac{\mathrm dS}{\mathrm dx}
\]
The value of the constant quantity $=\alpha\beta$, as follows of itself from $x=0$. If you prefer a finite form, you have
\[
\begin{aligned}
{}[98]\quad&F(\alpha,\beta,\gamma,x)F(-\alpha,-\beta,1-\gamma,x)\\
&-\frac{\alpha\beta}{\gamma-\gamma\gamma}\\&\qquad(x-xx)F(\alpha+1,\beta+1,\gamma+1,x)\\&\qquad F(1-\alpha,1-\beta,2-\gamma,x)=1
\end{aligned}
\]
Transforming each of the four functions here according to formula 82, and then writing $\gamma-\alpha,\gamma-\beta$ for $\alpha,\beta$, you will have
\[
\begin{aligned}
{}[99]\quad&(1-x)F(\alpha,\beta,\gamma,x)F(1-\alpha,1-\beta,1-\gamma,x)\\
&-\frac{\gamma-\alpha\mathbin{.}\gamma-\beta}{\gamma-\gamma\gamma}\\&\qquad xF(\alpha,\beta,\gamma+1,x)F(1-\alpha,1-\beta,2-\gamma,x)=1
\end{aligned}
\]

\Needspace{18\baselineskip}
\begin{center}\textit{Some special theorems.}\end{center}
\SixthArticle{53}
All the relations we have derived so far are most general in that the elements $\alpha,\beta,\gamma$ are subject to no conditions. We have, however, also found several others that presuppose special conditions between the elements $\alpha,\beta,\gamma$: undoubtedly many more still lie hidden, and perhaps even those we shall give here may in future be derived from higher principles.
\par\SourceLeaf{233}
First, in equation 80, let us set $x=\frac{4y}{(1+y)^2}$; then
\[
\mathrm dx=\mathrm dy\mathbin{.}\frac{4(1-y)}{(1+y)^3}
\]
and therefore
\[
\begin{aligned}
\frac{\mathrm dP}{\mathrm dx}&=\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(1+y)^3}{4(1-y)}\\
\frac{\mathrm{dd}P}{\mathrm dx}&=\mathrm d\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(1+y)^3}{4(1-y)}\\&\qquad+\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(2-y)(1+y)^2}{2(1-y)^2}\mathrm dy\\
\frac{\mathrm{dd}P}{\mathrm dx^2}&=\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac{(1+y)^6}{16(1-y)^2}\\&\qquad+\frac{(2-y)(1+y)^5}{8(1-y)^3}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}
\end{aligned}
\]
That equation consequently becomes
\[
\begin{aligned}
0={}&\alpha\beta P\\
&-(\gamma(1+y)^2-4(\alpha+\beta+1)y)\frac{1+y}{4(1-y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}\\
&-\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac{y(1+y)^2}4
-\frac{y(2-y)(1+y)}{2(1-y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}
\end{aligned}
\]
or
\[
\begin{aligned}
&0=4\alpha\beta(1-y)P\\
&-(\gamma(1+y)^2-4(\alpha+\beta+1)y-2y(2-y)(1+y))\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)(1+y)^2\frac{\mathrm{dd}P}{\mathrm dy^2}\\
&0=4\alpha\beta(1-y)P\\
&-(1+y)(\gamma-(4\alpha+4\beta-2\gamma)y+(\gamma-2)yy)\frac{\mathrm dP}{\mathrm dy}\\
&-(1+y)^2(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
Setting $P=(1+y)^{2\alpha}Q$ gives
\[
\begin{aligned}
\mathrm I.\quad 0={}&2\alpha(2\beta-\gamma+(2\alpha+1-\gamma)y)Q\\
&-(\gamma-(4\beta-2\gamma)y+(\gamma-4\alpha-2)yy)\frac{\mathrm dQ}{\mathrm dy}\\
&-(y-yy)(1+y)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Now, on supposing $\beta=\alpha+\frac12$, this equation takes the following form:
\[
\begin{aligned}
0={}&2\alpha(2\alpha+1-\gamma)Q\\
&-(\gamma-(4\alpha+2-\gamma)y)\frac{\mathrm dQ}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
whose solution is
\[
Q=F(2\alpha,2\alpha+1-\gamma,\gamma,y)
\]
\SourceLeaf{234}
so that the result is
\[
\begin{aligned}&[100]\quad(1+y)^{2\alpha}F(2\alpha,2\alpha+1-\gamma,\gamma,y)\\&=F(\alpha,\alpha+\tfrac12,\gamma,\tfrac{4y}{(1+y)^2})\end{aligned}
\]
\SixthArticle{54}
If instead of the relation $\beta=\alpha+\frac12$ we adopt $\gamma=2\beta$, equation I of the preceding article becomes
\[
\begin{aligned}
0={}&2\alpha(2\alpha+1-2\beta)yQ\\
&-(2\beta-(4\alpha+2-2\beta)yy)\frac{\mathrm dQ}{\mathrm dy}\\
&-y(1-yy)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Now setting $yy=z$ gives
\[
\begin{aligned}
\frac{\mathrm dQ}{\mathrm dy}&=2y\frac{\mathrm dQ}{\mathrm dz}\\
\frac{\mathrm{dd}Q}{\mathrm dy^2}&=4yy\frac{\mathrm{dd}Q}{\mathrm dz^2}+\frac{2\mathrm dQ}{\mathrm dz}
\end{aligned}
\]
and therefore
\[
\begin{aligned}
0={}&\alpha(\alpha+\tfrac12-\beta)Q\\
&-(\beta+\tfrac12-(2\alpha+\tfrac32-\beta)z)\frac{\mathrm dQ}{\mathrm dz}\\
&-(z-zz)\frac{\mathrm{dd}Q}{\mathrm dz^2}
\end{aligned}
\]
whose solution is
\[
Q=F(\alpha,\alpha+\tfrac12-\beta,\beta+\tfrac12,z)
\]
so we have
\[
\begin{aligned}&[101]\quad(1+y)^{2\alpha}F(\alpha,\alpha+\tfrac12-\beta,\beta+\tfrac12,yy)\\&=F(\alpha,\beta,2\beta,\tfrac{4y}{(1+y)^2})\end{aligned}
\]
\SixthArticle{55}
Secondly, let us set $x=4y-4yy$; then
\[
\begin{aligned}
\mathrm dx&=4\mathrm dy(1-2y)\\
\frac{\mathrm dP}{\mathrm dx}&=\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac1{4(1-2y)}\\
\frac{\mathrm{dd}P}{\mathrm dx^2}&=\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac1{16(1-2y)^2}
+\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac1{8(1-2y)^3}
\end{aligned}
\]
and equation 80 consequently becomes
\SourceLeaf{235}
\[
\begin{aligned}
&0=4\alpha\beta P\\
&-(\gamma-(4\alpha+4\beta+2)y+(4\alpha+4\beta+2)yy)\frac1{(1-2y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
To remove the fraction in the second term, $\gamma=\alpha+\beta+\frac12$ must be set, giving
\[
\begin{aligned}
0={}&4\alpha\beta P\\
&-(\alpha+\beta+\tfrac12-(2\alpha+2\beta+1)y)\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
whose solution is
\[
P=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)
\]
so we have
\[
\begin{aligned}&[102]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,4y-4yy)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)\end{aligned}
\]
If in this equation we were to change $y$ into $1-y$, the result would be
\[
F(\alpha,\beta,\alpha+\beta+\tfrac12,4y-4yy)=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,1-y)
\]
from which the paradox seems to follow:
\[
F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,1-y)
\]
This equation is certainly false. To resolve this, we must remember to distinguish carefully between the two meanings of the symbol $F$, according as it represents \textit{either} the function whose nature is expressed by differential equation 80, \textit{or} merely the sum of the infinite series. The latter always gives a fully determined quantity as long as the fourth element lies between $-1$ and $+1$; but you must take care not to exceed these bounds, since otherwise no meaning at all remains. The former meaning, however, represents a general function, which always changes according to the law of continuity when the fourth element changes in a continuous flow, whether you assign it real or imaginary values, provided that you always avoid the values 0 and 1. It follows that, in the latter sense, the function can acquire unequal values for equal values of the fourth element, after passing, or rather returning, through imaginary quantities; the value represented by the \textit{series} $F$
\SourceLeaf{236}
is only one of these. There is therefore no contradiction at all in \textit{some} value of the function $F(\alpha,\beta,\alpha+\beta+\frac12,4y-4yy)$ being equal to $F(2\alpha,2\beta,\alpha+\beta+\frac12,y)$, while \textit{another} value becomes $=F(2\alpha,2\beta,\alpha+\beta+\frac12,1-y)$; and it would be just as absurd to infer from this that these values are equal as to infer from $\mathrm{Arc.\ sin}\frac12=30^{0}$, $\mathrm{Arc.\ sin}\frac12=150^{0}$ that $30^{0}=150^{0}$. --- But if we take the symbol $F$ in the less general meaning, namely as representing only the sum of the series $F$, the arguments by which we derived equation 102 necessarily suppose that $y$ increases from the value 0 only until $x=1$ is reached, that is, as far as $y=\frac12$. At this very point, however, the \textit{continuity} of the series $P=F(\alpha,\beta,\alpha+\beta+\frac12,4y-4yy)$ is interrupted, since $\frac{\mathrm dP}{\mathrm dy}$ clearly jumps suddenly from a positive (finite) value to a negative one. Thus, in this meaning, equation 102 cannot be extended beyond the bounds from $y=\frac12-\BareRoot{\frac12}$ to $y=\frac12$. If you prefer, you can also express the same equation as follows:
\[
\begin{aligned}&[103]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,x)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\sqrt{1-x}}2)\end{aligned}
\]
or as follows:
\[
\begin{aligned}&[104]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,1-x)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\end{aligned}
\]
which yields the following corollary (formula 48):
\[
\begin{aligned}
{}[105]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac12)&=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12)}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)}\\
&=\frac{\Pi(\alpha+\beta-\tfrac12)\BareRoot{\pi}}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)}
\end{aligned}
\]
\SixthArticle{56}
Applying formula 87 to equation 104 gives
\[
\begin{aligned}&[106]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&=AF(\alpha,\beta,\tfrac12,x)+B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
which shows that the series
\[
F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-t}2)
\]
can be represented by the series
\[
\begin{aligned}&A+Bt+A\frac{\alpha\mathbin{.}\beta}{1\mathbin{.}\tfrac12}\mathbin{.}tt\\&+B\frac{\alpha+\tfrac12\mathbin{.}\beta+\tfrac12}{1\mathbin{.}\tfrac32}t^3\\&+A\frac{\alpha\mathbin{.}\alpha+1\mathbin{.}\beta\mathbin{.}\beta+1}{1\mathbin{.}2\mathbin{.}\tfrac12\mathbin{.}\tfrac32}t^4+\text{etc.}\end{aligned}
\]
setting, for brevity,
\SourceLeaf{237}
\[
\begin{aligned}&A=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12)}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)},\\&
B=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac32)}{\Pi(\alpha-1)\Pi(\beta-1)}\end{aligned}
\]
From this it may be concluded that
\[
\begin{aligned}&[107]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=AF(\alpha,\beta,\tfrac12,x)-B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
If anyone should find this conclusion insufficiently justified (although it would not be difficult to put it beyond all doubt), we could reach the same equation in the following way. Equation 87 gives
\[
\begin{aligned}
&F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=CF(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\
&\quad+D\left(\frac{1-x}4\right)^{\frac12-\alpha-\beta}F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)
\end{aligned}
\]
setting, for brevity,
\[
\begin{aligned}&C=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12-\alpha-\beta)}{\Pi(\alpha-\beta-\tfrac12)\Pi(\beta-\alpha-\tfrac12)},\\&
D=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(\alpha+\beta-\tfrac32)}{\Pi(2\alpha-1)\Pi(2\beta-1)}\end{aligned}
\]
But equation 104 easily gives
\[
\begin{aligned}
&F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)\\&=F(\tfrac12-\alpha,\tfrac12-\beta,\tfrac32-\alpha-\beta,1-x)\\
&=EF(\tfrac12-\alpha,\tfrac12-\beta,\tfrac12,x)\\&\qquad+G\BareRoot{x}\mathbin{.}F(1-\alpha,1-\beta,\tfrac32,x)
\end{aligned}
\]
setting, for brevity,
\[
\begin{aligned}&E=\frac{\Pi(\tfrac12-\alpha-\beta)\Pi(-\tfrac12)}{\Pi(-\alpha)\Pi(-\beta)},\\&
G=\frac{\Pi(\tfrac12-\alpha-\beta)\Pi(-\tfrac32)}{\Pi(-\tfrac12-\alpha)\Pi(-\tfrac12-\beta)}\end{aligned}
\]
From this, equation 82 again gives
\[
\begin{aligned}
&F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)\\
&\quad=E(1-x)^{\alpha+\beta-\frac12}F(\alpha,\beta,\tfrac12,x)\\&\qquad+G\BareRoot{x}\mathbin{.}(1-x)^{\alpha+\beta-\frac12}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)
\end{aligned}
\]
On substituting these, and setting
\[
AC+DE2^{2\alpha+2\beta-1}=M,\quad BC+DG2^{2\alpha+2\beta-1}=N
\]
the result is
\[
\begin{aligned}&F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=MF(\alpha,\beta,\tfrac12,x)+N\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
whose \textit{form} agrees with equation 107. Now we could indeed derive from the nature of the function $\Pi$ alone that $M=A$, $N=-B$, since it is easily shown by equations 55, 56 that
\[
\begin{aligned}&C=\frac{\cos(\alpha-\beta)\pi}{\cos(\alpha+\beta)\pi},\\&
\frac{DE2^{2\alpha+2\beta-1}}A=-\frac{2\sin\alpha\pi\sin\beta\pi}{\cos(\alpha+\beta)\pi},\\&
\frac{DG2^{2\alpha+2\beta-1}}B=-\frac{2\cos\alpha\pi\cos\beta\pi}{\cos(\alpha+\beta)\pi},\end{aligned}
\]
\SourceLeaf{238}
but even this work is unnecessary. For setting $x=0$ clearly requires
\[
M=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac12)=A
\]
while differentiating that equation gives
\[
\begin{aligned}
&x^{-\frac12}\frac{\alpha\beta}{\alpha+\beta+\tfrac12}F(2\alpha+1,2\beta+1,\alpha+\beta+\tfrac32,\tfrac{1+\BareRoot{x}}2)\\
&\quad=2\alpha\beta MF(\alpha+1,\beta+1,\tfrac32,x)\\
&\qquad+\tfrac23(\alpha+\tfrac12)(\beta+\tfrac12)N\BareRoot{x}\mathbin{.}F(\alpha+\tfrac32,\beta+\tfrac32,\tfrac52,x)\\&\qquad+\tfrac12Nx^{-\frac12}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)
\end{aligned}
\]
from which, on setting $x=0$, follows
\[
\begin{aligned}
N&=\frac{2\alpha\beta}{\alpha+\beta+\tfrac12}F(2\alpha+1,2\beta+1,\alpha+\beta+\tfrac32,\tfrac12)\\
&=\frac{2\alpha\beta}{\alpha+\beta+\tfrac12}\mathbin{.}\frac{\Pi(\alpha+\beta+\tfrac12)\Pi(-\tfrac12)}{\Pi\alpha\Pi\beta}\\
&=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac32)}{\Pi(\alpha-1)\Pi(\beta-1)}=-B
\end{aligned}
\]

\SixthArticle{57}
Thus, by combining equations 106, 107, we have
\[
\begin{aligned}
{}[108]\quad&2AF(\alpha,\beta,\tfrac12,x)\\
&\quad=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&\qquad+F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)
\end{aligned}
\]
\[
\begin{aligned}
{}[109]\quad&2B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\\
&\quad=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&\qquad-F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)
\end{aligned}
\]
Changing in equation 109 $\alpha$ to $\alpha-\frac12$, and $\beta$ to $\beta-\frac12$, you will easily see that the result is
\[
\begin{aligned}
{}[110]\quad&\frac{\alpha-\tfrac12\mathbin{.}\beta-\tfrac12}{\alpha+\beta-\tfrac12}A\BareRoot{x}\mathbin{.}F(\alpha,\beta,\tfrac32,x)\\
&\quad=F(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&\qquad-F(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\tfrac{1-\BareRoot{x}}2)
\end{aligned}
\]

\clearpage\selectlanguage{english}\fancyhead[L]{\small REMARKS.}\pdfbookmark[0]{Remarks}{en-nachlass-bemerkungen}\hypertarget{en-nachlass-bemerkungen}{}\zlabel{en-nachlass-bemerkungen}\SourceLeaf{239}
\begin{center}\textbf{REMARKS.}\par\smallskip\rule{.15\linewidth}{.4pt}\end{center}
In the manuscript, the \textit{Determinatio seriei nostrae per aequationem differentialem etc.} forms the second part of a paper entitled \lq\textit{Disquisitiones generales circa functiones a serie infinita $1+\frac{\alpha.\beta}{1.\gamma}x+$ etc. pendentes auctore} \textsc{Carolo Friderico Gauss} \textit{societati regiae traditae Nov.} 1811.\rq\ After a fuller development of its details, the first part became the well-known paper published in 1812 on January 30. The 27 articles thereby became 37, and the 65 numbered equations were increased to 79. In the manuscript, the numbers of the articles and equations of the second part continue those of the first; for the reader's convenience, however, they have been continued after those of the published paper, and the references that occur have also been related to that paper.

The personal copy of the printed paper \textit{Disqu. gen. circa seriem etc.} contains the following annotation to Article 28:
\[
\begin{aligned}&\textit{The best definition of }\Pi\textit{ is that}\\&
\Pi m=\int_{-\infty}^{+\infty}e^{(m+1)x}e^{-e^x}\,\mathrm dx\end{aligned}
\]
and also equation 58 in this form:
\[
\begin{aligned}&[58]\qquad \log\Pi z=(z+\tfrac12)\log z-z+\tfrac12\log2\pi\\&+\tfrac16.\tfrac12 P+\tfrac18.\tfrac23 Q+\tfrac1{10}.\tfrac34 R\\&+\tfrac1{12}.\tfrac45 S+\text{etc.}\end{aligned}
\]
which can be derived directly from 61, 62 and 57.

In a notebook, with the aid of equation 58 in \textsc{Euler}'s form, the value of $\log\Pi(10+i)$ and, from it, that of $\log\Pi i$ are calculated as
$9{,}7173075-17^{0}16^{\prime}57^{\prime\prime}693\,i$ and
$\Pi i=+0{,}4980156-0{,}1549496i$ (after the year 1847).

Article 48 is reproduced here as it must be read in the manuscript after repeated crossings-out of words and entire sentences; according to the author's intention, however, the words \lq\textit{e solo theoremate binomiali}\rq\ should probably still be omitted.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.4\linewidth}{.4pt}\end{center}

\clearpage\fancyhead[L]{\small REVIEW.}\pdfbookmark[0]{Reviews. 1815 July 1.}{en-anzeige-1815-pfaff}\hypertarget{en-anzeige-1815-pfaff}{}\zlabel{en-anzeige-1815-pfaff}\SourceLeaf{240}
\begin{center}\textbf{R E V I E W S.}\par\bigskip
\rule{.85\linewidth}{.4pt}\par
Göttingische gelehrte Anzeigen.\quad1815 July 1.\par
\rule{.85\linewidth}{.4pt}\end{center}
Professor \textsc{Gauss} has presented to the Royal Society a manuscript paper by Professor \textsc{Pfaff} of Halle, entitled:
\begin{center}\textit{Methodus generalis, aequationes differentiarum partialium, nec non aequationes differentiales vulgares, utrasque primi ordinis, inter quotcunque variabiles, complete integrandi.}\end{center}
The theory of first-order partial differential equations is known to owe two important extensions to \textsc{Lagrange}: their general integration either when, with any number of variables, they contain the partial derivatives only linearly, or, without restriction on their form, when there are only three variables. Until now, work had not really advanced beyond these two cases, and the method used by \textsc{Lagrange} for partial differential equations in three variables would present particular difficulties with a larger number. We must therefore regard it as a remarkable enrichment of the integral calculus that the perceptive author of the present paper has succeeded in finding the general integration of first-order partial differential equations for \textit{every} number of variables. In this investigation he has chosen a path of his own\SourceLeaf{241}%
 and connected it with another, no less interesting branch of the integral calculus: the theory of ordinary differential equations (of the first order) between more than two variables, whose true nature, as is known, \textsc{Monge} was the first to teach us, although this geometer completed their integration only for the simplest cases. Mr. \textsc{Pfaff} gives the general integration of this kind of differential equation, and that of partial differential equations then appears only as a special case of it. These investigations \textit{presuppose} the general integration of differential equations of every order between two variables. This is entirely appropriate, just as the general solution of algebraic equations is postulated in the higher parts of mathematics.

We believe we shall do those interested in higher mathematics a welcome service by placing this beautiful extension of the integral calculus at their disposal through the present review. An extract from the paper, which occupies 144 quarto pages, in which we followed the author step by step and passed over nothing essential, would, of course, far exceed the space allowed us. We shall therefore try, keeping only to the \textit{subject itself}, to bring out the essentials in a somewhat different presentation, so that knowledgeable readers can fully make them their own.

The main operation in the whole undertaking must be regarded as the reduction of a differential expression
\[
\Omega=p\,\mathrm dx+p^{\prime}\mathrm dx^{\prime}+p^{\prime\prime}\mathrm dx^{\prime\prime}+\text{etc.}+p^{(n-1)}\mathrm dx^{(n-1)}
\]
where each coefficient $p,p^{\prime},p^{\prime\prime}$ etc. is a function of the variables $x,x^{\prime},x^{\prime\prime}$ etc., to the form
\[
\Omega=\lambda(q\,\mathrm dy+q^{\prime}\mathrm dy^{\prime}+q^{\prime\prime}\mathrm dy^{\prime\prime}+\text{etc.}+q^{(n-2)}\mathrm dy^{(n-2)});
\]
such that $\lambda,y,y^{\prime},y^{\prime\prime}$ etc. are functions of $x,x^{\prime},x^{\prime\prime}$ etc., whereas $q,q^{\prime},q^{\prime\prime}$ etc. are functions of $y,y^{\prime},y^{\prime\prime}$ etc., and the number of these latter variables is one less than the number of variables $x,x^{\prime},x^{\prime\prime}$ etc.

This transformation, which we shall denote by (I) for brevity, is restricted to the case where $n$ is an even number. We shall explain below\SourceLeaf{242}%
 how it is to be carried out, and shall assume it here for the moment so as not to interrupt the overview.
\par
In the case where $n$ is an odd number, transformation I would be possible only under special conditions between the coefficients $p,p^{\prime},p^{\prime\prime}.\,.\,.$; in general, however, $\Omega$ can in this case be brought to the form
\[
p^{*}\mathrm{d}x+\lambda(q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{etc.}
+q^{(n-3)}\mathrm{d}y^{(n-3)})
\]
For the moment, regard $x$ in $\Omega$ as constant, and under this assumption use (I) to transform
\[
p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\mathrm{etc.}
+p^{(n-1)}\mathrm{d}x^{(n-1)}
\]
where the number of variables $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}.\,.\,.$ will now be even, into
\[
\lambda(q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{etc.}
+q^{(n-3)}\mathrm{d}y^{(n-3)})=\lambda\Omega^{\prime}
\]
Here, then, $q,q^{\prime},q^{\prime\prime}$ etc. will be functions of $y,y^{\prime},y^{\prime\prime}$ etc., while these, like $\lambda$, will be functions of $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}.\,.\,.\,.$. Of these quantities, however, the first, $x$, must be treated as constant in order to obtain, by expanding $\lambda\Omega^{\prime}$,
\[
p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\mathrm{etc.}
\]
The additional term that arises if $x$ is also regarded as variable in that expansion is
\[
=(q\cdot\frac{\mathrm{d}y}{\mathrm{d}x}
+q^{\prime}\cdot\frac{\mathrm{d}y^{\prime}}{\mathrm{d}x}
+q^{\prime\prime}\cdot\frac{\mathrm{d}y^{\prime\prime}}{\mathrm{d}x}+\mathrm{etc.})\lambda\mathrm{d}x
\]
Thus, to obtain the form above, one need only set
\[
p^{*}=p-\lambda(q\cdot\frac{\mathrm{d}y}{\mathrm{d}x}
+q^{\prime}\cdot\frac{\mathrm{d}y^{\prime}}{\mathrm{d}x}
+q^{\prime\prime}\cdot\frac{\mathrm{d}y^{\prime\prime}}{\mathrm{d}x}+\mathrm{etc.})
\]
We shall denote this transformation of $\Omega$ into $p^{*}\mathrm{d}x+\lambda\Omega^{\prime}$, which is restricted to odd values of $n$, by II. The same reduction can evidently be applied again to $\Omega^{\prime}$, putting
\[
\begin{aligned}
&\Omega^{\prime}=q^{*}\mathrm{d}y+\lambda^{\prime}(r\mathrm{d}z+r^{\prime}\mathrm{d}z^{\prime}+r^{\prime\prime}\mathrm{d}z^{\prime\prime}+\mathrm{etc.}\\&\qquad+r^{(n-5)}\mathrm{d}z^{(n-5)})\\
&=q^{*}\mathrm{d}y+\lambda^{\prime}\Omega^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{243}
and then again $\Omega^{\prime\prime}=r^{*}\mathrm{d}z+\lambda^{\prime\prime}\Omega^{\prime\prime\prime}$, until one finally reaches an expression containing only one variable. Thus $\Omega$ has been brought to the form
\[
p^{*}\mathrm{d}x+\lambda q^{*}\mathrm{d}y+\lambda\lambda^{\prime}r^{*}\mathrm{d}z+\mathrm{etc.}
\]
or to the form
\[
P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z+\mathrm{etc.}
\]
where the number of variables $x,y,z$ etc. $=\frac12(n+1)$, and all $n$ quantities $y,z$ etc., $P,Q,R$ etc. will be functions of $x,x^{\prime},x^{\prime\prime}$ etc. Let this reduction procedure be denoted by III.

If, in the case where an even number of variables was originally given, this procedure III is applied to the expression
\[
q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{etc.}
\]
obtained by reduction I, then
\[
\begin{aligned}&\Omega=p\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+\mathrm{etc.}
+p^{(n-1)}\mathrm{d}x^{(n-1)}\\&\qquad\text{into the form}\end{aligned}
\]
\[
Q\mathrm{d}y+R\mathrm{d}z+\mathrm{etc.}
\]
so that the number of variables $y,z$ etc. $=\frac12 n$, and all $n$ quantities $Q,R$ etc., $y,z$ etc. become functions of $x,x^{\prime},x^{\prime\prime}$ etc. Let this reduction be denoted by IV.

This general transformability of differential expressions according to III and IV is a theorem as new as it is remarkable. Although not explicitly stated in Mr. \textsc{Pfaff}'s paper, it follows readily from the investigations there.

The solutions of the problems mentioned at the beginning of this review can now easily be derived from it.

\Needspace{17\baselineskip}
\medskip
1) To integrate the differential equation
\[
0=p\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+\mathrm{etc.}
\]
or
\[
0=\Omega
\]
\SourceLeaf{244}
where $p,p^{\prime},p^{\prime\prime}$ etc. are given functions of the $n$ variables $x,x^{\prime},x^{\prime\prime}$ etc., one will, if $n$ is even, use IV to put
\[
\Omega=Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\mathrm{etc.}
\]
where $Q,y.R,z,S,u$ etc. will together be $n$ given functions of $x,x^{\prime},x^{\prime\prime}$. The differential equation
\[
0=Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\mathrm{etc.}
\]
will thus be equivalent to the given one, and its most general integration will be contained in the following system of $\frac12 n$ equations:
\[
\begin{aligned}&0=\varphi(y,z,u\ \mathrm{etc.}),\\&
\frac1Q\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}y}
\\&=\frac1R\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}z}
\\&=\frac1S\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}u}=\mathrm{etc.}\end{aligned}
\]
where $\varphi$ represents an arbitrary function, and the derivatives are, of course, \textit{partial}. Insofar as the equation
$0=\varphi(y,z,u\ \mathrm{etc.})$
allows $y$ to be determined in terms of the others, the solution can also be represented by the following equations:
\[
\begin{gathered}
y=\psi(z,u.\,.\,.\,.)\\
\frac{\mathrm{d}\psi(z,u.\,.\,.\,.)}{\mathrm{d}z}=-\frac RQ\\
\frac{\mathrm{d}\psi(z,u.\,.\,.\,.)}{\mathrm{d}u}=-\frac SQ\\
\text{etc.}
\end{gathered}
\]
Strictly speaking, however, this solution would be less general, since the arbitrary function $\varphi(y,z,u.\,.\,.\,.)$ also includes functions in which $y$ does not occur.

\Needspace{17\baselineskip}
\medskip
2) To integrate the same differential equation in the case where $n$ is odd, one will put $\Omega$ into the following form according to III:
\[
\Omega=P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z+\mathrm{etc.}
\]
where $P,Q,y,R,z$ etc. will together be $n$ given functions of $x,x^{\prime},x^{\prime\prime}$ etc. The most general integration of the differential equation $\Omega=0$ then rests on the following system of $\frac12(n+1)$ equations:
\[
\begin{aligned}&0=\varphi(x,y,z.\,.\,.),\\&
\frac1P\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}x}
=\frac1Q\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}y}
\\&=\frac1R\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}z}=\mathrm{etc.}\end{aligned}
\]
\par\SourceLeaf{245}
3) The general integration of a given first-order partial differential equation, that is, of a finite equation between the partial derivatives
\[
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime}}=p^{\prime},\qquad
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime\prime}}=p^{\prime\prime},\qquad
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime\prime\prime}}=p^{\prime\prime\prime},\quad\text{etc.}
\]
and $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ etc. (where $x$ represents a function of the $m$ variables $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ etc. that is still to be determined), is nothing other than the general integration of the ordinary differential equation
\[
0=-\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}
\]
For, since that finite equation allows one of the quantities $p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ etc., for example $p^{\prime}$, to be represented as a function of the others, $p^{\prime\prime},p^{\prime\prime\prime}$ etc., and of $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ etc., the differential equation just given is to be regarded as one between the $2m$ variables $x,x^{\prime},x^{\prime\prime}$ etc., $p^{\prime\prime},p^{\prime\prime\prime}$ etc., in which the differentials $\mathrm{d}p^{\prime\prime},\mathrm{d}p^{\prime\prime\prime}$ etc. have the coefficient $0$. Thus, to carry out the integration, one will bring the differential expression
\[
-\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}
\]
to the form
\[
Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\text{etc.}
\]
where the $2m$ quantities $Q,y,R,z,S.\ u$ etc. will be known functions of $x,x^{\prime},x^{\prime\prime}\, .\, .\, .\, .\, p^{\prime\prime},p^{\prime\prime\prime}\, .\, .\, .\, .$. The integration is then contained in the same system of equations as above (1), and if one imagines $p^{\prime\prime},p^{\prime\prime\prime}$ etc. eliminated from them, one finite equation between $x,x^{\prime},x^{\prime\prime}.x^{\prime\prime\prime}$ etc. remains. The \emph{actual} elimination can, of course, be carried out only insofar as \emph{determinate} functions are taken for $\varphi$. This circumstance, however, rests on the nature of the problem and not on the imperfection of analysis, which, as long as it remains general, can give the solution only in that form.

It is, moreover, immediately apparent that in a similar way the integration of \emph{several} simultaneous partial differential equations is within our power.

\Needspace{15\baselineskip}
It remains only for us to give a general method\SourceLeaf{246}%
 for the transformation denoted above by (I). Whatever functions of $x,x^{\prime},x^{\prime\prime}$ etc. are taken for $y,y^{\prime},y^{\prime\prime}$ etc., it is clear that, at least generally speaking, elimination will allow the quantities $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ etc. to be represented as functions of $x,y,y^{\prime},y^{\prime\prime}$ etc., whose differentiation will produce $n-1$ equations:
\[
\begin{aligned}
\mathrm{d}x^{\prime}&=\xi^{\prime}\mathrm{d}x+\alpha^{\prime}\mathrm{d}y+\varbeta^{\prime}\mathrm{d}y^{\prime}+\gamma^{\prime}\mathrm{d}y^{\prime\prime}+\text{etc.}\\
\mathrm{d}x^{\prime\prime}&=\xi^{\prime\prime}\mathrm{d}x+\alpha^{\prime\prime}\mathrm{d}y+\varbeta^{\prime\prime}\mathrm{d}y^{\prime}+\gamma^{\prime\prime}\mathrm{d}y^{\prime\prime}+\text{etc.}\\
\mathrm{d}x^{\prime\prime\prime}&=\xi^{\prime\prime\prime}\mathrm{d}x+\alpha^{\prime\prime\prime}\mathrm{d}y+\varbeta^{\prime\prime\prime}\mathrm{d}y^{\prime}+\gamma^{\prime\prime\prime}\mathrm{d}y^{\prime\prime}+\text{etc.}\quad\text{etc.}
\end{aligned}
\]
Here, then, the coefficients $\xi^{\prime},\xi^{\prime\prime},\xi^{\prime\prime\prime}$ etc., $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. are functions of $x,y,y^{\prime},y^{\prime\prime}$ etc. In this respect we shall distinguish their partial derivatives with respect to $x$ by enclosing them in parentheses. Evidently those quantities can also be regarded as functions of $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ etc.; in this respect we shall write the partial derivatives with respect to $x$ without parentheses, so that $\left(\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}x}\right)$ must be carefully distinguished from $\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}x}$. The same applies to $\left(\frac{\mathrm{d}p}{\mathrm{d}x}\right)$ and $\frac{\mathrm{d}p}{\mathrm{d}x}$ etc. Now, for $\Omega$ to acquire the prescribed form after substituting those values of $\mathrm{d}x^{\prime},\mathrm{d}x^{\prime\prime},\mathrm{d}x^{\prime\prime\prime}$ etc., \emph{first}, $\mathrm{d}x$ must evidently disappear, and hence the following condition [1] must hold:
\[
0=p+p^{\prime}\xi^{\prime}+p^{\prime\prime}\xi^{\prime\prime}+p^{\prime\prime\prime}\xi^{\prime\prime\prime}+\text{etc.}
\]
Furthermore, the coefficients of $\mathrm{d}y,\mathrm{d}y^{\prime},\mathrm{d}y^{\prime\prime}$ etc., namely
\[
\begin{aligned}
p^{\prime}\alpha^{\prime}+p^{\prime\prime}\alpha^{\prime\prime}+p^{\prime\prime\prime}\alpha^{\prime\prime\prime}+\text{etc.}&=A\\
p^{\prime}\beta^{\prime}+p^{\prime\prime}\beta^{\prime\prime}+p^{\prime\prime\prime}\beta^{\prime\prime\prime}+\text{etc.}&=B\\
p^{\prime}\gamma^{\prime}+p^{\prime\prime}\gamma^{\prime\prime}+p^{\prime\prime\prime}\gamma^{\prime\prime\prime}+\text{etc.}&=C,\quad\text{etc.}
\end{aligned}
\]
are to acquire the form $\lambda q,\lambda q^{\prime},\lambda q^{\prime\prime}$ etc., so that $q,q^{\prime},q^{\prime\prime}$ etc. become functions only of $y,y^{\prime},y^{\prime\prime}$ etc. For this to happen, we must, \emph{second}, have [2]:
\[
\frac{1}{A}\cdot\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)
=\frac{1}{B}\cdot\left(\frac{\mathrm{d}B}{\mathrm{d}x}\right)
=\frac{1}{C}\cdot\left(\frac{\mathrm{d}C}{\mathrm{d}x}\right)\text{etc.}
=\frac{1}{\lambda}\cdot\left(\frac{\mathrm{d}\lambda}{\mathrm{d}x}\right)
\]
Now,
\[
\begin{aligned}
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)={}&
p^{\prime}\left(\frac{\mathrm{d}\alpha^{\prime}}{\mathrm{d}x}\right)
+p^{\prime\prime}\left(\frac{\mathrm{d}\alpha^{\prime\prime}}{\mathrm{d}x}\right)
+p^{\prime\prime\prime}\left(\frac{\mathrm{d}\alpha^{\prime\prime\prime}}{\mathrm{d}x}\right)+\text{etc.}\\
&+\alpha^{\prime}\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime}\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime\prime}\left(\frac{\mathrm{d}p^{\prime\prime\prime}}{\mathrm{d}x}\right)+\text{etc.}
\end{aligned}
\]
\SourceLeaf{247}
\Needspace{20\baselineskip}
If we substitute here
\[
\left(\frac{\mathrm{d}\alpha^{\prime}}{\mathrm{d}x}\right)=\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}y},\qquad
\left(\frac{\mathrm{d}\alpha^{\prime\prime}}{\mathrm{d}x}\right)=\frac{\mathrm{d}\xi^{\prime\prime}}{\mathrm{d}y}.\quad\text{etc.}
\]
and subtract
\[
\begin{aligned}
0={}&\frac{\mathrm{d}p}{\mathrm{d}y}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}y}+\text{etc.}\\
&+p^{\prime}\cdot\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}y}
+p^{\prime\prime}\cdot\frac{\mathrm{d}\xi^{\prime\prime}}{\mathrm{d}y}+\text{etc.}
\end{aligned}
\]
which is the equation obtained by differentiating [1] with respect to $y$, then
\[
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)=
\left\{\begin{aligned}
&\phantom{-\frac{\mathrm{d}p}{\mathrm{d}y}}+\alpha^{\prime}\cdot\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime}\cdot\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)+\text{etc.}\\
&-\frac{\mathrm{d}p}{\mathrm{d}y}-\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}
-\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}y}-\text{etc.}
\end{aligned}\right.
\]
Since, moreover,
\[
\begin{aligned}
\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)&=\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime}}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime}}+\text{etc.}\\
\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)&=\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x^{\prime}}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x^{\prime\prime}}+\text{etc.},\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}p}{\mathrm{d}y}&=\alpha^{\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime}}
+\alpha^{\prime\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime\prime}}
+\alpha^{\prime\prime\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime\prime\prime}}+\text{etc.}\\
\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}&=\alpha^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime}}
+\alpha^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime}}
+\alpha^{\prime\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime\prime}}+\text{etc.},\quad\text{etc.}
\end{aligned}
\]
these substitutions give
\[
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)=k^{\prime}\alpha^{\prime}+k^{\prime\prime}\alpha^{\prime\prime}+k^{\prime\prime\prime}\alpha^{\prime\prime\prime}+\text{etc.}
\]
where
\[
\begin{array}{r@{}l@{}l@{}l@{}l@{}l}
k^{\prime}={}&(1,0)&\quad *\quad&+(1,2)\xi^{\prime\prime}&+(1,3)\xi^{\prime\prime\prime}&+\text{etc.}\\
k^{\prime\prime}={}&(2,0)&+(2,1)\xi^{\prime}&\quad *\quad&+(2,3)\xi^{\prime\prime\prime}&+\text{etc.}\\
k^{\prime\prime\prime}={}&(3,0)&+(3,1)\xi^{\prime}&+(3.2)\xi^{\prime\prime}-&\quad *\quad&+\text{etc.}
\end{array}
\]
etc., if, for brevity, we generally denote
\[
\frac{\mathrm{d}p^{(\mu)}}{\mathrm{d}x^{(\nu)}}
-\frac{\mathrm{d}p^{(\nu)}}{\mathrm{d}x^{(\mu)}}
\]
by $(\mu,\nu)$, so that in general $(\mu,\mu)=0$ and $(\nu,\mu)=-(\mu.\nu)$.
It is also easy to see that
\[
\begin{aligned}
\left(\frac{\mathrm{d}B}{\mathrm{d}x}\right)&=k^{\prime}\beta^{\prime}+k^{\prime\prime}\beta^{\prime\prime}+k^{\prime\prime\prime}\beta^{\prime\prime\prime}+\text{etc.}\\
\left(\frac{\mathrm{d}C}{\mathrm{d}x}\right)&=k^{\prime}\gamma^{\prime}+k^{\prime\prime}\gamma^{\prime\prime}+k^{\prime\prime\prime}\gamma^{\prime\prime\prime}+\text{etc.}
\end{aligned}
\]
\SourceLeaf{248}
etc., and consequently equations [2] will be satisfied if \(k^{\prime},\,k^{\prime\prime},\,k^{\prime\prime\prime}\) etc. become proportional, respectively, to the quantities \(p^{\prime}.\,p^{\prime\prime},\,p^{\prime\prime\prime}\) etc. If we also set
\[
k=\quad *\quad +(0,1)\xi^{\prime}+(0,2)\xi^{\prime\prime}+(0,3)\xi^{\prime\prime\prime}+\text{etc.}
\]
we have the identity
\[
0=k+k^{\prime}\xi^{\prime}+k^{\prime\prime}\xi^{\prime\prime}+k^{\prime\prime\prime}\xi^{\prime\prime\prime}+\text{etc.}
\]
from which, combined with [1], it follows readily that \(k\) must also be proportional to \(p\). This latter proportionality can replace equation [1]. With the aid of the \(n-1\) equations
\[
\frac{k}{p}=\frac{k^{\prime}}{p^{\prime}}=\frac{k^{\prime\prime}}{p^{\prime\prime}}=\frac{k^{\prime\prime\prime}}{p^{\prime\prime\prime}}=\text{etc.}
\]
the hitherto unknown functions \(\xi^{\prime},\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) etc., whose number is likewise \(n-1\), can now be determined. Closer consideration shows, however, that this determination can be carried out only for even values of \(n\). For odd \(n\), as soon as all but one of the quantities \(\xi^{\prime}.\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) etc. have been eliminated, this last one will always disappear of itself, leaving only a \emph{equation expressing a condition} between \(p,\,p^{\prime},\,p^{\prime\prime}\) etc. This circumstance is the reason why transformation (I) must be restricted to even values of \(n\).

The conditions for transformation I have thus now been reduced to the requirement that the partial derivatives \(\bigl(\frac{\mathrm{d}x^{\prime}}{\mathrm{d}x}\bigr),\ \bigl(\frac{\mathrm{d}x^{\prime\prime}}{\mathrm{d}x}\bigr),\ \bigl(\frac{\mathrm{d}x^{\prime\prime\prime}}{\mathrm{d}x}\bigr)\) etc., insofar as \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) etc. are regarded as functions of \(x,\,y,\,y^{\prime},\,y^{\prime\prime}\) etc., take the values now represented as known functions of \(x,\,x^{\prime},\,x^{\prime\prime}\) etc., namely \(\xi^{\prime},\xi^{\prime\prime},\xi^{\prime\prime\prime}\) etc. This can also be expressed as follows: insofar as \(y,\,y^{\prime},\,y^{\prime\prime}\) etc. are regarded as constant, and hence \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) etc. only as functions of the variable \(x\), the following \(n-1\) differential equations must be satisfied:
\[
\mathrm{d}x^{\prime}=\xi^{\prime}\mathrm{d}x,\qquad
\mathrm{d}x^{\prime\prime}=\xi^{\prime\prime}\mathrm{d}x,\qquad
\mathrm{d}x^{\prime\prime\prime}=\xi^{\prime\prime\prime}\mathrm{d}x,\quad\text{etc.}
\]
or, if one prefers the original equations from whose combination these actually arose, the following:
\SourceLeaf{249}
\[
\begin{aligned}
&\quad *\qquad +\frac{(0,1)}{p}\mathbin{.}\mathrm{d}x^{\prime}
 +\frac{(0,2)}{p}\mathbin{.}\mathrm{d}x^{\prime\prime}
 +\frac{(0,3)}{p}\mathbin{.}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}\\
&=\frac{(1,0)}{p^{\prime}}\mathbin{.}\mathrm{d}x\qquad *\quad
 +\frac{(1,2)}{p^{\prime}}\mathbin{.}\mathrm{d}x^{\prime\prime}
 +\frac{(1,3)}{p^{\prime}}\,\mathrm{d}x^{\prime\prime\prime}+\text{etc.}\\
&=\frac{(2,0)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x
 +\frac{(2,1)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x^{\prime}\qquad *\quad
 +\frac{(2,3)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x^{\prime\prime\prime}+\text{etc.}\\
&=\text{etc.}
\end{aligned}
\]
\Needspace{22\baselineskip}
The integration of these equations belongs, however, to ordinary integral calculus, and is presupposed here. Generally speaking, it will contain \(n-1\) independent constants \(H,\,H^{\prime},\,H^{\prime\prime},\,H^{\prime\prime\prime}\) etc., which appear as given functions of \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) etc., so that one obtains \(n-1\) finite equations
\[
H=X,\qquad H^{\prime}=X^{\prime},\qquad H^{\prime\prime}=X^{\prime\prime},\quad\text{etc.}
\]
if \(X,\,X^{\prime},\,X^{\prime\prime}\) etc. represent these functions. This analysis thus shows that the prescribed conditions will be satisfied if these very functions are chosen for \(y,\,y^{\prime},\,y^{\prime\prime}\) etc., or if
\[
y=X,\qquad y^{\prime}=X^{\prime},\qquad y^{\prime\prime}=X^{\prime\prime},\quad\text{etc.}
\]
is set.

We wish to add one further remark here. We have deliberately stated that the integration gives, \emph{generally speaking}, \(n-1\) independent constants. This no longer holds in special cases: namely, if the coefficients \(p,\,p^{\prime},\,p^{\prime\prime}\) etc. are such that the above \(n-1\) differential equations are not independent, but one can already be derived by combining the others. In this case, the determination of \(\xi^{\prime},\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) etc. by elimination will no longer be possible either. This case ought properly to be treated separately as an exception. Here, however, we are all the more content with a \emph{brief indication} of how to proceed, since the author has not touched upon it. To apply what precedes, one need only replace the one differential equation above that is already contained in the others by any other arbitrary linear equation between \(\mathrm{d}x,\,\mathrm{d}x^{\prime},\,\mathrm{d}x^{\prime\prime}\) etc. not already contained in them. It will always be most convenient to set one of these differentials \(=0\), or to treat one of the variables \(x,\,x^{\prime},\,x^{\prime\prime}\) etc.\SourceLeaf{250}
 as constant, for example \(x\), unless \(\mathrm{d}x=0\) already happens to follow from the existing equations. In this case, one of the integral equations will be
\[
H=x
\]
and, if one sets \(y=x\), it can be shown that in the transformed expression for \(\Omega\) the relation \(q=0\) always holds automatically.

\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\fancyhead[L]{\small LOGARITHM TABLES.}\pdfbookmark[0]{Remarks on logarithm tables}{en-logarithmentafeln}\hypertarget{en-logarithmentafeln}{}\zlabel{en-logarithmentafeln}
\begin{center}
REMARKS ON LOGARITHM TABLES.
\end{center}

\begin{center}
\rule{0.65\linewidth}{0.3pt}\\
Monatliche Correspondenz, edited by Baron von \textsc{Zach}. 1802 Nov.\\
\rule{0.65\linewidth}{0.3pt}
\end{center}

\begin{center}2.\end{center}

To the list of all misprints in the stereotype edition of \textsc{Callet}'s logarithm tables given on p. 497 of the preceding issue, Dr. \textsc{Gauss} has kindly supplied the following additional errata:

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}\begin{tabular}{@{}p{0.30\linewidth}lll@{}}
\textit{Log. Sin. de Seconde en Seconde}
& \(4^{0}\;15^{\prime}\;5^{\prime\prime}\quad\sin 8.8690096\) & read & \(8.8700096\) \\
& \(4\quad15\quad6\quad\sin 8.8690379\) & --- & \(8.8700379\) \\
\textit{Log. Sin. de} \(10\) \textit{en} \(10\) \textit{Secondes}
& \(\mathrm{Arc}\,21^{0}\;27^{\prime}\;20^{\prime\prime}\) & read & \(21^{0}\;27^{\prime}\;30^{\prime\prime}\).
\end{tabular}
\end{center}

For \(33^{0}\), at the bottom, instead of 59 Deg. read 56 Deg. (only in some impressions).

\Needspace{9\baselineskip}\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1811 May 25.}{en-prasse-1811}
\begin{center}
\rule{0.60\linewidth}{0.3pt}\\
Göttingische gelehrte Anzeigen. 1811 May 25.\\
\rule{0.60\linewidth}{0.3pt}
\end{center}

\textit{Logarithmische Tafeln für die Zahlen, Sinus und Tangenten, neu geordnet
von \textup{\textsc{Moritz von Prasse}}, ordentlichem Professor der Mathematik zu Leipzig.} 80 pages in octavo. Leipzig. Distributed by P. J. Besson.

These tables contain the same material as \textsc{Lalande}'s popular small tables: the logarithms of all numbers up to 10000, and the logarith\SourceLeaf{251}%
ms of the sines and tangents for every single minute of the quadrant, all to five decimal places. But Mr. von \textsc{Prasse} has reduced this to one third of the number of pages, in a format not much larger, by adopting the arrangement usual in larger tables: ten logarithms in each line, with the initial digits given only once. All the differences have had to be omitted, however. Thus what is gained in compactness seems to be lost again in convenience. Since this can be judged only from actual use, the reviewer, who was accustomed to \textsc{Lalande}'s small tables, set them aside for a time and tried using the present ones. He found that, for the logarithms of numbers, which occupy 31 pages here and 111 in \textsc{Lalande}, the advantage of having to turn far fewer pages appreciably outweighs those minor inconveniences, and he therefore likes using these new tables. He did not find this so with the trigonometric tables, which occupy 40 pages here and 90 in \textsc{Lalande}, particularly because Mr. von \textsc{Prasse} lets the arcs run from 0 to 90 degrees, thus separating the sines and tangents from the cosines and cotangents. This is all the more troublesome because one very often needs, for example, the sine and cosine of an arc together, or wants the cosine from the sine or tangent without needing the arc itself. Here he would therefore always prefer \textsc{Lalande}'s tables, and he wishes that Mr. von \textsc{Prasse} had instead divided each page once more across the middle with a horizontal line. This would have avoided that unwelcome separation while still allowing the material to be compressed into the small space.

These tables also differ in that the last digit of each logarithm, whenever it has been increased, is set in a different typeface. Mr. von P. believes that this can promote greater accuracy in calculations. But since in practice one mostly has to calculate with logarithms that must be interpolated, taking this circumstance into account is troublesome. Whenever one believes that logarithms reliable only to half a unit in the fifth decimal place cannot give sufficiently accurate results, it is better to use larger tables with six or seven decimal places. The reviewer therefore cannot regard this arrangement, which, generally speaking, can indeed serve to \SourceLeaf{252}
\emph{double} the accuracy of the calculation, as very useful, especially since the italic figures beside the others are unpleasant to the eye and here and there are not sharp enough. Otherwise the printing is neat; only those who use such tables a great deal will wish for heavier paper.

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Prasse. 1814 December 19.}{en-prasse1814}
\begin{center}
\rule{0.63\linewidth}{0.3pt}\\
Göttingische gelehrte Anzeigen. 1814 December 19.\\
\rule{0.63\linewidth}{0.3pt}
\end{center}

\emph{Tables logarithmiques pour les nombres, les sinus et les tangentes, disposées
dans un nouvel ordre par M. \textup{\textsc{de Prasse}}, professeur des mathématiques à Berlin} (at
Leipzig) \emph{corrigées et précédées d’une introduction traduite de l’allemand et accompagnée de notes et d’un avertissement par} M. \textsc{Halma} 1814. Paris. 80 pages. Price
One franc.

A new printing of von \textsc{Prasse}'s handy tables, which we reviewed in these pages [1811 May 25]. Three further years of use have confirmed in every respect our earlier judgment of the arrangement of the tables, which the French editor has retained unchanged. In the beauty of its printing and paper, the French edition seems to us rather inferior to the German one; several misprints in the latter have, however, been corrected here. Even if, for a work of this kind, which the late von \textsc{Prasse} certainly undertook at his own expense to serve science rather than for profit, one chooses not to inquire further into how far Mr. \textsc{Halma} was entitled to issue a new printing, one still cannot help being surprised that, for fear of being reprinted in turn, he has signed each individual copy and threatens to take legal action against anyone who reprints it.
\SourceLeaf{253}

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Table for more convenient calculation. 1812.}{en-gauss1812log}
\begin{center}
\rule{0.66\linewidth}{0.3pt}\\
Monatliche Correspondenz, edited by Baron von \textsc{Zach}. 1812. Nov.\\
\rule{0.66\linewidth}{0.3pt}
\end{center}

\emph{Table for more conveniently calculating the logarithm of the sum or difference of two quantities that are themselves given only by their logarithms. By Professor} \textsc{Gauss}.

As the work of astronomers engaged in computation continues to expand, every simplification, however small in itself, becomes more important to them. The \emph{Monatliche Correspondenz} has already rendered many services in this respect by publishing various tables too small to be issued separately. I am therefore glad to contribute to it a small table which, though not strictly astronomical, will nevertheless be especially welcome to astronomers engaged in computation, and which might in future very suitably accompany a new printing of \textsc{La
Lande}'s small tables. The operation it is intended to simplify occurs at every turn in astronomical calculations. It otherwise requires three lookups in the logarithm tables, or, with an easy transformation, still necessarily two; here these are reduced to one. As far as I know, \textsc{Leonelli} was the first to propose the idea. But he intended to construct such a table for calculations with 14 decimal places, and it is precisely this that I cannot consider appropriate. On that scale it would fill a large folio volume, calculating it would demand an enormous amount of work and time, and it would hardly ever be useful, and always only of little use. Calculations of such accuracy occur so rarely---in practical astronomy proper, never---that the relatively small saving would not repay the construction, or even the purchase, of such a table. Many years ago I constructed this table for my own use in calculations with 5 decimal places, which are the most frequent in practice. The saving, though small \emph{each time}, becomes very considerable when repeated many thousands of times, and has already amply repaid the effort I put into it. It would be desirable for someone to undertake the work of constructing a similar table on 10 or 100 times the scale for calculations with 7 decimal places, \SourceLeaf{254}
which could be added to the ordinary logarithm tables as a very valuable supplement.

\Needspace{24\baselineskip}The arrangement of the table, which consists of three columns, is very simple. The first column \(A\) runs from 0 to 2 by every thousandth, from there to \(3,4\) by every hundredth, and from \(3,4\) to \(5,0\) by every tenth. With \(5,0\) the table can be considered finished for 5 decimal places, since the second column vanishes for this and for larger values of \(A\), and the numbers in the third column become equal to those in the first. If a number in the first column is written \(A=\log m\), the second column gives \(B=\log(1+\frac{1}{m})\) and the third \(C=\log(1+m)\), so that always \(C=A+B\). The numbers in the three columns can therefore also be regarded as twice the logarithms of the tangents, cosecants and secants of angles from \(45^{0}\) to \(90^{0}\). Their use is as follows:

\begin{center}
I.\quad \emph{To find, from the logarithms of two quantities \(a,b\), the logarithm of their sum.}
\end{center}

Let \(\log a\) be the larger logarithm. One enters \(\log a-\log b\) in column \(A\) and takes alongside it either \(B\) from the second column or \(C\) from the third. Then
\[
\begin{aligned}
&\log(a+b)=\log a+B\\
\text{or}\qquad &\log(a+b)=\log b+C.
\end{aligned}
\]

\begin{center}
II.\quad \emph{To find, from the logarithms of two quantities \(a,b\), the logarithm of their difference.}
\end{center}

\emph{First,} if the difference of the logarithms \(\log a-\log b\) is greater than \(0,30103\), it is looked up in \(C\). This gives
\[
\begin{aligned}
&\log(a-b)=\log a-B\\
\text{or}\qquad &\log(a-b)=\log b+A
\end{aligned}
\]

\emph{Second,} if \(\log a-\log b\) is smaller than \(0,30103\), it is looked up in \(B\). This gives
\[
\begin{aligned}
&\log(a-b)=\log a-C\\
\text{or}\qquad &\log(a-b)=\log b-A
\end{aligned}
\]
\SourceLeaf{255}
There are therefore two ways of solving each problem. It is advisable, however, to become accustomed to one particular way, so that using the table can more easily become automatic. I have found the method given first in each case the most convenient for this.

\Needspace{12\baselineskip}\begin{center}\textit{Examples:}\end{center}

I. To find the logarithm of the sum from $\log a=0{,}36173$ and $\log b=0{,}23045$, $0{,}13128$ is looked up in $A$. This gives
\[
\begin{array}{rcr}
B&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}24033\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}36173\\\hline
\log(a+b)&\cdot\;\cdot&0{,}60206
\end{array}
\qquad
\begin{array}{rcr}
C&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}37161\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}23045\\\hline
&&0{,}60206
\end{array}
\]

II. The logarithm of the difference is required from $\log a=0{,}89042$ and $\log b=0{,}24797$. Since $\log a-\log b=0{,}64245$ is greater than $0{,}30103$, it is looked up in column $C$, alongside which are found
\[
\begin{array}{rcr}
B&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}11227\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}89042\\\hline
\log(a-b)&\cdot\;\cdot&0{,}77815
\end{array}
\qquad
\begin{array}{rcr}
A&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}53018\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}24797\\\hline
&&0{,}77815
\end{array}
\]

III. The logarithm of the difference is required from $\log a=0{,}25042$ and $\log b=0{,}19033$. Here $\log a-\log b=0{,}06009$, looked up in $B$, gives
\[
\begin{array}{rcr}
C&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}88871\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}25042\\\hline
\log(a-b)&\cdot\;\cdot&9{,}36171
\end{array}
\qquad
\begin{array}{rcr}
A&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}82862\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}19033\\\hline
&&9{,}36171
\end{array}
\]

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Pasquich. 1817 October 4.}{en-pasquich1817}
\begin{center}
\rule{0.65\linewidth}{0.4pt}\\
Göttingische gelehrte Anzeigen. 1817 October 4.\\
\rule{0.65\linewidth}{0.4pt}
\end{center}

\textit{Abgekürzte Logarithmisch-Trigonometrische Tafeln, mit neuen Zusätzen zur
Abkürzung und Erleichterung trigonometrischer Rechnungen, herausgegeben von }\textsc{Joh.}
\textsc{Pasquich}\textit{, Director der Königl. Ofner Sternwarte.} Leipzig. At the Weidmann bookshop, 1817. XXXII and 228 pages in octavo. (Also with a Latin title.)
\par\SourceLeaf{256}
Smaller logarithm tables with five decimal places are very popular among those who do much numerical calculation, especially astronomers. In fact, the cases in which they suffice are frequent, indeed the more frequent ones, and a convenient format and moderate size make the work much easier. \textsc{Lalande}'s neat small tables and \textsc{Prasse}'s tables are in everyone's hands. In the latter, compression into a small space has been carried as far as possible, partly, however, at the expense of convenience. As the preface reports, the publication of the present tables, which also give only five places, was prompted by the wish expressed by \textsc{Gauss} in the Monatliche Correspondenz of 1812: that the table first printed there for conveniently calculating the logarithms of sums and differences might be incorporated into a new edition of \textsc{Lalande}'s tables. The reprinting of this auxiliary table in the present collection will be welcome to those who had no access to the first printing, or found its use in the M. C. too troublesome. This collection is also distinguished by a new auxiliary table calculated by Mr. \textsc{Pasquich} and appended to the trigonometric tables, which we shall discuss in more detail below.

As in \textsc{Lalande} and von \textsc{Prasse}, the logarithms of numbers extend to 10000 and are printed here, as there, in their natural order. Two conveniences found in \textsc{Lalande}'s tables are unfortunately missing: the \textit{differences} are not supplied, and the lowest logarithms in each column are not repeated at the top of the next. These conveniences are absent from \textsc{Prasse}'s tables too, but there their loss is more than compensated by the small space occupied by the table: 24 pages there give exactly what takes 56 pages of a considerably larger format in \textsc{Pasquich}. These may seem trifles, and they are for anyone who only looks up logarithms now and then, but not for those who must constantly have logarithm tables to hand.

\Needspace{9\baselineskip}In the trigonometric tables, each page on the left contains the logarithms of the sines, cosines, tangents and cotangents, with three pages covering two degrees. This arrangement, dictated by the chosen format and type, seems somewhat inconvenient to us; \SourceLeaf{257}
we would have preferred either a smaller format, with half a degree on each page, or one slightly longer, with smaller type, so that a whole degree would fit on a page, as in \textsc{Shervin}'s tables. Of these logarithms, only the last four, three or two digits are printed for as long as the preceding digits remain unchanged. This made the work easier for the copyist, typesetter and proofreader, and gives the tables a cleaner appearance. Nevertheless, we cannot unreservedly approve this arrangement for tables intended for daily use: the eye must always make the effort, however small, of going up the column to find the remaining digits. The differences of the logarithms are given here already divided by 60, an arrangement also chosen in some other tables with the intention of making interpolation easier. Whether it really does so will depend on the calculator's habits. In this respect the reviewer finds \textsc{Lalande}'s tables, which give the full differences, at least no less convenient. Since the numbers involved are small, a calculator with some practice can easily carry out the operations needed for interpolation mentally, and can almost always find some advantage peculiar to the case. There is also the pleasant certainty of obtaining the interpolation result as accurately as possible. With the arrangement chosen by Mr. \textsc{Pasquich}, on the other hand, the interpolation error is, generally speaking, somewhat greater; this is not the place to develop that point in detail.

\Needspace{24\baselineskip}In the trigonometric tables, the page on the right contains the squares of the sines, cosines, tangents and cotangents. These are intended to make interpolation easier when, from the logarithm of a sine, cosine, tangent or cotangent, the logarithm of one of the other three trigonometric functions is required without needing the arc itself. This operation does indeed occur extremely often. The ordinary method requires one multiplication and one division in interpolating, whereas with Mr. \textsc{Pasquich}'s auxiliary table one multiplication suffices. The following is sufficiently accurate for interpolation:
\SourceLeaf{258}
\[
\begin{aligned}
\Delta\log\cos\varphi&=-\operatorname{tang}\varphi^{2}.\Delta\log\sin\varphi\\
\Delta\log\operatorname{tang}\varphi&=-\Delta\log\operatorname{cotang}\varphi=(1+\operatorname{tang}\varphi^{2}).\Delta\log\sin\varphi\\
\Delta\log\sin\varphi&=-\operatorname{cotang}\varphi^{2}.\Delta\log\cos\varphi\\
\Delta\log\operatorname{tang}\varphi&=-\Delta\log\operatorname{cotang}\varphi=-(1+\operatorname{cotang}\varphi^{2}).\Delta\log\cos\varphi\\
\Delta\log\sin\varphi&=\cos\varphi^{2}.\Delta\log\operatorname{tang}\varphi=-\cos\varphi^{2}.\Delta\log\operatorname{cotang}\varphi\\
\Delta\log\cos\varphi&=-\sin\varphi^{2}.\Delta\log\operatorname{tang}\varphi=\sin\varphi^{2}.\Delta\log\operatorname{cotang}\varphi
\end{aligned}
\]
The reviewer must nevertheless confess that he finds the ordinary method of interpolation not merely as convenient, but even more convenient. For one thing, it always takes some effort to become so accustomed to the above six formulas that they can be applied correctly without any thought or without keeping a separate sheet beside one. For another, it is troublesome first to look up the multiplier on the opposite page, or rather to piece it together, since the separation of initial and final digits mentioned above has also been used in printing this table. Finally, the ordinary method always involves only small numbers, which are easy to calculate with mentally, whereas the squares in \textsc{Pasquich}'s tables are given to five decimal places. Not all these are needed, of course, but for that very reason they are distracting, as every experienced calculator knows. Moreover, we cannot leave unmentioned that the ordinary method is, generally speaking, \textit{more accurate} than this more elaborate interpolation. The reasons for this assertion, of which a less careful examination might perhaps suggest the exact opposite, would take too much space here. We shall content ourselves with illustrating what has been said by an example. If, for \(\log\cos\varphi=9{,}92478\), \(\log\operatorname{tang}\varphi\) is required, the proportional part is found from \textsc{Pasquich}'s table by calculating \(4\times(1+2{,}4170)=13{,}668\), or, rounded, \(=14\), hence \(\log\operatorname{tang}\varphi=9{,}80850\). The ordinary method gives the proportional part just as conveniently by evaluating \(\frac{4\times28}{9}=12\frac49\), rounded, \(=12\), and the required logarithm \(=9{,}80848\). In this example the ordinary method also gives the more accurate result. In other cases the reverse can hold, but on average the advantage in this respect will lie with the ordinary method. We do not wish to deny, however, that this part of the table, even if it does not benefit interpolation, may sometimes be welcome for \SourceLeaf{259}
other purposes. But the convenience of logarithmic hand tables intended for daily use naturally decreases in the same proportion as their bulk increases. We also note that, in the first degree, the trigonometric logarithms are given every \(10\) seconds in successive \(10\)-second intervals up to \(56\) minutes, and in the last four minutes every \(20\) seconds in successive \(20\)-second intervals.

\textsc{Gauss}'s table for the logarithms of sums and differences is reprinted entirely unchanged. It seems inconsistent to us, however, that the author questions in his introduction the usefulness of a similar table with seven decimal places. Provided such a table is suitably arranged, its usefulness in accurate calculations is just as great as that of the tables reprinted here in calculations with five decimal places. With the smaller tables, as with the larger, the saving in time will naturally be felt only by people who have \textit{much} calculation to do. We may now soon expect the appearance of such a larger table, calculated by a skilful hand.

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Matthiessen. 1819 January 30.}{en-matthiessen1819}\medskip\hrule\smallskip
\begin{center}
Göttingische gelehrte Anzeigen. 1819 January 30.
\end{center}
\smallskip\hrule\medskip

[E. A. \textsc{Matthiessen}.] \textit{Tafel zur bequemern Berechnung des Logarithmen der
Summe oder Differenz zweier Grössen, welche selbst nur durch ihre Logarithmen gegeben sind.} Altona 1818. Published by J. F. Hammerich. Introduction, 33 pp.; tables,
212 pp., quarto. (Title and introduction also in Latin.)

In somewhat lengthy calculations, every shortcut is valuable; even aids that offer only a small advantage when used once become important through repeated use. One such aid is an auxiliary table first given in the Monatliche Correspondenz in 1812, for obtaining the logarithms of the sum or difference of two quantities directly from their logarithms: a single lookup achieves what would otherwise require three, or at least two. With such a table, one can usefully retain many \SourceLeaf{260} formulas in their original form, instead of seeking to make them more convenient for calculation by introducing auxiliary angles. The table mentioned was intended only for calculations with five decimal places: precisely because such calculations occur most frequently, this was the most immediate need. The wish expressed when it was published, that someone might take the trouble to calculate a similar table on a larger scale and with seven decimal places, led to the present tables. Through this laborious work their author, Mr \textsc{Matthiessen}, has earned the gratitude of everyone who does much logarithmic calculation. The preface describes the method used by the author in calculating the table, and his commendable care to make it reliable throughout, even in the last digit. In tables of this kind, the outward arrangement also matters. The author initially had an arrangement in mind that would compress the table into the smallest possible space. But since the table's entire purpose is to \textit{make calculations easier}, that purpose would be completely defeated if its arrangement were too intricate and required burdensome attention. On further consideration, the author therefore rightly decided to set aside that ingenious arrangement and choose a simpler one instead, although this considerably increased the size of the volume. Perhaps some users of the tables will join us in wishing that the author had gone a little further in this respect and printed each of the columns \(B\) and \(C\) in full, rather than printing only once their last four digits, which are common to both. This would have made the table still easier to take in, without increasing its format if slightly smaller type had been chosen. That could have been done without disadvantage, and perhaps even to the benefit of its appearance. Convenience also suffers somewhat from the almost excessive economy with digits, where as a rule only the fourth is printed while the preceding ones remain unchanged, and with proportional parts, which are always given only once and thus sometimes require the user to turn backwards or forwards. Finally, we would have wished the last part of the table, p. 212, to have been given over a range ten times as large, to make the second differences imperceptible; this would have required \SourceLeaf{261} only one additional page. All these remarks, which may in part depend on individual habits, are in no way intended to diminish the merit of this work, which will certainly be acknowledged by everyone who has occasion to use it.

\par\Needspace{40\baselineskip}\pdfbookmark[1]{Gauss to Schumacher. 1822 November 25.}{en-schumacher1822}\begin{center}\rule{0.72\linewidth}{0.3pt}\par Astronomische Nachrichten, edited by \textsc{Schumacher}. No. 24. Supplement 2. 1822 December.\par\rule{0.72\linewidth}{0.3pt}\end{center}

\begin{center}
\textsc{Gauss} to \textsc{Schumacher}.
\end{center}
\begin{flushright}
Göttingen, 1822 November 25.
\end{flushright}
--- --- I have often shared Professor \textsc{Encke}'s wish for logarithm tables with 6 digits, and you will certainly earn much gratitude if you arrange for such tables to be made. I endorse everything Mr \textsc{Encke} says about their outward form and contents as my own opinion, except that the proportional parts seem superfluous to me, and everything superfluous makes a table harder to use and take in at a glance. In such matters, much admittedly depends on individual habits; but if some users of tables have habits different from mine, others probably have the same habits. I therefore touch on one further point, namely the change in the \(4^{\mathrm{th}}\) digit in logarithm tables. You know the arrangement made in \textsc{Callet}'s tables in this respect, which some have regarded as an improvement. I admit that I hold the opposite opinion: for frequent use, I consider the \textit{regular} division into groups of 5 rows by horizontal lines every 5 rows, as in \textsc{Sherwin}'s and other tables, \textit{much} more essential and convenient, and I therefore never care to use \textsc{Callet}'s logarithms. In my many years of practice, I know of not a single instance in which using \textsc{Sherwin}'s tables led me into an error of calculation in the \(4^{\mathrm{th}}\) digit. I therefore attach no value at all to the asterisks in \textsc{Vega} and other tables, and prefer \textsc{Sherwin}'s because of their better paper and more attractive digits. Anyone who values such warning signs can easily add red or green dots at the relevant places in their own copy. ---

\clearpage\fancyhead[L]{\small REVIEWS. LOGARITHM TABLES.}
\SourceLeaf{262}
\pdfbookmark[1]{Babbage. 1828 January 19.}{en-babbage1828}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen. 1828 January 19.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Table of logarithms of the natural numbers, from} 1 \textit{to} 108000, \textit{by} \textsc{Charles}
\textsc{Babbage.} \textit{Stereotyped. London. Printed for J. Mawman.} 1827. 202 pp., large 8vo.

This new printing of the logarithm tables is distinguished from others by more deliberate attention to small incidental details. Those who only occasionally need to look up a few logarithms in the tables mainly ask for the greatest possible accuracy. But for others, to whom the tables are an everyday working tool, even the slightest details that can affect convenience of use cease to be matters of indifference. The colour, thickness and beauty of the paper; the format; the size, sharpness and attractive shape of the type; the quality of the printing ink; the arrangement of the numbers so that what is wanted can be found quickly and reliably without tiring the eye; the presence of everything needed, but also the absence of everything one does not want and that would merely make the table harder to take in: all these details acquire some importance in a task repeated a hundred times a day. Admittedly, much depends on the individual calculator and their habits, so that no single edition can well suit everyone best. A large format is cumbersome for a nearsighted person, who prefers smaller type, while for a farsighted person the reverse is true. A less practised calculator values one addition or another that a more practised calculator, who performs several parts of the operations mentally without effort, would rather have omitted, since everything superfluous is merely distracting. Yet there are also rules of general validity. In the preface, the editor of the present tables has collected a dozen such rules, derived from comparing many logarithm tables. Most are immediately self-evident, although some may deserve acceptance only with qualifications.

What most distinguishes the present edition of the logarithm tables from others is that it is printed on coloured (yellow) paper: one soon becomes accustomed to it and finds it, especially for use by artificial light, more \SourceLeaf{263} pleasant than white paper. The arrangement is essentially the usual one. After a change in the third digit, the fourth digit in the remaining logarithms in the same row is set in different type, about half the size of the rest. For the reviewer, who generally attaches little value to such warning signs, this type has not lost its unfamiliar, distracting appearance even after a couple of months' use. He would prefer the asterisks used in \textsc{Vega}’s table, or the dots printed in the better copies of \textsc{Taylor}’s tables. The editor chose not to use asterisks because they would have made the columns too wide, leaving no room for converting the numbers, regarded as seconds, into degrees, minutes and seconds. The reviewer would gladly have dispensed with this conversion column (arranged just as in \textsc{Callet}’s tables). A practised calculator will not open the tables for a conversion so easily made mentally; it is useful, however, that the editor has at least separated these columns from the logarithm table by a heavy line. Finally, where the last digit has been increased (because the logarithm, if continued, would have had 5 or a larger number as its eighth digit), this is marked by a dot placed beneath that seventh digit. This arrangement is at least better than \textsc{Prasse}'s use of differently shaped type; yet even so, some digits retain an unpleasantly unfamiliar appearance which, in our view already expressed in the review of \textsc{Prasse}’s tables in these pages [1811 May 25], is not outweighed by the benefit.

Otherwise, the type and paper in this edition of the logarithm tables leave nothing to be desired, and the greatest care has been devoted to accuracy. In an edition that gives so much care to small details affecting convenience of use, the sparse provision of proportional parts is surprising: one often has to turn backwards or forwards to find those needed at the moment.
\SourceLeaf{264}

\pdfbookmark[1]{Hassler. 1831 March 31.}{en-hassler1831}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen. 1831 March 31.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Tabulae logarithmicae et trigonometricae notis septem decimalibus expressae.}
\textit{In forma minima. Purgatae ab erroribus praecedentium tabularum cura} F. K. \textsc{Hassler.} New York. G. C. and H. Carvill.

This transatlantic edition of the logarithm tables is distinguished by the exceptional neatness of its stereotype printing. Throughout, it gives to seven decimal places the logarithms of numbers up to 100000, and the logarithms of sines, tangents, cosines and cotangents for every second in the first degree, every ten seconds in the next two degrees, and every thirty seconds in all the remaining degrees of the quadrant. It also gives the natural sines and tangents throughout at intervals of thirty seconds. All this occupies 312 pages in small octavo or large duodecimo. Such compression could admittedly be achieved only with very small type, which, for all its beauty, may well be almost too small for everyday use by most eyes that are not nearsighted. Particular care seems to have been devoted to accuracy: at least, during a period in which we tried using the tables frequently, we encountered not a single printing error.

\pdfbookmark[1]{Solution of Quadratic Equations. 1840.}{en-quadratisch1840}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par \textsc{Vega} and \textsc{Hülsse.} Sammlung mathematischer Tafeln. 1840.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Solution of quadratic equations in the form in which the coefficients}
\textit{of the equation themselves are not given, but their logarithms, and in which one needs}
\textit{not the roots themselves (or one of them), but rather their logarithms}
\textit{for further use.}

Carrying out this task with the ordinary logarithm tables alone necessarily requires four lookups. Two lookups suffice if one uses either the trigonometric logarithm tables or the tables for logarithms of sums and \SourceLeaf{265} differences. A single lookup suffices if the latter table is extended, as here, by the additional columns $D$, $E$ and $F$.

The fourth column, $D$, contains $B+C$, the fifth, $E$, contains $A+C$,
the sixth, $F$, contains $B-A$. If we suppose that the numbers themselves to which the logarithms $A$, $B$, $C$ belong are respectively $a$, $b$, $c$, then the fourth column would contain the logarithms of $bc$, the fifth those of $ac$, the sixth those of $\frac{b}{a}$.

It may also be pointed out that the logarithms in the sixth column $F$, which are positive up to $A=0{,}208$, become negative from $A=0{,}209$
onwards (p.\ 640). It makes little difference whether they are given in this negative form or, as here, by their complements; thus, for example, for $A=0{,}367$ under $F$ one could have $-0{,}21180$ or, as here, $9{,}78820$.

To apply these additional columns to the solution of the quadratic equation
\[
pxx+qx+r=0
\]
itself, four different cases must be distinguished:
\begin{enumerate}
\item[I.] $p$ and $r$ have the same signs and $\frac{qq}{pr}$ is not less than $4$;
\item[II.] $p$ and $r$ have the same signs and $\frac{qq}{pr}$ is less than $4$;
\item[III.] $p$ and $r$ have opposite signs and $-\frac{pr}{qq}$ is greater than $2$;
\item[IV.] $p$ and $r$ have opposite signs and $-\frac{pr}{qq}$ is less than $2$.
\end{enumerate}
The case in which $-\frac{pr}{qq}=2$ holds can be assigned either to III.\ or to IV.

\Needspace{24\baselineskip}
In case II.\ the roots are imaginary; in the other cases each of the two roots is obtained in two ways. The following scheme makes everything easy to take in. Here
\[
\frac{q}{p}=h,\quad \frac{r}{q}=g
\]
has been set, partly for brevity and partly because the calculation is indeed most conveniently carried out in this form.

\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.7}\begin{tabular}{rlll}
 & & \emph{First root.} & \emph{Second root.} \\
I. & $+\frac{h}{g}=bc=d$ & $-\frac{h}{b}=-gc$ & $-gb=-\frac{h}{c}$ \\
II. & $+\frac{h}{g}<4$ & Imaginary. & Imaginary. \\
III. & $-\frac{g}{h}=ac=e$ & $+ha=-\frac{g}{c}$ & $+\frac{g}{a}=-hc$ \\
IV. & $-\frac{g}{h}=\frac{b}{a}=f$ & $+\frac{h}{a}=-\frac{g}{b}$ & $+ga=-hb$
\end{tabular}\endgroup
\end{center}
\par
\SourceLeaf{266}
Each reader will easily be able to work out the proofs of these rules. For good measure, an example of their use may be added.

\begin{center}
\begin{tabular}{rl}
Let the given data be & $\log p=0{,}69897$ \\
 & $\log q=0{,}84510$ \\
 & $\log r=0{,}77815\,\mathrm{n}$ \\
Thus & $\log h=0{,}14613$ \\
 & $\log g=9{,}93305\,\mathrm{n}$ \\
 & $\log(-\frac{g}{h})=9{,}78692$
\end{tabular}
\end{center}

One sees immediately that case IV.\ applies here, so that $9{,}78692$ must be sought in the sixth column under $B-A$ or $F$. The only part of the table (p.\ 643) needed here would be the following:
\begin{center}
\begin{tabular}{c|c|c}
$A$ & $B$ & $B-A$ or $F$ \\
$0{,}367$ & $0{,}15520$ & $9{,}78820$ \\
$0{,}368$ & $0{,}15489$ & $9{,}78689$
\end{tabular}
\end{center}
Thus $F=9{,}78692$ corresponds to
\begin{center}
\begingroup\setlength{\tabcolsep}{3pt}\begin{tabular}{l}
$A=0{,}36798=\log a$, from which $\log\frac{h}{a}=9{,}77815$, $\log ga=0{,}30103\,\mathrm{n}$ or \\
$B=0{,}15490=\log b$, from which $\log(-\frac{g}{b})=9{,}77815$, $\log(-hb)=0{,}30103\,\mathrm{n}$.
\end{tabular}\endgroup
\end{center}

\expandafter\def\csname HistoricalNoteText21\endcsname{I have had long stretches of the table checked in this respect, but among thousands of cases only a single exception has been found, namely at the arc \(27^{0}54^{\prime}0^{\prime\prime}\). I can attribute this exception, and any others that may still occur here and there, only to an oversight, and not to an intention.}

\par\Needspace{12\baselineskip}\pdfbookmark[1]{Vega. Thesaurus Logarithmorum. 1851.}{en-vega1851}
\begin{center}
\rule{0.7\linewidth}{0.4pt}\par
Astronomische Nachrichten. No.\ 756. 1851. May 2.\par
\rule{0.7\linewidth}{0.4pt}
\end{center}
\begin{center}\emph{Some Remarks on} \textsc{Vega}'s \emph{Thesaurus Logarithmorum, by}\par
\emph{Privy Councillor} \textsc{Gauss}.\end{center}

As is well known, \textsc{Vega}'s \emph{Thesaurus Logarithmorum} is for the most part a new printing of \textsc{Vlacq}'s larger logarithm tables. In the preface, \textsc{Vega} lists a considerable number of errors in the original that he has corrected, adding that he has also put right a very large number of inaccuracies in the last digit of the logarithms, amounting to one, two, three or four units. The newly added tables too, he says, were calculated, checked and corrected with equal care (in particular, therefore, the logarithms of the trigonometric quantities given for every individual second in \SourceLeaf{267} the first two degrees). \textsc{Vega} now seems to have flattered himself with the hope that his tables had in this way become almost free of errors. To arrive at \emph{completely} error-free tables, he promises a reward of one ducat for the first report of each error that might still remain and could lead to an incorrect calculation (\emph{pro sphalmatibus calculum turbantibus}). Whether this offer, dated $1^{\mathrm{st}}$ October $1794$, ever had any result is unknown to me.

I am unsure whether \textsc{Vega} had made entirely clear to himself which errors should be regarded as possibly leading to incorrect calculations. For all tables intended to represent theoretically determined irrational quantities, the familiar principle is that the tabulated quantity should always approach the true value as closely as the chosen number of decimal places permits; consequently, the deviation must never exceed half a unit in the last decimal place. Every breach of this strict rule is an error that could lead a calculator who relies on strict agreement to an incorrect result. If this strict interpretation is abandoned and the \emph{significance} of the inaccuracy is allowed to enter the judgement, the decision strays into the realm of arbitrariness. The circumstance already mentioned, that \textsc{Vega} himself speaks of corrections to \textsc{Vlacq}'s tables amounting to only one unit in the last place, and describes complete freedom from error as his goal, does indeed seem to indicate that he had the strict interpretation in mind. Moreover, in very many comparisons made as occasion arose with determinations to more places, I have always found the first part of the Thesaurus, which contains the logarithms of consecutive integers, very accurate.

Since then, similar prizes for the first report of errors in the numbers have been offered for several other logarithm tables, with the aim of perfecting their accuracy. I do not know, however, whether these offers had any success, apart from that concerning the logarithmic and trigonometric handbook edited by \textsc{Köhler} and published by Tauchnitz in Leipzig in $1847$. When these tables first appeared, the publisher promised one louis d'or for the first \SourceLeaf{268} report, submitted within a specified period, of each error capable of causing incorrect results. According to a printed report of 1 July 1848, this reward was actually paid for four errors reported. What deserves honourable mention here is that one of these errors could qualify only if the strict interpretation above was accepted. The logarithm of \(103000\), which to \(12\) places is
\[
=5{,}012837224705
\]
was given in the first printings with eight digits as
\[
=5{,}01283723
\]
whereas the number rounded according to the principle is \(5{,}01283722\). It is to be hoped that this decision will be respected as a precedent in similar cases in future.

Had \textsc{Vega} accepted the same strict interpretation, he might easily have fared like King Shiram, whose granaries did not suffice to pay the reward he had promised the inventor of chess.

\Needspace{42\baselineskip}
That the reward offered by \textsc{Vega} could, on that assumption, have cost him dearly can already be seen, without any recalculation, from a circumstance that is easily confirmed but, to my knowledge, has not been discussed anywhere else. In the table of logarithms of trigonometric quantities, the numbers in the sine column are almost without exception\HistoricalNote{21} exactly equal to the sum of the numbers in the cosine and tangent columns. Since all these numbers are only rounded values of the exact irrational quantities, it is clear that with strictly correct rounding this equality will fail in every case where the deviations from the exact values in the second and third columns have the same sign and their sum exceeds half a unit in the last decimal place. It is easy to see that among a large \SourceLeaf{269} number of cases this exception will occur, on average, once in four. Actual counts in seven-digit tables in which care has been taken over the correctness of the last digit confirm this. (For example, such a count in the \textsc{Köhler} tables mentioned, over the \(900\) individual minutes from \(30^{0}0^{\prime}\) to \(44^{0}59^{\prime}\), gave exactly \(225\) such cases; this perfect agreement must, of course, be regarded as accidental.) \textsc{Vega}'s Thesaurus contains the logarithms of the sines, cosines and tangents of \(22680\) arcs. On the assumption, therefore, that all the numbers in two of these columns have been rounded strictly according to the principle, one may expect, with a small uncertainty either way, \(5670\) logarithms in the third column to be incorrect by one unit. For the price of that many ducats, capable people would probably have been willing to recalculate the whole.

Which two columns are the original ones can be determined by comparison with other determinations reliable to more than ten places: from only a few arcs, and with certainty, if the assumption of strict correctness in the original columns holds; otherwise, from a somewhat larger number, at least with a preponderance of probability.

\Needspace{42\baselineskip}
Some material useful for this purpose is already available at the end of the decimal tables published by \textsc{Hobert} and \textsc{Ideler} in 1799. Although printed with only seven digits, they had been completed in manuscript to twice as many. There, \(138\) erroneous logarithms in \textsc{Vega}'s Thesaurus are listed. To conform exactly to the rule, \(127\) of them require a correction of one unit in the tenth place, \(10\) a correction of two units, and one a correction of three units. Of the \(127\), \(49\) concern sines, \(35\) cosines and \(43\) tangents; the remaining \(11\) corrections, of \(2\) or \(3\) units, concern tangents only. The arcs in question are those measured by multiples of \(27\) minutes; those not listed are the ones whose logarithms needed no correction. These comparisons could, moreover, have been made without \textsc{Hobert-Ideler}'s manuscript tables, since the widely available \textsc{Callet} tables contain the logarithms of sines and cosines to \(14\) digits for every thousandth of the quadrant. If one also takes from them the material needed for all arcs below \SourceLeaf{270} two degrees that are measured by multiples of \(5^{\prime}24^{\prime\prime}\) but not of \(27^{\prime}\), one obtains a comparison of \textsc{Vega}'s logarithms for \(118\) arcs with more accurate determinations. The results are assembled in the following summary (I):
\[
\begin{array}{rccc}
 & \mathrm{Sin.} & \mathrm{Cos.} & \mathrm{Tang.} \\
0 & 65 & 75 & 54 \\
1 & 53 & 43 & 53 \\
2 &    &    & 10 \\
3 &    &    & 1
\end{array}
\]
The meaning of these numbers, for example those in the last column, is that among \(118\) tangent logarithms, \(54\) are correctly given, \(53\) need a correction of one unit in the tenth place, \(10\) a correction of two units, and one a correction of three units. This already shows decisively that \emph{none} of the columns in \textsc{Vega}'s table is correct throughout, and with a preponderance of probability that the tangent logarithms are the derived ones, obtained by simply subtracting the numbers in the cosine column from those in the sine column.

\Needspace{22\baselineskip}
The authors of the decimal tables mentioned could, moreover, have supplied twice as many comparisons from their manuscript. A much larger yield can be obtained, however, by using the very valuable table of \textsc{Brigg}'s in the Trigonometria Britannica, published by \textsc{Gellibrand} in 1633 after its author's death. It gives the logarithms of sines and cosines to \(14\) digits for every hundredth of an ordinary degree, and \textsc{Callet} took the numbers mentioned above from it. It supplies the material for checking \textsc{Vega}'s tables at \(1060\) arcs, or \(3180\) logarithms altogether. I myself have confined this check to \(81\) arcs, or \(243\) logarithms, from \(14^{0}0^{\prime}\) to \(18^{0}0^{\prime}\). The result follows here (II):
\[
\begin{array}{rccc}
 & \mathrm{Sin.} & \mathrm{Cos.} & \mathrm{Tang.} \\
0 & 29 & 56 & 36 \\
1 & 52 & 25 & 42 \\
2 &    &    & 3
\end{array}
\]
\par
\SourceLeaf{271}
Combining groups (I) and (II), but counting the two arcs common to both only once, gives the following yield for 190 arcs (III):
\begin{center}
\begin{tabular}{rrrr}
 & Sin. & Cos. & Tang. \\
0 & 89 & 126 & 87 \\
1 & 101 & 64 & 90 \\
2 & & & 12 \\
3 & & & 1
\end{tabular}
\end{center}
Before these numbers can be used to estimate the ratio of correct to incorrect logarithms, a small deduction must be made. In (I), the logarithm of the sine of $45^{0}$ has been counted twice, namely also as $\log\cos45^{0}$; the tangent column also includes the logarithm of the tangent of $45^{0}$, which is rational. The same applies to (III). For the purpose above, its result must therefore be stated as follows: of 568 irrational logarithms checked, 301 proved correct and 267 incorrect. If this ratio could be regarded as holding on average, among the 68038 irrational logarithms in \textsc{Vega}'s Thesaurus, excluding, as is reasonable, the cotangents, probability would lead one to expect about 31983 errors.

\Needspace{36\baselineskip}
This number is probably still much too small. Among my papers I find calculations of the trigonometric logarithms to 14 digits, made some time ago for other purposes, for a couple of groups of arcs that advance, not in jumps, but at the same intervals as \textsc{Vega}'s tables. These show at least that the result (III) above does not yet give a true measure of the inaccuracy of these tables. Among those 190 arcs, there is not a single case in which the logarithm of a sine or cosine would need correction by more than \textit{one} unit; such cases are by no means rare among arcs that do \textit{not} occur in the Trigonometria Britannica, and for which the material needed for comparison must therefore first be obtained by a separate calculation. I therefore append the results of those calculations, since they can give our conception of the degree of inaccuracy in the numbers of \textsc{Vega}'s Thesaurus a firmer basis.
\par
\SourceLeaf{272}
Comparison of the numbers in the Thesaurus for the 21 arcs from $15^{0}38^{\prime}20^{\prime\prime}$ to $15^{0}41^{\prime}40^{\prime\prime}$ with more accurately calculated values gave (IV):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&4&12&1\\
1&9&8&8\\
2&6&1&6\\
3&2&&4\\
4&&&2
\end{tabular}\end{center}
The greatest deviations occur at the following arcs:
\[
\begin{array}{l l r r r}
15^{0}40^{\prime}20^{\prime\prime},&\text{where the corrections}&+3,&-1,&+4\\
15\quad41\quad30,&\text{where the following}&+3,&0,&+4
\end{array}
\]
are to be applied to the logarithms of the sine, cosine and tangent.

\Needspace{11\baselineskip}Similarly, comparison of \textsc{Vega}'s numbers for the 93 arcs from $1^{0}19^{\prime}52^{\prime\prime}$ to $1^{0}21^{\prime}24^{\prime\prime}$ with a more accurate calculation gave the following (V):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&38&30&17\\
1&39&56&41\\
2&15&7&22\\
3&1&&11\\
4&&&2
\end{tabular}\end{center}
The greatest deviations occur at the arcs $1^{0}20^{\prime}10^{\prime\prime}$ and $1^{0}20^{\prime}15^{\prime\prime}$; the necessary corrections are $-2,+1,-4$ for the former and $-2,+2,-4$ for the latter.

\Needspace{28\baselineskip}
Groups IV and V do not have the same origin. The numbers in the Thesaurus for group IV were taken from \textsc{Vlacq}'s Trigonometria Artificialis, whereas the others belong to the newly added material calculated under \textsc{Vega}'s direction and supervision by Lieutenant \textsc{Dorfmund}. In the summaries above, the latter appear somewhat less inaccurate than the former, although group IV contains too few cases to support a firm judgement. In any event, combining the two groups gives an estimate \SourceLeaf{273} of the total inaccuracy of the tables that is more likely to be somewhat too favourable than the reverse. The combination gives, for 114 arcs (VI):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&42&42&18\\
1&48&64&49\\
2&21&8&28\\
3&3&&15\\
4&&&4
\end{tabular}\end{center}
Thus, among 342 logarithms, there are only 102. that need no correction, as against 240 inaccurate ones. At this ratio, among the 68038 irrational logarithms one would expect 47746 inaccurate ones.

The sum of the squares of the deviations is found to be 159 for sines, 96 for cosines and 360 for tangents. The mean error may therefore be taken as $1{,}18$ for sines, $0{,}92$ for cosines and $1{,}78$ for tangents. After this, there can be no doubt that the tangent logarithms are the derived ones.

\begin{samepage}
The smaller inaccuracy of the numbers in the cosine column than in the sine column can surely be attributed, at least in part, to the simpler interpolation methods needed to fill the gaps in the former. Other causes may possibly have contributed, but only uncertain conjectures could be made about them.
\begin{center}\bigskip\rule{.3\linewidth}{.4pt}\end{center}
\end{samepage}

\expandafter\def\csname HistoricalNoteText22\endcsname{This part of the solution has already been given by the illustrious \textsc{Euler}, by a method somewhat different from ours. \textit{Inst. Calc. Integr.} Vol. II, p. 432.}

\clearpage
\fancyhead[L]{\small THEORY OF INTERPOLATION}
\pdfbookmark[0]{Theory of interpolation treated by a new method}{en-interpolation-nachlass}\hypertarget{en-interpolation-nachlass}{}\zlabel{en-interpolation-nachlass}
\begingroup
\GaussNewcommand{\arraystretch}{1.35}
\SourceLeaf{274}
\begin{center}\textbf{POSTHUMOUS PAPERS.}\par\bigskip
\textbf{THEORY OF INTERPOLATION}\par\medskip
\textbf{TREATED BY A NEW METHOD.}\par\medskip
\rule{.15\linewidth}{.4pt}\end{center}
\InterpolationArticle{1}
\textsc{Problem.}\quad\textit{Find the sum of the series}
\[
\begin{aligned}
&\frac{a^n}{(a-b)(a-c)(a-d)(a-e)\ldots}\\[5pt]
&+\frac{b^n}{(b-a)(b-c)(b-d)(b-e)\ldots}\\
&+\frac{c^n}{(c-a)(c-b)(c-d)(c-e)\ldots}\\[5pt]
&+\frac{d^n}{(d-a)(d-b)(d-c)(d-e)\ldots}\\
&+\frac{e^n}{(e-a)(e-b)(e-c)(e-d)\ldots}+\text{etc.}
\end{aligned}
\]
\textit{where $a,b,c,d,e$ are $m$ distinct quantities, and $n$ is any integer, positive, negative or even 0.}

\textit{Solution.}\quad For brevity, put
\[
\begin{aligned}
\frac1{(a-b)(a-c)(a-d)(a-e)\ldots}&=\alpha\\
\frac1{(b-a)(b-c)(b-d)(b-e)\ldots}&=\beta\\
\frac1{(c-a)(c-b)(c-d)(c-e)\ldots}&=\gamma\\
\frac1{(d-a)(d-b)(d-c)(d-e)\ldots}&=\delta,\ \text{etc.}
\end{aligned}
\]
so that the required sum, which we shall denote by $S^n$, becomes $=\alpha a^n+\beta b^n+\gamma c^n+\delta d^n+$ etc. It is evident that, if $x$ denotes an indeterminate quantity, expanding the sum
\SourceLeaf{275}
\[
P=\frac\alpha{1-ax}+\frac\beta{1-bx}+\frac\gamma{1-cx}+\frac\delta{1-dx}+\text{etc.}
\]
in a series of ascending powers of $x$ gives
\[
S^{0}+S^1x+S^2xx+S^3x^3+\text{etc.}\quad\text{to infinity}
\]
Put $(1-ax)(1-bx)(1-cx)(1-dx)\ldots=Q$; then $Q$ will be a polynomial in the indeterminate $x$, reaching the $m^{\mathrm{th}}$ degree; $PQ$, however, will be a polynomial of the $m-1^{\mathrm{th}}$ degree, namely $=$
\[
\begin{aligned}
&\alpha(1-bx)(1-cx)(1-dx)\ldots\\
&+\beta(1-ax)(1-cx)(1-dx)\ldots\\
&+\gamma(1-ax)(1-bx)(1-dx)\ldots\\
&+\delta(1-ax)(1-bx)(1-cx)\ldots\\
&+\text{etc.}
\end{aligned}
\]
A closer examination shows that the substitution $x=\frac1a$ makes all terms except the first vanish, while the first becomes
\[
\alpha(1-\tfrac ba)(1-\tfrac ca)(1-\tfrac da)\ldots=\frac1{a^{m-1}}
\]
In the same way, the substitution $x=\frac1b$ makes all terms except the second vanish, and this becomes $=\frac1{b^{m-1}}$. Likewise, the substitutions $x=\frac1c$, $x=\frac1d$ etc. turn $PQ$ into $\frac1{c^{m-1}}$, $\frac1{d^{m-1}}$ etc. It follows that $PQ-x^{m-1}$ takes the value 0 under all these substitutions, which is impossible unless it is identically $=0$, or $PQ=x^{m-1}$; otherwise the equation $PQ-x^{m-1}=0$, whose degree is no higher than the $m-1^{\mathrm{th}}$, would have $m$ distinct roots $\frac1a,\frac1b,\frac1c,\frac1d\ldots$.

Now let
\[
Q=1-Ax+Bxx-Cx^3+Dx^4-\text{etc.}
\]
where $A$ is the sum of the quantities $a,b,c,d\ldots$; $B$ the sum of their products taken two at a time; $C$ the sum of their products taken three at a time, etc. Since expanding the fraction $\frac{x^{m-1}}Q=P$ must give
\[
S^{0}+S^1x+S^2xx+S^3x^3+\text{etc.}
\]
it is evident, first, that the following must hold: $S^{0}=0$, $S^1=0$, $S^2=0$ etc., up to $S^{m-2}=0$\HistoricalNote{22}; then
\SourceLeaf{276}
the relations $S^{m-1}=1$, $S^m=A$ hold, and finally the later terms are determined, as terms of a recurrent series, by the following rule:
\[
\begin{aligned}
S^m&=A\\
S^{m+1}&=AS^m-BS^{m-1}=AA-B\\
S^{m+2}&=AS^{m+1}-BS^m+CS^{m-1}=A^3-2BA+C\\
&\text{etc.}
\end{aligned}
\]
\Needspace{14\baselineskip}
It is indeed easy to infer from this that $S^{m+1}$ $=aa+bb+cc+\ldots+B$, or the sum of the squares together with the sum of all products of two distinct quantities among $a,b,c,d\ldots$. But to see more clearly how the later terms are formed from the elements $a,b,c,d\ldots$, we observe that $\frac1Q$ is the product of the series
\[
\begin{aligned}
&1+ax+aaxx+a^3x^3+\text{etc.}\\
&1+bx+bbxx+b^3x^3+\text{etc.}\\
&1+cx+ccxx+c^3x^3+\text{etc.}\\
&1+dx+ddxx+d^3x^3+\text{etc.}\\
&\text{etc.}
\end{aligned}
\]
This product is $=\Sigma a^\lambda b^\mu c^\nu\ldots\times x^{\lambda+\mu+\nu.\,.}$, where the exponents $\lambda,\mu,\nu\ldots$ must be assigned all integer values from 0 to infinity and combined in every possible way. Thus, in the series into which $\frac1Q$ expands, to obtain the coefficient of the term containing $x^{n+1-m}$ we must split the number $n+1-m$ in every possible way into $n$ integer parts $\lambda+\mu+\nu+.\,.$ (among which a part 0 is also allowed), admitting every permutation of these parts as well; we then add the individual products $a^\lambda b^\mu c^\nu\ldots$. Their sum will be the required coefficient, and at the same time $=S^n$. A little attention shows that the following rule is entirely equivalent: from the $m$ quantities $a,b,c,d\ldots$ take all combinations of $n+1-m$ elements, allowing repetitions, and regard each combination as a product; the sum of these products will be $=S^n$. Accordingly, as above, $S^{m+1}$ will be the sum of all products of two quantities among $a,b,c,d\ldots$, whether distinct or identical; $S^{m+2}$ the sum of all products of three, distinct or identical, etc.

It only remains for us to show how to determine the sum of our progression for negative values of $n$. For this purpose, we shall put the first term of the sum $S^{-n}$, namely $\frac{a^{-n}}{(a-b)(a-c)(a-d)\ldots}$, in the following form
\SourceLeaf{277}
\[
\pm\frac1{abcd\ldots}\times\frac{(\frac1a)^{m+n-2}}{(\frac1a-\frac1b)(\frac1a-\frac1c)(\frac1a-\frac1d)\ldots}
\]
\Needspace{15\baselineskip}
where the upper or lower sign is to be taken according as $m$ is odd or even; the same transformation can also be applied to the remaining terms. Therefore, if the symbol $T$ denotes the expression formed from $\frac1a,\frac1b,\frac1c,\frac1d.\,.$ in the same way as $S$ is formed from $a,b,c,d\ldots$, evidently $S^{-n}=\pm\frac{T^{m+n-2}}{abcd\ldots}$. This case has thus been reduced to the preceding one, and the result is
\[
S^{-1}=\pm\frac1{abcd\ldots},\qquad S^{-2}=\pm\frac{\frac1a+\frac1b+\frac1c+\frac1d+.\,.}{abcd\ldots},
\]
$S^{-3}$ equals the product of $\pm\frac1{abcd\ldots}$ and the sum of all products of two quantities among $\frac1a,\frac1b,\frac1c,\frac1d\ldots$, distinct or identical, etc.
\InterpolationArticle{2}
We shall apply the preceding investigation to the case in which the quantities $a,b,c,d$ are given imaginary values. In this way we shall very easily obtain some remarkable relations that would present greater difficulties if treated by another method. Let $E$ be the base of natural logarithms, and $i$ the imaginary quantity $\BareRoot{-1}$; in place of the real quantities $a,b,c\ldots$, let us consider the imaginary quantities $E^{ia},E^{ib},E^{ic},E^{id}\ldots$ and $E^{-ia},E^{-ib},E^{-ic},E^{-id}\ldots$, and put
\[
\begin{aligned}
&\frac{E^{ina}}{(E^{ia}-E^{ib})(E^{ia}-E^{ic})(E^{ia}-E^{id})\ldots}\\
&+\frac{E^{inb}}{(E^{ib}-E^{ia})(E^{ib}-E^{ic})(E^{ib}-E^{id})\ldots}\\
&+\frac{E^{inc}}{(E^{ic}-E^{ia})(E^{ic}-E^{ib})(E^{ic}-E^{id})\ldots}\\
&+\frac{E^{ind}}{(E^{id}-E^{ia})(E^{id}-E^{ib})(E^{id}-E^{ic})\ldots}+\text{etc.}=S^n,\quad\text{and}
\end{aligned}
\]
\[
\begin{aligned}
&\frac{E^{-ina}}{(E^{-ia}-E^{-ib})(E^{-ia}-E^{-ic})(E^{-ia}-E^{-id})\ldots}\\
&+\frac{E^{-inb}}{(E^{-ib}-E^{-ia})(E^{-ib}-E^{-ic})(E^{-ib}-E^{-id})\ldots}\\
&+\frac{E^{-inc}}{(E^{-ic}-E^{-ia})(E^{-ic}-E^{-ib})(E^{-ic}-E^{-id})\ldots}\\
&+\frac{E^{-ind}}{(E^{-id}-E^{-ia})(E^{-id}-E^{-ib})(E^{-id}-E^{-ic})\ldots}+\text{etc.}=T^n
\end{aligned}
\]
\SourceLeaf{278}
\Needspace{14\baselineskip}
Thus, if the number of quantities $a,b,c,d\ldots$ is denoted by $m$, the sums $S^{0},S^1,S^2\ldots S^{m-2}$, as well as $T^{0},T^1,T^2\ldots T^{m-2}$, will all be $=0$; further, $S^{m-1}=T^{m-1}=1$; $S^m$ will be the sum of the quantities $E^{ia},E^{ib},E^{ic},E^{id}\ldots$; $S^{m+1}$ the sum of all their products taken two at a time, distinct or identical; $S^{m+2}$ the sum of their products taken three at a time, etc. In the same way, the values of the sums $T^m,T^{m+1},T^{m+2}$ etc. are to be formed from the quantities $E^{-ia},E^{-ib},E^{-ic},E^{-id}\ldots$.

\Needspace{21\baselineskip}
Now, since it is known that $E^{ix}+E^{-ix}=2\cos x$, $E^{ix}-E^{-ix}=2i\sin x$, it is easy to see that the value of the expression $\frac12(S^n+T^n)$, which for $n=0,1,2\ldots m-2$ is $=0$ and for $n=m-1$ is $=1$, becomes, for $n=m$,
\[
=\cos a+\cos b+\cos c+\cos d\,.\,.\,.\,.
\]
and likewise that $\frac12(S^{m+1}+T^{m+1})$ is the sum of the cosines of all angles obtained by adding \textit{two} of the angles $a,b,c,d.\,.$, distinct or identical; $\frac12(S^{m+2}+T^{m+2})$ is the sum of the cosines of all angles obtained by adding \textit{three} of the same angles, etc. Similarly, $\frac{S^n-T^n}{2i}=0$ for $n=0,1,2\ldots m-1$; further, it is $=\sin a+\sin b+\sin c+\sin d+.\,.$ for $n=m$; and likewise $\frac{S^{m+1}-T^{m+1}}{2i}$ will be the sum of the sines of all angles obtained by adding two of the angles $a,b,c,d\ldots$, distinct or identical; $\frac{S^{m+2}-T^{m+2}}{2i}$ the sum of the sines of all angles obtained by combining three of the same angles, etc.

We shall now examine the terms of the sums $S^n,T^n$ more closely. We have
\[
\begin{aligned}E^{ia}-E^{ib}&=E^{\frac12i(a+b)}(E^{\frac12i(a-b)}-E^{\frac12i(b-a)})\\
&=2iE^{\frac12i(a+b)}\sin\tfrac12(a-b)\end{aligned}
\]
and likewise
\[
E^{ia}-E^{ic}=2iE^{\frac12i(a+c)}\sin\tfrac12(a-c)\quad\text{etc.}
\]
Hence the denominator of the first term in $S^n$ becomes
\[
=(2i)^{m-1}E^{\frac12i(b+c+d\ldots+(m-1)a)}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots
\]
and, putting $a+b+c+d+\ldots=s$, this term itself becomes
\[
=\frac{E^{i((n+1-\frac12m)a-\frac12s)}}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
In the same way, the following holds:
\[
E^{-ia}-E^{-ib}=-2iE^{-\frac12i(a+b)}\sin\tfrac12(a-b)
\]
from which the first term of the sum $T^n$ finally becomes
\SourceLeaf{279}
\[
=\frac{\pm E^{-i((n+1-\frac12m)a-\frac12s)}}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
\Needspace{24\baselineskip}
where the upper or lower sign applies according as $m$ is odd or even. Adding this to the first term of the sum $S^n$, or subtracting it from that term, we conclude, \textit{first}, that for odd $m$ the first term of the sum $\frac12(S^n+T^n)$ becomes
\[
=\frac{\cos((n+1-\frac12m)a-\frac12s)}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
and the first term of the sum $\frac{S^n-T^n}{2i}$ becomes
\[
=\frac{\sin((n+1-\frac12m)a-\frac12s)}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
\textit{second}, that for even $m$ the first term of the sum $\frac12(S^n+T^n)$ becomes
\[
=\frac{\sin((n+1-\frac12m)a-\frac12s)}{2^{m-1}i^{m-2}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
and the first term of the sum $\frac{S^n-T^n}{2i}$ becomes
\[
=\frac{-\cos((n+1-\frac12m)a-\frac12s)}{2^{m-1}i^{m-2}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
The later terms of the expressions $\frac12(S^n+T^n)$, $\frac{S^n-T^n}{2i}$ will evidently be entirely analogous to the first, and will arise from it simply by interchanging the symbol $a$ with $b,c,d\ldots$. Now denote an arbitrary angle by $k$ and put $n+1-\frac12m=\lambda$. With the aid of the formulas
\[
\begin{aligned}
\cos(\lambda a+k)&=\cos(k+\tfrac12s)\cos(\lambda a-\tfrac12s)\\&\qquad-\sin(k+\tfrac12s)\sin(\lambda a-\tfrac12s)\\
\sin(\lambda a+k)&=\cos(k+\tfrac12s)\sin(\lambda a-\tfrac12s)\\&\qquad+\sin(k+\tfrac12s)\cos(\lambda a-\tfrac12s)
\end{aligned}
\]
\Needspace{24\baselineskip}
we shall without difficulty obtain the sums of the following series
\[
\begin{aligned}
&\frac{\cos(\lambda a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}\\
&+\frac{\cos(\lambda b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\ldots}\\
&+\frac{\cos(\lambda c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\ldots}\\
&+\frac{\cos(\lambda d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\ldots}+\text{etc.}=U^\lambda
\end{aligned}
\]
and
\SourceLeaf{280}
\[
\begin{aligned}
&\frac{\sin(\lambda a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}\\
&+\frac{\sin(\lambda b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\ldots}\\
&+\frac{\sin(\lambda c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\ldots}\\
&+\frac{\sin(\lambda d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\ldots}+\text{etc.}=V^\lambda.
\end{aligned}
\]
\Needspace{27\baselineskip}
\begin{center}\textit{First case: $m$ is odd.}\end{center}
In this case $\lambda$ must be, not an integer, but an integer with the fraction $\frac12$ added, or half an odd number. There is no need to consider \textit{negative} values of $\lambda$, since $\cos(-\lambda a+k)=\cos(\lambda a-k)$ and $\sin(-\lambda a+k)=-\sin(\lambda a-k)$; thus the sum for a negative value follows directly from that for the opposite positive value simply by changing $k$ into $-k$. This observation will evidently apply in the next case too. It is now easy to see that for $n=0,1,\ldots m-2$, or for $\lambda=-\frac12m+1,-\frac12m+2,\ldots\frac12m-1$, or, if we omit the negative values, for $\lambda=\frac12,\frac32,\frac52\ldots\frac12m-1$, both $U^\lambda=0$ and $V^\lambda=0$ hold; further,
\[
\begin{aligned}
U^{\frac12m}&=(2i)^{m-1}\cos(\tfrac12s+k),\\V^{\frac12m}&=(2i)^{m-1}\sin(\tfrac12s+k)\\
U^{\frac12m+1}&=(2i)^{m-1}\{\cos(\tfrac12s+k+a)+\cos(\tfrac12s+k+b)\\&\qquad+\cos(\tfrac12s+k+c)\\
&\qquad+\cos(\tfrac12s+k+d)+\text{etc.}\}\\
V^{\frac12m+1}&=(2i)^{m-1}\{\sin(\tfrac12s+k+a)+\sin(\tfrac12s+k+b)\\&\qquad+\sin(\tfrac12s+k+c)\\
&\qquad+\sin(\tfrac12s+k+d)+\text{etc.}\}
\end{aligned}
\]
$U^{\frac12m+2}$ or $V^{\frac12m+2}$ equals the product of $(2i)^{m-1}$ and the sum of the cosines or sines of all angles obtained by adding $\frac12s+k$ to two of the angles $a,b,c,d\ldots$, distinct or identical; $U^{\frac12m+3}$ or $V^{\frac12m+3}$ equals the product of $(2i)^{m-1}$ and the sum of the cosines or sines of all angles obtained by adding $\frac12s+k$ to three of the same angles, etc. Moreover, there is scarcely any need to point out that a power of the imaginary quantity $i$ is $=+1$ when its exponent is twice an even number, and $=-1$ when it is twice an odd number.
\Needspace{24\baselineskip}
\begin{center}\textit{Second case: $m$ is even.}\end{center}
In this case $\lambda$ must be an integer, and for $\lambda=0,1,2\ldots\frac12m-1$ both $U^\lambda=0$ and $V^\lambda=0$ hold. Further,
\SourceLeaf{281}
\[
\begin{aligned}
U^{\frac12m}&=2^{m-1}i^{m-2}\sin(\tfrac12s+k),\\
V^{\frac12m}&=-2^{m-1}i^{m-2}\cos(\tfrac12s+k);\\
U^{\frac12m+1}&=2^{m-1}i^{m-2}\{\sin(\tfrac12s+k+a)+\sin(\tfrac12s+k+b)\\&\qquad+\sin(\tfrac12s+k+c)\\
&\qquad+\sin(\tfrac12s+k+d)+\text{etc.}\}\\
V^{\frac12m+1}&=-2^{m-1}i^{m-2}\{\cos(\tfrac12s+k+a)+\cos(\tfrac12s+k+b)\\&\qquad+\cos(\tfrac12s+k+c)\\
&\qquad+\cos(\tfrac12s+k+d)+\text{etc.}\}
\end{aligned}
\]
$U^{\frac12m+2},U^{\frac12m+3}$ etc. equal the product of $2^{m-1}i^{m-2}$ and the sum of the sines of all angles obtained by adding $\frac12s+k$ to two, three, etc. of the angles $a,b,c\ldots$, distinct or identical; $V^{\frac12m+2},U^{\frac12m+3}$ etc. equal the product of $-2^{m-1}i^{m-2}$ and the sum of the cosines of all angles obtained by adding $\frac12s+k$ to two, three, etc. of the same angles.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.35}
\InterpolationArticle{3}
Let $X$ be a function of the indeterminate $x$ of the form
\[
\alpha+\beta x+\gamma xx+\delta x^3+\text{etc.}
\]
which does not continue to infinity, but breaks off without going beyond the term containing $x^{m-1}$, so that the number of coefficients is no greater than $m$. Then, if for $m$ distinct values of $x$, namely $a,b,c,d\ldots$, the corresponding values of $X$ are known, namely $=A,B,C,D\ldots$, the value of $X$ corresponding to any other value of $x$ can be obtained neatly from these in the following way. Let $t$ be the new value of $x$, and $T$ the corresponding value of $X$, so that the following $m+1$ equations hold
\[
\begin{aligned}
A&=\alpha+\beta a+\gamma aa+\delta a^3+\ldots\\
B&=\alpha+\beta b+\gamma bb+\delta b^3+\ldots\\
C&=\alpha+\beta c+\gamma cc+\delta c^3+\ldots\\
D&=\alpha+\beta d+\gamma dd+\delta d^3+\ldots\\
&\text{etc.}\\
T&=\alpha+\beta t+\gamma tt+\delta t^3+\ldots
\end{aligned}
\]
\endgroup
\par
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{282}
Let these equations be multiplied respectively by
\[
\begin{gathered}
\frac{1}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.\,.}(a-t)}\\[4pt]
\frac{1}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.\,.}(b-t)}\\[4pt]
\frac{1}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.\,.}(c-t)}\\[4pt]
\frac{1}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.\,.}(d-t)}\\
\text{etc.}\\
\frac{1}{(t-a)(t-b)(t-c)\mathinner{.\,.\,.\,.}}
\end{gathered}
\]
and let the products be added to give
\[
\begin{aligned}
&\frac{A}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}(a-t)}\\
&{}+\frac{B}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}(b-t)}\\
&{}+\frac{C}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}(c-t)}\\
&{}+\frac{D}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}(d-t)}\\
&{}+\text{etc.}\\
&{}+\frac{T}{(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}=W
\end{aligned}
\]
Then, from Article 1, where $m$ denoted what for us here is $m+1$, it is easy to conclude that $W=0$; thus multiplication by $(t-a)(t-b)(t-c)\mathinner{.\,.\,.}$ gives
\[
\begin{aligned}
T={}&\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}A\\
&{}+\frac{(t-a)(t-c)(t-d)\mathinner{.\,.\,.}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}}B\\
&{}+\frac{(t-a)(t-b)(t-d)\mathinner{.\,.\,.}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}}C\\
&{}+\frac{(t-a)(t-b)(t-c)\mathinner{.\,.\,.}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}}D\\
&{}+\text{etc.}
\end{aligned}
\]
\InterpolationArticle{4}
The formula found in the preceding article has the property that, without any calculation, it is immediately evident that substituting for $t$ any one of the quantities $a,b,c,d\mathinner{.\,.}$ gives the
corresponding value $A,B,C,D\mathinner{.\,.}$. This is not its only recommendation: it is certainly by far the most convenient for practical use, at least whenever only a sin\SourceLeaf{283}%
gle value of $X$ is to be calculated from the given values. When several
are to be obtained, the following transformation of our formula may sometimes
be preferable
\[
\begin{aligned}
T={}&A+(t-a)\left(\frac{A}{a-b}+\frac{B}{b-a}\right)\\
&{}+(t-a)(t-b)\left(\frac{A}{(a-b)(a-c)}+\frac{B}{(b-a)(b-c)}+\frac{C}{(c-a)(c-b)}\right)\\
&{}+(t-a)(t-b)(t-c)\left(\frac{A}{(a-b)(a-c)(a-d)}+\frac{B}{(b-a)(b-c)(b-d)}\right.\\
&\qquad\left.{}+\frac{C}{(c-a)(c-b)(c-d)}+\frac{D}{(d-a)(d-b)(d-c)}\right)\\
&{}+\text{etc.}
\end{aligned}
\]
(It is derived very easily from the formula of Article 3 by supposing that the number of quantities
$a,b,c,d\mathinner{.\,.\,.}$ increases successively from the single quantity $a$ to the two $a,b$, then to the three $a,b,c$, etc.,
and subtracting each value of $T$ arising in this way from the next.)
Let the coefficients be denoted as follows:
\[
\begin{gathered}\frac{A}{a-b}+\frac{B}{(b-a)},\quad
\frac{A}{(a-b)(a-c)}+\frac{B}{(b-a)(b-c)}+\frac{C}{(c-a)(c-b)}\text{ etc.}\\
=A^{\prime},\ A^{\prime\prime}\text{ etc.}\end{gathered}
\]
\Needspace{23\baselineskip}
further, let $B^{\prime},B^{\prime\prime}$ etc. denote what results from $A^{\prime},A^{\prime\prime}$ etc. when $a,b,c\mathinner{.\,.\,.}$
are replaced respectively by $b,c,d\mathinner{.\,.\,.}$, and $A,B,C\mathinner{.\,.\,.}$ respectively by $B,C,D\mathinner{.\,.\,.}$; similarly, let $C^{\prime},C^{\prime\prime}$ etc. denote what results from $A^{\prime},A^{\prime\prime}$ etc. when $a,b,c\mathinner{.\,.\,.}$ are replaced respectively by $c,d,e\mathinner{.\,.\,.}$, and $A,B,C\mathinner{.\,.\,.}$ respectively by $C,D,E\mathinner{.\,.\,.}$, and so on. Then we shall have
\[
\begin{array}{lll}
A^{\prime}=\dfrac{A-B}{a-b},&B^{\prime}=\dfrac{B-C}{b-c},&C^{\prime}=\dfrac{C-D}{c-d}\ \mathinner{.\,.\,.}\\[5pt]
A^{\prime\prime}=\dfrac{A^{\prime}-B^{\prime}}{a-c},&B^{\prime\prime}=\dfrac{B^{\prime}-C^{\prime}}{b-d},&C^{\prime\prime}=\dfrac{C^{\prime}-D^{\prime}}{c-e}\ \mathinner{.\,.\,.}\\[5pt]
A^{\prime\prime\prime}=\dfrac{A^{\prime\prime}-B^{\prime\prime}}{a-d},&B^{\prime\prime\prime}=\dfrac{B^{\prime\prime}-C^{\prime\prime}}{b-e},&C^{\prime\prime\prime}=\dfrac{C^{\prime\prime}-D^{\prime\prime}}{c-f}\ \mathinner{.\,.\,.}\\
\text{etc.}&&
\end{array}
\]
and
\[\begin{aligned}
T&=A+A^{\prime}(t-a)+A^{\prime\prime}(t-a)(t-b)\\&+A^{\prime\prime\prime}(t-a)(t-b)(t-c)+\mathinner{.\,.}
\end{aligned}\]
The number of quantities $A^{\prime},B^{\prime},C^{\prime}$ etc. to be calculated here will be $m-1$, the number of
quantities $A^{\prime\prime},B^{\prime\prime},C^{\prime\prime}$ etc. will be $m-2$, and so on.
\InterpolationArticle{5}
The following modification of the formula of Article 3 can also be used
to advantage. Let $\mathfrak{X}$ be an arbitrary polynomial in the indeterminate $x$, but not beyond the
\SourceLeaf{284}
$m-1^{\mathrm{th}}$ degree; and let $\mathfrak{A},\mathfrak{B},\mathfrak{C}.\mathfrak{D}\mathinner{.\,.\,.\,.}\mathfrak{T}$ be its values for $x=a,b,c,d\mathinner{.\,.\,.}t$
respectively. Then, by Article 1,
\[
\begin{aligned}
0={}&\frac{\mathfrak{A}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}(a-t)}\\
&{}+\frac{\mathfrak{B}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}(b-t)}\\
&{}+\frac{\mathfrak{C}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}(c-t)}\\
&{}+\frac{\mathfrak{D}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}(d-t)}\\
&{}+\text{etc.}\\
&{}+\frac{\mathfrak{T}}{(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}
\end{aligned}
\]
From this it is easy to deduce
\[
\begin{aligned}
T={}&\mathfrak{T}\\
&{}+\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}(A-\mathfrak{A})\\
&{}+\frac{(t-a)(t-c)(t-d)\mathinner{.\,.\,.}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}}(B-\mathfrak{B})\\
&{}+\frac{(t-a)(t-b)(t-d)\mathinner{.\,.\,.}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}}(C-\mathfrak{C})\\
&{}+\frac{(t-a)(t-b)(t-c)\mathinner{.\,.\,.}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}}(D-\mathfrak{D})\\
&{}+\text{etc.}
\end{aligned}
\]
\Needspace{12\baselineskip}
If the function $\mathfrak{X}$ is chosen so as to represent the values of the function $X$, namely $A,B,C,D\mathinner{.\,.\,.}$,
closely, we gain the advantage that the coefficients
$\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}$ etc.
need be multiplied only by small quantities. A constant quantity can also be taken for $\mathfrak{X}$,
for example one of $A,B,C,D\mathinner{.\,.\,.}$; in this case one term disappears from the value of
$T$. Or $\mathfrak{X}$ can be determined so that two or more of these quantities
are represented by $\mathfrak{X}$, in which case just as many terms disappear from $T$.
\InterpolationArticle{6}
What precedes rests on the assumption that the function $X$ does not go beyond the power
$x^{m-1}$, or that the $m^{\mathrm{th}}$ difference vanishes together with the higher differences; in
this case the method of interpolation is rigorously correct. If, however, that assumption
does not hold, interpolation aims only to find, in place of the function $X$, the \textit{simplest} function that satisfies the given values $A,B,C,D\mathinner{.\,.\,.}$. Now,
to enable us to judge the error arising from the neglected higher differences,
\SourceLeaf{285}
let the terms in \(X\) after the power \(x^{m-1}\) be \(\mu x^m+\nu x^{m+1}+\text{etc.}\). Thus, in Article 3,
the relation is not \(W=0\) but, as follows from Article 1, \(W=\mu+\nu(a+b+c+d+\mathinner{.\,.\,.}+t)+\text{etc.}\)
Hence the following must still be added to the value of \(T\) given there
\[
(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}\times\{\mu+\nu(a+b+c+d+\mathinner{.\,.\,.}+t)+\text{etc.}\}
\]

\endgroup

\expandafter\def\csname HistoricalNoteText23\endcsname{The observation, easily derived from Article 5, that the sum of these coefficients must be \(=1\), serves as a check on the calculation.}

\expandafter\def\csname HistoricalNoteText24\endcsname{With the addition of the same restriction that we stated in Article 10.}

\InterpolationArticle{7}
The case most frequent in practice is that in which \(a,b,c,d\mathinner{.\,.\,.}\) form an arithmetic progression. Setting the interval \(=1\), so that \(b=a+1,\ c=a+2\)
etc., the formula of Article 4 becomes
\[
\begin{aligned}
T={}&A\\
&+(t-1)(B-A)\\
&+(t-1)(t-2)\left(\frac{C-2B+A}{2}\right)\\
&+(t-1)(t-2)(t-3)\left(\frac{D-3C+3B-A}{6}\right)\\
&+\text{etc.}
\end{aligned}
\]
or
\[\begin{aligned}
T&=A+A^{\prime}(t-1)+A^{\prime\prime}(t-1)(t-2)\\&+A^{\prime\prime\prime}(t-1)(t-2)(t-3)+\mathinner{.\,.}
\end{aligned}\]
where \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) etc. are calculated by the following algorithm
\[
\begin{array}{lll}
A^{\prime}=B-A,&B^{\prime}=C-B,&C^{\prime}=D-C\quad\text{etc.}\\
2A^{\prime\prime}=B^{\prime}-A^{\prime},&2B^{\prime\prime}=C^{\prime}-B^{\prime},&2C^{\prime\prime}=D^{\prime}-C^{\prime}\quad\text{etc.}\\
3A^{\prime\prime\prime}=B^{\prime\prime}-A^{\prime\prime},&3B^{\prime\prime\prime}=C^{\prime\prime}-B^{\prime\prime},&3C^{\prime\prime\prime}=D^{\prime\prime}-C^{\prime\prime}\quad\text{etc.}
\end{array}
\]
etc. This formula agrees completely with the usual formula for interpolation by differences.

\Needspace{42\baselineskip}
\InterpolationArticle{8}
If, for sufficiently many values of \(x\) proceeding in the arithmetic sequence
\(a,a+1,a+2\mathinner{.\,.\,.}\), the corresponding values of the function \(X\) are known, so that a sequence of \(m\)
successive values of \(x\) can be chosen at will for the calculation of \(T\):
the question arises, \emph{which} values it is best to prefer for this purpose, if we do not wish to use more than \(m\) or to go beyond the \(m-1^{\mathrm{th}}\) difference?
\SourceLeaf{286}
Clearly this must be decided so that the error arising from the difference of the \(m^{\mathrm{th}}\) order is
as small as possible; this error is
\[
=(t-a)(t-a-1)(t-a-2)\mathinner{.\,.\,.\,.}(t-a-m+1)\frac{\Delta}{1.2.3\mathinner{.\,.\,.} m}
\]
if the terms corresponding to \(x=a,a+1,a+2,\mathinner{.\,.\,.} a+m-1\) are used, or
\[
=(t-a-1)(t-a-2)(t-a-3)\mathinner{.\,.\,.\,.}(t-a-m)\frac{\Delta}{1.2.3\mathinner{.\,.\,.} m}
\]
if the terms corresponding to \(x=a+1,a+2,a+3,\mathinner{.\,.\,.} a+m\) are used, or
\[
=(t-a+1)(t-a)(t-a-1)\mathinner{.\,.\,.}(t-a-m+2)\frac{\Delta}{1.2.3\mathinner{.\,.\,.\,.}m}
\]
if the terms corresponding to \(x=a-1,a,a+1,\mathinner{.\,.\,.} a+m-2\) are used, denoting
by \(\Delta\) the difference of the \(m^{\mathrm{th}}\) order, which, since differences of higher orders
are disregarded, can here be considered constant. If, then, the \(m\) terms
corresponding to \(x=a,a+1,a+2,\mathinner{.\,.\,.} a+m-1\) are the most suitable, the first of those
three expressions must be the smallest, and thus, without regard to sign, \(t-a<\)
or at least not \(>t-a-m\), as well as \(t-a+1>\) or at least not \(<t-a-m+1\).
From the former condition it is easy to deduce that \(t-a-m\) must be a negative quantity lying between \(-\frac12m\) and \(-\infty\), whence \(t-a\) will lie between \(+\frac12m\) and \(-\infty\); from
the latter condition, however, \(t-a+1\) will be a positive quantity lying between \(\frac12m\) and
\(+\infty\); therefore \(t-a\) will lie between \(\frac12m-1\) and \(\frac12m\). It follows that, if \(m\) is an even number, the values to be used for interpolation must be chosen so that
the first half lie on one side of the desired term and the second half on the other; if, however,
\(m\) is odd, those terms must be chosen whose middle term lies as close as possible to the desired one.
Whenever, in this case, \(t\) is exactly midway between two consecutive values of \(x\), then, with respect to the error from the neglected difference of the \(m^{\mathrm{th}}\) order, generally speaking it makes no difference whether the term preceding or following the desired one is taken as the middle
of those to be used.

\InterpolationArticle{9}
\emph{Examples.} I. Suppose \(\log.\sin 24^{0}30^{\prime}\) is to be found, when the logarithms of the sines are available for each degree, with fourth and higher differences neglected. In
this case, then, following the rules of the preceding article, we shall use the logarithms of the sines
of the arcs \(23^{0},24^{0},25^{0},26^{0}\). Denoting these by \(A,B,C,D\), the desired logarithm is obtained from the formula of Article 3 as
\SourceLeaf{287}
\[
=-\frac{1}{16}A+\frac{9}{16}B+\frac{9}{16}C-\frac{1}{16}D
\]
whose numerical value, from
\[
\begin{aligned}
A&=9{,}5918780\\
B&=9{,}6093133\\
C&=9{,}6259483\\
D&=9{,}6418420
\end{aligned}
\]
is found to be \(9{,}6177271.5\); the tables give \(9{,}6177270\).

If here, in place of \(\log.\sin 23^{0}\), we had used the logarithm of \(\sin 27^{0}=E=9{,}6570468\), the formula
\[
+\frac{5}{16}B+\frac{15}{16}C-\frac{5}{16}D+\frac{1}{16}E
\]
would have given \(9{,}6177267\,.\,375\).

For this case, the formula of the preceding article gives the error arising from the neglected fourth difference
\(\Delta\) as \(=\frac{3}{128}\Delta\) if \(A,B,C,D\) are used, but as \(=-\frac{5}{128}\Delta\) if \(B,C,D\)\raisebox{-0.3ex}{:}\,\(E\) are used; this error must be added to the calculated value. In our example,
\(\Delta=-0{,}0000066\); the correction calculated from this brings both calculations into agreement with the tables.

II. Suppose the time of the new moon on 16 June 1806 is to be calculated from the longitudes of the sun and moon for
each day, taking account of differences up to and including the fourth.
The Paris ephemerides give the following for local true noon

\begin{center}
\begin{tabular}{r@{\qquad}rrr@{\qquad}rrr}
&\multicolumn{3}{c}{Sun's longitude}&\multicolumn{3}{c}{Moon's longitude}\\
1806 June 14&\(82^{0}\)&\(39^{\prime}\)&\(12^{\prime\prime}\)&\(53^{0}\)&\(19^{\prime}\)&\(15^{\prime\prime}\)\\
15&83&36&30&67&29&43\\
16&84&33&48&81&59&52\\
17&85&31&7&96&44&9\\
18&86&28&24&111&35&30
\end{tabular}
\end{center}

\Needspace{15\baselineskip}
Here the given values of \(x\) are the differences between the longitudes of the sun and moon, and the corresponding values of \(X\) are the times, reckoned from noon on 16 June; the value of \(X\) corresponding to \(x=0\) is sought. Thus
\SourceLeaf{288}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-29^{0}&19^{\prime}&57^{\prime\prime}&=&-105596^{\prime\prime}&A&=&-2\\
b&=&-16&6&47&=&-58007&B&=&-1\\
c&=&-2&33&56&=&-9236&C&=&0\\
d&=&+11&13&2&=&+40382&D&=&+1\\
e&=&+25&7&6&=&+90426&E&=&+2\\
t&=&0&&&&&&&
\end{array}
\]
\Needspace{23\baselineskip}
From this is calculated
\[
\begin{aligned}
\frac{(t-b)(t-c)(t-d)(t-e)}{(a-b)(a-c)(a-d)(a-e)}&=+0{,}0149084\\[5pt]
\frac{(t-a)(t-c)(t-d)(t-e)}{(b-a)(b-c)(b-d)(b-e)}&=-0{,}1050660\\[5pt]
\frac{(t-a)(t-b)(t-d)(t-e)}{(c-a)(c-b)(c-d)(c-e)}&=+0{,}9624567\\[5pt]
\frac{(t-a)(t-b)(t-c)(t-e)}{(d-a)(d-b)(d-c)(d-e)}&=+0{,}1434435\\[5pt]
\frac{(t-a)(t-b)(t-c)(t-d)}{(e-a)(e-b)(e-c)(e-d)}&=-0{,}0157429
\end{aligned}
\]
Multiplying these coefficients\HistoricalNote{23} respectively by \(-2,-1,0,1,2\), the sum of the products
is \(=+0{,}1872069\); hence the new moon will be on 16 June, at \(4^{\mathrm h}29^{\prime}34^{\prime\prime}7\) Paris true
time, or \(4^{\mathrm h}29^{\prime}41^{\prime\prime}4\) mean time; the Connaissance des tems gives \(4^{\mathrm h}27^{\prime}42^{\prime\prime}\).

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{37\baselineskip}
\InterpolationArticle{10}
Let \(X\) be a function of the indeterminate arc \(x\) of the form
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos 2x+\alpha^{\prime\prime\prime}\cos 3x+\text{etc.}\\
&\quad+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\text{etc.}
\end{aligned}
\]
which does not continue to infinity, but breaks off at \(\cos mx\) and \(\sin mx\), so
that the number of coefficients (unknowns) is \(2m+1\). For the same number of distinct values of \(x\), namely \(a,b,c,d\) etc., let the corresponding values of the function \(X\) be given,
namely \(A,B,C,D\mathinner{.\,.\,.}\) (Values of \(x\) whose difference is an entire circumference or a multiple of it clearly cannot here be considered distinct). From
these data a formula is sought for the value \(T\) which the function \(X\) takes for any other
value of \(x\), namely \(t\). Thus there are \(2m+2\) equations
\SourceLeaf{289}
\[
\begin{aligned}
A&=\alpha+\alpha^{\prime}\cos a+\alpha^{\prime\prime}\cos 2a+\alpha^{\prime\prime\prime}\cos 3a+\text{etc.}\\
 &\quad+\beta^{\prime}\sin a+\beta^{\prime\prime}\sin 2a+\beta^{\prime\prime\prime}\sin 3a+\text{etc.}\\
B&=\alpha+\alpha^{\prime}\cos b+\alpha^{\prime\prime}\cos 2b+\alpha^{\prime\prime\prime}\cos 3b+\text{etc.}\\
 &\quad+\beta^{\prime}\sin b+\beta^{\prime\prime}\sin 2b+\beta^{\prime\prime\prime}\sin 3b+\text{etc.}\\
C&=\alpha+\alpha^{\prime}\cos c+\alpha^{\prime\prime}\cos 2c+\alpha^{\prime\prime\prime}\cos 3c+\text{etc.}\\
 &\quad+\beta^{\prime}\sin c+\beta^{\prime\prime}\sin 2c+\beta^{\prime\prime\prime}\sin 3c+\text{etc.}\\
D&=\alpha+\alpha^{\prime}\cos d+\alpha^{\prime\prime}\cos 2d+\alpha^{\prime\prime\prime}\cos 3d+\text{etc.}\\
 &\quad+\beta^{\prime}\sin d+\beta^{\prime\prime}\sin 2d+\beta^{\prime\prime\prime}\sin 3d+\text{etc.}\\
 &\text{etc.}\\
T&=\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos 2t+\alpha^{\prime\prime\prime}\cos 3t+\text{etc.}\\
 &\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin 2t+\beta^{\prime\prime\prime}\sin 3t+\text{etc.}
\end{aligned}
\]
Multiplying these equations respectively by
\[
\begin{gathered}
\frac{1}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[6pt]
\frac{1}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[6pt]
\frac{1}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[6pt]
\frac{1}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
\text{etc.}\\[6pt]
\frac{1}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}}
\end{gathered}
\]
and adding the products, let the result be
\[
\begin{aligned}
&\frac{A}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[6pt]
+{}&\frac{B}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[6pt]
+{}&\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[6pt]
+{}&\frac{D}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
+{}&\text{etc.}\\[6pt]
+{}&\frac{T}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}=W
\end{aligned}
\]
\SourceLeaf{290}
Then, from Article 2, where $m$ was what here is $2m+2$, so that the second case applies, $W=0$ holds; hence multiplication by
\[
\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}
\]
gives
\[
\begin{aligned}
T={}&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}}A\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}}B\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}}C\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}}D\\[5pt]
&+\text{etc.}
\end{aligned}
\]
\Needspace{16\baselineskip}
Since this formula holds without restriction for any value of $t$, it is evident that, on expanding the products of sines in the numerators into cosines and sines of multiple
arcs, the result and
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\alpha^{\prime\prime\prime}\cos3t+\text{etc.}\\
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\beta^{\prime\prime\prime}\sin3t+\text{etc.}
\end{aligned}
\]
must be \emph{identical}; this makes the coefficients $\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ etc. known. Moreover, the formula for $T$, as given here, has the property that it is immediately evident, without calculation, that substituting for $t$ respectively $a,b,c,d$ etc. duly satisfies the given values $A,B,C,D$
etc.

\InterpolationArticle{11}

If the number of given values $A,B,C,D$ etc. were one less than
we assumed, namely $=2m$, these would not suffice to determine the $2m+1$ unknown coefficients unless some relation between them were known. In this case, then, the general expression for $T$ can only be given in a form that involves an unknown constant. The reasoning of the preceding article cannot be applied here, since the sum $W=0$, taken from Article 2, rested on the assumption that the number of
quantities $A,B\mathinner{.\,.\,.}T$ is even. The formula found in the preceding article for $T$ does, indeed, generally satisfy the values $A,B$ etc., whether their number is even
or odd; but a little attention shows that, in our case, expanding the products of sines
gives an expression unlike the one proposed, of the following form
\SourceLeaf{291}
\[
\begin{aligned}
&\mathfrak{A}\cos\tfrac12t+\mathfrak{A}^{\prime}\cos\tfrac32t+\mathfrak{A}^{\prime\prime}\cos\tfrac52t+\text{etc.}\\
&\quad+\mathfrak{B}\sin\tfrac12t+\mathfrak{B}^{\prime}\sin\tfrac32t+\mathfrak{B}^{\prime\prime}\sin\tfrac52t+\text{etc.}
\end{aligned}
\]
For this case, therefore, another path must be taken.

Let $X$ be multiplied by $\cos(\tfrac12x+k)$. Taking the last terms in $X$ to be $\alpha^m\cos mx+\beta^m\sin mx$ gives
\[
\begin{aligned}
&\alpha\cos(\tfrac12x+k)+\tfrac12\alpha^{\prime}\cos(\tfrac32x+k)\\&\qquad+\tfrac12\alpha^{\prime\prime}\cos(\tfrac52x+k)+\mathinner{.\,.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\alpha^m\cos((m+\tfrac12)x+k)\\
&+\tfrac12\alpha^{\prime}\cos(\tfrac12x-k)+\tfrac12\alpha^{\prime\prime}\cos(\tfrac32x-k)\\&\qquad+\tfrac12\alpha^{\prime\prime\prime}\cos(\tfrac52x-k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\alpha^m\cos((m-\tfrac12)x-k)\\
&\hspace{2em}+\tfrac12\beta^{\prime}\sin(\tfrac32x+k)+\tfrac12\beta^{\prime\prime}\sin(\tfrac52x+k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\beta^m\sin((m+\tfrac12)x+k)\\
&+\tfrac12\beta^{\prime}\sin(\tfrac12x-k)+\tfrac12\beta^{\prime\prime}\sin(\tfrac32x-k)\\&\qquad+\tfrac12\beta^{\prime\prime\prime}\sin(\tfrac52x-k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\beta^m\sin((m-\tfrac12)x-k)
\end{aligned}
\]
Now, if in this expression $x$ is replaced successively by $a,b,c,d\mathinner{.\,.\,.\,.}t$, the results
are multiplied respectively by
\[
\begin{aligned}
&\frac{1}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
&\text{etc.}\\[1ex]
&\frac{1}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
\end{aligned}
\]
and the sum of the products is set $=W$: from what we gave in Article 2
(in the first case, where $m$ was what here is $2m+1$), it follows easily that
\[
\begin{aligned}
W={}&\tfrac12(2i)^{2m}\alpha^m\cos(\tfrac12(a+b+c+d+\mathinner{.\,.\,.}+t)+k)\\
&+\tfrac12(2i)^{2m}\beta^m\sin(\tfrac12(a+b+c+d+\mathinner{.\,.\,.}+t)+k)
\end{aligned}
\]
On the other hand,
\endgroup
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{292}
\[
\begin{aligned}
W={}&\frac{A\cos(\tfrac12a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[5pt]
&+\frac{B\cos(\tfrac12b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[5pt]
&+\frac{C\cos(\tfrac12c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[5pt]
&+\frac{D\cos(\tfrac12d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\[5pt]
&+\text{etc.}\\[5pt]
&+\frac{T\cos(\tfrac12t+k)}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
\end{aligned}
\]
If we now set the quantity $k$, which is entirely arbitrary, $=-\tfrac12t$,
and the sum $a+b+c+d+\mathinner{.\,.\,.}=s$ (excluding $t$), then multiplication by
$\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}$
gives
\[
\begin{aligned}
T={}&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}}A\cos\tfrac12(t-a)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}}B\cos\tfrac12(t-b)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}}C\cos\tfrac12(t-c)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}}D\cos\tfrac12(t-d)\\[5pt]
&+\text{etc.}\\[5pt]
&+2^{2m-1}i^{2m}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}\\[5pt]
&\qquad\times\{\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s\}
\end{aligned}
\]
We add a few more remarks on this formula

I. $i^{2m}=+1$, or $-1$, according as $m$ is even or odd.

II. Since the formula holds without restriction for any value of $t$, expanding the products of sines into sines and cosines of multiple arcs must make it
identical with the formula
for $X$ when $x$ is replaced by $t$, that is, with
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\text{etc.}\\[5pt]
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\text{etc.}
\end{aligned}
\]
III. Thus all the coefficients $\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ etc. are determined by the known quantities and the single unknown
$\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s$; hence, if
some relation between them is given in addition, they can all readily be specified completely.
\par\SourceLeaf{293}
IV. If, however, only an expression of the same form as
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\text{etc.}\\[5pt]
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\text{etc.}
\end{aligned}
\]
is sought (whether identical with this or not), which represents the given values
$A,B,C,D$ etc. on substituting for $t$ respectively $a,b,c,d$ etc.: the quantity
$\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s$ changes from an unknown into an \emph{arbitrary} quantity, which may, if desired, even be set $=0$;
indeed, our formula for $T$ is arranged so that this property is immediately evident without
calculation.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{12}
It is worth applying a transformation analogous to the one we explained in Article 4
also to the formulas of Article 10 and the preceding article, when $\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s=0$
is set there; in this way these two different cases can be brought under a single formula.
Let the number of quantities $a,b,c,d\mathinner{.\,.\,.}$ therefore increase successively
from one $a$ to two $a,b$, then to three $a,b,c$ etc.; expand, using
Articles 10 and 11 alternately, the value which $t$ takes under each of these suppositions, and finally
subtract each value from the next, as follows:
\[
\begin{aligned}
&A\\[5pt]
&\frac{\sin\tfrac12(t-b)}{\sin\tfrac12(a-b)}A\cos\tfrac12(t-a)\\[5pt]
&+\frac{\sin\tfrac12(t-a)}{\sin\tfrac12(b-a)}B\cos\tfrac12(t-b)\\[5pt]
&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}A\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}B\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}C\\[5pt]
&\text{etc.}
\end{aligned}
\]
Here the difference between the first and second values is
\[
=\sin\tfrac12(t-a)\cos\tfrac12(t-b)
\left\{\frac{A}{\sin\tfrac12(a-b)}+\frac{B}{\sin\tfrac12(b-a)}\right\}
\]
The difference between the second and third values is
\[
\begin{aligned}
={}&\sin\tfrac12(t-a)\sin\tfrac12(t-b)\left\{
\frac{A\cos\tfrac12(a-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}\right.\\[5pt]&\qquad\left.
+\frac{B\cos\tfrac12(b-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}\right.\\[5pt]&\qquad\left.
+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}\right\}
\end{aligned}
\]
If this operation is continued further, the general rule is readily seen. Namely, setting
\SourceLeaf{294}
\[
\begin{aligned}
A^{\prime}={}&\frac{A}{\sin\tfrac12(a-b)}+\frac{B}{\sin\tfrac12(b-a)}\\[5pt]
A^{\prime\prime}={}&\frac{A\cos\tfrac12(a-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}\\[5pt]
&+\frac{B\cos\tfrac12(b-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}\\[5pt]
&+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}\\[5pt]
A^{\prime\prime\prime}={}&\frac{A}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)}\\[5pt]
&+\frac{B}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)}\\[5pt]
&+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)}\\[5pt]
&+\frac{D}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)}\\[5pt]
\end{aligned}\]
\[\begin{aligned}
A^{\prime\prime\prime\prime}={}&\frac{A\cos\tfrac12(a-e)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\sin\tfrac12(a-e)}\\[5pt]
&+\frac{B\cos\tfrac12(b-e)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\sin\tfrac12(b-e)}\\[5pt]
&+\frac{C\cos\tfrac12(c-e)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\sin\tfrac12(c-e)}\\[5pt]
&+\frac{D\cos\tfrac12(d-e)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\sin\tfrac12(d-e)}\\[5pt]
&+\frac{E}{\sin\tfrac12(e-a)\sin\tfrac12(e-b)\sin\tfrac12(e-c)\sin\tfrac12(e-d)}
\end{aligned}
\]
etc. gives
\[
\begin{aligned}
T={}&A+A^{\prime}\sin\tfrac12(t-a)\cos\tfrac12(t-b)\\[5pt]
&+A^{\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\\[5pt]
&+A^{\prime\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\cos\tfrac12(t-d)\\[5pt]
&+A^{\prime\prime\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\\[5pt]
&+A^{\mathrm{V}}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\\[5pt]&\qquad \sin\tfrac12(t-d)\sin\tfrac12(t-e)\cos\tfrac12(t-f)\\[5pt]
&+A^{\mathrm{VI}}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\\[5pt]&\qquad \sin\tfrac12(t-d)\sin\tfrac12(t-e)\sin\tfrac12(t-f)\\[5pt]
&+\text{etc.}
\end{aligned}
\]
This series must be continued to as many terms as there are given values of the function $X$.

The coefficients $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime},A^{\prime\prime\prime\prime}$ etc. can also be calculated by the following algorithm.
Let $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime},B^{\prime\prime\prime\prime}$ etc. denote what they respectively become when
\[
a,\quad A,\quad b,\quad B,\quad c,\quad C,\quad d,\quad D\quad\text{etc.}
\]
are respectively changed into
\[
b,\quad B,\quad c,\quad C,\quad d,\quad D,\quad e,\quad E\quad\text{etc.}
\]
Further, let the changes
\[\begin{gathered}
A^{\prime},A^{\prime\prime},A^{\prime\prime\prime},A^{\prime\prime\prime\prime}\text{ etc.}\quad\text{into}\quad C^{\prime},C^{\prime\prime},C^{\prime\prime\prime},C^{\prime\prime\prime\prime}\text{ etc.}\quad
\\[5pt]\text{or into}\quad D^{\prime},D^{\prime\prime},D^{\prime\prime\prime},D^{\prime\prime\prime\prime}\text{ etc. etc.}
\end{gathered}\]
take place when
\SourceLeaf{295}
\[
a,\ A,\ b,\ B,\ c,\ C,\ d,\ D\quad\text{etc.}
\]
are respectively changed into
\[
c,\ C,\ d,\ D,\ e,\ E,\ f,\ F\quad\text{etc.}
\]
or into
\[
d,\ D,\ e,\ E,\ f,\ F,\ g,\ G\quad\text{etc.}
\]
\hspace*{2em}etc.

Then
\[\begin{gathered}
A^{\prime}=\frac{A-B}{\sin\tfrac12(a-b)},\\[5pt]
B^{\prime}=\frac{B-C}{\sin\tfrac12(b-c)},\\[5pt]
C^{\prime}=\frac{C-D}{\sin\tfrac12(c-d)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime}=\frac{A^{\prime}\cos\tfrac12(a-c)-B^{\prime}}{\sin\tfrac12(a-c)},\\[5pt]
B^{\prime\prime}=\frac{B^{\prime}\cos\tfrac12(b-d)-C^{\prime}}{\sin\tfrac12(b-d)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime\prime}=\frac{A^{\prime\prime}\cos\tfrac12(a-c)+A^{\prime}\sin\tfrac12(a-c)-B^{\prime\prime}}{\sin\tfrac12(a-d)},\\[5pt]
B^{\prime\prime\prime}=\frac{B^{\prime\prime}\cos\tfrac12(b-d)+B^{\prime}\sin\tfrac12(b-d)-C^{\prime\prime}}{\sin\tfrac12(b-e)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime\prime\prime}=\frac{A^{\prime\prime\prime}\cos\tfrac12(a-e)-B^{\prime\prime\prime}}{\sin\tfrac12(a-e)},\\[5pt]
B^{\prime\prime\prime\prime}=\frac{B^{\prime\prime\prime}\cos\tfrac12(b-f)-C^{\prime\prime\prime}}{\sin\tfrac12(b-f)}\quad\text{etc.}
\end{gathered}\]
\[\begin{gathered}
A^{\mathrm{V}}=\frac{A^{\prime\prime\prime\prime}\cos\tfrac12(a-e)+A^{\prime\prime\prime}\sin\tfrac12(a-e)-B^{\prime\prime\prime\prime}}{\sin\tfrac12(a-f)},\\[5pt]
B^{\mathrm{V}}=\frac{B^{\prime\prime\prime\prime}\cos\tfrac12(b-f)+B^{\prime\prime\prime}\sin\tfrac12(b-f)-C^{\prime\prime\prime\prime}}{\sin\tfrac12(b-g)}\quad\text{etc.}
\end{gathered}\]
\[
A^{\mathrm{VI}}=\frac{A^{\mathrm{V}}\cos\tfrac12(a-g)-B^{\mathrm{V}}}{\sin\tfrac12(a-g)},\qquad
B^{\mathrm{VI}}=\frac{B^{\mathrm{V}}\cos\tfrac12(b-h)-C^{\mathrm{V}}}{\sin\tfrac12(a-h)}\quad\text{etc.}
\]
etc.

The rule of formation here is clear enough, provided one observes that the numerators in the values for $A^{\prime\prime}$, $A^{\prime\prime\prime}$, $A^{\prime\prime\prime\prime}$, $A^{\mathrm{V}}$, $A^{\mathrm{VI}}$ etc. (the value for $A^{\prime}$ must be excepted from this rule) consist alternately of two or three parts.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{23\baselineskip}
\InterpolationArticle{13}
\textsc{Theorem.}\quad\textit{If $X$ is a function of the arc $x$ of the form $(F)$}
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos 2x+\alpha^{\prime\prime\prime}\cos 3x+\text{etc.}\\[5pt]
&\phantom{\alpha}+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\text{etc.}
\end{aligned}
\]
\textit{or of the form $(G)$}
\[
\begin{aligned}
&\gamma\cos\tfrac12x+\gamma^{\prime}\cos\tfrac32x+\gamma^{\prime\prime}\cos\tfrac52x+\text{etc.}\\[5pt]
&+\delta\sin\tfrac12x+\delta^{\prime}\sin\tfrac32x+\delta^{\prime\prime}\sin\tfrac52x+\text{etc.}
\end{aligned}
\]
\textit{and, on setting $x=a$, the value of the function $X$ becomes $=0$, then $X$ is divisible by $\sin\tfrac12(x-a)$, and the quotient is of the form $G$ in the first case and of the form $F$ in the second.}

\textit{Proof.\quad First case.}\quad If, in the function $X$, each term $\cos nx$ is replaced by $\cos nx-\cos na$, each term $\sin nx$ by $\sin nx-\sin na$,
\SourceLeaf{296}
and finally $\alpha$ by $\alpha-\alpha$ or $0$, it is evident that the constant terms added in this way cancel one another, so that the function $X$ is unchanged. Each individual term of $X$ is now divisible by $\sin\tfrac12(x-a)$, namely
\[
\begin{aligned}
\frac{\cos nx-\cos na}{\sin\tfrac12(x-a)}
&=-2\sin((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{-}\text{etc.}\\[5pt]
&\phantom{=}{-}2\sin((\tfrac12x+(n-\tfrac12)a)
\end{aligned}
\]
\[
\begin{aligned}
\frac{\sin nx-\sin na}{\sin\tfrac12(x-a)}
&=+2\cos((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac52)x-\tfrac52a)\\[5pt]
&\phantom{=}{+}\text{etc.}\\[5pt]
&\phantom{=}{+}2\cos(\tfrac12x+(n-\tfrac12)a)
\end{aligned}
\]
Each coefficient can clearly be brought into the form $G$; hence the whole of $X$ is also divisible by $\sin\tfrac12(x-a)$, and the quotient can be brought into the form $G$. Q.~E.~D.

\Needspace{40\baselineskip}
\textit{Second case.}\quad If, in the function $X$, each term $\cos nx$ (where $n$ now denotes half an odd integer, rather than an integer as before) is replaced by $\cos nx-\cos\tfrac12(x-a)\cos na$, and each term $\sin nx$ by $\sin nx-\cos\tfrac12(x-a)\sin na$, it is evident that the terms added to the function $X$ in this way cancel one another, so that $X$ is unchanged. Each individual term of $X$ is now divisible by $\sin\tfrac12(x-a)$, namely
\[
\begin{aligned}
\frac{\cos nx-\cos\tfrac12(x-a)\cos na}{\sin\tfrac12(x-a)}\qquad\\[5pt]&=-2\sin((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{-}\text{etc.}\\[5pt]
&\phantom{=}{-}2\sin(x+(n-1)a)\\[5pt]
&\phantom{=}{-}\sin na
\end{aligned}
\]
\[
\begin{aligned}
\frac{\sin nx-\cos\tfrac12(x-a)\sin na}{\sin\tfrac12(x-a)}\qquad\\[5pt]&=+2\cos((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{+}\text{etc.}\\[5pt]
&\phantom{=}{+}2\cos(x+(n-1)a)\\[5pt]
&\phantom{=}{+}\cos na
\end{aligned}
\]
\SourceLeaf{297}
as is readily confirmed by multiplication. Each quotient is of the form $F$. Hence the whole function $X$ is divisible by $\sin\tfrac12(x-a)$, and the quotient can be brought into the form $F$. Q.~E.~D.

\Needspace{32\baselineskip}
\InterpolationArticle{14}
\textsc{Theorem.}\quad\textit{If a function $X$ of the form $F$ or $G$ becomes, for several distinct\HistoricalNote{24} values of $x$, namely $a$, $b$, $c$, $d$ etc., $=0$, then it is divisible by the product}
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\,.
\]
\textit{and the quotient will be of the same form as $X$ or of the other form, according as the number of values $a$, $b$, $c$, $d$ $.\,.\,.\,.$ is even or odd.}

\textit{Proof.}\quad Set $X=X^{\prime}\sin\tfrac12(x-a)$, and let $M$ be the value of $X^{\prime}$ for $x=b$. Then $M\sin\tfrac12(b-a)$ is the value of $X$ for $x=b$; since this must be $=0$, necessarily $M=0$. Thus $X^{\prime}$ is divisible by $\sin\tfrac12(x-b)$, and by the same reasoning the resulting quotient is divisible by $\sin\tfrac12(x-c)$, and so on. Hence $X$ is divisible by the product
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\quad\text{Q.~E.~D.}
\]
The second part of the theorem is so evident that no proof is needed.

The converse theorem is equally evident: if $X$ is divisible by the product
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\,.
\]
its value becomes $=0$ when $x$ is assigned any one of the values $a$, $b$, $c$, $d$ etc.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{34\baselineskip}
\InterpolationArticle{15}
It follows from the preceding theorem that, if the values of a function $X$ of the form $F$ for $x=a$, $b$, $c$, $d$ etc. are respectively $A$, $B$, $C$, $D$ etc., any other similar function of the arc $x$ that satisfies the same values must be contained in the formula $X+PY$, where by $P$ we denote the product
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\quad\text{etc.}
\]
and by $Y$ an undetermined function of the arc $x$ of the form $F$ or of the form
\SourceLeaf{298}
\(G\), according as the number of values \(a,b,c,d\) etc., which we will denote by \(\mu\), is even or odd. We now observe:

I. In Articles 10, 11 and 12 we explained how to find a function \(X\) of the \(m^{\mathrm{th}}\) order (that is, not extending beyond \(\cos mx\) and \(\sin mx\)) that satisfies the \(\mu\) given values \(A,B,C,D\) etc., with \(m\) \(=\frac{1}{2}\mu-\frac{1}{2}\) or \(\frac{1}{2}\mu\), according as \(\mu\) is odd or even. The product \(P\) is evidently of the \({\frac{1}{2}\mu}^{\mathrm{th}}\) order. Thus, when \(\mu\) is odd, so that \(Y\) is of the \({\frac{1}{2}}^{\mathrm{th}}\) order or higher, \(PY\) will be at least of the \({\frac{1}{2}\mu+\frac{1}{2}}^{\mathrm{th}}\) order and therefore of higher order than \(X\). It follows that functions other than \(X\) satisfying the same given values can only be of higher order. When \(\mu\) is even, however, \(PY\) is of the \({\frac{1}{2}\mu}^{\mathrm{th}}\) order only when a fixed quantity is taken for \(Y\); hence in this case there are indeed infinitely many functions of similar form and the same order as \(X\) that satisfy the same values, but they are all contained in the form \(X+hP\), where \(h\) denotes a fixed quantity. The same conclusions follow directly from the method by which, in Articles 10 and 11, we derived the function \(X\).

\Needspace{23\baselineskip}
II. Conversely, if a function \(X^{\prime}\) were known from elsewhere that satisfies all the given values \(A,B,C,D\) etc., but extends to a higher order than is needed, the function \(Y\) can be determined so that \(X^{\prime}+PY\) is reduced to the \({\frac{1}{2}\mu-\frac{1}{2}}^{\mathrm{th}}\) or \({\frac{1}{2}\mu}^{\mathrm{th}}\) order (according as \(\mu\) is odd or even). Let the highest terms in \(X^{\prime}\) be \(K\cos nx+L\sin nx\), and those in \(P\) be \(k\cos\frac{1}{2}\mu x+l\sin\frac{1}{2}\mu x\), and take as the highest terms in \(Y\)
\[
\rho=-\frac{2(Kk+Ll)}{kk+ll}\cos(n-\tfrac{1}{2}\mu)x
     +\frac{2(Kl-Lk)}{kk+ll}\sin(n-\tfrac{1}{2}\mu)x
\]
Calculation will then show that the coefficients of \(\cos nx\) and \(\sin nx\) in \(X^{\prime}+PY\) become \(=0\), provided that \(n>\frac{1}{2}\mu\); in the same way, from the highest terms of the expanded function \(X^{\prime}+P\rho\) (which will be of the \({n-1}^{\mathrm{th}}\) order), the next lower terms in \(Y\) (of the \({n-\frac{1}{2}\mu-1}^{\mathrm{th}}\) order) are determined. This operation must be repeated until \(X^{\prime}+PY\) has been reduced to an order no higher than \(\frac{1}{2}\mu\), and thus to the \({\frac{1}{2}\mu-\frac{1}{2}}^{\mathrm{th}}\) order when \(\mu\) is odd, or to the \({\frac{1}{2}\mu}^{\mathrm{th}}\) order when \(\mu\) is even. It is readily seen that this reduction cannot be carried further.

\Needspace{42\baselineskip}
III. Thus in the first case (when \(\mu\) is odd) we will necessarily arrive in this way at the same function \(X\) that we would have found from the given values \(A,B,C,D\) etc. by the method set out above. In the second case, however, the method just described supplies a function which is indeed of the same order as the function obtained by the method of Article 12, or by that of Article 11 when the last term is set
\SourceLeaf{299}
\(=0\), but may differ from it. Let the former function be \(X^{\prime\prime}\) and the latter \(X^{\prime\prime\prime}\); thus \(X^{\prime\prime\prime}=X^{\prime\prime}+hP\), where \(h\) denotes a fixed quantity. Let us take the highest terms in \(X^{\prime\prime}\) to be \(K^{\prime}\cos\frac{1}{2}\mu x+L^{\prime}\sin\frac{1}{2}\mu x\), and those in \(X^{\prime\prime\prime}\) to be \(K^{\prime\prime}\cos\frac{1}{2}\mu x+L^{\prime\prime}\sin\frac{1}{2}\mu x\), so that \(K^{\prime\prime}=K^{\prime}+hk\), \(L^{\prime\prime}=L^{\prime}+hl\). It is now not difficult to show from Article 11 or Article 12 that, if the sum \(a+b+c+d+\text{etc.}\) is denoted by \(s\), then \(K^{\prime\prime}\cos\frac{1}{2}s+L^{\prime\prime}\sin\frac{1}{2}s=0\), from which follows
\[
\begin{aligned}
h&=-\frac{K^{\prime}\cos\frac{1}{2}s+L^{\prime}\sin\frac{1}{2}s}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\\[5pt]
K^{\prime\prime}&=\phantom{-}\frac{K^{\prime}l-L^{\prime}k}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\sin\tfrac{1}{2}s\\[5pt]
L^{\prime\prime}&=-\frac{K^{\prime}l-L^{\prime}k}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\cos\tfrac{1}{2}s
\end{aligned}
\]
It is no harder to show that
\[
k=\pm\frac{\cos\frac{1}{2}s}{2^{\mu-1}},\quad
l=\pm\frac{\sin\frac{1}{2}s}{2^{\mu-1}}
\]
where the upper sign applies when \(\frac{1}{2}\mu\) is even, and the lower when it is odd. Hence, in the values just given for \(K^{\prime\prime}\) and \(L^{\prime\prime}\), the denominator becomes \(=\pm\frac{1}{2^{\mu-1}}\), and thus
\[
\begin{aligned}
K^{\prime\prime}&=\phantom{-}(K^{\prime}\sin\tfrac{1}{2}s-L^{\prime}\cos\tfrac{1}{2}s)\sin\tfrac{1}{2}s\\[5pt]
L^{\prime\prime}&=-(K^{\prime}\sin\tfrac{1}{2}s-L^{\prime}\cos\tfrac{1}{2}s)\cos\tfrac{1}{2}s
\end{aligned}
\]

\Needspace{42\baselineskip}
\InterpolationArticle{16}

So far we have considered functions containing both cosines and sines. Very often, however, one or the other is absent, and it is appropriate to treat these kinds of functions separately. Both cases could indeed be reduced to the general case considered so far; it nevertheless seems even more appropriate to reduce this investigation to the problem of Article 3.

\textit{First}, if it is known that all the coefficients \(\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}\) etc. in the function \(X\) (Article 10) are \(=0\), the number of unknowns is reduced to \(m+1\), and it therefore suffices to know, for that many distinct values of \(x\), the corresponding values of the function \(X\). Since in this case the value of the function \(X\) is unchanged when \(x\) is replaced by \(-x\), it is evident that not only values of \(x\) whose difference equals a circumference or a multiple of it, but also those whose sum equals \(0\) or a circumference or a multiple of it, must not be regarded as distinct. Or, in general, for two values of \(x\) to count as distinct, their cosines must be un\SourceLeaf{300}%
equal. With this understood, let the \(m+1\) given values of the function \(X\) be \(A, B, C, D\) etc., corresponding to the values of \(x\) given by \(a, b, c, d\) etc.; a general expression is sought for the value \(T\) taken by the function for \(x=0\).
Since, in our case, the function \(X\) can also be brought into the form
\[
\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}(\cos x)^2+\gamma^{\prime\prime\prime}(\cos x)^3+\text{etc.}+\gamma^m(\cos x)^m
\]
Article 3 gives
\[
\begin{aligned}
T={}&\frac{(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\mathinner{.\,.\,.}}\,A\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos b-\cos a)(\cos b-\cos c)(\cos b-\cos d)\mathinner{.\,.\,.}}\,B\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos c-\cos a)(\cos c-\cos b)(\cos c-\cos d)\mathinner{.\,.\,.}}\,C\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)\mathinner{.\,.\,.}}{(\cos d-\cos a)(\cos d-\cos b)(\cos d-\cos c)\mathinner{.\,.\,.}}\,D\\[5pt]
&+\text{etc.}
\end{aligned}
\]

\Needspace{43\baselineskip}
\textit{Second}, if all the coefficients \(\alpha,\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}\) etc. vanish, the number of unknowns is \(m\), and it therefore suffices to know the values of the function \(X\) for the same number of distinct values of \(x\). Since the value of the function \(X\) for \(x=-t\) follows directly from its value for
\(x=+t\) (merely by reversing the sign), these values cannot be regarded as distinct here either. It follows readily that here, as in the preceding case, only those values of \(x\) whose cosines are unequal count as distinct. Moreover, since the value of the function \(X\) for \(x=0,180^{0},360^{0}\)
etc., and in general for a value of \(x\) whose sine is \(=0\), is automatically \(=0\)
and is therefore already given by the nature of the problem, we suppose that such a value is not counted among the \(m\) given values. Now, since it is known that
\[
\frac{\sin nx}{\sin x}=2\cos(n-1)x+2\cos(n-3)x+2\cos(n-5)x+\mathinner{.\,.\,.}+2\cos x
\]
for an even value of \(n\), and
\[
=2\cos(n-1)x+2\cos(n-3)x+2\cos(n-5)x+\mathinner{.\,.}+2\cos 2x+1
\]
for an odd value of \(n\), it follows readily that \(\frac{X}{\sin x}\) can be brought into the form
\[
\delta+\delta^{\prime}\cos x+\delta^{\prime\prime}(\cos x)^2+\delta^{\prime\prime\prime}(\cos x)^3+\text{etc.}+\delta^{m-1}(\cos x)^{m-1}
\]
\SourceLeaf{301}
and hence, since the values of the function \(\frac{X}{\sin x}\) for \(x=a,b,c,d\mathinner{.\,.\,.}\) are
\(=\frac{A}{\sin a},\frac{B}{\sin b},\frac{C}{\sin c},\frac{D}{\sin d}\mathinner{.\,.\,.\,.}\), the same Article 3 gives
\[
\begin{aligned}
T={}&\frac{\sin t(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin a(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\mathinner{.\,.\,.}}\,A\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin b(\cos b-\cos a)(\cos b-\cos c)(\cos b-\cos d)\mathinner{.\,.\,.}}\,B\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin c(\cos c-\cos a)(\cos c-\cos b)(\cos c-\cos d)\mathinner{.\,.\,.}}\,C\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)\mathinner{.\,.\,.}}{\sin d(\cos d-\cos a)(\cos d-\cos b)(\cos d-\cos c)\mathinner{.\,.\,.}}\,D\\[5pt]
&+\text{etc.}
\end{aligned}
\]
In both cases, moreover, the formula for \(T\) becomes identical with the function \(X\) on replacing
\(t\) by \(x\), since it holds without restriction for any value of \(t\).

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{17}
It follows readily from algebraic principles that, if, in the first case of the preceding article, the product
\[
(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\text{ etc.}
\]
and, in the second case, the product
\[
\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\text{ etc.}
\]
is denoted by \(P\), every function similar to \(X\) that satisfies the same values
\(A,B,C,D\) etc. for \(x=a,b,c,d\) etc. must necessarily be contained in the form \(X+PY\),
where \(Y\) is an undetermined function of the arc \(x\) of the form
\[
\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\gamma^{\prime\prime\prime}\cos 3x+\text{etc.}
\]
The converse theorem, namely that every function contained in the form \(X+PY\) satisfies those values, is self-evident. Moreover, it is evident that the product
\(P\) is of the \(m+1^{\mathrm{th}}\) order, and thus of the order immediately above that of \(X\); hence no other function
similar to \(X\) that satisfies the same values exists except one of higher order
than \(X\).

Conversely, if a function \(X^{\prime}\), similar to \(X\) but of higher order,
is known from elsewhere and satisfies the given values \(A,B,C,D\) etc., the function \(Y\),
of the form we have given, can be determined so that \(X^{\prime}+PY\) is reduced to the
\endgroup
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{302}
\noindent
\(m^{\mathrm{th}}\) order; this must necessarily yield the very function \(X\) obtained from the values \(A,B,C,D\) etc.
by the method of the preceding article. Since the method of finding the highest term
of the function \(Y\) and then, successively, the lower terms can be derived as a special case
of the method given in Article 15, II, there is no need to dwell on this matter
any longer here.

\InterpolationArticle{18}
All the preceding investigations rest on the condition that \(X\) is a series ending with the cosine and sine of the arc \(mx\). If this condition does not
hold, as many values of \(X\) as we have so far assumed known clearly do not
suffice for a complete determination, and the expression for \(T\) given in the various cases we have considered will need a correction that depends on the following coefficients
in \(X\) and can readily be specified by the summations of Articles 1 and 2. If, however,
the series \(X\), whether it continues to infinity or ends somewhere, converges to such a degree
that the parts following \(\cos mx\) and \(\sin mx\) can be treated as vanishing,
that correction may also be neglected, and we will thus have obtained a value of \(T\) that is at least approximately
true. However this may be, \(T\) certainly represents the simplest function similar
to the true one by which all the given values can be satisfied.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{19}
Particularly frequent, and therefore deserving the greatest attention, is the case in which
the values of the arc \(x\) for which the values of the function \(X\) are given form an arithmetic progression whose common difference equals the quotient obtained
by dividing the whole circumference into as many parts as there are terms. Thus, if
the progression were continued beyond its last term, its first terms, increased by a whole circumference, would appear again in succession. Having completed the principal points of the general investigation above, we will now treat this case, in which
the given terms constitute, as it were, a complete \emph{period}, separately and more fully, to crown the discussion. Before we begin this investigation itself, however, two
lemmas must be given first.

\textsc{First Lemma.} \emph{If the arcs \(a,b,c,d\) etc., whose number is \(\mu\), form
an arithmetic progression in which the difference of the terms \(b-a=c-b=d-c\)
etc. is \(=\frac{360^{0}}{\mu}\), the product of \(\mu\) factors \(P=\)}
\SourceLeaf{303}
\[
\begin{aligned}
&\sin\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\ \mathrm{etc.}
\end{aligned}
\]
\noindent\emph{becomes \(=\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\), where the upper or lower sign applies according as \(\mu\) is even or odd.}

\emph{Proof.} This theorem can indeed readily be derived from another given by the distinguished \textsc{Euler} in \emph{Introd. in Anal. Infin.} I, \S. 240; so that nothing may seem to be missing here, however, we will briefly explain another proof.

\Needspace{30\baselineskip}
I. If the product \(P\) is first put in the form
\[
\begin{aligned}
&\cos\frac12(t-a-180^{0})\cos\frac12(t-b-180^{0})\\[5pt]&\qquad\cos\frac12(t-c-180^{0})\cos\frac12(t-d-180^{0})\mathinner{.\,.\,.}
\end{aligned}
\]
\noindent and then expanded into a sum of cosines by the known rules for sines, it will readily be seen that a function of either the form \(F\) or the form \(G\)
(Article 13) results, extending to the \(\frac12\mu^{\mathrm{th}}\) order, and that its \emph{highest} term becomes
\[
\begin{aligned}
&=\frac{1}{2^{\mu-1}}\cos\frac12(\mu t-a-b-c-d-\mathrm{etc.}-\mu\times180^{0})\\[5pt]
&=\frac{1}{2^{\mu-1}}\cos\bigl(\frac12\mu(t-a-360^{0})+90^{0}\bigr)\\[5pt]
&=-\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a-360^{0})\\[5pt]
&=-\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a)\cos\mu\times180^{0}\\[5pt]
&=\mp\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a)
\end{aligned}
\]
\noindent with the upper sign applying to an even value of \(\mu\), the lower to an odd value.

\Needspace{11\baselineskip}
II. Since \(\sin\frac12\mu(t-a)\) becomes \(=0\) when \(t\) is assigned one of the values \(a.\ b,c,d\) etc.,
the theorem of Article 14 shows that \(\sin\frac12\mu(t-a)\) is divisible by the product \(P\);
the quotient, however, must necessarily be a fixed quantity \(=h\), since \(\sin\frac12\mu(t-a)\) and \(P\)
are of the same order. But it follows evidently (by I) from the equation \(P=\frac1h\sin\frac12\mu(t-a)\)
that \(h=\mp2^{\mu-1}\), and therefore \(P=\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\)\quad Q.~E.~D.

\Needspace{32\baselineskip}
\textsc{Second Lemma.} \emph{If the arcs \(a,b,c,d\mathinner{.\,.\,.}\) have the same relation as in the first lemma, the product of \(\mu\) factors}
\[
\begin{aligned}
&(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}
\end{aligned}
\]
\noindent\emph{becomes \(=\frac{\cos\mu t-\cos\mu a}{2^{\mu-1}}\)}

\emph{Proof.} Since
\SourceLeaf{304}
\[
\begin{aligned}
&\cos t-\cos a=2\sin\frac12(t-a)\sin\frac12(-t-a)\\[5pt]
&\cos t-\cos b=2\sin\frac12(t-b)\sin\frac12(-t-b)\\[5pt]
&\cos t-\cos c=2\sin\frac12(t-c)\sin\frac12(-t-c)\\[5pt]
&\cos t-\cos d=2\sin\frac12(t-d)\sin\frac12(-t-d)\\[5pt]
&\mathrm{etc.}
\end{aligned}
\]
\noindent the product of these factors becomes, by the first lemma,
\[
\begin{aligned}
&=2^{\mu}\times\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\times\mp\frac{\sin\frac12\mu(-t-a)}{2^{\mu-1}}\\[5pt]
&=\frac{\sin\frac12\mu(t-a)\sin\frac12\mu(-t-a)}{2^{\mu-2}}=\frac{\cos\mu t-\cos\mu a}{2^{\mu-1}}\quad\mathrm{Q.\ E.\ D.}
\end{aligned}
\]

\Needspace{19\baselineskip}
Since
\[
\begin{aligned}
&\sin\frac12\mu(t-a)=-\sin\frac12\mu(t-b)\\[5pt]&=\sin\frac12\mu(t-c)=-\sin\frac12\mu(t-d)\ \mathrm{etc.}
\end{aligned}
\]
\noindent and also \(\cos\mu a=\cos\mu b=\cos\mu c=\cos\mu d\) etc., it is evident that the product
in the first lemma also becomes
\[
\begin{aligned}
&=\pm\frac{\sin\frac12\mu(t-b)}{2^{\mu-1}}\\[5pt]&=\mp\frac{\sin\frac12\mu(t-c)}{2^{\mu-1}}=\pm\frac{\sin\frac12\mu(t-d)}{2^{\mu-1}}\ \mathrm{etc.}
\end{aligned}
\]
\noindent and that the product in the second lemma also becomes
\[
\begin{aligned}
&=\frac{\cos\mu t-\cos\mu b}{2^{\mu-1}}=\frac{\cos\mu t-\cos\mu c}{2^{\mu-1}}\\[5pt]&=\frac{\cos\mu t-\cos\mu d}{2^{\mu-1}}\ \mathrm{etc.}
\end{aligned}
\]

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{20}
Let us first consider the general case of Article 10, where \(X\) has the form
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos2x+\alpha^{\prime\prime\prime}\cos3x+\mathinner{.\,.\,.}+\alpha^{(m)}\cos mx\\[5pt]
&\quad+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin2x+\beta^{\prime\prime\prime}\sin3x+\mathinner{.\,.\,.}+\beta^{(m)}\sin mx
\end{aligned}
\]
\noindent and \(\mu=2m+1\). Here, therefore,
\[
\begin{aligned}
&\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}=\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}\sin\frac12(t-a)}\\[5pt]
&=\frac{1}{2^{\mu-1}}\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos m(t-a)\bigr)
\end{aligned}
\]
\noindent so that, on substituting \(a\) for \(t\),
\[
\begin{aligned}
&\sin\frac12(a-b)\sin\frac12(a-c)\sin\frac12(a-d)\mathinner{.\,.\,.}=\frac{\mu}{2^{\mu-1}}
\end{aligned}
\]
\SourceLeaf{305}
Hence, in the formula of Article 10 for \(T\), the coefficient of \(A\) becomes
\[
\begin{aligned}
&=\frac{1}{\mu}(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos m(t-a))
\end{aligned}
\]
Similarly,
\[
\begin{aligned}
&\sin\frac12(t-a)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}
=-\frac{\sin\frac12\mu(t-b)}{2^{\mu-1}\sin\frac12(t-b)}\\[5pt]
&=-\frac{1}{2^{\mu-1}}(1+2\cos(t-b)+2\cos2(t-b)\\[5pt]&\qquad{}+2\cos3(t-b)+\mathinner{.\,.\,.}+2\cos m(t-b))
\end{aligned}
\]
and
\[
\begin{aligned}
&\sin\frac12(b-a)\sin\frac12(b-c)\sin\frac12(b-d)\mathinner{.\,.\,.}=-\frac{\mu}{2^{\mu-1}}
\end{aligned}
\]
Hence the coefficient of \(B\) in the formula for \(T\) becomes
\[
\begin{aligned}
&=\frac{1}{\mu}(1+2\cos(t-b)+2\cos2(t-b)\\[5pt]&\qquad{}+2\cos3(t-b)+\mathinner{.\,.\,.}+2\cos m(t-b))
\end{aligned}
\]
The coefficients of \(C,D\) etc. will be entirely similar, and it is thus finally concluded
that
\[
\begin{aligned}
&T=\frac{1}{\mu}(A+B+C+D+\mathinner{.\,.\,.})\\[5pt]
&+\frac{2}{\mu}(A\cos a+B\cos b+C\cos c+D\cos d+\mathinner{.\,.\,.})\cos t\\[5pt]
&+\frac{2}{\mu}(A\sin a+B\sin b+C\sin c+D\sin d+\mathinner{.\,.\,.})\sin t\\[5pt]
&+\frac{2}{\mu}(A\cos2a+B\cos2b+C\cos2c+D\cos2d+\mathinner{.\,.\,.})\cos2t\\[5pt]
&+\frac{2}{\mu}(A\sin2a+B\sin2b+C\sin2c+D\sin2d+\mathinner{.\,.\,.})\sin2t\\[5pt]
&+\mathrm{etc.}\\[5pt]
&+\frac{2}{\mu}(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathinner{.\,.\,.})\cos mt\\[5pt]
&+\frac{2}{\mu}(A\sin ma+B\sin mb+C\sin mc+D\sin md+\mathinner{.\,.\,.})\sin mt
\end{aligned}
\]
Since this formula must be identical with
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\beta^{\prime}\sin t+\alpha^{\prime\prime}\cos2t+\beta^{\prime\prime}\sin2t+\mathrm{etc.}\\[5pt]&\qquad{}+\alpha^{(m)}\cos mt+\beta^{(m)}\sin mt
\end{aligned}
\]
the values of the coefficients \(\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\) etc. are obtained from it
immediately.
\InterpolationArticle{21}
If the series for \(X\) does not end with the terms \(\cos mx\) and \(\sin mx\), whether
it continues to infinity or is finite, the value found for \(T\) in the preceding article will be incom\SourceLeaf{306}%
plete, and likewise the values of the individual coefficients \(\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\) etc. given there
will need a correction. This is determined more conveniently by the following method than by the summation of Article 2. First of all, we observe that
\[
\begin{aligned}
&\cos na+\cos nb+\cos nc+\cos nd+\mathinner{.\,.\,.}=\mu\cos na\\[5pt]
&\sin na+\sin nb+\sin nc+\sin nd+\mathinner{.\,.\,.}=\mu\sin na
\end{aligned}
\]
whenever \(n\) is an integer divisible by \(\mu\); on the other hand,
\[
\begin{aligned}
&\cos na+\cos nb+\cos nc+\cos nd+\mathinner{.\,.\,.}=0\\[5pt]
&\sin na+\sin nb+\sin nc+\sin nd+\mathinner{.\,.\,.}=0
\end{aligned}
\]
whenever \(n\) is an integer not divisible by \(\mu\). In the first case the matter is self-evident;
in the second, let the first sum be \(=P\), the second \(=Q\), from which it follows readily that
\[
\begin{aligned}
&P\cos n(b-a)-Q\sin n(b-a)=P\\[5pt]
&P\sin n(b-a)+Q\cos n(b-a)=Q
\end{aligned}
\]
Multiplying the first equation by \(\cos n(b-a)-1\) and the second by \(\sin n(b-a)\),
then adding and canceling opposite terms, gives
\[
\begin{aligned}
&2P(1-\cos n(b-a))=0
\end{aligned}
\]
Similarly, multiplying the first equation by \(\sin n(b-a)\) and the second by
\(1-\cos n(b-a)\), then adding, gives
\[
\begin{aligned}
&2Q(1-\cos n(b-a))=0
\end{aligned}
\]
Now, in the first case (where \(n\) is divisible by \(\mu\), and therefore \(\cos n(b-a)=1\)),
these equations are identities; in the second, however (where \(n\) is not divisible by \(\mu\), so that \(\cos n(b-a)=\cos\frac{n}{\mu}\times360^{0}\) cannot be \(=1\)), they cannot hold unless \(P=0\) and \(Q=0\).

\Needspace{30\baselineskip}
Now let us suppose that the terms \(\alpha^m\cos mx+\varbeta^m\sin mx\) in the expression for the function \(X\) are followed by
\[
\begin{aligned}
&\phantom{{}+{}}\alpha^{m+1}\cos(m+1)x+\alpha^{m+2}\cos(m+2)x+\mathrm{etc}\\[5pt]
&+\beta^{m+1}\sin(m+1)x+\beta^{m+2}\sin(m+2)x+\mathrm{etc.}
\end{aligned}
\]
and that the (incomplete) value found for \(T\) in the preceding article, on the assumption
that these parts are absent, is
\SourceLeaf{307}
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos t+\gamma^{\prime\prime}\cos2t+\gamma^{\prime\prime\prime}\cos3t+\mathinner{.\,.\,.}+\gamma^m\cos mt\\[5pt]
&\phantom{\gamma}\;+\delta^{\prime}\sin t+\delta^{\prime\prime}\sin2t+\delta^{\prime\prime\prime}\sin3t+\mathinner{.\,.\,.}+\delta^m\sin mt
\end{aligned}
\]
so that \(\gamma=\frac{1}{\mu}(A+B+C+D+\mathrm{etc.})\) etc. For \(A,B,C,D\)
etc., substitute their values, namely
\[
\begin{aligned}
&A=\alpha+\alpha^{\prime}\cos a+\alpha^{\prime\prime}\cos2a+\mathinner{.\,.\,.}+\alpha^m\cos ma\\[5pt]&\qquad{}+\alpha^{m+1}\cos(m+1)a\mathinner{.\,.\,.}\\[5pt]
&+\beta^{\prime}\sin a+\beta^{\prime\prime}\sin2a+\mathinner{.\,.\,.}+\beta^m\sin ma\\[5pt]&\qquad{}+\beta^{m+1}\sin(m+1)a\mathinner{.\,.\,.}\\[5pt]
&\mathrm{etc.}
\end{aligned}
\]
and the summation just given yields
\[
\begin{aligned}
&\gamma=\alpha+\alpha^{\mu}\cos\mu a+\alpha^{2\mu}\cos2\mu a+\alpha^{3\mu}\cos3\mu a+\mathrm{etc.}\\[5pt]
&+\beta^{\mu}\sin\mu a+\beta^{2\mu}\sin2\mu a+\beta^{3\mu}\sin3\mu a+\mathrm{etc.}\\[5pt]
&\gamma^{\prime}=\alpha^{\prime}+(\alpha^{\mu-1}+\alpha^{\mu+1})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-1}+\alpha^{2\mu+1})\cos2\mu a+\mathrm{etc.}\\[5pt]
&+(\beta^{\mu-1}+\beta^{\mu+1})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-1}+\beta^{2\mu+1})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^{\prime}=\beta^{\prime}-(\beta^{\mu-1}-\beta^{\mu+1})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-1}-\beta^{2\mu+1})\cos2\mu a-\mathrm{etc.}\\[5pt]
&-(\alpha^{\mu-1}-\alpha^{\mu+1})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-1}-\alpha^{2\mu+1})\sin2\mu a-\mathrm{etc.}\\[5pt]
&\gamma^{\prime\prime}=\alpha^{\prime\prime}+(\alpha^{\mu-2}+\alpha^{\mu+2})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-2}+\alpha^{2\mu+2})\cos2\mu a+\mathrm{etc.}\\[5pt]
&+(\beta^{\mu-2}+\beta^{\mu+2})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-2}+\beta^{2\mu+2})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^{\prime\prime}=\beta^{\prime\prime}-(\beta^{\mu-2}-\beta^{\mu+2})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-2}-\beta^{2\mu+2})\cos2\mu a-\mathrm{etc.}\\[5pt]
&-(\alpha^{\mu-2}-\alpha^{\mu+2})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-2}-\alpha^{2\mu+2})\sin2\mu a-\mathrm{etc.}
\end{aligned}
\]
etc., up to
\[
\begin{aligned}
&\gamma^m=\alpha^m+(\alpha^{\mu-m}+\alpha^{\mu+m})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-m}+\alpha^{2\mu+m})\cos2\mu a+\mathrm{etc.}\\[5pt]
&+(\beta^{\mu-m}+\beta^{\mu+m})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-m}+\beta^{2\mu+m})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^m=\beta^m-(\beta^{\mu-m}-\beta^{\mu+m})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-m}-\beta^{2\mu+m})\cos2\mu a-\mathrm{etc.}\\[5pt]
&-(\alpha^{\mu-m}-\alpha^{\mu+m})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-m}-\alpha^{2\mu+m})\sin2\mu a-\mathrm{etc.}
\end{aligned}
\]
If, therefore, the series converges to such a degree that \hfill\break\(\alpha^{m+1},\beta^{m+1},\alpha^{m+2},\beta^{m+2}\) etc. can be
neglected, the values \(\gamma,\gamma^{\prime},\delta^{\prime}\) etc. may be taken for the true values \(\alpha,\alpha^{\prime},\beta^{\prime}\) etc.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{22}
We pass to the other case of Article 11, where the series \(X\) remains the same as in Article 20, but the number of given values is one less than
the number of unknown coefficients, namely \(=2m=\mu\). Here the following holds
\SourceLeaf{308}
\[
\begin{aligned}
&\cos\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}\\[5pt]
&=-\frac{\sin\frac12\mu(t-a)\cos\frac12(t-a)}{2^{\mu-1}\sin\frac12(t-a)}\\[5pt]
&=-\frac{\cos\frac12(t-a)}{2^{\mu-2}}\bigl(\cos\frac12(t-a)+\cos\frac32(t-a)\\[5pt]&\qquad{}+\cos\frac52(t-a)+\mathinner{.\,.\,.}+\cos\frac{\mu-1}{2}(t-a)\bigr)\\[5pt]
&=-\frac{1}{2^{\mu-1}}\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos(m-1)(t-a)\\[5pt]
&\qquad +\cos m(t-a)\bigr)
\end{aligned}
\]
Hence, in the formula of Article 11 for $T$, the coefficient of $A$ becomes
\[
\begin{aligned}
&=\frac1\mu\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}\\[5pt]
&\qquad +2\cos(m-1)(t-a)+\cos m(t-a)\bigr)
\end{aligned}
\]
Entirely similar expressions (with only $a$ changed to $b,c,d$ etc.) are found for the coefficients of $B,C,D$ etc. Finally, the last part of $T$,
\[
\begin{aligned}
&2^{2m-1}i^{2m}\sin\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}\\[5pt]&\qquad\times\{\alpha^m\cos\frac12s+\varbeta^m\sin\frac12s\}
\end{aligned}
\]
becomes
\[
\begin{aligned}
&=-i^{2m}\sin m(t-a)\{\alpha^m\cos(ma+(2m-1)90^{0})\\[5pt]&\qquad{}+\varbeta^m\sin(ma+(2m-1)90^{0})\}\\[5pt]
&=-\sin m(t-a)(\alpha^m\sin ma-\varbeta^m\cos ma)
\end{aligned}
\]
From this it is finally concluded that
\[
\begin{aligned}
&T=\frac1\mu(A+B+C+D+\mathrm{etc.})\\[5pt]
&\quad+\frac2\mu(A\cos a+B\cos b+C\cos c+D\cos d+\mathrm{etc.})\cos t\\[5pt]
&\quad+\frac2\mu(A\sin a+B\sin b+C\sin c+D\sin d+\mathrm{etc.})\sin t\\[5pt]
&\quad+\frac2\mu(A\cos2a+B\cos2b+C\cos2c+D\cos2d+\mathrm{etc.})\cos2t\\[5pt]
&\quad+\frac2\mu(A\sin2a+B\sin2b+C\sin2c+D\sin2d+\mathrm{etc.})\sin2t\\[5pt]
&\quad+\mathrm{etc.}\\[5pt]
&\quad+\frac1\mu(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathrm{etc.})\cos mt\\[5pt]
&\quad+\frac1\mu(A\sin ma+B\sin mb+C\sin mc+D\sin md+\mathrm{etc.})\sin mt\\[5pt]
&\quad+(\alpha^m\sin ma-\beta^m\cos ma)\\[5pt]&\qquad(\sin ma\cos mt-\cos ma\sin mt)
\end{aligned}
\]
If this expression, with its last part removed, is represented by
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos t+\gamma^{\prime\prime}\cos2t+\mathrm{etc.}+\gamma^m\cos mt\\[5pt]
&\quad+\delta^{\prime}\sin t+\delta^{\prime\prime}\sin2t+\mathrm{etc.}+\delta^m\sin mt
\end{aligned}
\]
\SourceLeaf{309}
it is clear that all the coefficients $\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc. have precisely the same values as in the preceding article, where $\mu=2m+1$, except for the last two $\gamma^m,\delta^m$, which were twice as large there. Furthermore, it is clear that all the coefficients
$\alpha,\alpha^{\prime},\alpha^{\prime\prime}\mathinner{.\,.\,.}\alpha^{m-1},\beta^{\prime},\beta^{\prime\prime}\mathinner{.\,.\,.}\beta^{m-1}$ become respectively equal to $\gamma,\gamma^{\prime},\gamma^{\prime\prime}\mathinner{.\,.\,.}\gamma^{m-1},\delta^{\prime},\delta^{\prime\prime}\mathinner{.\,.\,.}\delta^{m-1}$ and are therefore known, while for the last two $\alpha^m,\beta^m$ the following equations hold
\[
\begin{aligned}
&\alpha^m=\gamma^m+(\alpha^m\sin ma-\beta^m\cos ma)\sin ma\\[5pt]
&\beta^m=\delta^m-(\alpha^m\sin ma-\beta^m\cos ma)\cos ma
\end{aligned}
\]
which, however (as could be foreseen from the nature of the problem), do not suffice to determine the coefficients $\alpha^m,\beta^m$ completely. For, since
\[
\begin{aligned}
&\cos ma=-\cos mb=\cos mc=-\cos md\ \mathrm{etc.}
\end{aligned}
\]
and
\[
\begin{aligned}
&\sin ma=-\sin mb=\sin mc=-\sin md\ \mathrm{etc.}
\end{aligned}
\]
and therefore
\[
\begin{aligned}
&\gamma^m=\frac{\cos ma}{\mu}(A-B+C-D+\mathrm{etc.})\\[5pt]
&\delta^m=\frac{\sin ma}{\mu}(A-B+C-D+\mathrm{etc.})
\end{aligned}
\]
it is readily seen that both equations are contained in the single equation
\[
\begin{aligned}
&\alpha^m\cos ma+\beta^m\sin ma=\frac1\mu(A-B+C-D+\mathrm{etc.})
\end{aligned}
\]
Another relation between $\alpha^m$ and $\beta^m$ must therefore also be given, so that both coefficients can be fully determined.

\Needspace{36\baselineskip}
\InterpolationArticle{23}
If the series $X$ does not end with $\cos mx$ and $\sin mx$, the value of $T$
found in the preceding article will be incomplete, and the coefficients $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. will differ from the true values
$\alpha,\alpha^{\prime},\beta^{\prime}$ etc. It is readily seen that, if the coefficients of the following terms in $X$ are denoted by the same symbols that we used in Article 21,
precisely the same values that we derived there result for $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. up to $\gamma^{m-1},\delta^{m-1}$;
the last two, however, become
\[
\begin{aligned}
&\gamma^m=\frac12\alpha^m+\frac12(\alpha^m+\alpha^{3m})\cos\mu a\\[5pt]&\qquad{}+\frac12(\alpha^{3m}+\alpha^{5m})\cos2\mu a+\mathrm{etc.}\\[5pt]
&\qquad +\frac12(\beta^m+\beta^{3m})\sin\mu a+\frac12(\beta^{3m}+\beta^{5m})\sin2\mu a+\mathrm{etc.}\\[5pt]
&\delta^m=\frac12\beta^m-\frac12(\beta^m-\beta^{3m})\cos\mu a\\[5pt]&\qquad{}-\frac12(\beta^{3m}-\beta^{5m})\cos2\mu a-\mathrm{etc.}\\[5pt]
&\qquad -\frac12(\alpha^m-\alpha^{3m})\sin\mu a-\frac12(\alpha^{3m}-\alpha^{5m})\sin2\mu a-\mathrm{etc.}
\end{aligned}
\]
\SourceLeaf{310}
In this case, therefore, the coefficients $\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}\mathinner{.\,.\,.}\gamma^{m-1},\delta^{m-1}$ may be taken for the true values
$\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\mathinner{.\,.\,.}\alpha^{m-1},\beta^{m-1}$ insofar as the following coefficients $\alpha^{m+1},\beta^{m+1}$ etc.
can be neglected; this conclusion must not, however, be extended to the last two $\gamma^m,\delta^m$ unless they themselves can be regarded as negligible.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{40\baselineskip}
\InterpolationArticle{24}
Through the investigation presented from Article 20 onward, we have reached the point where, given $\mu$
values of the function $X$ of the variable angle $x$ that form a complete period, we can determine a function $(X^{\prime})=$
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathinner{.\,.\,.}+\gamma^m\cos mx\\[5pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\mathinner{.\,.\,.}+\delta^m\sin mx
\end{aligned}
\]
that satisfies them all, with the number $m$ expressing the order of this function being either $=\frac12\mu-\frac12$ or $=\frac12\mu$, according as $\mu$ is odd or
even. From Articles 15 and 19 it follows that any other similar function satisfying the same values must be contained in the form $X^{\prime}+Y\sin\frac12\mu(x-a)$,
where $Y$ denotes an undetermined function of the angle $x$ of the form $G$ or $F$ (Article 13), according as $\mu$ is
odd or even. In the former case, besides $X^{\prime}$ there is no other similar function satisfying the same
values except one of higher order; hence $X^{\prime}$ will be identical with $X$ if
it is known that $X$ does not exceed the $m^{\mathrm{th}}$ order. In the latter case, infinitely many
other similar functions of the $m^{\mathrm{th}}$ order do indeed satisfy the same values, but all agree in
being contained in the form $X^{\prime}+h\sin m(x-a)$, with
$h$ denoting a fixed quantity. Consequently, if it is known that $X$ does not exceed the $m^{\mathrm{th}}$ order,
at least $X$ and $X^{\prime}$ will not differ except in the coefficients of $\cos mx$ and $\sin mx$;
in the function $X^{\prime}$, however, the equation
$\gamma^m\sin ma-\delta^m\cos ma=0$ will hold between these coefficients. Furthermore, it is clear that, if a function $X^{\prime\prime}$ similar in form to $X^{\prime}$ and satisfying the same values is known from elsewhere, any function $X^{\prime\prime}+Y\sin\frac12\mu(x-a)$ satisfies them, and $Y$ can be determined so that this function does not exceed the $m^{\mathrm{th}}$ order. To this end we observe that, if a part of $Y$ is represented by $K\cos(\kappa x+k)$, with $K$
denoting a fixed coefficient, $k$ a fixed angle, and $\kappa$ a number that is either an integer or has fractional part
$\frac12$ (according as $\mu$ is even or odd)---a form to which the individual parts can be reduced by combining the cosine and sine of the same angle---the corresponding part of the product $Y\sin\frac12\mu(x-a)$ will be represented by
\SourceLeaf{311}
\[
\begin{aligned}
&\frac12K\sin((\kappa+\frac12\mu)x+k-\frac12\mu a)\\[5pt]&\qquad{}-\frac12K\sin((\kappa-\frac12\mu)x+k+\frac12\mu a)
\end{aligned}
\]
or, equivalently, by
\[
\begin{aligned}
&L\sin(\lambda x+l)-L\sin((\lambda-\mu)x+l+\mu a)
\end{aligned}
\]
\Needspace{10\baselineskip}
with $\lambda$ denoting an integer. Thus, in $X^{\prime\prime}$, any part $L\sin(\lambda x+l)$ may be replaced by $L\sin((\lambda-\mu)x+l+\mu a)$, and similarly this in turn by
$L\sin((\lambda-2\mu)x+l+2\mu a)$, then by $L\sin((\lambda-3\mu)x+l+3\mu a)$ etc. To extend a similar conclusion to cosines, it suffices to observe that cosines appear in place of sines
if only $l$ is replaced by $l+90^{0}$. It follows that, if in $X^{\prime\prime}$ a term
$L\cos\lambda x$ occurs, with $\lambda$ denoting an integer greater than $\frac12\mu$, which can therefore be put in the form
$\lambda=\nu\mu\pm\lambda^{\prime}$ with $\nu$ an integer and $\lambda^{\prime}$ no greater than $\frac12\mu$, this term may be replaced by
\[
\begin{aligned}
&L\cos(\pm\lambda^{\prime}x+\nu\mu a)=L\cos\nu\mu a\cos\lambda^{\prime}x\mp L\sin\nu\mu a\sin\lambda^{\prime}x
\end{aligned}
\]
and similarly a term $L\sin\lambda x$ may be replaced by
\[
\begin{aligned}
&L\sin(\pm\lambda^{\prime}x+\nu\mu a)=L\sin\nu\mu a\cos\lambda^{\prime}x\pm L\cos\nu\mu a\sin\lambda^{\prime}x
\end{aligned}
\]
In this way the function $X^{\prime\prime}$ will evidently be reduced to another whose order is certainly no greater
than the $\frac12\mu^{\mathrm{th}}$ order.

\Needspace{24\baselineskip}
By this operation, therefore, $X^{\prime\prime}$ will always become $X^{\prime}$ itself whenever $\mu$
is odd; in the other case, where $\mu$ is even, it will certainly become a function that
can differ only in the coefficients of $\cos mx$ and $\sin mx$ from the function $X^{\prime}$.
To derive the corresponding coefficients in $X^{\prime}$ from those coefficients, the general method of Article 15 may be used. From this it follows without difficulty that, if
the last terms in that function are $K\cos mx+L\sin mx$, these must be replaced by the following in order to obtain the function $X^{\prime}$:
\[
\begin{aligned}
&\quad(K\cos ma+L\sin ma)\cos ma\cos mx\\[5pt]
&+(K\cos ma+L\sin ma)\sin ma\sin mx
\end{aligned}
\]
These terms become $=K\cos mx+L\sin mx$ if between $K$ and $L$ the equation $K\sin ma=L\cos ma$
holds, as is readily confirmed by calculation; in that case, therefore, the function is already entirely identical with $X^{\prime}$.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{312}
\Needspace{35\baselineskip}
\InterpolationArticle{25}
If the function $X$ does not stop at the terms $\cos mx$, $\sin mx$ but continues further, and the coefficients of the following terms are still too considerable to be neglected, the coefficients $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. in the function $X^{\prime}$, which satisfies the $\mu$ values of the function $X$ forming a complete period for $x=a,b,c,d$ etc., will differ notably from the corresponding coefficients $\alpha,\alpha^{\prime},\beta^{\prime}$ etc. Thus, if instead of the period $x=a,b,c,d$ etc. we treat another period of $\mu$ terms, say for $x=a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ etc., in the same way, and develop a function of the $m^{\mathrm{th}}$ order satisfying these new values of the function $X$, and represent it, just as we did $X^{\prime}$, by the expression
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+.\,.\,.+\gamma^m\cos mx\\[5pt]
&\phantom{\gamma}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+.\,.\,.+\delta^m\sin mx
\end{aligned}
\]
we shall now obtain values for the coefficients $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. notably different from those we found before. This shows how these coefficients may be regarded as \textit{variable}. Indeed, since it is clear from Articles 21, 23 that each is determined by the angle $\mu a^{\prime}$ in the same way as the earlier values were by the angle $\mu a$, each coefficient can be considered a function of the undetermined angle $y$, just as $X$ is a function of the angle $x$. \Needspace{34\baselineskip}
Now let us suppose that $\mu\nu=\pi$ values of the function $X$ forming a complete period are known for
\[
\begin{aligned}
&x=a,a^{\prime},a^{\prime\prime},.\,.\,.b,b^{\prime},b^{\prime\prime},.\,.\,.c,c^{\prime},c^{\prime\prime},.\,.\,.d,d^{\prime},d^{\prime\prime}.\,.\,.\text{ etc.}
\end{aligned}
\]
so that
\[
\begin{aligned}
&a^{\prime}=a+\tfrac1\pi360^{0}.\\[5pt]
&a^{\prime\prime}=a+\tfrac2\pi360^{0}\text{ etc.}\\[5pt]
&b=a+\tfrac\nu\pi360^{0}=a+\tfrac1\mu360^{0},\\[5pt]
&b^{\prime}=a+\tfrac{\nu+1}\pi360^{0}=a^{\prime}+\tfrac1\mu360^{0}\text{ etc.}\\[5pt]
&c=a+\tfrac{2\nu}\pi360^{0}=a+\tfrac2\mu360^{0}\text{ etc.}
\end{aligned}
\]
and that it is evident that this period of $\pi$ terms can be divided into $\nu$ periods of $\mu$ terms for
\[
\begin{aligned}
&x=a,\ b,\ c,\ d\text{ etc.}\\[5pt]
&x=a^{\prime},\ b^{\prime},\ c^{\prime},\ d^{\prime}\text{ etc.}\\[5pt]
&x=a^{\prime\prime},\ b^{\prime\prime},\ c^{\prime\prime},\ d^{\prime\prime}\text{ etc.}\\[5pt]
&\text{etc.}
\end{aligned}
\]
Thus, if for each period we develop the function
\SourceLeaf{313}
$X^{\prime}$ in the way we have shown, we obtain $\nu$ values of each coefficient $\gamma,\gamma^{\prime},\delta^{\prime}$ etc., which correspond in succession to the following values of $y$:
\[
\begin{aligned}
&y=\mu a,\\[5pt]
& y=\mu a^{\prime}=\mu a+\tfrac1\nu360^{0},\\[5pt]
& y=\mu a^{\prime\prime}=\mu a+\tfrac2\nu360^{0}\text{ etc.}
\end{aligned}
\]
\textit{and therefore form complete periods of $\nu$ terms}. \Needspace{40\baselineskip}
Consequently, by our method, each coefficient $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. can be represented by an expression of the form
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos y+\varepsilon^{\prime\prime}\cos2y+.\,.\,.\,.+\varepsilon^n\cos ny\\[5pt]
&\phantom{\varepsilon}+\zeta^{\prime}\sin y+\zeta^{\prime\prime}\sin2y+.\,.\,.\,.+\zeta^n\sin ny
\end{aligned}
\]
with $n$ either $=\tfrac12\nu-\tfrac12$ or $=\tfrac12\nu$, according as $\nu$ is odd or even. It is evident that such an expression takes the same value on substituting $y=\mu b,\mu c,\mu d$ etc. as it takes for $y=\mu a$, and likewise the same value for $y=\mu b^{\prime},\mu c^{\prime},\mu d^{\prime}$ etc. as for $y=\mu a^{\prime}$, and so on. Hence, if in
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\text{ etc.}\\[5pt]
&\phantom{\gamma}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\text{ etc.}
\end{aligned}
\]
for the individual coefficients $\gamma,\gamma^{\prime},\delta^{\prime}$ etc. these functions of the undetermined angle $y$ are substituted, a function $Z$ involving two angles $x,y$ results, and $Z$ will become the function $X^{\prime}$ derived from the first period if for $y$ any of the values $\mu a,\mu b,\mu c,\mu d$ etc. is substituted; but if for $y$ any of the values $\mu a^{\prime},\mu b^{\prime},\mu c^{\prime},\mu d^{\prime}$ etc. is taken, $Z$ will become the function derived from the second period. From this we finally conclude that, if in $Z$ for $y$ we directly write $\mu x$, so that a function of $x$ alone results ($X^{\prime\prime}$), it will be such that for all $\pi$ values of $x$ it satisfies the proposed values of the function $X$.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{22\baselineskip}
\InterpolationArticle{26}
If the method of Articles 20, 22 had been applied directly to all $\pi$ proposed values, without first dividing them into $\nu$ smaller periods, a function ($X^{\prime\prime\prime}$) of the $\tfrac12\pi-\tfrac12^{\mathrm{th}}$ or $\tfrac12\pi^{\mathrm{th}}$ order would have resulted, according as $\pi$ is odd or even; we shall now compare it with the function $X^{\prime\prime}$. Since the latter, when duly reduced, evidently reaches the $\mu n+m^{\mathrm{th}}$ order, we shall distinguish three cases.

I. When both $\mu$ and $\nu$ are odd, $\mu n+m=\tfrac12\mu\nu-\tfrac12=\tfrac12\pi-\tfrac12$ will hold. Hence it is clear that $X^{\prime\prime}$ must be entirely identical with $X^{\prime\prime\prime}$.

\Needspace{31\baselineskip}
II. When $\mu$ is even and $\nu$ odd, $\mu n+m=\tfrac12\mu\nu=\tfrac12\pi$, and therefore $X^{\prime\prime}$ is of the sa\SourceLeaf{314}%
me order as $X^{\prime\prime\prime}$. It therefore suffices to compare the last terms of the two functions. It is not difficult to see that these last terms in $X^{\prime\prime}$ arise solely from the terms $\gamma^m\cos mx+\delta^m\sin mx$, namely from those terms of the coefficients $\gamma^m,\delta^m$ that contain $\cos ny$ and $\sin ny$, or $\cos\mu nx$ and $\sin\mu nx$. Let these terms be
\[
\begin{aligned}
&\text{in }\gamma^m\quad.\,.\,.\,.\quad k\cos\mu nx+l\sin\mu nx\\[5pt]
&\text{in }\delta^m\quad.\,.\,.\,.\quad k^{\prime}\cos\mu nx+l^{\prime}\sin\mu nx
\end{aligned}
\]
from which there results in $X^{\prime\prime}$
\[
\begin{aligned}
&(k\cos\mu nx+l\sin\mu nx)\cos mx\\[5pt]
&\qquad{}+(k^{\prime}\cos\mu nx+l^{\prime}\sin\mu nx)\sin mx
\end{aligned}
\]
This gives the following terms of the $\mu n+m^{\mathrm{th}}$ order:
\[
\begin{aligned}
&\tfrac12(k-l^{\prime})\cos(\mu n+m)x+\tfrac12(l+k^{\prime})\sin(\mu n+m)x
\end{aligned}
\]
Now it can indeed be shown without difficulty \textit{from the formation of the coefficients} that
\[
\begin{aligned}
&(k-l^{\prime})\sin(\mu n+m)a=(l+k^{\prime})\cos(\mu n+m)a
\end{aligned}
\]
\Needspace{42\baselineskip}
but we prefer the following method, which seems more elegant. From Article 24 it follows that
\[
\begin{aligned}
&\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y=0
\end{aligned}
\]
\textit{both} when for $y$ the value $\mu a$ is substituted, and for $\gamma^m,\delta^m$ the values derived from the first period,
\textit{and} when for $y$ the value $\mu a^{\prime}$ is substituted, and for $\gamma^m,\delta^m$ the values derived from the second period, etc. Thus, if for $\gamma^m,\delta^m$ the undetermined expressions that have been found are substituted, so that $\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y$ becomes a function of the angle $y$ of the form $G$ reaching the $n+\tfrac12=\tfrac12\nu$ order, this function will, for all $\nu$ values of $y$, namely $\mu a,\mu a^{\prime},\mu a^{\prime\prime}$ etc., become $=0$, and will therefore, by Article 14, be divisible by
\[
\begin{aligned}
&\sin\tfrac12(y-\mu a)\sin\tfrac12(y-\mu a^{\prime})\sin\tfrac12(y-\mu a^{\prime\prime})\text{ etc.}
\end{aligned}
\]
and hence also by $\sin\tfrac12\nu(y-\mu a)$, and will consequently be of the form $h\sin\tfrac12\nu(y-\mu a)$, where $h$ is a fixed quantity. Thus the last terms of the expanded function $\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y$ must be
\[
\begin{aligned}
&-h\sin\tfrac12\pi a\cos\tfrac12\nu y+h\cos\tfrac12\pi a\sin\tfrac12\nu y
\end{aligned}
\]
and all preceding terms must vanish; but these last terms clearly become
\SourceLeaf{315}
\[
\begin{aligned}
&=-\tfrac12(l+k^{\prime})\cos(n+\tfrac12)y+\tfrac12(k-l^{\prime})\sin(n+\tfrac12)y
\end{aligned}
\]
Consequently, it will follow that
\[
\begin{aligned}
&\tfrac12(k-l^{\prime})=h\cos\tfrac12\pi a=h\cos\tfrac12(\mu n+m)a\\[5pt]
&\tfrac12(l+k^{\prime})=h\sin\tfrac12\pi a=h\sin\tfrac12(\mu n+m)a\qquad\text{Q.~E.~D.}
\end{aligned}
\]
This equation, however, will be precisely the criterion for the last coefficients of the function
$X^{\prime\prime\prime}$, as shown in Article 24; hence in this case too the function $X^{\prime\prime}$ will be
entirely identical with $X^{\prime\prime\prime}$.

\Needspace{32\baselineskip}
III. When $\nu$ is even, $\mu n+m=\tfrac12\pi+m$, and therefore $X^{\prime\prime}$ is of higher order
than $X^{\prime\prime\prime}$. It is easy to see, however, that all terms in $X^{\prime\prime}$ exceeding the
$\tfrac12\pi^{\mathrm{th}}$ order arise solely from those terms of the individual
coefficients $\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc. that contain $\cos ny$ and
$\sin ny$, or $\cos\mu nx$ and $\sin\mu nx$. In the expression for
any coefficient $\gamma^\lambda$ or $\delta^\lambda$, let these terms be $k\cos\mu nx+l\sin\mu nx$;
from them there results in $X^{\prime\prime}$
\[
\begin{aligned}
&(k\cos\mu nx+l\sin\mu nx)\cos\lambda x\quad\text{in the first case}\\[5pt]
&\text{or}\quad(k\cos\mu nx+l\sin\mu nx)\sin\lambda x\quad\text{in the second case}
\end{aligned}
\]
and hence
\[
\begin{aligned}
&\tfrac12k\cos(\mu n+\lambda)x+\tfrac12l\sin(\mu n+\lambda)x\\[5pt]
&+\tfrac12k\cos(\mu n-\lambda)x+\tfrac12l\sin(\mu n-\lambda)x
\end{aligned}
\]
in the first case, and
\[
\begin{aligned}
&-\tfrac12l\cos(\mu n+\lambda)x+\tfrac12k\sin(\mu n+\lambda)x\\[5pt]
&+\tfrac12l\cos(\mu n-\lambda)x-\tfrac12k\sin(\mu n-\lambda)x
\end{aligned}
\]
in the second case. By Article 24, however, for $\cos(\mu n+\lambda)x$,
or $\cos(\tfrac12\pi+\lambda)x$, we must substitute $\cos\pi a\cos(\tfrac12\pi-\lambda)x+\sin\pi a\sin(\tfrac12\pi-\lambda)x$;
and for $\sin(\mu n+\lambda)x$, or $\sin(\tfrac12\pi+\lambda)x$,
$\sin\pi a\cos(\tfrac12\pi-\lambda)x-\cos\pi a\sin(\tfrac12\pi-\lambda)x$.
We shall therefore have in the first case
\[
\begin{aligned}
&\tfrac12(k+k\cos\pi a+l\sin\pi a)\cos(\tfrac12\pi-\lambda)x\\[5pt]
&+\tfrac12(l+k\sin\pi a-l\cos\pi a)\sin(\tfrac12\pi-\lambda)x
\end{aligned}
\]
and in the second case
\[
\begin{aligned}
&\tfrac12(l-l\cos\pi a+k\sin\pi a)\cos(\tfrac12\pi-\lambda)x\\[5pt]
&-\tfrac12(k+l\sin\pi a+k\cos\pi a)\sin(\tfrac12\pi-\lambda)x
\end{aligned}
\]
\SourceLeaf{316}
But from the equation $k\sin\tfrac12\pi a=l\cos\tfrac12\pi a$, which must hold in both cases
between $k$ and $l$ (Article 24), it follows without difficulty that
\[
\begin{aligned}
&\tfrac12(k+k\cos\pi a+l\sin\pi a)=k\\[5pt]
&\tfrac12(l+k\sin\pi a-l\cos\pi a)=l
\end{aligned}
\]
\Needspace{32\baselineskip}
From this it finally follows that, in place of those parts of $X^{\prime\prime}$ which would arise from the last terms
\[
\begin{aligned}
&k\cos ny+l\sin ny
\end{aligned}
\]
of any coefficient $\gamma^\lambda$ or $\delta^\lambda$,
with $\lambda$ denoting an index greater than 0, the following may be directly substituted
\[
\begin{aligned}
&k\cos(\tfrac12\pi-\lambda)x+l\sin(\tfrac12\pi-\lambda)x\\[5pt]
&\qquad\text{in the former case, or}\\[5pt]
&l\cos(\tfrac12\pi-\lambda)x-k\sin(\tfrac12\pi-\lambda)x\\[5pt]
&\qquad\text{in the latter case}
\end{aligned}
\]
In this way, instead of the function $X^{\prime\prime}$, which would reach the $\tfrac12\pi+m^{\mathrm{th}}$
order, we obtain another, $X^{\prime\prime\prime\prime}$, which does not exceed the $\tfrac12\pi^{\mathrm{th}}$
order. It therefore remains only to compare the coefficients of the cosine and sine of the angle
$\tfrac12\pi x$, which have evidently remained the same in this function as in $X^{\prime\prime}$, with
the corresponding coefficients in $X^{\prime\prime\prime}$. A little attention shows, however,
that these terms arise solely from the first coefficient $\gamma$, namely
from its last terms; if these are represented by $k\cos ny+l\sin ny$, the former terms will be
$k\cos\tfrac12\pi x+l\sin\tfrac12\pi x$, and hence necessarily identical with
the corresponding terms in $X^{\prime\prime\prime}$. Thus it follows that the function $X^{\prime\prime\prime\prime}$, obtained by
the rules just given in place of the function $X^{\prime\prime}$, becomes entirely identical with the function $X^{\prime\prime\prime}$.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{45\baselineskip}
\InterpolationArticle{27}
Thus, for the case where the number of proposed values of the function $X$ forming a complete period is a composite number $=\pi=\mu\nu$, we have learned in Articles 25, 26 to derive, by dividing that period into $\nu$ periods of $\mu$ terms, the same function satisfying all the given values as would result from applying the general theory directly to the entire period. Anyone who tries it in practice will learn, however, that the former method reduces the tedium of mechanical calculation more. No further explanation will now be needed of how this division can be extended still further and applied when the total number of proposed values is a number composed of three or more factors, for example, if the number $\mu$
\SourceLeaf{317}
were again composite, in which case each period of $\mu$ terms can evidently be subdivided into several smaller periods. Of the many other remarks useful for practical application, we shall touch here only on the following. The values of sums such as
\[
\begin{aligned}
&A\cos\lambda a+B\cos\lambda b+C\cos\lambda c\\[5pt]
&\qquad{}+D\cos\lambda d+\text{etc.}=p\\[5pt]
&A\sin\lambda a+B\sin\lambda b+C\sin\lambda c\\[5pt]
&\qquad{}+D\sin\lambda d+\text{etc.}=q
\end{aligned}
\]
(where, as before, we suppose $b-a=c-b=d\quad c\ \text{etc.}=\tfrac1\mu360^{\mathord{0}}=\Delta$)
can often, if $a=0$ does not yet hold, be determined more conveniently by the formulas
\[
\begin{aligned}
&A+B\cos\lambda\Delta+C\cos2\lambda\Delta\\[5pt]
&\qquad{}+D\cos3\lambda\Delta+\text{etc.}=P\\[5pt]
&B\sin\lambda\Delta+C\sin2\lambda\Delta\\[5pt]
&\qquad{}+D\sin3\lambda\Delta+\text{etc.}=Q
\end{aligned}
\]
$p=P\cos a-Q\sin a$, $q=P\sin a+Q\cos a$, or alternatively, on setting
$\frac QP=\operatorname{tang}\varphi$ and $\frac P{\cos\varphi}=\frac Q{\sin\varphi}=R$,
\hfill\break{}by the formulas $p=R\cos(\varphi+a)$, $q=R\sin(\varphi+a)$.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{45\baselineskip}
\InterpolationArticle{28}
\textit{Example.} In the scholarly correspondence edited by the distinguished Baron \textsc{de Zach}, Volume X, p. 188, there is a table giving the northern and southern limits of the zodiac of \textit{Pallas}. The declination of each limit is regarded as a periodic function of right ascension, which advances in that table in steps of five degrees. To illustrate the preceding investigations, we shall apply them here to the northern limit; its declination will therefore be our $X$ and its right ascension our $x$. From that table we extract the following period of 12 terms:
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{r|r r l c r}
x&\multicolumn{5}{c}{X}\\ \hline
0^{\mathord{0}}&6^{\mathord{0}}&48^{\prime}&\text{N.}&=+&408^{\prime}\\
30&1&29&.\,.\,.\,.\,.\,.\,.&+&89\\
60&1&6&\text{S.}\,.\,.&-&66\\
90&0&10&\text{N.}\,.\,.\,.&+&10\\
120&5&38&.\,.\,.\,.\,.\,.\,.&+&338\\
150&13&27&.\,.\,.\,.\,.\,.\,.&+&807\\
180&20&38&.\,.\,.\,.\,.\,.\,.&+&1238\\
210&25&11&.\,.\,.\,.\,.\,.\,.&+&1511\\
240&26&23&.\,.\,.\,.\,.\,.\,.&+&1583\\
270&24&22&.\,.\,.\,.\,.\,.\,.&+&1462\\
300&19&43&.\,.\,.\,.\,.\,.\,.&+&1183\\
330&13&24&.\,.\,.\,.\,.\,.\,.&+&804
\end{array}
\]}
\SourceLeaf{318}
\Needspace{47\baselineskip}
Let us first divide this period into three periods of four terms each:
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{r r|r r|r r}
a=0^{\mathord{0}}&A=+408&a^{\prime}=30^{\mathord{0}}&A^{\prime}=+89&a^{\prime\prime}=60^{\mathord{0}}&A^{\prime\prime}=-66\\
b=90^{\mathord{0}}&B=+10&b^{\prime}=120^{\mathord{0}}&B^{\prime}=+338&b^{\prime\prime}=150^{\mathord{0}}&B^{\prime\prime}=+807\\
c=180^{\mathord{0}}&C=+1238&c^{\prime}=210^{\mathord{0}}&C^{\prime}=+1511&c^{\prime\prime}=240^{\mathord{0}}&C^{\prime\prime}=+1583\\
d=270^{\mathord{0}}&D=+1462&d^{\prime}=300^{\mathord{0}}&D^{\prime}=+1183&d^{\prime\prime}=330^{\mathord{0}}&D^{\prime\prime}=+804
\end{array}
\]}
In the formula
\[
\begin{aligned}
&X^{\prime}={}\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x\\[5pt]
&+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x
\end{aligned}
\]
the following values therefore result:
\[
\begin{aligned}
&\gamma=\tfrac14(A+B+C+D)=779^{\prime}{,}5\\[5pt]
&\gamma^{\prime}=\tfrac12(A\cos a+B\cos b+C\cos c+D\cos d)\\[5pt]
&=\tfrac12(A-C)=-415^{\prime}{,}0\\[5pt]
&\delta^{\prime}=\tfrac12(A\sin a+B\sin b+C\sin c+D\sin d)\\[5pt]
&=\tfrac12(B-D)=-726^{\prime}{,}0\\[5pt]
&\gamma^{\prime\prime}=\tfrac14(A\cos2a+B\cos2b+C\cos2c+D\cos2d)\\[5pt]
&=\tfrac14(A-B+C-D)\\[5pt]
&=+43^{\prime}{,}5\\[5pt]
&\delta^{\prime\prime}=\tfrac14(A\sin2a+B\sin2b+C\sin2c+D\sin2d)=0
\end{aligned}
\]
and similarly for the second and third periods. This gives
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{l|r|r|r|r|r|r}
\text{For the period}&\text{where }y=4x&\gamma&\gamma^{\prime}&\delta^{\prime}&\gamma^{\prime\prime}&\delta^{\prime\prime}\\ \hline
\text{first}&0^{\mathord{0}}&+779{,}5&-415{,}0&-726{,}0&+43{,}5&0\\
\text{second}&120^{\mathord{0}}&+780{,}2&-404{,}5&-721{,}4&+9{,}9&+17{,}1\\
\text{third}&240^{\mathord{0}}&+782{,}0&-413{,}5&-713{,}3&+11{,}7&-20{,}3
\end{array}
\]}
\Needspace{42\baselineskip}
Here, furthermore, $\gamma$ is represented by the formula
\[
\begin{aligned}
&\tfrac13(779^{\prime}{,}5+780{,}2+782{,}0)\\[5pt]
&+\tfrac23(779{,}5+780{,}2\cos120^{\mathord{0}}+782{,}0\cos240^{\mathord{0}})\cos4x\\[5pt]
&+\tfrac23(780{,}2\sin120^{\mathord{0}}+782{,}0\sin240^{\mathord{0}})\sin4x
\end{aligned}
\]
or by
\[
\begin{aligned}
&780{,}6-1{,}1\cos4x-1{,}0\sin4x,\quad\text{and similarly}
\end{aligned}
\]
\[
\begin{aligned}
&\gamma^{\prime}\quad\text{by}\quad-411{,}0-4{,}0\cos4x+5{,}2\sin4x\\[5pt]
&\delta^{\prime}\quad\text{by}\quad-720{,}2-5{,}8\cos4x-4{,}7\sin4x\\[5pt]
&\gamma^{\prime\prime}\quad\text{by}\quad+21{,}7+21{,}8\cos4x-1{,}1\sin4x\\[5pt]
&\delta^{\prime\prime}\quad\text{by}\quad-1{,}1+1{,}1\cos4x+21{,}6\sin4x
\end{aligned}
\]
On substituting these values in $X^{\prime}$, the following formula representing the 12 proposed values results:
\SourceLeaf{319}
\[
\begin{aligned}
&+780{,}6\\[5pt]
&-411{,}0\cos x-720{,}2\sin x\\[5pt]
&+43{,}4\cos2x-2{,}2\sin2x\\[5pt]
&-4{,}3\cos3x+5{,}5\sin3x\\[5pt]
&-1{,}1\cos4x-1.0\sin4x\\[5pt]
&+0{,}3\cos5x-0{,}3\sin5x\\[5pt]
&+0{,}1\cos6x
\end{aligned}
\]
\Needspace{42\baselineskip}
Let us next divide the same period into four periods of three terms each, each of which must therefore be satisfied by a formula of the first order,
\[
\begin{aligned}
&X^{\prime}=\gamma+\gamma^{\prime}\cos x+\delta^{\prime}\sin x
\end{aligned}
\]
Here the following values are found:
\begin{center}
\begin{tabular}{r|c|r|r|r}
For the period & where $y=3x$ & $\gamma$ & $\gamma^{\prime}$ & $\delta^{\prime}$\\\hline
first & $0^{0}$ & $+776{,}3$ & $-368{,}3$ & $-718{,}8$\\
second & $90^{0}$ & $+786{,}0$ & $-414{,}5$ & $-676{,}0$\\
third & $180^{0}$ & $+785{,}0$ & $-453{,}0$ & $-721{,}1$\\
fourth & $270^{0}$ & $+775{,}0$ & $-408{,}2$ & $-765{,}0$
\end{tabular}
\end{center}
From this the following formulas representing $\gamma,\gamma^{\prime},\delta^{\prime}$ are derived:
\[
\begin{aligned}
&\gamma\quad.\,.\,.\,.\quad+780{,}6-4{,}3\cos3x+5{,}5\sin3x\\[5pt]
&\qquad{}+0{,}1\cos6x\\[5pt]
&\gamma^{\prime}\quad.\,.\,.\,.\quad-411{,}0+42{,}3\cos3x-3{,}2\sin3x\\[5pt]
&\qquad{}+0{,}3\cos6x\\[5pt]
&\delta^{\prime}\quad.\,.\,.\,.\quad-720{,}2+1{,}2\cos3x+44{,}5\sin3x\\[5pt]
&\qquad{}+0{,}3\cos6x
\end{aligned}
\]
On substituting these values in $\gamma+\gamma^{\prime}\cos x+\delta^{\prime}\sin x$ and treating the last parts in $\gamma,\gamma^{\prime},\delta^{\prime}$ that contain $\cos6x$ according to the rules of Article 26, precisely the same formula is obtained as the one we reached above.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{42\baselineskip}
\InterpolationArticle{29}
There remain the cases in which the function $X$ contains only cosines or only sines, which we treated generally in Articles 16, 17. As before, we shall suppose that a period of $\mu$ terms is given, say $X=A,B,C,D$ etc. for $x=a,b,c,d$ etc. Two cases must, however, be carefully distinguished here, since they require different treatment:

the $1^{\mathrm{st}}$ case, in which $a$ is the complement of one of the following values $b,c,d$ etc. to $360^{0}$ or to $0$ or to a multiple of the circumference. Let this term be $a+\frac{k}{\mu}360^{0}$,
\SourceLeaf{320}
and let $a+\frac{k}{\mu}360^{0}+a=l\times360^{0}$, or $a=(\mu l-k)\frac{180}{\mu}$. Hence, in this case, $a$ will be divisible by $\frac{180}{\mu}$, and therefore $\sin\mu a=0$; furthermore, we have $b=(\mu l-k+2)\frac{180^{0}}{\mu}$, and $\sin\mu b=0$, and similarly for the following values $c,d$ etc. Thus, supposing $a$ to be less than $\frac{360^{0}}{\mu}$ but nonnegative (which is permissible, since we may subtract from each of $a,b,c,d$ etc. the nearest smaller multiple of the whole circumference and take the smallest of the remainders, which will have that property, as the beginning of the period), there will be either $a=0$, and $b=\frac1\mu360^{0}$, $c=\frac2\mu360^{0}$, $d=\frac3\mu360^{0}$ etc.; or $a=\frac1\mu180^{0}$, $b=\frac3\mu180^{0}$, $c=\frac5\mu180^{0}$, $d=\frac7\mu180^{0}$ etc.

\Needspace{22\baselineskip}
and the $2^{\mathrm{nd}}$ case, in which it is not the complement of any of the following values $b,c,d$ etc. to $360^{0}$ or $0$ or a multiple of the circumference. Here $a$ will not be divisible by $\frac{180^{0}}{\mu}$, and therefore $\sin\mu a=\sin\mu b=\sin\mu c=\sin\mu d$ etc. is not $=0$.

In the latter case, the general method of Article 16 can be applied immediately. In the former, however, from the values $a,b,c,d$ etc. (which we suppose reduced below $360^{0}$), all those greater than $180^{0}$ must first be discarded, since their complements to $360^{0}$ occur among the remaining values; and, in addition, the values $0$ and $180^{0}$, when present, if the function $X$ contains only sines. But since applying the general method in this way would be less convenient, we shall handle this case differently below. We shall now begin with the case in which $\sin\mu a$ is not $=0$.
\Needspace{37\baselineskip}
\InterpolationArticle{30}
First let $X$ be a function of the form
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos2x+\alpha^{\prime\prime\prime}\cos3x+.\,.\,.+\alpha^{n}\cos nx
\end{aligned}
\]
so that $\mu=n+1$ must hold. Here, by the second lemma of Article 19, we have
\[
\begin{aligned}
&(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\ \text{etc.}
\\[5pt]
&=\frac1{2^{\mu-1}}\times\frac{\cos\mu t-\cos\mu a}{\cos t-\cos a}\\[5pt]
&=\frac1{2^{\mu-1}\sin a}\{\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{etc.}+2\sin a\cos(\mu-1)t\}
\end{aligned}
\]
Indeed, it is easily confirmed that multiplying the sum in the second part of this equation by $\cos t-\cos a$ gives $=\sin a(\cos\mu t-\cos\mu a)$. Hence, on writing $a$ for $t$, there also results
\[
\begin{aligned}
&(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\ \text{etc.}
\\[5pt]
&=\frac1{2^{\mu-1}\sin a}\{\sin\mu a+2\sin(\mu-1)a\cos a\\[5pt]
&\qquad+2\sin(\mu-2)a\cos2a+\text{etc.}+2\sin a\cos(\mu-1)a\}
\end{aligned}
\]
\Needspace{14\baselineskip}
The sum in this expression is $=\mu\sin\mu a$, as is evident from the fact that
\SourceLeaf{321}
\[
\begin{aligned}
&\text{second term}=\sin\mu a+\sin(\mu-2)a\\[5pt]
&\text{last term}=\sin\mu a-\sin(\mu-2)a\\[5pt]
&\text{further, third term}=\sin\mu a+\sin(\mu-4)a\\[5pt]
&\text{next-to-last term}=\sin\mu a-\sin(\mu-4)a\\[5pt]
&\text{etc.}
\end{aligned}
\]
\Needspace{44\baselineskip}
It follows that the coefficient of $A$ in the formula of Article 16 for $T$ becomes
\[
\begin{aligned}
&\frac1{\mu\sin\mu a}\{\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{etc.}+2\sin a\sin(\mu-1)t\}
\end{aligned}
\]
Exactly similar expressions result for the coefficients of $B,C,D$ etc., merely changing $a$ into $b,c,d$ etc. Thus, on setting
\[
\begin{aligned}
&\varepsilon=\frac1\mu(A+B+C+D+\text{etc.})\\[5pt]
&\varepsilon^{\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-1)a+B\sin(\mu-1)b\\[5pt]
&\qquad{}+C\sin(\mu-1)c+D\sin(\mu-1)d+\text{etc.}\}\\[5pt]
&\varepsilon^{\prime\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-2)a+B\sin(\mu-2)b\\[5pt]
&\qquad{}+C\sin(\mu-2)c+D\sin(\mu-2)d+\text{etc.}\}\\[5pt]
&\varepsilon^{\prime\prime\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-3)a+B\sin(\mu-3)b\\[5pt]
&\qquad{}+C\sin(\mu-3)c+D\sin(\mu-3)d+\text{etc.}\}\\[5pt]
&\text{etc.}\\[5pt]
&\varepsilon^{n}=\frac2{\mu\sin\mu a}(A\sin a+B\sin b\\[5pt]
&\qquad{}+C\sin c+D\sin d+\text{etc.})
\end{aligned}
\]
there will be
\[
\begin{aligned}
&T=\varepsilon+\varepsilon^{\prime}\cos t+\varepsilon^{\prime\prime}\cos2t+\varepsilon^{\prime\prime\prime}\cos3t+\text{etc.}\\[5pt]
&\qquad{}+\varepsilon^{n}\cos nt
\end{aligned}
\]
Since this formula must hold generally for any value of $t$, it will necessarily become identical with $X$ on changing $t$ into $x$, and therefore the coefficients $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. will be equal respectively to $\alpha^{\prime},\alpha^{\prime},\alpha^{\prime\prime}$ etc.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\begingroup
\Needspace{45\baselineskip}
\InterpolationArticle{31}
Since the rules explained above provide a function $X^{\prime}$ of the form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+.\,.\,.+\gamma^{m}\cos mx\\[5pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+.\,.\,.\,.+\delta^{m}\sin mx
\end{aligned}
\]
satisfying all $\mu$ given values, and in which $m=\frac12\mu-\frac12$ or $\frac12\mu$ according as $\mu$ is odd or even, it is worthwhile to compare this function with the function just found
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos x+\varepsilon^{\prime\prime}\cos2x+\varepsilon^{\prime\prime\prime}\cos3x+.\,.\,.\\[5pt]
&\qquad{}+\varepsilon^{\mu-1}\cos(\mu-1)x
\end{aligned}
\]
\endgroup
\SourceLeaf{322}
which we shall denote by $X^{\prime\prime}$. Comparing the values of the coefficients
$\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ etc. given in Articles 20, 22 with the values of the coefficients
$\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. just found gives
\[
\begin{aligned}
&\varepsilon=\gamma\\[5pt]
&\varepsilon^{\prime}=\gamma^{\prime}-\delta^{\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-1}=\delta^{\prime}\operatorname{cosec}\mu a\\[5pt]
&\varepsilon^{\prime\prime}=\gamma^{\prime\prime}-\delta^{\prime\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-2}=\delta^{\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\varepsilon^{\prime\prime\prime}=\gamma^{\prime\prime\prime}-\delta^{\prime\prime\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-3}=\delta^{\prime\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\text{etc., as far as}\\[5pt]
&\left(\tfrac12\right)\varepsilon^m=\gamma^m-\delta^m\operatorname{cotang}\mu a,
\\[5pt]
&\left(\tfrac12\right)\varepsilon^{\mu-m}=\delta^m\operatorname{cosec}\mu a
\end{aligned}
\]
\Needspace{20\baselineskip}
The factor $\tfrac12$ placed before $\varepsilon^m$ and $\varepsilon^{\mu-m}$ applies only when $\mu$ is even and must be omitted when $\mu$ is odd. In this way, in the latter case, where $\mu-m=m+1$, all $\mu$ coefficients $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. are evidently determined by $\gamma,\gamma^{\prime},\delta^{\prime}$ etc.; in the former, however, where $m=\mu-m$, for the coefficient $\varepsilon^{\frac12\mu}$ we have the two values $2\gamma^{\frac12\mu}-2\delta^{\frac12\mu}\cot\mu a$, $2\delta^{\frac12\mu}\operatorname{cosec}\mu a$, whose equality is easily seen from the equation $\gamma^{\frac12\mu}\sin\tfrac12\mu a=\delta^{\frac12\mu}\cos\tfrac12\mu a$, and in place of which we can therefore also adopt this value: $\gamma^{\frac12\mu}-\delta^{\frac12\mu}\operatorname{cotg}\mu a+\delta^{\frac12\mu}\operatorname{cosec}\mu a$.

\Needspace{25\baselineskip}
It is easily deduced from this that, in both cases,
\[
\begin{aligned}
&X^{\prime\prime}-(X^{\prime}-\delta^{\prime}\sin x-\delta^{\prime\prime}\sin2x-\delta^m\sin3x-\text{etc.}-\delta^m\sin mx)\\[5pt]
&=-\operatorname{cotg}\mu a(\delta^{\prime}\cos x+\delta^{\prime\prime}\cos2x+\delta^{\prime\prime\prime}\cos3x+\mathinner{.\,.\,.}+\delta^m\cos mx)\\[5pt]
&\quad+\operatorname{cosec}\mu a(\delta^{\prime}\cos(\mu-1)x+\delta^{\prime\prime}\cos(\mu-2)x+\mathinner{.\,.\,.}+\delta^m\cos(\mu-m)x)
\end{aligned}
\]
It follows that $X^{\prime\prime}$ is obtained from $X^{\prime}$ by substituting for each term $\delta^\lambda\sin\lambda x$
\[
\begin{aligned}
&-\operatorname{cotg}\mu a\,\delta^\lambda\cos\lambda x+\operatorname{cosec}\mu a\,\delta^\lambda\cos(\mu-\lambda)x
\end{aligned}
\]
or
\[
\begin{aligned}
&\frac{-\delta^\lambda\cos\mu a\cos\lambda x+\delta^\lambda\cos(\mu-\lambda)x}{\sin\mu a}
\end{aligned}
\]
We leave to the readers the comparison of this rule with what was explained in Article 24.

\Needspace{28\baselineskip}
\InterpolationArticle{32}
If the function $X$ does not stop at $\cos nx$ but continues further, the following terms being expressed by $\alpha^\mu\cos\mu x+\alpha^{\mu+1}\cos(\mu+1)x+\text{etc.}$, we shall have
\SourceLeaf{323}
\[
\begin{aligned}
&\varepsilon=\alpha+\alpha^\mu\cos\mu a+\alpha^{2\mu}\cos2\mu a+\text{etc.}\\[5pt]
&\varepsilon^{\prime}=\frac{1}{\sin\mu a}\{\alpha^{\prime}\sin\mu a+\alpha^{\mu+1}\sin2\mu a+\alpha^{2\mu+1}\sin3\mu a+\text{etc.}\\[5pt]
&\qquad-\alpha^{2\mu-1}\sin\mu a-\alpha^{3\mu-1}\sin2\mu a-\alpha^{4\mu-1}\sin3\mu a-\text{etc.}\}\\[5pt]
&\varepsilon^{\prime\prime}=\frac{1}{\sin\mu a}\{\alpha^{\prime\prime}\sin\mu a+\alpha^{\mu+2}\sin2\mu a+\alpha^{2\mu+2}\sin3\mu+\text{etc.}\\[5pt]
&\qquad-\alpha^{2\mu-2}\sin\mu a-\alpha^{3\mu-2}\sin2\mu a-\alpha^{4\mu-2}\sin3\mu a-\text{etc.}\}\\[5pt]
&\text{etc.}\\[5pt]
&\varepsilon^{\rho-1}=\frac{1}{\sin\mu a}\{\alpha^{\mu-1}\sin\mu a+\alpha^{2\mu-1}\sin2\mu a+\alpha^{3\mu-1}\sin3\mu a+\text{etc.}\\[5pt]
&\qquad-\alpha^{\mu+1}\sin\mu a-\alpha^{2\mu+1}\sin2\mu a-\alpha^{3\mu+1}\sin3\mu a-\text{etc.}\}
\end{aligned}
\]
\Needspace{46\baselineskip}
From these formulas one can judge how far the difference of the coefficients $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ etc. from their true values $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. may be neglected. In this case, therefore, the function $X^{\prime\prime}$ will not be $X$ itself, although it agrees with it in satisfying all $\mu$ given values. All similar functions satisfying these values will, however, be contained in the form $X^{\prime\prime}+Y(\cos\mu x-\cos\mu a)$, where $Y$ denotes an undetermined function of the arc $x$ of the same form as $X$, namely free of sines. The function $X^{\prime\prime}$ will be the only one of the $\mu-1^{\mathrm{th}}$ order: every other similar function satisfying the given values will rise to a higher order. If such a function $X^{\prime\prime\prime}$ were known from elsewhere, all similar functions representing the given values would also be contained in the form $X^{\prime\prime\prime}+Y(\cos\mu x-\cos\mu a)$, and $Y$ could be determined so as to produce a function reduced to the $\mu-1^{\mathrm{th}}$ order, which will be $X^{\prime\prime}$ itself. The easiest method for this purpose seems to be first to derive from $X^{\prime\prime\prime}$ the function $X^{\prime}$ by Article 24, and from this $X^{\prime\prime}$ by Article 31. Thus, let any term in $X^{\prime\prime\prime}$ be $L\cos\lambda x$, and set $\lambda=k\mu+\lambda^{\prime}$, so that $\lambda^{\prime}<\mu$ and $k$ is an integer. Then, by Article 24, for that term there must be written in $X^{\prime}$
\[
\begin{aligned}
&L\cos k\mu a\cos\lambda^{\prime}x-L\sin k\mu a\sin\lambda^{\prime}x,
\\[5pt]
&\qquad\text{if }\lambda^{\prime}<\tfrac12\mu,\quad\text{but not }\lambda^{\prime}=0\\[5pt]
&L\cos(k+1)\mu a\cos(\mu-\lambda^{\prime})x+L\sin(k+1)\mu a\sin(\mu-\lambda^{\prime})x.
\\[5pt]
&\qquad\text{if }\lambda^{\prime}>\tfrac12\mu\\[5pt]
&L\cos\tfrac12\mu a\cos(k+\tfrac12)\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad{}+L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\sin\tfrac12\mu x,
\\[5pt]
&\qquad\text{if }\lambda^{\prime}=\tfrac12\mu
\end{aligned}
\]
\Needspace{38\baselineskip}
From this there results in $X^{\prime\prime}$, by the preceding article, in the first case
\[
\begin{aligned}
&L\cos k\mu a\cos\lambda^{\prime}x+L\sin k\mu a\operatorname{cotang}\mu a\cos\lambda^{\prime}x\\[5pt]
&\qquad{}-L\sin k\mu a\operatorname{cosec}\mu a\cos(\mu-\lambda^{\prime})x
\end{aligned}
\]
in the second case
\[
\begin{aligned}
&L\cos(k+1)\mu a\cos(\mu-\lambda^{\prime})x-L\sin(k+1)\mu a\operatorname{cotg}\mu a\cos(\mu-\lambda^{\prime})x\\[5pt]
&\qquad+L\sin(k+1)\mu a\operatorname{cosec}\mu a\cos\lambda^{\prime}x
\end{aligned}
\]
\SourceLeaf{324}
in the third case
\[
\begin{aligned}
&L\cos\tfrac12\mu a\cos(k+\tfrac12)\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad{}-L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\operatorname{cotg}\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad+L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\operatorname{cosec}\mu a\cos\tfrac12\mu x
\end{aligned}
\]
which expression in all three cases reduces to
\[
\begin{aligned}
&\frac{L\sin(k+1)\mu a\cos\lambda^{\prime}x-L\sin k\mu a\cos(\mu-\lambda^{\prime})x}{\sin\mu a}
\end{aligned}
\]
Whenever $\lambda^{\prime}=0$, however, we have in $X^{\prime}$ simply $L\cos k\mu a$, which term is retained unchanged in $X^{\prime\prime}$.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{28\baselineskip}
\InterpolationArticle{33}
Secondly, let $X$ be a function of the form
\[
\begin{aligned}
&\beta^{\prime}\sin x+\beta^{\prime\prime}\sin2x+\beta^{\prime\prime\prime}\sin3x+\text{etc.}+\beta^n\sin nx
\end{aligned}
\]
so that $\mu=n$ must hold. Here, by Article 30, the coefficient of $A$ in the second formula of Article 16 for $T$ becomes
\[
\begin{aligned}
&=\frac{1}{\mu\sin\mu a}\times\frac{\sin t}{\sin a}(\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{etc.}\\[5pt]
&\qquad+2\sin a\cos(\mu-1)t)\\[5pt]
&=\frac{1}{\mu\sin\mu a}(2\cos(\mu-1)a\sin t+2\cos(\mu-2)a\sin2t\\[5pt]
&\qquad{}+2\cos(\mu-3)a\sin3t+\text{etc.}\\[5pt]
&\qquad+2\cos a\sin(\mu-1)t+\sin\mu t)
\end{aligned}
\]
\Needspace{37\baselineskip}
Exactly similar expressions result for the coefficients of $B,C,D$ etc., merely changing the arc $a$ into $b,c,d$ etc. Thus, on setting
\[
\begin{aligned}
&\zeta^{\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-1)a+B\cos(\mu-1)b\\[5pt]
&\qquad{}+C\cos(\mu-1)c+D\cos(\mu-1)d+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-2)a+B\cos(\mu-2)b\\[5pt]
&\qquad{}+C\cos(\mu-2)c+D\cos(\mu-2)d+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-3)a+B\cos(\mu-3)b\\[5pt]
&\qquad{}+C\cos(\mu-3)c+D\cos(\mu-3)d+\text{etc.}\}\\[5pt]
&\text{etc.}\\[5pt]
&\zeta^{\mu-1}=\frac{2}{\mu\sin\mu a}\{A\cos a+B\cos b+C\cos c+D\cos d+\text{etc.}\}\\[5pt]
&\zeta^\mu=\frac{1}{\mu\sin\mu a}\{A+B+C+D+\text{etc.}\}
\end{aligned}
\]
there will be
\[
\begin{aligned}
&T=\zeta^{\prime}\sin t+\zeta^{\prime\prime}\sin2t+\zeta^{\prime\prime\prime}\sin3t+\text{etc.}+\zeta^\mu\sin\mu t
\end{aligned}
\]
Since this formula holds generally for any value of $t$, it will necessarily
\SourceLeaf{325}
be identical with $X$. On changing $t$ into $x$, the coefficients $\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}$ etc. will therefore be equal respectively to $\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}$ etc.

\Needspace{41\baselineskip}
\InterpolationArticle{34}
If, as in Article 31, all the given values have been satisfied by a function of this kind
\[
\begin{aligned}
&X^{\prime}={}\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\text{etc.}+\gamma^{m}\cos mx\\[5pt]
&+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\text{etc.}+\delta^{m}\sin mx
\end{aligned}
\]
with $m=\tfrac{1}{2}\mu-\tfrac{1}{2}$ or $=\tfrac{1}{2}\mu$ according as $\mu$ is odd or even, comparing this function with the following one
\[
\begin{aligned}
&X^{\prime\prime}=\zeta^{\prime}\sin x+\zeta^{\prime\prime}\sin 2x+\zeta^{\prime\prime\prime}\sin 3x+\text{etc.}+\zeta^{\mu}\sin\mu x
\end{aligned}
\]
which we obtained in the preceding article gives these equations:
\[
\begin{aligned}
&\zeta^{\mu}=\gamma\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime}=\delta^{\prime}+\gamma^{\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-1}=\gamma^{\prime}\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime\prime}=\delta^{\prime\prime}+\gamma^{\prime\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-2}=\gamma^{\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime\prime\prime}=\delta^{\prime\prime\prime}+\gamma^{\prime\prime\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-3}=\gamma^{\prime\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\text{etc., as far as}\\[5pt]
&(\tfrac{1}{2})\zeta^{m}=\delta^{m}+\gamma^{m}\operatorname{cotg}\mu a,\\[5pt]
&(\tfrac{1}{2})\zeta^{\mu-m}=\gamma^{m}\operatorname{cosec}\mu a
\end{aligned}
\]
\Needspace{40\baselineskip}
Here the factor $\tfrac{1}{2}$ placed before the coefficients $\zeta^{m},\zeta^{\mu-m}$ applies only to the case where $\mu$ is even; in the other case, where $\mu$ is odd, it must be omitted. Thus, in the latter case, where $\mu-m=m+1$, for each coefficient $\zeta^{\prime},\zeta^{\prime\prime}$ etc. we have one value in terms of $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ etc. and $\delta^{\prime},\delta^{\prime\prime}$ etc.; in the former, however, where $\mu-m=m$, for the coefficient $\zeta^{\frac{1}{2}\mu}$ there are two equal values, in place of which the value $\delta^{\frac{1}{2}\mu}+\gamma^{\frac{1}{2}\mu}\operatorname{cotg}\mu a+\gamma^{\frac{1}{2}\mu}\operatorname{cosec}\mu a$ can also be adopted. It follows that
\[
\begin{aligned}
&X^{\prime\prime}={}X^{\prime}-\gamma-\gamma^{\prime}\cos x-\gamma^{\prime\prime}\cos 2x-\text{etc.}-\gamma^{m}\cos mx\\[5pt]
&+\operatorname{cotg}\mu a(\gamma^{\prime}\sin x+\gamma^{\prime\prime}\sin 2x+\gamma^{\prime\prime\prime}\sin 3x+\text{etc.}+\gamma^{m}\sin mx)\\[5pt]
&+\operatorname{cosec}\mu a(\gamma\sin\mu x+\gamma^{\prime}\sin(\mu-1)x\\[5pt]
&\qquad{}+\gamma^{\prime\prime}\sin(\mu-2)x+\text{etc.}+\gamma^{\mu-m}\sin(\mu-m)x).
\end{aligned}
\]
Hence, from $X^{\prime}$ there is produced $X^{\prime\prime}$ by writing, for $\gamma$, $\gamma\operatorname{cosec}\mu a\sin\mu x=\frac{\gamma\sin\mu x}{\sin\mu a}$ and, for each term $\gamma^{\lambda}\cos\lambda x$,
\SourceLeaf{326}
\[
\begin{aligned}
&\gamma^{\lambda}\operatorname{cotg}\mu a\sin\lambda x\\[5pt]
&\qquad{}+\gamma^{\lambda}\operatorname{cosec}\mu a\sin(\mu-\lambda)x
\\[5pt]
&\text{or}\quad
\frac{\gamma^{\lambda}\cos\mu a\sin\lambda x+\gamma^{\lambda}\sin(\mu-\lambda)x}{\sin\mu a}
\end{aligned}
\]
Let the readers themselves compare this rule with what we presented in Article 24.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{32\baselineskip}
\InterpolationArticle{35}
If the function $X$ does not stop at $\sin nx$, but continues further, with the following terms expressed by $\delta^{\mu+1}\sin(\mu+1)x+\delta^{\mu+2}\sin(\mu+2)x$ etc., we shall have:
\[
\begin{aligned}
&\zeta^{\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime}\sin\mu a+\delta^{\mu+1}\sin 2\mu a+\delta^{2\mu+1}\sin 3\mu a+\text{etc.}\\[5pt]
&\qquad+\delta^{2\mu-1}\sin\mu a+\delta^{3\mu-1}\sin 2\mu a+\delta^{4\mu-1}\sin 3\mu a+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime\prime}\sin\mu a+\delta^{\mu+2}\sin 2\mu a+\delta^{2\mu+2}\sin 3\mu a+\text{etc.}\\[5pt]
&\qquad+\delta^{2\mu-2}\sin\mu a+\delta^{3\mu-2}\sin 2\mu a+\delta^{4\mu-2}\sin 3\mu a+\text{etc.}\}\\[5pt]
&\zeta^{\prime\prime\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime\prime\prime}\sin\mu a+\delta^{\mu+3}\sin 2\mu a+\delta^{2\mu+3}\sin 3\mu a+\text{etc.}\\[5pt]
&\qquad+\delta^{2\mu-3}\sin\mu a+\delta^{3\mu-3}\sin 2\mu a+\delta^{4\mu-3}\sin 3\mu a+\text{etc.}\}
\end{aligned}
\]
etc. For the last coefficient, however,
\[
\begin{aligned}
&\zeta^{\mu}=\frac{1}{\sin\mu a}(\delta^{\mu}\sin\mu a+\delta^{2\mu}\sin 2\mu a+\delta^{3\mu}\sin 3\mu a+\text{etc.})
\end{aligned}
\]
\Needspace{40\baselineskip}
These formulas show how far the difference between $X$ and $X^{\prime\prime}$ may be neglected. This latter formula will be the simplest among all similar ones that satisfy the $\mu$ proposed values; all these, however, will be contained in the formula $X^{\prime\prime}+Y\sin x(\cos\mu x-\cos\mu a)$, where $Y$ denotes, as in Article 32, an undetermined function of the arc $x$ free of sines. And generally, if $X^{\prime\prime\prime}$ is any function of the same form as $X$, i.e. containing only sines, that satisfies the $\mu$ given values, the formula $X^{\prime\prime\prime}+Y\sin x(\cos\mu x-\cos\mu a)$ will contain all functions of this kind; if $Y$ is suitably determined, it can be reduced to the $\mu^{\mathrm{th}}$ order, and in this way the function $X^{\prime\prime}$ itself must necessarily result. In precisely the same way as in Article 32, the following general rule is obtained for this purpose: for any term in $X^{\prime\prime\prime}$ of the form $L\sin\lambda x$, where $\lambda$ is greater than $\mu$, one must substitute in $X^{\prime\prime}$, setting $\lambda=k\mu+\lambda^{\prime}$ so that $k\mu$ is the multiple of $\mu$ immediately below $\lambda$, and thus $\lambda^{\prime}$ lies between the limits $1$ and $\mu$ inclusive, the terms
\[
\begin{aligned}
&L\frac{\sin(k+1)\mu a}{\sin\mu a}\sin\lambda^{\prime}x+L\frac{\sin k\mu a}{\sin\mu a}\sin(\mu-\lambda^{\prime})x
\end{aligned}
\]
which, whenever $\lambda^{\prime}=\mu$, reduce to the single term $L\frac{\sin\lambda a}{\sin\mu a}\sin\mu x$.
\SourceLeaf{327}
\Needspace{25\baselineskip}
\InterpolationArticle{36}
The transformations presented in the preceding article and in Article 32 can be derived more neatly from a certain general theorem; since it is also quite elegant in itself, we shall briefly touch on it here as well.

\textsc{Theorem.} \textit{Let $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ denote any integers. Let $\mu$ denote an integer that divides the differences between them, $\lambda^{\prime}-\lambda,\lambda^{\prime\prime}-\lambda^{\prime},\lambda-\lambda^{\prime\prime}$ (e.g. unity), $x$ an undetermined arc, and $a$ a fixed arc: the functions}
\[
\begin{aligned}
&P=\sin(\lambda^{\prime}-\lambda^{\prime\prime})a\cos\lambda x+\sin(\lambda^{\prime\prime}-\lambda)a\cos\lambda^{\prime}x+\sin(\lambda-\lambda^{\prime})a\cos\lambda^{\prime\prime}x\\[5pt]
&Q=\sin(\lambda^{\prime}-\lambda^{\prime\prime})a\sin\lambda x+\sin(\lambda^{\prime\prime}-\lambda)a\sin\lambda^{\prime}x+\sin(\lambda-\lambda^{\prime})a\cos\lambda^{\prime\prime}x
\end{aligned}
\]
\textit{will be divisible by} $\cos\mu x-\cos\mu a$\textit{.}

\Needspace{29\baselineskip}
\textit{Proof.} When $\lambda$ is divisible by $\mu$, and thus $\lambda^{\prime},\lambda^{\prime\prime}$ will also be divisible by $\mu$, it is easily confirmed that the value of $P,Q$, on substituting $x=a$, is identically $=0$; hence $P$ will not be changed by the following substitutions:
\[
\begin{array}{lll}
\cos\lambda x&\text{is replaced by}&\cos\lambda x-\cos\lambda a\\
\cos\lambda^{\prime}x&&\cos\lambda^{\prime}x-\cos\lambda^{\prime}a\\
\cos\lambda^{\prime\prime}x&&\cos\lambda^{\prime\prime}x-\cos\lambda^{\prime\prime}a
\end{array}
\]
nor will $Q$ by the substitutions:
\[
\begin{array}{lll}
\sin\lambda x&\text{is replaced by}&\displaystyle\sin\lambda x-\frac{\sin\lambda a\sin\mu x}{\sin\mu a}\\[6pt]
\sin\lambda^{\prime}x&&\displaystyle\sin\lambda^{\prime}x-\frac{\sin\lambda^{\prime}a\sin\mu x}{\sin\mu a}\\[6pt]
\sin\lambda^{\prime\prime}x&&\displaystyle\sin\lambda^{\prime\prime}x-\frac{\sin\lambda^{\prime\prime}a\sin\mu x}{\sin\mu a}
\end{array}
\]
\Needspace{32\baselineskip}
But these six expressions are divisible by $\cos\mu x-\cos\mu a$; it suffices to show this for the first and fourth for a positive value of $\lambda$. Indeed, it is easily confirmed by multiplication that
\[
\begin{aligned}
&\sin\mu a(\cos\lambda x-\cos\lambda a)\\[5pt]
&=(\cos\mu x-\cos\mu a)\{2\sin\mu a\cos(\lambda-\mu)x+2\sin 2\mu a\cos(\lambda-2\mu)x\\[5pt]
&\quad \qquad+2\sin 3\mu a\cos(\lambda-3\mu)x+\text{etc.}+2\sin(\lambda-\mu)a\cos\mu x+\sin\lambda a\}
\end{aligned}
\]
\[
\begin{aligned}
&\sin\mu a\sin\lambda x-\sin\lambda a\sin\mu x\\[5pt]
&=(\cos\mu x-\cos\mu a)\{2\sin\mu a\sin(\lambda-\mu)x+2\sin 2\mu a\sin(\lambda-2\mu)x\\[5pt]
&\quad \qquad+2\sin 3\mu a\sin(\lambda-3\mu)x+\text{etc.}+2\sin(\lambda-\mu)a\sin\mu x\}
\end{aligned}
\]
The case where $\lambda$ is negative reduces of itself to this one. Hence it is clear that the functions
\SourceLeaf{328}
$P$, $Q$ are composed of parts divisible by $\cos\mu x-\cos\mu a$, and are therefore themselves also divisible by this divisor.

\Needspace{34\baselineskip}
II. When $\lambda$ is not divisible by $\mu$, let $l$ be an arbitrary integer divisible by $\mu$, and set $\lambda=l+\theta$, $\lambda^{\prime}=l^{\prime}+\theta$, $\lambda^{\prime\prime}=l^{\prime\prime}+\theta$; then $l^{\prime}$, $l^{\prime\prime}$ will also be divisible by $\mu$. Now it is clear that, on setting
\[
\begin{aligned}
&\sin(l^{\prime}-l^{\prime\prime})a\cos lx+\sin(l^{\prime\prime}-l)a\cos l^{\prime}x+\sin(l-l^{\prime})a\cos l^{\prime\prime}x=P^{\prime}\\[5pt]
&\sin(l^{\prime}-l^{\prime\prime})a\sin lx+\sin(l^{\prime\prime}-l)a\sin l^{\prime}x+\sin(l-l^{\prime})a\sin l^{\prime\prime}x=Q^{\prime}
\end{aligned}
\]
there results
\[
\begin{aligned}
&P=P^{\prime}\cos\theta x-\theta^{\prime}\sin\theta x,\quad Q=P^{\prime}\sin\theta x+Q^{\prime}\cos\theta x,
\end{aligned}
\]
and that the functions $P^{\prime}$, $Q^{\prime}$, since they belong to the first case already completed, are divisible by $\cos\mu x-\cos\mu a$: hence evidently $P$ and $Q$ will also be divisible by $\cos\mu x-\cos\mu a$. Q.~E.~D. However, the proof of the first case has been carried out in such a way that it cannot be applied without some explanations whenever $\sin\mu a=0$; but then $P=0$, $Q=0$, so that no proof at all is needed.

\Needspace{24\baselineskip}
Thus, if $\lambda-\lambda^{\prime}=k\mu$, $\lambda-\lambda^{\prime\prime}=(k+1)\mu$ are set, it is clear that the following are divisible by $\cos\mu x-\cos\mu a$:
\[
\begin{aligned}
&\sin\mu a\cos\lambda x-\sin(k+1)\mu a\cos\lambda^{\prime}x+\sin k\mu a\cos(\lambda^{\prime}-\mu)x\\[5pt]
&\sin\mu a\sin\lambda x-\sin(k+1)\mu a\sin\lambda^{\prime}x+\sin k\mu a\sin(\lambda^{\prime}-\mu)x
\end{aligned}
\]
and hence also
\[
\begin{aligned}
&\displaystyle\cos\lambda x-\frac{\sin(k+1)\mu a\cos\lambda^{\prime}x-\sin k\mu a\cos(\mu-\lambda^{\prime})x}{\sin\mu a}\\[5pt]
&\displaystyle\sin\lambda x-\frac{\sin(k+1)\mu a\sin\lambda^{\prime}x+\sin k\mu a\sin(\mu-\lambda^{\prime})x}{\sin\mu a}
\end{aligned}
\]
From this the reason for the substitutions in Articles 32, 35 becomes clear at once: for the quotient from the latter division will consist only of sines, and hence will evidently again be divisible by $\sin x$.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{42\baselineskip}
\InterpolationArticle{37}

In Articles 30---36 we assumed that $\sin\mu a$ was not $=0$: it therefore remains to take up the same investigations for the case where $\sin\mu a=0$. Here we shall at once suppose that $a=0$ or $a=\frac{180^{\mathord{0}}}{\mu}$.
\SourceLeaf{329}
\par First let $X$ be a function of the form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{etc.}+\gamma^n\cos nx
\end{aligned}
\]
so that the number of unknown coefficients is $=1+n$. We already know that, among all the proposed values of the function $X$, those corresponding to a value of the argument greater than $180^{\mathord{0}}$ must be rejected: thus four cases must be distinguished here:

1) When $\mu$ is even and $a=0$, then $180^{\mathord{0}}$ will be the $\frac12\mu+1^{\mathrm{th}}$ value of $x$; hence, since the following ones must be rejected, $\frac12\mu+1$ values remain. Thus $n=\frac12\mu$ must hold.

2) Let $\mu$ be even and $a=\frac{180^{\mathord{0}}}{\mu}$. The $\frac12\mu^{\mathrm{th}}$ value of $x$ will be $180^{\mathord{0}}-\frac{180^{\mathord{0}}}{\mu}$; the following ones, which become greater than $180^{\mathord{0}}$, must be rejected. Thus $n=\frac12\mu-1$ must hold.

3) When $\mu$ is odd and $a=0$, for the value there results $\frac12\mu+\frac12^{\mathrm{th}}=180^{\mathord{0}}-\frac{180^{\mathord{0}}}{\mu}$, and

4) When $\mu$ is odd and $a=\frac{180^{\mathord{0}}}{\mu}$, for the value there results $\frac12\mu+\frac12^{\mathrm{th}}=180^{\mathord{0}}$: the following ones must be rejected in both cases, so that $n=\frac12\mu-\frac12$.

\Needspace{32\baselineskip}
Now, since the method used in the preceding articles could not be applied without some complications to the present case, where part of the given values would first have to be cut off from the complete period, we prefer the following method.

If, by the rules of Articles 20, 22, a function of the form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{etc.}+\gamma^m\cos mx\\[5pt]
&{}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\mathrm{etc.}+\delta^m\sin mx
\end{aligned}
\]
is sought that satisfies all the $\mu$ given values, and in which $m=\frac12\mu-\frac12$ or $=\frac12\mu$ according as $\mu$ is odd or even, the coefficients $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ etc. will of themselves become $=0$. For it is readily clear that, in an expression such as
\[
\begin{aligned}
&A\sin\lambda a+B\sin\lambda b+C\sin\lambda c+D\sin\lambda d+\mathrm{etc.}
\end{aligned}
\]
either the first part becomes $=0$, the last $=-B\sin\lambda b$, the next to last $=-C\sin\lambda c$, the one before that $=-D\sin\lambda d$ etc., namely when $a=0$; or the last becomes $=-A\sin\lambda a$, the next to last $=-B\sin\lambda b$, the one before that $=-C\sin\lambda c$ etc., when $a=\frac{180^{\mathord{0}}}{\mu}$, since for values of $x$ of which one is the complement of the other to $360^{\mathord{0}}$, the values of the function $X$ are equal. \Needspace{44\baselineskip}
Hence the function
\[
\begin{aligned}
&X^{\prime}=\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{etc,}+\gamma^m\cos mx
\end{aligned}
\]
\SourceLeaf{330}
in which the coefficients $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ etc. are determined by the formulas
\[
\begin{aligned}
&\gamma = \frac{1}{\mu}(A+B+C+D+\mathrm{etc.})\\[5pt]
&\gamma^{\prime} = \frac{2}{\mu}(A\cos a+B\cos b+C\cos c+D\cos d+\mathrm{etc.})\\[5pt]
&\gamma^{\prime\prime} = \frac{2}{\mu}(A\cos 2a+B\cos 2b+C\cos 2c+D\cos 2d+\mathrm{etc.})
\end{aligned}
\]
etc., but the last, when $\mu$ is even and thus $m=\frac12\mu$, by this one
\[
\begin{aligned}
&\gamma^m=\frac{1}{\mu}(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathrm{etc.})
\end{aligned}
\]
will necessarily be identical with the function $X$, provided that the latter is not of a higher degree than we defined above. For in cases $3$ and $4$, $X$ is of the $\frac12\mu-\frac12{}^{\mathrm{th}}$ order, i.e. the same as $X^{\prime}$, and therefore, by Article 24, identical with $X^{\prime}$. In the first case $X$ is of the same order as $X^{\prime}$, and in the second of no higher order; hence in both cases all terms at least up to the $\frac12\mu-1^{\mathrm{th}}$ order will agree in the two functions (Article 24). That the terms of the $\frac12\mu^{\mathrm{th}}$ order must also agree in these functions follows, by the same Article 24, from the fact that in $X$ the conditional equation $K\sin ma=L\cos ma$ holds; namely, $L=0$, and in the first case $\sin ma=0$, while in the second, where $X$ rises only to the order $\frac12\mu-1$, $K=0$. In the second case, moreover, $X^{\prime}$ seems to be of a higher order than $X$; but in this case the term of the $\frac12\mu^{\mathrm{th}}$ order in $X^{\prime}$ also vanishes, since
\[
\begin{aligned}
&\gamma^{\frac12\mu}=\frac{1}{\mu}(A\cos 90^{{\mathord{0}}}+B\cos 270^{{\mathord{0}}}+C\cos 450^{{\mathord{0}}}+D\cos 630^{{\mathord{0}}}+\mathrm{etc.})=0
\end{aligned}
\]
so that in this case too $X^{\prime}$ is in fact of the $m-1^{\mathrm{th}}$ order, or the $\frac12\mu-1^{\mathrm{th}}$.

\Needspace{46\baselineskip}
\InterpolationArticle{38}

If the function $X$ does not stop at the term $\cos nx$, but continues further, denoting the following terms by $\alpha^{n+1}\cos(n+1)x+\alpha^{n+2}\cos(n+2)x+\mathrm{etc.}$, there will be, by Articles 21, 23,
\[
\begin{aligned}
&\gamma = \alpha\pm\alpha^{\mu}+\alpha^{2\mu}\pm\mathrm{etc.}\\[5pt]
&\gamma^{\prime} = \alpha^{\prime}\pm\alpha^{\mu-1}\pm\alpha^{\mu+1}+\alpha^{2\mu-1}+\alpha^{2\mu+1}\pm\mathrm{etc.}\\[5pt]
&\gamma^{\prime\prime} = \alpha^{\prime\prime}\pm\alpha^{\mu-2}\pm\alpha^{\mu+2}+\alpha^{2\mu-2}+\alpha^{2\mu+2}\pm\mathrm{etc.}\\[5pt]
&\gamma^{\prime\prime\prime} = \alpha^{\prime\prime\prime}\pm\alpha^{\mu-3}\pm\alpha^{\mu+3}+\alpha^{2\mu-3}+\alpha^{2\mu+3}\pm\mathrm{etc.}
\end{aligned}
\]
and so on as far as the last coefficient $\gamma^m$ when $\mu$ is odd, or the next to last $\gamma^{m-1}$ when $\mu$ is even; the lower sign applies here whenever $a=\frac{180^{{\mathord{0}}}}{\mu}$, and thus
\SourceLeaf{331}
in cases $2$ and $4$, the upper in cases $1$ and $2$; finally, for the last coefficient in the first case there will be
\[
\begin{aligned}
&\gamma^m=\alpha^m+\alpha^{3m}+\alpha^{5m}+\mathrm{etc.}
\end{aligned}
\]
but in the second case $\gamma^m=0$. These equations show how far it may be permissible to neglect the difference between the functions $X$ and $X^{\prime}$. This latter function will be the simplest among all those that satisfy the $\mu$ proposed values; all these will be contained in the form $X^{\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$, which in cases $1$ and $3$ reduces to $X^{\prime}+Y\sin\frac12\mu x$, but in cases $2$ and $4$ to $X^{\prime}+Y\cos\frac12\mu x$. Evidently, however, if this expression is to be of the same form as $X$, i.e. free of sines, $Y$ must be
\[
\begin{aligned}
&\text{in the first case of the form} \quad  g\sin x+g^{\prime}\sin 2x+g^{\prime\prime}\sin 3x+\mathrm{etc.}\\[5pt]
&\text{in the second case of the form} \quad  g+g^{\prime}\cos x+g^{\prime\prime}\cos 2x+\mathrm{etc.}\\[5pt]
&\text{in the third case of the form} \quad  g\sin\frac12 x+g^{\prime}\sin\frac32 x+g^{\prime\prime}\sin\frac52 x+\mathrm{etc.}\\[5pt]
&\text{in the fourth case of the form} \quad  g\cos\frac12 x+g^{\prime}\cos\frac32 x+g^{\prime\prime}\cos\frac52 x+\mathrm{etc.}
\end{aligned}
\]
\Needspace{32\baselineskip}
And more generally, if $X^{\prime\prime}$ denotes any function similar to $X$ that satisfies the $\mu$ proposed values, all forms of this kind will be contained in the formula $X^{\prime\prime}+Y\sin\frac12\mu x$ or $X^{\prime\prime}+Y\cos\frac12\mu x$, where $Y$ denotes an undetermined function of the form that we have just presented. This can be carried out so that the function results reduced to the order $\frac12\mu$, $\frac12\mu-1$, $\frac12\mu-\frac12$, $\frac12\mu-\frac12$, and will evidently be identical with $X^{\prime}$. The general rule for reducing such a function $X^{\prime\prime}$ to $X^{\prime}$ is easily derived from Article 24. For any term $L\cos\lambda x$ in $X^{\prime\prime}$ one must substitute in $X^{\prime}$, setting $\lambda=k\mu\pm\lambda^{\prime}$ so that $\lambda^{\prime}$ is not greater than $\frac12\mu$, the term $\pm L\cos\lambda^{\prime}x$, where the lower sign must be taken whenever both $a=\frac{180^{{\mathord{0}}}}{\mu}$ and $k$ is even, and the upper in the remaining cases; finally, whenever in the second case, i.e. for $a=\frac{180^{{\mathord{0}}}}{\mu}$ and an even value of $\mu$, $\lambda^{\prime}=\frac12\mu$ results, one must at once put, for $L\cos\lambda x$, $0$ in $X^{\prime}$, or neglect that term entirely.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{34\baselineskip}
\InterpolationArticle{39}

Secondly, if the function $X$ is of the form
\[
\begin{aligned}
&\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\mathrm{etc.}+\beta^n\sin nx
\end{aligned}
\]
and thus the number of unknown coefficients is $=n$, the number of given values,
\SourceLeaf{332}
after subtracting the superfluous ones, must likewise be $=n$, so that they suffice for a complete determination of the coefficients. Now, since in this case those values of the function $X$ that correspond to a value of $x$ greater than $180^{0}$, as well as to the values $0$ and $180^{0}$, must be rejected as superfluous, we shall have, for the four cases distinguished above:
\[
\begin{array}{rllcl}
1.&\text{when }\mu\text{ is even},&a=0,&\text{there will be}&n=\frac12\mu-1\\
2.&\text{when }\mu\text{ is even},&a=\frac{180^{0}}{\mu},&\text{there will be}&n=\frac12\mu\\
3.&\text{when }\mu\text{ is odd},&a=0.&\text{there will be}&n=\frac12\mu-\frac12\\
4.&\text{when }\mu\text{ is odd},&a=\frac{180^{0}}{\mu},&\text{there will be}&n=\frac12\mu-\frac12
\end{array}
\]
\Needspace{31\baselineskip}
Now, in precisely the same way as in Article 37, in the function
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\text{etc.}+\gamma^m\cos mx\\[6pt]
&{}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\text{etc.}+\delta^m\sin mx
\end{aligned}
\]
obtained according to Articles 20, 22, which satisfies all the $\mu$ values and in which $m$ is either $=\frac12\mu-\frac12$ or $=\frac12\mu$, the coefficients $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ etc. will vanish of themselves. For in the series $A,B,C,D$ etc. the last terms, taken in reverse order, become in the present case either $=-B,-C,-D$ etc. or $=-A,-B,-C$ etc., according as $a=0$ or $=\frac{180^{0}}{\mu}$, and moreover in the former case $A=0$; hence evidently
\[
\begin{aligned}
&A\cos\lambda a+B\cos\lambda b+C\cos\lambda c+D\cos\lambda d+\text{etc.}
\end{aligned}
\]
for any value of $x$ will be $=0$. \Needspace{42\baselineskip}
Hence the function $X^{\prime}=$
\[
\begin{aligned}
&\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\delta^{\prime\prime\prime}\sin 3x+\text{etc.}+\delta^m\sin mx
\end{aligned}
\]
in which the coefficients $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ etc. are determined by the equations
\[
\begin{aligned}
&\delta^{\prime}=\frac2\mu(A\sin a+B\sin b+C\sin c+D\sin d+\text{etc.})\\[6pt]
&\delta^{\prime\prime}=\frac2\mu(A\sin 2a+B\sin 2b+C\sin 2c+D\sin 2d+\text{etc.})\\[6pt]
&\delta^{\prime\prime\prime}=\frac2\mu(A\sin 3a+B\sin 3b+C\sin 3c+D\sin 3d+\text{etc.})
\end{aligned}
\]
etc., but the last, when $\mu$ is even, and thus $m=\frac12\mu$, by this one
\[
\begin{aligned}
&\delta^m=\frac1\mu(A\sin ma+B\sin mb+C\sin mc+D\sin md+\text{etc.})
\end{aligned}
\]
will necessarily be identical with $X$, which is easily proved in the same way as in Article 37. Moreover, the function $X^{\prime}$ in the first case, where $a=0$ and $\mu$ is even, actually rises only to the or\SourceLeaf{333}%
der $\frac12\mu-1$, since
\[
\begin{aligned}
&\delta^m=\frac1\mu(A\sin 0+B\sin 180^{0}+C\sin 360^{0}+D\sin 540^{0}+\text{etc.})\\[6pt]
&=0
\end{aligned}
\]
\Needspace{43\baselineskip}
\InterpolationArticle{40}
If the function $X$ is not of the $n^{\mathrm{th}}$ order, as we assumed, but continues further, the following equations will show how the difference between $X^{\prime}$ and $X$ depends on the following coefficients (see Articles 21, 23):
\[
\begin{aligned}
&\delta^{\prime}=\varbeta^{\prime}\mp\varbeta^{\mu-1}\pm\varbeta^{\mu+1}-\varbeta^{2\mu-1}+\varbeta^{2\mu+1}\mp\text{etc.}\\[6pt]
&\delta^{\prime\prime}=\varbeta^{\prime\prime}\mp\varbeta^{\mu-2}\pm\varbeta^{\mu+2}-\varbeta^{2\mu-2}+\varbeta^{2\mu+2}\mp\text{etc.}\\[6pt]
&\delta^{\prime\prime\prime}=\varbeta^{\prime\prime\prime}\mp\varbeta^{\mu-3}\pm\varbeta^{\mu+3}-\varbeta^{2\mu-3}+\varbeta^{2\mu+3}\mp\text{etc.}
\end{aligned}
\]
and so on as far as the last coefficient $\delta^m$ or the next to last $\delta^{m-1}$, according as $\mu$ is odd or even; the upper signs apply here when $a=0$, the lower when $a=\frac{180^{0}}{\mu}$: finally, for the last coefficient there is, in case (1), $\delta^m=0$, but in case (2)
$\delta^m=\varbeta^m-\varbeta^{3m}+\varbeta^{5m}-\varbeta^{7m}+\text{etc.}$
All periodic functions that satisfy the $\mu$ proposed values, and among which $X^{\prime}$ is the simplest, will be contained in the form $X^{\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$, or more generally in the form $X^{\prime\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$, where $X^{\prime\prime}$ denotes any such function; this formula reduces, for cases 1 and 3, to $X^{\prime\prime}+Y\sin\frac12\mu x$, but for cases 2 and 4 to $X^{\prime\prime}+Y\cos\frac12\mu x$. However, $Y$, since we consider no functions other than those similar to $X$, i.e. composed only of sines, must necessarily be:
\[
\begin{array}{ll}
\text{in case 1 of the form}&g+g^{\prime}\cos x+g^{\prime\prime}\cos 2x+\text{etc.}\\
\text{in case 2 of the form}&g\sin x+g^{\prime}\sin 2x+g^{\prime\prime}\sin 3x+\text{etc.}\\
\text{in case 3 of the form}&g\cos\frac12x+g^{\prime}\cos\frac32x+g^{\prime\prime}\cos\frac52x+\text{etc.}\\
\text{in case 4 of the form}&g\sin\frac12x+g^{\prime}\sin\frac32x+g^{\prime\prime}\sin\frac52x+\text{etc.}
\end{array}
\]
\Needspace{23\baselineskip}
Here it will be possible to determine the function $Y$ so that a function results reduced to the order $\frac12\mu-1$, $\frac12\mu$, $\frac12\mu-\frac12$, $\frac12\mu-\frac12$, which will necessarily be identical with $X^{\prime}$. For reducing the function $X^{\prime\prime}$ to $X^{\prime}$ the following general rule holds:

Let any term in $X^{\prime\prime}$ of the form $L\sin\lambda x=L\sin(k\mu\pm\lambda^{\prime})x$ be transformed either into $\pm L\sin\lambda^{\prime}x$ (whenever $a=0$ or $k$ is even), or into $\mp L\sin\lambda^{\prime}x$ (whenever neither $a=0$ nor $k$ is even, i.e. whenever both $a=\frac{180^{0}}{\mu}$ and $k$ is odd): finally, whenever in the
\SourceLeaf{334}
first case, i.e. for \(a=0\) and an even value of \(\mu\), \(\lambda^{\prime}=\frac12\mu\) results, let the term \(L\sin\lambda x\) be destroyed entirely.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{44\baselineskip}
\InterpolationArticle{41}

Since all the special cases considered in Articles 29---40 have been completely reduced to the general case in Articles 20---28, all the devices that shorten the calculation in this case, such as those we explained in Articles 25, 26, 27, will also be applicable to them. Hence there will be no need to dwell on this investigation, which the following example, belonging to Articles 39, 40, will bring to a close.

The equation of the center for the new planet \textit{Juno}, using the eccentricity \(0{,}254236\), has been calculated by the indirect method at steps of ten degrees, as follows

\[
\begin{array}{r|r|rrrcr}
\multicolumn{2}{c|}{}&
\multicolumn{5}{c}{\text{Equation of the center}=X}\\
\multicolumn{2}{r|}{\text{Mean anomaly}=x}&-&+&&&\\ \hline
0^{\mathord{0}}&360^{\mathord{0}}&0&&&&0\\
10&350&3^{\mathord{0}}&50^{\prime}&38^{\prime\prime}30&\cdot\ \cdot\ \cdot\ \cdot&13838^{\prime\prime}30\\
20&340&7&38&21{,}47&\cdot\ \cdot\ \cdot\ \cdot&27501{,}47\\
30&330&11&20&8{,}79&\cdot\ \cdot\ \cdot\ \cdot&40808{,}79\\
40&320&14&52&48{,}06&\cdot\ \cdot\ \cdot\ \cdot&53568{,}06\\
50&310&18&12&49{,}21&\cdot\ \cdot\ \cdot\ \cdot&65569{,}21\\
60&300&21&16&17{,}02&\cdot\ \cdot\ \cdot\ \cdot&76577{,}02\\
70&290&23&58&42{,}92&\cdot\ \cdot\ \cdot\ \cdot&86322{,}92\\
80&280&26&14&55{,}85&\cdot\ \cdot\ \cdot\ \cdot&94495{,}85\\
90&270&27&58&52{,}36&\cdot\ \cdot\ \cdot\ \cdot&100732{,}36\\
100&260&29&3&28{,}13&\cdot\ \cdot\ \cdot\ \cdot&104608{,}13\\
110&250&29&20&33{,}68&\cdot\ \cdot\ \cdot\ \cdot&105633{,}68\\
120&240&28&41&2{,}10&\cdot\ \cdot\ \cdot\ \cdot&103262{,}10\\
130&230&26&55&22{,}77&\cdot\ \cdot\ \cdot\ \cdot&96922{,}77\\
140&220&23&55&2{,}70&\cdot\ \cdot\ \cdot\ \cdot&86102{,}70\\
150&210&19&35&0{,}79&\cdot\ \cdot\ \cdot\ \cdot&70500{,}79\\
160&200&13&57&40{,}52&\cdot\ \cdot\ \cdot\ \cdot&50260{,}52\\
170&190&7&16&58{,}33&\cdot\ \cdot\ \cdot\ \cdot&26218{,}33\\
180&180&0&&&&0
\end{array}
\]

\Needspace{15\baselineskip}
We divide this period of \(36\) terms into six smaller ones of six terms each; the six values of the function \(X\) contained in each period will be represented by a formula of the form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\gamma^{\prime\prime\prime}\cos 3x\\[6pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\delta^{\prime\prime\prime}\sin 3x
\end{aligned}
\]
\SourceLeaf{335}
where we find the following values for the coefficients \(\gamma,\gamma^{\prime},\delta^{\prime}\) etc.:

\begin{landscape}\thispagestyle{empty}\begingroup\fontsize{9}{12}\selectfont\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\[
\begin{array}{l|r|r|r|r|r|r|r|r}
\text{Period}&y=6x&\gamma&\gamma^{\prime}&\gamma^{\prime\prime}&\gamma^{\prime\prime\prime}&\delta^{\prime}&\delta^{\prime\prime}&\delta^{\prime\prime\prime}\\ \hline
\text{first}&0^{\mathord{0}}&0&0&0&0&
-103830{,}165&
+15406{,}638&0\\
\text{second}&60&+56^{\prime\prime}205&-217^{\prime\prime}757&+761^{\prime\prime}671&-1528{,}825&-103937{,}346&+15841{,}387&-882{,}667\\
\text{third}&120&+56{,}115&-217{,}467&+760{,}805&-1527{,}397&-104151{,}314&+16709{,}402&-2645{,}530\\
\text{fourth}&180&0&0&0&0&-104258{,}100&+17142{,}684&-3525{,}740\\
\text{fifth}&240&-56{,}115&-217{,}467&-760{,}805&+1527{,}397&-104151{,}314&+16709{,}402&-2645{,}530\\
\text{sixth}&300&-56{,}205&-217{,}757&-761{,}671&+1528{,}825&-103937{,}346&+15841{,}387&-882{,}667
\end{array}
\]
\endgroup\end{landscape}

\Needspace{39\baselineskip}
The individual coefficients \(\gamma,\gamma^{\prime},\gamma^{\prime\prime},\gamma^{\prime\prime\prime},\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}\) will in turn be reduced to a form such as
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos 6x+\varepsilon^{\prime\prime}\cos 12x+\varepsilon^{\prime\prime\prime}\cos 18x\\[6pt]
&\quad+\zeta^{\prime}\sin 6x+\zeta^{\prime\prime}\sin 12x+\zeta^{\prime\prime\prime}\sin 18x
\end{aligned}
\]
but it is readily seen that, for the first four, \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime},\varepsilon^{\prime\prime\prime}\) must vanish; and for the last three, \(\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}\). In this way one obtains
\[
\begin{aligned}
&\gamma=+64^{\prime\prime}{,}848\sin 6x+0^{\prime\prime}{,}052\sin 12x\\[6pt]
&\gamma^{\prime}=-251^{\prime\prime}{,}277\sin 6x-0^{\prime\prime}{,}167\sin 12x\\[6pt]
&\gamma^{\prime\prime}=+879^{\prime\prime}{,}002\sin 6x+0^{\prime\prime}{,}500\sin 12x\\[6pt]
&\gamma^{\prime\prime\prime}=-1764^{\prime\prime}{,}511\sin 6x-0^{\prime\prime}{,}824\sin 12x\\[6pt]
&\delta^{\prime}=-104044^{\prime\prime}{,}264+213^{\prime\prime}{,}968\cos 6x+0^{\prime\prime}{,}132\cos 12x\\[6pt]
&\qquad{}+0^{\prime\prime}{,}000\cos 18x\\[6pt]
&\delta^{\prime\prime}=+16275^{\prime\prime}{,}150-868^{\prime\prime}{,}020\cos 6x-0^{\prime\prime}{,}489\cos 12x\\[6pt]
&\qquad{}-0^{\prime\prime}{,}003\cos 18x\\[6pt]
&\delta^{\prime\prime\prime}=-1763^{\prime\prime}{,}689+1762^{\prime\prime}{,}868\cos 6x+0^{\prime\prime}{,}819\cos 12x\\[6pt]
&\qquad{}+0^{\prime\prime}{,}002\cos 18x
\end{aligned}
\]

\Needspace{24\baselineskip}
On substituting these values for \(\gamma,\gamma^{\prime}\) etc. and observing the rules of the preceding article, the following function results for the equation of the center, in which the individual coefficients are accurate to within one hundredth of a second of arc.

\[
\begin{array}{r|r}
-104044^{\prime\prime}264\sin x&-1^{\prime\prime}643\sin 9x\\
+16275{,}150\sin 2x&+0{,}494\sin 10x\\
-3527{,}378\sin 3x&-0{,}149\sin 11x\\
+873{,}511\sin 4x&+0{,}052\sin 12x\\
-232{,}622\sin 5x&-0{,}017\sin 13x\\
+64{,}848\sin 6x&+0{,}006\sin 14x\\
-18{,}655\sin 7x&-0{,}004\sin 15x\\
+5{,}491\sin 8x&+0{,}003\sin 16x
\end{array}
\]

\Needspace{36\baselineskip}
\SourceLeaf{336}
In this way the calculation evidently proceeds as if, in place of the arc \(x\), another, \(x^{\prime}=x-a\), were introduced. Often, too, the calculation can be greatly eased if, in place of the function \(X\), another, \(X-\mathfrak{x}\), is used, where for \(\mathfrak{x}\) any function similar to \(X\) may be taken, provided it does not exceed the \(\frac12\mu-\frac12{}^{\mathrm{th}}\) order for an odd value or the \(\frac12\mu^{\mathrm{th}}\) order for an even value of \(\mu\), and in the latter case the coefficients of the terms \(\cos\frac12\mu x\) and \(\sin\frac12\mu x\) (if it rises that far) are in the required ratio \((\cos\frac12\mu a:\sin\frac12\mu a)\). It is evident that, if the values of the function \(\mathfrak{x}\) for \(x=a.b,c,d\) etc. are respectively \(\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}\) etc., the values of the function \(X-\mathfrak{x}\) for the same values will be respectively \(A-\mathfrak{A},B-\mathfrak{B},C-\mathfrak{C},D-\mathfrak{D}\) etc.; if, further, the function \(Z\) satisfying these values is found by the preceding rules, the function \(\mathfrak{x}+Z\) will be identical with that which would result from applying these rules directly to the values of the function \(X\) itself. The function \(\mathfrak{x}\) must always be determined so that the proposed values of the function \(X\) are closely represented by it, whereby the quantities \(A-\mathfrak{A},B-\mathfrak{B},C-\mathfrak{C},D-\mathfrak{D}\) etc. will become small and more manageable in the calculation. Moreover, for \(\mathfrak{x}\) a constant quantity may also be taken, e.g. this one, \(\frac1\mu(A+B+C+D+\text{etc.})\), which constitutes the invariable part of the function sought.

\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small REMARKS.}\pdfbookmark[0]{Remarks on Interpolation}{en-interpolation-bemerkungen}\hypertarget{en-interpolation-bemerkungen}{}\zlabel{en-interpolation-bemerkungen}\SourceLeaf{337}
\begin{center}\textbf{REMARKS.}\end{center}
\begin{center}\rule{3em}{0.3pt}\end{center}

The present treatise on interpolation is a reworking of an investigation of which an earlier draft seems to have been begun in October 1805. It contains the methods that have often been applied in calculating the expressions for the changes in the elements of a planetary orbit produced by perturbing forces. Alongside this determination of the perturbations stands another procedure, which directly gives the values of the orbital elements for individual points in time and which, as follows from the final formulas recorded in the manuscript papers found among the posthumous remains, rests on the following principles.

\Needspace{28\baselineskip}
If the values of the argument for which the values of the function are given form an arithmetic progression, and one has introduced an argument $x$ which, at those values, advances like the integers, denotes the given values by $fx$, introduces their successive difference series:
\[
\begin{aligned}
&f(x+1)-fx=f^{1}(x+\frac12),\\[6pt]
&f^{1}(x+\frac12)-f^{1}(x-\frac12)=f^{2}x,\\[6pt]
&f^{2}(x+1)-f^{2}x=f^{3}(x+\frac12)\ \mbox{etc.}
\end{aligned}
\]
then their sum series beginning with arbitrary initial terms,
\hfill\break{}
$f^{-1}(x+\nobreak{}\tfrac12),\allowbreak{}\ f^{-2}x,\allowbreak{}\ f^{-3}(x+\nobreak{}\tfrac12)$ etc.,
for which
\[
\begin{aligned}
&fx=f^{-1}(x+\frac12)-f^{-1}(x-\frac12),\\[6pt]
&f^{-1}(x+\frac12)=f^{-2}(x+1)-f^{-2}x\ \mbox{etc.}
\end{aligned}
\]
and finally the mean values of successive terms of the series thus formed, namely
\[
\begin{aligned}
&\mathinner{.\,.\,.} f^{-1}x=\frac12f^{-1}(x+\frac12)+\frac12f^{-1}(x-\frac12),\\[6pt]
&f(x+\frac12)=\frac12f(x+1)+\frac12fx,\\[6pt]
&f^{1}x=\frac12f^{1}(x+\frac12)+\frac12f^{1}(x-\frac12)\mathinner{.\,.\,.}
\end{aligned}
\]
thus, arranged for a clear overview, the following system of given values and values initially calculated from them
\SourceLeaf{338}

\begin{landscape}\thispagestyle{empty}\begingroup\fontsize{9}{12}\selectfont\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\[
\begin{array}{ccc|cc||cc||cc|ccc}
 & \mbox{M. V.} & \mbox{II. sum.} & \mbox{M. V.} & \mbox{I. sum} & \mbox{given v.} & \mbox{M. V.} & \mbox{I. diff.} & \mbox{M. V.} & \mbox{II. diff.} & \mbox{M. V.} & \\
 & & \cdot & \cdot & & \cdot & & & \cdot & \cdot & & \\
 & \cdot & & & \cdot & & \cdot & \cdot & & & \cdot & \cdot \\
 & & f^{-2}(x-1) & f^{-1}(x-1) & & f(x-1) & & & f^{1}(x-1) & f^{2}(x-1) & & \\
\cdot & f^{-2}(x-\tfrac12) & & & f^{-1}(x-\tfrac12) & & f(x-\tfrac12) & f^{1}(x-\tfrac12) & & & f^{2}(x-\tfrac12) & \cdot \\
 & & f^{-2}x & f^{-1}x & & fx & & & f^{1}x & f^{2}x & & \\
\cdot & f^{-2}(x+\tfrac12) & & & f^{-1}(x+\tfrac12) & & f(x+\tfrac12) & f^{1}(x+\tfrac12) & & & f^{2}(x+\tfrac12) & \cdot \\
 & & f^{-2}(x+1) & f^{-1}(x+1) & & f(x+1) & & & f^{1}(x+1) & f^{2}(x+1) & & \\
\cdot & \cdot & & & \cdot & & \cdot & \cdot & & & \cdot & \cdot \\
 & & \cdot & \cdot & & \cdot & & & \cdot & \cdot & &
\end{array}
\]
\endgroup\end{landscape}

\Needspace{30\baselineskip}
then Article 4, if one $1^{\mathrm{st}}$ substitutes for $t,\allowbreak{}\ a,\allowbreak{}\ b,\allowbreak{}\ c,\allowbreak{}\ d,\allowbreak{}\ e\ldotp\ldotp$
respectively $x+t,\allowbreak{}\ x,\allowbreak{}\ x+1,\allowbreak{}\ x-1,\allowbreak{}\ x+2,\allowbreak{}\ x-2$, $2^{\mathrm{nd}}$ for
$t,\allowbreak{}\ a,\allowbreak{}\ b,\allowbreak{}\ c,\allowbreak{}\ d,\allowbreak{}\ e\ldotp\ldotp$ respectively $x+t,\allowbreak{}\ x,\allowbreak{}\ x-1,\allowbreak{}\ x+1,\allowbreak{}\ x-2,\allowbreak{}\ x+2\mathinner{.\,\allowbreak{}.\,\allowbreak{}.}$,
$3^{\mathrm{rd}}$ forms half the sum of the corresponding sides of the two equations thus obtained,
$4^{\mathrm{th}}$ forms half the sum from the same equations, after first substituting in the second $x+1$ and $t-1$ respectively for $x$ and $t$,
and $5^{\mathrm{th}}$ puts $t=\tfrac12$ in the equation last obtained, gives
the following equations for the values $\varphi(x+\nobreak{}t)$ and
$\varphi(x+\nobreak{}\tfrac12)$ to be determined by interpolation, of the function $\varphi x$ which, at every integer value
of $x$, becomes equal to the given quantity $fx$:
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}(x+\frac12)+\frac{t\cdot t-1}{1\cdot2}f^{2}x
\\[6pt]
&\qquad{}+\frac{t\cdot t-1\cdot t+1}{1\cdot2\cdot3}f^{3}(x+\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n-1)}f^{2n}x
\\[6pt]
&\qquad{}+\frac{\Pi(t+n)}{\Pi(2n+1)\cdot\Pi(t-n-1)}f^{2n+1}(x+\frac12)\ldotp\ldotp
\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}(x-\frac12)+\frac{t\cdot t+1}{1\cdot2}f^{2}x
\\[6pt]
&\qquad{}+\frac{t\cdot t+1\cdot t-1}{1\cdot2\cdot3}f^{3}(x-\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n)}{\Pi 2n\cdot\Pi(t-n)}f^{2n}x
\\[6pt]
&\qquad{}+\frac{\Pi(t+n)}{\Pi(2n+1)\cdot\Pi(t-n-1)}f^{2n+1}(x-\frac12)\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}x+\frac{t\cdot t}{1\cdot2}f^{2}x
+\frac{t\cdot t-1\cdot t+1}{1\cdot2\cdot3}f^{3}x+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n)}t f^{2n}x
+\frac{\Pi(t+n)}{\Pi(2n+1)\Pi(t-n-1)}f^{2n+1}x\\[6pt]
&\qquad{}+\mathinner{.\,.\,.}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
&\varphi(x+t)={}f(x+\frac12)+(t-\frac12)f^{1}(x+\frac12)
+\frac{t\cdot t-1}{1\cdot2}f^{2}(x+\frac12)
\\[6pt]
&\qquad{}+\frac{t\cdot t-1}{1\cdot2}(t-\frac12)f^{3}(x+\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n-1)}f^{2n}(x+\frac12)
\\[6pt]
&\qquad{}+\frac{\Pi(t+n-1)}{\Pi(2n+1)\cdot\Pi(t-n-1)}(t-\frac12)f^{2n+1}(x+\frac12)+\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+\frac12)={}f(x+\frac12)-\frac18f^{2}(x+\frac12)
+\frac{3}{128}f^{4}(x+\frac12)\\[6pt]
&\qquad{}-\frac{5}{1024}f^{6}(x+\frac12)
+\frac{35}{32768}f^{8}(x+\frac12)\mathinner{.\,.\,.}\\[6pt]
&+(-1)^n\frac{\Pi 2n}{\Pi n\cdot\Pi n}\,2^{-4n}\cdot f^{2n}(x+\frac12)+\mathinner{.\,.\,.}
\end{aligned}
\]
\Needspace{14\baselineskip}
The coefficients of $f^m$ in the third, fourth and fifth equations are equal to the coefficients of
$(2i\sin\omega)^m$ in the series expansions respectively of
$\cos 2t\omega+i\dfrac{\sin 2t\omega}{\cos\omega},\allowbreak{}\allowbreak \quad
\dfrac{\cos(2t-\nobreak{}1)\omega}{\cos\omega}+i\sin(2t-\nobreak{}1)\omega$
and $\dfrac{1}{\cos\omega}$ in powers of the quantity $2i\sin\omega$.
\Needspace{28\baselineskip}
\par\SourceLeaf{339}
If one now sets
\[
\begin{aligned}
&\Phi(x+\frac12)={}f^{-1}(x+\frac12)+\frac{1}{24}f^{1}(x+\frac12)
-\frac{17}{5760}f^{3}(x+\frac12)\\[6pt]
&\qquad{}+\frac{367}{967680}f^{5}(x+\frac12)
-\frac{27859}{164486400}f^{7}(x+\frac12)\\[6pt]
&+\frac{1295803}{122624409600}f^{9}(x+\frac12)-\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\Phi x={}f^{-1}x-\frac{1}{12}f^{1}x+\frac{11}{720}f^{3}x
-\frac{191}{60480}f^{5}x+\frac{2497}{3628800}f^{7}x\\[6pt]
&-\frac{14797}{95800320}f^{9}x+\frac{92427157}{2615348736000}f^{11}x-\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\Psi x={}f^{-2}x+\frac{1}{12}fx-\frac{1}{240}f^{2}x
+\frac{31}{60480}f^{4}x-\frac{289}{3628800}f^{6}x\\[6pt]
&+\frac{317}{22809600}f^{8}x-\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\Psi(x+\frac12)=f^{-2}(x+\frac12)-\frac{1}{24}f(x+\frac12)
+\frac{17}{1920}f^{2}(x+\frac12)\\[6pt]
&\qquad{}-\frac{367}{193536}f^{4}(x+\frac12)+\ldotp-\ldotp\ldotp
\end{aligned}
\]
\Needspace{30\baselineskip}
taking as the coefficients of $f^m$ in these four equations the coefficients that, in the
expansions respectively of
$\dfrac{1}{2i\omega},\allowbreak{}\allowbreak \ \dfrac{1}{2i\omega\cos\omega},\allowbreak{}\allowbreak \ -\dfrac{1}{4\omega\omega},\allowbreak{}\allowbreak \ -\dfrac{1}{4\omega\omega\cos\omega}$,
still arise in powers of $2i\sin\omega$,
then $\Phi(x+\nobreak{}\tfrac12),\allowbreak{}\ \Phi x,\allowbreak{}\ \Psi x,\allowbreak{}\ \Psi(x+\nobreak{}\tfrac12)$ are the particular values of functions
$\Phi(x+\nobreak{}t),\allowbreak{}\ \Psi(x+\nobreak{}t)$
for which the equations
\[
\begin{aligned}
&\Phi(x+t)-\Phi(x+t_0)=\int_{t_0}^{t}\varphi(x+t)\,dt),\\[6pt]
&\Psi(x+t)-\Psi(x+t_1)=\int_{t_1}^{t}\Phi(x+t)\,dt
\end{aligned}
\]
hold; they therefore become equal to definite integrals of $\varphi(x+\nobreak{}t)\,\allowbreak{}dt$ and
$\varphi(x+\nobreak{}t)\cdot dt\cdot dt$ if
the initial values of the sum series
\hfill\break{}
$f^{-1}(x-\nobreak{}\tfrac12),\allowbreak{}\ f^{-1}(x+\nobreak{}\tfrac12)\ldotp\ldotp,\allowbreak{}\ f^{-2}x,\allowbreak{}\ f^{-2}(x+\nobreak{}1)\ldotp\ldotp$
are suitably chosen.

The derivation of the series for $\Phi$ and $\Psi$ from the third and fourth of the above equations for
$\varphi(x+\nobreak{}t)$ is obtained directly if the integrations are carried out so that the expressions for
\hfill\break{}
$\Phi(x+\nobreak{}\tfrac12)-\Phi(x-\nobreak{}\tfrac12),\allowbreak{}\quad \Phi(x+\nobreak{}1)-\Phi x,\allowbreak{}\quad
\Psi(x+\nobreak{}1)-2\Psi x+\Psi(x-\nobreak{}1)$ and
$\Psi(x+\nobreak{}\tfrac32)-2\Psi(x+\nobreak{}\tfrac12)+\Psi(x-\nobreak{}\tfrac12)$
result first.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{9em}{0.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small DETERMINATION OF ATTRACTION}\thispagestyle{empty}\pdfbookmark[0]{Determination of Attraction}{en-attraction-title}\hypertarget{en-attraction-title}{}\zlabel{en-attraction-title}\SourceLeaf{340}
\vspace*{1.5em}
\begin{center}
\textbf{DETERMINATION OF THE ATTRACTION}

ON ANY POINT OF GIVEN POSITION

\textbf{THAT A PLANET WOULD EXERT IF ITS MASS}

AROUND ITS ENTIRE ORBIT

\textbf{IN PROPORTION TO THE TIME IN WHICH ITS INDIVIDUAL PARTS ARE TRAVERSED}

WERE UNIFORMLY DISTRIBUTED

\bigskip
BY

\bigskip
CARL FRIEDRICH GAUSS

\bigskip
PRESENTED TO THE ROYAL SOCIETY OF SCIENCES IN 1818, ON JANUARY 17.

\bigskip
\rule{0.7\linewidth}{0.4pt}

Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iv}.

Göttingen \textsc{mdcccxviii}.

\rule{0.7\linewidth}{0.4pt}
\end{center}
\clearpage\fancyhead[L]{\small DETERMINATION OF ATTRACTION}\SourceLeaf{342}
{\small\begin{center}
DETERMINATION OF THE ATTRACTION\\
ON ANY POINT OF GIVEN POSITION\\
THAT A PLANET WOULD EXERT IF ITS MASS\\
AROUND ITS ENTIRE ORBIT\\
IN PROPORTION TO THE TIME IN WHICH ITS INDIVIDUAL PARTS ARE TRAVERSED\\
WERE UNIFORMLY DISTRIBUTED.
\end{center}}

\begin{center}\rule{2cm}{0.3pt}\end{center}
\Needspace{23\baselineskip}
\AttractionArticle{1}
The secular variations that the elements of a planetary orbit undergo through perturbation by another planet are independent of the latter’s position in its orbit, and would be the same whether the perturbing planet moved in an elliptical orbit according to \textsc{Kepler’s} laws or its mass were conceived as distributed uniformly around the orbit in such a way that equal parts of the mass were now assigned to parts of the orbit otherwise traversed in equal intervals of time, provided that the periods of revolution of the perturbed and perturbing planets are not commensurable. This elegant theorem, if no one has so far stated it in express words, can at least be demonstrated very easily from the principles of physical astronomy. A problem therefore presents itself that is well worth attention both in itself and because of the several devices its solution requires: to determine exactly the attraction of a planetary orbit, or, if you prefer. of an elliptical ring whose thickness is infinitely small and variable according to the law just explained, on any point of given position.

\Needspace{40\baselineskip}
\AttractionArticle{2}
With the eccentricity of the orbit denoted by $e$ and the eccentric anomaly of any point in it by $E$, the element $\mathrm{d}E$ of the latter will correspond to the element of mean anomaly $(1-e\cos E)\mathrm{d}E$; consequently, the element of mass to be assigned to the small portion of the orbit to which these elements correspond will be to the entire mass, which we shall take as the unit, as $(1-e\cos E)\mathrm{d}E$ is to $2\pi$, where $\pi$ expresses the semicircumfe\SourceLeaf{343}%
rence of a circle of radius 1. Thus, setting the distance of the attracted point from the point of the orbit $=\rho$, the attraction produced by the orbital element will be
\[
\begin{aligned}
&=\frac{(1-e\cos E)\mathrm{d}E}{2\pi\rho\rho}
\end{aligned}
\]
We shall denote the major semiaxis by $a$ and the minor semiaxis by $b$, and adopt the former as the line of abscissas and the centre of the ellipse as the origin. Hence $aa-bb=aaee$ will hold, with the abscissa of the point of the orbit $=a\cos E$ and its ordinate $=b\sin E$. Finally, we shall denote the distance of the attracted point from the plane of the orbit by $C$, and its remaining coordinates parallel to the major and minor axes by $A$ and $B$. With these preparations, the attraction of the orbital element will be resolved into two attractions parallel to the major and minor axes and a third normal to the plane of the orbit, namely
\[
\begin{aligned}
&\frac{(A-a\cos E)(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\xi\\[6pt]
&\frac{(B-b\sin E)(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\eta\\[6pt]
&\frac{C(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\zeta
\end{aligned}
\]
where $\rho=\surd\bigl((A-a\cos E)^2+(B-b\sin E)^2+CC\bigr)$.

On integrating these differentials from $E=0$ to $E=360^{0}$, the partial attractions $\xi,\eta,\zeta$ will result in directions opposite to the directions of the coordinates, from which the entire attraction will be composed. and which may be referred to any other directions by the known method.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{32\baselineskip}
\AttractionArticle{3}
The task now comes down to reducing the radical expression to a simpler form by introducing another variable in place of $E$. For this purpose we shall set
\[
\begin{aligned}
&\cos E=\frac{\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T},\\[6pt]
&
\sin E=\frac{\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T}
\end{aligned}
\]
Here, however, the nine coefficients $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. are obviously not entirely arbitrary, but must satisfy certain conditions, which must be investigated first of all. We first observe that the substitution remains the same if all the coefficients are multiplied by the same factor, so that, without loss of generality, one of them could be assigned a fixed value, e. g. one could set $\gamma=\nobreak{}1$: nevertheless, for the sake of elegance, let all nine remain indeterminate for a while. Further, we point out that values must be ex\SourceLeaf{344}%
cluded for which $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ or $\beta,\beta^{\prime},\beta^{\prime\prime}$ would be respectively proportional to $\gamma,\gamma^{\prime}.\gamma^{\prime\prime}$: otherwise $E$ would no longer remain indeterminate. Therefore $\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime},\gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime},\gamma\alpha^{\prime}-\gamma^{\prime}\alpha$ cannot all vanish at once.

\Needspace{20\baselineskip}
The coefficients $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. must obviously be such that the following holds identically:
\[
\left.\begin{aligned}
 &(\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T)^2\\[5pt]
+&(\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T)^2\\[5pt]
-&(\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)^2
\end{aligned}\right\}=0
\]
whence this function must necessarily have the form
\[
\begin{aligned}
&k(\cos T^2+\sin T^2-1)
\end{aligned}
\]
From this we obtain six equations of condition
\[
\left.\begin{aligned}
-\alpha\alpha-\beta\beta+\gamma\gamma&=k\\[5pt]
-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime}&=-k\\[5pt]
-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}&=-k\\[5pt]
-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime}&=0\\[5pt]
-\alpha^{\prime\prime}\alpha-\beta^{\prime\prime}\beta+\gamma^{\prime\prime}\gamma&=0\\[5pt]
-\alpha\alpha^{\prime}-\beta\beta^{\prime}+\gamma\gamma^{\prime}&=0
\end{aligned}\right\}\quad\mathrm{(I)}
\]
\Needspace{27\baselineskip}
Several other equations depend on these, and it will be worthwhile to develop them. On setting, for brevity,
\[
\begin{aligned}
&\alpha\beta^{\prime}\gamma^{\prime\prime}+\alpha^{\prime}\beta^{\prime\prime}\gamma+\alpha^{\prime\prime}\beta\gamma^{\prime}
-\alpha\beta^{\prime\prime}\gamma^{\prime}-\alpha^{\prime}\beta\gamma^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}\gamma
\\[6pt]
&\qquad{}=\varepsilon\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad\text{(II)}
\end{aligned}
\]
the following nine are easily derived by combining equations (I):
\[
\left.\begin{aligned}
\varepsilon\alpha&=-k(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})\\[5pt]
\varepsilon\beta&=-k(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})\\[5pt]
\varepsilon\gamma&=+k(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\\[5pt]
\varepsilon\alpha^{\prime}&=+k(\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta)\\[5pt]
\varepsilon\beta^{\prime}&=+k(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)\\[5pt]
\varepsilon\gamma^{\prime}&=-k(\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha)\\[5pt]
\varepsilon\alpha^{\prime\prime}&=+k(\beta\gamma^{\prime}-\gamma\beta^{\prime})\\[5pt]
\varepsilon\beta^{\prime\prime}&=+k(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})\\[5pt]
\varepsilon\gamma^{\prime\prime}&=-k(\alpha\beta^{\prime}-\beta\alpha^{\prime})
\end{aligned}\right\}\quad\mathrm{(III)}
\]
\Needspace{38\baselineskip}
\SourceLeaf{345}
From the first three of these equations we again deduce the following:
\[
\begin{aligned}
&\varepsilon\alpha(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})+\varepsilon\beta(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})+\varepsilon\gamma(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\\[6pt]
&=-k(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})^2-k(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})^2\\[6pt]
&\qquad{}+k(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})^2
\end{aligned}
\]
to which the following is equivalent:
\[
\begin{aligned}
&\varepsilon\varepsilon=k(-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime})(-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[6pt]
&\qquad{}-k(-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime})^2
\end{aligned}
\]
which, with the aid of equations 2, 3, 4 in (I), becomes the following:
\[
\begin{aligned}
&\varepsilon\varepsilon=k^3\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\text{(IV)}
\end{aligned}
\]
The following are derived just as easily from equations (I):
\[
\left.\begin{aligned}
(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})^2&=-k(k-\alpha^{\prime}\alpha^{\prime}-\alpha^{\prime\prime}\alpha^{\prime\prime})\\[5pt]
(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})^2&=-k(k-\beta^{\prime}\beta^{\prime}-\beta^{\prime\prime}\beta^{\prime\prime})\\[5pt]
(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})^2&=+k(k+\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[5pt]
(\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta)^2&=+k(k+\alpha\alpha-\alpha^{\prime\prime}\alpha^{\prime\prime})\\[5pt]
(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)^2&=+k(k+\beta\beta-\beta^{\prime\prime}\beta^{\prime\prime})\\[5pt]
(\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha)^2&=-k(k-\gamma\gamma+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[5pt]
(\beta\gamma^{\prime}-\gamma\beta^{\prime})^2&=+k(k+\alpha\alpha-\alpha^{\prime}\alpha^{\prime})\\[5pt]
(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})^2&=+k(k+\beta\beta-\beta^{\prime}\beta^{\prime})\\[5pt]
(\alpha\beta^{\prime}-\beta\alpha^{\prime})^2&=-k(k-\gamma\gamma+\gamma^{\prime}\gamma^{\prime})
\end{aligned}\right\}\quad\text{(V)}
\]

\Needspace{14\baselineskip}
As an example we write out the expansion of the first, on whose model the others will readily be formed. Namely, equations 4, 2, 3 in (I) give
\[
\begin{aligned}
&(\gamma^{\prime}\gamma^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime})^2-(\gamma^{\prime}\gamma^{\prime}-\beta^{\prime}\beta^{\prime})(\gamma^{\prime\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime})\\[6pt]
&\qquad{}=\alpha^{\prime}\alpha^{\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}-(\alpha^{\prime}\alpha^{\prime}-k)(\alpha^{\prime\prime}\alpha^{\prime\prime}-k)
\end{aligned}
\]
which equation, when expanded, immediately gives the first in (V) itself.

\Needspace{26\baselineskip}
From these equations (V) we conclude that the value $k=0$ is not admissible in our investigation; for then all nine quantities $\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}$ etc. would necessarily vanish, i. e. the coefficients $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ would become proportional both to $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$ and to $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$. Hence also, by equation IV, the quantity $\varepsilon$ cannot vanish; consequently $k$ must necessarily be a positive quantity, provided that all the coefficients $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc. are to be real. Combining the first three equations in (III) with the first three in (V) gives the following new equations, which obviously depend on $k$ being nonzero:
\SourceLeaf{346}
\[
\left.\begin{aligned}
\alpha\alpha-\alpha^{\prime}\alpha^{\prime}-\alpha^{\prime\prime}\alpha^{\prime\prime}&=-k\\[5pt]
\beta\beta-\beta^{\prime}\beta^{\prime}-\beta^{\prime\prime}\beta^{\prime\prime}&=-k\\[5pt]
\gamma\gamma-\gamma^{\prime}\gamma^{\prime}-\gamma^{\prime\prime}\gamma^{\prime\prime}&=+k
\end{aligned}\right\}\quad\text{(VI)}
\]
\Needspace{20\baselineskip}
Combining the remaining ones would produce the same equations. Finally, to these we add the following three:
\[
\left.\begin{aligned}
\beta\gamma-\beta^{\prime}\gamma^{\prime}-\beta^{\prime\prime}\gamma^{\prime\prime}&=0\\[5pt]
\gamma\alpha-\gamma^{\prime}\alpha^{\prime}-\gamma^{\prime\prime}\alpha^{\prime\prime}&=0\\[5pt]
\alpha\beta-\alpha^{\prime}\beta^{\prime}-\alpha^{\prime\prime}\beta^{\prime\prime}&=0
\end{aligned}\right\}\quad\text{(VII)}
\]
which are easily derived from equations III; e. g. the second, fifth and eighth give:
\[
\begin{aligned}
&\varepsilon\beta\gamma-\varepsilon\beta^{\prime}\gamma^{\prime}-\varepsilon\beta^{\prime\prime}\gamma^{\prime\prime}=-k\gamma(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})\\[6pt]
&\qquad{}-k\gamma^{\prime}(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)-k\gamma^{\prime\prime}(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})=0
\end{aligned}
\]
These equations too obviously depend on the exclusion of the value $k=0$\HistoricalNote{25}.

\Needspace{36\baselineskip}
Since, as we have already pointed out above, all the coefficients $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc. may be multiplied by the same factor, whereby the value of $k$ will be multiplied by the square of that factor, from now on we shall always suppose
\[
\begin{aligned}
&k=1
\end{aligned}
\]
in which case there will necessarily also be either $\varepsilon=+1$ or $\varepsilon=-1$. It is therefore evident that the nine coefficients $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc., between which there are six equations of condition, must be reducible to three quantities independent of one another, which is accomplished most conveniently by means of three angles as follows:
\[
\begin{aligned}
&\alpha=\cos L\operatorname{tang}N\\[6pt]
&\beta=\sin L\operatorname{tang}N\\[6pt]
&\gamma=\sec N\\[6pt]
&\alpha^{\prime}=\cos L\cos M\sec N\pm\sin L\sin M\\[6pt]
&\beta^{\prime}=\sin L\cos M\sec N\mp\cos L\sin M\\[6pt]
&\gamma^{\prime}=\cos M\operatorname{tang}N\\[6pt]
&\alpha^{\prime\prime}=\cos L\sin M\sec N\mp\sin L\cos M\\[6pt]
&\beta^{\prime\prime}=\sin L\sin M\sec N\pm\cos L\cos M\\[6pt]
&\gamma^{\prime\prime}=\sin M\operatorname{tang}N
\end{aligned}
\]

\SourceLeaf{347}\noindent where the upper of the ambiguous signs refer to the case $\varepsilon=+1$, and the lower to the case $\varepsilon=-1$. Yet the analytical treatment is for the most part carried out more elegantly without using these angles. Moreover, it would not be difficult to assign a geometrical meaning both to these angles and to the other auxiliary quantities occurring in this investigation; but we leave this interpretation, which is not necessary for our purpose, to the experienced reader to explain.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{37\baselineskip}
\AttractionArticle{4}

If now, in the expression for the distance $\rho$, the values assumed above are substituted for $\cos E$ and $\sin E$, it will take the following form:
\[
\rho=\frac{\surd\left(\begin{gathered}G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2\\[5pt]
+2H\cos T\sin T+2H^{\prime}\sin T+2H^{\prime\prime}\cos T\end{gathered}\right)}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T}
\]
Here we shall determine the coefficients $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ etc. in such a way that, with the six equations of condition
\[
\left.\begin{aligned}
-\alpha\alpha-\beta\beta+\gamma\gamma&=1\\[5pt]
-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime}&=-1\\[5pt]
-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}&=-1\\[5pt]
-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime}&=0\\[5pt]
-\alpha^{\prime\prime}\alpha-\beta^{\prime\prime}\beta+\gamma^{\prime\prime}\gamma&=0\\[5pt]
-\alpha\alpha^{\prime}-\beta\beta^{\prime}+\gamma\gamma^{\prime}&=0
\end{aligned}\right\}\quad\text{[1]}
\]
and hence also the others flowing from them remaining valid, the following holds:
\[
\begin{aligned}
&H=0,\quad H^{\prime}=0,\quad H^{\prime\prime}=0
\end{aligned}
\]
\Needspace{24\baselineskip}
In this way the problem will, generally speaking, be determinate. If, therefore, we denote the denominator of $\rho$ by $t$, the following function of the three quantities $t$, $t\cos E$, $t\sin E$
\[
\begin{aligned}
&(AA+BB+CC)tt+aa(t\cos E)^2+bb(t\sin E)^2-2aAt\, .\, t\cos E\\[6pt]
&\qquad{}-2bBt\, .\, t\sin E
\end{aligned}
\]
must pass, through the substitution
\[
\begin{aligned}
&t\cos E=\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T\\[6pt]
&t\sin E=\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T\\[6pt]
&t=\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T
\end{aligned}
\]
\SourceLeaf{348}
into
\[
\begin{aligned}
&G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2
\end{aligned}
\]
\Needspace{28\baselineskip}
Clearly, this is the same as if you were to say that the following function of three indeterminates $x,y,z$, namely $(W)$,
\[
\begin{aligned}
&aaxx+bbyy+(AA+BB+CC)zz-2aAxz-2bByz
\end{aligned}
\]
through the substitution
\[
\begin{aligned}
&x=\alpha u+\alpha^{\prime}u^{\prime}+\alpha^{\prime\prime}u^{\prime\prime}\\[6pt]
&y=\beta u+\beta^{\prime}u^{\prime}+\beta^{\prime\prime}u^{\prime\prime}\\[6pt]
&z=\gamma u+\gamma^{\prime}u^{\prime}+\gamma^{\prime\prime}u^{\prime\prime}
\end{aligned}
\]
must pass into the following function of the indeterminates $u,u^{\prime},u^{\prime\prime}$:
\[
\begin{aligned}
&Guu+G^{\prime}u^{\prime}u^{\prime}+G^{\prime\prime}u^{\prime\prime}u^{\prime\prime}
\end{aligned}
\]
\Needspace{36\baselineskip}
But since from these formulas, with the aid of equations [1], it readily follows that
\[
\begin{aligned}
&u=-\alpha x-\beta y+\gamma z\\[6pt]
&u^{\prime}=\alpha^{\prime}x+\beta^{\prime}y-\gamma^{\prime}z\\[6pt]
&u^{\prime\prime}=\alpha^{\prime\prime}x+\beta^{\prime\prime}y-\gamma^{\prime\prime}z
\end{aligned}
\]
the function $W$ will clearly have to be identical with the following
\[
\begin{aligned}
&G(-\alpha x-\beta y+\gamma z)^2
+G^{\prime}(\alpha^{\prime}x+\beta^{\prime}y-\gamma^{\prime}z)^2
\\[6pt]
&\qquad{}+G^{\prime\prime}(\alpha^{\prime\prime}x+\beta^{\prime\prime}y-\gamma^{\prime\prime}z)^2
\end{aligned}
\]
whence we have six equations
\[
\left.
\begin{aligned}
aa&=G\alpha\alpha+G^{\prime}\alpha^{\prime}\alpha^{\prime}+G^{\prime\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}\\[5pt]
bb&=G\beta\beta+G^{\prime}\beta^{\prime}\beta^{\prime}+G^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}\\[5pt]
AA+BB+CC&=G\gamma\gamma+G^{\prime}\gamma^{\prime}\gamma^{\prime}+G^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}\\[5pt]
bB&=G\beta\gamma+G^{\prime}\beta^{\prime}\gamma^{\prime}+G^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}\\[5pt]
aA&=G\gamma\alpha+G^{\prime}\gamma^{\prime}\alpha^{\prime}+G^{\prime\prime}\gamma^{\prime\prime}\alpha^{\prime\prime}\\[5pt]
0&=G\alpha\beta+G^{\prime}\alpha^{\prime}\beta^{\prime}+G^{\prime\prime}\alpha^{\prime\prime}\beta^{\prime\prime}
\end{aligned}
\right\}\quad [2]
\]

From these twelve equations [1] and [2] our unknowns $G,\allowbreak G^{\prime},\allowbreak G^{\prime\prime},\allowbreak \alpha,\allowbreak \alpha^{\prime},\allowbreak \alpha^{\prime\prime}$ etc. will have to be determined.
\SourceLeaf{349}
\Needspace{36\baselineskip}
\AttractionArticle{5}

From the combination of equations [1] and [2] the following are easily derived:
\[
\begin{aligned}
&-\alpha aa+\gamma aA=\alpha G\\[6pt]
&-\beta bb+\gamma bB=\beta G\\[6pt]
&\gamma(AA+BB+CC)-\alpha aA-\beta bB=\gamma G
\end{aligned}
\]
whence it further follows that
\[
\begin{aligned}
&\alpha=\frac{\gamma aA}{aa+G}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[3]}\\[6pt]
&\beta=\frac{\gamma bB}{bb+G}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\quad.\,.\,.\,.\,.\,.}\quad\text{[4]}\\[6pt]
&AA+BB+CC-\frac{aaAA}{aa+G}-\frac{bbBB}{bb+G}=G
\end{aligned}
\]
We can also express the last as follows
\[
\begin{aligned}
&\frac{AA}{aa+G}+\frac{BB}{bb+G}+\frac{CC}{G}=1\quad\mathinner{.\,.\,.\,.\,.\,.}\quad\text{[5]}
\end{aligned}
\]

\Needspace{37\baselineskip}
In the same way, from the combination of equations [1] and [2], we deduce
\[
\begin{aligned}
&\alpha^{\prime}aa-\gamma^{\prime}aA=\alpha^{\prime}G^{\prime}\\[6pt]
&\beta^{\prime}bb-\gamma^{\prime}bB=\beta^{\prime}G^{\prime}\\[6pt]
&-\gamma^{\prime}(AA+BB+CC)+\alpha^{\prime}aA+\beta^{\prime}bB=\gamma^{\prime}G^{\prime}
\end{aligned}
\]
and hence
\[
\begin{aligned}
&\alpha^{\prime}{}=\frac{\gamma^{\prime}aA}{aa-G^{\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.}\quad\text{[6]}\\[6pt]
&\beta^{\prime}{}=\frac{\gamma^{\prime}bB}{bb-G^{\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[7]}\\[6pt]
&\frac{AA}{aa-G^{\prime}}+\frac{BB}{bb-G^{\prime}}-\frac{CC}{G^{\prime}}=1\quad\mathinner{.\,.\,.\,.\quad.\,.}\quad\text{[8]}
\end{aligned}
\]
\Needspace{34\baselineskip}
and in an entirely similar way
\[
\begin{aligned}
&\alpha^{\prime\prime}{}=\frac{\gamma^{\prime\prime}aA}{aa-G^{\prime\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[9]}\\[6pt]
&\beta^{\prime\prime}{}=\frac{\gamma^{\prime\prime}bB}{bb-G^{\prime\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[10]}\\[6pt]
&\frac{AA}{aa-G^{\prime\prime}}+\frac{BB}{bb-G^{\prime\prime}}-\frac{CC}{G^{\prime\prime}}=1\quad\mathinner{.\,.\,.\,.\,.\,.}\quad\text{[11]}
\end{aligned}
\]
It is therefore evident that $G,-G^{\prime},-G^{\prime\prime}$ are the roots of the equation
\[
\begin{aligned}
&\frac{AA}{aa+x}+\frac{BB}{bb+x}+\frac{CC}{x}=1\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[12]}
\end{aligned}
\]
\SourceLeaf{350}
which, when properly expanded, reads as follows
\[
\begin{aligned}
&x^3-(AA+BB+CC-aa-bb)xx\\[6pt]
&\qquad{}+(aabb-aaBB-aaCC-bbAA-bbCC)x\\[6pt]
&-aabbCC=0\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[13]}
\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{41\baselineskip}
\AttractionArticle{6}

The following should now be noted about the nature of this cubic equation.

I.\quad From the last term of the equation \(-aabbCC\) it is concluded that it certainly has one real root, which is either positive or, if \(C=0\), equal to zero. Let us denote this nonnegative real root by \(g\).

II.\quad Subtracting from equation 12, written as follows
\[
\begin{aligned}
&x=\frac{AAx}{aa+x}+\frac{BBx}{bb+x}+CC
\end{aligned}
\]
this equation\textperiodcentered
\[
\begin{aligned}
&g=\frac{AAg}{aa+g}+\frac{BBg}{bb+g}+CC
\end{aligned}
\]
and dividing by \(x-g\) gives a new equation containing the two remaining roots
\[
\begin{aligned}
&1=\frac{aaAA}{(aa+x)(aa+g)}+\frac{bbBB}{(bb+x)(bb+g)}
\end{aligned}
\]
which, when properly arranged and solved, gives \([14]\)
\[
\begin{aligned}
&2x=\frac{aaAA}{aa+g}+\frac{bbBB}{bb+g}-aa-bb\\[6pt]
&\qquad{}\pm\surd\!\left(\begin{gathered}\left(aa-bb-\frac{aaAA}{aa+g}+\frac{bbBB}{bb+g}\right)^2
\\[6pt]+\frac{4aabbAABB}{(aa+g)(bb+g)}\end{gathered}\right)
\end{aligned}
\]
Since the quantity under the radical sign is by its nature positive, or at least nonnegative, this expression shows that the two remaining roots are also always real.

\Needspace{28\baselineskip}
III.\quad Subtracting from one another, however, the equations written as follows
\[
\begin{aligned}
&gx=\frac{AAgx}{aa+x}+\frac{BBgx}{bb+x}+gCC\\[6pt]
&gx=\frac{AAgx}{aa+g}+\frac{BBgx}{bb+g}+xCC
\end{aligned}
\]
and dividing by \(g-x\) gives an equation containing the two remaining roots in this form:
\[
\begin{aligned}
&0=\frac{AAgx}{(aa+g)(aa+x)}+\frac{BBgx}{(bb+g)(bb+x)}+CC
\end{aligned}
\]
which clearly, if \(g\) is a positive quantity, cannot be satisfied by a positive value of \(x\). Hence we conclude that our cubic equation cannot have more than one positive root.
\SourceLeaf{351}\par
\Needspace{25\baselineskip}
IV.\quad Whenever, therefore, \(0\) is not among the roots of our equation, there will necessarily be one positive root with two negative ones. Whenever, however, \(C=0\), and hence \(0\) is one of the roots, the remaining roots will be contained in the equation
\[
\begin{aligned}
&xx-(AA+BB-aa-bb)x+aabb-aaBB-bbAA=0
\end{aligned}
\]
whence these roots will be expressed by
\[
\begin{aligned}
&\frac12(AA+BB-aa-bb)\pm\frac12\surd\!\left((AA-BB-aa+bb)^2+4AABB\right)
\end{aligned}
\]
Three cases will again have to be distinguished here.

\Needspace{20\baselineskip}
\textit{First}, if the last term \(aabb-aaBB-bbAA\) is positive (i.\ e.\ if the attracted point lies in the plane of the attracting ellipse \textit{inside} the curve), both roots, since they must be real, will have the same sign; and hence, since they cannot both be positive, they will necessarily be negative. This can also be concluded independently of what has already been proved, from the fact that the middle coefficient, which can be written as follows
\[
\begin{aligned}
&(aabb-aaBB-bbAA)\left(\frac1{aa}+\frac1{bb}\right)+\frac{bbAA}{aa}+\frac{aaBB}{bb}
\end{aligned}
\]
is clearly positive in this case.

\textit{Second}, if the last term is negative, or the attracted point is situated in the plane of the ellipse \textit{outside} the curve, one root will necessarily be positive, the other negative.

\Needspace{18\baselineskip}
\textit{Third}, however, if the last term itself were to vanish, or the attracted point were to lie on the very circumference of the ellipse, the second root too would become \(=0\), and the third
\[
\begin{aligned}
&=-\frac{bbAA}{aa}-\frac{aaBB}{bb}
\end{aligned}
\]
i.\ e.\ negative. This case, which is physically impossible and in which the attraction itself would become infinitely large, we shall exclude from our investigation, at least here.

\Needspace{46\baselineskip}
\AttractionArticle{7}

To determine the coefficients \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\), from equations \(1,3,4,6,7,9,10\) we find
\SourceLeaf{352}
\[
\left.\begin{aligned}
\gamma&=\frac{1}{\surd{\bigl(1-(\frac{aA}{aa+G})^2-(\frac{bB}{bb+G})^2\bigr)}}\\[9pt]
\gamma^{\prime}&=\frac{1}{\surd{\bigl((\frac{aA}{aa-G^{\prime}})^2+(\frac{bB}{bb-G^{\prime}})^2-1\bigr)}}\\[9pt]
\gamma^{\prime\prime}&=\frac{1}{\surd{\bigl((\frac{aA}{aa-G^{\prime\prime}})^2+(\frac{bB}{bb-G^{\prime\prime}})^2-1\bigr)}}
\end{aligned}\right\}\quad[15]
\]
From these equations, properly combined with 5, 8, 11, it also follows that:
\[
\left.\begin{aligned}
\gamma&=\surd{\frac{G}{(\frac{AG}{aa+G})^2+(\frac{BG}{bb+G})^2+CC}}\\[9pt]
\gamma^{\prime}&=\surd{\frac{G^{\prime}}{(\frac{AG^{\prime}}{aa-G^{\prime}})^2+(\frac{BG^{\prime}}{bb-G^{\prime}})^2+CC}}\\[9pt]
\gamma^{\prime\prime}&=\surd{\frac{G^{\prime\prime}}{(\frac{AG^{\prime\prime}}{aa-G^{\prime\prime}})^2+(\frac{BG^{\prime\prime}}{bb-G^{\prime\prime}})^2+CC}}
\end{aligned}\right\}\quad[16]
\]
These latter expressions show that none of the quantities $G,G^{\prime},G^{\prime\prime}$ can be negative, if $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ are to be real.

\Needspace{34\baselineskip}
In the case, therefore, where we do not have $C=0$, $G$ must necessarily be set equal to the positive root of equation $B$; and hence it is evident that $-G^{\prime}$ must equal one of the negative roots, and $-G^{\prime\prime}$ the other\HistoricalNote{26}; which root we adopt for $-G^{\prime}$, and which for $-G^{\prime\prime}$, will be entirely arbitrary.

Whenever $C=0$ and the attracted point is situated inside the curve, the two negative roots of equation 13 must necessarily be adopted for $-G^{\prime}$ and $-G^{\prime\prime}$, and hence $G=0$ must be set. Since, however, in this case the first formula in 16 becomes indeterminate, we shall retain the first formula in 15 in its place, which gives
\[
\begin{aligned}
&\gamma=\frac{1}{\surd{\bigl(1-\frac{AA}{aa}-\frac{BB}{bb}\bigr)}}
\end{aligned}
\]
\Needspace{24\baselineskip}
Whenever, however, for $C=0$ the attracted point lies outside the ellipse. the positive root of equa\SourceLeaf{353}%
tion 13 is to be set $=G$, and either the negative root $=-G^{\prime}$, and $G^{\prime\prime}=0$, or the negative root $=-G^{\prime\prime}$, and $G^{\prime}=0$; the coefficient $\gamma^{\prime\prime}$ or $\gamma^{\prime}$, however, we shall find by the formula
\[
\begin{aligned}
&\frac{1}{\surd{\bigl(\frac{AA}{aa}+\frac{BB}{bb}-1\bigr)}}
\end{aligned}
\]
In the case already excluded, where the attracted point were supposed to be situated on the very circumference of the ellipse, the coefficients $\gamma$ and $\gamma^{\prime}$, or $\gamma$ and $\gamma^{\prime\prime}$, would become infinite, which indicates that our transformation is entirely inapplicable to this case.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{29\baselineskip}
\AttractionArticle{8}
Although formulas 15, 16 could suffice for determining the coefficients $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$, still more elegant ones may be given. To this end we shall multiply equation [5] by $aabb-GG$, whence, after a slight reduction, the following results
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}-AAG+\frac{bbBB(aa+G)}{bb+G}-BBG+\frac{aabbCC}{G}-CCG\\[6pt]
&\qquad{}=aabb-GG
\end{aligned}
\]
But from the nature of the cubic equation it follows that
\[
\begin{aligned}
&\text{sum of the roots}\quad G-G^{\prime}-G^{\prime\prime}=AA+BB+CC-aa-bb\\[8pt]
&\text{product of the roots}\quad GG^{\prime}G^{\prime\prime}=aabbCC
\end{aligned}
\]
\Needspace{24\baselineskip}
Hence the preceding equation passes into the following:
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}+\frac{bbBB(aa+G)}{bb+G}+G^{\prime}G^{\prime\prime}-G(G-G^{\prime}-G^{\prime\prime}+aa+bb)\\[6pt]
&\qquad{}=aabb-GG
\end{aligned}
\]
which may also be written as follows
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}+\frac{bbBB(aa+G)}{bb+G}-(aa+G)(bb+G)\\[6pt]
&\qquad{}+(G+G^{\prime})(G+G^{\prime\prime})=0
\end{aligned}
\]
\Needspace{30\baselineskip}
Hence the value of the coefficient $\gamma$ from the first formula in [15] is transformed into the following:
\[
\begin{aligned}
&\gamma=\surd{\frac{(aa+G)(bb+G)}{(G+G^{\prime})(G+G^{\prime\prime})}}\quad.\,.\,.\,.\,.\,.\,.\,.\quad[17]
\end{aligned}
\]
By an entirely similar analysis the following is found
\[
\begin{aligned}
&\gamma^{\prime}=\surd{\frac{(aa-G^{\prime})(bb-G^{\prime})}{(G+G^{\prime})(G^{\prime\prime}-G^{\prime})}}\quad.\,.\,.\,.\,.\,.\,.\,.\quad[18]
\end{aligned}
\]
\[
\begin{aligned}
&\gamma^{\prime\prime}=\surd{\frac{(aa-G^{\prime\prime})(bb-G^{\prime\prime})}{(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}}\quad.\,.\,.\,.\,.\,.\,.\quad[19]
\end{aligned}
\]
\SourceLeaf{354}
\par After the coefficients $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ have been found, the remaining ones $\alpha,\beta,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ will be derived from them by formulas 3, 4, 6, 7, 9,\nobreak{} 10.

\Needspace{43\baselineskip}
\AttractionArticle{9}
It is readily seen that the signs of the radical expressions by which we have determined $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ may be chosen at will. It is worth investigating, however, how the sign of the quantity $\varepsilon$ is connected with those signs. To this end let us consider the third equation in III, Art. 3.
\[
\begin{aligned}
&\varepsilon\gamma=\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime}
\end{aligned}
\]
which is transformed by formulas 6, 7, 9, 10 into this:
\[
\begin{aligned}
&\varepsilon\gamma=\frac{abAB\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime})(bb-G^{\prime\prime})}-\frac{abAB\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime\prime})(bb-G^{\prime})}\\[8pt]
&=\frac{ab(aa-bb)AB(G^{\prime\prime}-G^{\prime})\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime})(aa-G^{\prime\prime})(bb-G^{\prime})(bb-G^{\prime\prime})}
\end{aligned}
\]
But from consideration of equation 13 we readily deduce
\[
\begin{aligned}
&(aa+G)(aa-G^{\prime})(aa-G^{\prime\prime})=aa(aa-bb)AA\\[8pt]
&(bb+G)(bb-G^{\prime})(bb-G^{\prime\prime})=-bb(aa-bb)BB
\end{aligned}
\]
\Needspace{22\baselineskip}
Hence the preceding equation becomes
\[
\begin{aligned}
&\varepsilon\gamma=\frac{(aa+G)(bb+G)(G^{\prime}-G^{\prime\prime})\gamma^{\prime}\gamma^{\prime\prime}}{ab(aa-bb)AB}
\end{aligned}
\]
which, combined with equation 17, gives
\[
\begin{aligned}
&\gamma\gamma^{\prime}\gamma^{\prime\prime}=\frac{\varepsilon ab(aa-bb)AB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}
\end{aligned}
\]
\Needspace{33\baselineskip}
Hence it is evident that, if the negative root of the cubic equation that is greater in absolute value has been chosen for $-G^{\prime}$, and at the same time the coefficients $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ have all been taken positive, $\varepsilon$ acquires the same sign as $AB$; and that the same happens if contrary choices have been made for all four of these conditions or for two of them, but the opposite if you have reversed one or three conditions. The following additional relations, which are easily derived from the preceding ones, should also be noted:
\SourceLeaf{355}
\[
\begin{aligned}
&\alpha\alpha^{\prime}\alpha^{\prime\prime}=\frac{\varepsilon aabAAB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\beta\beta^{\prime}\beta^{\prime\prime}=-\frac{\varepsilon abbABB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\alpha\beta=\frac{abAB}{(G+G^{\prime})(G+G^{\prime\prime})}\\[8pt]
&\alpha^{\prime}\beta^{\prime}=-\frac{abAB}{(G+G^{\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\alpha^{\prime\prime}\beta^{\prime\prime}=\frac{abAB}{(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}
\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{42\baselineskip}
\AttractionArticle{10}

Our formulas can become indeterminate in certain cases, which must be considered separately. First let us examine the case in which the negative roots $-G^{\prime}$, $-G^{\prime\prime}$ of the cubic equation become equal, so that, by formulas 18, 19, the coefficients $\gamma^{\prime}$, $\gamma^{\prime\prime}$ seem to acquire infinite values, which, however, are in fact indeterminate.

Setting $g=G$ in formula 14, it is evident that, for the two values of $x$, that is, $-G^{\prime}$ and $-G^{\prime\prime}$, to become equal, it is necessary that
\[
\begin{aligned}
&AB=0,\quad aa-bb-\frac{aaAA}{aa+G}+\frac{bbBB}{bb+G}=0
\end{aligned}
\]
\par Hence, since $aa-bb$ is by its nature either a positive quantity or $=0$, it readily follows that the following must hold:
\[
\begin{aligned}
&B=0
\end{aligned}
\]
\[
\begin{aligned}
&aa-bb=\frac{aaAA}{aa+G},\quad\text{or}\quad aa+G=\frac{aaAA}{aa-bb}
\end{aligned}
\]
Substituting these values in equation 14 gives
\[
\begin{aligned}
&G^{\prime}=G^{\prime\prime}=bb
\end{aligned}
\]
Substituting further the value $x=-bb$ in the cubic equation 13 gives
\[
\begin{aligned}
&(aa-bb)(CC+bb)=bbAA
\end{aligned}
\]
Whenever this conditional equation holds together with the equation $B=0$, the case treated here occurs. \Needspace{31\baselineskip}
And since
\[
\begin{aligned}
&G=\frac{aaAA}{aa-bb}-aa=\frac{aaCC}{bb}
\end{aligned}
\]
\noindent\SourceLeaf{356}
formula 17 gives
\[
\begin{aligned}
&\gamma=\surd{\frac{aabbAA}{(aa-bb)(aaCC+b^4)}}
=\surd{\frac{aaCC+aabb}{aaCC+b^4}}
\end{aligned}
\]
and then formulas 3, 4 give
\[
\begin{aligned}
&\alpha=\frac{\gamma(aa-bb)}{aA}=\frac{\gamma bbA}{a(CC+bb)}
=\surd{\frac{bb(aa-bb)}{aaCC+b^4}}
\\[6pt]
&\qquad{}=\surd{\frac{b^4AA}{(CC+bb)(aaCC+b^4)}}
\end{aligned}
\]
\[
\begin{aligned}
&\beta=0
\end{aligned}
\]
\Needspace{29\baselineskip}
\par The values of the coefficients $\gamma^{\prime}$, $\gamma^{\prime\prime}$ given by formulas 18, 19 remain indeterminate in this case, and so do the values of the remaining coefficients $\alpha^{\prime}$, $\beta^{\prime}$, $\alpha^{\prime\prime}$, $\beta^{\prime\prime}$. Nevertheless, all five of the others can be expressed in terms of one of these coefficients; for example, formula 6 gives
\[
\begin{aligned}
&\alpha^{\prime}=\frac{\gamma^{\prime}aA}{aa-bb}
\end{aligned}
\]
and then
\[
\begin{aligned}
&\beta^{\prime}=\surd{(1-\alpha^{\prime}\alpha^{\prime}+\gamma^{\prime}\gamma^{\prime})},\\[6pt]
&
\gamma^{\prime\prime}=\surd{(\gamma\gamma-1-\gamma^{\prime}\gamma^{\prime})},\\[6pt]
&
\alpha^{\prime\prime}=\frac{\gamma^{\prime\prime}aA}{aa-bb},\\[6pt]
&
\beta^{\prime\prime}{}=\surd{(1-\alpha^{\prime\prime}\alpha^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})}
\end{aligned}
\]
\Needspace{19\baselineskip}
But this is done more elegantly as follows. From
\[
\begin{aligned}
&\gamma\gamma=1+\alpha\alpha,\quad
\alpha\alpha^{\prime}=\gamma\gamma^{\prime},\quad
1=\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime}
\end{aligned}
\]
it follows that
\[
\begin{aligned}
&\beta^{\prime}\beta^{\prime}+\frac{\gamma^{\prime}\gamma^{\prime}}{\alpha\alpha}
=1-\alpha^{\prime}\alpha^{\prime}+\frac{\gamma\gamma\gamma^{\prime}\gamma^{\prime}}{\alpha\alpha}=1
\end{aligned}
\]
\Needspace{32\baselineskip}
\par We may therefore set
\[
\begin{aligned}
&\beta^{\prime}=\cos f,\quad\gamma^{\prime}=\alpha\sin f,\quad\alpha^{\prime}=\gamma\sin f
\end{aligned}
\]
Then, from the formulas
\[
\begin{aligned}
&\varepsilon\alpha^{\prime\prime}=\beta\gamma^{\prime}-\gamma\beta^{\prime},\quad
\varepsilon\beta^{\prime\prime}=\gamma\alpha^{\prime}-\alpha\gamma^{\prime},\quad
\varepsilon\gamma^{\prime\prime}=\beta\alpha^{\prime}-\alpha\beta^{\prime},\quad
\varepsilon\varepsilon=1
\end{aligned}
\]
we find
\[
\begin{aligned}
&\alpha^{\prime\prime}=-\varepsilon\gamma\cos f,\quad
\beta^{\prime\prime}=\varepsilon\sin f,\quad
\gamma^{\prime\prime}=-\varepsilon\alpha\cos f
\end{aligned}
\]
The value of the angle $f$ is arbitrary here, and either $\varepsilon=+1$ or $\varepsilon=-1$ may also be chosen at will.

\Needspace{43\baselineskip}
\AttractionArticle{11}

If $G^{\prime}$, $G^{\prime\prime}$ are unequal, the values of the coefficients $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ given by formulas 17, 18, 19 cannot be indeterminate. But whenever one of the quantities
\noindent\SourceLeaf{357}
$aa-G^{\prime}$, $bb-G^{\prime}$, $aa-G^{\prime\prime}$, $bb-G^{\prime\prime}$ vanishes, the value of the coefficient $\alpha^{\prime}$, $\beta^{\prime}$, $\alpha^{\prime\prime}$, $\gamma^{\prime\prime}$ given by formula 6, 7, 9, 10 respectively seems at first sight to remain indeterminate; a little attention will show, however, that this is otherwise.

Let us suppose, for example, that $aa-G^{\prime}=0$; then, by equation 18, $\gamma^{\prime}=0$, and also, by equation 7, $\beta^{\prime}=0$ (provided that $aa=bb$ does not hold at the same time), whence it is necessary that $\alpha^{\prime}=\pm1$. If, however, $aa=bb$ at the same time, the formula preceding the sixth in Art. 5 gives $\alpha^{\prime}A+\beta^{\prime}B=0$; this equation, combined with $\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}=1$, yields
\[
\begin{aligned}
&\alpha^{\prime}=\frac{B}{\surd{(AA+BB)}},\quad
\beta^{\prime}=\frac{-A}{\surd{(AA+BB)}}
\end{aligned}
\]
\par These expressions evidently cannot be indeterminate unless $A=0$, $B=0$ at the same time; but then we shall return to the case already considered in the preceding article.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{30\baselineskip}
\AttractionArticle{12}

Having shown how to determine completely the twelve quantities $G$, $G^{\prime}$, $G^{\prime\prime}$, $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$, $\beta$. $\beta^{\prime}$, $\beta^{\prime\prime}$, $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$, we proceed to calculate the differential $\mathrm dE$. Let us set
\[
\begin{aligned}
&t=\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[20]
\end{aligned}
\]
so that
\[
\begin{aligned}
&t\cos E=\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[21]
\end{aligned}
\]
\[
\begin{aligned}
&t\sin E=\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[22]
\end{aligned}
\]
\Needspace{27\baselineskip}
Hence we deduce
\[
\begin{aligned}
&t\,\mathrm dE=\cos E\,\mathrm d.\,t\sin E-\sin E\,\mathrm d.\,t\cos E\\[8pt]
&=\cos E(\beta^{\prime\prime}\cos T-\beta^{\prime}\sin T)\mathrm dT
-\sin E(\alpha^{\prime\prime}\cos T-\alpha^{\prime}\sin T)\mathrm dT
\end{aligned}
\]
and therefore
\[
\begin{aligned}
&tt\,\mathrm dE=(\alpha\beta^{\prime\prime}-\alpha^{\prime\prime}\beta)\cos T\,\mathrm dT
+(\alpha^{\prime}\beta-\beta^{\prime}\alpha)\sin T\,\mathrm dT
\\[6pt]
&\qquad{}+(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\mathrm dT\\[8pt]
&=\varepsilon\gamma^{\prime}\cos T\,\mathrm dT
+\varepsilon\gamma^{\prime\prime}\sin T\,\mathrm dT
+\varepsilon\gamma\,\mathrm dT=\varepsilon t\,\mathrm dT
\end{aligned}
\]
or
\[
\begin{aligned}
&t\,\mathrm dE{}=\varepsilon\,\mathrm dT\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[23]
\end{aligned}
\]
\Needspace{18\baselineskip}
\par It should be observed that the quantity $t$ is by its nature always positive if the coefficient $\gamma$ is positive, or always negative if $\gamma$ is negative. For, since
$(\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)^2+(\gamma^{\prime\prime}\cos T-\gamma^{\prime}\sin T)^2=\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}=\gamma\gamma-1$, the expression
\noindent\SourceLeaf{358}
$\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T$ will always, regardless of its sign, be less than $\gamma$. Hence we conclude that, whenever $\varepsilon\gamma$ is a positive quantity, the variables $E$ and $T$ always increase together; but whenever $\varepsilon\gamma$ is a negative quantity, one variable must always decrease while the other increases.

\Needspace{28\baselineskip}
\AttractionArticle{13}

The relation between the variables $E$ and $T$ is made still clearer by the following reasoning. Setting $\surd{(\gamma\gamma-1)}=\delta$, so that $\delta\delta=\alpha\alpha+\beta\beta=\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}$, we deduce from equations 20, 21, 22
\[
\begin{aligned}
&t(\delta+\alpha\cos E+\beta\sin E)\\[8pt]
&\quad=\gamma\delta+\alpha\alpha+\beta\beta
+(\gamma^{\prime}\delta+\alpha\alpha^{\prime}+\beta\beta^{\prime})\cos T
+(\gamma^{\prime\prime}\delta+\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime})\sin T\\[8pt]
&\quad=(\gamma+\delta)(\delta+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)
\end{aligned}
\]
\Needspace{30\baselineskip}
\par Similarly, from equations 21, 22 it follows that
\[
\begin{aligned}
&t(\alpha\sin E-\beta\cos E)=\varepsilon(\gamma^{\prime}\sin T-\gamma^{\prime\prime}\cos T)
\end{aligned}
\]
On setting
\[
\begin{aligned}
&\frac{\alpha}{\delta}=\cos L,\quad
\frac{\beta}{\delta}=\sin L,\quad
\frac{\gamma^{\prime}}{\delta}=\cos M,\quad
\frac{\gamma^{\prime\prime}}{\delta}=\sin M
\end{aligned}
\]
these equations take the following form:
\[
\begin{aligned}
&t(1+\cos(E-L))=(\gamma+\delta)(1+\cos(T-M))
\end{aligned}
\]
\[
\begin{aligned}
&t\sin(E-L)=\varepsilon\sin(T-M)
\end{aligned}
\]
whence, by division, since $(\gamma+\delta)(\gamma-\delta)=1$,
\[
\begin{aligned}
&\mathrm{tang}\,\frac12(E-L)=\varepsilon(\gamma-\delta)\mathrm{tang}\,\frac12(T-M)
\end{aligned}
\]
\[
\begin{aligned}
&\mathrm{tang}\,\frac12(T-M)=\varepsilon(\gamma+\delta)\mathrm{tang}\,\frac12(E-L)
\end{aligned}
\]
\Needspace{18\baselineskip}
\par Hence not only is the same conclusion derived as the one to which we were led at the end of the preceding article, but it is also evident that, if the value of $E$ increases by 360 degrees, the value of $T$ either increases or decreases by the same amount, according as $\varepsilon\gamma$ is a positive or a negative quantity. Furthermore, on setting $\delta=\mathrm{tang}\,N$, $\gamma=\sec N$, it will evidently follow that
\[
\begin{aligned}
&\gamma-\delta=\mathrm{tang}(45^{0}-\frac12N),\quad
\gamma+\delta=\mathrm{tang}(45^{0}+\frac12N)
\end{aligned}
\]
\SourceLeaf{359}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{42\baselineskip}
\AttractionArticle{14}

Combining equations 20, 21, 22 with the equations of Art. 5, we obtain:
\[
\begin{aligned}
&at(A-a\cos E)=\alpha G-\alpha^{\prime}G^{\prime}\cos T-\alpha^{\prime\prime}G^{\prime\prime}\sin T\\[8pt]
&bt(B-b\sin E)=\beta G-\beta^{\prime}G^{\prime}\cos T-\beta^{\prime\prime}G^{\prime\prime}\sin T
\end{aligned}
\]
\par Thus, on setting for brevity
\[
\begin{aligned}
&(\alpha G-\alpha^{\prime}G^{\prime}\cos T-\alpha^{\prime\prime}G^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=aX\\[8pt]
&(\beta G-\beta^{\prime}G^{\prime}\cos T-\beta^{\prime\prime}G^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=bY\\[8pt]
&C(\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=Z
\end{aligned}
\]
it follows that
\[
\begin{aligned}
&\mathrm d\xi=\frac{\varepsilon X\,\mathrm dT}{2\pi t^3\rho^3},\qquad
\mathrm d\eta=\frac{\varepsilon Y\,\mathrm dT}{2\pi t^3\rho^3},\qquad
\mathrm d\zeta=\frac{\varepsilon Z\,\mathrm dT}{2\pi t^3\rho^3}
\end{aligned}
\]
\Needspace{23\baselineskip}
\par But
\[
\begin{aligned}
&t\rho=\pm\surd{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)}
\end{aligned}
\]
with the upper or lower sign taken according as $t$ is a positive or a negative quantity (for $\rho$ is by its nature always taken as positive), that is, according as the coefficient $\gamma$ is positive or negative. Hence
\[
\begin{aligned}
&\frac{\varepsilon\,\mathrm dT}{2\pi t^3\rho^3}
=\pm\frac{\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
where the choice of sign depends on the sign of the quantity $\gamma\varepsilon$.

\Needspace{27\baselineskip}
To obtain the values of $\xi,\eta,\zeta$, we must now integrate the differentials from the value of $T$ corresponding to $E=0$ to the value corresponding to $E=360^{0}$, or also (which evidently amounts to the same thing) from the value of $T$ corresponding to an arbitrary value of $E$ to the value corresponding to that value of $E$ increased by $360^{0}$. We may therefore integrate from $T=0$ to $T=360^{0}$ whenever $\varepsilon\gamma$ is a positive quantity, or from $T=360^{0}$ to $T=0$ whenever $\varepsilon\gamma$ is negative. Evidently, therefore, independently of the sign of $\varepsilon\gamma$, it will be the case that:
\[
\begin{aligned}
&\xi=\int\frac{X\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\eta=\int\frac{Y\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\zeta=\int\frac{Z\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
the integrations being taken from $T=0$ to $T=360^{0}$.
\SourceLeaf{360}
\Needspace{43\baselineskip}
\AttractionArticle{15}

It is readily seen that the integrals
\[
\begin{aligned}
&\int\frac{\cos T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\sin T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\cos T\sin T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
taken from $T=180^{0}$ to $T=360^{0}$ have values equal to those they have when taken from $T=0$ to $T=180^{0}$, but with opposite signs; therefore these integrals taken from $T=0$ to $T=360^{0}$ evidently become $=0$. Hence we conclude. that
\[
\begin{aligned}
&\xi{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\alpha G-(\gamma^{\prime}-e\alpha^{\prime})\alpha^{\prime}G^{\prime}\cos T^2\\-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\alpha^{\prime\prime}G^{\prime\prime}\sin T^2)\,\mathrm dT\end{gathered}}{2\pi a(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\eta{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\beta G-(\gamma^{\prime}-e\alpha^{\prime})\beta^{\prime}G^{\prime}\cos T^2\\-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\beta^{\prime\prime}G^{\prime\prime}\sin T^2)\,\mathrm dT\end{gathered}}{2\pi b(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\zeta{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\gamma+(\gamma^{\prime}-e\alpha^{\prime})\gamma^{\prime}\cos T^2\\+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\gamma^{\prime\prime}\sin T^2)C\,\mathrm dT\end{gathered}}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
\Needspace{38\baselineskip}
with the integrals taken from $T=0$ to $T=360^{0}$. If, therefore, we denote the values of the integrals taken over the same interval,
\[
\begin{aligned}
&\int\frac{\cos T^2\,\mathrm dT}{2\pi((G+G^{\prime})\cos T^2+(G+G^{\prime\prime})\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\sin T^2\,\mathrm dT}{2\pi((G+G^{\prime})\cos T^2+(G+G^{\prime\prime})\sin T^2)^{\frac32}}
\end{aligned}
\]
by $P,Q$, it follows that
\[
\begin{aligned}
&a\xi=((\gamma-e\alpha)\alpha G-(\gamma^{\prime}-e\alpha^{\prime})\alpha^{\prime}G^{\prime})P\\[6pt]
&\qquad{}+((\gamma-e\alpha)\alpha G-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\alpha^{\prime\prime}G^{\prime\prime})Q\\[8pt]
&b\eta=((\gamma-e\alpha)\beta G-(\gamma^{\prime}-e\alpha^{\prime})\beta^{\prime}G^{\prime})P\\[6pt]
&\qquad{}+((\gamma-e\alpha)\beta G-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\beta^{\prime\prime}G^{\prime\prime})Q\\[8pt]
&\zeta=((\gamma-e\alpha)\gamma+(\gamma^{\prime}-e\alpha^{\prime})\gamma^{\prime})CP\\[6pt]
&\qquad{}+((\gamma-e\alpha)\gamma+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\gamma^{\prime\prime})CQ
\end{aligned}
\]
and in this way our problem is completely solved.
\SourceLeaf{361}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{44\baselineskip}
\AttractionArticle{16}

As for the quantities $P,Q$, each evidently becomes
\[
\begin{aligned}
&=\frac{1}{2(G+G^{\prime})^{\frac32}}
\end{aligned}
\]
whenever $G^{\prime}=G^{\prime\prime}$, whereas in all other cases they must be referred to transcendental quantities. How these may be expressed by series is well known. We hope, however, that readers will welcome our taking this opportunity to explain the determination of these and other transcendental quantities by a special, most convenient algorithm, which we have frequently used for many years now, and which we intend to discuss more fully elsewhere.

\Needspace{36\baselineskip}
Let $m,n$ be two positive quantities, and let us set
\[
\begin{aligned}
&m^{\prime}=\frac12(m+n),\qquad n^{\prime}=\surd{mn}
\end{aligned}
\]
so that $m^{\prime},n^{\prime}$ are respectively the arithmetic and geometric means between $m$ and $n$. We shall assume that the geometric mean is always taken as positive. Similarly, let
\[
\begin{aligned}
&m^{\prime\prime}=\frac12(m^{\prime}+n^{\prime}),\qquad n^{\prime\prime}=\surd{m^{\prime}n^{\prime}}\\[8pt]
&m^{\prime\prime\prime}=\frac12(m^{\prime\prime}+n^{\prime\prime}),\qquad n^{\prime\prime\prime}=\surd{m^{\prime\prime}n^{\prime\prime}}
\end{aligned}
\]
and so on. In this way the sequences $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ etc., and $n,n^{\prime},n^{\prime\prime},n^{\prime\prime\prime}$ etc. will converge very rapidly towards a \emph{common limit}, which we shall denote by $\mu$ and simply call the \emph{arithmetic-geometric mean} between $m$ and $n$. We shall now prove that $\frac1\mu$ is the value of the integral
\[
\begin{aligned}
&\int\frac{\mathrm dT}{2\pi\surd{(mm\cos T^2+nn\sin T^2)}}
\end{aligned}
\]
taken from $T=0$ to $T=360^{0}$.

\Needspace{40\baselineskip}
\emph{Proof.} Let us suppose that the variable $T$ is expressed in terms of another $T^{\prime}$ so that
\[
\begin{aligned}
&\sin T=\frac{2m\sin T^{\prime}}{(m+n)\cos T^{\prime 2}+2m\sin T^{\prime 2}}
\end{aligned}
\]
and it will readily be seen that, as $T^{\prime}$ increases from the value $0$ to $90^{0},180^{0},270^{0},360^{0}$, $T$ too increases, although at unequal intervals, from $0$ to $90^{0},180^{0},270^{0},360^{0}$. On carrying out the expansion properly, it is found that
\[
\begin{aligned}
&\frac{\mathrm dT}{\surd{(mm\cos T^2+nn\sin T^2)}}
=\frac{\mathrm dT^{\prime}}{\surd{(m^{\prime}m^{\prime}\cos T^{\prime 2}+n^{\prime}n^{\prime}\sin T^{\prime 2})}}
\end{aligned}
\]
\SourceLeaf{362}
\Needspace{34\baselineskip}
and hence the values of the integrals
\[
\begin{gathered}\int\frac{\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)},\\[7pt]
\int\frac{\mathrm{d}T^{\prime}}{2\pi\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}\end{gathered}
\]
are equal when each variable is taken from the value $0$ to the value $360^{0}$. Since this process may be continued in the same way, it is clear that these values also equal the value of the integral
\[
\int\frac{\mathrm{d}\Theta}{2\pi\surd(\mu\mu\cos\Theta^2+\mu\mu\sin\Theta^2)}
\]
from $\Theta=0$ to $\Theta=360^{0}$, which evidently becomes $=\frac{1}{\mu}$. Q.~E.~D.

\Needspace{44\baselineskip}
\AttractionArticle{17}
From the equation expressing the relation between $T$ and $T^{\prime}$,
\[
(m-n)\sin T.\sin T^{\prime2}=2m\sin T^{\prime}-(m+n)\sin T
\]
it readily follows that
\[
\begin{aligned}
\surd(mm\cos T^2+nn\sin T^2)&=m-(m-n)\sin T.\sin T^{\prime}\\[6pt]
\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})&=m\mathop{\mathrm{cotang}}T.\mathop{\mathrm{tang}}T^{\prime}
\end{aligned}
\]
and hence, with the aid of the same equation,
\[
\begin{aligned}
&\sin T.\sin T^{\prime}.\surd(mm\cos T^2+nn\sin T^2)+m^{\prime}(\cos T^2-\sin T^2)\\[6pt]
&=\cos T.\cos T^{\prime}.\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})-\tfrac12(m-n)\sin T^{\prime2}
\end{aligned}
\]
\par Multiplying this equation by
\[
\frac{\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}
=\frac{\mathrm{d}T^{\prime}}{\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}
\]
gives
\[
\begin{aligned}&\frac{m^{\prime}(\cos T^2-\sin T^2)\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&=-\frac{\tfrac12(m-n)\sin T^{\prime2}\mathrm{d}T^{\prime}}{\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}+\mathrm{d}.\sin T^{\prime}\cos T\end{aligned}
\]
\Needspace{30\baselineskip}
\par Multiplying this equation by $\frac{m-n}{\pi}$, substituting
$m^{\prime}(m-n)=\tfrac12(mm-nn)$,
$(m-n)^2=4(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})$,
$\sin T^{\prime2}=\tfrac12-\tfrac12(\cos T^{\prime2}-\sin T^{\prime2})$, and integrating from the values $T$ and $T^{\prime}=0$ to $360^{0}$, we have:
\[
\begin{aligned}
&(mm-nn)\int\frac{(\cos T^2-\sin T^2).\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}\\[6pt]
&=-\frac{2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})}{\mu}\\[7pt]&\quad+2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})\int\frac{(\cos T^{\prime2}-\sin T^{\prime2})\mathrm{d}T^{\prime}}{2\pi\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}
\end{aligned}
\]
\SourceLeaf{363}
Since the definite integral on the right may be transformed in the same way, the integral
\[
\int\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}
\]
will evidently be expressed by the very rapidly convergent infinite series
\[
-\frac{\begin{gathered}2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})+4(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})\\+8(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})+\mathrm{etc.}\end{gathered}}{(mm-nn)\mu}
=-\frac{\nu}{\mu}
\]
\Needspace{31\baselineskip}
\par The numerical calculation is most conveniently carried out by logarithms if we set
\[
\begin{gathered}\tfrac14\surd(mm-nn)=\lambda,\quad\tfrac14\surd(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})=\lambda^{\prime},\\[6pt]\tfrac14\surd(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})=\lambda^{\prime\prime}\ \mathrm{etc.}\end{gathered}
\]
whence it will follow that
\[
\lambda^{\prime}=\frac{\lambda\lambda}{m^{\prime}},\quad
\lambda^{\prime\prime}=\frac{\lambda^{\prime}\lambda^{\prime}}{m^{\prime\prime}},\quad
\lambda^{\prime\prime\prime}=\frac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{m^{\prime\prime\prime}}\ \mathrm{etc.}\quad\text{and}
\]
\[
\nu=\frac{2\lambda^{\prime}\lambda^{\prime}+4\lambda^{\prime\prime}\lambda^{\prime\prime}+8\lambda^{\prime\prime\prime}\lambda^{\prime\prime\prime}+\mathrm{etc.}}{\lambda\lambda}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small DETERMINATION OF ATTRACTION}
\Needspace{40\baselineskip}
\AttractionArticle{18}
By the method explained here, even \textit{indefinite} integrals (starting at the value of the variable $=0$) may be given with the greatest elegance. Namely, if $T^{\prime\prime}$ is assumed to be determined by $m^{\prime},\ n^{\prime},\ T^{\prime}$ in the same way as $T^{\prime}$ by $m.\ n,\ T$, and again $T^{\prime\prime\prime}$ by $m^{\prime\prime},\ n^{\prime\prime},\ T^{\prime\prime}$, and so on, then for any determinate value of $T$ too, the values of the terms of the sequence $T,\ T^{\prime},\ T^{\prime\prime},\ T^{\prime\prime\prime}$ etc. will converge very rapidly to a limit $\Theta$, and it will be the case that
\[
\int\frac{\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}=\frac{\Theta}{\mu}
\]
\[
\begin{aligned}&\int\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&=-\frac{\nu\Theta}{\mu}\\[7pt]&\quad+\frac{\begin{gathered}\lambda^{\prime}\cos T\sin T^{\prime}+2\lambda^{\prime\prime}\cos T^{\prime}\sin T^{\prime\prime}\\+4\lambda^{\prime\prime\prime}\cos T^{\prime}\sin T^{\prime\prime\prime}+\mathrm{etc.}\end{gathered}}{\lambda\lambda}\end{aligned}
\]
\par But it may suffice to have indicated these matters here in passing, since they are not necessary for our purpose.

\Needspace{40\baselineskip}
\AttractionArticle{19}
If we now set $m=\surd(G+G^{\prime})$, $n=\surd(G+G^{\prime\prime})$, the values of the quantities $P,\ Q$ will readily be reduced to the transcendental quantities $\mu,\ \nu$. For since $P,\ Q$ are the values of the integrals
\SourceLeaf{364}
\[
\begin{gathered}\int\frac{\cos T^2\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}},\\[7pt]\int\frac{\sin T^2\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\end{gathered}
\]
taken from $T=0$ to $T=360^{0}$, it is immediately evident, first, that
\[
mmP+nnQ=\frac{1}{\mu}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\quad[24]
\]
\Needspace{36\baselineskip}
\par Furthermore,
\[
\begin{aligned}
&\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&\quad+\frac{(mm\cos T^2-nn\sin T^2)\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\\[6pt]
&\qquad=\frac{(mm\cos T^4-nn\sin T^4)\mathrm{d}T}{\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\\[6pt]
&\qquad=\mathrm{d}.\frac{\cos T\sin T}{\pi\surd(mm\cos T^2+nn\sin T^2)}
\end{aligned}
\]
\par Integrating this equation from $T=0$ to $T=360^{0}$ gives
\[
-\frac{\nu}{\mu}+mmP-nnQ=0\quad .\, .\, .\, .\, .\, .\, .\, .\, .\quad[25]
\]
\par From the combination of equations 24, 25 we finally conclude that
\[
P=\frac{1+\nu}{2mm\mu},\qquad Q=\frac{1-\nu}{2nn\mu}
\]
\begin{center}\rule{0.22\textwidth}{0.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small REVIEW. DETERMINATION OF ATTRACTION}
\pdfbookmark[0]{REVIEW. DETERMINATION OF ATTRACTION}{en-work-native366}\hypertarget{en-work-native366}{}\zlabel{en-work-native366}
\SourceLeaf{366}
\selectlanguage{english}
\begin{center}
\textbf{REVIEW.}
\end{center}
\begin{center}
\rule{0.62\linewidth}{0.4pt}\\[6pt]
Göttingische gelehrte Anzeigen.\quad 1818 February 9.\\[6pt]
\rule{0.62\linewidth}{0.4pt}
\end{center}

On January $17^{\mathrm{th}}$, Mr. Court Councillor \textsc{Gauss} presented a lecture to the Royal Society:

\begin{center}
\textit{Determinatio attractionis, quam in punctum quodlibet positionis datae exerceret
planeta, cuius massa per totam eius orbitam, ratione temporis, quo singulae partes
describuntur, uniformiter esset dispertita.}
\end{center}

\Needspace{27\baselineskip}
By a theorem which perhaps no one has yet expressly stated, but which is easily proved from the principles of physical astronomy, the secular variations of a planetary orbit caused by perturbation by another planet are the same whether the perturbing planet actually traverses its elliptical orbit according to Kepler's laws, or its mass is conceived as distributed over the circumference of the ellipse in such a way that portions of the ellipse otherwise traversed in equal times. receive equal shares of the whole mass: provided that the periods of revolution of the perturbed and perturbing planets are not in a rational ratio to one another. The problem forming the subject of this paper, namely the determination, which is not approximate but exact, not dependent on moderate eccentricity of the ellipse. but general, of the attraction exerted on any point in space by an elliptical ring of infinitesimally small and, according to the above
\SourceLeaf{367}
law, unchanging thickness, is therefore of great interest to physical astronomy. It is, however, no less remarkable from a purely mathematical point of view, because of the various devices required for its complete solution.

\Needspace{40\baselineskip}
It is not readily feasible to give an extract of the solution itself here. The author has chosen a purely analytical treatment; knowledgeable readers who follow it attentively will readily perceive the geometric counterparts of the individual quantities occurring in the investigation, and how it can be recast in geometric form. It may suffice here to give only the final result. Three unknown quantities $G,\ G^{\prime},\ G^{\prime\prime}$ are determined by the roots of a cubic equation, whose nature permits it to be proved that it always has three real roots. The attraction of the elliptical ring resolved in any direction is then represented by an expression of the form $pP+qQ$, where $p$ and $q$ depend algebraically on $G,\ G^{\prime},\ G^{\prime\prime}$, while $P$ and $Q$ denote the definite values of the integrals
\[
\int\frac{\cos T^{2}\,.\,\mathrm{d}T}
{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}
\]
\[
\int\frac{\sin T^{2}\,.\,\mathrm{d}T}
{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}
\]
when the integrations are taken from $T=0$ to $T=360^{0}=2\pi$, and where
\[
m=\surd(G+G^{\prime}),\quad n=\surd(G+G^{\prime\prime})
\]
\Needspace{45\baselineskip}
\par Since these integrals (except when $m=n$) are transcendental in nature. and are known to be connected with other much-studied transcendental quantities occurring in perturbation calculations, the solution could have been regarded as complete once it had been brought to this point. The author has, however, used this first opportunity that presented itself to give the first outlines of a \textit{new algorithm}, which he has used for many years to determine these transcendental quantities, and on which he will publish an extensive investigation in the future, leading to many remarkable results. Only the main theorems can be given here, omitting the proofs. If from two gi\SourceLeaf{368}%
ven positive quantities $m$ and $n$ other quantities $m^{\prime},\ m^{\prime\prime},\ m^{\prime\prime\prime}$ etc., $n^{\prime},\ n^{\prime\prime},\ n^{\prime\prime\prime}$ etc. are derived according to the following rules:
\[
\begin{array}{ll}
m^{\prime}=\frac{1}{2}(m+n),&n^{\prime}=\surd mn\\[0.4em]
m^{\prime\prime}=\frac{1}{2}(m^{\prime}+n^{\prime}),&n^{\prime\prime}=\surd m^{\prime}n^{\prime}\\[0.4em]
m^{\prime\prime\prime}=\frac{1}{2}(m^{\prime\prime}+n^{\prime\prime}),&n^{\prime\prime\prime}=\surd m^{\prime\prime}n^{\prime\prime}\ \mbox{etc.}
\end{array}
\]
\Needspace{27\baselineskip}
that is, if $m^{\prime},\ n^{\prime}$ are respectively the arithmetic and geometric means between $m$ and $n$; likewise $m^{\prime\prime},\ n^{\prime\prime}$ the arithmetic and geometric means between $m^{\prime}$ and $n^{\prime}$, and so forth: then the terms both of the sequence $m,\ m^{\prime},\ m^{\prime\prime},\ m^{\prime\prime\prime}$ etc., and of the sequence $n,\ n^{\prime},\ n^{\prime\prime},\ n^{\prime\prime\prime}$ etc. approach a common limit $=\mu$ with extreme rapidity, which the author calls the arithmetic-geometric mean of $m$ and $n$. Evidently $\mu$ is at the same time the arithmetic-geometric mean of $m^{\prime}$ and $n^{\prime}$, or generally of any two corresponding terms of the two sequences. The author now proves that $\frac{1}{\mu}$ is the value of the integral
\[
\int\frac{\mathrm{d}T}{2\pi\surd(mm\cos T^{2}+nn\sin T^{2})}
\]
when the integration is taken from $T=0$ to $T=360^{0}$. It will readily be seen that this could also have been stated as follows: if the expansion of the function
\[
\frac{1}{\surd(\alpha+\beta\cos\psi)}
\]
gives the series
\[
A+B\cos\psi+C\cos2\psi+D\cos3\psi+\mathrm{etc.}
\]
then $\frac{1}{A}$ is always the arithmetic-geometric mean of the two quantities $\surd(\alpha+\beta)$ and $\surd(\alpha-\beta)$.

\Needspace{38\baselineskip}
A second equally important theorem is that, if the sum of the infinite series, which always converges very rapidly,
\[
2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})+4(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})+8(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})+\mbox{etc.}
\]
in which the numerical coefficients form a geometric progression, is set $=\nobreak{}(mm-nn)\nu$, the value of the integral
\[
\int\frac{\cos2T\,.\,\mathrm{d}T}
{2\pi\surd(mm\cos T^{2}+nn\sin T^{2})}
\]
\SourceLeaf{369}
taken from $T=0$ to $T=360^{0}$ becomes $=-\frac{\nu}{\mu}$. Evidently the second coefficient of the above series is thereby also known, namely $B=-\frac{\nu}{2\mu}$, when $m=\surd(\alpha+\varbeta)$, $n=\surd(\alpha-\varbeta)$ have been set. All the following coefficients $C$, $D$, etc., however, are known to be determined algebraically and simply by the first two $A$ and $B$. A special, very convenient procedure for the numerical calculation of the quantities $m^{\prime}m^{\prime}-n^{\prime}n^{\prime}$, $m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime}$ etc. is also taught in the paper itself.
\par
Application to the transcendental quantities of the present investigation finally gives the simple expressions
\[
P=\frac{1+\nu}{2mm\mu},\qquad Q=\frac{1-\nu}{2nn\mu}
\]
\Needspace{32\baselineskip}
\par Attentive readers will not fail to notice how many interesting problems connected with the transcendental quantities considered here are solved with the greatest ease by the algorithm explained. As an example, we give here the rectification of the ellipse. If its major semiaxis is set $=m$ and its minor semiaxis $=n$, its circumference becomes
\[
\begin{aligned}&=\frac{2\pi}{\mu}\bigl\{m^{\prime}m^{\prime}-2(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})\bigr.\\[5pt]&\qquad\bigl.-4(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})-8(m^{\prime\prime\prime\prime}m^{\prime\prime\prime\prime}-n^{\prime\prime\prime\prime}n^{\prime\prime\prime\prime})-\mathrm{etc.}\bigr\}\end{aligned}
\]
Another example is the duration of pendulum oscillations over finite arcs, which is to the duration of infinitesimally small oscillations as unity is to the arithmetic-geometric mean between $1$ and the cosine of one quarter of the whole arc of oscillation.
\Needspace{14\baselineskip}
\par
Finally, it must be mentioned that the author believed it necessary to present these results in their original form, as he had found them many years ago independently of similar investigations by \textsc{Lagrange} and \textsc{Legendre}, although they could in part easily have been derived from the discoveries of these geometers; partly because that form seemed to him to have substantial advantages, and partly because in just this form they constitute the beginning of a much more extensive theory, in which his work has taken a direction quite different from that of the geometers named.
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN}
\pdfbookmark[0]{ARITHMETIC–GEOMETRIC MEAN}{en-work-native370}\hypertarget{en-work-native370}{}\zlabel{en-work-native370}
\SourceLeaf{370}
\selectlanguage{english}
\begin{center}
\textbf{POSTHUMOUS WRITINGS.}\par
\textbf{[ARITHMETIC–GEOMETRIC MEAN.]}\par
\textbf{PART I.}\par
\textbf{ON THE ORIGIN AND}\\\textbf{GENERAL PROPERTIES OF}\par
\textbf{ARITHMETIC–GEOMETRIC MEANS.}\par
\rule{0.09\linewidth}{0.4pt}\par
\end{center}
\AGMArticle{1}
\Needspace{22\baselineskip}
Let $\left\{\begin{array}{l}a,\allowbreak \ a^{\prime},\allowbreak \ a^{\prime\prime},\allowbreak \ a^{\prime\prime\prime}\ .\,\allowbreak .\,\allowbreak .\,\allowbreak .\\ b,\allowbreak \ b^{\prime},\allowbreak \ b^{\prime\prime},\allowbreak \ b^{\prime\prime\prime}\ .\,\allowbreak .\,\allowbreak .\,\allowbreak .\end{array}\right\}$ be two sequences of quantities formed by the rule that
their corresponding terms are \textit{means} of the preceding terms,
the terms of the upper sequence being arithmetic means and those of the lower sequence geometric means; thus
\[
\begin{aligned}&a^{\prime}=\tfrac12(a+b),\quad b^{\prime}=\surd ab,\\[6pt]&a^{\prime\prime}=\tfrac12(a^{\prime}+b^{\prime}),\quad b^{\prime\prime}=\surd a^{\prime}b^{\prime},\\[6pt]&a^{\prime\prime\prime}=\tfrac12(a^{\prime\prime}+b^{\prime\prime}),\quad b^{\prime\prime\prime}=\surd a^{\prime\prime}b^{\prime\prime}\ \mathrm{etc.}\end{aligned}
\]
We shall assume that $a$, $b$ are positive real numbers, and that the positive values
of the square roots are taken throughout; the sequences can then be continued
as far as desired, all their terms will be fully determined, and their values will be positive and real. The following observations immediately present themselves:
\par
I. If $a=b$, all the terms of both sequences will be $=a=b$.
\par
II. If, however, $a$, $b$ are unequal, then $(a^{\prime}-b^{\prime})(a^{\prime}+b^{\prime})=\tfrac14(a-b)^2$, whence
it follows that $b^{\prime}<a^{\prime}$; likewise, $b^{\prime\prime}<a^{\prime\prime}$, $b^{\prime\prime\prime}<a^{\prime\prime\prime}$, etc., that is, every term of the lower sequence will be smaller than the corresponding term of the upper sequence. In this case
we shall therefore also assume $b<a$.
\par
\Needspace{13\baselineskip}
III. Under the same assumption, $a^{\prime}<a$, $b^{\prime}>b$; $a^{\prime\prime}<a^{\prime}$, $b^{\prime\prime}>b^{\prime}$, etc.; thus the upper
sequence steadily decreases and the lower steadily increases. It is therefore evident
that each has a limit; these limits are conveniently denoted by $a^{\infty}$, $b^{\infty}$.
\par
\Needspace{19\baselineskip}
IV. Finally, from $\frac{a^{\prime}-b^{\prime}}{a-b}=\frac{(a-b)}{4(a^{\prime}+b^{\prime})}=\frac{a-b}{2(a+b)+4b^{\prime}}$ it follows that \hfill\\{}
$a^{\prime}-\nobreak{}b^{\prime}<\nobreak{}\tfrac12(a-\nobreak{}b)$;
likewise, $a^{\prime\prime}-b^{\prime\prime}<\tfrac12(a^{\prime}-b^{\prime})$, etc. It follows that $a-b$, $a^{\prime}-b^{\prime}$,
\SourceLeaf{371}
$a^{\prime\prime}-b^{\prime\prime}$, $a^{\prime\prime\prime}-b^{\prime\prime\prime}$, etc. form a steadily decreasing sequence whose
limit is $=0$. Hence $a^{\infty}=b^{\infty}$, that is, the upper and lower sequences will have the same
limit, the former always remaining greater than it and the latter smaller.
\par
We call this limit the \textit{arithmetic–geometric mean between $a$ and $b$},
and denote it by $\mathrm{M}(a,b)$.
\Needspace{35\baselineskip}
\AGMArticle{2}
The roots of the equation $xx-2ax+bb=0$ will be positive real numbers provided
$a\geqq b$; their arithmetic mean will be $a$ and their geometric mean $b$. Thus, if
one root, namely the larger if they are unequal, is denoted by ${}^{\prime}\!a$, and the other by ${}^{\prime}\!b$, ${}^{\prime}\!a$ can be regarded as the term of the upper sequence preceding $a$, and similarly ${}^{\prime}\!b$ as the term of the lower sequence preceding $b$. Likewise, if the roots are denoted as follows,
\begingroup\fontsize{9}{11}\selectfont
\begingroup\setlength{\arraycolsep}{2pt}
\[
\begin{array}{@{}lllll@{}}
\mathrm{equation}&xx-2\,{}^{\prime}\!ax+{}^{\prime}\!b\,{}^{\prime}\!b=0&\mathrm{larger\ root\ denoted\ by}&{}^{\prime\prime}\!a&\mathrm{smaller\ by}\ {}^{\prime\prime}\!b\\[6pt]
&xx-2\,{}^{\prime\prime}\!ax+{}^{\prime\prime}\!b\,{}^{\prime\prime}\!b=0&&{}^{\prime\prime\prime}\!a&\hfill{}^{\prime\prime\prime}\!b\\[6pt]
&xx-2\,{}^{\prime\prime\prime}\!ax+{}^{\prime\prime\prime}\!b\,{}^{\prime\prime\prime}\!b=0&&{}^{\prime\prime\prime\prime}\!a&\hfill{}^{\prime\prime\prime\prime}\!b
\end{array}
\]\endgroup
\endgroup
${}^{\prime}\!a$, ${}^{\prime\prime}\!a$, ${}^{\prime\prime\prime}\!a$, etc. can be regarded as the continuation of the upper sequence to the left, and ${}^{\prime}\!b$, ${}^{\prime\prime}\!b$, ${}^{\prime\prime\prime}\!b$, etc. as the continuation of the lower sequence. There are thus now
two sequences that can be continued indefinitely in both directions:
\[
\begin{array}{@{}ll@{}}
.\,.\,.\,.\ {}^{\prime\prime\prime\prime}\!a,\;{}^{\prime\prime\prime}\!a,\;{}^{\prime\prime}\!a,\;{}^{\prime}\!a,\; a,\; a^{\prime},\; a^{\prime\prime},\; a^{\prime\prime\prime},\; a^{\prime\prime\prime\prime}\ .\,.\,.\,.\,.&\mathrm{(I)}\\[6pt]
.\,.\,.\,.\ {}^{\prime\prime\prime\prime}\!b,\;{}^{\prime\prime\prime}\!b,\;{}^{\prime\prime}\!b,\;{}^{\prime}\!b,\; b,\; b^{\prime},\; b^{\prime\prime},\; b^{\prime\prime\prime},\; b^{\prime\prime\prime\prime}\ .\,.\,.\,.\,.&\mathrm{(II)}
\end{array}
\]
\Needspace{32\baselineskip}
\par Every term of sequence (I) will therefore be greater than the corresponding term of sequence (II); the former steadily decreases from left to right and increases
from right to left; the latter steadily increases from left to right and decreases in the opposite direction.
To the right, both sequences have the same limit; to the left, however, (I)
increases beyond every bound, while (II) has the limit $0$ (unless all the terms of both sequences are equal). For ${}^{\prime}\!a=\nobreak{}a+\nobreak{}\surd(aa-bb)$; ${}^{\prime}\!b=a-\surd(aa-bb)$;
hence ${}^{\prime}\!a\,{}^{\prime}\!a-{}^{\prime}\!b\,{}^{\prime}\!b=4a\surd(aa-bb)>4(aa-bb)$, and likewise ${}^{\prime\prime}\!a\,\allowbreak {}^{\prime\prime}\!a-{}^{\prime\prime}\!b\,\allowbreak {}^{\prime\prime}\!b>4({}^{\prime}\!a\,\allowbreak {}^{\prime}\!a-{}^{\prime}\!b\,\allowbreak {}^{\prime}\!b)$,
etc. It is therefore evident that the sequence $aa-bb$, ${}^{\prime}\!a\,{}^{\prime}\!a-{}^{\prime}\!b\,{}^{\prime}\!b$, ${}^{\prime\prime}\!a\,{}^{\prime\prime}\!a-{}^{\prime\prime}\!b\,{}^{\prime\prime}\!b$, etc., and consequently also
$a$, ${}^{\prime}\!a$, ${}^{\prime\prime}\!a$, etc., can exceed every bound; $\frac{{}^{\prime}\!b}{b}=\frac{b}{{}^{\prime}\!a}<\frac{b}{a}$, and likewise $\frac{{}^{\prime\prime}\!b}{{}^{\prime}\!b}<\frac{{}^{\prime}\!b}{{}^{\prime}\!a}$, etc.,
that is, $\frac{{}^{n+1}\!b}{{}^{n}\!b}$ can be made smaller than any bound by increasing $n$, and consequently the limit
of the sequence $b$, ${}^{\prime}\!b$, ${}^{\prime\prime}\!b$, etc. is $=0$.
\Needspace{9\baselineskip}
\SourceLeaf{372}
\par 
The following theorem is so evident from the definition of the arithmetic–geometric mean
that no further explanation is now needed:

\textsc{Theorem.}\quad \textit{The mean between any corresponding terms of sequences I, II is the same as that between $a$ and $b$.}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN}
\Needspace{32\baselineskip}
\AGMArticle{3}

To show more clearly how rapidly sequences (I) and (II) approach their limit
to the right, and how the former increases and the latter decreases to the left,
we give a few examples here:

\Needspace{20\baselineskip}\begin{center}\textit{Example} 1.\quad $a=1,\ b=0{,}2$\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[

\]\endgroup

Here $a^{\mathrm V}$, $b^{\mathrm V}$ first differ in the $23^{\mathrm{rd}}$ digit;
${}^{\mathrm V}b$ is smaller than $(\frac{1}{10})^{40}$;
${}^{\prime\prime\prime\prime}a$, ${}^{\mathrm V}a$, ${}^{\mathrm{VI}}a$, etc.
form, for practical purposes, a geometric sequence whose common ratio is $=2$.

\Needspace{20\baselineskip}\begin{center}\textit{Example} 2.\quad $a=1,\ b=0{,}6$.\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[%
\]\endgroup

\Needspace{35\baselineskip}
\AGMArticle{4}

In addition to the sequences
\[
\begin{array}{l}
.\;.\;.{}^{\prime\prime\prime}a,\;{}^{\prime\prime}a,\;{}^{\prime}a,\; a,\; a^{\prime},\; a^{\prime\prime},\; a^{\prime\prime\prime}.\;.\;.\\[6pt]
.\;.\;.{}^{\prime\prime\prime}b,\;{}^{\prime\prime}b,\;{}^{\prime}b,\; b,\; b^{\prime},\; b^{\prime\prime},\; b^{\prime\prime\prime}.\;.\;.
\end{array}
\]
let there be two others,
\[
%
\]
formed in the same way; and let us suppose that two terms of the latter are
\textit{proportional} to two terms of the former, for example, $a:b=c:d$, or $a:c=b:d=1:n$.
Then all the terms of I will stand to the terms of III, and all those of II to those of IV
(taken in corresponding positions relative to $a$, $b$, $c$, $d$) in the same ratio; thus
\SourceLeaf{374}
\[
\begin{gathered}c^{\prime}=na^{\prime},\quad c^{\prime\prime}=na^{\prime\prime},\quad c^{\prime\prime\prime}=na^{\prime\prime\prime},\\ {}^{\prime}c={}^{\prime}an,\quad d^{\mathrm V}=nb^{\mathrm V},\quad{}^{\mathrm V}d={}^{\mathrm V}bn\end{gathered}
\]
It follows easily that the limit of sequences I, II will also stand to the limit of sequences
III, IV as $1$ to $n$, or, in general, $\mathrm M(na,nb)=n\mathrm M(a,b)$.
Consequently, in general, $\mathrm M(a,b)=a\mathrm M(1,\frac{b}{a})=b\mathrm M(\frac{a}{b},1)$.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN}
\Needspace{36\baselineskip}
\AGMArticle{5}

\textsc{Problem.}\quad \textit{Express the arithmetic–geometric mean between the number $1+x$, greater than unity, and unity as a series in powers of $x$.}

\textit{Solution.}\quad Since $\mathrm M(1,1)=1$, let us assume
\[
\mathrm M(1+x,1)=1+h^{\prime}x+h^{\prime\prime}x^2+h^{\prime\prime\prime}x^3+h^{\prime\prime\prime\prime}x^4+\text{etc.}
\]
where $h^{\prime}$, $h^{\prime\prime}$, $h^{\prime\prime\prime}$, $h^{\prime\prime\prime\prime}$ are constant coefficients independent of $x$.
Let $x=\nobreak{}2t+\nobreak{}tt$; then
\[
\begin{aligned}&\mathrm M(1+x,1)=\mathrm M(1+t+\tfrac12tt,\ 1+t)\\&=(1+t)\mathrm M(1+\frac{\tfrac12tt}{1+t},1).\end{aligned}
\]
Hence
\[
\begin{aligned}
&1+h^{\prime}(2t+tt)+h^{\prime\prime}(2t+tt)^2+h^{\prime\prime\prime}(2t+tt)^3+\text{etc.}\\[6pt]
={}&1+t+h^{\prime}(\tfrac12tt)+h^{\prime\prime}\frac{\tfrac14t^4}{1+t}+h^{\prime\prime\prime}\frac{\tfrac18t^6}{(1+t)^2}+\text{etc.}
\end{aligned}
\]
\Needspace{29\baselineskip}
This gives the equations
\[
\begin{aligned}
2h^{\prime}&=1\\[6pt]
4h^{\prime\prime}+h^{\prime}&=\tfrac12h^{\prime}\\[6pt]
8h^{\prime\prime\prime}+4h^{\prime\prime}&=0\\[6pt]
16h^{\prime\prime\prime\prime}+12h^{\prime\prime\prime}+h^{\prime\prime}&=\tfrac14h^{\prime\prime}\\[6pt]
32h^{\mathrm V}+32h^{\prime\prime\prime\prime}+6h^{\prime\prime\prime}&=-\tfrac14h^{\prime\prime}\\[6pt]
64h^{\mathrm{VI}}+80h^{\mathrm V}+24h^{\prime\prime\prime\prime}+h^{\prime\prime\prime}&=\tfrac14h^{\prime\prime}+\tfrac18h^{\prime\prime\prime}\\[6pt]
128h^{\mathrm{VII}}+192h^{\mathrm{VI}}+80h^{\mathrm V}+8h^{\prime\prime\prime\prime}&=-\tfrac14h^{\prime\prime}-\tfrac28h^{\prime\prime\prime}\\[6pt]
256h^{\mathrm{VIII}}+448h^{\mathrm{VII}}+240h^{\mathrm{VI}}+40h^{\mathrm V}+h^{\prime\prime\prime\prime}&=\tfrac14h^{\prime\prime}+\tfrac38h^{\prime\prime\prime}+\tfrac1{16}h^{\prime\prime\prime\prime}
\end{aligned}
\]
etc.\quad whence
\[
\begin{gathered}h^{\prime}=\tfrac12,\quad h^{\prime\prime}=-\tfrac1{16},\quad h^{\prime\prime\prime}=\tfrac1{32},\\ h^{\prime\prime\prime\prime}=-\tfrac{21}{1024},\quad h^{\mathrm V}=\tfrac{31}{2048},\quad h^{\mathrm{VI}}=-\tfrac{195}{16384}\end{gathered}
\]
Hence
\[
\begin{aligned}&\mathrm M(1+x,1)=1+\tfrac12x-\tfrac1{16}xx+\tfrac1{32}x^3\\&\quad-\tfrac{21}{1024}x^4+\tfrac{31}{2048}x^5-\tfrac{195}{16384}x^6\ \text{etc.}\end{aligned}
\]
Moreover, it is readily seen that the mean between $1$ and the number
\SourceLeaf{375}
\(1-x\), less than unity, will be \(1-h^{\prime}x+h^{\prime\prime}xx-h^{\prime\prime\prime}x^3+\text{etc.}=1-\frac12x-\frac1{16}xx-\frac1{32}x^3-\frac{21}{1024}x^4-\text{etc.}\)
Since these coefficients show no obvious law, we pass over these series
and try another path, which will yield greater success.

\Needspace{29\baselineskip}
\AGMArticle{6}

\textsc{Problem.} \textit{Express the arith.–geom. mean between \(1+x\) and \(1-x\) as a series in powers of \(x\).}

\textit{Solution.} Since
\[
\mathrm{M}(1+x,1-x)=(1-x)\mathrm{M}(1+\frac{2x}{1-x},1)
\]
the series of the preceding article immediately gives, on substituting \(\frac{2x}{1-x}\) for \(x\) there,
\[
\begin{aligned}&\mathrm{M}(1+\frac{2x}{1-x},1)=1+x+\frac34xx+\frac34x^3\\&\quad+\frac{43}{64}x^4+\frac{43}{64}x^5+\frac{161}{256}x^6+\text{etc.}\end{aligned}
\]
and hence
\[
\mathrm{M}(1+x,1-x)=1-\frac14xx-\frac5{64}x^4-\frac{11}{256}x^6+\text{etc.}
\]

\Needspace{31\baselineskip}
The coefficients of this series can also be obtained independently of the series of the preceding article by the following method. Let \(x=\frac{2t}{1+tt}\); then
\[
\begin{aligned}&\mathrm{M}(1+x,1-x)=\mathrm{M}(\frac{1-tt}{1+tt},1)\\&=\frac1{1+tt}\mathrm{M}(1+tt,1-tt)\end{aligned}
\]
Hence, on setting
\[
\mathrm{M}(1+x,1-x)=1+\alpha xx+\beta x^4+\gamma x^6+\delta x^8+\text{etc.}
\]
(for it is self-evident that powers of \(x\) with odd exponent do not occur), the result will be
\[
\begin{aligned}
&(1+tt)\{1+\alpha(\frac{2t}{1+tt})^2+\beta(\frac{2t}{1+tt})^4\\&\quad+\gamma(\frac{2t}{1+tt})^6+\delta(\frac{2t}{1+tt})^8+\text{etc.}\}\\[6pt]
&\qquad=1+\alpha t^4+\beta t^8+\gamma t^{12}+\delta t^{16}+\text{etc.}
\end{aligned}
\]
\Needspace{29\baselineskip}
This gives the equations
\[
\begin{aligned}
1+4\alpha&=0\\&\qquad\text{whence }\alpha=-\frac14\\[6pt]
-4\alpha+16\beta&=\alpha\\&\qquad\beta=-\frac5{64}\\[6pt]
4\alpha-48\beta+64\gamma&=0\\&\qquad\gamma=-\frac{11}{256}\\[6pt]
-4\alpha+96\beta-320\gamma+256\delta&=\beta\\&\qquad\delta=-\frac{29}{1024}-\frac5{16384}=-\frac{469}{16384}\\[6pt]
&\text{etc.}\qquad\text{etc.}
\end{aligned}
\]
\Needspace{23\baselineskip}
In this series too, the coefficients follow no simple law; but if unity is divided by
that series, the result is
\SourceLeaf{376}
\[
\begin{aligned}&\frac1{\mathrm{M}(1+x,1-x)}=1+\frac14xx+\frac9{64}x^4+\frac{25}{256}x^6\\&\quad+\frac{1225}{16384}x^8+\text{etc.}\end{aligned}
\]
where we see at first sight that the coefficients are the squares of the roots
\(\frac12,\allowbreak \ \frac12.\frac34,\allowbreak \ \frac12.\frac34.\frac56,\allowbreak \ \frac12.\frac34.\frac56.\frac78\),
and thus proceed according to a very simple law. But the method by
which we have reached this very beautiful conclusion has only the force
of an inductive inference; we propose to raise it to the level of certainty
in the following investigations.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN}
\Needspace{39\baselineskip}
\AGMArticle{7}

On setting
\[
\frac1{\mathrm{M}(1+x,1-x)}=1+Axx+Bx^4+Cx^6+\text{etc.}
\]
and, as in the preceding article, \(x=\frac{2t}{1+tt}\), we have
\[
\begin{aligned}
&1+A(\frac{2t}{1+tt})^2+B(\frac{2t}{1+tt})^4\\&\quad+C(\frac{2t}{1+tt})^6+D(\frac{2t}{1+tt})^8+\text{etc.}\\[6pt]
&=1+tt+At^4+At^6+Bt^8+Bt^{10}\\&\quad+Ct^{12}+Ct^{14}+Dt^{16}+Dt^{18}+\text{etc.}
\end{aligned}
\]
whence the equations
\[
\begin{aligned}
4A&=1\\[6pt]
-8A+16B&=A\\[6pt]
12A-64B+64C&=A\\[6pt]
-16A+160B-384C+256D&=B\qquad\text{etc.}
\end{aligned}
\]
\Needspace{31\baselineskip}
and hence \(A=\frac14,\allowbreak \ B=\frac14.\frac9{16},\allowbreak \ C=\frac14.\frac9{16}.\frac{25}{36},\allowbreak \ D=\frac14.\frac9{16}.\frac{25}{36}.\frac{49}{64}\), as above;
but the basis of the law would be more laborious to deduce from this, so we prefer the following method. From the equation
\[
\begin{aligned}&\frac{2t}{1+tt}+A(\frac{2t}{1+tt})^3+B(\frac{2t}{1+tt})^5+\text{etc.}\\&=2t(1+At^4+Bt^8.\;.\;.)\end{aligned}
\]
the following equations result:
\[
\begin{array}{@{}rcl@{\quad}r@{}}
1&=&1&[1]\\[6pt]
0&=&1-4A&[2]\\[6pt]
A.&=&1-12A+16B&[3]\\[6pt]
0&=&1-24A+80B-64C&[4]\\[6pt]
B&=&1-40A+240B-448C+256D&[5]\\[6pt]
0&=&1-60A+560B-1792C+2304D-1024E&[6]
\end{array}
\]
\SourceLeaf{377}
\Needspace{40\baselineskip}
whose coefficients are readily brought under a general formula: namely, the \(n^{\mathrm{th}}\) equation will be
\[
\begin{aligned}
M={}&1-4A\times\frac{n.n-1}{1.2}\\&\quad+16B\times\frac{n+1.n.n-1.n-2}{1.2.3.4}\\&\quad-64C\times\frac{n+2.n+1.n.n-1.n-2.n-3}{1.2.3.4.5.6}\\[6pt]
&+256D\times\frac{n+3.n+2.n+1.n.n-1.n-2.n-3.n-4}{1.2.3.4.5.6.7.8}-\text{etc.}
\end{aligned}
\]
where \(M\) will be either \(=0\) (when \(n\) is even), or equal to the \(\frac12(n+1)^{\mathrm{th}}\) term of the series
\(1,\ A,\ B,\ C,\ D\) etc. (when \(n\) is odd). From these equations we now deduce the following new ones\HistoricalNote{27}.
\[
\begin{aligned}
\relax [2],\quad&0=1-4A\\[6pt]
4[3]-[1],\quad&4A-1=3-48A+64B\\[6pt]
9[4]-4[2],\quad&0=5-200A+720B-576C\\[6pt]
16[5]-9[3],\quad&16B-9A=7-532A+3696B-7168C\\&\quad+4096D\\[6pt]
25[6]-16[4],\quad&0=9-1116A+12720B\\&\quad-43776C+57600D-25600E
\end{aligned}
\]
\Needspace{41\baselineskip}
etc., where the coefficients are readily brought under a general law. Namely, the \(n^{\mathrm{th}}\) equation will be
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]&=(2n-1)(1-4A\times\frac{3nn-3n+2}{1.2}
\\&\quad+16B\times\frac{n.n-1.5nn-5n+6}{1.2.3.4}\\[6pt]
&-16C\times\frac{n+1.n.n-1.n-2.7nn-7n+12}{1.2.3.4.5.6}\\[6pt]
&+64D\times\frac{n+2.n+1.n.n-1.n-2.n-3.9nn-9n+20}{1.2.3.4.5.6.7.8}-\text{etc.})\quad\text{\textsuperscript{**)}}
\end{aligned}
\]\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{\csname HistoricalNoteText28\endcsname}\endgroup
where the progression of the factors is evident (that is, besides the simple factors, each coefficient contains a quadratic factor of the form\hfill\\{}
\(knn-\nobreak{}kn+\nobreak{}\frac14(kk-\nobreak{}1)\)). These equations
are expressed more simply in the following way, by dividing each right-hand side into two
parts (except in the first equation, which is retained unchanged):
\[
\begin{aligned}
0&=1-4A\\[6pt]
4A-1&=\{3-36A\\[6pt]
&\phantom{=\{}-12A+64B\}\\[6pt]
0&=\{5-180A+400B\\[6pt]
&\phantom{=\{}-20A+320B-576C\}\\[6pt]
16B-9A&=\{7-504A+2800B-3136C\\[6pt]
&\phantom{=\{}-28A+896B-4032C+4096D\}\\[6pt]
0&=\{9-1080A+10800B-28224C+20736D\\[6pt]
&\phantom{=\{}-36A+1920B-15552C+36864D-25600E\}
\end{aligned}
\]
\SourceLeaf{378}
\Needspace{39\baselineskip}
namely, in general, the \(n^{\mathrm{th}}\) equation
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]
&=(2n-1)\Biggl\{\begin{aligned}
1&-3.4A\frac{n. n-1}{1.2}
\\&\quad+5.16B\frac{n+1. n. n-1. n-2}{1.2.3.4}
\\&\quad-7.64C\frac{n+2. n+1.\;.\;.\;. n-3}{1.2.\;.\;.6}\\[6pt]
&-4A\frac{2}{1.2}
\\&\quad+16B\frac{n. n-1.16}{1.2.3.4}
\\&\quad-64C\frac{n+1. n. n-1. n-2.54}{1.2.3.4.5.6}
\end{aligned}\\[6pt]
&\qquad\begin{aligned}
&.\;.\;.\;.\;.\pm k.2^{k-1}K
\frac{n+\frac{k-3}{2}. n+\frac{k-5}{2}. n+\frac{k-7}{2}.\;.\;. n-\frac{k-1}{2}}
{1.2.3.\;.\;.\;. k-1}.\;.\;.\\[6pt]
&.\;.\;.\;.\;.\pm 2^{k-1}K
\frac{n+\frac{k-5}{2}. n+\frac{k-7}{2}.\;.\;.\;. n-\frac{k-3}{2}.\frac14(k-1)^3}
{1.2.\;.\;.\;.\;.\;.\;.\;.\;. k-1}.\;.\;.
\end{aligned}\Biggr\}
\end{aligned}
\]
where \(k\) denotes any odd number without restriction, so that the equations take the form
\[
\begin{aligned}
0&=1-4A\\[6pt]
4A-1&=3(1-4A)-4(9A-16B)\\[6pt]
0&=5(1-4A)-20(9A-16B)+16(25B-36C)\\[6pt]
16B-9A&=7(1-4A)-56(9A-16B)+112(25B-36C)\\&\quad-64(49C-64D)\\[6pt]
0&=9(1-4A)-120(9A-16B)\\&\quad+432(25B-36C)-576(49C-64D)\\[6pt]
&\qquad+256(81D-100E)
\end{aligned}
\]
\Needspace{38\baselineskip}
etc., and in general the \(n^{\mathrm{th}}\) equation
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]
&=(2n-1)(1-4A)\\&\quad-4\frac{2n-1. n. n-1}{1.2.3}(9A-16B)\\&\quad+16\frac{2n-1. n+1. n. n-1. n-2}{1.2.3.4.5}(25B-36C)\\[6pt]
&\qquad-64\frac{2n-1. n+2. n+1. n. n-1. n-2. n-3}{1.2.3.4.5.6.7}(49C-64D)+\text{etc.}
\end{aligned}
\]
where the universality of the evident law follows directly from the calculation. From this, however, it is clear
that necessarily
\[
\begin{gathered}0=1-4A,\quad 0=9A-16B,\quad 0=25B-36C,\\[6pt]
0=49C-64D,\quad 0=81D-100E\end{gathered}
\]
\textit{etc. to infinity,} and thus
\[
\begin{gathered}A=\tfrac14,\\ B=\tfrac14.\tfrac9{16},\\[6pt]
C=\tfrac14.\tfrac9{16}.\tfrac{25}{36},\\[6pt]
D=\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{64},\\[6pt]
E=\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{64}.\tfrac{81}{100}\end{gathered}
\]
\textit{and so on to infinity.} Q.~E.~D.
\SourceLeaf{379}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN}
\Needspace{43\baselineskip}
\AGMArticle{8}
If we set
\[
1+\tfrac14xx+\tfrac14.\tfrac9{16}x^4
+\tfrac14.\tfrac9{16}.\tfrac{25}{36}x^6+\text{etc.}=y
\]
then
\[
\begin{aligned}&\tfrac12xx+\tfrac14.\tfrac94x^4\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{6}x^6\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{8}x^8
+\text{etc.}=\frac{x\mathrm{d}y}{\mathrm{d}x}\end{aligned}
\]
and
\[
\begin{aligned}&xx+\tfrac14.9x^4+\tfrac14.\tfrac9{16}.25x^6\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{36}.49x^8+\text{etc.}\\&=\frac{xx\mathrm{dd}y}{\mathrm{d}x^2}+\frac{x\mathrm{d}y}{\mathrm{d}x}\end{aligned}
\]
whence it follows directly that
\[
\frac{xx\mathrm{dd}y}{\mathrm{d}x^2}+3\frac{x\mathrm{d}y}{\mathrm{d}x}+y
=\frac1{xx}\left(xx\frac{\mathrm{dd}y}{\mathrm{d}x^2}+\frac{x\mathrm{d}y}{\mathrm{d}x}\right)
\]
or
\[
(x^3-x)\frac{\mathrm{dd}y}{\mathrm{d}x^2}
+(3xx-1)\frac{\mathrm{d}y}{\mathrm{d}x}+xy=0
\]
In this way, therefore, our arithmetic–geometric means have been reduced to integral quantities
and supply a particular solution of this differential equation of the second order.

\Needspace{12\baselineskip}
The complete integral of the same equation is
\(\dfrac{\mathfrak{A}}{\mathrm{M}(1+x,\,1-x)}+\dfrac{\mathfrak{B}}{\mathrm{M}(1,x)}\).

\Needspace{32\baselineskip}
Let \(\varphi\) be an arbitrary angle. The value of the integral
\(\int\cos\varphi^2\mathrm{d}\varphi\), from \(\varphi=0\) to
\(\varphi=\pi\), will be, as is commonly known, \(=\tfrac12\pi\); in the same way,
the value of the integral \(\int\cos\varphi^4\mathrm{d}\varphi\) between the same limits is
\(=\tfrac12.\tfrac34\pi\); the value of the integral is given by
\(\int\cos\varphi^6\mathrm{d}\varphi=\tfrac12.\tfrac34.\tfrac56\pi\)
etc. --- finally, as is self-evident, \(\int\mathrm{d}\varphi=\pi\).
Hence it is clear that the value of the integral
\[
\begin{aligned}&\int\mathrm{d}\varphi\times
\bigl(1+\tfrac12x^2\cos\varphi^2\\&\quad+\tfrac12.\tfrac34x^4\cos\varphi^4\\&\quad+\tfrac12.\tfrac34.\tfrac56x^6\cos\varphi^6+\text{etc.}\bigr)\end{aligned}
\]
or of this one, \(\int\dfrac{\mathrm{d}\varphi}{\surd(1-xx\cos\varphi^2)}\),
is \(=\pi y\) if it is taken from \(\varphi=0\) to \(\varphi=\pi\),
regarding the quantity \(x\) as constant.

\Needspace{25\baselineskip}
Now if the function \(\dfrac1{\surd(1-xx\cos\varphi^2)}\) is supposed to be expanded into a series of the form
\[
P+2Q\cos2\varphi+2R\cos4\varphi+2S\cos6\varphi+\text{etc.}
\]
so that the coefficients \(P,Q,R,S\) etc. depend on \(x\) alone, the complete value
of the integral given above will be
\[
P\varphi+Q\sin2\varphi+\tfrac12R\sin4\varphi+\tfrac13S\sin6\varphi
+\text{etc.}+\text{Const.}
\]
\SourceLeaf{380}
\Needspace{31\baselineskip}
and thus the value within the limits previously stated will be $=P\varphi$, whence $y=P$. We now observe
that, since $\frac{1}{y}=\mathrm{M}(1+x,1-x)$, it is also the case that
$\frac{1}{y}=\mathrm{M}(1,\surd(1-xx))$. From this the following more general theorem is very readily derived:
If an expression of the form
$\frac{\alpha}{\surd(\beta-\gamma\cos\varphi^{2})}=W$
is expanded into a series proceeding according to cosines of the angles $2\varphi$, $4\varphi$, $6\varphi$ etc.,
and its constant term is denoted by $P$, while the maximum
and minimum values of $W$ (namely $\frac{\alpha}{\surd(\beta-\gamma)}$ and
$\frac{\alpha}{\surd\beta}$) are denoted by $v,v^{\prime}$, then $\frac{1}{P}$ will be the arithmetic–geometric mean between $\frac{1}{v}$ and $\frac{1}{v^{\prime}}$. In the first instance,
the preceding arguments apply only to the case where $\gamma$ is a positive
quantity; but they extend very readily also to the case where $\gamma$ is negative.
For in this case the result is $W=\frac{\alpha}{\surd(\beta-\gamma+\gamma\cos\psi^{2})}$
on setting $\psi=90-\varphi$; whence $\frac{1}{P}$ is the mean between
$\frac{\surd\beta}{\alpha}$ and $\frac{\surd(\beta-\gamma)}{\alpha}$. As above.
\Needspace{28\baselineskip}
Moreover, it is readily seen that the same theorem extends without any change also to expressions of the form $\frac{\alpha}{\surd(\beta+\gamma\cos\varphi)}$, namely, that
$\frac{1}{\text{Const. term}}$ becomes
\[
\begin{gathered}\\=\mathrm{M}\left(\frac{1}{\text{max. value}},\frac{1}{\text{min. value}}\right)\\=\mathrm{M}\left(\frac{\surd(\beta-\gamma)}{\alpha},
                 \frac{\surd(\beta+\gamma)}{\alpha}\right)\end{gathered}
\]
for functions of this kind will be reduced to the form
$\frac{\alpha}{\surd(\beta-\gamma+2\gamma\cos\psi^{2})}$, entirely similar to the one of which we have just spoken,
if we write $\varphi=2\psi$\HistoricalNote{29}.

\Needspace{24\baselineskip}
Finally, we point out that a much more general proof of these same theorems
will be given below from more natural principles; moreover, we shall soon also show how to obtain all
the remaining coefficients $Q,R,S$ etc. by equally convenient methods.
Here this inquiry will also serve to make these investigations dearer to those who,
while having no taste for the sublimity and divine beauty of eternal truths, know
how to judge their worth solely by the use they can bring to the branches of
applied mathematics. Everyone knows how useful
an expansion of the coefficients $P,Q,R,S$ etc. as rapid as the one that follows from these principles
is in physical astronomy, or the theory of planetary perturbations.

\par\begin{center}\rule{.15\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small TRANSCENDENTAL FUNCTIONS}
\pdfbookmark[0]{PART II. TRANSCENDENTAL FUNCTIONS}{en-agm-pars2}\hypertarget{en-agm-pars2}{}\zlabel{en-agm-pars2}
\SourceLeaf{381}
\begin{center}
\textbf{PART II.}\par
\textbf{ON THE TRANSCENDENTAL FUNCTIONS ARISING FROM THE DIFFERENTIATION}\par
\textbf{OF ARITHMETIC–GEOMETRIC MEANS.}
\end{center}
\par\begin{center}\rule{.15\linewidth}{.4pt}\end{center}
\Needspace{43\baselineskip}
\AGMArticle{9}
Let
\[
\left\{\begin{array}{llllll}
x,&x^{\prime},&x^{\prime\prime},&x^{\prime\prime\prime}\; .\; .\; .\; .&&\text{(I)}\\[6pt]
y,&y^{\prime},&y^{\prime\prime},&y^{\prime\prime\prime}\; .\; .\; .\; .&&\text{(II)}
\end{array}\right.
\]
be progressions formed in the same way as the progressions in Article 1, namely so that each term in
$\left\{\begin{array}{c}\mathrm{I}\\\mathrm{II}\end{array}\right\}$ is the
$\left\{\begin{array}{c}\text{arithmetic}\\\text{geometric}\end{array}\right\}$
mean between the two preceding terms, and thus $x^{\infty}=y^{\infty}=\mathrm{M}(x,y)$:
it is clear that all these quantities, and hence also their limit, are functions
of the two variables $x,y$, and change as soon as either or both of these
undergo a change. Here we shall speak only of infinitely small changes.
\Needspace{24\baselineskip}
It follows, therefore, that
\[
\begin{aligned}&\mathrm{d}x^{\prime}=\tfrac12\mathrm{d}x+\tfrac12\mathrm{d}y,\\&
\mathrm{d}y^{\prime}=\tfrac12\surd\frac{y}{x}. \mathrm{d}x
+\tfrac12\surd\frac{x}{y}. \mathrm{d}y\\&=\tfrac12\frac{y^{\prime}}{x}\mathrm{d}x+\tfrac12\frac{y^{\prime}}{y}\mathrm{d}y\end{aligned}
\]
and. similarly
\[
\begin{aligned}&\mathrm{d}x^{\prime\prime}=\tfrac12\mathrm{d}x^{\prime}+\tfrac12\mathrm{d}y^{\prime},\\&
\mathrm{d}y^{\prime\prime}=\tfrac12\frac{y^{\prime\prime}}{x^{\prime}}. \mathrm{d}x^{\prime}
+\tfrac12\frac{y^{\prime\prime}}{y^{\prime}}\mathrm{d}y^{\prime}\quad\text{etc.}\end{aligned}
\]
In this way the differentials of all the terms in I and II could be expressed through the differentials of
$x,y$ by substitutions; but the law of the progression would emerge in a very
obscure form. To bring it before our eyes as clearly as possible, we shall use the following
abbreviations: we shall write
\Needspace{20\baselineskip}
\SourceLeaf{382}
\[
\begin{array}{lll}
\dfrac{\mathrm{d}x}{x}+\dfrac{\mathrm{d}y}{y}=f,&
\dfrac{\mathrm{d}x^{\prime}}{x^{\prime}}+\dfrac{\mathrm{d}y^{\prime}}{y^{\prime}}=f^{\prime},&
\dfrac{\mathrm{d}x^{\prime\prime}}{x^{\prime\prime}}+\dfrac{\mathrm{d}y^{\prime\prime}}{y^{\prime\prime}}=f^{\prime\prime}\quad\mathrm{etc.}\\[7pt]
\dfrac{\mathrm{d}x}{x}-\dfrac{\mathrm{d}y}{y}=g,&
\dfrac{\mathrm{d}x^{\prime}}{x^{\prime}}-\dfrac{\mathrm{d}y^{\prime}}{y^{\prime}}=g^{\prime},&
\dfrac{\mathrm{d}x^{\prime\prime}}{x^{\prime\prime}}-\dfrac{\mathrm{d}y^{\prime\prime}}{y^{\prime\prime}}=g^{\prime\prime}\quad\mathrm{etc.}
\end{array}
\]
\Needspace{34\baselineskip}
whence it follows at once that
\[
\begin{aligned}
f^{\prime}&=\tfrac12\left(\frac{\mathrm{d}x}{x^{\prime}}+\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{x^{\prime}}+\frac{\mathrm{d}y}{y}\right)\\&=f+\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})+\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(y-x^{\prime})\\[7pt]
&=f+\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})-\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(x-x^{\prime})\\&=f+\tfrac12 g\frac{x-x^{\prime}}{x^{\prime}}
\end{aligned}
\]
and in precisely the same way
\[
f^{\prime\prime}=f^{\prime}+\tfrac12 g^{\prime}\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}},\quad
f^{\prime\prime\prime}=f^{\prime\prime}+\tfrac12 g^{\prime\prime}\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}\quad\mathrm{etc.}
\]
\Needspace{27\baselineskip}
Similarly,
\[
\begin{aligned}&g^{\prime}=\tfrac12\left(\frac{\mathrm{d}x}{x^{\prime}}-\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{x^{\prime}}-\frac{\mathrm{d}y}{y}\right)\\&=\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})+\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(y-x^{\prime})\\&=\tfrac12 g\left(\frac{x-x^{\prime}}{x^{\prime}}\right)\end{aligned}
\]
and in the same way \(g^{\prime\prime}=\tfrac12 g^{\prime}\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}},\quad
g^{\prime\prime\prime}=\tfrac12 g^{\prime\prime}\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}\) etc.
It is also clear from this that
\(f^{\prime}=f+g^{\prime},\ f^{\prime\prime}=f+g^{\prime}+g^{\prime\prime},\ f^{\prime\prime\prime}=f+g^{\prime}+g^{\prime\prime}+g^{\prime\prime\prime}\) etc.
\Needspace{25\baselineskip}
It is readily seen that the sequence
\(\frac{g^{\prime}}{g},\frac{g^{\prime\prime}}{g},\frac{g^{\prime\prime\prime}}{g}\) etc.
decreases extremely rapidly below every bound; hence we shall have, by an infinite series converging extremely rapidly,
\[
\begin{aligned}&f^\infty=f+g\Bigl\{\tfrac12\frac{x-x^{\prime}}{x^{\prime}}
+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}\\&\qquad+\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}\cdot\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}
+\mathrm{etc.}\Bigr\},\\&g^\infty=0\end{aligned}
\]\Needspace{24\baselineskip}

hence
\[
\begin{aligned}
\frac{2\mathrm{d}x^\infty}{x^\infty}
&=\frac{2\mathrm{d}y^\infty}{y^\infty}
=\frac{2\mathrm{d}\mathrm{M}(x,y)}{\mathrm{M}(x,y)}\\[7pt]
&=\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{y}\\&\quad+\left\{\frac{\mathrm{d}x}{x}-\frac{\mathrm{d}y}{y}\right\}\times
\left\{\tfrac12\frac{x-x^{\prime}}{x}+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}+\mathrm{etc.}\right\}
\end{aligned}
\]
\Needspace{28\baselineskip}
or
\[
\begin{aligned}
&\mathrm{d}\mathrm{M}(x,y)=\mathrm{M}(x,y)\times\Bigl\{\\&\quad\frac{\mathrm{d}x}{x}\times\left(\tfrac12+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}+\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}+\mathrm{etc.}\right)\\&\quad+\frac{\mathrm{d}y}{y}\times\left(\tfrac12-\tfrac14\frac{x-x^{\prime}}{x^{\prime}}-\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}-\mathrm{etc.}\right)\Bigr\}
\end{aligned}
\]
\Needspace{39\baselineskip}
\par We obtain a somewhat more convenient calculation as follows: it follows that
\[
\begin{aligned}&\frac{x-x^{\prime}}{x^{\prime}}=\frac{x-y}{x+y}=\frac{(x-y)^2}{xx-yy}\\&=\frac{(x+y)^2-4xy}{xx-yy}=4\frac{x^{\prime}x^{\prime}-y^{\prime}y^{\prime}}{xx-yy}\text{\textsuperscript{*)}}\end{aligned}
\]\footnotetext{\csname HistoricalNoteText30\endcsname}
whence follows
\[
\begin{aligned}
&\mathrm{d}\mathrm{M}(x,y)=\frac{\mathrm{M}(x,y)}{2(xx-yy)}\times\Bigl\{\\&\quad\frac{\mathrm{d}x}{x}\times\bigl(xx-yy+2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})\\&\qquad+4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})+8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}).\;.\;.\bigr)\\&\quad+\frac{\mathrm{d}y}{y}\times\bigl(xx-yy-2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})\\&\qquad-4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})-8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}).\;.\;.\bigr)\Bigr\}
\end{aligned}
\]
\Needspace{26\baselineskip}
\SourceLeaf{383}
\par 
To make the calculation as easy as possible by means of logarithms, we append the following formulas, which follow directly from the algorithm of progressions I. II:
\[
(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})=\frac{(xx-yy)^2}{16x^{\prime}x^{\prime}},\quad
x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}=\frac{(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})^2}{16x^{\prime\prime}x^{\prime\prime}}\quad\mathrm{etc.}
\]
these also show at once how rapidly our series must converge.

\par If preferred, the following formulas may also be used:
\[
x^{\prime}x^{\prime}-y^{\prime}y^{\prime}=\tfrac14(x-y)^2,\quad
x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}=\tfrac14(x^{\prime}-y^{\prime})^2\quad\mathrm{etc.}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small TRANSCENDENTAL FUNCTIONS}
\Needspace{43\baselineskip}
\AGMArticle{10}
The following examples will show how rapidly these series converge:

\Needspace{13\baselineskip}\par I. Let \(x=\surd 2,\ y=1\) (cf. Article 3). Here \(xx-yy=1\)
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rcll}
2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})&=\tfrac12(x-y)^2=&0{,}0857864376&2690\\[7pt]
4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})&=(x^{\prime}-y^{\prime})^2=&0{,}\mathord{.}\mathord{.}\mathord{.}3203980&4927\\[7pt]
8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime})&=2(x^{\prime\prime}-y^{\prime\prime})^2=&0{,}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}22&3462\\[7pt]
16(x^{\prime\prime\prime\prime}x^{\prime\prime\prime\prime}-y^{\prime\prime\prime\prime}y^{\prime\prime\prime\prime})&=4(x^{\prime\prime\prime}-y^{\prime\prime\prime})=&0{,}&\\[7pt]
\cline{2-4}
&\mathrm{Sum}\quad=&0{,}0861068379&10
\end{array}
\]
\endgroup
It follows that
\[
\begin{aligned}&\mathrm{d}\mathrm{M}(x,y)=\mathrm{M}(x,y)\times
\Bigl\{\frac{\mathrm{d}x}{2\surd 2}\times1{,}0861068379.\;.\;.\\&\quad+\frac{\mathrm{d}y}{2}\times0{,}9138931621.\;.\;.\Bigr\}\end{aligned}
\]
or, in numbers,
\[
=\mathrm{d}x\times0{,}460082\mathord{.}\mathord{.}\mathord{.}\mathord{.}
+\mathrm{d}y\times0{,}5474860839
\]
\Needspace{25\baselineskip}
\Needspace{8\baselineskip}\par II. Let
\[
\begin{gathered}x=5{,}202778+2{,}784072=7{,}986850,\\[7pt]
y=5{,}202778-2{,}784072=2{,}418706\end{gathered}
\]
where \(x,y\) are the greatest and least distances between Jupiter and Ceres (neglecting eccentricity and the inclination of the planes). Hence
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{lll}
x=7{,}9868500&y=2{,}4187060&xx-y^{\prime}y^{\prime}=59{,}\\[7pt]
x^{\prime}=5{,}2027780&y^{\prime}=4{,}395207&2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})=1{,}28\\[7pt]
x^{\prime\prime}=4{,}7989925&y^{\prime\prime}=4{,}781975&4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})=\\[7pt]
x^{\prime\prime\prime}=4{,}7904838&y^{\prime\prime\prime}=4{,}790476&8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime})=\\[7pt]
x^{\prime\prime\prime\prime}=4{,}790480&&
\end{array}
\]
\endgroup

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small TRANSCENDENTAL FUNCTIONS}
\Needspace{10\baselineskip}
\AGMArticle{11}
Now also easily the subsequent coefficients of the series

\par\noindent\hfill\rule{0.25\linewidth}{0.4pt}\hfill\mbox{}\par
\clearpage\selectlanguage{english}\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\pdfbookmark[0]{CONTINUATION OF THE INVESTIGATIONS ON THE ARITHMETIC–GEOMETRIC MEAN}{en-agm-fortsetzung}\hypertarget{en-agm-fortsetzung}{}\zlabel{en-agm-fortsetzung}
\SourceLeaf{384}
\begin{center}\bfseries
CONTINUATION OF THE INVESTIGATIONS

ON THE ARITHMETIC–GEOMETRIC MEAN.

\rule{0.08\linewidth}{0.3pt}
\end{center}
[\textsc{Gauss}'s further investigations on the arithmetic–geometric mean were written down so incompletely, only in their final formulas, and with such changing notation, that almost all sense of the whole would be lost if the printed text reproduced only those formulas without accompanying explanation. In the following articles I have highlighted the passages found among the posthumous papers and connected them by a train of thought which may have prompted \textsc{Gauss} to set out the results in question from a recognizably common point of view.]

\Needspace{43\baselineskip}
\AGMArticle{12}
[In several places, besides the two original progressions of quantities $(a,b)$ considered in the preceding articles, which refer to the same arithmetic–geometric mean, \textsc{Gauss} also uses a third progression of quantities $(c)$. It is connected with the former by the equation $aa=bb+cc$, which holds for every common index of the three terms $(a,b,c)$. According to the conventions in Article 2, the equations for calculating the quantities derived from $a,b,c$ in the backward and forward directions can be put in the form:
\SourceLeaf{385}
\Needspace{10\baselineskip}
\[
\begin{aligned}&.\ .\quad{}^{\prime\prime}a={}^{\prime} a+{}^{\prime} c,\quad{}^{\prime} a=a+c,\quad a,\\&\qquad2a^{\prime}=a+b,\quad2a^{\prime\prime}=a^{\prime}+b^{\prime},\quad.\ .\\[9pt]&.\ .\quad{}^{\prime\prime}b={}^{\prime} a-{}^{\prime} c,\quad{}^{\prime} b=a-c,\quad b,\\&\qquad b^{\prime}b^{\prime}=ab; \quad b^{\prime\prime}b^{\prime\prime}=a^{\prime}b^{\prime},\quad.\ .\\[9pt]&.\ .\quad{}^{\prime\prime}c{}^{\prime\prime}c=4{}^{\prime} a{}^{\prime} c,\quad{}^{\prime} c{}^{\prime} c=4ac,\quad c,\\&\qquad2c^{\prime}=a-b,\quad2c^{\prime\prime}=a^{\prime}-b^{\prime},\quad.\ .\end{aligned}
\]
\Needspace{18\baselineskip}
From this it follows directly that, while
\Needspace{10\baselineskip}
\[
\begin{aligned}&\mathrm{M}(a,b)=\mathrm{M}(a^{\mathrm{n}},b^{\mathrm{n}})=\mathrm{M}({}^{\mathrm{n}}a,{}^{\mathrm{n}}b)\\&=\lim a^{\mathrm{m}}=\lim b^{\mathrm{m}}\quad\hbox{for}\quad m=\infty\end{aligned}
\]
holds,
\Needspace{10\baselineskip}
\[
\begin{aligned}&\mathrm{M}(a,c)=2^n\mathrm{M}(a^{\mathrm{n}},c^{\mathrm{n}})=2^{-n}\mathrm{M}({}^{\mathrm{n}}a,{}^{\mathrm{n}}c)\\&=\lim\frac{{}^{\mathrm{m}}a}{2^m}=\lim\frac{{}^{\mathrm{m}}c}{2^m}\quad\hbox{for}\quad m=\infty\end{aligned}
\]
holds, and that the remark appended to the first example in Article 3, that ${}^{\mathrm{n}}a,{}^{\mathrm{n}+1}a,{}^{\mathrm{n}+2}a$ increase approximately like the terms of a geometric progression with the ratio $2$, is thus shown to hold generally; further, that for the case calculated in Example 4 of Article 3, $a=b\surd2=c\surd2$, the following hold for every $n$: ${}^{\mathrm{n}}a=2^n.a^{\mathrm{n}}$, ${}^{\mathrm{n}}b=2^n.c^{\mathrm{n}}$, ${}^{\mathrm{n}}c=2^n.b^{\mathrm{n}}$.

\Needspace{12\baselineskip}
\par The way in which these quantities approach their limits follows from the following series expansions
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)&=a^{\mathrm{n}}-c^{\mathrm{n}+1}-c^{\mathrm{n}+2}\\&\quad-.\;.\;.-c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)&=b^{\mathrm{n}}+c^{\mathrm{n}+1}-c^{\mathrm{n}+2}\\&\quad-.\;.\;.-c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)&=2^{-n}.{}^{\mathrm{n}}a-2^{-n-1}.{}^{\mathrm{n}+1}b-2^{-n-2}.{}^{\mathrm{n}+2}b\\&\quad-.\;.\;.-2^{-n-m}.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)&=2^{-n}.{}^{\mathrm{n}}c+2^{-n-1}.{}^{\mathrm{n}+1}b-2^{-n-2}.{}^{\mathrm{n}+2}b\\&\quad-.\;.\;.-2^{-n-m}.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)^2&=a^{\mathrm{n}}.a^{\mathrm{n}}-\frac12c^{\mathrm{n}}.c^{\mathrm{n}}-\frac32c^{\mathrm{n}+1}.c^{\mathrm{n}+1}\\&\quad-.\;.\;.-\frac32c^{\mathrm{n}+\mathrm{m}}.c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)^2&=b^{\mathrm{n}}.b^{\mathrm{n}}+\frac12c^{\mathrm{n}}.c^{\mathrm{n}}-\frac32c^{\mathrm{n}+1}.c^{\mathrm{n}+1}\\&\quad-.\;.\;.-\frac32c^{\mathrm{n}+\mathrm{m}}.c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)^2&=2^{-2n}.{}^{\mathrm{n}}c.{}^{\mathrm{n}}c+\frac12 2^{-2n}.{}^{\mathrm{n}}b.{}^{\mathrm{n}}b-\frac32 2^{-2n-2}.{}^{\mathrm{n}+1}b.{}^{\mathrm{n}+1}b\\&\quad-.\;.\;.\qquad-\frac32 2^{-2n-2m}.{}^{\mathrm{n}+\mathrm{m}}b.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)^2&=2^{-2n}.{}^{\mathrm{n}}a.{}^{\mathrm{n}}a-\frac12 2^{-2n}.{}^{\mathrm{n}}b.{}^{\mathrm{n}}b-\frac32 2^{-2n-2}.{}^{\mathrm{n}+1}b.{}^{\mathrm{n}+1}b\\&\quad-.\;.\;.\qquad-\frac32 2^{-2n-2m}.{}^{\mathrm{n}+\mathrm{m}}b.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,b)&=\surd a^{\mathrm{n}}-\surd c^{\mathrm{n}+2}-\surd c^{\mathrm{n}+4}\\&\quad-.\;.\;.-\surd c^{\mathrm{n}+2\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,b)&=\surd b^{\mathrm{n}}+\surd c^{\mathrm{n}+2}-\surd c^{\mathrm{n}+4}\\&\quad-.\;.\;.-\surd c^{\mathrm{n}+2\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{12\baselineskip}
\SourceLeaf{386}
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,c)&=\surd2^{-n}.{}^{\mathrm{n}}a-\surd2^{-n-2}.{}^{\mathrm{n}+2}b-\surd2^{-n-4}.{}^{\mathrm{n}+4}b\\&\quad-.\;.\;.-\surd2^{-n-2m}.{}^{\mathrm{n}+2\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,c)&=\surd2^{-n}.{}^{\mathrm{n}}c+\surd2^{-n-2}.{}^{\mathrm{n}+2}b-\surd2^{-n-4}.{}^{\mathrm{n}+4}b\\&\quad-.\;.\;.-\surd2^{-n-2m}.{}^{\mathrm{n}+2\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}&\displaystyle=\frac1{2^n}\log4\frac{a^{\mathrm{n}}}{c^{\mathrm{n}}}-\frac1{2^n}\log\frac{a^{\mathrm{n}}}{a^{\mathrm{n}+1}}\\&\quad-.\;.\;.-\frac1{2^{n+m}}\log\frac{a^{\mathrm{n}+\mathrm{m}}}{a^{\mathrm{n}+\mathrm{m}+1}}-.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}&\displaystyle=\frac1{2^n}\log4\frac{b^{\mathrm{n}+1}}{c^{\mathrm{n}}}+\frac3{2^{n+1}}\log\frac{b^{\mathrm{n}+2}}{b^{\mathrm{n}+1}}\\&\quad+.\;.\;.+\frac3{2^{n+m}}\log\frac{b^{\mathrm{n}+\mathrm{m}+1}}{b^{\mathrm{n}+\mathrm{m}}}+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}&\displaystyle=\frac1{2^n}\log2\frac{{}^{\mathrm{n}}a}{{}^{\mathrm{n}}b}-\frac1{2^n}\log2\frac{{}^{\mathrm{n}}a}{{}^{\mathrm{n}+1}a}\\&\quad-.\;.\;.-\frac1{2^{n+m}}\log2\frac{{}^{\mathrm{n}+\mathrm{m}}a}{{}^{\mathrm{n}+\mathrm{m}+1}a}-.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}&\displaystyle=\frac1{2^n}\log2\frac{{}^{\mathrm{n}+1}c}{{}^{\mathrm{n}}b}+\frac3{2^{n+1}}\log\frac12\frac{{}^{\mathrm{n}+2}c}{{}^{\mathrm{n}+1}c}\\&\quad+.\;.\;.+\frac3{2^{n+m}}\log\frac12\frac{{}^{\mathrm{n}+\mathrm{m}+1}c}{{}^{\mathrm{n}+\mathrm{m}}c}+.\;.\end{aligned}
\]
\Needspace{27\baselineskip}
\par In the last four equations, $\frac\pi2$ has been put in place of the limits, for continually increasing $m$, of respectively
\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{\mathrm{M}(a^{\mathrm{m}},c^{\mathrm{m}})}{\mathrm{M}(a^{\mathrm{m}},b^{\mathrm{m}})}.\log4\frac{a^{\mathrm{m}}}{c^{\mathrm{m}}};\\[9pt]
\frac{\mathrm{M}(a^{\mathrm{m}},c^{\mathrm{m}})}{\mathrm{M}(a^{\mathrm{m}},b^{\mathrm{m}})}.\log4\frac{b^{\mathrm{m}+1}}{c^{\mathrm{m}}},\\[9pt]
\frac{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}b)}{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}c)}.\log4\frac{{}^{\mathrm{m}}a}{{}^{\mathrm{m}}b},\\[9pt]
\frac{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}b)}{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}c)}.\log2\frac{{}^{\mathrm{m}+1}c}{{}^{\mathrm{m}}b}\end{gathered}
\]
\Needspace{25\baselineskip}
that is, in place of the limit of $\mathrm{M}(1,\varepsilon)\log\frac4\varepsilon$ for positive values of $\varepsilon$ decreasing to zero. For it follows first from those equations, in which, as the relations
\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{a^{\prime}}a=1-\frac{c^{\prime}}a,\\[7pt]
\left(\frac{b^{\prime}}b\right)^4=1+\frac{cc}{bb},\\[7pt]
\frac{{}^{\prime} a}a=2-\frac{{}^{\prime} b}a,\\[7pt]
\left(\frac12\frac{{}^{\prime} c}c\right)^4=1+\frac{bb}{cc}\end{gathered}
\]
readily show, the values whose logarithms are to be taken, as soon as they are all real, decrease steadily to unity from the second term of the progression onward, that the quantity sought is fully determined and, for example, if $a=b\surd2=c\surd2$ is set, is a quantity lying between the bounds $\frac94\log2$ and $\frac{10}4\log2$. The above equations also hold for complex values of the variables if $n=0$ is set and those values of $\log{}^{\mathrm{m}}a$, $\log{}^{\mathrm{m}}c$, $\log a$, $\log b$, $\log c$, $\log a^{\mathrm{m}}$, $\log b^{\mathrm{m}}$ are used which follow by continuous change from the real quantities. Now take as one system $(a,b,c)$ the system consisting of real quantities and subject to the condition $a=b\surd2=c\surd2$, and as another system $(\alpha,\beta,\gamma)$ that for which $\alpha=c$, $\beta=b\surd{-1}$, $\gamma=a=b\surd2=c\surd2$ and the values of $\beta^{\mathrm{m}}$ and ${}^{\mathrm{m}}\gamma$ to be determined by extracting roots have positive real parts. A third variable system $(A,B,C)$ can then be set up which passes continuously from the one $(a,b,c)$ to the other $(\alpha,\beta,\gamma)$, and does so
\SourceLeaf{387}
in such a way that during this passage none of the variables ${}^{\mathrm{m}}A$, ${}^{\mathrm{m}}C$, $A$, $B$, $C$, $A^{\mathrm{m}}$, $B^{\mathrm{m}}$ touches the value zero or acquires a negative real part. The last of those equations, with $n$ set equal to zero, therefore holds both for the system $(a,b,c)$ and for $(\alpha,\beta,\gamma)$, and since
\Needspace{10\baselineskip}
\[
\begin{gathered}\mathrm{M}(\alpha,\beta)=\tfrac12(1+\surd{-1})\mathrm{M}(a,b),\\[7pt]
\mathrm{M}(\alpha,\gamma)=\mathrm{M}(a,c)=\mathrm{M}(a,b)\end{gathered}
\]
holds, $\frac{\pi}{2}\surd{-1}=\log\surd{-1}$ follows; thus $\pi$ has its usual meaning as the ratio of the length of the circumference of a circle to its diameter.

\Needspace{16\baselineskip}
\par With the aid of this consideration, the correctness of the following remark recorded by \textsc{Gauss} can also be established. I give it the notation used here and follow it with an example calculated by \textsc{Gauss}:]
\par \textit{The arithmetic–geometric means take a different form if the negative value is chosen for one of $b^{\prime}, b^{\prime\prime}, b^{\prime\prime\prime}\ .\ .$: yet all the results are included in the following form:}
\Needspace{10\baselineskip}
\[
\frac{1}{\mathfrak{M}(a,b)}=\frac{1}{\mathrm{M}(a,b)}+\frac{4ik}{\mathrm{M}(a,c)}
\]
[where $k$ denotes a real integer.]

\Needspace{38\baselineskip}
\par \textit{Example of an imaginary value of the A. G. mean}
\Needspace{10\baselineskip}
\[
\begin{array}[t]{r@{\,=\,}r l r}
a&3.0000000&\log\ .\ .&0.4771213\\
b&1.0000000&&0.0000000\\[6pt]
a^{\prime}&2.0000000&&0.3010300\\
b^{\prime}&1.7320508&&0.2385606\\[6pt]
a^{\prime\prime}&1.8660254&&0.2709175\\
b^{\prime\prime}&1.8612098&&0.2697953\\[6pt]
a^{\prime\prime\prime}&1.8636176&&0.2703568\\
b^{\prime\prime\prime}&1.8636159&&0.2703564\\[6pt]
a^{\prime\prime\prime\prime}&1.8636167&&0.2703566\\\hline
\end{array}
\]
\Needspace{10\baselineskip}
\[
\begin{array}[t]{r@{\,=\,}l l r}
a&3.0000000&\log\ .\ .&0.4771213\\
c&2.8284270&&0.4515450\\[6pt]
\frac12\mathbin{.}{}^{\prime}a&2.9142\mathrm{i}35&&0.4645214\\[6pt]
\frac12\mathbin{.}{}^{\prime}c&2.9129510&&0.4643332\\[6pt]
\frac14\mathbin{.}{}^{\prime\prime}a&2.9135822&&0.4644273\\[4pt]\hline
\end{array}
\]
\Needspace{43\baselineskip}
\SourceLeaf{388}
\begingroup\small\setlength{\arraycolsep}{2pt}
\Needspace{10\baselineskip}
\[
\begin{array}{r@{\,=\,}r@{}l r r r r}
a&3.0000000&&\log\ .\ .\ 0.4771213&0&&\\
b&1.0000000&&0.0000000&360^{0}&&\\[6pt]
a^{\prime}&2.0000000&&0.3010300&0&&\\
b^{\prime}&-1.7320508&&0.2385606&180^{0}&&\\[6pt]
a^{\prime\prime}&0.1339746&&9.1270225&0&&\\
b^{\prime\prime}&&{}+1.8612098\,i&0.2697953&90^{0}&&\\[6pt]
a^{\prime\prime\prime}&0.0669873&{}+0.9306049\,i&9.9698876&85^{0}&52^{\prime}&58^{\prime\prime}10\\
b^{\prime\prime\prime}&0.3530969&{}+0.3530969\,i&9.6984089&45&0&0\\[6pt]
a^{\prime\prime\prime\prime}&0.2100421&{}+0.6418509\,i&9.8295254&\SourceUncertain{71^{0}}{71}&52&46.58\\
b^{\prime\prime\prime\prime}&0.2836930&{}+0.6208239\,i&9.8341482&65&26&29.05\\[6pt]
a^{\mathrm{V}}&0.2468676&{}+0.6313374\,i&9.8311572&68&38&36.05\\
b^{\mathrm{V}}&0.2470649&{}+0.6324002\,i&9.8318368&68&39&37.82\\[6pt]
a^{\mathrm{VI}}&0.24699625&{}+0.6318688\,i&9.8314971&68&39&6.95\\
b^{\mathrm{VI}}&0.24699625&{}+0.6318685\,i&9.8314970&68&39&6.93\\[6pt]
a^{\mathrm{VII}}&0.24699625&{}+0.63186865\,i&9.83149705&68&39&6.94\\\hline
\end{array}
\]
\endgroup
\Needspace{10\baselineskip}
\[
\begin{aligned}&\frac{1}{\mathfrak{M}(a,b)}=+0.5365910-1.3728774\,i\\&=\frac{1}{\mathrm{M}(a,b)}+\frac{4i}{\mathrm{M}(a,c)}\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{34\baselineskip}
\AGMArticle{13}
[The first-order differentials of the individual terms of the complete algorithm for an arithmetic–geometric mean are related to one another in two ways in Article 9. One relation involves only the differentials of the logarithms of the quotients of those quantities. It follows from repeated application of the two relations $aa=bb+cc$, $\frac{a^{\prime}}{c^{\prime}}=\frac{a+b}{a-b}$, and, by using the results obtained in the preceding article, can be extended to determine the differential of the quotient of two corresponding arithmetic–geometric means and expressed so that $\frac{1}{cc}\,\mathrm{d}\log\frac{a}{b}$, which may be denoted by $\Delta$, has the following expressions for every positive and negative $n$, where a negative following index $n$ is interpreted as equivalent to a positive preceding index of the same absolute value:
\SourceLeaf{389}
\Needspace{10\baselineskip}
\[
\begin{aligned}&\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{a^{\mathrm{n}}a^{\mathrm{n}}}\,\mathrm{d}\log\frac{c^{\mathrm{n}}}{b^{\mathrm{n}}}\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{b^{\mathrm{n}}b^{\mathrm{n}}}\,\mathrm{d}\log\frac{c^{\mathrm{n}}}{a^{\mathrm{n}}}\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{c^{\mathrm{n}}c^{\mathrm{n}}}\,\mathrm{d}\log\frac{a^{\mathrm{n}}}{b^{\mathrm{n}}}\\&=\frac{\pi}{2}\mathbin{.}\frac{1}{\mathrm{M}(a,b)\mathbin{.}\mathrm{M}(a,c)}\,\mathrm{d}\log\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}\end{aligned}
\]
\Needspace{21\baselineskip}
The other relation also extends to the differentials of the logarithms of products of two terms. It follows from $b^{\prime}b^{\prime}=ab$ and ${}^{\prime}c{}^{\prime}c=4ac$ in the form
\Needspace{10\baselineskip}
\[
\begin{aligned}
\mathrm{d}\log(a^{\mathrm{m}}\mathbin{.} b^{\mathrm{m}})&=\mathrm{d}\log(a^{\mathrm{m}+1}\mathbin{.} b^{\mathrm{m}+1})\\&\quad-\Delta\mathbin{.}2^{m+1}\mathbin{.} c^{\mathrm{m}+1}\mathbin{.} c^{\mathrm{m}+1}\\[3pt]
\mathrm{d}\log({}^{\mathrm{m}}a\mathbin{.}{}^{\mathrm{m}}c)&=\mathrm{d}\log({}^{\mathrm{m}+1}a\mathbin{.}{}^{\mathrm{m}+1}c)\\&\quad+\Delta\mathbin{.}\frac{1}{2^{m+1}}\mathbin{.}{}^{\mathrm{m}+1}b\mathbin{.}{}^{\mathrm{m}+1}b
\end{aligned}
\]
\Needspace{20\baselineskip}
and, when $m$ is allowed to grow to the infinite limit, gives the equation stated in Article 9 and the corresponding one, namely:
\Needspace{10\baselineskip}
\[
\begin{aligned}
2\,\mathrm{d}\log\mathrm{M}(a,b)&=\mathrm{d}\log(a^{\mathrm{n}}\mathbin{.} b^{\mathrm{n}})\\&\quad+\Delta\{2^{n+1}\mathbin{.} c^{\mathrm{n}+1}\mathbin{.} c^{\mathrm{n}+1}+\ .\ +2^{n+m}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}+\ .\}\\[3pt]
2\,\mathrm{d}\log\mathrm{M}(a,c)&=\mathrm{d}\log({}^{\mathrm{n}}a\mathbin{.}{}^{\mathrm{n}}c)\\&\quad-\Delta\{2^{-n-1}\mathbin{.}{}^{\mathrm{n}+1}b\mathbin{.}{}^{\mathrm{n}+1}b+\ .\ +2^{-n-m}\mathbin{.}{}^{\mathrm{n}+\mathrm{m}}b\mathbin{.}{}^{\mathrm{n}+\mathrm{m}}b+\ .\}
\end{aligned}
\]
\Needspace{22\baselineskip}
\par From this, by eliminating the differentials with the aid of the expression for $\Delta$ found above, the equation
\Needspace{10\baselineskip}
\[
\begin{aligned}
\frac{4}{\pi}\mathrm{M}(a,b)\,\mathrm{M}(a,c)&=.\ .-2^{-\mu+n}\mathbin{.}{}^{\mu-\mathrm{n}}b\mathbin{.}{}^{\mu-\mathrm{n}}b\\&\quad-.\ .-2^{n-1}\mathbin{.} b^{\mathrm{n}-1}\mathbin{.} b^{\mathrm{n}-1}\\
&{}+2^{n}\mathbin{.} a^{\mathrm{n}}\mathbin{.} a^{\mathrm{n}}-2^{n+1}\mathbin{.} c^{\mathrm{n}+1}\mathbin{.} c^{\mathrm{n}+1}\\&\quad-.\ .-2^{n+m}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}-.\ .
\end{aligned}
\]
can be derived. \textsc{Gauss} wrote it down alongside the first equation for $\frac{\pi}{2}\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}$ reproduced in the preceding article, without indicating the route by which they had been found.]
\Needspace{30\baselineskip}
\AGMArticle{14}
\par [For the total differentials of the second order, it follows directly from the expressions for $\Delta$ that every system of terms $a,b,c$ bearing a common index satisfies the three equations
\Needspace{10\baselineskip}
\[
\begin{aligned}
\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{b}\mathbin{.}\mathrm{d}\log a&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{b}\right)\\[4pt]
\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{a}\mathbin{.}\mathrm{d}\log b&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{a}\right)\\[4pt]
\frac{1}{\Delta}\,\mathrm{d}\log\frac{a}{b}\mathbin{.}\mathrm{d}\log c&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{a}{b}\right)
\end{aligned}
\]
\Needspace{15\baselineskip}
If the numerators and denominators under the logarithms to be differentiated twice are multiplied in turn by $a,b,c$, and all logarith\SourceLeaf{390}ms of quotients are split into differences of logarithms, it is easily seen that the expression
\Needspace{10\baselineskip}
\[
\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}\mathbin{.}\mathrm d\log b^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}b^{\mathrm n}\right)
\]
which is to be denoted by $D$, does not change its value if
$a^{\mathrm n}$ and $b^{\mathrm n}$ are replaced by $a^{\mathrm n}$ and $c^{\mathrm n}$ or by
$b^{\mathrm n}$ and $c^{\mathrm n}$. Taking the mean of the last two expressions so obtained and noting that
\Needspace{10\baselineskip}
\[
\mathrm d\log a^{\mathrm n}+\mathrm d\log b^{\mathrm n}
=2\mathrm d\log b^{\mathrm n+1}
\]
holds, it follows that the two quantities named may also be replaced in that expression, without changing its value, by $c^{\mathrm n}$ and $b^{\mathrm n+1}$; and further, if $\mathrm d\log c^{\mathrm n}$ is again replaced in this by
$\frac12\mathrm d\log a^{\mathrm n+1}+\frac12\mathrm d\log c^{\mathrm n+1}$,
that $a^{\mathrm n+1}$ and $b^{\mathrm n+1}$ can be substituted with the same result for
$a^{\mathrm n}$ and $b^{\mathrm n}$. \Needspace{23\baselineskip}
The value of that differential expression is therefore independent of $n$ and hence equal to
\Needspace{23\baselineskip}
\[
\begin{aligned}
D&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log b^{\mathrm n}\mathbin{.}\mathrm d\log c^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log b^{\mathrm n}c^{\mathrm n}\right)\\[6pt]
&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log c^{\mathrm n}\mathbin{.}\mathrm d\log a^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log c^{\mathrm n}a^{\mathrm n}\right)\\[6pt]
&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}\mathbin{.}\mathrm d\log b^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}b^{\mathrm n}\right)\\[6pt]
&=\displaystyle\mathrm M(a,b)\,\mathrm d\left\{\frac{1}{\Delta}\,\mathrm d\frac{1}{\mathrm M(a,b)}\right\}\\&=\mathrm M(a,c)\,\mathrm d\left\{\frac{1}{\Delta}\,\mathrm d\frac{1}{\mathrm M(a,c)}\right\}
\end{aligned}
\]
\Needspace{22\baselineskip}
\par If $a$ is assumed constant, then
\Needspace{10\baselineskip}
\[
D=\Delta bbcc=-bb\,\mathrm d\log b=cc\,\mathrm d\log c
\]
and the differential equation derived in Article 8 from the series expansion is obtained, with
$\frac{a}{\mathrm M(a,c)}$ and $\frac{a}{\mathrm M(a,b)}$ as values of $\mu$:
\Needspace{10\baselineskip}
\[
\mathrm{dd}\mu-\frac{\mathrm d\Delta}{\Delta}\mathbin{.}\mathrm d\mu
-\Delta\Delta bbcc\mathbin{.}\mu=0
\]
From this, by the investigations in the paper
`\textit{Determinatio seriei nostrae per aequationem differentialem secundi ordinis}',
one again obtains the representations by the \textsc{Gauss}ian series:
\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{a}{\mathrm M(a,b)}=F\left(\frac12,\frac12,1,\frac{cc}{aa}\right),\\[7pt]
\frac{a}{\mathrm M(a,c)}=F\left(\frac12,\frac12,1,\frac{bb}{aa}\right)\end{gathered}
\]
\SourceLeaf{391}
and, as special cases of equations [90] and [96] there, the limit found above in Article 12 of $\mathrm M(1,\varepsilon)\log\frac{4}{\varepsilon}$ and the first-order differential equation between
$\mathrm M(a,b)$ and $\mathrm M(a,c)$ stated in the preceding article.]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{36\baselineskip}
\AGMArticle{15}
[The second-order differential equation for the terms of the arithmetic–geometric mean progression takes a form containing differentials only of quotients of the variables if, with an arbitrary quantity $e$, one forms the expression
$D+\mathrm d(\frac{1}{\Delta}\,\allowbreak \mathrm d\log e)+\frac{1}{\Delta}(\mathrm d\log e)^2$;
namely, this becomes
\Needspace{10\baselineskip}
\[
\begin{aligned}&-\surd(eea^{\mathrm n}b^{\mathrm n})\mathbin{.}\mathrm d
\left(\frac{1}{\Delta a^{\mathrm n}b^{\mathrm n}}\mathbin{.}\mathrm d
\surd\frac{a^{\mathrm n}b^{\mathrm n}}{ee}\right)\\&\quad-\frac{1}{4\Delta}\left(\mathrm d\log\frac{a^{\mathrm n}}{b^{\mathrm n}}\right)^2\end{aligned}
\]
an expression whose value is therefore independent of $n$ and also does not change if $b^{\mathrm n}$ and $c^{\mathrm n}$, or $c^{\mathrm n}$ and
$a^{\mathrm n}$, are substituted for $a^{\mathrm n}$ and $b^{\mathrm n}$. For steadily increasing positive values and for negative values of $n$, this expression is transformed into
\Needspace{10\baselineskip}
\[
\begin{gathered}-e\mathrm M(a,b)\mathbin{.}\mathrm d
\left\{\frac{1}{\Delta\mathrm M(a,b)^2}\,\mathrm d\frac{\mathrm M(a,b)}{e}\right\}
\\[7pt]\mbox{and into}\\[7pt]
-e\mathrm M(a,c)\mathbin{.}\mathrm d
\left\{\frac{1}{\Delta\mathrm M(a,c)^2}\,\mathrm d\frac{\mathrm M(a,c)}{e}\right\}\end{gathered}
\]
whereas, for $n$ equal to zero and for $a$, $b$, $c$ as special values of $e$, it becomes respectively $+\Delta bbcc,\quad-\Delta ccaa,\quad-\Delta aabb.$

\Needspace{24\baselineskip}
\par Thus, writing for brevity
\Needspace{10\baselineskip}
\[
\begin{gathered}\surd\frac{a}{\mathrm M(a,b)}=p,\\[7pt]
\surd\frac{b}{\mathrm M(a,b)}=q,\\[7pt]
\surd\frac{c}{\mathrm M(a,b)}=r,\\[7pt]
-\pi\frac{\mathrm M(a,b)}{\mathrm M(a,c)}=\log y\end{gathered}
\]
\Needspace{25\baselineskip}
and taking account of the equation for $\Delta$ in Article 13 gives:
\Needspace{23\baselineskip}
\[
\begin{aligned}
\displaystyle\frac{\Delta}{2}\mathrm M(a,b)^2
&=\displaystyle\frac14\mathrm d\log y\\&=\frac{1}{p^4}\,\mathrm d\log\frac{r}{q}\\&=\frac{1}{q^4}\,\mathrm d\log\frac{r}{p}\\&=\frac{1}{r^4}\,\mathrm d\log\frac{p}{q}\\[8pt]
&=\displaystyle-\frac{pp}{q^4r^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)\\&=\frac{qq}{r^4p^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{qq}\right)\\&=\frac{rr}{p^4q^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{rr}\right)
\end{aligned}
\]
\Needspace{18\baselineskip}
and the expressions for $-\frac{\Delta}{2}\mathrm M(a,c)^2$ in terms of
\Needspace{10\baselineskip}
\[
\begin{gathered}\surd\frac{a}{\mathrm M(a,c)},\\[7pt]
\surd\frac{c}{\mathrm M(a,c)},\\[7pt]
\surd\frac{b}{\mathrm M(a,c)},\\[7pt]
-\pi\frac{\mathrm M(a,c)}{\mathrm M(a,b)}\end{gathered}
\]
have the same form.
\Needspace{25\baselineskip}
\par Eliminating any two of the three quantities $p,q,r$ gives
\Needspace{10\baselineskip}
\[
\begin{aligned}&\left\{\frac{1}{p^4}\frac{1}{\mathrm d\log y}\,\mathrm d\log
\left[\frac{16}{p^6}\frac{1}{\mathrm d\log y}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)\right]\right\}^{2}\\&\quad-\frac{16}{p^6}\frac{1}{\mathrm d\log y}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)-1=0\end{aligned}
\]
\SourceLeaf{392}%
as a differential equation for $p$ as well as for $q$ and for $r$, that is, for
$\surd{\frac{a}{\mathrm M(a,b)}}$, $\surd{\frac{b}{\mathrm M(a,b)}}$ and
$\surd{\frac{c}{\mathrm M(a,b)}}$; and likewise, if
$-\pi\frac{\mathrm M(a,c)}{\mathrm M(a,b)}=\log z$ is substituted in it for $\log y$,
as a differential equation for $\surd{\frac{a}{\mathrm M(a,c)}}$,
$\surd{\frac{c}{\mathrm M(a,c)}}$ and $\surd{\frac{b}{\mathrm M(a,c)}}$.]

\Needspace{28\baselineskip}
\AGMArticle{16}
[The quotients of the quantities $a,b,c,\mathrm M(a,b),\mathrm M(a,c)$ can be represented by series proceeding in powers of $y^{\frac14}$ or $z^{\frac14}$ with the aid of the fundamental theorems of the algorithm to be investigated here, for example, in the following way.

By the definition of $y$ and the theorem stated in Article 12 for the algorithm extended backwards, the following holds:
\Needspace{10\baselineskip}
\[
-\pi\frac{\mathrm M(a,b)}{\mathrm M(a,c)}
=-\pi\frac{\mathrm M(a^{\mathrm n},b^{\mathrm n})}{2^n\mathrm M(a^{\mathrm n},c^{\mathrm n})}=\log y
\]
Thus, by the equations in Article 12, the limit of
$\frac12y^{-2^{n-2}}\cdot\surd{\frac{c^{\mathrm n}}{\mathrm M(a^{\mathrm n},b^{\mathrm n})}}$ for steadily increasing $n$, or, equivalently, the limit of $\frac12y^{-\frac14}r(y)$,
where $r(y)$ is written for $\surd{\frac{c}{\mathrm M(a,b)}}$, for positive $y^{\frac14}$ decreasing to zero, equals unity.

\Needspace{27\baselineskip}
If we further denote $\surd{\frac{a}{\mathrm M(a,b)}}$ and $\surd{\frac{b}{\mathrm M(a,b)}}$ by $p(y)$ and $q(y)$, then from
$aa=bb+cc$ and the two equations for $\surd{\mathrm M(a,b)}$ in Article 12 it follows that
\Needspace{10\baselineskip}
\[
\begin{aligned}p(y)&=1+r(y^4)+r(y^{16})+r(y^{64})\\&\quad+.\;.+r(y^{2^{2n}})+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(y)&=1-r(y^4)+r(y^{16})+r(y^{64})\\&\quad+.\;.+r(y^{2^{2n}})+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}r(y)^4&=p(y)^4-q(y)^4\end{aligned}
\]
\Needspace{25\baselineskip}
The series for $p,q,r$ that proceed in integral powers of $y^{\frac14}$ and satisfy these conditions are found, as far as the expansion is carried out, to have the form:
\Needspace{10\baselineskip}
\[
\begin{aligned}p(y)&=1+2y+2y^4+2y^9\\&\quad+.\;.+2y^{nn}+.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(y)&=1-2y+2y^4-2y^9\\&\quad+.\;.\pm2y^{nn}\mp.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}r(y)&=2y^{\frac14}+2y^{\frac94}+2y^{\frac{25}4}+2y^{\frac{49}4}\\&\quad+.\;.+2y^{(n+\frac12)^2}+.\;.\;.\end{aligned}
\]

\Needspace{29\baselineskip}
\SourceLeaf{393}%
That the law indicated here for forming the terms is generally valid seems to have been proved by \textsc{Gauss}, among other ways, as follows. Alongside the corresponding equations referring to series with two arguments, which will appear below in Articles 23 and 25, \textsc{Gauss} made the following note:]

\begingroup\itshape
On the theory of decomposing numbers into four squares.

The theorem: the product of two sums of four squares is itself a sum of four squares, is expressed most simply as follows:

let $l,m,\lambda,\mu,\lambda^{\prime},\mu^{\prime}$ be six complex numbers such that $\lambda,\lambda^{\prime}$ and $\mu,\mu^{\prime}$ are conjugate pairs.
Let $\mathrm N$ denote the norm. Then
\Needspace{10\baselineskip}
\[
(\mathrm Nl+\mathrm Nm)(\mathrm N\lambda+\mathrm N\mu)
=\mathrm N(l\lambda+m\mu)+\mathrm N(l\mu^{\prime}-m\lambda^{\prime})
\]
\par\endgroup
\Needspace{20\baselineskip}
[and therefore also
\Needspace{18\baselineskip}
\[
\begin{aligned}
&\{\mathrm N(n+in_{\prime})+\mathrm N(n_{\prime\prime}+in_{\prime\prime\prime})\}
\\&\quad\{\mathrm N(1-i)+\mathrm N(1+i)\}\\
&\qquad=\mathrm N\{(n+n_{\prime}+n_{\prime\prime}-n_{\prime\prime\prime})
\\&\qquad\quad+i(-n+n_{\prime}+n_{\prime\prime}+n_{\prime\prime\prime})\}\\
&\qquad\quad+\mathrm N\{(n+n_{\prime}-n_{\prime\prime}+n_{\prime\prime\prime})
\\&\qquad\quad-i(+n-n_{\prime}+n_{\prime\prime}+n_{\prime\prime\prime})\}
\end{aligned}
\]
From this the following two theorems can easily be derived. In them, different representations of a number as a sum of four square numbers refer to the different systems of values of the four roots, taking account of both the signs and the order of the roots; further, zero is included among the even numbers.

\Needspace{10\baselineskip}
If four times a number of the form $4k+1$ can be represented by four odd square numbers, then the number itself can be represented half as often by one odd and three even square numbers; conversely, if a number can be represented in the latter way, then four times that number can be represented twice as often in the former way.

\Needspace{10\baselineskip}
If four times a number of the form $4k+3$ can be represented by four odd square numbers, then the number itself can be represented half as often by one even and three odd square numbers; conversely, if a number can be represented in the latter way, then four times that number can be represented twice as often in the former way.

\Needspace{21\baselineskip}
With the aid of these two theorems it can be proved directly that the series above satisfy the equation $r(y)^4=p(y)^4-q(y)^4$, and further, by \SourceLeaf{394}%
repeated application of this relation, that if, according to the scheme
\Needspace{10\baselineskip}
\[
p+q=2p^{\prime\prime},\quad p-q=2r^{\prime\prime},\quad(p^{\prime\prime})^4-(r^{\prime\prime})^4=(q^{\prime\prime})^4
\]
the terms of the algorithm for an arithmetic–geometric mean with positive even indices are formed from the values of the squares of the first two series, namely $pp$ and $qq$, as initial terms, then also
\Needspace{10\baselineskip}
\[
p^{2\mathrm n}=p(y^{2^{2n}}),\quad q^{2\mathrm n}=q(y^{2^{2n}}),\quad r^{2\mathrm n}=r(y^{2^{2n}})
\]
holds. Passing to the limit of $n$ therefore gives, by Article 12:
\Needspace{10\baselineskip}
\[
\mathrm M(pp,qq)=1,\qquad
\frac\pi2\frac{\mathrm M(pp,qq)}{\mathrm M(pp,rr)}=-\tfrac12\log y\ ]
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{30\baselineskip}
\AGMArticle{17}
[From the properties derived in the preceding article of the functions $p,q,r$ defined by the series stated there, it follows that, if $a,b,c$ are three quantities satisfying the equation $aa=bb+cc$, they can be put in the form
\Needspace{10\baselineskip}
\[
\begin{gathered}a=\mathrm M(a,b)\cdot(py)^2,\\[5pt] b=\mathrm M(a,b)\cdot(qy)^2,\\[5pt] c=\mathrm M(a,b)\cdot(ry)^2\end{gathered}
\]
and that then $\frac{\log y}{\pi}=-\frac{\mathrm M(a,b)}{\mathrm M(a,c)}$ must hold. If one further sets
\Needspace{10\baselineskip}
\[
\begin{gathered}a=\mathrm M(a,c)\cdot(pz)^2,\\[5pt] c=\mathrm M(a,c)\cdot(qz)^2,\\[5pt] b=\mathrm M(a,b)\cdot(rz)^2\end{gathered}
\]
then
\Needspace{10\baselineskip}
\[
\frac{\log z}{\pi}=-\frac{\mathrm M(a,c)}{\mathrm M(a,b)}=\frac{\pi}{\log y}.
\]
The theorem obtained by combining these two representations was stated by \textsc{Gauss} in the form that the functions
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathfrak P t&=1+2e^{-\pi t}+2e^{-4\pi t}+2e^{-9\pi t}\\&\quad+.\;.+2e^{-nn\pi t}+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathfrak Q t&=1-2e^{-\pi t}+2e^{-4\pi t}-2e^{-9\pi t}\\&\quad+.\;.\pm2e^{-nn\pi t}\mp.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathfrak R t&=2e^{-\frac14\pi t}+2e^{-\frac94\pi t}+2e^{-\frac{25}4\pi t}\\&\quad+.\;.+2e^{-(n+\frac12)^2\pi t}+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
satisfy the equations
\SourceLeaf{395}
\[
\begin{gathered}\mathfrak{P}t=\frac1{\surd t}\mathfrak{P}\frac1t,\\[5pt]
\mathfrak{Q}t=\frac1{\surd t}\mathfrak{R}\frac1t,\\[5pt]
\mathfrak{R}t=\frac1{\surd t}\mathfrak{Q}\frac1t\end{gathered}
\]
where the signs of the square roots are to be taken so that the real part is positive.

\Needspace{25\baselineskip}
From this property and the other property of the same functions that he recorded, namely that
\Needspace{10\baselineskip}
\[
\begin{gathered}\mathfrak{P}t=\mathfrak{Q}(t+i),\\[5pt]
\mathfrak{Q}t=\mathfrak{P}(t+i),\\[5pt]
\mathfrak{R}t=\surd i.\mathfrak{R}(t+i)\end{gathered}
\]
holds, \textsc{Gauss} seems to have derived the following theorem:]

\begin{itshape}
Let $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ be real integers, $\alpha\delta-\beta\gamma=1$,
$\dfrac{\alpha t-\beta i}{\delta+\gamma ti}=t^{\prime}$.

\Needspace{35\baselineskip}
We distinguish 6 cases, according as, modulo 2,
\Needspace{18\baselineskip}
\[
\begin{array}{r@{\;}c@{\quad}cccccc}
\alpha&\equiv&1&1&1&0&1&0\\
\beta&\equiv&0&1&0&1&1&1\\
\gamma&\equiv&0&0&1&1&1&1\\
\delta&\equiv&1&1&1&1&0&0
\end{array}
\]
Then
\Needspace{18\baselineskip}
\[
\begin{array}{r@{\;}c@{\quad}cccccc}
h\mathfrak{P}t^{\prime}&=&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{R}t&\mathfrak{R}t&\mathfrak{Q}t&\mathfrak{P}t\\
h\mathfrak{Q}t^{\prime}&=&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{R}t&\mathfrak{R}t\\
h\mathfrak{R}t^{\prime}&=&\mathfrak{R}t&\mathfrak{R}t&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{Q}t
\end{array}
\]
\Needspace{10\baselineskip}
\[
h=\surd i^\lambda(\delta+\gamma ti)
\]
\end{itshape}

[where $\lambda$ generally has different values for the factors of the three functions $\mathfrak{P},\allowbreak \mathfrak{Q},\allowbreak \mathfrak{R}$.]

\begin{itshape}
\Needspace{24\baselineskip}
If here $t=\dfrac{\surd d+bi}{a}$, $t^{\prime}=\dfrac{\surd d+b^{\prime}i}{a^{\prime}}$,
$-d=bb-ac=b^{\prime}b^{\prime}-a^{\prime}c^{\prime}$, then the form $(a,\allowbreak b,\allowbreak c)$ passes into $(a^{\prime},\allowbreak b^{\prime},\allowbreak c^{\prime})$ through the transformation
$\left(\begin{smallmatrix}\delta,\allowbreak &-\beta\\-\gamma,\allowbreak &\alpha\end{smallmatrix}\right)$.

\Needspace{14\baselineskip}
Connection between the forms of the negative determinant $-p$ and the summatory functions.

Namely, if the forms $(a,\allowbreak b,\allowbreak c)$ $(A,\allowbreak B,\allowbreak C)$ are equivalent, the function $f$ is to be considered for which $ft\equiv fu$ both when $\dfrac{t-u}{i}$ is an integer and when
$t=\dfrac1u$.
\par
Each class then corresponds to a definite value of $f\dfrac{\surd p+bi}{a}$.
\end{itshape}

\SourceLeaf{396}
\Needspace{34\baselineskip}
\AGMArticle{18}

[\textsc{Gauss} connected another algorithm with that of the arithmetic–geometric mean. Like the latter, it starts from two given quantities, here to be denoted by $\alpha$ and $\beta$, and can be brought into a form showing many analogies with it, namely, if
\Needspace{10\baselineskip}
\[
\begin{aligned}
4a^{\prime}a^{\prime}&=(a+b)^2,\quad b^{\prime}b^{\prime}=ab,\quad\text{etc.}\\
4\alpha^{\prime}\alpha^{\prime}&=(\alpha+\beta)^2,\quad\beta^{\prime}\beta^{\prime}=\alpha\beta,\quad\text{etc.}
\end{aligned}
\]
is set. Just as the preceding investigations became considerably easier to survey by introducing, through the equation $aa=bb+cc$, the quantity $c$, a corresponding simplification of the formulas is obtained here if
$\gamma$ is introduced by the equation $\alpha\alpha=\beta\beta+\gamma\gamma$ and $\delta$ by
\Needspace{10\baselineskip}
\[
\begin{aligned}bc(b\gamma-c\beta)&=ca(a\gamma-c\alpha)\\&=ab(b\alpha-a\beta)\\&=abc\delta\end{aligned}
\]
and likewise $\gamma^{\mathrm n}$, $\delta^{\mathrm n}$ by the same equations after all symbols have been given the index $n$. Among the relations between these quantities, the following find frequent application in investigating this algorithm:
\Needspace{26\baselineskip}
\[
\begin{gathered}\frac{\alpha+\beta}{a+b}=\frac{\gamma-\delta}{c},\\[5pt]
\frac{\alpha-\beta}{a-b}=\frac{\gamma+\delta}{c},\\[5pt]
\frac{\alpha+\gamma}{a+c}=\frac{\beta+\delta}{b},\\[5pt]
\frac{\alpha-\gamma}{a-c}=\frac{\beta-\delta}{c},\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{aligned}
\alpha^{\prime}&=\frac1{a^{\prime}}\left(\frac{\alpha+\beta}{2}\right)^2
=\frac1{c^{\prime}}\left(\frac{\gamma-\delta}{2}\right)^2,\quad
\beta^{\prime}=\frac1{b^{\prime}}\alpha\beta\\
\gamma^{\prime}&=\frac1{c^{\prime}}\left(\frac{\alpha-\beta}{2}\right)^2
=\frac1{a^{\prime}}\left(\frac{\gamma+\delta}{2}\right)^2,\quad
\delta^{\prime}=\frac1{b^{\prime}}\gamma\delta
\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\alpha\alpha+\delta\delta&=\beta\beta+\gamma\gamma
\\&=\frac ab(\alpha\beta+\gamma\delta)\\&=\frac ac(\alpha\gamma-\beta\delta)
\\&=a(\alpha^{\prime}+\gamma^{\prime})\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\alpha\alpha-\gamma\gamma&=\beta\beta-\delta\delta
\\&=\frac bc(\beta\gamma-\alpha\delta)\\&=\frac ba(\alpha\beta-\gamma\delta)
\\&=b(\alpha^{\prime}-\gamma^{\prime})\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\alpha\alpha-\beta\beta&=\gamma\gamma-\delta\delta
\\&=\frac ca(\alpha\gamma+\beta\delta)\\&=\frac cb(\beta\gamma+\alpha\delta)
\\&=2c\surd{\alpha^{\prime}\gamma^{\prime}}\end{aligned}
\]
\Needspace{18\baselineskip}
The limits of the terms in the seven progressions of quantities $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ can be reduced to these four:

\SourceLeaf{397}
\Needspace{10\baselineskip}
\[
k=\mathrm M(a,b)=\lim a^{\mathrm n}=\lim b^{\mathrm n}
\]
\Needspace{26\baselineskip}
\[
\begin{aligned}
\surd y&=e^{-\frac\pi2\frac{\mathrm M(a,b)}{\mathrm M(a,c)}}
=\lim{}^{2^n}\!\surd{\frac{c^{\mathrm n}}{4a^{\mathrm n}}}\\
&=\frac{c}{4a}\cdot\frac a{a^{\prime}}\cdot\surd{\frac{a^{\prime}}{a^{\prime\prime}}}
\cdot{}^{2^2}\!\surd{\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}}\\&\quad\cdot{}^{2^3}\!\surd{\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}}
.\;.{}^{2^{n-1}}\!\surd{\frac{a^{\mathrm n-1}}{a^{\mathrm n}}}.\;.
\end{aligned}
\]
\Needspace{26\baselineskip}
\[
\begin{aligned}
\frac xk&=\lim{}^{2^n}\!\surd{\frac{\alpha^{\mathrm n}}{k}}
=\lim{}^{2^n}\!\surd{\frac{\beta^{\mathrm n}}{k}}\\
&=\frac\beta b\cdot\surd{\frac ba\frac\alpha\beta}
\cdot{}^{2^2}\!\surd{\frac{b^{\prime}}{a^{\prime}}\frac{\alpha^{\prime}}{\beta^{\prime}}}
\\&\quad\cdot{}^{2^3}\!\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}\frac{\alpha^{\prime\prime}}{\beta^{\prime\prime}}}
.\;.\;.{}^{2^n}\!\surd{\frac{b^{\mathrm n-1}}{a^{\mathrm n-1}}\frac{\alpha^{\mathrm n-1}}{\beta^{\mathrm n-1}}}.\;.
\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\frac xk\surd y.\eta^{\pm1}
=\lim{}^{2^{n-1}}\!\surd{\left[\surd{\frac{\gamma^{\mathrm n}}{4k}}\pm\surd{\frac{\delta^{\mathrm n}}{4k}}\right]}
\]
\Needspace{18\baselineskip}
If $\alpha$ and $\beta$ and all quantities $a^{\mathrm n}$, $b^{\mathrm n}$ are positive, then
$\dfrac{a^{\mathrm n}}{b^{\mathrm n}}$ and $\dfrac{a^{\mathrm n}a^{\mathrm n}}{b^{\mathrm n}\beta^{\mathrm n}}$ decrease steadily from the values
$\dfrac{a^{\prime}}{b^{\prime}}$ and $\dfrac{a^{\prime}a^{\prime}}{b^{\prime}\beta^{\prime}}$ to unity;
the foregoing expressions therefore give a definite value for $x$.
The same follows for $\eta$, if $\gamma$, $\delta$ and all $c^{\mathrm n}$ and $b^{\mathrm n}$ are positive, from
\Needspace{26\baselineskip}
\[
\begin{aligned}
\frac xk y^{\frac12}\eta&=\lim{}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{k}}
=\lim{}^{2^n}\!\surd{\frac{\delta^{\mathrm n}}{k}}\\
&=\frac\delta b\cdot\surd{\frac ba\frac\gamma\delta}
\cdot{}^{2^2}\!\surd{\frac{b^{\prime}}{a^{\prime}}\frac{\gamma^{\prime}}{\delta^{\prime}}}
\\&\quad\cdot{}^{2^3}\!\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}\frac{\gamma^{\prime\prime}}{\delta^{\prime\prime}}}
.\;.\;.{}^{2^n}\!\surd{\frac{b^{\mathrm n-1}}{a^{\mathrm n-1}}\frac{\gamma^{\mathrm n-1}}{\delta^{\mathrm n-1}}}.\;.\;.
\end{aligned}
\]
\Needspace{25\baselineskip}
but, if $\delta$ is negative, from the substitution used by \textsc{Gauss}
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta}{\gamma}}
=\mathrm{tang}\,U\cdot\surd{\frac ab}
=\mathrm{tang}\,V\cdot\surd{\frac ba}
\\=\surd{(\mathrm{tang}\,U\cdot\mathrm{tang}\,V)}
=\mathrm{tang}\,U^{\prime}\\
U+V=2V^{\prime}
\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta^{\prime}}{\gamma^{\prime}}}
=\mathrm{tang}\,2U^{\prime}\cdot\surd{\frac{a^{\prime}}{b^{\prime}}}
=\mathrm{tang}\,2V^{\prime}\cdot\surd{\frac{b^{\prime}}{a^{\prime}}}
\\=\surd{(\mathrm{tang}\,2U^{\prime}\cdot\mathrm{tang}\,2V^{\prime})}
=\mathrm{tang}\,2U^{\prime\prime}\\
U^{\prime}+V^{\prime}=2V^{\prime\prime}
\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta^{\prime\prime}}{\gamma^{\prime\prime}}}
=\mathrm{tang}\,4U^{\prime\prime}\cdot\surd{\frac{a^{\prime\prime}}{b^{\prime\prime}}}
=\mathrm{tang}\,4V^{\prime\prime}\cdot\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}}
\\=\surd{(\mathrm{tang}\,4U^{\prime\prime}\cdot\mathrm{tang}\,4V^{\prime\prime})}
=\mathrm{tang}\,4U^{\prime\prime\prime}\\
U^{\prime\prime}+V^{\prime\prime}=2V^{\prime\prime\prime}
\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta^{\mathrm n}}{\gamma^{\mathrm n}}}
=\mathrm{tang}\,2^nU^{\mathrm n}\cdot\surd{\frac{a^{\mathrm n}}{b^{\mathrm n}}}
=\mathrm{tang}\,2^nV^{\mathrm n}\cdot\surd{\frac{b^{\mathrm n}}{a^{\mathrm n}}}
\\=\surd{(\mathrm{tang}\,2^nU^{\mathrm n}\cdot\mathrm{tang}\,2^nV^{\mathrm n})}
=\mathrm{tang}\,2^nU^{\mathrm n+1}\\
U^{\mathrm n}+V^{\mathrm n}=2V^{\mathrm n+1}
\end{gathered}
\]
because then
\Needspace{32\baselineskip}
\[
\begin{aligned}
\sin U^2&=\frac bc\frac{-\delta}{\alpha},\\[4pt]&\quad
\cos U^2=\frac ac\frac\gamma\alpha,\\[4pt]&\quad
aa\sin U^2+bb\cos U^2=ab\frac\beta\alpha\\[4pt]
\sin V^2&=\frac ac\frac{-\delta}{\beta},\\[4pt]&\quad
\cos V^2=\frac bc\frac\gamma\beta,\\[4pt]&\quad
aa\cos V^2+bb\sin V^2=ab\frac\alpha\beta
\end{aligned}
\]
holds, and these equations also hold when $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n},\allowbreak \alpha^{\mathrm n},\allowbreak \beta^{\mathrm n},\allowbreak \gamma^{\mathrm n},\allowbreak \delta^{\mathrm n},\allowbreak 2^nU^{\mathrm n},\allowbreak 2^nV^{\mathrm n}$
are substituted for $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak U,\allowbreak V$, so that
\Needspace{10\baselineskip}
\[
\eta^{\pm\frac12}
=\lim e^{\pm iU^{\mathrm n}}=\lim e^{\pm iV^{\mathrm n}}=e^{\pm iu}
\]
results.

\SourceLeaf{398}
\Needspace{24\baselineskip}
For $\delta=0$ all $\delta^{\mathrm n}$ vanish, and
\Needspace{26\baselineskip}
\[
\begin{gathered}\frac\alpha a=\frac\beta b=\frac\gamma c=.\;.
\\={}^{2^n}\!\surd{\frac{\alpha^{\mathrm n}}{a^{\mathrm n}}}
={}^{2^n}\!\surd{\frac{\beta^{\mathrm n}}{b^{\mathrm n}}}
={}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{c^{\mathrm n}}}=\frac xk,\\[5pt]
{}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{\alpha^{\mathrm n}}\frac{a^{\mathrm n}}{c^{\mathrm n}}}=\eta=1,\\[5pt] u=0\end{gathered}
\]
\Needspace{25\baselineskip}
If the limits $k,\allowbreak y,\allowbreak x,\allowbreak \eta,\allowbreak u$ obtained when the combined algorithm is formed starting from the quantities $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$ are compared with the limits $k^{\prime},\allowbreak y^{\prime},\allowbreak x^{\prime},\allowbreak \eta^{\prime},\allowbreak u^{\prime}$ that would be obtained by starting such an algorithm from the definite quantities $a^{\prime},\allowbreak b^{\prime},\allowbreak \alpha^{\prime},\allowbreak \beta^{\prime}$ previously obtained as initial terms, it is immediately seen that
\Needspace{18\baselineskip}
\[
\begin{gathered}k^{\prime}=k,\\[5pt] y^{\prime}=yy,\\[5pt]\frac{x^{\prime}}{k^{\prime}}=\frac{xx}{kk},\\[5pt]
\eta^{\prime}=\eta\eta,\\[5pt] u^{\prime}=2u\end{gathered}
\]
must hold, and that the equations formed by this law give, for $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak \alpha^{\mathrm n},\allowbreak \beta^{\mathrm n}$, the corresponding limits $k^{\mathrm n},\allowbreak y^{\mathrm n},\allowbreak x^{\mathrm n},\allowbreak \eta^{\mathrm n},\allowbreak u^{\mathrm n}$.

\Needspace{25\baselineskip}
From equations of the form:
\Needspace{18\baselineskip}
\[
\begin{gathered}\frac{c^{\prime}}{a^{\prime}}=\frac{a-b}{a+b},\\[5pt]
\frac{c^{\prime}}{a^{\prime}}\frac{\gamma^{\prime}}{\alpha^{\prime}}=\left(\frac{\alpha-\beta}{\alpha+\beta}\right)^2,\\[5pt]
\frac{c^{\prime}}{a^{\prime}}\frac{\alpha^{\prime}}{\gamma^{\prime}}=\left(\frac{\gamma-\delta}{\gamma+\delta}\right)^2\end{gathered}
\]
it follows that, if all the terms of the algorithm become positive, $y$, $y\eta$ and
$\dfrac1\eta$ are less than unity.

\Needspace{28\baselineskip}
The method given by \textsc{Gauss} for determining the limit of
$U^{\mathrm n}$ and $V^{\mathrm n}$, and likewise the determination of $\dfrac xk$ with the aid of those angles, leads very rapidly to the result in numerical calculations. The formulas above for determining a real $\eta$ and the corresponding $\dfrac xk$ are less convenient for numerical calculation. This circumstance will have been the reason why \textsc{Gauss} set out the algorithm:]
\Needspace{10\baselineskip}
\[
\begin{aligned}
A^{\prime}&=\frac{A+B}{2},\quad B^{\prime}=\frac{2ABa^{\prime}}{b^{\prime}(A+B)}\\
A^{\prime\prime}&=\frac{A^{\prime}+B^{\prime}}{2},\quad B^{\prime\prime}=\frac{2A^{\prime}B^{\prime}a^{\prime\prime}}{b^{\prime}(A^{\prime}+B^{\prime})}
\end{aligned}
\]
and so on. [with the limit]
\Needspace{10\baselineskip}
\[
\begin{aligned}\frac Hk&=\frac Bb\surd{\frac{bA}{aB}}
\cdot{}^{4}\!\surd{\frac{b^{\prime}A^{\prime}}{a^{\prime}B^{\prime}}}
\\&\quad\cdot{}^{8}\!\surd{\frac{b^{\prime\prime}A^{\prime\prime}}{a^{\prime\prime}B^{\prime\prime}}}
\cdot{}^{16}\!\surd{\frac{b^{\prime\prime\prime}A^{\prime\prime\prime}}{a^{\prime\prime\prime}B^{\prime\prime\prime}}}.\;.\end{aligned}
\]
\Needspace{25\baselineskip}
[which can be reduced to the one above if
$A=\alpha$, $B=\beta$ are set, since then
\SourceLeaf{399}
\Needspace{26\baselineskip}
\[
\begin{gathered}A^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\alpha^{\mathrm n}}{\beta^{\mathrm n}}}\cdot\surd{\alpha\beta},\\[9pt]
B^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\beta_{\mathrm n}}{\alpha^{\mathrm n}}}\cdot\surd{\alpha\beta},\\[9pt] H=x\end{gathered}
\]
holds. The determination of a real $\eta$ is left unfinished by a gap in \textsc{Gauss}'s notes. It is obtained, however, if the same algorithm is formed from $C=\gamma$ and $D=\delta$ as just from $A$ and $B$; for then:
\Needspace{26\baselineskip}
\[
\begin{gathered}
C^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\gamma^{\mathrm n}}{\delta^{\mathrm n}}}\surd{\gamma\delta},\\[7pt]
D^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\delta^{\mathrm n}}{\gamma^{\mathrm n}}}\surd{\gamma\delta}\\
\begin{aligned}\dfrac{H}{k}y^{\frac12}\eta&=\dfrac{D}{b}\cdot\surd{\dfrac{bC}{aD}}\cdot
{}^{4}\!\surd{\dfrac{b^{\prime}C^{\prime}}{a^{\prime}D^{\prime}}}\\&\quad\cdot{}^{8}\!\surd{\dfrac{b^{\prime\prime}C^{\prime\prime}}{a^{\prime\prime}D^{\prime\prime}}}\cdot
{}^{16}\!\surd{\dfrac{b^{\prime\prime\prime}C^{\prime\prime\prime}}{a^{\prime\prime\prime}D^{\prime\prime\prime}}}.\;.\;.\end{aligned}\end{gathered}
\]
and these quantities $C,\allowbreak D$ approach the value $\frac{k}{b^{\prime}}\surd{\gamma\delta}$ rapidly, while $\gamma^{\mathrm n}$ and $\delta^{\mathrm n}$ together either grow or decrease considerably as soon as $\frac{x}{k}y^{\frac12}\eta$ differs from unity.]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{28\baselineskip}
\AGMArticle{19}

[The relations between the differentials of the quantities under investigation are particularly simple when $a$ and $b$ remain unchanged; it follows immediately from the equations expressing the conditions on terms with the same index that the expression
$\frac{1}{2^n}\frac{1}{b^{\mathrm n}}\surd{\frac{\beta^{\mathrm n}\delta_{\mathrm n}}{\alpha^{\mathrm n}\gamma^{\mathrm n}}}\cdot\mathrm{d}\log\frac{\delta^{\mathrm n}}{\beta^{\mathrm n}}$
does not change its value when $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ are successively substituted for $\beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak \alpha$ in it. The two expressions thus obtained can be combined into an expression for the index $n+1$ corresponding to the first one; the value of this expression is therefore also independent of the index $n$. Passing to the limit and comparing with the differentials of the quotients formed in various ways gives
\Needspace{24\baselineskip}
\[
\begin{aligned}\dfrac{1}{k}\mathrm{d}\log\eta
&=\dfrac{1}{a}\surd{\dfrac{\alpha\delta}{\beta\gamma}}\cdot\mathrm{d}\log\dfrac{\delta}{\alpha}
\\[7pt]&=\dfrac{1}{b}\surd{\dfrac{\beta\delta}{\alpha\gamma}}\cdot\mathrm{d}\log\dfrac{\delta}{\beta}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\gamma\delta}{\alpha\beta}}\cdot\mathrm{d}\log\dfrac{\delta}{\gamma}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\delta^{\prime}}{\beta^{\prime}}}\cdot\mathrm{d}\log\dfrac{\delta\delta}{\delta^{\prime}}
\\[7pt]&=\dfrac{1}{a}\surd{\dfrac{\beta\gamma}{\alpha\delta}}\cdot\mathrm{d}\log\dfrac{\gamma}{\beta}
\\[7pt]&=\dfrac{1}{b}\surd{\dfrac{\alpha\gamma}{\beta\delta}}\cdot\mathrm{d}\log\dfrac{\gamma}{\alpha}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\alpha\beta}{\gamma\delta}}\cdot\mathrm{d}\log\dfrac{\alpha}{\beta}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\beta^{\prime}}{\delta^{\prime}}}\cdot\mathrm{d}\log\dfrac{\beta^{\prime}}{\beta\beta}\end{aligned}
\]
\Needspace{16\baselineskip}
a relation that therefore always holds when the indices of $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak \eta$ are increased by the same number of units. From this follows the theorem recorded by \textsc{Gauss}:]
\Needspace{12\baselineskip}
\[
\begin{aligned}\int\dfrac{\mathrm{d}U}{\surd{(aa\sin U^2+bb\cos U^2)}}
&=\int\dfrac{\mathrm{d}V}{\surd{(aa\cos V^2+bb\sin V^2)}}\\[6pt]&=\dfrac{u}{k}\end{aligned}
\]

\Needspace{22\baselineskip}
\SourceLeaf{400}
[With the aid of the equation for $\mathrm{d}\log\frac{\beta^{\prime}}{\beta\beta}$, repeated application of it immediately gives the series for the differentials of the individual quantities $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$; for a negative $\delta$, the result is:
\Needspace{22\baselineskip}
\[
\begin{aligned}\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\alpha}{x}}{\mathrm{d}u}+2c^{\prime}\sin 2V^{\prime}
&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\beta}{x}}{\mathrm{d}u}
\\[7pt]&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\gamma}{x}}{\mathrm{d}u}+a\dfrac{\sin V}{\cos U}
\\[7pt]&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\delta}{x}}{\mathrm{d}u}-b\dfrac{\cos V}{\sin U}
\\[7pt]&=c^{\prime}\sin 2V^{\prime}+c^{\prime\prime}\sin 2^2V^{\prime\prime}+c^{\prime\prime\prime}\sin 2^3V^{\prime\prime\prime}+.\;.\;.\text{]}\end{aligned}
\]

\Needspace{24\baselineskip}
\AGMArticle{20}

[The differentials of the second order, which refer to the quantity $\eta$ as the sole independent variable, can be derived immediately by differentiating the differential equation of the first order, and the determination of their values can be represented in such a way that expressions of the form
\Needspace{12\baselineskip}
\[
\dfrac{\mathrm{d}}{\mathrm{d}\log\eta}
\left[\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}\right]
+\tfrac12\dfrac{\mathrm{d}\log\dfrac{\alpha\beta}{\gamma\delta}}{\mathrm{d}\log\eta}
\cdot\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}
\]
vanish for $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ bearing any common index, in whatever order $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ may be substituted in them. Multiplying the numerator and denominator inside the logarithm to be differentiated twice by $\beta$, replacing $\alpha\beta$ by $b^{\prime}\beta^{\prime}$ and the derivatives of the first order by their values gives, for two successive indices:
\Needspace{12\baselineskip}
\[
\dfrac{\mathrm{dd}\log\dfrac{\beta^{\prime}}{\beta\beta}}{(\mathrm{d}\log\eta)^2}
+2\dfrac{a^{\prime}c^{\prime}}{kk}\dfrac{\delta^{\prime}}{\beta^{\prime}}
-2\dfrac{ac}{kk}\dfrac{\delta}{\beta}-\tfrac12\dfrac{cc}{kk}=0
\]
\Needspace{24\baselineskip}
and from this, by repeated application of this equation and with the aid of the series found in Article 13 for $\mathrm{d}\log\mathrm{M}(a,\allowbreak b)$, the equation
\Needspace{22\baselineskip}
\[
\begin{aligned}\dfrac{\mathrm{d}\log\dfrac{b}{k}}{\mathrm{d}\log y}
&=\dfrac{\mathrm{dd}\log\dfrac{\alpha}{x}}{(\mathrm{d}\log\eta)^2}-\tfrac12\dfrac{ac}{kk}\dfrac{\gamma}{\alpha}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\beta}{x}}{(\mathrm{d}\log\eta)^2}+\tfrac12\dfrac{ac}{kk}\dfrac{\delta}{\beta}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\gamma}{x}}{(\mathrm{d}\log\eta)^2}-\tfrac12\dfrac{ac}{kk}\dfrac{\alpha}{\gamma}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\delta}{x}}{(\mathrm{d}\log\eta)^2}+\tfrac12\dfrac{ac}{kk}\dfrac{\beta}{\delta}\end{aligned}
\]
which remains valid when $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ are given any common index different from zero.

\Needspace{16\baselineskip}
\SourceLeaf{401}
Combining this result with the expansion of $\mathrm{d}\log\frac{\alpha}{x}$ found in the preceding article gives the evaluation of the integral found by \textsc{Gauss}:]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\int\surd{(aa\sin U^2+bb\cos U^2)}\,\mathrm{d}U
\\[7pt]&=\int\dfrac{aabb\,\mathrm{d}V}{(aa\cos V^2+bb\sin V^2)^{\frac32}}\\
&=\dfrac{u}{k}\{a^{\prime}a^{\prime}-2c^{\prime\prime}c^{\prime\prime}-4c^{\prime\prime\prime}c^{\prime\prime\prime}-8c^{\prime\prime\prime\prime}c^{\prime\prime\prime\prime}-.\;.\}\\
&\quad+c^{\prime}\sin 2V^{\prime}-c^{\prime\prime}\sin 4V^{\prime\prime}\\&\quad-c^{\prime\prime\prime}\sin 8V^{\prime\prime\prime}-c^{\prime\prime\prime\prime}\sin 16V^{\prime\prime\prime\prime}-.\;.\;.\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{28\baselineskip}
\AGMArticle{21}

[If the equations between the derivatives of $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ with respect to the quantity $y$ as independent variable are formed, the same coefficients of these derivatives must arise as in the equations for the differentials with respect to $\eta$. Since the latter equations can be put into a form that determines the ratios between the derivatives of quotients, the coefficients mentioned must also be inversely proportional to these derivatives. Replacing them by the reciprocal values shows that the remaining terms of those equations can also be represented by such derivatives, in such a way that the expression of the form
\Needspace{10\baselineskip}
\[
\dfrac{\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\beta}}{\mathrm{d}\log y}\right]}
{\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\beta}}{\mathrm{d}\log\eta}\right]}
-\tfrac12\dfrac{\mathrm{d}\log\dfrac{\alpha\beta}{xx}}{\mathrm{d}\log\eta}
\]
does not change its value for any common index of the symbols $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$, in whatever order the quantities $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ are interchanged. Comparing this expression, which refers to $\frac{\delta}{\beta},\allowbreak \frac{\alpha\gamma}{xx},\allowbreak \eta,\allowbreak y$, with that for $\frac{\delta^{\prime}}{\beta^{\prime}}=\frac{\gamma\delta}{\alpha\beta},\allowbreak \frac{\alpha^{\prime}\gamma^{\prime}}{x^{\prime}x^{\prime}},\allowbreak \eta^{\prime}=\eta\eta,\allowbreak y^{\prime}=yy$ and observing that, by Article 19,
\Needspace{14\baselineskip}
\[
\begin{gathered}\left[\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}\right]^2
=\dfrac{\mathrm{d}\log\dfrac{\gamma^{\prime}}{\beta^{\prime}}}{\mathrm{d}\log\eta}\cdot
\dfrac{\mathrm{d}\log\dfrac{\alpha^{\prime}}{\beta^{\prime}}}{\mathrm{d}\log\eta},\\[9pt]
\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\gamma}}{\mathrm{d}\log\eta}\right]^2
=\dfrac{\mathrm{d}\log\dfrac{\delta^{\prime}}{\alpha^{\prime}}}{\mathrm{d}\log\eta}\cdot
\dfrac{\mathrm{d}\log\dfrac{\delta^{\prime}}{\gamma^{\prime}}}{\mathrm{d}\log\eta}\end{gathered}
\]
shows that the value of that expression must also be independent of the index of the symbols $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ and, as follows from the limits, must equal zero.
\Needspace{22\baselineskip}
\SourceLeaf{402}

To determine the derivative with respect to $y$ of each of the four quantities $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$, it will first be necessary to transform that expression so that it contains only two of the quantities. This can be done, for example, with the aid of the second derivatives of the quotients with respect to $\eta$ determined in the preceding article, so that all expressions
\Needspace{12\baselineskip}
\[
\begin{aligned}&\dfrac{\mathrm d\log\dfrac{\alpha}{\beta}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\log\dfrac{\alpha}{\beta}}{(\mathrm d\log\eta)^2}
\\[8pt]&{}-\dfrac12\dfrac{\mathrm d\log\dfrac{\alpha\beta}{xx}}{\mathrm d\log\eta}
\cdot\dfrac{\mathrm d\log\dfrac{\alpha}{\beta}}{\mathrm d\log\eta}\end{aligned}
\]
vanish, in whatever order $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ are interchanged and whatever common index is given to them and to the symbols $y,\allowbreak x,\allowbreak \eta$. If $\frac{\alpha}{\beta}$ is replaced by $\frac{b^{\prime}\beta^{\prime}}{\beta\beta}$, $\alpha\beta$ by $b^{\prime}\beta^{\prime}$ and, according to the preceding article,
\Needspace{14\baselineskip}
\[
\begin{gathered}\dfrac{\mathrm d\log\dfrac{b^{\prime}}{k}}{2\mathrm d\log y}
\quad\text{by}\\[9pt]
\dfrac{\mathrm d\mathrm d\log\dfrac{\beta^{\prime}}{x}}{(2\mathrm d\log\eta)^2}
+\dfrac12\left[\dfrac{\mathrm d\log\dfrac{\beta\beta}{\beta^{\prime}}}{\mathrm d\log\eta}\right]^2\end{gathered}
\]
it is seen that the expression
\Needspace{12\baselineskip}
\[
\begin{aligned}&\dfrac{\mathrm d\log\dfrac{\beta}{x}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\log\dfrac{\beta}{x}}{(\mathrm d\log\eta)^2}
\\[8pt]&{}-\dfrac12\left[\dfrac{\mathrm d\log\dfrac{\beta}{x}}{\mathrm d\log\eta}\right]^2\end{aligned}
\]
remains unchanged in value, not only, as just found, when $\beta$ is interchanged with $\alpha$ or $\gamma$ or $\delta$, but also when these quantities, together with $y,\allowbreak x,\allowbreak \eta$, are given any common index. For an index that increases steadily, the value of the expression vanishes, and multiplication by $\frac12\surd {\frac{\beta}{x}}$ therefore gives
\Needspace{10\baselineskip}
\[
\dfrac{\mathrm d\surd {\dfrac{\alpha}{x}}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\surd {\dfrac{\alpha}{x}}}{(\mathrm d\log\eta)^2}=0
\]
as a partial differential equation for each of the quantities $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$.]

\Needspace{26\baselineskip}
\AGMArticle{22}
[The values of all terms of the algorithm depend on four quantities, which may be taken as $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$, but also as $k,\allowbreak y,\allowbreak x,\allowbreak \eta$, since these can vary independently of one another. All equations between the terms of the progressions can be put into a form that is homogeneous both in $a,\allowbreak b,\allowbreak c,\allowbreak .\;. a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n},\allowbreak k$ and in

\SourceLeaf{403}

\Needspace{10\baselineskip}
\[
\begin{gathered}\dfrac{\alpha}{k},\ \dfrac{\beta}{k},\ \dfrac{\gamma}{k},\ \dfrac{\delta}{k}\ .\;.\;.\\[8pt]\
{}^{2^n}\!\surd {\dfrac{\alpha^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\beta^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\gamma^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\delta^{\mathrm n}}{k}},\ \dfrac{x}{k}\end{gathered}
\]
The ratios between the latter therefore depend neither on $k$ nor on $x$, but only on $y$ and $\eta$; we can therefore set
\Needspace{14\baselineskip}
\[
\begin{gathered}\alpha=x P(y,\eta)^2,\\[5pt]
\beta=x Q(y,\eta)^2,\\[5pt]
\gamma=x R(y,\eta)^2,\\[5pt]
\delta=x S(y,\eta)^2\end{gathered}
\]
and it then follows from the considerations in Article 18 that these functions $P,\allowbreak \ Q,\allowbreak \ R,\allowbreak \ S$ remain the same when $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ are given any index. \Needspace{16\baselineskip}
From the same article, using also the notation employed in Article 15, it follows for $a,\allowbreak b. c,\allowbreak y$ bearing the same index that
\[
\begin{aligned}
P(y,1)&=py=\surd {\dfrac ak}=\surd {\dfrac a{\mathrm M(a,b)}}\\
Q(y,1)&=qy=\surd {\dfrac bk}\\
R(y,1)&=ry=\surd {\dfrac ck}\\
S(y,1)&=0
\end{aligned}
\]
and, further, as equations corresponding to those by which the quantities $\gamma$ and $\delta$ were determined:
\Needspace{24\baselineskip}
\[
\begin{gathered}
qqrr(qqRR-rrQQ)\\[4pt]=rrpp(ppRR-rrPP)\\
=ppqq(qqPP-ppQQ)\\[4pt]=ppqqrrSS\\[4pt]
\dfrac{PP+QQ}{p(yy)}=\dfrac{RR-SS}{r(yy)}.\\[9pt]
\dfrac{PP-QQ}{r(yy)}=\dfrac{RR+SS}{p(yy)}\\[4pt]
\dfrac{PP+RR}{p(\surd  y)}=\dfrac{QQ+SS}{q(\surd  y)},\\[9pt]
\dfrac{PP-RR}{q(\surd  y)}=\dfrac{QQ-SS}{p(\surd  y)}
\end{gathered}
\]
\Needspace{12\baselineskip}
and as equations representing the law by which the algorithm is formed:
\[
\begin{aligned}
2p(yy)\cdot P(yy,\eta\eta)&=PP+QQ,\\[5pt]
2p(yy)\cdot R(yy,\eta\eta)&=RR+SS\\[5pt]
2r(yy)\cdot R(yy,\eta\eta)&=PP-QQ,\\[5pt]
2r(yy)\cdot P(yy,\eta\eta)&=RR-SS\\[5pt]
q(yy)\cdot Q(yy,\eta\eta)&=PQ,\\[5pt]
q(yy)\cdot S(yy,\eta\eta)&=RS
\end{aligned}
\]
where all functions beside which no argument is written refer to the simple $y$ and $\eta$.

\Needspace{22\baselineskip}
\SourceLeaf{404}

To calculate the values of the functions that belong to given values of $\frac ab=\frac{pp}{qq}$ and $U$ or $V$, the following equations are obtained from \textsc{Gauss}'s formula for $H$ or $x$, if, for brevity,
\Needspace{10\baselineskip}
\[
\begin{aligned}&(a^{\mathrm n}\sin 2^{\mathrm n} U^{\mathrm n})^2+(b^{\mathrm n}\cos 2^{\mathrm n} U^{\mathrm n})^2\\[5pt]&=b^{\mathrm n} b^{\mathrm n}\Delta^{\mathrm n}\Delta^{\mathrm n}\end{aligned}
\]
is set:
\Needspace{18\baselineskip}
\[
\begin{aligned}
Q&=q\cdot\surd \Delta\cdot{}^{4}\!\surd {\Delta^{\prime}}\cdot{}^{8}\!\surd {\Delta^{\prime\prime}}\cdot{}^{16}\!\surd {\Delta^{\prime\prime\prime}}.\;.\;.\\[9pt]
P&=\dfrac pq Q\dfrac1\Delta\\[9pt]
R&=\dfrac rq Q\dfrac{\cos U}{\Delta}\\[9pt]
S&=\dfrac pr Q\dfrac{\sin U}{\Delta}i
\end{aligned}
\]

\Needspace{20\baselineskip}
The determination of the quantities $k,\allowbreak y,\allowbreak x,\allowbreak \eta$ as limits shows that, with a suitable choice of the signs of the functions $P,\allowbreak Q,\allowbreak R,\allowbreak S$, which is still permissible here, for values of $y,\allowbreak y\eta,\allowbreak \frac1\eta$ decreasing to zero, the expressions
\Needspace{16\baselineskip}
\[
\begin{gathered}P(y,\eta),\\[6pt] Q(y,\eta).\\[6pt]
\dfrac{R(y,\eta)}{y^{\frac14}\eta^{\frac12}},\\[6pt]
\dfrac{S(y,\eta)}{y^{\frac14}\eta^{\frac12}}\end{gathered}
\]
\Needspace{16\baselineskip}
approach the limit unity; but for a steadily decreasing $y$ and a finite real $u$ the expressions
\[
\begin{gathered}P(y,e^{2iu}),\\[6pt] Q(y,e^{2iu}),\\[6pt]
\dfrac{R(y,e^{2iu})}{2y^{\frac14}\cos u},\\[6pt]
\dfrac{S(y,e^{2iu})}{i2y^{\frac14}\sin u}\end{gathered}
\]
have that limit.

\Needspace{16\baselineskip}
The functions $P,\allowbreak Q,\allowbreak R,\allowbreak iS$ have real values for a complex $\eta^{\frac12}$ of the form $e^{iu}$ and remain unchanged except for $iS$, which merely changes sign, when $u$ is changed into $-u$; thus
\Needspace{10\baselineskip}
\[
\begin{aligned}\dfrac{P(y,\dfrac1\eta)}P
&=\dfrac{Q(y,\dfrac1\eta)}Q
\\[7pt]&=\dfrac{R(y,\dfrac1\eta)}R
\\[7pt]&=\dfrac{-S(y,\dfrac1\eta)}S=1
\text{]}\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{28\baselineskip}
\AGMArticle{23}
[If the same algorithm as before for $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ is now formed for $A,\allowbreak B,\allowbreak C,\allowbreak D$ and $A=\gamma,\allowbreak \ B=\delta$ is set, then evidently, for every $n$, $A^{\mathrm n}=\gamma^{\mathrm n},\allowbreak \ B^{\mathrm n}=\delta^{\mathrm n},\allowbreak \ C^{\mathrm n}=\alpha^{\mathrm n},\allowbreak \ D^{\mathrm n}=\beta^{\mathrm n}$, and hence for the limits $K,\allowbreak H$ corresponding to
\SourceLeaf{405}
$x,\allowbreak \eta$: $\frac{x}k=\frac Kk\cdot y^{\frac12}\cdot H,\allowbreak \ \frac{x}k y^{\frac12}\eta=\frac Kk$; the functional equations are therefore
\Needspace{14\baselineskip}
\[
\begin{aligned}\dfrac{R(y,\dfrac1{y\eta})}P
&=\dfrac{S(y,\dfrac1{y\eta})}Q
\\[7pt]&=\dfrac{P(y,\dfrac1{y\eta})}R
\\[7pt]&=\dfrac{Q(y,\dfrac1{y\eta})}S
\\[7pt]&=y^{-\frac14}\eta^{-\frac12}\end{aligned}
\]

If, however, $A=\beta,\allowbreak \ B=\alpha$ is set, then $C=-\delta,\allowbreak \ D=-\gamma$, and for every $n$ equal to or greater than unity: $A^{\mathrm n}=\alpha^{\mathrm n},\allowbreak \ B^{\mathrm n}=\beta^{\mathrm n},\allowbreak \ C^{\mathrm n}=\gamma^{\mathrm n},\allowbreak \ D=\delta^{\mathrm n}$; thus one obtains:
\Needspace{14\baselineskip}
\[
\begin{aligned}\dfrac{Q(y,-\eta)}P
&=\dfrac{P(y,-\eta)}Q
\\[7pt]&=-\dfrac{iS(y,-\eta)}R
\\[7pt]&=-\dfrac{iR(y,-\eta)}S\\[7pt]&=1\end{aligned}
\]

\Needspace{22\baselineskip}
Finally, if $2\surd {A^{\prime\prime}}=\surd \alpha+\surd \beta,\allowbreak \ 2\surd {C^{\prime\prime}}=\surd \alpha-\surd \beta$ is set, then for every $n\geqq1$
\[
\begin{gathered}
2A^{\mathrm n+1}=\surd {a^{\mathrm n}\alpha^{\mathrm n}}+\surd {b^{\mathrm n}\beta^{\mathrm n}},\\[7pt]
2C^{\mathrm n+1}=\surd {a^{\mathrm n}\alpha^{\mathrm n}}-\surd {b^{\mathrm n}\beta^{\mathrm n}}\\[7pt]
2B^{\mathrm n+1}=\surd {b^{\mathrm n}\alpha^{\mathrm n}}+\surd {a^{\mathrm n}\beta^{\mathrm n}},\\[7pt]
2D^{\mathrm n+1}=\surd {b^{\mathrm n}\alpha^{\mathrm n}}-\surd {a^{\mathrm n}\beta^{\mathrm n}}\\[7pt]
2\surd {A^{\mathrm n+2}}=\surd {\alpha^{\mathrm n}}+\surd {\beta^{\mathrm n}},\\[7pt]
2\surd {C^{\mathrm n+2}}=\surd {\alpha^{\mathrm n}}-\surd {\beta^{\mathrm n}},\\[7pt]
4A^{\mathrm n+1}C^{\mathrm n+1}=c^{\mathrm n}\gamma^{\mathrm n}\\[7pt]
\left(\dfrac Kk\right)^4=\dfrac{x}k,\\[7pt] HH=\eta
\end{gathered}
\]
and hence:
\Needspace{12\baselineskip}
\[
\begin{aligned}
2P(y^4,\eta\eta)&=P+Q,\\[6pt]2R(y^4,\eta\eta)&=P-Q\\[6pt]
2P(yy,\eta)^2&=pP+qQ,\\[6pt]2R(yy,\eta)^2&=pP-qQ\\[6pt]
2Q(yy,\eta)^2&=qP+pQ.\\[6pt]2S(yy,\eta)^2&=qP-pQ
\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}
p(\surd  y)\cdot P(\surd  y,\eta)&=PP+RR,\\[6pt]
q(\surd  y)\cdot P(\surd  y,\eta)&=QQ-SS,\\[6pt]
r(\surd  y)\cdot R(\surd  y,\eta&=2PR\\[6pt]
q(\surd  y)\cdot Q(\surd  y,\eta)&=PP-RR,\\[6pt]
p(\surd  y)\cdot Q(\surd  y,\eta)&=QQ+SS,\\[6pt]
r(\surd  y)\cdot S(\surd  y,\eta&=2QS
\end{aligned}
\]
where once again those functions to which no arguments are appended refer to the simple $y$ and $\eta$.

The new algorithm thus obtained, in which one passes from the functions $P,\allowbreak Q,\allowbreak R,\allowbreak S$ with the arguments $y,\allowbreak \eta$ to the functions with the arguments $yy,\allowbreak \eta$, is evidently the one used by \textsc{Gauss} in Article 16 of the \textit{Determinatio attractionis quam in punctum quodvis positionis datae exerceret planeta etc.}

The relations between the functions referring to the two arbitrary values $\xi,\allowbreak \eta$ of the second argument and those functions with the second arguments $\xi\eta$ and $\frac\xi\eta$ can be derived in various ways with
\SourceLeaf{406}
the aid of the algorithm established for $\alpha,\allowbreak \beta$. The method in which the developments are least lengthy seems to be the one referring to functions in which, alongside the second arguments $\xi\eta$ and $\frac{\xi}{\eta}$, the first argument is the square of the first argument of the functions that have $\xi,\allowbreak \eta$ as their second argument.]

\Needspace{22\baselineskip}
\AGMArticle{24}
[In the algorithm of the arithmetic–geometric mean, the terms arising through backward extension yield, with the aid of the equations
\Needspace{12\baselineskip}
\[
\begin{aligned}\dfrac{a_{\mathrm n}}{{}^{\mathrm n}\!a}&=\dfrac{c_{\mathrm n}}{{}^{\mathrm n}\!c}\\[7pt]&=\dfrac{b_{\mathrm n}}{{}^{\mathrm n}\!b}\\[7pt]&=\dfrac{1}{2^{\mathrm n}}\end{aligned}
\]
\Needspace{28\baselineskip}
the terms $a_{\mathrm n},\allowbreak c_{\mathrm n},\allowbreak b_{\mathrm n}$, which depend on $a,\allowbreak c$ in the same way as $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n}$ depend on $a,\allowbreak b$. If, accordingly, in the combined algorithm $b$ is interchanged with $c$ and $\beta$ with $\gamma$ at the same time, while $\alpha$ is left unchanged, then $\delta$ changes only its sign; we therefore obtain an algorithm that depends on $a,\allowbreak c,\allowbreak \alpha,\allowbreak \gamma$ in the same way as the one considered so far depends on $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$, if we set
\[
\begin{gathered}
\alpha_0=\alpha,\\[7pt]\gamma_0=\beta,\\[7pt]\beta_0=\gamma,\\[7pt]\delta_0=-\delta\\[8pt]
\begin{aligned}
\alpha_1&=\dfrac{1}{a_1}\left(\dfrac{\alpha_0+\gamma_0}{2}\right)^2
\\[6pt]&=\dfrac{1}{b_1}\left(\dfrac{\beta_0-\delta_0}{2}\right)^2,
\\[7pt]\gamma_1&=\dfrac{1}{c_1}\alpha_0\gamma_0\\[8pt]
\beta_1&=\dfrac{1}{b_1}\left(\dfrac{\alpha_0-\gamma_0}{2}\right)^2
\\[6pt]&=\dfrac{1}{a_1}\left(\dfrac{\beta_0+\delta_0}{2}\right)^2,
\\[7pt]\delta_1&=\dfrac{1}{c_1}\beta_0\delta_0
\end{aligned}
\end{gathered}
\]
\Needspace{20\baselineskip}
and so on up to the limits:
\[
\begin{gathered}
\lim a_{\mathrm n}=\lim c_{\mathrm n}=\mathrm{M}(a,c)=l\\[7pt]
\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{b_{\mathrm n}}{4l}}=e^{-\dfrac{\pi}{2}\dfrac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}}=\surd  z\\[7pt]
\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{\alpha_{\mathrm n}}{l}}=\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{\gamma_{\mathrm n}}{l}}=\dfrac{\lambda}{l}\\[7pt]
{}^{2^{n-1}}\!\surd {\left[\surd {\dfrac{\beta_{\mathrm n}}{4l}}\mathbin{\pm}\surd {\dfrac{\delta_{\mathrm n}}{4l}}\right]}=\dfrac{\lambda}{l}z^{\frac12}\zeta^{\pm1}
\end{gathered}
\]
Thus $\alpha,\allowbreak \gamma,\allowbreak \beta,\allowbreak -\delta$ are functions of $l,\allowbreak z,\allowbreak \lambda,\allowbreak \zeta$ of the same kind as $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ are of $k,\allowbreak y,\allowbreak x,\allowbreak \eta$; and since $\frac{l}{\lambda}$ depends only on $y$ and $\eta$, in precisely the same way as $\frac{\lambda}{l}$ depends on $\eta$ and $y$, for $\frac{\log y}{\pi}=\frac{\pi}{\log z}$,

\SourceLeaf{407}

\Needspace{22\baselineskip}
\[
\begin{aligned}\dfrac{P(z,\zeta)}{P(y,\eta)}&=\dfrac{R(z,\zeta)}{Q(y,\eta)}\\[7pt]&=\dfrac{Q(z,\zeta)}{R(y,\eta)}\\[7pt]&=\dfrac{iS(z,\zeta)}{S(y,\eta)}\\[7pt]&=T(y,\eta)\\[7pt]&=\dfrac{1}{T(z,\zeta)}\end{aligned}
\]
\Needspace{10\baselineskip}
must hold. Here, besides $T$, $\zeta$ must still be determined as a function of $y,\allowbreak \eta$, and specifically $\zeta$ so that $y,\allowbreak \eta,\allowbreak \zeta$ can be interchanged respectively with $z,\allowbreak \zeta,\allowbreak \eta$, thus so that
\[
\begin{aligned}\dfrac{\log y}{\pi}&=\dfrac{\pi}{\log z}\\[7pt]&=\varphi[(\log\eta)^2,(\log\zeta)^2]\\[7pt]&=\dfrac{1}{\varphi[(\log\zeta)^2,(\log\eta)^2]}\end{aligned}
\]
holds.

\Needspace{24\baselineskip}
Here the same signs have been taken for $P,\allowbreak Q,\allowbreak R$ as square roots of $\frac{\alpha}{x},\allowbreak \frac{\beta}{x},\allowbreak \frac{\gamma}{x}$, because by Article 18 $\eta$ and $\zeta$ take the value $1$ at the same time, and hence by Articles 22 and 17
\[
\begin{aligned}\dfrac{P(z,1)}{P(y,1)}&=\dfrac{R(z,1)}{Q(y,1)}\\[7pt]&=\dfrac{Q(z,1)}{R(y,1)}\\[7pt]&=T(y,1)\\[7pt]&=\dfrac{1}{T(z,1)}\\[7pt]&=\dfrac{pz}{py}\\[7pt]&=\dfrac{rz}{qy}\\[7pt]&=\dfrac{qz}{ry}\\[7pt]&=\surd {\dfrac{-\log y}{\pi}}\\[7pt]&=\surd {\dfrac{\pi}{-\log z}}\end{aligned}
\]
holds; the sign of the square root used here is the one for which the real part is positive.

If the second arguments $\zeta,\allowbreak \eta$ are changed into their reciprocals, then $P,\allowbreak Q,\allowbreak R$ remain unchanged and $S$ changes only its sign; thus
\Needspace{5\baselineskip}
\[
T(y,\eta)=T(y,\tfrac{1}{\eta})
\]
and a corresponding condition holds for $y$ as a function of $\eta,\allowbreak \zeta$, as is intended to be indicated by the form of the $\varphi$ function given above.

\Needspace{18\baselineskip}
If, in the equation by which $T$ was introduced, $P,\allowbreak Q,\allowbreak R,\allowbreak S$ are transformed so that the arguments $z,\allowbreak \zeta,\allowbreak y,\allowbreak \eta$ pass first into $z,\allowbreak -\zeta,\allowbreak y,\allowbreak \frac{1}{y\eta}$ and then into $\surd  z,\allowbreak \zeta,\allowbreak yy,\allowbreak \eta\eta$, and account is taken of the fact that
\[
\begin{aligned}\dfrac{p\surd  z}{pyy}&=\dfrac{r\surd  z}{qyy}\\[7pt]&=\dfrac{q\surd  z}{ryy}\\[7pt]&=\surd {\dfrac{-\log yy}{\pi}}\\[7pt]&=\surd {\dfrac{\pi}{-\log\surd  z}}\end{aligned}
\]
holds, one obtains
\Needspace{24\baselineskip}
\[
\begin{gathered}\begin{aligned}\dfrac{Q(z,-\zeta)}{R(y,\dfrac{1}{y\eta})}&=\dfrac{iS(z,-\zeta)}{S(y,\dfrac{1}{y\eta})}\\[7pt]&=\dfrac{P(z,-\zeta)}{R(y,\dfrac{1}{y\eta})}\\[7pt]&=\dfrac{R(z,-\zeta)}{Q(y,\dfrac{1}{y\eta})}\\[7pt]&=y^{\frac14}\eta^{\frac12}T(y,\eta)\\[7pt]&=T(y,\tfrac{1}{y\eta})\end{aligned}\\[10pt]\begin{aligned}\dfrac{P(\surd  z,\zeta)}{P(yy,\eta\eta)}&=\dfrac{R(\surd  z,\zeta)}{Q(yy,\eta\eta)}\\[7pt]&=\dfrac{Q(\surd  z,\zeta)}{R(yy,\eta\eta)}\\[7pt]&=\dfrac{iS(\surd  z,\zeta)}{S(yy,\eta\eta)}\\[7pt]&=2\surd {\dfrac{\pi}{-\log yy}}\cdot T(y,\eta)^2\\[7pt]&=T(yy,\eta\eta)\end{aligned}\end{gathered}
\]

\SourceLeaf{408}

\Needspace{22\baselineskip}
\[
\begin{gathered}\begin{aligned}\dfrac{\log y}{\pi}&=\dfrac{\pi}{\log z}\\[7pt]&=\varphi[(\log\eta)^2,(\log\zeta)^2]\\[7pt]&=\varphi[(\log\eta)^2,(\pi i+\log\zeta)^2]\end{aligned}\\[10pt]\begin{aligned}\dfrac{\log yy}{\pi}&=\dfrac{\pi}{\log\surd  z}\\[7pt]&=2\varphi[(\log\eta)^2,\log\zeta)^2]\\[7pt]&=\varphi[(\log\eta\eta)^2,(\log\zeta)^2]\end{aligned}\end{gathered}
\]
and hence
\Needspace{8\baselineskip}
\[
\begin{gathered}
T(y,\eta)=\surd {\dfrac{-\log y}{\pi}}\cdot e^{\frac{(\log\eta)^2}{4\log y}}\\[7pt]
\dfrac{\log y}{\pi}=\dfrac{\pi}{\log z}=\mathbin{\pm}i\cdot\dfrac{\log\eta}{\log\zeta}
\end{gathered}
\]
Here the sign of the square root is to be taken so that its real part is positive, but the sign of $\mathbin{\pm}i\frac{\log\eta}{\log\zeta}$ so that the real part of this expression is negative.]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\Needspace{28\baselineskip}
\AGMArticle{25}
[From the functional equations for $P,\allowbreak Q,\allowbreak R,\allowbreak S$ that hold when the second argument $\eta$ is changed into its reciprocal, when its sign is changed and when it is multiplied by the first argument $y$, as well as from the known values of the functions for $\eta=1$, or also from the partial differential equation established in Article 21 for the general functions, it follows that, if $P,\allowbreak Q,\allowbreak R,\allowbreak S$ can be expanded in series in increasing integer powers of $y^{\frac14}$ and $\eta^{\frac12}$, these must be
\Needspace{30\baselineskip}
\[
\begin{aligned}
P(y,\eta)&=1+y(\eta+\eta^{-1})\\[4pt]&\quad{}+y^4(\eta^2+\eta^{-2})\\[4pt]&\quad{}+y^9(\eta^3+\eta^{-3})\\[4pt]&\quad{}+y^{16}(\eta^4+\eta^{-4})+\,+\,.\\[10pt]
Q(y,\eta)&=1-y(\eta+\eta^{-1})\\[4pt]&\quad{}+y^4(\eta^2+\eta^{-2})\\[4pt]&\quad{}-y^9(\eta^3+\eta^{-3})\\[4pt]&\quad{}+y^{16}(\eta^4+\eta^{-4})-\,+\,.\\[10pt]
R(y,\eta)&=y^{\frac14}(\eta^{\frac12}+\eta^{-\frac12})+y^{\frac94}(\eta^{\frac32}+\eta^{-\frac32})\\[4pt]&\quad{}+y^{\frac{25}4}(\eta^{\frac52}+\eta^{-\frac52})\\[4pt]&\quad{}+y^{\frac{49}4}(\eta^{\frac72}+\eta^{-\frac72})+\,+\,.\\[10pt]
S(y,\eta)&=y^{\frac14}(\eta^{\frac12}-\eta^{-\frac12})-y^{\frac94}(\eta^{\frac32}-\eta^{-\frac32})\\[4pt]&\quad{}+y^{\frac{25}4}(\eta^{\frac52}-\eta^{-\frac52})\\[4pt]&\quad{}-y^{\frac{49}4}(\eta^{\frac72}-\eta^{-\frac72})+\,-\,.
\end{aligned}
\]

\Needspace{24\baselineskip}
The statement that the series $P,\allowbreak Q$ multiplied by the limit $\surd  H$ represent the quantities $\surd  A,\allowbreak \surd  B$, to which the algorithm used by \textsc{Gauss} and reproduced at the end of Article 18 refers, is given as a special theorem in the manuscript remains, and at the same time it is noted that]
\SourceLeaf{409}

\Needspace{24\baselineskip}
\[
\begin{aligned}
\operatorname{tang}\tfrac12 U
 &=\dfrac{\begin{gathered}y^{\frac18}\sin\dfrac12u-y^{\frac98}\sin\dfrac32u\\[3pt]+y^{\frac{25}8}\sin\dfrac52u-y^{\frac{49}8}\sin\dfrac72u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac18}\cos\dfrac12u+y^{\frac98}\cos\dfrac32u\\[3pt]+y^{\frac{25}8}\cos\dfrac52u+y^{\frac{49}8}\cos\dfrac72u+\mathord{.}\,\mathord{.}\end{gathered}}\\[14pt]
\operatorname{tang} U^{\prime}
 &=\dfrac{\begin{gathered}y^{\frac14}\sin u-y^{\frac94}\sin3u\\[3pt]+y^{\frac{25}4}\sin5u-y^{\frac{49}4}\sin7u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac14}\cos u+y^{\frac94}\cos3u\\[3pt]+y^{\frac{25}4}\cos5u+y^{\frac{49}4}\cos7u+\mathord{.}\,\mathord{.}\end{gathered}}\\[14pt]
\operatorname{tang}2U^{\prime\prime}
 &=\dfrac{\begin{gathered}y^{\frac12}\sin2u-y^{\frac92}\sin6u\\[3pt]+y^{\frac{25}2}\sin10u-y^{\frac{49}2}\sin14u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac12}\cos2u+y^{\frac92}\cos6u\\[3pt]+y^{\frac{25}2}\cos10u+y^{\frac{49}2}\cos14u+\mathord{.}\,\mathord{.}\end{gathered}}
\end{aligned}
\]
[results. For the theorem that the series $P$, $Q$ satisfy the functional equations that determine the algorithm discussed, and that were collected above in Article 22, \textsc{Gauss} probably also gave another proof, besides the proof based on transforming those series into infinite products and contained in the paper ‘Hundred Theorems on the New Transcendent’ that follows below, such as can easily be obtained from the indications given above in Article 16.]

\Needspace{24\baselineskip}
\AGMArticle{26}
[If, departing from the notation followed in the preceding articles, we denote the first derivatives of the functions $P(y,\allowbreak \eta)$, $Q(y,\allowbreak \eta)$, $R(y,\allowbreak \eta)$, $S(y,\allowbreak \eta)$ with respect to the quantity $\log\eta$ as independent variable by $P^{\prime}$, $Q^{\prime}$, $R^{\prime}$, $S^{\prime}$ and the second derivatives with respect to the same quantity by $P^{\prime\prime}$, $Q^{\prime\prime}$, $R^{\prime\prime}$, $S^{\prime\prime}$, and further the first derivatives of the functions $py$, $qy$, $ry$ with respect to $\log y$ as independent variable by $p^{\prime}$, $q^{\prime}$, $r^{\prime}$, then the differential equations found for $a$, $b$, $c$, $\alpha$, $\beta$, $\gamma$, $\delta$ give:
\Needspace{12\baselineskip}
\[
\begin{aligned}\dfrac{qr^{\prime}-rq^{\prime}}{qrp^4}&=\dfrac{pr^{\prime}-rp^{\prime}}{rpq^4}
 \\[7pt]&=\dfrac{qp^{\prime}-pq^{\prime}}{pqr^4}\\[7pt]&=\tfrac14\end{aligned}
\]
\Needspace{20\baselineskip}
\[
\begin{aligned}\dfrac{PS^{\prime}-SP^{\prime}}{ppQR}&=\dfrac{QS^{\prime}-SQ^{\prime}}{qqPR}
 \\[7pt]&=\dfrac{RS^{\prime}-SR^{\prime}}{rrPQ}\\[7pt]&=\dfrac{QR^{\prime}-RQ^{\prime}}{ppPS}
 \\[7pt]&=\dfrac{PR^{\prime}-RP^{\prime}}{qqQS}\\[7pt]&=\dfrac{QP^{\prime}-PQ^{\prime}}{rrRS}\\[7pt]&=1\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}-4\dfrac{Q^{\prime}}Q&=(ry)^2\mathbin{.}\dfrac{S(yy,\eta\eta)}{Q(yy,\eta\eta)}\\[6pt]&\quad{}+
(ryy)^2\mathbin{.}\dfrac{S(y^4,\eta^4)}{Q(y^4,\eta^4)}\\[6pt]&\quad{}+
(ry^4)^2\mathbin{.}\dfrac{S(y^8,\eta^8)}{Q(y^8,\eta^8)}+\mathord{.}\,\mathord{.}\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\dfrac{P^{\prime}P^{\prime}-PP^{\prime\prime}}{PP}+\tfrac14pprr\dfrac{RR}{PP}
 &=\dfrac{Q^{\prime}Q^{\prime}-QQ^{\prime\prime}}{QQ}-\tfrac14pprr\dfrac{SS}{QQ}
\\[8pt]&=\dfrac{R^{\prime}R^{\prime}-RR^{\prime\prime}}{RR}+\tfrac14pprr\dfrac{PP}{RR}
 \\[8pt]&=\dfrac{S^{\prime}S^{\prime}-SS^{\prime\prime}}{SS}-\tfrac14pprr\dfrac{QQ}{SS}
\\[8pt]&=-\dfrac{q^{\prime}}q\\[8pt]&=\tfrac18\{(ry)^4+2(ryy)^4+4(ry^4)^4+8(ry^8)^4+\mathord{.}\,\mathord{.}\}
\end{aligned}
\]

\SourceLeaf{410}

\Needspace{8\baselineskip}
\[
\dfrac{\mathrm d\mathrm dP}{(\mathrm d\log\eta)^2}
 =\dfrac{\mathrm dP}{\mathrm d\log y},
\]
each of the functions $P$, $Q$, $R$, $S$ satisfying this last equation. The preceding chain of equalities between the first and second derivatives of the functions with respect to the quantity $\log\eta$ is found, as far as it concerns $P$ and $S$, in \textsc{Gauss}'s manuscript remains at a place separate from the other investigations of these functions. There $P$, $S$, $p$, $r$ are defined by their series in a form somewhat more convenient for this particular development than the one used here, \Needspace{14\baselineskip}
and the text then reads,] \textit{this gives}
\[
\begin{aligned}
P^{\prime}P^{\prime}-PP^{\prime\prime}&=-\dfrac{\mathrm dp(yy)}{\mathrm d\log y}\mathbin{.}P(yy,\eta\eta)\\[5pt]&\quad{}-
\dfrac{\mathrm dr(yy)}{\mathrm d\log y}\mathbin{.}R(yy,\eta\eta)\\[9pt]
S^{\prime}S^{\prime}-SS^{\prime\prime}&=+\dfrac{\mathrm dr(yy)}{\mathrm d\log y}\mathbin{.}P(yy,\eta\eta)\\[5pt]&\quad{}-
\dfrac{\mathrm dp(yy)}{\mathrm d\log y}\mathbin{.}R(yy,\eta\eta)
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}
PP&=+p(yy)\mathbin{.}P(yy,\eta\eta)+r(yy)\mathbin{.}R(yy,\eta\eta)\\
SS&=-r(yy)\mathbin{.}P(yy,\eta\eta)+p(yy)\mathbin{.}R(yy,\eta\eta)
\end{aligned}
\]
\Needspace{10\baselineskip}
\textit{it remains to note here (though the proof of this lies deeper)}
\[
\begin{aligned}&p(yy)\mathbin{.}\dfrac{\mathrm dr(yy)}{\mathrm d\log y}
-r(yy)\mathbin{.}\dfrac{\mathrm dp(yy)}{\mathrm d\log y}
\\[6pt]&=\tfrac12p(yy)\mathbin{.}r(yy)\mathbin{.}\{p(yy)^4-r(yy)^4\}\end{aligned}
\]
\Needspace{10\baselineskip}
\textit{hence}
\[
\begin{aligned}&\dfrac{P^{\prime}P^{\prime}-PP^{\prime\prime}}{PP}-\dfrac{S^{\prime}S^{\prime}-SS^{\prime\prime}}{SS}
\\[6pt]&=-\tfrac12\left(\dfrac{PP}{SS}+\dfrac{SS}{PP}\right)
\mathbin{.}p(yy)\mathbin{.}r(yy)\mathbin{.}\{p(yy)^2-r(yy)^2\}\end{aligned}
\]
\Needspace{14\baselineskip}
\textit{one also finds}
\[
\begin{aligned}
PS^{\prime}-SP^{\prime}={}&\tfrac12\left\{\begin{gathered}y^{\frac18}+3y^{\frac98}\\[3pt]-5y^{\frac{25}8}
 -7y^{\frac{49}8}+9y^{\frac{81}8}+\mathord{.}-\mathord{.}-\mathord{.}\end{gathered}\right\}\times\\[10pt]
&\times\left\{\begin{gathered}y^{\frac18}(\eta^{\frac12}+\eta^{-\frac12})
\\[3pt]-y^{\frac98}(\eta^{\frac32}+\eta^{-\frac32})
\\[3pt]-y^{\frac{25}8}(\eta^{\frac52}+\eta^{-\frac52})
 +\mathord{.}+\mathord{.}-\mathord{.}-\end{gathered}\right\}
\end{aligned}
\]
\Needspace{6\baselineskip}
\textit{The square of the second factor on the other side of the preceding equation becomes}
\[
=r\mathbin{.}Q(y,\eta\eta)+q\mathbin{.}R(y,\eta\eta)
\]
\Needspace{6\baselineskip}
\textit{The first factor becomes}
\[
=\{p(yy)^2+r(yy)^2\}{}^4\!\surd \tfrac12
 \{p(yy)^2-r(yy)^2\}p(yy)ryy)\ ?
\]
\Needspace{12\baselineskip}
\textit{Taken together, reductis reducendis, this becomes}

\SourceLeaf{411}

\[
\begin{aligned}
(PS^{\prime}-SP^{\prime})^2={}&\tfrac14\{p(yy)^2+r(yy)^2\}\\[6pt]&\quad\{p(yy)P(yy,\eta\eta)-r(yy)R(yy,\eta\eta)\}\times\\
&\times\{r(yy)P(yy,\eta\eta)+p(yy)R(yy,\eta\eta)\}\\[10pt]
={}&\tfrac14\{[p(yy)^2-r(yy)^2]PP+2p(yy)r(yy)SS\}\times\\
&\times\{2p(yy)r(yy)PP-[p(yy)^2-r(yy)^2]SS\}
\end{aligned}
\]
\Needspace{16\baselineskip}
\textit{If, therefore, one sets}
\[
\eta=e^{i\varphi}
\]
\[
\dfrac{-iS}{P}\surd {\dfrac{p(yy)^2-r(yy)^2}{2p(yy)r(yy)}}=\sin\theta
\]
\textit{this gives}
\[
\mathrm d\varphi=
\dfrac{2\,\mathrm d\theta}
 {\surd {\left(\begin{gathered}{}[p(yy)^2-r(yy)^2]\cos\theta^2\\[3pt]{}+
[p(yy)^2+r(yy)^2]\sin\theta^2\end{gathered}\right)}}
\]
\[
\cos\theta=\dfrac RP\surd {\dfrac{p(yy)^2+r(yy)^2}{2p(yy)r(yy)}}
\]
\begin{center}\rule{0.23\textwidth}{0.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage
\SourceLeaf{412}
\fancyhead[L]{\small ARITHMETIC–GEOMETRIC MEAN.}
\pdfbookmark[1]{Arithmetic–geometric means}{en-agm-numerical-table}
\begin{center}
\textit{Arithmetic–geometric means between unity and the sines at each half-degree.}\par
\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.0}
\endgroup\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\SourceLeaf{413}\fancyhead[L]{\small LEMNISCATIC FUNCTIONS I.}\pdfbookmark[0]{More elegant properties of the integral}{en-lemniscatic-i}\hypertarget{en-lemniscatic-i}{}\zlabel{en-lemniscatic-i}

\begin{center}
\textbf{MORE ELEGANT PROPERTIES OF THE INTEGRAL $\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^4)}$.}
\end{center}
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\LemnArticle{1}
We always denote the value of this integral from $x=0$ to $x=1$ by $\frac12\varpi$. We denote the variable $x$ by the notation sin lemn with respect to the integral, and by cos lemn with respect to the complement of the integral to $\frac12\varpi$. Thus
\[
\begin{gathered}\slemn\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}=x,\\[8pt]
\clemn\left(\tfrac12\varpi-\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}\right)=x\end{gathered}
\]
The variable $x$ can be considered as the radius vector of the curve, and the integral as the corresponding arc of the curve; the curve will then be the one that has been called the lemniscate. This is enough to understand what follows.
\Needspace{12\baselineskip}
\LemnArticle{2}
\[
\begin{gathered}1=ss+cc+sscc\\[6pt]\text{or}\quad
2=(1+ss)(1+cc)=\left(\dfrac1{ss}-1\right)\left(\dfrac1{cc}-1\right)\end{gathered}
\]
\[
s=\surd\dfrac{1-cc}{1+cc},\qquad c=\surd\dfrac{1-ss}{1+ss}
\]
\[
\begin{aligned}
\slemn(a\pm b)&=\dfrac{sc^{\prime}\pm s^{\prime}c}{1\mp scs^{\prime}c^{\prime}}\\[10pt]
\clemn(a\pm b)&=\dfrac{cc^{\prime}\mp ss^{\prime}}{1\pm ss^{\prime}cc^{\prime}}
\end{aligned}
\]
\[
\slemn(-a)=-\slemn a,\qquad \clemn(-a)=\clemn a
\]
\Needspace{14\baselineskip}
\[
\begin{array}{ll}
\slemn k\varpi=0&\slemn(k+\dfrac12)\varpi=\pm1\\[10pt]
\clemn k\varpi=\pm1&\clemn(k+\dfrac12)\varpi=0
\end{array}
\]

\SourceLeaf{414}

With $k$ denoting any positive or negative integer, the upper sign is to be taken whenever $k$ is even, and the lower whenever it is odd.
\Needspace{16\baselineskip}
\LemnArticle{3}
\[
\begin{aligned}\slemn\varphi&=s\end{aligned}
\]
\[
\begin{aligned}\slemn2\varphi&=sc(1+ss)\dfrac2{1+s^4}=sc(1+cc)\dfrac2{1+c^4}\end{aligned}
\]
\[
\begin{aligned}\slemn3\varphi&=s\dfrac{3-6s^4-s^8}{1+6s^4-3s^8}\end{aligned}
\]
\[
\begin{aligned}\slemn4\varphi\\[3pt]&=4sc(1+ss)\dfrac{1-5s^4-5s^8+s^{12}}{1+20s^4-26s^8+20s^{12}+s^{16}}\end{aligned}
\]
\[
\begin{aligned}\slemn5\varphi&=s.\dfrac{5-2s^4+s^8}{1-2s^4+5s^8}\\[5pt]&\quad .\dfrac{1-12s^4-26s^8+52s^{12}+s^{16}}{1+52s^4-26s^8+12s^{12}+s^{16}}\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\slemn n\varphi=s.\dfrac{\begin{gathered}n-\dfrac{n.nn-1.nn+6}{60}s^4\\[5pt]{}-\dfrac{n^6-13n^4+36nn+420.n.nn+1}{10080}s^8\mathord{.}\mathord{.}\mathord{.}\end{gathered}}{\begin{gathered}1+\dfrac{n.n.nn-1}{12}s^4\\[5pt]{}-\dfrac{nn.nn-1.nn-4.nn+75}{10080}s^8\mathord{.}\mathord{.}\mathord{.}\end{gathered}}
\]
\[
\begin{aligned}\clemn\varphi&=c\end{aligned}
\]
\[
\begin{aligned}\clemn2\varphi&=-\dfrac{1-2cc-c^4}{1+2cc-c^4}=\dfrac{1-2ss-s^4}{1+2ss+s^4}\end{aligned}
\]
\[
\begin{aligned}\clemn3\varphi&=c\dfrac{1-4ss-6s^4-4s^6+s^8}{1+4ss-6s^4+4s^6+s^8}\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\clemn4\varphi\\[3pt]&=\dfrac{\begin{gathered}1-8ss-12s^4+8s^6-38s^8\\[3pt]{}-8s^{10}-12s^{12}+8s^{14}+s^{16}\end{gathered}}{\begin{gathered}1+8ss-12s^4-8s^6-38s^8\\[3pt]{}+8s^{10}-12s^{12}-8s^{14}+s^{16}\end{gathered}}\end{aligned}
\]
\Needspace{28\baselineskip}
\LemnArticle{4}
\[
\begin{aligned}\operatorname{arc\,sin\,lemn}x&=x+\dfrac12.\dfrac15x^5+\dfrac{1.3}{2.4}\dfrac19x^9\\[6pt]&\quad{}+\dfrac{1.3.5}{2.4.6}\dfrac1{13}x^{13}+\dfrac{1.3.5.7}{2.4.6.8}\dfrac1{17}x^{17}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}\slemn\varphi&=\varphi-\dfrac1{10}\varphi^5+\dfrac1{120}\varphi^9-\dfrac{11}{15600}\varphi^{13}\\[6pt]&\quad{}+\dfrac{211}{3536000}\varphi^{17}-\dfrac{1607}{318240000}\varphi^{21}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
P\varphi&=\varphi-\dfrac1{60}\varphi^5-\dfrac1{10080}\varphi^9\\[6pt]&\quad{}+\dfrac{23}{259459200}\varphi^{13}+\dfrac{107}{207484333056000}\varphi^{17}+\mathord{.}\mathord{.}\mathord{.}\\[12pt]
&=\varphi-\dfrac2{1.2.3.4.5}\varphi^5-\dfrac{36}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}9}\varphi^9\\[6pt]&\quad{}+\dfrac{552}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}13}\varphi^{13}+\dfrac{5136}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}17}\varphi^{17}+\dfrac{5146848}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}21}\varphi^{21}\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
Q\varphi&=1+\dfrac1{12}\varphi^4-\dfrac1{10080}\varphi^8\\[6pt]&\quad{}+\dfrac{17}{19958400}\varphi^{12}+\dfrac{283}{435891456000}\varphi^{16}\mathord{.}\mathord{.}\\[12pt]
&=1+\dfrac2{1.2.3.4}\varphi^4-\dfrac4{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}8}\varphi^8\\[6pt]&\quad{}+\dfrac{408}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}12}\varphi^{12}+\dfrac{13584}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}16}\varphi^{16}\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\SourceLeaf{415}
\[
\begin{aligned}\clemn\varphi&=1-\varphi\varphi+\dfrac12\varphi^4-\dfrac3{10}\varphi^6\\[6pt]&\quad{}+\dfrac7{40}\varphi^8-\dfrac{61}{600}\varphi^{10}+\dfrac{71}{1200}\varphi^{12}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\left.\begin{matrix}p\varphi\\q\varphi\end{matrix}\right\}
&=1\mp\dfrac12\varphi\varphi-\dfrac1{24}\varphi^4\mp\dfrac1{240}\varphi^6\\[6pt]&\quad{}+\dfrac{17}{40320}\varphi^8\mp\dfrac1{403200}\varphi^{10}+\dfrac{37}{159667200}\varphi^{12}\\[6pt]
&\quad\pm\dfrac{113}{4151347200}\varphi^{14}+\dfrac{4171}{6974263296000}\varphi^{16}\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{10\baselineskip}
The formulas for $P$, $Q$, $p$, $q$, continued indefinitely, converge faster than any given rate of convergence; the formula for $\slemn\varphi$, however, will diverge if $\varphi$ is taken to be $>\frac{\varpi}{\surd2}$, or $\varphi^4>\frac{\varpi^4}{4}$, while the formula for $\clemn\varphi$ will diverge if $\varphi>\varpi$
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small LEMNISCATIC FUNCTIONS I.}
\par\Needspace{8\baselineskip}\pdfbookmark[0]{Some New Formulas Concerning Lemniscatic Functions}{en-lemn-new-formulas}\hypertarget{en-lemn-new-formulas}{}\zlabel{en-lemn-new-formulas}\begin{center}\textit{Some New Formulas Concerning Lemniscatic Functions.}\end{center}\selectlanguage{english}
Let $\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^4)}=\varphi$, or
\Needspace{10\baselineskip}
\[
\begin{aligned}\varphi&=x+\dfrac12.\dfrac15x^5+\dfrac{1.3}{2.4}.\dfrac19x^9\\[6pt]&\quad{}+\dfrac{1.3.5}{2.4.6}\dfrac1{13}x^{13}\mathord{.}\mathord{.}\end{aligned}
\]

Then one has
\Needspace{10\baselineskip}
\[
\begin{aligned}\varphi\varphi&=xx+\dfrac35.\dfrac13x^6+\dfrac{3.7}{5.9}.\dfrac15x^{10}\\[6pt]&\quad{}+\dfrac{3.7.11}{5.9.13}.\dfrac17x^{14}.\end{aligned}
\]
Let $x=\slemn\varphi$, $y=\slemn\psi$, $z=\slemn(\varphi+\psi)$

then one has
\Needspace{10\baselineskip}
\[
\begin{aligned}z&=\dfrac{x\surd(1-y^4)+y\surd(1-x^4)}{1+xxyy}\\[6pt]&=\dfrac{xx-yy}{x\surd(1-y^4)-y\surd(1-x^4)}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\dfrac{1-zz}{1+zz}&=\dfrac{-2xy+\surd(1-x^4)\surd(1-y^4)}{1+xx+yy-xxyy}\\[6pt]&=\dfrac{1-xx-yy-xxyy}{2xy+\surd(1-x^4)\surd(1-y^4)}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\dfrac{1-z^4}{zz}&=\dfrac{\begin{gathered}x(1+y^4)\surd(1-x^4)\\[3pt]{}-y(1+x^4)\surd(1-y^4)\end{gathered}}{(1+xxyy)(xx-yy)}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd(1-z^4)&=\dfrac{\begin{gathered}(1-xxyy)\surd(1-x^4)\surd(1-y^4)\\[3pt]{}-2xy(xx+yy)\end{gathered}}{(1+xxyy)^2}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd(1-zz)&=\dfrac{\begin{gathered}\surd(1-xx)\surd(1-yy)\\[3pt]{}-xy\surd(1+xx)\surd(1+yy)\end{gathered}}{1+xxyy}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd(1+zz)&=\dfrac{\begin{gathered}\surd1+xx)\surd(1+yy)\\[3pt]{}+xy\surd(1-xx)\surd(1-yy)\end{gathered}}{1+xxyy}\end{aligned}
\]

\SourceLeaf{416}
\Needspace{16\baselineskip}
The following seems to be the simplest way to expand $\slemn\varphi$ in powers of $\varphi$: one has
\Needspace{8\baselineskip}
\[
\slemn(1+i)\varphi=\dfrac{(1+i)\slemn\varphi}{\surd(1-\slemn\varphi^4)}
\]
thus, setting
\Needspace{8\baselineskip}
\[
(\slemn\varphi)^{-2}=\varphi^{-2}(1+\alpha\varphi^4+\beta\varphi^8+\gamma\varphi^{12}\mathord{.}\mathord{.}\mathord{.}\mathord{.})
\]
and consequently
\Needspace{10\baselineskip}
\[
\begin{aligned}(\slemn(1+i)\varphi)^{-2}&=-\tfrac12i\varphi^{-2}(1-4\alpha\varphi^4+16\beta\varphi^8\\[6pt]&\quad{}-64\gamma\varphi^{12}\mathord{.}\mathord{.}\mathord{.})\end{aligned}
\]
hence
\Needspace{10\baselineskip}
\[
\begin{aligned}
\slemn\varphi^2&=-2i(\slemn(1+i)\varphi)^{-2}+(\slemn\varphi)^{-2}\\[6pt]
&=5\alpha\varphi\varphi-15\beta\varphi^6+65\gamma\varphi^{10}-255\delta\varphi^{14}\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
one therefore has
\Needspace{10\baselineskip}
\[
\begin{aligned}(1+\alpha t+\beta t^2+\gamma t^3+\delta t^4+\mathord{.}\mathord{.}\mathord{.})\\[6pt]&\quad(5\alpha-15\beta t+65\gamma t^2-255\delta t^3\\[5pt]&\quad{}+1025\varepsilon t^4\mathord{.}\mathord{.}\mathord{.})=1\end{aligned}
\]
\Needspace{10\baselineskip}
from this
\[
\begin{aligned}5\alpha=1\\[5pt]&\alpha=\dfrac15\\[5pt]&\quad=\dfrac15\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}3\beta=\alpha\alpha\\[5pt]&\beta=\dfrac1{75}\\[5pt]&\quad=\dfrac1{3.25}\\[5pt]&\quad=\dfrac1{15}\alpha\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}13\gamma=2\alpha\beta\\[5pt]&\gamma=\dfrac2{4875}\\[5pt]&\quad=\dfrac2{3.5^3.13}\\[5pt]&\quad=\dfrac2{65}\beta\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}51\delta=14\alpha\gamma-3\beta\beta\\[5pt]&\delta=\dfrac1{82875}\\[5pt]&\quad=\dfrac1{3.5^3.13.17}\\[5pt]&\quad=\dfrac1{34}\gamma\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}205\varepsilon=50\alpha\delta-10\beta\gamma\\[5pt]&\varepsilon=\dfrac2{6215625}\\[5pt]&\quad=\dfrac2{9.5^5.13.17}\\[5pt]&\quad=\dfrac2{75}\delta\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}819\zeta=206\alpha\varepsilon-54\beta\delta+13\gamma\gamma\\[5pt]&\zeta=\dfrac2{242409375}\\[5pt]&\quad=\dfrac2{3^3.5^5.13^2.17}\\[5pt]&\quad=\dfrac1{39}\varepsilon\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}3277\eta=818\alpha\zeta-202\beta\varepsilon+38\gamma\delta\\[5pt]&\eta=\dfrac4{19527421875}\\[5pt]&\quad=\dfrac4{3.5^7.13^2.17.29}\\[5pt]&\quad=\dfrac{18}{725}\zeta\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}13107\theta=3278\alpha\eta-822\beta\zeta+218\gamma\varepsilon-51\delta\delta,\\[5pt]&\theta=\dfrac{223}{44815433203125}\\[5pt]&\quad=\dfrac{223}{3^4.5^8.13^2.17^2.29}\\[5pt]&\quad=\dfrac{223}{9180}\eta\end{aligned}
\]
The limit of the ratio of two successive terms is
\Needspace{6\baselineskip}
\[
(2{,}6220\mathord{.}\mathord{.})^4:1=47{,}27:1
\]

\SourceLeaf{417}

To a very close approximation,
\Needspace{8\baselineskip}
\[
\zeta=\dfrac{92}{(2\varpi)^{24}},\qquad
\eta=\dfrac{108}{(2\varpi)^{28}},\qquad
\theta=\dfrac{124}{(2\varpi)^{32}}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\log P&=\log\varphi-\dfrac1{12}\alpha\varphi^4-\dfrac1{56}\beta\varphi^8
\\[6pt]&\quad{}-\dfrac1{132}\gamma\varphi^{12}-\dfrac1{240}\delta\varphi^{16}
\\[6pt]&\quad{}-\dfrac1{380}\varepsilon\varphi^{20}-\dfrac1{552}\zeta\varphi^{24}\mathord{.}\mathord{.}\mathord{.}\\[6pt]
&=\log\varphi-\dfrac1{60}\varphi^4-\dfrac1{4200}\varphi^8
\\[6pt]&\quad{}-\dfrac1{321750}\varphi^{12}-\dfrac1{19890000}\varphi^{16}
-\dfrac1{1180968750}\varphi^{20}\\[6pt]
&\quad-\dfrac{22}{1756255921875}\varphi^{24}-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\log\operatorname{sin\,lemn}\varphi
&=\log\varphi-\dfrac36\alpha\varphi^4+\dfrac7{28}\beta\varphi^8
\\[6pt]&\quad{}-\dfrac{33}{66}\gamma\varphi^{12}+\dfrac{127}{120}\delta\varphi^{16}
\\[6pt]&\quad{}-\dfrac{513}{190}\varepsilon\varphi^{20}+\dfrac{2047}{276}\zeta\varphi^{24}\mathord{.}\mathord{.}\\[6pt]
&=\log\varphi-\dfrac1{10}\varphi^4+\dfrac1{300}\varphi^8
\\[6pt]&\quad{}-\dfrac1{4875}\varphi^{12}+\dfrac{127}{9945000}\varphi^{16}
-\dfrac3{3453125}\varphi^{20}\\[6pt]
&\quad+\dfrac{89}{1454456250}\varphi^{24}-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
The coefficients $\alpha$, $\beta$, $\gamma$, and so on can also be determined by the following equation
\[
\begin{aligned}1+\alpha t+\beta tt+\gamma t^3+\mathord{.}\mathord{.}\mathord{.}
\\[6pt]&=\left(\begin{gathered}1+\dfrac3{2.3}\alpha t+\dfrac7{8.7}\beta tt
\\[4pt]{}+\dfrac{33}{32.11}\gamma t^3+\dfrac{127}{128.15}\delta t^4\mathord{.}\mathord{.}\mathord{.}\end{gathered}\right)^2\end{aligned}
\]
The most convenient way to expand $\log\operatorname{cos\,lemn}\varphi$ in a series is as follows. One has
\Needspace{10\baselineskip}
\[
\begin{aligned}\dfrac{\mathrm d\log\operatorname{cos\,lemn}\varphi}{\mathrm d\varphi}
&=-\dfrac{2\mathrm d\varphi^{\prime}}{\mathrm d\log\operatorname{sin\,lemn}\varphi}
\\[7pt]&=-(1-i)\operatorname{sin\,lemn}(1+i)\varphi\end{aligned}
\]
this gives
\Needspace{18\baselineskip}
\[
\begin{aligned}
\log\operatorname{cos\,lemn}\varphi
&=-\varphi\varphi-\dfrac2{15}\varphi^6-\dfrac2{75}\varphi^{10}
\\[6pt]&\quad{}-\dfrac{44}{6825}\varphi^{14}-\dfrac{422}{248625}\varphi^{18}
\\[6pt]&\quad{}-\dfrac{6428}{13673375}\varphi^{22}\\[6pt]
&\quad-\dfrac{6044}{44890625}\varphi^{26}
-\dfrac{20824792}{527240390625}\varphi^{30}-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
P\dfrac{\mathrm d^4P}{\mathrm d\varphi^4}
-4\dfrac{\mathrm dP}{\mathrm d\varphi}\, .\,\dfrac{\mathrm d^3P}{\mathrm d\varphi^3}
+3\left(\dfrac{\mathrm d\mathrm dP}{\mathrm d\varphi^2}\right)^2=2PP
\]
\Needspace{24\baselineskip}
\[
\begin{aligned}
P\varphi&=\varphi-\dfrac2{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}5}\varphi^5
-\dfrac{36}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}9}\varphi^9
\\[6pt]&\quad{}+\dfrac{552}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}13}\varphi^{13}
+\dfrac{5136}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}17}\varphi^{17}
\\[6pt]&\quad{}+\dfrac{5146848}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}21}\varphi^{21}-\mathord{.}\mathord{.}\\[6pt]
&=\varphi-\dfrac1{4.3.5}\varphi^5-\dfrac1{32.9.5.7}\varphi^9
\\[6pt]&\quad{}+\dfrac{23}{128.81.25.7.11.13}\varphi^{13}
\\[6pt]&\quad{}+\dfrac{107}{2048.243.125.49.11.13.17}\varphi^{17}\\[6pt]
&\quad+\dfrac{23.37}{8192.729.625.49.11.13.17.19}\varphi^{21}-\mathord{.}\mathord{.}
\end{aligned}
\]
\SourceLeaf{418}
\Needspace{12\baselineskip}
\[
\begin{aligned}
P\psi\varpi&=+2.6220575\,\psi\\
&\phantom{{}={}}-2.0656648\,\psi^5\\
&\phantom{{}={}}-0.5811918\,\psi^9\\
&\phantom{{}={}}+0.0245475\,\psi^{13}\\
&\phantom{{}={}}+0.0001890\,\psi^{17}\\
&\phantom{{}={}}+0.0000620\,\psi^{21}
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
P\tfrac12\varpi=+1.2453446
={}^{4}\!\surd\tfrac12\, .\,e^{\dfrac18\pi}
\]
\Needspace{8\baselineskip}
\[
\dfrac{\mathrm d\mathrm d\log Q}{\mathrm d\varphi^2}=\dfrac{PP}{QQ}
\]
\Needspace{18\baselineskip}
Halving can be done very conveniently as follows
\Needspace{16\baselineskip}
\[
\begin{aligned}
\operatorname{cos\,lemn}\varphi&=\operatorname{tang}u\\[8pt]
\operatorname{sin\,lemn}\varphi&=\surd\cos2u\\[8pt]
\operatorname{cos\,lemn}\varphi&=\surd\operatorname{tang}\tfrac12(45^{0}+u)\\[8pt]
\operatorname{sin\,lemn}\varphi&=\surd\operatorname{tang}\tfrac12(45^{0}-u)
\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
\operatorname{sin\,lemn}(\varphi+i\psi)&=r(\cos v+i\sin v)\\[8pt]
\operatorname{sin\,lemn}\varphi^2&=\operatorname{tang}\Phi\\[8pt]
\operatorname{sin\,lemn}\psi^2&=\operatorname{tang}\Psi\\[8pt]
r&=\surd\operatorname{tang}(\Phi+\Psi)\\[8pt]
\operatorname{tang}v&=\surd\dfrac{\operatorname{tang}2\Psi}{\operatorname{tang}2\Phi}
\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\operatorname{sin\,lemn}(\varphi+\psi)
&=\dfrac{\surd(\cos2\Phi\sin2\Psi)+\surd(\sin2\Phi\cos2\Psi)}{\cos(\Phi-\Psi)\, .\,\surd2}\\[8pt]
&=\dfrac{\sin(\Psi-\Phi)\, .\,\surd2}{\surd(\cos2\Phi\sin2\Psi)-\surd(\sin2\Phi\cos2\Psi)}
\end{aligned}
\]
\Needspace{16\baselineskip}
Let
\Needspace{12\baselineskip}
\[
\operatorname{sin\,lemn}A=x,\qquad
\operatorname{sin\,lemn}B=y,\qquad
\operatorname{sin\,lemn}\dfrac{A+B}{1+i}=z
\]
then
\Needspace{10\baselineskip}
\[
\begin{aligned}(1+i)z&=\dfrac{\begin{gathered}\surd(1+xx)(1-yy)\\[3pt]{}-\surd(1-xx)(1+yy)\end{gathered}}{x-y}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\dfrac{1-i}{z}&=\dfrac{\begin{gathered}\surd1+xx)(1-yy)\\[3pt]{}+\surd(1-xx)(1+yy)\end{gathered}}{x+y}\end{aligned}
\]
\SourceLeaf{419}
\Needspace{10\baselineskip}
\[
\dfrac{\operatorname{sin\,lemn}\dfrac{A-B}{1+i}}
{\operatorname{sin\,lemn}\dfrac{A+B}{1+i}}
=\dfrac{\operatorname{sin\,lemn}A-\operatorname{sin\,lemn}B}
{\operatorname{sin\,lemn}A+\operatorname{sin\,lemn}B}
\]
\Needspace{8\baselineskip}
\[
pp=QQ-PP,\qquad qq=QQ+PP
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}P(a-b)\, .\,Q(a+b)&=Pa\, .\,Qa\, .\,\surd(Qb^4-Pb^4)\\[5pt]&\quad{}-Pb\, .\,Qb\, .\,\surd(Qa^4-Pa^4)\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P(a-b)\, .\,P(a+b)&=Pa^2\, .\,Qb^2-Qa^2\, .\,Pb^2\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q(a-b)\, .\,Q(a+b)&=Pa^2\, .\,Pb^2+Qa^2\, .\,Qb^2\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}
q(a-b)\, .\,q(a+b)&=pa^2\, .\,Pb^2+qa^2\, .\,Qb^2\\
&=pb^2\, .\,Pa^2+qb^2\, .\,Qa^2
\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(a-b)\, .\,Q(a+b)&=qa\, .\,qb\, .\,Qa\, .\,Qb\\[5pt]&\quad{}-pa\, .\,pb:Pa\, .\,Pb\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(a-b)\, .\,P(a+b)&=qa\, .\,pb\, .\,Pa\, .\,Qb\\[5pt]&\quad{}+pa\, .\,qb\, .\,Qa\, .\,Pb\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
P\varphi&=P\\[4pt]
Q\varphi&=Q\\[4pt]
p\varphi&=\surd(QQ-PP)\\[4pt]
q\varphi&=\surd(QQ+PP)
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
P2\varphi&=2PQ\surd(Q^4-P^4)\\[4pt]
Q2\varphi&=Q^4+P^4\\[4pt]
p2\varphi&=Q^4-2QQPP-P^4\\[4pt]
q2\varphi&=Q^4+2QQPP+P^4
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P3\varphi&=3Q^8P-6Q^4P^5-P^9\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q3\varphi&=Q^9+6Q^5P^4-3QP^8\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}p3\varphi&=\surd(QQ-PP)\, .\,(Q^8-4Q^6PP\\[5pt]&\quad{}-6Q^4P^4-4QQP^6+P^8)\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q3\varphi&=\surd(QQ+PP)\, .\,(Q^4+4Q^6PP\\[5pt]&\quad{}-6Q^4P^4+4QQP^6+P^8)\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}P4\varphi&=4PQ\surd(Q^4-P^4)\\[5pt]&\quad{}\, .\,(Q^{12}-5Q^8P^4-5Q^4P^8+P^{12})\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}Q4\varphi&=Q^{16}+20Q^{12}P^4-26Q^8P^8\\[5pt]&\quad{}+20Q^4P^{12}+P^{16}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}p4\varphi&=Q^{16}-8Q^{14}PP-12Q^{12}P^4\\[5pt]&\quad{}-8Q^{10}P^6+38Q^8P^8+8Q^6P^{10}\\[5pt]&\quad{}-12Q^4P^{12}+8QQP^4+P^{16}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}q4\varphi&=Q^{16}+8Q^{14}PP-12Q^{12}P^4\\[5pt]&\quad{}+8Q^{10}P^6+38Q^8P^8-8Q^6P^{10}\\[5pt]&\quad{}-12Q^4P^{12}-8QQP^4+P^{16}\end{aligned}
\]

\SourceLeaf{420}
\Needspace{30\baselineskip}
\[
\begin{aligned}
\dfrac{Qn\varphi}{Q\varphi^{nn}}
&=1+\dfrac1{12}(n^4-nn)\left(\dfrac{P\varphi}{Q\varphi}\right)^4
\\[5pt]&\quad{}-\dfrac1{10080}(n^8+70n^6\\[5pt]&\quad{}-371n^4+300nn)\left(\dfrac{P\varphi}{Q\varphi}\right)^8\\[7pt]
&\quad+\dfrac1{19958400}(17n^{12}+165n^{10}\\[5pt]&\quad{}+4191n^8-106865n^6+426492n^4\\[7pt]
&\quad-324000nn)\, .\,\left(\dfrac{P\varphi}{Q\varphi}\right)^{12}\\[7pt]
&=1+\dfrac1{12}nn(n-1)\left(\dfrac{P\varphi}{Q\varphi}\right)^4
\\[5pt]&\quad{}-\dfrac1{10080}nn(nn-1)(nn-4)(nn+75)\left(\dfrac{P\varphi}{Q\varphi}\right)^8\\[7pt]
&\quad+\dfrac1{19958400}nn(nn-1)(nn-4)(nn-9)\\[5pt]&\quad{}(17n^4+403nn+9000)\, .\,\left(\dfrac{P\varphi}{Q\varphi}\right)^{12}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
Pi\varphi&=iP\varphi\\[4pt]
Qi\varphi&=Q\varphi\\[4pt]
pi\varphi&=q\varphi\\[4pt]
qi\varphi&=p\varphi
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
P(1+i)\varphi&=(1+i)PQ\\[4pt]
Q(1+i)\varphi&=\surd(Q^4-P^4)=pq\\[4pt]
p(1+i)\varphi&=QQ-iPP\\[4pt]
q(1+i)\varphi&=QQ+iPP
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P(2+i)\varphi&=(2+i)PQ^4-iP^5\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q(2+i)\varphi&=Q^5-(1-2i)QP^4\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}p(2+i)\varphi&=\surd(QQ+PP)\\[5pt]&\quad{}\, .\,\{Q^4-(2+2i)QQPP+P^4\}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(2+i)\varphi&=\surd(QQ-PP)\\[5pt]&\quad{}\, .\,\{Q^4+(2+2i)QQPP+P^4\}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}P(3+i)\varphi&=(3+i)PQ^3-(2+6i)P^5Q^5\\[5pt]&\quad{}+(3+i)P^9Q\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}Q(3+i)\varphi&=\surd(Q^4-P^4)\\[5pt]&\quad{}\, .\,\{Q^8+(2+8i)P^4Q^4+P^8\}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}p(3+i)\varphi&=Q^{10}-(4-3i)Q^8PP\\[5pt]&\quad{}-(2-4i)Q^6P^4+(4+2i)Q^4P^6\\[5pt]&\quad{}-(3+4i)QQP^8-iP^{10}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}q(3+i)\varphi&=Q^{10}+(4-3i)Q^8PP\\[5pt]&\quad{}-(2-4i)Q^6P^4-(4+2i)Q^4P^6\\[5pt]&\quad{}-(3+4i)QQP^8+iP^{10}\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P(1+2i)\varphi&=(1+2i)PQ^4-P^5\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q(1+2i)\varphi&=Q^5-(1+2i)QP^4\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}P(1+3i)\varphi&=(1+3i)PQ^9-(6+2i)P^5Q^5\\[5pt]&\quad{}+(1+3i)P^9Q\end{aligned}
\]
\Needspace{6\baselineskip}
\[
\begin{aligned}Q(1+3i)\varphi&=Q^{10}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}P(1+4i)\varphi&=(1+4i)PQ^{16}-(20+12i)P^5Q^{12}\\[5pt]&\quad{}-(10-28i)P^9Q^8\\[5pt]&\quad{}+(12-20i)P^{13}Q^4+P^{17}\end{aligned}
\]
\Needspace{6\baselineskip}
\[
\begin{aligned}Q(1+4i)\varphi&=\end{aligned}
\]

\SourceLeaf{421}
\Needspace{14\baselineskip}
\[
\begin{aligned}
P(1+ni)\varphi
 &= (1+in)PQ^{nn}
 \\[5pt]&\quad{}-\left(\dfrac{nn.nn-1}{12}+\dfrac{n.nn-1.nn-4}{60}i\right)P^5Q^{nn-4}+{}\\[7pt]
 &= (1+in)PQ^{nn}\\[5pt]&\quad{}-\dfrac{n.nn-1.1+in.n-4i}{60}P^5Q^{nn-4}
\end{aligned}
\]
Among the numbers $y=x,\ 2x+1,\ 2x+i,\ 2x-1,\ 2x-i$ there is always at least one (or three or all) that makes it possible to solve the congruence $1-y^4\equiv zz$ for any modulus.
\Needspace{28\baselineskip}
\[
\slemn X=x,\qquad \slemn Y=y,\qquad \slemn Z=z
\]
\Needspace{22\baselineskip}
\[
\begin{gathered}\slemn(X+Y+Z)=\\[7pt]
\dfrac{\begin{aligned}
 &-2xyz(xx+yy+zz-xxyyzz)\\[4pt]&\quad{}+x\surd(1-y^4).\surd(1-z^4)\\[3pt]&\quad{}.(1-yyzz+xxzz+xxyy)\\
 &+y\surd(1-x^4).\surd(1-z^4)\\[3pt]&\quad{}.(1+yyzz-xxzz+xxyy)\\
 &+z\surd(1-x^4).\surd(1-y^4)\\[3pt]&\quad{}.(1+yyzz+xxzz-xxyy)
\end{aligned}}{\begin{gathered}1+2yyzz+2xxzz+2xxyy+y^4z^4\\[4pt]{}+x^4z^4+x^4y^4-2x^4yyzz\\[4pt]{}-2xxy^4zz-2xxyyz^4\end{gathered}}\end{gathered}
\]

\Needspace{18\baselineskip}
If
\Needspace{14\baselineskip}
\[
\begin{array}{rll}
\varphi+\varphi^{\prime}+\varphi^{\prime\prime}=0,\\[5pt]&\slemn\varphi=x&\clemn\varphi=y\\[4pt]
&\slemn\varphi^{\prime}=x^{\prime}&\clemn\varphi^{\prime}=y^{\prime}\\[4pt]
&\slemn\varphi^{\prime\prime}=x^{\prime\prime}&\clemn\varphi^{\prime}=y^{\prime\prime}
\end{array}
\]
then
\Needspace{10\baselineskip}
\[
\begin{aligned}x(y-y^{\prime}y^{\prime\prime})&=x^{\prime}(y^{\prime}-yy^{\prime\prime})=x^{\prime\prime}(y^{\prime\prime}-yy^{\prime}),\\[7pt]&\qquad
y^{\prime\prime}=\dfrac{xy-x^{\prime}y^{\prime}}{xy^{\prime}-x^{\prime}y}\end{aligned}
\]
\Needspace{24\baselineskip}
\begin{center}
\small
\begin{tabular}{r|r|l}
\multicolumn{1}{c}{$Q$}&\multicolumn{1}{c}{}&\multicolumn{1}{c}{}\\
$-1+2i$&$5$&$1+(-1+2i)x^4$\\[9pt]
$-3$&$9$&$1+6x^4-3x^8$\\[9pt]
$+3+2i$&$13$&$\begin{aligned}[t]1+(-11+10i)x^4\\[3pt]{}+(7-4i)x^8+(3+2i)x^{12}\end{aligned}$\\[9pt]
$+1+4i$&$17$&$\begin{aligned}[t]1+(+12-20i)x^4\\[3pt]{}+(-10+28i)x^8-(20+12i)x^{12}\\[3pt]{}+(1+4i)x^{16}\end{aligned}$\\[9pt]
$5$&$25$&$\begin{aligned}[t]1+50x^4-125x^8\\[3pt]{}+300x^{12}-105x^{16}\\[3pt]{}-62x^{20}+5x^{24}\end{aligned}$
\end{tabular}
\end{center}

\Needspace{14\baselineskip}
for \hfill $x^4=+1$\quad and\quad $x^4=-1$\hfill\mbox{}

these functions become respectively equal to the squares and cubes
\Needspace{8\baselineskip}
\[
\begin{array}{rccccc}
\text{of}&1-i&-2&-2-2i&-4i&+8\\
\text{for }M=&5&9&13&17&25
\end{array}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
Q(a+bi)\varphi={}&Q^{aa+bb}+\dfrac1{12}\{(a+bi)^4-(aa+bb)\}Q^{aa+bb-4}P^4\\[7pt]
&-\dfrac1{10080}\{(a+bi)^8+70(a+bi)^4(aa+bb)\\[5pt]&\quad{}-35(aa+bb)^2-336(a+bi)^4\\[5pt]&\quad{}+300(aa+bb)\}.\\[7pt]
&\quad.Q^{aa+bb-8}P^8\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}\pdfbookmark[0]{On the Lemniscate}{en-de-curva-lemniscata}\hypertarget{en-de-curva-lemniscata}{}\zlabel{en-de-curva-lemniscata}\SourceLeaf{422}

\begin{center}
\textbf{ON THE LEMNISCATE.}\par\medskip
\rule{2cm}{0.3pt}
\end{center}

\CurvaArticle{1}{\textbf{1.}}
With the integral $\int\frac{\mathrm{d}x}{\surd(1-x^4)}$ taken from $x=0$ to $x=s$, $=\varphi$, we call $s$ the lemniscatic sine of $\varphi$, $s=\sin\operatorname{lemn}\varphi$.

\Needspace{34\baselineskip}
\CurvaArticle{2}{\textbf{2.}}
The value of the integral from $x=0$ to $x=1$ is $=1.3110287771\;4605987$ according to \textsc{Stirling}; we have found this value correct through the eleventh digit, using the formula: $\operatorname{arc}\sin\operatorname{lemn}\frac{7}{23}+2\operatorname{arc}\sin\operatorname{lemn}\frac12$ (\textsc{Euler} has $1.311031$). We have found the following powers of this number, whose double we shall always denote by $\varpi$
\Needspace{24\baselineskip}
\[
\begin{array}{r@{\quad}c@{\quad}r@{\quad}l@{\quad}l}
1& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &1.3110287771&4605990680&320.7\\[5pt]
2& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &1.7187964545&0509311.7&\\[5pt]
4& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &2.9542612520&1927863.4&\\[5pt]
5& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &3.8731215170&0712625\;4&\\[5pt]
6& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &5.0777737656&5251025.3&\\[5pt]
8& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &8.7276595451&8251569.0&\\[5pt]
9& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &11.4422128208&59&\\[5pt]
12& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &25.7837864151&41749&\\[5pt]
13& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &33.8032859402&5&
\end{array}
\]

\SourceLeaf{423}
\Needspace{12\baselineskip}
\[
\begin{aligned}
\operatorname{log}\operatorname{brigg}\dfrac12\varpi&=0.1176122226\quad9692.2\\[5pt]
\operatorname{log}\operatorname{hyp}\dfrac12\varpi&=0.2708121550\quad7159155410\quad6425\\[5pt]
\operatorname{log}\operatorname{hyp}\varpi&=0.9639593356\quad3153686352\quad36577
\end{aligned}
\]
We shall call the lemniscatic sine of $(\tfrac12\varpi-a)$ the lemniscatic cosine of $a$.

\Needspace{22\baselineskip}
\CurvaArticle{3}{\textbf{3.}}
Of the equation
\Needspace{8\baselineskip}
\[
\dfrac{\mathrm{d}x}{\surd(1-x^4)}+\dfrac{\mathrm{d}y}{\surd(1-y^4)}=0
\]
the complete integral is found to be
\Needspace{12\baselineskip}
\[
\dfrac{x\surd\dfrac{1-yy}{1+yy}+y\surd\dfrac{1-xx}{1+xx}}
{1-xy\surd\dfrac{1-xx}{1+xx}\,\dfrac{1-yy}{1+yy}}=C
\]

But an integral of the same equation is
\Needspace{8\baselineskip}
\[
\operatorname{arc}\sin\operatorname{lemn}x+\operatorname{arc}\sin\operatorname{lemn}y=c
\]
\Needspace{24\baselineskip}
from which it follows that $C$ is a function of $c$. To see what function it is, let us put $y=0$; then $C=x$, $c=\operatorname{arc}\sin\operatorname{lemn}x$, hence $c=\operatorname{arc}\sin\operatorname{lemn}C$, or $C=\sin\operatorname{lemn}c$. Thus, if $\sin\operatorname{lemn}p=x$, $\sin\operatorname{lemn}q=y$, the result will be
\Needspace{12\baselineskip}
\[
\sin\operatorname{lemn}(p+q)=
\dfrac{x\surd\dfrac{1-yy}{1+yy}+y\surd\dfrac{1-xx}{1+xx}}
{1-xy\surd\dfrac{1-xx}{1+xx}\,\dfrac{1-yy}{1+yy}}
\]

\Needspace{20\baselineskip}
Hence, setting $p=\tfrac12\varpi$, $q=-a$, because of
\Needspace{8\baselineskip}
\[
\sin\operatorname{lemn}(-a)=-\sin\operatorname{lemn}a,\quad
\sin\operatorname{lemn}\dfrac12\varpi=1
\]
the result is
\Needspace{10\baselineskip}
\[
\cos\operatorname{lemn}a=\surd\dfrac{1-\sin\operatorname{lemn}a^2}{1+\sin\operatorname{lemn}a^2}
\]
\Needspace{30\baselineskip}
The preceding form, however, changes into the following

\SourceLeaf{424}
\Needspace{14\baselineskip}
\[
\begin{aligned}\sin\operatorname{lemn}(p\pm q)&=\\[7pt]&\quad{}
\dfrac{\sin\operatorname{lemn}p\,\cos\operatorname{lemn}q\pm\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p}
{1\mp\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}\cos\operatorname{lemn}(p\pm q)&=\\[7pt]&\quad{}
\dfrac{\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q\mp\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q}
{1\pm\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q}\end{aligned}
\]

\Needspace{24\baselineskip}
\noindent[Later remark:]

\noindent I.\hfill $\alpha+\varbeta+\gamma=180^{0}\;[=\varpi]$\hfill\mbox{}

If one sets
\Needspace{12\baselineskip}
\[
\begin{array}{ll}
\sin\operatorname{lemn}\alpha=\operatorname{tang}a,&\cos\operatorname{lemn}\alpha=\cos A\\[5pt]
\sin\operatorname{lemn}\varbeta=\operatorname{tang}b,&\cos\operatorname{lemn}\varbeta=\cos B\\[5pt]
\sin\operatorname{lemn}\gamma=\operatorname{tang}c,&\cos\operatorname{lemn}\gamma=\cos C
\end{array}
\]
then $a,\ b,\ c,\ A,\ B,\ C$ are the sides and angles of a spherical triangle in which
\Needspace{8\baselineskip}
\[
\dfrac{\sin A}{\sin a}=\dfrac{\sin B}{\sin b}=\dfrac{\sin C}{\sin c}=\surd2
\]

\Needspace{24\baselineskip}
\par\Needspace{7\baselineskip}\noindent II.\hfill $\alpha+\varbeta+\gamma=90^{0}\;[=\tfrac12\varpi]$\hfill\mbox{}

If one sets
\Needspace{12\baselineskip}
\[
\begin{array}{ll}
\sin\operatorname{lemn}\alpha=\cos a,&\cos\operatorname{lemn}\alpha=-\operatorname{tang}A\\[5pt]
\sin\operatorname{lemn}\varbeta=\cos b,&\cos\operatorname{lemn}\varbeta=-\operatorname{tang}B\\[5pt]
\sin\operatorname{lemn}\gamma=\cos c,&\cos\operatorname{lemn}\gamma=-\operatorname{tang}C
\end{array}
\]
then $a,\ b,\ c,\ A,\ B,\ C$ are again the sides and angles of a spherical triangle in which
\Needspace{8\baselineskip}
\[
\dfrac{\sin A}{\sin a}=\dfrac{\sin B}{\sin b}=\dfrac{\sin C}{\sin c}=\surd\dfrac12
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{14\baselineskip}
\CurvaArticle{4}{[4.]}
If the values $s\;[=\sin\frac{\pi}{\varpi}\varphi]$ which make $\sin\operatorname{lemn}\varphi=0$ are conceived, according to the known rules, to generate an infinite product, and likewise the values of $s$ which make $\sin\operatorname{lemn}\varphi=\infty$, the first product being $P\varphi$ and the second $Q\varphi$, it will be permissible (as we can rigorously demonstrate) to set
\[
\sin\operatorname{lemn}\varphi=\dfrac{P\varphi}{Q\varphi}
\]

\Needspace{26\baselineskip}
\SourceLeaf{425}
\noindent Here
\Needspace{12\baselineskip}
\[
\begin{aligned}P\varphi &=\alpha s
 \Bigl(1+\dfrac{4ss}{(e^{\pi}-e^{-\pi})^{2}}\Bigr)
 \Bigl(1+\dfrac{4ss}{(e^{2\pi}-e^{-2\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1+\dfrac{4ss}{(e^{3\pi}-e^{-3\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}Q\varphi &=
 \Bigl(1-\dfrac{4ss}{(e^{\frac12\pi}+e^{-\frac12\pi})^{2}}\Bigr)
 \Bigl(1-\dfrac{4ss}{(e^{\frac32\pi}+e^{-\frac32\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1-\dfrac{4ss}{(e^{\frac52\pi}+e^{-\frac52\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}\alpha &=\dfrac{\varpi}{\pi}\end{aligned}
\]
\Needspace{28\baselineskip}
Similarly, setting
\Needspace{12\baselineskip}
\[
\begin{aligned}p\varphi &=c
 \Bigl(1-\dfrac{4ss}{(e^{\pi}+e^{-\pi})^{2}}\Bigr)
 \Bigl(1-\dfrac{4ss}{(e^{2\pi}+e^{-2\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1-\dfrac{4ss}{(e^{3\pi}+e^{-3\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}q\varphi &=
 \Bigl(1+\dfrac{4ss}{(e^{\frac12\pi}-e^{-\frac12\pi})^{2}}\Bigr)
 \Bigl(1+\dfrac{4ss}{(e^{\frac32\pi}-e^{-\frac32\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1+\dfrac{4ss^{\prime}}{(e^{\frac52\pi}-e^{-\frac52\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\noindent the result is
\[
\cos\operatorname{lemn}\varphi=\dfrac{p\varphi}{q\varphi}
\]
\Needspace{26\baselineskip}
\CurvaArticle{5}{[5.]}
\Needspace{12\baselineskip}
\[
\begin{aligned}
{}^{4}\!\surd 2\, .\,P(\varphi+\dfrac12\varpi)&=p\varphi\\[5pt]
{}^{4}\!\surd 2\, .\,Q(\varphi+\dfrac12\varpi)&=q\varphi
\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}
p(\varphi+\dfrac12\varpi)&=-{}^{4}\!\surd 2\, .\,P\varphi\\[5pt]
q(\varphi+\dfrac12\varpi)&=\phantom{-}{}^{4}\!\surd 2\, .\,Q\varphi
\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}
Pi\psi\varpi&=ie^{\pi\psi\psi}P\psi\varpi\\[5pt]
Qi\psi\varpi&=e^{\pi\psi\psi}Q\psi\varpi\\[5pt]
pi\psi\varpi&=e^{\pi\psi\psi}q\psi\varpi\\[5pt]
qi\psi\varpi&=e^{\pi\psi\psi}p\psi\varpi
\end{aligned}
\]
\Needspace{18\baselineskip}
\noindent [If the series investigated elsewhere, on page 405 of this volume,
\Needspace{16\baselineskip}
\[
\begin{aligned}
&\varphi-\dfrac1{60}\varphi^{5}-\dfrac1{10080}\varphi^{9}+\mathord{.}\mathord{.}\\[5pt]
&1+\dfrac1{12}\varphi^{4}-\dfrac1{10080}\varphi^{8}+\mathord{.}\mathord{.}\\[5pt]
&1-\dfrac12\varphi\varphi-\dfrac1{24}\varphi^{4}-\mathord{.}\mathord{.}\mathord{.}\\[5pt]
&1+\dfrac12\varphi\varphi-\dfrac1{24}\varphi^{4}+\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\noindent are denoted by $\mathfrak{P}\varphi$, $\mathfrak{Q}\varphi$, $\mathfrak{p}\varphi$, $\mathfrak{q}\varphi$, respectively, then:]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\mathfrak{P}\psi\varpi&=e^{\frac12\pi\psi\psi}P\psi\varpi
\\[5pt] \mathfrak{p}\psi\varpi&=e^{\frac12\pi\psi\psi}p\psi\varpi\\[5pt]
\mathfrak{Q}\psi\varpi&=e^{\frac12\pi\psi\psi}Q\psi\varpi
\\[5pt] \mathfrak{q}\psi\varpi&=e^{\frac12\pi\psi\psi}q\psi\varpi
\end{aligned}
\]

\Needspace{24\baselineskip}
\SourceLeaf{426}
\CurvaArticle{6}{[6.]}
From the expressions given above it follows that
\Needspace{22\baselineskip}
\[
\begin{aligned}
\sin\operatorname{lemn}\varphi
&=\dfrac{\dfrac{\pi}{\varpi}(e^{\frac12\pi}-e^{-\frac12\pi})}
        {e^{\frac12\pi}-2s+e^{-\frac12\pi}}
 -\dfrac{\dfrac{\pi}{\varpi}(e^{\frac12\pi}-e^{-\frac12\pi})}
        {e^{\frac12\pi}+2s+e^{-\frac12\pi}}\\[5pt]
&\quad-\dfrac{\dfrac{\pi}{\varpi}(e^{\frac32\pi}-e^{-\frac32\pi})}
        {e^{\frac32\pi}-2s+e^{-\frac32\pi}}
 +\dfrac{\dfrac{\pi}{\varpi}(e^{\frac32\pi}-e^{-\frac32\pi})}
        {e^{\frac32\pi}+2s+e^{-\frac32\pi}}\\[5pt]
&\quad+\text{etc.}\\[5pt]
\cos\operatorname{lemn}\varphi&= 
\end{aligned}
\]
\Needspace{14\baselineskip}
From this it follows that
\Needspace{14\baselineskip}
\[
\begin{aligned}\sin\operatorname{lemn}\psi\varpi
&=\dfrac{\pi}{\varpi}\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\sin\psi\pi
\\[7pt]&\quad{}-\dfrac{\pi}{\varpi}\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3\psi\pi
+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{16\baselineskip}
\CurvaArticle{7}{[7.]}
\Needspace{14\baselineskip}
\[
\begin{aligned}\log(1+\mu\cos\varphi)
&=2\Bigl\{\dfrac{\mu}{1+\surd(1-\mu\mu)}\cos\varphi
\\[7pt]&\quad{}-\Bigl(\dfrac{\mu}{1+\surd(1-\mu\mu)}\Bigr)^{2}\dfrac{\cos2\varphi}{2}
\\[7pt]&\quad{}+\Bigl(\dfrac{\mu}{1+\surd(1-\mu\mu)}\Bigr)^{3}\dfrac{\cos3\varphi}{3}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log Q\psi\varpi&=-\dfrac12\log2+\dfrac1{12}\pi\\[5pt]
&\quad+\dfrac{2}{e^{\pi}-e^{-\pi}}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{2\pi}-e^{-2\pi}}\cos4\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{2}{e^{3\pi}-e^{-3\pi}}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log P\psi\varpi&=\dfrac12\log2-\dfrac16\pi+\log\sin\psi\pi\\[5pt]
&\quad-\dfrac{2}{e^{2\pi}-1}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{4\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{6\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log q\psi\varpi&=-\dfrac14\log2+\dfrac1{12}\pi\\[5pt]
&\quad-\dfrac{2}{e^{\pi}-e^{-\pi}}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{2\pi}-e^{-2\pi}}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{3\pi}-e^{-3\pi}}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log p\psi\varpi&=\dfrac34\log2-\dfrac16\pi+\log\cos\psi\pi\\[5pt]
&\quad+\dfrac{2}{e^{2\pi}-1}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{4\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{2}{e^{6\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log\sin\operatorname{lemn}\psi\varpi&=\log2-\dfrac14\pi+\log\sin\psi\pi\\[5pt]
&\quad-\dfrac{2}{e^{\pi}-1}\cos2\psi\pi
+\dfrac12\dfrac{2}{e^{2\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{3\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]

\Needspace{36\baselineskip}
\SourceLeaf{427}
\Needspace{22\baselineskip}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}l@{\quad}l}
\log Q\psi\pi={}&-&0.0847742372&7&\\[5pt]
&+&0.0865895371&57&\cos2\psi\pi\\[5pt]
&-&0.0018674144&52&\cos4\psi\pi\\[5pt]
&+&0.0000537996&86&\cos6\psi\pi\\[5pt]
&-&17436&71&\cos8\psi\pi\\[5pt]
&+&602&81&\cos10\psi\pi\\[5pt]
&-&21&71&\cos12\psi\pi\\[5pt]
&+&&81&\cos14\psi\pi\\[5pt]
&-&&\phantom{0}3&\cos16\psi\pi
\end{array}
\]
\Needspace{16\baselineskip}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}l@{\quad}l}
\log P\psi\varpi={}&\multicolumn{4}{l}{\log\sin\psi\pi}\\[5pt]
&-&0.1770251853&2&\\[5pt]
&-&0.0037418731&98&\cos2\psi\pi\\[5pt]
&-&34873&54&\cos4\psi\pi\\[5pt]
&-&43&42&\cos6\psi\pi\\[5pt]
&-&&\phantom{0}6&\cos8\psi\pi
\end{array}
\]
\Needspace{20\baselineskip}
\CurvaArticle{8}{[8.]}
\Needspace{18\baselineskip}
\[
\begin{aligned}\sin\operatorname{lemn}\psi\varpi
&=\\[8pt]&\quad{}\surd\dfrac{4}{e^{\frac12\pi}}\, .\,
\dfrac{\sin\psi\pi-e^{-2\pi}\sin3\psi\pi+e^{-6\pi}\sin5\psi\pi-\mathord{.}\mathord{.}}
{1+2e^{-\pi}\cos2\psi\pi+2e^{-4\pi}\cos4\psi\pi-\mathord{.}\mathord{.}}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}P\psi\varpi&=2^{\frac34}\surd\dfrac{\pi}{\varpi}\, .\,
\\[7pt]&\quad{}\bigl\{e^{-\frac14\pi}\sin\psi\pi-e^{-\frac94\pi}\sin3\psi\pi
+e^{-\frac{25}{4}\pi}\sin5\psi\pi-\mathord{.}\mathord{.}\bigr\}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}Q\psi\varpi&=\dfrac{1}{2^{\frac14}}\surd\dfrac{\pi}{\varpi}\, .\,
\\[7pt]&\quad{}\bigl\{1+2e^{-\pi}\cos2\psi\pi+2e^{-4\pi}\cos4\psi\pi-\mathord{.}\mathord{.}\bigr\}\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
1-2e^{-\pi}+2e^{-4\pi}-2e^{-9\pi}+\mathord{.}\mathord{.}\mathord{.}\mathord{.}
&=\surd\dfrac{\varpi}{\pi}\\[5pt]
e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}{4}\pi}+\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}
&=\dfrac12\surd\dfrac{\varpi}{\pi}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\surd\dfrac{\varpi}{\pi}&=0.9135791381\;5611682140\;724259\\[5pt]
2e^{-\frac14\pi}&=0.9118762555\;3199247353\;1842589456\;058838833\\[5pt]
2e^{-\frac94\pi}&=0.0017028766\;8561031607\;1704906\\[5pt]
2e^{-\frac{25}{4}\pi}&=.\,.\,.\,.\,.\,.\,.\,.\,.59\;3851399312\;9644497731\;18\\[5pt]
2e^{-\frac{49}{4}\pi}&=.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\;.\,.\,.\,.\,.\,.3867\;40505991
\end{aligned}
\]

\Needspace{18\baselineskip}
\SourceLeaf{428}
\Needspace{18\baselineskip}
\[
\begin{aligned}
2e^{-\pi}&=0.0864278365\ 2754449954\ 8835474343\ 4560225514\\[5pt]
2e^{-4\pi}&=0.0000069746\ 8471241799\ 0983550387\ 96535\\[5pt]
2e^{-9\pi}&=\text{. .......... .105109703 5201288}\\[5pt]
2e^{-16\pi}&=\text{. .......... .......... .295807}
\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{20\baselineskip}
\CurvaArticle{9}{[9.]}
\Needspace{18\baselineskip}
\[
\begin{aligned}\dfrac{1}{\sin\operatorname{lemn}\psi\varpi}
&=\dfrac{\pi}{\varpi}\biggl(\dfrac{1}{\sin\psi\pi}
-\dfrac{4}{e^{\pi}+1}\sin\psi\pi
\\[7pt]&\quad{}-\dfrac{4}{e^{3\pi}+1}\sin3\psi\pi
-\dfrac{4}{e^{5\pi}+1}\sin5\psi\pi-.\,.\biggr).\end{aligned}
\]
\Needspace{24\baselineskip}
\[
\begin{aligned}
\dfrac{1}{P\psi\varpi}
&=\dfrac{\pi}{\varpi}\biggl[\dfrac{1}{\sin\psi\pi}
\\[7pt]&\quad{}-4(e^{-2\pi}-e^{-6\pi}+e^{-12\pi}-\mathord{.}\mathord{.}\mathord{.})\sin\psi\pi\\[5pt]
&-4(e^{-4\pi}-e^{-10\pi}+e^{-18\pi}-\mathord{.}\mathord{.}\mathord{.})\sin3\psi\pi\\[5pt]
&-4(e^{-6\pi}-e^{-14\pi}+e^{-24\pi}-\mathord{.}\mathord{.}\mathord{.})\sin5\psi\pi\\[5pt]
&-.\,.
\end{aligned}
\]
\Needspace{16\baselineskip}
\CurvaArticle{10}{[10].}
\Needspace{12\baselineskip}
\[
\begin{aligned}
\sin\operatorname{lemn}\psi\varpi&=\operatorname{tang}u\pi\\[5pt]
\pi\,\mathrm{d}u&=\varpi\cos\operatorname{lemn}\psi\varpi.\mathrm{d}\psi
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}\cos\operatorname{lemn}\psi\varpi
&=\dfrac{\pi}{\varpi}\biggl(
\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\cos\psi\pi
\\[7pt]&\quad{}+\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\cos3\psi\pi+\mathord{.}\mathord{.}\mathord{.}\biggr)\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}u\pi&=\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\sin\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3\psi\pi+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
1+2p\cos\varphi+2pp\cos2\varphi+\mathord{.}\mathord{.}\mathord{.}
=\dfrac{\dfrac1p-p}{\dfrac1p+p-2\cos\varphi}
\]
\Needspace{12\baselineskip}
\[
1-2p\cos\varphi+2pp\cos2\varphi-\mathord{.}\mathord{.}\mathord{.}
=\dfrac{\dfrac1p-p}{\dfrac1p+p+2\cos\varphi}
\]
\Needspace{12\baselineskip}
\[
p\cos\varphi+p^3\cos3\varphi+\mathord{.}\mathord{.}\mathord{.}
=\dfrac{(\dfrac1p-p)\cos\varphi}{(\dfrac1p+p)^2-4\cos\varphi^2}
\]
\Needspace{12\baselineskip}
\[
2p\sin\varphi+\dfrac23p^3\sin3\varphi+\mathord{.}\mathord{.}\mathord{.}
=\operatorname{arc\,tang}\dfrac{2\sin\varphi}{\dfrac1p-p}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}\dfrac12u\pi
&=\operatorname{arc\,tang}\dfrac{2\sin\psi\pi}{e^{\frac12\pi}-e^{-\frac12\pi}}
\\[7pt]&\quad{}-\operatorname{arc\,tang}\dfrac{2\sin\psi\pi}{e^{\frac32\pi}-e^{-\frac32\pi}}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]

\Needspace{32\baselineskip}
\SourceLeaf{429}
\CurvaArticle{11}{[11.]}
\Needspace{28\baselineskip}
\[
\begin{aligned}
(P\psi\varpi)^2
&=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\cos\dfrac18\pi}
\\[6pt]&\quad{}(1+2e^{-2\pi}\cos4\psi\pi+2e^{-8\pi}\cos8\psi\pi+\mathord{.}\mathord{.}\mathord{.})\\[4pt]
&\quad-\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\sin\dfrac18\pi}
\\[7pt]&\quad{}(2e^{-\frac12\pi}\cos2\psi\pi+2e^{-\frac92\pi}\cos6\psi\pi
+2e^{-\frac{25}2\pi}\cos10\psi\pi+\mathord{.}\mathord{.}\mathord{.})
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
(Q\psi\varpi)^2
&=2^{\frac34}\cos\dfrac18\pi.\surd\dfrac\pi\varpi.
(1+2e^{-2\pi}\cos4\psi\pi+\mathord{.}\mathord{.}\mathord{.}\\[5pt]
&\quad+2^{\frac34}\sin\dfrac18\pi.\surd\dfrac\pi\varpi.
(2e^{-\frac12\pi}\cos2\psi\pi+\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
A=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac72}\cos\dfrac18\pi},
\qquad
B=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\sin\dfrac18\pi}
\]
\Needspace{20\baselineskip}
\[
\begin{aligned}
0.3522376226\ 6118372314&=A\\[5pt]
0.3535519576\ 3585935635&=2Be^{-\frac12\pi}\\[5pt]
0.0013155679\ 2352259042&=2Ae^{-2\pi}\\[5pt]
0.0000012329\ 5741446398&=2Be^{-\frac92\pi}\\[5pt]
\text{. .......... 0856752170}&=2Ae^{-8\pi}\\[5pt]
\text{. .......... ......1494}&=2Be^{-\frac{25}2\pi}
\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{18\baselineskip}
\CurvaArticle{12}{[12.]}
\begin{center}Various hidden series summations.\end{center}
\Needspace{14\baselineskip}
\[
\begin{aligned}1^{0}\quad&
\biggl[\dfrac{2}{e^\pi+e^{-\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{2\pi}+e^{-2\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{3\pi}+e^{-3\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac{\varpi\varpi}{\pi\pi}-\dfrac{1}{2\pi}-\dfrac12\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}2^{0}\quad&
\biggl[\dfrac{2}{e^{\frac12\pi}-e^{-\frac12\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac32\pi}-e^{-\frac32\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac52\pi}-e^{-\frac52\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac{\varpi\varpi}{\pi\pi}-\dfrac{1}{2\pi}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}3^{0}\quad&
\biggl[\dfrac{2}{e^\pi-e^{-\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{2\pi}-e^{-2\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{3\pi}-e^{-3\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac16-\dfrac{1}{2\pi}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}4^{0}\quad&
\biggl[\dfrac{2}{e^{\frac12\pi}+e^{-\frac12\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac32\pi}+e^{-\frac32\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac52\pi}+e^{-\frac52\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac{1}{2\pi}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}5^{0}\quad&
\dfrac{2}{e^{\frac12\pi}+e^{-\frac12\pi}}
+\dfrac{2}{e^{\frac32\pi}+e^{-\frac32\pi}}+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac\varpi\pi\end{aligned}
\]
\nopagebreak[4]
\[
\begin{aligned}6^{0}\quad&\end{aligned}
\]

\Needspace{18\baselineskip}
\SourceLeaf{430}
\CurvaArticle{13}{[13.]}
\begin{center}\textit{Calculations pertaining to the lemniscate.}\end{center}
\Needspace{18\baselineskip}
\[
\begin{aligned}
\{(\sin\operatorname{lemn}\dfrac25\varpi)^2
+(\sin\operatorname{lemn}\dfrac45\varpi)^2\}^2&=14\surd5-30\\[5pt]
\{(\sin\operatorname{lemn}\dfrac25\varpi)^2
-(\sin\operatorname{lemn}\dfrac45\varpi)^2\}^2&=10\surd5-22
\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{gathered}
\dfrac12(\sin\operatorname{lemn}\dfrac25\varpi)^4
+\dfrac12(\sin\operatorname{lemn}\dfrac45\varpi)^4
\\[5pt]=6\surd5-13\\[5pt]
=0.4164078649\ 9873817845\ 5042012387\ 65741
\end{gathered}
\]
\Needspace{16\baselineskip}
\[
\begin{gathered}
\{\dfrac12(\sin\operatorname{lemn}\dfrac25\varpi)^4
-\dfrac12(\sin\operatorname{lemn}\dfrac45\varpi)^4\}^4
\\[5pt]=340-152\surd5\\[5pt]
=0.1176674200\ 3196614580\ 5602352846\ 01228
\end{gathered}
\]
\Needspace{10\baselineskip}
\noindent hence the root
\[
0.3430268503\ 0761971797\ 7310507555\ 85731
\]
\noindent thus
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac45\varpi)^4
&=\\[5pt]&\quad{}0.0733810146\ 9111846047\ 7731504831\ 80010\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac25\varpi)^4
&=\\[5pt]&\quad{}0.7594347153\ 0635789643\ 2352519943\ 51472\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac45\varpi)^2
&=\\[5pt]&\quad{}0.2708893033\ 8999814497\ 30710\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac25\varpi)^2
&=\\[5pt]&\quad{}0.8714555153\ 9155336074\ 646029\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
Q\dfrac1{10}\varpi
&={}^{5}\!\surd(\dfrac34\cos\dfrac1{10}\pi+\dfrac14\sin\dfrac1{10}\pi)\\[5pt]
Q\dfrac2{10}\varpi
&={}^{5}\!\surd(\dfrac34\cos\dfrac1{10}\pi-\dfrac14\sin\dfrac1{10}\pi)
\end{aligned}
\]
\Needspace{18\baselineskip}
\CurvaArticle{14}{[14.]}
\begin{center}\textit{Lemniscatic function.}\end{center}
\Needspace{10\baselineskip}
\[
\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}=\varphi,
\qquad
\int\dfrac{\mathrm{d}X}{\surd(1-X^4)}=\Phi
\]
\Needspace{18\baselineskip}
\[
\begin{array}{rcccc}
\text{Let}&1&x&\surd(1-xx)&\surd(1+xx)\\[5pt]
\text{be as}&p&q&r&s\\[7pt]
\text{and}&1&X&\surd(1-XX)&\surd(1+XX)\\[5pt]
\text{be as}&P&Q&R&S\quad.
\end{array}
\]
\Needspace{18\baselineskip}
\noindent then the quantities corresponding to $\varphi+\Phi$ are

\SourceLeaf{431}
\begingroup\small\setlength{\arraycolsep}{4pt}\[
\begin{array}{@{}ll|l|l|l@{}}
\text{as}&ppPP+qqQQ&pqRS+rsPQ&prPR-qsQS&psPS+qrQR\\
\text{or}&pqRS-rsPQ&qqPP-ppQQ&qrPS-psQR&qsPR-prQS\\
\text{or}&prPR+qsQS&qrPS+psQR&ppRR-qqSS&2pqPQ+rsRS\\
&&&=rrPP-ssQQ&\\
\text{or}&psPS-qrQR&qsRR+prQS&rsRS-2pqPQ&ssPP+rrQQ\\
&&&&=ppSS+qqRR
\end{array}
\]\endgroup
\Needspace{12\baselineskip}
\noindent Let
\[
\begin{aligned}
\sin\operatorname{lemn}X&=x\\[5pt]
\sin\operatorname{lemn}Y&=y\\[5pt]
\sin\operatorname{lemn}Z&=z
\end{aligned}
\]
\Needspace{12\baselineskip}
\noindent and let $X,\ Y,\ Z$ depend on one another in such a way that
\[
X+Y+Z=0
\]
\Needspace{10\baselineskip}
\noindent Set
\[
\int xx\,\mathrm{d}X=FX
\]
\noindent and
\[
FX+FY+FZ=u
\]
\Needspace{18\baselineskip}
\noindent From formulas encountered earlier it follows that
\[
\begin{aligned}
xx-zz&=yz\surd(1-x^4)-xy\surd(1-z^4)\\[5pt]
yy-zz&=xz\surd(1-y^4)-xy\surd(1-z^4)\\[5pt]
xx-yy&=yz\surd(1-x^4)-xz\surd(1-y^4)
\end{aligned}
\]
\Needspace{16\baselineskip}
\noindent From
\[
\begin{aligned}
\mathrm{d}u&=\dfrac{xx\,\mathrm{d}x}{\surd(1-x^4)}
+\dfrac{yy\,\mathrm{d}y}{\surd(1-y^4)}
+\dfrac{zz\,\mathrm{d}z}{\surd(1-z^4)}\\[5pt]
0&=\dfrac{\mathrm{d}x}{\surd(1-x^4)}
+\dfrac{\mathrm{d}y}{\surd(1-y^4)}
+\dfrac{\mathrm{d}z}{\surd(1-z^4)}
\end{aligned}
\]
\Needspace{22\baselineskip}
\noindent it follows that
\[
\begin{aligned}
\mathrm{d}u&=(yy-xx)\dfrac{\mathrm{d}y}{\surd(1-y^4)}
+(zz-xx)\dfrac{\mathrm{d}z}{\surd(1-z^4)}\\[5pt]
&=xz\,\mathrm{d}y+xy\,\mathrm{d}z-yz.\surd(1-x^4).
\\[7pt]&\quad{}\biggl[\dfrac{\mathrm{d}y}{\surd(1-y^4)}+\dfrac{\mathrm{d}z}{\surd(1-z^4)}\biggr]\\[5pt]
&=xz\,\mathrm{d}y+xy\,\mathrm{d}z+yz\,\mathrm{d}x=\mathrm{d}.xyz
\end{aligned}
\]
\Needspace{12\baselineskip}
\SourceLeaf{432}

thus
\[
u=xyz
\]
Consequently,
\Needspace{12\baselineskip}
\[
\begin{aligned}F(a+b)&=Fa+Fb\\[7pt]&\quad{}-\sin\operatorname{lemn}a.\sin\operatorname{lemn}b.\sin\operatorname{lemn}(a+b)\end{aligned}
\]
If one sets
\[
Fa-\frac{a}{90^{0}}F90^{0}=Ga
\]
\Needspace{12\baselineskip}
then
\[
\begin{aligned}G(a+b)&=Ga+Gb\\[7pt]&\quad{}-\sin\operatorname{lemn}a.\sin\operatorname{lemn}b.\sin\operatorname{lemn}(a+b)\end{aligned}
\]
\Needspace{10\baselineskip}
\[
Ga=\frac{\mathrm dQa}{Qa.\mathrm da}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{18\baselineskip}
\CurvaArticle{15}{[15.]}
\Needspace{16\baselineskip}
\[
\begin{aligned}\frac{\varpi}{\pi}&=\Bigl\{1+\Bigl(\frac12\Bigr)^2.\frac12+
\Bigl(\frac{1.3}{2.4}\Bigr)^2.\frac14+
\\[7pt]&\quad{}\Bigl(\frac{1.3.5}{2.4.6}\Bigr)^2\frac18+..\Bigr\}\surd {\frac12}\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}\frac{\varpi}{\pi}&=\Bigl(1+\frac{1.3}{4.4}.\frac19+
\frac{1.3.5.7}{4.4.8.8}.\frac1{81}+
\\[7pt]&\quad{}\frac{1.3.5.7.9.11}{4.4.8.8.12.12}.\frac1{729}+..\Bigr)\surd {\frac23}\end{aligned}
\]
\Needspace{20\baselineskip}
\[
\begin{aligned}\frac{\varpi}{\pi}-\frac2{\varpi}&=\Bigl(\frac14.\frac13+\frac{1.3.5}{4.4.8}.\frac1{27}+
\\[7pt]&\quad{}\frac{1.3.5.7.9}{4.4.8.8.12}.\frac1{243}+
\frac{1.3.5.7.9.11.13}{4.4.8.8.12.12.16}.\frac1{2187}+..\Bigr)\surd {\frac23}\end{aligned}
\]

\Needspace{26\baselineskip}
\CurvaArticle{16}{[16.]}
If one sets
\[
\frac1{\mathrm M(1,\cos\varphi)}=N+a\cos2\varphi+b\cos4\varphi+\ .\ .\ .
\]
then
\begingroup\small\[
\begin{array}{rl@{\hspace{12pt}}rl}
N&=1.393203&-\frac1\pi\log(1-\cos2\varphi)&=+0.220635\\
a&=0.581803&&+0.636620\cos2\varphi\\
b&=0.309601&&+0.318310\cos4\varphi\\
c&=0.209449&&+0.212207\cos6\varphi\\
d&=0.157960&&+0.159155\cos8\varphi\\
e&=0.126704.&&+0.127324\cos10\varphi
\end{array}
\]\endgroup

\Needspace{16\baselineskip}
\SourceLeaf{433}

\Needspace{12\baselineskip}
\[
N=\left(\frac{3.3.7.7.11.11.15}{2.4.6.8.10.12.14}\ .\ .\ .\right)^2
=2\frac{\varpi\varpi}{\pi\pi}
\]
\Needspace{12\baselineskip}
\[
a=\frac12\left(\frac{5.5}{4.6}.\frac{9.9}{8.10}.\frac{13.13}{12.14}\ .\ .\ .\right)^2
=\frac4{\varpi\varpi}
\]
\Needspace{8\baselineskip}
\[
b=\frac29N
\]
\Needspace{10\baselineskip}
\[
\frac{\varpi}{\surd 8}=\frac{4.6.8.10.12.14}{5.5.9.9.13.13}\ .\ .\ .
\]
\Needspace{10\baselineskip}
\[
\frac{\varpi}{2}=\frac32.\frac45.\frac76.\frac89.\frac{11}{10}.\frac{12}{13}\ .\ .\ .
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{20\baselineskip}
\CurvaArticle{17}{[17.]}
\[
\begin{aligned}
&1+\Bigl(\frac12\Bigr)^3x^4+\Bigl(\frac12.\frac34\Bigr)^3x^8+
\\[7pt]&\quad{}\Bigl(\frac12.\frac34.\frac56\Bigr)^3x^{12}+\ .\ .\ .\\[5pt]
&=\Bigl\{1+\Bigl(\frac14\Bigr)^2x^4+\Bigl(\frac14.\frac58\Bigr)^2x^8+
\\[7pt]&\quad{}\Bigl(\frac14.\frac58.\frac9{12}\Bigr)^2x^{12}+\ .\ .\Bigr\}^2
\end{aligned}
\]
\Needspace{12\baselineskip}
\textit{Proof.} Set
\[
1+\left(\frac14\right)^2x^4+\left(\frac14.\frac58\right)^2x^8+\ .\ .\ .=t
\]
\Needspace{12\baselineskip}
Then, writing
\[
x(x^4-1)\frac{\mathrm{dd}t}{\mathrm dx^2}-(3x^4-1)\frac{\mathrm dt}{\mathrm dx}+x^3t=R,\quad R=0
\]
\Needspace{16\baselineskip}
it also follows that
\[
\begin{aligned}&0=x\frac{\mathrm dR}{\mathrm dx}+R;\\[7pt]&\text{and also}\quad
0=2xt\frac{\mathrm dR}{\mathrm dx}+2\left(t+3x\frac{\mathrm dt}{\mathrm dx}\right)R\end{aligned}
\]
\Needspace{24\baselineskip}
Expanding then gives
\[
\begin{aligned}
0={}&xx(x^4-1)\left(2t\frac{\mathrm d^3t}{\mathrm dx^3}+6\frac{\mathrm dt}{\mathrm dx}\frac{\mathrm{dd}t}{\mathrm dx^2}\right)
\\[7pt]&\quad{}+3x(3x^4-1)\left(2t\frac{\mathrm{dd}t}{\mathrm dx^2}+2\frac{\mathrm dt}{\mathrm dx}\frac{\mathrm dt}{\mathrm dx}\right)\\[5pt]
&+(19x^4-1)2t\frac{\mathrm dt}{\mathrm dx}+8x^3tt
\end{aligned}
\]
\Needspace{16\baselineskip}
or, on setting $tt=u$
\[
\begin{aligned}0&=xx(x^4-1)\frac{\mathrm d^3u}{\mathrm dx^3}+3x(3x^4-1)\frac{\mathrm{dd}u}{\mathrm dx^2}
\\[7pt]&\quad{}+(19x^4-1)\frac{\mathrm du}{\mathrm dx}+8x^3u\end{aligned}
\]
\Needspace{12\baselineskip}
As a solution of this equation one finds
\[
u=1+\left(\frac12\right)^3x^4+\left(\frac{1.3}{2.4}\right)^3x^8+\ .\ .
\]

\Needspace{18\baselineskip}
\SourceLeaf{434}

Now, since
\[
t=\frac{\surd 8}{\pi}\int\frac{\mathrm dz}{{}^{4}\!\surd{(1-z^4)(1-x^4z^4)}}
\]
from $z=0$ to $z=1$, one obtains, for $x=1$,
\[
t=\frac{\surd 8}{\pi}.\frac{\varpi}{2}=\frac{\varpi}{\pi}\surd 2
\]
\Needspace{14\baselineskip}
and therefore
\[
1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+
\left(\frac{1.3.5}{2.4.6}\right)^3+\ .\ .\ .=2\frac{\varpi\varpi}{\pi\pi}
\]
\Needspace{24\baselineskip}
\begin{center}\textit{The same in another way}\end{center}
The value of the series
\[
1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+
\left(\frac{1.3.5}{2.4.6}\right)^3+\ .\ .
\]
is
\[
=\frac4{\pi\pi}\iint\frac{\mathrm d\varphi\,\mathrm d\psi}{\surd {(1-\cos\varphi^2\cos\psi^2)}}
\]
from $\varphi=0$ to $\varphi=90^{0}$ and from $\psi=0$ to $\psi=90^{0}$.
\Needspace{18\baselineskip}
Thus, setting $\cos\varphi\cos\psi=\cos\upsilon$, the same value becomes
\[
=\frac4{\pi\pi}\iint\frac{\mathrm d\varphi\,\mathrm d\upsilon}{\surd {(\cos\varphi^2-\cos\upsilon^2)}}
\]
namely, from $\upsilon=0$ to $\upsilon=90^{0}$ and from $\varphi=0$ to $\varphi=\upsilon$.
\Needspace{18\baselineskip}
Finally, setting $\varphi+\upsilon=f$, $\upsilon-\varphi=g$, our expression becomes
\[
=\frac2{\pi\pi}\iint\frac{\mathrm df.\mathrm dg}{\surd {\sin f\sin g}}
\]
from $g=0$ to $g=90^{0}$ and from $f=g$ to $f=180^{0}-g$.
\Needspace{16\baselineskip}
But it is not difficult to prove that the integral has the same value if taken
from $f=0$ to $f=90^{0}$ and from $g=0$ to $g=90^{0}$, from which its value follows
\[
=2\frac{\varpi\varpi}{\pi\pi}
\]
as above.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\GaussNewcommand{\GaussIIITranscriptionDigits}[1]{\text{\ttfamily #1}}
\SourceLeaf{435}

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[0]{Collection of Calculations}{en-sammlung-rechnungen}\hypertarget{en-sammlung-rechnungen}{}\zlabel{en-sammlung-rechnungen}\centerline{[17.]}

\begin{center}\textit{Collection of Calculations,}\end{center}
chiefly those employing my methods for finding the factors of large
numbers and \textsc{Wolfram's} logarithm tables.

\Needspace{26\baselineskip}
\begin{center}\textit{First Calculation for $e^{-\pi}=A$}\end{center}

A preliminary approximation had already shown that $A$ was, to the
$14^{\mathrm{th}}$ digit, $0,0432139182\ 6377$; hence $11.10^{10}A$ was very nearly $4753531008$
$=128.243.152827$. The question was therefore whether the number $152827$ could be resolved further into simple
factors.

\Needspace{26\baselineskip}
Division by small primes was unsuccessful; more elaborate methods therefore
had to be used. Comparing the number itself and various multiples of it with
the nearest squares gave, among other things,
\[
552^2\equiv950,\quad677^2\equiv152\quad\mathrm{mod.}\ 152827
\]
from which it was immediately concluded that
\[
1104^2\equiv3800,\quad3385^2\equiv3800
\]
and thus that the number $152827$ was not prime, since otherwise the squares of two
numbers both smaller than half of it could not possibly be congruent
(\textit{Disqu. Arr. art.}\quad.). The method taught in that work
(\textit{art.}\quad) then gave the factors of the number $152827$, namely $67.2281$.

\Needspace{26\baselineskip}
It was therefore certain that the hyperbolic logarithm of
\[
N=128.243.67.2281.11^{-1}.10^{-10}
\]
could be determined from the available tables and, at the same time, that it could
differ from the given logarithm, $-\pi$, only in the $10^{\mathrm{th}}$ decimal place.
It was therefore only necessary to calculate the number whose logarithm is this
difference and multiply it by $N$ to obtain $A$,
\[
A=Ne^{\log11+10\log10-\log2281-\log2144-\log972-\pi}=Ne^\delta
\]

\Needspace{34\baselineskip}
\SourceLeaf{436}

\textsc{Wolfram's} table gave:

[For brevity, set $\delta-\log(1+2135.10^{-13})=\delta^{\prime}$,
$\delta^{\prime}-\log(1+1443.10^{-17})=\delta^{\prime\prime}$.]

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[

\]\endgroup

\Needspace{20\baselineskip}
To make sure of the correctness of this result by a second calculation,
the number $A$ was multiplied by $599.10^8$, which gave
$2588513703,999957..$, so that a very easy calculation remained
if the number $2588513704$ could be resolved into factors smaller than $10000$.
A trial gave $2588513704=8.7.17.2719027$. The question was
therefore whether $2719027$ was prime. It was found that $-1848$ must certainly
be a quadratic residue of $2719027$ if this number was prime,
and that in that case this number must occur \textit{once} in the form $3xx+616yy$ and, conversely, that if composite it must be representable by this form
either not at all or \textit{more than once}.
But the method of exclusion showed that the number did indeed occur only once
in the form $3xx+616yy$, namely $2719027=3.197^2+616.65^2$,
\SourceLeaf{437}
from which it followed with certainty that $2719027$ was prime and that the
method attempted was therefore not applicable this time.

\Needspace{18\baselineskip}
After a few other unsuccessful attempts, the following method was finally
tried, with better success. The number $A$ multiplied by $10^{14}$ gave $4321391826377,25$
and the number $4321391826375$ resolved into the factors $125.81.13.32831087$. That
the number $32831087$ was not prime followed from its not occurring in the
form $xx+190yy$; the first of the methods taught in the \textit{Disqui. Arr.}
was therefore applied to it, revealing that it was the product
of $373.8819$.

\Needspace{30\baselineskip}
\begin{center}\textit{Second Calculation for $e^{-\pi}=A$}\end{center}

$59.10^9A$ was found very nearly $=2549621178=54.13.3631939$. The number
$3631939$ resolved into the factors $1091.3329$ (which had been found from
\[
3631939=40.232^2+19.279^2=40.300^2+19.41^2
\]
). Thus
\[
\begin{aligned}59A&=702.1091.3329.10^{-9}\\[7pt]&\quad{}e^{9\log10+\log59-\log702-\log1091-\log3329-\pi}=Ne^\delta\end{aligned}
\]
\Needspace{29\baselineskip}
\textsc{Wolfram's} table gave [setting $\delta-\log(1-17157.10^{-14})=\delta^{\prime}$,
\hfill\break{} $\frac12\delta^{\prime}\delta^{\prime}+\frac16\delta^{\prime3}=\varepsilon$]
\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[

\]\endgroup

\Needspace{9\baselineskip}
\SourceLeaf{438}

At the same time, the agreement of both calculations allows the conclusion
that the logarithms of $2,3,5,11,13,59,67,1091,2281,3329$ in
\textsc{Wolfram's} table are correct to the last digit.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\GaussNewcommand{\GaussIIITranscriptionDigits}[1]{\text{\ttfamily #1}}
\Needspace{24\baselineskip}
\begin{center}\textit{Double Calculation of $e^{-\frac14\pi}=A$.}\end{center}
\begin{center}First Calculation.\end{center}

From an earlier calculation it was already known that the
value of $A$ was, to the last digit, $=0,4559381277\ 6599$; hence
$19.131.A$ or $2489A=1134,8300000095$ or $248900A$ was very nearly $=113483$.
One found $113483=283.401$ from
\[
113483=311^2+58.17^2=79^2+58.43^2
\]
and thus
\[
\begin{aligned}2489A&=113483.10^{-2}.\\[7pt]&\quad{}e^{2\log10-\log283-\log401+\log2489-\frac14\pi}=Ne^\delta\end{aligned}
\]
\Needspace{24\baselineskip}
\textsc{Wolfram's} tables gave

[if, for brevity,
\[
\delta-\log(1+8428.10^{-15})=\delta^{\prime}
\]
is set]:
\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{rcrlllll}
\delta&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.842825208}&\GaussIIITranscriptionDigits{2107272461}&\GaussIIITranscriptionDigits{7421888198}&\GaussIIITranscriptionDigits{29069513}&\\[5pt]
\delta^{\prime}&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.....25208}&\GaussIIITranscriptionDigits{2142788053}&\GaussIIITranscriptionDigits{7419892695}&\GaussIIITranscriptionDigits{5615344103}&\\[5pt]
\frac12\delta^{\prime}\delta^{\prime}&=&&&&\GaussIIITranscriptionDigits{\phantom{0}317727033}&\GaussIIITranscriptionDigits{5630835760}&\\[5pt]
\frac12\delta^{\prime3}&=&&&&&\GaussIIITranscriptionDigits{\phantom{0000000}267}&\\[5pt]
e^{\delta^{\prime}}&=&\GaussIIITranscriptionDigits{1,..........}&\GaussIIITranscriptionDigits{.....25208}&\GaussIIITranscriptionDigits{2142788053}&\GaussIIITranscriptionDigits{7737619729}&\GaussIIITranscriptionDigits{1246180130}&\\[5pt]
e^\delta&=&\GaussIIITranscriptionDigits{1,..........}&\GaussIIITranscriptionDigits{.842825208}&\GaussIIITranscriptionDigits{2142790178}&\GaussIIITranscriptionDigits{3220163906}&\GaussIIITranscriptionDigits{2965706721}&\\[5pt]
2489A&&&&&&&\\[5pt]
&=&\GaussIIITranscriptionDigits{1134,8300000095}&\GaussIIITranscriptionDigits{6463331037}&\GaussIIITranscriptionDigits{8102578065}&\GaussIIITranscriptionDigits{2249279282}&\GaussIIITranscriptionDigits{5372958193}&\\[5pt]
A&=&\GaussIIITranscriptionDigits{0,4559381277}&\GaussIIITranscriptionDigits{6599623676}&\GaussIIITranscriptionDigits{5921294728}&\GaussIIITranscriptionDigits{0294194166}&\GaussIIITranscriptionDigits{04366}&
\end{array}
\]\endgroup

\Needspace{28\baselineskip}
\SourceLeaf{439}

\begin{center}\emph{Second Calculation for $e^{-\frac14\pi}=A$}\end{center}

$113A$ was found to be $51{,}52100843755$. The number $515210084352$ resolved into the factors $27.131072.145583$.
Finally, from
\[
4.145583=437^2+163.49^2=763^2+163
\]
one obtained
$145583=197.739$, and therefore
\[
\begin{aligned}113A&=96^3.788.739.10^{-10}.\\[7pt]&\quad{}e^{10\log10+\log113-3\log96-\log788-\log739-\frac14\pi}=Ne^\delta\end{aligned}
\]
\Needspace{19\baselineskip}
[and if $\delta-\log(1+4576.10^{-15})=\delta^{\prime}$ is set]

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4575948387 & 0747214839 & 8399455217 & 14190720 & \\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,.\,.\,51612 & 8205796360 & 1919946163 & 4337976121 & \\[5pt]
+\tfrac12\delta^{\prime}\delta^{\prime} & 0{,} &  &  &  & 1331941624 & 0928492341 & \\[5pt]
1-e^{\delta^{\prime}} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,.\,.\,51612 & 8205796360 & 0588043539 & 3409483780 & \\[5pt]
e^\delta & 1{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4575978387 & 1794180021 & 9145023046 & 2961445343 & \\[5pt]
113A & 51{,} & 5210084375 & 5757475454 & 9106304267 & 3243940900 & 3220627240 & 5\\[5pt]
A & 0{,} & 4559381277 & 6599623676 & 5921294728 & 0294194166 & 0436523820 & \\[5pt]
\end{array}
\]\endgroup

\[
e^{-\frac14\pi}=0{,}4559382=3671.54.23.10^{-7}
\]

\Needspace{30\baselineskip}
\begin{center}\emph{Third Calculation for $e^{-\frac14\pi}=A$.}\end{center}

$455938128=144.3166237$ The divisors of the number $3166237$ were found by developing the period of the reduced form
$(1,1779,-1396)$, in which the form $(-1897,530,1521)$ was the sixth. Hence
\[
\begin{aligned}(11+28.1779)^2\equiv1521&=39^2,\\[6pt]&\text{and }3166237=107.127.233\end{aligned}
\]
\[
\begin{aligned}A&=455938128.10^{-9}.\\[7pt]&\quad{}e^{9\log10-\frac14\pi-\log455938128}=Ne^\delta\end{aligned}
\]
\Needspace{16\baselineskip}
[and setting $\delta-\log(1-513.10^{-12})=\delta^{\prime}$]:

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
-\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,5 & 1323578556 & 7221212746 & 8124092623 & 9185579000 & \\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,23578543 & 5636712701 & 8105102450 & 7737514264 & \\[5pt]
+\tfrac12\delta^{\prime}\delta^{\prime} &  &  &  & \phantom{00000}27797 & 3858291971 & 9406911797 & \\[5pt]
-\tfrac16\delta^{\prime3} &  &  &  &  & \phantom{00000000}21 & 8473957577 & \\[5pt]
1-e^{\delta^{\prime}} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,23578543 & 5636684904 & 4246810500 & 6804560044 & \\[5pt]
1-e^\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,5 & 1323578543 & 5515726975 & 9436016940 & 9818422176 & \\[5pt]
\end{array}
\]\endgroup

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISCATIC FUNCTIONS II.}
\Needspace{30\baselineskip}
\par\Needspace{8\baselineskip}\SourceLeaf{440}

\begin{center}\emph{Calculation of $e^{-\frac94\pi}=A$.}\end{center}

An approximation had already given $A=0{,}0008514383\ 42805$. One then found
$8514383436=4.9.13.19.307.3119$, and hence, very accurately,
\[
A=4.9.13.19.307.3119.10^{-13}
\]
and from \textsc{Wolfram's} table
\[
13\log10-\log3119-\log1842-\log1482-\frac94\pi=\delta
\]
\Needspace{23\baselineskip}
[and setting
\[
\begin{aligned}\delta-\log(1-9335.10^{-13})&=\delta^{\prime},\\[7pt]&
\delta^{\prime}-\log(1-285.10^{-16})=\delta^{\prime\prime}\end{aligned}
\]
]:

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
-\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,9 & 3352850560 & 8342583868 & 5326823995 & 3184946898 & 8\\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,2850517 & 2631458732 & 9539039720 & 5781872612 & 0\\[5pt]
-\delta^{\prime\prime} & 0{,} &  & .\,.\,.\,.\,.\,.\,.\,517 & 2631458326 & 8289039720 & 5396053412 & 0\\[5pt]
\tfrac12\delta^{\prime\prime}\delta^{\prime\prime} & 0{,} &  &  &  & \phantom{0000}133780 & 5810183616 & 8\\[5pt]
1-e^{\delta^{\prime\prime}} & 0{,} &  & .\,.\,.\,.\,.\,.\,.\,517 & 2631458326 & 8288905939 & 9585869795 & 2\\[5pt]
1-e^{\delta^{\prime}} & 0{,} &  & .\,.\,.\,2850517 & 2631458326 & 6814705974 & 3354407457 & 0\\[5pt]
1-e^\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,9 & 3352850517 & 2604848748 & 0300042494 & 7639127186 & 6\\[5pt]
A & 0{,} & 0008514383 & 4280515803 & 5852453295 & 4846487994 & 1872486024 & \\[5pt]
\multicolumn{2}{c}{}&\multicolumn{6}{r}{8176915}\\[5pt]
\end{array}
\]\endgroup

\[
e^{-\frac94\pi}\quad\text{quite accurately}\quad=4.11.13.29.3593.7^{-1}.10^{-10}
\]

\Needspace{24\baselineskip}
\begin{center}\emph{Here, now, is the calculation for $e^{\frac12\pi}$.}\end{center}

Using Briggsian logarithms, we find approximately $e^{\frac12\pi}=4{,}810484$.
But $48104847=2293.37.7.81$ and
\[
\begin{gathered}
-\log81.259.2293+7\log10+\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,15214\ 7666454820\ 0537824776\ 3190\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,15214\ 7550690316\ 7468363738\ 6798\\[5pt]
e^{\frac12\pi}=4{,}8104773809\ 6535165547\ 3044648993\ 1536
\end{gathered}
\]

\Needspace{34\baselineskip}
\par\Needspace{8\baselineskip}\SourceLeaf{441}

\begin{center}\emph{Second Calculation for $e^{\frac12\pi}$.}\end{center}

We find $48104773808=195497.13^3.7.16$; it therefore remains to examine whether $195497$ is not prime.
We therefore try the equation
\[
195497=16xx+\square
\]
Lim $x=111$, Excl. values $x=\text{---\ ---\ ---}$
\[
\begin{aligned}
195497&=44^2+193561=76^2+189721\\[6pt]&=356^2+68761=364^2+63001\\[5pt]
&=364^2+251^2\quad\text{therefore }195497\text{ is prime.}
\end{aligned}
\]
\[
\frac{26905}{5593}=3+\tfrac47+\tfrac{16}{17}+\tfrac{14}{47}=4{,}8104773824\ 4\ .\ .
\]
\[
\begin{gathered}
\log\frac{7.799}{5.5381}+\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,3\ 0703542806\ 9410475204\ 9155\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,3\ 0703542802\ 2275098164\ 7660
\end{gathered}
\]

\Needspace{25\baselineskip}
\begin{center}\emph{Calculation for $e^{-\frac12\pi}$}\end{center}

\[
\begin{aligned}e^{-\frac12\pi}\quad\text{approximately}&=0{,}20787957\\[6pt]&=7151.19.17.9.10^{-8}\end{aligned}
\]
\[
\begin{gathered}
-\log51.57.7151+8\log10-\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,305\ 5019697961\ 8740193606\ 8277\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,.\,.\,305\ 5019651296\ 1477199011\ 4138
\end{gathered}
\]
\Needspace{12\baselineskip}
Investigation of the divisors of the number $2078795763=99.20997937{,}005$
\begin{center}---\quad---\quad---\end{center}
\[
20997937=1848.34^2+4343^2\quad\text{prime number}
\]

\Needspace{23\baselineskip}
\begin{center}\emph{Second Calculation for $e^{-\frac12\pi}$}\end{center}

\[
11.e^{-\frac12\pi}=2{,}286675339858378
\]
\[
228667536=81.16.176441
\]
\[
176441=880xx+yy=73.2417
\]
\[
\begin{gathered}
\log\frac{11}{144.657.2417}+8\log10-\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,.\,88\ 0825474705\ 3269478285\ 7110
\end{gathered}
\]
\par\nobreak\medskip\centerline{\rule{.44\linewidth}{.3pt}}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\selectlanguage{english}\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. I.}\pdfbookmark[0]{Miscellaneous topics, chiefly on the integral}{en-transscendentes-i}\hypertarget{en-transscendentes-i}{}\zlabel{en-transscendentes-i}\SourceLeaf{442}
\begin{center}
[I.]\par\medskip
\textbf{MISCELLANEOUS TOPICS, CHIEFLY ON THE INTEGRAL}
\[
\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}
\]
\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}
\end{center}
\[
\begin{gathered}\mu=\operatorname{tang}v,\\[7pt]
\frac{\pi}{\mathrm{M}\surd(1+\mu\mu)}
=\frac{\pi\cos v}{\mathrm{M}\cos v}=\varpi,\\[7pt]
\frac{\pi}{\mu\mathrm{M}\surd(1+\frac{1}{\mu\mu})}
=\frac{\pi\cos v}{\mathrm{M}\sin v}=\varpi^{\prime}\end{gathered}
\]
\Needspace{14\baselineskip}
\[
\begin{gathered}S\psi\varpi=\frac{\pi}{\mu\varpi}
\Bigl[
\frac{4\sin\psi\pi}{e^{\frac12\frac{\varpi^{\prime}}{\varpi}\pi}+e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}-\frac{4\sin3\psi\pi}{e^{\frac32\frac{\varpi^{\prime}}{\varpi}\pi}+e^{-\frac32\frac{\varpi^{\prime}}{\varpi}\pi}}
+ .\,.
\Bigr]=\frac{T\psi\varpi}{W\psi\varpi}\end{gathered}
\]
\[
\begin{gathered}W\psi\varpi=\surd\mathrm{M}\cos v\,.
\Bigl[1+e^{-\frac{\varpi^{\prime}}{\varpi}\pi}\,2\cos2\psi\pi
\\[7pt]\quad{}+e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}\,2\cos4\psi\pi+ .\,.\Bigr]\end{gathered}
\]
\Needspace{14\baselineskip}
\[
\begin{gathered}
T\psi\varpi=\surd\operatorname{cotg}v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[e^{-\frac14\frac{\varpi^{\prime}}{\varpi}\pi}\,2\sin\psi\pi
\\[7pt]\quad{}-e^{-\frac94\frac{\varpi^{\prime}}{\varpi}\pi}\,2\sin3\psi\pi+ .\,.\Bigr]
\\[7pt]
T\tfrac12\varpi=\surd\cos v
\end{gathered}
\]
\[
\left[\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}
=\varphi=\psi\varpi,\qquad S\varphi=\sin u\right]
\]
\Needspace{18\baselineskip}
\[
\begin{gathered}(S\psi\varpi)^{2}=A+2B\Bigl[
\frac{\cos2\psi\pi}{e^{\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}-\frac{2\cos4\psi\pi}{e^{2\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}+\frac{3\cos6\psi\pi}{e^{3\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-3\frac{\varpi^{\prime}}{\varpi}\pi}}
- .\,.\Bigr]\end{gathered}
\]
\Needspace{12\baselineskip}
\[
\begin{gathered}\text{Constant term}\quad
\\[7pt]\quad{}(S\varphi)^{2}=\frac{8\pi\pi}{\mu\mu\varpi\varpi}\,.
\frac{e^{-\frac{\varpi^{\prime}}{\varpi}\pi}+4e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+9e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+ .\,.}
{1+2e^{-\frac{\varpi^{\prime}}{\varpi}\pi}+2e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+ .\,.}\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. I.}

\Needspace{14\baselineskip}
\SourceLeaf{443}
\noindent Problem.\quad Sum the series
\[
\begin{gathered}\Bigl[\frac{1}{x+\frac1x}\Bigr]^{2}
+\Bigl[\frac{1}{x^{3}+\frac1{x^{3}}}\Bigr]^{2}
+\Bigl[\frac{1}{x^{5}+\frac1{x^{5}}}\Bigr]^{2}+ .\,.
\\[7pt]\quad{}=\frac{\frac1{xx}+\frac4{x^{8}}+\frac9{x^{18}}+\frac{16}{x^{32}}+ .\,.}
{1+\frac2{xx}+\frac2{x^{8}}+\frac2{x^{18}}+ .\,.}\end{gathered}
\]
\[
\begin{gathered}
(T\psi\varpi)^{2}
=\frac{\cos v\surd\mathrm{M}\cos v}{2\cos\frac12v}
\\[7pt]\quad{}\Bigl[1+2e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\cos4\psi\pi
+2e^{-8\frac{\varpi^{\prime}}{\varpi}\pi}\cos8\psi\pi+ .\,.\Bigr]
\\[7pt]
\quad-\frac{\cos v\surd\mathrm{M}\cos v}{2\sin\frac12v}
\\[7pt]\quad{}\Bigl[2e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}\cos2\psi\pi
+2e^{-\frac92\frac{\varpi^{\prime}\pi}{\varpi}}\cos6\psi\pi+ .\,.\Bigr]
\end{gathered}
\]
\[
\begin{gathered}
(W\psi\varpi)^{2}
=\cos\tfrac12v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[1+2e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\cos4\psi\pi
+2e^{-8\frac{\varpi^{\prime}}{\varpi}\pi}\cos8\psi\pi+ .\,.\Bigr]
\\[7pt]
\quad+\sin\tfrac12v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[2e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}\cos2\psi\pi
+2e^{-\frac92\frac{\varpi^{\prime}}{\varpi}\pi}\cos6\psi\pi+ .\,.\Bigr]
\end{gathered}
\]
\[
\begin{gathered}
T(\tfrac12\varpi-\varphi)^{2}=\cos v\,.(W\varphi^{2}-T\varphi^{2})
\\[7pt]
W(\tfrac12\varpi-\varphi)^{2}=\frac1{\cos v}\,.(\sin v^{2}\,T\varphi^{2}+\cos v^{2}\,W\varphi^{2})
\end{gathered}
\]
\[
\begin{gathered}T\psi\varpi\,.W(\tfrac12-\psi)\varpi
\\[7pt]\quad{}=\frac{\surd2\cos v\,.\surd\mathrm{M}\cos v}{{}^{4}\!\surd\sin v}
\\[7pt]\quad{}\Bigl[e^{-\frac{\varpi^{\prime}\pi}{8\varpi}}\sin\psi\pi
-e^{-\frac{9\varpi^{\prime}\pi}{8\varpi}}\sin3\psi\pi
+e^{-\frac{25\varpi^{\prime}\pi}{8\varpi}}\sin5\psi\pi- .\,.\Bigr]\end{gathered}
\]
\Needspace{32\baselineskip}
\noindent If
\[
\begin{gathered}(1+\alpha x)(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})(1+\tfrac{x^{5}}{\alpha})\ .\,.\,.=k\end{gathered}
\]
\noindent is assumed to yield
\[
.\,.+\frac{R}{\alpha\alpha}+\frac{Q}{\alpha}+P+Q\alpha+R\alpha\alpha+ .\,.
\]
\noindent then the following product will yield the series below
\[
\begin{gathered}(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac1{\alpha x})(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})\ .\,.\,.
\\[7pt]\quad{}=k\,.\frac{1+\frac1{\alpha x}}{1+\alpha x}\end{gathered}
\]
\[
\begin{gathered}
.\,.\,.+\frac{R}{x^{4}}\frac1{\alpha\alpha}
+\frac{Q}{xx}\frac1\alpha+P+Qxx\alpha+Rx^{4}\alpha\alpha+ .\,.
\\[7pt]
=.\,.\,.+\frac{Q}{x}\frac1{\alpha\alpha}+\frac{P}{x}\frac1\alpha
+\frac{Q}{x}+\frac{R}{x}\alpha+\frac{S}{x}\alpha\alpha+ .\,.
\end{gathered}
\]
\[
\begin{gathered}
(1+\alpha x)(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})(1+\tfrac{x^{5}}{\alpha})\ .\,.\,.
\\[7pt]
=P\{1+x(\alpha+\tfrac1\alpha)
+x^{4}(\alpha\alpha+\tfrac1{\alpha\alpha})
+x^{9}(\alpha^{3}+\tfrac1{\alpha^{3}})+ .\,.\}
\end{gathered}
\]

\Needspace{28\baselineskip}
\SourceLeaf{444}
\noindent If the square yields
\[
.\,.+\frac{Q}{\alpha}+P+Q\alpha+ .\,.\,.
\]
\noindent then there results
\[
\begin{gathered}
.\,.\,.+\frac{R}{x^{4}}\frac1{\alpha\alpha}+\frac{Q}{xx}\frac1\alpha
+P+Qxx\alpha+Rx^{4}\alpha\alpha+ .\,.\,.
\\[7pt]
=.\,.\,.+\frac{P}{xx}\frac1{\alpha\alpha}+\frac{Q}{xx}\frac1\alpha
+\frac{R}{xx}+\frac{S}{xx}\alpha+\frac{T}{xx}\alpha\alpha+ .\,.\,.
\end{gathered}
\]
\[
\begin{gathered}
(1+\alpha x)^{2}(1+\alpha x^{3})^{2}(1+\alpha x^{5})^{2}\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})^{2}(1+\tfrac{x^{3}}{\alpha})^{2}(1+\tfrac{x^{5}}{\alpha})^{2}\ .\,.\,.
\\[7pt]
=P\{1+xx(\alpha\alpha+\tfrac1{\alpha\alpha})
+x^{8}(\alpha^{4}+\tfrac1{\alpha^{4}})
+x^{18}(\alpha^{6}+\tfrac1{\alpha^{6}})+ .\,.\}
\\[7pt]
\quad+Q\{(\alpha+\tfrac1\alpha)
+x^{4}(\alpha^{3}+\tfrac1{\alpha^{3}})
+x^{12}(\alpha^{5}+\tfrac1{\alpha^{5}})
+x^{24}(\alpha^{7}+\tfrac1{\alpha^{7}})+ .\,.\}
\end{gathered}
\]
\[
\begin{gathered}
T\varphi=0,\quad \varphi=k\varpi+l\varpi^{\prime}\surd-1
\\[7pt]
W\varphi=0, \varphi=(k+\tfrac12)\varpi+(l+\tfrac12)\varpi^{\prime}\surd-1
\end{gathered}
\]
\[
\begin{gathered}T\psi\varpi=\frac{\varpi}{\pi}\sin\psi\pi
\\[7pt]\quad{}\Bigl[1+\frac{4\sin\psi\pi^{2}}
{\Bigl[e^{\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-\frac{\varpi^{\prime}}{\varpi}\pi}\Bigr]^{2}}\Bigr]
\\[7pt]\quad{}\Bigl[1+\frac{4\sin\psi\pi^{2}}
{\Bigl[e^{2\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\Bigr]^{2}}\Bigr]\ .\,.\,.\end{gathered}
\]
\[
x=e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi};\qquad
\alpha=\cos\psi\pi+\varepsilon\sin\psi\pi
\]
\[
\begin{gathered}T\psi\varpi=\frac{\varpi}{\pi}\sin\psi\pi\,.
\frac{\begin{gathered}(1-x^{4}\alpha^{2})(1-x^{8}\alpha^{2})(1-x^{12}\alpha^{2})\ .\,.\,.
\\[5pt](1-\frac{x^{4}}{\alpha^{2}})(1-\frac{x^{8}}{\alpha^{2}})(1-\frac{x^{12}}{\alpha^{2}})\ .\,.\,.\end{gathered}}
{(1-x^{4})^{2}(1-x^{8})^{2}(1-x^{12})^{2}\ .\,.\,.}\end{gathered}
\]
\[
\begin{gathered}W\psi\varpi=
\frac{\begin{gathered}(1+xx\alpha\alpha)(1+x^{6}\alpha\alpha)(1+x^{10}\alpha\alpha)\ .\,.\,.
\\[5pt](1+\frac{x^{2}}{\alpha\alpha})(1+\frac{x^{6}}{\alpha\alpha})(1+\frac{x^{8}}{\alpha\alpha})\ .\,.\,.\end{gathered}}
{(1+xx)^{2}(1+x^{6})^{2}(1+x^{10})^{2}\ .\,.\,.}\end{gathered}
\]
\Needspace{12\baselineskip}
\noindent Observation
\[
\frac{\text{Mean between }1\text{ and }\surd2-1}
{\text{Mean between }1\text{ and }\surd(2\surd2-2)}=\surd\tfrac12
\]
\[
\frac{\mathrm{M}\sin75^{0}}{\mathrm{M}\sin15^{0}}=\surd3
\]
\begin{center}\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{en-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\clearpage\selectlanguage{english}\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. II.}\pdfbookmark[0]{Concerning the theory of transcendental functions}{en-transscendentes-ii}\hypertarget{en-transscendentes-ii}{}\zlabel{en-transscendentes-ii}\SourceLeaf{445}
\begin{center}[II.]\end{center}
\begin{center}\textbf{CONCERNING THE THEORY OF TRANSCENDENTAL FUNCTIONS.}\end{center}
\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}
\TransscendentArticle{1}
Let $\sum e^{-\alpha(k+\omega)^2}=T$, where $k$ ranges over all positive and negative integers, and
\[
T=A+2B\cos\omega P+2C\cos2\omega P+2D\cos3\omega P+\text{ etc.}
\]
\Needspace{15\baselineskip}
then
\[
\begin{gathered}
A=\int T\,\mathrm{d}\omega,\qquad B=\int T\cos\omega P\mathbin{.}\mathrm{d}\omega,\qquad
\\[7pt]\quad{}C=\int T\cos2\omega P\mathbin{.}\mathrm{d}\omega,\\[7pt]
D=\int T\cos3\omega P\mathbin{.}\mathrm{d}\omega,\quad\text{etc.}
\end{gathered}
\]
\Needspace{18\baselineskip}
all integrals being taken from $\omega=0$ to $\omega=1$. It is clear, however, that these integrals between these limits agree with the integrals
\[
\begin{gathered}\int e^{-\alpha\omega\omega}\,\mathrm{d}\omega,\quad
\int e^{-\alpha\omega\omega}\cos\omega P\mathbin{.}\mathrm{d}\omega,\quad
\\[7pt]\quad{}\int e^{-\alpha\omega\omega}\cos2\omega P\mathbin{.}\mathrm{d}\omega,\quad
\int e^{-\alpha\omega\omega}\cos3\omega P\mathbin{.}\mathrm{d}\omega,\text{ etc.}\end{gathered}
\]
\Needspace{20\baselineskip}
when these are taken from $\omega=-\infty$ to $\omega=+\infty$. Since, in general,
\[
\begin{gathered}
e^{-\alpha\omega\omega}\cos n\omega P\\[7pt]
=\tfrac12e^{-\alpha\omega\omega+in\omega P}+\tfrac12e^{-\alpha\omega\omega-in\omega P}
\\[7pt]\quad{}=\tfrac12e^{-\frac{nnPP}{4\alpha}}
\Bigl\{e^{-\alpha\Bigl(\omega-\frac{inP}{2\alpha}\Bigr)^2}
+e^{-\alpha\Bigl(\omega+\frac{inP}{2\alpha}\Bigr)^2}\Bigr\}
\end{gathered}
\]

\Needspace{8\baselineskip}
\SourceLeaf{446}
it follows easily that
\[
\int e^{-\alpha\omega\omega}\cos n\omega P\mathbin{.}\mathrm{d}\omega
=e^{-\frac{nn\pi\pi}{\alpha}}\surd\frac{\pi}{\alpha}
\]
\Needspace{12\baselineskip}
hence
\[
\begin{gathered}T=\surd\frac{\pi}{\alpha}\mathbin{.}
\Bigl\{1+2e^{-\frac{\pi\pi}{\alpha}}\cos\omega P
\\[7pt]\quad{}+2e^{-4\frac{\pi\pi}{\alpha}}\cos2\omega P
+2e^{-9\frac{\pi\pi}{\alpha}}\cos3\omega P+\text{ etc.}\Bigr\}\end{gathered}
\]
\Needspace{9\baselineskip}
In another form:
\[
\sum e^{-\alpha(k+\omega)^2}
=\surd\frac{\pi}{\alpha}\mathbin{.}e^{-\alpha\omega\omega}\mathbin{.}
\sum e^{-\frac{\pi\pi}{\alpha}\left(k+\frac{\alpha\omega i}{\pi}\right)^2}
\]
\Needspace{15\baselineskip}
More generally:
\[
\begin{gathered}
\sum e^{-\alpha(k+\omega)^2}\\[7pt]\quad{}\{\cos2(k+\omega)\alpha\psi-i\sin2(k+\omega)\alpha\psi\}\\[7pt]
=\surd\frac{\pi}{\alpha}\mathbin{.}
\sum e^{-\frac{\pi\pi}{\alpha}\Bigl(k-\frac{\alpha\psi}{\pi}\Bigr)^2}
\{\cos2k\omega\pi-i\sin2k\omega\pi\}
\end{gathered}
\]
\Needspace{17\baselineskip}
Or, setting $\alpha\alpha^{\prime}=\pi\pi$ and $-\alpha\psi=\omega^{\prime}\pi$,
\[
\begin{gathered}
\sum e^{-\alpha(k+\omega)^2}\\[7pt]\quad{}\{\cos(2k+2\omega)\omega^{\prime}\pi-i\sin(2k+2\omega)\omega^{\prime}\pi\}\\[7pt]
=\surd\frac{\pi}{\alpha}\mathbin{.}\sum e^{-\alpha^{\prime}(k+\omega^{\prime})^2}
\{\cos2k\omega\pi-i\sin2k\omega\pi\}
\end{gathered}
\]
\[
\begin{gathered}\sum e^{-\alpha(k+\omega-\frac14)^2}-\sum e^{-\alpha(k+\omega+\frac14)^2}
\\[7pt]\quad{}=4\surd\frac{\pi}{\alpha}\mathbin{.}
\Bigl\{e^{-\frac{\pi\pi}{\alpha}}\sin\omega P
-3e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P+\text{ etc.}\Bigr\}\end{gathered}
\]
\Needspace{9\baselineskip}
The theorem may also be stated as follows:
\[
\sum t e^{-\pi t^{4}kk-2\pi ttk\surd u-\frac12\pi u}
\]
is unchanged when $t$ is replaced by $\dfrac1t$ and $u$ by $-u$.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{en-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. II.}

\Needspace{25\baselineskip}
\TransscendentArticle{2}
Set
\[
\begin{gathered}P=1+\frac{x^n\mathbin{.}1-x^{2n+1}}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\mathbin{.}1-x^{2n+2}\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^{2n+3}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
+\text{ etc.}\end{gathered}
\]
\[
\begin{gathered}Q=\frac{x^n}{1+x^n}
+\frac{x^{2n}\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
+\text{ etc.}\end{gathered}
\]
\[
R=P-Q
\]

\Needspace{26\baselineskip}
\SourceLeaf{447}
First find this difference by subtracting the first, second, third terms, and so on, of the series $Q$ from the first, second, third terms of the series $P$; this gives
\[
\begin{gathered}R=\frac1{1+x^n}
\\[7pt]\quad{}+\frac{x^n\mathbin{.}1-x^n}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\mathbin{.}1-x^n\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^n\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
+\text{etc.}\end{gathered}
\]
We denote this series by $\varphi(x,n)$.

\Needspace{22\baselineskip}
Next find the difference $R$ by subtracting the first, second, third terms, and so on, of the series $Q$ from the second, third, fourth terms, and so on, of the series
$P$; this gives
\[
\begin{gathered}R=1-\frac{x^{2n+1}}{1+x^{n+1}}
\\[7pt]\quad{}-\frac{x^{3n+2}\mathbin{.}1-x^{n+1}}{1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}-\frac{x^{4n+3}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
-\text{ etc.}\end{gathered}
\]
\Needspace{7\baselineskip}
or, evidently,
\[
R=1-x^{2n+1}\mathbin{.}\varphi(x,n+1)
\]
\Needspace{7\baselineskip}
hence
\[
\varphi(x,n)=1-x^{2n+1}\mathbin{.}\varphi(x,n+1)
\]
\Needspace{9\baselineskip}
This conclusion is general as long as $n>1$; under this restriction we therefore have
\[
\varphi(x,n)=1-x^{2n+1}+x^{4n+4}-x^{6n+9}+x^{8n+16}-\text{ etc.}
\]
\Needspace{9\baselineskip}
For the case $n=0$, however, the last term of $Q$ must not be regarded as vanishing. If it is set $=T$, the first value of $R$ will be smaller than the second by
$T$, so
\[
T=1-x\varphi(x,1)-\varphi(x,0)
\]
\Needspace{9\baselineskip}
or
\[
\begin{gathered}\varphi(x,0)=1-x\varphi(x,1)-T\\[7pt]\quad{}=1-x+x^4-x^9+x^{16}-\ .\ .\ -T\end{gathered}
\]
\Needspace{8\baselineskip}
thus, since
\[
\varphi(x,0)=\tfrac12
\]
\Needspace{8\baselineskip}
and
\[
2T=\frac{1-x}{1+x}\mathbin{.}\frac{1-xx}{1+xx}\mathbin{.}\frac{1-x^3}{1+x^3}\mathbin{.}\frac{1-x^4}{1+x^4}\quad\text{etc.}
\]
\Needspace{10\baselineskip}
we obtain
\SourceLeaf{448}
\[
\begin{gathered}\frac{1-x}{1+x}\,.\,\frac{1-xx}{1+xx}\,.\,\frac{1-x^3}{1+x^3}\,.\,\frac{1-x^4}{1+x^4}\ \text{etc.}
\\[7pt]\quad{}=1-2x+2x^4-2x^9+2x^{16}-\text{etc.}\end{gathered}
\]
\Needspace{17\baselineskip}
here the first part is
\[
\begin{gathered}
=1-x\,.\,1-x^3\,.\,1-x^5\,.\,1-x^7\ \text{etc.}\quad
\\[7pt]\quad{}\frac{1-xx}{1+x}\,.\,\frac{1-x^4}{1+xx}\,.\,\frac{1-x^6}{1+x^3}\ \text{etc.}\\[7pt]
=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)(1-x^5)^2(1-x^6)\ \text{etc.}
\end{gathered}
\]
\Needspace{10\baselineskip}
If we also denote
\[
1-2x+2x^4-2x^9+2x^{16}\ \text{etc.}\quad\text{by }Fx
\]
then, evidently,
\[
Fx\,.\,F(-x)=(Fxx)^2
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{en-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. II.}

\Needspace{26\baselineskip}
\TransscendentArticle{3}
If, in the same way, one subtracts from the series
\[
\begin{gathered}\frac{1-x^{2n+2}}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^n\,.\,1-x^{2n+4}\,.\,1-x^{n+2}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^{2n+6}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{etc.}\end{gathered}
\]
\Needspace{12\baselineskip}
the series
\[
\begin{gathered}\frac{x^n\,.\,1-x^{n+2}}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{3n}\,.\,1-x^{n+2}\,.\,1-x^{n+4}\,.\,1-x^{n+6}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{etc.}\end{gathered}
\]
\Needspace{16\baselineskip}
one obtains, first,
\[
\begin{gathered}\frac{1-x^n}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^n\,.\,1-x^n\,.\,1-x^{n+2}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^n\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{etc.}=\psi(x,n)\end{gathered}
\]
\Needspace{15\baselineskip}
and second,
\[
\begin{gathered}
1+x^{n+1}+\frac{x^{2n+3}\,.\,1-x^{n+2}}{1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n+3}\,.\,x^{n+2}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+3}\,.\,1-x^{n+5}}+\text{etc.}\\[7pt]
=1+x^{n+1}+x^{2n+3}\psi(x,n+2)
\end{gathered}
\]
\Needspace{8\baselineskip}
Thus, except for the case \(n=0\), one has
\Needspace{8\baselineskip}
\[
\psi(x,n)=1+x^{n+1}+x^{2n+3}\psi(x,n+2)
\]
hence
\[
\psi(x,n)=1+x^{n+1}+x^{2n+3}+x^{3n+6}+x^{4n+10}+\text{etc.}
\]
\Needspace{10\baselineskip}
whereas, for the case \(n=0\), one has
\[
\begin{gathered}\psi(x,0)=1+x+x^3\psi(x,2)\\[7pt]\quad{}-\frac{1-x^2\,.\,1-x^4\,.\,1-x^6}{1-x\,.\,1-x^3\,.\,1-x^5}\ \text{etc.}\end{gathered}
\]
\Needspace{8\baselineskip}
\SourceLeaf{449}
hence
\[
\frac{1-x^2\,.\,1-x^4\,.\,1-x^6\ .\ .\ .}{1-x\,.\,1-x^3\,.\,1-x^5\ .\ .\ .}
=1+x+x^3+x^6+x^{10}+\text{etc.}
\]

\Needspace{24\baselineskip}
\TransscendentArticle{4}
We denote
\[
1-x\,.\,1-xx\,.\,1-x^3\ \text{etc.}\qquad\text{by }[x]
\]
then:
\[
\begin{gathered}
1+x+x^3+x^6+\text{etc.}
\\[7pt]\quad{}=\frac{1-xx\,.\,1-x^4\,.\,1-x^6\ .\ .\ .}{1-x\,.\,1-x^3\,.\,1-x^5\ .\ .\ .}\\[7pt]\quad{}=\frac{[xx]^2}{[x]}\\[7pt]
=1+x\,.\,1+xx\,.\,1+x^3\,.\,1+x^4\,.\,1+x^5\ .\ .\ .\\[7pt]\quad{}1-x^2\,.\,1-x^4\,.\,1-x^{16}\ .\ .\ .
\end{gathered}
\]
\[
\begin{gathered}1-2x+2x^4-2x^9+\text{etc.}
\\[7pt]\quad{}=\frac{1-x\,.\,1-xx\,.\,1-x^3\ .\ .\ .}{1+x\,.\,1+xx\,.\,1+x^3\ .\ .\ .}\\[7pt]\quad{}=\frac{[x]^2}{[xx]}\end{gathered}
\]
\[
\begin{gathered}
1+2x+2x^4+2x^9+\text{etc.}
\\[7pt]\quad{}=\frac{1+x\,.\,1-xx\,.\,1+x^3\ .\ .\ .}{1-x\,.\,1+xx\,.\,1-x^3\ .\ .\ .}\\[7pt]\quad{}=\frac{[xx]^5}{[x]^2[x^4]^2}\\[7pt]
=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)(1+x^5)^2\ .\ .\ .
\end{gathered}
\]
\[
[-x]=\frac{[xx]^3}{[x][x^4]}
\]
\[
\begin{gathered}
(1+xy)(1+x^3y)(1+x^5y)\ .\ .\ .
\\[7pt]\quad{}\Bigl(1+\frac{x}{y}\Bigr)\Bigl(1+\frac{x^3}{y}\Bigr)\Bigl(1+\frac{x^5}{y}\Bigr)\ .\ .\ .\\[7pt]
\qquad=\frac{1}{[xx]}\Bigl\{1+x\Bigl(y+\frac{1}{y}\Bigr)+x^4\Bigl(yy+\frac{1}{yy}\Bigr)+x^9\Bigl(y^3+\frac{1}{y^3}\Bigr)+\,.\Bigr\}
\end{gathered}
\]

\Needspace{13\baselineskip}
\[
\begin{gathered}\text{etc.}+x^{(\omega-1)^2}+x^{\omega\omega}+x^{(\omega+1)^2}+\text{etc.}
\\[7pt]\quad{}=[xx]\frac{\ .\ .\ .1+x^{2\omega+3}\,.\,1+x^{2\omega+1}\,.\,1+x^{2\omega-1}\,.\,1+x^{2\omega-3}\ .\ .\ .}{x^{-\omega\omega}\,.\,x^{2\omega-1}\,.\,x^{2\omega-3}\ .\ .\ .}\end{gathered}
\]

\Needspace{23\baselineskip}
\[
[x]^3=1-3x+5x^3-7x^6+9x^{10}-\text{etc.}
\]
follows easily from
\[
\begin{gathered}
\Bigl\{\Bigl(y-\frac{1}{y}\Bigr)x-\Bigl(y^3-\frac{1}{y^3}\Bigr)x^9+\Bigl(y^5-\frac{1}{y^5}\Bigr)x^{25}-\,.\,.\Bigr\}
\\[7pt]\quad{}\Bigl\{\Bigl(y+\frac{1}{y}\Bigr)x+\Bigl(y^3+\frac{1}{y^3}\Bigr)x^9+\Bigl(y^5+\frac{1}{y^5}\Bigr)x^{25}+\,.\,.\Bigr\}\\[7pt]
\qquad=\Bigl\{1-2x^8+2x^{32}-\,.\,.\Bigr\}
\\[7pt]\quad{}\Bigl\{\Bigl(yy-\frac{1}{yy}\Bigr)xx-\Bigl(y^6-\frac{1}{y^6}\Bigr)x^{18}+\text{etc.}\Bigr\}
\end{gathered}
\]
if one sets \(y=1+\omega\) and forms the equations of condition from this.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{en-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. II.}

\Needspace{20\baselineskip}
\SourceLeaf{450}
\TransscendentArticle{5}
The following theorem is one of the principal theorems of this theory.
If one denotes
\[
\begin{gathered}\{e^{-\frac{P\alpha}{24}}-e^{-\frac{25P\alpha}{24}}
-e^{-\frac{49P\alpha}{24}}\\[7pt]\quad{}+e^{-\frac{121P\alpha}{24}}
+e^{-\frac{169P\alpha}{24}}+\mathinner{..}\}\mathbin{.}{}^{4}\!\surd\alpha
\quad\text{by }\varphi\alpha\end{gathered}
\]
then
\[
\varphi\alpha=\varphi\frac{1}{\alpha}
\]
\Needspace{8\baselineskip}
This function reaches its maximum for $\alpha=1$, where its value
\[
=0{,}7682255=\frac{1}{{}^{4}\!\surd2\mathbin{.}\surd1{,}19814\mathinner{..}}
={}^{4}\!\surd\tfrac12\mathbin{.}\surd\frac{\varpi}{\pi}
\]
furthermore,

\Needspace{8\baselineskip}
\[
(\varphi 2\lambda)^{24}=4(\varphi\lambda)^8(\varphi 4\lambda)^8
\{(\varphi\lambda)^8+(\varphi 4\lambda)^8\}
\]

\Needspace{8\baselineskip}
\[
\varphi\alpha=e^{-\frac{\alpha}{24}P}{}^{4}\!\surd\alpha\mathbin{.}
(1-e^{-aP})(1-e^{-2\alpha P})(1-e^{-3\alpha P})\ .\ .\ .
\]
or

\Needspace{10\baselineskip}
\[
[x]=\frac{\varphi\frac{-\log x}{P}\mathbin{.}{}^{24}\!\surd\frac1x}
{{}^{4}\!\surd\frac{-\log x}{P}}
\]
\Needspace{13\baselineskip}
Let
\[
\begin{gathered}(1+xy)(1+x^3y)(1+x^5y)\ .\ .\ .
\\[7pt]\quad{}(1+\tfrac{x}{y})(1+\tfrac{x^3}{y})(1+\tfrac{x^5}{y})\ .\ .\ .=F(x,y)\end{gathered}
\]
then

\Needspace{13\baselineskip}
\[
\begin{gathered}F\bigl[e^{-\frac12\alpha P},\quad e^{P\omega\surd\alpha}\bigr]
\mathbin{.}e^{-\frac{P}{24\alpha}}
\\[7pt]\quad{}=F\bigl[e^{-\frac12\frac{P}{\alpha}},\quad
e^{iP\omega\surd\frac1\alpha}\bigr]
\mathbin{.}e^{-\frac{P\alpha}{24}}\mathbin{.}e^{\frac12P\omega\omega},\end{gathered}
\]

\Needspace{20\baselineskip}
\TransscendentArticle{6}
The division into seven parts leads to the following equation
\[
\begin{gathered}
b=\Bigl[\frac{1-2x+2x^4-\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2\\[7pt]
A=\Bigl[\frac{1+2x^7+2x^{28}+\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2\\[7pt]
B=\Bigl[\frac{1-2x^7+2x^{28}+\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2
\end{gathered}
\]

\Needspace{18\baselineskip}
\SourceLeaf{451}
\[
\begin{gathered}
A^8-\tfrac47A^6+\frac{16-32bb}{49}A^5-\frac{30}{343}A^4
\\[7pt]\quad{}+\frac{32-64bb}{2401}A^3
\\[7pt]\quad{}-\frac{20+768bb-768b^4}{16807}A^2\\[7pt]
+\frac{48-2144bb+6144b^4-4096\mathbin{.}b^6}{823543}A
-\frac1{823543}=0
\end{gathered}
\]

\Needspace{18\baselineskip}
\[
\begin{gathered}
B^8-\tfrac47bbB^6+\frac{16b^3-32b}{49}B^5-\frac{30b^4}{343}B^4
\\[7pt]\quad{}+\frac{32b^5-64b^3}{2401}B^3
\\[7pt]\quad{}-\frac{20b^6+768b^4-768b^2}{16807}B^2\\[7pt]
+\frac{48b^7-2144b^5+6144b^3-4096b}{823543}B
-\frac1{823543}=0
\end{gathered}
\]
\Needspace{8\baselineskip}
If, in the first equation, one replaces $bb$ by $1-bb$ and $A$ by $-A$, the equation is unchanged.

\Needspace{20\baselineskip}
\TransscendentArticle{7}
For the division into three parts, one has
\[
\begin{array}{ccc}
a&b&\dfrac ba=t\\[5pt]
A&B&\dfrac BA=T
\end{array}
\]
\[
\begin{gathered}T^4+(12t-16t^3)T^3+6ttT^3\\[7pt]\quad{}-(16t-12t^3)T+t^4=0\end{gathered}
\]
or
\[
(T-t)^4=16(t-t^3)(T-T^3)
\]
\[
\frac Aa=\frac{3t-t^3+T(1-3tt)}{3[T(1-tt)+t(1-TT)]}
\]
\Needspace{13\baselineskip}
If one sets $T=\operatorname{tang}N$ and $t=\operatorname{tang}n$, then
\[
\begin{gathered}
3\sin(2N-2n)^2=4\sin(N+3n)\mathbin{.}\sin(3N+n)\\[7pt]
\sin(N-n)^4=\sin4n\mathbin{.}\sin4N
\end{gathered}
\]

\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{A\cos n}{a\cos N}=\frac{B\sin n}{b\sin N}
\\[7pt]\quad{}=\frac{2\sin(N+3n)}{3\sin(2N-2n)}
=\frac{\sin(2N-2n)}{2\sin(3N+n)}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{en-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. II.}

\Needspace{20\baselineskip}
\TransscendentArticle{8}
The following will serve to prove the beautiful theorems of reciprocity:
I.\quad The product of all
\[
1-\frac{\eta}{ak+N}
\]
is the product of all
\SourceLeaf{452}
\[
\frac{1-\dfrac{\eta-N}{ak}}{1+\dfrac{N}{ak}}
\]
\noindent thus
\[
\begin{gathered}=\frac{\sin\dfrac{N-\eta}{a}\pi}{\sin\dfrac{N}{a}\pi}\\[9pt]=e^{-\frac{\eta\pi i}{a}}\mathbin{.}
 \frac{1-e^{-\frac{2(N-\eta)}{a}\pi i}}{1-e^{-\frac{2N}{a}\pi i}}\\[9pt]=e^{\frac{\eta\pi i}{a}}\mathbin{.}
 \frac{1-e^{\frac{2(N-\eta)}{a}\pi i}}{1-e^{\frac{2N}{a}\pi i}}\end{gathered}
\]

\Needspace{19\baselineskip}
II. If, however, only odd numbers are to be substituted for $k$, that product is
\[
\begin{gathered}=\frac{\cos\dfrac{N-\eta}{a}\dfrac{\pi}{2}}{\cos\dfrac{N}{a}\dfrac{\pi}{2}}\\[9pt]=e^{-\frac{\eta\pi i}{2a}}\mathbin{.}
 \frac{1+e^{-\frac{N-\eta}{a}\pi i}}{1+e^{-\frac{N}{a}\pi i}}\\[9pt]=e^{\frac{\eta\pi i}{2a}}\mathbin{.}
 \frac{1+e^{\frac{N-\eta}{a}\pi i}}{1+e^{\frac{N}{a}\pi i}}\end{gathered}
\]
\Needspace{18\baselineskip}
If one therefore sets $N=k^{\prime}\alpha^{\prime}$ and
\[
e^{-\frac{\alpha^{\prime}\pi i}{a}}=x\quad\text{and}\quad
e^{\frac{\eta\pi i}{a}}=y
\]
then the value of that product is
\[
=y^{-\frac12}\mathbin{.}\frac{1+x^k y}{1+x^k}
=y^{\frac12}\mathbin{.}\frac{1+x^{-k}\mathbin{.}\dfrac1y}{1+x^{-k}}
\]
\Needspace{8\baselineskip}
Consequently, the product of all values, with $k^{\prime}$ taking all odd numbers, is
\[
=(x,y)\frac{[x]^2[x^4]^2}{[xx]^4}
\]
\Needspace{15\baselineskip}
Let $m,n$ be two arbitrary positive real quantities, and let $\lambda$ be real or imaginary. Set
\[
e^{-\frac mn\pi}=x,\qquad e^{\frac\lambda n\pi}=y
\]
\Needspace{13\baselineskip}
Then, according to the above, the product of all
\[
1-\frac{\lambda}{km+k^{\prime}ni}
\]
with $k$ and $k^{\prime}$ taking all odd integer values, is

\SourceLeaf{453}
\[
=(x,y)\frac{[x]^2[x^4]^2}{[xx]^4}
\]
\Needspace{9\baselineskip}
\noindent But evidently the above product is also the product of all
\[
1-\frac{\lambda i}{kmi+k^{\prime}n}
\]
\Needspace{12\baselineskip}
Thus, if one sets
\[
e^{-\frac nm\pi}=x^{\prime},\qquad e^{\frac\lambda m\pi i}=y^{\prime}
\]
that product is
\[
=(x^{\prime},y^{\prime})\frac{[x^{\prime}]^2[x^{\prime4}]^2}{[x^{\prime}x^{\prime}]^4}
\]
\Needspace{19\baselineskip}
Consequently, these two expressions are equal, or
\[
\begin{gathered}\frac{1+xy\mathbin{.}1+\dfrac xy\mathbin{.}1+x^3y\mathbin{.}1+\dfrac{x^3}y\mathinner{.\,.\,.}}
 {1+x\mathbin{.}1+x\mathbin{.}1+x^3\mathbin{.}1+x^3\mathinner{.\,.\,.}}\\[9pt]=
\frac{1+x^{\prime}y^{\prime}\mathbin{.}1+\dfrac{x^{\prime}}{y^{\prime}}\mathbin{.}1+x^{\prime3}y^{\prime}\mathbin{.}1+\dfrac{x^{\prime3}}{y^{\prime}}\mathinner{.\,.\,.}}
 {1+x^{\prime}\mathbin{.}1+x^{\prime}\mathbin{.}1+x^{\prime3}\mathbin{.}1+x^{\prime3}\mathinner{.\,.\,.}}\end{gathered}
\]
These conclusions require improvement (all, directly, still a constant part in the denominator).

\Needspace{19\baselineskip}
\TransscendentArticle{9}
\[
\begin{gathered}
\frac{x+4x^4+9x^9+16x^{16}+\mathinner{.\,.}}{1+2x+2x^4+2x^9+\mathinner{.\,.}}
\\[9pt]=\frac{x}{1-xx}-\frac{2xx}{1-x^4}+\frac{3x^3}{1-x^6}-\mathinner{.\,.\,.}
\qquad \mathrm{I}\\[9pt]=\frac{x}{(1+x)^2}+\frac{x^3}{(1+x^3)^2}+\frac{x^5}{(1+x^5)^2}+\mathinner{.\,.\,.}
\qquad \mathrm{II}
\end{gathered}
\]
thus
\[
\begin{gathered}\tfrac12\log(1+2x+2x^4+2x^9+\mathinner{.\,.})\\[9pt]=\frac{x}{1+x}+\frac{x^3}{3(1+x^3)}+\frac{x^5}{5(1+x^5)}+\mathinner{.\,.\,.}\end{gathered}
\]
\Needspace{20\baselineskip}
I. From differentiating the logarithm of the expression in product form.

If I is expanded into
\[
\begin{array}{rrrrl}
x&+x^3&+x^5&+x^7&+\mathinner{.\,.\,.}\\
-2xx&-2x^6&-2x^{10}&-2x^{14}&-\mathinner{.\,.\,.}\\
+3x^3&+3x^9&+3x^{15}&+3x^{21}&+\mathinner{.\,.\,.}\\
-4x^4&-4x^{12}&-4x^{20}&-4x^{28}&-\mathinner{.\,.\,.}\\
\multicolumn{5}{c}{.\quad .\quad .\quad .\quad .\quad .}
\end{array}
\]
and each vertical series is summed separately, II results.

\Needspace{13\baselineskip}
\SourceLeaf{454}
\[
\begin{gathered}(1+2x+2x^4+2x^9+\mathinner{.\,.})^4\\[7pt]=1+\frac{8x}{1-x}+\frac{16xx}{1+xx}+\frac{24x^3}{1-x^3}+\frac{32x^4}{1+x^4}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1-2x+2x^4-2x^9+\mathinner{.\,.})^4\\[7pt]=1-\frac{8x}{1+x}+\frac{16xx}{1+xx}-\frac{24x^3}{1+x^3}+\frac{32x^4}{1+x^4}-\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathinner{.\,.})^4\\[7pt]=\frac{16x}{1-xx}+\frac{48x^3}{1-x^6}+\frac{80x^5}{1-x^{10}}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1+2x+2x^4+2x^9+\mathinner{.\,.})^4\\[7pt]=1+\frac{8x}{(1-x)^2}+\frac{8xx}{(1+xx)^2}+\frac{8x^3}{(1-x^3)^2}+\frac{8x^4}{(1+x^4)^2}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1-2x+2x^4-2x^9+\mathinner{.\,.})^4\\[7pt]=1-\frac{8x}{(1+x)^2}+\frac{8xx}{(1+xx)^2}-\frac{8x^3}{(1+x^3)^2}+\frac{8x^4}{(1+x^4)^2}-\mathinner{.\,.}\end{gathered}
\]
\[
\begin{gathered}(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathinner{.\,.})^4\\[7pt]=\frac{16(1+xx)x}{(1-xx)^2}+\frac{16(1+x^6)x^3}{(1-x^6)^2}+\frac{16(1+x^{10})x^5}{(1-x^{10})^2}+\mathinner{.\,.\,.}\end{gathered}
\]
\Needspace{27\baselineskip}
The series
\[
\begin{aligned}
p&=1+2x+2x^4+\mathrm{etc.},&\quad\frac1{pp}&=t\\
q&=1-2x+2x^4-\mathrm{etc.},&\quad\frac1{qq}&=u
\end{aligned}
\]
are most simply expressed by differential equations as follows
\[
\begin{array}{lll}
\dfrac{x\,\mathrm{d}t}{\mathrm{d}x}=t^{\prime},&
\dfrac{x\,\mathrm{d}t^{\prime}}{\mathrm{d}x}=t^{\prime\prime},&
\dfrac{x\,\mathrm{d}t^{\prime\prime}}{\mathrm{d}x}=t^{\prime\prime\prime}\\[9pt]
\dfrac{x\,\mathrm{d}u}{\mathrm{d}x}=u^{\prime},&
\dfrac{x\,\mathrm{d}u^{\prime}}{\mathrm{d}x}=u^{\prime\prime},&
\dfrac{x\,\mathrm{d}u^{\prime\prime}}{\mathrm{d}x}=u^{\prime\prime\prime}
\end{array}
\]
\[
\frac ut-\frac tu=2(tu^{\prime}-ut^{\prime})=-4u^3t^{\prime\prime}=+4t^3u^{\prime\prime}
\]
\[
\frac{t^{\prime\prime\prime}}{t^{\prime\prime}}+3\frac{t^{\prime}}t
=\surd\bigl(\frac1{t^4}+16\frac{t^{\prime\prime}}t\bigr)
\]
\par\nobreak\medskip\centerline{\rule{.28\textwidth}{.3pt}}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\selectlanguage{english}\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}\pdfbookmark[0]{Concerning the Theory of the New Transcendental Functions III}{en-transscendentes-iii}\hypertarget{en-transscendentes-iii}{}\zlabel{en-transscendentes-iii}\SourceLeaf{455}
\begin{center}
[III.]\par
\textbf{[CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS.]}\par
\rule{13mm}{0.3pt}
\end{center}
\Needspace{22\baselineskip}
We arrange the theorems concerning those series and infinite products which belong to the theory of arithmetic–geometric means as follows:
\[
\begin{array}{r@{\qquad}l}
1.&1-x\mathbin{.}1-xx\mathbin{.}1-x^3\mathbin{.}1-x^4\mathinner{.\,.\,.}=[x]\\[7pt]
2.&1+x\mathbin{.}1+xx\mathbin{.}1+x^3\mathbin{.}1+x^4\mathinner{.\,.\,.}=\dfrac{[xx]}{[x]}\\[11pt]
3.&1-x\mathbin{.}1-x^3\mathbin{.}1-x^5\mathbin{.}1-x^7\mathinner{.\,.\,.}=\dfrac{[x]}{[xx]}\\[11pt]
4.&1+x\mathbin{.}1+x^3\mathbin{.}1+x^5\mathbin{.}1+x^7\mathinner{.\,.\,.}=\dfrac{[xx]^2}{[x][x^4]}\\[7pt]
5.&[-x]=\dfrac{[xx]^3}{[x][x^4]}
\end{array}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}6.\quad1+xy\mathbin{.}1+x^3y\mathbin{.}1+x^5y\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xy^{-1}\mathbin{.}1+x^3y^{-1}\mathbin{.}1+x^5y^{-1}\mathinner{.\,.\,.}\end{gathered}
\]
is expanded into the series
\[
\begin{gathered}Fx\mathbin{.}\{1+(y+y^{-1})x+(y^2+y^{-2})x^4\\[8pt]\quad{}+(y^3+y^{-3})x^9+\mathinner{.\,.\,.}\}\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}7.\quad\text{thus}\quad
Fx=\frac{(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}}
{1-2x+2x^4-2x^9+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{[x]^2}{[xx]^2}\mathbin{.}
\frac{1}{1-2x+2x^4-2x^9+\mathinner{.\,.\,.}}\end{gathered}
\]

\Needspace{14\baselineskip}
\SourceLeaf{456}
\[
\begin{gathered}8.\quad Fx=
\frac{1+xx\mathbin{.}1+x^6\mathbin{.}1+x^{10}\mathinner{.\,.\,.}}
{1-2x^4+2x^{16}-2x^{36}+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{[x^4]^2}{[xx][x^8]}\mathbin{.}
\frac{1}{1-2x^4+2x^{16}-\mathinner{.\,.\,.}}\end{gathered}
\]

\Needspace{8\baselineskip}
\[
\begin{gathered}9.\quad [xx]Fx=[x^8]Fx^4=[x^{32}]Fx^{16}\\[8pt]\quad{}=[x^{128}]Fx^{64}=\mathrm{etc.}=1\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}10.\quad1-2x+2x^4-\mathinner{.\,.}
=\frac{[x]^2}{[xx]}
\\[8pt]\quad{}=\frac{1-x\mathbin{.}1-xx\mathbin{.}1-x^3\mathinner{.\,.}}
{1+x\mathbin{.}1+xx\mathbin{.}1+x^3\mathinner{.\,.}}\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}11.\quad1+2x+2x^4+\mathinner{.\,.}
=\frac{[xx]^5}{[x]^2[x^4]^2}
\\[8pt]\quad{}=\frac{1+x\mathbin{.}1-xx\mathbin{.}1+x^3\mathbin{.}1-x^4\mathinner{.\,.}}
{1-x\mathbin{.}1+xx\mathbin{.}1-x^3\mathbin{.}1+x^4\mathinner{.\,.}}\end{gathered}
\]
\Needspace{20\baselineskip}
Other proofs of these theorems.

If, in 6, one replaces $y$ by $xy$, then
\[
\begin{gathered}
1+\frac{1}{yy}\mathbin{.}1+xxyy\mathbin{.}1+x^4yy\mathbin{.}1+x^6yy\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xxy^{-2}\mathbin{.}1+x^4y^{-2}\mathbin{.}1+x^6y^{-2}\mathinner{.\,.}\\[8pt]
\qquad=\frac{1}{[xx]}\{(1+y^{-2})+(y^2+y^{-4})xx+(y^4+y^{-6})x^6+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{16\baselineskip}
or
\[
\begin{gathered}
12.\quad{}y+\frac{1}{y}\mathbin{.}1+xxyy\mathbin{.}1+x^4yy\mathbin{.}1+x^6yy\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xxy^{-2}\mathbin{.}1+x^4y^{-2}\mathbin{.}1+x^6y^{-2}\mathinner{.\,.}\\[8pt]
\qquad=\frac{1}{[xx]x^{\frac14}}\{(y+y^{-1})x^{\frac14}+(y^3+y^{-3})x^{\frac94}+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{8\baselineskip}
Another proof
\[
13.\quad x^{\frac14}\frac{[x^4]^2}{[xx]}=x^{\frac14}+x^{\frac94}+\mathinner{.\,.\,.}
\]
\Needspace{10\baselineskip}
or
\[
\begin{gathered}14.\quad\frac{[xx]^2}{[x]}=1+x+x^3+x^6+x^{10}+\mathinner{.\,.}
\\[8pt]\quad{}=\frac{1-xx\mathbin{.}1-x^4\mathinner{.\,.}}{1-x\mathbin{.}1-x^3\mathinner{.\,.}}\end{gathered}
\]
\Needspace{32\baselineskip}
Another proof.
\[
\begin{gathered}15.\quad(1-2x+2x^4-\mathinner{.\,.})\quad(1+2x+2x^4+\mathinner{.\,.})
\\[8pt]=(1-2xx+2x^8-\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}16.\quad(1-2x+2x^4-\mathinner{.\,.})^2+(1+2x+2x^4+\mathinner{.\,.})
\\[8pt]=2(1+2xx+2x^8+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}17.\quad(1+2x+2x^4+\mathinner{.\,.})^2(x^{\frac14}+x^{\frac94}+\mathinner{.\,.})
\\[8pt]=(x^{\frac18}+x^{\frac98}+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}18.\quad(1+2x+2x^4+\mathinner{.\,.})^2+(2x^{\frac14}+2x^{\frac94}+\mathinner{.\,.})^2
\\[8pt]=(1+2x^{\frac12}+2x^2+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}19.\quad(1+2x+2x^4+\mathinner{.\,.})^4
\\[8pt]=(1-2x+2x^4-\mathinner{.\,.})^4+(2x^{\frac14}+2x^{\frac14}+\mathinner{.\,.})^4\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}

\Needspace{27\baselineskip}
\SourceLeaf{457}
Application to arithmetic–geometric means.
\[
\begin{gathered}
20.\quad a=h(1+2x+2x^4+\mathinner{.\,.})^2\\[6pt]b=h(1-2x+2x^4-\mathinner{.\,.})^2\\[7pt]
a^{\prime}=h(1+2xx+2x^8+\mathinner{.\,.})^2\\[6pt]b^{\prime}=h(1-2xx+2x^8-\mathinner{.\,.})^2\\[7pt]
a^{\prime\prime}=h(1+2x^4+2x^{16}+\mathinner{.\,.})^2\\[6pt]b^{\prime\prime}=h(1-2x^4+2x^{16}-\mathinner{.\,.})^2\\[7pt]
a^{\prime\prime\prime}=h(1+2x^8+2x^{32}+\mathinner{.\,.})^2\\[6pt]b^{\prime\prime\prime}=h(1-2x^8+2x^{32}-\mathinner{.\,.})^2\\[5pt]
\qquad\mathrm{etc.}\qquad\mathrm{etc.}
\end{gathered}
\]

\Needspace{36\baselineskip}
\[
\begin{gathered}
c=\surd(aa-bb)\\[8pt]
c^{\prime}=\surd(a^{\prime}a^{\prime}-b^{\prime}b^{\prime})\\[7pt]=\tfrac12(a-b)=\dfrac{cc}{4a^{\prime}}=\dfrac{cc}{4a^{\prime}},
\\[7pt]\surd\dfrac{c^{\prime}}{4h}=\dfrac{c}{4}\dfrac{1}{\surd a^{\prime}h}\\[12pt]
c^{\prime\prime}=\surd(a^{\prime\prime}a^{\prime\prime}-b^{\prime\prime}b^{\prime\prime})\\[7pt]=\tfrac12(a^{\prime}-b^{\prime})=\dfrac{c^{\prime}c^{\prime}}{4a^{\prime\prime}}=\dfrac{c^4}{64a^{\prime}a^{\prime}a^{\prime\prime}},
\\[7pt]{}^{4}\!\surd\dfrac{c^{\prime\prime}}{4h}=\dfrac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}h^{\frac14}}\\[12pt]
c^{\prime\prime\prime}=\surd(a^{\prime\prime\prime}a^{\prime\prime\prime}-b^{\prime\prime\prime}b^{\prime\prime\prime})\\[7pt]=\tfrac12(a^{\prime\prime}-b^{\prime\prime})=\dfrac{c^{\prime\prime}c^{\prime\prime}}{4a^{\prime\prime\prime}}=\dfrac{c^8}{2^{14}{a^{\prime}}^4{a^{\prime\prime}}^2a^{\prime\prime\prime}},
\\[7pt]{}^{8}\!\surd\dfrac{c^{\prime\prime\prime}}{4h}=\dfrac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}{a^{\prime\prime\prime}}^{\frac18}h^{\frac18}}\\[7pt]
\qquad\mathrm{etc.}\\[7pt]\mathrm{etc.}
\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}21.\quad x^{\frac12}=\frac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}{a^{\prime\prime\prime}}^{\frac18}\mathinner{.\,.}}
\\[8pt]\quad{}=\frac{c}{4a^{\prime}}\Bigl[\frac{a^{\prime}}{a^{\prime\prime}}\Bigr]^{\frac12}
\Bigl[\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}\Bigr]^{\frac14}
\Bigl[\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}\Bigr]^{\frac18}\ \mathrm{etc.}\end{gathered}
\]

\Needspace{8\baselineskip}
\[
22.\quad x=\frac{a-b}{8a^{\prime\prime}}\left[\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}\right]^{\frac12}
\left[\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}\right]^{\frac14}\ \mathrm{etc.}
\]
\Needspace{14\baselineskip}
If, in 6, one replaces $x$ by $x^3$ and $y$ by $-x$, then
\[
\begin{gathered}
1-x^4\mathbin{.}1-x^{10}\mathbin{.}1-x^{16}\mathinner{.\,.\,.}
\\[8pt]\quad{}1-x^2\mathbin{.}1-x^8\mathbin{.}1-x^{14}\mathinner{.\,.\,.}\\[8pt]
\qquad=\frac{1}{[x^6]}\{1-xx-x^4+x^{10}+x^{14}-x^{24}-x^{30}+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{7\baselineskip}
or
\[
23.\quad[x]=1-x-xx+x^5+x^7-x^{12}-x^{15}+\mathrm{etc.}
\]
\Needspace{18\baselineskip}
Another proof.

In 6, replace $x$ by $x^3$ and $y$ by $+x$; then

\SourceLeaf{458}
\[
\begin{gathered}
24.\quad 1+x+xx+x^{5}+x^{7}+x^{12}+x^{15}+\mathrm{etc.}
 \\[8pt]\quad{}= [x^{3}]\mathbin{.}1+x\mathbin{.}1+xx\mathbin{.}1+x^{4}\mathbin{.}1+x^{5}\mathinner{.\,.}\\[8pt]
 \\[8pt]\quad{}=\frac{[xx][x^{3}]^{2}}{[x][x^{6}]}
\end{gathered}
\]
\Needspace{14\baselineskip}
In 6, replace $x$ by $x^{3}$ and $y$ by $xxy$; then
\[
\begin{gathered}
1+\frac{x}{y}+x^{5}y+\frac{x^{8}}{yy}+x^{16}yy+\mathrm{etc.}\\[8pt]
\qquad=1+\frac{x}{y}\mathbin{.}1+\frac{x^{7}}{y}\mathbin{.}1+\frac{x^{13}}{y}\mathinner{.\,.\,.}
  \\[8pt]\quad{}1+x^{5}y\mathbin{.}1+x^{11}y\mathbin{.}1+x^{17}y\mathinner{.\,.\,.}[x^{6}]
\end{gathered}
\]
\Needspace{14\baselineskip}
or, replacing $x$ by $x^{3}$
\[
\begin{gathered}
x+\frac{x^{4}}{y}+x^{16}y+\frac{x^{25}}{yy}+x^{49}yy+\mathrm{etc.}\\[8pt]
\qquad=x\mathbin{.}1+\frac{x^{3}}{y}\mathbin{.}1+\frac{x^{21}}{y}\mathbin{.}1+\frac{x^{39}}{y}\mathinner{.\,.\,.}
  \\[8pt]\quad{}1+x^{15}y\mathbin{.}1+x^{33}y\mathbin{.}1+x^{51}y\mathinner{.\,.\,.}[x^{18}]
\end{gathered}
\]
\Needspace{16\baselineskip}
thus
\[
\begin{gathered}
25.\quad x+x^{4}+x^{16}+x^{25}+x^{49}+\mathinner{.\,.}\\[8pt]
 =x\mathbin{.}1+x^{3}\mathbin{.}1+x^{15}\mathbin{.}1+x^{21}\\[8pt]\quad{}\mathbin{.}1+x^{33}\mathbin{.}1+x^{39}\mathinner{.\,.\,.}[x^{18}]
 \\[8pt]\quad{}=x\frac{[x^{6}]^{2}[x^{9}][x^{36}]}{[x^{3}][x^{12}][x^{18}]}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
26.\quad x-x^{4}-x^{16}+x^{25}+x^{49}-\mathrm{etc.}
 \\[8pt]\quad{}=x\mathbin{.}1-x^{3}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{33}\mathinner{.\,.}[x^{18}]\\[8pt]
 \\[8pt]\quad{}=x\frac{[x^{3}][x^{18}]^{2}}{[x^{6}][x^{9}]}
\end{gathered}
\]
\Needspace{28\baselineskip}
Now, since
\[
\begin{gathered}\frac{x\mathbin{.}1-x^{3}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{33}\mathinner{.\,.\,.}[x^{18}]}
     {x\mathbin{.}1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathinner{.\,.\,.}}
 \\[8pt]\quad{}=\frac{[x^{18}]^{2}}{[x^{9}]}
\\[8pt]\quad{} =1+x^{9}+x^{27}+x^{54}+\mathinner{.\,.}\end{gathered}
\]
it follows that
\[
\begin{gathered}
27.\quad x-x^{4}-x^{16}+x^{25}+x^{29}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac98}+x^{\frac{81}{8}}+x^{\frac{225}{8}}+x^{\frac{441}{8}}+\mathrm{etc.}\}
\end{gathered}
\]
\Needspace{27\baselineskip}
Furthermore, it follows from 24, if one replaces $x$ by $x^{3}$, since
\[
\begin{gathered}\frac{1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.\,.}}
     {1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}}
 \\[8pt]\quad{}=\frac{[x^{6}][x^{9}]^{2}}{[x^{3}][x^{18}]}
\\[8pt]\quad{} =1+x^{3}+x^{6}+x^{15}+x^{21}+\mathinner{.\,.}\end{gathered}
\]
\[
\begin{gathered}28.\quad 1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.}
\\[8pt]\quad{} =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}+x^{\frac{25}{8}}+x^{\frac{49}{8}}+\mathrm{etc.}\}\end{gathered}
\]
\Needspace{16\baselineskip}
thus, by combining 27 and 28
\SourceLeaf{459}
\[
\begin{gathered}
29.\quad 1-2x+2x^{4}-2x^{9}+2x^{16}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-2x^{\frac98}+x^{\frac{25}{8}}+x^{\frac{49}{8}}-2x^{\frac{81}{8}}-\mathrm{etc.}\}
\end{gathered}
\]
\Needspace{24\baselineskip}
Furthermore, it follows from 23 that
\[
x^{\frac18}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{121}{8}}+\mathinner{.\,.}
 =x^{\frac18}[x^{3}]
\]
thus
\[
\begin{gathered}
30.\quad 1-2x^{3}+2x^{12}-2x^{27}+2x^{48}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{121}{8}}+x^{\frac{169}{8}}-\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{20\baselineskip}
Adding 29 and 30 gives
\[
\begin{gathered}
31.\quad \{1-2x+2x^{4}-2x^{9}+\mathinner{.\,.}\}\\[8pt]\quad{}+\{1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.}\}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{2}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-x^{\frac98}-x^{\frac{81}{8}}+x^{\frac{121}{8}}+x^{\frac{169}{8}}-\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{20\baselineskip}
Adding 28 and 30 gives
\[
\begin{gathered}
32.\quad \{1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.}\}\\[8pt]\quad{}+\{1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.}\}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{2}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}+x^{\frac{121}{8}}+x^{\frac{169}{8}}+x^{\frac{529}{8}}+\mathinner{.\,.}\}
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}

\Needspace{17\baselineskip}
If, in 6, one replaces $x$ by $x^{6}$ and $y$ by $xy$, then
\[
\begin{gathered}
1+x^{7}y\mathbin{.}1+x^{19}y\mathbin{.}1+x^{31}y\mathinner{.\,.\,.}\\[8pt]\quad{}1+\frac{x^{5}}{y}\mathbin{.}1+\frac{x^{17}}{y}\mathinner{.\,.\,.}[x^{12}]\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{x^{5}}{y}+x^{7}y+\frac{x^{22}}{yy}+x^{26}yy+\mathinner{.\,.}
\end{gathered}
\]
Thus one has the factorizations

\Needspace{15\baselineskip}
\[
\begin{gathered}
33.\quad (1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.})\\[8pt]\quad{}+(1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.})\\[8pt]
 =2[x^{36}]\mathbin{.}1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1+x^{15}\mathbin{.}1+x^{21}\mathbin{.}1+x^{51}\mathbin{.}1+x^{57}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
34.\quad (1-2x+2x^{4}-2x^{9}+\mathinner{.\,.})\\[8pt]\quad{}+(1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.})\\[8pt]
 =2[x^{12}]\mathbin{.}1-x\mathbin{.}1-x^{3}\mathbin{.}1-x^{5}\mathbin{.}1-x^{7}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1+x^{5}\mathbin{.}1+x^{7}\mathbin{.}1+x^{17}\mathbin{.}1+x^{19}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
35.\quad (1+2x^{3}+2x^{12}+2x^{27}+\mathinner{.\,.})\\[8pt]\quad{}+(1+2x^{9}+2x^{36}+2x^{81}+\mathinner{.\,.})\\[8pt]
 =2[x^{36}]\mathbin{.}1+x^{3}\mathbin{.}1+x^{9}\mathbin{.}1+x^{15}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{51}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
36.\quad (1+2x+2x^{4}+2x^{9}+\mathinner{.\,.})\\[8pt]\quad{}+(1+2x^{3}+2x^{12}+2x^{27}+\mathinner{.\,.})\\[8pt]
 =2[x^{12}]\mathbin{.}1+x\mathbin{.}1+x^{3}\mathbin{.}1+x^{5}\mathbin{.}1+x^{7}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1-x^{5}\mathbin{.}1-x^{7}\mathbin{.}1-x^{17}\mathbin{.}1-x^{19}\mathinner{.\,.\,.}
\end{gathered}
\]

\SourceLeaf{460}

This also gives the factors of the last part in 31.

\Needspace{17\baselineskip}
From the subtraction of 28 and 30
\[
\begin{gathered}
37.\quad (1-2x^9+2x^{36}-2x^{81}+ .\,.)\\[8pt]\quad{}-(1-2x^3+2x^{12}- .\,.)\\[8pt]
\qquad=2\,.\,1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,
\\[8pt]\quad{}\frac{1}{x^{\frac18}}\bigl(x^{\frac{25}{8}}+x^{\frac{49}{8}}+x^{\frac{289}{8}}+x^{\frac{361}{8}}+ .\,.\bigr)
\end{gathered}
\]

\Needspace{18\baselineskip}
If, in 6, one replaces $x$ by $x^6$ and $y$ by $x^5y$, then
\[
\begin{gathered}
1+x^{11}y\,.\,1+x^{23}y\,.\,1+x^{35}y\,.\,.\,.\,
\\[8pt]\quad{}1+\frac{x}{y}\,.\,1+\frac{x^{13}}{y}\,.\,1+\frac{x^{25}}{y}\,.\,.\,.\,.\,[x^{12}]\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{x}{y}+x^{11}y+\frac{x^{14}}{yy}+x^{34}yy+ .\,.\,.
\end{gathered}
\]

\Needspace{17\baselineskip}
Hence the factorization
\[
\begin{gathered}
38.\quad (1-2x^5+2x^{36}-2x^{81}+ .\,.)\\[8pt]\quad{}-(1-2x^3+2x^{12}- .\,.)\\[8pt]
=2x^3[x^{36}]\,.\,1+x^3\,.\,1+x^{33}\,.\,1+x^{39}\,.\,1+x^{69}\,.\,.\,.\,\\[8pt]\quad{}
1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
39.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)\\[8pt]\quad{}-(1-2x+2x^4- .\,.)\\[8pt]
=2x[x^{12}]\,.\,1+x\,.\,1+x^{11}\,.\,1+x^{13}\,.\,1+x^{23}\,.\,.\,.\,\\[8pt]\quad{}
1-x\,.\,1-x^3\,.\,1-x^5\,.\,.\,.
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
40.\quad (1+2x^3+2x^{12}+2x^{27}+ .\,.)\\[8pt]\quad{}-(1+2x^9+2x^{36}+ .\,.)\\[8pt]
=2x^3[x^{36}]\,.\,1-x^3\,.\,1-x^{33}\,.\,1-x^{39}\,.\,1-x^{69}\,.\,.\,.\,\\[8pt]\quad{}
1+x^3\,.\,1+x^9\,.\,1+x^{15}\,.\,.\,.
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
41.\quad (1+2x+2x^4+2x^9+ .\,.)\\[8pt]\quad{}-(1+2x^3+2x^{12}+ .\,.)\\[8pt]
=2x[x^{12}]\,.\,1-x\,.\,1-x^{11}\,.\,1-x^{13}\,.\,1-x^{23}\,.\,.\,.\,\\[8pt]\quad{}
1+x\,.\,1+x^3\,.\,1+x^5\,.\,.\,.
\end{gathered}
\]

\Needspace{18\baselineskip}
From the subtraction of 29 and 30 it follows that
\[
\begin{gathered}
42.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)\\[8pt]\quad{}-(1-2x+2x^4- .\,.)\\[8pt]
\qquad=2\,.\,1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.\,
\\[8pt]\quad{}\frac{1}{x^{\frac18}}\bigl(x^{\frac98}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{81}{8}}+x^{\frac{225}{8}}- .\,.\bigr)
\end{gathered}
\]
This gives the factorization of the last term of this equation.

\Needspace{23\baselineskip}
Multiplying 34 and 39 gives
\[
\begin{gathered}
43.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)^2\\[8pt]\quad{}-(1-2x+2x^4- .\,.)^2\\[8pt]
\quad=4x[x^{12}]^2\,.\,(1-x)^2(1-x^3)^2(1-x^5)^2\,.\,.\,.\,\\[8pt]\quad{}
1+x\,.\,1+x^5\,.\,1+x^7\,.\,1+x^{11}\,.\,.\,.\\[8pt]
\quad=4x\frac{[x^{12}]^2[x]^2}{[xx]^2}\,.\,
\frac{[xx]^2[x^3][x^{12}]}{[x][x^4][x^6]^2}
\\[8pt]\quad{}=4x\frac{[x][x^3][x^{12}]^3}{[x^4][x^6]^2}
\end{gathered}
\]

\Needspace{24\baselineskip}
Similarly, multiplying 36 and 41 gives

\SourceLeaf{461}
\[
\begin{gathered}
44.\quad (1+2x+2x^4+ .\,.)^2\\[8pt]\quad{}-(1+2x^3+2x^{12}+2x^{27}+ .\,.)^2\\[8pt]
\quad=4x[x^{12}]^2\,.\,(1+x)^2(1+x^3)^2(1+x^5)^2\,.\,.\,.\,\\[8pt]\quad{}
1-x\,.\,1-x^5\,.\,1-x^7\,.\,1-x^{11}\,.\,.\,.\\[8pt]
\quad=4x\frac{[x^{12}]^2[xx]^4}{[x]^2[x^4]^2}\,.\,
\frac{[x][x^6]}{[xx][x^3]}
\\[8pt]\quad{}=4x\frac{[xx]^3[x^6][x^{12}]^2}{[x][x^3][x^4]^2}
\end{gathered}
\]

\Needspace{23\baselineskip}
Hence the quotient
\[
\begin{gathered}
45.\quad \frac{(1-2x^3+2x^{12}-2x^{27}+ .\,.)^2-(1-2x+2x^4- .\,.)^2}
{(1+2x^3+2x^{12}+2x^{27}+ .\,.)^2-(1+2x+2x^4+ .\,.)^2}\\[8pt]
\qquad=-\Bigl(\frac{1-x}{1+x}\Bigr)^3
\Bigl(\frac{1-x^3}{1+x^3}\Bigr)
\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^3
\\[8pt]\quad{}\Bigl(\frac{1-x^7}{1+x^7}\Bigr)^3
\Bigl(\frac{1-x^9}{1+x^9}\Bigr)\,.\,.\,.\\[8pt]
\qquad=\frac{[x]^2[x^3]^2[x^4][x^{12}]}{[xx]^3[x^6]^3}
\end{gathered}
\]

\Needspace{18\baselineskip}
and the product
\[
\begin{gathered}
45^{\mathrm b}.\quad \bigl\{(1-2x^3+2x^{12}- .\,.)^2-(1-2x+2x^4- .\,.)^2\bigr\}\\[8pt]
\quad\times\bigl\{(1+2x^3+2x^{12}+ .\,.)^2-(1+2x+2x^4+ .\,.)^2\bigr\}\\[8pt]
\qquad=-16xx\frac{[xx]^3[x^{12}]^5}{[x^4]^3[x^6]}
\end{gathered}
\]

\Needspace{18\baselineskip}
From $28+i\,30$ it follows that
\[
\begin{gathered}
46.\quad (1-2x^9+2x^{36}- .\,.)\\[8pt]\quad{}-i(1-2x^3+2x^{12}- .\,.)\\[8pt]
\qquad=1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.\,
\\[8pt]\quad{}\frac{1-i}{x^{\frac18}}\bigl(x^{\frac18}+ix^{\frac{25}{8}}+ix^{\frac{49}{8}}+x^{\frac{121}{8}}+ .\,.\bigr)
\end{gathered}
\]

\Needspace{22\baselineskip}
Now, from 6 and what was shown between 22 and 23, one finds
\[
\begin{gathered}
1+x^4y\,.\,1+x^{10}y\,.\,1+x^{16}y\,.\,.\,.\,
\\[8pt]\quad{}1+\frac{xx}{y}\,.\,1+\frac{x^8}{y}\,.\,1+\frac{x^{14}}{y}\,.\,.\,.\,\\[8pt]\quad{}
1-x^6\,.\,1-x^{12}\,.\,.\,.\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{xx}{y}+x^4y+\frac{x^{10}}{yy}+x^{14}yy+ .\,.\,.
\end{gathered}
\]
\Needspace{19\baselineskip}
Thus
\[
\begin{gathered}
1+x^4i\,.\,1-x^{10}i\,.\,1+x^{16}i\,.\,.\,.\,
\\[8pt]\quad{}1-\frac{xx}{i}\,.\,1+\frac{x^8}{i}\,.\,1-\frac{x^{14}}{i}\,.\,.\,.\,\\[8pt]\quad{}
1+x^6\,.\,1-x^{12}\,.\,1+x^{18}\,.\,.\,.\\[8pt]
\qquad=1+ixx+ix^4+x^{10}+x^{14}+ .\,.\,.
\end{gathered}
\]

\Needspace{22\baselineskip}
Hence the factorization
\[
\begin{gathered}
47.\quad (1-2x^3+2x^{12}- .\,.)\\[8pt]\quad{}-i(1-2x+2x^4- .\,.)\\[8pt]
\qquad=1-x\,.\,1-x^3\,.\,1-x^5\,.\,.\,.\,\\[8pt]\quad{}
1-i\,.\,1+x^3\,.\,1-x^6\,.\,1+x^9\,.\,.\,.\\[8pt]
\qquad\quad\times1+ix\,.\,1+ixx\,.\,1-ix^4\,.\,1-ix^5\,.\,1+ix^7\,.\,1+ix^8\,.\,.\,.
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}
\par \SourceLeaf{462}

\Needspace{27\baselineskip}
and further
\[
\begin{gathered}
48.\quad{}
(1-2x^3+2x^{12}- .\,. )+i(1-2x+2x^4- .\,. )\\[8pt]
\quad=1-x\,.\,1-x^3\,.\,1-x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1+i\,.\,1+x^3\,.\,1-x^6\,.\,1+x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times1-ix\,.\,1-ixx\,.\,\\[8pt]\quad{}1+ix^4\,.\,\\[8pt]\quad{}1+ix^5\,.\,1-ix^7\,.\,1-ix^8\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{27\baselineskip}
\[
\begin{gathered}
49.\quad{}
(1+2x^3+2x^{12}+ .\,. )-i(1+2x+2x^4+ .\,. )\\[8pt]
\quad=1+x\,.\,1+x^3\,.\,1+x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1-i\,.\,1-x^3\,.\,1-x^6\,.\,1-x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times\\[8pt]\quad{}1-ix\,.\,1+ixx\,.\,\\[8pt]\quad{}1-ix^4\,.\,1+ix^5\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{27\baselineskip}
\[
\begin{gathered}
50.\quad{}
(1+2x^3+2x^{12}+ .\,. )+i(1+2x+2x^4+ .\,. )\\[8pt]
\quad=1+x\,.\,1+x^3\,.\,1+x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1+i\,.\,1-x^3\,.\,1-x^6\,.\,1-x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times\\[8pt]\quad{}1+ix\,.\,1-ixx\,.\,\\[8pt]\quad{}1+ix^4\,.\,1-ix^5\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{40\baselineskip}
Thus, by multiplying 47 and 48
\[
\begin{gathered}
51.\quad{}
(1-2x^3+2x^{12}-\mathinner{.\,.\,.})^2+(1-2x+2x^4-\mathinner{.\,.\,.})^2\\[8pt]
\quad=2(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^3)^2(1-x^6)^2(1+x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+xx\,.\,1+x^4\,.\,1+x^8\,.\,1+x^{10}\mathinner{.\,.\,.}\\[8pt]
\quad=2(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^3)^2 1+x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times(1-x^6)^3(1-x^{12})^2\\[8pt]\quad{}\mathinner{.\,.\,.} 1+xx\,.\,1+x^4\,.\,1+x^6\,.\,1+x^8\mathinner{.\,.\,.}\\[8pt]
\quad=2\frac{[x]^2[x^6]^4}{[xx]^2[x^3]^2[x^{12}]^2}\,.\,\frac{[x^6]^3}{[x^{12}]}\,.\,\frac{[x^4]}{[xx]}
\\[8pt]\quad{}=\frac{2[x]^2[x^4][x^6]^7}{[x^2]^3[x^3]^2[x^{12}]^3}
\end{gathered}
\]

\Needspace{27\baselineskip}
and by multiplying 49 and 50
\[
\begin{gathered}
52.\quad{}
(1+2x^3+2x^{12}+ .\,. )^2+(1+2x+2x^4+\mathinner{.\,.\,.})^2\\[8pt]
\quad=2(1+x)^2(1+x^3)^2(1+x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1-x^3)^2(1-x^6)^2(1-x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+xx\,.\,1+x^4\,.\,1+x^8\,.\,1+x^{10}\mathinner{.\,.\,.}\\[8pt]
\quad=2\frac{[xx]^4}{[x]^2[x^4]^2}[x^3]^2\frac{[x^4][x^6]}{[xx][x^{12}]}
\\[8pt]\quad{}=\frac{2[xx]^3[x^3]^2[x^6]}{[x]^2[x^4][x^{12}]}
\end{gathered}
\]

\Needspace{30\baselineskip}
and the quotient
\[
\begin{gathered}
53.\quad{}
\frac{(1-2x^3+2x^{12}- .\,. )^2+(1-2x+2x^4- .\,. )^2}
{(1+2x^3+2x^{12}+ .\,. )^2+(1+2x+2x^4+ .\,. )^2}\\[8pt]
\quad=\Bigl(\frac{1-x}{1+x}\Bigr)^2\Bigl(\frac{1-x^3}{1+x^3}\Bigr)^2\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^2\mathinner{.\,.\,.}
\\[8pt]\quad{}\Bigl(\frac{1+x^3}{1-x^3}\Bigr)^2\Bigl(\frac{1+x^9}{1-x^9}\Bigr)^2\mathinner{.\,.\,.}\\[8pt]
\quad=\Bigl(\frac{1-x}{1+x}\Bigr)^2\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^2\Bigl(\frac{1-x^7}{1+x^7}\Bigr)^2\mathinner{.\,.\,.}
\\[8pt]\quad{}=\frac{[x]^4[x^4]^2[x^6]^6}{[x^2]^6[x^3]^4[x^{12}]^2}
\end{gathered}
\]
\SourceLeaf{463}

\Needspace{20\baselineskip}
and the product
\[
\begin{gathered}
54.\quad{}
\{(1-2x^3+ .\,. )^2+(1-2x+ .\,. )^2\}\\[8pt]\quad{}\ \{(1+2x^3+ .\,. )^2-(1+2x+ .\,. )^2\}\\[8pt]
\quad=4\frac{[x^6]^8}{[x^{12}]^4}=4(1-2x^6+2x^{24}- .\,. )^2
\end{gathered}
\]

\Needspace{26\baselineskip}
From formula 23 it follows that
\[
\begin{gathered}55.\quad{}
x+x^9+x^{25}+ .\,. \\[8pt]\quad{}=x\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}(1-x^{16}-x^{32}+x^{80}+x^{112}- .\,. )\end{gathered}
\]
\[
\frac32\ \text{exponent}=\square-1
\]

\Needspace{20\baselineskip}
From formula 26 it follows that
\[
\begin{gathered}56.\quad{}
x^3+x^{27}+x^{75}+ .\,. \\[8pt]\quad{}=x\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}(x^2-x^{10}-x^{42}+x^{66}+x^{130}- .\,. )\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}\text{or, with}\quad x^{\frac13}\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}=A,\quad x^2=t^3\quad\text{set}\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}55.\quad{}
x+x^9+x^{25}+ .\,. \\[8pt]\quad{}=A(t-t^{25}-t^{49}+t^{121}+t^{169}-\mathinner{.\,.\,.})\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}56.\quad{}
x^3+x^{27}+x^{75}+ .\,. \\[8pt]\quad{}=A(t^4-t^{16}-t^{64}+t^{100}+t^{196}-\mathinner{.\,.\,.})\end{gathered}
\]

\Needspace{20\baselineskip}
Now, from the factorization in 24, it follows very easily, if one replaces \(x\) by \(it\)
and \(y\) by \(i\), that
\[
\begin{gathered}
it-it^4+it^{16}-it^{25}-it^{49}+ .\,.\\[8pt]
\quad=it\,.\,1-t^3\,.\,1+t^{15}\,.\,1+t^{21}\,.\,1-t^{33}\mathinner{.\,.\,.}\\[8pt]\quad{}1+t^{18}\,.\,1-t^{36}\,.\,1+t^{54}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{23\baselineskip}
Thus, from 55---56
\[
\begin{gathered}
57.\quad{}
(x+x^9+x^{25}+ .\,. )-(x^3+x^{27}+x^{75}+ .\,. )\\[8pt]
\quad=x\,.\,1-xx\,.\,1+x^{10}\,.\,1+x^{14}\,.\,1-x^{22}\,.\,1-x^{26}\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+x^{12}\,.\,1-x^{24}\,.\,1+x^{36}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{23\baselineskip}
And, in this way, very easily
\[
\begin{gathered}
58.\quad{}
(x+x^9+x^{25}+ .\,. )+(x^3+x^{27}+x^{75}+ .\,. )\\[8pt]
\quad=x\,.\,1+xx\,.\,1-x^{10}\,.\,1-x^{14}\,.\,1+x^{22}\,.\,1+x^{26}\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+x^{12}\,.\,1-x^{24}\,.\,1+x^{36}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}

\Needspace{23\baselineskip}
Thus, by multiplication
\SourceLeaf{464}

\[
\begin{gathered}
59.\quad{}
(x+x^9+x^{25}+ .\,. )^2-(x^3+x^{27}+x^{75}+ .\,. )^2\\[8pt]
\quad=xx\,.\,1-x^4\,.\,1-x^{20}\,.\,1-x^{28}\,.\,1-x^{44}\,.\,1-x^{52}\mathinner{.\,.\,.}\\[8pt]
\qquad\times(1+x^{12})^2(1-x^{24})^2(1+x^{36})^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^8)^2(1+x^{16})^2\mathinner{.\,.\,.}\\[8pt]
\quad=xx\frac{[x^4][x^{16}]^2[x^{24}]^7}{[x^8]^3[x^{12}]^3[x^{48}]^2}
\end{gathered}
\]

\Needspace{17\baselineskip}
Similarly, from the factorization in 24, if one replaces \(x\) by \(t\) and
\(y\) by \(-i\), it follows that
\[
\begin{gathered}t+it^4-it^{16}-t^{25}-t^{49}\mathinner{.\,.\,.}\\[8pt]\quad{}=t\,.\,1+it^3\,.\,1-it^{15}\,.\,1+it^{21}\,.\,1-it^{33}\mathinner{.\,.\,.}[t^{18}]\end{gathered}
\]

\Needspace{19\baselineskip}
thus
\[
\begin{gathered}
60.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})+i(x^3+x^{27}+x^{75}+\mathinner{.\,.})\\[8pt]
=x\,.\,1+ixx\,.\,1-ix^{10}\,.\,1+ix^{14}\,.\,1-ix^{22}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\mathinner{.\,.\,.}\\[8pt]\quad{}1-x^{12}\,.\,1-x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{19\baselineskip}
and similarly
\[
\begin{gathered}
61.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})-i(x^3+x^{27}+x^{75}+\mathinner{.\,.})\\[8pt]
=x\,.\,1-ixx\,.\,1+ix^{10}\,.\,1-ix^{14}\,.\,1+ix^{22}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\mathinner{.\,.\,.}\\[8pt]\quad{}1-x^{12}\,.\,1-x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{21\baselineskip}
Thus, by multiplication
\[
\begin{gathered}
62.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})^2+(x^3+x^{27}+ .\,. )^2\\[8pt]
\quad=xx\frac{[x^8]^2}{[x^4][x^{16}]}\,.\,\frac{[x^{12}][x^{48}]}{[x^{24}]^2}\,.\,\frac{[x^{16}]^2}{[x^8]^2}\,.\,[x^{12}]^2
\\[8pt]\quad{}=xx\frac{[x^{12}]^3[x^{16}][x^{48}]}{[x^4][x^{24}]^2}
\end{gathered}
\]

\Needspace{14\baselineskip}
Thus, the product of 59 and 62
\[
\begin{gathered}63.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})^4-(x^3+x^{27}+x^{75}+\mathinner{.\,.})^4
\\[8pt]\quad{}=x^4\frac{[x^{16}]^3[x^{24}]^5}{[x^8]^3[x^{48}]}\end{gathered}
\]

\Needspace{27\baselineskip}
Multiplying 62 and 44 gives
\[
\begin{gathered}
64.\quad{}
\{(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+ .\,. )^2+(x^{\frac32}+x^{\frac{27}2}+ .\,. )^2\}\\[8pt]
\quad\times\{(1+2x^2+2x^8+ .\,. )^2-(1+2x^6+2x^{24}+ .\,. )^2\}\\[8pt]
\quad=4xx\frac{[x^4]^3[x^{12}][x^{24}]^2}{[x^2][x^6][x^8]^2}\,.\,x\frac{[x^6]^3[x^8][x^{24}]}{[x^2][x^{12}]^2}
\\[8pt]\quad{}=4x^3\frac{[x^4]^3[x^6]^2[x^{24}]^3}{[x^2]^2[x^{12}][x^8]}
\end{gathered}
\]

\Needspace{31\baselineskip}
By multiplying 59 and 44

\SourceLeaf{465}

\[
\begin{gathered}
65.\quad{}
\{(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+\mathinner{.\,.})^2
 -(x^{\frac32}+x^{\frac{27}2}+\mathinner{.\,.})^2\}\\[8pt]
\quad\times\{(1+2x^2+2x^8+\mathinner{.\,.})^2
 -(1+2x^6+2x^{24}+\mathinner{.\,.})^2\}\\[8pt]
\qquad=4x^3\frac{[xx][x^8]^2[x^{12}]^7}{[x^4]^3[x^6]^3[x^{24}]^2}
 \cdot\frac{[x^4]^3[x^{12}][x^{24}]^2}{[x^2][x^6][x^8]^2}\\[8pt]
\qquad=4x^3\frac{[x^{12}]^8}{[x^6]^4}
 \\[8pt]\quad{}=4(x^{\frac32}+x^{\frac{27}2}+x^{\frac{75}2}+\mathinner{.\,.})^4
\end{gathered}
\]

\Needspace{15\baselineskip}
One further has
\[
\begin{gathered}66.\quad{}
[x]=\frac{a^{\frac1{12}}b^{\frac13}(aa-bb)^{\frac1{24}}}
 {2^{\frac13}x^{\frac1{24}}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac ah=\frac{[x^2]^{10}}{[x]^4[x^4]^4}\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}67.\quad{}
[xx]=\frac{a^{\frac16}b^{\frac16}(aa-bb)^{\frac1{12}}}
 {2^{\frac23}x^{\frac1{12}}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac bh=\frac{[x]^4}{[xx]^2}\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}68.\quad{}
[x^4]=\frac{a^{\frac1{12}}b^{\frac1{12}}(aa-bb)^{\frac16}}
 {2^{\frac43}x^{\frac16}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac{aa-bb}{hh}=16x\frac{[x^4]^8}{[xx]^4}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}

\Needspace{27\baselineskip}
\textit{For division into five parts}\quad
$\left\{\begin{array}{cc}a&b\\A&B\end{array}\right\}$
\[
\begin{gathered}
\Bigl(\frac{a-A}{5A-a}\Bigr)^4=\frac{AA-BB}{aa-bb}\cdot\frac{BB}{bb}\\[8pt]
\Bigl(\frac{B-b}{5B-b}\Bigr)^4=\frac{AA-BB}{aa-bb}\cdot\frac{AA}{aa}\\[8pt]
\frac{a-A}{B-b}=\frac{5B-b}{5A-a}=\mathord{{}^{4}\!\surd}{\frac{aB}{bA}}
\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}
(a-A)(5A-a)^5=256Aabb(aa-bb)\\[8pt]
(B-b)(5B-b)^5=256Baab(aa-bb)
\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}
(a-A)^5(5A-a)=256AaBB(AA-BB)\\[8pt]
(B-b)^5(5B-b)=256AAbB(AA-BB)
\end{gathered}
\]

\Needspace{24\baselineskip}
\[
\begin{gathered}
a-A=\frac{4x[xx]^2[x^5][x^{20}]}{[x][x^4]}
 \\[8pt]\quad{}=2^{\frac43}\frac{a^{\frac16}A^{\frac16}B^{\frac5{12}}(AA-BB)^{\frac5{24}}}
 {b^{\frac1{12}}(aa-bb)^{\frac1{24}}}\\[1ex]
5A-a=4\frac{[x][x^4][x^{10}]^2}{[x^5][x^{20}]}
 \\[8pt]\quad{}=2^{\frac43}\frac{a^{\frac16}A^{\frac16}b^{\frac5{12}}(aa-bb)^{\frac5{24}}}
 {B^{\frac1{12}}(AA-BB)^{\frac1{24}}}
\end{gathered}
\]

\SourceLeaf{466}

\Needspace{27\baselineskip}
The following theorems belong to the theory of division into five parts. We denote
$1+xy\,.\,1+x^3y\,.\,1+x^5y\mathinner{.\,.\,.}1+\frac xy\,.\,1+\frac{x^3}y\,.\,1+\frac{x^5}y\mathinner{.\,.\,.}$
by $(x,y)$; then
\[
\begin{gathered}
[69]\quad{}
(x,\alpha y).(x,\tfrac ya)
\\[8pt]\quad{}=P\{1+xx(yy+\tfrac1{yy})+x^8(y^4+\tfrac1{y^4})+\mathinner{.\,.}\}\\[8pt]
\quad+Q\{y+\tfrac1y+x^4(y^3+\tfrac1{y^3})+x^{12}(y^5+\tfrac1{y^5})+\mathinner{.\,.}\}
\end{gathered}
\]
where $P$, $Q$ are independent of $y$.

\Needspace{13\baselineskip}
Thus
\[
\begin{gathered}(x,\alpha i)(x,\tfrac ai)=(xx,\alpha\alpha)
 \\[8pt]\quad{}=P(1-2xx+2x^8-\mathinner{.\,.})=\frac{[xx]^2}{[x^4]}P\end{gathered}
\]
\Needspace{9\baselineskip}
or
\[
P=(xx,\alpha\alpha)\frac{[x^4]}{[xx]^2}
\]

\Needspace{20\baselineskip}
Further, for $y=-\alpha x$
\[
\begin{gathered}
(x,-\alpha\alpha x).(x,-x)=0\\[8pt]
=P(1+\tfrac1{aa}+\alpha\alpha x^4+\tfrac{x^4}{a^4}+\mathinner{.\,.})
 \\[8pt]\quad{}-Q(\alpha x+\tfrac1{ax}+\tfrac x{a^3}+\alpha^3x^7+\tfrac{x^7}{a^5}+\mathinner{.\,.\,.})
\end{gathered}
\]
\Needspace{16\baselineskip}
that is
\[
\begin{gathered}
P\{\alpha+\tfrac1a+x^4(\alpha^3+\tfrac1{a^3})+x^{12}(\alpha^5+\tfrac1{a^5})+\mathinner{.\,.}\}\\[8pt]
\quad=\frac Qx\{1+xx(\alpha\alpha+\tfrac1{aa})+x^8(\alpha^4+\tfrac1{a^4})+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{10\baselineskip}
Now
\[
P=\frac1{[xx]^2}\{1+xx(\alpha\alpha+\tfrac1{aa})+\mathinner{.\,.}\}
\]
\Needspace{10\baselineskip}
Thus
\[
Q=\frac x{[xx]}\{(\alpha+\tfrac1a)+x^4(\alpha^3+\tfrac1{a^3})+\mathinner{.\,.\,.}\}
\]

\Needspace{30\baselineskip}
and our theorem
\[
\begin{gathered}
70.\quad{}
(x,\alpha y).(x,\tfrac ya)\\[8pt]
=\frac1{[xx]^2}\left\{\begin{gathered}
\phantom{{}+x}\{1+xx(\alpha\alpha+\tfrac1{aa})+x^8(\alpha^4+\tfrac1{a^4})+\mathinner{.\,.}\}\\[8pt]
\quad\times\{1+xx(yy+\tfrac1{yy})+x^8(y^4+\tfrac1{y^4})+\mathinner{.\,.}\}\\[1ex]
+x\{\alpha+\tfrac1a+x^4(\alpha^3+\tfrac1{a^3})+x^{12}(\alpha^5+\tfrac1{a^5})+\mathinner{.\,.}\}\\[8pt]
\quad\times\{y+\tfrac1y+x^4(y^3+\tfrac1{y^3})+x^{12}(y^5+\tfrac1{y^5})+\mathinner{.\,.}\}
\end{gathered}\right\}
\end{gathered}
\]

\SourceLeaf{467}

\Needspace{18\baselineskip}
or
\[
\begin{gathered}(x,\alpha y).(x,\tfrac ya)
 =\frac{[x^4]^2}{[xx]^2}\{(xx,\alpha\alpha).(xx,yy)
 \\[8pt]\quad{}+x\alpha y(xx,\alpha\alpha xx).(xx,xxyy)\}\end{gathered}
\]

\Needspace{19\baselineskip}
(One can also easily make the series by which $P$ is multiplied $=0$,
by $y=ix$)
\[
71.\quad{}
(x,y)+(x,\tfrac xy)\mathord{{}^{4}\!\surd}{\frac x{yy}}
 =(x^{\frac14},y^{\frac12})\frac{[x^{\frac12}]}{[xx]}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}(x,\alpha x)=\frac1a(x,\tfrac xa),
\\[8pt]\quad{}\qquad
(x,\alpha xx)=\frac1{ax}(x,\alpha)\end{gathered}
\]

\Needspace{18\baselineskip}
Theorem 70 can also be stated as follows
\[
\begin{gathered}72.\quad{}
(x,\alpha).(x,\beta)=\frac{[x^4]^2}{[xx]^2}
 \{(xx,\alpha\beta).(xx,\tfrac a\beta)
 \\[8pt]\quad{}+x\alpha(xx,\alpha\beta xx).(xx,\tfrac{axx}\beta)\}\end{gathered}
\]

\Needspace{18\baselineskip}
From this it follows that
\[
\begin{gathered}(x,\tfrac xa).(x,\tfrac x\beta)=\frac{[x^4]^2}{[xx]^2}
 \{(xx,\tfrac{xx}{a\beta}).(xx,\tfrac a\beta)
 \\[8pt]\quad{}+\alpha(xx,\alpha\beta).(xx,\tfrac{axx}\beta)\}\end{gathered}
\]

\Needspace{19\baselineskip}
and further from this
\[
\begin{gathered}73.\quad{}
(x,\alpha).(x,\beta)+(x,\tfrac xa).(x,\tfrac x\beta)\mathord{\surd}{\frac x{a\beta}}
 \\[8pt]\quad{}=\frac{[x]^2}{[xx]^2}.(x^{\frac12},\mathord{\surd}{\alpha\beta}).(x^{\frac12},\mathord{\surd}{\tfrac\beta a})\end{gathered}
\]
\Needspace{25\baselineskip}
Now
\[
\begin{gathered}
\frac{1+2x+2x^4+\mathinner{.\,.\,.}}{1+2x^5+2x^{20}+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{(ix^{\frac52},ix^{\frac32}).(ix^{\frac52},-ix^{\frac12})}
 {(ix^{\frac52},-ix^{\frac32}).(ix^{\frac52},ix^{\frac12})}\\[1ex]
\\[8pt]\quad{}=\frac{(-x^5,xx)(-x^5,-x)+x(-x^5,-x^3)(-x^5,x^4)}
 {(-x^5,xx)(-x^5,-x)-x(-x^5,-x^3)(-x^5,x^4)}
\end{gathered}
\]

\Needspace{28\baselineskip}
From this the first theorem to be proved follows directly. Similarly,
\[
\begin{gathered}
\frac{1+2x+2x^4+\mathinner{.\,.\,.}}{1+2x^5+2x^{20}+\mathinner{.\,.\,.}}\\[8pt]
\quad=\dfrac{\begin{gathered}1-\varepsilon x\,.\,1-\varepsilon\varepsilon x\,.\,1-\varepsilon^3x\,.\,1-\varepsilon^4x\,.\,\\[6pt]1+\varepsilon xx\,.\,1+\varepsilon\varepsilon xx\,.\,1+\varepsilon^3xx\,.\,1+\varepsilon^4xx\mathinner{.\,.\,.}\end{gathered}}
 {\begin{gathered}1+\varepsilon x\,.\,1+\varepsilon\varepsilon x\,.\,1+\varepsilon^3x\,.\,1+\varepsilon^4x\,.\,\\[6pt]1-\varepsilon xx\,.\,1-\varepsilon\varepsilon xx\,.\,1-\varepsilon^3xx\,.\,1-\varepsilon^4xx\mathinner{.\,.\,.}\end{gathered}}\\[1ex]
\quad=\frac{1-\varepsilon^4\,.\,1-\varepsilon^3}{1+\varepsilon^4\,.\,1+\varepsilon}
 \cdot\frac{(ix^{\frac12},i\varepsilon x^{\frac12}).(ix^{\frac12},i\varepsilon\varepsilon x^{\frac12})}
 {(ix^{\frac12},-i\varepsilon x^{\frac12}).(ix^{\frac12},i\varepsilon\varepsilon x^{\frac12})}\\[1ex]
\quad=\frac{\varepsilon\varepsilon-\varepsilon^3\,.\,\varepsilon-\varepsilon^4}
 {\varepsilon\varepsilon+\varepsilon^3\,.\,\varepsilon+\varepsilon^4}
 \cdot\frac{(-x,-\varepsilon^3x).(-x,\varepsilon)-\varepsilon x(-x,\varepsilon^3xx)(-x,-\varepsilon x)}
 {(-x,-\varepsilon^3x).(-x,\varepsilon)+\varepsilon x(-x,\varepsilon^3xx)(-x,-\varepsilon x)}\\[1ex]
\quad=\frac{-\varepsilon+\varepsilon\varepsilon+\varepsilon^3-\varepsilon^4}
 {+\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4}
 \cdot\frac{(x,\varepsilon^3x).(x,-\varepsilon)+\varepsilon^3(x,-\varepsilon^3)(x,\varepsilon x)}
 {(x,\varepsilon^3x).(x,-\varepsilon)-\varepsilon^3(x,-\varepsilon^3)(x,\varepsilon x)}
\end{gathered}
\]
From this the second theorem to be proved follows directly.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. III.}
\SourceLeaf{468}

\Needspace{21\baselineskip}
\[
\begin{gathered}
(x,x)=2(1+xx)^2(1+x^4)^2\mathinner{.\,.\,.}
       =2\frac{[x^4]^2}{[xx]^2}\\[8pt]
(x,1)=(1+x)^2\ (1+x^3)^2\mathinner{.\,.\,.}
       =\frac{[xx]^4}{[x]^2[x^4]^2}
\end{gathered}
\]

\Needspace{14\baselineskip}
Thus one has
\[
\begin{gathered}(x,\alpha)^2=\frac{[x^4]^2}{[xx]^2}
\Bigl\{(xx,\alpha\alpha)\frac{[x^4]^4}{[xx]^2[x^8]^2}
\\[8pt]\quad{}+2x\alpha(xx,\alpha\alpha xx)\frac{[x^8]^2}{[x^4]^2}\Bigr\}\end{gathered}
\]

\Needspace{24\baselineskip}
Expanding $(x,y)^3$ gives
\[
\begin{gathered}P\Bigl\{1+x^3\Bigl(y^3+\frac{1}{y^3}\Bigr)+.\,.\Bigr\}
\\[8pt]\quad{}+Q\Bigl\{x^{\frac13}\Bigl(y+\frac1y\Bigr)
\\[8pt]\quad{}+x^{\frac43}\Bigl(yy+\frac1{yy}\Bigr)
+x^{\frac{16}3}\Bigl(y^4+\frac1{y^4}\Bigr)+.\,.\Bigr\}\end{gathered}
\]

\Needspace{16\baselineskip}
thus, for $y=-\varepsilon x$
\[
\begin{gathered}(1-\varepsilon\varepsilon)^3\frac{[x^6]^3}{[x^2]^3}
\\[8pt]\quad{}=Qx^{-\frac23}\{\varepsilon-\varepsilon\varepsilon
-(\varepsilon-\varepsilon\varepsilon)xx-\mathinner{.\,.\,.}\}\end{gathered}
\]
\Needspace{15\baselineskip}
or
\[
\begin{gathered}3x^{\frac23}.\frac{[x^6]^3}{[x^2]^3}
\\[8pt]\quad{}=Q(1-xx-x^4+x^{10}+x^{14}-\mathinner{.\,.\,.})=[xx]Q\end{gathered}
\]
\Needspace{10\baselineskip}
thus
\[
Q=3x^{\frac23}.\frac{[x^6]^3}{[xx]^4}
\]

\Needspace{25\baselineskip}
Expanding $(x,y).(x,-y)^2$ gives
\[
\begin{gathered}P^{\prime}\Bigl\{1+x^3\Bigl(y^3+\frac1{y^3}\Bigr)+\mathinner{.\,.\,.}\Bigr\}
\\[8pt]\quad{}+Q^{\prime}\Bigl\{x^{\frac13}\Bigl(y+\frac1y\Bigr)
+x^{\frac43}\Bigl(yy+\frac1{yy}\Bigr)+.\,.\Bigr\}\end{gathered}
\]

\Needspace{19\baselineskip}
\[
\begin{gathered}(1-\varepsilon\varepsilon)(1+\varepsilon\varepsilon)^2
\frac{[x^6][x^8][x^{12}]^3}{[xx][x^4]^3[x^{24}]}
\\[8pt]\quad{}=Q^{\prime}x^{-\frac23}(\varepsilon-\varepsilon\varepsilon)[xx]\end{gathered}
\]
\[
Q^{\prime}=-x^{\frac23}.\frac{[x^6][x^8][x^{12}]^3}{[xx]^2[x^4]^3[x^{24}]}
\]

\Needspace{36\baselineskip}
One readily deduces from this that one may set
\[
T(x,y)^3+U(x,y)(x,-y)^2=(x^3,y^3)
\]
so that $T$ and $U$ are functions of $x$. To determine them we set

\SourceLeaf{469}

\[
\begin{gathered}1)\qquad y=x\qquad\text{then}\qquad
T(x,x)^3=(x^3,x^3)\\[8pt]\quad{}\quad\text{or}\quad
T=\tfrac14\frac{[x^{12}]^2[xx]^6}{[x^6]^2[x^4]^6}\end{gathered}
\]

\Needspace{11\baselineskip}
\[
2)\qquad y=-\varepsilon x\quad\text{then}\quad
T(x,-\varepsilon x)^2=U(x,+\varepsilon x)^2
\]
\Needspace{13\baselineskip}
or
\[
T\frac{(1-\varepsilon\varepsilon)^2[x^6]^2}{[xx]^2}
=\frac{[x^{12}]^2[xx]^2}{[x^6]^2[x^4]^2}U(1+\varepsilon\varepsilon)^2
\]
\Needspace{9\baselineskip}
or
\[
T=-\tfrac13 U\frac{[xx]^4[x^{12}]^2}{[x^6]^4[x^4]^2}
\]
\Needspace{9\baselineskip}
or
\[
U=-\tfrac34\frac{[x^6]^2[xx]^2}{[x^4]^4}
\]

\Needspace{17\baselineskip}
consequently
\[
\begin{gathered}\frac{T\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^3
+U\dfrac{(x,-y)}{(x,y)}}
{T+U\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^2}
=\frac{(x^3,-y^3)}{(x^3,y^3)}\end{gathered}
\]
\Needspace{23\baselineskip}
thus
\[
\begin{gathered}\frac{\dfrac{[xx]^4}{[x^4]^2}
\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^3
-3\dfrac{[x^6]^4}{[x^{12}]^2}\dfrac{(x,-y)}{(x,y)}}
{\dfrac{[xx]^4}{[x^4]^2}
-3\dfrac{[x^6]^4}{[x^{12}]^2}
\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^2}
=\frac{(x^3,-y^3)}{(x^3,y^3)}\end{gathered}
\]
\begin{center}\rule{.23\textwidth}{.3pt}\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\selectlanguage{english}\fancyhead[L]{\small ONE HUNDRED THEOREMS ON THE NEW TRANSCENDENTAL FUNCTIONS.}\pdfbookmark[0]{One Hundred Theorems on the New Transcendental Functions IV}{en-transscendentes-iv}\hypertarget{en-transscendentes-iv}{}\zlabel{en-transscendentes-iv}\SourceLeaf{470}
\fancyhead[L]{\footnotesize ONE HUNDRED THEOREMS ON THE NEW TRANSCENDENTAL FUNCTIONS.}

\Needspace{30\baselineskip}
\begin{center}
[IV.]\par
\bigskip
\textbf{ONE HUNDRED THEOREMS ON THE NEW TRANSCENDENTAL FUNCTIONS.}\par
\medskip
\rule{.09\textwidth}{.3pt}\par
\bigskip
\pdfbookmark[1]{Art. 1}{en-transscendentes-iv-art-1}1.
\end{center}

\Needspace{19\baselineskip}
Let
\[
\begin{gathered}
T={}1+\frac{a^n-1}{a-1}.t
+\frac{a^n-1.a^n-a}{a-1.aa-1}.tt
\\[8pt]\quad{}+\frac{a^n-1.a^n-a.a^n-aa}{a-1.aa-1.a^3-1}.t^3\\[8pt]
+\frac{a^n-1.a^n-a.a^n-aa.a^n-a^3}
{a-1.aa-1.a^3-1.a^4-1}.t^4+\text{etc.}
\end{gathered}
\]
where we leave $n,a,t$ entirely unspecified. Whenever $n$ is a nonnegative
integer, the series obviously terminates and consists of $n+1$ terms; moreover,
as we have shown in the memoir \textit{Summatio quarundam serierum singularium}, all the coefficients are polynomial functions of $a$. But if $n$ is fractional or negative, neither property holds.

\Needspace{20\baselineskip}
Multiplying $T$ by $1+a^n t$ gives
\[
\begin{gathered}T.(1+a^n t)=1+\frac{a^{n+1}-1}{a-1}.t
+\frac{a^{n+1}-1.a^{n+1}-a}{a-1.aa-1}.tt
\\[8pt]\quad{}+\frac{a^{n+1}-1.a^{n+1}-a.a^{n+1}-aa}{a-1.aa-1.a^3-1}.t^3
+\text{etc.}\end{gathered}
\]

\Needspace{20\baselineskip}
Thus, if in $T$ one regards the element $n$ as variable and uses
the function symbol $\Theta$ so that
\[
T=\Theta n
\]
one will have
\[
\Theta(n+1)=(1+a^n t)\Theta n
\]

\Needspace{26\baselineskip}
From this follows the 1st \textsc{Theorem.}

\SourceLeaf{471}

\Needspace{24\baselineskip}
\begin{center}
\textit{If $n$ denotes a positive integer, then}
\end{center}
\[
\begin{gathered}
1+\frac{a^n-1}{a-1}\,t
 +\frac{a^n-1.a^n-a}{a-1.aa-1}\,tt
 \\[8pt]\quad{}+\frac{a^n-1.a^n-a.a^n-aa}{a-1.aa-1.a^3-1}\,t^3
 +\text{etc.}\ .\ .
\\[8pt]
\qquad=(1+t)(1+at)(1+aat)(1+a^3t)\mathinner{.\,.\,.}(1+a^{n-1}t)
\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize ONE HUNDRED THEOREMS ON THE NEW TRANSCENDENTAL FUNCTIONS.}

\Needspace{23\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{en-transscendentes-iv-art-2}\centerline{2.}\nobreak\smallskip
If we write $T$ as follows
\[
\begin{gathered}
1+\frac{1-a^n}{1-a}\,t
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.att
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.
  \frac{1-a^{n-2}}{1-a^3}\,a^3t^3
\\[8pt]
\qquad\\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.
  \frac{1-a^{n-2}}{1-a^3}.\frac{1-a^{n-3}}{1-a^4}.a^6.t^4
 +\text{etc.}
\end{gathered}
\]
where the exponents of $a$ will be the triangular numbers, it is evident
that the last term will be
\[
a^{\frac12(nn-n)}t^n=y^n
\]

\Needspace{26\baselineskip}
if we set $a^{\frac12(n-1)}t=y$. The whole series then becomes,
when we combine the last term with the first, the next to last with the second,
etc., for even $n$
\[
\begin{gathered}
(1+y^n)+\frac{1-a^n}{1-a}\,t(1+y^{n-2})
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\,at(1+y^{n-4})+.\ .
\\[8pt]
\qquad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}..\frac{1-a^{\frac12n+3}}{1-a^{\frac12n-1}}
 a^{\frac12(\frac12n-1)(\frac12n-2)}t^{\frac12n-1}(1+yy)
\\[8pt]
\qquad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}..\frac{1-a^{\frac12n+1}}{1-a^{\frac12n}}
 a^{\frac12.\frac12n.\frac12n-1}t^{\frac12n}
\end{gathered}
\]

\Needspace{19\baselineskip}
with the middle term left isolated. If we denote it
by $A$ and set $a=xx$, the series becomes
\[
\begin{gathered}
A\bigl\{1+\frac{1-x^n}{1-x^{n+2}}\,x(y+y^{-1})
 \\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}\,x^4(yy+y^{-2})
\\[8pt]
+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.
 \frac{1-x^{n-4}}{1-x^{n+6}}\,x^9(y^3+y^{-3})+\mathinner{.\,.}\bigr\}
\end{gathered}
\]
etc.; this series consists of $\frac12(n+2)$ terms and then terminates.

\Needspace{12\baselineskip}
Our product $(1+t)(1+at)(1+aat)..(1+a^{n-1}t)$, on the other hand, becomes

\SourceLeaf{472}

\[
(1+\frac{y}{x^{n-1}})(1+\frac{y}{x^{n-3}})(1+\frac{y}{x^{n-5}})\mathinner{.\,.\,.}(1+x^{n-1}y)
\]

\Needspace{14\baselineskip}
The product of the first half of the factors
\[
\begin{gathered}=\frac{y^{\frac12n}}{x^{\frac14nn}}.(1+\frac{x^{n-1}}y)(1+\frac{x^{n-3}}y)\\[8pt]\quad{}(1+\frac{x^{n-5}}y)\mathinner{.\,.}(1+\frac{x^3}y)(1+\frac{2}{y}\end{gathered}
\]
to which the remaining ones are added
\[
(1+xy)(1+x^3y(1+x^5y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\]

\Needspace{18\baselineskip}
Since now
\[
\begin{gathered}A=\frac{1-x^{n+2}}{1-xx}.\frac{1-x^{n+4}}{1-x^4}.\frac{1-x^{n+6}}{1-x^6}\mathinner{.\,.}\frac{1-x^{2n}}{1-x^n}\\[8pt]\quad{}.\frac{y^{\frac12n}}{x^{\frac14nn}}\end{gathered}
\]

\Needspace{32\baselineskip}
the first \textsc{Theorem} is transformed into the following \textsc{second}: \textit{for even $n$:}
\[
\begin{gathered}
1+\frac{1-x^n}{1-x^{n+2}}.x(y+\frac1y)
\\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.x^4(yy+\frac1{yy})\\[8pt]
\quad\\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.\frac{1-x^{n-4}}{1-x^{n+6}}.x^9(y^3+y^{-3})+\text{etc.}\\[8pt]
=(1+xy)(1+x^3y(1+x^5y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\\[8pt]\quad{}(1+\frac xy)(1+\frac{x^3}y)(1+\frac{x^5}y)\mathinner{.\,.\,.}(1+\frac{x^{n-1}}y)\\[8pt]
\quad\times\frac{1-xx}{1-x^{n+2}}.\frac{1-x^4}{1-x^{n+4}}.\frac{1-x^6}{1-x^{n+6}}\mathinner{.\,.}\frac{1-x^n}{1-x^{2n}}
\end{gathered}
\]

\Needspace{29\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{en-transscendentes-iv-art-3}\centerline{3.}\nobreak\smallskip
If $n$ is odd, the series takes the following form:
\[
\begin{gathered}
(1+y^n)+\frac{1-a^n}{1-a}t(1+y^{n-2})
\\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}att(1+y^{n-4})+\mathinner{.\,.}\\[8pt]
\quad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\mathinner{.\,.}\frac{1-a^{\frac12(n+3)}}{1-a^{\frac12(n-3)}}\\[8pt]\quad{}a^{\frac18(n-3)(n-5)}t^{\frac12(n-3)}(1+y^3)\\[8pt]
\quad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\mathinner{.\,.}\frac{1-a^{\frac12(n+3)}}{1-a^{\frac12(n-1)}}\\[8pt]\quad{}a^{\frac12.\frac12(n-1)\frac12(n-3)}t^{\frac12(n-1)}(1+y)
\end{gathered}
\]

\Needspace{17\baselineskip}
If, as before, we put $a=xx$ and set the term that is the last here $=Bx^{\frac14}.(y^{\frac12}+y^{-\frac12})$, the series becomes
\[
\begin{gathered}
=B\{x^{\frac14}(y^{\frac12}+y^{-\frac12})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]
+\frac{1-x^{n-1}}{1-x^{n+3}}.\frac{1-x^{n-3}}{1-x^{n+5}}x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\}
\end{gathered}
\]

\SourceLeaf{473}

\Needspace{14\baselineskip}
a series consisting of $\frac12(n+1)$ terms and then terminating. We represent the first $\frac12(n-1)$ factors of our product as follows
\[
\begin{gathered}\frac{y^{\frac12(n-1)}}{x^{\frac14(nn-1)}}.(1+\frac{x^{n-1}}y)(1+\frac{x^{n-3}}y)\\[8pt]\quad{}(1+\frac{x^{n-5}}y)\mathinner{.\,.}(1+\frac{xx}y)\end{gathered}
\]
to which is added
\[
(1+y)(1+xxy)(1+x^4y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\]

\Needspace{23\baselineskip}
Since now
\[
\begin{gathered}
B=\frac{1-x^{n+3}}{1-xx}.\frac{1-x^{n+5}}{1-x^4}.\frac{1-x^{n+7}}{1-x^6}\mathinner{.\,.}\frac{1-x^{2n}}{1-x^{n-1}}.
\\[8pt]\quad{}\frac{x^{\frac14nn-n+\frac34}.y^{\frac12(n-1)}y^{\frac12}}{x^{\frac12nn-n+\frac12}.x^{\frac14}}\\[8pt]
=\frac{1-x^{n+3}}{1-xx}\mathinner{.\,.\,.}\frac{1-x^{2n}}{1-x^{n-1}}.\frac{y^{\frac12n}}{x^{\frac14nn}}
\end{gathered}
\]

\Needspace{29\baselineskip}
the first \textsc{Theorem} yields the following \textsc{third}: \textit{for odd $n$}
\[
\begin{gathered}
x^{\frac14}(y^{\frac12}+y^{-\frac12})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}.x^{\frac94}(y^{\frac32}+y^{-\frac32})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}.x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\\[8pt]
=x^{\frac14}(y^{\frac12}+y^{-\frac12})(1+xxy)(1+x^4y)(1+x^6y)\mathinner{.\,.\,.}(1+x^{n-1}y)\\[8pt]
\quad\times(1+\frac{xx}y)\quad(1+\frac{x^4}y)\quad(1+\frac{x^6}y)\mathinner{.\,.\,.\,.}(1+\frac{x^{n-1}}y)\\[8pt]
\quad\times\frac{1-xx}{1-x^{n+3}}.\frac{1-x^4}{1-x^{n+5}}.\frac{1-x^6}{1-x^{n+7}}\mathinner{.\,.\,.\,.\,.}\frac{1-x^{n-1}}{1-x^{2n}}
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize ONE HUNDRED THEOREMS ON THE NEW TRANSCENDENTAL FUNCTIONS.}

\Needspace{32\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{en-transscendentes-iv-art-4}\centerline{4.}\nobreak\smallskip
If $n$ is allowed to increase to infinity, the series and products of the second and third theorems become infinite series and products. In this form, the \textsc{fourth theorem} is
\[
\begin{gathered}
1+x(y+\frac1y)+x^4(yy+\frac1{yy})+x^9(y^3+\frac1{y^3})+\text{etc. in inf.}\\[8pt]
=(1+xy)(1+\frac xy)(1+x^3y)(1+\frac{x^3}y)\\[8pt]\quad{}(1+x^5y)(1+\frac{x^5}y)\mathinner{.\,.\,.}\\[8pt]
\quad\times(1-xx)(1-x^4)(1-x^6)(1-x^8)\mathinner{.\,.}
\end{gathered}
\]

\Needspace{19\baselineskip}
and \textsc{the fifth}
\[
\begin{gathered}
x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]\quad{}+x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc. in inf.}\\[8pt]
=x^{\frac14}(y^{\frac12}+y^{-\frac12}).(1+xxy)(1+x^4y)(1+x^6y)\mathinner{.\,.}\\[8pt]
\quad\times(1+\frac{xx}y)\quad(1+\frac{x^4}y)\quad(1+\frac{x^6}y)\mathinner{.\,.}\\[8pt]
\quad\times(1-xx)\quad(1-x^4)\quad(1-x^6)\mathinner{.\,.}
\end{gathered}
\]

\SourceLeaf{474}

\Needspace{28\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{en-transscendentes-iv-art-5}\centerline{5.}\nobreak\smallskip
The functions expanded into infinite products by the fourth and fifth theorems are of great importance, and it will be useful to denote them here by special function symbols. We therefore write
\[
P(x,y)=1+x(y+y^{-1})+x^4(yy+y^{-2})+x^9(y^3+y^{-3})+\text{etc.}
\]
\[
\begin{gathered}R(x,y)=x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]\quad{}+x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\end{gathered}
\]
and at the same time
\[
Q(x,y)=1-x(y+y^{-1})+x^4(yy+y^{-2})-x^9(y^3+y^{-3})+\text{etc.}
\]

\Needspace{25\baselineskip}
so that $Q(x,y)=P(-x,y)=P(x,-y)$. The simplest value that can be assigned to $y$ is $1$, and since the corresponding values of our function are of especially great importance and will occur frequently, we write, for brevity, $P(x,1),Q(x,1),R(x,1)$ simply as $Px,Qx,Rx$. We also note that when an exponent refers only to the argument of a function, this is indicated by parentheses, as in $P(x^3)$; without parentheses, it must always be understood to refer to the function, so that $Px^3$ means the same as $(Px)^3$. Thus
\[
\begin{gathered}
Px=1+2x+2x^4+\mathord{.}\\[8pt]
Qx=1-2x+2x^4-\mathord{.}\\[8pt]
Rx=2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathord{.}
\end{gathered}
\]

\Needspace{12\baselineskip}
Finally, in this memoir we shall use the function symbol $F$ to express the infinite product
\[
Fx=(1-x)(1-xx)(1-x^3)(1-x^4)\mathinner{.\,.\,.}
\]

\Needspace{22\baselineskip}
In this notation, the last two theorems take the form
\[
\begin{gathered}\text{4.}\qquad P(x,y)=(1+xy)(1+\frac xy)(1+x^3y)(1+\frac{x^3}y)\\[8pt]\quad{}(1+x^5y)(1+\frac{x^5}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]
\[
\begin{gathered}\text{5.}\qquad R(x,y)=x^{\frac14}(y^{\frac12}+y^{-\frac12})(1+xxy)(1+\frac{xx}y)\\[8pt]\quad{}(1+x^4y)(1+\frac{x^4}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]
And thus, obviously
\[
\begin{gathered}\text{6.}\qquad Q(x,y)=(1-xy)(1-\frac xy)(1-x^3y)(1-\frac{x^3}y)\\[8pt]\quad{}(1-x^5y)(1-\frac{x^5}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]

\SourceLeaf{475}

\Needspace{22\baselineskip}
further, setting $y=1$
\[
\begin{gathered}
7.\quad Px=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)\\[8pt]\quad{}(1+x^5)^2(1-x^6)\mathinner{.\,.\,.}\\[8pt]
8.\quad Qx=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)\\[8pt]\quad{}(1-x^5)^2(1-x^6)\mathinner{.\,.\,.}\\[8pt]
9.\quad Rx=2x^{\frac14}(1+xx)^2(1-xx)\\[8pt]\quad{}(1+x^4)^2(1-x^4)(1+x^6)^2(1-x^6)\mathinner{.\,.}
\end{gathered}
\]

\Needspace{18\baselineskip}
Substituting here $1+x=\dfrac{1-xx}{1-x}$, $1+x^3=\dfrac{1-x^6}{1-x^3}$, etc., transforms these expressions into the following
\[
\begin{gathered}
10.\quad Px=\frac{(Fxx)^5}{(Fx)^2(Fx^4)^2}\\[8pt]
11.\quad Qx=\frac{(Fx)^2}{Fxx}\\[8pt]
12.\quad Rx=2x^{\frac14}\frac{(Fx^4)^2}{Fxx}
\end{gathered}
\]

\Needspace{29\baselineskip}
from this there further follows
\[
\begin{gathered}
13.\quad Px.Qx=(Qxx)^2\\[8pt]
14.\quad Px.Rx=\tfrac12(R\mathord{\surd}{x})^2\qquad\text{or equivalently}
\end{gathered}
\]
\[
Pxx.Rxx=\tfrac12(Rx)^2,\qquad Rxx=\frac{(Rx)^2}{2Pxx}
\]
\[
Qxx(Rx)^2=4x^{\frac12}.(Fx^4)^3\qquad\text{thus}
\]
\[
\begin{gathered}15.\quad Fx\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{Q(x^{\frac12})(Rx^{\frac14})^2}{4x^{\frac18}}}
\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{P(x^{\frac12})Q(x^{\frac12})R(x^{\frac12})}{2x^{\frac18}}}
\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{(Qx)^2R(x^{\frac12})}{2x^{\frac18}}}\end{gathered}
\]

\Needspace{16\baselineskip}
further
\[
\begin{gathered}
16.\quad Px+Qx=2P(x^4)\\[8pt]
17.\quad Px-Qx=2R(x^4)
\end{gathered}
\]
Thus, by multiplication, using 14
\[
18.\quad (Px)^2-(Qx)^2=2(Rxx)^2
\]

\Needspace{14\baselineskip}
If, further, $i$ denotes the imaginary quantity $\mathord{\surd}{-1}$, then
\[
\begin{gathered}
19.\quad Px+iQx=(1+i)Q(ix)\\[8pt]
20.\quad Px-iQx=(1-i)P(ix)
\end{gathered}
\]

\Needspace{12\baselineskip}
Thus, by multiplication

\SourceLeaf{476}

\[
21.\quad (Px)^2+(Qx)^2=2(Pxx)^2
\]
and from multiplying 18 and 21, with the use of 14
\[
22.\quad (Px)^4-(Qx)^4=(Rx)^4
\]

\Needspace{29\baselineskip}
It is therefore seen that $(Pxx)^2$ is the arithmetic mean between $(Px)^2$ and $(Qx)^2$, and since, by 13, the quantity $(Qxx)^2$ represents the geometric mean between these same quantities, and since (\textit{Theor. attract. el. p.}), if two series of quantities
\[
\begin{array}{llll}
m,&m^{\prime},&m^{\prime\prime},&m^{\prime\prime\prime}\mathinner{.\,.\,.}\\[8pt]
n,&n^{\prime},&n^{\prime\prime},&n^{\prime\prime\prime}\mathinner{.\,.\,.}
\end{array}
\]
are connected so that $m^{(\lambda)}$ is always the arithmetic and $n^{(\lambda)}$ the geometric mean between $m^{(\lambda-1)}$ and $n^{(\lambda-1)}$, their common limit is called the arithmetic–geometric mean of $m$, $n$, or of any corresponding pair of quantities in the two series, the following \textsc{Theorem} (23), of the greatest importance, results:

\textit{The arithmetic–geometric mean between $(Px)^2$ and $(Qx)^2$ is always $=1$.}

\Needspace{17\baselineskip}
According to what we have proved at the cited place, it therefore also follows that
\[
24.\quad\text{\textit{the integral}}\qquad
\int\frac{\mathrm{d}\varphi}{\mathord{\surd}{((Px)^4\cos\varphi^2+(Qx)^4\sin\varphi^2)}}
\]
\textit{extended from $\varphi=0$ to $\varphi=2\pi$, $=2\pi$, or also from $\varphi=0$ to $\varphi=\tfrac12k\pi$, where $k$ denotes any integer, $=\tfrac12k\pi$.}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize ONE HUNDRED THEOREMS ON THE NEW TRANSCENDENTAL FUNCTIONS.}

\Needspace{34\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{en-transscendentes-iv-art-6}\centerline{6.}\nobreak\smallskip
To develop further the connection of the arithmetic–geometric mean algorithm with our functions, we first note that if
\[
\begin{gathered}\frac{n}{m}=\frac{(Qx)^2}{(Px)^2}\ \text{and}\ m=\mu Px^2,\\[8pt]\quad{}\qquad n=\mu Qx^2,\\[8pt]\quad{}\qquad mm-nn=\mu\mu(R)^4\end{gathered}
\]
is set, one has

\SourceLeaf{477}

\[
\begin{gathered}
m^{\prime}=\mu(Pxx)^2, n^{\prime}=\mu(Qxx)^2,\\[6pt]m^{\prime}m^{\prime}-n^{\prime}n^{\prime}=\mu\mu(Rxx)^4\\[8pt]
m^{\prime\prime}=\mu(Px^4)^2,n^{\prime\prime}=\mu(Qx^4)^2,\\[6pt]m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime}=\mu\mu(Rx^4)^4\\[8pt]
m^{\prime\prime\prime}=\mu(Px^8)^2,n^{\prime\prime\prime}=\mu(Qx^8)^2,\\[6pt]m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime}=\mu\mu(Rx^8)^4\\[8pt]
m^{\prime\prime\prime\prime}=\mu(Px^{16})^2,n^{\prime\prime\prime\prime}=\mu(Qx^{16})^2,\\[6pt]m^{\prime\prime\prime\prime}m^{\prime\prime\prime\prime}-n^{\prime\prime\prime\prime}n^{\prime\prime\prime\prime}=\mu\mu(Rx^{16})^4
\end{gathered}
\]

\Needspace{18\baselineskip}
etc., or in general
\[
\begin{gathered}m^{(\lambda)}=\mu(Px^{2^\lambda})^2,\\[8pt]\quad{}\qquad
n^{(\lambda)}=\mu(Qx^{2^\lambda})^2,\\[8pt]\quad{}\qquad
m^\lambda m^\lambda-n^\lambda n^\lambda=\mu\mu(Rx^{2^\lambda})^4\end{gathered}
\]

\Needspace{19\baselineskip}
and that $\mu$ is obviously the arithmetic–geometric mean between $m$ and $n$ themselves. Thus, as soon as we are able to determine the value of $x$ corresponding to given values of $m$ and $n$, we shall be able to represent every term of the series
\[
\begin{array}{lll}
m,&m^{\prime},&m^{\prime\prime}\mathinner{.\,.}\\[8pt]
n,&n^{\prime},&n^{\prime\prime}\mathinner{.\,.}
\end{array}
\]
directly, and also to interpolate the series and continue them backwards. The most immediate way to determine $x$ is the following.

\Needspace{22\baselineskip}
It is easily seen that the terms of the series
\[
\begin{gathered}
h=\Bigl(\frac{Rx}{2}\Bigr)^4,\qquad
h^{\prime}=\Bigl(\frac{Rxx}{2}\Bigr)^2,\qquad
h^{\prime\prime}=\frac{Rx^4}{2},\qquad
\\[8pt]\quad{}h^{\prime\prime\prime}=\Bigl(\frac{Rx^8}{2}\Bigr)^{\frac12},\\[8pt]
h^{\prime\prime\prime\prime}=\Bigl(\frac{Rx^{16}}{2}\Bigr)^{\frac14},\qquad
h^{\mathrm{v}}=\Bigl(\frac{Rx^{32}}{2}\Bigr)^{\frac18}\mathinner{.\,.\,.}
\end{gathered}
\]
approach $x$ more and more closely, so that $x$ is their limit. Thus one has
\[
x=h.\frac{h^{\prime}}{h}.\frac{h^{\prime\prime}}{h^{\prime}}.\frac{h^{\prime\prime\prime}}{h^{\prime\prime}}.\frac{h^{\prime\prime\prime\prime}}{h^{\prime\prime\prime}}\mathinner{.\,.\,.}
\]

\Needspace{22\baselineskip}
Now, by 14
\[
\begin{gathered}\frac{h}{h^{\prime}}=(Pxx)^2\ \text{and thus}\ \frac{h^{\prime}}{h^{\prime\prime}}=Px^4,\\[8pt]\quad{}\qquad
\frac{h^{\prime\prime}}{h^{\prime\prime\prime}}=(Px^8)^{\frac12},\\[8pt]\quad{}\qquad
\frac{h^{\prime\prime\prime}}{h^{\prime\prime\prime\prime}}=(Px^{16})^{\frac14}\end{gathered}
\]

\Needspace{15\baselineskip}
Thus
\[
\begin{gathered}
x=\frac{h}{(Pxx)^2.Px^4.(Px^2)^{\frac12}.(Px^{16})^{\frac14}\mathinner{.\,.}}\\[8pt]
=\frac{h}{\dfrac{m^{\prime}}{\mu}.\Bigl(\dfrac{m^{\prime\prime}}{\mu}\Bigr)^{\frac12}.\Bigl(\dfrac{m^{\prime\prime\prime}}{\mu}\Bigr)^{\frac14}.\Bigl(\dfrac{m^{\prime\prime\prime\prime}}{\mu}\Bigr)^{\frac18}\mathinner{.\,.\,.}}
\end{gathered}
\]

\SourceLeaf{478}

\Needspace{20\baselineskip}
we consequently have
\[
\begin{gathered}25.\quad x=\frac{mm-nn}{16m^{\prime}\mu\Bigl(\dfrac{m^{\prime\prime}}{\mu}\Bigr)^{\frac12}.\Bigl(\dfrac{m^{\prime\prime\prime}}{\mu}\Bigr)^{\frac14}.\Bigl(\dfrac{m^{\prime\prime\prime\prime}}{\mu}\Bigr)^{\frac18}\mathinner{.\,.}}\end{gathered}
\]
which may also be written as
\[
\begin{gathered}x=\frac{mm-nn}{16m^{\prime}m^{\prime\prime}}.\Bigl(\frac{m^{\prime\prime}}{m^{\prime\prime\prime}}\Bigr)^{\frac12}.\Bigl(\frac{m^{\prime\prime\prime}}{m^{\prime\prime\prime\prime}}\Bigr)^{\frac14}.\Bigl(\frac{m^{\prime\prime\prime\prime}}{m^{\mathrm{v}}}\Bigr)^{\frac18}\mathinner{.\,.\,.}\end{gathered}
\]
Since the terms $m^{\prime}$, $m^{\prime\prime}$, $m^{\prime\prime\prime}$ approach equality extremely rapidly, $x$ is obtained with the greatest convenience.
\begin{center}\rule{0.25\textwidth}{0.3pt}\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}\fancyhead[L]{\footnotesize CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}\pdfbookmark[0]{Concerning the Theory of the New Transcendental Functions V}{en-transscendentes-v}\hypertarget{en-transscendentes-v}{}\zlabel{en-transscendentes-v}\SourceLeaf{479}

\begin{center}[V.]\par\rule{.10\linewidth}{.3pt}\end{center}

\Needspace{13\baselineskip}
\pdfbookmark[1]{Art. 1}{en-transscendentes-v-art-1}\begin{center}[1.]\par\emph{General Theorem} (1827 Aug. 6)\end{center}
\[
\begin{gathered}P(x,ty).P\Bigl(x,\frac yt\Bigr)=P(xx,tt).P(xx,yy)\\[8pt]\quad{}+R(xx,tt).R(xx,yy)\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{en-transscendentes-v-art-2}\centerline{[2.]}\nobreak\smallskip
The following is easily confirmed by factorization, if
\[
(1+x)(1+x^3)(1+x^5)(1+x^7)\ .\ .\ .\ .=M
\]
is set:
\[
\begin{gathered}
P(ix^{\frac32},\quad ix^{\frac12})=\frac{P(x,1)}{M}\\[8pt]
P(ix^{\frac32},-ix^{\frac12})=\frac{P(x^3,1)}{M}
\end{gathered}
\]

\Needspace{13\baselineskip}
thus, by addition
\[
\begin{gathered}
P(x,1)+P(x^3,1)=2M.P(x^6,-x)\\[8pt]
P(x,1)-P(x^3,1)=2Mx.P(x^6,-x^5)
\end{gathered}
\]

\Needspace{24\baselineskip}
thus
\[
\begin{gathered}
P(x,1)^2-P(x^3,1)^2
\\[8pt]\quad{}=4MMx.F(x^{12}).(1-x)(1-x^5)\\[8pt]\quad{}(1-x^7)(1-x^{11})(1-x^{13})\ .\ .\ .\\[8pt]
\\[8pt]\quad{}=4MMx.\frac{Fx.F(x^6).F(x^{12})}{Fxx.F(x^3)}
\\[8pt]\quad{}=2\surd\frac{pP}{r}\ R^{\frac32}
\end{gathered}
\]

\Needspace{36\baselineskip}
\SourceLeaf{480}

\[
\begin{gathered}
P(x,xt)=\frac{1}{x^{\frac14}\surd t}R(x,t)\\[8pt]
R(x,xt)=\frac{1}{x^{\frac14}\surd t}P(x,t)
\end{gathered}
\]
\[
\begin{gathered}P(x,1)^2.P(x,y)^2=Q(x,1)^2.Q(x,y)^2\\[8pt]\quad{}+R(x,1)^2.R(x,y)^2\end{gathered}
\]
\[
\begin{gathered}
P(x,y).Q(x,y)=Q(xx,1).Q(xx,yy)\\[8pt]
P(x,y)^2+Q(x,y)^2=2P(xx,1).P(xx,yy)\\[8pt]
P(x,y)^2-Q(x,y)^2=2R(xx,1).R(xx,yy)
\end{gathered}
\]
\[
\begin{gathered}P(x,y).P(xx,yy)=P(x^6,1).P(x^3,y^3)
\\[8pt]\quad{}+\tfrac12\{P(x^{\frac23},1)-P(x^6,1)\}.
\{P(x^{\frac13},y)-P(x^3,y^3)\}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{en-transscendentes-v-art-3}\centerline{[3.]}\nobreak\smallskip
\[
\begin{gathered}
P(x^3,1)=P,\qquad Q(x^3,1)=Q,\qquad R(x^3,1)=R\\[8pt]
P(x,1)=p,\qquad Q(x,1)=q,\qquad R(x,1)=r
\end{gathered}
\]
\[
\begin{gathered}
pqr^3.P(x^3,y^3)=pqR.P(x,y)^3\\[8pt]\quad{}+3PQR.P(x,y).Q(x,y)^2\\[8pt]
pq^3r.P(x^3,y^3)=prQ.P(x,y)^3\\[8pt]\quad{}-3PQR.P(x,y).R(x,y)^2
\end{gathered}
\]
\[
\begin{gathered}
3pPQR=r^3Q-q^3R\\[8pt]
3qPQR=r^3P-p^3R\\[8pt]
3rPQR=p^3Q-q^3P
\end{gathered}
\]
\[
3PPQQ=PPqq+ppQQ+ppqq
\]
\[
\begin{gathered}
3pP=\frac{r^3}{R}-\frac{q^3}{Q}=\frac{3Q^3}{q}-\frac{3R^3}{r}\\[8pt]
3qQ=\frac{r^3}{R}-\frac{p^3}{P}=\frac{3P^3}{p}-\frac{3R^3}{r}\\[8pt]
3rR=\frac{p^3}{P}-\frac{q^3}{Q}=\frac{3Q^3}{q}-\frac{3P^3}{p}
\end{gathered}
\]

\Needspace{32\baselineskip}
\[
\begin{gathered}
\frac{r^4+3R^4}{rR}=\frac{q^4+3Q^4}{qQ}=\frac{p^4+3P^4}{pP}\\[8pt]
=4+24xx+24x^6+24x^8\\[8pt]\quad{}+48x^{14}+24x^{18}+24x^{24}+48x^{26}\\[8pt]
=8P(xx,1)P(x^6,1)-4Q(xx,1)Q(x^6,1)\\[8pt]\quad{}\ ?\quad\text{would then be}\\[8pt]
=4\surd(pp+qq)(PP+QQ)-4\surd pqPQ\\[8pt]
=2\surd(pp+qq)(PP+QQ)+2\surd(pp-qq)(PP-QQ)
\end{gathered}
\]

\Needspace{13\baselineskip}
\SourceLeaf{481}

\[
\begin{gathered}
\frac{dp}{p}-\frac{dP}{P}=+\tfrac12qrQR.\frac{dx}{x}\\[8pt]
\frac{dq}{q}-\frac{dQ}{Q}=-\tfrac12prPR.\frac{dx}{x}\\[8pt]
\frac{dr}{r}-\frac{dR}{R}=+\tfrac12pqPQ.\frac{dx}{x}
\end{gathered}
\]

\Needspace{29\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{en-transscendentes-v-art-4}\centerline{[4.]}\nobreak\smallskip
As
\[
x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})+.\ +\ .\ .\ .
\]
is denoted by $R(x,y)$, we also wish to denote
\[
x^{\frac14}(y^{\frac12}-y^{-\frac12})-x^{\frac94}(y^{\frac32}-y^{-\frac32})+.\ -\ .\ .\ .
\]
by $S(x,y)$. Then
\[
iS(x,y)=R(x,-y)
\]

\Needspace{19\baselineskip}
\[
\begin{gathered}
S(x,y)=\frac{\surd[Q(x,1)^2.P(x,y)^2-P(x,1)^2.Q(x,y)^2]}{R(x,1)}\\[8pt]
=\frac{\surd[P(x,1)^2.R(x,y)^2-R(x,1)^2.P(x,y)^2]}{Q(x,1)}
\end{gathered}
\]
\[
\begin{gathered}
R(x,y).S(x,y)=Q(xx,1).S(xx,yy)\\[8pt]
R(x,y)^2+S(x,y)^2=2P(xx,1).R(xx,yy)\\[8pt]
R(x,y)^2-S(x,y)^2=2R(xx,1).P(xx,yy)
\end{gathered}
\]

\Needspace{32\baselineskip}
\[
\begin{gathered}
R(x,y).R(x,z)+S(x,y).S(x,z)\\[8pt]\quad{}=2R(xx,yz).P\Bigl(xx,\frac yz\Bigr)\\[8pt]
R(x,y).R(x,z)-S(x,y).S(x,z)\\[8pt]\quad{}=2R\Bigl(xx,\frac yz\Bigr).P(xx,yz)\\[8pt]
R(x,y).S(x,z)+S(x,y).R(x,z)\\[8pt]\quad{}=2S(xx,yz).Q\Bigl(xx,\frac yz\Bigr)\\[8pt]
R(x,y).S(x,z)-S(x,y).R(x,z)\\[8pt]\quad{}=2S\Bigl(xx,\frac zy\Bigr).Q(xx,yz)
\end{gathered}
\]

\Needspace{22\baselineskip}
If
\[
\Sigma e^{-\theta(k+\alpha)^2}=(\theta,\alpha)
\]
is set, where $k$ ranges over all integers, the theorems are contained in
\[
\begin{gathered}(\theta,2\alpha).(\theta,2\beta)
\\[8pt]\quad{}=(2\theta,\alpha+\beta).(2\theta,\alpha-\beta)
\\[8pt]\quad{}+(2\theta,\alpha+\beta+\tfrac12).(2\theta,\alpha-\beta+\tfrac12)\end{gathered}
\]

\providecommand{\GaussCircleArrow}{\ensuremath{\mathord{\vcenter{\hbox{\setlength{\unitlength}{1pt}\begin{picture}(10,11)\linethickness{.55pt}\put(3.3,3.3){\circle{5.2}}\put(5.1,5.1){\line(1,1){3.2}}\put(5.6,8.3){\line(1,0){2.7}}\put(8.3,5.6){\line(0,1){2.7}}\end{picture}}}}}}

\Needspace{8\baselineskip}
\SourceLeaf{482}
also
\[
(\theta,\alpha)=(\theta,-\alpha)
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}

\Needspace{23\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{en-transscendentes-v-art-5}\centerline{[5.]}\nobreak\smallskip
Set
\[
\begin{gathered}
\cos\theta=\frac{R(x,y)}{P(x,y)}\,.\,\frac{p}{r},
\\[8pt]\quad{}\qquad i\sin\theta=\frac{S(x,y)}{P(x,y)}\,.\,\frac{q}{r}
\\[8pt]
\cos\tfrac12\theta=\frac{R(x^{\frac12},y^{\frac12})}{\surd 2rP(x,y)},
\\[8pt]\quad{}\qquad i\sin\tfrac12\theta=\frac{S(x^{\frac12},y^{\frac12})}{\surd 2rP(x,y)}
\\[8pt]
y=\cos u+i\sin u
\end{gathered}
\]

\Needspace{18\baselineskip}
then
\[
\begin{gathered}
P(x,y)\,\mathrm{d}\theta=pqQ(x,y)\,\mathrm{d}u
\\[8pt]
\mathrm{d}u=\frac{\mathrm{d}\theta}{\surd(p^4-r^4\cos\theta^2)}
=\frac{\mathrm{d}\theta}{\surd(p^4\sin\theta^2+q^4\cos\theta^2)}
\end{gathered}
\]
\[
\begin{gathered}R(x,y)=x^{\frac14}y^{\frac12}P(x,xy),
\\[8pt]\quad{}\qquad S(x,y)=x^{\frac14}y^{\frac12}Q(x,xy)\end{gathered}
\]

\Needspace{22\baselineskip}
If
\[
\sin\psi=\frac{rr}{pp}\cos\theta
\]
is set, then
\[
\begin{gathered}
\cos\psi=\frac{q}{p}\,.\,\frac{Q(x,y)}{P(x,y)},
\qquad \sin\psi=\frac{r}{p}\,.\,\frac{R(x,y)}{P(x,y)}
\\[8pt]
\mathrm{d}u=-\frac{\mathrm{d}\psi}{\surd(r^4-p^4\sin\psi^2)}
\end{gathered}
\]

\Needspace{40\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{en-transscendentes-v-art-6}\centerline{[6.]}\nobreak\smallskip
\[
\begin{gathered}
P(x,y)\,.\,P(x,z)=P(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}+R(xx,yz)\,.\,R(xx,\tfrac{y}{z})\\[8pt]
Q(x,y)\,.\,Q(x,z)=P(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}-R(xx,yz)\,.\,R(xx,\tfrac{y}{z})\\[8pt]
P(x,y)\,.\,Q(x,z)=Q(xx,yz)\,.\,Q(xx,\tfrac{y}{z})\\[8pt]\quad{}+S(xx,yz)\,.\,S(xx,\tfrac{y}{z})\\[8pt]
R(x,y)\,.\,R(x,z)=R(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}+P(xx,yz)\,.\,R(xx,\tfrac{y}{z})
\end{gathered}
\]
\[
\begin{gathered}P(x,y)^2\,.\,P(x,z)^2+S(x,y)^2\,.\,S(x,z)^2
\\[8pt]\quad{}=Q(x,y)^2\,.\,Q(x,z)^2+R(x,y)^2\,.\,R(x,z)^2\end{gathered}
\]

\SourceLeaf{483}

\Needspace{42\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 7}{en-transscendentes-v-art-7}\centerline{[7.]}\nobreak\smallskip
\[
\begin{gathered}
R(x,1)^7\,.\,P(x^7,y^7)=\text{Product of}\quad\frac{Fx^{14}}{(Fx^2)^7}\\[8pt]
\quad .\ R(x,1)\,.\,P(x,y)\\[8pt]
\quad .\ \{R(x,\varepsilon)\,.\,P(x,y)-S(x,\varepsilon)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon\varepsilon)\,.\,P(x,y)-S(x,\varepsilon\varepsilon)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^3)\,.\,P(x,y)-S(x,\varepsilon^3)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^4)\,.\,P(x,y)-S(x,\varepsilon^4)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^5)\,.\,P(x,y)-S(x,\varepsilon^5)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^6)\,.\,P(x,y)-S(x,\varepsilon^6)\,.\,Q(x,y)\}\\[8pt]
=R(x^7,1)\,.\,P(x,y)^7-\ .\ .\ .\ .\ .\ .\ .\ .\ \\[8pt]\quad{}+7\frac{PQR}{pq}\,.\,P(x,y)\,.\,Q(x,y)^6
\end{gathered}
\]

\Needspace{27\baselineskip}
where $\varepsilon^7=1$. The proof uses the following, which is easily established:
\[
\begin{gathered}
P(x,\varepsilon y)\,.\,P(x,\tfrac{y}{\varepsilon})
=P(xx,yy)\,.\,P(xx,\varepsilon\varepsilon)\\[8pt]\quad{}+R(xx,yy)\,.\,R(xx,\varepsilon\varepsilon)\\[8pt]
=\frac{P(x,y)^2+Q(x,y)^2}{2P(xx,1)}\,.\,P(xx,\varepsilon\varepsilon)
\\[8pt]\quad{}+\frac{P(x,y)^2-Q(x,y)^2}{2R(xx,1)}\,.\,R(xx,\varepsilon\varepsilon)\\[8pt]
=P(x,y)^2\,.\,\frac{R(x,\varepsilon)^2}{R(x,1)^2}
-Q(x,y)^2\,.\,\frac{S(x,\varepsilon)^2}{R(x,1)^2}
\end{gathered}
\]

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 8}{en-transscendentes-v-art-8}\centerline{[8.]}\nobreak\smallskip
\[
\begin{aligned}
P(x,1)&=p, & \frac{x\,\mathrm{d}p}{p\,\mathrm{d}x}&=p^{\prime}\\[8pt]
Q(x,1)&=q, & \frac{x\,\mathrm{d}q}{q\,\mathrm{d}x}&=q^{\prime}\\[8pt]
R(x,1)&=r, & \frac{x\,\mathrm{d}r}{r\,\mathrm{d}x}&=r^{\prime}
\end{aligned}
\]

\Needspace{29\baselineskip}
\[
\begin{gathered}
\tfrac12p^{\prime}=x-2xx+4x^3-4x^4+6x^5-8x^6\\[8pt]\quad{}+8x^7-8x^8+13x^9-12x^{10}\ .\ .\\[8pt]
\tfrac12q^{\prime}=-x-2xx-4x^3-4x^4-6x^5-8x^6\\[8pt]\quad{}-8x^7-8x^8-13x^9-12x^{10}\ .\ .\\[8pt]
4r^{\prime}=1+8xx-8x^4+32x^6-40x^8+48x^{10}\\[8pt]\quad{}-32x^{12}+64x^{14}-104x^{16}+104x^{18}\ .\ .
\end{gathered}
\]

\Needspace{22\baselineskip}
The coefficient of $x^{2^\mu a^\alpha b^{\beta}c^\gamma\ .\ .}$, when $a,b,c\ .\ .$ are prime numbers, is
\[
A\frac{a^{\alpha+1}-1}{a-1}\,.\,\frac{b^{\beta+1}-1}{b-1}\,.\,\frac{c^{\gamma+1}-1}{c-1}\ .\ .
\]
[where, for those three series, respectively]
$A=2^\mu(-1)^{\mu+1},\ A=2^\mu,\ A=8(3-2^\mu)$

\Needspace{13\baselineskip}
\SourceLeaf{484}
\[
\begin{gathered}
4p^{\prime}-4q^{\prime}=r^4\\[8pt]
4r^{\prime}-4p^{\prime}=q^4\\[8pt]
4r^{\prime}-4q^{\prime}=p^4
\end{gathered}
\]

\Needspace{30\baselineskip}
\[
\begin{gathered}
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^2}{px^2}
=\frac{\mathrm{d}x}{x}\,.\,\tfrac12(qx)^2\,.\,(rx^2)^2\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^3}{px^3}
=\frac{\mathrm{d}x}{x}\,.\,\tfrac12(qx)\,.\,(rx)\,.\,(qx^3)\,.\,(rx^3)\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^4}{px^4}
=\frac{\mathrm{d}x}{x}\,.\,(qx)\,.\,(px^2)^2\,.\,(rx^4)\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^5}{px^5}
=\frac{\mathrm{d}x}{4x}\,.\,
\frac{r^4qq(pp-3PP)+R^4QQ(25PP-15pp)}{ppqq-5PPQQ}
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}
\providecommand{\GaussCircleArrow}{\ensuremath{\mathord{\vcenter{\hbox{\setlength{\unitlength}{1pt}\begin{picture}(10,11)\linethickness{.55pt}\put(3.3,3.3){\circle{5.2}}\put(5.1,5.1){\line(1,1){3.2}}\put(5.6,8.3){\line(1,0){2.7}}\put(8.3,5.6){\line(0,1){2.7}}\end{picture}}}}}}

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 9}{en-transscendentes-v-art-9}\centerline{[9.]}\nobreak\smallskip
For the $5^{\mathrm{plic.}}$ case, the following holds (Aug. 29)
\[
\begin{aligned}
pp-PP&= A\,.\,\surd\frac{p}{P}, &5PP-pp&=B\surd\frac{P}{p}\\[8pt]
qq-QQ&=-A\,.\,\surd\frac{q}{Q}, &5QQ-qq&=B\surd\frac{Q}{q}\\[8pt]
\GaussCircleArrow\quad rr-RR&=A\,.\,\surd\frac{r}{R},
&5RR-rr&=-B\surd\frac{R}{r}
\end{aligned}
\]

\Needspace{25\baselineskip}
\[
\begin{gathered}AB=-2ppPP+2qqQQ+2rrRR=[16pqrPQR]^{\frac23},
\\[8pt]\quad{}\qquad\frac{A}{B}=\frac{PQR}{pqr}\end{gathered}
\]
\[
A=2^{\frac43}\,.\,\frac{(PQR)^{\frac56}}{(pqr)^{\frac16}},
\qquad B=2^{\frac43}\,.\,\frac{(pqr)^{\frac56}}{(PQR)^{\frac16}}
\]
thus
\[
pp=(QR+qr)\,.\,\mathord{{}^{6}\!\surd}\frac{ppPP}{16qrQR}\quad\text{etc.}
\]
\[
5=-\frac{qr}{QR}+\frac{pr}{PR}+\frac{pq}{PQ}
\]
See further below [Art. 11.]

\Needspace{22\baselineskip}
The derivation uses, among other things,
\[
\begin{gathered}
P(x^5,x^4)\,.\,P(x^5,-xx)
=P(x^{10},-xx)\,.\,P(x^{10},-x^6)\\[8pt]\quad{}+xP(x^{10},-x^4)\,.\,P(x^{10},-x^8)\\[8pt]
P(x^5,-x^4)\,.\,P(x^5,xx)
=P(x^{10},-xx)\,.\,P(x^{10},-x^6)\\[8pt]\quad{}-xP(x^{10},-x^4)\,.\,
P(x^{10},-x^8)
\end{gathered}
\]

\Needspace{24\baselineskip}
\SourceLeaf{485}
thus, by multiplication
\[
\begin{gathered}
Q(x^{10},1)^2\, .\,P(x^{10},-x^8)\, .\,P(x^{10},-x^4)\\[8pt]
\quad=P(x^{10},-xx)^2\, .\,P(x^{10},-x^6)^2\\[8pt]\quad{}-xxP(x^{10},-x^4)^2\, .\,P(x^{10},-x^8)^2
\end{gathered}
\]
\[
\frac{(Fx^{10})^4}{(Fx^{20})^2}
=\frac{(Fx^4)^3(Fx^{10})^2}{Fx^2\, .\,Fx^{20}}
-xx\frac{Fx^2\, .\,(Fx^{20})^3}{Fx^4\, .\,Fx^{10}}
\]

\Needspace{13\baselineskip}
which is identical to \GaussCircleArrow{}, namely
\[
p^{\frac16}q^{\frac16}(\tfrac12r)^{\frac23}
P^{\frac{1}{3}}
Q^{\frac{1}{3}}
(\tfrac12R)^{\frac23}=
\]

\Needspace{28\baselineskip}
It is also easily proved that
\[
\begin{gathered}
pp=PP+4\{x^{\frac15}+x^{\frac{16}5}+x^{\frac{36}5}+x^{\frac{81}5}+\, .\,.\}
\\[8pt]\quad{}\{x^{\frac45}+x^{\frac95}+x^{\frac{49}5}+x^{\frac{64}5}+\, .\,.\}\\[8pt]
=PP+4xP(x^5,x^4)\, .\,P(x^5,xx)\\[8pt]
=PP+4x\surd\{\tfrac pP\, .\,\tfrac{(Fx^{10})^5}{Fxx}\}\\[8pt]
=PP+4\surd\frac pP\, .\,\frac{\left(\frac{PQR}{2}\right)^{\frac56}}{\left(\frac{pqr}{2}\right)^{\frac16}}
\end{gathered}
\]

\Needspace{30\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 10}{en-transscendentes-v-art-10}\centerline{[10.]}\nobreak\smallskip
For trisection, retaining the previous meanings of \(p,P\) etc.
and setting \(P(x^{\frac13},1)=P^{0}\), the following also holds
\[
\begin{gathered}
\left(\frac{3PP-P^{0}P^{0}}{2}\right)^2=p^4-4\left(\frac{pqr}{2}\right)^{\frac43}\\[8pt]
\left(\frac{3QQ-Q^{0}Q^{0}}{2}\right)^2=q^4+4\left(\frac{pqr}{2}\right)^{\frac43}
\end{gathered}
\]
In general, if \(P(x,1),Q(x,1)\) are given and \(P(x^n,1),Q(x^n,1)\) are sought,
where \(n\) is odd, the quantities associated with \(P(x^n,1)\) are
\(\pm\surd\frac1n\, .\,P(x^{\frac1n},1)\)
or \(\pm i\surd\frac1n\, .\,P(x^{\frac1n},1)\), according as \(n\) has the form
\(4k+1\) or \(4k-1\).
The equation is easily found by expanding the sum of the even powers
of the \(n+1\) roots.

\Needspace{34\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 11}{en-transscendentes-v-art-11}\centerline{[11.]}\nobreak\smallskip
If
\[
\begin{gathered}P(x^5,y^5)=\frac{R}{r^5}\, .\,P(x,y)^5
\\[8pt]\quad{}+A\, .\,P(x,y)^3Q(x,y)^2
+\frac{5PQR}{pqr^5}\, .\,P(x,y)Q(x,y)^4\end{gathered}
\]

\SourceLeaf{486}
is set, then also
\[
\begin{gathered}
Q(x^5,y^5)
=\frac{5PQR}{pqr^5}\, .\,P(x,y)^4\, .\,Q(x,y)\\[8pt]
\quad+A\, .\,P(x,y)^2\, .\,Q(x,y)^3
+\frac{R}{r^5}Q(x,y)^5
\end{gathered}
\]

\Needspace{25\baselineskip}
Setting \(y=1\) here gives
\[
\begin{gathered}
Ap^3q^3=Pq-\frac{R}{r^5}\, .\,p^5q
-\frac{5PQR}{r^5}\, .\,q^4\\[8pt]
=Qp-\frac{R}{r^5}\, .\,q^5p
-\frac{5PQR}{r^5}\, .\,p^4
\end{gathered}
\]
from which the earlier equation [Art.\ 9] follows
\[
0=pQr-Pqr+pqR-5PQR
\]
hence
\[
A=\frac{r(p^3P-q^3Q)-(p^4+q^4)R}{ppqqr^5}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}

\Needspace{18\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 12}{en-transscendentes-v-art-12}\centerline{[12.]}\nobreak\smallskip
\textsc{Theorem.} If the imaginary part of \(t\) and \(\frac1t\) lies between \(-i\) and
\(+i\), then the real part of
\[
\left(\frac{Qt}{Pt}\right)^2
\]
is positive.

\noindent\begin{minipage}{.45\linewidth}
To be proved geometrically
\end{minipage}\hfill
\resizebox{.47\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (770,270);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (85,73) -- (727,73);
\draw[line width=2.5bp] (86,221) -- (728,221);
\draw[line width=2.5bp] (92,81) -- (91,213);
\draw[line width=2bp] (101,85) .. controls (112,109) and (115,129.0) .. (100,141.0);
\draw[line width=2bp] (100,151.0) .. controls (115,168.0) and (112,187) .. (101,208);
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (72,52) {\scalebox{4}{\ensuremath{i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (247,38) {\scalebox{4}{\ensuremath{1+i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (62,140) {\scalebox{4}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (386,147) {\scalebox{3.65}{\textbf{Region for }$t$\textbf{ and }$\dfrac1t$}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}

\Needspace{20\baselineskip}
Under this condition, therefore, the arithmetic-geometric mean between
\[
\mu P(\tfrac12t)^2\qquad\qquad\mu Q(\tfrac12t)^2
\]
always taking the geometric mean between \(m,n\) so that
\(\frac{\surd mn}{m}\) has a positive real part, is
\[
=\mu
\]
We call such a mean the simplest mean.

\Needspace{26\baselineskip}
If the simplest A.G.\ mean is, between \(m,n,=\mu\), and that between
\(m,\surd(mm-nn),=\frac\mu t\), then \(t\) is the canon of the ratio
\(\frac nm\), namely

\SourceLeaf{487}
\[
\frac mn=\left(\frac{Qt}{Pt}\right)^2
\]
then the simplest A.G.\ mean between \(m\) and \(-n\) is
\[
=\frac\mu{1+2it}
\]
and the corresponding canon is
\[
=\frac t{1+2it}=\frac1{\frac1t+2i}
\]

\Needspace{19\baselineskip}
The equation
\[
\left(\frac{Qt}{Pt}\right)^2=A
\]
always has one and only one solution in the region
\begin{center}
\resizebox{.48\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (800,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (110,56) -- (757,56);
\draw[line width=2.5bp] (110,204) -- (755,205);
\draw[line width=2.5bp] (117,64) -- (116,196);
\draw[line width=2bp] (126,68) .. controls (137,92) and (140,112.0) .. (125,124.0);
\draw[line width=2bp] (125,134.0) .. controls (140,151.0) and (137,170) .. (126,191);
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (76,37) {\scalebox{3.9}{\ensuremath{\frac12 i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (90,132) {\scalebox{4}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (415,132) {\scalebox{4}{\ensuremath{t}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}

\Needspace{17\baselineskip}
Let \(\alpha\delta-\beta\gamma=1,\)
\(\alpha\equiv\delta\equiv1\ (\mathrm{mod.}\,4),\)
\(\beta,\gamma\) be even
\[
t^{\prime}=i\frac{\alpha t+\beta i}{\gamma t+\delta i}
\]
then
\[
\left(\frac{Qt^{\prime}}{Pt^{\prime}}\right)^2=i^\gamma\left(\frac{Qt}{Pt}\right)^2
\]

\Needspace{28\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 13}{en-transscendentes-v-art-13}\centerline{[13.]}\nobreak\smallskip
Division into fifths
\[
\begin{array}{ll}
a&A\\[8pt]
b&B\\[8pt]
c=\surd(aa-bb)&C=\surd(AA-BB)
\end{array}
\]
\[
2v=-aA+bB+cC
\]
\[
4v=aa-6aA+5AA=-(bb-6bB+5BB)=-(cc-6cC+5CC)
\]
\[
v=-A\surd(AA+v)+B\surd(BB-v)+C\surd(CC-v)
\]

\Needspace{18\baselineskip}
\SourceLeaf{488}

Elimination applied to an equation
\[
\surd a+\surd b+\surd c+\surd d=0
\]
gives
\[
0=\Sigma(a^4-4a^3b-2aabb+4aabc-24abcd)
\]

\Needspace{19\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 14}{en-transscendentes-v-art-14}\centerline{[14.]}\nobreak\smallskip
The $7^{\mathrm{plication}}$ rests on
\[
\begin{gathered}
\relax[a\sin(\varphi+A)+b\sin(3\varphi+B)]^2\sin(\varphi+k)\\[8pt]
=\alpha\sin(\varphi+l)
 +\beta\sin(3\varphi+l)
 \\[8pt]\quad{}+\gamma\sin(5\varphi+l)+\delta\sin(7\varphi+l)
\end{gathered}
\]

\Needspace{28\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 15}{en-transscendentes-v-art-15}\centerline{[15.]}\nobreak\smallskip
For trisection, setting
\[
\surd\frac{q}{p}=n,\qquad \surd\frac{Q}{P}=N
\]
gives
\[
\frac{N^{4}
 -n^{4}}{1-nnNN}
 =2nN,\qquad
\frac{ppQQ-qqPP}{pP-qQ}=2\surd pPqQ
\]

proportional
\begingroup\small\setlength{\arraycolsep}{1.5pt}\[
\begin{array}{c|l||c|l||c|l}
p^4&3\cos\varphi\sin\varphi^3
&q^4&3\cos(60^{0}-\varphi)\sin(60^{0}-\varphi)^3
&r^4&3\cos(120^{0}-\varphi)\sin(120^{0}-\varphi)^3\\[8pt]
P^4&\cos\varphi^3\sin\varphi
&Q^4&\cos(60^{0}-\varphi)^3\sin(60^{0}-\varphi)
&R^4&\cos(120^{0}-\varphi)^3\sin(120^{0}-\varphi)
\end{array}
\]\endgroup

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\footnotesize CONCERNING THE THEORY OF THE NEW TRANSCENDENTAL FUNCTIONS. V.}

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 16}{en-transscendentes-v-art-16}\centerline{[16.]}\nobreak\smallskip
If throughout the interior of a bounded figure
\[
\frac{\mathrm{dd}V}{\mathrm{d}x^2}
+\frac{\mathrm{dd}V}{\mathrm{d}y^2}=0
\]
while on the boundary $V$ is constant $=A$, then necessarily $V=A$ throughout the region as well

\Needspace{20\baselineskip}
Proof. Let $\mathrm{d}M$ be an element of the area and
\[
\begin{gathered}\int\Bigl\{
\Bigl(\frac{\mathrm{d}V}{\mathrm{d}x}\Bigr)^2
+\Bigl(\frac{\mathrm{d}V}{\mathrm{d}y}\Bigr)^2
\\[8pt]\quad{}+\Bigl(\frac{\mathrm{dd}V}{\mathrm{d}x^2}
+\frac{\mathrm{dd}V}{\mathrm{d}y^2}\Bigr)(V-A)
\Bigr\}\mathrm{d}M=\Omega\end{gathered}
\]

\Needspace{25\baselineskip}
\SourceLeaf{489}

If $V$ were not constant, the integral would obviously be \emph{positive}. But the integral is also
\[
\int(V-A)\left(\frac{\mathrm{d}V}{\mathrm{d}x}\mathrm{d}y
-\frac{\mathrm{d}V}{\mathrm{d}y}\mathrm{d}x\right)
\]
taken around the perimeter of the figure, hence $=0$. Since this contradicts the preceding result,
the supposition is inadmissible.

The same applies with three indeterminates.

Various beautiful consequences can be drawn from this.

A point cannot be in stable equilibrium inside a hollow space unless no action occurs anywhere within the entire space,
either in the case of repulsion or in that of attraction.

\Needspace{20\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 17}{en-transscendentes-v-art-17}\centerline{[17.]}\nobreak\smallskip
That there can be no \emph{negative} parts on the periphery of an equilibrium figure
is proved as follows. Suppose $AB$ were negative; then $V-A$ ($A$ being the value
of $V$ on the periphery) would be positive just outside $AB$, and negative beside the other parts. There will therefore be a finite region in which this positive value holds;
let it lie within $ABCDE$; but then, since it is $0$ on the boundary, it would be constant
throughout this region, which is a contradiction.

The same reasoning can be applied in three dimensions.

\Needspace{18\baselineskip}
In three dimensions, for the surface $s$ on which $V=\mathrm{Const.}$, there is also the
beautiful theorem that $\int\frac{\mathrm{d}V}{\mathrm{d}\rho}\mathrm{d}s$,
when $\rho$ is normal to $s$, $=4\pi M$, where $M$ is
the entire mass (presumably always the mass enclosed by such a surface,
thus excluding the mass outside it).

Presumably the theorem holds for \emph{every} enclosing surface, without $V$
needing to be constant.

\Needspace{20\baselineskip}
Let there be two surfaces, one enclosing the other, on which $V$ is constant,
namely $V=A$, $V=B$, respectively; let $\mathrm{d}W$ be an element of the space between them,
and $p$ the force of attraction at each point. Then
\[
\int pp\,\mathrm{d}W=(B-A)\, .\,4\pi M
\]
where $M$ is the mass in the inner region, it being assumed that there is no attracting mass
in the region $W$.

\par\nopagebreak\begin{center}\rule{93.96bp}{0.35pt}\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small THE WONDERFUL PENTAGRAM.}\pdfbookmark[0]{The Wonderful Pentagram}{en-pentagramma}\hypertarget{en-pentagramma}{}\zlabel{en-pentagramma}\SourceLeaf{490}

\begin{center}
\textbf{THE WONDERFUL PENTAGRAM.}

\rule{39.96bp}{0.35pt}
\end{center}

\begin{center}
\resizebox{.94\linewidth}{!}{

}
\end{center}

\Needspace{38\baselineskip}
\SourceLeaf{491}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 1}{en-pentagramma-art-1}\centerline{[1.]}\nobreak\smallskip
\[
\begin{gathered}
\cos 1=\sin 2\, .\,\sin 5\\[8pt]
\cos 2=\sin 3\, .\,\sin 1\\[8pt]
\cos 3=\sin 4\, .\,\sin 2\\[8pt]
\cos 4=\sin 5\, .\,\sin 3\\[8pt]
\cos 5=\sin 1\, .\,\sin 4
\end{gathered}
\]
\[
\begin{gathered}
1=\cos 1\, .\,\operatorname{tang}3\, .\,\operatorname{tang}4\\[8pt]
 =\cos 2\, .\,\operatorname{tang}4\, .\,\operatorname{tang}5\\[8pt]
 =\cos 3\, .\,\operatorname{tang}5\, .\,\operatorname{tang}1\\[8pt]
 =\cos 4\, .\,\operatorname{tang}1\, .\,\operatorname{tang}2\\[8pt]
 =\cos 5\, .\,\operatorname{tang}2\, .\,\operatorname{tang}3
\end{gathered}
\]

\Needspace{23\baselineskip}
\[
\begin{array}{r@{\qquad}rcl}
8.&-\mathrm{d}1&=&\mathrm{d}2\, .\,\cos 4+\mathrm{d}5\, .\,\cos 3\\[8pt]
9.&-\mathrm{d}2&=&\mathrm{d}3\, .\,\cos 5+\mathrm{d}1\, .\,\cos 4\\[8pt]
10.&-\mathrm{d}3&=&\mathrm{d}4\, .\,\cos 1+\mathrm{d}2\, .\,\cos 5\\[8pt]
11.&-\mathrm{d}4&=&\mathrm{d}5\, .\,\cos 2+\mathrm{d}3\, .\,\cos 1\\[8pt]
12.&-\mathrm{d}5&=&\mathrm{d}1\, .\,\cos 3+\mathrm{d}4\, .\,\cos 2
\end{array}
\]
Eliminating $\mathrm{d}5$ from $8$ and $12$ gives
\[
\mathrm{d}1\, .\,\sin 3^2=-\mathrm{d}2\, .\,\cos 4+\mathrm{d}4\, .\,\cos 2\, .\,\cos 3
\]
Eliminating $\mathrm{d}3$ from $9$ and $10$, on the other hand, gives
\[
\mathrm{d}2\, .\,\sin 5^2=-\mathrm{d}1\, .\,\cos 4+\mathrm{d}4\, .\,\cos 1\, .\,\cos 5
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small The Wonderful Pentagram}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{en-pentagramma-art-2}\centerline{[2.]}\nobreak\smallskip
The plane pentagon obtained by the central projection of that spherical pentagon onto an arbitrary plane has the property that the normals drawn from the individual vertices to the opposite side meet at one point (the viewpoint). At the same time, the products of the two parts into which that common intersection divides each normal are equal for all of them.

\providecommand{\EqOverGt}{\mathrel{\substack{=\\>}}}

\Needspace{30\baselineskip}
\SourceLeaf{492}

\begin{center}
\resizebox{.60\linewidth}{!}{

}
\end{center}
\[
\begin{gathered}\cos A=\alpha,\quad \cos B=\varbeta,\quad \cos C=\gamma,\\[9pt]\quad{}\quad \cos D=\delta,\quad \cos E=\varepsilon\end{gathered}
\]

To obtain the vertices expressed by complex integers, let $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime},p^{\prime\prime\prime\prime}$ be five complex integers, namely
\[
p=a+bi,\quad p^{\prime}=a^{\prime}+b^{\prime}i,\quad\text{etc.}
\]
Set
\[
a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime}=(1,3),\quad a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime}=(2,4)\quad\text{etc.}
\]

\Needspace{10\baselineskip}
and take for the vertices
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\resizebox{.98\linewidth}{!}{$\displaystyle \begin{array}{rccccc} & (1,3)(2,4)p, & (2,4)(3,0)p^{\prime}, & (3,0)(4,1)p^{\prime\prime}, & (4,1)(0,2)p^{\prime\prime\prime}, & (0,2)(1,3)p^{\prime\prime\prime\prime}\\[9pt] = & q, & q^{\prime}, & q^{\prime\prime}, & q^{\prime\prime\prime}, & q^{\prime\prime\prime\prime} \end{array}$}
\]\endgroup\par

\Needspace{14\baselineskip}
thus
\[
\begin{gathered} q=(a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime})(a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime})a \\[9pt]\quad{}+(a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime})(a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime})bi\\[9pt] \qquad\text{and so on} \end{gathered}
\]
Then
\[
\begin{gathered} q^{\prime}-q=(ba^{\prime}-ab^{\prime})(2,4)(b^{\prime\prime\prime}-a^{\prime\prime\prime}i)\\[9pt]\quad{}=-(ba^{\prime}-ab^{\prime})(2,4)p^{\prime\prime\prime}i\\[9pt] \qquad\text{and so on} \end{gathered}
\]

\Needspace{24\baselineskip}
\SourceLeaf{493}

The intersection of $qq^{\prime}$ with $oq^{\prime\prime\prime}$ has the complex number $=$
\[
Q^{\prime\prime\prime}=\frac{(1,3)(2,4)(3,0)}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}}p^{\prime\prime\prime} \quad\text{etc.}
\]
The product mentioned above becomes
\[
\begin{gathered}  =-(0,2)(1,3)(2,4)(3,0)(4,1)\\[9pt] Q^{\prime\prime\prime}-q=\frac{(1,3)(2,4)(ba^{\prime\prime\prime}-ab^{\prime\prime\prime})}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}} (b^{\prime\prime\prime}-a^{\prime\prime\prime}i)\\[9pt] q^{\prime}-Q^{\prime\prime\prime}=\frac{(2,4)(3,0)(a^{\prime}b^{\prime\prime\prime}-b^{\prime}a^{\prime\prime\prime})}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}} (b^{\prime\prime\prime}-a^{\prime\prime\prime}i) \end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small The Wonderful Pentagram}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{en-pentagramma-art-3}\centerline{[3.]}\nobreak\smallskip
The relations between the sides of the spherical pentagon are as follows
\begingroup\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{cccc} \multicolumn{3}{c}{\text{Squares of}}&\text{Equations}\\[9pt] \text{Tangents}&\text{Secants}&\text{Cosecants}&\\[9pt] \alpha&\gamma\delta&\frac{\gamma\delta}{\alpha}&1+\alpha=\gamma\delta\\[9pt] \beta&\delta\varepsilon&\frac{\delta\varepsilon}{\beta}&1+\beta=\delta\varepsilon\\[9pt] \gamma&\varepsilon\alpha&\frac{\varepsilon\alpha}{\gamma}&1+\gamma=\varepsilon\alpha\\[9pt] \delta&\alpha\beta&\frac{\alpha\beta}{\delta}&1+\delta=\alpha\beta\\[9pt] \varepsilon&\beta\gamma&\frac{\beta\gamma}{\varepsilon}&1+\varepsilon=\beta\gamma \end{array}
\]\endgroup
These equations are not independent; indeed, the following identity holds:
\[
\begin{gathered} (1+\gamma)(1+\beta-\delta\varepsilon) -(1+\beta)(1+\gamma-\varepsilon\alpha) \\[9pt]\quad{}=\varepsilon\{(1+\beta)\alpha-(1+\gamma)\delta\}\\[9pt] \\[9pt]\quad{}=\varepsilon\{(\alpha\beta-\delta-1)-(\gamma\delta-\alpha-1)\} \end{gathered}
\]
and in a similar way the fifth is derived from three of the others.

\Needspace{16\baselineskip}
From two of the quantities $\alpha,\beta,\gamma,\delta,\varepsilon$ the others follow
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\begin{array}{llll} \beta=\frac{1+\alpha+\gamma}{\alpha\gamma}, &\beta=\frac{1+\delta}{\alpha}, &\gamma=\frac{1+\alpha}{\alpha\beta-1}, &\beta=\frac{1+\varepsilon}{\alpha\varepsilon-1}\\[9pt] \delta=\frac{1+\alpha}{\gamma}, &\gamma=\frac{1+\alpha}{\delta}, &\delta=\alpha\beta-1, &\gamma=\alpha\varepsilon-1\\[9pt] \varepsilon=\frac{1+\gamma}{\alpha}, &\varepsilon=\frac{1+\alpha+\delta}{\alpha\delta}, &\varepsilon=\frac{1+\beta}{\alpha\beta-1}, &\delta=\frac{1+\alpha}{\alpha\varepsilon-1} \end{array}
\]\endgroup\par

\Needspace{24\baselineskip}
Example

\SourceLeaf{494}

\[
\begin{array}{lccrrr} &\cos^{2}&\sin^{2}&&&\\[9pt] \alpha=9&\frac{1}{10}&\frac{9}{10}&71^{0}&33^{\prime}&56^{\prime\prime}\\[9pt] \beta=\frac{3}{2}&\frac{3}{5}&\frac{2}{5}&39&13&54\\[9pt] \gamma=2&\frac{1}{3}&\frac{2}{3}&54&44&7\\[9pt] \delta=5&\frac{1}{6}&\frac{5}{6}&65&54&19\\[9pt] \varepsilon=\frac{1}{3}&\frac{3}{4}&\frac{1}{4}&30&0&0 \end{array}
\]
A beautiful equation
\[
\begin{gathered}3+\alpha+\beta+\gamma+\delta+\varepsilon =\alpha\beta\gamma\delta\varepsilon \\[9pt]\quad{}=\surd(1+\alpha)(1+\beta)(1+\gamma)(1+\delta)(1+\varepsilon)\end{gathered}
\]
\par The area of the spherical pentagon is $360^{0}$ minus the sum of the sides.
If the sum is set $=S$ and
\[
(1+i\surd\alpha)(1+i\surd\beta)(1+i\surd\gamma) (1+i\surd\delta)(1+i\surd\varepsilon)=A+Bi
\]
then:
\[
\begin{gathered} A=\alpha\beta\gamma\delta\varepsilon.\cos S\\[9pt] B=\alpha\beta\gamma\delta\varepsilon.\sin S \end{gathered}
\]

\Needspace{24\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{en-pentagramma-art-4}\centerline{[4.]}\nobreak\smallskip
\[
\begin{gathered} G(\alpha x+\beta y+\gamma z)^2 +G^{\prime}(\alpha^{\prime}x+\beta^{\prime}y+\gamma^{\prime}z)^2 \\[9pt]\quad{}+G^{\prime\prime}(\alpha^{\prime\prime}x+\beta^{\prime\prime}y+\gamma^{\prime\prime}z)^2\\[9pt] \quad=Axx+Byy+Czz+2ayz+2bxz+2cxy \end{gathered}
\]
\[
\begin{array}{rrrr} (A-G)\alpha+&c\beta+&b\gamma&=0\\[9pt] c\alpha+&(B-G)\beta+&a\gamma&=0\\[9pt] b\alpha+&a\beta+&(C-G)\gamma&=0 \end{array}
\]
\[
\begin{gathered}\{a(A-G)-bc\}\alpha\\[9pt]\quad{}=\{b(B-G)-ac\}\beta\\[9pt]\quad{}=\{c(C-G)-ab\}\gamma\end{gathered}
\]
\[
\frac{bc}{a(A-G)-bc}+\frac{ac}{b(B-G)-ac} +\frac{ab}{c(C-G)-ab}+1=0
\]
\[
\begin{gathered}(A-G)(B-G)(C-G)+2abc\\[9pt]\quad{}=aa(A-G)+bb(B-G)+cc(C-G)\end{gathered}
\]
\[
\alpha\alpha=\frac{1}{1+ \left(\frac{a(A-G)-bc}{b(B-G)-ac}\right)^2+ \left(\frac{a(A-G)-bc}{c(C-G)-ab}\right)^2}
\]

\Needspace{22\baselineskip}
\SourceLeaf{495}

If one sets
\[
\frac{bc}{a(A-x)-bc}+\frac{ac}{b(B-x)-ac}+\frac{ab}{c(C-x)-ab}+1=\Omega
\]
then, identically,
\[
\begin{gathered} \{a(A-x)-bc\}\,\{b(B-x)-ac\}\,\{c(C-x)-ab\}\,\Omega\\[9pt] =-abc(x-G)(x-G^{\prime})(x-G^{\prime\prime}) \end{gathered}
\]

\Needspace{24\baselineskip}
If one differentiates and, after differentiation, sets $x=G$, then
\[
\begin{gathered} \{a(A-G)-bc\}\,\{b(B-G)-ac\}\{c(C-G)-ab\}\\[9pt] \times abc\Bigl\{\frac{1}{(a(A-G)-bc)^2}+\frac{1}{(b(B-G)-ac)^2}\\[9pt]\quad{}+\frac{1}{(c(C-G)-ab)^2}\Bigr\}\\[9pt] =abc(G-G^{\prime})(G-G^{\prime\prime}) \end{gathered}
\]
from which
\[
\alpha=\surd{\frac{[b(B-G)-ac][c(C-G)-ab]}{[a(A-G)-bc](G-G^{\prime})(G-G^{\prime\prime})}}
\]

The deductions require modification if one of the quantities $a,b,c$
vanishes. The first equation above for $G$ would then be an identity.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small The Wonderful Pentagram}
\providecommand{\EqOverGt}{\mathrel{\substack{=\\>}}}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{en-pentagramma-art-5}\centerline{[5.]}\nobreak\smallskip
Equation of the points on the conical surface containing the points $(1)(2)(3)(4)(5)$; the vertex of the cone is at the center of the sphere, which is also the origin of coordinates. The $x$ axis passes through the point $(3)$, so the $yz$ plane passes through $(1)$ and $(5)$, and the $y$ axis passes through $(1)$
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c} &x&y&z\\[9pt] (3)&1&0&0\\[9pt] (4)&\cos1&0&\sin1\\[9pt] (5)&0&\cos3&\sin3\\[9pt] (1)&0&1&0\\[9pt] (2)&\cos5&\cos4&-\cos3\mathord{.}\sin5 \end{array}
\]
Equation
\[
(z\mathord{.}\cos1-x\mathord{.}\sin1)(z\mathord{.}\cos3-y\mathord{.}\sin3)\cos2=xy
\]

\Needspace{24\baselineskip}
\SourceLeaf{496}

or
\[
zz=xz\surd{\alpha}+yz\surd{\gamma}+\frac{1+\alpha+\gamma}{\surd{\alpha\gamma}}xy
\]
By changing the coordinate planes, it can be put in the form
\[
z^{\prime}z^{\prime}=Lx^{\prime}x^{\prime}+My^{\prime}y^{\prime}
\]
If one solves the equation
\[
t(2t-1)^2=\alpha\beta\gamma\delta\varepsilon(t-1)
\]
which has one negative $(G)$ and two positive roots $(G^{\prime},G^{\prime\prime})$, then
\[
\begin{gathered} Gz^{\prime}z^{\prime}+G^{\prime}x^{\prime}x^{\prime}+G^{\prime\prime}y^{\prime}y^{\prime}=0\\[9pt] GG^{\prime}G^{\prime\prime}=-\tfrac14\alpha\beta\gamma\delta\varepsilon\\[9pt] \qquad(G-1)(G^{\prime}-1)(G^{\prime\prime}-1)=-\tfrac14\\[9pt] (2G-1)(2G^{\prime}-1)(2G^{\prime\prime}-1)=-\alpha\beta\gamma\delta\varepsilon \end{gathered}
\]

\Needspace{18\baselineskip}
For the example above
\[
t(2t-1)^2=20(t-1)
\]
Roots\quad
$-2{,}1973145,\quad+1{,}06931815,\quad+2{,}1279965$

If one sets
\[
\alpha\beta\gamma\delta\varepsilon=\omega\quad\text{and}\quad \surd{\frac{(18\omega+1)^2}{(3\omega+1)^{3}}}=\cos3\psi
\]
then
\[
t=\tfrac13-\tfrac13\cos\psi\mathord{.}\surd{(3\omega+1)}
\]

\Needspace{44\baselineskip}
The behavior of the cubic equation
\[
\frac{t(2t-1)^2}{t-1}=\alpha\beta\gamma\delta\varepsilon
\]
(which is most conveniently solved with \textsc{Weidenbach}'s table, where for
$\frac{1-x}{1+x}=y$
one must seek $\frac{1}{yxx}=\alpha\beta\gamma\delta\varepsilon$, after which
$2t-1=\frac1x$ results) is seen in the following table

\SourceLeaf{497}

\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\resizebox{.84\linewidth}{!}{$\displaystyle \begin{array}{r@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\quad}r} t&\alpha\beta\gamma\delta\varepsilon&t&\alpha\beta\gamma\delta\varepsilon&t&\alpha\beta\gamma\delta\varepsilon\\[9pt] \infty&\infty&+1.9&+16.6&+1.0&\infty\\[9pt] +10&+400.9&+1.8&+15.2&\mathord{.}\ \mathord{.}\ \mathord{.}\ \mathord{.}\ \mathord{.}&\text{negative}\\[9pt] +9&+325.1&+1.7&+14.0&-1.0&\infty\\[9pt] +8&+257.1&+1.6&+12.9&-1.618034&+11.0901699\\[9pt] +7&+197.2&+1.5&+12.0&-2&+16.7\\[9pt] +6&+145.2&+1.4&+11.34&-3&+36.7\\[9pt] +5&+101.2&+1.309017&+11.0901699&-4&+64.8\\[9pt] +4&+65.3&+1.3&+11.09&-5&+100.8\\[9pt] +3&+37.5&+1.2&+11.76&-\infty&\infty\\[9pt] +2&+18&+1.1&+15.84&& \end{array}$}
\]\endgroup\par

\Needspace{9\baselineskip}
Thus, for three real roots to exist, one must have
$\alpha\beta\gamma\delta\varepsilon\EqOverGt11.0901699$
or $\frac{11}{2}+\frac{\surd{125}}{2}$; the limiting values for $t$ are therefore:
$+1.309017=\frac{3+\surd5}{4}$ and $-1.618034=-\frac{1+\surd5}{2}$.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small The Wonderful Pentagram}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{en-pentagramma-art-6}\centerline{[6].}\nobreak\smallskip
\noindent\hspace*{2em}$A,\,B,\,C,\,D,\,E$\quad the vertices of the polygon\par
\noindent\hspace*{2em}$a,\quad b,\quad c,\quad d,\quad e$\quad poles of the diagonals\par
\noindent\hspace*{2em}$0,\quad1,\quad2$\quad the three principal axes corresponding to the roots
$G,G^{\prime},G^{\prime\prime}$ of the equation
\[
\begin{gathered}\frac{t(2t-1)^2}{t-1}\\[9pt]\quad{}=(\operatorname{tang}AB\mathord{.}\operatorname{tang}BC\mathord{.}\operatorname{tang}CD\mathord{.}\operatorname{tang}DE\mathord{.}\operatorname{tang}EA)^2\end{gathered}
\]
where the negative root may be taken for $G$; so that
\[
Guu++G^{\prime}u^{\prime}u^{\prime}+G^{\prime\prime}u^{\prime\prime}u^{\prime\prime}=0
\]
if $u$ denotes the coordinates of any one of the points $A,B,C,D,E$, and thus also $uu+u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime\prime}=1$.

\Needspace{18\baselineskip}
The source of the principal propositions is contained in the two equations
\[
\begin{gathered} \text{I.}\qquad\cos0A\mathord{.}\cos0b=-\frac{\operatorname{tang}EA\mathord{.}(2G-1-\operatorname{tang}AB^2)}{4(G-G^{\prime})(G-G^{\prime\prime})}\\[9pt] \text{II.}\qquad\cos0A\mathord{.}\cos0C=-\frac{2G-1-\frac{1}{\sin DE^2}}{4\cos BC\mathord{.}\cos AB(G-G^{\prime})(G-G^{\prime\prime})} \end{gathered}
\]

\Needspace{44\baselineskip}
\SourceLeaf{498}

Equation I represents 30 equations, whereas II represents 15, since all permutations of the axes and the vertices are allowed. More elegantly still
(in the initial notation, where $\alpha=\operatorname{tang}CD^2$ etc.)
\begingroup\small\setlength{\arraycolsep}{3pt}\[
\resizebox{.95\linewidth}{!}{$\displaystyle \begin{array}{ll} \mathrm{I.}&\left\{\begin{aligned} \cos 0C\mathbin{.}\cos 0d&=\frac{1+\alpha-2G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\varepsilon=\mathfrak{A}\mathbin{.}\surd\varepsilon\\[9pt] \cos 0D\mathbin{.}\cos 0c&=\frac{1+\alpha-2G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\beta=\mathfrak{A}\mathbin{.}\surd\beta \end{aligned}\right.\\[18pt] \mathrm{II.}&\displaystyle \cos 0B\mathbin{.}\cos 0E=\frac{2\alpha+1-2\alpha G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\beta\varepsilon=\mathfrak{a}\mathbin{.}\surd\beta\varepsilon \end{array}$}
\]\endgroup

\Needspace{28\baselineskip}
The ten equations I can only count as nine, since multiplying five yields the same result as multiplying the five others.
There must therefore be four equations of condition between the 10 quantities $\mathfrak{A},\mathfrak{a},\mathfrak{B},\mathfrak{b}$ etc., which are most elegantly represented as follows
\[
\begin{gathered} \beta\mathfrak{b}\mathfrak{c}\mathfrak{C}=\varepsilon\mathfrak{e}\mathfrak{d}\mathfrak{D},\\[9pt] \gamma\mathfrak{c}\mathfrak{d}\mathfrak{D}=\alpha\mathfrak{a}\mathfrak{e}\mathfrak{E}\quad\text{etc. or also}\\[9pt] \beta\mathfrak{a}\mathfrak{A}\mathfrak{C}=\gamma\mathfrak{d}\mathfrak{B}\mathfrak{D},\\[9pt] \gamma\mathfrak{b}\mathfrak{B}\mathfrak{D}=\delta\mathfrak{e}\mathfrak{C}\mathfrak{E}\quad\text{etc.} \end{gathered}
\]
But
\[
\begin{gathered}\cos 0A^2=\frac{\mathfrak{e}\mathfrak{a}\mathfrak{b}}{\mathfrak{c}\mathfrak{d}}\mathbin{.}\alpha =\frac{\mathfrak{D}\mathfrak{b}\gamma}{\mathfrak{E}} =\frac{\mathfrak{C}\mathfrak{c}\delta}{\mathfrak{B}}\quad\text{etc.,} \\[9pt]\quad{}\qquad\cos 0a^2=\frac{\mathfrak{C}\mathfrak{D}}{\mathfrak{a}}\quad\text{etc.}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small The Wonderful Pentagram}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 7}{en-pentagramma-art-7}\centerline{[7.]}\nobreak\smallskip
1843. April 20. The eccentric anomalies $\varphi,\varphi^{\prime},\varphi^{\prime\prime},\varphi^{\prime\prime\prime},\varphi^{\prime\prime\prime\prime}$ of the points
$A,B,C,D,E$ are connected by the equations (with $G$ regarded as negative)
\[
\begin{gathered} \frac{\sin\frac12(\varphi^{\prime\prime\prime}+\varphi^{\prime\prime})}{\cos\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} =\frac{G}{G^{\prime\prime}}\mathbin{.}\sin\varphi,\\[9pt]\quad{}\qquad \frac{\cos\frac12(\varphi^{\prime\prime\prime}+\varphi^{\prime\prime})}{\operatorname{cso}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} =\frac{G}{G^{\prime\prime}}\mathbin{.}\cos\varphi\\[9pt] \frac{\sin\frac12(\varphi^{\prime}+\varphi^{\prime\prime\prime\prime})}{\cos\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})} =\surd\frac{G(G-1)}{G^{\prime\prime}(G^{\prime\prime}-1)}\mathbin{.}\sin\varphi \\[9pt]\quad{}=\frac{G(2G-1}{G^{\prime\prime}(2G^{\prime\prime}-1)}\sin\varphi\\[9pt] \frac{\cos\frac12(\varphi^{\prime}+\varphi^{\prime\prime\prime\prime})}{\cos\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})} =\surd\frac{G(G-1)}{G^{\prime}(G^{\prime}-1)}\mathbin{.}\cos\varphi \\[9pt]\quad{}=\frac{G(2G-1)}{G^{\prime}(2G^{\prime}-1)}\cos\varphi \end{gathered}
\]

\Needspace{30\baselineskip}
The relations between the angles $\varphi^{0},\varphi^{\prime},\varphi^{\prime\prime}$ are most simply represented as follows; on setting $\surd\frac{G^{\prime}}{G^{\prime}-1}=\xi$, $\surd\frac{G^{\prime\prime}}{G^{\prime\prime}-1}=\eta$, the result is $\xi\eta=$
\[
\begin{gathered}\frac{\operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{0})}{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime})}{\operatorname{tang}\frac12(\varphi^{0}-\varphi^{\prime\prime\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{0})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{0}-\varphi^{\prime\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{\prime})}\end{gathered}
\]
for $\frac{\xi\eta+1}{\xi\eta-1}$ there is a similar expression, which is easily derived from this.

\begin{landscape}
\SourceLeaf{499}

Numerically
\par\nopagebreak
\begingroup\small\relax\setlength{\arraycolsep}{2pt}\[
\resizebox{.98\linewidth}{!}{$\displaystyle \begin{array}{r@{\;}c@{\;}rrr@{\quad}rrr@{\quad}rrr@{\quad}rrr} &&&&&&&&&&&\log\operatorname{tang}&\log\operatorname{tang}&\log\Delta\\[9pt] \varphi^{0}&=&50^{0}&29^{\prime}&20^{\prime\prime}&80^{0}&54^{\prime}&55^{\prime\prime}&49^{0}&13^{\prime}&4^{\prime\prime}&0.79616&0.06418&9.81007\\[9pt] \varphi^{\prime}&=&92&56&38&55&49&27&15&16&12.5&0.16814&9.43617&9.182\\[9pt] \varphi^{\prime\prime}&=&162&8&14&83&48&52&59&41&16.5&0.96505&0.23313&9.97901\\[9pt] \varphi^{\prime\prime\prime}&=&260&34&22&64&29&16.5&21&13&39&0.32127&9.58931&9.33515\\[9pt] \varphi^{\prime\prime\prime\prime}&=&291&6&47&74&57&29&34&35&48&0.57068&9.83871&9. \end{array}$}
\]\endgroup\par

\hfill $0.73196=\log\xi\eta$\hspace*{.12\textwidth}\par

\end{landscape}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 8}{en-pentagramma-art-8}\centerline{[8.]}\nobreak\smallskip
The $\varphi,\varphi^{\prime},\varphi^{\prime\prime},\varphi^{\prime\prime\prime},\varphi^{\prime\prime\prime\prime}$ are precisely the amplitudes of five transcendental arguments increasing by $\frac45K$ (in the sense of \textsc{Jacobi},
p.\,31), where the modulus $k$
\[
\begin{gathered}=\surd\frac{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{G^{\prime\prime}G^{\prime\prime}}}{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}} =\sin\mu,\\[9pt]\quad{}\qquad \cos\mu=\surd\frac{\frac{1}{G^{\prime\prime}G^{\prime\prime}}-\frac{1}{GG}}{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}}\end{gathered}
\]
The transcendental argument itself, in indefinite form, is
\[
=\int\frac{x\,\mathrm{d}y-y\,\mathrm{d}x}{\surd(xx+yy)}\mathbin{.} \surd\frac{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}} {\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)xx+\left(\frac{1}{G^{\prime\prime}G^{\prime\prime}}-\frac{1}{GG}\right)yy}
\]

\Needspace{23\baselineskip}
$\Delta$ is used in \textsc{Jacobi}’s notation, so that $\Delta\varphi=\surd(1-kk\sin\varphi^2)$,
the following relations hold
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\resizebox{.98\linewidth}{!}{$\displaystyle \begin{array}{c|c|c|c|c} & & &\text{propositional}&\\[9pt] \text{the three quantities}&\text{likewise}&&\text{to the numbers}&\text{or}\\[9pt] \operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})& \operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{0})&\text{etc.}& G(2G-1)\surd\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)& \operatorname{tang}\operatorname{am}\frac45K\\[9pt] \operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})& \operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime\prime})&& -G\surd\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)& \operatorname{tang}\operatorname{am}\frac25K\\[9pt] \Delta\varphi^{0}&\Delta\varphi^{\prime}&&1&1 \end{array}$}
\]\endgroup\par

\par\nopagebreak\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[C]{}
\clearpage\fancyhead[L]{\small REMARKS.}\pdfbookmark[0]{Remarks}{en-final-bemerkungen}\hypertarget{en-final-bemerkungen}{}\zlabel{en-final-bemerkungen}\SourceLeaf{500}
\begin{center}\Large\textbf{REMARKS.}\end{center}
\begin{center}\rule{.09\textwidth}{.4pt}\end{center}

In this third volume of \textsc{Gauss}’s works I have brought together all the treatises and papers from general analysis, specifically from the theory of algebraic functions, Gaussian series and elliptic functions, together with some communications concerning \textsc{Pfaff}’s theorem and the construction of logarithm tables. They comprise a doctoral dissertation (previously printed in quarto); previously published treatises: five in the \textit{‘Commentationes societatis regiae scientiarum Gottingensis’} (quarto), one in the \textit{‘Abhandlungen der Königlichen Gesellschaft der}
\textit{Wissenschaften zu Göttingen’} (quarto) and one in \textsc{Crelle}’s \textit{‘Journal für reine und angewandte Mathematik’} (quarto); also six notices of his own treatises in the \textit{‘Göttingischen Gelehrten Anzeigen}
\textit{und Nachrichten’} (octavo); twelve communications on writings by others in the \textit{‘Göttingischen gelehrten Anzeigen’} (octavo) (unsigned by \textsc{Gauss}, but his authorship confirmed by the records of the Göttingen University Library), in the \textit{‘Monatlichen Correspondenz zur Beförderung der Erd-}
\textit{und Himmels-Kunde herausgegeben vom Freiherrn \textsc{von Zach}’} (octavo), and in the \textit{‘Astronomischen Nachrichten}
\textit{herausgegeben von \textsc{Schumacher}’} (quarto); and also two explanations, in the \textit{‘Monatlichen Correspondenz’} and in \textsc{Vega}’s \textit{‘Sammlung von Hülfstafeln’} (quarto), of the Gaussian addition and subtraction logarithm tables. I have not had these tables themselves reprinted here, since they are very widely available and the format of these works would be inconvenient for using such tables.

In editing I have followed the same principles as in the earlier volumes. To make the subjects in so extensive a volume easier to survey, the principal theorems are distinguished typographically in the same way. To make both the earlier editions and the present one easier to use, in references to writings not contained in this volume I have given their own titles instead of the place of publication, and the article numbers instead of the page numbers. On page 20, in lines 15 and 16, in accordance with a handwritten remark, \textit{‘objectionem secundam et quar\SourceLeaf{501}%
tam’} has been put instead of \textit{‘objectionem tertiam et quartam’}, and in line 19 likewise \textit{‘objectionem tertiam’} instead of \textit{‘objectionem}
\textit{primam’}. Otherwise the present edition differs from the earlier editions of the same writings only by the correction of some printing errors, for which I was able in part to use \textsc{Gauss}’s original manuscripts.

From the manuscript estate I have included the notes attached to pages 30 and 112, the second part of the treatise \textit{‘Disquisitiones generales circa seriem infinitam etc.’}, a detailed treatise on interpolation with some additions explained in my remarks on page 328 and following, and a series of treatises concerning elliptic functions.

Here, as previously, I have had the manuscript records printed without alteration apart from the correction of insignificant slips of the pen, and have marked off my insertions by [brackets]. With the exception of the \textit{‘Fortsetzung der Untersuchungen über das arithmetisch-geometrische Mittel’}, these insertions consist only of short sentences. I have brought together the historical information and necessary additions concerning the posthumous papers on hypergeometric series and interpolation in the remarks immediately following those treatises.

\bigskip
The Royal Society of Sciences at Göttingen wished \textsc{Riemann} to edit \textsc{Gauss}’s works on elliptic functions, and the manuscripts were handed over to him for that purpose. Unfortunately he left neither a written nor an oral communication from these studies. Only after \textsc{Riemann}’s regrettably early death, and after this third volume had been printed apart from that portion, was I able to take over the Gaussian manuscripts for my own editorial work.

\bigskip
\textsc{Gauss} published only part of his investigations of the functions we now call elliptic: an application of this theory to higher arithmetic in the \textit{Summatio quarundam serierum singularium}, 1808 \textit{September}, and an application to the determination of the secular perturbations of the planets in the \textit{Determinatio attractionis, quam in punctum quodvis positionis datae exerceret planeta, si}
\textit{ejus massa per totam orbitam ratione temporis, quo singulae partes describuntur, uniformiter esset dipertita,} 1818 \textit{January.} He set down the greater part in some incomplete drafts of the beginnings of various treatises and in numerous records of individual formulas scattered very widely among other work. I have arranged these investigations from the manuscript estate here in separate groups, according as they start from the algorithm of the arithmetic–geometric mean, or from another algorithm analogous to it and connected with it, or concern the special lemniscatic functions, or, finally, use representations of the general functions by products as an essential aid. The investigation of the \textit{Pentagramma}
\textit{mirificum} is an application of the division of complete elliptic integrals into five parts.

\bigskip
The treatise with the two sections \textit{de origine proprietatibusque generalibus numerorum mediorum arithmetico-geometricorum} and \textit{de functionibus transcendentibus quae ex differentiatione mediorum}
\providecommand{\TStart}{\hspace*{.5em}}\providecommand{\TCont}{\hspace*{1em}}\providecommand{\TD}{\hspace{.3em}.\hspace{.3em}.}
\SourceLeaf{502}
\textit{arithmetico-geometricorum oriuntur} forms the first entry, and a very carefully written one, in a handbook which, as its title states, was used from the year 1800 onwards. Work on this subject will, however, have begun at a much earlier time; according to reports of an oral statement by \textsc{Gauss}, he seems to have known in 1794 the relations between arithmetic–geometric means and the power series whose exponents advance through the square numbers.

The formulas for the algorithm included in Art. 18, page 389, which reduces the new transcendental functions introduced by \textsc{Gauss}, with the squared values of both arguments, to the transcendental functions with the simple argument values, follow immediately in a handbook after an astronomical calculation ending with the words `\textit{completed on 2 May} 1809'. The records of the other investigations of the arithmetic–geometric mean occur partly on individual undated sheets and partly as short entries in the handbooks at places earlier left empty between different kinds of work to make them easier to survey; they permit no certain dating.

As already remarked in Art. 12, I thought it necessary, for the reader’s convenience, to unite these very fragmented investigations in a connected exposition, even at the risk of setting out here some developments which \textsc{Gauss} did not carry out. These include, for example, the derivation of the differential equation for the arithmetic–geometric mean without presupposing the expansion in series and the representation by definite integrals, a derivation which follows on from the investigation carried out in Art. 10 and differs from the first derivation of this kind given by Mr. \textsc{Borchardt}. The question raised in Art. 17 concerning the connection between binary quadratic forms with negative determinants and the new transcendental functions found by \textsc{Gauss} receives its most complete resolution in Mr. \textsc{Kronecker}’s investigations of this subject.

\medskip
For the \textit{lemniscatic functions} we possess the date recorded by \textsc{Gauss} in a handbook: `\textit{We had begun to consider lemniscatic functions} 1797. \textit{January.} 8.' Judging by the paper and the form of the handwriting, the articles of the \textit{first group} of investigations of lemniscatic functions, written on a separate sheet and designated here by me as 1, 2, 3, 4, seem to be the earliest of the records in the estate. The following records of the same first group, assembled here on pages 406--412 under the common heading used by \textsc{Gauss} in several places, `\textit{Einige neue Formeln die Lemniscatischen Functionen betreffend}', belong to a much later time. Their results were probably found much earlier and written down anew, partly as a test of memory and partly in the pursuit of especially elegant formulas, in two handbooks, one of which was begun in `\textit{November} 1801', the other `\textit{in May} 1809 \textit{begun}'. \textsc{Gauss} everywhere denotes the functions sin. lemn. and cos. lemn. by characters formed by contracting \(s\) and \(l\), and \(c\) and \(l\), respectively. Since these characters are not yet available in printing type, I have replaced them here by the words themselves.

\SourceLeaf{503}

Of the investigations chiefly concerning the representation of lemniscatic functions by infinite products and trigonometric series, which I have assembled as a \textit{second group}, the first four articles form the \textit{Scheda prima} of a notebook begun in July 1798 according to its title page. The articles 1, 2, 3 were numbered by \textsc{Gauss} himself; then, in the same notebook, the contents of Art. [4.] [5.], page 415, immediately follow, and after these, with frequent interruptions by astronomical investigations, the portion of the calculations included in Art. [17.], page 431, which is explained in Latin, and the separate portions of the contents of Art. [6.] [7.], page 417,418. The contents of Art. [8.] [9.] [10.], pages 418, 419, and Art. [15.] [16.], pages 423--425, are scattered through a notebook begun in 1799 November. The records of the remaining investigations probably belong to a later time, perhaps with the exception of the division of the whole lemniscatic arc into five parts in Art. [13.]. Apart from the summation formulas for the lemniscatic integral of the second kind reproduced in Art. [14.] and entered in a handbook after 20 February 1817, they are all on separate sheets.

\medskip
The earliest record concerning general elliptic functions preserved in the manuscript estate is probably the treatise \textit{Zur Theorie der neuen Transscendenten} I, begun in November 1799 and printed on pages 433--435. It is scattered among investigations of quite different subjects in a notebook whose title page bears the inscription `\textit{Varia, imprimis de Integrali} \(\displaystyle\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}\), \textit{Novembr.} 1799'.

\medskip
Treatise II, headed `\textit{Zur Theorie der transscendenten Functionen gehörig}', follows immediately in a handbook after the auxiliary tables reproduced in the \textit{Theoria motus corporum coelestium}. These investigations, particularly those concerning division into seven parts, probably belong to the year 1808 and will have occasioned a communication to \textsc{Schumacher}.

\medskip
Treatise III, with the opening words `We arrange the theorems concerning those series and infinite products which belong to the theory of arithmetic–geometric means as follows:', pages 446--460, follows immediately in a handbook after an astronomical calculation to which the remark `completed on 28 April 1809' is attached.

\medskip
Treatise IV, `Hundert Theoreme über die neue Transscendente', pages 461--469, is on individual sheets without any indication of date.

\medskip
Treatise V, pages 470--480, with the opening words `General Theorem', contains the two dates 1827 Aug. 6 and Aug. 29. The last part of this paper probably forms one of \textsc{Gauss}’s earliest preliminary studies for his `Allgemeinen Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte', and suggests that he had recognized the connection of this field with another field of analysis, namely the \SourceLeaf{504}theory of functions with complex arguments, a connection which led \textsc{Riemann} to so fruitful a field of research.

\medskip
The investigation of the \textit{Pentagramma mirificum}, a spherical pentagon whose five diagonals are quadrants, occurs at two separate places in a handbook, with Art.\,[4.] on a separate sheet. What I have designated here as Art.\,[1.] and [2.] was written before 23 January 1836; the other part contains in Art.\,[7.] the date 1843 April 20.

\medskip
Among the investigations of the new transcendental functions assembled under No.\ I there is also the beginning of a treatise headed ‘\textit{Motus solidi a nullis viribus sollicitati}’. The problem is carried there as far as the elliptic integral appearing in the known solution, so that it may be supposed that \textsc{Gauss} had recognized that the equations determining this motion can be expressed in finite form with the aid of the new transcendental functions.

The record of the investigations of the new transcendental functions assembled here under V, with the dates 1827 August 6 and August 29, was probably occasioned by \textsc{Jacobi}’s letters to \textsc{Schumacher}, dated at Königsberg 1827 June 13 and Aug.\ 2. The first gives the algebraic equations for division of elliptic integrals into three and five parts, and the other the equation between the trigonometric tangents of the arguments for transformation of arbitrary degree. These two letters were published in September 1827 in No.\ 123 of the ‘Astronomischen Nachrichten’, but the originals had previously been communicated to \textsc{Gauss}, as is evident from \textsc{Gauss}’s letters to \textsc{Schumacher} of 4 and 19 Aug.\ 1827. \textsc{Jacobi} himself published the proofs of those theorems of his in a letter to \textsc{Schumacher} dated at Königsberg 13 November 1827 and printed in December 1827 in No.\ 127 of the ‘Astronomischen Nachrichten’.

It was not yet at that time, but later in the same year, that \textsc{Abel}’s treatise ‘\textit{Recherches sur les fonctions elliptiques} \S.\ I.\,---\,\S.\ VII.’ appeared in the second issue of the second volume of \textsc{Crelle}’s Journal für reine und angewandte Mathematik. This was probably the work of \textsc{Abel} about which \textsc{Gauss} wrote to \textsc{Schumacher} on 30 May 1828: ‘which, I tell you, has probably anticipated \(\frac{1}{3}\) of my own investigations, and agrees with them in part even in the letters chosen to denote the quantities’.

The following passage from a letter of \textsc{Crelle} to \textsc{Abel} of 15 May 1828 probably refers to the same work: --- --- Here is what Mr.\ \textsc{Gauss} of Göttingen writes to me, whom I had also asked to send me something on elliptic functions, with which, as I have learned, he has been occupied for more than 30 years. ‘Other occupations prevent me for the moment from writing up these investigations. Mr.\ \textsc{Abel} has anticipated me by at least a third. He has just taken precisely the same route from which I set out in 1798. Thus I am not at all surprised that, for the greater part, he has arrived at the same results. Since, moreover, he has shown so much sagacity, penetration and elegance in his derivation, I consider myself thereby excused from writing up my own investigations.’ --- ---

\SourceLeaf{505}

We also possess a statement of \textsc{Gauss} about \textsc{Legendre}. In an undated letter he writes to \textsc{Olbers}: ‘In your last letter [probably the one marked ‘Bremen, 16 Aug.\ 1817, \textit{Received on 25 Aug.}’; the letters of those months are: O. to G., July 17. --- G. to O., Aug.\ 2. --- G. to O., the undated letter excerpted here --- O. to G., Nov.\ 2. --- G. to O., Dec.\ 2.], dearest friend, you asked for my opinion of \textsc{Mossotti}’s method of calculating the orbits of H. K., given in the Milan ephemerides. When I wrote to you recently, the subject was not sufficiently present to my mind, although I had earlier read that paper far enough to form a provisional opinion about it. At that moment my time did not allow me to study the matter properly again at once, and I therefore passed over your question. Since then I have had occasion to read that paper once more and enter further into its true spirit, and today I intend to spend an hour discussing this subject with you.’

‘Inclined, as I have always been, to welcome with affection every new original or inspired thought\HistoricalNote{31}, I was struck at my first reading by the truly new idea in \textsc{Mossotti}’s paper.’ --- ---

\medskip

\medskip
It particularly deserves to be stated that, concerning the theory of division of the lemniscatic arc, the manuscript estate contains nothing beyond the auxiliary propositions offered for it in the present printing, whereas in the work ‘\textit{Disquisitiones arithmeticae}’, issued in July 1801, Art.\ 335 of the seventh section, de aequationibus circuli sectiones definientibus, states: --- ‘Moreover, the principles of the theory which we are about to expound extend much more widely than they are carried here. For they can be applied not only to circular functions, but with equal success to many other transcendental functions, for example to those which depend on the integral \(\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^{4})}\), and furthermore also to various kinds of congruences. But since we are preparing a substantial separate work on those transcendental functions, and congruences will be treated at length in the continuation of the arithmetical investigations, it has seemed appropriate to consider only circular functions here.’ ---

\textsc{Abel} and \textsc{Jacobi} did not find \textsc{Gauss}’s investigations of elliptic functions available to them; they had to discover this field of science anew.

I shall attempt to present the particular relations between \textsc{Gauss}’s work in this field of pure analysis and the work of others in a separate publication, in connection with a history of \textsc{Gauss}’s entire scientific activity, whereas in these remarks appended to his own works I have included only the relevant documented facts.

\par Göttingen, June 1865.
\begin{flushright}
\textsc{Schering}.
\end{flushright}
\begin{center}
\rule{0.27\linewidth}{0.2pt}
\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[C]{}
\providecommand{\TStart}{\hspace*{.5em}}\providecommand{\TCont}{\hspace*{1em}}\providecommand{\TD}{\hspace{.3em}.\hspace{.3em}.}
\clearpage\fancyhead[L]{\small CONTENTS.}\pdfbookmark[0]{Contents}{en-original-inhalt}\hypertarget{en-original-inhalt}{}\zlabel{en-original-inhalt}\SourceLeaf{506}

\begin{center}
\textbf{CONTENTS.}\par
\medskip
\textbf{GAUSS’S WORKS VOLUME III.\quad ANALYSIS.}\par
\medskip
\rule{2em}{0.4pt}
\end{center}
\begingroup\small
\setlength{\tabcolsep}{0pt}
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}

\endgroup
\begin{center}\rule{7em}{0.4pt}\end{center}

\clearpage\fancyhead[L]{}\pdfbookmark[0]{Printer’s Imprint}{en-original-colophon}\hypertarget{en-original-colophon}{}\zlabel{en-original-colophon}\SourceLeaf{509}

\vspace*{0.24\textheight}
\begin{center}
{\large GÖTTINGEN,}\par
\medskip
\textbf{PRINTED AT THE DIETERICH\\UNIVERSITY PRINTING HOUSE}\par
\smallskip
\textsc{W. Fr. Kaestner.}
\end{center}
\clearpage
\endgroup

\clearpage\begingroup\raggedright\small
\section*{References}
\pdfbookmark[0]{References}{en-editorial-references}\hypertarget{en-editorial-references}{}\zlabel{en-editorial-references}
\begin{description}
\item[{\normalfont [WIII]}] Carl Friedrich Gauss. \emph{Werke. Dritter Band}. Issued by the K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen. Dieterichsche Universit\"ats-Druckerei, W.~Fr.~Kaestner, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [DG1866]}] Carl Friedrich Gauss. \emph{Disquisitiones generales circa seriem infinitam \ldots\ Pars prior}. In \emph{Werke. Dritter Band}, pp.~123--162. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [MN1866]}] Carl Friedrich Gauss. \emph{Methodus nova integralium valores per approximationem inveniendi}. In \emph{Werke. Dritter Band}, pp.~163--196. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [M1889]}] Carl Friedrich Gauss. \emph{Carl Friedrich Gauss' Untersuchungen \"uber h\"ohere Arithmetik}. German translation and edition by H.~Maser. Julius Springer, Berlin, 1889. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN373456743}.

\item[{\normalfont [MH1902]}] Carl Friedrich Gauss. \emph{General Investigations of Curved Surfaces of 1827 and 1825}. Translated with notes and a bibliography by James Caddall Morehead and Adam Miller Hiltebeitel. Princeton University Library, Princeton, New Jersey, 1902. Project Gutenberg eBook~36856. \nolinkurl{https://www.gutenberg.org/ebooks/36856}.

\item[{\normalfont [TL1983]}] Carl Friedrich Gauss. \emph{Another new proof of the theorem that every integral rational algebraic function of one variable can be resolved into real factors of the first or second degree} (1815). English translation by Paul Taylor, corrected by Bernard Leak, December 1983. Online edition: August 2003; revision 8~June 2007. \nolinkurl{https://www.paultaylor.eu/misc/gauss.html}.

\item[{\normalfont [GA2025]}] Ulrich G\"ortz. \emph{Algebra, Wintersemester 2021/22}. Lecture notes, Universit\"at Duisburg-Essen, Fakult\"at f\"ur Mathematik, Essen. Version 20~February 2025. Section~3.1, \emph{Ringe, Ringhomomorphismen und Ideale}. \nolinkurl{https://math.ug/a-ws2122/sect0006.html}.

\item[{\normalfont [GL2025]}] Ulrich G\"ortz. \emph{Lineare Algebra~II, Sommersemester 2021}. Lecture notes, Universit\"at Duisburg-Essen, Fakult\"at f\"ur Mathematik, Essen. Version 21~February 2025. Section~18.4, \emph{Quotienten von Ringen nach Idealen}. \nolinkurl{https://math.ug/la2-ss21/sec-quotient-ring.html}.

\item[{\normalfont [M2016]}] Nikolay Moshchevitin. \emph{Eine Bemerkung \"uber positiv definite quadratische Formen und rationale Punkte}. arXiv:1510.06214v3 [math.NT], 9~January 2016. DOI: \nolinkurl{10.48550/arXiv.1510.06214}. \nolinkurl{https://arxiv.org/abs/1510.06214v3}.

\item[{\normalfont [CC0]}] Creative Commons. \emph{CC0~1.0 Universal}. Version~1.0, 2009. \nolinkurl{https://creativecommons.org/publicdomain/zero/1.0/}.

\item[{\normalfont [PDM]}] Creative Commons. \emph{Public Domain Mark~1.0 Universal}. Version~1.0, 2010. \nolinkurl{https://creativecommons.org/publicdomain/mark/1.0/}.

\item[{\normalfont [AR2026]}] R. A. Askey and R. Roy. \emph{Gamma Function}. Chapter 5 in \emph{NIST Digital Library of Mathematical Functions}, F. W. J. Olver, A. B. Olde Daalhuis, D. W. Lozier, B. I. Schneider, R. F. Boisvert, C. W. Clark, B. R. Miller, B. V. Saunders, H. S. Cohl and M. A. McClain (eds.). National Institute of Standards and Technology, Gaithersburg, Maryland. Release 1.2.8, 15 September 2026. \nolinkurl{https://dlmf.nist.gov/5}.

\item[{\normalfont [D1964]}] Philip J. Davis. \emph{Gamma Function and Related Functions}. In Milton Abramowitz and Irene A. Stegun (eds.), \emph{Handbook of Mathematical Functions with Formulas, Graphs, and Mathematical Tables}, Chapter 6, pp. 253--293. National Bureau of Standards Applied Mathematics Series 55. U.S. Government Printing Office, Washington, D.C., 1964. \nolinkurl{https://www.nist.gov/mathematics-statistics/handbook-mathematical-functions-abramowitz-and-stegun}.

\item[{\normalfont [AS1964]}] Milton Abramowitz and Irene A. Stegun (eds.). \emph{Handbook of Mathematical Functions with Formulas, Graphs, and Mathematical Tables}. National Bureau of Standards Applied Mathematics Series 55. U.S. Government Printing Office, Washington, D.C., 1964. \nolinkurl{https://www.nist.gov/mathematics-statistics/handbook-mathematical-functions-abramowitz-and-stegun}.

\item[{\normalfont [W1]}] Carl Friedrich Gauss. \emph{Werke. Erster Band}. Zweiter Abdruck. Herausgegeben von der K\"oniglichen Gesellschaft der Wissenschaften zu G\"ottingen. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1870. \nolinkurl{https://archive.org/details/werkecarlf01gausrich}.
\end{description}\endgroup

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\providecommand{\GaussBetaFont}{}
\GaussNewcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\setlength{\parindent}{1.2em}\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small Ein neuer Beweis}
\fancyfoot[C]{\thepage}\GaussNewcommand{\headrulewidth}{.25pt}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{native-#1}{}\label{native-#1}}
\GaussNewcommand{\Article}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{first-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\HistoricalNote}[1]{\footnote{\csname HistoricalNoteText#1\endcsname}}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\raggedbottom
\GaussNewcommand{\BareRoot}[2][]{\mathord{{}^{#1}\!\surd}#2}
\GaussNewcommand{\SecondArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{second-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\ThirdArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{third-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\FifthArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{fifth-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\SixthArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{sixth-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\SeventhArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{seventh-paper-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\InterpolationArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{interpolation-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\AttractionArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{attraction-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\AGMArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{agm-art-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}
\GaussNewcommand{\slemn}{\operatorname{sin\,lemn}}
\GaussNewcommand{\clemn}{\operatorname{cos\,lemn}}
\GaussNewcommand{\LemnArticle}[1]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{lemn-i-art-#1}\centerline{\textbf{[#1.]}}\nobreak\smallskip}
\GaussNewcommand{\CurvaArticle}[2]{\par\medskip\Needspace{4\baselineskip}\pdfbookmark[1]{Art. #1}{lemn-ii-art-#1}\centerline{#2}\nobreak\smallskip}
\GaussNewcommand{\SourceUncertain}[2]{#1}
\expandafter\def\csname HistoricalNoteText1\endcsname{Unter einer imaginären Größe verstehe ich hier stets eine Größe der Form $a+b\sqrt{-1}$, solange $b$ nicht $=0$ ist. In diesem Sinn haben alle Mathematiker ersten Ranges jenen Ausdruck stets gebraucht. Ich meine, man sollte diejenigen nicht anhören, die eine Größe $a+b\sqrt{-1}$ nur dann imaginär nennen wollen, wenn $a=0$ ist, dagegen unmöglich, wenn nicht $a=0$ ist; denn diese Unterscheidung ist weder nötig noch von irgendeinem Nutzen. --- Sollen imaginäre Größen überhaupt in der Analysis beibehalten werden (was aus mehreren Gründen ratsamer erscheint, als sie abzuschaffen, sofern sie nur hinreichend sicher begründet werden), so muss man sie notwendig als ebenso möglich wie die reellen betrachten. Daher möchte ich die reellen und die imaginären Größen lieber unter der gemeinsamen Bezeichnung \textit{mögliche Größen} zusammenfassen. Dagegen würde ich eine Größe \textit{unmöglich} nennen, die Bedingungen erfüllen soll, die sich selbst bei Zulassung imaginärer Größen nicht erfüllen lassen, jedoch so, dass diese \textit{Ausdrucksweise} dasselbe bedeutet, wie wenn man sagt, eine solche Größe gebe es im gesamten Bereich der Größen nicht. Daraus eine besondere Art von Größen zu bilden, würde ich keineswegs gestatten. Sagt jemand, ein geradliniges gleichseitiges rechtwinkliges Dreieck sei unmöglich, so wird niemand widersprechen. Wollte er aber ein solches unmögliches Dreieck als eine neue Art von Dreiecken betrachten und andere Eigenschaften der Dreiecke darauf anwenden, wer könnte das Lachen zurückhalten? Das hieße mit Worten spielen oder vielmehr sie missbrauchen. --- Zwar haben auch die größten Mathematiker häufig Wahrheiten, die die Möglichkeit der Größen, auf die sie sich beziehen, offenkundig voraussetzen, auf solche angewendet, deren Möglichkeit noch zweifelhaft war. Auch will ich nicht bestreiten, dass derartige Freiheiten meist nur die Form und gleichsam die Hülle der Schlussfolgerungen betreffen, die der Scharfblick eines wahren Mathematikers bald durchdringen kann. Dennoch scheint es ratsamer und der Erhabenheit einer Wissenschaft, die mit Recht als vollkommenstes Muster von Klarheit und Gewissheit gerühmt wird, angemessener, solche Freiheiten entweder ganz zu verbannen oder sie wenigstens sparsamer und nur dort zu gebrauchen, wo auch weniger Geübte erkennen können, dass die Sache ohne ihre Hilfe vielleicht weniger kurz, aber ebenso streng hätte erledigt werden können. --- Im Übrigen will ich nicht bestreiten, dass man das, was ich hier gegen den Missbrauch der unmöglichen Größen gesagt habe, in gewisser Hinsicht auch gegen die imaginären einwenden könnte; doch behalte ich mir deren Verteidigung sowie eine ausführlichere Darstellung dieser ganzen Sache für eine andere Gelegenheit vor.}
\expandafter\def\csname HistoricalNoteText2\endcsname{Es ist zu beachten, dass der ausgezeichnete \textsc{d'Alembert} in seiner eigenen Darstellung dieses Beweises geometrische Betrachtungen benutzt und $X$ als Abszisse, $x$ als Ordinate einer Kurve betrachtet hat (nach der Gewohnheit aller Mathematiker des ersten Teils dieses Jahrhunderts, bei denen der Begriff der Funktion weniger gebräuchlich war). Da jedoch alle seine Schlussfolgerungen, wenn man nur auf ihren wesentlichen Inhalt sieht, auf keinen geometrischen, sondern auf rein analytischen Grundlagen beruhen und die Ausdrücke imaginäre Kurven und imaginäre Ordinaten etwas hart erscheinen und den heutigen Leser leichter befremden können, habe ich hier eine rein analytische Darstellungsform vorgezogen. Diese Anmerkung habe ich hinzugefügt, damit niemand, der den eigentlichen Beweis von \textsc{d'Alembert} mit dieser kurzen Darstellung vergleicht, vermutet, es sei etwas Wesentliches verändert worden.}
\expandafter\def\csname HistoricalNoteText3\endcsname{Bei dieser Gelegenheit bemerke ich nebenbei, dass sehr viele dieser Reihen auf den ersten Blick äußerst stark zu konvergieren scheinen, zum Beispiel größtenteils diejenigen, mit denen der ausgezeichnete \textsc{Euler} im hinteren Teil der \textit{Inst. Calc. Diff.}, Kapitel VI, S. 441--474 die Summe anderer Reihen möglichst genau bestimmt (die übrigen Reihen auf S. 475--478 können nämlich tatsächlich konvergieren). Soweit ich weiß, hat dies bisher niemand bemerkt. Daher wäre sehr zu wünschen, dass deutlich und streng gezeigt würde, warum derartige Reihen, die anfangs sehr schnell, dann allmählich immer langsamer konvergieren und schließlich immer stärker divergieren, dennoch eine nahezu wahre Summe liefern, sofern man nur nicht zu viele Glieder nimmt, und wie weit man eine solche Summe sicher als genau ansehen darf?}
\expandafter\def\csname HistoricalNoteText4\endcsname{Diese ganze Sache wird durch eine andere, bereits im Druck befindliche Untersuchung sehr erhellt werden. Dort hätte ich bei einem zwar ganz anderen, aber dennoch analogen Gegenstand eine ähnliche Freiheit mit genau demselben Recht gebrauchen können, wie es hier bei den Gleichungen von allen Analysten geschehen ist. Obwohl ich mithilfe solcher Fiktionen die Beweise mehrerer Wahrheiten mit wenigen Worten hätte abschließen können, die ohne sie sehr schwierig wurden und die feinsten Kunstgriffe erfordern, habe ich doch vorgezogen, ganz darauf zu verzichten, und hoffe, dass ich nur wenige zufriedengestellt hätte, wenn ich die Methode der Analysten nachgeahmt hätte.}
\expandafter\def\csname HistoricalNoteText5\endcsname{Euler hat irrtümlich $C$ und setzt daher auch später fälschlich $pqr=C$.}
\expandafter\def\csname HistoricalNoteText6\endcsname{In diese Darstellung scheint sich ein Fehler eingeschlichen zu haben: Auf S. 118, Zeile 5, muss man nämlich anstelle des Zeichens $p$ (``man wählte nur diejenigen, in denen $p$ vorkam'', usw.) notwendig \textit{ein und dieselbe beliebige Wurzel der vorgelegten Gleichung} oder etwas Ähnliches lesen, da das Erstere keinen Sinn hat.}
\expandafter\def\csname HistoricalNoteText7\endcsname{Im zweiten Band derselben \textit{Miscellanea}, S. 337, sind Erläuterungen zu dieser Abhandlung enthalten. Diese betreffen jedoch nicht die vorliegende Untersuchung, sondern die Logarithmen negativer Größen, von denen in derselben Abhandlung die Rede war.}
\expandafter\def\csname HistoricalNoteText8\endcsname{Die vierte Figur wurde unter der Annahme $X=x^4-2xx+3x+10$ gezeichnet, sodass Leser, die mit allgemeinen und abstrakten Untersuchungen weniger vertraut sind, die gegenseitige Lage beider Kurven an einem konkreten Fall betrachten können. Die Länge der Linie $CG$ wurde als $=10$ angenommen ($CN=1{,}26255$.)}
\expandafter\def\csname HistoricalNoteText9\endcsname{Ist $S>\BareRoot{\frac12}$, so folgt die zweite Bedingung aus der ersten; ist dagegen $S<\BareRoot{\frac12}$, so folgt die erste aus der zweiten.}
\expandafter\def\csname HistoricalNoteText10\endcsname{Es scheint gewiss hinreichend gut bewiesen zu sein, dass eine algebraische Kurve weder irgendwo plötzlich abbrechen kann (wie es etwa bei der transzendenten Kurve mit der Gleichung $y=\frac1{\mathrm{log}\,x}$ geschieht), noch sich nach unendlich vielen Windungen gleichsam in irgendeinem Punkt verlieren kann (wie die logarithmische Spirale); und meines Wissens hat niemand dagegen einen Zweifel erhoben. Sollte dennoch jemand einen Beweis verlangen, der keinerlei Zweifeln ausgesetzt ist, so werde ich es übernehmen, ihn bei einer anderen Gelegenheit zu geben. Im vorliegenden Fall ist aber klar: Verließe irgendein Zweig, etwa 2, den Kreis nirgends wieder (Fig. 3), so könnte man zwischen 0 und 2 in den Kreis eintreten, dann um diesen ganzen Zweig herumgehen (der sich im Kreisgebiet verlieren müsste) und schließlich zwischen 2 und 4 wieder aus dem Kreis austreten, ohne auf dem ganzen Weg irgendwo die erste Linie zu treffen. Dass dies widersinnig ist, erkennt man daran, dass man beim Eintritt in den Kreis die erste Fläche über sich hatte, beim Austritt aber unter sich. Man müsste daher notwendig irgendwo auf die erste Fläche selbst, also auf einen Punkt der ersten Linie getroffen sein. --- Aus dieser Überlegung, die sich auf Grundsätze der Geometrie der Lage stützt, die nicht weniger gültig sind als die der Geometrie der Größe, folgt übrigens nur, dass man, wenn man auf irgendeinem Zweig der ersten Linie in den Kreis eintritt, an einer anderen Stelle wieder austreten kann, wobei man stets auf der ersten Linie bleibt; nicht aber, dass der Weg eine stetige Linie in dem Sinne ist, wie man es in der höheren Geometrie versteht. Hier genügt jedoch, dass der Weg im gewöhnlichen Sinne eine stetige Linie ist, d.\,h. nirgends unterbrochen, sondern überall zusammenhängend.}
\expandafter\def\csname HistoricalNoteText11\endcsname{Tatsächlich kann nur derjenige Faktor, der jener gemeinsame Teiler ist, die Determinante 0 haben. Doch würde der Beweis dieses Satzes hier zu einigen Umwegen führen; er ist hier auch nicht nötig, da man den anderen Faktor, selbst wenn auch dessen Determinante verschwinden könnte, auf dieselbe Weise behandeln und in Faktoren zerlegen dürfte.}
\expandafter\def\csname HistoricalNoteText12\endcsname{Jeder wird auch ohne unseren Hinweis sehen, dass die im vorigen Artikel eingeführten Zeichen auf diesen Artikel allein beschränkt sind und daher die jetzige Bedeutung der Zeichen $\varphi,w$ nicht mit der früheren verwechselt werden darf.}
\expandafter\def\csname HistoricalNoteText13\endcsname{Wie schon von selbst klar ist. Das unbestimmte Integral ergibt sich übrigens leicht als $=m\varphi+45^{0}-\mathrm{arc.tang}\frac UT$, und es lässt sich \textit{auf anderem Wege} beweisen (denn es ist noch nicht von selbst ersichtlich, welchen der unendlich vielen Werte der mehrwertigen Funktion $\mathrm{arc.\ tang.}\frac UT$ man für $\varphi=360^{0}$ wählen muss), dass sein bis $\varphi=360^{0}$ erstreckter Wert $=m\times360^{0}$ oder $=2m\pi$ zu setzen ist. Für unseren Zweck ist dies jedoch nicht notwendig.}
\expandafter\def\csname HistoricalNoteText14\endcsname{Es ist leicht zu zeigen, dass die gleiche Reihenfolge auch für den Wert $r=R$ selbst noch gilt, nur mit der Einschränkung, dass dann in ganz besonderen Fällen ein Übergangswert von $\rho$ (also einer, bei dem $T$ verschwindet oder $U=0$ wird) mit einer der Größen $-\omega,\ \omega,\ 3\omega,\ 5\omega$ usw. zusammenfallen kann. Für alle größeren Werte von $r$ muss dagegen jeder Übergangswert von $\rho$ \emph{zwischen} zwei dieser Größen liegen. Ich halte mich jedoch damit nicht auf, da es für unseren Zweck ausreicht, nachgewiesen zu haben, dass jene Reihenfolge von irgendeinem Wert von $r$ an gilt.}
\expandafter\def\csname HistoricalNoteText15\endcsname{Dass sie immer einen ganz bestimmten Verlauf hat, beruht darauf, dass sie einen Teil der äußeren Begrenzung einer Fläche bilden soll, für die $T$ ein bestimmtes Vorzeichen hat. Ich habe das positive Vorzeichen gewählt, was an sich völlig beliebig ist. So verstanden setzt sich beispielsweise die bei $1$ eintretende Linie durch $11$ nach $10$ fort. Als Teil der Grenzlinie einer Fläche, in der $T$ negativ ist, müsste die Linie $1.11$ nach $2$ fortgesetzt werden. Spricht man dagegen nur von einer Linie, in der $T=0$ ist, ohne sie als Teil der Begrenzung einer bestimmten Fläche zu betrachten, so könnte eher $11.9$ als natürliche Fortsetzung von $1.11$ gelten. Der hier gewählte Gesichtspunkt unterscheidet mein gegenwärtiges Verfahren von dem von $1799$ und trägt wesentlich zur Vereinfachung der Beweisführung bei.}
\expandafter\def\csname HistoricalNoteText25\endcsname{Vielleicht wird der Hinweis nicht überflüssig sein, dass wir die vorangehende Analyse absichtlich gewählt und einer anderen Herleitung der Beziehungen III---VII vorgezogen haben, die zwar etwas eleganter schien, sich jedoch bei sorgfältiger Prüfung als mit gewissen Zweifeln behaftet erwies, die sich nicht ohne Umwege hätten ausräumen lassen.}
\expandafter\def\csname HistoricalNoteText26\endcsname{Genau genommen folgt aus der vorangehenden Analysis nur, dass $-G^{\prime}$ und $-G^{\prime\prime}$ die Gleichung 13 erfüllen müssen; daraus scheint ein Zweifel zu entstehen, ob es nicht zulässig sei, beide, $-G^{\prime}$ und $-G^{\prime\prime}$, \textit{derselben} negativen Wurzel gleichzusetzen und die dritte Wurzel völlig zu vernachlässigen. Man wird aber leicht erkennen, sofern die zweite und dritte Wurzel der Gleichung ungleich sind, dass aus $-G^{\prime}=\allowbreak -G^{\prime\prime}$ die Beziehungen $\gamma^{\prime}=\gamma^{\prime\prime}$, $\alpha^{\prime}=\alpha^{\prime\prime}$, $\varbeta^{\prime}=\varbeta^{\prime\prime}$ und folglich
$-\alpha^{\prime}\alpha^{\prime\prime}-\varbeta^{\prime}\varbeta^{\prime\prime}+\allowbreak \gamma^{\prime}\gamma^{\prime\prime}=\allowbreak -\alpha^{\prime}\alpha^{\prime}-\varbeta^{\prime}\varbeta^{\prime}+\allowbreak \gamma^{\prime}\gamma^{\prime}=1$ folgen, was der vierten Gleichung in [1] widerspricht. Vergleiche, was unten über den Fall zweier gleicher Wurzeln der Gleichung 13 gesagt werden wird.}
\expandafter\def\csname HistoricalNoteText27\endcsname{Die Zeichen der Herleitung werden in den \textit{Disquisitionibus Arithmeticis}, Artikel 162, erläutert.}
\expandafter\def\csname HistoricalNoteText28\endcsname{Hier sind \(L\) und \(N\) entweder beide \(=0\) (wenn \(n\) ungerade ist) oder jeweils gleich den \(\frac12n^{\mathrm{ten}},\ \frac12n+1^{\mathrm{ten}}\) Gliedern der Reihe
\(1,\ A,\ B,\ C,\ D,\ E\) usw.}
\expandafter\def\csname HistoricalNoteText29\endcsname{Übrigens folgt unmittelbar aus dem Vorangegangenen, dass, wenn mehrere Ausdrücke der Form
$\frac{\alpha}{\surd(\beta+\gamma\cos\varphi)}$ so beschaffen sind, dass ihre
Extremwerte gleich sind, die konstanten Glieder ihrer Entwicklungen notwendig gleich sein müssen, auch wenn alle übrigen Koeffizienten stark voneinander abweichen.}
\expandafter\def\csname HistoricalNoteText30\endcsname{und ebenso
\(\dfrac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}=4\dfrac{x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}}{x^{\prime}x^{\prime}-y^{\prime}y^{\prime}},\quad
\dfrac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}=4\dfrac{x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}}{x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}}\) usw.
}
\expandafter\def\csname HistoricalNoteText31\endcsname{‘Ich brauche Ihnen wohl nicht zu sagen, dass die kürzliche merkwürdige Rezension von \textsc{Legendre}’s \textit{Exercices de calcul Intégral} in unseren G. A. [Göttingische gelehrte Anzeigen 1817 August 14.] nicht von mir ist, da dieses Werk so manches der oben erwähnten Art enthält.’}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\frontmatter
\begin{titlepage}\centering
{\Large Carl Friedrich Gauss\par}\bigskip
{\LARGE\bfseries Werke\par}\bigskip
{\Large Band III\par}\bigskip
{\large Ein neuer Beweis des Satzes, dass jedes Polynom in einer Variablen in reelle Faktoren ersten oder zweiten Grades zerlegt werden kann\par}\bigskip
{\large Algebraische Arbeiten, unendliche Reihen und Integrale\par}\bigskip
Moderne deutsche Übersetzung\par\bigskip
\end{titlepage}
\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Umfang dieses Bandes\par}\medskip
\begingroup\fontsize{9}{9.7}\selectfont\raggedright
Es folgen die historischen Titelblätter und die vollständige Dissertation von 1799, Artikel 1–24, mit den zehn historischen Fußnoten von Gauss und allen vier Figuren. Es folgt der vollständige zweite Beweis, Artikel 1–20 mit beiden historischen Fußnoten und seinem Titelblatt. Er wurde 1815 vorgelegt und 1816 veröffentlicht. Es folgt der vollständige dritte Beweis, vorgelegt am 30. Januar 1816 und im selben Jahr veröffentlicht, mit Titelblatt, Einleitung, Artikeln 1–4 und historischer Fußnote. Es folgt die vollständige Arbeit Beweis eines algebraischen Lehrsatzes von 1828 über positive und negative Wurzeln und Vorzeichenwechsel und Vorzeichenfolgen der Koeffizienten, auch bei fehlenden Gliedern. Es folgen die vollständigen Beiträge zur Theorie der algebraischen Gleichungen, vorgelesen am 16. Juli 1849 und veröffentlicht 1850, mit Titelblatt, Einleitung, Artikeln 1–20, zwei historischen Fußnoten und der Figur. Es folgen die vollständigen Anzeigen vom 23. Dezember 1815, 2. März 1816 und 30. Juli 1849 unter Anzeigen, einschließlich der handschriftlichen Bemerkungen zur Anzeige von 1816. Es folgen die vollständigen Anzeigen zu Coytier vom 6. März 1813 und Fourier vom 25. Februar 1833. Der vollständige Erste Teil der Allgemeinen Untersuchungen über die unendliche Reihe (1812/1813) folgt mit Titelblatt, Einleitung, Artikeln 1–37, beiden Fußnoten des Autors und der historischen Zahlentafel. Es folgt die vollständige Neue Methode zur näherungsweisen Bestimmung der Werte von Integralen (vorgelegt 1814, veröffentlicht 1816) mit Titelblatt, Artikeln 1–23, beiden Fußnoten des Autors, Koeffiziententafeln und sieben Zahlenbeispielen. Unter Anzeigen folgen die vollständigen Anzeigen vom 10. Februar 1812 und 26. September 1814. Die vollständige nachgelassene Bestimmung unserer Reihe durch eine Differentialgleichung zweiter Ordnung folgt mit Überschrift, Artikeln 38–57 und Scherings historischen redaktionellen Bemerkungen. Es folgt die vollständige Anzeige vom 1. Juli 1815 zu Pfaffs Methodus generalis mit den Reduktionen der Differentialausdrücke, den drei Integrationsaufgaben und dem abschließenden Ausnahmefall. Die vollständig verfügbare Abteilung Bemerkungen über Logarithmentafeln beginnt mit der vollständigen Errata-Mitteilung vom November 1802 und den vollständigen Anzeigen zu Prasses Tafeln vom 25. Mai 1811 und 19. Dezember 1814. Es folgen der vollständig verfügbare erläuternde Text von 1812 über die Logarithmen von Summen und Differenzen mit seinen drei Beispielen und die vollständige Anzeige zu Pasquichs Tafeln vom 4. Oktober 1817. Die vollständigen Anzeigen zu Matthiessen (30. Januar 1819), Babbage (19. Januar 1828) und Hassler (31. März 1831) sowie Gauss’ Brief an Schumacher vom 25. November 1822 folgen in ihrer historischen Reihenfolge. Es folgt die vollständige Anwendung auf quadratische Gleichungen aus den Tafeln von Vega und Hülsse (1840) mit ihren Regeln und dem Beispiel. Den Abschluss der Abteilung bilden die vollständigen Bemerkungen von 1851 zu Vegas Thesaurus Logarithmorum mit Gauss’ Fußnote. Es folgt die nachgelassene Theorie der Interpolation nach einer neuen Methode behandelt mit Titel, Artikeln 1–41, allen drei historischen Fußnoten und Scherings anschließenden redaktionellen Bemerkungen. Es folgt die Arbeit von 1818 über die Anziehung einer Planetenbahn mit dem vollständigen und dem wiederholten Titel, den Artikeln 1–19 und beiden historischen Fußnoten. Die vollständige Anzeige vom 9. Februar 1818 folgt in modernem Deutsch; das historische deutsche Original wird gesondert bewahrt. \par\endgroup\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Umfang dieses Bandes (Fortsetzung)\par}\medskip
\begingroup\fontsize{9}{9.7}\selectfont\raggedright
Es folgt die nachgelassene Arbeit zum arithmetisch-geometrischen Mittel mit Überschrift, dem vollständigen Teil I, den Artikeln 1–8 und allen drei historischen Fußnoten sowie dem Titel von Teil II, den Artikeln 9–10 und der historischen Fußnote zu Artikel 9. Es folgen der überlieferte Anfang von Artikel 11 sowie der vollständige Titel, die Einleitung und die Artikel 12–26 der historischen redaktionellen Fortsetzung mit den zitierten Bemerkungen von Gauss und den Zahlentafeln. Es folgt die vollständige Zahlentafel der arithmetisch-geometrischen Mittel. Aus dem Lateinischen übersetzt schließt sich Elegantere Eigenschaften des Integrals mit Titel und Artikeln 1–4 an. Es folgt der vollständige Text Einige neue Formeln zu den lemniskatischen Funktionen in modernem Deutsch; das Original wird gesondert bewahrt. Es folgt Über die Lemniskate vollständig mit Titel und Artikeln 1–17. Artikel 13–14 sind in modernem Deutsch wiedergegeben; das deutsche Original wird gesondert bewahrt. Die vollständige historische spätere Bemerkung I–II und der Abschnitt in eckigen Klammern in Artikel 5 sind in modernem Deutsch wiedergegeben; das deutsche Original wird gesondert bewahrt. Die Sammlung von Rechnungen folgt vollständig mit Titel, Einleitung und allen zehn Rechnungen. Ihre lateinischen Abschnitte sind übersetzt; die ursprünglich deutschen Abschnitte sind in modernem Deutsch wiedergegeben, ihre Originale werden gesondert bewahrt. Verschiedenes, vor allem über das Integral folgt vollständig aus dem Lateinischen übersetzt mit Titel, Reihen, Produktidentitäten, Bemerkung und Schlussstrich. Zur Theorie der transzendenten Funktionen gehörig folgt vollständig mit Titel, allen Artikeln 1--9 auf den historischen Seiten 445--454 und dem Schlussstrich. Teil III folgt vollständig mit Titel, allen nummerierten Sätzen 1--73 einschließlich 45b und der wiederholten Nummern 55 und 56 sowie den anschließenden Formeln und Argumenten bis zur historischen Seite 469 und dem Schlussstrich in modernem Deutsch; das Original wird gesondert bewahrt. Dieser deutsche Originaltext wird in modernes Deutsch übertragen; das Original wird getrennt aufbewahrt. Hundert Sätze über die neuen Transzendenten [IV.] folgt mit Titel und allen sechs vorhandenen Artikeln auf den historischen Seiten 470--478, den nummerierten Formeln bis 25 und dem Schlussstrich in modernem Deutsch; das historische deutsche Original wird gesondert bewahrt. Teil V folgt mit Titel und den vollständigen Artikeln 1--17 auf den historischen Seiten 479--489, beiden editierbaren Diagrammen und dem Schlussstrich in modernem Deutsch; das deutsche Original wird gesondert bewahrt. Das wunderbare Pentagramm folgt mit Titel, beiden vollständigen editierbaren Diagrammen und vollständigen Artikeln 1--8 und dem Schlussstrich auf den historischen Seiten 490--499. Der lateinische Titel ist übersetzt und der deutsche Text in modernem Deutsch wiedergegeben; die historischen Originale werden gesondert bewahrt. Scherings vollständige abschließende redaktionelle Bemerkungen auf den historischen Seiten 500--505 folgen mit den zitierten Briefen, Gauss’ Note 31, der Göttinger Unterschrift vom Juni 1865 und dem Schlussstrich. Der deutsche Originaltext ist in modernem Deutsch wiedergegeben; die lateinischen und französischen Zitate sind ins Deutsche KI-übersetzt. Die historischen Texte werden gesondert bewahrt. Das ursprüngliche Inhaltsverzeichnis auf den historischen Seiten 506--508 und der vollständige Druckvermerk auf Seite 509 folgen in Übersetzung mit allen drei editierbaren Inhaltstabellen und den historischen Seitenangaben. Weitere Arbeiten des dritten Bandes sind nicht enthalten. Scherings Bemerkungen zur Interpolation sind in modernem Deutsch wiedergegeben; das historische Original wird gesondert bewahrt. Die historische redaktionelle Fortsetzung ist in modernem Deutsch wiedergegeben; das deutsche Original wird gesondert bewahrt. Historische Verweise behalten die Nummerierung der Vorlage bei.
\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Historische Vorlage und Übersetzung\par}\medskip
\par\medskip Historische Vorlage: Carl Friedrich Gauss, \emph{Werke}, dritter Band, Göttingen, 1866; Dissertation erstmals 1799 bei C. G. Fleckeisen in Helmstedt erschienen. Die ursprünglich deutschen Titelblätter und die Arbeiten von 1828 und 1849 sowie die Anzeigen von 1815, 1816 und 1849 sowie die Anzeigen zu Coytier und Fourier sowie die Anzeigen vom 10. Februar 1812 und 26. September 1814 und Scherings redaktionelle Bemerkungen sowie die Anzeige zu Pfaff vom 1. Juli 1815 sowie die Mitteilungen zu Logarithmentafeln von 1802, 1811 und 1814 und die Texte von 1812, 1817, 1819, 1822, 1828, 1831, 1840 und 1851 sind in modernem Deutsch wiedergegeben; ihre historischen Originale werden gesondert bewahrt.
\par\medskip Mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt ins Deutsche; KI-erzeugter Satz.
\par\endgroup\clearpage

\clearpage\thispagestyle{empty}\enlargethispage{3\baselineskip}\begingroup\small\raggedright
\noindent{\Large\bfseries Quellen und Terminologie\par}\medskip
Historischer Text: Carl Friedrich Gauss, \emph{Werke}, dritter Band, Göttingen, 1866. Diese englischen und deutschen Texte sind aus der originalsprachlichen Ausgabe KI-übersetzt. Die folgenden menschlichen Übersetzungen und Schriften werden für die angegebene Terminologie und den Sprachgebrauch herangezogen; ihr fortlaufender Wortlaut wird nicht übernommen. Die ursprünglichen mathematischen Formulierungen von Gauss bleiben maßgeblich. [WIII]
\par\medskip\textbf{Paul Taylor; Bernard Leak.} Taylors englische Übersetzung des zweiten Beweises von Gauss für den Fundamentalsatz der Algebra, mit Korrekturen von Leak, 1983. Die entsprechende Übersetzung des Beweises von 1815 dient der englischen Terminologie zu Polynomen, Teilern, Graden, symmetrischen Funktionen und Beweisen. Verwandte Terminologie wurde auch für die Dissertation von 1799, die Vorzeichenarbeit von 1828, die Einleitung und die Artikel 1 und 10 von 1849, die Anzeigen von 1815 und 1849, die Anzeigen zu Coytier und Fourier, die Artikel 7–17 der Reihenarbeit von 1812/1813 sowie den englischen Titel und die Artikel 1–2, 11–12 und 19–21 der Arbeit über Näherungswerte von Integralen von 1814/1816 sowie die Anzeigen vom 10. Februar 1812 und 26. September 1814 herangezogen; zu diesen ist dies keine Parallelübersetzung. Fortlaufender Text aus dieser menschlichen Übersetzung wird nicht übernommen. Ihr späterer Gebrauch komplexer Größen ersetzt hier nicht die Definition imaginärer Größen von Gauss. Die herangezogene Online-Ausgabe nennt Dezember 1983 als Übersetzungsdatum, August 2003 für die LaTeX-Fassung und den 8. Juni 2007 als letztes Änderungsdatum der zugrunde liegenden Quelle. Ihre Danksagung nennt Mark Wainwright für die Rückgabe von Taylors Notizen und Nikita Danilov für die Korrektur von Tippfehlern. [TL1983]\par
\url{https://www.paultaylor.eu/misc/gauss.html}
\par\medskip\textbf{H. Maser.} Deutscher Übersetzer und Herausgeber, \emph{Carl Friedrich Gauss’ Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Verwandte deutsche Terminologie für algebraische Funktionen, Wurzeln, Teilbarkeit, Quotienten, Grade, Potenzen, Reihen, unendliche Produkte, Grenzen, Kettenbrüche, Logarithmen, Tafeln sowie Beweise und Existenz; keine Parallelübersetzung dieser Arbeiten. [M1889]\par
\url{https://archive.org/details/carlfriedrichga00gausgoog}
\par\medskip\textbf{James Caddall Morehead und Adam Miller Hiltebeitel.} Übersetzer von Gauss’ \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856, TeX-Ausgabe. Verwandte englische Terminologie zu Geometrie, Trigonometrie, Reihen, Koordinaten, Stetigkeit, Integration, vorzeichenbehafteten Flächen und unendlich kleinen Größen sowie zu Differentialgleichungen und allgemeinen Lösungen für die Artikel 38–57 der nachgelassenen Bestimmung unserer Reihe; keine Parallelübersetzung dieser Arbeiten. [MH1902]\par
 Verwandter englischer mathematischer Sprachgebrauch wurde auch für Scherings historische redaktionelle Bemerkungen herangezogen. Verwandter englischer Sprachgebrauch zu partiellen und gewöhnlichen Differentialgleichungen, allgemeiner Integration, beliebigen Funktionen, Differentiation und der Kombination von Gleichungen wurde auch für die Anzeige zu Pfaff vom 1. Juli 1815 herangezogen. Verwandter englischer Sprachgebrauch zu Winkeln, Rechnungen und Dezimalstellen wurde für die Mitteilungen zu Logarithmentafeln von 1802, 1811 und 1814 herangezogen.
\url{https://www.gutenberg.org/ebooks/36856}
\par\endgroup\clearpage\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Quellen und Terminologie (Fortsetzung)\par}\medskip

\par\medskip\textbf{Logarithmische Rechnungen.} Verwandter englischer Sprachgebrauch zu Winkeln, Rechnungen und Dezimalstellen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Logarithmen, Tafeln und Rechnungen in Masers Übersetzung wurden für den erläuternden Text von 1812 und die Anzeige zu Pasquich von 1817 herangezogen. [M1889; MH1902]

\par\medskip\textbf{Logarithmentafeln und Briefwechsel.} Verwandter englischer Sprachgebrauch zu Rechnungen und Dezimalstellen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Logarithmen, Tafeln und Rechnungen in Masers Übersetzung wurden für die Anzeigen zu Matthiessen (1819), Babbage (1828) und Hassler (1831) sowie den Brief an Schumacher (1822) herangezogen. [M1889; MH1902]

\par\medskip\textbf{Quadratische Gleichungen.} Verwandter englischer Sprachgebrauch zu Rechnungen und Dezimalstellen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Logarithmen, Tafeln und Rechnungen in Masers Übersetzung wurden für die Anwendung von 1840 und die Bemerkungen zu Vega von 1851 herangezogen. [M1889; MH1902]
\par\medskip\textbf{Interpolation.} Verwandter englischer Sprachgebrauch zu Einsetzungen, algebraischen Ausdrücken, mathematischer Argumentation, Winkelrechnungen und Dezimalstellen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Unbestimmten, ganzrationalen Funktionen, Koeffizienten, Wurzeln, Produkten, Logarithmen, Tafeln und Rechnungen in Masers Übersetzung wurden für die Artikel 1–41, alle drei historischen Fußnoten und Scherings anschließende redaktionelle Bemerkungen zur nachgelassenen Theorie der Interpolation herangezogen. Dies sind keine Parallelübersetzungen dieser Arbeit. [M1889; MH1902]
\par\medskip\textbf{Anziehung einer Planetenbahn.} Verwandter englischer Sprachgebrauch zur mathematischen Darstellung, zu Differentialausdrücken, algebraischen Argumentationen, Ausdrücken und Einsetzungen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zur Bezeichnung mathematischer Größen, zu Unbestimmten, Koeffizienten, Einsetzungen und Produkten in Masers Übersetzung wurden für die Titel, Artikel 1–19 und beide historischen Fußnoten der Arbeit von 1818 sowie für die Anzeige vom 9. Februar 1818 herangezogen. Dies sind keine Parallelübersetzungen dieser Arbeit. [M1889; MH1902]
\par\medskip\textbf{Arithmetisch-geometrisches Mittel.} Verwandte englische algebraische Argumentation und Bezeichnungsweise in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu mathematischen Größen, Wurzeln und algebraischer Argumentation in Masers Übersetzung wurden für die Artikel 1–10 und alle vier historischen Fußnoten der nachgelassenen Arbeit, den überlieferten Anfang von Artikel 11 sowie den Titel, die Einleitung und die Artikel 12–26 der historischen redaktionellen Fortsetzung sowie die Überschrift der anschließenden Zahlentafel herangezogen. Dies sind keine Parallelübersetzungen dieser Arbeit. [M1889; MH1902]
\par\medskip\textbf{Lemniskatische Funktionen.} Verwandte englische mathematische Argumentation, Bezeichnungsweise und geometrische Darstellung in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu mathematischen Größen, Wurzeln und algebraischer Argumentation in Masers Übersetzung wurden für Titel und Artikel 1–4 von Elegantere Eigenschaften des Integrals herangezogen. Dies sind keine Parallelübersetzungen dieses Textes. [M1889; MH1902]
 Verwandter englischer Sprachgebrauch zur mathematischen Argumentation und zu algebraischen Ausdrücken sowie verwandter deutscher Sprachgebrauch zu Koeffizienten, Wurzeln, Größen und Einsetzungen wurden außerdem für Einige neue Formeln zu den lemniskatischen Funktionen herangezogen. Dies sind keine Parallelübersetzungen dieses Textes.
 Verwandter englischer Sprachgebrauch zu Differentialausdrücken und mathematischer Argumentation sowie verwandter deutscher Sprachgebrauch zu Größen, Wurzeln und Einsetzungen wurden außerdem für Titel und Artikel 1–3 von Über die Lemniskate und die historische spätere Bemerkung I–II herangezogen. Dies sind keine Parallelübersetzungen dieses Textes.
\par\endgroup\clearpage\thispagestyle{empty}\noindent{\Large\bfseries Quellen und Terminologie (Fortsetzung)\par}\medskip
\begingroup\fontsize{9}{9.5}\selectfont\raggedright
 Verwandter englischer Sprachgebrauch zu Ausdrücken, algebraischer Argumentation und Bezeichnungen sowie verwandter deutscher Sprachgebrauch zu Größen, Wurzeln, Produkten und Einsetzungen wurden für Artikel 4–6 einschließlich des deutschen Abschnitts in eckigen Klammern in Artikel 5 herangezogen. Dies sind keine Parallelübersetzungen dieser Artikel. Artikel 7–11 bestehen aus mathematischen Ausdrücken und historischen Zahlenangaben, die in der Schreibweise der Vorlage beibehalten sind.
\par\medskip\textbf{Über die Lemniskate, Artikel 12–14.} Verwandter englischer Sprachgebrauch zu Ausdrücken, mathematischer Argumentation und Verhältnissen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Größen, Wurzeln, Produkten, Einsetzungen und Verhältnissen in Masers Übersetzung wurden herangezogen. Dies sind keine Parallelübersetzungen dieser Artikel. Artikel 13–14 sind in modernem Deutsch wiedergegeben; das deutsche Original wird gesondert bewahrt. Verwandter englischer Sprachgebrauch zu Einsetzungen und Bezeichnungen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Einsetzungen, Größen und Produkten in Masers Übersetzung wurden für Artikel 15–16 herangezogen. Dies sind keine Parallelübersetzungen dieser Artikel. Verwandter englischer Sprachgebrauch zu Differentialausdrücken und algebraischer Argumentation in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Einsetzungen, Ausdrücken, Koeffizienten und Produkten in Masers Übersetzung wurden für Artikel 17 herangezogen. Dies sind keine Parallelübersetzungen dieses Artikels. [M1889; MH1902]

\par\endgroup\clearpage\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Quellen und Terminologie (Fortsetzung)\par}\medskip
\par\medskip\textbf{Ulrich Görtz.} \emph{Algebra}, Wintersemester 2021/22, Abschnitt 3.1.1, Beispiele 3.1–3.2. Verwandter zeitgenössischer deutscher Sprachgebrauch zu Polynomen, Unbestimmten, Summen, Zählern und Nennern sowie zur mathematischen Argumentation. Diese Quelle dient der Terminologie; sie ist keine Parallelübersetzung dieser Beweise. Fortlaufender Text und moderne ringtheoretische Argumente werden nicht übernommen. [GA2025, §3.1.1]\par
\url{https://math.ug/a-ws2122/sect0006.html}
\par\medskip\textbf{R. A. Askey und R. Roy.} Autoren von Kapitel 5 der \emph{NIST Digital Library of Mathematical Functions}, Abschnitt 5.2(iii), Version 1.2.8 vom 15. September 2026; Online-Text und TeX-Formeln. Verwandte englische Terminologie zu Fakultätsfunktionen für die Arbeit von 1812/1813 und deren Anzeige vom 10. Februar 1812; keine Parallelübersetzung dieser Texte. Fortlaufender Wortlaut, moderne Notation und Formeln werden nicht übernommen. Das Kapitel nennt Kapitel 6 von P. J. Davis in Abramowitz und Stegun (1964) als eine seiner Grundlagen. [AR2026, §5.2(iii); D1964, ch.6; AS1964]\par
\url{https://dlmf.nist.gov/5.2.iii}
\par\medskip\textbf{Historische Berechnungen.} In seiner Anmerkung zu Artikel 31 nennt Gauss Fridericus Bernhardus Gothofredus Nicolai als Urheber der dort berichteten wiederholten und erweiterten Berechnung sowie des zweiten Teils seiner Zahlentafel. In derselben historischen Anmerkung wird die frühere Berechnung von Mascheroni angeführt. In Artikel 23 der Neuen Methode zur näherungsweisen Bestimmung der Werte von Integralen führt Gauss Bessels Berechnung des Integrals an. [DG1866, art.31, p.154; MN1866, art.23, p.196]
\par\medskip\textbf{Sammlung von Rechnungen.} Verwandter englischer Sprachgebrauch zu Ausdrücken und mathematischer Argumentation in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Größen, Produkten und Faktoren in Masers Übersetzung wurden für Titel, Einleitung und die ersten beiden Rechnungen herangezogen. Dies sind keine Parallelübersetzungen dieses Textes. [M1889; MH1902]
 Verwandter englischer Sprachgebrauch zu Ausdrücken, mathematischer Argumentation und Einsetzungen in der Übersetzung von Morehead und Hiltebeitel sowie verwandter deutscher Sprachgebrauch zu Größen, Produkten, Faktoren und Einsetzungen in Masers Übersetzung wurden für die folgenden drei Rechnungen zur Exponentialfunktion von minus einem Viertel pi herangezogen. Dies sind keine Parallelübersetzungen dieser Rechnungen. [M1889; MH1902]
 Dieselben genannten Übersetzungen wurden für verwandten englischen Sprachgebrauch zu Ausdrücken und Einsetzungen sowie deutschen Sprachgebrauch zu Größen, Produkten und Faktoren in den übrigen fünf Rechnungen herangezogen; sie sind keine Parallelübersetzungen dieser Sammlung.
 Für die ersten Formeln von Verschiedenes, vor allem über das Integral wurden verwandter englischer Sprachgebrauch zu Ausdrücken bei Morehead und Hiltebeitel sowie deutscher Sprachgebrauch zu Koeffizienten, Größen und Wurzeln bei Maser berücksichtigt. Dies sind keine Parallelübersetzungen dieses Textes. Der lateinische Titel und die Bezeichnung des konstanten Gliedes sind unabhängig übersetzt. [M1889; MH1902]
 Für die übrigen Formeln und Bemerkungen wurden verwandter englischer Sprachgebrauch zu Ausdrücken und Argumentationen bei Morehead und Hiltebeitel sowie deutscher Sprachgebrauch zu Koeffizienten, Produkten, Größen und Einsetzungen bei Maser herangezogen. Dies sind keine Parallelübersetzungen oder Belege für die historischen Identitäten; fortlaufender menschlicher Wortlaut und moderne Formeln werden nicht übernommen. [M1889; MH1902]
 Für Artikel 1--9 von Zur Theorie der transzendenten Funktionen gehörig wurden verwandter englischer Sprachgebrauch zu Ausdrücken und Argumentationen bei Morehead und Hiltebeitel sowie deutscher Sprachgebrauch zu Größen, Einsetzungen und Koeffizienten bei Maser herangezogen. Dies sind keine Parallelübersetzungen oder Belege für die Integral- und Transformationsaussagen; fortlaufender menschlicher Wortlaut und moderne Formeln werden nicht übernommen. [M1889; MH1902]
\par\medskip\textbf{KI-Urheberschaft und Quellen.} Mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt; KI-erzeugter Satz. Gauss ist der Autor des historischen mathematischen Textes. Die menschlichen Quellen dienen der genannten Terminologie und dem Sprachgebrauch.
\par\medskip Bibliografische Metadaten: \texttt{CITATIONS.bib}.
\par\endgroup\clearpage

\clearpage\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Quellen und Terminologie (Fortsetzung)\par}\medskip
\par\medskip\textbf{Zur Theorie der neuen Transzendenten, Teil III.} Für den vollständigen Teil III einschließlich Titel, aller nummerierten Sätze und der anschließenden Formeln und Argumente wurden verwandter englischer Sprachgebrauch zu Ausdrücken, Argumentationen und Bezeichnungen in der Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel von 1902 sowie verwandter deutscher Sprachgebrauch zu Sätzen, Beweisen, Koeffizienten, Produkten, Größen und Einsetzungen in H. Masers Übersetzung und Ausgabe von 1889 herangezogen. Dies sind keine Parallelübersetzungen, Belege für den historischen Wortlaut oder Belege für die Formeln. Fortlaufender menschlicher Wortlaut und moderne Formeln werden nicht übernommen. Der historische deutsche Text ist ins Englische KI-übersetzt und in modernem Deutsch wiedergegeben; das Original wird gesondert bewahrt. Die genauen Quellenfassungen und URLs stehen in den vorangehenden Quellenangaben und in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\medskip\textbf{Hundert Sätze über die neuen Transzendenten [IV.].} Für die vollständige vorhandene Arbeit einschließlich Titel und Artikel 1--6 wurden verwandter englischer Sprachgebrauch zu Ausdrücken, Einsetzungen, Funktionszeichen und Folgerungen in der Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel von 1902 sowie verwandter deutscher Sprachgebrauch zu Koeffizienten, Funktionen und Einsetzungen in H. Masers Übersetzung und Ausgabe von 1889 herangezogen. Dies sind keine Parallelübersetzungen, Belege für den historischen Wortlaut oder Belege für die Formeln. Fortlaufender menschlicher Wortlaut und moderne Formeln werden nicht übernommen. Der historische deutsche Text ist ins Englische KI-übersetzt und in modernem Deutsch wiedergegeben; das Original wird gesondert bewahrt. Die genauen Quellenfassungen und URLs stehen in den vorangehenden Quellenangaben und in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Übersetzungsquellen und Terminologie (Fortsetzung)\par}\medskip
\textbf{Zur Theorie der neuen Transzendenten [V.].} Für Titel und Artikel 1--17 wurden verwandter englischer Sprachgebrauch zu Funktionen, Ausdrücken, Einsetzungen und Argumenten in der Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel von 1902 sowie verwandter deutscher Sprachgebrauch zu Größen, Koeffizienten, Produkten und Einsetzungen in H. Masers Übersetzung und Ausgabe von 1889 herangezogen. Dies sind keine Parallelübersetzungen oder Belege für die historischen Formeln. Fortlaufender menschlicher Wortlaut und moderne Formeln werden nicht übernommen. Der deutsche Originaltext ist ins Englische KI-übersetzt und in modernem Deutsch wiedergegeben; sein historischer Wortlaut wird gesondert bewahrt. Genaue Quellenfassungen und URLs stehen in den vorangehenden Quellenangaben und in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Übersetzungsquellen und Terminologie (Fortsetzung)\par}\medskip
\textbf{Das wunderbare Pentagramm.} Für Titel und Artikel 1--8 wurden verwandter englischer Sprachgebrauch zu Elimination und geometrischen Argumenten in der Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel von 1902 sowie verwandter deutscher Sprachgebrauch zu Ausdrücken und mathematischen Argumenten in H. Masers Übersetzung und Ausgabe von 1889 herangezogen. Dies sind keine Parallelübersetzungen, Belege für den historischen Titel oder Autoritäten für Diagramm und Formeln. Fortlaufender menschlicher Wortlaut und moderne Formeln werden nicht übernommen. Der lateinische Titel ist KI-übersetzt; die deutsche Prosa ist ins Englische KI-übersetzt und in modernem Deutsch wiedergegeben. Die historischen Originale und das editierbare Diagramm werden gesondert bewahrt. Genaue Quellenfassungen und URLs stehen in den vorangehenden Quellenangaben und in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Übersetzungsquellen und Terminologie (Fortsetzung)\par}\medskip
\textbf{Scherings abschließende redaktionelle Bemerkungen.} Verwandter englischer Sprachgebrauch für Ausdrücke und mathematische Argumente in der Übersetzung von James Caddall Morehead und Adam Miller Hiltebeitel von 1902 sowie verwandter deutscher Sprachgebrauch für Ausdrücke und Gleichungen in H. Masers Übersetzung und Ausgabe von 1889 wurden herangezogen. Dies sind keine Parallelübersetzungen von Scherings Bemerkungen oder der zitierten Note 31 von Gauss und keine Belege für die historische Chronologie oder die Angaben zu Handschriften. Menschliche laufende Prosa und moderne Formeln sind nicht übernommen. Scherings Herausgeberstimme und die Stimmen in den zitierten Briefen bleiben erhalten. Der deutsche Originaltext ist ins Englische KI-übersetzt und in modernem Deutsch wiedergegeben; die laufenden lateinischen und französischen Zitate sind in beide Sprachen KI-übersetzt. Zitierte Werktitel bleiben im Original. Die historischen Originale werden gesondert bewahrt. Genaue Quellenversionen und URLs stehen in den vorangehenden Quellenangaben und in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\endgroup\clearpage
\thispagestyle{empty}\begingroup\fontsize{9}{9.5}\selectfont\raggedright
\noindent{\Large\bfseries Übersetzungsquellen und Terminologie (Fortsetzung)\par}\medskip
\textbf{Ursprüngliches Inhaltsverzeichnis und Druckvermerk.} Die deutschen, lateinischen und französischen Titel und Überschriften sind ins Englische und in modernes Deutsch KI-übersetzt; der englische Titel bleibt im Englischen erhalten und ist ins Deutsche KI-übersetzt. Die Seitenverweise und Zeitangaben der Vorlage und alle drei editierbaren Tabellen bleiben erhalten. Die historischen Originale werden gesondert bewahrt. Verwandter englischer Sprachgebrauch für Ausdrücke und mathematische Argumente in Morehead und Hiltebeitels Übersetzung von 1902 sowie verwandter deutscher Sprachgebrauch für Ausdrücke und Gleichungen in Masers Übersetzung und Ausgabe von 1889 wurden herangezogen. Sie sind keine Parallelübersetzungen und keine Belege für diese historischen Titel, Daten oder Druckangaben. Menschliche laufende Prosa und moderne Formeln sind nicht übernommen. Genaue Versionen und URLs stehen in den vorangehenden Quellenangaben und in \texttt{CITATIONS.bib}. [M1889; MH1902]
\par\medskip\noindent Die unsignierte Titelvignette stammt aus dem \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{zweiten Abdruck der \textit{Werke} I von 1870}, digitalisiert nach dem Exemplar der University of California Libraries. Dasselbe Motiv steht auf dem \href{https://gdz.sub.uni-goettingen.de/id/PPN235999628}{Göttinger Titelblatt von 1866}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}. [W1; WIII; PDM]
\par\endgroup\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{002}
\vspace*{1cm}
\begin{center}\small
\textbf{CARL FRIEDRICH GAUSS: WERKE}\\[1em]
\textbf{BAND III.}
\end{center}
\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{004}
\vspace*{1cm}
\begin{center}\small
\textbf{CARL FRIEDRICH GAUSS}\\[0.5em]
\textbf{WERKE}\\[1em]
\textbf{DRITTER BAND}\\[2em]
\includegraphics[height=2.08421in]{de_gauss_title_vignette_1870.jpg}\\[2em]
\textbf{HERAUSGEGEBEN}\\[0.5em]
\textbf{VON DER}\\[0.5em]
\textbf{KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\\[0.5em]
\textbf{ZU GÖTTINGEN}\\[1em]
\textbf{1866.}
\end{center}
\clearpage

\clearpage\thispagestyle{empty}\SourceLeaf{006}
\vspace*{1cm}
\begin{center}\small
\textbf{EIN NEUER BEWEIS}\\[0.75em]
\textbf{DES SATZES,}\\[0.75em]
\textbf{DASS JEDES POLYNOM}\\[0.5em]
\textbf{}\\[0.75em]
\textbf{IN EINER VARIABLEN}\\[0.75em]
\textbf{IN REELLE FAKTOREN ERSTEN ODER ZWEITEN GRADES}\\[0.75em]
\textbf{ZERLEGT WERDEN KANN}\\[1.5em]
\textbf{ZUR ERLANGUNG}\\[0.5em]
\textbf{DER HÖCHSTEN WÜRDEN IN DER PHILOSOPHIE}\\[0.5em]
\textbf{DER HOCHBERÜHMTEN PHILOSOPHISCHEN FAKULTÄT}\\[0.75em]
\textbf{DER ACADEMIA JULIA CAROLINA}\\[1.5em]
\textbf{VORGELEGT VON}\\[0.75em]
\textbf{CARL FRIEDRICH GAUSS}\\[1.5em]
\rule{0.65\linewidth}{0.4pt}\\[0.75em]
\textbf{HELMSTEDT}\\[0.5em]
\textbf{BEI C. G. FLECKEISEN. MDCCLXXXXIX.}
\end{center}

\clearpage

\mainmatter
\SourceLeaf{008}
\begin{center}\small
EIN NEUER BEWEIS DES SATZES,\\[5pt]
\textbf{DASS JEDES POLYNOM}\\[5pt]
IN EINER VARIABLEN\\[5pt]
IN REELLE FAKTOREN ERSTEN ODER ZWEITEN GRADES ZERLEGT WERDEN KANN.\\[8pt]
\rule{1.5cm}{0.3pt}
\end{center}
\Article{1}
Jede bestimmte algebraische Gleichung lässt sich auf die Form
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}+M=0
\]
bringen, wobei $m$ eine positive ganze Zahl ist. Bezeichnen wir die linke Seite dieser Gleichung mit $X$ und nehmen wir an, dass die Gleichung $X=0$ durch mehrere ungleiche Werte von $x$ erfüllt wird, etwa indem wir $x=\alpha$, $x=\beta$, $x=\gamma$ usw. setzen, so ist die Funktion $X$ durch das Produkt aus den Faktoren $x-\alpha$, $x-\beta$, $x-\gamma$ usw. teilbar. Umgekehrt: Wenn das Produkt aus mehreren linearen Faktoren $x-\alpha$, $x-\beta$, $x-\gamma$ usw. die Funktion $X$ teilt, so wird die Gleichung $X=0$ erfüllt, wenn man $x$ irgendeiner der Größen $\alpha$, $\beta$, $\gamma$ usw. gleichsetzt. Ist schließlich $X$ gleich einem Produkt aus $m$ solchen linearen Faktoren (ob sie nun alle verschieden oder einige von ihnen identisch sind), so können keine anderen linearen Faktoren die Funktion $X$ teilen. Eine Gleichung vom Grad $m$ kann daher nicht mehr als $m$ Wurzeln haben. Zugleich ist aber klar, dass eine Gleichung vom Grad $m$ \textit{weniger} Wurzeln haben kann, auch wenn sich $X$ in $m$ lineare Faktoren zerlegen lässt: Sind nämlich einige dieser Faktoren identisch, so ist die Anzahl der verschiedenen Möglichkeiten, die Gleichung zu erfüllen, notwendig kleiner als $m$. Der Einheitlichkeit halber haben es die Mathematiker dennoch vorgezogen, auch in diesem Fall zu sagen, die Gleichung habe $m$ Wurzeln und nur einige davon seien einander gleich; was sie sich durchaus erlauben können.

\SourceLeaf{009}
\Article{2}
Was bisher dargelegt wurde, wird in den Büchern über Algebra ausreichend bewiesen und verstößt nirgends gegen die geometrische Strenge. Doch scheinen die Analysten allzu voreilig und ohne vorherigen stichhaltigen Beweis den Satz angenommen zu haben, auf dem fast die gesamte Lehre von den Gleichungen beruht: \textit{Jede Funktion wie $X$ lässt sich stets in $m$ lineare Faktoren zerlegen}, oder, was damit völlig übereinstimmt, \textit{jede Gleichung vom Grad $m$ hat tatsächlich $m$ Wurzeln}. Da schon bei quadratischen Gleichungen sehr häufig Fälle auftreten, die diesem Satz widersprechen, waren die Algebraiker gezwungen, um auch diese Fälle unter ihn zu bringen, eine imaginäre Größe zu erfinden, deren Quadrat $-1$ ist. Darauf erkannten sie: Lässt man Größen der Form $a+b\sqrt{-1}$ ebenso zu wie reelle, so gilt der Satz nicht nur für quadratische, sondern auch für kubische und biquadratische Gleichungen. Daraus durfte man jedoch keineswegs schließen, dass sich nach Zulassung der Größen der Form $a+b\sqrt{-1}$ jede Gleichung fünften oder höheren Grades erfüllen lässt oder, wie man gewöhnlich sagt (obwohl ich diese schlüpfrige Formulierung nicht gutheißen möchte), dass die Wurzeln jeder Gleichung auf die Form $a+b\sqrt{-1}$ gebracht werden können. Der Sache nach unterscheidet sich dieser Satz in nichts von dem im Titel dieser Schrift ausgesprochenen; einen neuen strengen Beweis dafür zu geben, ist das Ziel der vorliegenden Dissertation.

Seit die Analysten erkannt haben, dass es unendlich viele Gleichungen gibt, die überhaupt keine Wurzel hätten, wenn nicht Größen der Form $a+b\sqrt{-1}$ zugelassen würden, hat man solche erdachten Größen als eine besondere Art von Größen betrachtet, sie zur Unterscheidung von den \textit{reellen} als \textit{imaginäre} bezeichnet und in die gesamte Analysis eingeführt. Mit welchem Recht? Das erörtere ich hier nicht. --- Ich werde meinen Beweis ohne jede Hilfe imaginärer Größen durchführen, obwohl es auch mir erlaubt wäre, dieselbe Freiheit in Anspruch zu nehmen, deren sich alle neueren Analysten bedient haben.

\Article{3}
Was in den meisten elementaren Büchern als Beweis unseres Satzes angeführt wird, ist zwar so gehaltlos und von geometrischer Strenge so weit entfernt, dass es kaum der Erwähnung wert ist; damit aber nichts fehlt, will ich es dennoch kurz berühren. `Um zu zeigen, dass jede Gleichung
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}+M=0
\]
\SourceLeaf{010}
oder $X=0$ tatsächlich $m$ Wurzeln hat, unternimmt man den Beweis, dass sich $X$ in $m$ lineare Faktoren zerlegen lässt. Dazu nimmt man $m$ lineare Faktoren $x-\alpha$, $x-\beta$, $x-\gamma$ usw. an, wobei $\alpha$, $\beta$, $\gamma$ usw. noch unbekannt sind, und setzt ihr Produkt der Funktion $X$ gleich. Durch Vergleich der Koeffizienten erhält man dann $m$ Gleichungen, aus denen sich, wie man sagt, die Unbekannten $\alpha$, $\beta$, $\gamma$ usw. bestimmen lassen, da auch ihre Anzahl $m$ ist. Man könne nämlich $m-1$ Unbekannte eliminieren, sodass eine Gleichung übrig bleibe, die nur noch diejenige Unbekannte enthalte, die man beliebig auswählt.' Von den übrigen Einwänden gegen eine solche Schlussweise will ich schweigen und nur fragen: Woher können wir sicher wissen, dass diese letzte Gleichung tatsächlich irgendeine Wurzel hat? Warum könnte es nicht sein, dass weder diese letzte noch die vorgelegte Gleichung durch irgendeine Größe im gesamten Bereich der reellen und imaginären Größen erfüllt wird? --- Im Übrigen werden Sachkundige leicht erkennen, dass diese letzte Gleichung notwendig mit der vorgelegten \textit{völlig identisch} ist, sofern die \mbox{Rechnung richtig durchgeführt wurde}: Nach Elimination der Unbekannten $\beta$, $\gamma$ usw. muss nämlich die Gleichung
\[
\alpha^m+A\alpha^{m-1}+B\alpha^{m-2}+\text{usw.}+M=0
\]
entstehen. Mehr braucht über diese Schlussweise nicht gesagt zu werden.

Einige Autoren, die die Schwäche dieser Methode bemerkt zu haben scheinen, nehmen als \textit{Axiom} an, jede Gleichung habe tatsächlich Wurzeln, wenn nicht mögliche, dann unmögliche. Was sie unter möglichen und unmöglichen Größen verstehen wollen, scheinen sie nicht hinreichend deutlich erläutert zu haben. Sollen die möglichen Größen dasselbe wie die reellen, die unmöglichen dasselbe wie die imaginären bezeichnen, so darf jenes Axiom keineswegs zugestanden werden, sondern bedarf notwendig eines Beweises. Doch scheinen die Ausdrücke nicht in diesem Sinn gemeint zu sein; vielmehr scheint der Sinn des Axioms dieser zu sein: `Obwohl wir noch nicht sicher sind, dass es notwendig $m$ reelle oder imaginäre Größen gibt, die eine gegebene Gleichung vom Grad $m$ erfüllen, wollen wir dies dennoch eine Zeit lang voraussetzen; sollte es nämlich geschehen, dass sich so viele reelle und imaginäre Größen nicht finden lassen, so bleibt uns gewiss der Ausweg zu sagen, die übrigen seien unmöglich.' Zieht jemand diese Ausdrucksweise der einfachen Aussage vor, die Gleichung werde in diesem Fall nicht so viele Wurzeln haben, so habe ich nichts dagegen. Benutzt er dann aber diese unmöglichen Wurzeln, als wären sie etwas Wirkliches, und sagt zum Beispiel, die Summe aller Wurzeln der Gleichung $x^m+Ax^{m-1}+\text{usw.}=0$ sei $=-A$, auch wenn sich unmögliche darunter befinden (was eigentlich bedeutet: \textit{auch wenn einige fehlen}), so kann ich dies keineswegs gutheißen. Denn unmögliche Wurzeln\SourceLeaf{011}, in diesem Sinn genommen, sind dennoch Wurzeln; dann darf jenes Axiom auf keinen Fall ohne Beweis zugestanden werden, und wäre es abwegig zu fragen, ob es nicht Gleichungen geben könnte, die nicht einmal unmögliche Wurzeln haben?\HistoricalNote{1}

\Article{4}
Bevor ich die Beweise anderer Mathematiker für unseren Satz durchgehe und darlege, was mir an jedem von ihnen zu beanstanden scheint, bemerke ich: Es genügt, nur zu zeigen, dass sich jede Gleichung eines beliebigen Grades
\[
x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}+M=0
\]
oder $X=0$ (wobei die Koeffizienten $A,B$ usw. als reell vorausgesetzt werden) auf wenigstens eine Weise durch einen Wert von $x$ der Form $a+b\sqrt{-1}$ erfüllen lässt. Bekanntlich ist $X$ dann durch den reellen quadratischen Faktor \mbox{$xx-2ax+aa+bb$} teilbar, wenn $b$ nicht $=0$ ist, und durch den reellen linearen Faktor $x-a$, wenn $b=0$ ist. In beiden Fällen ist der Quotient reell und von niedrigerem Grad als $X$; und da dieser auf dieselbe Weise einen reellen Faktor ersten oder zweiten Grades haben muss\SourceLeaf{012}, ist klar, dass die Fortsetzung dieses Verfahrens die Funktion $X$ schließlich in reelle lineare oder quadratische Faktoren zerlegt oder, wenn man für jeden reellen quadratischen Faktor lieber zwei imaginäre lineare verwendet, in $m$ lineare Faktoren.

\Article{5}
Der erste Beweis des Satzes stammt von dem ausgezeichneten Mathematiker \textsc{d'Alembert}, \textit{Recherches sur le calcul intégral, Histoire de l'Acad. de Berlin, Année} 1746, S. 182 ff. Er findet sich auch bei \textsc{Bougainville}, \textit{Traité du calcul intégral, à Paris} 1754, S. 47 ff. Die Hauptschritte dieser Methode sind folgende.

Zunächst zeigt er: Wird irgendeine Funktion $X$ der veränderlichen Größe $x$ entweder für $x=0$ oder für $x=\infty$ gleich $=0$ und kann sie einen unendlich kleinen positiven reellen Wert annehmen, wenn man $x$ einen reellen Wert gibt, so kann diese Funktion auch einen unendlich kleinen negativen reellen Wert durch einen Wert von $x$ annehmen, der entweder reell ist oder die imaginäre Form $p+q\sqrt{-1}$ hat. Bezeichnet nämlich $\Omega$ einen unendlich kleinen Wert von $X$ und $\omega$ den entsprechenden Wert von $x$, so behauptet er, $\omega$ lasse sich durch eine rasch konvergierende Reihe $a\Omega^\alpha+b\Omega^\beta+c\Omega^\gamma$ usw. ausdrücken, deren Exponenten $\alpha$, $\beta$, $\gamma$ usw. fortwährend zunehmende rationale Größen sind, die daher wenigstens von einer bestimmten Entfernung vom Anfang an positiv werden und die Glieder, in denen sie vorkommen, unendlich klein machen. Kommt nun unter diesen Exponenten kein Bruch mit geradem Nenner vor, so werden alle Glieder der Reihe sowohl für einen positiven als auch für einen negativen Wert von $\Omega$ reell. Finden sich dagegen unter jenen Exponenten Brüche mit geradem Nenner, so haben für einen negativen Wert von $\Omega$ die entsprechenden Glieder bekanntlich die Form $p+q\sqrt{-1}$. Wegen der unendlichen Konvergenz der Reihe genügt es aber im ersten Fall, nur das erste (das heißt größte) Glied beizubehalten; im zweiten braucht man nicht über dasjenige Glied hinauszugehen, das zuerst einen imaginären Teil hervorbringt.

Durch ähnliche Überlegungen lasse sich zeigen: Kann $X$ durch einen reellen Wert von $x$ einen unendlich kleinen negativen Wert annehmen, so kann diese Funktion durch einen reellen Wert von $x$ oder einen imaginären der Form $p+q\sqrt{-1}$ einen unendlich kleinen positiven reellen Wert erhalten.

Daraus schließt er zweitens, dass es auch einen endlichen reellen Wert von $X$ gibt, im ersten Fall einen negativen, im zweiten einen positiven, der durch einen imaginären Wert von $x$ der Form $p+q\sqrt{-1}$ hervorgebracht werden kann.

\SourceLeaf{013}
Hieraus folgt: Ist $X$ eine solche Funktion von $x$, die durch einen reellen Wert $v$ von $x$ einen reellen Wert $V$ erhält und durch einen reellen Wert von $x$ auch einen um eine unendlich kleine Größe größeren oder kleineren reellen Wert annimmt, so kann sie auch einen reellen Wert erhalten, der entsprechend um eine unendlich kleine und folglich um eine endliche Größe kleiner oder größer als $V$ ist, indem man $x$ einen Wert der Form $p+q\sqrt{-1}$ gibt. Das ergibt sich ohne Schwierigkeit aus dem Vorhergehenden, wenn man sich für $X$ den Ausdruck $V+Y$ und für $x$ den Ausdruck $v+y$ eingesetzt denkt.

Schließlich behauptet der ausgezeichnete \textsc{d'Alembert}: Nimmt man an, dass $X$ ein ganzes Intervall zwischen zwei reellen Werten $R,S$ durchlaufen kann (das heißt sowohl $R$ als auch $S$ und allen dazwischenliegenden reellen Werten gleich werden kann), indem man $x$ stets Werte der Form $p+q\sqrt{-1}$ gibt, so kann die Funktion $X$ noch um jede endliche reelle Größe vermehrt oder vermindert werden (je nachdem, ob $S>R$ oder $S<R$ ist), wobei $x$ stets die Form $p+q\sqrt{-1}$ behält. Gäbe es nämlich eine reelle Größe $U$ (zwischen der und $R$ der Wert $S$ liegen soll), der $X$ durch einen solchen Wert von $x$ nicht gleich werden könnte, so müsste es einen \textit{größten} Wert von $X$ geben (wenn $S>R$ ist; einen kleinsten dagegen, wenn $S<R$ ist), etwa $T$, den sie durch einen Wert $p+q\sqrt{-1}$ von $x$ erreichte, sodass man $x$ keinen Wert derselben Form geben könnte, der die Funktion $X$ auch nur um den kleinsten Betrag näher an $U$ brächte. Setzt man nun in dieser Gleichung zwischen $X$ und $x$ überall $p+q\sqrt{-1}$ für $x$ ein und setzt dann sowohl den reellen Teil als auch den Teil, der den Faktor $\sqrt{-1}$ enthält, nach Weglassung dieses Faktors gleich null, so kann man aus den beiden entstehenden Gleichungen (in denen $p,q$ und $X$ zusammen mit Konstanten vorkommen) durch Elimination zwei andere gewinnen. In der einen stehen $p,X$ und Konstanten; die andere ist von $p$ frei und enthält nur $q,X$ und Konstanten. Da also $X$ durch reelle Werte von $p,q$ alle Werte von $R$ bis $T$ durchlaufen hat, kann $X$ nach dem Vorhergehenden noch näher an den Wert $U$ herankommen, wenn man $p,q$ entsprechend Werte der Formen $\alpha+\gamma\sqrt{-1}$ und $\beta+\delta\sqrt{-1}$ gibt. Dann wird aber $x=\alpha-\delta+(\gamma+\beta)\sqrt{-1}$, hat also weiterhin die Form $p+q\sqrt{-1}$, entgegen der Voraussetzung.

Nimmt man jetzt an, dass $X$ eine Funktion wie $x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}+M$ bezeichnet, so sieht man ohne Schwierigkeit, dass man $x$ solche reellen Werte geben kann, dass $X$ ein ganzes Intervall zwischen zwei reellen Werten durchläuft. Daher kann $x$ einen Wert der Form $p+q\sqrt{-1}$ erhalten, durch den $X$ gleich $=0$ wird. Q. E. D.\HistoricalNote{2}
\SourceLeaf{014}
\Article{6}
Die Einwände, die sich gegen den Beweis von \textsc{d'Alembert} erheben lassen, laufen im Wesentlichen auf Folgendes hinaus.

1. Der ausgezeichnete d'A. zweifelt nicht an der \textit{Existenz} der Werte von $x$, denen gegebene Werte von $X$ entsprechen, sondern setzt sie voraus und untersucht nur die \textit{Form} jener Werte.

Obwohl dieser Einwand für sich genommen sehr schwer wiegt, betrifft er hier doch nur die Ausdrucksweise, die sich leicht so ändern lässt, dass er vollständig entfällt.

2. Die Behauptung, $\omega$ lasse sich stets durch eine Reihe der von ihm angegebenen Art ausdrücken, ist gewiss falsch, wenn $X$ auch eine beliebige transzendente Funktion bezeichnen soll (wie d'A. an mehreren Stellen andeutet). Das ist zum Beispiel klar, wenn man $X=e^{\frac1x}$ oder $x=\frac1{\log X}$ setzt. Beschränken wir jedoch den Beweis auf den Fall, dass $X$ eine algebraische Funktion von $x$ ist (was für die vorliegende Aufgabe genügt), so ist der Satz allerdings richtig. --- Im Übrigen hat d'A. zur Bestätigung seiner Voraussetzung nichts angeführt. Der berühmte \textsc{Bougainville} setzt voraus, dass $X$ eine algebraische Funktion von $x$ ist, und empfiehlt zur Auffindung der Reihe das \textsc{Newton}sche Parallelogramm.

3. Er bedient sich unendlich kleiner Größen freier, als es mit geometrischer Strenge vereinbar ist oder wenigstens in unserer Zeit (in der sie mit Recht in schlechtem Ruf stehen) von einem gewissenhaften Analysten zugestanden würde. Auch erläutert er den Sprung von einem unendlich kleinen Wert von $\Omega$ zu einem endlichen nicht deutlich genug. Seinen Satz, dass $\Omega$ auch einen endlichen Wert annehmen kann, scheint er weniger aus der Möglichkeit eines unendlich kleinen Wertes von $\Omega$ zu folgern als vielmehr daraus: Bezeichnet $\Omega$ eine sehr kleine Größe, so komme man wegen der raschen Konvergenz der Reihe dem wahren Wert von $\omega$ umso näher, je mehr Glieder der Reihe man nimmt; oder je mehr Glieder man in die für $\omega$ genommene Summe einbezieht, desto genauer werde die Gleichung erfüllt, die die Beziehung zwischen $\omega$ und $\Omega$ beziehungsweise $x$ und $X$ ausdrückt. Abgesehen davon, dass diese ganze Argumentation zu unbestimmt erscheint, um daraus irgendeinen strengen Schluss zu ziehen, bemerke ich, dass es durchaus Reihen gibt, die, wie klein man auch den Wert der Größe ansetzt,
\SourceLeaf{015}
nach deren Potenzen sie fortschreiten, dennoch immer divergieren, sodass man, wenn man sie nur weit genug fortsetzt, zu Gliedern gelangen kann, die größer als jede gegebene Größe sind\HistoricalNote{3}. Das tritt ein, wenn die Koeffizienten der Reihe eine hypergeometrische Progression bilden. Daher hätte notwendig bewiesen werden müssen, dass im vorliegenden Fall eine solche hypergeometrische Reihe nicht entstehen kann.

Im Übrigen scheint mir, dass der ausgezeichnete d'A. hier zu Unrecht zu unendlichen Reihen gegriffen hat und dass diese zur Begründung dieses Fundamentalsatzes der Gleichungslehre nicht geeignet sind.

4. Aus der Annahme, dass $X$ den Wert $S$, nicht aber den Wert $U$ annehmen kann, folgt noch nicht, dass zwischen $S$ und $U$ notwendig ein Wert $T$ liegt, den $X$ erreichen, aber nicht überschreiten kann. Es bleibt noch ein anderer Fall: Zwischen $S$ und $U$ könnte eine Grenze liegen, der $X$ beliebig nahe kommen kann, ohne sie jemals zu erreichen. Aus den vom ausgezeichneten d'A. angeführten Gründen folgt nur, dass $X$ jeden einmal erreichten Wert noch um eine endliche Größe überschreiten kann. Ist sie etwa gleich $=S$ geworden, so kann sie noch um eine endliche Größe $\Omega$ vermehrt werden; danach kommt ein neuer Zuwachs $\Omega^{\prime}$ hinzu, dann wieder ein Zuwachs $\Omega^{\prime\prime}$ usw., sodass, wie viele Zuwächse auch schon hinzugefügt sind, keiner als der letzte angesehen werden darf, sondern stets noch ein neuer hinzukommen kann. Doch obwohl die \textit{Anzahl} der möglichen Zuwächse durch keine Grenzen beschränkt ist, könnte es durchaus geschehen, dass bei fortwährender Abnahme der Zuwächse $\Omega,\Omega^{\prime},\Omega^{\prime\prime}$ usw. die Summe $S+\Omega+\Omega^{\prime}+\Omega^{\prime\prime}$ usw. dennoch eine Grenze niemals erreicht, wie viele Glieder man auch betrachtet.

Dieser Fall kann zwar nicht vorkommen, wenn $X$ ein Polynom in $x$ bezeichnet; ohne Beweis, dass dies nicht geschehen kann, muss die Methode dennoch notwendig als unvollständig gelten. Ist dagegen $X$ eine transzendente oder auch eine gebrochene algebraische Funktion, so kann jener Fall durchaus eintreten, zum Beispiel immer dann, wenn einem bestimmten Wert von $X$ ein unendlich großer Wert von $x$ entspricht\SourceLeaf{016}. Dann scheint sich die Methode von \textsc{d'Alembert} nicht ohne viele Umwege und in manchen Fällen vielleicht überhaupt nicht auf unbezweifelbare Grundlagen zurückführen zu lassen.

Aus diesen Gründen kann ich den Beweis von \textsc{d'Alembert} nicht für befriedigend halten. Dennoch scheint mir seine eigentliche Beweiskraft durch alle diese Einwände keineswegs gebrochen. Ich glaube, dass sich auf derselben Grundlage (wenn auch auf ganz andere Weise und wenigstens mit größerer Umsicht) nicht nur ein strenger Beweis unseres Satzes aufbauen lässt, sondern daraus auch alles gewonnen werden kann, was man sich für die Theorie \textit{transzendenter} Gleichungen wünschen könnte. Über diese sehr wichtige Sache werde ich bei anderer Gelegenheit ausführlicher sprechen; man vergleiche inzwischen unten Artikel 24.

\Article{7}
Nach \textsc{d'Alembert} veröffentlichte der ausgezeichnete \textsc{Euler} seine Untersuchungen über denselben Gegenstand in \textit{Recherches sur les racines imaginaires des équations, Hist. de l'Acad. de Berlin A.} 1749, S. 223 ff. Er gab dort zwei Methoden an; der wesentliche Inhalt der ersten ist folgender.

Zunächst unternimmt der ausgezeichnete Euler den Beweis, dass, wenn $m$ irgendeine Potenz der Zahl 2 bezeichnet, die Funktion $x^{2m}+Bx^{2m-2}+Cx^{2m-3}+\text{usw.}+M=X$ (in der der Koeffizient des zweiten Gliedes $=0$ ist) stets in zwei reelle Faktoren zerlegt werden kann, in denen $x$ bis zum Grad $m$ aufsteigt. Dazu nimmt er zwei Faktoren an,
\[
x^m-ux^{m-1}+\alpha x^{m-2}+\beta x^{m-3}+\text{usw.},\;\text{und}\; x^m+ux^{m-1}+\lambda x^{m-2}+\mu x^{m-3}\ \text{usw.}
\]
wobei die Koeffizienten $u,\alpha,\beta$ usw., $\lambda,\mu$ usw. noch unbekannt sind, und setzt ihr Produkt der Funktion $X$ gleich. Der Vergleich der Koeffizienten liefert dann $2m-1$ Gleichungen. Offenbar muss nur bewiesen werden, dass man den Unbekannten $u,\alpha,\beta$ usw., $\lambda,\mu$ usw. (deren Anzahl ebenfalls $2m-1$ ist) solche reellen Werte geben kann, die jene Gleichungen erfüllen. Euler behauptet nun: Betrachtet man zunächst $u$ als bekannt, sodass die Anzahl der Unbekannten um eins kleiner ist als die der Gleichungen, so lassen sich durch geeignete Verbindung dieser Gleichungen nach bekannten algebraischen Methoden alle $\alpha,\beta$ usw., $\lambda,\mu$ usw. rational und ohne irgendein Wurzelziehen durch $u$ und die Koeffizienten $B,C$ usw. bestimmen; sie erhalten also reelle Werte, sobald $u$ reell wird. Außerdem kann man alle $\alpha,\beta$ usw., $\lambda,\mu$ usw. eliminieren, sodass eine Gleichung $U=0$ entsteht, in der $U$ ein Polynom allein in $u$ und den bekannten Koeffizienten ist. Diese Gleichung selbst nach der gewöhnlichen Eliminationsmethode zu entwickeln, wäre eine ungeheure Arbeit, wenn die vorgelegte Gleichung $X=0$ von etwas\SourceLeaf{017} höherem Grad ist, und für einen unbestimmten Grad ganz unmöglich (nach Eulers eigenem Urteil, S. 239). Hier genügt es jedoch, eine Eigenschaft dieser Gleichung zu kennen: Das konstante Glied in $U$ (das die Unbekannte $u$ nicht enthält) ist notwendig negativ. Daraus folgt bekanntlich, dass die Gleichung wenigstens eine reelle Wurzel hat oder dass sich $u$ und somit auch $\alpha,\beta$ usw., $\lambda,\mu$ usw. auf wenigstens eine Weise reell bestimmen lassen. Jene Eigenschaft lässt sich durch die folgenden Überlegungen bestätigen. Da $x^m-ux^{m-1}+\alpha x^{m-2}+\text{usw.}$ ein Faktor der Funktion $X$ sein soll, muss $u$ die Summe von $m$ Wurzeln der Gleichung $X=0$ sein und daher ebenso viele Werte haben, wie man auf verschiedene Weise aus $2m$ Wurzeln $m$ auswählen kann, also nach den Grundsätzen der Kombinatorik $\frac{2m\mathbin{.}\overline{2m-1}\mathbin{.}\overline{2m-2}.\,.\,.\,.\,.\overline{m+1}}{1\mathbin{.}2\mathbin{.}3\ldots m}$ Werte. Diese Zahl ist stets das Doppelte einer ungeraden Zahl (den nicht schwierigen Beweis lasse ich weg). Setzt man sie also $=2k$, so ist ihre Hälfte $k$ ungerade; die Gleichung $U=0$ hat aber den Grad $2k$. Da nun in der Gleichung $X=0$ das zweite Glied fehlt, ist die Summe aller $2m$ Wurzeln 0. Ist also die Summe irgendwelcher $m$ Wurzeln $+p$, so ist die Summe der übrigen $-p$; das heißt: Gehört $+p$ zu den Werten von $u$, so gehört auch $-p$ dazu. Hieraus schließt Euler, dass $U$ das Produkt aus $k$ quadratischen Faktoren wie $uu-pp$, $uu-qq$, $uu-rr$ usw. ist, wobei $+p$, $-p$, $+q$, $-q$ usw. alle $2k$ Wurzeln der Gleichung $U=0$ bezeichnen. Wegen der ungeraden Anzahl dieser Faktoren ist daher das konstante Glied in $U$ das Quadrat des Produkts $pqr$ usw. mit negativem Vorzeichen. Das Produkt $pqr$ usw. lässt sich aber stets aus den Koeffizienten $B,C$ usw. rational bestimmen und ist deshalb notwendig eine reelle Größe. Sein Quadrat mit negativem Vorzeichen ist somit gewiss eine negative Größe. Q. E. D.

Da diese beiden reellen Faktoren von $X$ den Grad $m$ haben und $m$ eine Potenz der Zahl 2 ist, lässt sich jeder auf dieselbe Weise erneut in zwei reelle Faktoren vom Grad $\frac12m$ zerlegen. Durch wiederholte Halbierung der Zahl $m$ muss man schließlich zu zwei gelangen; daher erhält man durch Fortsetzung des Verfahrens die Funktion $X$ offenbar in reelle quadratische Faktoren zerlegt.

Wird dagegen eine Funktion vorgelegt, in der das zweite Glied nicht fehlt, etwa $x^{2m}+Ax^{2m-1}+Bx^{2m-2}+\text{usw.}+M$, wobei $2m$ weiterhin eine Zweierpotenz bezeichnet, so geht sie durch die Substitution $x=y-\frac{A}{2m}$ in eine ähnliche Funktion ohne zweites Glied über. Daraus folgt leicht, dass auch diese Funktion in reelle quadratische Faktoren zerlegt werden kann.

Ist schließlich eine Funktion vom Grad $n$ vorgelegt, wobei $n$ eine Zahl bezeichnet, die keine
\SourceLeaf{018}
Zweierpotenz ist, so setze man die nächstgrößere Zweierpotenz über $n$ gleich $=2m$ und multipliziere die vorgelegte Funktion mit beliebigen $2m-n$ reellen linearen Faktoren. Aus der Zerlegbarkeit des Produkts in reelle quadratische Faktoren ergibt sich ohne Schwierigkeit, dass auch die vorgelegte Funktion in reelle Faktoren zweiten oder ersten Grades zerlegbar sein muss.

\Article{8}
Gegen diesen Beweis lässt sich Folgendes einwenden.

1. Die Regel, nach der Euler schließt, dass sich aus $2m-1$ Gleichungen alle $2m-2$ Unbekannten $\alpha,\beta$ usw., $\lambda,\mu$ usw. rational bestimmen lassen, ist keineswegs allgemein, sondern lässt sehr häufig Ausnahmen zu. Betrachtet man zum Beispiel in Artikel 3 eine der Unbekannten als bekannt und versucht, die übrigen durch sie und die gegebenen Koeffizienten rational auszudrücken, so findet man leicht, dass dies unmöglich ist und keine unbekannte Größe anders als durch eine Gleichung vom Grad $m-1$ bestimmt werden kann. Obwohl sich hier unmittelbar a priori erkennen lässt, dass dies notwendig so geschehen musste, könnte man doch mit Recht bezweifeln, ob sich die Sache nicht auch im vorliegenden Fall für manche Werte von $m$ ebenso verhält, sodass sich die Unbekannten $\alpha,\beta$ usw., $\lambda,\mu$ usw. aus $u,B,C$ usw. nur durch eine Gleichung von vielleicht höherem Grad als $2m$ bestimmen lassen. Für den Fall, dass die Gleichung $X=0$ vierten Grades ist, leitet Euler rationale Werte der Koeffizienten durch $u$ und die gegebenen Koeffizienten her; dass dies aber auch bei allen höheren Gleichungen möglich ist, bedurfte gewiss einer ausführlicheren Erklärung. --- Im Übrigen scheint es der Mühe wert, jene Formeln, die $\alpha,\beta$ usw. rational durch $u,B,C$ usw. ausdrücken, tiefer und in größter Allgemeinheit zu untersuchen. Dies und andere zur Eliminationstheorie gehörende Dinge (ein keineswegs erschöpftes Thema) werde ich bei einer anderen Gelegenheit ausführlicher behandeln.

2. Selbst wenn bewiesen worden ist, dass sich unabhängig vom Grad der Gleichung $X=0$ stets Formeln finden lassen, die $\alpha,\beta$ usw., $\lambda,\mu$ usw. rational durch $u,B,C$ usw. ausdrücken, ist doch sicher, dass diese Formeln für manche bestimmten Werte der Koeffizienten $B,C$ usw. \textit{unbestimmt} werden können. Dann ist es nicht nur unmöglich, jene Unbekannten aus $u,B,C$ usw. rational zu bestimmen, sondern in manchen Fällen entsprechen einem reellen Wert von $u$ tatsächlich keine reellen Werte von $\alpha,\beta$ usw., $\lambda,\mu$ usw. Zur Bestätigung verweise ich den Leser der Kürze halber auf Eulers Abhandlung selbst, in der die Gleichung vierten Grades auf S. 236 ausführlicher behandelt wird. Jeder wird sofort sehen, dass die Formeln für die Koeffizienten $\alpha,\beta$ unbestimmt\SourceLeaf{019} werden, wenn $C=0$ ist und für $u$ der Wert $0$ angenommen wird, und dass sich ihre Werte nicht nur nicht ohne Wurzelziehen angeben lassen, sondern nicht einmal reell sind, wenn $BB-4D$ eine negative Größe ist. Zwar lässt sich in diesem Fall leicht erkennen, dass $u$ noch andere reelle Werte hat, denen reelle Werte von $\alpha,\beta$ entsprechen; dennoch könnte man befürchten, dass die Auflösung dieser Schwierigkeit (die Euler überhaupt nicht berührt hat) bei höheren Gleichungen weit größere Mühe macht. Gewiss darf diese Sache in einem genauen Beweis keineswegs stillschweigend übergangen werden.

3. Der ausgezeichnete Euler setzt stillschweigend voraus, dass die Gleichung $X=0$ insgesamt $2m$ Wurzeln hat, und setzt ihre Summe $=0$, weil das zweite Glied in $X$ fehlt. Wie ich über diese Freiheit denke (deren sich alle Autoren zu diesem Gegenstand bedienen), habe ich schon oben in Artikel 3 erklärt. Der Satz, dass die Summe aller Wurzeln einer Gleichung ihrem ersten Koeffizienten mit umgekehrtem Vorzeichen gleich ist, scheint nur auf Gleichungen anwendbar, die Wurzeln haben. Da nun gerade durch diesen Beweis gezeigt werden soll, dass die Gleichung $X=0$ tatsächlich Wurzeln hat, scheint es nicht zulässig, ihre Existenz vorauszusetzen. Ohne Zweifel werden diejenigen, die den Fehlschluss in dieser Argumentation noch nicht durchschaut haben, antworten, \textit{hier werde nicht bewiesen, dass die Gleichung $X=0$ erfüllt werden kann} (denn das bedeutet der Ausdruck, sie habe Wurzeln), \textit{sondern nur, dass sie durch Werte von $x$ erfüllt werden kann, die in der Form $a+b\sqrt{-1}$ enthalten sind; das Erstere werde dagegen als Axiom vorausgesetzt}. Da sich aber außer der reellen und der imaginären Form $a+b\sqrt{-1}$ keine anderen Formen von Größen denken lassen, scheint nicht hinreichend klar, wie sich das, was bewiesen werden soll, von dem unterscheidet, was als Axiom vorausgesetzt wird. Selbst wenn es möglich wäre, noch andere Formen von Größen zu ersinnen, etwa die Form $F,F^{\prime},F^{\prime\prime}$ usw., dürfte man dennoch nicht ohne Beweis zugestehen, dass eine Gleichung durch irgendeinen Wert von $x$ erfüllt werden kann, der entweder reell oder in der Form $a+b\sqrt{-1}$ oder in der Form $F$ oder in $F^{\prime}$ usw. enthalten ist. Jenes Axiom kann daher keinen anderen Sinn haben als diesen: Jede Gleichung lässt sich \textit{entweder} durch einen reellen Wert der Unbekannten erfüllen \textit{oder} durch einen imaginären Wert in der Form $a+b\sqrt{-1}$ \textit{oder} vielleicht durch einen Wert in einer anderen, bisher unbekannten Form \textit{oder} durch einen Wert, der überhaupt in keiner Form enthalten ist. Wie sich aber solche Größen, von denen man sich nicht einmal eine Vorstellung machen kann --- ein wahrer Schatten eines Schattens ---, addieren oder multiplizieren lassen, versteht man gewiss nicht mit der Klarheit, die in der Mathematik stets gefordert wird\HistoricalNote{4}.

\SourceLeaf{020}
Im Übrigen will ich die Schlussfolgerungen, die Euler aus seiner Voraussetzung gezogen hat, durch diese Einwände keineswegs verdächtig machen. Vielmehr bin ich sicher, dass sie sich durch eine weder schwierige noch von der \textsc{Eulerschen} sehr verschiedene Methode so bestätigen lassen, dass niemandem auch nur der geringste Zweifel bleiben dürfte. Ich beanstande allein die \textit{Form}, die zwar beim \textit{Finden} neuer Wahrheiten von großem Nutzen sein kann, beim \textit{Beweisen} vor der Öffentlichkeit aber keineswegs billigenswert erscheint.

4. Zum Beweis der Behauptung, das Produkt $pqr$ usw. lasse sich aus den Koeffizienten in $X$ \textit{rational} bestimmen, hat der ausgezeichnete Euler überhaupt nichts angeführt. Alles, was er hierzu bei Gleichungen \textit{vierten Grades} erläutert, ist Folgendes (wobei $a,b,c,d$ die Wurzeln der vorgelegten Gleichung $x^4+Bxx+Cx+D=0$ sind):

\lq Man wird mir ohne Zweifel einwenden, ich hätte hier vorausgesetzt, die Größe $pqr$ sei eine reelle Größe und ihr Quadrat $ppqqrr$ sei positiv; das sei noch zweifelhaft gewesen, da die Wurzeln $a,b,c,d$ imaginär seien und es daher sehr wohl geschehen könne, dass das Quadrat der aus ihnen zusammengesetzten Größe $pqr$ negativ sei. Darauf antworte ich, dass dieser Fall niemals eintreten kann; denn wie imaginär auch die Wurzeln $a,b,c,d$ sein mögen, weiß man doch, dass $a+b+c+d=0$ gelten muss: $ab+ac+ad+bc+bd+cd=B$; $abc+abd+acd+bcd=-C$\HistoricalNote{5}; $abcd=D$, wobei diese Größen $B,C,D$ reell sind. Da aber $p=a+b$, $q=a+c$, $r=a+d$ ist, lässt sich ihr Produkt \mbox{$pqr=(a+b)(a+c)(a+d)$}, \textit{wie man weiß}, durch die Größen $B,C,D$ bestimmen und wird folglich reell sein, ebenso wie wir gesehen haben, dass tatsächlich $pqr=-C$ und \mbox{$ppqqrr=CC$} ist. Ebenso wird man leicht erkennen, dass derselbe Umstand bei höheren Gleichungen eintreten muss und man mir von dieser Seite keine Einwände machen kann.\rq{}
Die Bedingung, dass sich das Produkt $pqr$ usw. \textit{rational} durch $B,C$ usw. bestimmen lässt, hat Euler nirgends hinzugefügt; doch scheint er sie stets mitverstanden zu haben, da der Beweis ohne sie keine Beweiskraft haben kann. Nun ist zwar bei Gleichungen vierten Grades richtig, dass die Entwicklung des Produkts $(a+b)(a+c)(a+d)$ den Ausdruck $aa(a+b+c+d)+abc+abd+acd+bcd=-C$ ergibt; doch scheint nicht hinreichend klar, wie sich das Produkt bei allen höheren Gleichungen rational\SourceLeaf{021} durch die Koeffizienten bestimmen lässt. Der berühmte \textsc{de Foncenex}, der dies zuerst bemerkt hat (\textit{Miscell. phil. math. soc. Taurin.}, Bd. I, S. 117), behauptet mit Recht, dass die Methode ohne einen strengen Beweis dieses Satzes ihre ganze Beweiskraft verliert. Er gesteht aber, dass ihm dieser Beweis ziemlich schwierig erscheint, und berichtet, welchen Weg er \mbox{vergeblich} versucht hat\HistoricalNote{6}. Dennoch lässt sich die Sache ohne große Schwierigkeit durch die folgende Methode erledigen (deren wesentlichen Inhalt ich hier nur andeuten kann). Obwohl bei Gleichungen vierten Grades nicht hinreichend klar ist, dass sich das Produkt $(a+b)(a+c)(a+d)$ durch die Koeffizienten $B,C,D$ bestimmen lässt, sieht man doch leicht, dass dasselbe Produkt auch $=(b+a)(b+c)(b+d)$ sowie $=(c+a)(c+b)(c+d)$ und schließlich auch $=(d+a)(d+b)(d+c)$ ist. Das Produkt $pqr$ ist daher ein Viertel der Summe $(a+b)(a+c)(a+d)+(b+a)(b+c)(b+d)+(c+a)(c+b)(c+d)+(d+a)(d+b)(d+c)$. Dass diese nach der Entwicklung ein Polynom in den Wurzeln $a,b,c,d$ sein wird, in das alle auf dieselbe Weise eingehen, lässt sich ohne Mühe a priori erkennen. Solche Funktionen lassen sich aber stets rational durch die Koeffizienten der Gleichung ausdrücken, deren Wurzeln $a,b,c,d$ sind. --- Dasselbe ist auch klar, wenn man das Produkt $pqr$ auf die Form
\[
\tfrac12(a+b-c-d)\times\tfrac12(a+c-b-d)\times\tfrac12(a+d-b-c)
\]
bringt; denn man kann leicht voraussehen, dass dieses Produkt nach der Entwicklung alle $a,b,c,d$ auf dieselbe Weise enthalten wird. Zugleich werden Sachkundige hieraus leicht entnehmen, wie dies auf höhere Gleichungen anzuwenden ist. --- Eine vollständige Darstellung des Beweises, die ich der Kürze wegen hier nicht beifügen kann, behalte ich mir zusammen mit einer ausführlicheren Untersuchung von Funktionen, die mehrere Veränderliche auf dieselbe Weise enthalten, für eine andere Gelegenheit vor.

Im Übrigen bemerke ich, dass sich außer diesen vier Einwänden noch manches andere an Eulers Beweis beanstanden ließe. Das übergehe ich jedoch stillschweigend, um nicht etwa als allzu strenger Kritiker zu erscheinen, zumal das Vorhergehende hinreichend zu zeigen scheint, dass der Beweis jedenfalls in der von Euler vorgelegten Form keineswegs als vollständig gelten kann.

Nach diesem Beweis hat Euler noch einen anderen Weg gezeigt, den Satz für Gleichungen, deren Grad keine Zweierpotenz ist, auf die Auflösung solcher Gleichungen zurückzuführen. Da diese Methode aber für Gleichungen, deren
\SourceLeaf{022}
Grad eine Zweierpotenz ist, nichts lehrt und außerdem allen vorigen Einwänden (außer dem vierten) ebenso ausgesetzt ist wie der erste allgemeine Beweis, ist es nicht nötig, sie hier ausführlicher zu erläutern.

\Needspace{14\baselineskip}
\Article{9}
In derselben Abhandlung hat der ausgezeichnete Euler auf S. 263 versucht, unseren Satz noch auf einem anderen Weg zu bestätigen, dessen wesentlicher Inhalt Folgendes ist. Für eine vorgelegte Gleichung $x^n+Ax^{n-1}+Bx^{n-2}\ \text{usw.}=0$ konnte bisher zwar kein analytischer Ausdruck gefunden werden, der ihre Wurzeln darstellt, wenn der Exponent $n>4$ ist; dennoch scheint sicher zu sein (wie Euler behauptet), dass er nichts anderes enthalten kann als Rechenoperationen und Wurzelziehungen, die umso verwickelter miteinander verbunden sind, je größer $n$ ist. Gibt man dies zu, so zeigt Euler sehr gut, dass sich der Wert der Formel, wie verwickelt die Wurzelzeichen auch miteinander verbunden sein mögen, stets durch die Form $M+N\BareRoot{-1}$ darstellen lässt, wobei $M,N$ reelle Größen sind.

Gegen diese Schlussweise lässt sich einwenden, dass nach den Bemühungen so vieler großer Mathematiker nur sehr geringe Hoffnung bleibt, jemals zur allgemeinen Auflösung algebraischer Gleichungen zu gelangen, sodass es immer wahrscheinlicher wird, dass eine solche Auflösung überhaupt unmöglich und widersprüchlich ist. Dies darf umso weniger paradox erscheinen, \textit{als das, was man gewöhnlich die Auflösung einer Gleichung nennt, eigentlich nichts anderes ist als ihre Zurückführung auf reine Gleichungen}. Denn die Auflösung reiner Gleichungen wird dadurch nicht gelehrt, sondern vorausgesetzt; und wenn man eine Wurzel der Gleichung $x^m=H$ durch $\BareRoot[m]{H}$ ausdrückt, hat man sie keineswegs gelöst und nicht mehr getan, als wenn man zur Bezeichnung einer Wurzel der Gleichung $x^n+Ax^{n-1}+\text{usw.}=0$ irgendein Zeichen ersänne und die Wurzel diesem gleichsetzte. Es ist wahr, dass reine Gleichungen wegen der Leichtigkeit, ihre Wurzeln näherungsweise zu finden, und wegen des eleganten Zusammenhangs, den alle ihre Wurzeln untereinander haben, alle übrigen weit übertreffen. Daher ist keineswegs zu tadeln, dass die Analysten ihre Wurzeln durch ein besonderes Zeichen bezeichnet haben. Daraus aber, dass sie dieses Zeichen ebenso wie die Rechenzeichen für Addition, Subtraktion, Multiplikation, Division und Potenzierung unter dem Namen \textit{analytische Ausdrücke} zusammengefasst haben, folgt keineswegs, dass sich eine Wurzel jeder Gleichung durch sie darstellen lässt. Oder, um die Worte beiseitezulassen: Ohne hinreichenden Grund wird vorausgesetzt, dass sich die Auflösung jeder Gleichung auf die Auflösung reiner Gleichungen zurückführen lässt. Vielleicht wäre es nicht so schwierig, diese Unmöglichkeit schon für den fünften Grad mit aller Strenge zu beweisen; meine Untersuchungen darüber werde ich an anderer Stelle ausführlicher vorlegen.
\SourceLeaf{023}
Hier genügt es, dass die allgemeine Lösbarkeit der Gleichungen, in jenem Sinn verstanden, noch sehr zweifelhaft ist und daher ein Beweis, dessen ganze Beweiskraft von jener Voraussetzung abhängt, beim gegenwärtigen Stand der Sache kein Gewicht hat.

\Article{10}
Später versuchte auch der berühmte \textsc{de Foncenex}, nachdem er in \textsc{Eulers} erstem Beweis einen Mangel bemerkt hatte (oben Artikel 8, Einwand 4), den er nicht beheben konnte, noch einen anderen Weg und legte ihn in der genannten Abhandlung auf S. 120 vor\HistoricalNote{7}. Er besteht in Folgendem.

Es sei die Gleichung $Z=0$ vorgelegt, wobei $Z$ eine Funktion vom Grad $m$ der Unbekannten $z$ bezeichnet. Ist $m$ eine ungerade Zahl, so steht bereits fest, dass diese Gleichung eine reelle Wurzel hat. Ist aber $m$ gerade, so versucht der berühmte Foncenex auf folgende Weise zu beweisen, dass die Gleichung wenigstens eine Wurzel der Form $p+q\BareRoot{-1}$ hat. Es sei $m=2^n i$, wobei $i$ eine ungerade Zahl bezeichnet, und es werde vorausgesetzt, dass $zz+uz+M$ ein Teiler der Funktion $Z$ ist. Dann sind die einzelnen Werte von $u$ die Summen von je zwei Wurzeln der Gleichung $Z=0$ mit umgekehrtem Vorzeichen; daher hat $u$ insgesamt $\frac{m\mathbin{.}m-1}{1\mathbin{.}2}=m^{\prime}$ Werte. Wird vorausgesetzt, dass $u$ durch eine Gleichung $U=0$ bestimmt wird (wobei $U$ ein Polynom in $u$ und den bekannten Koeffizienten in $Z$ bezeichnet), so hat diese den Grad $m^{\prime}$. Man sieht aber leicht, dass $m^{\prime}$ eine Zahl der Form $2^{n-1}i^{\prime}$ sein wird, wobei $i^{\prime}$ eine ungerade Zahl bezeichnet. Ist nun $m^{\prime}$ nicht ungerade, so werde wiederum $uu+u^{\prime}u+M^{\prime}$ als Teiler von $U$ vorausgesetzt. Durch ähnliche Überlegungen wird klar, dass $u^{\prime}$ durch eine Gleichung $U^{\prime}=0$ bestimmt wird, wobei $U^{\prime}$ eine Funktion vom Grad $\frac{m^{\prime}\mathbin{.}m^{\prime}-1}{1\mathbin{.}2}$ in $u^{\prime}$ ist. Setzt man $\frac{m^{\prime}\mathbin{.}m^{\prime}-1}{1\mathbin{.}2}=m^{\prime\prime}$, so ist $m^{\prime\prime}$ eine Zahl der Form $2^{n-2}i^{\prime\prime}$, wobei $i^{\prime\prime}$ eine ungerade Zahl bezeichnet. Ist nun $m^{\prime\prime}$ nicht ungerade, so werde $u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime}+M^{\prime\prime}$ als Teiler der Funktion $U^{\prime}$ angenommen. Dann wird $u^{\prime\prime}$ durch eine Gleichung $U^{\prime\prime}=0$ bestimmt, die, wenn man ihren Grad gleich $m^{\prime\prime\prime}$ setzt, für $m^{\prime\prime\prime}$ eine Zahl der Form $2^{n-3}i^{\prime\prime\prime}$ ergibt. Offenbar ist in der Folge der Gleichungen $U=0$, $U^{\prime}=0$, $U^{\prime\prime}=0$ usw. die Gleichung an der Stelle $n$ von ungeradem Grad und hat daher eine reelle Wurzel. Wir setzen der Kürze halber $n=3$, sodass die Gleichung $U^{\prime\prime}=0$ eine reelle Wurzel $u^{\prime\prime}$ hat; denn man sieht ohne Mühe, dass dieselbe Schlussweise für jeden anderen Wert von $n$ gilt. Dann behauptet der berühmte de Foncenex, dass sich der Koeffizient $M^{\prime\prime}$ durch $u^{\prime\prime}$ und die Koeffizienten in $U^{\prime}$ (die, wie man leicht erkennt, Polynome in den Koeffizienten in $Z$ sind), also durch $u^{\prime\prime}$ und die Koeffizienten in
\SourceLeaf{024}
$Z$ rational bestimmen lässt und daher reell ist. Hieraus folgt, dass die Wurzeln der Gleichung $u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime}+M^{\prime\prime}=0$ in der Form $p+q\BareRoot{-1}$ enthalten sein werden; sie werden aber offenbar zugleich die Gleichung $U^{\prime}=0$ erfüllen. Es gibt daher einen Wert von $u^{\prime}$, der in der Form $p+q\BareRoot{-1}$ enthalten ist. Nun lässt sich der Koeffizient $M^{\prime}$ auf dieselbe Weise wie zuvor rational durch $u^{\prime}$ und die Koeffizienten in $Z$ bestimmen und wird daher ebenfalls in der Form $p+q\BareRoot{-1}$ enthalten sein. Somit werden die Wurzeln der Gleichung $uu+u^{\prime}u+M^{\prime}$ in derselben Form enthalten sein und zugleich die Gleichung $U=0$ erfüllen; das heißt, diese Gleichung wird eine Wurzel in der Form $p+q\BareRoot{-1}$ haben. Schließlich folgt hieraus auf ähnliche Weise, dass auch $M$ in derselben Form enthalten ist, ebenso eine Wurzel der Gleichung $zz+uz+M=0$, die offenbar auch die vorgelegte Gleichung $Z=0$ erfüllen wird. Daher wird jede Gleichung wenigstens eine Wurzel der Form $p+q\BareRoot{-1}$ haben.

\Article{11}
Die Einwände 1, 2 und 3, die ich gegen \textsc{Eulers} ersten Beweis erhoben habe (Artikel 8), haben gegen diese Methode dieselbe Beweiskraft, jedoch mit dem Unterschied, dass der zweite Einwand, dem \textsc{Eulers} Beweis nur in einigen besonderen Fällen ausgesetzt war, den vorliegenden in allen Fällen treffen muss. Man kann nämlich a priori beweisen: Selbst wenn eine Formel gegeben ist, die den Koeffizienten $M^{\prime}$ rational durch $u^{\prime}$ und die Koeffizienten in $Z$ ausdrückt, muss diese für mehrere Werte von $u^{\prime}$ notwendig unbestimmt werden. Ebenso wird die Formel, die den Koeffizienten $M^{\prime\prime}$ durch $u^{\prime\prime}$ darstellt, für gewisse Werte von $u^{\prime\prime}$ unbestimmt usw. Dies erkennt man am deutlichsten, wenn man eine Gleichung vierten Grades als Beispiel nimmt. Wir setzen also $m=4$, und die Wurzeln der Gleichung $Z=0$ seien $\alpha$, $\beta$, $\gamma$, $\delta$. Dann ist klar, dass die Gleichung $U=0$ sechsten Grades sein wird und ihre Wurzeln $-(\alpha+\beta)$, $-(\alpha+\gamma)$, $-(\alpha+\delta)$, $-(\beta+\gamma)$, $-(\beta+\delta)$, $-(\gamma+\delta)$ sind. Die Gleichung $U^{\prime}=0$ ist dagegen fünfzehnten Grades, und die Werte von $u^{\prime}$ sind
\[
\begin{gathered}
2\alpha+\beta+\gamma,\quad 2\alpha+\beta+\delta,\quad 2\alpha+\gamma+\delta,\\
2\beta+\alpha+\gamma,\quad 2\beta+\alpha+\delta,\quad 2\beta+\gamma+\delta,\\
2\gamma+\alpha+\beta,\quad 2\gamma+\alpha+\delta,\quad 2\gamma+\beta+\delta,\\
2\delta+\alpha+\beta,\quad 2\delta+\alpha+\gamma,\quad 2\delta+\beta+\gamma,\\
\alpha+\beta+\gamma+\delta,\quad\alpha+\beta+\gamma+\delta,\quad\alpha+\beta+\gamma+\delta
\end{gathered}
\]
Bei dieser Gleichung muss man nun stehen bleiben, da ihr Grad ungerade ist. Sie wird tatsächlich die reelle Wurzel $\alpha+\beta+\gamma+\delta$ haben (die dem ersten Koeffizienten in $Z$ mit umgekehrtem Vorzeichen gleich und daher nicht nur reell, sondern auch rational sein wird, wenn die Koeffi\SourceLeaf{025}zienten in $Z$ rational sind). Man kann aber ohne Mühe erkennen: Ist eine Formel gegeben, die den Wert von $M^{\prime}$ rational durch den zugehörigen Wert von $u^{\prime}$ ausdrückt, so wird sie notwendig für $u^{\prime}=\alpha+\beta+\gamma+\delta$ unbestimmt. Denn dieser Wert ist \textit{dreimal} eine Wurzel der Gleichung $U^{\prime}=0$, und ihm entsprechen drei Werte von $M^{\prime}$, nämlich $(\alpha+\beta)(\gamma+\delta)$, $(\alpha+\gamma)(\beta+\delta)$ und $(\alpha+\delta)(\beta+\gamma)$, die alle irrational sein können. Offenbar könnte aber eine rationale Formel in diesem Fall weder einen irrationalen Wert von $M^{\prime}$ noch drei verschiedene Werte liefern. Aus diesem Beispiel lässt sich hinreichend entnehmen, dass die Methode des berühmten \textsc{de Foncenex} keineswegs befriedigt. Soll sie aber in jeder Hinsicht vollständig werden, so muss die Eliminationstheorie weit tiefer untersucht werden.

\Article{12}
Schließlich hat der ausgezeichnete \textsc{La Grange} unseren Satz in der Abhandlung \textit{Sur la forme des racines imaginaires des équations, Nouv. Mém. de l'Acad. de Berlin} 1772, S. 222 ff., behandelt. Dieser große Mathematiker hat sich besonders bemüht, die Mängel in \textsc{Eulers} erstem Beweis zu ergänzen, und tatsächlich vor allem das, was oben (Artikel 8) den zweiten und vierten Einwand ausmacht, so tief untersucht, dass nichts weiter zu wünschen bleibt, außer dass vielleicht in der früheren Untersuchung über die Eliminationstheorie, auf der diese ganze Untersuchung beruht, einige Zweifel übrig zu sein scheinen. --- Den dritten Einwand hat er jedoch überhaupt nicht berührt; vielmehr baut die ganze Untersuchung auf der Voraussetzung auf, jede Gleichung vom Grad $m$ habe tatsächlich $m$ Wurzeln.

Nach sorgfältiger Erwägung dessen, was bisher dargelegt wurde, hoffe ich daher, dass den Sachkundigen ein neuer, aus ganz anderen Grundsätzen abgeleiteter Beweis dieses höchst wichtigen Satzes nicht unwillkommen sein wird. Diesen darzustellen, gehe ich nun sogleich an.

\Article{13}
\textsc{Lemma.} \textit{Bezeichnet $m$ eine beliebige positive ganze Zahl, so ist die Funktion $\sin\varphi\mathbin{.}x^m-\sin m\varphi\mathbin{.}r^{m-1}x+\sin(m-1)\varphi\mathbin{.}r^m$ durch $xx-2\cos\varphi\mathbin{.}rx+rr$ teilbar.}

\textit{Beweis.} Für $m=1$ wird jene Funktion $=0$ und ist daher durch jeden Faktor teilbar; für $m=2$ wird der Quotient gleich $\sin\varphi$, und für jeden größeren Wert ist der Quotient $\sin\varphi\mathbin{.}x^{m-2}+\sin2\varphi\mathbin{.}rx^{m-3}+\sin3\varphi\mathbin{.}rrx^{m-4}+\text{usw.}+\sin(m-1)\varphi\mathbin{.}r^{m-2}$. Denn man bestätigt leicht, dass nach Multiplikation dieser Funktion mit $xx-2\cos\varphi\mathbin{.}rx+rr$ das Produkt der vorgelegten Funktion gleich wird.

\SourceLeaf{026}
\Article{14}
\textsc{Lemma.} \textit{Sind die Größe $r$ und der Winkel $\varphi$ so bestimmt, dass die Gleichungen}
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi+Br^{m-2}\cos(m-2)\varphi+\text{usw.}\\
&\hspace{3em}+Krr\cos2\varphi+Lr\cos\varphi+M=0\quad.\quad.\quad[1]\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi+Br^{m-2}\sin(m-2)\varphi+\text{usw.}\\
&\hspace{3em}+Krr\sin2\varphi+Lr\sin\varphi=0\quad.\quad.\quad[2]
\end{aligned}
\]
\textit{gelten, so ist das Polynom $x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}+Kxx+Lx+M=X$ durch den quadratischen Faktor $xx-2\cos\varphi\mathbin{.}rx+rr$ teilbar, sofern nicht $r\sin\varphi$ $=0$ gilt; ist dagegen $r\sin\varphi=0$, so ist dasselbe Polynom durch den linearen Faktor $x-r\cos\varphi$ teilbar.}

\textit{Beweis.} I. Nach dem vorigen Artikel sind alle folgenden Größen durch $xx-2\cos\varphi\mathbin{.}rx+rr$ teilbar:
{\small
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{rll}
\sin\varphi\mathbin{.}rx^m&-\sin m\varphi\mathbin{.}r^m x&+\sin(m-1)\varphi\mathbin{.}r^{m+1}\\
A\sin\varphi\mathbin{.}rx^{m-1}&-A\sin(m-1)\varphi\mathbin{.}r^{m-1}x&+A\sin(m-2)\varphi\mathbin{.}r^m\\
B\sin\varphi\mathbin{.}rx^{m-2}&-B\sin(m-2)\varphi\mathbin{.}r^{m-2}x&+B\sin(m-3)\varphi\mathbin{.}r^{m-1}\\
&\text{usw.}&\text{usw.}\\
K\sin\varphi\mathbin{.}rxx&-K\sin2\varphi\mathbin{.}rrx&+K\sin\varphi\mathbin{.}r^3\\
L\sin\varphi\mathbin{.}rx&-L\sin\varphi\mathbin{.}rx&\qquad *\\
M\sin\varphi\mathbin{.}r&\qquad *&+M\sin(-\varphi)\mathbin{.}r
\end{array}
\]
}
Daher ist auch ihre Summe durch $xx-2\cos\varphi\mathbin{.}rx+rr$ teilbar. Die ersten Teile dieser Größen bilden aber die Summe $\sin\varphi\mathbin{.}rX$; die zweiten ergeben zusammen nach $[2]$ den Wert $0$. Dass auch die Summe der dritten Teile verschwindet, erkennt man leicht, wenn man $[1]$ mit $\sin\varphi$ und $[2]$ mit $\cos\varphi$ multipliziert und das erste Produkt vom zweiten abzieht. Daraus folgt, dass das Polynom $\sin\varphi\mathbin{.}rX$ durch $xx-2\cos\varphi\mathbin{.}rx+rr$ teilbar ist, und damit auch das Polynom $X$, sofern nicht $r\sin\varphi=0$ gilt. Q. E. P.

II. Ist dagegen $r\sin\varphi=0$, so ist entweder $r=0$ oder $\sin\varphi=0$. Im ersten Fall ist nach $[1]$ auch $M=0$, und daher ist $X$ durch $x$ oder durch $x-r\cos\varphi$ teilbar; im zweiten Fall ist $\cos\varphi=\pm1$, $\cos2\varphi=+1$, $\cos3\varphi=\pm1$ und allgemein $\cos n\varphi=\cos\varphi^n$. Wegen $[1]$ ergibt sich also $X=0$, wenn man $x=r\cos\varphi$ setzt, und folglich ist das Polynom $X$ durch $x-r\cos\varphi$ teilbar. Q. E. S.

\SourceLeaf{027}
\Article{15}
Der vorige Satz wird gewöhnlich mit Hilfe imaginärer Größen bewiesen; siehe \textsc{Euler}, \textit{Introd. in Anal. Inf.}, Bd. I, S. 110. Ich hielt es für der Mühe wert zu zeigen, wie er sich ebenso leicht ohne ihre Hilfe herleiten lässt. Es ist nun klar, dass zum Beweis unseres Satzes nur noch Folgendes zu zeigen ist: \textit{Für jedes vorgegebene Polynom $X$ der Form $x^m+Ax^{m-1}+Bx^{m-2}+\text{usw.}+Lx+M$ lassen sich $r$ und $\varphi$ so bestimmen, dass die Gleichungen $[1]$ und $[2]$ gelten.} Daraus folgt nämlich, dass $X$ einen reellen Faktor ersten oder zweiten Grades besitzt. Die Division ergibt notwendig einen reellen Quotienten niedrigeren Grades, der aus demselben Grund ebenfalls einen Faktor ersten oder zweiten Grades besitzt. Setzt man dieses Verfahren fort, so wird $X$ schließlich in reelle lineare oder quadratische Faktoren zerlegt. Diesen Satz zu beweisen ist also das Ziel der folgenden Untersuchungen.

\Needspace{15\baselineskip}
\Article{16}
Man denke sich eine feste unendliche Ebene (die Ebene der Tafel, Fig. 1) und darin eine feste unendliche Gerade $GC$, die durch einen festen Punkt $C$ geht. Man wähle eine Länge als Einheit, sodass sich alle Geradenlängen durch Zahlen ausdrücken lassen. In jedem Punkt $P$ der Ebene, dessen Abstand vom Mittelpunkt $C$ gleich $r$ ist und dessen Winkel $GCP=\varphi$ beträgt, errichte man eine Senkrechte gleich dem Wert des Ausdrucks
\[
r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi+\text{usw.}+Lr\sin\varphi
\]
den ich im Folgenden der Kürze halber stets mit $T$ bezeichnen werde. Den Abstand $r$ betrachte ich stets als positiv. Für Punkte auf der anderen Seite der Achse muss der Winkel $\varphi$ entweder als größer als zwei rechte Winkel oder als negativ angesehen werden (was hier auf dasselbe hinausläuft). Die Endpunkte dieser Senkrechten (die für einen positiven Wert von $T$ oberhalb der Ebene, für einen negativen unterhalb und bei verschwindendem Wert in der Ebene selbst zu nehmen sind) liegen auf einer stetigen gekrümmten Fläche, die sich nach allen Richtungen ins Unendliche erstreckt. Ich werde sie im Folgenden der Kürze halber die \textit{erste Fläche} nennen. Ganz ebenso beziehe man auf dieselbe Ebene, denselben Mittelpunkt und dieselbe Achse eine andere Fläche, deren Höhe über jedem Punkt der Ebene gleich
\[
r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi+\text{usw.}+Lr\cos\varphi+M
\]
ist; diesen Ausdruck werde ich der Kürze halber stets mit $U$ bezeichnen. Diese Fläche, die ebenfalls stetig ist und sich nach allen Richtungen ins Unendliche erstreckt, werde ich von der vorigen durch die Bezeichnung
\SourceLeaf{028}
\textit{zweite Fläche} unterscheiden. Damit ist klar, dass die ganze Aufgabe darin besteht zu zeigen, dass es mindestens einen Punkt gibt, der zugleich in der Ebene, auf der ersten Fläche und auf der zweiten Fläche liegt.

\Article{17}
Man erkennt leicht, dass die erste Fläche teils oberhalb, teils unterhalb der Ebene liegt. Denn offenbar lässt sich der Abstand $r$ vom Mittelpunkt so groß wählen, dass die übrigen Glieder in $T$ gegenüber dem ersten Glied $r^m\sin m\varphi$ verschwinden; dieses kann aber durch geeignete Wahl des Winkels $\varphi$ sowohl positiv als auch negativ werden. Die feste Ebene wird daher notwendig von der ersten Fläche geschnitten. Diese Schnittlinie der Ebene mit der ersten Fläche werde ich die \textit{erste Linie} nennen; sie wird also durch die Gleichung $T=0$ bestimmt. Aus demselben Grund wird die Ebene von der zweiten Fläche geschnitten; der Schnitt bildet eine durch die Gleichung $U=0$ bestimmte Kurve, die ich die \textit{zweite Linie} nennen werde. Eigentlich besteht jede der beiden Kurven aus mehreren Zweigen, die vollständig voneinander getrennt sein können, während jeder für sich eine stetige Linie ist. Die erste Linie ist sogar stets eine sogenannte zusammengesetzte Kurve, und die Achse $GC$ ist als Teil dieser Kurve anzusehen: Welchen Wert man $r$ auch gibt, es gilt stets $T$ $=0$, wenn $\varphi$ $=0$ oder $=180^{0}$ ist. Doch ist es besser, die Gesamtheit aller Zweige, die durch sämtliche Punkte mit $T=0$ gehen, als eine einzige Kurve zu betrachten (entsprechend dem in der höheren Geometrie allgemein üblichen Gebrauch), und ebenso sämtliche Zweige durch alle Punkte mit $U=0$. Es ist nun klar, dass die Aufgabe darauf zurückgeführt ist zu zeigen, dass es mindestens einen Punkt in der Ebene gibt, in dem irgendein Zweig der ersten Linie von einem Zweig der zweiten Linie geschnitten wird. Dazu müssen wir die Beschaffenheit dieser Linien näher betrachten.

\Article{18}
Zunächst bemerke ich, dass beide Kurven algebraisch sind, und zwar bei Darstellung durch rechtwinklige Koordinaten vom Grad $m$. Wählt man nämlich den Anfangspunkt der Abszissen in $C$, die Abszissen $x$ in Richtung $G$ und die Ordinaten $y$ in Richtung $P$, so gilt $x=r\cos\varphi$, $y=r\sin\varphi$ und daher allgemein, welchen Wert $n$ auch haben mag,
\[
\begin{aligned}
r^n\sin n\varphi={}&nx^{n-1}y-\frac{n\mathbin{.}n-1\mathbin{.}n-2}{1\mathbin{.}2\mathbin{.}3}x^{n-3}y^3\\
&+\frac{n\mathbin{.}\mathbin{.}\mathbin{.}n-4}{1\mathbin{.}\mathbin{.}\mathbin{.}\mathbin{.}5}x^{n-5}y^5-\text{usw.},\\
r^n\cos n\varphi={}&x^n-\frac{n\mathbin{.}n-1}{1\mathbin{.}2}x^{n-2}yy\\
&+\frac{n\mathbin{.}n-1\mathbin{.}n-2\mathbin{.}n-3}{1\mathbin{.}2\mathbin{.}3\mathbin{.}4}x^{n-4}y^4-\text{usw.}
\end{aligned}
\]
Also bestehen sowohl $T$ als auch $U$ aus mehreren Gliedern der Form $ax^{\alpha}y^{\beta}$,
\SourceLeaf{029}
wobei $\alpha$ und $\beta$ positive ganze Zahlen bezeichnen, deren Summe im größten Fall $=m$ ist. Ferner lässt sich leicht voraussehen, dass alle Glieder von $T$ den Faktor $y$ enthalten und die erste Linie somit eigentlich aus einer Geraden (mit der Gleichung $y=0$) und einer Kurve vom Grad $m-1$ zusammengesetzt ist; doch brauchen wir auf diese Unterscheidung hier nicht einzugehen.

Wichtiger wird die Untersuchung sein, ob die erste und die zweite Linie ins Unendliche verlaufende Arme besitzen und wie viele und welcher Art diese sind. In unendlicher Entfernung vom Punkt $C$ fällt die erste Linie, deren Gleichung $\sin m\varphi+\frac{A}{r}\sin(m-1)\varphi+\frac{B}{rr}\sin(m-2)\varphi\ \text{usw.}=0$ lautet, mit der Linie zusammen, deren Gleichung $\sin m\varphi=0$ ist. Diese stellt $m$ Geraden dar, die sich im Punkt $C$ schneiden. Die erste ist die Achse $GCG^{\prime}$; die übrigen sind gegen sie unter den Winkeln $\frac{1}{m}180$, $\frac{2}{m}180$, $\frac{3}{m}180$ usw. Grad geneigt. Die erste Linie besitzt daher $2m$ unendliche Zweige, welche den Umfang eines mit unendlichem Radius beschriebenen Kreises in $2m$ gleiche Teile zerlegen: Der erste Zweig schneidet den Umfang im Schnittpunkt von Kreis und Achse, der zweite im Abstand $\frac{1}{m}180^{0}$, der dritte im Abstand $\frac{2}{m}180^{0}$ usw. Ebenso besitzt die zweite Linie in unendlicher Entfernung vom Mittelpunkt eine durch die Gleichung $\cos m\varphi=0$ ausgedrückte Asymptote. Diese ist eine Gesamtheit von $m$ Geraden, die sich ebenfalls im Punkt $C$ unter gleichen Winkeln schneiden, jedoch so, dass die erste mit der Achse $CG$ den Winkel $\frac{1}{m}90^{0}$ bildet, die zweite den Winkel $\frac{3}{m}90^{0}$, die dritte den Winkel $\frac{5}{m}90^{0}$ usw. Daher besitzt auch die zweite Linie $2m$ unendliche Zweige, von denen jeder die Mitte zwischen zwei benachbarten Zweigen der ersten Linie einnimmt. Sie schneiden also den Umfang eines mit unendlich großem Radius beschriebenen Kreises in Punkten, deren Winkelabstände von der Achse $\frac{1}{m}90^{0}$, $\frac{3}{m}90^{0}$, $\frac{5}{m}90^{0}$ usw. betragen. Ferner ist klar, dass die Achse selbst stets zwei unendliche Zweige der ersten Linie bildet, nämlich den ersten und den an der Stelle $m+1$. Sehr deutlich zeigt sich diese Lage der Zweige in Fig. 2, die für den Fall $m=4$ gezeichnet ist. Die Zweige der zweiten Linie sind dort zur Unterscheidung von denen der ersten punktiert dargestellt; dasselbe gilt auch für die vierte Figur\HistoricalNote{8}. --- Da diese Folgerungen aber von größter Bedeutung sind und unendlich große Größen bei manchen Lesern Anstoß erregen könnten, werde ich im nächsten Artikel zeigen, wie man sie auch ohne die Hilfe von Unendlichkeiten herleiten kann.

\Article{19}
\textsc{Satz.} \textit{Bleibt alles wie oben, so lässt sich um den Mittelpunkt $C$ ein Kreis beschreiben,}
\SourceLeaf{030}
\textit{auf dessen Umfang $2m$ Punkte mit $T=0$ und ebenso viele mit $U=0$ liegen, und zwar so, dass jeder der letzteren zwischen zweien der ersteren liegt.}

Die Summe aller positiv genommenen Koeffizienten $A,B$ usw. $K,L,M$ sei $=S$, und man wähle $R$ zugleich $>S\BareRoot{2}$ und $>1$\HistoricalNote{9}. Dann behaupte ich, dass für den mit dem Radius $R$ beschriebenen Kreis notwendig gilt, was der Satz ausspricht. Der Kürze halber bezeichne man den Punkt dieses Umfangs, der $\frac1m45$ Grad von dessen Schnitt mit dem linken Teil der Achse entfernt ist, oder für den $\varphi=\frac1m45^{0}$ gilt, mit (1); ebenso den Punkt im Abstand $\frac3m45^{0}$ von diesem Schnitt, oder für den $\varphi=\frac3m45^{0}$ gilt, mit (3); ferner den Punkt mit $\varphi=\frac5m45^{0}$ mit (5) usw. bis zu $(8m-1)$. Dieser liegt $\frac{8m-1}m45$ Grad von jenem Schnitt entfernt, wenn man stets in derselben Richtung fortschreitet (oder $\frac1m45^{0}$ in der entgegengesetzten Richtung). So erhält man insgesamt $4m$ Punkte auf dem Umfang in gleichen Abständen. Zwischen $(8m-1)$ und (1) liegt ein Punkt mit $T=0$; ebenso liegt je ein solcher Punkt zwischen (3) und (5), zwischen (7) und (9), zwischen (11) und (13) usw., sodass ihre Anzahl $2m$ beträgt. Auf dieselbe Weise liegen je einzelne Punkte mit $U=0$ zwischen (1) und (3), zwischen (5) und (7), zwischen (9) und (11); ihre Anzahl ist also ebenfalls $=2m$. Außer diesen $4m$ Punkten gibt es schließlich auf dem ganzen Umfang keine weiteren, in denen entweder $T$ oder $U$ den Wert $=0$ hat.

\textit{Beweis.} I. Im Punkt (1) ist $m\varphi=45^{0}$ und daher
\[ T=R^{m-1}(R\BareRoot{\tfrac12}+A\sin(m-1)\varphi+\tfrac BR\sin(m-2)\varphi+\text{usw.}+\tfrac L{R^{m-2}}\sin\varphi)
\]
Die Summe $A\sin(m-1)\varphi+\frac BR\sin(m-2)\varphi$ usw. kann aber gewiss nicht größer als $S$ sein und ist daher notwendig kleiner als $R\BareRoot{\frac12}$. Daraus folgt, dass der Wert von $T$ in diesem Punkt gewiss positiv ist. Umso mehr hat also $T$ einen positiven Wert, wenn $m\varphi$ zwischen $45^{0}$ und $135^{0}$ liegt, d.\,h. der Wert von $T$ ist vom Punkt (1) bis (3) stets positiv. Aus demselben Grund hat $T$ vom Punkt (9) bis (11) überall einen positiven Wert und allgemein von jedem Punkt $(8k+1)$ bis $(8k+3)$, wobei $k$ eine beliebige ganze Zahl bezeichnet. Ebenso hat $T$ überall zwischen (5) und (7), zwischen (13) und (15) usw. und allgemein zwischen $(8k+5)$ und $(8k+7)$ einen negativen Wert; in allen diesen Intervallen kann es also nirgends $=0$ sein. Da dieser Wert aber in (3) positiv und in (5) negativ ist, muss er irgendwo zwischen (3) und (5) $=0$ sein; ebenso irgendwo zwischen (7) und (9), zwischen (11) und (13) usw.
\SourceLeaf{031}
bis einschließlich des Intervalls zwischen $(8m-1)$ und (1), sodass insgesamt in $2m$ Punkten $T=0$ gilt. Q. E. P.

II. Dass es außer diesen $2m$ Punkten keine weiteren mit dieser Eigenschaft gibt, erkennt man folgendermaßen. Da zwischen (1) und (3), zwischen (5) und (7) usw. keine solchen Punkte liegen, könnte es mehr davon nur geben, wenn in irgendeinem Intervall zwischen (3) und (5) oder zwischen (7) und (9) usw. mindestens zwei lägen. Dann müsste aber $T$ irgendwo in demselben Intervall ein \textit{Maximum} oder \textit{Minimum} sein, und daher wäre $\frac{\mathrm dT}{\mathrm d\varphi}=0$. Es ist jedoch $\frac{\mathrm dT}{\mathrm d\varphi}=mR^{m-2}(R\cos m\varphi+\frac{m-1}mA\cos(m-1)\varphi+\text{usw.})$, und $\cos m\varphi$ ist zwischen (3) und (5) stets negativ und $>\BareRoot{\frac12}$. Daraus erkennt man leicht, dass $\frac{\mathrm dT}{\mathrm d\varphi}$ in diesem ganzen Intervall eine negative Größe ist; ebenso ist es zwischen (7) und (9) überall positiv, zwischen (11) und (13) negativ usw. Es kann also in keinem dieser Intervalle 0 sein, und die Annahme kann nicht bestehen. Folglich usw. Q. E. S.

III. Ganz ebenso beweist man, dass $U$ überall zwischen (3) und (5), zwischen (11) und (13) usw. und allgemein zwischen $(8k+3)$ und $(8k+5)$ einen negativen Wert hat, dagegen zwischen (7) und (9), zwischen (15) und (17) usw. und allgemein zwischen $(8k+7)$ und $(8k+9)$ einen positiven. Daraus folgt sofort, dass irgendwo zwischen (1) und (3), zwischen (5) und (7) usw., also in $2m$ Punkten, $U=0$ gelten muss. In keinem dieser Intervalle kann aber $\frac{\mathrm dU}{\mathrm d\varphi}=0$ sein (was man leicht ebenso wie oben beweist). Daher gibt es auf dem Kreisumfang nicht mehr als jene $2m$ Punkte, in denen $U=0$ gilt. Q. E. T. und Q.

Der Teil des Satzes, wonach es nicht mehr als $2m$ Punkte mit $T=0$ und nicht mehr als $2m$ Punkte mit $U=0$ gibt, lässt sich übrigens auch daraus beweisen, dass die Gleichungen $T=0$, $U=0$ Kurven vom Grad $m$ darstellen. Aus der höheren Geometrie ist bekannt, dass solche Kurven von einem Kreis als Kurve zweiten Grades nicht in mehr als $2m$ Punkten geschnitten werden können.

\Article{20} Beschreibt man um denselben Mittelpunkt einen anderen Kreis mit einem größeren Radius als $R$ und teilt ihn auf dieselbe Weise, so liegt auch auf ihm zwischen den Punkten (3) und (5) ein Punkt mit $T=0$, ebenso zwischen (7) und (9) usw. Man erkennt leicht, dass solche zwischen (3) und (5) auf den beiden Umfängen liegenden Punkte einander umso näher sein müssen, je weniger sich der Radius dieses Kreises vom Radius $R$ unterscheidet. Dasselbe gilt, wenn man einen Kreis mit einem etwas kleineren Radius als $R$ beschreibt, der jedoch größer als $S\BareRoot{2}$ und 1 bleibt. Daraus versteht man ohne Mühe, dass der Umfang des mit dem Radius $R$ beschriebenen Kreises
\SourceLeaf{032}
in dem Punkt zwischen (3) und (5), in dem $T=0$ gilt, tatsächlich von irgendeinem Zweig der ersten Linie \textit{geschnitten} wird; dasselbe gilt für die übrigen Punkte mit $T=0$. Ebenso ist klar, dass der Umfang dieses Kreises in allen $2m$ Punkten mit $U=0$ von irgendeinem Zweig der zweiten Linie geschnitten wird. Diese Folgerungen lassen sich auch so ausdrücken: Beschreibt man um den Mittelpunkt $C$ einen Kreis von der erforderlichen Größe, so treten $2m$ Zweige der ersten Linie und ebenso viele der zweiten in ihn ein, und zwar so, dass je zwei benachbarte Zweige der ersten Linie durch irgendeinen Zweig der zweiten voneinander getrennt werden. Siehe Fig. 2, in der der Kreis nun eine endliche statt einer unendlichen Größe hat. Die den einzelnen Zweigen beigeschriebenen Zahlen dürfen nicht mit den Zahlen verwechselt werden, mit denen ich im vorigen und in diesem Artikel der Kürze halber bestimmte Grenzen auf dem Umfang bezeichnet habe.

\Article{21} Aus dieser gegenseitigen Lage der in den Kreis eintretenden Zweige lässt sich die Notwendigkeit eines Schnittes irgendeines Zweiges der ersten Linie mit einem Zweig der zweiten innerhalb des Kreises auf so viele verschiedene Arten herleiten, dass ich beinahe nicht weiß, welche Methode vor den übrigen zu wählen ist. Am deutlichsten scheint mir die folgende. Bezeichnen wir (Fig. 2) den Punkt des Kreisumfangs, in dem er vom linken Teil der Achse geschnitten wird (der selbst einer der $2m$ Zweige der ersten Linie ist), mit 0; den nächsten Punkt, in dem ein Zweig der zweiten Linie eintritt, mit 1; den darauf folgenden, in dem der zweite Zweig der ersten Linie eintritt, mit 2; und so fort bis $4m-1$. Damit tritt in jedem mit einer geraden Zahl bezeichneten Punkt ein Zweig der zweiten Linie in den Kreis ein, dagegen ein Zweig der zweiten Linie in allen mit ungeraden Zahlen bezeichneten Punkten. Aus der höheren Geometrie ist nun bekannt, dass jede algebraische Kurve (oder jeder einzelne Teil einer algebraischen Kurve, falls sie aus mehreren zusammengesetzt ist) entweder in sich zurückkehrt oder nach beiden Seiten ins Unendliche verläuft. Tritt also irgendein Zweig einer algebraischen Kurve in ein begrenztes Gebiet ein, so muss er es notwendig irgendwo wieder verlassen\HistoricalNote{10}. Daraus schließt man leicht, dass jeder mit einer geraden Zahl\SourceLeaf{033}
 bezeichnete Punkt (oder der Kürze halber \textit{jeder gerade Punkt}) innerhalb des Kreises durch einen Zweig der ersten Linie mit einem anderen geraden Punkt verbunden sein muss; ebenso jeder mit einer ungeraden Zahl bezeichnete Punkt durch einen Zweig der zweiten Linie mit einem anderen solchen Punkt. Obwohl diese Verbindung von je zwei Punkten je nach der Beschaffenheit des Polynoms $X$ sehr verschieden sein und daher nicht allgemein bestimmt werden kann, lässt sich doch leicht beweisen, dass \textit{sie, wie sie auch beschaffen sein mag, stets einen Schnitt der ersten mit der zweiten Linie hervorbringt.}

\Article{22} Der Beweis dieser Notwendigkeit lässt sich wohl am bequemsten durch Widerspruch führen. Nehmen wir also an, die Verbindung je zweier gerader und je zweier ungerader Punkte könne so eingerichtet werden, dass daraus kein Schnitt eines Zweiges der ersten Linie mit einem Zweig der zweiten entsteht. Da die Achse ein Teil der ersten Linie ist, ist offenbar der Punkt 0 mit dem Punkt $2m$ verbunden. Der Punkt 1 kann daher mit keinem jenseits der Achse liegenden Punkt verbunden sein, d.\,h. mit keinem Punkt, der durch eine größere Zahl als $2m$ bezeichnet wird; sonst würde die Verbindungslinie notwendig die Achse schneiden. Nimmt man also an, \mbox{1 sei mit dem Punkt $n$ verbunden, so ist $n<2m$}. Aus einem ähnlichen Grund gilt $n^{\prime}<n$, wenn man annimmt, 2 sei mit $n^{\prime}$ verbunden; sonst würde nämlich der Zweig $2\ldots n^{\prime}$ notwendig den Zweig $1\ldots n$ schneiden. Aus demselben Grund ist der Punkt 3 mit einem der zwischen 4 und $n^{\prime}$ liegenden Punkte verbunden. Nimmt man an, 3, 4, 5 usw. seien mit $n^{\prime\prime}$, $n^{\prime\prime\prime}$, $n^{\prime\prime\prime\prime}$ usw. verbunden, so liegt offenbar $n^{\prime\prime\prime}$ zwischen 5 und $n^{\prime\prime}$, $n^{\prime\prime\prime\prime}$ zwischen 6 und $n^{\prime\prime\prime}$ usw. Es ist also klar, dass man schließlich zu irgendeinem Punkt $h$ gelangt, der mit dem Punkt $h+2$ verbunden ist. Dann schneidet der Zweig, der im Punkt $h+1$ in den Kreis eintritt, notwendig den Zweig, der die Punkte $h$ und $h+2$ verbindet. Da aber der eine dieser beiden Zweige zur ersten Linie und der andere zur zweiten gehört, ist nun klar, dass die Annahme widersprüchlich ist und daher notwendig irgendwo ein Schnitt der ersten mit der zweiten Linie stattfindet.
\SourceLeaf{034}
Verbindet man dies mit dem Vorhergehenden, so ergibt sich aus allen dargelegten Untersuchungen, dass der Satz, \textit{jedes Polynom in einer Variablen lasse sich in reelle Faktoren ersten oder zweiten Grades zerlegen}, mit voller Strenge bewiesen ist.

\Article{23} Aus denselben Grundsätzen lässt sich übrigens ohne große Schwierigkeit herleiten, dass es nicht nur einen, sondern mindestens $m$ Schnitte der ersten mit der zweiten Linie gibt. Allerdings kann die erste Linie auch von mehreren Zweigen der zweiten im selben Punkt geschnitten werden; in diesem Fall besitzt das Polynom $X$ mehrere gleiche Faktoren. Da es hier jedoch genügt, die Notwendigkeit eines einzigen Schnittes bewiesen zu haben, halte ich mich der Kürze halber nicht länger dabei auf. Aus demselben Grund gehe ich hier auch auf andere Eigenschaften dieser Linien nicht näher ein, etwa darauf, dass die Schnitte stets unter rechten Winkeln erfolgen; oder dass, wenn mehrere Arme beider Kurven in demselben Punkt zusammenkommen, ebenso viele Arme der ersten wie der zweiten Linie vorhanden sind, die abwechselnd liegen und sich unter gleichen Winkeln schneiden usw.

Schließlich bemerke ich, dass es keineswegs unmöglich ist, den vorigen Beweis, den ich hier auf geometrische Grundsätze gestützt habe, auch in rein analytischer Form darzustellen. Doch glaubte ich, die hier entwickelte Darstellung werde weniger abstrakt ausfallen und die eigentliche Kraft des Beweises werde hier viel deutlicher vor Augen geführt, als von einem analytischen Beweis zu erwarten wäre.

Zum Abschluss werde ich noch eine andere Methode zum Beweis unseres Satzes andeuten. Auf den ersten Blick wird sie nicht nur von dem vorigen Beweis, sondern auch von allen übrigen oben angeführten Beweisen sehr verschieden erscheinen; ihrem Wesen nach ist sie dennoch eigentlich dieselbe wie die von \textsc{d'Alembert}. Den Vergleich mit dieser und die Untersuchung der Parallele zwischen beiden überlasse ich den Sachkundigen, allein für die sie hinzugefügt ist.

\Article{24} Über der Ebene von Fig. 4 denke ich mir die erste und die zweite Fläche in Bezug auf die Achse $CG$ und den festen Punkt $C$ auf dieselbe Weise wie oben beschrieben. Man nehme irgendeinen Punkt auf irgendeinem Zweig der ersten Linie, also einen Punkt mit $T=0$ (etwa einen beliebigen Punkt $M$ auf der Achse). Gilt in ihm nicht auch $U=0$, so gehe man von diesem Punkt auf der ersten Linie in der Richtung weiter, in der der absolute\SourceLeaf{035}
 Betrag von $U$ abnimmt. Nimmt im Punkt $M$ der absolute Betrag von $U$ nach beiden Seiten ab, so ist es gleichgültig, in welcher Richtung man weitergeht; was zu tun ist, wenn $U$ nach beiden Seiten wächst, werde ich sogleich zeigen. Es ist also klar, dass man, wenn man stets auf der ersten Linie weitergeht, notwendig schließlich zu einem Punkt gelangt, in dem $U=0$ gilt, oder zu einem solchen, in dem der Wert von $U$ ein Minimum wird, etwa zum Punkt $N$. Im ersten Fall ist das Gesuchte gefunden. Im zweiten lässt sich beweisen, dass sich in diesem Punkt mehrere Zweige der ersten Linie schneiden (und zwar eine gerade Anzahl von Zweigen), von denen die Hälfte so beschaffen ist, dass beim Abbiegen in einen von ihnen (nach dieser oder jener Seite) der Wert von $U$ weiterhin abnimmt. (Den Beweis dieses Satzes, der eher lang als schwierig ist, muss ich der Kürze halber weglassen.) Auf diesem Zweig kann man also wieder weitergehen, bis $U$ entweder $=0$ wird (wie es in Fig. 4 in $P$ geschieht) oder wiederum ein Minimum. Dann biegt man erneut ab und gelangt notwendig schließlich zu einem Punkt, in dem $U=0$ gilt.

Gegen diesen Beweis könnte man den Zweifel vorbringen, ob es nicht möglich sei, dass, wie weit man auch fortschreitet und obwohl der Wert von $U$ stets abnimmt, diese Abnahmen doch immer langsamer werden und jener Wert irgendeine Grenze nirgends erreicht. Dieser Einwand entspräche dem vierten in Artikel 6. Es wäre aber nicht schwer, eine Grenze anzugeben, jenseits deren sich der Wert von $U$ notwendig nicht nur immer schneller ändern muss, sondern auch nicht mehr \textit{abnehmen} kann. Der Wert 0 muss also notwendig schon vor dem Erreichen dieser Grenze vorgekommen sein. Dies und das Übrige, was ich in diesem Beweis nur andeuten konnte, behalte ich mir für eine andere Gelegenheit zu einer ausführlicheren Behandlung vor.

\begin{center}
\rule{8cm}{0.3pt}\\[8pt]
\textit{Die Grundsätze, auf denen dieser Beweis beruht, haben wir Anfang Oktober} 1797 \textit{entdeckt.}\\[8pt]
\rule{5cm}{0.3pt}
\end{center}

\clearpage
\SourceLeaf{036}
\pdfbookmark[1]{Figuren 1–4}{de-first-paper-figures}
\thispagestyle{empty}
\begin{center}
\resizebox{\linewidth}{!}{

}

\small\textit{Gauss, Werke, Band III, Seite 30}
\end{center}
\clearpage

\clearpage
\SourceLeaf{038}
\pdfbookmark[0]{Ein weiterer neuer Beweis}{de-second-paper}\hypertarget{de-second-paper}{}\zlabel{de-second-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.25in}
{\large\bfseries EIN WEITERER NEUER BEWEIS}\par
\vspace{.18in}
DES SATZES\par
\vspace{.35in}
{\Large\bfseries DASS JEDES POLYNOM\par
\medskip }\par
\vspace{.25in}
IN EINER VARIABLEN\par
\vspace{.25in}
{\bfseries IN REELLE FAKTOREN ERSTEN ODER ZWEITEN GRADES}\par
\vspace{.25in}
ZERLEGT WERDEN KANN\par
\vspace{.6in}
V O N\par
\vspace{.3in}
{\large CARL FRIEDRICH GAUSS}\par
\vspace{.35in}
DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN VORGELEGT, 1815, DEZEMBER 7.\par
\vspace{.65in}
\rule{.88\linewidth}{.3pt}\par
\medskip
{\small Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.\par}
\medskip
Göttingen \textsc{mdcccxvi}.\par
\medskip
\rule{.88\linewidth}{.3pt}
\end{center}
\clearpage

\SourceLeaf{040}
\fancyhead[L]{\small Ein weiterer neuer Beweis}
\begin{center}
\textbf{EIN WEITERER NEUER BEWEIS DES SATZES,}\\[12pt]
\textbf{DASS JEDES POLYNOM}\\[12pt]
IN EINER VARIABLEN\\[12pt]
\textbf{\parbox{.95\linewidth}{\centering IN REELLE FAKTOREN ERSTEN ODER ZWEITEN GRADES\\ZERLEGT WERDEN KANN.}}\\[12pt]
\rule{3cm}{0.3pt}
\end{center}

\SecondArticle{1} Obwohl der Beweis des Satzes über die Zerlegung von Polynomen in Faktoren, den ich in einer vor sechzehn Jahren veröffentlichten Abhandlung gegeben habe, sowohl an Strenge als auch an Einfachheit nichts zu wünschen übrig zu lassen scheint, hoffe ich doch, dass es den Mathematikern nicht unwillkommen sein wird, wenn ich auf dieselbe höchst wichtige Frage zurückkomme und versuche, einen anderen, nicht weniger strengen Beweis aus ganz anderen Grundsätzen zu begründen. Jener frühere Beweis hängt nämlich wenigstens zum Teil von geometrischen Betrachtungen ab; der Beweis, den ich hier darzustellen beginne, wird dagegen auf rein analytischen Grundsätzen beruhen. In der angeführten Abhandlung habe ich die bedeutenderen analytischen Methoden besprochen, mit denen andere Mathematiker bis dahin unseren Satz zu beweisen versucht hatten, und ihre Mängel ausführlich dargelegt. Der schwerwiegendste und tatsächlich grundlegende dieser Mängel ist allen jenen Versuchen ebenso wie den neueren, die mir bekannt geworden sind, gemeinsam. Doch habe ich schon damals erklärt, dass er bei einem analytischen Beweis keineswegs unvermeidlich zu sein scheint. Die Sachkundigen mögen nun beurteilen, ob die damals gegebene Zusage durch diese neuen Bemühungen vollständig eingelöst ist.

\SecondArticle{2} Der Hauptuntersuchung werden einige Voruntersuchungen vorausgeschickt, sowohl damit nicht der Eindruck entsteht, etwas fehle, als auch weil ihre Behandlung vielleicht selbst auf Dinge, die andere bereits\SourceLeaf{041}
 berührt haben, noch etwas neues Licht werfen kann. Zunächst werden wir den größten gemeinsamen Teiler zweier Polynome in einer Unbestimmten behandeln. Dabei sei vorweg bemerkt, dass hier stets nur von Polynomen die Rede ist: Bildet man aus zweien von ihnen ein Produkt, so heißt jedes ein \textit{Teiler} dieses Produkts. Der \textit{Grad} eines Teilers bestimmt sich nach dem Exponenten der höchsten darin vorkommenden Potenz der Unbestimmten, ohne jede Rücksicht auf die Zahlenkoeffizienten. Im Übrigen können wir die Eigenschaften gemeinsamer Teiler von Polynomen umso kürzer behandeln, als sie denen der gemeinsamen Teiler von Zahlen vollkommen entsprechen.

Sind zwei Polynome $Y,Y^{\prime}$ in der Unbestimmten $x$ gegeben, von denen das erste einen höheren oder wenigstens keinen niedrigeren Grad als das zweite hat, so bilden wir die folgenden Gleichungen:
\[
\begin{gathered} Y=qY^{\prime}+Y^{\prime\prime}\\ Y^{\prime}=q^{\prime}Y^{\prime\prime}+Y^{\prime\prime\prime}\\ Y^{\prime\prime}=q^{\prime\prime}Y^{\prime\prime\prime}+Y^{\prime\prime\prime\prime}\\ \text{usw. bis}\\ Y^{(\mu-1)}=q^{(\mu-1)}Y^{(\mu)}
\end{gathered}
\]
Dabei gilt folgende Regel: Zuerst wird $Y$ auf die übliche Weise durch $Y^{\prime}$ dividiert; dann $Y^{\prime}$ durch den Rest $Y^{\prime\prime}$ der ersten Division, der einen niedrigeren Grad als $Y^{\prime}$ hat; dann wieder der erste Rest durch den zweiten, $Y^{\prime\prime\prime}$, und so fort, bis man zu einer Division ohne Rest gelangt. Dass dies schließlich notwendig eintreten muss, folgt daraus, dass der Grad der Polynome $Y^{\prime},Y^{\prime\prime},Y^{\prime\prime\prime}$ usw. fortwährend abnimmt. Dass diese Funktionen ebenso wie die Quotienten $q,q^{\prime},q^{\prime\prime}$ usw. \textit{Polynome} in $x$ sind, braucht kaum erwähnt zu werden. Danach ist klar:

I. Geht man von der letzten dieser Gleichungen zur ersten zurück, so erkennt man, dass das Polynom $Y^{(\mu)}$ jedes der vorhergehenden teilt und daher gewiss ein gemeinsamer Teiler der vorgegebenen Polynome $Y,Y^{\prime}$ ist.

II. Geht man von der ersten Gleichung zur letzten weiter, so zeigt sich, dass jeder gemeinsame Teiler der Polynome $Y,Y^{\prime}$ auch jedes der folgenden und damit auch das letzte, $Y^{(\mu)}$, teilt. Die Polynome $Y,Y^{\prime}$ können daher keinen gemeinsamen Teiler höheren Grades als $Y^{(\mu)}$ haben. Jeder gemeinsame Teiler desselben Grades wie $Y^{(\mu)}$ steht zu diesem im Verhältnis einer Zahl zu einer Zahl; daher ist dieser selbst als größter gemeinsamer Teiler anzusehen.
\par
\SourceLeaf{042}
III. Hat $Y^{(\mu)}$ den Grad 0, ist es also eine Zahl, so kann keine Funktion der Unbestimmten $x$ im eigentlichen Sinne die Polynome $Y,Y^{\prime}$ teilen. In diesem Fall sagt man daher, diese Polynome hätten keinen gemeinsamen Teiler.

\Needspace{18\baselineskip}IV. Man nehme die vorletzte unserer Gleichungen und eliminiere daraus $Y^{(\mu-1)}$ mit Hilfe der drittletzten Gleichung; dann eliminiere man wiederum $Y^{(\mu-2)}$ mit Hilfe der vorhergehenden Gleichung und so fort. Auf diese Weise erhält man
\[
\begin{aligned}
Y^{(\mu)}&=+kY^{(\mu-2)}-k^{\prime}Y^{(\mu-1)}\\
&=-k^{\prime}Y^{(\mu-3)}+k^{\prime\prime}Y^{(\mu-2)}\\
&=+k^{\prime\prime}Y^{(\mu-4)}-k^{\prime\prime\prime}Y^{(\mu-3)}\\
&=-k^{\prime\prime\prime}Y^{(\mu-5)}+k^{\prime\prime\prime\prime}Y^{(\mu-4)}\\
&\quad\text{usw.}
\end{aligned}
\]
wenn man annimmt, die Polynome $k,k^{\prime},k^{\prime\prime}$ usw. seien nach der folgenden Regel gebildet:
\[
\begin{aligned}
k&=1\\
k^{\prime}&=q^{(\mu-2)}\\
k^{\prime\prime}&=q^{(\mu-3)}k^{\prime}+k\\
k^{\prime\prime\prime}&=q^{(\mu-4)}k^{\prime\prime}+k^{\prime}\\
k^{\prime\prime\prime\prime}&=q^{(\mu-5)}k^{\prime\prime\prime}+k^{\prime\prime}\\
&\quad\text{usw.}
\end{aligned}
\]
Damit gilt
\[
\pm k^{(\mu-2)}Y\mp k^{(\mu-1)}Y^{\prime}=Y^{(\mu)}
\]
wobei die oberen Zeichen für gerades $\mu$ und die unteren für ungerades gelten. Haben also $Y$ und $Y^{\prime}$ keinen gemeinsamen Teiler, so kann man auf diese Weise zwei Polynome $Z,Z^{\prime}$ in der Unbestimmten $x$ finden, sodass
\[
ZY+Z^{\prime}Y^{\prime}=1
\]
V. Diese Aussage gilt offenbar auch umgekehrt: Kann die Gleichung
\[
ZY+Z^{\prime}Y^{\prime}=1
\]
so erfüllt werden, dass $Z,Z^{\prime}$ Polynome in der Unbestimmten $x$ sind, dann können $Y$ und $Y^{\prime}$ gewiss keinen gemeinsamen Teiler haben.

\SourceLeaf{043}
\Needspace{16\baselineskip}\SecondArticle{3}
Die zweite Voruntersuchung betrifft die Umformung symmetrischer Funktionen. Es seien $a,b,c$ usw. unbestimmte Größen, und ihre Anzahl sei $m$. Mit $\lambda^{\prime}$ bezeichnen wir ihre Summe, mit $\lambda^{\prime\prime}$ die Summe ihrer Produkte aus je zweien, mit $\lambda^{\prime\prime\prime}$ die Summe ihrer Produkte aus je dreien usw., sodass die Entwicklung des Produkts
\[
(x-a)(x-b)(x-c)\, .\, .\, .\, .
\]
den Ausdruck
\[
x^m-\lambda^{\prime}x^{m-1}+\lambda^{\prime\prime}x^{m-2}-\lambda^{\prime\prime\prime}x^{m-3}+\text{usw.}
\]
ergibt. Somit sind $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. symmetrische Funktionen der Unbestimmten $a,b,c$ usw., d.\,h. solche, in denen diese Unbestimmten auf dieselbe Weise vorkommen, oder deutlicher: solche, die bei jeder Vertauschung dieser Unbestimmten untereinander unverändert bleiben. Allgemeiner ist offenbar jedes Polynom in $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. (ob es nur diese Unbestimmten oder noch andere, von $a,b,c$ usw. unabhängige enthält) ein symmetrisches Polynom in den Unbestimmten $a,b,c$ usw.

\SecondArticle{4}
Der umgekehrte Satz liegt etwas weniger nahe. Es sei $\rho$ eine symmetrische Funktion der Unbestimmten $a,b,c$ usw.; sie besteht also aus einer bestimmten Anzahl von Gliedern der Form
\[
Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .
\]
wobei $\alpha,\beta,\gamma$ usw. nichtnegative ganze Zahlen bezeichnen und $M$ ein bestimmter oder wenigstens von $a,b,c$ usw. unabhängiger Koeffizient ist (falls außer $a,b,c$ usw. noch andere Unbestimmte in die Funktion $\rho$ eingehen). Zunächst legen wir für diese einzelnen Glieder eine bestimmte Ordnung fest. Dazu ordnen wir zuerst die Unbestimmten $a,b,c$ usw. in einer bestimmten, an sich völlig beliebigen Reihenfolge an, etwa so, dass $a$ die erste Stelle einnimmt, $b$ die zweite, $c$ die dritte usw. Von den beiden Gliedern
\[
Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\quad\text{und}\quad Ma^{\alpha^{\prime}}b^{\beta^{\prime}}c^{\gamma^{\prime}}\, .\, .\, .\, .
\]
weisen wir dann dem ersten eine höhere Stelle in der Ordnung zu als dem zweiten, wenn
\[
\begin{gathered}\text{oder}\quad\alpha>\alpha^{\prime},\quad\text{oder}\quad\alpha=\alpha^{\prime}\text{ und }\beta>\beta^{\prime},\\\text{oder}\quad\alpha=\alpha^{\prime},\ \beta=\beta^{\prime}\text{ und }\gamma>\gamma^{\prime},\quad\text{oder usw.}\end{gathered}
\]

\SourceLeaf{044}
also wenn die erste nicht verschwindende unter den Differenzen $\alpha-\alpha^{\prime},\beta-\beta^{\prime},\gamma-\gamma^{\prime}$ usw. positiv ist. Da Glieder derselben Stelle in der Ordnung sich nur im Koeffizienten $M$ unterscheiden und daher zu einem Glied zusammengefasst werden können, nehmen wir an, dass die einzelnen Glieder der Funktion $\rho$ verschiedene Stellen in der Ordnung einnehmen.

Nun bemerken wir: Ist $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$ unter allen Gliedern der Funktion $\rho$ das höchste in dieser Ordnung, so muss $\alpha$ größer oder wenigstens nicht kleiner als $\beta$ sein. Wäre nämlich $\beta>\alpha$, so hätte das Glied $Ma^\beta b^\alpha c^\gamma\, .\, .\, .\, .\, .$, das die Funktion $\rho$ wegen ihrer Symmetrie ebenfalls enthalten muss, eine höhere Stelle als $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$, gegen die Voraussetzung. Ebenso ist $\beta$ größer oder wenigstens nicht kleiner als $\gamma$; ferner ist $\gamma$ nicht kleiner als der nächste Exponent $\delta$ usw. Daher sind die einzelnen Differenzen $\alpha-\beta$, $\beta-\gamma,\gamma-\delta$ usw. nichtnegative ganze Zahlen.

\Needspace{15\baselineskip}Zweitens betrachten wir ein Produkt aus beliebig vielen Polynomen in den Unbestimmten $a,b,c$ usw. Sein höchstes Glied muss das Produkt der höchsten Glieder dieser Faktoren sein. Ebenso ist klar, dass die höchsten Glieder der Funktionen $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. jeweils $a,ab,abc$ usw. sind. Daraus folgt, dass das höchste aus dem Produkt
\[
p=M{\lambda^{\prime}}^{\alpha-\beta}{\lambda^{\prime\prime}}^{\beta-\gamma}{\lambda^{\prime\prime\prime}}^{\gamma-\delta}\, .\, .\, .\, .\, .
\]
hervorgehende Glied $Ma^\alpha b^\beta c^\gamma\, .\, .\, .\, .\, .$ ist. Setzt man also $\rho-p=\rho^{\prime}$, so liegt das höchste Glied der Funktion $\rho^{\prime}$ in der Ordnung gewiss niedriger als das höchste Glied der Funktion $\rho$. Offenbar sind aber $p$ und daher auch $\rho^{\prime}$ symmetrische Polynome in $a,b,c$ usw. Behandelt man daher $\rho^{\prime}$ ebenso wie vorher $\rho$, so zerfällt es in $p^{\prime}+\rho^{\prime\prime}$, wobei $p^{\prime}$ ein Produkt aus Potenzen von $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw., multipliziert mit einem bestimmten oder wenigstens von $a,b,c$ usw. unabhängigen Koeffizienten, ist, während $\rho^{\prime\prime}$ ein symmetrisches Polynom in $a,b,c$ usw. ist, dessen höchstes Glied in der Ordnung niedriger liegt als das höchste Glied von $\rho^{\prime}$. Fährt man auf dieselbe Weise fort, so wird $\rho$ offenbar schließlich auf die Form $p+p^{\prime}+p^{\prime\prime}+p^{\prime\prime\prime}$ usw. gebracht, also in ein Polynom in $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. umgeformt.

\SecondArticle{5}
Den im vorigen Artikel bewiesenen Satz können wir auch so aussprechen: Ist irgendein symmetrisches Polynom $\rho$ in den Unbestimmten $a,b,c$ usw. gegeben, so lässt sich ein Polynom in ebenso vielen anderen Unbestimmten $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. angeben, das durch die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw.
\SourceLeaf{045}
in $\rho$ übergeht. Außerdem zeigt man leicht, dass \textit{dies nur auf eine einzige Weise möglich ist.} Nehmen wir nämlich an, zwei verschiedene Funktionen der Unbestimmten $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw., etwa $r$ und $r^{\prime}$, ergäben nach den Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. dieselbe Funktion von $a,b,c$ usw. Dann wäre $r-r^{\prime}$ eine Funktion von $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw., die für sich nicht verschwindet, nach jenen Substitutionen aber identisch verschwindet. Dass dies widersinnig ist, erkennen wir leicht, wenn wir bedenken, dass $r-r^{\prime}$ notwendig aus einer bestimmten Anzahl von Teilen der Form
\[
M{l^{\prime}}^\alpha{l^{\prime\prime}}^\beta{l^{\prime\prime\prime}}^\gamma\, .\, .\, .\, .\, .
\]
besteht, deren Koeffizienten $M$ nicht verschwinden und die sich jeweils in ihren Exponenten unterscheiden. \Needspace{8\baselineskip}Die aus diesen einzelnen Teilen hervorgehenden höchsten Glieder werden daher durch
\[
Ma^{\alpha+\beta+\gamma+\text{usw.}}b^{\beta+\gamma+\text{usw.}}c^{\gamma+\text{usw.}}\, .\, .\, .\, .\, .
\]
dargestellt und gehören somit verschiedenen Stellen in der Ordnung an, sodass das höchste Glied überhaupt auf keine Weise wegfallen kann.

Die eigentliche Rechnung bei solchen Umformungen ließe sich durch mehrere Abkürzungen erheblich verkürzen. Dabei halten wir uns hier jedoch nicht auf, da für unseren Zweck schon die bloße Möglichkeit der Umformung genügt.

\SecondArticle{6}
Wir betrachten das Produkt aus $m(m-1)$ Faktoren
\[
\begin{aligned}
&(a-b)(a-c)(a-d)\, .\, .\, .\, .\, .\\
\times{}&(b-a)(b-c)(b-d)\, .\, .\, .\, .\, .\\
\times{}&(c-a)(c-b)(c-d)\, .\, .\, .\, .\, .\\
\times{}&(d-a)(d-b)(d-c)\, .\, .\, .\, .\, .\\
&\text{usw.}
\end{aligned}
\]
das wir mit $\pi$ bezeichnen. Da es die Unbestimmten $a,b,c$ usw. symmetrisch enthält, nehmen wir an, es sei auf die Form eines Polynoms in $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. gebracht. Dieses Polynom gehe in $p$ über, wenn anstelle von $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. jeweils $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. eingesetzt werden. Danach nennen wir $p$ die \textit{Determinante} des Polynoms
\[
y=x^m-l^{\prime}x^{m-1}+l^{\prime\prime}x^{m-2}-l^{\prime\prime\prime}x^{m-3}+\text{usw.}
\]
\SourceLeaf{046}
So haben wir zum Beispiel für $m=2$
\[
p=-{l^{\prime}}^2+4l^{\prime\prime}
\]
Ebenso findet man für $m=3$
\[
p=-{l^{\prime}}^2{l^{\prime\prime}}^2+4{l^{\prime}}^3l^{\prime\prime\prime}+4{l^{\prime\prime}}^3-18l^{\prime}l^{\prime\prime}l^{\prime\prime\prime}+27{l^{\prime\prime\prime}}^2
\]
Die Determinante des Polynoms $y$ ist also ein Polynom in den Koeffizienten $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw., das durch die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. in das Produkt aus allen Differenzen zwischen je zweien der Größen $a,b,c$ usw. übergeht. Im Fall $m=1$, wenn also nur eine einzige Unbestimmte $a$ und daher überhaupt keine Differenz vorhanden ist, empfiehlt es sich, die Zahl 1 selbst als Determinante des Polynoms $y$ anzunehmen.

\Needspace{8\baselineskip}Bei der Festlegung des Begriffs der Determinante mussten die Koeffizienten des Polynoms $y$ als unbestimmte Größen betrachtet werden. Die Determinante eines Polynoms mit bestimmten Koeffizienten,
\[
Y=x^m-L^{\prime}x^{m-1}+L^{\prime\prime}x^{m-2}-L^{\prime\prime\prime}x^{m-3}+\text{usw.}
\]
ist eine bestimmte Zahl $P$, nämlich der Wert des Polynoms $p$ für $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime}$, $l^{\prime\prime\prime}=L^{\prime\prime\prime}$ usw. Nehmen wir also an, $Y$ lasse sich in lineare Faktoren zerlegen,
\[
Y=(x-A)(x-B)(x-C)\, .\, .\, .\, .\, .
\]
oder $Y$ entstehe aus
\[
\upsilon=(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .
\]
indem man $a=A,b=B,c=C$ usw. setzt, sodass dieselben Substitutionen $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. jeweils in $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ usw. überführen, so ist $P$ offenbar gleich dem Produkt aus den Faktoren
\[
\begin{aligned}
&(A-B)(A-C)(A-D)\, .\, .\, .\, .\, .\\
\times{}&(B-A)(B-C)(B-D)\, .\, .\, .\, .\, .\\
\times{}&(C-A)(C-B)(C-D)\, .\, .\, .\, .\, .\\
\times{}&(D-A)(D-B)(D-C)\, .\, .\, .\, .\, .\\
&\text{usw.}
\end{aligned}
\]
Ist also $P=0$, so müssen sich unter den Größen $A,B,C$ usw. wenigstens zwei gleiche befinden; ist dagegen nicht $P=0$, so sind sämtliche Größen $A,B,C$ usw. notwendig ungleich. Nun bemerken wir: Setzt man $\frac{\mathrm dY}{\mathrm dx}=Y^{\prime}$, oder

\SourceLeaf{047}
\[
\begin{gathered}Y^{\prime}=mx^{m-1}-(m-1)L^{\prime}x^{m-2}+(m-2)L^{\prime\prime}x^{m-3}\\-(m-3)L^{\prime\prime\prime}x^{m-4}+\text{usw.}\end{gathered}
\]
so gilt
\[
\begin{aligned}
Y^{\prime}={}&(x-B)(x-C)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-C)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-B)(x-D)\, .\, .\, .\, .\, .\\
&+(x-A)(x-B)(x-C)\, .\, .\, .\, .\, .\\
&+\text{usw.}
\end{aligned}
\]
\Needspace{16\baselineskip}Sind also zwei der Größen $A,B,C$ usw. gleich, etwa $A=B$, so ist $Y^{\prime}$ durch $x-A$ teilbar; mit anderen Worten, $Y$ und $Y^{\prime}$ enthalten den gemeinsamen Teiler $x-A$. Nimmt man umgekehrt an, $Y^{\prime}$ habe mit $Y$ irgendeinen gemeinsamen Teiler, so muss $Y^{\prime}$ einen der linearen Faktoren $x-A,x-B,x-C$ usw. enthalten, etwa den ersten, $x-A$. Dies kann offenbar nur geschehen, wenn $A$ einer der übrigen Größen $B,C,D$ usw. gleich ist. Aus alledem erhalten wir also zwei \textsc{Sätze}:

I. \textit{Ist die Determinante des Polynoms $Y$ $=0$, so hat $Y$ gewiss mit $Y^{\prime}$ einen gemeinsamen Teiler; haben also $Y$ und $Y^{\prime}$ keinen gemeinsamen Teiler, so kann die Determinante des Polynoms $Y$ nicht $=0$ sein.}

II. \textit{Ist die Determinante des Polynoms $Y$ nicht $=0$, so können $Y$ und $Y^{\prime}$ gewiss keinen gemeinsamen Teiler haben; oder, wenn $Y$ und $Y^{\prime}$ einen gemeinsamen Teiler haben, muss die Determinante des Polynoms $Y$ notwendig $=0$ sein.}

\SecondArticle{7}
Doch ist sorgfältig zu beachten, dass die ganze Kraft dieses sehr einfachen Beweises auf der Annahme beruht, das Polynom $Y$ lasse sich in lineare Faktoren zerlegen. Gerade hier, wo die allgemeine Möglichkeit dieser Zerlegung bewiesen werden soll, wäre diese Annahme nichts anderes als eine Vorwegnahme des zu Beweisenden. Dennoch haben sich nicht alle, die analytische Beweise des Hauptsatzes versucht haben, vor genau solchen Fehlschlüssen gehütet. Den Ursprung dieses täuschenden Anscheins haben wir schon in der Formulierung der Untersuchung selbst bemerkt: Alle haben nur nach der \textit{Form} der Wurzeln von Gleichungen gefragt, während sie deren voreilig angenommene \textit{Existenz} hätten beweisen müssen. Doch ist über dieses Vorgehen, das sich allzu weit von Strenge und Klarheit entfernt, schon in der oben angeführten Abhandlung genug gesagt worden. Wir werden daher nun die Sätze des vorigen Artikels,
\SourceLeaf{048}
von denen wir für unseren Zweck wenigstens einen nicht entbehren können, auf eine festere Grundlage stellen. Wir beginnen mit dem zweiten als dem leichteren.

\Needspace{18\baselineskip}\SecondArticle{8}
Wir bezeichnen mit $\rho$ die Funktion
\[
\begin{aligned}
&\frac{\pi(x-b)(x-c)(x-d)\, .\, .\, .\, .\, .}{(a-b)^2(a-c)^2(a-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-c)(x-d)\, .\, .\, .\, .\, .}{(b-a)^2(b-c)^2(b-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-b)(x-d)\, .\, .\, .\, .\, .}{(c-a)^2(c-b)^2(c-d)^2\, .\, .\, .\, .\, .}\\
&+\frac{\pi(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .}{(d-a)^2(d-b)^2(d-c)^2\, .\, .\, .\, .\, .}\\
&+\text{usw.}
\end{aligned}
\]
die, weil $\pi$ durch jeden einzelnen Nenner teilbar ist, ein Polynom in den Unbestimmten $x,a,b,c$ usw. ist. Ferner setzen wir $\frac{\mathrm d\upsilon}{\mathrm dx}=\upsilon^{\prime}$, sodass gilt
\[
\begin{aligned}
\upsilon^{\prime}={}&(x-b)(x-c)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-c)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-b)(x-d)\, .\, .\, .\, .\, .\\
&+(x-a)(x-b)(x-c)\, .\, .\, .\, .\, .\\
&+\text{usw.}
\end{aligned}
\]
Für $x=a$ gilt offenbar $\rho\upsilon^{\prime}=\pi$. Daraus schließen wir, dass das Polynom $\pi-\rho\upsilon^{\prime}$ identisch durch $x-a$ und ebenso durch $x-b,x-c$ usw. sowie durch ihr Produkt $\upsilon$ teilbar ist. Setzen wir also
\[
\frac{\pi-\rho\upsilon^{\prime}}{\upsilon}=\sigma
\]
so ist $\sigma$ ein Polynom in den Unbestimmten $x,a,b,c$ usw., das wie $\rho$ hinsichtlich der Unbestimmten $a,b,c$ usw. symmetrisch ist. Es lassen sich daher zwei Polynome $r,s$ in den Unbestimmten $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. finden, die durch die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. jeweils in $\rho,\sigma$ übergehen. Bezeichnen wir nun entsprechend das Polynom
\[
\begin{gathered}mx^{m-1}-(m-1)l^{\prime}x^{m-2}+(m-2)l^{\prime\prime}x^{m-3}\\-(m-3)l^{\prime\prime\prime}x^{m-4}+\text{usw.}\end{gathered}
\]
also die Ableitung $\frac{\mathrm dy}{\mathrm dx}$, mit $y^{\prime}$, sodass $y^{\prime}$ durch dieselben
\SourceLeaf{049}
Substitutionen in $\upsilon^{\prime}$ übergeht, so geht offenbar $p-sy-ry^{\prime}$ durch dieselben Substitutionen in $\pi-\sigma\upsilon-\rho\upsilon^{\prime}$, also in 0 über und muss daher schon für sich identisch verschwinden (Artikel 5). Wir haben somit die identische Gleichung
\[
p=sy+ry^{\prime}
\]
Nehmen wir nun an, durch die Substitution $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ usw. ergebe sich $r=R,s=S$, so gilt ebenfalls identisch
\[
P=SY+RY^{\prime}
\]
Da hier $S,R$ Polynome in $x$ sind, $P$ dagegen eine bestimmte Größe oder Zahl ist, folgt von selbst, dass $Y$ und $Y^{\prime}$ keinen gemeinsamen Teiler haben können, wenn nicht $P=0$ ist. Dies ist genau der zweite Satz von Artikel 6.

\SecondArticle{9}
Den Beweis des ersten Satzes werden wir so abschließen, dass wir zeigen: Haben $Y$ und $Y^{\prime}$ keinen gemeinsamen Teiler, so kann gewiss nicht $P=0$ gelten. Dazu nehmen wir zunächst an, nach den Vorschriften von Artikel 2 seien zwei Polynome in der Unbestimmten $x$, nämlich $fx$ und $\varphi x$, gefunden worden, sodass die identische Gleichung
\[
fx\, .\,Y+\varphi x\, .\,Y^{\prime}=1
\]
gilt. Wir schreiben sie hier in der Form
\[
fx\, .\,\upsilon+\varphi x\, .\,\upsilon^{\prime}=1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}
\]
oder, da
\[
\begin{aligned}
\upsilon^{\prime}={}&(x-b)(x-c)(x-d)\, .\, .\, .\, .\\
&+(x-a)\, .\,\frac{\mathrm d[(x-b)(x-c)(x-d)\, .\, .\, .\, .]}{\mathrm dx}
\end{aligned}
\]
gilt, in der folgenden Form:
\[
\begin{aligned}
&\varphi x\, .\,(x-b)(x-c)(x-d)\, .\, .\, .\, .\\
&+\varphi x\, .\,(x-a)\, .\,\frac{\mathrm d[(x-b)(x-c)(x-d)\, .\, .\, .\, .]}{\mathrm dx}\\
&+fx\, .\,(x-a)(x-b)(x-c)(x-d)\, .\, .\, .\, .\\&=1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}
\end{aligned}
\]
\Needspace{8\baselineskip}Der Kürze halber bezeichnen wir das Polynom
\[
fx\, .\,(y-Y)+\varphi x\, .\,\frac{\mathrm d(y-Y)}{\mathrm dx}
\]
\SourceLeaf{050}
in den Unbestimmten $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw.
\[
\text{mit}\quad F(x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})
\]
Damit gilt identisch
\[
\begin{gathered}1+fx\, .\,(\upsilon-Y)+\varphi x\, .\,\frac{\mathrm d(\upsilon-Y)}{\mathrm dx}\\=1+F(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\end{gathered}
\]
Wir erhalten also die identischen Gleichungen [1]
\[
\begin{aligned}
&\varphi a\, .\,(a-b)(a-c)(a-d)\, .\, .\, .\, .\\&=1+F(a,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
&\varphi b\, .\,(b-a)(b-c)(b-d)\, .\, .\, .\, .\\&=1+F(b,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
&\varphi c\, .\,(c-a)(c-b)(c-d)\, .\, .\, .\, .\\&=1+F(c,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
&\text{usw.}
\end{aligned}
\]
Nehmen wir nun an, das Produkt aus allen Ausdrücken
\[
\begin{gathered}
1+F(a,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
1+F(b,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
1+F(c,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
\text{usw.}
\end{gathered}
\]
das ein Polynom in den Unbestimmten $a,b,c$ usw., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. und hinsichtlich $a,b,c$ usw. symmetrisch ist, werde durch
\[
\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})
\]
dargestellt. Dann ergibt die Multiplikation sämtlicher Gleichungen [1] die neue identische Gleichung [2]
\[
\pi\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .=\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})
\]
Da ferner das Produkt $\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .$ die Unbestimmten $a,b,c$ usw. symmetrisch enthält, lässt sich offenbar ein Polynom in den Unbestimmten $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. finden, das durch die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. in $\varphi a\, .\,\varphi b\, .\,\varphi c\, .\, .\, .\, .$ übergeht. Dieses Polynom sei $t$. Dann gilt ebenfalls \mbox{identisch [3]}
\[
pt=\psi(l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime})
\]
denn die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. führen diese Gleichung in die identische Gleichung [2] über.

Aus der Definition der Funktion $F$ selbst folgt nun identisch
\SourceLeaf{051}
\[
F(x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=0
\]
Daher gilt auch identisch
\[
\begin{gathered}
1+F(a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=1\\
1+F(b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=1\\
1+F(c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=1\\
\text{usw.}
\end{gathered}
\]
und somit ebenfalls identisch
\[
\psi(\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=1
\]
also auch identisch [4]
\[
\psi(l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.},\ L^{\prime}.\,L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=1
\]
Verbinden wir die Gleichungen [3] und [4] und setzen $l^{\prime}=L^{\prime}$, $l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ usw., so erhalten wir daher [5]
\[
PT=1
\]
wobei $T$ den Wert des Polynoms $t$ bei diesen Substitutionen bezeichnet. Da dieser Wert notwendig eine endliche Größe ist, kann $P$ gewiss nicht $=0$ sein. Q. E. D.

\Needspace{18\baselineskip}\SecondArticle{10}
Aus dem Vorhergehenden ist nun klar, dass sich jedes Polynom $Y$ in einer Unbestimmten $x$, dessen Determinante $=0$ ist, in Faktoren zerlegen lässt, von denen keiner die Determinante 0 hat. Bestimmt man nämlich den größten gemeinsamen Teiler der Polynome $Y$ und $\frac{\mathrm dY}{\mathrm dx}$, so ist das erste damit in zwei Faktoren zerlegt. Hat einer dieser Faktoren\HistoricalNote{11} wiederum die Determinante 0, so wird er auf dieselbe Weise in zwei Faktoren zerlegt. So fahren wir fort, bis $Y$ schließlich in Faktoren zerlegt ist, von denen keiner die Determinante 0 hat.

Ferner sieht man leicht, dass sich unter diesen Faktoren, in die $Y$ zerlegt wird, wenigstens
\SourceLeaf{052}
einer befinden muss, der folgende Eigenschaft hat: Unter den Faktoren der Zahl, die seinen Grad angibt, kommt die Zahl zwei nicht öfter vor als unter den Faktoren der Zahl $m$, die den Grad des Polynoms $Y$ angibt. Setzt man also $m=k\, .\,2^\mu$, wobei $k$ eine ungerade Zahl bezeichnet, so findet sich unter den Faktoren des Polynoms $Y$ wenigstens einer vom Grad $k^{\prime}\, .\,2^\nu$, wobei auch $k^{\prime}$ ungerade ist und entweder $\nu=\mu$ oder $\nu<\mu$ gilt. Die Richtigkeit dieser Behauptung folgt von selbst daraus, dass $m$ die Summe der Zahlen ist, welche die Grade der einzelnen Faktoren von $Y$ angeben.

\SecondArticle{11}
Bevor wir weitergehen, erläutern wir einen Ausdruck, dessen Einführung bei allen Untersuchungen über symmetrische Funktionen sehr nützlich ist und der auch uns sehr gelegen kommt. Es sei $M$ eine Funktion einiger der Unbestimmten $a,b,c$ usw.; $\mu$ sei dabei die Anzahl derjenigen, die in den Ausdruck $M$ eingehen, ohne Rücksicht auf andere Unbestimmte, die $M$ etwa noch enthält. Vertauscht man diese $\mu$ Unbestimmten auf alle möglichen Arten sowohl untereinander als auch mit den übrigen $m-\mu$ aus $a,b,c$ usw., so entstehen aus $M$ andere, $M$ ähnliche Ausdrücke. Insgesamt erhält man
\[
m(m-1)(m-2)(m-3)\, .\, .\, .\, .\, .\,(m-\mu+1)
\]
Ausdrücke einschließlich $M$ selbst. Ihre Gesamtheit nennen wir kurz die \textit{Gesamtheit aller $M$.} Damit ist von selbst klar, was die Summe aller $M$, das Produkt aus allen $M$ usw. bedeutet. So heißt zum Beispiel $\pi$ das Produkt aus allen $a-b$, $\upsilon$ das Produkt aus allen $x-a$ und $\upsilon^{\prime}$ die Summe aller $\frac{\upsilon}{x-a}$ usw.

Ist $M$ hinsichtlich einiger der $\mu$ darin enthaltenen Unbestimmten symmetrisch, so ändern deren Vertauschungen untereinander die Funktion $M$ nicht. In der Gesamtheit aller $M$ kommt daher jedes Glied mehrfach vor, und zwar $1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu$ Mal, wenn $\nu$ die Anzahl der Unbestimmten ist, hinsichtlich deren $M$ symmetrisch ist. Ist aber $M$ nicht nur hinsichtlich $\nu$ Unbestimmter symmetrisch, sondern außerdem hinsichtlich $\nu^{\prime}$ anderer und ferner hinsichtlich $\nu^{\prime\prime}$ anderer usw., so bleibt $M$ unverändert, ob nun zwei der ersten $\nu$ Unbestimmten untereinander vertauscht werden oder zwei der zweiten $\nu^{\prime}$ oder zwei der dritten $\nu^{\prime\prime}$ usw. Es entsprechen somit stets
\[
1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu\, .\quad1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime}\, .\quad1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime\prime}\text{ usw.}
\]
\SourceLeaf{053}
Vertauschungen identischen Gliedern. Behalten wir von diesen identischen Gliedern jeweils nur eines, so erhalten wir insgesamt
\[
\frac{m(m-1)(m-2)(m-3)\, .\, .\, .\, .\, .\,(m-\mu+1)}{1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu\, .\,1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime}\, .\,1\, .\,2\, .\,3\, .\, .\, .\, .\, .\,\nu^{\prime\prime}\text{ usw.}}
\]
Glieder. Ihre Gesamtheit nennen wir die \textit{Gesamtheit aller $M$ mit ausgeschlossenen Wiederholungen}, um sie von der \textit{Gesamtheit aller $M$ mit zugelassenen Wiederholungen} zu unterscheiden. Wird nichts ausdrücklich bemerkt, so verstehen wir stets, dass die Wiederholungen zugelassen sind.

Ferner sieht man leicht, dass die Summe aller $M$ oder das Produkt aus allen $M$ oder allgemein irgendeine symmetrische Funktion aller $M$ stets eine symmetrische Funktion der Unbestimmten $a,b,c$ usw. ist, ob Wiederholungen zugelassen oder ausgeschlossen werden.

\SecondArticle{12}
Nun betrachten wir, mit $u,x$ als Unbestimmten, das Produkt aus allen $u-(a+b)x+ab$ mit ausgeschlossenen Wiederholungen und bezeichnen es mit $\zeta$. Somit ist $\zeta$ das Produkt aus den folgenden \mbox{$\frac12m(m-1)$} Faktoren:
\[
\begin{gathered}
u-(a+b)x+ab\\
u-(a+c)x+ac\\
u-(a+d)x+ad\\
\text{usw.}\\
u-(b+c)x+bc\\
u-(b+d)x+bd\\
\text{usw.}\\
u-(c+d)x+cd\\
\text{usw. usw.}
\end{gathered}
\]
Da diese Funktion die Unbestimmten $a,b,c$ usw. symmetrisch enthält, lässt sich ein Polynom in den Unbestimmten $u,x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. angeben, das wir mit $z$ bezeichnen und das in $\zeta$ übergeht, wenn anstelle der Unbestimmten $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. $\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. eingesetzt werden. Schließlich bezeichnen wir mit $Z$ die Funktion allein der Unbestimmten $u,x$, in die $z$ übergeht, wenn den Unbestimmten $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. die bestimmten Werte $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ usw. gegeben werden.

Diese drei Funktionen $\zeta,z,Z$ lassen sich als Polynome vom Grad\\
\mbox{$\frac12m(m-1)$} in der Unbestimmten $u$ mit unbestimmten Koeffizienten auffassen. Diese
\SourceLeaf{054}
Koeffizienten sind
\[
\begin{aligned}
&\text{für }\zeta,\quad\text{Funktionen der Unbestimmten }x,a,b,c\text{ usw.}\\
&\text{für }z,\quad\text{Funktionen der Unbestimmten }x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.}\\
&\text{für }Z,\quad\text{Funktionen allein der Unbestimmten }x.
\end{aligned}
\]
\Needspace{12\baselineskip}Die einzelnen Koeffizienten von $z$ gehen durch die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. in die Koeffizienten von $\zeta$ und durch die Substitutionen $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime},l^{\prime\prime\prime}=L^{\prime\prime\prime}$ usw. in die Koeffizienten von $Z$ über. Was wir eben über die Koeffizienten gesagt haben, gilt ebenso für die Determinanten der Funktionen $\zeta,z,Z$. Diese wollen wir nun näher untersuchen, und zwar mit dem Ziel, den folgenden Satz zu beweisen.

\textsc{Satz.} \textit{Gilt nicht $P=0$, so kann die Determinante der Funktion $Z$ gewiss nicht identisch $=0$ sein.}

\SecondArticle{13}
Der Beweis dieses Satzes wäre allerdings sehr leicht, wenn man annehmen dürfte, $Y$ lasse sich in lineare Faktoren zerlegen:
\[
(x-A)(x-B)(x-C)(x-D)\, .\, .\, .\, .\, .
\]
Dann wäre nämlich auch gewiss, dass $Z$ das Produkt aus allen $u-(A+B)x+AB$ und die Determinante der Funktion $Z$ das Produkt aus den Differenzen zwischen je zweien der Größen
\[
\begin{gathered}
(A+B)x-AB\\
(A+C)x-AC\\
(A+D)x-AD\\
\text{usw.}\\
(B+C)x-BC\\
(B+D)x-BD\\
\text{usw.}\\
(C+D)x-CD\\
\text{usw. usw.}
\end{gathered}
\]
ist. Dieses Produkt kann aber nicht identisch verschwinden, wenn nicht einer seiner Faktoren selbst identisch $=0$ wird. Daraus würde folgen, dass zwei der Größen $A,B,C$ usw. gleich sind und somit die Determinante $P$ des Polynoms $Y$ $=0$ wird, gegen die Voraussetzung.

\SourceLeaf{055}
Doch lassen wir diese Argumentation beiseite, die offenbar wie in Artikel 6 von einer Vorwegnahme des zu Beweisenden ausgeht, und gehen sogleich zu einem sicheren Beweis des Satzes von Artikel 12 über.

\SecondArticle{14}
Die Determinante der Funktion $\zeta$ ist das Produkt aus allen Differenzen zwischen je zweien der Ausdrücke $(a+b)x-ab$. Die Anzahl dieser Differenzen ist
\[
\frac12m(m-1)(\tfrac12m(m-1)-1)=\frac14(m+1)m(m-1)(m-2)
\]
Diese Zahl gibt also den Grad der Determinante der Funktion $\zeta$ hinsichtlich der Unbestimmten $x$ an. Die Determinante der Funktion $z$ hat denselben Grad. Dagegen kann die Determinante der Funktion $Z$ durchaus einen niedrigeren Grad haben, wenn einige Koeffizienten, von der höchsten Potenz von $x$ an, verschwinden. Wir haben nun zu beweisen, dass in der Determinante der Funktion $Z$ gewiss nicht \textit{alle} Koeffizienten verschwinden können.

Betrachten wir die Differenzen, deren Produkt die Determinante der Funktion $\zeta$ ist, näher, so finden wir: Ein Teil von ihnen, nämlich die Differenzen zwischen je zweien der Ausdrücke $(a+b)x-ab$ mit einem gemeinsamen Element, liefert
\[
\text{das Produkt aus allen}\quad(a-b)(x-c)
\]
Aus den übrigen, nämlich den Differenzen zwischen je zweien der Ausdrücke $(a+b)x-ab$ mit verschiedenen Elementen, entsteht dagegen
\[
\begin{gathered}\text{das Produkt aus allen}\quad(a+b-c-d)x-ab+cd,\\\text{mit ausgeschlossenen Wiederholungen.}\end{gathered}
\]
Das erste Produkt enthält offenbar jeden Faktor $a-b$ genau $m-2$ Mal und jeden Faktor $x-c$ genau $(m-1)(m-2)$ Mal. Daraus schließen wir leicht, dass dieses Produkt
\[
=\pi^{m-2}\upsilon^{(m-1)(m-2)}
\]
ist. Bezeichnen wir also das zweite Produkt mit $\rho$, so ist die Determinante der Funktion $\zeta$
\[
=\pi^{m-2}\upsilon^{(m-1)(m-2)}\rho
\]
Bezeichnen wir ferner mit $r$ diejenige Funktion der Unbestimmten $x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw., die durch die Substitutionen $l^{\prime}=\lambda^{\prime},l^{\prime\prime}=\lambda^{\prime\prime},l^{\prime\prime\prime}=\lambda^{\prime\prime\prime}$ usw. in $\rho$ übergeht, und mit $R$
\SourceLeaf{056}
die Funktion allein von $x$, in die $r$ durch die Substitutionen $l^{\prime}=L^{\prime},l^{\prime\prime}=L^{\prime\prime}$, $l^{\prime\prime\prime}=L^{\prime\prime\prime}$ usw. übergeht, so ist offenbar die Determinante der Funktion $z$
\[
=p^{m-2}y^{(m-1)(m-2)}r
\]
die Determinante der Funktion $Z$ dagegen
\[
=P^{m-2}Y^{(m-1)(m-2)}R
\]
Da nach Voraussetzung $P$ nicht $=0$ ist, kommt es nun darauf an, zu beweisen, dass $R$ gewiss nicht identisch verschwinden kann.

\SecondArticle{15}
Dazu führen wir noch eine weitere Unbestimmte $w$ ein und betrachten das Produkt aus allen
\[
(a+b-c-d)w+(a-c)(a-d)
\]
mit ausgeschlossenen Wiederholungen. Da es $a,b,c$ usw. symmetrisch enthält, lässt es sich als Polynom in den Unbestimmten $w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw. darstellen. Wir bezeichnen diese Funktion mit $f(w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})$. Die Anzahl jener Faktoren $(a+b-c-d)w+(a-c)(a-d)$ ist
\[
=\frac12m(m-1)(m-2)(m-3)
\]
woraus wir leicht schließen, dass
\[
f(0,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})=\pi^{(m-2)(m-3)}
\]
und daher auch
\[
f(0,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})=p^{(m-2)(m-3)}
\]
sowie
\[
f(0,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=P^{(m-2)(m-3)}
\]
gilt. Das Polynom $f(w,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ usw.})$ hat im Allgemeinen den Grad
\[
\frac12m(m-1)(m-2)(m-3)
\]
in besonderen Fällen kann es aber durchaus einen niedrigeren Grad haben, wenn etwa einige Koeffizienten, von der höchsten Potenz von $w$ an, verschwinden. Unmöglich ist dagegen, dass die ganze Funktion identisch $=0$ ist, denn
\SourceLeaf{057}
die eben gefundene Gleichung zeigt, dass wenigstens ihr letztes Glied nicht verschwindet. Wir nehmen an, das höchste Glied des Polynoms $f(w,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ usw.})$ mit nicht verschwindendem Koeffizienten sei $Nw^\nu$. Setzen wir nun $w=x-a$, so ist $f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})$ offenbar ein Polynom in den Unbestimmten $x,a$ oder, was dasselbe ist, ein Polynom in $x$ mit Koeffizienten, die von der Unbestimmten $a$ abhängen. Sein höchstes Glied ist dabei jedoch $Nx^\nu$ und hat somit einen bestimmten, von $a$ unabhängigen Koeffizienten, der nicht $=0$ ist. Ebenso sind $f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.}),f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})$ Polynome in der Unbestimmten $x$, deren höchstes Glied jeweils $Nx^\nu$ ist, während die Koeffizienten der folgenden Glieder jeweils von $b,c$ usw. abhängen. Das Produkt aus den $m$ Faktoren
\[
\begin{gathered}
f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
\text{usw.}
\end{gathered}
\]
ist daher ein Polynom in $x$, dessen höchstes Glied $N^mx^{m\nu}$ ist, während die Koeffizienten der folgenden Glieder von den Unbestimmten $a,b,c$ usw. abhängen.

Wir betrachten nun weiter das Produkt aus den folgenden $m$ Faktoren:
\[
\begin{gathered}
f(x-a,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
f(x-b,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
f(x-c,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
\text{usw.}
\end{gathered}
\]
Da es eine Funktion der Unbestimmten $x,a,b,c$ usw., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. ist, und zwar hinsichtlich $a,b,c$ usw. symmetrisch, lässt es sich als Funktion der Unbestimmten $x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}$ usw., $l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}$ usw. darstellen, die wir mit
\[
\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})
\]
bezeichnen. Somit ist
\[
\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})
\]
das Produkt aus den Faktoren
\[
\begin{gathered}
f(x-a,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
f(x-b,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
f(x-c,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
\text{usw.}
\end{gathered}
\]
\SourceLeaf{058}
und daher identisch durch $\rho$ teilbar, da man leicht sieht, dass jeder Faktor von $\rho$ in einem jener Faktoren enthalten ist. Wir setzen also
\[
\begin{aligned}
&\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})\\
&=\rho\psi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]
wobei das Zeichen $\psi$ ein Polynom bezeichnet. Daraus folgt aber leicht, dass auch identisch
\[
\begin{aligned}
&\varphi(x,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ usw.},\allowbreak \ L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ usw.})\\
&=R\psi(x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]
gilt. Oben haben wir jedoch bewiesen, dass das Produkt aus den Faktoren
\[
\begin{gathered}
f(x-a,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
f(x-b,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
f(x-c,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
\text{usw.}
\end{gathered}
\]
das $=\varphi(x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})$ ist, das höchste Glied $N^mx^{m\nu}$ hat. Dasselbe höchste Glied hat daher auch die Funktion $\varphi(x,\allowbreak L^{\prime},\allowbreak L^{\prime\prime},\allowbreak L^{\prime\prime\prime}\text{ usw.},\allowbreak $
$L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})$, und sie ist somit gewiss nicht identisch $=0$. Folglich kann auch $R$ nicht identisch $=0$ sein und daher ebenso wenig die Determinante der Funktion $Z$. Q. E. D.

\SecondArticle{16}
\textsc{Satz.} \textit{Es bezeichne $\varphi(u,x)$}\HistoricalNote{12}\textit{ ein Produkt aus beliebig vielen Faktoren, in welche die Unbestimmten $u,x$ nur linear eingehen, die also die Form}
\[
\begin{gathered}
\alpha+\beta u+\gamma x\\
\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x\\
\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x\\
\text{usw.}
\end{gathered}
\]
\textit{haben; ferner sei $w$ eine weitere Unbestimmte. Dann ist die Funktion}
\[
\varphi(u+w\, .\,\tfrac{\mathrm d\varphi(u,x)}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm d\varphi(u,x)}{\mathrm du})=\Omega
\]
\textit{identisch durch $\varphi(u,x)$ teilbar.}

\SourceLeaf{059}
\textit{Beweis.} Setzen wir
\[
\begin{aligned}
\varphi(u,x)&=(\alpha+\beta u+\gamma x)Q\\
&=(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)Q^{\prime}\\
&=(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)Q^{\prime\prime}\\
&\quad\text{usw.}
\end{aligned}
\]
so sind $Q,Q^{\prime},Q^{\prime\prime}$ usw. Polynome in den Unbestimmten $u,\allowbreak x,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \alpha^{\prime},\allowbreak \beta^{\prime},\allowbreak \gamma^{\prime}$, $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}$ usw., und es gilt
\[
\begin{aligned}
\frac{\mathrm d\varphi(u,x)}{\mathrm dx}&=\gamma Q+(\alpha+\beta u+\gamma x)\, .\,\frac{\mathrm dQ}{\mathrm dx}\\
&=\gamma^{\prime}Q^{\prime}+(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm dx}\\
&=\gamma^{\prime\prime}Q^{\prime\prime}+(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm dx}\\
&\quad\text{usw.}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm d\varphi(u,x)}{\mathrm du}&=\beta Q+(\alpha+\beta u+\gamma x)\, .\,\frac{\mathrm dQ}{\mathrm du}\\
&=\beta^{\prime}Q^{\prime}+(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm du}\\
&=\beta^{\prime\prime}Q^{\prime\prime}+(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm du}\\
&\quad\text{usw.}
\end{aligned}
\]
Setzt man diese Werte in die Faktoren ein, deren Produkt $\Omega$ ist, nämlich in
\[
\begin{gathered}
\alpha+\beta u+\gamma x+\beta w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x+\beta^{\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma^{\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x+\beta^{\prime\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\frac{\mathrm d\varphi(u,x)}{\mathrm du}\\
\text{usw., jeweils}
\end{gathered}
\]
so erhalten diese die folgenden Werte:
\[
\begin{gathered}
(\alpha+\beta u+\gamma x)(1+\beta w\, .\,\tfrac{\mathrm dQ}{\mathrm dx}-\gamma w\, .\,\tfrac{\mathrm dQ}{\mathrm du})\\
(\alpha^{\prime}+\beta^{\prime}u+\gamma^{\prime}x)(1+\beta^{\prime}w\, .\,\tfrac{\mathrm dQ^{\prime}}{\mathrm dx}-\gamma^{\prime}w\, .\,\tfrac{\mathrm dQ^{\prime}}{\mathrm du})\\
(\alpha^{\prime\prime}+\beta^{\prime\prime}u+\gamma^{\prime\prime}x)(1+\beta^{\prime\prime}w\, .\,\tfrac{\mathrm dQ^{\prime\prime}}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\tfrac{\mathrm dQ^{\prime\prime}}{\mathrm du})\\
\text{usw.}
\end{gathered}
\]
\SourceLeaf{060}
Daher ist $\Omega$ das Produkt aus $\varphi(u,x)$ und den Faktoren
\[
\begin{gathered}
1+\beta w\, .\,\frac{\mathrm dQ}{\mathrm dx}-\gamma w\, .\,\frac{\mathrm dQ}{\mathrm du}\\
1+\beta^{\prime}w\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm dx}-\gamma^{\prime}w\, .\,\frac{\mathrm dQ^{\prime}}{\mathrm du}\\
1+\beta^{\prime\prime}w\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm dx}-\gamma^{\prime\prime}w\, .\,\frac{\mathrm dQ^{\prime\prime}}{\mathrm du}
\end{gathered}
\]
usw., also aus $\varphi(u,x)$ und einem Polynom in den Unbestimmten $u,\allowbreak x,\allowbreak w,\allowbreak\alpha,\allowbreak\beta,\allowbreak\gamma$, $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}$ usw. Q. E. D.

\Needspace{20\baselineskip}\SecondArticle{17}
Der Satz des vorigen Artikels ist offenbar auf die Funktion $\zeta$ anwendbar, die wir von nun an durch
\[
f(u,x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})
\]
darstellen. Dann ist
\[
f(u+w\, .\,\tfrac{\mathrm d\zeta}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm d\zeta}{\mathrm du},\ \lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})
\]
identisch durch $\zeta$ teilbar. Den Quotienten, ein Polynom in den Unbestimmten $u,x,w,a,b,c$ usw., das hinsichtlich $a,b,c$ usw. symmetrisch ist, stellen wir durch
\[
\psi(u,x,w,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})
\]
dar. Daraus schließen wir, dass auch identisch
\[
\begin{aligned}
&f(u+w\, .\,\tfrac{\mathrm dz}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dz}{\mathrm du},\ l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})\\
&=z\psi(u,x,w,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]
sowie
\[
\begin{aligned}
&f(u+w\, .\,\tfrac{\mathrm dZ}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dZ}{\mathrm du},\ L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})\\
&=Z\psi(u,x,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]
gilt. Stellen wir also die Funktion $Z$ einfach durch $F(u,x)$ dar, sodass
\[
f(u,x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})=F(u,x)
\]
gilt, so haben wir identisch
\[
\begin{aligned}
&F(u+w\, .\,\tfrac{\mathrm dZ}{\mathrm dx},\ x-w\, .\,\tfrac{\mathrm dZ}{\mathrm du})\\
&=Z\psi(u,x,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]

\SourceLeaf{061}
\SecondArticle{18}
Nehmen wir nun an, aus bestimmten Werten von $u,x$, nämlich aus $u=U,x=X$, ergebe sich
\[
\frac{\mathrm dZ}{\mathrm dx}=X^{\prime},\quad\frac{\mathrm dZ}{\mathrm du}=U^{\prime}
\]
Dann gilt identisch
\[
\begin{aligned}
&F(U+wX^{\prime},\ X-wU^{\prime})\\
&=F(U,X)\, .\,\psi(U,X,w,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]
Sooft $U^{\prime}$ nicht verschwindet, dürfen wir
\[
w=\frac{X-x}{U^{\prime}}
\]
setzen. Daraus ergibt sich
\[
\begin{aligned}
&F(U+\tfrac{XX^{\prime}}{U^{\prime}}-\tfrac{X^{\prime}x}{U^{\prime}},\ x)\\
&=F(U,X)\, .\,\psi(U,X,\tfrac{X-x}{U^{\prime}},L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})
\end{aligned}
\]
Dies lässt sich auch so aussprechen:

Setzt man in der Funktion $Z$ den Wert $u=U+\frac{XX^{\prime}}{U^{\prime}}-\frac{X^{\prime}x}{U^{\prime}}$, so geht sie in
\[
F(U,X)\, .\,\psi(U,X,\tfrac{X-x}{U^{\prime}},L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})
\]
über.

\SecondArticle{19}
Da im Fall, dass nicht $P=0$ gilt, die Determinante der Funktion $Z$ eine für sich nicht verschwindende Funktion der Unbestimmten $x$ ist, ist die Anzahl der bestimmten Werte von $x$, bei denen diese Determinante den Wert 0 annehmen kann, offenbar endlich. Es lassen sich daher unendlich viele bestimmte Werte von $x$ angeben, die jener Determinante einen von 0 verschiedenen Wert geben. Es sei $X$ ein solcher Wert von $x$, den man außerdem als \textit{reell} annehmen darf. Die Determinante der Funktion $F(u,X)$ ist dann nicht $=0$. Nach Satz II von Artikel 6 können also die Funktionen
\[
F(u,X)\quad\text{und}\quad\frac{\mathrm dF(u,X)}{\mathrm du}
\]
keinen gemeinsamen Teiler haben. Wir nehmen ferner an, es gebe einen bestimmten Wert von $u$, etwa $U$, der entweder reell oder imaginär, also von der Form $g+h\BareRoot{-1}$ ist und $F(u,X)=0$ bewirkt, sodass $F(U,X)=0$ gilt. Dann ist $u-U$ ein Faktor des Polynoms $F(u,X)$, und die Funktion $\frac{\mathrm dF(u,X)}{\mathrm du}$ ist daher gewiss nicht durch $u-U$ teilbar. Nehmen wir also an, diese Funktion,
\SourceLeaf{062}
$\frac{\mathrm dF(u,X)}{\mathrm du}$, erhalte den Wert $U^{\prime}$, wenn $u=U$ gesetzt wird. Dann kann gewiss nicht $U^{\prime}=0$ sein. Offenbar ist aber $U^{\prime}$ der Wert der partiellen Ableitung $\frac{\mathrm dZ}{\mathrm du}$ für $u=U,x=X$. Bezeichnen wir ferner den Wert der partiellen Ableitung $\frac{\mathrm dZ}{\mathrm dx}$ bei denselben Werten von $u,x$ mit $X^{\prime}$, so ist nach dem im vorigen Artikel Bewiesenen klar, dass die Funktion $Z$ durch die Substitution
\[
u=U+\frac{XX^{\prime}}{U^{\prime}}-\frac{X^{\prime}x}{U^{\prime}}
\]
identisch verschwindet und daher identisch durch den Faktor
\[
u+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})
\]
teilbar ist. Setzen wir nun $u=xx$, so ist offenbar $F(xx,x)$ durch
\[
xx+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})
\]
teilbar und nimmt daher den Wert 0 an, wenn für $x$ eine Wurzel der Gleichung
\[
xx+\frac{X^{\prime}}{U^{\prime}}x-(U+\frac{XX^{\prime}}{U^{\prime}})=0
\]
genommen wird, also wenn man
\[
x=\frac{-X^{\prime}\pm\BareRoot{(4UU^{\prime}U^{\prime}+4XX^{\prime}U^{\prime}+X^{\prime}X^{\prime})}}{2U^{\prime}}
\]
setzt. Diese Werte sind bekanntlich entweder reell oder von der Form \mbox{$g+h\BareRoot{-1}$}.

Nun lässt sich leicht beweisen, dass bei denselben Werten von $x$ auch die Funktion $Y$ verschwinden muss. Denn $f(xx,x,\lambda^{\prime},\lambda^{\prime\prime},\lambda^{\prime\prime\prime}\text{ usw.})$ ist offenbar das Produkt aus allen $(x-a)(x-b)$ mit ausgeschlossenen Wiederholungen und somit $=\upsilon^{m-1}$. Daraus folgt von selbst
\[
\begin{aligned}
f(xx,x,l^{\prime},l^{\prime\prime},l^{\prime\prime\prime}\text{ usw.})&=y^{m-1}\\
f(xx,x,L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}\text{ usw.})&=Y^{m-1}
\end{aligned}
\]
oder $F(xx,x)=Y^{m-1}$, dessen bestimmter Wert also nur verschwinden kann, wenn zugleich der Wert von $Y$ verschwindet.

\SecondArticle{20}
Mithilfe der vorangehenden Untersuchungen ist die \textit{Lösung} der Gleichung $Y=0$, also das Auffinden eines bestimmten Wertes von $x$, der entweder reell oder von der Form $g+h\BareRoot{-1}$ ist und ihr genügt, auf die Lösung der Gleichung $F(u,X)=0$ zurückgeführt,
\SourceLeaf{063}
sofern die Determinante der Funktion $Y$ nicht $=0$ ist. Zu bemerken ist: Sind alle Koeffizienten in $Y$, also die Zahlen $L^{\prime},L^{\prime\prime},L^{\prime\prime\prime}$ usw., reelle Größen, so sind auch alle Koeffizienten in $F(u,X)$ reell, sofern für $X$ eine reelle Größe genommen wird, was zulässig ist. Der Grad der zweiten Gleichung $F(u,X)=0$ wird durch die Zahl $\frac12m(m-1)$ ausgedrückt. Ist also $m$ eine gerade Zahl von der Form $2^\mu k$, wobei $k$ eine unbestimmte ungerade Zahl bezeichnet, so hat die zweite Gleichung einen Grad von der Form $2^{\mu-1}k$.

Ist die Determinante der Funktion $Y$ $=0$, so lässt sich nach Artikel 10 ein anderes, sie teilendes Polynom $\mathfrak{Y}$ angeben, dessen Determinante nicht $=0$ ist und dessen Grad durch eine Zahl von der Form $2^\nu k$ ausgedrückt wird, wobei entweder $\nu<\mu$ oder $\nu=\mu$ gilt. Jede Lösung der Gleichung $\mathfrak{Y}=0$ genügt auch der Gleichung $Y=0$. Die Lösung der Gleichung $\mathfrak{Y}=0$ wird wiederum auf die Lösung einer anderen Gleichung zurückgeführt, deren Grad durch eine Zahl von der Form $2^{\nu-1}k$ ausgedrückt wird.

Daraus schließen wir also, dass sich allgemein die Lösung jeder Gleichung, deren Grad eine gerade Zahl von der Form $2^\mu k$ ist, auf die Lösung einer anderen Gleichung zurückführen lässt, deren Grad die Form $2^{\mu^{\prime}}k$ hat, wobei $\mu^{\prime}<\mu$ gilt. Ist diese Zahl noch immer gerade, also $\mu^{\prime}$ nicht $=0$, so wird dieselbe Methode erneut angewandt. So fahren wir fort, bis wir zu einer Gleichung gelangen, deren Grad ungerade ist. Alle ihre Koeffizienten sind reell, sofern sämtliche Koeffizienten der ursprünglichen Gleichung reell waren. Eine solche Gleichung ungeraden Grades ist bekanntlich gewiss lösbar, und zwar durch eine reelle Wurzel. Daher sind auch alle vorhergehenden Gleichungen lösbar, entweder durch reelle Wurzeln oder durch Wurzeln von der Form $g+h\BareRoot{-1}$.

\Needspace{16\baselineskip}Damit ist erwiesen, dass jedes Polynom $Y$ von der Form $x^m-L^{\prime}x^{m-1}+L^{\prime\prime}x^{m-2}-$ usw., wobei $L^{\prime},L^{\prime\prime}$ usw. bestimmte reelle Größen sind, einen Faktor $x-A$ enthält, wobei $A$ eine entweder reelle Größe oder eine Größe von der Form $g+h\BareRoot{-1}$ ist. Im letzteren Fall sieht man leicht, dass $Y$ auch durch die Substitution $x=g-h\BareRoot{-1}$ den Wert 0 erhält, also durch $x-(g-h\BareRoot{-1})$ und daher auch durch das Produkt $xx-2gx+gg+hh$ teilbar ist. Jedes Polynom $Y$ enthält also gewiss einen reellen Faktor ersten oder zweiten Grades. Da dasselbe wiederum für den Quotienten gilt, ist klar, dass sich $Y$ in reelle Faktoren ersten oder zweiten Grades zerlegen lässt. Dies zu beweisen war das Ziel dieser Abhandlung.
\begin{center}\rule{3cm}{0.3pt}\end{center}

\clearpage
\clearpage
\SourceLeaf{064}
\pdfbookmark[0]{Dritter Beweis}{de-third-paper}\hypertarget{de-third-paper}{}\zlabel{de-third-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.25in}
{\large\bfseries DRITTER BEWEIS}\par
\vspace{.35in}
{\Large\bfseries DES SATZES\par
\medskip ÜBER DIE ZERLEGBARKEIT}\par
\vspace{.35in}
{\bfseries VON POLYNOMEN}\par
\vspace{.35in}
{\large\bfseries IN REELLE FAKTOREN}\par
\vspace{.5in}
ERGÄNZUNG ZUR VORHERGEHENDEN ABHANDLUNG\par
\vspace{.5in}
V O N\par
\vspace{.3in}
{\large CARL FRIEDRICH GAUSS}\par
\vspace{.4in}
DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN AM 30. JANUAR 1816 VORGELEGT.\par
\vspace{.65in}
\rule{.88\linewidth}{.3pt}\par
\medskip
{\small Neue Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Bd.~\textsc{iii}.\par}
\medskip
Göttingen \textsc{mdcccxvi}.\par
\medskip
\rule{.88\linewidth}{.3pt}
\end{center}
\clearpage

\fancyhead[L]{\small Dritter Beweis}
\SourceLeaf{066}
\begin{center}
\textbf{SATZ ÜBER DIE ZERLEGBARKEIT}\\[8pt]
\textbf{VON POLYNOMEN}\\[8pt]
\textbf{IN REELLE FAKTOREN.}\\[8pt]
DRITTER BEWEIS.\\[8pt]
ERGÄNZUNG ZUR VORHERGEHENDEN ABHANDLUNG.\\[12pt]
\rule{3cm}{0.3pt}
\end{center}
Nachdem die vorhergehende Abhandlung bereits gedruckt war, führten erneute Überlegungen über denselben Gegenstand zu einem neuen Beweis des Satzes. Wie der vorhergehende ist auch dieser rein analytisch, beruht aber auf völlig anderen Grundsätzen und scheint ihm hinsichtlich der Einfachheit bei Weitem vorzuziehen zu sein. Diesem \textit{dritten} Beweis seien daher die folgenden wenigen Seiten gewidmet.

\ThirdArticle{1}
Gegeben sei folgende Funktion der Unbestimmten $x$:
\[
X=x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\text{usw.}+Lx+M
\]
in der die Koeffizienten $A,B,C$ usw. bestimmte reelle Größen sind. Es seien $r,\varphi$ weitere Unbestimmte, und wir setzen
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+Br^{m-2}\cos(m-2)\varphi\\
&\qquad+Cr^{m-3}\cos(m-3)\varphi+\text{usw.}+Lr\cos\varphi+M=t\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+Br^{m-2}\sin(m-2)\varphi\\
&\qquad+Cr^{m-3}\sin(m-3)\varphi+\text{usw.}+Lr\sin\varphi=u
\end{aligned}
\]
\SourceLeaf{067}
\[
\begin{aligned}
&mr^m\cos m\varphi+(m-1)Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+(m-2)Br^{m-2}\cos(m-2)\varphi\\
&\qquad+(m-3)Cr^{m-3}\cos(m-3)\varphi+\text{usw.}+Lr\cos\varphi=t^{\prime}\\
&mr^m\sin m\varphi+(m-1)Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+(m-2)Br^{m-2}\sin(m-2)\varphi\\
&\qquad+(m-3)Cr^{m-3}\sin(m-3)\varphi+\text{usw.}+Lr\sin\varphi=u^{\prime}\\[6pt]
&mmr^m\cos m\varphi+(m-1)^2Ar^{m-1}\cos(m-1)\varphi\\
&\qquad+(m-2)^2Br^{m-2}\cos(m-2)\varphi\\
&\qquad+(m-3)^2Cr^{m-3}\cos(m-3)\varphi+\text{usw.}+Lr\cos\varphi=t^{\prime\prime}\\
&mmr^m\sin m\varphi+(m-1)^2Ar^{m-1}\sin(m-1)\varphi\\
&\qquad+(m-2)^2Br^{m-2}\sin(m-2)\varphi\\
&\qquad+(m-3)^2Cr^{m-3}\sin(m-3)\varphi+\text{usw.}+Lr\sin\varphi=u^{\prime\prime}
\end{aligned}
\]
\[
\frac{(tt+uu)(tt^{\prime\prime}+uu^{\prime\prime})+(tu^{\prime}-ut^{\prime})^2-(tt^{\prime}+uu^{\prime})^2}{r(tt+uu)^2}=y
\]
Der Faktor $r$ lässt sich offenbar aus dem Nenner der letzten Formel kürzen, da $t^{\prime},u^{\prime},t^{\prime\prime},u^{\prime\prime}$ durch ihn teilbar sind. Schließlich sei $R$ eine bestimmte positive Größe, die beliebig ist, jedoch die größte der Größen
\[
mA\BareRoot{2},\quad\BareRoot{(mB\BareRoot{2})},\quad\BareRoot[3]{(mC\BareRoot{2})},\quad\BareRoot[4]{(mD\BareRoot{2})}\quad\text{usw.}
\]
übertrifft, wobei von den Vorzeichen der Größen $A,B,C$ usw. abgesehen wird, also etwaige negative Größen unter ihnen durch positive ersetzt werden. Nach diesen Vorbereitungen behaupte ich, dass $tt^{\prime}+uu^{\prime}$ gewiss einen positiven Wert annimmt, wenn man $r=R$ setzt, welchen (reellen) Wert man $\varphi$ auch beilegt.

\textit{Beweis.} Wir setzen
\[
\begin{aligned}
&R^m\cos45^{0}+AR^{m-1}\cos(45^{0}+\varphi)\\
&\qquad+BR^{m-2}\cos(45^{0}+2\varphi)\\
&\quad+CR^{m-3}\cos(45^{0}+3\varphi)+\text{usw.}\\
&\qquad+LR\cos(45^{0}+(m-1)\varphi)+M\cos(45^{0}+m\varphi)=T\\
&R^m\sin45^{0}+AR^{m-1}\sin(45^{0}+\varphi)\\
&\qquad+BR^{m-2}\sin(45^{0}+2\varphi)\\
&\quad+CR^{m-3}\sin(45^{0}+3\varphi)+\text{usw.}\\
&\qquad+LR\sin(45^{0}+(m-1)\varphi)+M\sin(45^{0}+m\varphi)=U\\
&mR^m\cos45^{0}+(m-1)AR^{m-1}\cos(45^{0}+\varphi)\\
&\qquad+(m-2)BR^{m-2}\cos(45^{0}+2\varphi)\\
&\quad+(m-3)CR^{m-3}\cos(45^{0}+3\varphi)+\text{usw.}\\
&\qquad+LR\cos(45^{0}+(m-1)\varphi)=T^{\prime}\\
&mR^m\sin45^{0}+(m-1)AR^{m-1}\sin(45^{0}+\varphi)\\
&\qquad+(m-2)BR^{m-2}\sin(45^{0}+2\varphi)\\
&\quad+(m-3)CR^{m-3}\sin(45^{0}+3\varphi)+\text{usw.}\\
&\qquad+LR\sin(45^{0}+(m-1)\varphi)=U^{\prime}
\end{aligned}
\]
Es ist klar, dass

I. $T$ aus den Teilen
\SourceLeaf{068}
\[
\begin{aligned}
&\frac{R^{m-1}}{m\BareRoot{2}}[R+mA\BareRoot{2}\, .\,\cos(45^{0}+\varphi)]\\
&+\frac{R^{m-2}}{m\BareRoot{2}}[RR+mB\BareRoot{2}\, .\,\cos(45^{0}+2\varphi)]\\
&+\frac{R^{m-3}}{m\BareRoot{2}}[R^3+mC\BareRoot{2}\, .\,\cos(45^{0}+3\varphi)]\\
&+\frac{R^{m-4}}{m\BareRoot{2}}[R^4+mD\BareRoot{2}\, .\,\cos(45^{0}+4\varphi)]\\
&+\text{usw.}
\end{aligned}
\]
besteht, von denen jeder bei jedem bestimmten reellen Wert von $\varphi$ positiv wird, wie man leicht erkennt. Daher erhält $T$ notwendig einen positiven Wert. Ebenso beweist man, dass auch $U,T^{\prime},U^{\prime}$ positiv werden, woraus folgt, dass auch $TT^{\prime}+UU^{\prime}$ notwendig eine positive Größe ist.

II. Für $r=R$ gehen die Funktionen $t,u,t^{\prime},u^{\prime}$ der Reihe nach in
\[
\begin{gathered}
T\cos(45^{0}+m\varphi)+U\sin(45^{0}+m\varphi)\\
T\sin(45^{0}+m\varphi)-U\cos(45^{0}+m\varphi)\\
T^{\prime}\cos(45^{0}+m\varphi)+U^{\prime}\sin(45^{0}+m\varphi)\\
T^{\prime}\sin(45^{0}+m\varphi)-U^{\prime}\cos(45^{0}+m\varphi)
\end{gathered}
\]
über, wie man durch Ausmultiplizieren leicht beweist. Daraus ergibt sich für die Funktion $tt^{\prime}+uu^{\prime}$ bei $r=R$ der Wert $=TT^{\prime}+UU^{\prime}$; dieser ist also eine positive Größe. Q. E. D.

Aus denselben Formeln folgt außerdem, dass der Wert der Funktion $tt+uu$ für $r=R$ gleich $TT+UU$, also positiv ist. Wir schließen daraus, dass für keinen Wert von $r$, der jede der Größen $mA\BareRoot{2},\BareRoot{(mB\BareRoot{2})},\BareRoot[3]{(mC\BareRoot{2})}$ usw. übertrifft, gleichzeitig $t=0,u=0$ gelten kann.

\ThirdArticle{2}
\textsc{Satz.} \textit{Innerhalb der Grenzen $r=0$ und $r=R$ sowie $\varphi=0$ und $\varphi=360^{0}$ gibt es gewiss solche Werte der Unbestimmten $r,\varphi$, für die gleichzeitig $t=0$ und $u=0$ gilt.}

\textit{Beweis.} Wir nehmen an, der Satz sei nicht wahr. Offenbar muss dann der Wert von $tt+uu$ für sämtliche Werte der Unbestimmten innerhalb der angegebenen Grenzen eine positive Größe sein, und daher muss der Wert von $y$ stets endlich bleiben. Wir betrachten das Doppelintegral
\[
\iint y\,\mathrm dr\,\mathrm d\varphi
\]
von $r=0$ bis $r=R$ und von $\varphi=0$ bis $\varphi=360^{0}$, das somit einen endlichen, vollständig bestimmten Wert erhält. Dieser Wert, den
\SourceLeaf{069}
wir mit $\Omega$ bezeichnen werden, muss derselbe sein, ob man zuerst nach $\varphi$ und dann nach $r$ oder in umgekehrter Reihenfolge integriert. Behandeln wir $r$ als konstant, so erhalten wir aber als \textit{unbestimmtes Integral}
\[
\int y\,\mathrm d\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}
\]
wie man durch Differentiation nach $\varphi$ leicht bestätigt. Eine Konstante ist nicht hinzuzufügen, wenn wir das Integral bei $\varphi=0$ beginnen lassen, da für $\varphi=0$ der Wert $\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}=0$ ist. Da nun offenbar $\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}$ auch für $\varphi=360^{0}$ verschwindet, ist das Integral $\int y\,\mathrm d\varphi$ von $\varphi=0$ bis $\varphi=360^{0}$ $=0$, während $r$ unbestimmt bleibt. Daraus folgt $\Omega=0$.

\Needspace{23\baselineskip}
Ebenso erhalten wir als unbestimmtes Integral, wenn wir $\varphi$ als konstant betrachten,
\[
\int y\,\mathrm dr=\frac{tt^{\prime}+uu^{\prime}}{tt+uu}
\]
wie man ebenso leicht durch Differentiation nach $r$ bestätigt. Auch hier ist keine Konstante hinzuzufügen, wenn das Integral bei $r=0$ beginnt. Nach dem im vorhergehenden Artikel Bewiesenen ist daher das Integral von $r=0$ bis $r=R$ $=\frac{TT^{\prime}+UU^{\prime}}{TT+UU}$ und somit nach dem dortigen Satz für jeden reellen Wert von $\varphi$ stets eine positive Größe. Daher ist auch $\Omega$, also der Wert des Integrals
\[
\int\frac{TT^{\prime}+UU^{\prime}}{TT+UU}\,\mathrm d\varphi
\]
von $\varphi=0$ bis $\varphi=360^{0}$, notwendig eine positive Größe\HistoricalNote{13}. Das ist absurd, da wir dieselbe Größe zuvor als $=0$ gefunden haben. Die Annahme kann also nicht bestehen, und damit ist die Wahrheit des Satzes erwiesen.

\ThirdArticle{3}
Die Funktion $X$ geht durch die Substitution $x=r(\cos\varphi+\sin\varphi\, .\,\BareRoot{-1})$ in $t+u\BareRoot{-1}$ über und durch die Substitution $x=r(\cos\varphi-\sin\varphi\, .\,\BareRoot{-1})$ in $t-u\BareRoot{-1}$. Wenn also für bestimmte Werte von $r,\varphi$, etwa für $r=g,\varphi=G$, gleichzeitig $t=0,u=0$ gilt (dass solche Werte existieren, wurde im vorhergehenden Artikel bewiesen), erhält $X$ durch jede der beiden Substitutionen
\SourceLeaf{070}
\[
x=g(\cos G+\sin G\, .\,\BareRoot{-1}),\quad x=g(\cos G-\sin G\, .\,\BareRoot{-1})
\]
den Wert 0 und ist daher identisch durch
\[
x-g(\cos G+\sin G\, .\,\BareRoot{-1}),\quad\text{sowie durch}\quad x-g(\cos G-\sin G\, .\,\BareRoot{-1})
\]
teilbar. Wenn weder $\sin G=0$ noch $g=0$ gilt, sind diese Teiler verschieden, und daher ist $X$ auch durch ihr Produkt
\[
xx-2g\cos G\, .\,x+gg
\]
teilbar. Wenn dagegen entweder $\sin G=0$, also $\cos G=\pm1$, oder $g=0$ gilt, sind jene Faktoren identisch, nämlich $=x\mp g$. Somit enthält die Funktion $X$ gewiss einen reellen Teiler zweiten oder ersten Grades. Da derselbe Schluss wiederum für den Quotienten gilt, lässt sich $X$ vollständig in solche Faktoren zerlegen. Q.~E.~D.

\ThirdArticle{4}
Obwohl wir die gestellte Aufgabe im Vorhergehenden bereits vollständig gelöst haben, wird es nicht überflüssig sein, noch einiges über die Schlussweise des Artikels 2 hinzuzufügen. Aus der Annahme, dass $t$ und $u$ für keine Werte der Unbestimmten $r,\varphi$ innerhalb der dort angegebenen Grenzen gleichzeitig verschwinden, sind wir zu einem unvermeidlichen Widerspruch gelangt und haben daraus die Unrichtigkeit der Annahme geschlossen. Dieser Widerspruch muss also wegfallen, wenn es tatsächlich Werte von $r,\varphi$ gibt, für die $t$ und $u$ gleichzeitig $=0$ werden. Zur näheren Erläuterung bemerken wir, dass für solche Werte $tt+uu=0$ gilt und somit $y$ selbst unendlich wird. Daher darf man das Doppelintegral $\iint y\,\mathrm dr\,\mathrm d\varphi$ nicht mehr als eine Größe mit bestimmtem Wert behandeln. Bezeichnen allgemein $\xi,\eta,\zeta$ unbestimmte Koordinaten von Punkten im Raum, so stellt das Integral $\iint y\,\mathrm dr\,\mathrm d\varphi$ das Volumen des Körpers dar, der zwischen den fünf Ebenen mit den Gleichungen
\[
\xi=0,\quad\eta=0,\quad\zeta=0,\quad\xi=R,\quad\eta=360^{0}
\]
und der Fläche mit der Gleichung $\zeta=y$ enthalten ist, wobei diejenigen Teile als negativ betrachtet werden, in denen die Koordinaten $\zeta$ negativ sind. Dabei wird jedoch stillschweigend vorausgesetzt, dass die sechste Fläche \textit{stetig} ist. Fällt diese Bedingung weg, indem $y$ unendlich wird, so kann jener Begriff durchaus seinen Sinn verlieren. In einem solchen Fall kann von einer Summierung des Integrals $\iint y\,\mathrm dr\,\mathrm d\varphi$ keine Rede sein, und es ist daher nicht verwunderlich, dass analytische Operationen, die man durch blindes Rechnen auf leere Begriffe anwendet, zu Widersinn führen.

\SourceLeaf{071}
Die Integration $\int y\,\mathrm d\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}$ ist nur insofern eine wirkliche Integration, also eine Summierung, als $y$ überall zwischen den Grenzen, über die sie sich erstreckt, eine endliche Größe ist. Sie ist dagegen widersinnig, wenn $y$ irgendwo zwischen diesen Grenzen unendlich wird. Wenn wir ein Integral wie $\int\eta\,\mathrm d\xi$, das allgemein die Fläche zwischen der Abszissenachse und der Kurve darstellt, deren Ordinate für die Abszisse $\xi$ $=\eta$ ist, nach den üblichen Regeln berechnen, ohne die Stetigkeit zu beachten, verwickeln wir uns sehr oft in Widersprüche. Setzen wir beispielsweise $\eta=\frac1{\xi\xi}$, so liefert die Analysis das Integral $=C-\frac1\xi$, das die Fläche richtig bestimmt, solange die Kurve stetig bleibt. Da diese Stetigkeit bei $\xi=0$ unterbrochen wird, erhält jemand, der unpassenderweise nach der Größe der Fläche von einer negativen bis zu einer positiven Abszisse fragt, von der Formel die widersinnige Antwort, sie sei negativ. Was diese und ähnliche Paradoxien der Analysis bedeuten, werden wir bei anderer Gelegenheit ausführlicher verfolgen.

\Needspace{22\baselineskip}
Hier sei nur noch eine Bemerkung hinzugefügt. Wenn Fragen, die in gewissen Fällen widersinnig werden können, \textit{ohne Einschränkung} gestellt werden, hilft sich die Analysis sehr oft dadurch, dass sie die Antwort zum Teil unbestimmt lässt. Für den Wert des Integrals $\iint y\,\mathrm dr\,\mathrm d\varphi$ von $r=e$ bis $r=f$ und von $\varphi=E$ bis $\varphi=F$ erhält man nämlich, wenn der Wert von $\frac ut$
\[
\begin{aligned}
&\text{für }r=e,\ \varphi=E\quad\text{mit}\quad\theta\\
&\qquad r=e,\ \varphi=F\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime}\\
&\qquad r=f,\ \varphi=E\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime\prime}\\
&\qquad r=f,\ \varphi=F\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad\theta^{\prime\prime\prime}
\end{aligned}
\]
bezeichnet wird, durch analytische Operationen leicht
\[
\mathrm{Arc.\ tang}\,\theta-\mathrm{Arc.\ tang}\,\theta^{\prime}-\mathrm{Arc.\ tang}\,\theta^{\prime\prime}+\mathrm{Arc.\ tang}\,\theta^{\prime\prime\prime}
\]
Tatsächlich kann das Integral nur dann einen bestimmten Wert haben, wenn $y$ innerhalb der angegebenen Grenzen stets endlich bleibt. Dieser Wert ist zwar in der angegebenen Formel enthalten, wird durch sie aber noch nicht vollständig bestimmt, da Arc. tang. eine mehrwertige Funktion ist. Man wird gesondert durch andere Überlegungen (die allerdings nicht schwierig sind) entscheiden müssen, welche Werte der Funktion im bestimmten Fall gerade zu verwenden sind. Wird dagegen $y$ irgendwo innerhalb der angegebenen Grenzen unendlich, so ist die Frage nach dem Wert des Integrals $\iint y\,\mathrm dr\,\mathrm d\varphi$ widersinnig. Besteht man trotzdem darauf, der Analysis eine Antwort abzuzwingen, so wird sie je nach der Verschiedenheit der Methoden bald diese, bald jene geben; jede einzelne dieser Antworten wird jedoch in der zuvor angegebenen allgemeinen Formel enthalten sein.
\begin{center}\rule{3cm}{0.3pt}\end{center}

\clearpage
\clearpage
\selectlanguage{german}
\SourceLeaf{072}
\pdfbookmark[0]{Beweis eines algebraischen Lehrsatzes}{de-fourth-paper}\hypertarget{de-fourth-paper}{}\zlabel{de-fourth-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{2cm}
{\Large\bfseries BEWEIS}\par
\vspace{1cm}
\textsc{Eines}\par
\vspace{1cm}
{\Large\bfseries ALGEBRAISCHEN LEHRSATZES.}\par
\vspace{3cm}
\rule{0.85\linewidth}{0.4pt}\par\medskip
Journal für die reine und ang. Mathematik herausgegeben von \textsc{Crelle}. Band III.\par
\medskip Berlin 1828.\par\medskip
\rule{0.85\linewidth}{0.4pt}
\end{center}
\clearpage

\fancyhead[L]{\small Beweis eines algebraischen Lehrsatzes}
\SourceLeaf{074}
\begin{center}
\textsc{Beweis}\par\medskip
{\large\bfseries EINES ALGEBRAISCHEN LEHRSATZES.}\par\medskip
\rule{0.28\linewidth}{0.4pt}
\end{center}
Gegenstand dieses Aufsatzes ist der \textsc{Cartes}sche, gewöhnlich nach \textsc{Harriot} benannte Satz über den Zusammenhang zwischen der Anzahl der positiven und negativen Wurzeln einer algebraischen Gleichung und der Anzahl der Wechsel und Folgen in den Vorzeichen ihrer Koeffizienten. Den von verschiedenen Autoren versuchten Beweisen dieses Satzes fehlen die Klarheit, Kürze und umfassende Allgemeinheit, die man bei einem so elementaren Gegenstand mit Recht verlangen kann. Eine neue Behandlung scheint daher nicht überflüssig zu sein.

Es sei $X$ ein Polynom in $x$ vom Grad $m$, geordnet nach absteigenden Potenzen von $x$. Wir nehmen ohne Einschränkung der Allgemeinheit an, dass das höchste Glied $x^m$ ist und das konstante, von $x$ unabhängige Glied nicht fehlt. Nur die tatsächlich vorhandenen Glieder sollen aufgeschrieben werden; etwa fehlende Glieder werden also nicht mit dem Koeffizienten $0$ eingefügt.

Sind nicht alle Koeffizienten positiv, so weisen sie einen oder mehrere Vorzeichenwechsel auf. Es sei $-Nx^n$ das erste negative Glied, $+Px^p$ das erste darauf folgende positive und $-Qx^q$ das erste darauf folgende negative Glied usw. Somit sind $m,n,p,q$ usw. abnehmende ganze Zahlen und $N,P,Q$ usw. positiv, und $X$ hat folgende Darstellung:
\[
X=x^m+\,+\, .\, .\,-Nx^n-\,-\, .\, .\,+Px^p+\,+\, .\, .\,-Qx^q-\text{usw.}
\]
\SourceLeaf{075}
Man multipliziere $X$ mit dem linearen Faktor $x-\alpha$, wobei $\alpha$ als positiv vorausgesetzt wird. Man sieht leicht, dass im Produkt $x^{n+1}$ einen negativen, $x^{p+1}$ einen positiven und $x^{q+1}$ einen negativen Koeffizienten hat usw., sodass das Produkt die Form
\[
X(x-\alpha)=x^{m+1}\ldots-N^{\prime}x^{n+1}\ldots
+P^{\prime}x^{p+1}\, .\, .\,-Q^{\prime}x^{q+1}\ldots
\]
annimmt, wobei $N^{\prime},P^{\prime},Q^{\prime}$ usw. positiv sind. Die Vorzeichen zwischen den aufgeführten Gliedern bleiben zwar unbestimmt. Doch ist klar, dass vom höchsten Glied bis zur Potenz $x^{n+1}$ mindestens ein Vorzeichenwechsel, bis $x^{p+1}$ mindestens zwei, bis $x^{q+1}$ mindestens drei usw. auftreten. Liegt der letzte Vorzeichenwechsel in $X$ beim Glied $\pm Ux^u$ und bezeichnet man den Koeffizienten von $x^{u+1}$ in $X(x-\alpha)$ mit $\pm U^{\prime}$, so ist $U^{\prime}$ positiv, und bis zum Glied $\pm U^{\prime}x^{u+1}$ sind mindestens ebenso viele Vorzeichenwechsel aufgetreten, wie es in $X$ gibt. Das letzte Glied in $X(x-\alpha)$ hat aber das Vorzeichen $\mp$; bis dahin muss also mindestens ein weiterer Vorzeichenwechsel hinzugekommen sein. Wir schließen somit, dass $X(x-\alpha)$ mindestens einen Vorzeichenwechsel mehr hat als $X$.

Es sei nun $X$ das Produkt aller linearen Faktoren, die den negativen und imaginären Wurzeln einer Gleichung $y=0$ entsprechen. Sind also $\alpha,\beta,\gamma$ usw. die positiven Wurzeln derselben Gleichung, so ist
\[
y=X(x-\alpha)(x-\beta)(x-\gamma)\ldots
\]
Nach dem vorstehenden Satz hat somit $X(x-\alpha)$ mindestens einen Vorzeichenwechsel mehr als $X$, $X(x-\alpha)(x-\beta)$ mindestens zwei mehr, $X(x-\alpha)(x-\beta)(x-\gamma)$ mindestens drei mehr usw. Folglich gibt es in $y$, selbst wenn in $X$ gar kein Vorzeichenwechsel vorkommt, mindestens ebenso viele Vorzeichenwechsel wie positive Wurzeln. Es ist unmittelbar klar, dass man, wenn die Gleichung weder negative noch imaginäre Wurzeln hat, $X=1$ setzen muss und dieser Schluss gültig bleibt.

Es gehe $y$ in $y^{\prime}$ über, wenn man die Vorzeichen der Koeffizienten der Potenzen $x^{m-1}$, $x^{m-3}$, $x^{m-5}$ usw. umkehrt. Sämtliche Wurzeln der Gleichung $y^{\prime}=0$ sind dann den Wurzeln der Gleichung $y=0$ entgegengesetzt. Daher gibt es in $y^{\prime}$ mindestens ebenso viele Vorzeichenwechsel, wie die Gleichung $y=0$ negative Wurzeln hat.
\par
\SourceLeaf{076}
Wir haben daher folgenden Satz:

\emph{Die Gleichung $y=0$ kann nicht mehr positive Wurzeln haben, als es Vorzeichenwechsel in $y$ gibt, und nicht mehr negative Wurzeln, als es Vorzeichenwechsel in $y^{\prime}$ gibt.}

Diese Formulierung des Satzes scheint die zweckmäßigste zu sein, da sie die größte Einfachheit mit der umfassendsten Allgemeinheit verbindet und alle Formen des Satzes, die nur unter besonderen Bedingungen gelten, von selbst aus ihr folgen.

Will man die Schranke für die Anzahl der negativen Wurzeln unmittelbar an den Vorzeichen der Koeffizienten von $y$ ablesen, so muss man die \emph{unmittelbaren} Vorzeichenwechsel und Vorzeichenfolgen, bei Gliedern, deren Exponenten von $x$ sich um eins unterscheiden, von den durch fehlende Glieder \emph{unterbrochenen} unterscheiden. Offenbar entspricht jeder unmittelbare und jeder durch eine gerade Anzahl fehlender Glieder unterbrochene Vorzeichenwechsel in $y^{\prime}$ einer gleichartigen Vorzeichenfolge in $y$, während ein durch eine ungerade Anzahl fehlender Glieder unterbrochener Vorzeichenwechsel in $y^{\prime}$ auch in $y$ ein gleichartiger Vorzeichenwechsel bleibt. Der zweite Teil des Satzes lässt sich daher auch so ausdrücken:

Die Anzahl der negativen Wurzeln der Gleichung $y=0$ kann nicht größer sein als die Anzahl der unmittelbaren und der durch eine gerade Anzahl fehlender Glieder unterbrochenen Vorzeichenfolgen, vermehrt um die Anzahl der durch eine ungerade Anzahl fehlender Glieder unterbrochenen Vorzeichenwechsel in $y$.

Fehlt in $y$ kein Glied, so ist die Anzahl der negativen Wurzeln nicht größer als die Anzahl der Vorzeichenfolgen.

Bezeichnet $A$ die Anzahl der unmittelbaren Vorzeichenwechsel und $B$ die Anzahl der unmittelbaren Vorzeichenfolgen in $y$, so ist, wenn kein Glied fehlt, $A+B=m$, also gleich der Anzahl aller Wurzeln. Da diese Vorzeichen nur besagen, dass die Anzahl der positiven Wurzeln nicht größer als $A$ und die der negativen nicht größer als $B$ sein kann, bleibt unentschieden, ob und wie viele imaginäre Wurzeln vorhanden sind. Weiß man aber aus anderer Quelle, dass die Gleichung keine imaginären. Wurzeln hat, so muss $A$ notwendig der Anzahl der positiven und $B$ der Anzahl der negativen Wurzeln gleich sein.

Anders verhält es sich, wenn in $y$ Glieder fehlen. Um klar
\SourceLeaf{077}
zu übersehen, was sich daraus über die imaginären Wurzeln schließen lässt, bezeichnen wir mit $a$ die Anzahl der durch eine gerade und mit $c$ die Anzahl der durch eine ungerade Anzahl fehlender Glieder unterbrochenen Vorzeichenwechsel; mit $b$ und $d$ jeweils die Anzahl der durch eine gerade und eine ungerade Anzahl fehlender Glieder unterbrochenen Vorzeichenfolgen in $y$. Man sieht leicht, dass $m-A-B-a-b-c-d$ gleich der Anzahl sämtlicher fehlender Glieder ist, die wir mit $e$ bezeichnen wollen. Nach unserem Satz ist nun die Anzahl der positiven Wurzeln höchstens $A+a+c$ und die Anzahl der negativen höchstens $B+b+c$, also die Anzahl aller reellen Wurzeln höchstens
\[
A+B+a+b+2c=m+c-d-e
\]
Die Anzahl der imaginären Wurzeln muss daher mindestens $e-c+d$ sein.

Zählt man also alle fehlenden Glieder zusammen, rechnet dabei aber in jeder Lücke mit einer ungeraden Anzahl fehlender Glieder bei einem Vorzeichenwechsel eins weniger und bei einer Vorzeichenfolge eins mehr, als Glieder fehlen, so erhält man eine Zahl, die von der Anzahl der imaginären Wurzeln mindestens erreicht werden muss.
\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}

\clearpage
\clearpage
\SourceLeaf{078}
\pdfbookmark[0]{Beiträge zur Theorie der algebraischen Gleichungen}{de-fifth-paper}\hypertarget{de-fifth-paper}{}\zlabel{de-fifth-paper}
\thispagestyle{empty}
\begin{center}
\vspace*{.45in}
{\Large\bfseries BEITRÄGE ZUR THEORIE\par}
\bigskip
DER\par
\bigskip
{\Large\bfseries ALGEBRAISCHEN GLEICHUNGEN\par}
\bigskip\bigskip
VON\par
\bigskip
{\large CARL FRIEDRICH GAUSS\par}
\bigskip
Vorgelesen in der Sitzung der Königlichen Gesellschaft der Wissenschaften
am 16. Juli 1849.\par
\bigskip
\rule{0.6\linewidth}{0.4pt}\par
Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.
Band \textsc{iv}.\par
Göttingen, 1850.\par
\rule{0.6\linewidth}{0.4pt}
\end{center}
\clearpage

\fancyhead[L]{\small Beiträge zur Theorie}
\SourceLeaf{080}
\begin{center}
{\large\bfseries BEITRÄGE ZUR THEORIE\par}
\medskip
{\Large\bfseries DER ALGEBRAISCHEN GLEICHUNGEN.\par}
\medskip
\rule{0.18\linewidth}{0.4pt}
\end{center}

In dieser Abhandlung werden zwei verschiedene Gegenstände behandelt, die algebraische Gleichungen betreffen. Zuerst stelle ich den vor fünfzig Jahren von mir gegebenen Beweis des Fundamentalsatzes der Theorie algebraischer Gleichungen in veränderter Form und mit erheblichen Zusätzen dar. Der zweite Teil ist einer besonderen Behandlung algebraischer Gleichungen mit drei Gliedern gewidmet und enthält Methoden, mit denen sich nicht nur die reellen, sondern auch die imaginären Wurzeln solcher Gleichungen leicht bestimmen lassen.

\begin{center}
\rule{0.18\linewidth}{0.4pt}\par
\medskip
\textbf{ERSTE ABTEILUNG.}
\end{center}

Die im Jahr 1799 erschienene Abhandlung \emph{Ein neuer Beweis des Satzes, dass jedes Polynom in einer Variablen in reelle Faktoren ersten oder zweiten Grades zerlegt werden kann} hatte zwei Ziele: erstens zu zeigen, dass sämtliche bis dahin versuchten Beweise dieses wichtigsten Satzes der Theorie algebraischer Gleichungen unzureichend und illusorisch sind, und zweitens einen neuen, vollkommen strengen Beweis zu geben. Es ist nicht nötig, auf den ersten Gegenstand noch einmal zurückzukommen. Dem dort gegebenen neuen Beweis habe ich selbst später noch zwei andere folgen lassen; ein vierter wurde zuerst von \textsc{Cauchy} aufgestellt. Diese vier Beweise \SourceLeaf{081}beruhen alle auf ebenso vielen verschiedenen Grundlagen. Sie stimmen aber darin überein, dass jeder zunächst nur das Vorhandensein \emph{eines} Faktors der betreffenden Funktion beweist. Der Strenge der Beweise tut dies allerdings keinen Abbruch. Denn es ist klar, dass nach dem Abtrennen dieses einen Faktors von der gegebenen Funktion eine ähnliche Funktion niedrigeren Grades übrig bleibt, auf die der Satz erneut angewandt werden kann, und dass die Wiederholung des Verfahrens schließlich eine vollständige Zerlegung der ursprünglichen Funktion in Faktoren der bezeichneten Art ergeben muss. Dennoch gewinnt jeder Beweis zweifellos an Vollendung, wenn gezeigt wird, dass er das Vorhandensein sämtlicher Faktoren unmittelbar anschaulich machen kann. Dass dies beim ersten Beweis der Fall ist, habe ich bereits in der genannten Abhandlung, Artikel 23, angedeutet, ohne es dort weiter auszuführen. Dies soll jetzt ergänzt werden. Zugleich nutze ich die Gelegenheit, die Hauptpunkte des gesamten Beweises in veränderter und, wie ich glaube, größerer Klarheit bietender Form zu wiederholen. Was die äußere Formulierung des Satzes selbst betrifft, so wurde 1799 die Aussage, dass die Funktion $x^n+Ax^{n-1}+Bx^{n-2}+\mathrm{usw.}$ in reelle Faktoren ersten oder zweiten Grades zerlegt werden kann, deshalb gewählt, weil jede Einbeziehung imaginärer Größen vermieden werden sollte. Heute, da der Begriff der komplexen Größen jedem geläufig ist, scheint es angemessener, jene Form aufzugeben und den Satz so auszusprechen, dass die Funktion in $n$ \emph{lineare} Faktoren zerlegt werden kann. Die konstanten Teile dieser Faktoren brauchen dann keine reellen Größen zu sein; für sie müssen auch beliebige komplexe Werte zugelassen werden. Bei dieser Formulierung gewinnt der Satz selbst an Allgemeinheit, weil auch bei den Koeffizienten $A,B$ usw. keine Beschränkung auf reelle Werte vorausgesetzt werden muss, sondern beliebige Werte zulässig bleiben.

\FifthArticle{1}
Wir betrachten demnach die Funktion der Unbestimmten $x$
\[
x^n+Ax^{n-1}+Bx^{n-2}+\mathrm{usw.}+Mx+N=X
\]
wobei $A,B\,.\,.\,.\,.\,M,N$ bestimmte reelle oder imaginäre Koeffizienten bezeichnen.
\par
\SourceLeaf{082}
Aus der elementaren Algebra ist der Zusammenhang zwischen den Wurzeln der Gleichung $X=0$ und den linearen Faktoren von $X$ bekannt. Wird nämlich jene Gleichung durch die Substitution $x=p$ erfüllt, so ist $x-p$ ein Faktor von $X$. Gibt es $n$ verschiedene Möglichkeiten, jene Gleichung zu erfüllen, nämlich $x=p$, $x=p^{\prime}$, $x=p^{\prime\prime}$ usw., so ist das Produkt $(x-p)$ $(x-p^{\prime})(x-p^{\prime\prime})\, .\, .\, .\, .$ mit $X$ identisch. Unter besonderen Umständen kann aber eine Lösung wie $x=p$ in $X$ auch den Faktor $(x-p)^2$ oder $(x-p)^3$ oder eine höhere Potenz bedingen; dann zählt man die Wurzel $p$ als zweimal, dreimal usw. vorhanden.

Soll also nur bewiesen werden, dass die Funktion $X$ sicher \textit{einen} linearen Faktor hat, so genügt es, das Vorhandensein irgendeiner Wurzel der Gleichung $X=0$ nachzuweisen. Soll dagegen die vollständige Zerlegbarkeit der Funktion in lineare Faktoren auf einmal bewiesen werden, so muss gezeigt werden, dass die Gleichung $X=0$ entweder durch $n$ ungleiche Werte von $x$ oder durch eine kleinere Anzahl ungleicher Lösungen erfüllt werden kann, von denen aber ein Teil die Eigenschaften mehrfach zählender gleicher Wurzeln so besitzt, dass die Zusammenzählung aller ungleichen und gleichen Wurzeln die Gesamtsumme $=n$ ergibt.

\FifthArticle{2}
Das gesamte Gebiet der komplexen Größen, in dem die Werte von $x$ gesucht werden sollen, die der Gleichung $X=0$ genügen, ist ein unendliches zweidimensionales Gebiet. Setzt man nämlich einen solchen Wert in der Form $x=t+iu$ an, wobei $i$ stets die imaginäre Einheit $\surd{-1}$ bezeichnet, so sind für $t$ und $u$ alle reellen Werte von $-\infty$ bis $+\infty$ zulässig. Wir müssen nun zunächst aus diesem unendlichen Gebiet ein begrenztes endliches absondern, außerhalb dessen sicher keine Wurzel der gegebenen Gleichung $X=0$ liegen kann. Dies kann auf mehr als eine Weise geschehen; die folgende scheint unserem Zweck am besten zu entsprechen.

Anstelle der Form $t+iu$ verwende man
\[
x=r(\cos\rho+i\sin\rho)
\]
Um das gesamte unendliche Gebiet der komplexen Größen zu erfassen, muss dann $r$ alle positiven Werte von $0$ bis $+\infty$ und $\rho$ alle Werte von $0$ bis $360^{0}$ durchlaufen, oder, was
\SourceLeaf{083}
dasselbe ist, von einem beliebigen Anfangswert bis zu einem um $360^{0}$ größeren Endwert.

Um für $r$ eine Schranke zu erhalten, oberhalb derer kein Wert mehr einer Wurzel der Gleichung $X=0$ entsprechen kann, bringe ich zunächst die Koeffizienten der einzelnen Glieder von $X$ in eine ähnliche Form wie $x$, nämlich
\[
\begin{array}{l}
A=a(\cos\alpha+i\sin\alpha)\\
B=b(\cos\beta+i\sin\beta)\\
C=c(\cos\gamma+i\sin\gamma)\quad\mbox{usw.}
\end{array}
\]
Dabei sollen $a,b,c$ bestimmte positive Größen bezeichnen, abgesehen davon, dass auch die eine oder andere von ihnen $=0$ sein kann. Ich betrachte sodann die Gleichung
\[
r^n-\surd2\,.(ar^{n-1}+br^{n-2}+cr^{n-3}+\mbox{usw.})=0
\]
die, wie man leicht sieht, eine positive Wurzel hat, und zwar nach dem Satz von \textsc{Harriot} nur eine solche. Es sei $R$ diese Wurzel. Dann ist unmittelbar klar, dass für jeden positiven Wert von $r$, der größer als $R$ ist, der Wert von
$r^n-\surd2\,.(ar^{n-1}+br^{n-2}+cr^{n-3}+\mbox{usw.})$
positiv ist und dasselbe auch für die Funktion
\[
nr^n-\surd2\,.((n-1)ar^{n-1}+(n-2)br^{n-2}+(n-3)cr^{n-3}+\mbox{usw.})
\]
gilt, da diese das $n$-Fache der ersten Funktion um
\[
\surd2\,.(ar^{n-1}+2br^{n-2}+3cr^{n-3}+\mbox{usw.})
\]
also um eine positive Differenz übertrifft.

\Needspace{13\baselineskip}\FifthArticle{3}
Ich behaupte nun, dass die Größe $R$ als eine solche Schranke für die Werte von $r$ dienen kann, wie sie im vorhergehenden Artikel verlangt wurde. Der Satz ist folgendermaßen zu beweisen.

\Needspace{10\baselineskip}Ich setze allgemein $X=T+iU$, wobei $T$ und $U$ selbstverständlich reelle Größen bezeichnen. Dabei gilt
\[
\begin{array}{r@{}l}
T={}&r^n\cos n\rho+ar^{n-1}\cos((n-1)\rho+\alpha)+br^{n-2}\cos((n-2)\rho+\beta)\\
&{}+cr^{n-3}\cos((n-3)\rho+\gamma)+\mbox{usw.}
\end{array}
\]
\SourceLeaf{084}
\[
\begin{array}{r@{}l}
U={}&r^n\sin n\rho+ar^{n-1}\sin((n-1)\rho+\alpha)+br^{n-2}\sin((n-2)\rho+\beta)\\
&{}+cr^{n-3}\sin((n-3)\rho+\gamma)+\mbox{usw.}
\end{array}
\]
\Needspace{15\baselineskip}Man sieht leicht, dass, wenn für $r$ irgendein positiver Wert größer als $R$ gewählt wird, $T$ notwendig dasselbe Vorzeichen wie $\cos n\rho$ hat, sobald der Betrag dieses Kosinus nicht kleiner als $\surd\frac12$ ist. Dazu braucht man nur $T$ in die folgende Form zu bringen:
\[
\begin{array}{r@{}l}
\pm T={}&\surd\frac12\,.r^n-ar^{n-1}-br^{n-2}-cr^{n-3}-\mbox{usw.}\\
&{}+[\pm\cos n\rho-\surd\frac12]r^n\\
&{}+[1\pm\cos((n-1)\rho+\alpha)]ar^{n-1}\\
&{}+[1\pm\cos((n-2)\rho+\beta)]br^{n-2}\\
&{}+[1\pm\cos((n-3)\rho+\gamma)]cr^{n-3}\\
&{}+\mbox{usw.}
\end{array}
\]
Hier gelten die oberen Vorzeichen für einen positiven und die unteren für einen negativen Wert von $\cos n\rho$. Der erste Teil des Ausdrucks auf der rechten Seite ist nach dem Satz des vorhergehenden Artikels positiv, während die übrigen Teile zumindest nicht negativ werden können. Auf ganz ähnliche Weise folgt, indem man in der obigen Formel nur $U$ statt $T$ und durchgehend Sinus statt Kosinus schreibt, dass unter derselben Voraussetzung über $r$ stets $U$ dasselbe Vorzeichen wie $\sin n\rho$ hat, sobald der Betrag dieses Sinus nicht kleiner als $\surd\frac12$ ist. Daher hat in allen Fällen mindestens eine der beiden Größen $T,U$ ein im Voraus bestimmtes positives oder negatives Vorzeichen, und folglich kann für keinen Wert von $\rho$ die Gleichung $X=0$ erfüllt sein. W.~Z.~B.~W.

\Needspace{16\baselineskip}\FifthArticle{4}
Um das Verhalten von $T$ und $U$ hinsichtlich ihrer Vorzeichen und Vorzeichenwechsel bei einem festen, $R$ überschreitenden Wert von $r$ noch deutlicher zu machen, lasse man $\rho$ alle Werte zwischen zwei um $360^{0}$ verschiedenen Grenzen durchlaufen. Dafür sollen jedoch nicht $0$ und $360^{0}$ gewählt werden, sondern, wenn zur Abkürzung
\[
\frac{45^{0}}{n}=\omega
\]
\SourceLeaf{085}
gesetzt wird, $-\omega$ und $(8n-1)\omega$. Den gesamten Zwischenraum teile ich in $4n$ gleiche Teile, sodass der erste von $-\omega$ bis $\omega$, der zweite von $\omega$ bis $3\omega$, der dritte von $3\omega$ bis $5\omega$ usw. reicht. Zunächst sind auch die Werte der Ableitungen $\frac{\mathrm{d}T}{\mathrm{d}\rho}$, $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ zu betrachten, für die gilt
\[
\begin{array}{rl}
\frac{\mathrm{d}T}{\mathrm{d}\rho}
&=-nr^n\sin n\rho-(n-1)ar^{n-1}\sin\bigl((n-1)\rho+\alpha\bigr)\\
&\qquad -(n-2)br^{n-2}\sin\bigl((n-2)\rho+\beta)\bigr)\\
&\qquad -(n-3)cr^{n-3}\sin\bigl((n-3)\rho+\gamma\bigr)-\mathrm{usw.}\\
\frac{\mathrm{d}U}{\mathrm{d}\rho}
&=nr^n\cos n\rho+(n-1)ar^{n-1}\cos\bigl((n-1)\rho+\alpha\bigr)\\
&\qquad +(n-2)br^{n-2}\cos\bigl((n-2)\rho+\beta)\bigr)\\
&\qquad +(n-3)cr^{n-3}\cos\bigl((n-3)\rho+\gamma\bigr)+\mathrm{usw.}
\end{array}
\]
Daraus erkennt man leicht durch ähnliche Schlüsse wie im vorhergehenden Artikel und unter Verwendung des Satzes am Ende von Artikel 2, dass $\frac{\mathrm{d}T}{\mathrm{d}\rho}$ stets das entgegengesetzte Vorzeichen von $\sin n\rho$ hat, sobald der Betrag dieses Sinus nicht kleiner als $\surd\frac{1}{2}$ ist, während $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ stets dasselbe Vorzeichen wie $\cos n\rho$ hat, sobald der Betrag dieses Kosinus nicht kleiner als $\surd\frac{1}{2}$ ist. Daraus ergeben sich die folgenden Schlüsse.

\Needspace{14\baselineskip}Im ersten Intervall, also von $\rho=-\omega$ bis $\rho=+\omega$, ist $T$ stets positiv. Dagegen ist $U$ beim Anfangswert negativ und beim Endwert positiv, also dazwischen sicher einmal $=0$, und zwar \emph{nur} einmal, weil $\frac{\mathrm{d}U}{\mathrm{d}\rho}$ im gesamten Intervall positiv ist.

Im zweiten Intervall ist $U$ stets positiv, $T$ zu Beginn positiv und am Ende negativ, dazwischen einmal $T=0$, und zwar nur einmal, weil $\frac{\mathrm{d}T}{\mathrm{d}\rho}$ im gesamten Intervall negativ ist.

Im dritten Intervall ist $T$ stets negativ, während $U$ einen Vorzeichenwechsel durchläuft, sodass \emph{einmal} $U=0$ gilt.

Im vierten Intervall ist $U$ stets negativ und $T$ \emph{einmal} $=0$.

In den folgenden Intervallen wiederholen sich diese Verhältnisse in derselben Reihenfolge, sodass das fünfte dem ersten, das sechste dem zweiten usw. entspricht.

\FifthArticle{5}
Aus der im vorhergehenden Artikel erörterten Reihenfolge der positiven und negativen Werte von $T$ und $U$, die bei jedem über $R$ hinausgehenden\SourceLeaf{086} Wert von $r$ gilt\HistoricalNote{14}, lässt sich nun folgern, dass innerhalb des Gebiets der kleineren Werte von $r$ gewisse Kreuzungen in diesen Anordnungen vorhanden sein müssen, die das Wesen unseres zu beweisenden Satzes enthalten. Ich werde die Beweisführung in einer der Geometrie der Lage entnommenen Form darstellen, weil sie dadurch die größte Anschaulichkeit und Einfachheit gewinnt. Im Grunde gehört aber der eigentliche Inhalt der ganzen Argumentation einem höheren, vom Räumlichen unabhängigen Gebiet der allgemeinen abstrakten Größenlehre an, dessen Gegenstand die durch Stetigkeit zusammenhängenden Größenkombinationen sind. Dieses Gebiet ist bisher noch wenig ausgebaut, und man kann sich darin auch nicht ohne eine von räumlichen Bildern entlehnte Sprache bewegen.

\FifthArticle{6}
Das ganze Gebiet der komplexen Größen wird durch eine unbegrenzte Ebene dargestellt, in der jeder Punkt mit den Koordinaten $t,u$ bezüglich zweier senkrecht aufeinander stehender Achsen als der komplexen Größe $x=t+iu$ entsprechend betrachtet wird. Bringt man diese komplexe Größe in die Form $x=r(\cos\rho+i\sin\rho)$, so bedeuten $r,\rho$ die Polarkoordinaten des entsprechenden Punktes. Die Gesamtheit aller komplexen Größen, für die $r$ denselben bestimmten Wert hat, wird demnach durch einen Kreis dargestellt, dessen Radius dieser Wert und dessen Mittelpunkt der Koordinatenursprung ist. Denjenigen dieser Kreise, für den $r$ um eine beliebig gewählte Differenz größer als $R$ ist, will ich mit $K$ bezeichnen, und mit $(1),\,(2),\,(3)\,.\,.\,.\,.\,(2n)$ diejenigen Punkte darauf, die den jeweils zwischen $\omega$ und $3\omega$, zwischen $5\omega$ und $7\omega$, zwischen $9\omega$ und $11\omega$ usw. bis zwischen $(8n-3)\omega$ und $(8n-1)\omega$ liegenden Werten von $\rho$ entsprechen, für die nach Artikel 4 $T=0$ wird. Man beachte dabei, dass für die Punkte $(1),\,(3),\,(5)$ usw. $U$ positiv, für die Punkte $(2),\,(4),\,(6)$ usw. hingegen negativ sein wird.
\SourceLeaf{087}
\Needspace{14\baselineskip}\FifthArticle{7}
Die Gesamtheit derjenigen Punkte in unserer Ebene, für die $T$ positiv ist, bildet zusammenhängende Flächenteile. Das wird schon deutlich, wenn man bedenkt, dass bei einem stetigen Übergang von einem Punkt zu einem anderen $T$ sich stetig ändert. Ebenso bilden sämtliche Punkte, für die $T$ negativ wird, zusammenhängende Flächenteile. Zwischen den Flächenteilen der ersten und denen der zweiten Art liegen Punkte, in denen $T=0$ wird. Nach der Natur der Funktion $T$ können diese Punkte nicht ebenfalls Flächenstücke, sondern nur Linien bilden, die auf der einen Seite die einen, auf der anderen die anderen Flächenteile begrenzen.

Der außerhalb von $K$ liegende Raum enthält $n$ Flächen der ersten Art, die mit ebenso vielen der zweiten Art abwechseln und von denen jede sich von einem Stück der Kreislinie $K$ aus zusammenhängend ins Unendliche erstreckt. Zugleich ist aber klar, dass jedes dieser Flächenstücke sich über die Kreislinie hinaus in den inneren Raum fortsetzt und dass für die weitere Gestalt folgende Fälle eintreten können.

1) Das betreffende, an einem Teil von $K$ beginnende Flächenstück endet für sich innerhalb der Kreisfläche. Seine äußere Begrenzung besteht dann nur aus zwei zusammenhängenden Stücken, von denen eines ein Bestandteil von $K$ ist und das andere innerhalb des Kreises liegt. In der beigefügten Figur, die sich auf eine Gleichung fünften Grades bezieht und in der die Vorzeichen von $T$ in die verschiedenen Flächenteile eingetragen sind, gehören drei der Flächen mit positivem $T$ zu diesem Fall. Die eine hat die Grenzlinien $10.1$ und $1.11.10$, die zweite $4.5$ und $5.12.4$, die dritte $6.7$ und $7.13.6$. Zwei ähnliche Flächenteile mit negativem $T$ sind vorhanden.

2) Das Flächenstück durchquert die Kreisfläche einfach so, dass es mit einem an einer anderen Stelle eintretenden eine zusammenhängende Fläche bildet. Die gesamte äußere Begrenzungslinie besteht dann aus vier Stücken, von denen zwei zur Kreislinie $K$ und die beiden anderen zum inneren Raum gehören. In unserer Figur tritt dieser Fall bei dem durch $2.3;$ $3.0.8;\ 8.9;\ 9.11.2$ begrenzten Flächenstück auf.

3) Das Flächenstück verzweigt sich im inneren Kreisraum einmal oder mehrmals so, dass es mit noch zwei oder mehr an anderen Stellen eintretenden eine zusammenhängende Fläche bildet. Deren gesamte äußere \SourceLeaf{088}Begrenzung besteht dann aus sechs, acht oder mehr Stücken in gerader Anzahl, die abwechselnd zur Kreislinie und zum inneren Raum gehören. In unserer Figur tritt dies bei einem Flächenteil ein, dessen Begrenzung durch die sechs Stücke $3.4;\ 4.12.5;\ 5.6;\ 6.13.7;\ 7.8;\ 8.0.3$ gebildet wird, in dem aber $T$ negativ ist.

\Needspace{19\baselineskip}\FifthArticle{8}

Bei einer vollständigen Aufzählung aller denkbaren Gestalten der in den inneren Kreisraum eintretenden Flächenteile müssten den angegebenen Fällen noch weitere Abwandlungen hinzugefügt werden. Wenn sich beispielsweise ein solcher Flächenteil in zwei Äste teilt, die sich im inneren Raum wieder vereinigen, könnte dieser Fall dem ersten oder zweiten Fall des vorhergehenden Artikels zugerechnet werden, je nachdem, ob die Fläche nach der Vereinigung im Inneren endet oder sich (ohne neue Teilung) bis zu einer anderen Stelle der Kreislinie fortsetzt. Die Gestalt der Fläche wäre dann nur durch den Einschluss einer nicht zu ihr gehörenden Insel verändert. Übrigens wäre es nicht schwer, streng zu beweisen, dass bei der besonderen Beschaffenheit der Funktion $T$ solche Abwandlungen \emph{überhaupt nicht möglich} sind. Für unseren Zweck ist das jedoch unnötig, da es nur auf die Folge der Stücke der \emph{äußeren} Begrenzung jedes der betreffenden Flächenteile ankommt (also derjenigen, in denen $T$ positiv ist).

Wir haben nämlich schon darauf hingewiesen, dass die Anzahl dieser Stücke immer gerade ist (zwei im ersten Fall des vorhergehenden Artikels, vier im zweiten, sechs oder mehr im dritten), wobei abwechselnd eines zur Kreislinie $K$ und eines zum inneren Raum gehört. Ferner ist klar: Wird jene äußere Begrenzungslinie stets in derselben Richtung durchlaufen, wofür hier diejenige gewählt werden soll, in der die Nummern der Punkte von $K$ zunehmen (also beispielsweise in unserer Figur so, dass die Fläche immer rechts von der Begrenzungslinie liegt), dann sind Anfangs- und Endpunkt eines zur Kreislinie gehörenden Stücks jeweils mit einer geraden und der um eins größeren ungeraden Zahl bezeichnet. Somit sind Anfangs- und Endpunkt jedes den inneren Raum durchlaufenden Stücks immer jeweils mit einer ungeraden und einer geraden Zahl bezeichnet.

Es steht also fest, dass von den $n$ Linien, die an einem mit einer ungeraden Zahl\SourceLeaf{089} bezeichneten Punkt von $K$ in den inneren Raum eintreten und in denen überall $T=0$ ist, jede diesen Raum auf eine ganz bestimmte Art\HistoricalNote{15} zusammenhängend durchläuft, bis sie an einer anderen, mit einer geraden Zahl bezeichneten Stelle wieder austritt. Da nun, wie schon oben (am Ende von Artikel 6) bemerkt, der Wert von $U$ an ihrem Anfangspunkt positiv und am Endpunkt negativ ist, muss wegen der Stetigkeit der Wertänderung notwendig an einem Zwischenpunkt $U=0$ werden. Dieser Punkt stellt dann eine Wurzel der Gleichung $X=0$ dar. Da die Anzahl solcher Linien $=n$ ist, ergeben sich auf diese Weise immer $n$ Wurzeln jener Gleichung.

\Needspace{18\baselineskip}\FifthArticle{9}

Wenn die genannten Linien den Kreisraum durchlaufen, ohne einander zu treffen, sind die so erhaltenen $n$ Wurzeln offenbar notwendig verschieden. Ein solches freies Durchlaufen findet sich in unserer Figur bei den Linien von $3$ nach $8$, von $5$ nach $4$ und von $7$ nach $6$; dazu gehören die durch die Punkte $0,\ 12,\ 13$ dargestellten Wurzeln. Haben hingegen zwei oder mehr solcher Linien einen Punkt gemeinsam, so ist dadurch zwar noch nicht notwendig, aber doch möglich, dass dieser Punkt zugleich derjenige ist, an dem $U=0$ wird. Dann fallen zwei oder mehr Wurzeln in eine zusammen, oder sie sind, wie man gewöhnlich sagt, einander gleich. In unserer Figur treffen die Linien $1.10$ und $9.2$ am Punkt $11$ zusammen, und dort wird zugleich $U=0$. Die Gleichung hat also außer den schon genannten drei verschiedenen noch zwei gleiche Wurzeln.

\FifthArticle{10}

Es bleibt nur noch nachzuweisen: Liegt der eine Wurzel $=p$\SourceLeaf{090} darstellende Punkt $P$ zugleich auf zwei oder mehr Linien $T=0$, so ist das Quadrat von $x-p$ oder die der Anzahl jener zusammentreffenden Linien entsprechende höhere Potenz als Faktor in $X$ enthalten. Der Beweis dafür beruht auf den folgenden Sätzen.

Man führe anstelle der unbestimmten Größe $x$ eine andere $z$ ein, indem man $x=z+p$ setzt. Durch diese Substitution gehe $X$ in $Z$ über. Dann ist $Z$ eine Funktion von $z$ vom gleichen Grad wie $X$ in $x$, deren konstantes Glied aber fehlt. Ordnet man sie nach aufsteigenden Potenzen von $z$, so sei das niedrigste nicht verschwindende Glied
\[
=Kz^m\quad\mbox{und}\quad Z=Kz^m(1+\zeta)
\]
wobei $\zeta$ die Form $Lz+L^{\prime}zz+L^{\prime\prime}z^3+\mbox{usw.}+\frac{1}{K}z^{n-m}$ hat. Schließlich setze man
\[
z=s(\cos\psi+i\sin\psi)
\]

Der reelle und der imaginäre Bestandteil von $z$ drücken als rechtwinklige Koordinaten die Lage jedes unbestimmten Punktes der Ebene aus, und die Größen $s$, $\psi$ als Polarkoordinaten, jeweils bezüglich des Punktes $P$. Das entspricht genau der Weise, in der die Bestandteile von $x$ und die Größen $r$, $\varphi$ die Lage bezüglich des ursprünglichen Koordinatenursprungs bezeichnen. Verbindet man einen bestimmten Wert von $s$ mit allen Werten von $\psi$ über einen Bereich von $360^{0}$, so werden dadurch die Punkte einer Kreislinie dargestellt, deren Mittelpunkt $P$ und deren Radius $=s$ ist.

Setzt man nun $K=k(\cos\kappa+i\sin\kappa)$ und folglich
\[
Kz^m=ks^m(\cos(m\psi+\kappa)+i\sin(m\psi+\kappa))
\]
so darf für ein unendlich kleines $s$ die Größe $\zeta$, die mindestens von derselben Ordnung wie $s$ ist, gegenüber $1$ vernachlässigt und somit
\[
T=ks^m\cos(m\psi+\kappa)
\]
gesetzt werden. Daraus folgt, dass, während $\psi$ um $360^{0}$ wächst, das Vorzeichen von $T$ auf $m$ Stücken des Kreisumfangs positiv und auf ebenso vielen mit ihnen abwechselnden negativ ist, oder dass $T$ an $2m$ Punkten $=0$ wird, nämlich für $\psi=\frac{1}{m}(\kappa-90^{0})$, $\frac{1}{m}(\kappa+90^{0})$, $\frac{1}{m}(\kappa+270^{0})$ usw. Von $P$\SourceLeaf{091} gehen demnach insgesamt $2m$ Linien aus, in denen $T=0$ ist. Verbindet man sie aber paarweise so, dass jede, bei der mit wachsendem $\psi$ das Vorzeichen von $-$ in $+$ übergeht, zusammen mit der nächstfolgenden, bei der der entgegengesetzte Übergang stattfindet, als Begrenzungslinie eines Flächenteils mit positivem $T$ betrachtet wird, so treffen in $P$ insgesamt $m$ solche Begrenzungslinien zusammen.

Andererseits ist klar: So wie $Z$ identisch durch $z^m$ und durch keine höhere Potenz von $z$ teilbar ist, enthält $X$ den Faktor $(x-p)^m$, aber keine höhere Potenz von $x-p$. Wenn also $p$ irgendeine Wurzel der Gleichung $X=0$ bezeichnet, ist der Exponent der höchsten Potenz von $x-p$, durch die $X$ teilbar ist, immer gleich der Anzahl der \emph{in} $P$ zusammentreffenden Begrenzungslinien für Flächen mit positivem $T$, oder, was dasselbe ist, der Anzahl solcher \emph{an} $P$ zusammentreffender Flächen.

Übrigens lässt sich der Beweisführung leicht eine Form geben, die von der Einbeziehung unendlich kleiner Größen völlig unabhängig und der Schlussreihe in den Artikeln 3 und 4 ganz ähnlich ist. Es lässt sich nämlich ein Wert von $s$ nachweisen, für den ebenso wie für jeden kleineren der gesamte Zyklus aller Werte von $\psi$ dieselbe abwechselnde Folge von $m$ Stücken mit positivem $T$ und ebenso vielen mit negativem Wert bietet. Diese Eigenschaft hat die positive Wurzel der Gleichung
\[
0=m\surd\frac{1}{2}-(m+1)ls-(m+2)l^{\prime}ss-(m+3)l^{\prime\prime}s^3-\mbox{usw.}
\]
wobei $l$, $l^{\prime}$, $l^{\prime\prime}$ usw. die positiven Quadratwurzeln aus den Normen der komplexen Größen $L$, $L^{\prime}$, $L^{\prime\prime}$ usw. bedeuten, oder wobei
\[
\begin{array}{rl}
L&=l\,(\cos\lambda+i\sin\lambda)\\
L^{\prime}&=l^{\prime}(\cos\lambda^{\prime}+i\sin\lambda^{\prime})\\
L^{\prime\prime}&=l^{\prime\prime}(\cos\lambda^{\prime\prime}+i\sin\lambda^{\prime\prime})\ \mbox{usw.}
\end{array}
\]
gesetzt ist. Ich glaube jedoch, die sehr leichte Entwicklung dieses Satzes hier übergehen zu können.

Schließlich sei noch bemerkt, dass bei der Beweisführung in der Abhandlung von 1799 die Betrachtung \emph{zweier} Systeme von Linien erforderlich war: Das eine enthielt die Linien, in denen $T=0$, das andere diejenigen, in denen $U=0$ ist. In unserem jetzigen Verfahren hat dagegen die Betrachtung eines Systems\SourceLeaf{092} ausgereicht. Ich habe dafür das System der Begrenzungslinien der Flächenteile mit positivem $T$ gewählt; ebenso gut hätte aber die Betrachtung der Begrenzungslinien der Flächen mit positivem (oder negativem) $U$ demselben Zweck dienen können.

\begin{center}\rule{0.16\linewidth}{0.4pt}\end{center}
\Needspace{8\baselineskip}
\begin{center}ZWEITE ABTEILUNG.\end{center}

\FifthArticle{11}
Zur numerischen Bestimmung der Wurzeln algebraischer Gleichungen, die nur aus drei Gliedern bestehen, lassen sich verschiedene Methoden anwenden. Sie können hier eine Eleganz und Bequemlichkeit erreichen, hinter denen die mühsamen Operationen weit zurückbleiben, die bei Gleichungen weniger einfacher Gestalt unvermeidlich sind. Solche Methoden verdienen daher wohl eine eigene Darstellung, zumal Gleichungen dieser Form häufig genug vorkommen.

Dies gilt zunächst für die Entwicklung der Wurzeln in unendliche Reihen. Tatsächlich lässt sich \textit{jede} Wurzel einer Gleichung mit drei Gliedern, gleichgültig ob reell oder imaginär, durch eine konvergente Reihe mit einfachem Bildungsgesetz ausdrücken. Ich werde jedoch \textit{diese} Lösungsart aus mehreren Gründen von meiner gegenwärtigen Betrachtung ganz ausschließen. Hier bemerke ich nur, dass die Konvergenzgeschwindigkeit vom Verhältnis der Koeffizienten zueinander abhängt: Sie ist umso langsamer, je näher dieses Verhältnis demjenigen kommt, bei dem die Gleichung zwei gleiche Wurzeln hat, und in diesem Grenzfall selbst ist sie langsamer als bei jeder fallenden geometrischen Folge. So bemerkenswert diese Reihen in allgemeiner theoretischer Hinsicht auch sind, wird man in der Praxis doch immer den \textit{indirekten} Methoden den Vorzug geben, die in den folgenden Artikeln entwickelt werden sollen, abgesehen von dem Fall, dass die Reihen sehr schnell konvergieren.

\FifthArticle{12}
Um die \textit{reellen} Wurzeln zu finden, benutze ich meine erstmals 1810 gedruckte Hilfstafel für Logarithmen von Summen und Differenzen oder, wenn eine größere Genauigkeit verlangt wird, als fünfstellige Logarithmen bieten\SourceLeaf{093} können, die ähnliche, aber erweiterte Tafel von \textsc{Matthiessen}. Einige besondere Anwendungen dieses Verfahrens habe ich schon früher veröffentlicht: zur Lösung quadratischer Gleichungen bei der 1840 erschienenen zwanzigsten Ausgabe von \textsc{Vega}s logarithmischem Handbuch und zur Lösung der kubischen Gleichung, die bei parabolischer Bewegung zur Bestimmung der wahren Anomalie dient, in Nr. 474 der Astronomischen Nachrichten. Dort wurde auch schon auf die allgemeine Anwendbarkeit des Verfahrens auf alle algebraischen Gleichungen mit drei Gliedern hingewiesen. Obwohl die Ausführung dieses ganz elementaren Gegenstands keine Schwierigkeiten bereitet, wird man bei der recht großen Vielfalt der Fälle doch gern einige Seiten für ihre übersichtliche Einteilung und die Zusammenstellung gebrauchsfertiger Vorschriften eingeräumt sehen.

Anstelle jener logarithmischen Hilfstafeln kann man auch die gewöhnlichen logarithmisch-trigonometrischen Tafeln verwenden. Die ersteren sind jedoch im Allgemeinen für den vorliegenden Zweck bequemer und bieten eine doppelt so große Genauigkeit wie die letzteren. Ich würde daher den Gebrauch trigonometrischer Tafeln für diese Aufgabe auf den seltenen Fall beschränken, dass man auch die mit siebenstelligen Logarithmen erreichbare Genauigkeit noch übertreffen möchte und dafür die bekannten zehnstelligen Logarithmen in \textsc{Vlacq}s oder \textsc{Vega}s Thesaurus verwenden kann. Übrigens sind beim Gebrauch der Hilfslogarithmen doppelt so viele Fälle zu unterscheiden wie beim Gebrauch der trigonometrischen Logarithmen. Als Nachteil darf dies jedoch nicht gelten: Liegt einmal die vollständige allgemeine Einteilung vor, lässt sich jeder einzelne Fall leicht seiner Klasse zuordnen, und die eigentliche indirekte Aufgabe lässt sich umso leichter ausführen, wenn die ganze Klasse nur den halben Umfang hat. Gerade deshalb lässt sich aber die allgemeine Einteilung für die Lösung mit trigonometrischen Logarithmen kürzer und bequemer darstellen. Ich werde sie daher vorausschicken, da sich die Einteilung für die andere Lösungsform dann von selbst daraus ergibt.

\FifthArticle{13}
Die Methode wird unmittelbar nur zur Bestimmung der \textit{positiven} Wurzeln einer gegebenen Gleichung angewandt. Die negativen Wurzeln\SourceLeaf{094} erhält man, indem man dasselbe Verfahren auf die Gleichung anwendet, die aus jener durch Einführung der zur ursprünglichen Unbekannten entgegengesetzten Größe entsteht.

Ich setze die Gleichung in die Form
\[
x^{m+n}\pm e x^m\pm f=0
\]
wobei $m$, $n$, $e$, $f$ gegebene \textit{positive} Größen bedeuten. Diese Form umfasst je nach der Kombination der Vorzeichen eigentlich vier verschiedene Fälle. Der erste, bei dem beide Male die oberen Vorzeichen gewählt werden, fällt jedoch weg, da die Gleichung
\[
x^{m+n}+e x^m+f=0
\]
offenbar keine positive Wurzel haben kann. Übrigens darf man voraussetzen, dass $m$ und $n$ (worunter ganze Zahlen verstanden werden, obwohl die Anwendbarkeit der Methode an sich davon unabhängig ist) keinen gemeinsamen Teiler haben, da sich jeder andere Fall leicht auf diesen zurückführen lässt. Schließlich schreibe ich zur Abkürzung
\[
\frac{f^n}{e^{m+n}}=\lambda
\]

\Needspace{6\baselineskip}\begin{center}\textit{Erste Form.}\end{center}
\[
x^{m+n}+e x^m-f=0
\]
Man führe einen Winkel $\theta$ ein, der immer im ersten Quadranten zu nehmen ist, sodass
\[
\frac{x^{m+n}}{f}=\sin\theta^2,\quad
\frac{e x^m}{f}=\cos\theta^2
\]
und somit (I)
\[
x^{m+n}=f\sin\theta^2,\quad
x^m=\frac{f\cos\theta^2}{e},\quad
x^n=e\mathrm{tang}\theta^2
\]
gilt. Durch Elimination von $x$ ergibt sich die Gleichung
\[
\lambda=\frac{\sin\theta^{2m}}{\cos\theta^{2m+2n}}
\]
aus der $\theta$ bestimmt werden muss. Man erkennt leicht, dass die rechte Seite dieser Gleichung, als Funktion einer unbestimmten Größe $\theta$ betrachtet, von $0$\SourceLeaf{095} bis $\infty$ wächst, während $\theta$ alle Werte von $0$ bis $90^{0}$ durchläuft. Daher gibt es einen und nur einen Wert von $\theta$, der jener Gleichung genügt. Ist er gefunden, erhält man $x$ aus einer der Formeln I. Man beachte, dass $\theta=45^{0}$ für $\lambda=2^n$ wird und daher $\theta$ im ersten Oktanten zu suchen ist, wenn $\lambda$ kleiner, und im zweiten, wenn $\lambda$ größer als $2^n$ ist.

\Needspace{6\baselineskip}\begin{center}\textit{Zweite Form.}\end{center}
\[
x^{m+n}-ex^m-f=0
\]
Hier setzt man
\[
fx^{-m-n}=\sin\theta^2,\quad ex^{-n}=\cos\theta^2
\]
oder (I)
\[
x^{m+n}=\frac{f}{\sin\theta^2},\quad
x^n=\frac{e}{\cos\theta^2},\quad
x^m=\frac{f\mathrm{cotang}\theta^2}{e}
\]
Demnach ist $\theta$ aus der Gleichung
\[
\lambda=\frac{\sin\theta^{2n}}{\cos\theta^{2m+2n}}
\]
zu bestimmen, was auf eine und nur eine Weise geschehen kann. Der Wert von $x$ ergibt sich dann aus einer der Gleichungen I. $\theta$ liegt im ersten oder zweiten Oktanten, je nachdem, ob $\lambda$ kleiner oder größer als $2^m$ ist.

\Needspace{6\baselineskip}\begin{center}\textit{Dritte Form.}\end{center}
\[
x^{m+n}-ex^m+f=0
\]
Hier setzt man
\[
\frac{x^n}{e}=\sin\theta^2,\quad
\frac{fx^{-m}}{e}=\cos\theta^2
\]
oder (I)
\[
x^{m+n}=f\mathrm{tang}\theta^2,\quad
x^m=\frac{f}{e\cos\theta^2},\quad
x^n=e\sin\theta^2
\]
Eine dieser Formeln dient zur Bestimmung von $x$, sobald der Wert von $\theta$ gefunden ist. Dieser ergibt sich durch Lösung der Gleichung
\[
\lambda=\cos\theta^{2n}\sin\theta^{2m}
\]
Da die rechte Seite dieser Gleichung, als Funktion einer unbestimmten Größe $\theta$ betrachtet, sowohl für $\theta=0$ als auch für $\theta=90^{0}$ verschwindet, muss dazwischen ein größter Wert liegen. Da das Differential des\SourceLeaf{096} Logarithmus dieser Funktion $=(2m\mathrm{cotg}\theta-2n\mathrm{tang}\theta)\,\mathrm{d}\theta$ ist, tritt der größte Wert für $\theta=\theta^*$ ein, wenn man $\surd\frac{m}{n}=\mathrm{tang}\theta^*$ setzt. Die Funktion nimmt demnach von $0$ bis zu ihrem größten Wert, der offenbar
\[
=\frac{m^m n^n}{(m+n)^{m+n}}
\]
ist, zu und von dort bis $0$ ab, während $\theta$ von $0$ bis $\theta^*$ und von dort bis $90^{0}$ zunimmt. Der Maximalwert ist daher stets größer als der Wert für $\theta=45^{0}$, also größer als $\frac{1}{2^{m+n}}$, außer wenn $m=n$ und somit $\frac{1}{2^{m+n}}$ selbst der Maximalwert ist.

Daraus folgt, dass, je nachdem, ob $\lambda$ größer als
\[
\frac{m^m n^n}{(m+n)^{m+n}}
\]
oder kleiner ist, die Gleichung $\lambda=\cos\theta^{2n}\sin\theta^{2m}$ gar nicht oder durch zwei verschiedene Werte von $\theta$ erfüllt werden kann. Im ersten Fall hat die Gleichung $x^{m+n}-ex^m+f=0$ keine (positive) Wurzel, im anderen zwei. Im besonderen Fall, dass
\[
\lambda=\frac{m^m n^n}{(m+n)^{m+n}}
\]
gilt, fallen beide Lösungen zusammen, und die Gleichung hat zwei gleiche Wurzeln. Dafür kann man nach Belieben eine der drei Formeln verwenden:
\[
x^{m+n}=\frac{fm}{n},\quad
x^m=\frac{f(m+n)}{en},\quad
x^n=\frac{em}{m+n}
\]

Was die Oktanten betrifft, in die die Werte von $\theta$ fallen, wenn tatsächlich zwei Lösungen vorhanden sind, so erkennt man leicht: Ist $\lambda$ größer als $\frac{1}{2^{m+n}}$, so liegen beide Werte von $\theta$ mit $\theta^*$ im selben Oktanten, und zwar im ersten oder zweiten, je nachdem, ob $m$ kleiner oder größer als $n$ ist. Ist dagegen $\lambda$ kleiner als $\frac{1}{2^{m+n}}$, so ist ein Wert von $\theta$ im ersten, der andere im zweiten Oktanten zu suchen. Im besonderen Fall, dass $\lambda=\frac{1}{2^{m+n}}$, ist $45^{0}$ selbst ein Wert von $\theta$, und der andere liegt im selben Oktanten wie $\theta^*$.

Noch sei die aus dieser Untersuchung aller drei Formen leicht folgende Konsequenz bemerkt, dass unsere Gleichung (sofern wir annehmen, dass $m$ und $n$ keinen gemeinsamen Teiler haben) nicht mehr als drei reelle Wurzeln haben kann, was auch aus anderen Gründen bekannt ist.
\SourceLeaf{097}

\FifthArticle{14}
Die vorstehenden Vorschriften lassen sich nun leicht in diejenigen umschmelzen, die der Anwendung der Hilfslogarithmen entsprechen, da sich diese $A=\log a$.
$B=\log b$, $C=\log c$, als die Logarithmen der Quadrate der Tangenten, Kosekanten und Sekanten der von $45^{0}$ bis $90^{0}$ zunehmenden Winkel auffassen lassen oder, was dasselbe ist, als die Logarithmen der Quadrate der Kotangenten,
Sekanten und Kosekanten der von $45^{0}$ bis $0$ abnehmenden Winkel. Also gilt
\[
a=\mathrm{tang}\theta^2,\quad \frac{1}{b}=\sin\theta^2,\quad
\frac{1}{c}=\cos\theta^2
\]
für die Werte von $\theta$ im zweiten Oktanten oder
\[
\frac{1}{a}=\mathrm{tang}\theta^2,\quad
\frac{1}{c}=\sin\theta^2,\quad
\frac{1}{b}=\cos\theta^2
\]
für die Werte von $\theta$ im ersten Oktanten.

Die vollständigen Vorschriften vereinige ich im folgenden Schema, in dem wie oben
\[
\lambda=\frac{f^n}{e^{m+n}}
\]
gesetzt ist.

\Needspace{6\baselineskip}\begin{center}\textit{Erste Form.}\end{center}
\[
x^{m+n}+ex^m-f=0
\]
\textit{Erster Fall.} $\lambda>2^n$
\[
\lambda=a^{m+n}b^n=a^m c^n=\frac{c^{m+n}}{b^m}
\]
\[
x^{m+n}=\frac{f}{b},\quad x^m=\frac{f}{ec},\quad x^n=ea
\]
\textit{Zweiter Fall.} $\lambda<2^n$
\[
\lambda=\frac{b^n}{a^m}=\frac{c^n}{a^{m+n}}=\frac{b^{m+n}}{c^m}
\]
\[
x^{m+n}=\frac{f}{c},\quad x^m=\frac{f}{eb},\quad x^n=\frac{e}{a}
\]

\Needspace{6\baselineskip}\begin{center}\textit{Zweite Form.}\end{center}
\[
x^{m+n}-ex^m-f=0
\]
\textit{Erster Fall.} $\lambda>2^m$
\SourceLeaf{098}
\[
\lambda=a^{m+n}b^m=a^nc^m=\frac{c^{m+n}}{b^n}
\]
\[
x^{m+n}=fb,\quad x^m=\frac{f}{ea},\quad x^n=ec
\]
\textit{Zweiter Fall.}\quad $\lambda<2^m$
\[
\lambda=\frac{b^m}{a^n}=\frac{c^m}{a^{m+n}}=\frac{b^{m+n}}{c^n}
\]
\[
x^{m+n}=fc,\quad x^m=\frac{fa}{e},\quad x^n=eb
\]
\Needspace{6\baselineskip}\begin{center}\textit{Dritte Form.}\end{center}
\[
x^{m+n}-ex^m+f=0
\]
\textit{Erster Fall.}\quad $\frac{1}{\lambda}<\frac{(m+n)^{m+n}}{m^mn^n}$

Gar keine Lösung.

\textit{Zweiter Fall.}\quad $\frac{1}{\lambda}=\frac{(m+n)^{m+n}}{m^mn^n}$

Zwei gleiche Wurzeln, zu deren Bestimmung eine der Gleichungen
\[
x^{m+n}=\frac{fm}{n},\quad x^m=\frac{f(m+n)}{en},\quad x^n=\frac{em}{m+n}
\]
dient.

\textit{Dritter Fall.}\quad $\frac{1}{\lambda}$ größer als $\frac{(m+n)^{m+n}}{m^mn^n}$, aber nicht größer als $2^{m+n}$, und zugleich
$m$ größer als $n$.

Zwei Wurzeln, für die
\[
\frac{1}{\lambda}=a^nb^{m+n}=\frac{c^{m+n}}{a^m}=b^mc^n
\]
\[
x^{m+n}=fa,\quad x^m=\frac{fc}{e},\quad x^n=\frac{e}{b}
\]
\textit{Vierter Fall.}\quad Für $\frac{1}{\lambda}$ dieselben Grenzen wie im dritten Fall, aber $m$ kleiner
als $n$.

Zwei Wurzeln, für die
\[
\frac{1}{\lambda}=a^mb^{m+n}=\frac{c^{m+n}}{a^n}=b^nc^m
\]
\[
x^{m+n}=\frac{f}{a},\quad x^m=\frac{fb}{e},\quad x^n=\frac{e}{c}
\]
\textit{Fünfter Fall.}\quad $\frac{1}{\lambda}$ größer als $2^{m+n}$.

Zwei Wurzeln, von denen die eine durch die Formeln des dritten Falles und
die andere durch die des vierten bestimmt wird.
\SourceLeaf{099}
Es sei noch bemerkt, dass im dritten Fall der Wert von $a$, der der einen Wurzel entspricht, kleiner als $\frac{m}{n}$ und der zur anderen Wurzel gehörende größer als $\frac{m}{n}$ ist; im vierten Fall verhalten sich die beiden Werte von
$a$ in ähnlicher Weise zu $\frac{n}{m}$.

\FifthArticle{15}
Über die Anwendung dieser Vorschriften ist noch Folgendes hinzuzufügen.

Zur Bestimmung jeder Wurzel sind zwei Operationen auszuführen: Zuerst ist aus $\lambda$ der zugehörige Wert von $a$ (und damit zugleich der von $b$ oder $c$) abzuleiten; dann ist daraus der Wert von $x$ zu berechnen. Für jede dieser beiden Operationen kann man zwischen drei Formeln wählen; ich bevorzuge in den meisten Fällen die zuerst angegebenen. Bei allen diesen Rechnungen hat man es gar nicht mit den Größen $\lambda$, $a$, $b$, $c$ selbst zu tun, sondern nur mit ihren Logarithmen. Die erste Operation ist indirekt und beruht daher in der Regel auf mehreren schrittweise fortschreitenden Näherungen. Dabei wird es bequem sein, anfangs Tafeln mit einer geringeren Ziffernzahl zu verwenden. \textsc{Matthiessen}s Tafel hat bekanntlich sieben Dezimalstellen, meine fünf; \textsc{Encke} und \textsc{Ursin} haben sie mit vier Ziffern abdrucken lassen. Wenn man zu Beginn der Arbeit noch gar keine Kenntnis einer ersten groben Näherung mitbringt, wird man es vielleicht vorteilhaft finden, einen noch kürzeren Auszug aus den Tafeln mit nur drei Ziffern auf einem eigenen kleinen Blatt vor sich zu haben, etwa so:
\[
\begin{array}[t]{c|c|}
A&B\\\hline
0&0{,}301\\
0{,}1&0{,}254\\
0{,}2&0{,}212\\
0{,}3&0{,}176\\
0{,}4&0{,}146\\
0{,}5&0{,}119\\
0{,}6&0{,}097\\
0{,}7&0{,}079\\
0{,}8&0{,}064\\
0{,}9&0{,}051\\
1{,}0&0{,}041
\end{array}
\begin{array}[t]{c|c|}
A&B\\\hline
1{,}0&0{,}041\\
1{,}1&0{,}033\\
1{,}2&0{,}027\\
1{,}3&0{,}021\\
1{,}4&0{,}017\\
1{,}5&0{,}014\\
1{,}6&0{,}011\\
1{,}7&0{,}009\\
1{,}8&0{,}007\\
1{,}9&0{,}005\\
2{,}0&0{,}004
\end{array}
\begin{array}[t]{c|c}
A&B\\\hline
2{,}0&0{,}004\\
2{,}1&0{,}003\\
2{,}2&0{,}003\\
2{,}3&0{,}002\\
2{,}4&0{,}002\\
2{,}5&0{,}001\\
2{,}9&0{,}001\\
3{,}0&0{,}000
\end{array}
\]
\SourceLeaf{100}

\FifthArticle{16}
Als Beispiel diene die Gleichung
\[
x^7+28x^4-480=0
\]
für die
\[
\lambda=\frac{6750}{823543},\quad \log\frac{1}{\lambda}=2{,}0863825
\]
gilt. Die Gleichung hat die erste Form, somit \textit{eine} positive Wurzel, und gehört, da $\lambda$ kleiner als $8$ ist, zum zweiten Fall. Die erste Operation besteht darin, die Gleichung $\log\frac{1}{\lambda}=4A-3B$ zu erfüllen, also, wenn man die Rechnung mit drei Dezimalstellen beginnt, die Gleichung
\[
2{,}086=4A-3B
\]
Schon ein flüchtiger Blick auf die obige Tafel zeigt, dass $A$ zwischen $0{,}5$ und $0{,}6$ zu suchen ist. Es ergibt sich nämlich
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Fehler}\\\hline
0{,}5&1{,}643&-0{,}443\\
0{,}6&2{,}109&+0{,}023
\end{array}
\]
woraus sich auf den genaueren Wert $0{,}595$ schließen lässt. Eine neue Rechnung mit den Tafeln mit fünf Dezimalstellen, bei der also $\log\frac{1}{\lambda}=2{,}08638$ zu setzen ist, ergibt
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Fehler}\\\hline
0{,}595&2{,}08501&-0{,}00137\\
0{,}596&2{,}08961&+0{,}00323
\end{array}
\]
woraus sich der noch genauere Wert $0{,}5953$ erkennen lässt. Schließlich hat man für sieben Dezimalstellen
\[
\begin{array}{c|c|c}
A&4A-3B&\mbox{Fehler}\\\hline
0{,}5952&2{,}0859279&-0{,}0004546\\
0{,}5953&2{,}0863885&+0{,}0000060
\end{array}
\]
Zum Wert $A=0{,}5953$ muss also noch die Korrektur $-\frac{60}{4606}$ in Einheiten der vierten Dezimalstelle hinzukommen. Ich behalte sie in dieser Form bei, da es, wenn zur Bestimmung von $x$ die erste Formel
\SourceLeaf{101}
\[
x^{7}=\frac{f}{c}
\]
verwendet werden soll, nur darauf ankommt, den entsprechenden Wert von $C$ zu finden. Diesen erhält man, indem man zu dem neben $A=0{,}5953$ stehenden Wert $C=0{,}6935705$ die Korrektur $-\frac{60}{4606}\times798$ hinzufügt, wobei Letztere in Einheiten der siebenten Dezimalstelle zu verstehen ist. Also ergibt sich
\[
\begin{array}{rcl}
C&=&0{,}6935695\\
\log f&=&2{,}6812412\\ \hline
7\log x&=&1{,}9876717\\
\log x&=&0{,}2839531\\
x&=&1{,}9228841
\end{array}
\]

Um die negativen Wurzeln zu finden, schreibt man $x=-y$ und sucht die positiven Wurzeln der Gleichung
\[
y^{7}-28y^{4}+480=0
\]
auf. Diese gehört zur dritten Form. Da $\frac{1}{\lambda}=\frac{823543}{6750}$ größer als $\frac{7^{7}}{3^{3}4^{4}}=\frac{823543}{6912}$, aber kleiner als $2^{7}=128$ ist und zugleich $m$ größer als $n$ ist, gilt der dritte Fall: Es gibt zwei Wurzeln, zu deren Bestimmung die Gleichung
\[
2{,}0863825=3A+7B
\]
erfüllt werden muss. Aus der Schlussbemerkung von Artikel 14 weiß man, dass der eine Wert von $A$ kleiner und der andere größer als $\log\frac{4}{3}=0{,}12494$ sein muss. Auch ergeben sich die Grenzen der Werte von $A$ sofort aus der obigen Tafel mit dreistelligen Logarithmen, nach der man erhält:
\[
\begin{array}{c|c|r}
A&3A+7B&\mbox{Fehler}\\ \hline
0{,}0&2{,}107&+0{,}021\\
0{,}1&2{,}078&-0{,}008\\
0{,}2&2{,}084&-0{,}002\\
0{,}3&2{,}132&+0{,}046
\end{array}
\]
Will man zur genaueren Bestimmung zunächst vierstellige Logarithmen verwenden, so hat man für die erste Lösung anfangs
\SourceLeaf{102}
\[
\begin{array}{r|r|r}
A&3A+7B&\mathrm{Fehler}\\\hline
0{,}05&2{,}0869&+0{,}0005\\
0{,}06&2{,}0847&-0{,}0017
\end{array}
\]
Danach ergeben die fünfstelligen Tafeln
\[
\begin{array}{r|r|r}
0{,}052&2{,}08667&+0{,}00029\\
0{,}053&2{,}08638&0
\end{array}
\]
und schließlich die siebenstelligen
\[
\begin{array}{r|r|r}
0{,}0529&2{,}0863943&+0{,}0000118\\
0{,}0530&2{,}0863660&-0{,}0000165
\end{array}
\]
Hiernach wird
\[
\begin{array}{rcl}
A&=&0{,}0529417\\
\log f&=&2{,}6812412\\
7\log y&=&2{,}7341829\\
\log y&=&0{,}3905976\\
-y&=x=&-2{,}4580892
\end{array}
\]
Für die zweite Lösung sieht die auf ähnliche Weise durchgeführte Rechnung folgendermaßen aus:
\[
\begin{array}{r|r|r}
A&3A+7B&\mathrm{Fehler}\\\hline
0{,}19&2{,}0843&-0{,}0021\\
0{,}20&2{,}0868&+0{,}0004
\end{array}
\]
\[
\begin{array}{r|r|r}
0{,}197&2{,}08627&-0{,}00011\\
0{,}198&2{,}08654&+0{,}00016
\end{array}
\]
\[
\begin{array}{r|r|r}
0{,}1975&2{,}0863805&-0{,}0000020\\
0{,}1976&2{,}0864082&+0{,}0000257
\end{array}
\]
\[
\begin{array}{rcl}
A&=&0{,}1975072\\
\log f&=&2.6812412\\\hline
7\log y&=&2{,}8787484\\
\log y&=&0{,}4112498\\
x&=&-2{,}5778036
\end{array}
\]
\SourceLeaf{103}
Die Gleichung, die uns hier als Beispiel diente, wurde absichtlich so gewählt, dass zwei ihrer Wurzeln nur wenig verschieden sind. In einem solchen Fall sind die Reihen, wie schon oben in Artikel\ 11 bemerkt wurde, wegen ihrer sehr langsamen Konvergenz wenig brauchbar. Auch bei der indirekten Lösung ist zumindest eine schwache Analogie dazu erkennbar: Bei den beiden negativen Wurzeln, die gerade die wenig verschiedenen sind, schreiten die aufeinanderfolgenden Näherungen etwas träger fort als bei der positiven. Ein wesentlicher Unterschied besteht aber darin, dass die sehr langsame Konvergenz der Reihen für sämtliche Wurzeln eintritt, während beim indirekten Verfahren die langsamere Annäherung, die auch nur in geringem Grad spürbar ist, lediglich bei den beiden wenig verschiedenen Wurzeln vorkommt.

\FifthArticle{17}
Das Verfahren, das zur Bestimmung der imaginären Wurzeln angewandt werden muss, unterscheidet sich ganz von dem in den vorangehenden Artikeln gelehrten. Im Allgemeinen ist die indirekte Bestimmung imaginärer Wurzeln weit schwieriger als die reeller Wurzeln, weil jene in einem unendlichen Gebiet von zwei Dimensionen gesucht werden müssen, diese nur in einem Unendlichen von einer Dimension. Gerade deshalb verdient ein sehr umfassender besonderer Fall eine eigene Ausführung, in dem man jene Schwierigkeit umgehen und die Frage in dasselbe Gebiet versetzen kann, zu dem die Suche nach reellen Wurzeln gehört. Einen solchen Fall bieten die Gleichungen mit drei Gliedern.

Da sich die Methode mit gleicher Leichtigkeit anwenden lässt, gleichgültig ob die Koeffizienten der Gleichung reell oder imaginär sind, lege ich sofort die allgemeine Form der Gleichung zugrunde:
\[
\mathrm{X}=x^{m+n}+e(\cos\varepsilon+i\sin\varepsilon)x^m+f(\cos\varphi+i\sin\varphi)=0
\]
Dabei bedeuten $e$ und $f$ positive Größen. Für einen reellen, positiven oder negativen Koeffizienten ist der betreffende Winkel ($\varepsilon$ oder $\varphi$) dann entweder $0$ oder $180^{0}$. Die Voraussetzung, dass $m$ und $n$ keinen gemeinsamen Teiler haben, kann auch hier ohne Beeinträchtigung der Allgemeinheit beibehalten werden. Eine imaginäre Wurzel $x=t+iu$, die der Gleichung genügt, setzt man in die Form $r(\cos\rho+i\sin\rho)$. Für unseren gegenwärtigen Zweck ist es
\SourceLeaf{104}
vorteilhafter, die sonst übliche Bedingung, dass $r$ positiv sein soll, hier nicht zu stellen, sondern stattdessen zu verlangen, dass $\rho$ immer zwischen den Grenzen $0$ und $180^{0}$ genommen wird. Sind beide Koeffizienten der Gleichung reell, so lässt sich der Umfang der Werte von $\rho$ noch weiter auf die Hälfte einschränken. Da die imaginären Wurzeln einer solchen Gleichung bekanntlich paarweise zusammengehören, etwa $t+iu$ und $t-iu$, fällt für die eine Wurzel jedes Paares der Wert von $\rho$ offenbar zwischen $0$ und $90^{0}$. Nur diese braucht man durch das indirekte Verfahren zu bestimmen; die andere folgt daraus von selbst, indem man $\rho$ mit $180^{0}-\rho$ und $r$ mit $-r$ vertauscht.

\FifthArticle{18}
Das Wesen der Methode besteht darin, eine Gleichung aufzustellen, die nur $\rho$, ohne $r$, enthält. Um sie zu erhalten, bringt man die Gleichung $\mathrm{X}=0$ durch Division durch ihr erstes Glied in die Form
\[
1+e(\cos\varepsilon+i\sin\varepsilon)x^{-n}+f(\cos\varphi+i\sin\varphi)x^{-m-n}=0
\]
oder
\[
\begin{aligned}&1+er^{-n}(\cos(n\rho-\varepsilon)-i\sin(n\rho-\varepsilon))\\
&\quad+fr^{-m-n}(\cos[(m+n)\rho-\varphi]-i\sin[(m+n)\rho-\varphi])=0\end{aligned}
\]
Da sich hier die imaginären Teile aufheben müssen, hat man\nobreak\hspace{.5em}(I)
\[
r^m=-\frac{f\sin((m+n)\rho-\varphi)}{e\sin(n\rho-\varepsilon)}
\]
Auf ähnliche Weise erhält man, wenn man die Gleichung $\mathrm{X}=0$ durch ihr zweites oder drittes Glied dividiert und beachtet, dass sich in beiden Fällen die imaginären Teile der neuen Gleichungen aufheben müssen, die Gleichungen
\[
\left.
\begin{array}{rcl}
r^{m+n}&=&\displaystyle\frac{f\sin(m\rho+\varepsilon-\varphi)}{\sin(n\rho-\varepsilon)}\\[1.2ex]
r^n&=&\displaystyle-\frac{e\sin(m\rho+\varepsilon-\varphi)}{\sin((m+n)\rho-\varphi)}
\end{array}
\right\}\quad\mathrm{(I)}
\]
Man sieht, dass sich jede der drei Gleichungen (I) auch schon aus der Verbindung der beiden anderen ableiten lässt. Eliminiert man aber $r$ aus der Verbindung zweier Gleichungen, so erhält man (II)
\SourceLeaf{105}
\[
\lambda=(-1)^{m+n}\frac{\sin(m\rho+\varepsilon-\varphi)^m\sin(n\rho-\varepsilon)^n}{\sin((m+n)\rho-\varphi)^{m+n}}
\]
wobei zur Abkürzung wie oben
\[
\frac{f^n}{e^{m+n}}=\lambda
\]
gesetzt ist. Aus dieser Gleichung sind die verschiedenen Werte von $\rho$ zu bestimmen. Den Wert von $r$, der jedem Wert von $\rho$ entspricht, findet man dann aus einer der Gleichungen (I), dem Betrag nach am besten aus der zweiten. Ist jedoch $m+n$ gerade, muss noch eine der beiden anderen Gleichungen zur Entscheidung des Vorzeichens herangezogen werden.

\FifthArticle{19}
Die Gleichung II wird man auf indirektem Weg immer mit Leichtigkeit lösen können. Dazu wird auch die Berücksichtigung der folgenden Bemerkungen beitragen.

1) Die Werte von $\rho$ liegen zwischen $0$ und $180^{0}$. Sind die Koeffizienten der vorgegebenen Gleichung reell, so braucht man nur die halbe Anzahl einzeln aufzusuchen, nämlich die zwischen $0$ und $90^{0}$ liegenden.

2) In beiden Fällen teilt man zunächst das betreffende Intervall in die verschiedenen Unterabschnitte, die durch die Vorzeichenwechsel der Werte der auf der rechten Seite der Gleichung II stehenden Funktion von $\rho$ entstehen. Die Übergangswerte von $\rho$ können offenbar nur dort liegen, wo einer der Winkel $m\rho+\varepsilon-\varphi,\ n\rho-\varepsilon,\ (m+n)\rho-\varphi$ durch $180^{0}$ teilbar ist und daher die Funktion selbst entweder $0$ oder unendlich wird. Diejenigen dieser Unterabschnitte, in denen der Wert der Funktion negativ wird, sind dann von selbst von der weiteren Untersuchung ausgeschlossen.

3) Falls man nicht schon auf anderen Wegen Näherungswerte von $\rho$ erhalten kann, wird man sich die indirekte Suche in den geeigneten Intervallen sehr erleichtern, indem man die ersten Versuche mit abgekürzten Tafeln mit wenigen Ziffern durchführt, ähnlich wie es die Beispiele von Artikel 16 zeigen. In manchen Fällen mag es bequem sein,
\SourceLeaf{106}
dafür zunächst nur die Logarithmen der Sinus mit drei Ziffern zu verwenden, die etwa von Grad zu Grad auf einem kleinen Blatt verzeichnet sind.

\FifthArticle{20}
Zur weiteren Erläuterung diene als Beispiel die Berechnung der imaginären Wurzeln der oben behandelten Gleichung
\[
x^7+28x^4-480=0
\]
Nach der Bezeichnung von Artikel 17 haben wir hier zunächst wie oben $m=4,\ n=3,\ e=28,\ f=480$ und außerdem $\varepsilon=0,\ \varphi=180^{0}$. Die Formeln I von Artikel 18 werden daher
\[
\begin{aligned}
r^4&=\frac{480\sin7\rho}{28\sin3\rho}\\
r^7&=-\frac{480\sin4\rho}{\sin3\rho}\\
r^3&=-\frac{28\sin4\rho}{\sin7\rho}
\end{aligned}
\]
und die Formel II wird
\[
\frac{1}{\lambda}=\frac{823543}{6750}=\frac{\sin7\rho^7}{\sin3\rho^3\sin4\rho^4}
\]
Aus dieser Gleichung sind zwei zwischen $0$ und $90^{0}$ liegende Werte von $\rho$ zu bestimmen, da die Gleichung $\mathrm{X}=0$ neben ihren drei bereits ermittelten reellen Wurzeln noch zwei Paare zusammengehöriger imaginärer Wurzeln hat. Innerhalb dieser Grenzen wird $\sin7\rho$ dreimal $=0$, nämlich für $\rho=25\frac57$ Grad, $51\frac37$ Grad und $77\frac17$ Grad, wobei $\sin7\rho^7$ jedes Mal sein Vorzeichen ändert. $\sin3\rho$ wird einmal $=0$, für $\rho=60^{0}$, ebenfalls mit Vorzeichenwechsel von $\sin3\rho^3$. Schließlich wird $\sin4\rho$ einmal $=0$, für $\rho=45^{0}$, aber ohne Vorzeichenwechsel von $\sin4\rho^4$. Berücksichtigt man nun noch, dass der Wert von $\frac{\sin7\rho^7}{\sin3\rho^3\sin4\rho^4}$ für $\rho=0$ gleich dem Grenzwert $\frac{7^7}{3^3 4^4}$ zu setzen ist, so lässt sich das Verhalten der Werte jener Funktion in den sechs Unterabschnitten des Intervalls von $0$ bis $90^{0}$ in folgender Übersicht zusammenfassen:
\SourceLeaf{107}
\[

\]
Daraus erkennt man, dass sowohl im vierten als auch im sechsten Intervall ein Wert von $\rho$ liegen muss, der der Formel II genügt. Mehr braucht es für unseren Zweck nicht, da schon von vornherein feststeht, dass es nur zwei solche Werte gibt. Ich bringe die Gleichung II in die Form
\[
7\log\sin7\rho-3\log\sin3\rho-4\log\sin4\rho=S=2{,}0863825
\]
Die folgende Übersicht zeigt, wie sich der zwischen $51\frac37$ und $60$ Grad liegende Wert durch schrittweise Näherung mit Tafeln von $3,\ 4,\ 5,\ 7$ Ziffern finden lässt:
\[
%
\]
Hieraus folgt $\rho=57^{0}41^{\prime}41^{\prime\prime}366$ und weiter nach der zweiten der Formeln I
\SourceLeaf{108}
\[
%
\]
und damit
\[
x=+1{,}6843159+2{,}6637914\,i
\]
sowie die andere zugehörige Wurzel
\[
x=+1{,}6843159-2{,}6637914\,i
\]

Der andere zwischen $77\frac{1}{7}$ und $90^{0}$ liegende Wert von $\rho$ wird mit Tafeln mit drei Dezimalstellen als zwischen $86^{0}$ und $87^{0}$ liegend erkannt. Die Rechnung hat dieselbe Form wie im vorhergehenden Fall:
\[
%
\]
Zieht man es vor, $r$ positiv zu haben, so braucht man nur zugleich für $\rho$ den um $180^{0}$ vergrößerten Wert $266^{0}19^{\prime}13^{\prime\prime}342$ anzusetzen. Die Wurzel selbst ist
\[
x=-0{,}1278113-1{,}9874234\,i
\]
und die andere zugehörige unterscheidet sich nur im Vorzeichen des imaginären Teils davon.
\par\SourceLeaf{109}
Sämtliche Wurzeln der Gleichung $x^7+28x^4-480=0$ sind daher
\[
%
\]
Die Summe der Wurzeln, $+0{,}0000005$, stimmt so genau mit dem wahren Wert $0$ überein, wie es vom Gebrauch siebenstelliger Logarithmen nur erwartet werden durfte. In der anderen Form hat man
\[
%
\]
Die Summe der Logarithmen der Werte von $r$ ergibt sich zu $=2{,}6812411$ und stimmt ebenfalls mit befriedigender Genauigkeit mit dem Logarithmus von $480$ überein.

Es ist wohl kaum nötig, daran zu erinnern, dass die in diesem Artikel sowie in Artikel 16 angegebenen Rechnungen nur den Gang der Arbeit in seinen Hauptschritten erläutern sollen. Für die Form des kleinen Mechanismus der Operationen sollen sie keineswegs maßgebend sein. Wer im Rechnen geübter ist, wird meistens weniger Zwischenstufen bevorzugen als die in jenen Beispielen verwendeten. Überhaupt wird jeder, der mit solchen Arbeiten einigermaßen vertraut ist, die Einzelheiten leicht selbst in die Form bringen, die den jeweiligen Umständen und seiner eigenen Gewohnheit am besten entspricht. Hier kann nicht der Ort sein, auf solche Einzelheiten weiter einzugehen.
\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\SourceLeaf{110}
\pdfbookmark[1]{Figur}{de-fifth-paper-figure}
\thispagestyle{empty}
\begin{center}
\resizebox{\linewidth}{!}{

}

\small\textit{Gauss, Werke, Band III, Seite 102}
\end{center}
\clearpage

\clearpage
\thispagestyle{empty}
\SourceLeaf{112}
\pdfbookmark[0]{Anzeigen}{de-anzeigen}\hypertarget{de-anzeigen}{}\zlabel{de-anzeigen}
\fancyhead[L]{\small ANZEIGEN.}
\vspace*{.3\textheight}
\begin{center}{\Large\bfseries\addfontfeatures{LetterSpace=12}ANZEIGEN.}\end{center}
\vfill
\clearpage

\SourceLeaf{114}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 23. Dezember 1815.}{de-anzeige1815}
\begin{center}
\rule{0.65\linewidth}{0.4pt}\par
Göttingische gelehrte Anzeigen. 23. Dezember 1815.\par
\rule{0.65\linewidth}{0.4pt}
\end{center}

Am 7. Dezember legte Herr Professor \textsc{Gauss} der Königlichen Gesellschaft eine Vorlesung mit folgendem Titel vor:

\begin{center}
\emph{Ein weiterer neuer Beweis des Satzes, dass jedes Polynom in einer Variablen in reelle Faktoren ersten oder zweiten Grades zerlegt werden kann.}
\end{center}

Der hier ausgesprochene Satz, der wichtigste in der Theorie der Gleichungen, hat bekanntlich mehrere der bedeutendsten Mathematiker auf vielfältige Weise beschäftigt. Die wichtigsten Versuche, einen vollkommen strengen Beweis dafür zu geben, von \textsc{d'Alembert}, \textsc{Euler}, \textsc{Foncenex} und \textsc{Lagrange}, hat der Verfasser der vorliegenden Abhandlung bereits in einer vor sechzehn Jahren erschienenen Schrift zusammengestellt und geprüft. So sehr der Scharfsinn anzuerkennen ist, der jene Arbeiten auszeichnet, lässt sich doch nicht leugnen, dass sie alle mehr oder weniger Lücken lassen, die ihre Beweiskraft zerstören. Obwohl \textsc{Lagrange}s tiefgehende Untersuchungen die meisten jener Mängel behoben haben, lassen sich weder die Bemühungen dieses großen Mathematikers noch die scharfsinnige Art, wie \textsc{Laplace} den Gegenstand später behandelt hat, von dem Hauptvorwurf freisprechen, der alle jene versuchten Beweise trifft. Er besteht darin, dass die Sache so behandelt wurde, als sei lediglich die \emph{Form} der Wurzeln zu bestimmen, während ihre \emph{Existenz} vorausgesetzt wurde, ohne sie zu beweisen,
\SourceLeaf{115}
eine Schlussweise, die gerade hier nur trügerisch und tatsächlich eine echte \emph{petitio principii} ist. Alle erwähnten Beweise sind rein analytisch, auch der von \textsc{d'Alembert}, obwohl er in einer geometrischen Einkleidung erscheint, die für die Sache selbst völlig gleichgültig ist. Man könnte sich daher fast zu dem Schluss verleiten lassen, jene Voraussetzung, deren Unzulässigkeit übrigens dem genannten Analysten selbst entgangen ist, habe sich bei einer analytischen Behandlung gar nicht vermeiden lassen.

Der Verfasser der vorliegenden Abhandlung hatte den Gegenstand in der oben erwähnten Schrift auf eine ganz andere Weise behandelt und einen äußerst einfachen neuen Beweis gegeben. Dessen Besonderheit ist, dass er sich zum Teil auf die Geometrie der Lage stützt und im Übrigen hinsichtlich der Strenge nichts zu wünschen übrigzulassen scheint. Zugleich hatte er aber schon damals erklärt, dass er es keineswegs für unmöglich halte, auf rein analytischem Weg zu einem vollkommen strengen Beweis zu gelangen, und sich die ausführliche Entwicklung seiner Ideen für eine andere Zeit vorbehalten. Andere Beschäftigungen hatten ihn bisher von diesem Gegenstand abgehalten: Die vorliegende Abhandlung soll jene Zusage erfüllen.

Was diesen neuen Beweis selbst betrifft, so steht er dem erwähnten früheren an Einfachheit und Kürze freilich weit nach; doch liegt dies in der Beschaffenheit der subtilen Untersuchung selbst. Es bleibt stets erfreulich, neben einem äußerst einfachen, aber zum Teil auf andersartigem Stoff beruhenden Beweis des wichtigen Satzes noch einen zweiten zu besitzen, der zwar länger und kunstvoller, aber für sich ganz selbstständig ist. Eine Darstellung der Hauptideen des neuen Beweises würde, wenn sie auch nur einigermaßen befriedigend ausfallen sollte, weit mehr Raum beanspruchen, als der Zweck dieser Blätter erlaubt. Wir müssen daher diejenigen, die einen Hauptreiz der Mathematik in der vollkommenen Klarheit ihrer Wahrheiten und der höchsten Strenge ihrer Beweise finden, auf den bald erscheinenden dritten Band der Commentationes der Gesellschaft verweisen.
\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}

\clearpage\SourceLeaf{116}
\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 2. März 1816.}{de-anzeige1816}
\begin{center}
\rule{0.45\linewidth}{0.4pt}\par
\textbf{Göttingische gelehrte Anzeigen.\quad 2. März 1816.}\par
\rule{0.45\linewidth}{0.4pt}
\end{center}

Nachdem die Vorlesung von Herrn Professor \textsc{Gauss}, über die in diesen Anzeigen im vorigen Jahr berichtet wurde, bereits gedruckt war, hatte er bei der weiteren Beschäftigung mit demselben Gegenstand das Glück, dasselbe Ziel auf einem ganz neuen Weg zu erreichen. Er hat darüber am 30. Januar der Königlichen Gesellschaft eine kurze Abhandlung mit folgendem Titel vorgelegt:

\begin{center}
\emph{Dritter Beweis des Satzes über die Zerlegbarkeit von Polynomen in reelle Faktoren.}
\end{center}

Die beiden früheren Beweise des wichtigsten Satzes in der Theorie der Gleichungen unterschieden sich dadurch, dass der erste sehr kurz und einfach war, aber zum Teil auf geometrischen Betrachtungen beruhte, während der andere rein analytisch, aber viel komplizierter war, sodass sich in dem engen Raum dieser Blätter kein ausreichender Auszug daraus geben ließ. Der jetzige dritte Beweis beruht auf völlig anderen Prinzipien und ist ebenfalls rein analytisch. Er übertrifft aber selbst den ersten so sehr an Einfachheit und Kürze, dass wir hier ohne Weiteres alles Wesentliche auf wenigen Seiten mitteilen können.

Es bezeichne $X$ die algebraische Funktion der Unbestimmten $x$,
\[
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}+\mathrm{usw.}
\]
\SourceLeaf{117}
wobei die Koeffizienten $A,B,C$ usw. bestimmte reelle Größen sind. Ferner seien $r$ und $\varphi$ zwei neue Unbestimmte, und es sei
\[
\begin{aligned}
&r^m\cos m\varphi+Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+Br^{m-2}\cos(m-2)\varphi+Cr^{m-3}\cos(m-3)\varphi
+\mathrm{usw.}=t\\
&r^m\sin m\varphi+Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+Br^{m-2}\sin(m-2)\varphi+Cr^{m-3}\sin(m-3)\varphi
+\mathrm{usw.}=u\\
&mr^m\cos m\varphi+(m-1)Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+(m-2)Br^{m-2}\cos(m-2)\varphi+(m-3)Cr^{m-3}\cos(m-3)\varphi
+\mathrm{usw.}=t^{\prime}\\
&mr^m\sin m\varphi+(m-1)Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+(m-2)Br^{m-2}\sin(m-2)\varphi+(m-3)Cr^{m-3}\sin(m-3)\varphi
+\mathrm{usw.}=u^{\prime}\\
&mmr^m\cos m\varphi+(m-1)^2Ar^{m-1}\cos(m-1)\varphi
\\
&\quad+(m-2)^2Br^{m-2}\cos(m-2)\varphi\\
&\quad+(m-3)^2Cr^{m-3}\cos(m-3)\varphi
+\mathrm{usw.}=t^{\prime\prime}\\
&mmr^m\sin m\varphi+(m-1)^2Ar^{m-1}\sin(m-1)\varphi
\\
&\quad+(m-2)^2Br^{m-2}\sin(m-2)\varphi\\
&\quad+(m-3)^2Cr^{m-3}\sin(m-3)\varphi
+\mathrm{usw.}=u^{\prime\prime}\\
&\frac{(tt+uu)(tt^{\prime\prime}+uu^{\prime\prime})+(tu^{\prime}-ut^{\prime})^2-(tt^{\prime}+uu^{\prime})^2}
{r(tt+uu)^2}=y
\end{aligned}
\]

Der Faktor $r$ kann offenbar aus dem Nenner des Ausdrucks für $y$ entfernt werden, da $t^{\prime},u^{\prime},t^{\prime\prime},u^{\prime\prime}$ durch $r$ teilbar sind.

Ferner sei $R$ eine beliebige bestimmte positive Größe, mit der einzigen Einschränkung, dass sie größer ist als die größte der folgenden Größen:
\[
mA\surd2,\quad\surd(mB\surd2),\quad
{}^3\!\surd(mC\surd2),\quad{}^4\!\surd(mD\surd2)\ \mathrm{usw.}
\]
wobei von den Vorzeichen von $A,B,C$ usw. abgesehen wird oder alle als positiv betrachtet werden.

Schließlich seien noch folgende Bezeichnungen eingeführt:
\[
\begin{aligned}
&R^m\cos45^{0}+AR^{m-1}\cos(45^{0}+\varphi)
\\
&\quad+BR^{m-2}\cos(45^{0}+2\varphi)+CR^{m-3}\cos(45^{0}+3\varphi)
+\mathrm{usw.}=T\\
&R^m\sin45^{0}+AR^{m-1}\sin(45^{0}+\varphi)
\\
&\quad+BR^{m-2}\sin(45^{0}+2\varphi)+CR^{m-3}\sin(45^{0}+3\varphi)
+\mathrm{usw.}=U\\
&mR^m\cos45^{0}+(m-1)AR^{m-1}\cos(45^{0}+\varphi)
\\
&\quad+(m-2)BR^{m-2}\cos(45^{0}+2\varphi)
\\
&\quad+(m-3)CR^{m-3}\cos(45^{0}+3\varphi)+\mathrm{usw.}=T^{\prime}\\
&mR^m\sin45^{0}+(m-1)AR^{m-1}\sin(45^{0}+\varphi)
\\
&\quad+(m-2)BR^{m-2}\sin(45^{0}+2\varphi)
\\
&\quad+(m-3)CR^{m-3}\sin(45^{0}+3\varphi)+\mathrm{usw.}=U^{\prime}
\end{aligned}
\]

Nach all diesen Vorbereitungen, die wir zur leichteren Übersicht zusammengestellt haben, ergeben sich leicht die folgenden Schlüsse:

I. Die Größe $T$ ist notwendig positiv, welchen Wert auch immer $\varphi$ erhält. Dies ist leicht zu erkennen, wenn $T$ in die folgende Form gebracht wird:
\[
\begin{aligned}
&\frac{R^{m-1}}{m\surd2}(R+mA\surd2.\cos(45^{\mathrm{a}}+\varphi))\\
&\quad+\frac{R^{m-2}}{m\surd2}(RR+mB\surd2.\cos(45^{0}+2\varphi))\\
&\quad+\frac{R^{m-3}}{m\surd2}(R^3+mC\surd2.\cos(45^{0}+3\varphi))\\
&\quad+\frac{R^{m-4}}{m\surd2}(R^4+mD\surd2.\cos(45^{0}+4\varphi))\\
&\quad+\mathrm{usw.}
\end{aligned}
\]
\SourceLeaf{118}
denn jeder Teil wird für sich genommen notwendig positiv. Auf ähnliche Weise lässt sich leicht beweisen, dass für jeden Wert von $\varphi$ auch $U,T^{\prime},U^{\prime}$ notwendig positiv werden.

II. Für $r=R$ nehmen die Funktionen $t,u,t^{\prime},u^{\prime}$ der Reihe nach folgende Werte an:
\[
\begin{gathered}
T\cos(45^{0}+m\varphi)+U\sin(45^{0}+m\varphi)\\
T\sin(45^{0}+m\varphi)-U\cos(45^{0}+m\varphi)\\
T^{\prime}\cos(45^{0}+m\varphi)+U^{\prime}\sin(45^{0}+m\varphi)\\
T^{\prime}\sin(45^{0}+m\varphi)-U^{\prime}\cos(45^{0}+m\varphi)
\end{gathered}
\]
Daraus folgt, dass für $r=R$, $tt+uu=TT+UU$, $tt^{\prime}+uu^{\prime}=TT^{\prime}+UU^{\prime}$, also beide notwendig positiv werden.

III. Somit können für keinen Wert von $r$, der größer ist als jede der Größen $mA\surd2$, $\surd(mB\surd2)$, ${}^3\!\surd(mC\surd2)$ usw., zugleich $t=0$ und $u=0$ gelten.

Der Hauptsatz lautet nun:

\emph{Innerhalb der Grenzen $r=0$, $r=R$ und $\varphi=0$, $\varphi=360^{0}$ (einschließlich) gibt es gewiss Werte für $r$ und $\varphi$, die zugleich $t=0$ und $u=0$ ergeben.}

Der Beweis wird folgendermaßen geführt. Wird angenommen, der Satz sei nicht wahr, so folgt, dass $tt+uu$ für alle Werte von $r$ und $\varphi$ zwischen den angegebenen Grenzen stets positiv und folglich $y$ stets \emph{endlich} sein muss. Betrachten wir nun den Wert des Doppelintegrals
\[
\iint y\,\mathrm{d}r\,\mathrm{d}\varphi
\]
von $r=0$ bis $r=R$ und von $\varphi=0$ bis $\varphi=360^{0}$, der also eine ganz bestimmte endliche Größe haben wird. Dieser mit $\Omega$ zu bezeichnende Wert lässt sich auf zwei Arten finden: durch Integration zuerst nach $\varphi$ und dann nach $r$ oder in umgekehrter Reihenfolge. Beide Wege müssen notwendig zum selben Ergebnis führen.

Nun gilt aber, wenn $r$ als konstant betrachtet wird, unbestimmt
\[
\int y\,\mathrm{d}\varphi=\frac{tu^{\prime}-ut^{\prime}}{r(tt+uu)}
\]
wie sich durch Differentiation leicht nachprüfen lässt. Eine konstante Größe
\SourceLeaf{119}
ist bei der Integration nicht hinzuzufügen, sofern diese bei $\varphi=0$ beginnen soll, denn für diesen Wert gilt offenbar
\[
\frac{tu^{\prime}-ut^{\prime}}{tt+uu}=0
\]
Da dasselbe für $\varphi=360^{0}$ gilt, ist der Wert von $\int y\,d\varphi$, von $\varphi=0$ bis $\varphi=360^{0}$ genommen, $=0$, und zwar bei jedem Wert von $r$. Daraus schließen wir also $\Omega=0$.

Andererseits gilt, wenn $\varphi$ als konstant betrachtet wird, unbestimmt
\[
\int y\,dr=\frac{tt^{\prime}+uu^{\prime}}{tt+uu}
\]
wie ebenfalls durch Differentiation nach $r$ leicht bestätigt wird. Auch hier ist keine konstante Größe hinzuzufügen, sofern die Integration bei $r=0$ beginnen soll. Das Integral $\int y\,dr$, von $r=0$ bis $r=R$ genommen, wird folglich nach II
\[
=\frac{TT^{\prime}+UU^{\prime}}{TT+UU}
\]
also gewiss positiv für jeden Wert von $\varphi$. Daher wird auch $\Omega$, also der Wert des Integrals
\[
\int\frac{TT^{\prime}+UU^{\prime}}{TT+UU}\,d\varphi
\]
von $\varphi=0$ bis $\varphi=360^{0}$ genommen, notwendig positiv, was dem ersten Ergebnis widerspricht. Die Annahme war folglich unzulässig, und damit ist die Wahrheit des Satzes selbst bewiesen.

Dass für alle Werte von $r$ und $\varphi$, die zugleich $t=0$ und $u=0$ ergeben,
\[
r(\cos\varphi+\sin\varphi\surd(-1))\quad\hbox{und}\quad
r(\cos\varphi-\sin\varphi\surd(-1))
\]
Wurzeln der Gleichung $X=0$ sind oder dass die Funktion $X$ dann entweder den Faktor zweiten Grades
\[
xx-2r\cos\varphi.x+rr
\]
(wenn weder $r$ noch $\sin\varphi$ verschwindet) oder den Faktor ersten Grades
\[
x\mp r
\]
\SourceLeaf{120}
(wenn entweder $\sin\varphi=0$ und somit $\cos\varphi=\pm1$ oder $r=0$ gilt) enthält, ist hinreichend bekannt und braucht hier nicht weiter ausgeführt zu werden. Was gerade von $X$ bewiesen wurde, gilt anschließend wieder für den Quotienten, wenn $X$ durch jenen Faktor dividiert ist, und so fort. Daraus ergibt sich die vollständige Zerlegbarkeit der Funktion $X$ in solche Faktoren.

Mit dieser kurzen Folge von Schlüssen ist das eigentliche Ziel vollständig erreicht. Nicht gefordert, aber doch gewünscht werden könnte noch eine Erläuterung, inwiefern der obige Widerspruch, der unvermeidlich war, wenn der Satz als unwahr angesehen wurde, entfällt, wenn von der Wahrheit des Satzes ausgegangen wird. Der Verfasser hat dazu einige Hinweise gegeben, die hier nur kurz berührt werden können. Ist der Satz wahr, so sind nicht mehr alle Werte von $y$ endlich. Folglich ist es nicht mehr ohne Weiteres erlaubt, $\iint y\,dr\,d\varphi$ als eine wirkliche bestimmte Größe anzusehen. Es darf daher nicht verwundern, dass der bloße blinde Mechanismus des Kalküls auf verschiedenen Wegen widersprechende Ergebnisse liefert. Die Analysis hilft sich sehr häufig so, dass sie auf Fragen, die ihr ohne Einschränkung vorgelegt werden, obwohl sie in gewissen Fällen unsinnig sein können, nur teilweise bestimmte Antworten gibt. So verhält es sich bei der Bestimmung des Wertes des Integrals $\iint y\,dr\,d\varphi$. Soll es allgemein von $r=k$ bis $r=l$ und von $\varphi=K$ bis $\varphi=L$ genommen werden und wird der Wert von $\frac{u}{t}$
\[
\begin{array}{rcl}
\hbox{für }r=k,\quad\varphi=K&\hbox{durch}&\theta\\
r=k,\quad\varphi=L&\hbox{durch}&\theta^{\prime}\\
r=l,\quad\varphi=K&\hbox{durch}&\theta^{\prime\prime}\\
r=l,\quad\varphi=L&\hbox{durch}&\theta^{\prime\prime\prime}
\end{array}
\]
bezeichnet, so ergeben die analytischen Operationen für jenes Integral den Ausdruck
\[
\mathrm{Arc\,tg}\,\theta-\mathrm{Arc\,tg}\,\theta^{\prime}
-\mathrm{Arc\,tg}\,\theta^{\prime\prime}+\mathrm{Arc\,tg}\,\theta^{\prime\prime\prime}
\]

Das Integral hat tatsächlich nur dann einen wahren Wert, wenn $y$ innerhalb der angegebenen Grenzen stets endlich bleibt. Dieser wahre Wert ist dann zwar im obigen Ausdruck enthalten, aber durch ihn allein noch nicht vollständig bestimmt, da die Funktion Arc. tg. mehrwertig ist. Erst durch weitere, im Übrigen nicht schwierige Betrachtungen muss entschieden werden, \emph{welche}
\SourceLeaf{121}
Werte dieser Funktion im jeweiligen Fall zu nehmen sind. Wird dagegen $y$ irgendwo innerhalb der angegebenen Grenzen unendlich, so ist die Frage nach dem Wert von $\iint y\,dr\,d\varphi$ eigentlich unsinnig. Wird dennoch der Versuch unternommen, sie unter Missachtung dieses Unsinns zu beantworten, so darf es nicht befremden, auf einem Weg diese und auf anderen Wegen jene Antwort zu erhalten. Diese verschiedenen Antworten sind jedoch stets im obigen teilweise bestimmten Ausdruck enthalten.

\par\medskip\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
\begingroup\small
\emph{Handschriftliche Bemerkungen.}

Die \emph{Bedingung} für $R$ lässt sich auch so formulieren, dass es größer ist als $1$ und als die absolute Summe der Größen $A,B,C$ usw., multipliziert mit $\surd2$. Diese absolute Summe sei $=\alpha A+\beta B+\gamma C+\delta D+\mathrm{usw.}$, sodass jeder der Koeffizienten $\alpha,\beta,\gamma$ usw. entweder $+1$ oder $-1$ ist. Dann ist der positive Wert von $T$ usw. aus folgender Form ersichtlich:
\[
\begin{aligned}&T=R^{m-1}\cos45^{0}\bigl(R-\surd2.(\alpha A+\varbeta B+\gamma C+\mathrm{usw.})\bigr)\\
&\quad+R^{m-1}\bigl(\alpha A+A\cos(45^{0}+\varphi)\bigr)\\
&\quad+R^{m-2}\bigl(\varbeta BR+B\cos(45^{0}+2\varphi)\bigr)+\mathrm{usw.}
\end{aligned}
\]

\emph{Satz.} Sind $a,b,c\,.\,.\,.\,m,n$ die Wurzeln der Gleichung $fx=0$ und $a^{\prime},b^{\prime},c^{\prime}\,.\,.\,.\,m^{\prime}$ die Wurzeln der Gleichung $f^{\prime}x=0$, wobei $f^{\prime}x=\frac{dfx}{dx}$ gilt, und bezeichnen dieselben Buchstaben die entsprechenden Punkte in der Ebene, so herrscht, wenn in $a,b,c\,.\,.\,.\,m,n$ gleiche abstoßende oder anziehende Massen gedacht werden, die im umgekehrten Verhältnis der Entfernung wirken, in $a^{\prime},b^{\prime},c^{\prime}\,.\,.\,.\,m^{\prime}$ Gleichgewicht.
\endgroup

\par\medskip\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}

\clearpage
\pdfbookmark[1]{Nachrichten. 30. Juli 1849.}{de-anzeige_1849_122_124}
\SourceLeaf{122}
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
\begin{center}
\textbf{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 30. Juli 1849.}
\end{center}

\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

Die Vorlesung, die der Geheime Hofrat \textsc{Gauss} in der Sitzung der Königlichen Gesellschaft der Wissenschaften am 16. Juli hielt, betraf die
\begin{center}
\textit{Theorie der algebraischen Gleichungen.}
\end{center}
Von der ausführlichen Abhandlung, die in Kürze im Druck erscheinen wird, geben wir hier nur den folgenden Bericht.

Sie besteht aus zwei Abteilungen, von denen jede einem besonderen Gegenstand gewidmet ist.

Die erste Abteilung behandelt den Fundamentalsatz der Theorie der algebraischen Gleichungen, nämlich die Zerlegbarkeit jedes Polynoms in einer Variablen in Faktoren. Darüber hatte der Verfasser bereits 1799 eine Abhandlung unter dem Titel \textit{Ein neuer Beweis des Satzes, dass jedes Polynom} \textit{in einer Variablen in reelle Faktoren ersten oder zweiten Grades zerlegt werden kann} veröffentlicht. Diese Abhandlung hatte einen doppelten Zweck: erstens zu zeigen, dass sämtliche bis dahin versuchten Beweise des ausgesprochenen Satzes unzureichend und trügerisch waren, und zweitens einen vollkommen strengen neuen Beweis zu geben. Auf den ersten Gegenstand noch einmal zurückzukommen, wäre unnötig. Es muss jedoch bemerkt werden, dass der Verfasser jenem ersten neuen Beweis später noch zwei weitere folgen ließ, die sich im 3. Band
\SourceLeaf{123}
der \textit{Commentationes recentiores} unserer Gesellschaft befinden, und dass ein vierter zuerst von \textsc{Cauchy} aufgestellt wurde. Alle diese vier vollkommen strengen Beweise beruhen auf ebenso vielen unterschiedlichen Grundlagen. Gemeinsam ist ihnen jedoch, dass sie alle \textit{unmittelbar} nur die Existenz eines Faktors der betreffenden Funktion nachweisen. Die Strenge der Beweise wird dadurch nicht beeinträchtigt. Denn nach Abtrennung dieses einen Faktors von der gegebenen Funktion bleibt offensichtlich eine ähnliche Funktion niedrigeren Grades übrig, auf die der Satz erneut angewandt werden kann. Die fortgesetzte Wiederholung des Verfahrens ergibt schließlich eine vollständige Zerlegung der ursprünglichen Funktion in Faktoren der bezeichneten Art. Jede Beweisführung gewinnt jedoch offenbar eine höhere Vollendung, wenn gezeigt wird, dass sie die Existenz sämtlicher einzelner Faktoren auf einmal unmittelbar anschaulich machen kann. Dies ist beim ersten Beweis tatsächlich der Fall, wie in der erwähnten Abhandlung (Art. 23) bereits angedeutet, aber nicht weiter ausgeführt wurde. Die vorliegende Abhandlung gibt nun diese Erweiterung, jedoch als Bestandteil einer Umarbeitung der Abhandlung von 1799 und nicht als deren Zusatz. Der Beweis wird hier selbstständig neu dargestellt, aber mit einigen wesentlichen Änderungen im Ablauf, die eine bedeutende Vereinfachung ergeben. Auch die gesamte Einkleidung ist verändert. Sie war in der älteren Schrift bewusst so gewählt, dass jede Einbeziehung imaginärer Größen vollständig vermieden werden konnte. Die Beweisführung steht jedoch sowohl ihrem \textit{Ursprung} als auch ihrem wahren Wesen nach in engstem Zusammenhang mit der Vorstellung komplexer Größen. Seit diese sich in der Mathematik eingebürgert hat, ist dies aufmerksamen Lesern jener Abhandlung nicht entgangen. Der Verfasser hielt es daher für angemessen, jene erste Einkleidung jetzt aufzugeben und die Argumentation auf ihr eigentliches Feld zurückzuführen, dessen Grundbegriffe nun jedem geläufig sind, zumal dadurch nicht nur größere Einfachheit, sondern auch noch etwas größere Allgemeinheit gewonnen wird.

Die zweite Abteilung ist den algebraischen Gleichungen mit drei Gliedern gewidmet. Ihre Besonderheit ist, dass einige Methoden zur numerischen Lösung von Gleichungen bei ihnen eine Geschmeidigkeit und Eleganz erreichen können, von der ihre Anwendung auf Gleichungen weniger einfacher Gestalt weit entfernt bleibt. Dies gilt insbesondere für die Lösung
\SourceLeaf{124}
durch unendliche Reihen und für die indirekte Methode. Die Entwicklung dieser Methoden für Gleichungen jener Form scheint daher umso mehr eine besondere Darstellung zu verdienen, als solche Gleichungen tatsächlich sehr häufig vorkommen.

Die Lösung durch unendliche Reihen hat der Verfasser jedoch aus seinem gegenwärtigen Vorhaben vollständig ausgeschlossen. Er hat lediglich bemerkt, dass sich für \textit{jede} Wurzel einer solchen Gleichung, ob reell oder imaginär, eine konvergente Reihe finden lässt, die nach einem leicht erkennbaren Gesetz fortschreitet. So schön diese Lösungsart in allgemein theoretischer Hinsicht auch ist, wird bei tatsächlichen praktischen Anwendungen doch in allen Fällen den indirekten Methoden der Vorzug gegeben, in denen jene Konvergenz nicht sehr schnell ist.

Diese indirekten Methoden sind nun der Gegenstand der zweiten Abteilung. Es handelt sich hier um \textit{zwei} Methoden, denn das Verfahren zur Bestimmung der imaginären Wurzeln unterscheidet sich völlig von dem für die reellen Wurzeln. Vom letzteren hat der Verfasser bereits bei anderen Gelegenheiten einige Beispiele für besondere Fälle gegeben und dabei zugleich die allgemeine Anwendbarkeit des Verfahrens angedeutet. Obwohl diese Verallgemeinerung keinerlei Schwierigkeit bereitet, glaubte der Verfasser doch, dass eine Zusammenstellung gebrauchsfertiger Vorschriften willkommen wäre, zumal die Zahl der dabei zu unterscheidenden und einzeln zu behandelnden Fälle beträchtlich ist.

Die Bestimmung der imaginären Wurzeln auf indirektem Weg ist viel schwieriger als die der reellen, sofern nicht schon einigermaßen angenäherte Werte von anderer Seite bekannt sind. Denn jene müssen in einem unendlichen Gebiet von zwei Dimensionen gesucht werden, diese nur in einem unendlichen Gebiet von einer Dimension. Bei Gleichungen mit drei Gliedern lässt sich diese Schwierigkeit durch einen einfachen, sehr naheliegenden Kunstgriff umgehen, der jedoch bisher, wie es scheint, sonst noch nicht benutzt wurde. Auch für diese Aufgabe sind die zur Lösung erforderlichen Vorschriften vollständig und in gebrauchsfertiger Form mitgeteilt.
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage
\pdfbookmark[1]{Coytier. 6. März 1813.}{de-anzeige_coytier_125_127}
\SourceLeaf{125}
\begin{center}
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
Göttingische gelehrte Anzeigen. 6. März 1813.
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par
\end{center}

\textit{Mathematische Untersuchungen oder verschiedene ungelöste Fragen oder solche, deren Lösung} \textit{etwas zu wünschen übrig lässt.} Von P. L. \textsc{Coytier.} \textit{Erste Abhandlung mit} \textit{allgemeinen Bemerkungen über algebraische Gleichungen.} Paris 1813. \textit{Bei Eberhardt.} (16 Seiten im Quartformat.)\par

Wenn wir die wortreiche, schwülstige Vorrede richtig verstehen, so sollen der vorliegende Aufsatz und weitere, die ihm folgen sollen, mit den Waffen der Synthese allerlei Ergebnisse bekämpfen und umstürzen, die sich die Analysis nach Meinung des Verfassers unrechtmäßig angeeignet hat. Aus der gesamten Schrift wird jedoch deutlich, dass der Verfasser mit den Wörtern Analysis und Synthese eigene Vorstellungen verbindet: Bei jener denkt er an ein bloßes blindes Spiel mit Zeichen, bei dieser an eine wirkliche anschauliche Erkenntnis. Ein solches Unternehmen verdient durchaus Lob, wenn ein solches blindes Zeichenspiel vorliegt, das sich den Namen Analysis anmaßt. Bei den meisten Versuchen dieser Art, diesseits und jenseits des Rheins, finden wir jedoch, dass die Blindheit beim Angreifer und nicht beim Angegriffenen lag. Wohin die vorliegende Schrift gehört, mag anhand ihres Inhalts beurteilt werden, den wir kurz darstellen wollen.\par

Die vorliegende Schrift richtet sich hauptsächlich gegen die Zerlegbarkeit algebraischer Gleichungen in einfache Faktoren (schon dieser Ausdruck enthält eine Unrichtigkeit, der sich freilich auch manche andere Schriftsteller
\SourceLeaf{126}
schuldig gemacht haben). Der Verfasser nennt sie auch öfter den Satz von 1746, zweifellos weil \textsc{d’Alembert} um diese Zeit erstmals einen strengen Beweis versuchte. Dass dieser Beweis von \textsc{d’Alembert} ebenso wie die Beweise von \textsc{Euler}, \textsc{Foncenex} und \textsc{Lagrange} keineswegs befriedigend ist, haben wir bereits vor 14 Jahren an anderer Stelle erklärt. Ebenso müssen wir nach unserer Überzeugung freilich die späteren Arbeiten von \textsc{Laplace} und \textsc{Lagrange} über denselben Gegenstand beurteilen. Auf diese Beweise selbst geht unser Verfasser jedoch überhaupt nicht ein. Seine Bemerkungen sind ganz anderer Art und richten sich gegen den Satz selbst und nicht gegen die Beweise. Er behauptet nämlich (um beim einfachsten Fall einer quadratischen Gleichung $xx-2ax+b=0$ zu bleiben), $x-[a+\surd(aa-b)]$ sei überhaupt kein einfacher Faktor, weil $x-[a+\surd(aa-b)]=0$ gar keine Gleichung ersten Grades, sondern eine echte quadratische Gleichung sei. Ob vor die Wurzelgröße das Zeichen $+$ oder das Doppelzeichen $\pm$ geschrieben werde, sie drücke immer beide Wurzeln zugleich aus. Jede Gleichung stelle eigentlich die Beziehung zwischen zwei veränderlichen und einer konstanten linearen Größe dar. Die Einteilung der Gleichungen und die der Kurven nach Graden müsse aufs Genaueste zusammenhängen. Die Gleichung $x-[a+\surd(aa-b)]=0$ müsse als identisch mit der Gleichung $xx-2ax+b=0$ angesehen und folglich die erste ebenso wie die zweite zum zweiten Grad gezählt werden. Diese Behauptungen bilden den Inhalt der Schrift und zeigen uns nur die Verworrenheit der Vorstellungen des Verfassers. Die gewöhnliche Algebra kennt überhaupt keine veränderlichen Größen, sondern nur unbekannte und bekannte. Das Wurzelzeichen $\surd$ hat in der mathematischen Zeichensprache eigentlich eine doppelte Bedeutung (und dies ist durchaus eine kleine Unvollkommenheit): $\surd A$ soll entweder als \textit{eine} Größe definiert werden, deren Quadrat $=A$, oder als \textit{die} positive Größe, deren Quadrat $=A$, sofern $A$ positiv ist. Der Analyst kann entscheiden, wie er das Zeichen gebrauchen will. Ein denkender, vorsichtiger Analyst wird sich dessen stets klar bewusst sein und sich immer so ausdrücken, dass auch dem Leser kein Zweifel bleibt, ob das Zeichen in unbestimmter oder bestimmter Bedeutung verwendet wird. \textit{Gleichungen} werden, wie wir oben bereits andeuteten, überhaupt nicht in Faktoren zerlegt, sondern Funktionen \textit{einer} veränderlichen Größe. Also wird nicht die Gleichung $xx-2ax+b=0$, sondern die Funktion $xx-2ax+b$ in die Faktoren $x-[a+\surd(aa-b)]$, $x-[a-\surd(aa-b)]$ zerlegt, und inso\SourceLeaf{127}%
fern darin nur $x$ als veränderlich betrachtet wird, \textit{nennt} man diese Faktoren ersten Grades. Der Verfasser mag durchaus, wenn er die Gleichung $xx-2ax+b=0$ als Ausdruck einer Kurve und $a$ oder $b$ als veränderlich betrachtet, den Faktor $x-[a+\surd(aa-b)]$ einen Ausdruck zweiten Grades nennen. Er bestreitet damit keine \textit{Wahrheit}, sondern nur die Angemessenheit einer \textit{Benennung} in einem Fall, in dem sie nicht verwendet wird und nie verwendet wurde.\par

Für die meisten mathematischen Leser dieser Blätter sind diese Erörterungen freilich überflüssig. Wir glauben dennoch, die Vorstellungen des Verfassers etwas entwickeln zu müssen, damit sich niemand durch den Titel der Schrift verleiten lässt, neue Aufschlüsse darin zu erwarten, für die dem Verfasser die ersten Grundlagen zu fehlen scheinen.\par
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage
\pdfbookmark[1]{Fourier. 25. Februar 1833.}{de-anzeige_fourier_128_130}
\SourceLeaf{128}
\begin{center}
\rule{0.55\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen.\quad 25. Februar 1833.\par \rule{0.55\linewidth}{0.4pt}
\end{center}
\textit{Analysis bestimmter Gleichungen, von} \textsc{Fourier}.\quad\textit{Erster Teil.}\quad Paris 1831. \textit{Bei Firmin Didot frères.}\quad (XXIV und 258 Seiten im Quartformat.)

Nach dem Plan des Verfassers sollte dieses Werk aus zwei Abteilungen bestehen. Die erste sollte neben einem allgemeinen Überblick über das Ganze die beiden ersten Abschnitte enthalten, die zweite Abteilung die fünf übrigen Abschnitte. Der Tod entriss den Verfasser den Wissenschaften, als der Druck gerade begonnen hatte. Die gesamte erste Abteilung, die wir hier durch die Bemühungen von Herrn \textsc{Navier} erhalten, fand sich jedoch nahezu vollständig ausgearbeitet vor, während der Rest von der Vollendung noch weit entfernt war. Dies ist umso bedauerlicher, als aus dem allgemeinen Überblick hervorgeht, dass dafür manche interessante Untersuchungen vorgesehen waren. Wir müssen hier übergehen, was wir hätten erwarten können, wenn dem Verfasser ein längeres Leben vergönnt gewesen wäre, und uns auf den Bericht über das beschränken, was wir tatsächlich erhalten haben.

Das Werk soll die numerische Lösung bestimmter algebraischer Gleichungen in einen völlig sicheren und möglichst einfachen Ablauf bringen. Insbesondere soll die Anzahl der reellen und imaginären Wurzeln mit vollständiger Bestimmtheit ermittelt werden. Die reellen Wurzeln sollen einzeln in feste Grenzen eingeschlossen und die schrittweise Annäherung an ihre Werte, die sich zu beliebiger Genauigkeit führen lässt, ganz methodisch geordnet werden. Die Hauptgrundlage des Ganzen bildet ein eigener Satz des Verfassers,
\SourceLeaf{129}
der als eine glückliche Verallgemeinerung des Satzes von \textsc{Descartes} (gewöhnlich nach \textsc{Harriot} benannt) anzusehen ist und im Wesentlichen Folgendes besagt. Es sei $X$ ein geordnetes Polynom in $x$ mit ausschließlich reellen Zahlenkoeffizienten. Ferner seien $a,a^{\prime}$ zwei beliebige bestimmte, ungleiche reelle Größen, wobei $a^{\prime}-a$ positiv ist. Durch die Substitutionen $x=y+a,\ x=y+a^{\prime}$ gehe $X$ in die ebenfalls geordneten Funktionen $Y,Y^{\prime}$ über, in deren Koeffizienten der Reihe nach $g,g^{\prime}$ Vorzeichenfolgen vorkommen. Der Ausnahmefall, dass ein oder mehrere Koeffizienten verschwinden, wird hier der Kürze wegen beiseitegelassen. Unter diesen Voraussetzungen kann die Gleichung $X=0$ innerhalb der Grenzen $x=a,\ x=a^{\prime}$ nicht mehr als $g^{\prime}-g$ reelle Wurzeln enthalten. Genauer gilt: Ist die Anzahl der reellen Wurzeln zwischen jenen Grenzen $=\lambda$, so ist $g^{\prime}-g-\lambda$ stets entweder $=0$ oder eine gerade positive Zahl. Ist demnach die Differenz $g^{\prime}-g$, die niemals negativ sein kann, $=0$, so gibt es zwischen jenen Grenzen überhaupt keine reelle Wurzel. Gilt $g^{\prime}-g=1$, so enthalten die Grenzen eine reelle Wurzel und nicht mehr. Ist schließlich $g^{\prime}-g=2$, so bleibt vorerst ungewiss, ob zwei reelle Wurzeln zwischen den Grenzen liegen oder überhaupt keine. Statt zweier Grenzen $a,a^{\prime}$ lässt sich eine größere Zahl auf ganz ähnliche Weise behandeln und so wählen, dass erstens der kleinsten eine Funktion $Y$ mit ausschließlich Vorzeichenwechseln entspricht, der größten eine mit ausschließlich Vorzeichenfolgen. Werden also die entsprechenden Anzahlen der Vorzeichenfolgen der Reihe nach mit $g,g^{\prime},g^{\prime\prime},g^{\prime\prime\prime}$ usw. bezeichnet, so ist die erste dieser Zahlen $=0$ und die letzte gleich dem Grad der Gleichung. Zweitens sollen sämtliche einzelnen Differenzen $g^{\prime}-g,\ g^{\prime\prime}-g^{\prime},\ g^{\prime\prime\prime}-g^{\prime\prime}$ usw. nur entweder $=1$ oder $=2$ sein. Dadurch werden sämtliche reellen Wurzeln so zwischen Grenzen eingeschlossen, dass in jedem einzelnen Intervall entweder eine liegen muss oder zwei liegen können. Wie im letzteren Fall ganz methodisch, nötigenfalls durch weitere Verengung der Grenzen, entschieden wird, ob die zwei reellen Wurzeln tatsächlich vorhanden sind oder fehlen, lässt sich hier aus Platzgründen nicht näher ausführen. Wir bemerken nur, dass es immer dann, wenn dieser letzte Fall eintritt, innerhalb solcher Grenzen einen Zwischenwert gibt, bei dem in der Funktion $Y$ ein Koeffizient vor dem letzten verschwindet, während der vorhergehende und der folgende dasselbe Vorzeichen haben. \textsc{Fourier} nennt solche Stellen kritisch. Jede solche kritische
\SourceLeaf{130}
Stelle bedingt also das Fehlen von zwei reellen Wurzeln. Wenn \textsc{Fourier} sich aber zugleich so ausdrückt, dass jedes Mal zwei solche ausfallenden reellen Wurzeln \textit{imaginär} werden, können wir diesen Ausdruck nicht ganz billigen, weil er leicht zu einer Fehlinterpretation führen könnte. Tatsächlich enthält die Gleichung $X=0$ zwar \textit{zusammengezählt} genau so viele Paare imaginärer Wurzeln, wie solche Ausfälle oder kritischen Stellen vorkommen. Die Werte aller imaginären Wurzeln sind jedoch an sich ebenso bestimmte Größen wie die reellen. Jener Ausdruck kann daher leicht so verstanden werden, als gehöre zu jeder \textit{bestimmten} Lücke ein \textit{bestimmtes} Paar imaginärer Wurzeln. Dies ist nicht nur von \textsc{Fourier} \textit{nicht} nachgewiesen, sondern muss zweifelhaft bleiben, solange tiefergehende Untersuchungen diesen interessanten Punkt noch nicht geklärt haben. Damit soll im Übrigen nicht gesagt werden, dass \textsc{Fourier} selbst den Ausdruck so verstanden habe. Wir möchten eher das Gegenteil annehmen und fast vermuten, dass er über die Existenz oder Nichtexistenz eines solchen bestimmten Zusammenhangs im Ungewissen blieb und absichtlich einer offenen Erklärung zu dem verfänglichen Ausdruck auswich. Überhaupt ist \textsc{Fourier} in diesem Werk auf das Wesen und die Berechnung der imaginären Wurzeln gar nicht eingegangen. Daher bleibt noch ein weites Feld zu bearbeiten.\par
Einem so gewandten Mathematiker, wie \textsc{Fourier} es war, konnte es, einmal im Besitz jenes schönen Satzes --- und nach den von Herrn \textsc{Navier} mitgeteilten Notizen war er dies schon seit sehr langer Zeit ---, nicht schwerfallen, darauf die Organisation der Technik zur numerischen Lösung von Gleichungen zu gründen. Die Entwicklung ist mit großer Vollständigkeit und Ausführlichkeit dargestellt. Geübtere Leser würden vielleicht eine etwas gedrängtere Darstellung und die Streichung mancher Wiederholungen vorziehen. Den weniger Geübten werden die vielen gut gewählten und ausführlich behandelten Beispiele willkommen sein. Jedenfalls sichert dieses Werk dem Namen \textsc{Fourier} auch in diesem Teil der Mathematik einen ehrenvollen Platz, den er in anderen schon längst einnimmt.\par
\par\noindent\hfill\rule{0.30\linewidth}{0.4pt}\hfill\mbox{}\par

\clearpage\SourceLeaf{132}\pdfbookmark[0]{Allgemeine Untersuchungen über die unendliche Reihe}{de-sixth-paper}\hypertarget{de-sixth-paper}{}\zlabel{de-sixth-paper}\thispagestyle{empty}
\begin{center}
ALLGEMEINE UNTERSUCHUNGEN

\medskip
ÜBER DIE UNENDLICHE REIHE
\[
\begin{aligned}&1+\frac{\alpha\beta}{1\mathbin{.}\gamma}x\\
&{}+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\mathbin{.}2\mathbin{.}\gamma(\gamma+1)}xx\\
&{}+\frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\mathbin{.}2\mathbin{.}3\mathbin{.}\gamma(\gamma+1)(\gamma+2)}x^3+\mathrm{usw.}
\end{aligned}
\]
\bigskip
ERSTER TEIL

\bigskip
V O N

\bigskip
CARL FRIEDRICH GAUSS

\bigskip
DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN AM 30. JANUAR 1812 VORGELEGT.

\bigskip
\rule{0.7\linewidth}{0.4pt}

Neuere Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. Bd.~\textsc{ii}.

Göttingen \textsc{mdcccxiii}.

\rule{0.7\linewidth}{0.4pt}
\end{center}

\clearpage\selectlanguage{ngerman}\fancyhead[L]{\small ALLGEMEINE UNTERSUCHUNGEN}
\SourceLeaf{134}
\begin{center}
ALLGEMEINE UNTERSUCHUNGEN

\medskip
ÜBER DIE UNENDLICHE REIHE
\[
\begin{aligned}&1+\frac{\alpha\beta}{1\mathbin{.}\gamma}x\\
&{}+\frac{\alpha(\alpha+1)\beta(\beta+1)}{1\mathbin{.}2\mathbin{.}\gamma(\gamma+1)}xx\\
&{}+\frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\mathbin{.}2\mathbin{.}3\mathbin{.}\gamma(\gamma+1)(\gamma+2)}x^3+\mathrm{usw.}
\end{aligned}
\]
ERSTER TEIL.

\medskip
\rule{0.13\linewidth}{0.4pt}

\medskip
\textit{EINLEITUNG.}

\end{center}
\SixthArticle{1}
Die Reihe, deren Untersuchung wir in dieser Abhandlung unternehmen, kann als Funktion von vier Größen $\alpha,\beta,\gamma,x$ betrachtet werden, die wir ihre \textit{Elemente} nennen werden. Wir unterscheiden sie der Reihe nach als erstes Element $\alpha$, zweites $\beta$, drittes $\gamma$ und viertes $x$. Offenbar lässt sich das erste Element mit dem zweiten vertauschen. Bezeichnen wir also der Kürze halber unsere Reihe mit $F(\alpha,\beta,\gamma,x)$, so gilt $F(\beta,\alpha,\gamma,x)=F(\alpha,\beta,\gamma,x)$.

\SixthArticle{2}
Weist man den Elementen $\alpha,\beta,\gamma$ bestimmte Werte zu, so wird unsere Reihe zu einer Funktion der einzigen Variablen $x$. Diese bricht offenbar nach dem $1-\alpha^{\mathrm{ten}}$ oder $1-\beta^{\mathrm{ten}}$ Glied ab, wenn $\alpha-1$ oder $\beta-1$ eine negative ganze Zahl ist; in den übrigen Fällen setzt sie sich dagegen ins Unendliche fort. Im ersten Fall stellt die Reihe eine rationale algebraische Funktion dar, im zweiten dagegen meistens eine transzendente Funktion. Das dritte Element $\gamma$ darf weder eine negative ganze Zahl noch $=0$ sein, damit wir nicht zu unendlich großen Gliedern gelangen.
\SourceLeaf{135}
\SixthArticle{3}
Die Koeffizienten der Potenzen $x^m$, $x^{m+1}$ in unserer Reihe verhalten sich wie
\[
1+\frac{\gamma+1}{m}+\frac{\gamma}{mm}:1+\frac{\alpha+\beta}{m}+\frac{\alpha\beta}{mm}
\]
und ihr Verhältnis nähert sich daher umso mehr der Einheit, je größer $m$ angenommen wird. Wird also auch dem vierten Element $x$ ein bestimmter Wert zugewiesen, so hängt die Konvergenz oder Divergenz von dessen Beschaffenheit ab. Wird nämlich $x$ ein reeller Wert, positiv oder negativ, kleiner als die Einheit zugewiesen, so wird die Reihe sicher, wenn nicht gleich von Anfang an, so doch nach einem gewissen Abschnitt konvergieren und zu einer endlichen, vollständig bestimmten Summe führen. Dasselbe tritt bei einem imaginären Wert von $x$ der Form $a+b\BareRoot{-1}$ ein, wenn $aa+bb<1$ ist. Dagegen wird die Reihe für einen reellen Wert von $x$, der größer als die Einheit ist, oder für einen imaginären Wert der Form $a+b\BareRoot{-1}$, wenn $aa+bb>1$ ist, notwendig divergieren, wenn nicht sofort, so doch nach einem gewissen Abschnitt, sodass von ihrer \textit{Summe} nicht die Rede sein kann. Schließlich hängt für den Wert $x=1$ (oder allgemeiner für einen Wert der Form $a+b\BareRoot{-1}$, wenn $aa+bb=1$ ist) die Konvergenz oder Divergenz der Reihe von der Beschaffenheit von $\alpha,\beta,\gamma$ selbst ab. Darüber und insbesondere über die Summe der Reihe für $x=1$ werden wir im dritten Abschnitt sprechen.

Es ist daher klar, dass die Untersuchung, soweit unsere Funktion als Summe einer Reihe definiert ist, ihrer Natur nach auf diejenigen Fälle beschränkt ist, in denen die Reihe tatsächlich konvergiert. Es ist also eine unsinnige Frage, welchen Wert die Reihe für einen Wert von $x$ hat, der größer als die Einheit ist. Weiter unten, vom vierten Abschnitt an, werden wir unsere Funktion jedoch auf ein höheres Prinzip gründen, das die allgemeinste Anwendung zulässt.

\SixthArticle{4}
Die Differentiation unserer Reihe, bei der allein das vierte Element $x$ als variabel betrachtet wird, führt auf eine ähnliche Funktion, da offenbar gilt
\[
\frac{\mathrm{d}F(\alpha,\beta,\gamma,x)}{\mathrm{d}x}
=\frac{\alpha\beta}{\gamma}F(\alpha+1,\beta+1,\gamma+1,x)
\]
Dasselbe gilt für wiederholte Differentiationen.

\SixthArticle{5}
Es wird sich lohnen, hier einige Funktionen anzuführen, die sich auf unsere Reihe zurückführen lassen und in der gesamten Analysis sehr häufig gebraucht werden.
\SourceLeaf{136}
\[

\]
wobei das Element $\beta$ beliebig ist.
\[
%
\]
wobei $\omega$ eine unendlich kleine Größe bezeichnet.
\[
%
\]
wobei $e$ die Basis der natürlichen Logarithmen und $k$ eine unendlich große Zahl bezeichnet.
\[
%
\]
wobei $k$, $k^{\prime}$ unendlich große Zahlen bezeichnen.
\[
%
\]

\SourceLeaf{137}
\SixthArticle{6}
Die vorangehenden Funktionen sind algebraische Funktionen sowie transzendente Funktionen, die von den Logarithmen und dem Kreis abhängen. Keineswegs jedoch unternehmen wir unsere \textit{allgemeine} Untersuchung um \textit{dieser} willen, sondern vielmehr, um die Theorie der höheren transzendenten Funktionen voranzubringen, von denen unsere Reihe eine sehr umfangreiche Klasse umfasst. Dazu gehören unter unendlich vielen anderen die Koeffizienten, die entstehen, wenn die Funktion $(aa+bb-2ab\cos\varphi)^{-n}$ in eine Reihe nach den Kosinus der Winkel $\varphi$, $2\varphi$, $3\varphi$ usw. entwickelt wird. Über diese werden wir bei anderer Gelegenheit \textit{im Besonderen} ausführlicher sprechen. Diese Koeffizienten lassen sich auf mehrere Arten auf die Form unserer Reihe zurückführen. Setzen wir nämlich
\[
(aa+bb-2ab\cos\varphi)^{-n}=\Omega=A+2A^{\prime}\cos\varphi+2A^{\prime\prime}\cos2\varphi+2A^{\prime\prime\prime}\cos3\varphi+\mbox{usw.}
\]
so haben wir \textit{erstens}
\[

\]
\begin{center}usw.\end{center}
Betrachtet man nämlich $aa+bb-2ab\cos\varphi$ als Produkt aus $a-br$ und $a-br^{-1}$ (wobei $r$ die Größe $\cos\varphi+\sin\varphi.\BareRoot{-1}$ bezeichnet), so wird $\Omega$ gleich dem Produkt
\[
%
\]
Da dieses Produkt mit
\[
A+A^{\prime}(r+r^{-1})+A^{\prime\prime}(rr+r^{-2})+A^{\prime\prime\prime}(r^3+r^{-3})
\]
identisch sein muss, ergeben sich die oben angegebenen Werte unmittelbar.

Ferner haben wir \textit{zweitens}
\SourceLeaf{138}
\[
%
\]
\begin{center}usw.\end{center}
Diese Werte ergeben sich leicht aus
\[
\Omega(aa+bb)^n=1+n(r+r^{-1})\frac{ab}{aa+bb}+\frac{n(n+1)}{1\mathbin{.}2}(r+r^{-1})^2\frac{aabb}{(aa+bb)^2}+\mathrm{usw.}
\]
\Needspace{10\baselineskip}
\textit{Drittens} gilt
\[
%
\]
\begin{center}usw.\end{center}
Jene und diese Werte ergeben sich leicht aus
\[
%
\]
\begin{center}\rule{.23\linewidth}{.4pt}\end{center}

\par\Needspace{14\baselineskip}
\SourceLeaf{139}
\begin{center}\textit{ERSTER ABSCHNITT.}\\[4pt]
\textit{Beziehungen zwischen benachbarten Funktionen:}\end{center}
\SixthArticle{7}
Wir nennen eine \textit{Funktion} zu $F(\alpha,\beta,\gamma,x)$ \textit{benachbart}, wenn sie daraus entsteht, indem das erste, zweite oder dritte Element um eins vergrößert oder verkleinert wird, während die drei übrigen Elemente unverändert bleiben. Die ursprüngliche Funktion $F(\alpha,\beta,\gamma,x)$ liefert somit sechs benachbarte Funktionen; zwischen je zweien von ihnen und der ursprünglichen Funktion selbst besteht eine sehr einfache lineare Gleichung. Diese fünfzehn Gleichungen stellen wir hier zusammen, wobei wir der Kürze halber das vierte Element, das stets als $=x$ mitzudenken ist, weglassen und die ursprüngliche Funktion einfach mit $F$ bezeichnen.
\[

\]
\SixthArticle{8}
Nun zum Beweis dieser Formeln. Setzt man
\[
\frac{(\alpha+1)(\alpha+2)\mathinner{.\,.\,.}(\alpha+m-1)\beta(\beta+1)\mathinner{.\,.\,.\,.\,.}(\beta+m-2)}{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}m\mathbin{.}\gamma(\gamma+1)\mathinner{.\,.\,.\,.\,.}(\gamma+m-1)}=M
\]
\SourceLeaf{140}
so ist der Koeffizient der Potenz $x^m$
\[
%
\]
der Koeffizient der Potenz $x^{m-1}$ in $F(\alpha+1,\beta,\gamma)$ dagegen, oder der Koeffizient der Potenz $x^m$ in $xF(\alpha+1,\beta,\gamma)$,
\[
=m(\gamma+m-1)M
\]
Daraus folgt unmittelbar die Richtigkeit der Formeln 5 und 3. Vertauscht man $\alpha$ mit $\beta$, so entsteht aus 5 die Formel 12 und aus diesen beiden durch Elimination 2. Ebenso entsteht durch dieselbe Vertauschung aus 3 die Formel 6; die Verbindung von 6 und 12 ergibt 9, daraus entsteht durch Vertauschung 14, und die Verbindung dieser beiden ergibt 7. Schließlich erhält man aus 2 und 6 die Formel 1 und daraus durch Vertauschung 10. Die Formel 8 lässt sich ähnlich wie oben die Formeln 5 und 3 durch Betrachtung der Koeffizienten herleiten (auf dieselbe Weise ließen sich, wenn man wollte, \textit{alle} 15 Formeln gewinnen), oder eleganter aus den bereits bekannten auf folgende Weise. Ersetzt man in Formel 5 das Element $\alpha$ durch $\alpha-1$ und $\gamma$ durch $\gamma+1$, so ergibt sich
\[
0=(\gamma-\alpha+1)F(\alpha-1,\beta,\gamma+1)+(\alpha-1)F(\alpha,\beta,\gamma+1)-\gamma F(\alpha-1,\beta,\gamma)
\]
Ersetzt man dagegen in Formel 9 nur $\gamma$ durch $\gamma+1$, so ergibt sich
\[
\begin{aligned}0={}&(\alpha-1-(\gamma-\beta)x)F(\alpha,\beta,\gamma+1)\\
&{}+(\gamma-\alpha+1)F(\alpha-1,\beta,\gamma+1)-\gamma(1-x)F(\alpha,\beta,\gamma)\end{aligned}
\]
Durch Subtraktion dieser Formeln entsteht unmittelbar 8 und daraus durch Vertauschung 13. Aus 1 und 8 ergibt sich 4 und daraus durch Vertauschung 11. Schließlich wird aus 8 und 9 die Formel 15 hergeleitet.
\SixthArticle{9}
Sind $\alpha^{\prime}-\alpha$, $\beta^{\prime}-\beta$, $\gamma^{\prime}-\gamma$ sowie $\alpha^{\prime\prime}-\alpha$, $\beta^{\prime\prime}-\beta$, $\gamma^{\prime\prime}-\gamma$ ganze Zahlen (positiv oder negativ), so kann man von der Funktion $F(\alpha,\beta,\gamma)$ zur Funktion $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$ und ebenso von dieser bis zur Funktion $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$ durch eine Folge ähnlicher Funktionen übergehen, von denen jede ihrer Vorgängerin und Nachfolgerin benachbart ist. Dazu wird zuerst ein Element, etwa $\alpha$, fortlaufend um eins verändert, bis man von $F(\alpha,\beta,\gamma)$ zu $F(\alpha^{\prime},\beta,\gamma)$ gelangt ist; dann wird das zweite Element verändert, bis\SourceLeaf{141}
$F(\alpha^{\prime},\beta^{\prime},\gamma)$ erreicht ist, und schließlich das dritte, bis $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$ erreicht ist; und ebenso geht man von dieser bis zu $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$ über. Da es nach Artikel 7 lineare Gleichungen zwischen der ersten, zweiten und dritten Funktion und allgemein zwischen je drei aufeinanderfolgenden Funktionen dieser Folge gibt, sieht man leicht, dass sich daraus durch Elimination eine lineare Gleichung zwischen den Funktionen $F(\alpha,\beta,\gamma)$, $F(\alpha^{\prime},\beta^{\prime},\gamma^{\prime})$, $F(\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime})$ herleiten lässt. Daher lässt sich, allgemein gesprochen, aus zwei Funktionen, deren erste drei Elemente sich um ganze Zahlen unterscheiden, jede andere Funktion mit derselben Eigenschaft ableiten, sofern das vierte Element dasselbe bleibt. Hier genügt es uns jedoch, diese bemerkenswerte Wahrheit allgemein festgestellt zu haben; wir verweilen hier nicht bei Abkürzungen, durch die sich die dazu nötigen Operationen möglichst kurz gestalten lassen.
\SixthArticle{10}
Es seien zum Beispiel die Funktionen
\[
F(\alpha,\beta,\gamma),\ F(\alpha+1,\beta+1,\gamma+1),\ F(\alpha+2,\beta+2,\gamma+2)
\]
gegeben, zwischen denen eine lineare Gleichung gefunden werden soll. Verbinden wir sie durch benachbarte Funktionen auf folgende Weise:
\[
\begin{array}{rl}
F(\alpha,\varbeta,\gamma)&=F
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta,\gamma)&=F^{\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta+1,\gamma)&=F^{\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+1,\varbeta+1,\gamma+1)&=F^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+1,\gamma+1)&=F^{\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+2,\gamma+1)&=F^{\prime\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rl}
F(\alpha+2,\varbeta+2,\gamma+2)&=F^{\prime\prime\prime\prime\prime\prime}
\end{array}
\]
Wir haben somit fünf lineare Gleichungen (aus den Formeln 6, 13, 5 des Artikels 7):
\[
\begin{array}{rcl}
\mathrm{I.}&0=&(\gamma-\alpha-1)F-(\gamma-\alpha-1-\varbeta)F^{\prime}-\varbeta(1-x)F^{\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{II.}&0=&\gamma F^{\prime}-\gamma(1-x)F^{\prime\prime}-(\gamma-\alpha-1)xF^{\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{III.}&0=&\gamma F^{\prime\prime}-(\gamma-\alpha-1)F^{\prime\prime\prime}-(\alpha+1)F^{\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{IV.}&0=&(\gamma-\alpha-1)F^{\prime\prime\prime}-(\gamma-\alpha-2-\varbeta)F^{\prime\prime\prime\prime}-(\varbeta+1)(1-x)F^{\prime\prime\prime\prime\prime}
\end{array}
\]
\[
\begin{array}{rcl}
\mathrm{V.}&0=&(\gamma+1)F^{\prime\prime\prime\prime}-(\gamma+1)(1-x)F^{\prime\prime\prime\prime\prime}-(\gamma-\alpha-1)xF^{\prime\prime\prime\prime\prime\prime}
\end{array}
\]
Aus I und II ergibt sich durch Elimination von $F^{\prime}$

\SourceLeaf{142}
\[
\mathrm{VI.}\quad 0=\gamma F-\gamma(1-x)F^{\prime\prime}-(\gamma-\alpha-\varbeta-1)xF^{\prime\prime\prime}
\]
Hieraus und aus III ergibt sich durch Elimination von $F^{\prime\prime}$
\[
\mathrm{VII.}\quad 0=\gamma F-(\gamma-\alpha-1-\varbeta x)F^{\prime\prime\prime}-(\alpha+1)(1-x)F^{\prime\prime\prime\prime}
\]
Ferner ergibt sich aus IV und V durch Elimination von $F^{\prime\prime\prime\prime\prime}$
\[
\mathrm{VIII.}\quad 0=(\gamma+1)F^{\prime\prime\prime}-(\gamma+1)F^{\prime\prime\prime\prime}+(\varbeta+1)xF^{\prime\prime\prime\prime\prime\prime}
\]
Hieraus und aus VII ergibt sich durch Elimination von $F^{\prime\prime\prime\prime}$
\[
\begin{aligned}&\mathrm{IX.}\quad 0=\gamma(\gamma+1)F\\&{}-(\gamma+1)(\gamma-(\alpha+\varbeta+1)x)F^{\prime\prime\prime}\\&{}-(\alpha+1)(\varbeta+1)x(1-x)F^{\prime\prime\prime\prime\prime\prime}\end{aligned}
\]

\SixthArticle{11}
Wollten wir alle Beziehungen zwischen je drei Funktionen $F(\alpha,\beta,\gamma)$, $F(\alpha+\lambda,\beta+\mu,\gamma+\nu)$, $F(\alpha+\lambda^{\prime},\beta+\mu^{\prime},\gamma+\nu^{\prime})$, in denen $\lambda,\mu,\nu,\lambda^{\prime},\mu^{\prime},\nu^{\prime}$ entweder $=0$ oder $=+1$ oder $=-1$ sind, erschöpfend aufstellen, so würde die Anzahl der Formeln auf 325 steigen. Eine solche Sammlung, wenigstens der einfacheren dieser Formeln, wäre nicht nutzlos. Hier möge es jedoch genügen, nur einige angegeben zu haben, die jeder ohne Mühe entweder aus den Formeln des Artikels 7 oder, wenn er es vorzieht, auf ähnliche Weise beweisen kann, wie die ersten beiden von jenen in Artikel 8 hergeleitet wurden.
\[
\begin{aligned}&[16]\quad F(\alpha,\beta,\gamma)-F(\alpha,\beta,\gamma-1)\\&{}=-\frac{\alpha\beta x}{\gamma(\gamma-1)}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[17]\quad F(\alpha,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{\alpha x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[18]\quad F(\alpha+1,\beta,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{\beta x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[19]\quad F(\alpha,\beta+1,\gamma+1)-F(\alpha,\beta,\gamma)\\&{}=\frac{\alpha(\gamma-\beta)x}{\gamma(\gamma+1)}F(\alpha+1,\beta+1,\gamma+2)
\end{aligned}
\]
\[
\begin{aligned}&[20]\quad F(\alpha+1,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\&{}=\frac{\beta(\gamma-\alpha)x}{\gamma(\gamma+1)}F(\alpha+1,\beta+1,\gamma+2)
\end{aligned}
\]
\[
\begin{aligned}&[21]\quad F(\alpha-1,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{(\alpha-\beta-1)x}{\gamma}F(\alpha,\beta+1,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[22]\quad F(\alpha+1,\beta-1,\gamma)-F(\alpha,\beta,\gamma)\\&{}=\frac{(\beta-\alpha-1)x}{\gamma}F(\alpha+1,\beta,\gamma+1)
\end{aligned}
\]
\[
\begin{aligned}&[23]\quad F(\alpha-1,\beta+1,\gamma)-F(\alpha+1,\beta-1,\gamma)\\&{}=\frac{(\alpha-\beta)x}{\gamma}F(\alpha+1,\beta+1,\gamma+1)
\end{aligned}
\]
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\SourceLeaf{143}
\par\Needspace{9\baselineskip}\pdfbookmark[1]{Kettenbrüche}{de-sixth-section-2}\begin{center}\textbf{\textit{ZWEITER ABSCHNITT.}}\\[6pt]\textbf{\textit{Kettenbrüche.}}\end{center}
\SixthArticle{12}
Bezeichnet man
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}\quad\hbox{mit}\quad G(\alpha,\beta,\gamma,x)
\]
so ergibt sich
\[
\frac{F(\alpha+1,\beta,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}=\frac{F(\beta,\alpha+1,\gamma+1,x)}{F(\beta,\alpha,\gamma,x)}=G(\beta,\alpha,\gamma,x)
\]
und daher durch Division der Gleichung 19 durch $F(\alpha,\beta+1,\gamma+1,x)$
\[
1-\frac{1}{G(\alpha,\beta,\gamma,x)}=\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,G(\beta+1,\alpha,\gamma+1,x)
\]
oder
\[
[24]\qquad G(\alpha,\beta,\gamma,x)=\cfrac{1}{1-\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,G(\beta+1,\alpha,\gamma+1,x)}
\]
und da ebenso
\[
G(\beta+1,\alpha,\gamma+1,x)=\cfrac{1}{1-\frac{(\beta+1)(\gamma+1-\alpha)}{(\gamma+1)(\gamma+2)}x\,G(\alpha+1,\beta+1,\gamma+2,x)}
\]
usw. gilt, ergibt sich für $G(\alpha,\beta,\gamma,x)$ der Kettenbruch
\[
[25]\qquad\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\cfrac{ax}{1-\cfrac{bx}{1-\cfrac{cx}{1-\cfrac{dx}{1-\hbox{usw.}}}}}}
\]
wobei
\[
\begin{array}{ll}
a=\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}&b=\frac{(\beta+1)(\gamma+1-\alpha)}{(\gamma+1)(\gamma+2)}\\[6pt]
c=\frac{(\alpha+1)(\gamma+1-\beta)}{(\gamma+2)(\gamma+3)}&d=\frac{(\beta+2)(\gamma+2-\alpha)}{(\gamma+3)(\gamma+4)}\\[6pt]
e=\frac{(\alpha+2)(\gamma+2-\beta)}{(\gamma+4)(\gamma+5)}&f=\frac{(\beta+3)(\gamma+3-\alpha)}{(\gamma+5)(\gamma+6)}
\end{array}
\]
usw.; das Fortsetzungsgesetz ist offensichtlich.

Ferner folgt aus den Gleichungen 17, 18, 21, 22
\SourceLeaf{144}
\[
\begin{array}{rl}
[26]&\frac{F(\alpha,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{\alpha x}{\gamma}G(\beta+1,\alpha,\gamma,x)}\\[12pt]
[27]&\frac{F(\alpha+1,\beta,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{\beta x}{\gamma}G(\alpha+1,\beta,\gamma,x)}\\[12pt]
[28]&\frac{F(\alpha-1,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{(\alpha-\beta-1)x}{\gamma}G(\beta+1,\alpha-1,\gamma,x)}\\[12pt]
[29]&\frac{F(\alpha+1,\beta-1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}=\cfrac{1}{1-\frac{(\beta-\alpha-1)x}{\gamma}G(\alpha+1,\beta-1,\gamma,x)}
\end{array}
\]
Setzt man hierin für die Funktion $G$ ihre Werte als Kettenbrüche ein, so ergeben sich ebenso viele neue Kettenbrüche.

Im Übrigen ist von selbst klar, dass der Kettenbruch in Formel 25 abbricht, wenn eine der Zahlen $\alpha,\beta,\gamma-\alpha,\gamma-\beta$ eine negative ganze Zahl ist, andernfalls aber ins Unendliche fortläuft.
\SixthArticle{13}
Die im vorigen Artikel hergeleiteten Kettenbrüche sind von größter Bedeutung, und man kann behaupten, dass die Analysten bisher kaum Kettenbrüche mit einem offensichtlichen Fortsetzungsgesetz gefunden haben, die nicht als Sonderfälle in unseren enthalten sind. Besonders bemerkenswert ist der Fall, in dem in Formel 25 $\beta=0$ gesetzt wird. Daraus folgt $F(\alpha,\beta,\gamma,x)=1$ und somit, wenn man $\gamma-1$ für $\gamma$ schreibt,
\[
\begin{aligned}
{}[30]\quad F(\alpha,1,\gamma)&=1+\frac{\alpha}{\gamma}x+\frac{\alpha(\alpha+1)}{\gamma(\gamma+1)}xx\\&{}+\frac{\alpha(\alpha+1)(\alpha+2)}{\gamma(\gamma+1)(\gamma+2)}x^3+\hbox{usw.}\\[9pt]
&=\cfrac{1}{1-\cfrac{ax}{1-\cfrac{bx}{1-\cfrac{cx}{1-\cfrac{dx}{1-\hbox{usw.}}}}}}
\end{aligned}
\]
wobei
\[
\begin{array}{ll}
a=\frac{\alpha}{\gamma}&b=\frac{\gamma-\alpha}{\gamma(\gamma+1)}\\[6pt]
c=\frac{(\alpha+1)\gamma}{(\gamma+1)(\gamma+2)}&d=\frac{2(\gamma+1-\alpha)}{(\gamma+2)(\gamma+3)}\\[6pt]
e=\frac{(\alpha+2)(\gamma+1)}{(\gamma+3)(\gamma+4)}&f=\frac{3(\gamma+2-\alpha)}{(\gamma+4)(\gamma+5)}
\end{array}
\]
\begin{center}usw.\end{center}

\SourceLeaf{145}
\SixthArticle{14}

Es wird sich lohnen, hier einige Sonderfälle anzuführen. Setzt man $t=1$, $\beta=1$ in Formel I des Artikels 5, so ergibt sich
\[
[31]\qquad
(1+u)^n=
\cfrac{1}{1-\cfrac{nu}{1+\cfrac{\frac{n+1}{2}u}{1-\cfrac{\frac{n-1}{2\cdot3}u}{1+\cfrac{\frac{2(n+2)}{3\cdot4}u}{1-\cfrac{\frac{2(n-2)}{4\cdot5}u}{1+\mathrm{usw.}}}}}}}
\]

Aus den Formeln VI, VII des Artikels 5 folgt
\[
[32]\qquad
\log(1+t)=
\cfrac{t}{1+\cfrac{\frac12t}{1+\cfrac{\frac16t}{1+\cfrac{\frac26t}{1+\cfrac{\frac2{10}t}{1+\cfrac{\frac3{10}t}{1+\cfrac{\frac3{14}t}{1+\mathrm{usw.}}}}}}}}
\]
\[
[33]\qquad
\log\cfrac{1+t}{1-t}=
\cfrac{2t}{1-\cfrac{\frac13tt}{1-\cfrac{\frac{2\cdot2}{3\cdot5}tt}{1-\cfrac{\frac{3\cdot3}{5\cdot7}tt}{1-\cfrac{\frac{4\cdot4}{7\cdot9}tt}{1-\mathrm{usw.}}}}}}
\]
Ersetzt man hier die Zeichen $-$ durch $+$, so erhält man einen Kettenbruch für den Arkustangens von $t$.
\par
Ferner haben wir
\[
[34]\qquad
e^t=
\cfrac{1}{1-\cfrac{t}{1+\cfrac{\frac13t}{1-\cfrac{\frac16t}{1+\cfrac{\frac16t}{1-\cfrac{\frac1{10}t}{1+\cfrac{\frac1{10}t}{1-\mathrm{usw.}}}}}}}}
\]
\SourceLeaf{146}
\[
[35]\qquad
t=
\cfrac{\sin t\cos t}{1-\cfrac{\frac{1\cdot2}{1\cdot3}\sin t^2}{1-\cfrac{\frac{1\cdot2}{3\cdot5}\sin t^2}{1-\cfrac{\frac{3\cdot4}{5\cdot7}\sin t^2}{1-\cfrac{\frac{3\cdot4}{7\cdot9}\sin t^2}{1-\cfrac{\frac{5\cdot6}{9\cdot11}\sin t^2}{1-\mathrm{usw.}}}}}}}
\]

Setzt man $\alpha=3$, $\gamma=\frac52$ in Formel 30, so ergibt sich unmittelbar der in Artikel 90 der \textit{Theoria motus corporum coelestium} angegebene Kettenbruch. Dort wurden zwei weitere Kettenbrüche angeführt, deren Herleitung bei dieser Gelegenheit nachzuliefern angemessen erschien. Setzt man
\[
Q=1-\cfrac{\frac{5\cdot8}{7\cdot9}x}{1-\cfrac{\frac{1\cdot4}{9\cdot11}x}{1-\frac{7\cdot10}{11\cdot13}x\ \mathrm{usw.}}}
\]
so ergibt sich an der angeführten Stelle $\displaystyle x-\xi=\cfrac{x}{1+\frac{2x}{35Q}}=\frac{xQ}{Q+\frac2{35}x}$ und daher
\[
\xi=\frac{\frac2{35}xx}{Q+\frac2{35}x}
\]
Dies ist die erste Formel; die zweite wird auf folgende Weise hergeleitet. Setzt man
\[
R=1-\cfrac{\frac{1\cdot4}{7\cdot9}x}{1-\cfrac{\frac{5\cdot8}{9\cdot11}x}{1-\cfrac{\frac{3\cdot6}{11\cdot13}x}{1-\frac{7\cdot10}{13\cdot15}x\ \mathrm{usw.}}}}
\]
so ergibt sich nach Formel 25
\[
\frac1R=G(\frac12,\frac32,\frac72,x),
\qquad\mbox{und}\qquad
\frac1Q=G(\frac52,-\frac12,\frac72,x)
\]
Daraus folgt
\SourceLeaf{147}
\[
\begin{array}{rcl}
RF(\frac12,\frac52,\frac92,x)&=&F(\frac12,\frac32,\frac72,x)\\[4pt]
QF(\frac52,\frac12,\frac92,x)&=&F(\frac52,-\frac12,\frac72,x)
\end{array}
\]
oder, wenn das erste Element mit dem zweiten vertauscht wird,
\[
QF(\frac12,\frac52,\frac92,x)=F(-\frac12,\frac52,\frac72,x)
\]
\par
Nach Gleichung 21 haben wir aber
\[
F(-\frac12,\frac52,\frac72,x)-F(\frac12,\frac32,\frac72,x)
=-\frac47xF(\frac12,\frac52,\frac92,x)
\]
Daraus folgt $Q=R-\frac47x$. Setzt man diesen Wert in die oben angegebene Formel ein, so erhält man
\[
\xi=\frac{\frac2{35}xx}{R-\frac{18}{35}x}
\]
Dies ist die zweite Formel.
\par
Setzt man in Formel 30 $\alpha=\frac mn$, $x=-\gamma nt$, so ergibt sich für einen unendlich großen Wert von $\gamma$
\[
\begin{aligned}
{}[36]\qquad F(\frac mn,1,\gamma,-\gamma nt)
&=1-mt+m(m+n)tt\\&{}-m(m+n)(m+2n)t^3+\mathrm{usw.}\\[8pt]
&=\displaystyle\cfrac{1}{1+\cfrac{mt}{1+\cfrac{nt}{1+\cfrac{(m+n)t}{1+\cfrac{2nt}{1+\cfrac{(m+2n)t}{1+3nt\ \mathrm{usw.}}}}}}}
\end{aligned}
\]
\begin{center}\rule{0.27\textwidth}{0.4pt}\end{center}

\par\Needspace{9\baselineskip}\pdfbookmark[1]{Über die Summe der Reihe}{de-sixth-section-3}\begin{center}
\textit{DRITTER ABSCHNITT.}\\[6pt]
\textit{Über die Summe unserer Reihe, wenn das vierte Element $=1$ gesetzt wird, wobei zugleich einige andere}\\
\textit{transzendente Funktionen untersucht werden.}\\[6pt]
\end{center}
\SixthArticle{15}

Sind die Elemente $\alpha,\beta,\gamma$ sämtlich positive Größen, so sind alle Koeffizienten der Potenzen des vierten Elements $x$ positiv. Ist dagegen das eine oder andere dieser Elemente negativ, so haben wenigstens von irgendeiner Potenz $x^m$ an alle Koeffizienten dasselbe Vorzeichen, sofern $m$ größer als der absolute Wert des größten negativen Elements gewählt wird. Daraus ergibt sich ferner unmittelbar, dass die Summe der Reihe für
\SourceLeaf{148}
$x=1$ nur dann endlich sein kann, wenn die Koeffizienten wenigstens von einem gewissen Glied an gegen Null abnehmen, oder, um in der bei den Analysten üblichen Weise zu sprechen, wenn der Koeffizient des Gliedes $x^{\infty}$ $=0$ ist. Wir werden nun, und zwar mit voller Strenge zugunsten derjenigen, die den strengen Methoden der alten Geometer den Vorzug geben, zeigen,

\Needspace{14\baselineskip}
\textit{erstens}, dass die Koeffizienten (sofern die Reihe nicht abbricht) ins Unendliche wachsen, wenn $\alpha+\beta-\gamma-1$ eine positive Größe ist;

\textit{zweitens}, dass die Koeffizienten sich stetig einer endlichen Grenze nähern, wenn $\alpha+\beta-\gamma-1=0$ ist;

\textit{drittens}, dass die Koeffizienten gegen Null abnehmen, wenn $\alpha+\beta-\gamma-1$ eine negative Größe ist;

\textit{viertens}, dass die Summe unserer Reihe für $x=1$ trotz der Konvergenz im dritten Fall unendlich ist, wenn $\alpha+\beta-\gamma$ eine positive Größe oder $=0$ ist;

\textit{fünftens}, dass die Summe dagegen \textit{endlich} ist, wenn $\alpha+\beta-\gamma$ eine negative Größe ist.

\SixthArticle{16}
Wir werden diese Untersuchung allgemeiner auf eine unendliche Reihe $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ usw. anwenden, die so gebildet ist, dass die Quotienten $\frac{M^{\prime}}{M},\frac{M^{\prime\prime}}{M^{\prime}},\frac{M^{\prime\prime\prime}}{M^{\prime\prime}}$ usw. jeweils die Werte des Bruchs
\[
\frac{t^{\lambda}+At^{\lambda-1}+Bt^{\lambda-2}+Ct^{\lambda-3}+\mathrm{usw.}}
{t^{\lambda}+at^{\lambda-1}+bt^{\lambda-2}+ct^{\lambda-3}+\mathrm{usw.}}
\]
für $t=m$, $t=m+1$, $t=m+2$ usw. sind. Der Kürze halber werden wir den Zähler dieses Bruchs mit $P$, den Nenner mit $p$ bezeichnen. Außerdem werden wir voraussetzen, dass $P,p$ nicht identisch sind, also die Differenzen $A-a,B-b,C-c$ usw. nicht sämtlich zugleich verschwinden.

I. Ist von den Differenzen $A-a,B-b,C-c$ usw. die erste, die nicht verschwindet, positiv, so lässt sich eine Grenze $l$ angeben, nach deren Überschreitung durch den Wert von $t$ die Werte der Funktionen $P$ und $p$ gewiss stets positiv werden und $P>p$ gilt. Dies tritt offenbar ein, wenn als $l$ die größte reelle Wurzel der Gleichung $p(P-p)=0$ genommen wird; hat diese Gleichung aber überhaupt keine reellen Wurzeln, so gilt jene Eigenschaft für alle Werte von $t$. Daher sind in der Reihe $\frac{M^{\prime}}{M},\frac{M^{\prime\prime}}{M^{\prime}},\frac{M^{\prime\prime\prime}}{M^{\prime\prime}}$ usw. wenigstens nach einem gewissen Abschnitt, wenn nicht von Anfang an, alle Glieder positiv und größer als die Einheit. Wird also keines $=0$ oder unendlich groß, so ist klar, dass
\SourceLeaf{149}
\textit{die Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., wenn nicht von Anfang an, so doch nach einem gewissen Abschnitt, lauter Glieder desselben Vorzeichens besitzt, die stetig wachsen.}

Ist in gleicher Weise von den Differenzen $A-a,B-b,C-c$ usw. die erste, die nicht verschwindet, negativ, so besitzt die Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., wenn nicht von Anfang an, so doch nach einem gewissen Abschnitt, lauter Glieder desselben Vorzeichens, die stetig abnehmen.

II. Sind nun die Koeffizienten $A,a$ ungleich, so werden die Glieder der Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw. je nachdem, ob die Differenz $A-a$ positiv oder negativ ist, über alle Grenzen wachsen oder gegen Null abnehmen. Wir beweisen dies folgendermaßen. Ist $A-a$ eine positive Größe, so nehme man eine ganze Zahl $h$ so, dass $h(A-a)>1$ wird, und setze $\frac{M^h}{m}=N$, $\frac{M^{\prime h}}{m+1}=N^{\prime}$, $\frac{M^{\prime\prime h}}{m+2}=N^{\prime\prime}$, $\frac{M^{\prime\prime\prime h}}{m+3}=N^{\prime\prime\prime}$ usw. sowie $tP^h=Q$, $(t+1)p^h=q$. Dann sind offenbar $\frac{N^{\prime}}{N},\frac{N^{\prime\prime}}{N^{\prime}},\frac{N^{\prime\prime\prime}}{N^{\prime\prime}}$ usw. die Werte des Bruchs $\frac{Q}{q}$, wenn $t=m$, $t=m+1$, $t=m+2$ usw. gesetzt wird; $Q,q$ selbst sind dagegen algebraische Funktionen folgender Form:
\[
\begin{array}{l}
Q=t^{\lambda h+1}+hAt^{\lambda h}+\mathrm{usw.}\\
q=t^{\lambda h+1}+(ha+1)t^{\lambda h}+\mathrm{usw.}
\end{array}
\]
Da nach Voraussetzung die Differenz $hA-(ha+1)$ eine positive Größe ist, werden die Glieder der Reihe $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ usw., wenn nicht von Anfang an, so doch nach einem gewissen Abschnitt, stetig wachsen (nach \textsc{i}). Daher müssen die Glieder der Reihe $mN,(m+1)N^{\prime},(m+2)N^{\prime\prime}$, $(m+3)N^{\prime\prime\prime}$ usw. über alle Grenzen wachsen, und folglich auch die Glieder der Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., deren Potenzen mit dem Exponenten $h$ jenen Gliedern gleich sind. Q.~E.~P.

Ist $A-a$ eine negative Größe, so muss man eine ganze Zahl $h$ so wählen, dass $h(a-A)$ größer als $1$ wird. Dann werden durch ähnliche Schlüsse die Glieder der Reihe
\[
mM^h,\quad (m+1)M^{\prime h},\quad (m+2)M^{\prime\prime h},\quad (m+3)M^{\prime\prime\prime h}\quad\mathrm{usw.}
\]
nach einem gewissen Abschnitt stetig abnehmen. Daher müssen die Glieder der Reihe $M^h$, $M^{\prime h},M^{\prime\prime h}$ usw. und somit auch die Glieder von $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ usw. gegen Null abnehmen. Q.~E.~S.

III. Sind dagegen die ersten Koeffizienten $A,a$ gleich, so werden sich die Glieder der Reihe $M,\allowbreak M^{\prime},\allowbreak M^{\prime\prime},\allowbreak M^{\prime\prime\prime}$ usw. stetig einer endlichen Grenze nähern. Wir beweisen dies folgendermaßen. Wir nehmen zunächst an, dass die Glieder der Reihe nach einem gewissen Abschnitt stetig wachsen, dass also von den Differenzen $B-b,C-c$ usw. die erste, die nicht verschwindet,
\SourceLeaf{150}
positiv ist. Es sei $h$ eine ganze Zahl, für die $h+b-B$ eine positive Größe wird, und man setze
\[
M\left(\frac{m}{m-1}\right)^h=N,\quad
M^{\prime}\left(\frac{m+1}{m}\right)^h=N^{\prime},\quad
M^{\prime\prime}\left(\frac{m+2}{m+1}\right)^h=N^{\prime\prime}\quad\mathrm{usw.}
\]
und $(tt-1)^hP=Q,\ t^{2h}p=q$, sodass $\frac{N^{\prime}}{N},\frac{N^{\prime\prime}}{N^{\prime}}$ usw. die Werte des Bruchs $\frac{Q}{q}$ sind, wenn $t=m,\ t=m+1$ usw. gesetzt wird. Da nun
\[
\begin{array}{l}
Q=t^{\lambda+2h}+At^{\lambda+2h-1}+(B-h)t^{\lambda+2h-2}\quad\mathrm{usw.}\\
q=t^{\lambda+2h}+At^{\lambda+2h-1}+bt^{\lambda+2h-2}\quad\mathrm{usw.}
\end{array}
\]
gilt und nach Voraussetzung $B-h-b$ eine negative Größe ist, werden die Glieder der Reihe $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ usw. wenigstens nach einem gewissen Abschnitt stetig abnehmen. Daher können die Glieder der Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., die jeweils stets kleiner als jene sind, während ihres stetigen Wachstums sich nur einer endlichen Grenze nähern. Q.~E.~P.

Nehmen die Glieder der Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw. nach einem gewissen Abschnitt stetig ab, so muss für $h$ eine ganze Zahl gewählt werden, für die $h+B-b$ eine positive Größe ist. Durch ganz ähnliche Schlüsse wird sich zeigen lassen, dass die Glieder der Reihe
\[
M\left(\frac{m-1}{m}\right)^h,\quad
M^{\prime}\left(\frac{m}{m+1}\right)^h,\quad
M^{\prime\prime}\left(\frac{m+1}{m+2}\right)^h\quad\mathrm{usw.}
\]
nach einem gewissen Abschnitt stetig wachsen. Daher können die Glieder der Reihe $M,M^{\prime},M^{\prime\prime}$ usw., die jeweils stets größer als jene sind, während ihrer stetigen Abnahme notwendig nur gegen eine endliche Grenze abnehmen. Q.~E.~S.

IV. Was schließlich die \textit{Summe} der Reihe mit den Gliedern $M,M^{\prime},$ $M^{\prime\prime},M^{\prime\prime\prime}$ usw. in dem Fall betrifft, dass diese gegen Null abnehmen, so nehmen wir zunächst an, dass $A-a$ zwischen $0$ und $-1$ liegt, dass also $A+1-a$ entweder eine positive Größe oder $=0$ ist. Es sei $h$ eine positive ganze Zahl, und zwar beliebig in dem Fall, dass $A+1-a$ eine positive Größe ist, oder so gewählt, dass sie die Größe $h+m+A+B-b$ positiv macht, wenn $A+1-a=0$ ist. Dann ist
\[
\begin{array}{l}
P(t-(m+h-1))=t^{\lambda+1}+(A+1-m-h)t^\lambda\\\qquad{}+(B-A(m+h-1))t^{\lambda-1}\quad\mathrm{usw.}\\
p(t-(m+h))=t^{\lambda+1}+(a-m-h)t^\lambda\\\qquad{}+(b-a(m+h))t^{\lambda-1}\quad\mathrm{usw.}
\end{array}
\]
wobei entweder $A+1-m-h-(a-m-h)$ eine positive Größe sein wird oder, wenn diese $=0$ wird, wenigstens $B-A(m+h-1)-(b-a(m+h))$ positiv sein wird. Daher lässt sich (nach \textsc{i}) für die Größe $t$ ein Wert $l$ angeben, nach dessen Überschreitung die Werte des Bruchs $\frac{P(t-(m+h-1))}{p(t-(m+h))}$ stets positiv und größer als die Einheit werden. Es sei $n$ eine ganze Zahl,
\SourceLeaf{151}
die größer als $l$ und zugleich größer als $h$ ist, und die Glieder der Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., die den Werten $t=m+n,\ t=m+n+1,\ t=m+n+2$ usw. entsprechen, seien $N,N^{\prime},N^{\prime\prime},N^{\prime\prime\prime}$ usw. Dann sind
\[
\frac{(n+1-h)N^{\prime}}{(n-h)N},\quad
\frac{(n+2-h)N^{\prime\prime}}{(n+1-h)N^{\prime}},\quad
\frac{(n+3-h)N^{\prime\prime\prime}}{(n+2-h)N^{\prime\prime}}\quad\mathrm{usw.}
\]
positive Größen, die größer als die Einheit sind; daher ist
\[
N^{\prime}>\frac{(n-h)N}{n+1-h},\quad
N^{\prime\prime}>\frac{(n-h)N}{n+2-h},\quad
N^{\prime\prime\prime}>\frac{(n-h)N}{n+3-h}\quad\mathrm{usw.}
\]
und somit ist die Summe der Reihe $N+N^{\prime}+N^{\prime\prime}+N^{\prime\prime\prime}+$ usw. größer als die Summe der Reihe
\[
(n-h)N\left(\frac{1}{n-h}+\frac{1}{n+1-h}+\frac{1}{n+2-h}+\frac{1}{n+3-h}+\mathrm{usw.}\right)
\]
wie viele Glieder auch zusammengefasst werden. Die letztere Reihe überschreitet aber alle Grenzen, wenn die Zahl der Glieder ins Unendliche wächst, da die Summe der Reihe $1+\frac12+\frac13+\frac14+$ usw., die bekanntlich unendlich ist, auch dann unendlich bleibt, wenn die anfänglichen Glieder $1+\frac12+\frac13+\mathrm{usw.}$ $+\frac{1}{n-1-h}$ weggelassen werden. Daher wächst die Summe der Reihe $N+N^{\prime}+N^{\prime\prime}+N^{\prime\prime\prime}+$ usw. und somit auch die Summe von $M+M^{\prime}+M^{\prime\prime}+M^{\prime\prime\prime}+$ usw., deren Teil sie ist, über alle Grenzen.

V. Ist dagegen $A-a$ eine negative Größe, deren absoluter Wert größer als die Einheit ist, so wird die Summe der ins Unendliche fortgesetzten Reihe $M+M^{\prime}+M^{\prime\prime}+M^{\prime\prime\prime}+$ usw. gewiss endlich sein. Es sei nämlich $h$ eine positive Größe, die kleiner als $a-A-1$ ist. Dann wird sich durch ähnliche Schlüsse zeigen lassen, dass sich ein Wert $l$ der Größe $t$ angeben lässt, über den hinaus der Bruch $\frac{Pt}{p(t-h-1)}$ stets positive Werte kleiner als die Einheit annimmt. Wird nun für $n$ eine ganze Zahl genommen, die größer als $l,m,h+1$ ist, und werden die Glieder der Reihe $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., die den Werten $t=n,\ t=n+1,\ t=n+2$ usw. entsprechen, mit $N,N^{\prime},N^{\prime\prime}$ usw. bezeichnet, so ist
\[
N^{\prime}<\frac{n-h-1}{n}\cdot N,\quad
N^{\prime\prime}<\frac{(n-h-1)(n-h)}{n(n+1)}\cdot N^{\prime}\quad\mathrm{usw.}
\]
und somit ist die Summe der Reihe $N+N^{\prime}+N^{\prime\prime}+$ usw., wie viele Glieder auch zusammengefasst werden, kleiner als das Produkt aus $N$ und der Summe ebenso vieler Glieder der Reihe
\[
1+\frac{n-h-1}{n}+\frac{(n-h-1)(n-h)}{n(n+1)}+
\frac{(n-h-1)(n-h)(n-h+1)}{n(n+1)(n+2)}\quad\mathrm{usw.}
\]
Deren Summe lässt sich für jede Anzahl von Gliedern leicht angeben; es ist nämlich
\[
\begin{array}{lr}
\mathrm{erstes\ Glied}&=\displaystyle\frac{n-1}{h}-\frac{n-h-1}{h}
\end{array}
\]
\SourceLeaf{152}
\[
\begin{array}{@{}l@{\;}l@{}}
\text{Summe zweier Glieder}&=\displaystyle\frac{n-1}{h}-\frac{(n-h-1)(n-h)}{hn}\\[7pt]
\text{Summe dreier Glieder}&=\displaystyle\frac{n-1}{h}-\frac{(n-h-1)(n-h)(n-h+1)}{hn(n+1)}\quad\text{usw.}
\end{array}
\]
Da der zweite Teil (nach II) eine gegen Null abnehmende Reihe bildet, muss jene ins Unendliche fortgesetzte Summe $=\frac{n-1}{h}$ gesetzt werden. Daher bleibt $N+N^{\prime}+N^{\prime\prime}$ usw. ins Unendliche fortgesetzt stets kleiner als $\frac{N(n-1)}{h}$, und folglich wird $M+M^{\prime}+M^{\prime\prime}$ usw. gewiss gegen eine endliche Summe konvergieren. Q.~E.~D.

\Needspace{8\baselineskip}
VI. Um das, was wir allgemein über die Reihe $M,M^{\prime},M^{\prime\prime}$ usw. bewiesen haben, auf die Koeffizienten der Potenzen $x^m,x^{m+1},x^{m+2}$ usw. in der Reihe $F(\alpha,\beta,\gamma,x)$ anzuwenden, wird man $\lambda=2$, $A=\alpha+\beta$, $B=\alpha\beta$, $a=\gamma+1$, $b=\gamma$ setzen müssen. Daraus ergeben sich unmittelbar die fünf im vorigen Artikel aufgestellten Behauptungen.

\SixthArticle{17}
Die Untersuchung der Beschaffenheit der Summe der Reihe $F(\alpha,\beta,\gamma,1)$ beschränkt sich daher ihrer Natur nach auf den Fall, dass $\gamma-\alpha-\beta$ eine positive Größe ist; dann stellt jene Summe stets eine endliche Größe dar. Wir schicken jedoch folgende Bemerkung voraus. Wenn die Koeffizienten der Reihe $1+ax+bxx+cx^3+$ usw. $=S$ von einem gewissen Glied an gegen Null abnehmen, so muss das Produkt
\[
(1-x)S=1+(a-1)x+(b-a)xx+(c-b)x^3+\quad\text{usw.}
\]
für $x=1$ als $=0$ angesetzt werden, selbst wenn die Summe der Reihe $S$ selbst unendlich groß wird. Denn fasst man zwei Glieder zusammen, so ist die Summe $=a$, bei drei Gliedern $=b$, bei vier Gliedern $=c$ usw.; die Grenze der ins Unendliche fortgesetzten Summe ist daher $=0$. Ist also $\gamma-\alpha-\beta$ eine positive Größe, so muss $(1-x)F(\alpha,\beta,\gamma-1,x)=0$ für $x=1$ gesetzt werden, woraus wir nach Gleichung 15 des Artikels 7 erhalten:
\[
0=\gamma(\alpha+\beta-\gamma)F(\alpha,\beta,\gamma,1)+(\gamma-\alpha)(\gamma-\beta)F(\alpha,\beta,\gamma+1,1),\quad\text{oder}
\]
\[
[37]\qquad F(\alpha,\beta,\gamma,1)=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma(\gamma-\alpha-\beta)}F(\alpha,\beta,\gamma+1,1)
\]
Da sich in gleicher Weise
\[
\begin{aligned}
F(\alpha,\beta,\gamma+1,1)&=\frac{(\gamma+1-\alpha)(\gamma+1-\beta)}{(\gamma+1)(\gamma+1-\alpha-\beta)}F(\alpha,\beta,\gamma+2,1)\\[6pt]
F(\alpha,\beta,\gamma+2,1)&=\frac{(\gamma+2-\alpha)(\gamma+2-\beta)}{(\gamma+2)(\gamma+2-\alpha-\beta)}F(\alpha,\beta,\gamma+3,1)
\end{aligned}
\]
ergibt und so fort, gilt allgemein, wenn $k$ eine beliebige positive ganze Zahl bezeichnet,
\SourceLeaf{153}
\[
\begin{array}{@{}ll@{}}
&F(\alpha.\beta,\gamma,1)\quad\text{ist gleich dem Produkt aus}\quad F(\alpha,\beta,\gamma+k,1)\\[6pt]
\text{und}&(\gamma-\alpha)(\gamma+1-\alpha)(\gamma+2-\alpha)\mathinner{.\,.\,.\,.}(\gamma+k-1-\alpha)\\[5pt]
\text{und}&(\gamma-\beta)(\gamma+1-\beta)(\gamma+2-\beta)\mathinner{.\,.\,.\,.}(\gamma+k-1-\beta)\\[8pt]
\multicolumn{2}{@{}l@{}}{\text{geteilt durch das Produkt}}\\[6pt]
\text{aus}&\gamma(\gamma+1)(\gamma+2)\mathinner{.\,.\,.\,.}(\gamma+k-1)\\[5pt]
\text{und}&(\gamma-\alpha-\beta)(\gamma+1-\alpha-\beta)(\gamma+2-\alpha-\beta)\mathinner{.\,.\,.}(\gamma+k-1-\alpha-\beta)
\end{array}
\]

\SixthArticle{18}
Wir führen von nun an folgende Bezeichnung ein:
\[
[38]\qquad \Pi(k,z)=\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}k}{(z+1)(z+2)(z+3)\mathinner{.\,.\,.\,.}(z+k)}k^z
\]
wobei unter $k$ seiner Natur nach eine positive ganze Zahl zu verstehen ist; mit dieser Einschränkung stellt $\Pi(k,z)$ eine vollständig bestimmte Funktion der beiden Größen $k,z$ dar. Damit lässt sich leicht erkennen, dass der am Ende des vorigen Artikels aufgestellte Satz folgendermaßen dargestellt werden kann:
\[
[39]\qquad F(\alpha,\beta,\gamma,1)=\frac{\Pi(k,\gamma-1)\mathbin{.}\Pi(k,\gamma-\alpha-\beta-1)}{\Pi(k,\gamma-\alpha-1)\mathbin{.}\Pi(k,\gamma-\beta-1)}\mathbin{.}F(\alpha,\beta,\gamma+k,1)
\]
\SixthArticle{19}
Es wird sich lohnen, die Beschaffenheit der Funktion $\Pi(k,z)$ genauer zu betrachten. Ist $z$ eine negative ganze Zahl, so nimmt die Funktion offenbar einen unendlich großen Wert an, sobald $k$ ein hinreichend großer Wert gegeben wird. Für nichtnegative ganzzahlige Werte von $z$ haben wir dagegen
\[
\begin{aligned}
\Pi(k,0)&=1\\[5pt]
\Pi(k,1)&=\frac{1}{1+\frac1k}\\[5pt]
\Pi(k,2)&=\frac{1\mathbin{.}2}{(1+\frac1k)(1+\frac2k)}\\[5pt]
\Pi(k,3)&=\frac{1\mathbin{.}2\mathbin{.}3}{(1+\frac1k)(1+\frac2k)(1+\frac3k)}
\end{aligned}
\]
usw. oder allgemein
\[
[40]\qquad \Pi(k,z)=\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.\,.}z}{(1+\frac1k)(1+\frac2k)(1+\frac3k)\mathinner{.\,.\,.\,.}(1+\frac zk)}
\]
\SourceLeaf{154}
Allgemein haben wir aber für \textit{jeden beliebigen} Wert von $z$
\[
[41]\qquad \Pi(k,z+1)=\Pi(k,z)\mathbin{.}\frac{1+z}{1+\frac{1+z}{k}}
\]
\[
[42]\qquad \Pi(k+1,z)=\Pi(k,z)\mathbin{.}\left\{\frac{(1+\frac1k)^{z+1}}{1+\frac{1+z}{k}}\right\}
\]
und somit, da $\Pi(1,z)=\frac1{z+1}$ ist,
\[
[43]\qquad \Pi(k,z)=\frac1{z+1}\mathbin{.}\frac{2^{z+1}}{1^z\mathbin{.}(2+z)}\mathbin{.}\frac{3^{z+1}}{2^z(3+z)}\mathbin{.}\frac{4^{z+1}}{3^z(4+z)}\mathinner{.\,.\,.\,.}\frac{k^{z+1}}{(k-1)^z(k+z)}
\]
\SixthArticle{20}
Besondere Aufmerksamkeit verdient jedoch der \textit{Grenzwert}, dem sich für einen gegebenen Wert von $z$ die Funktion $\Pi(k,z)$ stetig nähert, während $k$ ins Unendliche wächst. Es sei zunächst $h$ ein endlicher Wert von $k$, der größer als $z$ ist. Dann ist klar, dass, wenn man $k$ von $h$ zu $h+1$ übergehen lässt, der Logarithmus von $\Pi(k,z)$ einen Zuwachs erhält, der durch folgende konvergente Reihe ausgedrückt wird:
\[
\frac{z(1+z)}{2(h+1)^2}+\frac{z(1-zz)}{3(h+1)^3}+\frac{z(1+z^3)}{4(h+1)^4}+\frac{z(1-z^4)}{5(h+1)^5}+\quad\text{usw.}
\]
Geht also $k$ vom Wert $h$ zu $h+n$ über, so erhält der Logarithmus von $\Pi(k,z)$ den Zuwachs
\[
\begin{aligned}
&\tfrac12 z(1+z)\left(\frac1{(h+1)^2}+\frac1{(h+2)^2}+\frac1{(h+3)^2}+\text{usw.}+\frac1{(h+n)^2}\right)\\[5pt]
&+\tfrac13 z(1-zz)\left(\frac1{(h+1)^3}+\frac1{(h+2)^3}+\frac1{(h+3)^3}+\text{usw.}+\frac1{(h+n)^3}\right)\\[5pt]
&+\tfrac14 z(1+z^3)\left(\frac1{(h+1)^4}+\frac1{(h+2)^4}+\frac1{(h+3)^4}+\text{usw.}+\frac1{(h+n)^4}\right)\\[5pt]
&+\text{usw.}
\end{aligned}
\]
von dem sich leicht beweisen lässt, dass er stets endlich bleibt, selbst wenn $n$ ins Unendliche wächst. Sofern also nicht schon in $\Pi(h,z)$ ein unendlicher Faktor vorhanden war, das heißt, sofern $z$ keine negative ganze Zahl ist, wird der Grenzwert von $\Pi(k,z)$ für $k=\infty$ gewiss eine endliche Größe sein. Offenbar hängt somit $\Pi(\infty,z)$ nur von $z$ ab oder stellt eine vollständig bestimmte Funktion von $z$ dar, die von nun an einfach mit $\Pi z$ bezeichnet wird. Wir definieren daher die Funktion $\Pi z$ durch den Wert des Produkts
\[
\frac{1\mathbin{.}2\mathbin{.}3\mathinner{.\,.\,.\,.\,.}k\mathbin{.}k^z}{(z+1)(z+2)(z+3)\mathinner{.\,.\,.\,.}(z+k)}
\]
\SourceLeaf{155}
für $k=\infty$ oder, wenn man will, durch den Grenzwert des unendlichen Produkts
\[
\frac{1}{z+1}.\frac{2^{z+1}}{1^z(2+z)}.
\frac{3^{z+1}}{2^z(3+z)}.\frac{4^{z+1}}{3^z(4+z)}\quad\mathrm{usw.}
\]

\Needspace{24\baselineskip}
\SixthArticle{21}
Aus Gleichung 41 folgt unmittelbar die Grundgleichung
\[
\begin{array}{@{}ll@{}}
[44]&\displaystyle\Pi(z+1)=(z+1)\Pi z
\end{array}
\]
und daraus allgemein, wenn $n$ eine beliebige positive ganze Zahl bezeichnet,
\[
\begin{array}{@{}ll@{}}
[45]&\displaystyle\Pi(z+n)=(z+1)(z+2)(z+3)\,.\,.\,.\,.(z+n)\Pi z
\end{array}
\]
Für einen negativen ganzzahligen Wert von $z$ ist der Wert der Funktion $\Pi z$ unendlich groß; für nichtnegative ganzzahlige Werte haben wir
\[
\begin{array}{rcl}
\Pi0&=&1\\
\Pi1&=&1\\
\Pi2&=&2\\
\Pi3&=&6\\
\Pi4&=&24\quad\mathrm{usw.}
\end{array}
\]
und allgemein
\[
\begin{array}{@{}ll@{}}
[46]&\displaystyle\Pi z=1.2.3\,.\,.\,.\,.z
\end{array}
\]
Es ist aber verfehlt, diese Eigenschaft unserer Funktion als ihre Definition auszugeben: Sie ist ihrer Natur nach auf ganzzahlige Werte beschränkt und kommt außer unserer Funktion noch unendlich vielen anderen zu (zum Beispiel $\cos2\pi z.\Pi z$, $\cos\pi z^{2n}\Pi z$ usw., wobei $\pi$ den halben Umfang eines Kreises bezeichnet, dessen Radius $=1$ ist).

\SixthArticle{22}
Die Funktion $\Pi(k,z)$ mag zwar allgemeiner erscheinen als $\Pi z$, wird uns aber von nun an entbehrlich sein, da sie sich leicht auf die letztere zurückführen lässt. Aus der Verbindung der Gleichungen 38, 45, 46 ergibt sich nämlich
\[
\begin{array}{@{}ll@{}}
[47]&\displaystyle\Pi(k,z)=\frac{k^z\Pi k.\Pi z}{\Pi(k+z)}
\end{array}
\]
Im Übrigen ist der Zusammenhang dieser Funktionen mit denen, die der berühmte \textsc{Kramp} \emph{numerische\SourceLeaf{156} Fakultäten} genannt hat, an sich offensichtlich. Die numerische Fakultät, die dieser Autor mit
$a^{bIc}$
bezeichnet, ist nämlich in unseren Zeichen

\[
=\frac{c^b b^{\frac{a}{c}-1}\Pi b}{\Pi(b,\frac{a}{c}-1)}
=\frac{c^b\Pi(\frac{a}{c}+b-1)}{\Pi(\frac{a}{c}-1)}
\]
Es scheint aber ratsamer, eine Funktion \emph{einer} Veränderlichen in die Analysis einzuführen als eine Funktion dreier Veränderlicher, besonders da sich diese auf jene zurückführen lässt.

\SixthArticle{23}
Die Stetigkeit der Funktion $\Pi z$ wird unterbrochen, sooft ihr Wert unendlich groß wird, das heißt für negative ganzzahlige Werte von $z$. Sie wird daher von $z=-1$ bis $z=\infty$ positiv sein; da $\Pi z$ an beiden Grenzen einen unendlich großen Wert annimmt, wird es dazwischen einen kleinsten Wert geben, den wir als $=0{,}8856024$ gefunden haben und der dem Wert $z=0{,}4616321$ entspricht. Zwischen den Grenzen $z=-1$ und $z=-2$ wird der Wert der Funktion $\Pi z$ negativ, zwischen $z=-2$ und $z=-3$ wieder positiv und so fort, wie sich unmittelbar aus Gleichung 44 ergibt. Ferner ist klar: Darf man sämtliche Werte der Funktion $\Pi z$ zwischen beliebigen, um die Einheit verschiedenen Grenzen, zum Beispiel von $z=0$ bis $z=1$, als bekannt ansehen, so lässt sich daraus mit Hilfe der Gleichung 45 der Wert der Funktion für jeden anderen reellen Wert von $z$ leicht herleiten. Zu diesem Zweck haben wir eine \emph{Tafel} angefertigt, die am Ende dieses Abschnitts angefügt ist und die Briggsschen Logarithmen der Funktion $\Pi z$ für $z=0$ bis $z=1$ in Schritten von einem Hundertstel mit zwanzig Stellen angibt, mit größter Sorgfalt berechnet. Dabei ist jedoch zu bemerken, dass die letzte, zwanzigste Stelle bisweilen um eine oder zwei Einheiten fehlerhaft sein kann.

\SixthArticle{24}
Da der Grenzwert der Funktion $F(\alpha,\beta,\gamma+k,1)$, wenn $k$ ins Unendliche wächst, offenbar die Einheit ist, geht Gleichung 39 in folgende über:
\[
\begin{array}{@{}ll@{}}
[48]&\displaystyle F(\alpha,\beta,\gamma,1)=
\frac{\Pi(\gamma-1).\Pi(\gamma-\alpha-\beta-1)}
{\Pi(\gamma-\alpha-1).\Pi(\gamma-\beta-1)}
\end{array}
\]
Diese Formel gibt die vollständige Lösung der Frage, die den Gegenstand dieses Abschnitts bildet. Daraus folgen unmittelbar die eleganten Gleichungen:
\SourceLeaf{157}
\[
\begin{array}{@{}ll@{}}
[49]&\displaystyle F(\alpha,\beta,\gamma,1)=F(-\alpha,-\beta,\gamma-\alpha-\beta,1)\\[3pt]
[50]&\displaystyle F(\alpha,\beta,\gamma,1).F(-\alpha,\beta,\gamma-\alpha,1)=1\\[3pt]
[51]&\displaystyle F(\alpha,\beta,\gamma,1).F(\alpha,-\beta,\gamma-\beta,1)=1
\end{array}
\]
wobei in der ersten $\gamma$, in der zweiten $\gamma-\beta$ und in der dritten $\gamma-\alpha$ eine positive Größe sein muss.

\SixthArticle{25}
Wenden wir Formel 48 auf einige der Gleichungen des Artikels 5 an. Setzt man $t=90^{0}=\frac12\pi$, so wird Formel XIII zu $\frac12\pi=F(\frac12,\frac12,\frac32,1)$ oder ist gleichbedeutend mit der bekannten Gleichung
\[
\frac12\pi=1+\frac{1.1}{2.3}+\frac{1.1.3}{2.4.5}
+\frac{1.1.3.5}{2.4.6.7}+\mathrm{usw.}
\]
Da nun nach Formel 48 $F(\frac12,\frac12,\frac32,1)=\frac{\Pi\frac12.\Pi(-\frac12)}{\Pi0.\Pi0}$ und außerdem $\Pi0=1$, $\Pi\frac12=\frac12\Pi(-\frac12)$ gilt, ergibt sich $\pi=(\Pi(-\frac12))^2$ oder
\[
\begin{array}{@{}ll@{}}
[52]&\displaystyle\Pi(-\tfrac12)=\BareRoot{\pi}\\[3pt]
[53]&\displaystyle\Pi\tfrac12=\tfrac12\BareRoot{\pi}
\end{array}
\]
Formel XVI des Artikels 5, die gleichbedeutend mit der bekannten Gleichung
\[
\sin nt=n\sin t-\frac{n(nn-1)}{2.3}\sin t^3
+\frac{n(nn-1)(nn-9)}{2.3.4.5}\sin t^5-\mathrm{usw.}
\]
ist und allgemein für jeden beliebigen Wert von $n$ gilt, sofern $t$ die Grenzen $-90^{0}$ und $+90^{0}$ nicht überschreitet, ergibt für $t=\frac12\pi$
\[
\sin\frac{n\pi}{2}=
\frac{n\Pi\frac12.\Pi(-\frac12)}{\Pi(-\frac12n).\Pi\frac12n}
\]
woraus die elegante Formel folgt:
\[
\Pi\frac12n.\Pi(-\frac12n)=\frac{\frac12n\pi}{\sin\frac12n\pi},
\quad\hbox{oder mit }n=2z
\]
\[
\begin{array}{@{}ll@{}}
[54]&\displaystyle\Pi(-z).\Pi(+z)=\frac{z\pi}{\sin z\pi}\\[3pt]
[55]&\displaystyle\Pi(-z).\Pi(z-1)=\frac{\pi}{\sin z\pi}
\end{array}
\]
und außerdem, wenn $z+\frac12$ für $z$ geschrieben wird,
\[
\begin{array}{@{}ll@{}}
[56]&\displaystyle\Pi(-\tfrac12+z).\Pi(-\tfrac12-z)=\frac{\pi}{\cos z\pi}
\end{array}
\]
\SourceLeaf{158}
Aus der Verbindung der Formel 54 mit der Definition der Funktion $\Pi$ folgt, dass $\frac{z\pi}{\sin z\pi}$ der Grenzwert des unendlichen Produkts
\[
\frac{(1.2.3.4\,.\,.\,.\,.k)^2}
{(1-zz)(4-zz)(9-zz)\,.\,.\,.\,.(kk-zz)}
\]
ist, wenn $k$ ins Unendliche wächst; daher ist
\[
\sin z\pi=z\pi(1-zz)(1-\frac{zz}{4})(1-\frac{zz}{9})\quad
\mathrm{usw.\ ins\ Unendliche}
\]
In gleicher Weise ergibt sich aus 56
\[
\cos z\pi=(1-4zz)(1-\frac{4zz}{9})(1-\frac{4zz}{25})\quad
\mathrm{usw.\ ins\ Unendliche}
\]
Dies sind die sehr bekannten Formeln, die von den Analysten gewöhnlich mit völlig anderen Methoden hergeleitet werden.

\SixthArticle{26}
Bezeichnet $n$ eine ganze Zahl, so ergibt sich der Wert des Ausdrucks
\[
\frac{n^{nz}\Pi(k,z).\Pi(k,z-\frac1n).\Pi(k,z-\frac2n)
\,.\,.\,.\,.\Pi(k,z-\frac{n-1}{n})}{\Pi(nk,nz)}
\]
nach gehörigem Zusammenfassen zu
\[
=\frac{(1.2.3\,.\,.\,.\,.k)^n n^{nk}}
{1.2.3\,.\,.\,.\,.nk.k^{\frac12(n-1)}}
\]
und ist daher von $z$ unabhängig, bleibt also gleich bei jeder Wertzuweisung an $z$. Da $\Pi(k,0)=\Pi(nk,0)=1$ ist, lässt er sich somit als folgendes Produkt darstellen:
\[
\Pi(k,-\frac1n).\Pi(k,-\frac2n).\Pi(k,-\frac3n)
\,.\,.\,.\,.\Pi(k,-\frac{n-1}{n})
\]
Lassen wir also $k$ ins Unendliche wachsen, so erhalten wir
\[
\begin{gathered}
\frac{n^{nz}\Pi z.\Pi(z-\frac1n).\Pi(z-\frac2n)
\,.\,.\,.\,.\Pi(z-\frac{n-1}{n})}{\Pi nz}\\[4pt]
=\Pi(-\frac1n).\Pi(-\frac2n).\Pi(-\frac3n)
\,.\,.\,.\,.\Pi(-\frac{n-1}{n})
\end{gathered}
\]
Multipliziert man das Produkt auf der rechten Seite mit sich selbst bei umgekehrter Reihenfolge der Faktoren, so ergibt sich nach Formel 55
\[
\frac{\pi}{\sin\frac1n\pi}.\frac{\pi}{\sin\frac2n\pi}.
\frac{\pi}{\sin\frac3n\pi}\,.\,.\,.\,.
\frac{\pi}{\sin\frac{n-1}{n}\pi}=\frac{(2\pi)^{n-1}}{n}
\]
Daher haben wir den eleganten Satz
\SourceLeaf{159}
\[
\begin{aligned}
{}\text{[57]}\quad &
\frac{n^{nz}\Pi z.\Pi(z-\frac1n).\Pi(z-\frac2n).\,.\,.\,.
\Pi(z-\frac{n-1}{n})}{\Pi nz}
=\frac{(2\pi)^{\frac12(n-1)}}{\BareRoot n}
\end{aligned}
\]

\expandafter\def\csname HistoricalNoteText17\endcsname{Wenn wir statt der Größen selbst ihre Logarithmen einführen, wird diese Elimination nur auf lineare Gleichungen anzuwenden sein.}

\SixthArticle{27}
Das Integral $\int x^{\lambda-1}(1-x^\mu)^\nu\,\mathrm{d}x$, so gewählt, dass es für $x=0$ verschwindet, wird durch die folgende Reihe ausgedrückt, sofern $\lambda,\mu$ positive Größen sind:
\[
\frac{x^\lambda}{\lambda}
-\frac{\nu x^{\mu+\lambda}}{\mu+\lambda}
+\frac{\nu(\nu-1)x^{2\mu+\lambda}}{1.2.(2\mu+\lambda)}
-\mathrm{usw.}
=\frac{x^\lambda}{\lambda}F(-\nu,\frac\lambda\mu,
\frac\lambda\mu+1,x^\mu)
\]
Sein Wert für $x=1$ ist daher
\[
=\frac{\Pi\frac\lambda\mu.\Pi\nu}
{\lambda\Pi(\frac\lambda\mu+\nu)}.
\]
Aus diesem Satz ergeben sich von selbst alle Beziehungen, die der berühmte \textsc{Euler} einst mit großer Mühe entwickelt hat. Setzt man beispielsweise
\[
\int\frac{\mathrm{d}x}{\BareRoot{(1-x^4)}}=A,\qquad
\int\frac{xx\,\mathrm{d}x}{\BareRoot{(1-x^4)}}=B
\]
so ergibt sich $A=\frac{\Pi\frac14.\Pi(-\frac12)}{\Pi(-\frac14)}$, $B=\frac{\Pi\frac34.\Pi(-\frac12)}{3\Pi\frac14}
=\frac{\Pi(-\frac14).\Pi(-\frac12)}{4\Pi\frac14}$ und somit $AB=\frac14\pi$. Zugleich folgt daraus, da $\Pi\frac14.\Pi(-\frac14)=\frac{\frac14\pi}{\sin\frac14\pi}
=\frac\pi{\BareRoot{8}}$ ist,
\[
\Pi\frac14=\BareRoot[4]{(\frac18\pi AA)}
=\BareRoot[4]{\frac{\pi^3}{128BB}},\qquad
\Pi(-\frac14)=\BareRoot[4]{\frac{\pi^3}{8AA}}
=\BareRoot[4]{(2\pi BB)}
\]
Der Zahlenwert von $A$ ist nach der Berechnung von \textsc{Stirling} $=1{,}3110287771\;\allowbreak 4605987$; der Wert von $B$ ist nach demselben Autor $=0{,}5990701173\;\allowbreak 6779611$, nach unserer Berechnung, die auf einem besonderen Kunstgriff beruht, $=0{,}5990701173\;\allowbreak 6779610372$.

Allgemein lässt sich leicht zeigen, dass der Wert der Funktion $\Pi z$, wenn $z$ eine rationale Größe $=\frac m\mu$ ist und $m,\mu$ ganze Zahlen bezeichnen, aus $\mu-1$ bestimmten Werten solcher Integrale für $x=1$ hergeleitet werden kann, und zwar auf sehr viele verschiedene Arten. Nimmt man nämlich für $\lambda$ eine ganze Zahl und für $\nu$ einen Bruch, dessen Nenner $=\mu$ ist, so lässt sich der Wert jenes Integrals stets auf drei $\Pi z$ zurückführen, wobei $z$ ein Bruch mit dem Nenner $=\mu$ ist; jedes derartige $\Pi z$ lässt sich aber nach Formel 45 entweder auf $\Pi(-\frac1\mu)$ oder auf $\Pi(-\frac2\mu)$ oder auf $\Pi(-\frac3\mu)$ usw. oder auf $\Pi(-\frac{\mu-1}{\mu})$ zurückführen, sofern $z$ tatsächlich ein Bruch ist; denn ist $z$ eine ganze Zahl, so ist $\Pi z$ an sich bekannt. Aus jenen Werten der Integrale lässt sich aber, allgemein gesprochen, jedes $\Pi(-\frac m\mu)$,
\SourceLeaf{160}
wenn $m<\mu$ ist, durch Elimination gewinnen\HistoricalNote{17}.
Sogar halb so viele derartige Integrale genügen, wenn wir zugleich Formel 54 zu Hilfe nehmen. Setzt man beispielsweise
\[
\begin{gathered}
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)}}=C,\quad
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^2}}=D,\quad
\\\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^3}}=E,\quad
\int\frac{\mathrm{d}x}{\BareRoot[5]{(1-x^5)^4}}=F,
\end{gathered}
\]
so ergibt sich
\[
\begin{gathered}
C=\Pi\frac15.\Pi(-\frac15),\quad
D=\frac{\Pi\frac15.\Pi(-\frac25)}{\Pi(-\frac15)},\quad
\\E=\frac{\Pi\frac15.\Pi(-\frac35)}{\Pi(-\frac25)},\quad
F=\frac{\Pi\frac15.\Pi(-\frac45)}{\Pi(-\frac35)}
\end{gathered}
\]
Da $\Pi\frac15=\frac15\Pi(-\frac45)$ ist, haben wir daher
\[
\begin{gathered}
\Pi(-\frac15)=\BareRoot[5]{\frac{5C^4}{DEF}},\quad
\Pi(-\frac25)=\BareRoot[5]{\frac{25C^3D^3}{EEFF}},\quad
\\\Pi(-\frac35)=\BareRoot[5]{\frac{125CCDDEE}{F^3}},\\
\Pi(-\frac45)=\BareRoot[5]{(625CDEF)}
\end{gathered}
\]
Die Formeln 54 und 55 ergeben ferner
\[
C=\frac\pi{\sin\frac15\pi},\qquad
\frac DF=\frac{\sin\frac15\pi}{\sin\frac25\pi}
\]
sodass die beiden Integrale $D,E$ oder $E$ und $F$ genügen, um alle Werte $\Pi(-\frac15)$, $\Pi(-\frac25)$ usw. zu berechnen.

\SixthArticle{28}
Setzt man $y=\nu x$ und $\mu=1$, so ist $\frac{\Pi\lambda.\Pi\nu}{\lambda\Pi(\lambda+\nu)}$ der Wert des Integrals $\int\frac{y^{\lambda-1}(1-\frac y\nu)^\nu\,\mathrm{d}y}{\nu^\lambda}$ von $y=0$ bis $y=\nu$, oder der Wert des Integrals $\int y^{\lambda-1}(1-\frac y\nu)^\nu\,\mathrm{d}y$ zwischen denselben Grenzen ist $=\frac{\nu^\lambda\Pi\lambda.\Pi\nu}{\lambda\Pi(\lambda+\nu)}
=\frac{\Pi(\nu,\lambda)}\lambda$ (Form. 47), sofern $\nu$ eine ganze Zahl bezeichnet. Wächst nun $\nu$ ins Unendliche, so ist der Grenzwert von $\Pi(\nu,\lambda)$ $=\Pi\lambda$, der Grenzwert von $(1-\frac y\nu)^\nu$ dagegen $e^{-y}$, wobei $e$ die Basis der natürlichen Logarithmen bezeichnet. Wenn also $\lambda$ positiv ist, drückt $\frac{\Pi\lambda}\lambda$ oder $\Pi(\lambda-1)$ das Integral $\int y^{\lambda-1}e^{-y}\,\mathrm{d}y$ von $y=0$ bis $y=\infty$ aus; oder, wenn $\lambda$ für $\lambda-1$ geschrieben wird, ist $\Pi\lambda$ der Wert des Integrals $\int y^\lambda e^{-y}\,\mathrm{d}y$ von $y=0$ bis $y=\infty$, sofern $\lambda+1$ eine positive Größe ist.

Setzt man allgemeiner $y=z^\alpha$, $\alpha\lambda+\alpha-1=\beta$, so geht $\int y^\lambda e^{-y}\,\mathrm{d}y$ in $\int\alpha z^\beta e^{-z^\alpha}\,\mathrm{d}z$ über; dieses wird also zwischen den Grenzen $z=0$ und $z=\infty$ durch $\Pi(\frac{\beta+1}\alpha-1)$ ausgedrückt

\noindent oder

Der Wert des Integrals $\int z^\beta e^{-z^\alpha}\,\mathrm{d}z$ von $z=0$ bis $z=\infty$ ist $=\frac{\Pi(\frac{\beta+1}\alpha-1)}\alpha
=\frac{\Pi\frac{\beta+1}\alpha}{\beta+1}$, sofern $\alpha$ und $\beta+1$ positive Größen sind (wenn beide negativ sind, wird das\SourceLeaf{161} Integral durch $-\frac{\Pi\frac{\beta+1}\alpha}{\beta+1}$ ausgedrückt). So ergibt sich beispielsweise für $\beta=0$, $\alpha=2$ der Wert des Integrals $\int e^{-zz}\,\mathrm{d}z$ zu $=\Pi\frac12=\frac12\BareRoot\pi$.

\SixthArticle{29}
Der berühmte \textsc{Euler} hat für die Summe der Logarithmen $\log1+\log2+\log3+\mathrm{usw.}+\log z$ die Reihe $(z+\frac12)\log z-z+\frac12\log2\pi
+\frac{\mathfrak A}{1.2z}-\frac{\mathfrak B}{3.4z^3}
+\frac{\mathfrak C}{5.6z^5}-\mathrm{usw.}$ hergeleitet, wobei $\mathfrak A=\frac16$, $\mathfrak B=\frac1{30}$, $\mathfrak C=\frac1{42}$ usw. die \textsc{Bernoulli}schen Zahlen sind. Durch diese Reihe wird also $\log\Pi z$ ausgedrückt; denn wenn dieser Schluss auf den ersten Blick auch auf ganzzahlige Werte beschränkt scheint, so zeigt eine genauere Betrachtung doch, dass die von \textsc{Euler} verwendete Entwicklung (Instit. Calc. Diff. Cap.\,\textsc{vi}. 159) zumindest auf positive gebrochene Werte mit demselben Recht wie auf ganze Zahlen angewandt werden kann: Sie setzt nämlich nur voraus, dass die in eine Reihe zu entwickelnde Funktion von $z$ so beschaffen ist, dass ihre Abnahme, wenn $z$ in $z-1$ übergeht, durch den Satz von \textsc{Taylor} dargestellt werden kann und dass zugleich diese Abnahme $=\log z$ ist. Die erste Bedingung beruht auf der \emph{Stetigkeit} der Funktion und gilt daher nicht für negative Werte von $z$, auf die jene Reihe folglich nicht ausgedehnt werden darf; die zweite Bedingung kommt dagegen der Funktion $\log\Pi z$ allgemein zu, ohne Beschränkung auf ganzzahlige Werte von $z$. Setzen wir also
\[
\begin{aligned}
{}\text{[58]}\quad &\log\Pi z=(z+\frac12)\log z-z+\frac12\log2\pi\\[4pt]
&+\frac{\mathfrak A}{1.2z}-\frac{\mathfrak B}{3.4z^3}
+\frac{\mathfrak C}{5.6z^5}-\frac{\mathfrak D}{7.8z^7}
+\mathrm{usw.}
\end{aligned}
\]
Da sich hieraus auch
\[
\begin{aligned}
&\log\Pi2z=(2z+\frac12)\log2z-2z+\frac12\log2\pi\\[4pt]
&+\frac{\mathfrak A}{1.2.2z}-\frac{\mathfrak B}{3.4.8z^3}
+\frac{\mathfrak C}{5.6.32z^5}-\frac{\mathfrak D}{7.8.128z^7}
+\mathrm{usw.}
\end{aligned}
\]
ergibt und nach Formel 57, wenn $n=2$ gesetzt wird,
\[
\log\Pi(z-\frac12)=\log\Pi2z-\log\Pi z
-(2z+\frac12)\log2+\frac12\log2\pi,\quad\text{ergibt sich}
\]
\[
\begin{aligned}
{}\text{[59]}\quad &\log\Pi(z-\frac12)=z\log z-z+\frac12\log2\pi\\[4pt]
&-\frac{\mathfrak A}{1.2.2z}+\frac{7\mathfrak B}{3.4.8z^3}
-\frac{31\mathfrak C}{5.6.32z^5}+\frac{127\mathfrak D}{7.8.128z^7}
-\mathrm{usw.}
\end{aligned}
\]
Diese beiden Reihen konvergieren für große Werte von $z$ anfangs recht rasch, sodass sich eine angenäherte Summe bequem und hinreichend genau ermitteln lässt. Es ist jedoch wohl zu beachten, dass sich für jeden gegebenen Wert von $z$, wie groß er auch sein mag, nur eine begrenzte Genauigkeit erreichen lässt, da die \textsc{Bernoulli}schen Zahlen eine hypergeometrische Reihe bilden und jene Reihen daher, wenn sie nur weit genug fortgesetzt werden, gewiss aus konvergenten in divergente übergehen. Im Übrigen lässt sich nicht leugnen, dass die Theorie solcher divergenten Reihen noch mit gewissen Schwierigkeiten belastet ist, über die wir vielleicht bei anderer Gelegenheit ausführlicher sprechen werden.

\expandafter\def\csname HistoricalNoteText18\endcsname{Da dieser Wert von der zwanzigsten Ziffer an von demjenigen abweicht, den der berühmte \textsc{Mascheroni} in Adnotat. ad \textsc{Euleri} \textit{Calculum Integr.} berechnet hat, habe ich \textsc{Fridericus Bernhardus Gothofredus Nicolai}, einen im Rechnen unermüdlichen jungen Mann, dazu aufgefordert, jene Berechnung zu wiederholen und weiter fortzuführen. Er fand also durch zwei Berechnungen, nämlich sowohl von $z=50$ als auch von $z=100$ abwärts rechnend,
\[
\Psi0=-0{,}5772156649\ 0153286060\ 6512090082\ 4024310421
\]
Auch der zweite Teil der am Ende dieses Abschnitts angefügten Tafel stammt von demselben höchst geübten Rechner; er gibt die Werte der Funktion $\Psi z$ auf 18 Ziffern (deren letzte nicht sicher ist) für alle Werte von $z$ von 0 bis 1 in Schritten von je einem Hundertstel an. Im Übrigen beruhen die Methoden, nach denen beide Tafeln berechnet wurden, teils auf den hier mitgeteilten Sätzen, teils auf besonderen Kunstgriffen des Rechnens, die wir bei anderer Gelegenheit vorlegen werden.}

\SourceLeaf{162}
\SixthArticle{30}
Aus Formel 38 folgt
\[
\frac{\Pi(k,z+\omega)}{\Pi(k,z)}
=\frac{z+1}{z+1+\omega}\cdot\frac{z+2}{z+2+\omega}\cdot\frac{z+3}{z+3+\omega}
\mathinner{.\,.\,.\,.}\frac{z+k}{z+k+\omega}\cdot k^{\omega}
\]
Nimmt man die Logarithmen und entwickelt sie in unendliche Reihen, so ergibt sich
\[
\begin{aligned}
{}\text{[60]}\quad&\log\Pi(k,z+\omega)=\log\Pi(k,z)\\
&+\omega\left(\log k-\frac{1}{z+1}-\frac{1}{z+2}-\frac{1}{z+3}-\text{usw.}-\frac{1}{z+k}\right)\\
&+\tfrac12\omega\omega\left(\frac{1}{(z+1)^2}+\frac{1}{(z+2)^2}+\frac{1}{(z+3)^2}+\text{usw.}+\frac{1}{(z+k)^2}\right)\\
&-\tfrac13\omega^3\left(\frac{1}{(z+1)^3}+\frac{1}{(z+2)^3}+\frac{1}{(z+3)^3}+\text{usw.}+\frac{1}{(z+k)^3}\right)\\
&+\text{usw. ins Unendliche}
\end{aligned}
\]
Die hier mit $\omega$ multiplizierte Reihe, die, wenn man es vorzieht, auch so dargestellt werden kann:
\[
\begin{aligned}
&-\frac{1}{z+1}+\log 2-\frac{1}{z+2}+\log\tfrac32-\frac{1}{z+3}\\[4pt]
&+\log\tfrac43-\frac{1}{z+4}+\log\tfrac54-\text{usw.}
+\log\frac{k}{k-1}-\frac{1}{z+k}
\end{aligned}
\]
besteht aus einer endlichen Anzahl von Gliedern; wächst aber $k$ ins Unendliche, so konvergiert sie gegen einen bestimmten Grenzwert, der uns eine neue Art transzendenter Funktionen liefert, die künftig mit $\Psi z$ bezeichnet werden soll.

Bezeichnen wir ferner die Summen der folgenden, ins \textit{Unendliche} fortgesetzten Reihen
\[
\begin{array}{l}
\dfrac{1}{(z+1)^2}+\dfrac{1}{(z+2)^2}+\dfrac{1}{(z+3)^2}+\text{usw.}\\[10pt]
\dfrac{1}{(z+1)^3}+\dfrac{1}{(z+2)^3}+\dfrac{1}{(z+3)^3}+\text{usw.}\\[10pt]
\dfrac{1}{(z+1)^4}+\dfrac{1}{(z+2)^4}+\dfrac{1}{(z+3)^4}+\text{usw.}\\[10pt]
\text{usw.}
\end{array}
\]
der Reihe nach mit $P,Q,R$ usw. (für die es weniger notwendig scheint, Funktionszeichen einzuführen), so haben wir
\[
\begin{aligned}
{}\text{[61]}\quad&\log\Pi(z+\omega)=\log\Pi z+\omega\Psi z\\[4pt]
&+\tfrac12\omega\omega P-\tfrac13\omega^3Q+\tfrac14\omega^4R-\text{usw.}
\end{aligned}
\]
Offenbar ist die Funktion $\Psi z$ die erste Ableitung der Funktion $\log\Pi z$, und daher ist
\[
{}\text{[62]}\qquad \frac{\mathrm{d}\Pi z}{\mathrm{d}z}=\Pi z\cdot\Psi z
\]
Ebenso ist $P=\dfrac{\mathrm{d}\Psi z}{\mathrm{d}z}$, $Q=-\dfrac{\mathrm{dd}\Psi z}{2\mathrm{d}z^2}$, $R=+\dfrac{\mathrm{d}^3\Psi z}{2.3\mathrm{d}z^3}$ usw.
\SourceLeaf{163}
\SixthArticle{31}
Die Funktion $\Psi z$ ist fast ebenso bemerkenswert wie die Funktion $\Pi z$; deshalb wollen wir hier die wichtigeren sie betreffenden Beziehungen zusammenstellen. Durch Differentiation der Gleichung 44 ergibt sich
\[
\Psi(z+1)=\Psi z+\frac{1}{z+1}\tag*{[63]}
\]
woraus folgt
\[
\Psi(z+n)=\Psi z+\frac{1}{z+1}+\frac{1}{z+2}+\frac{1}{z+3}+\text{usw.}+\frac{1}{z+n}\tag*{[64]}
\]
Mit ihrer Hilfe kann man von kleineren Werten von $z$ zu größeren fortschreiten oder von größeren zu kleineren zurückgehen. Für größere positive Werte von $z$ lassen sich die Zahlenwerte der Funktion recht bequem durch die folgenden Formeln berechnen, die aus der Differentiation der Gleichungen 58 und 59 hervorgehen; dabei ist jedoch dasselbe zu beachten, worauf wir in Artikel 29 bei den Formeln 58 und 59 hingewiesen haben:
\[
\Psi z=\log z+\frac{1}{2z}-\frac{\mathfrak{A}}{2zz}+\frac{\mathfrak{B}}{4z^4}-\frac{\mathfrak{C}}{6z^6}+\text{usw.}\tag*{[65]}
\]
\[
\Psi\left(z-\tfrac12\right)=\log z+\frac{\mathfrak{A}}{2\cdot2zz}-\frac{7\mathfrak{B}}{4\cdot8z^4}+\frac{31\mathfrak{C}}{6\cdot32z^6}-\text{usw.}\tag*{[66]}
\]
So haben wir für $z=10$ berechnet:
\[
\Psi z=2{,}3517525890\ 6672110764\ 743
\]
woraus wir zurückgehen zu
\[
\Psi0=-0{,}5772156649\ 0153286060\ 653\HistoricalNote{18}
\]
Für einen positiven ganzzahligen Wert von $z$ gilt allgemein
\[
\Psi z=\Psi0+1+\tfrac12+\tfrac13+\text{usw.}+\frac1z\tag*{[67]}
\]
Für einen negativen ganzzahligen Wert wird $\Psi z$ dagegen offenbar zu einer unendlich großen Größe.
\SourceLeaf{164}
\SixthArticle{32}
Formel 55 liefert uns $\log\Pi(-z)+\log\Pi(z-1)=\log\pi-\log\sin z\pi$, woraus durch Differentiation folgt:
\[
\Psi(-z)-\Psi(z-1)=\pi\operatorname{cotang}z\pi\tag*{[68]}
\]
Und da nach der Definition der Funktion $\Psi$ allgemein
\[
\Psi x-\Psi y=-\frac1{x+1}+\frac1{y+1}-\frac1{x+2}+\frac1{y+2}-\frac1{x+3}+\text{usw.}\tag*{[69]}
\]
gilt, ergibt sich die bekannte Reihe
\[
\pi\operatorname{cotang}z\pi=\frac1z-\frac1{1-z}+\frac1{1+z}-\frac1{2-z}+\frac1{2+z}-\frac1{3-z}+\text{usw.}
\]
Ebenso ergibt sich durch Differentiation der Formel 57
\[
\begin{aligned}
&\Psi z+\Psi\left(z-\frac1n\right)+\Psi\left(z-\frac2n\right)+\text{usw.}+\Psi\left(z-\frac{n-1}{n}\right)\\[4pt]
&=n\Psi nz-n\log n
\end{aligned}
\tag*{[70]}\]
und daher, wenn $z=0$ gesetzt wird,
\[
\begin{aligned}
&\Psi\left(-\frac1n\right)+\Psi\left(-\frac2n\right)+\Psi\left(-\frac3n\right)+\text{usw.}+\Psi\left(-\frac{n-1}{n}\right)\\[4pt]
&=(n-1)\Psi0-n\log n
\end{aligned}
\tag*{[71]}\]
So gilt beispielsweise
\[
\begin{aligned}
&\Psi\left(-\tfrac12\right)=\Psi0-2\log2=-1{,}9635100260\ 2142347944\ 099,\\[4pt]
&\quad\text{woraus ferner}
\end{aligned}
\]
\[
\Psi\tfrac12=+0{,}0364899739\ 7857652055\ 901.
\]

\SixthArticle{33}
Wie wir im vorigen Artikel $\Psi\left(-\tfrac12\right)$ auf $\Psi0$ und einen Logarithmus zurückgeführt haben, so werden wir allgemein $\Psi\left(-\frac mn\right)$, wobei $m,n$ ganze Zahlen bezeichnen, von denen $m$ die kleinere ist, auf $\Psi0$ und Logarithmen zurückführen. Setzen wir $\frac{2\pi}{n}=\omega$, und sei $\varphi$ gleich einem der Winkel $\omega,2\omega,3\omega\ .\ .\ .\ .\ (n-1)\omega$; dann ist $1=\cos n\varphi=\cos2n\varphi=\cos3n\varphi$ usw., $\cos\varphi=\cos(n+1)\varphi=\cos(n+2)\varphi$ usw., $\cos2\varphi=\cos(n+2)\varphi$ usw. und außerdem $\cos\varphi+\cos2\varphi+\cos3\varphi+\text{usw.}+\cos(n-1)\varphi+1=0$. Wir haben also
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}=-n\cos\varphi+\cos\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+1}\cos(n+1)\varphi+\cos\varphi\cdot\log\tfrac32-\text{usw.}
\end{aligned}
\]
\[
\begin{aligned}
&\cos2\varphi\cdot\Psi\frac{2-n}{n}=-\frac n2\cos2\varphi+\cos2\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+2}\cos(n+2)\varphi+\cos2\varphi\cdot\log\tfrac32-\text{usw.}
\end{aligned}
\]
\[
\begin{aligned}
&\cos3\varphi\cdot\Psi\frac{3-n}{n}=-\frac n3\cos3\varphi+\cos3\varphi\cdot\log2\\[4pt]
&-\frac{n}{n+3}\cos(n+3)\varphi+\cos3\varphi\cdot\log\tfrac32-\text{usw.}
\end{aligned}
\]
usw. bis zu
\SourceLeaf{165}
\[
\begin{aligned}
&\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)
\\[4pt]
&=-\frac{n}{n-1}\cos(n-1)\varphi+\cos(n-1)\varphi\cdot\log2\\[4pt]
&-\frac{n}{2n-1}\cos(2n-1)\varphi
+\cos(n-1)\varphi\cdot\log\tfrac32-\text{usw.}
\end{aligned}
\]
\[
\Psi0=-\frac nn\cos n\varphi+\log2-\frac{n}{2n}\cos2n\varphi+\log\tfrac32-\text{usw.}
\]
und durch \textit{Summation}
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}+\cos2\varphi\cdot\Psi\frac{2-n}{n}\\[4pt]
&+\cos3\varphi\cdot\Psi\frac{3-n}{n}+\text{usw.}\\[4pt]
&+\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)+\Psi0
\\[4pt]
&=-n(\cos\varphi+\tfrac12\cos2\varphi+\tfrac13\cos3\varphi+\tfrac14\cos4\varphi+\text{usw. ins Unendliche})
\end{aligned}
\]
Für einen Wert von $x$, der nicht größer als die Einheit ist, gilt aber allgemein
\[
\begin{aligned}
&\log(1-2x\cos\varphi+xx)\\[4pt]
&=-2(x\cos\varphi+\tfrac12xx\cos2\varphi+\tfrac13x^3\cos3\varphi+\text{usw.})
\end{aligned}
\]
Diese Reihe ergibt sich leicht aus der Entwicklung von $\log(1-rx)+\log\left(1-\frac xr\right)$, wobei $r$ die Größe $\cos\varphi+\BareRoot{-1}\cdot\sin\varphi$ bezeichnet. Hierdurch geht die vorige Gleichung über in
\[
\begin{aligned}
&\cos\varphi\cdot\Psi\frac{1-n}{n}+\cos2\varphi\cdot\Psi\frac{2-n}{n}\\[4pt]
&+\cos3\varphi\cdot\Psi\frac{3-n}{n}+\text{usw.}\\[4pt]
&+\cos(n-1)\varphi\cdot\Psi\left(-\frac1n\right)
\\[4pt]
&=-\Psi0+\tfrac12n\log(2-2\cos\varphi)
\end{aligned}
\tag*{[72]}\]
In dieser Gleichung setze man der Reihe nach $\varphi=\omega$, $\varphi=2\omega$, $\varphi=3\omega$ usw. bis $\varphi=(n-1)\omega$, multipliziere diese Gleichungen in derselben Reihenfolge mit $\cos m\omega$, $\cos2m\omega$, $\cos3m\omega$ usw. bis $\cos(n-1)m\omega$ und füge zur Summe der Produkte Gleichung 71 hinzu:
\[
\begin{aligned}
&\Psi\frac{1-n}{n}+\Psi\frac{2-n}{n}+\Psi\frac{3-n}{n}+\text{usw.}+\Psi\left(-\frac1n\right)\\[4pt]
&=(n-1)\Psi0-n\log n
\end{aligned}
\]
Berücksichtigt man nun, dass
\[
\begin{aligned}
&1+\cos m\omega\cdot\cos k\omega+\cos2m\omega\cdot\cos2k\omega\\[4pt]
&+\cos3m\omega\cdot\cos3k\omega
+\text{usw.}+\cos(n-1)m\omega\cdot\cos(n-1)k\omega=0
\end{aligned}
\]
gilt, wobei $k$ eine der Zahlen $1,2,3\ .\ .\ .\ .\ (n-1)$ mit Ausnahme der beiden $m$ und $n-m$ bezeichnet, für die jene Summe $=\tfrac12n$ wird, so ist ersichtlich, dass aus der Summation jener Gleichungen nach Division durch $\frac n2$ folgt:
\[
\begin{aligned}
&\Psi\left(-\frac mn\right)+\Psi\left(-\frac{n-m}{m}\right)=
\\[4pt]
&2\Psi0-2\log n+\cos m\omega\cdot\log(2-2\cos\omega)\\[4pt]
&+\cos2m\omega\cdot\log(2-2\cos2\omega)
\\[4pt]
&+\cos3m\omega\cdot\log(2-2\cos3\omega)+\text{usw.}\\[4pt]
&+\cos(n-1)m\omega\cdot\log(2-2\cos(n-1)\omega)
\end{aligned}
\tag*{[73]}\]
Offenbar ist das letzte Glied dieser Gleichung $=\cos m\omega\cdot\log(2-2\cos\omega)$, das\SourceLeaf{166} vorletzte $=\cos 2m\omega.\log(2-2\cos 2\omega)$ usw., sodass stets je zwei Glieder gleich sind, mit Ausnahme, wenn $n$ gerade ist, des einzelnen Gliedes $\cos\frac{n}{2}.m\omega\log(2-2\cos\frac{n}{2}\omega)$; dieses wird $=+2\log 2$ für gerades $m$ oder $=-2\log 2$ für \mbox{ungerades $m$}. Verbinden wir nun mit Gleichung 73 die Gleichung
\[
\Psi\left(-\frac{m}{n}\right)-\Psi\left(-\frac{n-m}{n}\right)=\pi\operatorname{cotang}\frac{m}{n}\pi
\]
so haben wir für einen ungeraden Wert von $n$, sofern $m$ eine positive ganze Zahl kleiner als $n$ ist,
\[
\begin{aligned}
&{}\text{[74]}\qquad \Psi\left(-\frac{m}{n}\right)
\\[4pt]
&=\Psi 0+\tfrac12\pi\operatorname{cotang}\frac{m\pi}{n}-\log n\\[4pt]
&+\cos\frac{2m\pi}{n}.\log\left(2-2\cos\frac{2\pi}{n}\right)
\\[4pt]
&+\cos\frac{4m\pi}{n}.\log\left(2-2\cos\frac{4\pi}{n}\right)\\[4pt]
&+\cos\frac{6m\pi}{n}.\log\left(2-2\cos\frac{6\pi}{n}\right)+\text{usw.}
\\[4pt]
&+\cos\frac{(n-1)m\pi}{n}.\log\left(2-2\cos\frac{(n-1)\pi}{n}\right)
\end{aligned}
\]
Für einen geraden Wert von $n$ dagegen
\[
\begin{aligned}
&{}\text{[75]}\qquad \Psi\left(-\frac{m}{n}\right)
\\[4pt]
&=\Psi 0+\tfrac12\pi\operatorname{cotang}\frac{m\pi}{n}-\log n\\[4pt]
&+\cos\frac{2m\pi}{n}\log\left(2-2\cos\frac{2\pi}{n}\right)
\\[4pt]
&+\cos\frac{4m\pi}{n}\log\left(2-2\cos\frac{4\pi}{n}\right)+\text{usw.}\\[4pt]
&+\cos\frac{(n-2)m\pi}{n}\log\left(2-2\cos\frac{(n-2)\pi}{n}\right)
\pm\log 2
\end{aligned}
\]
wobei das obere Zeichen für gerades $m$, das untere für ungerades gilt. So ergibt sich beispielsweise
\[
\begin{aligned}
&\Psi\left(-\tfrac14\right)=\Psi 0+\tfrac12\pi-3\log 2, 
\\[4pt]
&\Psi\left(-\tfrac34\right)=\Psi 0-\tfrac12\pi-3\log 2
\\[4pt]
&\Psi\left(-\tfrac13\right)=\Psi 0+\tfrac12\pi\BareRoot{\tfrac13}-\tfrac32\log 3, 
\\[4pt]
&\Psi\left(-\tfrac23\right)=\Psi 0-\tfrac12\pi\BareRoot{\tfrac13}-\tfrac22\log 3
\end{aligned}
\]
Verbindet man im Übrigen diese Gleichungen mit Gleichung 64, so zeigt sich von selbst, dass sich $\Psi z$ allgemein für \emph{jeden rationalen Wert} von $z$, sei er positiv oder negativ, durch $\Psi 0$ und Logarithmen bestimmen lässt; dieser Satz ist gewiss höchst bemerkenswert.

\SixthArticle{34}
Da nach Artikel 28 $\Pi\lambda$ der Wert des Integrals $\int y^\lambda e^{-y}\mathrm{d}y$ von $y=0$ bis $y=\infty$ ist, sofern $\lambda+1$ eine positive Größe ist, ergibt sich durch Differentiation nach $\lambda$
\[
\frac{\mathrm{d}\Pi\lambda}{\mathrm{d}\lambda}
=\frac{\mathrm{d}\int y^\lambda e^{-y}\mathrm{d}y}{\mathrm{d}\lambda}
=\int y^\lambda e^{-y}\log y\,\mathrm{d}y
\]
oder
\[
\begin{aligned}
&[76]\qquad \Pi\lambda.\Psi\lambda=\int y^\lambda e^{-y}\log y.\mathrm{d}y,\\[4pt]
&\quad\text{von }y=0\text{ bis }y=\infty
\end{aligned}
\]
\par\SourceLeaf{167}
{\raggedright\parindent=1.2em Setzt man allgemeiner $y=z^\alpha$, $\alpha\lambda+\alpha-1=\beta$, so ist der Wert des Integrals $\int z^\beta e^{-z^\alpha}\log z\,\mathrm{d}z$ von $z=0$ bis $z=\infty$ gleich\par}
\[
\begin{aligned}
&=\frac{1}{\alpha\alpha}\Pi\left(\frac{\beta+1}{\alpha}-1\right).\Psi\left(\frac{\beta+1}{\alpha}-1\right)
\\[4pt]
&=\frac{1}{\alpha(\beta+1)}\Pi\frac{\beta+1}{\alpha}.\Psi\frac{\beta+1}{\alpha}
-\frac{1}{(\beta+1)^2}\Pi\frac{\beta+1}{\alpha}
\end{aligned}
\]
sofern $\beta+1$ und $\alpha$ zugleich positive Größen sind; oder er ist derselben Größe mit entgegengesetztem Zeichen gleich, wenn sowohl $\beta+1$ als auch $\alpha$ negativ sind.

\SixthArticle{35}
Nicht nur das Produkt $\Pi\lambda.\Psi\lambda$, sondern auch die Funktion $\Psi\lambda$ selbst lässt sich durch ein bestimmtes Integral darstellen. Bezeichnet $k$ eine positive ganze Zahl, so hat das Integral $\int\frac{x^\lambda-x^{\lambda+k}}{1-x}.\mathrm{d}x$ von $x=0$ bis $x=1$ den Wert
\[
=\frac{1}{\lambda+1}+\frac{1}{\lambda+2}+\frac{1}{\lambda+3}+\text{usw.}+\frac{1}{\lambda+k}
\]
Da ferner der Wert des Integrals $\int\left(\frac{1}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x$ allgemein $=\mathrm{Const.}+\log\frac{1-x^k}{1-x}$ ist, ist sein Wert zwischen den Grenzen $x=0$ und $x=1$ $=\log k$; daraus ergibt sich für das Integral $S=\int\left(\frac{1-x^\lambda+x^{\lambda+k}}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x$ zwischen denselben Grenzen der Wert
\[
=\log k-\frac{1}{\lambda+1}-\frac{1}{\lambda+2}-\frac{1}{\lambda+3}-\text{usw.}-\frac{1}{\lambda+k}
\]
Diesen Ausdruck wollen wir mit $\Omega$ bezeichnen. Zerlegen wir das Integral $S$ in zwei Teile:
\[
\int\left(\frac{1-x^\lambda}{1-x}\right)\mathrm{d}x+\int\left(\frac{x^{\lambda+k}}{1-x}-\frac{kx^{k-1}}{1-x^k}\right)\mathrm{d}x
\]
Der erste Teil $\int\frac{1-x^\lambda}{1-x}.\mathrm{d}x$ geht, wenn $x=y^k$ gesetzt wird, über in
\[
\int\frac{ky^{k-1}-ky^{\lambda k+k-1}}{1-y^k}\mathrm{d}y
\]
woraus sich von selbst ergibt, dass sein Wert von $x=0$ bis $x=1$ dem Wert des Integrals
\[
\int\frac{kx^{k-1}-kx^{\lambda k+k-1}}{1-x^k}\mathrm{d}x
\]
zwischen denselben Grenzen gleich ist, da man den Buchstaben $y$ unter dieser Einschränkung offenbar in $x$ ändern darf. Hierdurch wird das Integral $S$ zwischen denselben Grenzen zu
\[
=\int\left(\frac{x^{\lambda+k}}{1-x}-\frac{kx^{\lambda k+k-1}}{1-x^k}\right)\mathrm{d}x
\]
Dieses Integral geht aber, wenn $x^k=z$ gesetzt wird, über in
\SourceLeaf{168}
\[
\int\left(\frac{z^{\frac{\lambda+1}{k}}}{k(1-z)^{\frac{1}{k}}}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
\]
was also zwischen den Grenzen $z=0$ und $z=1$ genommen gleich $\Omega$ ist. Wächst aber $k$ ins Unendliche, so ist der Grenzwert von $\Omega$ gleich $\Psi\lambda$, der Grenzwert von $\frac{\lambda+1}{k}$ gleich $0$, der Grenzwert von $k(1-z)^{\frac{1}{k}}$ dagegen gleich $\log\frac{1}{z}$ oder $-\log z$. Wir haben daher
\[
\begin{aligned}
&[77]\qquad \Psi\lambda\\[4pt]
&=\int\left(\frac{1}{\log\frac{1}{z}}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
=\int\left(-\frac{1}{\log z}-\frac{z^\lambda}{1-z}\right)\mathrm{d}z
\end{aligned}
\]
von $z=0$ bis $z=1$.

\SixthArticle{36}
Die bestimmten Integrale, durch die oben die Funktionen $\Pi\lambda$, $\Pi\lambda.\Psi\lambda$ ausgedrückt wurden, mussten auf solche Werte von $\lambda$ beschränkt werden, für die $\lambda+1$ eine positive Größe ist. Diese Einschränkung ergab sich aus der Herleitung selbst; tatsächlich lässt sich leicht erkennen, dass jene Integrale für andere Werte von $\lambda$ stets unendlich werden, obwohl die Funktionen $\Pi\lambda$, $\Pi\lambda.\Psi\lambda$ endlich bleiben können. Auch der Gültigkeit der Formel 77 muss gewiss dieselbe Bedingung zugrunde liegen, dass $\lambda+1$ eine positive Größe ist (andernfalls wird das Integral nämlich gewiss unendlich, obwohl die Funktion $\Psi\lambda$ endlich bleibt); doch scheint die Herleitung der Formel auf den ersten Blick allgemein und keiner Einschränkung unterworfen zu sein. Bei genauerer Betrachtung zeigt sich aber leicht, dass diese Einschränkung bereits in der Analyse selbst enthalten ist, durch die die Formel gewonnen wurde. Wir haben nämlich stillschweigend vorausgesetzt, dass das Integral $\int\frac{1-x^\lambda}{1-x}\mathrm{d}x$, für das wir das gleiche Integral $\int\frac{kx^{k-1}-kx^{\lambda k+k-1}}{1-x^k}\mathrm{d}x$ eingesetzt haben, einen \emph{endlichen} Wert hat; diese Bedingung verlangt, dass $\lambda+1$ eine positive Größe ist. Aus unserer Analyse folgt zwar, dass diese beiden Integrale stets gleich sind, wenn das letztgenannte von $x=0$ bis $x=1-\omega$, das erstgenannte von $x=0$ bis $x=(1-\omega)^k$ erstreckt wird, wie klein die Größe $\omega$ auch sein mag, sofern sie nicht $=0$ ist. Trotzdem konvergieren in dem Fall, in dem $\lambda+1$ keine positive Größe ist, die beiden Integrale von $x=0$ bis zu \emph{derselben} Grenze $x=1-\omega$ keineswegs zur Gleichheit; vielmehr wächst ihre Differenz dann ins Unendliche, wenn $\omega$ gegen Null abnimmt. Dieses Beispiel zeigt, wie viel Umsicht bei der Behandlung unendlicher Größen nötig ist, die nach unserem Urteil in analytischen Schlüssen nur insoweit zugelassen werden dürfen, als sie sich auf die Theorie der Grenzwerte zurückführen lassen.
\SourceLeaf{169}
\SixthArticle{37}
Setzt man in Formel 77 $z=e^{-u}$, so ist ersichtlich, dass sie sich auch folgendermaßen darstellen lässt:
\[
\begin{aligned}
&\Psi\lambda=-\int\left(\frac{e^{-u}}{u}-\frac{e^{-u\lambda-u}}{1-e^{-u}}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{von }u=\infty\text{ bis }u=0,\text{ d. h.}
\end{aligned}
\]
\[
\begin{aligned}
&\text{[78]}\qquad
\Psi\lambda=\int\left(\frac{e^{-u}}{u}-\frac{e^{-\lambda u}}{e^u-1}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{von }u=0\text{ bis }u=\infty.
\end{aligned}
\]
(Ebenso geht der in Artikel 28 angegebene Wert von $\Pi\lambda$, wenn $e^{-y}=\upsilon$ gesetzt wird, in den folgenden über:
\[
\Pi\lambda=\int\left(\log\frac{1}{\upsilon}\right)^\lambda\mathrm{d}\upsilon,
\quad\text{von }\upsilon=0\text{ bis }\upsilon=1)
\]
Ferner ergibt sich aus Formel 77
\[
\text{[79]}\qquad
\Psi\lambda-\Psi\mu=\int\frac{z^\mu-z^\lambda}{1-z}\mathrm{d}z,
\quad\text{von }z=0\text{ bis }z=1
\]
wobei außer $\lambda+1$ auch $\mu+1$ eine positive Größe sein muss.

Setzt man in derselben Formel 77 $z=u^\alpha$, wobei $\alpha$ eine positive Größe bezeichnet, so ergibt sich
\[
\begin{aligned}
&\Psi\lambda=\int\left(-\frac{u^{\alpha-1}}{\log u}
-\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}\right)\mathrm{d}u,
\\[4pt]
&\quad\text{von }u=0\text{ bis }u=1
\end{aligned}
\]
und da ebenso für einen positiven Wert von $\beta$
\[
\Psi\lambda=\int\left(-\frac{u^{\beta-1}}{\log u}
-\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}\right)\mathrm{d}u
\]
gesetzt werden kann, ist ersichtlich, dass
\[
0=\int\left(\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}
+\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}
-\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}\right)\mathrm{d}u
\]
oder
\[
\int\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}\mathrm{d}u
=\int\left(\frac{\beta u^{\beta\lambda+\beta-1}}{1-u^\beta}
-\frac{\alpha u^{\alpha\lambda+\alpha-1}}{1-u^\alpha}\right)\mathrm{d}u
\]
wobei die Integrale stets von $u=0$ bis $u=1$ erstreckt werden. Setzt man aber $\lambda=0$, so kann das letztere Integral \emph{unbestimmt} angegeben werden; es ist nämlich $=\log\frac{1-u^\alpha}{1-u^\beta}$, wenn es für $u=0$ verschwinden soll. Da man also für $u=1$ den Wert $\frac{1-u^\alpha}{1-u^\beta}=\frac{\alpha}{\beta}$ ansetzen muss, ist das Integral $\log\frac{\alpha}{\beta}=\int\frac{u^{\alpha-1}-u^{\beta-1}}{\log u}\mathrm{d}u$ von $u=0$ bis $u=1$, ein Satz, den der berühmte \textsc{Euler} einst mit anderen Methoden hergeleitet hat.
\par\medskip\noindent\hfill\rule{.25\linewidth}{.4pt}\hfill\par

\clearpage\SourceLeaf{170}
\begingroup\fontsize{9}{10}\selectfont
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1}
\begin{center}
\fbox{\fbox{$
$}}
\end{center}
\endgroup

\clearpage\SourceLeaf{172}\pdfbookmark[0]{Neue Methode zur näherungsweisen Bestimmung der Werte von Integralen}{de-seventh-paper}\hypertarget{de-seventh-paper}{}\zlabel{de-seventh-paper}\thispagestyle{empty}
\begin{center}
NEUE METHODE

\medskip
ZUR NÄHERUNGSWEISEN BESTIMMUNG

DER WERTE VON INTEGRALEN

VON

CARL FRIEDRICH GAUSS

DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN AM 16. SEPTEMBER 1814 VORGELEGT.

\par\bigskip\rule{.7\linewidth}{.4pt}\par\medskip
Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iii}.

Gottingae \textsc{mdcccxvi}.
\par\medskip\rule{.7\linewidth}{.4pt}
\end{center}
\clearpage\fancyhead[L]{\small NÄHERUNGSWERTE VON INTEGRALEN}
\SourceLeaf{174}
\begin{center}
NEUE METHODE

ZUR NÄHERUNGSWEISEN BESTIMMUNG

DER WERTE VON INTEGRALEN.

\medskip\rule{.1\linewidth}{.4pt}
\end{center}
\SeventhArticle{1}
Unter den zur näherungsweisen numerischen Bestimmung von Integralen vorgeschlagenen Methoden nehmen die Regeln einen hervorragenden Platz ein, die \textsc{Cotes} im Anschluss an den großen \textsc{Newton} entwickelt hat. Wird nämlich der Wert des Integrals $\int y\,\mathrm{d}x$ von $x=g$ bis $x=h$ gesucht, so sind die Werte von $y$ für diese beiden äußersten Werte von $x$ und für beliebig viele Zwischenwerte, die vom ersten bis zum letzten in gleichen Schritten fortschreiten, mit gewissen numerischen Koeffizienten zu multiplizieren. Die Summe der Produkte, mit $h-g$ multipliziert, liefert dann das gesuchte Integral, und zwar umso genauer, je mehr Glieder bei dieser Rechnung verwendet werden. Da die Grundsätze dieser Methode, die von den Geometern anscheinend seltener angewendet wird, als sie es verdient, meines Wissens nirgends ausführlicher erläutert worden sind, wird es unserem Vorhaben entsprechen, einige Bemerkungen darüber vorauszuschicken.

\SeventhArticle{2}
Die Anzahl der Glieder, die verwendet werden sollen, sei $n+1$, und wir setzen $h-g=\Delta$, sodass die Werte von $x$ gleich $g$, $g+\frac{\Delta}{n}$, $g+\frac{2\Delta}{n}$, $g+\frac{3\Delta}{n}$ usw. bis $g+\Delta$ sind, wobei die entsprechenden Werte von $y$ jeweils $A$, $A^{\prime}$, $A^{\prime\prime}$, $A^{\prime\prime\prime}$ usw. bis $A^{(n)}$ sind. Schließlich werde allgemein $x=g+\Delta t$ gesetzt, sodass $y$ auch als Funktion von $t$ betrachtet werden kann. Wir bezeichnen mit $Y$ die folgende Funktion
\SourceLeaf{175}
\[
\begin{aligned}
&A.\;\frac{(nt-1)(nt-2)(nt-3)\ldotp\ldotp\ldotp\ldotp(nt-n)}{(-1)\quad(-2)\, .\,(-3)\ldotp\ldotp\ldotp\ldotp(-n)}\\
{}+{}&A^{\prime}.\;\frac{nt\, .\,(nt-2)\, .\,(nt-3)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{1\, .\,(-1)\quad(-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(1-n)}\\
{}+{}&A^{\prime\prime}.\;\frac{nt\, .\,(nt-1)\, .\,(nt-3)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{2.\quad1.\quad(-1)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(2-n)}\\
{}+{}&A^{\prime\prime\prime}.\;\frac{nt\, .\,(nt-1)\, .\,(nt-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n)}{3.\quad2.\quad1\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(3-n)}\\
{}+{}&\text{usw.}\\
{}+{}&A^{(n)}.\;\frac{nt(nt-1)\, .\,(nt-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp(nt-n+1)}{n\, .\,(n-1)\quad(n-2)\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp1}
\end{aligned}
\]
oder $\sum\dfrac{A^{(\mu)}T^{(\mu)}}{M^{(\mu)}}$, wobei $\mu$ die einzelnen ganzen Zahlen $0,1,2,3\ldotp\ldotp\ldotp n$ durchläuft,
\[
T^{(\mu)}=\frac{nt(nt-1)(nt-2)(nt-3)\ldotp\ldotp\ldotp\ldotp(nt-n)}{nt-\mu}
\]
\[
M^{(\mu)}\quad\text{Wert von }T\text{ für }nt=\mu.
\]
Offenbar ist $Y$ ein Polynom in $t$ vom Grad $n$, und seine Werte für die einzelnen $n+1$ Werte von $t$, nämlich $0,\frac1n,\frac2n,\frac3n\ldotp\ldotp\ldotp\ldotp1$, sind gleich den Werten von $y$. Ferner ist klar: Ist $Y^{\prime}$ ein anderes Polynom, das für dieselben Werte mit $y$ übereinstimmt, so verschwindet $Y^{\prime}-Y$ für diese Werte und ist daher durch die Faktoren $t,t-\frac1n,t-\frac2n,t-\frac3n\ldotp\ldotp\ldotp\ldotp t-1$ und folglich auch durch deren Produkt (das den Grad $n+1$ hat) teilbar. Somit muss $Y^{\prime}$, sofern es nicht völlig mit $Y$ identisch ist, gewiss einen höheren Grad haben; mit anderen Worten ist $Y$ unter allen Polynomen, deren Grad $n$ nicht überschreitet, das einzige, das für jene $n+1$ Werte mit $y$ übereinstimmt. Bricht also $y$, in eine Reihe nach Potenzen von $t$ entwickelt, vollständig vor dem Glied ab, das $t^{n+1}$ enthält, so ist diese Funktion mit $Y$ identisch. Konvergiert die Reihe dagegen wenigstens so schnell, dass die folgenden Glieder vernachlässigt werden dürfen, so kann die Funktion $Y$ zwischen den Grenzen $t=0,t=1$ oder $x=g,x=h$ an die Stelle von $y$ treten.

\SeventhArticle{3}
Nun geht unser Integral $\int y\,\mathrm{d}x$ in $\Delta\int y\,\mathrm{d}t$ über, von $t=0$ bis $t=1$ genommen. An dessen Stelle verwenden wir nach dem soeben Bemerkten $\Delta\int Y\,\mathrm{d}t$. Entwickelt man also $T^{(\mu)}$ in
\[
\alpha t^n+\beta t^{n-1}+\gamma t^{n-2}+\delta t^{n-3}+\text{usw.}
\]
so ergibt sich für $\int T^{(\mu)}\,\mathrm{d}t$, von $t=0$ bis $t=1$,
\SourceLeaf{176}
\[
=\frac{\alpha}{n+1}+\frac{\beta}{n}+\frac{\gamma}{n-1}+\frac{\delta}{n-2}+\text{usw.}
\]
Setzt man diese Größe $=M^{(\mu)}R^{(\mu)}$, so ergibt sich für das gesuchte Integral
\[
=\Delta(AR+A^{\prime}R^{\prime}+A^{\prime\prime}R^{\prime\prime}+A^{\prime\prime\prime}R^{\prime\prime\prime}+\text{usw.}+A^{(n)}R^{(n)})
\]
Als Beispiel geben wir die Berechnung des Koeffizienten $R^{\prime\prime}$ für $n=5$. Hier ergibt sich
\[
\begin{aligned}
T^{\prime\prime}&=5^5t^5-13\, .\,5^4t^4+59\, .\,5^3t^3-107\, .\,5^2tt+60\, .\,5\, .\,t\\[5pt]
M^{\prime\prime}&=2\times1\times(-1)\times(-2)\times(-3)=-12
\end{aligned}
\]
Daher ist $-12R^{\prime\prime}=\allowbreak \frac{3125}{6}-1625+\allowbreak \frac{7375}{4}-\frac{2675}{3}+\allowbreak 150=\allowbreak -\frac{25}{12}$, und somit $R^{\prime\prime}=\frac{25}{144}$.

Die Rechnung wird etwas kürzer, wenn $2t-1=u$ gesetzt wird. Dann ergibt sich
\[
T^{(\mu)}=\frac{\begin{gathered}(nu+n)(nu+n-2)(nu+n-4)\ldotp\ldotp\ldotp\\(nu-n+4)(nu-n+2)(nu-n)\end{gathered}}{2^n(nu+n-2\mu)}
\]
Wir setzen
\[
\frac{\begin{gathered}(nnuu-nn)\, .\,(nnuu-(n-2)^2)\, .\,(nnuu-(n-4)^2)\\\, .\,(nnuu-(n-6)^2)\ldotp\ldotp\ldotp\ldotp\end{gathered}}{nnuu-(n-2\mu)^2}=U^{(\mu)}
\]
wobei der Zähler in $\ldotp\ldotp\ldotp(nnuu-9)(nnuu-1)$ enden muss, wenn $n$ ungerade ist, oder in $\ldotp\ldotp\ldotp(nnuu-4)nu$, wenn $n$ gerade ist; dann ist
\[
T^{(\mu)}=\frac{(nu-n+2\mu)U^{(\mu)}}{2^n}
\]
Nun ist das Integral $\int T^{(\mu)}\,\mathrm{d}t$, von $t=0$ bis $t=1$ genommen, gleich dem Integral
\[
\int\tfrac12 T^{(\mu)}\,\mathrm{d}u=\int\frac{nuU^{(\mu)}\,\mathrm{d}u}{2^{n+1}}+\int\frac{(2\mu-n)U^{(\mu)}\,\mathrm{d}u}{2^{n+1}}
\]
von $u=-1$ bis $u=+1$.

Setzt man also
\[
U^{(\mu)}=\alpha u^{n-1}+\beta u^{n-3}+\gamma u^{n-5}+\delta u^{n-7}+\text{usw.}
\]
\begingroup\rightskip=0pt plus1fil\relax\noindent (denn es ist von selbst klar, dass die Potenzen $u^{n-2},\allowbreak u^{n-4},\allowbreak u^{n-6}$ usw. fehlen), so verschwindet der Teil $\int\dfrac{nuU^{(n)}\,\mathrm{d}u}{2^{n+1}}$ des Integrals bei einem ungeraden Wert von $n$, der andere Teil $\int\dfrac{(2\mu-n)U^{(\mu)}\,\mathrm{d}u}{2^{n+1}}$ dagegen bei einem geraden Wert. Daher erhält man für das Integral $\int T^{(\mu)}\,\mathrm{d}t$ bei geradem $n$\par\endgroup
\[
=\frac{n}{2^n}\left(\frac{\alpha}{n+1}+\frac{\beta}{n-1}+\frac{\gamma}{n-3}+\frac{\delta}{n-5}+\text{usw.}\right)
\]
\SourceLeaf{177}
bei ungeradem $n$ dagegen
\[
=\frac{2\mu-n}{2^n}\left(\frac{\alpha}{n}+\frac{\beta}{n-2}+\frac{\gamma}{n-4}+\frac{\delta}{n-6}+\text{usw.}\right)
\]
\Needspace{8\baselineskip}In unserem Beispiel ergibt sich
\[
U^{\prime\prime}=(25uu-25)(25uu-9)=625u^4-850uu+225,\quad\text{daher}
\]
\[
-12R^{\prime\prime}=-\tfrac1{32}\left(125-\tfrac{850}{3}+225\right)=-\tfrac{25}{12}\quad\text{wie oben.}
\]
Es ist zu beachten: $U^{(n-\mu)}=U^{(\mu)}$ und daher $\int T^{(n-\mu)}\,\mathrm{d}t=\pm\int T^{(\mu)}\,\mathrm{d}t$. Das obere Zeichen gilt bei geradem $n$, das untere bei ungeradem. Da ferner leicht einzusehen ist, dass ebenso $M^{(n-\mu)}=\pm M^{(\mu)}$ gilt, gilt stets $R^{(n-\mu)}=R^{(\mu)}$; das heißt, unter den Koeffizienten $R,R^{\prime},R^{\prime\prime}\ldotp\ldotp\ldotp\ldotp R^{(n)}$ ist der letzte gleich dem ersten, der vorletzte gleich dem zweiten und so weiter.

\SeventhArticle{4}
Die von \textsc{Cotes} bis $n=10$ berechneten numerischen Werte dieser Koeffizienten schreiben wir hier aus der \textit{Harmonia Mensurarum} ab.

Für $n=1$, also bei zwei Gliedern.
\[
R=R^{\prime}=\tfrac12
\]
Für $n=2$, also bei drei Gliedern.
\[
R=R^{\prime\prime}=\tfrac16,\ R^{\prime}=\tfrac23
\]
Für $n=3$, also bei vier Gliedern.
\[
R=R^{\prime\prime\prime}=\tfrac18,\ R^{\prime}=R^{\prime\prime}=\tfrac38
\]
Für $n=4$, also bei fünf Gliedern.
\[
\begin{gathered}
R=R^{\prime\prime\prime\prime}=\tfrac7{90},\quad R^{\prime}=R^{\prime\prime\prime}=\tfrac{16}{45},\\[5pt]
R^{\prime\prime}=\tfrac2{15}
\end{gathered}
\]
Für $n=5$, also bei sechs Gliedern.
\[
\begin{gathered}
R=R^{\mathrm{V}}=\tfrac{19}{288},\quad R^{\prime}=R^{\prime\prime\prime\prime}=\tfrac{25}{96},\\[5pt]
R^{\prime\prime}=R^{\prime\prime\prime}=\tfrac{25}{144}
\end{gathered}
\]
Für $n=6$, also bei sieben Gliedern.
\[
\begin{gathered}
R=R^{\mathrm{VI}}=\tfrac{41}{840},\quad R^{\prime}=R^{\mathrm{V}}=\tfrac9{35},\\[5pt]
R^{\prime\prime}=R^{\mathrm{IV}}=\tfrac9{280},\quad R^{\prime\prime\prime}=\tfrac{34}{105}
\end{gathered}
\]
Für $n=7$, also bei acht Gliedern.
\[
\begin{gathered}
R=R^{\mathrm{VII}}=\tfrac{751}{17280},\quad R^{\prime}=R^{\mathrm{VI}}=\tfrac{3577}{17280},\\[5pt]
R^{\prime\prime}=R^{\mathrm{V}}=\tfrac{49}{640},\quad R^{\prime\prime\prime}=R^{\prime\prime\prime\prime}=\tfrac{2989}{17280}
\end{gathered}
\]
Für $n=8$, also bei neun Gliedern.
\[
\begin{gathered}
R=R^{\mathrm{VIII}}=\tfrac{989}{28350},\quad R^{\prime}=R^{\mathrm{VII}}=\tfrac{2944}{14175},\\[5pt]
R^{\prime\prime}=R^{\mathrm{VI}}=-\tfrac{464}{14175},\quad R^{\prime\prime\prime}=R^{\mathrm{V}}=\tfrac{5248}{14175},\\[5pt]
R^{\mathrm{IV}}=-\tfrac{454}{2835}
\end{gathered}
\]
\SourceLeaf{178}
Für $n=9$, also bei zehn Gliedern.
\[
\begin{gathered}
R=R^{\mathrm{IX}}=\frac{2857}{89600},\quad R^{\prime}=R^{\mathrm{VIII}}=\frac{15741}{89600},\\[5pt]
R^{\prime\prime}=R^{\mathrm{VII}}=\frac{27}{2240},\quad R^{\prime\prime\prime}=R^{\mathrm{VI}}=\frac{1209}{5600},\\[5pt]
R^{\mathrm{IV}}=R^{\mathrm{V}}=\frac{2889}{44800}
\end{gathered}
\]
Für $n=10$, also bei elf Gliedern.
\[
\begin{gathered}
R=R^{\mathrm{X}}=\frac{16067}{598752},\quad R^{\prime}=R^{\mathrm{IX}}=\frac{26575}{149688}.\quad
R^{\prime\prime}=R^{\mathrm{VIII}}=-\frac{16175}{199584},\\[5pt]
R^{\prime\prime\prime}=R^{\mathrm{VII}}=\frac{5675}{12474},\quad R^{\mathrm{IV}}=R^{\mathrm{VI}}=-\frac{4825}{11088},\\[5pt]
R^{\mathrm{V}}=\frac{17807}{24948}.
\end{gathered}
\]

\SeventhArticle{5}

Da die Formel $\Delta(AR+\allowbreak A^{\prime}R^{\prime}+\allowbreak A^{\prime}R^{\prime}+\allowbreak A^{\prime\prime}R^{\prime\prime}+\allowbreak \text{usw.}+\allowbreak A^{(n)}R^{(n)})$ das Integral $\int y\,\mathrm{d}x$ von $x=g$ bis $x=g+\Delta$ oder das Integral $\Delta\int y\,\mathrm{d}t$ von $t=0$ bis $t=1$ genau darstellt, wenn $y$, in eine Reihe entwickelt, die Potenz $t^n$ nicht überschreitet, dagegen nur näherungsweise, wenn $y$ darüber hinausgeht, müssen wir noch zeigen, wie der durch die unmittelbar folgenden Glieder verursachte Fehler zu bestimmen ist. Wir bezeichnen allgemein mit $k^{(m)}$ die Differenz zwischen dem wahren Wert des Integrals $\int t^m\,\mathrm{d}t$ von $t=0$ bis $t=1$ und dem durch die Formel erhaltenen Wert, sodass
\[
\begin{aligned}
k&=1-R-R^{\prime}-R^{\prime\prime}-R^{\prime\prime\prime}-\text{usw.}-R^{(n)}\\
k^{\prime}&=\frac12-\frac1n(R^{\prime}+2R^{\prime\prime}+3R^{\prime\prime\prime}+\text{usw.}+nR^{(n)})\\
k^{\prime\prime}&=\frac13-\frac1{nn}(R^{\prime}+4R^{\prime\prime}+9R^{\prime\prime\prime}+\text{usw.}+nnR^{(n)})\\
k^{\prime\prime\prime}&=\frac14-\frac1{n^2}(R^{\prime}+8R^{\prime\prime}+27R^{\prime\prime\prime}+\text{usw.}\ n^3R^{(n)})
\end{aligned}
\]
usw. Wird also $y$ in die Reihe
\[
K+K^{\prime}t+K^{\prime\prime}tt+K^{\prime\prime\prime}t^3+\text{usw.}
\]
entwickelt, so stellt der folgende Ausdruck offenbar die Differenz zwischen dem wahren Wert des Integrals $\int y\,\mathrm{d}t$ und dem durch die Formel gelieferten Näherungswert dar:
\[
Kk+K^{\prime}k^{\prime}+K^{\prime\prime}k^{\prime\prime}+K^{\prime\prime\prime}k^{\prime\prime\prime}+\text{usw.}
\]
Aber $k$, $k^{\prime}$, $k^{\prime\prime}$ usw. bis $k^{(n)}$ verschwinden offenbar von selbst ($=0$); die Korrektur der Näherungsformel lautet daher
\[
K^{(n+1)}k^{(n+1)}+K^{(n+2)}k^{(n+2)}+K^{(n+3)}k^{(n+3)}+\text{usw.}
\]

Die Beschaffenheit der Größen $k^{(n+1}$, $k^{(n+2)}$ usw. werden wir unten genauer untersuchen. Hier genügt es, für die einzelnen Werte von $n$ die Zahlenwerte der ersten oder der zweiten anzugeben, damit sich daraus der Genauigkeitsgrad der Näherungsformel beurteilen lässt.
\SourceLeaf{179}

\begin{longtable}{@{}l@{\quad}l@{}}
$\text{Für }n=1\ \text{haben wir }$ & $k^{\prime\prime}=-\frac16,\quad k^{\prime\prime\prime}=-\frac14,\quad k^{\prime\prime\prime\prime}=-\frac3{10}$ \\[16pt]
$\text{Für }n=2\ \text{finden wir }$ & $k^{\prime\prime\prime}=0,\quad k^{\prime\prime\prime\prime}=-\frac1{120},\quad k^{\mathrm{V}}=-\frac1{48}$ \\[16pt]
$\text{Für }n=3\ \text{ergibt sich }$ & $k^{\prime\prime\prime\prime}=-\frac1{270},\quad k^{\mathrm{V}}=-\frac1{108}$ \\[16pt]
$\text{Für }n=4\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{V}}=0,\quad k^{\mathrm{VI}}=-\frac1{2688},\quad k^{\mathrm{VII}}=-\frac1{768}$ \\[16pt]
$\text{Für }n=5\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VI}}=-\frac{11}{52500},\quad k^{\mathrm{VII}}=-\frac{11}{15000}$ \\[16pt]
$\text{Für }n=6\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VII}}=0,\quad k^{\mathrm{VIII}}=-\frac1{38880},\quad k^{\mathrm{IX}}=-\frac1{8640}$ \\[16pt]
$\text{Für }n=7\ldotp\ldotp\ldotp\ $ & $k^{\mathrm{VIII}}=-\frac{167}{10588410},\quad k^{\mathrm{IX}}=-\frac{167}{2352980}$ \\[16pt]
$\text{Für }n=8\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{IX}}=0,\quad k^{\mathrm{X}}=-\frac{37}{17301504},\\[3pt]&k^{\mathrm{XI}}=-\frac{37}{3145728}\end{aligned}$ \\[16pt]\noalign{\vskip 8pt}
$\text{Für }n=9\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{X}}=-\frac{865}{631351908},\\[3pt]&k^{\mathrm{XI}}=-\frac{865}{114791256}\end{aligned}$ \\[16pt]\noalign{\vskip 8pt}
$\text{Für }n=10\ldotp\ldotp\ldotp\ $ & $\begin{aligned}[t]&k^{\mathrm{XI}}=0,\quad k^{\mathrm{XII}}=-\frac{26927}{136500000000},\\[3pt]&k^{\mathrm{XIII}}=-\frac{26927}{21000000000}\end{aligned}$ \\[16pt]
\end{longtable}

Bei einem geraden Wert von $n$ beobachten wir hier überall $k^{(n+1)}=0$ und außerdem $k^{(n+3)}=\frac{n+3}{2}k^{(n+2)}$; bei einem ungeraden Wert von $n$ ergibt sich dagegen überall $k^{(n+2)}=\frac{n+2}{2}k^{(n+1)}$. Der Grund dieser Ergebnisse lässt sich leicht aus den folgenden Betrachtungen entnehmen.

Wir bezeichnen allgemein mit $l^{(m)}$ die Differenz zwischen dem wahren Wert des Integrals $\int(t-\frac12)^m\,\mathrm{d}t$ von $t=0$ bis $t=1$ und dem durch die Näherungsformel erhaltenen Wert, sodass
\[
\begin{aligned}
l^{(m)}={}&\int(t-\tfrac12)^m\,\mathrm{d}t
-\bigl[(-\tfrac12)^mR+(\tfrac1n-\tfrac12)^mR^{\prime}
\\ &\qquad +(\tfrac2n-\tfrac12)^mR^{\prime\prime}+(\tfrac3n-\tfrac12)^mR^{\prime\prime\prime}+\text{usw.}\\
&\qquad +(\tfrac12-\tfrac1n)^mR^{(n-1)}+(\tfrac12)^mR^{(n)}\bigr]
\end{aligned}
\]
wobei das Integral von $t=0$ bis $t=1$ genommen wird. Offenbar verschwinden bei einem ungeraden Wert von $m$ sowohl der wahre als auch der angenäherte Wert des Integrals. Es ist daher $l^{\prime}=0$, $l^{\prime\prime\prime}=0$, $l^{\mathrm{V}}=0$, $l^{\mathrm{VII}}=0$ usw., oder allgemein $l^{(m)}=0$ bei einem ungeraden Wert von $m$. Bei einem geraden Wert von $m$ geben wir der Formel dagegen die folgende Gestalt
\[
\begin{aligned}
l^{(m)}={}&\frac1{2^m(m+1)}-\frac2{n^m}\bigl((\tfrac12n)^mR
+(\tfrac12n-1)^mR^{\prime}\\ &\qquad +(\tfrac12n-2)^mR^{\prime\prime}+\text{usw.}\\
&\qquad +2^mR^{(\frac12n-2)}+R^{(\frac12n-1)}\bigr)
\end{aligned}
\]
wenn zugleich $n$ gerade ist; oder die folgende Gestalt
\[
\begin{aligned}
l^{(m)}={}&\frac1{2^m}\bigl(\frac1{m+1}-\frac2{n^m}\bigl(n^mR
+(n-2)^mR^{\prime}\\ &\qquad +(n-4)^mR^{\prime\prime}+\text{usw.}\\
&\qquad +3^mR^{(\frac12n-\frac32)}+R^{(\frac12n-\frac12)}\bigr)\bigr)
\end{aligned}
\]
wenn zugleich $n$ ungerade ist.
\par\SourceLeaf{180}
Ergibt sich also bei der Entwicklung von $y$ in eine Reihe nach Potenzen von $t-\frac12$
\[
y=L+L^{\prime}(t-\tfrac12)+L^{\prime\prime}(t-\tfrac12)^2+L^{\prime\prime\prime}(t-\tfrac12)^3+\text{usw.}
\]
so lautet die am Näherungswert des Integrals $\int y\,\mathrm{d}t$ von $t=0$ bis $t=1$ anzubringende Korrektur
\[
Ll+L^{\prime\prime}l^{\prime\prime}+L^{\prime\prime\prime\prime}l^{\prime\prime\prime\prime}+L^{\mathrm{VI}}l^{\mathrm{VI}}+\text{usw.}
\]
\Needspace{14\baselineskip}oder vielmehr, da $l^{(m)}$ für jeden ganzzahligen Wert von $m$, der nicht größer als $n$ ist, notwendig verschwindet, lautet die Korrektur
\[
L^{(n+2)}l^{(n+2)}+L^{(n+4)}l^{(n+4)}+L^{(n+6)}l^{(n+6)}+\text{usw.}
\]
bei geradem $n$ oder
\[
L^{(n+1)}l^{(n+1)}+L^{(n+3)}l^{(n+3)}+L^{(n+5)}l^{(n+5)}+\text{usw.}
\]
bei ungeradem $n$.

Die Korrekturen $l^{(m)}$ lassen sich nun sehr leicht auf $k^{(m)}$ zurückführen und umgekehrt. Da nämlich
\[
(t-\tfrac12)^m=t^m-\tfrac12m\mathbin{.}t^{m-1}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}t^{m-2}+\text{usw.}
\]
so ergibt sich
\[
l^{(m)}=k^{(m)}-\tfrac12m k^{(m-1)}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}k^{(m-2)}+\text{usw.}
\]
Ebenso ergibt sich
\[
k^{(m)}=l^{(m)}+\tfrac12m l^{(m-1)}
+\tfrac14\mathbin{.}\frac{m(m-1)}{1\mathbin{.}2}l^{(m-1)}+\text{usw.}
\]

Aus der letzteren Formel werden die Glieder entfernt, in denen $l$ einen ungeraden Index hat; beide Formeln sind jedoch nur bis zum Index $n+1$ einschließlich fortzusetzen. Wir haben daher offenbar
\[
\begin{aligned}
&\textit{bei geradem $n$}\\
&\qquad k^{(n+1)}=0\\
&\qquad k^{(n+2)}=l^{(n+2)}\\
&\qquad k^{(n+3)}=\frac{n+3}{2}\mathbin{.}l^{(n+2)}\\
&\textit{bei ungeradem $n$}\\
&\qquad k^{(n+1)}=l^{(n+1)}\\
&\qquad k^{(n+2)}=\frac{n+2}{2}\mathbin{.}l^{(n+1)}
\end{aligned}
\]
woraus die oben angegebenen Beobachtungen folgen.
\SourceLeaf{181}
\SeventhArticle{6}

Im Allgemeinen wird es daher bei der Anwendung des Verfahrens von Cotes vorzuziehen sein, $n$ einen geraden Wert zu geben, also eine ungerade Anzahl von Gliedern zu verwenden. Die Genauigkeit nimmt nämlich nur sehr wenig zu, wenn wir von einem geraden Wert von $n$ zum nächsthöheren ungeraden übergehen, da der Fehler von derselben Ordnung bleibt, wenn auch sein Koeffizient etwas kleiner ist. Geht man dagegen von einem ungeraden Wert von $n$ zum nächstfolgenden geraden über, so erhöht sich die Ordnung des Fehlers um zwei, und ein stärker verminderter Koeffizient erhöht die Genauigkeit zusätzlich. Werden beispielsweise fünf Glieder verwendet, also bei $n=4$, so wird der Fehler näherungsweise durch $-\frac{1}{2688}K^6$ oder durch $-\frac{1}{2688}L^6$ ausgedrückt. Setzt man $n=5$, so ist der Fehler näherungsweise $-\frac{11}{52500}K^6$ oder $-\frac{11}{52500}L^6$ und somit noch nicht einmal auf die Hälfte des vorigen Fehlers herabgesetzt. Setzt man dagegen $n=6$, so ergibt sich für den Fehler näherungsweise $=-\frac{1}{38880}K^8$ oder $=-\frac{1}{38880}L^8$; die Genauigkeit nimmt dabei umso mehr zu, je schneller die Reihe, in die die Funktion entwickelt wird, bereits von sich aus konvergiert.

\SeventhArticle{7}

Nach diesen vorausgeschickten Bemerkungen über das Verfahren von Cotes gehen wir zu einer allgemeinen Untersuchung über und lassen die Bedingung fallen, dass die Werte von $x$ eine arithmetische Folge bilden. Wir behandeln also die Aufgabe, den Wert des Integrals $\int y\,\mathrm{d}x$ zwischen gegebenen Grenzen aus einigen gegebenen Werten von $y$ entweder genau oder möglichst nahe zu bestimmen. Wir nehmen an, das Integral sei von $x=g$ bis $x=g+\Delta$ zu nehmen, und führen anstelle von $x$ eine andere Variable $t=\frac{x-g}{\Delta}$ ein, sodass das Integral $\Delta\int y\,\mathrm{d}t$ von $t=0$ bis $t=1$ zu untersuchen ist. Die $n+1$ gegebenen Werte von $y$, nämlich $A,\ A^{\prime},\ A^{\prime\prime},\ A^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp A^{(n)}$, sollen den verschiedenen Werten von $t$, nämlich $a,\ a^{\prime},\ a^{\prime\prime},\ a^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp a^{(n)}$, entsprechen, und wir bezeichnen mit $Y$ das folgende Polynom vom Grad $n$:
\[
\begin{aligned}
& A\;\frac{(t-a^{\prime})(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a-a^{\prime})(a-a^{\prime\prime})(a-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a-a^{(n)})}\\[6pt]
&{}+A^{\prime}\;\frac{(t-a)(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a^{\prime}-a)(a^{\prime}-a^{\prime\prime})(a^{\prime}-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{\prime}-a^{(n)})}\\[6pt]
&{}+A^{\prime\prime}\;\frac{(t-a)(t-a^{\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})}
{(a^{\prime\prime}-a)(a^{\prime\prime}-a^{\prime})(a^{\prime\prime}-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{\prime\prime}-a^{(n)})}\\[6pt]
&{}+\text{usw.}\\[6pt]
&{}+A^{(n)}\;\frac{(t-a)(t-a^{\prime})(t-a^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n-1)})}
{(a^{(n)}-a)(a^{(n)}-a^{\prime})(a^{(n)}-a^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(a^{(n)}-a^{(n-1)})}
\end{aligned}
\]
Offenbar stimmen die Werte dieser Funktion, wenn $t$ einer der Größen $a,\allowbreak \ a^{\prime},\allowbreak \ a^{\prime\prime},\allowbreak \ a^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp a^{(m)}$ gleichgesetzt wird, mit den entsprechenden Werten der Funktion $y$ überein. Daraus\SourceLeaf{182} schließen wir wie in Artikel 2, dass $Y$ mit $y$ identisch ist, wenn $y$ ebenfalls ein Polynom ist, dessen Grad $n$ nicht überschreitet, oder dass sie zumindest an die Stelle von $y$ treten kann, wenn $y$, in eine Reihe nach Potenzen von $t$ entwickelt, so schnell konvergiert, dass Glieder höherer Ordnungen vernachlässigt werden dürfen.

\expandafter\def\csname HistoricalNoteText19\endcsname{Es wird kaum nötig sein, darauf hinzuweisen, dass die Zeichen $T,T^{\prime},T^{\prime\prime}$ hier in einem anderen Sinn gebraucht werden als in Artikel 2.}

\SeventhArticle{8}
Um nun das Integral $\int Y\,\mathrm{d}t$ zu bestimmen, betrachten wir die einzelnen Teile von $Y$. Wir bezeichnen das Produkt
\[
(t-a)(t-a^{\prime})(t-a^{\prime\prime})(t-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(t-a^{(n)})
\]
mit $T$. Durch Ausmultiplizieren dieses Produkts ergibt sich
\[
T=t^{n+1}+\alpha t^n+\alpha^{\prime}t^{n-1}+\alpha^{\prime\prime}t^{n-2}+\text{usw.}+\alpha^{(n)}
\]
Der Zähler des Bruchs, mit dem im ersten Teil von $Y$ die Größe $A$ multipliziert ist, lautet $=\frac{T}{t-a}$; die Zähler in den folgenden Teilen sind entsprechend $\frac{T}{t-a^{\prime}},\frac{T}{t-a^{\prime\prime}},\frac{T}{t-a^{\prime\prime\prime}}$ usw. Die Nenner sind dagegen nichts anderes als die Werte dieser Zähler, wenn jeweils $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$ usw. gesetzt wird. Wir bezeichnen diese Nenner entsprechend mit $M,M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw., sodass
\[
\begin{aligned}&Y=\frac{AT}{M(t-a)}+\frac{A^{\prime}T}{M^{\prime}(t-a^{\prime})}+\frac{A^{\prime\prime}T}{M^{\prime\prime}(t-a^{\prime\prime})}\\ &+\text{usw.}+\frac{A^{(n)}T}{M^{(n)}(t-a^{(n)})}\end{aligned}
\]
Da $T=0$ für $t=a$ ist, haben wir die identische Gleichung
\[
a^{n+1}+\alpha a^n+\alpha^{\prime}a^{n-1}+\alpha^{\prime\prime}a^{n-2}+\text{usw.}+\alpha^{(n)}=0
\]
und daher
\[
\begin{aligned}
T={}&t^{n+1}-a^{n+1}+\alpha(t^n-a^n)+\alpha^{\prime}(t^{n-1}-a^{n-1})
\\ &+\alpha^{\prime\prime}(t^{n-2}-a^{n-2})+\text{usw.}\\
&+\alpha^{(n-1)}(t-a)
\end{aligned}
\]
Division durch $t-a$ ergibt nun
\[
\begin{aligned}
\frac{T}{t-a}={}&t^n+at^{n-1}+aat^{n-2}+a^3t^{n-3}+\text{usw.}+a^n\\[4pt]
&+\alpha t^{n-1}+\alpha at^{(n-2)}+\alpha aat^{n-3}+\text{usw.}+\alpha a^{n-1}\\[4pt]
&\hspace{1.01em}+\alpha^{\prime}t^{n-2}+\alpha^{\prime}at^{n-3}+\text{usw.}+\alpha^{\prime}a^{n-2}\\[4pt]
&\hspace{2.01em}+\alpha^{\prime\prime}t^{n-3}+\text{usw.}+\alpha^{\prime\prime}a^{n-3}\\[4pt]
&\hspace{3.01em}+\text{usw. usw.}\\[4pt]
&\hspace{4.01em}+\alpha^{(n-1)}
\end{aligned}
\]
\SourceLeaf{183}Der Wert dieser Funktion für $t=a$ ergibt sich zu
\[
\begin{aligned}&=(n+1)a^n+n\alpha a^{n-1}+(n-1)\alpha^{\prime}a^{n-2}\\ &+(n-2)\alpha^{\prime\prime}a^{n-3}
+\text{usw.}+\alpha^{(n-1)}\end{aligned}
\]
Somit ist $M$ gleich dem Wert von $\frac{\mathrm{d}T}{\mathrm{d}t}$ für $t=a$, wie auch aus einer anderen Betrachtung bekannt ist. Entsprechend sind $M^{\prime},M^{\prime\prime},M^{\prime\prime\prime}$ usw. die Werte von $\frac{\mathrm{d}T}{\mathrm{d}t}$ für $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$ usw.

Ferner finden wir für das Integral $\int\frac{T\,\mathrm{d}t}{t-a}$ von $t=0$ bis $t=1$ den Wert
\[
\begin{aligned}
={}&\frac{1}{n+1}+\frac{a}{n}+\frac{aa}{n-1}+\frac{a^3}{n-2}+\text{usw.}+a^n\\[4pt]
&+\frac{\alpha}{n}+\frac{\alpha a}{n-1}+\frac{\alpha aa}{n-2}+\text{usw.}+\alpha a^{n-1}\\[4pt]
&\hspace{5.01em}+\frac{\alpha^{\prime}}{n-1}+\frac{\alpha^{\prime}a}{n-2}+\text{usw.}+\alpha^{\prime}a^{n-2}\\[4pt]
&\hspace{6.01em}+\frac{\alpha^{\prime\prime}}{n-2}+\text{usw.}+\alpha^{\prime\prime}a^{n-3}\\[4pt]
&\hspace{7.01em}+\text{usw. usw.}\\[4pt]
&\hspace{8.01em}+\alpha^{(n-1)}
\end{aligned}
\]
Diese Glieder ordnen wir folgendermaßen an:
\[
\begin{aligned}
&a^n+\alpha a^{n-1}+\alpha^{\prime}a^{n-2}+\alpha^{\prime\prime}a^{n-3}+\text{usw.}+\alpha^{(n-1)}\\[4pt]
&\quad+\tfrac12(a^{n-1}+\alpha a^{n-2}+\alpha^{\prime}a^{n-3}+\text{usw.}+\alpha^{(n-2)})\\[4pt]
&\quad+\tfrac13(a^{n-2}+\alpha a^{n-3}+\alpha^{\prime}a^{n-4}+\text{usw.}+\alpha^{(n-3)})\\[4pt]
&\quad+\tfrac14(a^{n-3}+\alpha a^{n-4}+\alpha^{\prime}a^{n-5}+\text{usw.}+\alpha^{(n-4)})\\[4pt]
&\quad+\text{usw.}\\[4pt]
&\quad+\frac{1}{n-1}(aa+\alpha a+\alpha^{\prime})\\[4pt]
&\quad+\frac{1}{n}(a+\alpha)\\[4pt]
&\quad+\frac{1}{n+1}
\end{aligned}
\]
Offenbar ergibt sich aber dieselbe Größe, wenn in dem Produkt aus der Multiplikation der Funktion $T$ mit der unendlichen Reihe
\[
t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}\ \text{usw.}
\]
nach Weglassen aller Glieder, die Potenzen von $t$ mit negativen Exponenten enthalten (oder kürzer: in dem Teil des Produkts, der ein Polynom in $t$ ist), $t$ durch $a$ ersetzt wird. Wir setzen daher\HistoricalNote{19}
\[
T(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{usw.})=T^{\prime}+T^{\prime\prime}
\]
\SourceLeaf{184}Dabei sei $T^{\prime}$ das in diesem Produkt enthaltene Polynom in $t$, während $T^{\prime\prime}$ den anderen Teil bezeichnet, nämlich eine unendliche Reihe nach absteigenden Potenzen. Dann ist der Wert des Integrals $\int\frac{T\,\mathrm{d}t}{t-a}$ von $t=0$ bis $t=1$ gleich dem Wert der Funktion $T^{\prime}$ für $t=a$. Bezeichnen wir also die Werte der Funktion
\[
\frac{T^{\prime}}{\left(\dfrac{\mathrm{d}T}{\mathrm{d}t}\right)}
\]
für $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$, $t=a^{\prime\prime\prime}$ usw. bis $t=a^{(n)}$ entsprechend mit $R,R^{\prime},R^{\prime\prime},R^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp R^{(n)}$, so ergibt sich für das Integral $\int Y\,\mathrm{d}t$ von $t=0$ bis $t=1$
\[
=RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{usw.}+R^{(n)}A^{(n)}
\]
was, mit $\Delta$ multipliziert, entweder den wahren oder den angenäherten Wert des Integrals $\int y\,\mathrm{d}x$ von $x=g$ bis $x=g+\Delta$ liefert.

\SeventhArticle{9}
Diese Operationen lassen sich etwas leichter ausführen, wenn anstelle der Unbestimmten $t$ eine andere, $u=2t-1$, eingeführt wird. Der Kürze wegen schreiben wir außerdem $b=2a-1$, $b^{\prime}=2a^{\prime}-1$, $b^{\prime\prime}=2a^{\prime\prime}-1$ usw. Wird in $T$ anstelle von $t$ der Wert $\tfrac12u+\tfrac12$ eingesetzt, so gehe die Funktion in $\frac{U}{2^{n+1}}$ über; es sei also
\[
U=(u-b)(u-b^{\prime})(u-b^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(u-b^n)
\]
Dann ist $\frac{\mathrm{d}T}{\mathrm{d}t}=\frac{1}{2^n}\cdot\frac{\mathrm{d}U}{\mathrm{d}u}$, und somit sind $M,M^{\prime},M^{\prime\prime}$ usw. die Werte von $\frac{1}{2^n}\cdot\frac{\mathrm{d}U}{\mathrm{d}u}$, wenn der Reihe nach $u=b$, $u=b^{\prime}$, $u=b^{\prime\prime}$ usw. gesetzt wird.

Da die Reihe $t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{usw.}$ nichts anderes ist als $\log.\frac{1}{1-t^{-1}}=\log\frac{1+u^{-1}}{1-u^{-1}}$, geht sie durch die Substitution $t=\tfrac12u+\tfrac12$ notwendig in $2u^{-1}+\tfrac23u^{-3}+\tfrac25u^{-5}+\tfrac27u^{-7}+\text{usw.}$ über. Setzen wir daher
\[
U(u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{usw.})=U^{\prime}+U^{\prime\prime}
\]
wobei $U^{\prime}$ das in diesem Produkt enthaltene Polynom in $u$ und $U^{\prime\prime}$ den anderen Teil, nämlich eine unendliche Reihe nach absteigenden Potenzen, bezeichnet, so ist offenbar
\[
T^{\prime}+T^{\prime\prime}=\frac{1}{2^n}(U^{\prime}+U^{\prime\prime})
\]
Aber $T^{\prime}$ muss als Polynom in $t$ offenbar durch die Substitution $t=\tfrac12u+\tfrac12$ ein Polynom in $u$ ergeben. Dagegen erzeugt $T^{\prime\prime}$, das nur negative Potenzen von $t$ enthält, durch dieselbe Substitution auch nur negative Potenzen\SourceLeaf{185} von $u$. Somit ist $U^{\prime}$ nichts anderes als das durch diese Substitution umgeformte $2^nT^{\prime}$, und entsprechend entsteht $U^{\prime\prime}$ aus $2^nT^{\prime\prime}$. Es ist daher gleichgültig, ob wir in $\dfrac{T^{\prime}}{\left(\dfrac{\mathrm{d}T}{\mathrm{d}t}\right)}$ den Wert $t=a$ einsetzen oder in $\dfrac{U^{\prime}}{\left(\dfrac{\mathrm{d}U}{\mathrm{d}u}\right)}$ die Gleichung $u=b$ ansetzen. Daraus schließen wir: $R, R^{\prime}, R^{\prime\prime}, R^{\prime\prime\prime}$ usw. sind auch die Werte der Funktion $\dfrac{U^{\prime}}{\left(\dfrac{\mathrm{d}U}{\mathrm{d}u}\right)}$ für $u=b$. $u=b^{\prime},\ u=b^{\prime\prime},\ u=b^{\prime\prime\prime}$ usw.

\SeventhArticle{10}
Bevor wir weitergehen, wollen wir diese Vorschriften an einem Beispiel veranschaulichen. Es sei $n=5$, und wir setzen $a=0,\ a^{\prime}=\frac15,\ a^{\prime\prime}=\frac25,\ a^{\prime\prime\prime}=\frac35,\ a^{\prime\prime\prime\prime}=\frac45,\ a^{\prime\prime\prime\prime\prime}=1$. Daraus ergibt sich
\[
T=t^6-3t^5+\tfrac{17}{5}t^4-\tfrac95t^3+\tfrac{274}{625}tt-\tfrac{24}{625}t
\]
Durch Multiplikation mit $t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\frac14t^{-4}+$ usw. erhalten wir
\[
T^{\prime}=t^5-\tfrac52t^4+\tfrac{67}{30}t^3-\tfrac{17}{20}tt+\tfrac{913}{7500}t-\tfrac{19}{7500}
\]
Die Werte der Koeffizienten $R, R^{\prime}, R^{\prime\prime}, R^{\prime\prime\prime}, R^{\prime\prime\prime\prime}, R^{\prime\prime\prime\prime\prime}$ werden daher durch die rationale Funktion
\[
\frac{\begin{gathered}t^5-\frac25t^4+\frac{67}{30}t^3\\-\frac{17}{20}tt+\frac{913}{7500}t-\frac{19}{7500}\end{gathered}}
{\begin{gathered}6t^5-15t^4+\frac{68}{5}t^3\\-\frac{27}{5}tt+\frac{548}{625}t-\frac{24}{625}\end{gathered}}
\]
ausgedrückt, in der für $t$ der Reihe nach die Werte $0,\ \frac15,\ \frac25,\ \frac35,\ \frac45,\ 1$ einzusetzen sind. Etwas kürzer ist die andere Methode, die $b=-1,\ b^{\prime}=-\frac35,\ b^{\prime\prime}=-\frac15,\ b^{\prime\prime\prime}=\frac15,\ b^{\prime\prime\prime\prime}=\frac35,\ b^{\prime\prime\prime\prime\prime}=1$ liefert.
\[
\begin{aligned}
U&=u^6-\tfrac75u^4+\tfrac{259}{625}uu-\tfrac9{625}\\
U^{\prime}&=u^5-\tfrac{16}{15}u^3+\tfrac{277}{1875}u
\end{aligned}
\]
Daraus ergeben sich $R.\ R^{\prime},\ R^{\prime\prime}$ usw. als Werte der rationalen Funktion
\[
\frac{u^4-\frac{16}{15}uu+\frac{277}{1875}}
{6u^4-\frac{28}{5}uu+\frac{518}{625}}
\]
für $u=-1,\ u=-\frac35,\ u=-\frac15$ usw. Beide Methoden liefern dieselben Zahlen, die wir in Artikel 4 aus der Harmonia Mensurarum mitgeteilt haben. In einem Fall wie dem vorliegenden Beispiel, in dem $a, a^{\prime}, a^{\prime\prime}$ usw. rationale Größen sind, lassen sich die Werte des Nenners $\frac{\mathrm{d}T}{\mathrm{d}t}$ übrigens bequemer in seiner ursprünglichen Gestalt berechnen, nämlich $(a-a^{\prime})(a-a^{\prime\prime}).(a-a^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(a-a^{(n)})$ für $t=a$, und entsprechend für die übrigen. Dasselbe gilt für den Nenner $\frac{\mathrm{d}U}{\mathrm{d}u}$, der für $u=b$ den Wert $=(b-b^{\prime})(b-b^{\prime\prime})(b-b^{\prime\prime\prime})\ldotp\ldotp\ldotp\ldotp(b-b^{(n)})$ annimmt.

\SourceLeaf{186}
\SeventhArticle{11}
Wenn die Größen $a, a^{\prime}, a^{\prime\prime}$ usw. zum Teil oder sämtlich irrational sind, ist es nützlich, die rationale Funktion, aus der wir die Zahlen $R, R^{\prime}, R^{\prime\prime}$ usw. herleiten, in ein Polynom umzuwandeln. Da sich die Grundsätze einer solchen Umformung nicht in algebraischen Lehrbüchern finden, wollen wir sie hier kurz erläutern. Gegeben seien drei Polynome $Z,\zeta,\zeta^{\prime}$ in der Unbestimmten $z$; gesucht ist ein Polynom, das an die Stelle des Bruchs $\frac Z\zeta$ treten kann, wenn für $z$ eine beliebige Wurzel der Gleichung $\zeta^{\prime}=0$ genommen wird. Wir setzen jedoch voraus, dass $\zeta$ für keinen dieser Werte von $z$ verschwindet, oder, was dasselbe bedeutet, dass $\zeta$ und $\zeta^{\prime}$ keinen gemeinsamen nichtkonstanten Teiler haben. Die Exponenten der höchsten Potenzen von $z$ in $\zeta$ und $\zeta^{\prime}$ bezeichnen wir mit $k,k^{\prime}$.

Man dividiere $\zeta$ auf die gewöhnliche Weise durch $\zeta^{\prime}$, bis der Grad des Restes unter $k^{\prime}$ liegt. Der Rest sei $=\frac{\zeta^{\prime\prime}}{\lambda}$, sein Grad $=k^{\prime\prime}$, sodass $\frac1\lambda z^{k^{\prime\prime}}$ sein höchstes Glied ist; den Quotienten der Division setzen wir $=\frac p\lambda$. Entsprechend ergebe die Division der Funktion $\zeta^{\prime}$ durch $\zeta^{\prime\prime}$ den Rest $\frac{\zeta^{\prime\prime\prime}}{\lambda^{\prime}}$ vom Grad $k^{\prime\prime\prime}$ und den Quotienten $\frac{p^{\prime}}{\lambda^{\prime}}$; dann ergebe die Division der Funktion $\zeta^{\prime\prime}$ durch $\zeta^{\prime\prime\prime}$ den Rest $\frac{\zeta^{\prime\prime\prime\prime}}{\lambda^{\prime\prime}}$ vom Grad $k^{\prime\prime\prime\prime}$ und den Quotienten $\frac{p^{\prime\prime}}{\lambda^{\prime\prime}}$, und so fort, bis in der Folge der Funktionen $\zeta^{\prime\prime},\ \zeta^{\prime\prime\prime}.\ \zeta^{\prime\prime\prime\prime}$ usw., die jeweils im höchsten Glied den Koeffizienten $1$ haben, die Funktion $\zeta^{(m)}=1$ erreicht wird. Dass dies schließlich eintreten muss, ist leicht einzusehen, da keine der Funktionen $\zeta,\ \zeta^{\prime}\ \zeta^{\prime\prime},\ \zeta^{\prime\prime\prime}$ usw. mit der vorhergehenden einen gemeinsamen nichtkonstanten Teiler haben kann. Somit kann eine Division ohne Rest gewiss nicht eintreten, solange der Grad des Divisors größer als $0$ ist. Wir haben daher die Folge von Gleichungen
\[
\begin{aligned}
\zeta^{\prime\prime}&=\lambda\zeta-p\zeta^{\prime}\\
\zeta^{\prime\prime\prime}&=\lambda^{\prime}\zeta^{\prime}-p^{\prime}\zeta^{\prime\prime}\\
\zeta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}\zeta^{\prime\prime}-p^{\prime\prime}\zeta^{\prime\prime\prime}\\
\zeta^{\prime\prime\prime\prime\prime}&=\lambda^{\prime\prime\prime}\zeta^{\prime\prime\prime}-p^{\prime\prime\prime}\zeta^{\prime\prime\prime\prime}\\
&\text{usw. bis}\\
\zeta^{(m)}&=\lambda^{(m-2)}\zeta^{(m-2)}-p^{(m-2)}\zeta^{(m-1)}
\end{aligned}
\]
Dabei sind $\zeta^{\prime\prime},\allowbreak \ \zeta^{\prime\prime\prime},\allowbreak \ \zeta^{\prime\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\zeta^{(m)}$ Polynome in $z$ von den Graden $k^{\prime\prime},\allowbreak \ k^{\prime\prime\prime},\allowbreak \ k^{\prime\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp k^{(m)}$; die Zahlen $k^{\prime},\allowbreak \ k^{\prime\prime},\allowbreak \ k^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp k^{(m)}$ nehmen fortwährend ab bis zur letzten, $k^{(m)}=0$; auch $p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime}$ usw. sind Polynome in $z$ von den Graden $k-k^{\prime},\allowbreak \ k^{\prime}-k^{\prime\prime},\allowbreak \ k^{\prime\prime}-k^{\prime\prime\prime},\allowbreak \ k^{\prime\prime\prime}-k^{\prime\prime\prime\prime}$ usw. (ausgenommen den Fall $k<k^{\prime}$, in dem offenbar $p=0$ zu setzen ist).

Nach diesen Vorbereitungen bilden wir eine \textit{zweite} Folge von Polynomen in $z$, nämlich $\eta,\ \eta^{\prime},\ \eta^{\prime\prime},\ \eta^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\eta^{(m)}$. Wir setzen $\eta=1,\ \eta^{\prime}=0$; alle übrigen\SourceLeaf{187} leiten wir jeweils aus den beiden vorhergehenden nach demselben Gesetz her, durch das die Funktionen $\zeta,\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}$ usw. miteinander verknüpft sind, nämlich durch die Gleichungen
\[
\begin{aligned}
\eta^{\prime\prime}&=\lambda\eta-p\eta^{\prime}\\
\eta^{\prime\prime\prime}&=\lambda^{\prime}\eta^{\prime}-p^{\prime}\eta^{\prime\prime}\\
\eta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}\eta^{\prime\prime}-p^{\prime\prime}\eta^{\prime\prime\prime}\\
\eta^{\prime\prime\prime\prime\prime}&=\lambda^{\prime\prime\prime}\eta^{\prime\prime\prime}-p^{\prime\prime\prime}\eta^{\prime\prime\prime\prime}\quad\text{usw. bis}\\
\eta^{(m)}&=\lambda^{(m-2)}\eta^{(m-2)}-p^{(m-2)}\eta^{(m-1)}
\end{aligned}
\]
Offenbar hat hier $\eta^{\prime\prime}=\lambda$ den Grad $0$; $\eta^{\prime\prime\prime}=-\lambda p^{\prime}$ hat den Grad $k^{\prime}-k^{\prime\prime}$, und entsprechend haben die folgenden Funktionen $\eta^{\prime\prime\prime\prime},\eta^{\prime\prime\prime\prime\prime}$ usw. jeweils die Grade $k^{\prime}-k^{\prime\prime\prime},\ k^{\prime}-k^{\prime\prime\prime\prime}$ usw., sodass die letzte, $\eta^{(m)}$, den Grad $k^{\prime}-k^{(m-1)}$ erreicht.

Betrachten wir ferner die \textit{dritte} Folge von Funktionen, $\zeta-\zeta\eta,\ \zeta^{\prime}-\zeta\eta^{\prime},\ \zeta^{\prime\prime}-\zeta\eta^{\prime\prime},\ \zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime}$ usw. Zwischen je drei aufeinanderfolgenden Gliedern dieser Folge besteht offenbar eine entsprechende Beziehung, nämlich
\[
\begin{aligned}
\zeta^{\prime\prime}-\zeta\eta^{\prime\prime}&=\lambda(\zeta-\zeta\eta)-p(\zeta^{\prime}-\zeta\eta^{\prime})\\
\zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime}&=\lambda^{\prime}(\zeta^{\prime}-\zeta\eta^{\prime})-p^{\prime}(\zeta^{\prime\prime}-\zeta\eta^{\prime\prime})\\
\zeta^{\prime\prime\prime\prime}-\zeta\eta^{\prime\prime\prime\prime}&=\lambda^{\prime\prime}(\zeta^{\prime\prime}-\zeta\eta^{\prime\prime})-p^{\prime\prime}(\zeta^{\prime\prime\prime}-\zeta\eta^{\prime\prime\prime})
\end{aligned}
\]
Für die erste dieser Funktionen ergibt sich $=0$, für die zweite $=\zeta^{\prime}$; daraus folgt leicht, dass jede durch $\zeta^{\prime}$ teilbar ist.

Daraus folgt nun ohne Mühe, dass anstelle des Bruchs $\frac Z\zeta$ das Polynom $Z\eta^{(m)}$ genommen werden kann, sofern $z$ nur Werte erhält, die Wurzeln der Gleichung $\zeta^{\prime}=0$ sind. Denn die Differenz $\frac{Z(1-\zeta\eta^{(m)})}{\zeta}$ muss für einen solchen Wert von $z$ verschwinden, da $1-\zeta\eta^{(m)}=\zeta^{(m)}-\zeta\eta^{(m)}$ durch $\zeta^{\prime}$ teilbar ist.

Anstelle der Funktion $Z\eta^{(m)}$ kann auch der bei ihrer Division durch $\zeta^{\prime}$ entstehende Rest genommen werden, dessen Grad kleiner ist als der Grad der Funktion $\zeta^{\prime}$.

Dieser Rest lässt sich jedoch durch den folgenden Algorithmus bequemer unmittelbar bestimmen. Man bilde die Gleichungen
\[
\begin{aligned}
Z&=q^{\prime}\zeta^{\prime}+Z^{\prime}\\
Z^{\prime}&=q^{\prime\prime}\zeta^{\prime\prime}+Z^{\prime\prime}\\
Z^{\prime\prime}&=q^{\prime\prime\prime}\zeta^{\prime\prime\prime}+Z^{\prime\prime\prime}\\
Z^{\prime\prime\prime}&=q^{\prime\prime\prime\prime}\zeta^{\prime\prime\prime\prime}+Z^{\prime\prime\prime\prime}\quad\text{usw. bis}\\
Z^{(m-1)}&=q^{(m)}\zeta^{(m)}+Z^{(m)}
\end{aligned}
\]
\SourceLeaf{188}indem man der Reihe nach $Z$ durch $\zeta^{\prime}$, dann den Rest der ersten Division, $Z^{\prime}$, durch $\zeta^{\prime\prime}$, dann den Rest der zweiten Division durch $\zeta^{\prime\prime\prime}$ dividiert und so fortfährt. Da der Rest stets einen niedrigeren Grad hat als der Divisor, sind die Grade der Funktionen $Z^{\prime},Z^{\prime\prime},Z^{\prime\prime\prime},Z^{\prime\prime\prime\prime}$ usw. jeweils kleiner als $k^{\prime},k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}$ usw. Die letzte, $Z^{(m)}$, wird notwendig $=0$, da der Divisor $\zeta^{(m)}$ $=1$ ist. Wir haben daher
\[
Z=q^{\prime}\zeta^{\prime}+q^{\prime\prime}\zeta^{\prime\prime}+q^{\prime\prime\prime}\zeta^{\prime\prime\prime}+q^{\prime\prime\prime\prime}\zeta^{\prime\prime\prime\prime}+\text{usw.}+q^{(m)}\zeta^{(m)}
\]
Wenn für $z$ nur Wurzeln der Gleichung $\zeta^{\prime}=0$ genommen werden, ist $\zeta^{\prime}=0$, $\zeta^{\prime\prime}=\zeta\eta^{\prime\prime}$, $\zeta^{\prime\prime\prime}=\zeta\eta^{\prime\prime\prime}$, $\zeta^{\prime\prime\prime\prime}=\zeta\eta^{\prime\prime\prime\prime}$ usw.; unter derselben Einschränkung gilt daher
\[
\frac{Z}{\zeta}=q^{\prime\prime}\eta^{\prime\prime}+q^{\prime\prime\prime}\eta^{\prime\prime\prime}+q^{\prime\prime\prime\prime}\eta^{\prime\prime\prime\prime}+\text{usw.}+q^{(m)}\eta^{(m)}
\]
Der Grad dieses Ausdrucks muss unter $k^{\prime}$ liegen. Da nämlich die Grade der Quotienten $q^{\prime\prime},q^{\prime\prime\prime},q^{\prime\prime\prime\prime}$ usw. unter $k^{\prime}-k^{\prime\prime}$, $k^{\prime\prime}-k^{\prime\prime\prime}$, $k^{\prime\prime\prime}-k^{\prime\prime\prime\prime}$ usw. liegen müssen, sind die Grade der einzelnen Teile $q^{\prime\prime}\eta^{\prime\prime}$, $q^{\prime\prime\prime}\eta^{\prime\prime\prime}$, $q^{\prime\prime\prime\prime}\eta^{\prime\prime\prime\prime}$ usw. kleiner als $k^{\prime}-k^{\prime\prime}$, $k^{\prime}-k^{\prime\prime\prime}$, $k^{\prime}-k^{\prime\prime\prime\prime}$ usw.

Schließlich bemerken wir noch: Sollten unter den Werten der Unbestimmten $z$, die in den Bruch $\frac{Z}{\zeta}$ einzusetzen sind, rationale und irrationale Werte gemischt vorkommen, so ist es vorteilhafter, jene von diesen zu trennen und nur diese in der Gleichung $\zeta^{\prime}=0$ zusammenzufassen. Für rationale Werte ist eine solche Verkürzung der Rechnung nicht nötig; für irrationale Werte wird die Rechnung dagegen umso einfacher, je niedriger der Grad des Polynoms ist, auf das sich die rationale Funktion zurückführen lässt.

\SeventhArticle{12}
Hier folgt nun ein Beispiel der im vorigen Artikel erläuterten Umformung. Gegeben sei die rationale Funktion
\[
\frac{z^6-\frac{50}{39}z^4+\frac{283}{715}zz-\frac{256}{15015}}{7z^6-\frac{105}{13}z^4+\frac{315}{143}zz-\frac{35}{429}}
\]
in der $z$ eine beliebige Wurzel der folgenden Gleichung bezeichnet:
\[
z^7-\frac{21}{13}z^5+\frac{105}{143}z^3-\frac{35}{429}z=0
\]
Sollten hier alle sieben Wurzeln einbezogen werden, so würden wir zu einem Polynom sechsten Grades gelangen. Für den rationalen Wert $z=0$ ist die Berechnung des Bruchs jedoch offenbar unmittelbar möglich und liefert den Wert $\frac{256}{1225}$. Lassen wir diese Wurzel also beiseite, so beschränken wir uns auf die Gleichung sechsten Grades:\SourceLeaf{189}
\[
z^6-\frac{21}{13}z^4+\frac{105}{143}zz-\frac{35}{429}=0
\]
Auf diese Weise können wir leicht voraussehen, dass ein Polynom vierten Grades entsteht. Die Anwendung der vorhergehenden Vorschriften liefert nun Folgendes:
\[
\begin{aligned}
\zeta&=7z^6-\frac{105}{13}z^4+\frac{315}{143}zz-\frac{35}{429}\\[5pt]
\zeta^{\prime}&=z^6-\frac{21}{13}z^4+\frac{105}{143}zz-\frac{35}{429}\\[5pt]
\zeta^{\prime\prime}&=z^4-\frac{10}{11}zz+\frac{5}{33}\\[5pt]
\zeta^{\prime\prime\prime}&=zz-\frac{3}{7}\\[5pt]
\zeta^{\prime\prime\prime\prime}&=1
\end{aligned}\]
\[\begin{aligned}
\lambda&=\frac{13}{42}&p&=\frac{13}{6}\\[5pt]
\lambda^{\prime}&=-\frac{4719}{280}&p^{\prime}&=-\frac{4719}{280}zz+\frac{3333}{280}\\[5pt]
\lambda^{\prime\prime}&=-\frac{147}{8}&p^{\prime\prime}&=-\frac{147}{8}zz+\frac{777}{88}
\end{aligned}\]
\[\begin{aligned}
\eta&=1\\[5pt]
\eta^{\prime}&=0\\[5pt]
\eta^{\prime\prime}&=\frac{13}{42}\\[5pt]
\eta^{\prime\prime\prime}&=\frac{20449}{3920}zz-\frac{14443}{3920}\\[5pt]
\eta^{\prime\prime\prime\prime}&=\frac{61347}{640}z^4-\frac{127413}{1120}zz+\frac{120263}{4480}
\end{aligned}\]
\[\begin{aligned}
Z&=z^6-\frac{50}{39}z^4+\frac{283}{715}zz-\frac{256}{15015};&q^{\prime}&=1\\[5pt]
Z^{\prime}&=\frac{1}{3}z^4-\frac{22}{65}zz+\frac{323}{5005}&q^{\prime\prime}&=\frac{1}{3}\\[5pt]
Z^{\prime\prime}&=-\frac{76}{2145}zz+\frac{632}{45045}&q^{\prime\prime\prime}&=-\frac{76}{2145}\\[5pt]
Z^{\prime\prime\prime}&=-\frac{4}{3465}&q^{\prime\prime\prime\prime}&=-\frac{4}{3465}
\end{aligned}
\]
Schließlich ergibt sich das folgende Polynom, das dem gegebenen Bruch äquivalent ist:
\[
-\frac{1859}{16800}z^4-\frac{1573}{29400}zz+\frac{7947}{39200}
\]

\SeventhArticle{13}
Um den Genauigkeitsgrad unserer Integralformel $RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{usw.}+R^{(n)}A^{(n)}$ zu bestimmen, setzen wir allgemein
\[
Ra^m+R^{\prime}a^{\prime}{}^m+R^{\prime\prime}a^{\prime\prime}{}^m+\text{usw.}+R^{(n)}a^{(n)m}=\frac{1}{m+1}-k^{(m)}
\]
sodass $k^{(m)}$ die Differenz zwischen dem wahren und dem angenäherten Wert des Integrals $\int t^m\,\mathrm{d}t$ von $t=0$ bis $t=1$ ist. Entwickeln wir die einzelnen Brüche in Reihen, so erhalten wir\SourceLeaf{190}
\[
\begin{aligned}
&\frac{R}{t-a}+\frac{R^{\prime}}{t-a^{\prime}}+\frac{R^{\prime\prime}}{t-a^{\prime\prime}}+\text{usw.}+\frac{R^{(n)}}{t-a^{(n)}}\\
&\quad=(1-k)t^{-1}+(\tfrac12-k^{\prime})t^{-2}+(\tfrac13-k^{\prime\prime})t^{-3}\\ &\qquad+(\tfrac14-k^{\prime\prime\prime})t^{-4}+\text{usw.}\\
&\quad=t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{usw.}-\theta
\end{aligned}
\]
wenn wir setzen
\[
\theta=kt^{-1}+k^{\prime}t^{-2}+k^{\prime\prime}t^{-3}+k^{\prime\prime\prime}t^{-4}+\text{usw.}
\]
oder vielmehr (da wir bereits wissen, dass $k$, $k^{\prime}$, $k^{\prime\prime}$, $k^{\prime\prime\prime}$ usw. bis $k^{(n)}$ von selbst verschwinden müssen)
\[
\theta=k^{(n+1)}t^{-(n+2)}+k^{(n+2)}t^{-(n+3)}+k^{(n+3)}t^{-(n+4)}+\text{usw.}
\]

Multiplikation mit $T$ ergibt
\[
\begin{aligned}&T\left(\frac{R}{t-a}+\frac{R^{\prime}}{t-a^{\prime}}+\frac{R^{\prime\prime}}{t-a^{\prime\prime}}+\text{usw.}+\frac{R^{(n)}}{t-a^{(n)}}\right)\\ &=T^{\prime}+T^{\prime\prime}-T\theta\end{aligned}
\]
Die linke Seite dieser Gleichung ist ein Polynom in $t$ vom Grad $n$, und ihre Werte für $t=a$, $t=a^{\prime}$, $t=a^{\prime\prime}$ usw. sind jeweils $MR$, $M^{\prime}R^{\prime}$, $M^{\prime\prime}R^{\prime\prime}$ usw. Da dasselbe für die Funktion $T^{\prime}$ gilt, wie aus der Art der Bestimmung der Zahlen $R$, $R^{\prime}$, $R^{\prime\prime}$ usw. selbst ersichtlich ist, muss die linke Seite der Gleichung mit $T^{\prime}$ identisch sein, und daher gilt $T^{\prime\prime}=T\theta$. Somit entsteht $\theta$ durch Entwicklung des Bruchs $\frac{T^{\prime\prime}}{T}$; auf diese Weise lassen sich die Koeffizienten $k^{(n+1)}$, $k^{(n+2)}$ usw. beliebig weit bestimmen. Sind diese gefunden, so lautet die Korrektur unseres Näherungswertes des Integrals $\int y\,\mathrm{d}t$
\[
=k^{(n+1)}K^{(n+1)}+k^{(n+2)}K^{(n+2)}+\text{usw.}
\]
wenn die Reihe, in die $y$ entwickelt wird, lautet
\[
y=K+K^{\prime}t+K^{\prime\prime}tt+K^{\prime\prime\prime}t^3+\text{usw.}
\]

\SeventhArticle{14}
Zieht man es vor, die Korrektur durch die Koeffizienten der Reihe nach Potenzen von $t-\tfrac12$ auszudrücken,
\[
y=L+L^{\prime}(t-\tfrac12)+L^{\prime\prime}(t-\tfrac12)^2+L^{\prime\prime\prime}(t-\tfrac12)^3+\text{usw.}
\]
so lautet sie\SourceLeaf{191}
\[
=l^{(n+1)}L^{(n+1)}+l^{(n+2)}L^{(n+2)}+l^{(n+3)}L^{(n+3)}+\text{usw.}
\]
wenn wir allgemein mit $l^{(m)}$ die Korrektur des Näherungswertes des Integrals $\int(t-\tfrac12)^m\,\mathrm{d}t$ bezeichnen. Diese Korrekturen $l^{(m)}$ sind mit den Korrekturen $k^{(m)}$ durch folgende Gleichung verknüpft:
\[
\begin{aligned}&l^{(m)}=k^{(m)}-\tfrac12mk^{(m-1)}+\tfrac14\cdot\frac{m\cdot m-1}{1\cdot2}k^{(m-2)}\\ &-\tfrac18\cdot\frac{m\cdot m-1\cdot m-2}{1\cdot2\cdot3}k^{(m-3)}+\text{usw.}\end{aligned}
\]
Um sie jedoch unabhängig davon zu bestimmen, beachten wir: Die Funktion $\theta$ wird durch die Substitution $t=\tfrac12u+\tfrac12$ zu
\[
\begin{aligned}
&\phantom{{}+{}}2k(u^{-1}-u^{-2}+u^{-3}-u^{-4}+\text{usw.})\\
&+4k^{\prime}(u^{-2}-2u^{-3}+3u^{-4}-4u^{-5}+\text{usw.})\\
&+8k^{\prime\prime}(u^{-3}-3u^{-4}+6u^{-5}-10u^{-6}+\text{usw.})\\
&+16k^{\prime\prime\prime}(u^{-4}-4u^{-5}+10u^{-6}-20u^{-7}+\text{usw.})\\
&+\text{usw.}
\end{aligned}
\]
oder zu
\[
\begin{aligned}
&2ku^{-1}+4(k^{\prime}-\tfrac12)u^{-2}+8(k^{\prime\prime}-\tfrac12\cdot2k^{\prime}+\tfrac14k)u^{-3}\\
&\qquad+16(k^{\prime\prime\prime}-\tfrac12\cdot3k^{\prime\prime}+\tfrac14\cdot3k^{\prime}-\tfrac18k)u^{-4}+\text{usw.}
\end{aligned}
\]
oder zu
\[
2lu^{-1}+4l^{\prime}u^{-2}+8l^{\prime\prime}u^{-3}+16l^{\prime\prime\prime}u^{-4}+\text{usw.}
\]
oder schließlich, da wir im Voraus wissen, dass $l$, $l^{\prime}$, $l^{\prime\prime}$, $l^{\prime\prime\prime}$ usw. bis $l^{(n)}$ von selbst verschwinden, zu
\[
\begin{aligned}&2^{n+2}l^{(n+1)}u^{-(n+2)}+2^{n+3}l^{(n+2)}u^{-(n+3)}\\ &+2^{n+4}l^{(n+4)}u^{-(n+4)}+\text{usw.}\end{aligned}
\]
Es ist aber $\theta=\frac{T^{\prime\prime}}{T}$. Da $T$, $T^{\prime\prime}$ durch die Substitution $t=\tfrac12u+\tfrac12$ in $\frac{U}{2^{n+1}}$, $\frac{U^{\prime\prime}}{2^n}$ übergehen (Artikel 9), geht die Funktion $\theta$ durch dieselbe Substitution in $\frac{2U^{\prime\prime}}{U}$ über. Bezeichnen wir daher die durch Entwicklung des Bruchs $\frac{U^{\prime\prime}}{U}$ entstehende Reihe mit $\Omega$, so ist
\[
\begin{aligned}&\Omega=2^{n+1}l^{(n+1)}u^{-(n+2)}+2^{n+2}l^{(n+2)}u^{-(n+3)}\\ &+2^{n+3}l^{(n+3)}u^{-(n+4)}+\text{usw.}\end{aligned}
\]
wodurch sich die Koeffizienten $l^{(n+1)}$, $l^{(n+2)}$ usw. beliebig weit bestimmen lassen.

So finden wir im Beispiel des Artikels 10
\[
\begin{aligned}
U^{\prime\prime}&=-\tfrac{176}{13125}u^{-1}-\tfrac{304}{28125}u^{-3}-\tfrac{2576}{309375}u^{-5}-\text{usw.}\\
\Omega&=-\tfrac{176}{13125}u^{-7}-\tfrac{832}{28125}u^{-9}-\tfrac{189856}{4296875}u^{-11}-\text{usw.}
\end{aligned}
\]
\SourceLeaf{192}und daher lautet die Korrektur des Näherungswertes des Integrals
\[
=-\frac{11}{52500}L^{\mathrm{VI}}-\frac{13}{112500}L^{\mathrm{VIII}}-\frac{5933}{137500000}L^{\mathrm{X}}-\text{usw.}
\]
\SeventhArticle{15}
Der Koeffizient $K^{(m)}$ der in eine Reihe entwickelten Funktion $y$ ist nach dem Satz von \textsc{Taylor} gleich dem Wert von
\[
\frac{1}{1.2.3\mathinner{.\,.\,.\,.}m}\mathbin{.}\frac{\mathrm{d}^m y}{\mathrm{d}t^m}
\quad\text{oder}\quad
\frac{\Delta^m}{1.2.3\mathinner{.\,.\,.\,.}m}\mathbin{.}\frac{\mathrm{d}^m y}{\mathrm{d}x^m}
\]
für $t=0$ oder $x=g$; entsprechend ist der Koeffizient $L^{(m)}$ der Wert desselben Ausdrucks für $t=\frac12$ oder $u=0$ oder $x=g+\frac12\Delta$. Beiden Koeffizienten schreiben wir die \textit{Ordnung} $m$ zu. Im Allgemeinen ist unsere Integration daher bis zur Ordnung $n$ einschließlich exakt, welche Werte auch für $a,a^{\prime},a^{\prime\prime}\mathinner{.\,.\,.\,.}a^{(n)}$ genommen werden. Dies hindert jedoch nicht daran, durch geschickte Wahl dieser Werte die Genauigkeit auf einen höheren Grad zu bringen. So haben wir bereits oben gesehen, dass sich beim Verfahren von \textsc{Cotes}, also für $a=0,a^{\prime}=\frac1n,a^{\prime\prime}=\frac2n,a^{\prime\prime\prime}=\frac3n$ usw., die Genauigkeit von selbst bis zur Ordnung $n+1$ einschließlich erstreckt, wenn $n$ eine gerade Zahl ist. Allgemein ist klar: Werden die Werte $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw. so gewählt, dass in der Funktion $T^{\prime\prime}$ oder $U^{\prime\prime}$ ein oder mehrere Anfangsglieder wegfallen, so wird die Genauigkeit um ebenso viele Ordnungen über die Ordnung $n$ hinaus erhöht, wie Glieder wegfallen. Da die Anzahl der Größen, die wir frei wählen dürfen, $n+1$ beträgt, folgt daraus leicht, dass sich durch ihre geeignete Bestimmung die Genauigkeit stets bis zur Ordnung $2n+1$ einschließlich steigern lässt. Auf diese Weise lässt sich mit $n+1$ Gliedern dieselbe Genauigkeitsordnung erreichen, für die sonst $2n+1$ oder $2n+2$ Glieder verwendet werden müssten, wenn wir dem Verfahren von \textsc{Cotes} folgten.

\SeventhArticle{16}
Die ganze Aufgabe verlangt von uns, für jeden gegebenen Wert von $n$ eine Funktion $T$ der Form $t^{n+1}+\alpha t^n+\alpha^{\prime}t^{n-1}+\alpha^{\prime\prime}t^{n-2}$ usw. zu finden, die so beschaffen ist, dass bei der Entwicklung des Produkts
\[
T(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\tfrac14t^{-4}+\text{usw.})
\]
die Potenzen $t^{-1},t^{-2},t^{-3}\mathinner{.\,.\,.\,.}t^{-(n+1)}$ sämtlich den Koeffizienten $0$ erhalten; oder, wenn man es vorzieht, eine Funktion $U$ der Form $u^{n+1}+\beta u^n+\beta^{\prime}u^{n-1}+\beta^{\prime\prime}u^{n-2}+$ usw., deren Produkt mit $u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\frac17u^{-7}+$ usw. die Potenzen \SourceLeaf{193}%
$u^{-1},u^{-2},u^{-3},u^{-4}\mathinner{.\,.\,.\,.}u^{-(n+1)}$ nicht enthält. Das letztere Verfahren wird etwas einfacher sein: Denn man sieht leicht, dass die Koeffizienten von $U$ abwechselnd verschwinden müssen, damit die vorgeschriebene Bedingung erfüllt ist, oder dass man $\beta=0,\beta^{\prime\prime}=0,\beta^{\prime\prime\prime\prime}=0$ usw. setzen muss; damit kann beinahe die Hälfte der Arbeit bereits als erledigt gelten. Entwickeln wir einige einfachere Fälle.

I. Für $n=0$ muss der einzige Koeffizient von $t^{-1}$ im Produkt
\[
(t+\alpha)(t^{-1}+\tfrac12t^{-2}+\tfrac13t^{-3}+\text{usw.})
\]
verschwinden. Da er $=\frac12+\alpha$ wird, haben wir $\alpha=-\frac12$ oder $T=t-\frac12$. Ebenso ist $U=u$.

II. Für $n=1$ hängt die Bestimmung von $T$ von zwei Gleichungen ab:
\[
\begin{aligned}
0&=\tfrac13+\tfrac12\alpha+\alpha^{\prime}\\
0&=\tfrac14+\tfrac13\alpha+\tfrac12\alpha^{\prime}
\end{aligned}
\]
Daraus leiten wir $\alpha=-1,\alpha^{\prime}=+\frac16$ oder $T=tt-t+\frac16$ ab. Die Bestimmung der Funktion $U$ ergibt nur eine Gleichung:
\[
0=\tfrac13+\beta^{\prime}
\]
Daraus folgt $\beta^{\prime}=-\frac13$ oder $U=uu-\frac13$.

III. Für $n=2$ wird die Funktion $T$ mithilfe dreier Gleichungen bestimmt:
\[
\begin{aligned}
0&=\tfrac14+\tfrac13\alpha+\tfrac12\alpha^{\prime}+\alpha^{\prime\prime}\\
0&=\tfrac15+\tfrac14\alpha+\tfrac13\alpha^{\prime}+\tfrac12\alpha^{\prime\prime}\\
0&=\tfrac16+\tfrac15\alpha+\tfrac14\alpha^{\prime}+\tfrac13\alpha^{\prime\prime}
\end{aligned}
\]
Daraus erhalten wir $\alpha=-\frac32,\alpha^{\prime}=\frac35,\alpha^{\prime\prime}=-\frac1{20}$ und somit $T=t^3-\frac32tt+\frac35t-\frac1{20}$. Zur Bestimmung von $U$ genügt eine einzige Gleichung:
\[
0=\tfrac15+\tfrac13\beta^{\prime}
\]
Daraus folgt $\beta^{\prime}=-\frac35$ oder $U=u^3-\frac35u$.

Wir werden dieses Verfahren, das zu immer mühsameren Rechnungen führt, hier jedoch nicht weiter verfolgen, sondern zum eigentlichen Ursprung der allgemeinen Lösung übergehen.
\SourceLeaf{194}
\SeventhArticle{17}
Für einen gegebenen Kettenbruch
\[
\varphi=\cfrac{v}{w+\cfrac{v^{\prime}}{w^{\prime}+\cfrac{v^{\prime\prime}}{w^{\prime\prime}+\cfrac{v^{\prime\prime\prime}}{w^{\prime\prime\prime}+\text{usw.}}}}}
\]
findet man bekanntlich immer näher kommende Näherungsbrüche durch den folgenden Algorithmus. Man bilde zwei Reihen von Größen, $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$ usw., $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$ usw., nach diesen Formeln:
\[
\begin{array}{ll}
V=0&W=1\\[4pt]
V^{\prime}=v&W^{\prime}=wW\\[4pt]
V^{\prime\prime}=w^{\prime}V^{\prime}+v^{\prime}V&W^{\prime\prime}=w^{\prime}W^{\prime}+v^{\prime}W\\[4pt]
V^{\prime\prime\prime}=w^{\prime\prime}V^{\prime\prime}+v^{\prime\prime}V^{\prime}&W^{\prime\prime\prime}=w^{\prime\prime}W^{\prime\prime}+v^{\prime\prime}W^{\prime}\\[4pt]
V^{\prime\prime\prime\prime}=w^{\prime\prime\prime}V^{\prime\prime\prime}+v^{\prime\prime\prime}V^{\prime\prime}&W^{\prime\prime\prime\prime}=w^{\prime\prime\prime}W^{\prime\prime\prime}+v^{\prime\prime\prime}W^{\prime\prime}
\end{array}
\]
usw.; dann ist
\[
\begin{aligned}
\cfrac VW&=0\\[9pt]
\cfrac{V^{\prime}}{W^{\prime}}&=\cfrac vw\\[9pt]
\cfrac{V^{\prime\prime}}{W^{\prime\prime}}&=\cfrac v{w+\cfrac{v^{\prime}}{w^{\prime}}}\\[9pt]
\cfrac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}&=\cfrac v{w+\cfrac{v^{\prime}}{w^{\prime}+\cfrac{v^{\prime\prime}}{w^{\prime\prime}}}}
\end{aligned}
\]
und so weiter. Ferner ist bekannt oder lässt sich aus den vorstehenden Gleichungen selbst leicht bestätigen, dass gilt:
\[
\begin{aligned}
VW^{\prime}-V^{\prime}W&=-v\\
V^{\prime}W^{\prime\prime}-V^{\prime\prime}W^{\prime}&=+vv^{\prime}\\
V^{\prime\prime}W^{\prime\prime\prime}-V^{\prime\prime\prime}W^{\prime\prime}&=-vv^{\prime}v^{\prime\prime}\\
V^{\prime\prime\prime}W^{\prime\prime\prime\prime}-V^{\prime\prime\prime\prime}W^{\prime\prime\prime}&=+vv^{\prime}v^{\prime\prime}v^{\prime\prime\prime}
\end{aligned}
\]
usw. Daher gilt für die Reihe
\[
\frac v{WW^{\prime}}-\frac{vv^{\prime}}{W^{\prime}W^{\prime\prime}}+\frac{vv^{\prime}v^{\prime\prime}}{W^{\prime\prime}W^{\prime\prime\prime}}-\frac{vv^{\prime}v^{\prime\prime}v^{\prime\prime\prime}}{W^{\prime\prime\prime}W^{\prime\prime\prime\prime}}+\text{usw.}
\]
\SourceLeaf{195}
\[
\begin{array}{ll}
\text{erstes Glied}&=\dfrac{V^{\prime}}{W^{\prime}}\\[10pt]
\text{Summe der ersten beiden Glieder}&=\dfrac{V^{\prime\prime}}{W^{\prime\prime}}\\[10pt]
\text{Summe der ersten drei Glieder}&=\dfrac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}\\[10pt]
\text{Summe der ersten vier Glieder}&=\dfrac{V^{\prime\prime\prime\prime}}{W^{\prime\prime\prime\prime}}
\end{array}
\]
und so weiter; folglich wird die Reihe selbst, bis ins Unendliche oder bis zu ihrem Abbruch fortgesetzt, den Kettenbruch $\varphi$ selbst ausdrücken. Zugleich ergibt sich daraus die Differenz zwischen $\varphi$ und den einzelnen Näherungsbrüchen $\frac{V^{\prime}}{W^{\prime}},\frac{V^{\prime\prime}}{W^{\prime\prime}},\frac{V^{\prime\prime\prime}}{W^{\prime\prime\prime}}$ usw.

Aus Formel 33 des Artikels 14 der \textit{Allgemeinen Untersuchungen über die unendliche Reihe} erhalten wir, indem wir $t$ durch $\frac1u$ ersetzen, leicht die Umwandlung der Reihe
\[
\varphi=u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{usw.}
\]
in den folgenden Kettenbruch,
\[
\cfrac{1}{u-\cfrac{\cfrac13}{u-\cfrac{\cfrac{2\mathbin{.}2}{3\mathbin{.}5}}{u-\cfrac{\cfrac{3\mathbin{.}3}{5\mathbin{.}7}}{u-\cfrac{\cfrac{4\mathbin{.}4}{7\mathbin{.}9}}{u-\text{usw.}}}}}}
\]
sodass gilt:
\[
\begin{aligned}
v&=1,\ v^{\prime}=-\tfrac13,\ v^{\prime\prime}=-\tfrac4{15},\ v^{\prime\prime\prime}=-\tfrac9{35},\ v^{\prime\prime\prime\prime}=-\tfrac{16}{63}\ \text{usw.}\\
w&=w^{\prime}=w^{\prime\prime}=w^{\prime\prime\prime}=w^{\prime\prime\prime\prime}\ \text{usw.}=u.
\end{aligned}
\]
Daraus erhalten wir für $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$ usw., $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$ usw. die folgenden Werte:
\[
\begin{aligned}&V=0,\\[5pt]&\qquad W=1\\[5pt]&V^{\prime}=1,\\[5pt]&\qquad W^{\prime}=u\\[5pt]&V^{\prime\prime}=u,\\[5pt]&\qquad W^{\prime\prime}=uu-\tfrac13\\[5pt]&V^{\prime\prime\prime}=uu-\tfrac4{15},\\[5pt]&\qquad W^{\prime\prime\prime}=u^3-\tfrac35u\end{aligned}\]
\[\begin{aligned}&V^{\prime\prime\prime\prime}=u^3-\tfrac{11}{21}u,\\[5pt]&\qquad W^{\prime\prime\prime\prime}=u^4-\tfrac67uu+\tfrac3{35}\\[5pt]&V^{\mathrm{V}}=u^4-\tfrac79uu+\tfrac{64}{945},\\[5pt]&\qquad W^{\mathrm{V}}=u^5-\tfrac{10}{9}u^3+\tfrac5{21}u\\[5pt]&V^{\mathrm{VI}}=u^5-\tfrac{34}{33}u^3+\tfrac15u,\\[5pt]&\qquad W^{\mathrm{VI}}=u^6-\tfrac{15}{11}u^4+\tfrac5{11}uu-\tfrac5{231}\\[5pt]&V^{\mathrm{VII}}=u^6-\tfrac{50}{39}u^4+\tfrac{283}{715}uu-\tfrac{256}{15015},\\[5pt]&\qquad W^{\mathrm{VII}}=u^7-\tfrac{21}{13}u^5+\tfrac{105}{143}u^3-\tfrac{35}{429}u\ \text{usw.}\end{aligned}
\]
\SourceLeaf{196}
Mit etwas Aufmerksamkeit wird klar, dass die einzelnen Größen $V,V^{\prime},V^{\prime\prime},V^{\prime\prime\prime}$ usw., $W,W^{\prime},W^{\prime\prime},W^{\prime\prime\prime}$ usw. Polynome in der Unbestimmten $u$ sind; das höchste Glied in $V^{(m)}$ ist $u^{m-1}$, und die Potenzen $u^{m-2},u^{m-4},u^{m-6}$ usw. fehlen; das höchste Glied in $W^{(m)}$ ist hingegen $u^m$, und die Potenzen $u^{m-1},u^{m-3},u^{m-5}$ usw. fehlen. Nach dem, was wir oben bewiesen haben, ist aber
\[
\begin{aligned}&\varphi=\frac1{WW^{\prime}}+\frac1{3W^{\prime}W^{\prime\prime}}+\frac{2\mathbin{.}2}{3\mathbin{.}3\mathbin{.}5W^{\prime\prime}W^{\prime\prime\prime}}\\[5pt]&+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7W^{\prime\prime\prime}W^{\prime\prime\prime\prime}}+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathbin{.}4\mathbin{.}4}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7\mathbin{.}7\mathbin{.}9W^{\prime\prime\prime\prime}W^{\prime\prime\prime\prime\prime}}+\text{usw.}\end{aligned}
\]
und somit allgemein
\[
\begin{aligned}
\varphi-\frac{V^{(m)}}{W^{(m)}}&=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.} m\mathbin{.}m}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.}(2m-1)(2m+1)W^{(m)}W^{(m+1)}}\\[5pt]
&\quad+\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(m+1)(m+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2m+1)(2m+3)W^{(m+1)}W^{(m+2)}}\\[5pt]
&\quad+\text{usw.}
\end{aligned}
\]
Wird daher $\varphi-\frac{V^{(m)}}{W^{(m)}}$ in eine absteigende Reihe entwickelt, so lautet ihr erstes Glied
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.} m\mathbin{.}m u^{-(2m+1)}}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.}(2m-1)(2m+1)}
\]
Das Produkt $\varphi W^{(m)}$ besteht hingegen aus dem Polynom $V^{(m)}$ und einer unendlichen Reihe, deren erstes Glied lautet
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.} mmu^{-(m+1)}}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2m-1)(2m+1)}
\]
Damit ist die Funktion $U$ vom Grad $n+1$, welche die im vorigen Artikel festgelegte Bedingung erfüllt, von selbst gefunden: Das Produkt $\varphi U$ soll nämlich die Potenzen $u^{-1},u^{-2},u^{-3}\mathinner{.\,.\,.\,.\,.} u^{-(n+1)}$ nicht enthalten. Sie ist keine andere als $W^{(n+1)}$; zugleich ist klar, dass $U^{\prime}$ gleich $V^{(m+1)}$ ist und das erste Glied von $U^{\prime\prime}$ lautet
\[
=\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}\mathbin{.}u^{-(n+2)}
\]
Nimmt man daher für $b,b^{\prime},b^{\prime\prime}\mathinner{.\,.\,.\,.\,.} b^{(n)}$ die Wurzeln der Gleichung $W^{(n+1)}=0$ und ermittelt die Werte der Koeffizienten $R,R^{\prime},R^{\prime\prime}\mathinner{.\,.\,.\,.\,.} R^{(n)}$ nach den oben gegebenen Regeln, so besitzt unsere Integralformel eine Genauigkeit, die bis zur Ordnung $2n+1$ reicht, und ihre Korrektur wird näherungsweise ausgedrückt durch
\[
\begin{aligned}&\frac1{2^{2n+2}}\mathbin{.}\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}L^{(2n+2)}\\[5pt]&=\frac{1\mathbin{.}1\mathbin{.}2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}{2\mathbin{.}6\mathbin{.}6\mathbin{.}10\mathbin{.}10\mathbin{.}14\mathinner{.\,.\,.\,.\,.}(4n+2)(4n+6)}L^{(2n+2)}\end{aligned}
\]
\SourceLeaf{197}

\SeventhArticle{18}
Die Untersuchungen des vorigen Artikels zeigen zwar, wie sich geeignete Funktionen $U$ für die einzelnen Werte der Zahl $n$ finden lassen, jedoch nur der Reihe nach, da man von kleineren Werten zu größeren übergehen muss. Wir sehen aber leicht, dass diese Funktionen allgemein dargestellt werden durch
\[
\begin{aligned}&
u^{n+1}-\frac{(n+1)n}{2\mathbin{.}(2n+1)}u^{n-1}
\\[5pt]&+\frac{(n+1)n(n-1)(n-2)}{2\mathbin{.}4(2n+1)(2n-1)}u^{n-3}
\\[5pt]&-\frac{(n+1)n(n-1)(n-2)(n-3)(n-4)}{2\mathbin{.}4\mathbin{.}6\mathbin{.}(2n+1)(2n-1)(2n-3)}u^{n-5}\\ &
+\text{usw.}
\end{aligned}
\]
oder auch, wenn wir das Zeichen $F$ wie in der oben angeführten Abhandlung verwenden, durch
\[
u^{n+1}F(-\tfrac12n,\ -\tfrac12(n+1),\ -(n+\tfrac12),\ u^{-2})
\]
Diese Induktion lässt sich durch die allgemein bekannte Methode leicht in einen strengen Beweis verwandeln oder, wenn man es vorzieht, mithilfe der Formel 19 in der angeführten Abhandlung. Die Funktion $U$ kann, wenn man es vorzieht, auch bei umgekehrter Reihenfolge der Glieder dargestellt werden durch
\[
\pm\frac{3\mathbin{.}5\mathbin{.}7\mathinner{.\,.\,.\,.}(n+1)}{(n+3)(n+5)\mathinner{.\,.\,.\,.}(2n+1)}\mathbin{.}uF(-\tfrac12n,\ \tfrac12(n+3),\ \tfrac32,\ uu)
\]
für gerades $n$, wobei das obere oder untere Zeichen gilt, je nachdem, ob $\frac12n$ gerade oder ungerade ist; oder durch
\[
\pm\frac{1\mathbin{.}3\mathbin{.}5\mathinner{.\,.\,.\,.} n}{(n+2)(n+4)\mathinner{.\,.\,.\,.}(2n+1)}F(-\tfrac12(n+1),\ \tfrac12n+1,\ \tfrac12,\ uu)
\]
für ungerades $n$, wobei das obere oder untere Zeichen gilt, je nachdem, ob $\frac12(n+1)$ gerade oder ungerade ist.

Die Funktion $U^{\prime}$ lässt keinen ebenso einfachen allgemeinen Ausdruck zu. Aus der Entstehung der Größen $V,V^{\prime},V^{\prime\prime}$ usw. selbst ergibt sich jedoch leicht, dass das letzte Glied von $U^{\prime}$ für gerades $n$ lautet
\[
=\pm\frac{2\mathbin{.}2\mathbin{.}4\mathbin{.}4\mathbin{.}6\mathbin{.}6\mathinner{.\,.\,.\,.\,.} n\mathbin{.}n}{3\mathbin{.}5\mathbin{.}7\mathbin{.}9\mathbin{.}11\mathbin{.}13\mathinner{.\,.\,.\,.\,.}(2n-1)(2n+1)}
\]
wobei das obere oder untere Zeichen gilt, je nachdem, ob $\frac12n$ gerade oder ungerade ist.

Die Funktion $U^{\prime\prime}=\varphi W^{(n+1)}-V^{(n+1)}$, deren erstes Glied wir bereits im vorigen Artikel zu bestimmen gelehrt haben, lässt sich auch durch einen Rekursionsalgorithmus entwickeln, da offenbar allgemein gilt:
\[
\begin{aligned}
\varphi W^{\prime\prime}-V^{\prime\prime}&=w^{\prime}(\varphi W^{\prime}-V^{\prime})+v^{\prime}(\varphi W-V)\\
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=w^{\prime\prime}(\varphi W^{\prime\prime}-V^{\prime\prime})+v^{\prime\prime}(\varphi W^{\prime}-V^{\prime})\\
\varphi W^{\prime\prime\prime\prime}-V^{\prime\prime\prime\prime}&=w^{\prime\prime\prime}(\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime})+v^{\prime\prime\prime}(\varphi W^{\prime\prime}-V^{\prime\prime})
\end{aligned}
\]
\SourceLeaf{198}
usw., und somit in dem von uns betrachteten Fall
\[
\begin{aligned}&\varphi W^{(m+2)}-V^{(m+2)}=u(\varphi W^{(m+1)}-V^{(m+1)})\\[5pt]&-\frac{(m+1)^2}{(2m-1)(2m+1)}(\varphi W^{(m)}-V^{(m)})\end{aligned}
\]
So finden wir
\[
\begin{aligned}
\varphi W-V&=u^{-1}+\tfrac13u^{-3}+\tfrac15u^{-5}+\tfrac17u^{-7}+\text{usw.}\\
\varphi W^{\prime}-V^{\prime}&=\tfrac13u^{-2}+\tfrac15u^{-4}+\tfrac17u^{-6}+\tfrac19u^{-8}+\text{usw.}\\
\varphi W^{\prime\prime}-V^{\prime\prime}&=\tfrac4{45}u^{-3}+\tfrac8{105}u^{-5}+\tfrac4{63}u^{-7}+\tfrac{112}{2079}u^{-9}+\text{usw.}\\
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=\tfrac4{175}u^{-4}+\tfrac8{315}u^{-6}+\tfrac4{165}u^{-8}+\tfrac{16}{715}u^{-10}+\text{usw.}
\end{aligned}
\]
usw. Diese Reihen lassen sich auch folgendermaßen darstellen:
\[
\begin{aligned}
\varphi W-V&=u^{-1}\left(1+\frac{1\mathbin{.}2}{2\mathbin{.}3}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{1\mathbin{.}2\mathbin{.}3\mathbin{.}4}{2\mathbin{.}4\mathbin{.}3\mathbin{.}5}u^{-4}+\frac{1\mathbin{.}2\mathbin{.}3\mathbin{.}4\mathbin{.}5\mathbin{.}6}{2\mathbin{.}4\mathbin{.}6\mathbin{.}3\mathbin{.}5\mathbin{.}7}u^{-6}+\text{usw.}\right)\\[4pt]
\varphi W^{\prime}-V^{\prime}&=\tfrac13u^{-2}\left(1+\frac{2\mathbin{.}3}{2\mathbin{.}5}u^{-4}\right.\\[3pt]&\qquad\left.+\frac{2\mathbin{.}3\mathbin{.}4\mathbin{.}5}{2\mathbin{.}4\mathbin{.}5\mathbin{.}7}u^{-4}+\frac{2\mathbin{.}3\mathbin{.}4\mathbin{.}5\mathbin{.}6\mathbin{.}7}{2\mathbin{.}4\mathbin{.}6\mathbin{.}5\mathbin{.}7\mathbin{.}9}u^{-6}+\text{usw.}\right)\\[4pt]
\varphi W^{\prime\prime}-V^{\prime\prime}&=\tfrac4{45}u^{-3}\left(1+\frac{3\mathbin{.}4}{2\mathbin{.}7}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{3\mathbin{.}4\mathbin{.}5\mathbin{.}6}{2\mathbin{.}4\mathbin{.}7\mathbin{.}9}u^{-4}+\frac{3\mathbin{.}4\mathbin{.}5\mathbin{.}6\mathbin{.}7\mathbin{.}8}{2\mathbin{.}4\mathbin{.}6\mathbin{.}7\mathbin{.}9\mathbin{.}11}u^{-6}+\text{usw.}\right)\\[4pt]
\varphi W^{\prime\prime\prime}-V^{\prime\prime\prime}&=\tfrac4{175}u^{-4}\left(1+\frac{4\mathbin{.}5}{2\mathbin{.}9}u^{-2}\right.\\[3pt]&\qquad\left.+\frac{4\mathbin{.}5\mathbin{.}6\mathbin{.}7}{2\mathbin{.}4\mathbin{.}9\mathbin{.}11}u^{-4}+\frac{4\mathbin{.}5\mathbin{.}6\mathbin{.}7\mathbin{.}8\mathbin{.}9}{2\mathbin{.}4\mathbin{.}6\mathbin{.}9\mathbin{.}11\mathbin{.}13}u^{-6}+\text{usw.}\right)
\end{aligned}
\]
usw. Folgen wir dieser Induktion, so ist allgemein
\[
U^{\prime\prime}=\varphi W^{(n+1)}-V^{(n+1)}\quad\text{gleich dem Produkt aus}
\]
\[
\frac{2\mathbin{.}2\mathbin{.}3\mathbin{.}3\mathbin{.}4\mathbin{.}4\mathinner{.\,.\,.\,.\,.}(n+1)\mathbin{.}(n+1)}{3\mathbin{.}3\mathbin{.}5\mathbin{.}5\mathbin{.}7\mathbin{.}7\mathbin{.}9\mathinner{.\,.\,.\,.\,.}(2n+1)(2n+3)}u^{-(n+2)}
\]
und der unendlichen Reihe
\[
1+\frac{(n+2)(n+3)}{2(2n+5)}u^{-2}+\frac{(n+2)(n+3)(n+4)(n+5)}{2\mathbin{.}4\mathbin{.}(2n+5)(2n+7)}u^{-4}+\text{usw.}
\]
oder, wenn man es vorzieht, der Funktion $F(\frac12n+1,\ \frac12n+\frac32,\ n+\frac52,\ u^{-2})$. Auch diese Induktion lässt sich sehr leicht zur vollen Gewissheit erheben, entweder durch die allgemein bekannte Methode oder mithilfe der Formel 19 in der mehrfach angeführten Abhandlung.

\expandafter\def\csname HistoricalNoteText20\endcsname{Zugleich ergibt sich daraus ein Beweis, dass $U$ und $\frac{\mathrm{d}U}{\mathrm{d}u}$ keinen gemeinsamen nichtkonstanten Teiler haben können und somit die Gleichung $U=0$ keine \emph{gleichen} Wurzeln haben kann.}

\SeventhArticle{19}
Da es genügt, eine der beiden Funktionen $T,U$ zu kennen, haben wir die Bestimmung der letzteren als die einfachere vorgezogen. Wie diese sich auf die Entwicklung der Reihe $u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\text{usw.}$ in einen Kettenbruch stützt, hätten wir durch ähnliche Überlegungen aus der Entwicklung der Reihe $t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\frac14t^{-4}+\text{usw.}$ in den Kettenbruch
\SourceLeaf{199}
\[
\cfrac1{t-\cfrac{\frac12}{1-\cfrac{\frac16}
{t-\cfrac{\frac26}{1-\cfrac{\frac2{10}}
{t-\cfrac{\frac3{10}}{1-\mathrm{usw.}}}}}}}
\]
einen Algorithmus zur Bestimmung der Funktion $T$ für die aufeinanderfolgenden Werte der Zahl $n$ herleiten können. Zu demselben Ergebnis gelangen wir jedoch, wenn wir bedenken, dass $T$ nichts anderes als $\frac U{2^{n+1}}$ oder $\frac{W^{(n+1)}}{2^{n+1}}$ ist, wenn für $u$ der Ausdruck $2t-1$ geschrieben wird. So erhält man die nacheinander für $T$ zu verwendenden Funktionen durch den folgenden Algorithmus:
\[
\begin{aligned}
W&=1\\
\tfrac12W^{\prime}&=t-\tfrac12\\
\tfrac14W^{\prime\prime}&=(t-\tfrac12).\tfrac12W^{\prime}-\frac{1.1}{2.6}W
\\[3pt]&\qquad=tt-t+\tfrac16\\
\tfrac18W^{\prime\prime\prime}&=(t-\tfrac12).\tfrac14W^{\prime\prime}-\frac{2.2}{6.10}.\tfrac12W^{\prime}
\\[3pt]&\qquad=t^3-\tfrac32tt+\tfrac35t-\tfrac1{20}\\
\tfrac1{10}W^{\prime\prime\prime\prime}&=(t-\tfrac12).\tfrac18W^{\prime\prime\prime}-\frac{3.3}{10.14}.\tfrac14W^{\prime\prime}
\\[3pt]&\qquad=t^4-2t^3+\tfrac97tt-\tfrac27t+\tfrac1{70}
\end{aligned}
\]
usw. Durch Induktion ergibt sich daraus allgemein
\[
\begin{aligned}
T={}&t^{n+1}-\frac{(n+1)^2}{1.(2n+2)}t^n
+\frac{(n+1)^2.nn}{1.2.(2n+2)(2n+1)}t^{n-1}\\
&-\frac{(n+1)^2.nn.(n-1)^2}{1.2.3.(2n+2)(2n+1).2n}t^{n-2}
+\mathrm{usw.}
\end{aligned}
\]
oder $T=t^{n+1}F(-(n+1),-(n+1),-2(n+1),t^{-1})$; dieser Induktion lässt sich leicht die Kraft eines Beweises verleihen. Wenn man es vorzieht, kann $T$ auch bei umgekehrter Reihenfolge der Glieder dargestellt werden durch
\[
\pm\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{2.6.10.14\mathinner{.\,.\,.\,.\,.}(4n+2)}
F(n+2,-(n+1),1,t)
\]
wobei das obere Zeichen für ungerades $n$, das untere für gerades gilt. Schließlich ergibt sich auf ähnliche Weise allgemein $T^{\prime\prime}$ als Produkt aus
\[
\frac{1.1.2.2.3.3\mathinner{.\,.\,.\,.\,.}(n+1).(n+1)}
{2.6.6.10.10.14\mathinner{.\,.\,.\,.\,.}(4n+2).(4n+6)}t^{-(n+2)}
\]
und der unendlichen Reihe
\[
\begin{aligned}
1&+\frac{(n+2)^2}{1.(2n+4)}t^{-1}
+\frac{(n+2)^2(n+3)^2}{1.2.(2n+4)(2n+5)}t^{-2}\\
&+\frac{(n+2)^2.(n+3)^2(n+4)^2}
{1.2.3.(2n+4)(2n+5)(2n+6)}t^{-3}+\mathrm{usw.}
\end{aligned}
\]
oder $F(n+2,n+2,2n+4,t^{-1})$
\SourceLeaf{200}
\SeventhArticle{20}
Da in der Funktion $U$ die Potenzen $u^n$, $u^{n-2}$, $u^{n-4}$ usw. fehlen, werden unter den Wurzeln der Gleichung $U=0$ stets je zwei von gleicher Größe und entgegengesetztem Vorzeichen sein; bei geradem Wert von $n$ muss außerdem die einzelne Wurzel $0$ hinzukommen. Sind die Wurzeln gefunden, so erhält man die Werte der Koeffizienten $R,R^{\prime},R^{\prime\prime}$ usw. nach dem Verfahren des Artikels 11 durch ein Polynom in $u$, das bei ungeradem Wert von $n$ die Form
\[
\gamma u^{n-1}+\gamma^{\prime}u^{n-3}+\gamma^{\prime\prime}u^{n-5}+\mathrm{usw.}
\]
und bei geradem Wert, wenn der zur Wurzel $u=0$ gehörende Koeffizient ausgeschlossen wird, die Form
\[
\gamma u^{n-2}+\gamma^{\prime}u^{n-4}+\gamma^{\prime\prime}u^{n-6}+\mathrm{usw.}
\]
hat. Das Beispiel des Artikels 12 zeigt genau diese Reduktion für $n=6$. Entgegengesetzten Werten von $u$ entsprechen somit offenbar stets gleiche Koeffizienten. Im Fall, dass $n$ gerade ist, lässt sich außerdem der zur Wurzel $u=0$ gehörende Koeffizient leicht allgemein a priori angeben. Man erhält diesen Koeffizienten, indem man in $\frac{U^{\prime}}{(\frac{\mathrm{d}U}{\mathrm{d}u})}$ den Wert $u=0$ einsetzt. Den Wert des Zählers $U^{\prime}$ für $u=0$ haben wir bereits in Artikel 18 angegeben; der Wert des Nenners ergibt sich aber aus demselben Artikel zu
\[
\begin{aligned}&=\pm\frac{3.5.7\mathinner{.\,.\,.\,.\,.}(n+1)}
{(n+3)(n+5)\mathinner{.\,.\,.\,.\,.}(2n+1)}\\[5pt]&=\pm\frac{3.3.5.5.7.7\mathinner{.\,.\,.\,.\,.}(n+1)(n+1)}
{3.5.7.9.11\mathinner{.\,.\,.\,.\,.}(2n+1)}\end{aligned}
\]
und somit lautet der gesuchte Koeffizient
\[
=\left(\frac{2.4.6.8\mathinner{.\,.\,.\,.\,.} n}
{3.5.7.9\mathinner{.\,.\,.\,.\,.}(n+1)}\right)^2
\]

\SeventhArticle{21}
Das Polynom in $u$, welches die Koeffizienten $R,R^{\prime},R^{\prime\prime}$ usw. in dem hier betrachteten Fall darstellt, lässt sich auch unabhängig vom allgemeinen Verfahren des Artikels 11 folgendermaßen finden. Wir differenzieren zunächst die Gleichung
\[
\varphi-\frac{U^{\prime}}U=\frac{U^{\prime\prime}}U
\]
Nach anschließender Substitution von $\frac{\mathrm{d}\varphi}{\mathrm{d}u}
=\frac1{1-uu}$ und Multiplikation mit $UU(uu-1)$ erhalten wir
\[
\begin{aligned}&(uu-1)U^{\prime}\frac{\mathrm{d}U}{\mathrm{d}u}
-U\left(\frac{\mathrm{d}U^{\prime}}{\mathrm{d}u}.(uu-1)+U\right)\\[5pt]&=(uu-1)UU\frac{\mathrm{d}(\frac{U^{\prime\prime}}U)}{\mathrm{d}u}\end{aligned}
\]
\SourceLeaf{201}
Die Glieder auf der linken Seite dieser Gleichung bilden offenbar ein Polynom in $u$; daher müssen sich auf der rechten Seite die Koeffizienten der Potenzen von $u$ mit negativen Exponenten notwendig gegenseitig aufheben.

Doch $\frac{\mathrm{d}\frac{U^{\prime\prime}}U}{\mathrm{d}u}$ ergibt eine unendliche Reihe, deren erstes Glied lautet
\[
-\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2u^{-(2n+4)}
\]
Wird diese Reihe also mit $(uu-1)UU$ multipliziert, so kann sich nichts anderes als die konstante Größe
\[
-\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2
\]
ergeben. Daraus schließen wir\HistoricalNote{20}, dass
\[
(uu-1)U^{\prime}\frac{\mathrm{d}U}{\mathrm{d}u}
+\left(\frac{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}
{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}\right)^2
\]
durch $U$ teilbar ist; daher ist dem rationalen Ausdruck $\frac{U^{\prime}}{(\frac{\mathrm{d}U}{\mathrm{d}u})}$, der die Koeffizienten $R,R^{\prime},R^{\prime\prime}$ usw. liefert, das folgende Polynom äquivalent:
\[
-\left(\frac{1.3.5.7\mathinner{.\,.\,.\,.\,.}(2n+1)}
{1.2.3.4\mathinner{.\,.\,.\,.\,.}(n+1)}U^{\prime}\right)^2.(uu-1)
\]
Anstelle dieser Funktion, die vom Grad $2n+2$ ist und offenbar nur gerade Potenzen von $u$ enthält, kann der bei ihrer Division durch $U$ entstehende Rest genommen werden; er ist vom Grad $n$ beziehungsweise $n-1$, je nachdem, ob $n$ gerade oder ungerade ist. Wollen wir jedoch im ersteren Fall den zur Wurzel $u=0$ gehörenden Koeffizienten lieber ausschließen, so nehmen wir anstelle jener Funktion ihren Rest bei der Division durch $\frac Uu$, der nur bis zum Grad $n-2$ reicht.

\SeventhArticle{22}
Damit alles zur Anwendung der bisher erläuterten Methode Erforderliche bereitsteht, erschien es angebracht, für die aufeinanderfolgenden Werte der Zahl $n$ die auf sechzehn Ziffern berechneten Zahlenwerte sowohl der Größen $a,a^{\prime},a^{\prime\prime}$ usw. als auch der Koeffizienten $R,R^{\prime}.R^{\prime\prime}$ usw. beizufügen, zusammen mit ihren Logarithmen auf zehn Ziffern.
\SourceLeaf{202}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\par\Needspace{12\baselineskip}\begin{center}I.\quad\textit{Ein Glied}, \(n=0\).\end{center}
\[

\]
\noindent Näherungsweise Korrektur der Integralformel \(=\frac{1}{12}L^{\prime\prime}\).

\par\Needspace{12\baselineskip}\begin{center}II.\quad\textit{Zwei Glieder}, \(n=1\).\end{center}
\[
%
\]
\noindent Allgemeiner Ausdruck für diese Koeffizienten \(-\frac{35}{144}uu+\frac{17}{48}\)

\noindent Näherungsweise Korrektur \(=\frac{1}{44100}L^{\mathrm{VIII}}\)
\endgroup
\SourceLeaf{203}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\par\Needspace{36\baselineskip}\begin{center}V.\quad\textit{Fünf Glieder}, \(n=4\).\end{center}
\[
%
\]
\noindent Allgemeiner Ausdruck für diese Koeffizienten, ausgenommen \(R^{\prime\prime}\),
\[
-\frac{91}{400}uu+\frac{1099}{3600}
\]
\noindent Näherungsweise Korrektur \(=\frac{1}{698544}L^{\mathrm{X}}\)

\clearpage\begin{center}VI.\quad\textit{Sechs Glieder}, \(n=5\).\end{center}
\[
%
\]
\noindent Allgemeiner Ausdruck für die Koeffizienten
\[
-\frac{77}{800}u^4-\frac{7}{75}uu+\frac{23}{96}
\]
\noindent Näherungsweise Korrektur \(=\frac{1}{11099088}L^{\mathrm{XII}}\)
\endgroup
\SourceLeaf{204}
\begingroup\GaussNewcommand{\arraystretch}{1.6}
\clearpage\begin{center}VII.\quad\textit{Sieben Glieder}, \(n=6\).\end{center}
\[
%
\]
\noindent Für diese Koeffizienten, \(R^{\prime\prime\prime}\) ausgenommen, lautet der allgemeine Ausdruck
\[
-\frac{1859}{16800}u^4-\frac{1373}{29400}uu+\frac{7947}{39200}
\]
\noindent Näherungsweise Korrektur \(=\frac{1}{176679360}L^{\mathrm{XIV}}\)

\Needspace{14\baselineskip}\SeventhArticle{23}
Als krönenden Abschluss werden wir die Wirksamkeit unserer Methode zeigen, indem wir den Wert des Integrals berechnen
\[
\int\frac{\mathrm{d}x}{\log x}
\]
von \(x=100000\) bis \(x=200000\).
\[
%
\]
\endgroup
\SourceLeaf{205}
\[
\begin{gathered}\mbox{IV.\quad Aus vier Gliedern . . . . .}\\[3pt]
\left\{%
\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{V.\quad Aus fünf Gliedern . . . . .}\\[3pt]
\left\{%
\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{VI.\quad Aus sechs Gliedern . . . . . . . .}\\[3pt]
\left\{%
\right.\end{gathered}
\]
\[
\begin{gathered}\mbox{VII.\quad Aus sieben Gliedern . . . . .}\\[3pt]
\left\{%
\right.\end{gathered}
\]

Aus den Rechnungen des berühmten \textsc{Bessel} wurde der Wert desselben Integrals $=8406{,}24312$ gefunden.

\begin{center}\rule{0.24\linewidth}{0.3pt}\end{center}

\clearpage\SourceLeaf{206}
\selectlanguage{ngerman}\fancyhead[L]{\small ANZEIGE.}\pdfbookmark[0]{ANZEIGEN.}{de-anzeigen206}\hypertarget{de-anzeigen206}{}\zlabel{de-anzeigen206}
\begin{center}\textbf{A N Z E I G E N.}\end{center}
\par\Needspace{9\baselineskip}\begin{center}
\rule{0.52\linewidth}{0.3pt}\par\medskip
Göttingische gelehrte Anzeigen.\quad 1812 Februar 10.\par\medskip
\rule{0.52\linewidth}{0.3pt}
\end{center}

Die logarithmischen und Kreisfunktionen sind als die einfachsten Arten der transzendenten Funktionen diejenigen, mit denen sich die Analytiker am meisten beschäftigt haben. Sie verdienten diese Ehre sowohl wegen ihres ständigen Eingreifens in fast alle theoretischen und praktischen mathematischen Untersuchungen als auch wegen des nahezu unerschöpflichen Reichtums an interessanten Wahrheiten, den ihre Theorie bietet.\quad Weit weniger wurden bisher andere transzendente Funktionen untersucht, die sich nicht auf jene zurückführen lassen, sondern als eigene höhere Arten betrachtet werden müssen, die nur in besonderen Fällen mit jenen zusammenhängen. Dennoch sind manche dieser Funktionen nicht weniger reich an interessanten Beziehungen und daher für denjenigen, der die Analysis um ihrer selbst willen schätzt, nicht weniger wichtig; ebenso muss ihr häufiges Vorkommen in verschiedenen anderen Untersuchungen sie demjenigen empfehlen, der gern zuerst nach dem praktischen Nutzen fragt. Professor \textsc{Gauss} beschäftigt sich bereits seit vielen Jahren mit Untersuchungen über solche höheren transzendenten Funktionen, deren weitreichende Ergebnisse das Gesagte bestätigen. Einen im Verhältnis dazu freilich nur sehr kleinen Teil dieser Untersuchungen, der gleichsam als Einleitung zu einer künftig vorzulegenden Reihe von Abhandlungen angesehen werden kann, hat er am 30. Januar unter dem Titel

\begin{center}\emph{Disquisitiones generales circa seriem infinitam}\end{center}
\[
\begin{aligned}&1+\frac{\alpha.\beta}{1.\gamma}x
+\frac{\alpha.\alpha+1.\beta.\beta+1}{1.2.\gamma.\gamma+1}xx
\\[5pt]&+\frac{\alpha.\alpha+1.\alpha+2.\beta.\beta+1.\beta+2}{1.2.3.\gamma.\gamma+1.\gamma+2}x^3+\mathit{usw.}\end{aligned}
\]
\begin{center}\emph{Pars prior,}\end{center}
\SourceLeaf{207}
der königlichen Gesellschaft der Wissenschaften als Vorlesung übergeben; die Hauptpunkte ihres Inhalts wollen wir hier anzeigen.

Die transzendenten Funktionen haben ihre wahre Quelle stets, offen oder verborgen, im Unendlichen. Die Operationen des Integrierens, der Summation unendlicher Reihen, der Entwicklung unendlicher Produkte, der ins Unendliche fortlaufenden Kettenbrüche oder überhaupt die Annäherung an eine Grenze durch Operationen, die nach bestimmten Gesetzen ohne Ende fortgesetzt werden --- dies ist der eigentliche Boden, auf dem die transzendenten Funktionen erzeugt werden; oder, wenn man lieber ein anderes Bild verwenden möchte, dies sind die eigentlichen Wege, auf denen man zu ihnen gelangt. Zu \emph{einem} Ziel führen gewöhnlich mehrere solcher Wege: Die Umstände und die Ziele, die man sich setzt, müssen bestimmen, welchen man zuerst oder vorzugsweise wählen will. Die Reihe, die den Gegenstand der vorliegenden Abhandlung bildet, besitzt eine sehr umfassende Allgemeinheit. Je nachdem, wie die Größen $\alpha$, $\beta$, $\gamma$ bestimmt werden (die der Verfasser zusammen mit $x$ durch die Bezeichnungen erstes, zweites, drittes und viertes \emph{Element} unterscheidet, während er der Kürze halber die gesamte durch die Reihe dargestellte Funktion mit den Zeichen $F(\alpha,\beta,\gamma,x)$ bezeichnet), stellt sie algebraische, logarithmische, trigonometrische oder höhere transzendente Funktionen dar. Man kann behaupten, dass bisher kaum eine transzendente Funktion von den Analytikern untersucht wurde, die sich nicht auf diese Reihe zurückführen ließe. Eine große Anzahl bereits gefundener Wahrheiten über solche schon betrachteten Funktionen lässt sich aus der allgemeinen Natur der durch unsere Reihen dargestellten Funktion ableiten. Schon deshalb würden Untersuchungen darüber die Aufmerksamkeit der Geometer verdienen, obwohl dies nur als Nebensache und die Eröffnung des Zugangs zu neuen Wahrheiten als Hauptzweck anzusehen ist. Die vorliegende Abhandlung enthält erst die Hälfte der allgemeinen Untersuchungen des Verfassers, deren zu großer Umfang eine Teilung notwendig machte. Hier gilt die Reihe selbst als Ursprung der transzendenten Funktionen, die im weiteren Verlauf der Arbeit aus einer allgemeiner anwendbaren Quelle abgeleitet und von einem höheren Standpunkt aus betrachtet werden sollen. Die erste Erzeugungsart erfordert ihrer Natur nach die Beschränkung auf die Fälle, in denen die Reihe konvergiert, also auf diejenigen, in denen das vierte Element $x$, positiv oder negativ,
\SourceLeaf{208}
den Wert $1$ nicht überschreitet: Die andere Erzeugungsart wird diese Beschränkung beseitigen. Doch bereits die erste Erzeugungsart führt auf einem bequemeren und gleichsam elementareren Weg zu einer Vielzahl bemerkenswerter Wahrheiten; deshalb hat der Verfasser mit ihr begonnen.

Diese erste Hälfte der Untersuchungen gliedert sich in drei Abschnitte, denen einige allgemeine Bemerkungen vorangestellt sind. Um eine Probe der weitreichenden Anwendbarkeit der Reihe zu geben, werden zunächst $23$ verschiedene Reihenentwicklungen algebraischer, logarithmischer und trigonometrischer Funktionen auf sie zurückgeführt. Dasselbe geschieht als Beispiel höherer transzendenter Funktionen mit den Koeffizienten der Reihe, die aus der Entwicklung von $(aa+bb-2ab\cos\varphi)^n$ entsteht und nach den Kosinus der Vielfachen von $\varphi$ fortschreitet, und zwar bei diesen Koeffizienten auf drei verschiedene Arten.

Der \textit{erste Abschnitt} befasst sich mit den Beziehungen zwischen Reihen der obigen Form, bei denen sich die Werte eines der ersten drei Elemente um eine Einheit unterscheiden, während die Werte der drei übrigen gleich sind. Solche Reihen nennt der Verfasser \textit{series contiguae}; im Deutschen könnte man sie etwa \textit{verwandte Reihen} nennen. Jeder Reihe $F(\alpha,\beta,\gamma,x)$ stehen somit sechs verwandte zur Seite, nämlich $F(\alpha+1,\beta,\gamma,x)$, $F(\alpha-1,\beta,\gamma,x)$, $F(\alpha,\beta+1,\gamma,x)$, $F(\alpha,\beta-1,\gamma,x)$, $F(\alpha,\beta,\gamma+1,x)$, $F(\alpha,\beta,\gamma-1,x)$. Hier wird gezeigt, dass zwischen der ersten und je zweien der verwandten eine lineare Gleichung besteht. Auf diese Weise entstehen fünfzehn Gleichungen. Daraus folgt der wichtige Satz, dass, wenn $\alpha^{\prime}-\alpha$, $\alpha^{\prime\prime}-\alpha$, $\varbeta^{\prime}-\varbeta$, $\varbeta^{\prime\prime}-\varbeta$, $\gamma^{\prime}-\gamma$, $\gamma^{\prime\prime}-\gamma$ ganze Zahlen sind, auch zwischen $F(\alpha,\varbeta,\gamma,x)$, $F(\alpha^{\prime},\varbeta^{\prime},\gamma^{\prime},x)$, $F(\alpha^{\prime\prime},\varbeta^{\prime\prime},\gamma^{\prime\prime},x)$ eine lineare Gleichung besteht und somit, allgemein gesprochen, aus den Werten zweier dieser Funktionen der Wert der dritten abgeleitet werden kann. Einige der einfachsten oder anderweitig bemerkenswerten Fälle hat der Verfasser hier außerdem gesondert zusammengestellt.

Der \textit{zweite Abschnitt} liefert Umwandlungen in Kettenbrüche, und zwar für die Quotienten
\[
\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)},\quad
\frac{F(\alpha,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)},\quad
\frac{F(\alpha-1,\beta+1,\gamma,x)}{F(\alpha,\beta,\gamma,x)}
\]
auf die sich durch die offenbar zulässige Vertauschung der beiden ersten Elemente noch drei andere zurückführen lassen. Fast alle bisher bekannten Entwicklungen in Kettenbrüche sind nur besondere Fälle dieser Sätze.
\SourceLeaf{209}
Besonders bemerkenswert ist der Fall, in dem man in der zweiten Entwicklung $\beta=0$ setzt. Daraus folgt ein Satz, den wir wegen seiner weitreichenden Anwendbarkeit hier beifügen. Die Funktion $F(\alpha,1,\gamma.x)$ oder, was dasselbe ist, die Reihe
\[
1+\frac{\alpha}{\gamma}x
+\frac{\alpha\,.\,\alpha+1}{\gamma\,.\,\gamma+1}xx
+\frac{\alpha\,.\,\alpha+1\,.\,\alpha+2}{\gamma\,.\,\gamma+1\,.\,\gamma+2}x^3+\mathrm{usw.}
\]
ergibt den Kettenbruch
\[
\dfrac{1}{\displaystyle 1-\dfrac{ax}{\displaystyle 1-\dfrac{bx}{\displaystyle 1-\dfrac{cx}{\displaystyle 1-\dfrac{dx}{1-\mathrm{usw.}}}}}}
\]
in dem die Koeffizienten $a,b,c,d$ usw. nach folgendem Gesetz fortschreiten:
\[
\begin{array}{ll}
a=\dfrac{\alpha}{\gamma}&b=\dfrac{\gamma-\alpha}{\gamma(\gamma+1)}\\[6pt]
c=\dfrac{(\alpha+1)\gamma}{(\gamma+1)(\gamma+2)}&d=\dfrac{2(\gamma+1-\alpha)}{(\gamma+2)(\gamma+3)}\\[6pt]
e=\dfrac{(\alpha+2)(\gamma+1)}{(\gamma+3)(\gamma+4)}&f=\dfrac{3(\gamma+2-\alpha)}{(\gamma+4)(\gamma+5)}\quad\mbox{usw.}
\end{array}
\]
Hiernach lassen sich zum Beispiel die Potenz eines Binoms, die Reihen für $\log(1+x)$, $\log\dfrac{1+x}{1-x}$, für Exponentialgrößen, für den Bogen aus der Tangente oder aus dem Sinus und andere in unendliche Kettenbrüche umwandeln. Darauf beruhen auch die in der \textit{Theoria motus corporum coelestium} angegebenen Umwandlungen in solche Brüche, deren Beweise der Verfasser hier nachliefert.

Den weitaus größten Teil der Abhandlung nimmt der \textit{dritte Abschnitt} ein, der den Wert der Reihe behandelt, wenn man das vierte Element $=1$ setzt. Nachdem zunächst mit geometrischer Strenge bewiesen wurde, dass die Reihe für $x=1$ nur dann zu einer endlichen Summe konvergiert, wenn $\gamma-\alpha-\beta$ eine positive Größe ist, führt der Verfasser diese Summe oder $F(\alpha,\beta,\gamma,1)$ auf den Ausdruck $\dfrac{\Pi(\gamma-1)\,.\,\Pi(\gamma-\alpha-\beta-1)}{\Pi(\gamma-\alpha-1)\,.\,\Pi(\gamma-\beta-1)}$ zurück. Dabei bezeichnet das Symbol $\Pi$ eine eigene Art transzendenter Funktionen, deren Erzeugung der Verfasser auf ein unendliches Produkt gründet. Diese in der gesamten Analysis höchst wichtige Funktion ist im Grunde nichts anderes als \textsc{Eulers} inexplikable Funktion
\[
\Pi z=1\,.\,2\,.\,3\,.\,4\,.\,.\,.\,.\,.\,z
\]
\SourceLeaf{210}
Doch \textit{diese} Erzeugungsart oder Definition ist nach dem Urteil des Verfassers völlig unstatthaft, da sie nur für positive ganzzahlige Werte von $z$ einen klaren Sinn hat. Die vom Verfasser gewählte Begründungsart ist allgemein anwendbar und ergibt selbst bei imaginären Werten von $z$ einen ebenso klaren Sinn wie bei reellen. Dabei besteht keinerlei Gefahr, in solche Paradoxien und Widersprüche zu geraten wie ehemals Herr\ \textsc{Kramp} bei seinen numerischen Fakultäten. Diese lassen sich, wie man leicht zeigen kann, auf die obige Funktion zurückführen, scheinen aber für die Aufnahme in die Analysis weniger geeignet als diese, da sie von drei Größen abhängen, während diese nur von einer abhängt und dennoch als ebenso allgemein angesehen werden muss. Der Verfasser wünscht, dass dieser transzendenten Funktion $\Pi z$ in der Analysis das Bürgerrecht gegeben wird. Vielleicht würde die Wahl eines eigenen Namens für sie dies am meisten fördern: Das Recht dazu mag demjenigen vorbehalten bleiben, der die wichtigsten Entdeckungen in der Theorie dieser Funktion macht, die der Anstrengungen der Geometer sehr würdig ist. Der Verfasser hat hier bereits eine beträchtliche Anzahl bemerkenswerter Sätze über sie zusammengestellt, von denen ein Teil als neu anzusehen ist. Der Raum erlaubt uns nicht, hier auf ihre Einzelheiten einzugehen: Wir heben nur den einen hervor, dass sich der Wert des Integrals $\int x^{\lambda-1}(1-x^\mu)^\nu\,\mathrm{d}x$ von $x=0$ bis $x=1$ leicht auf die Funktion $\Pi$ zurückführen lässt und dass sich alle von \textsc{Euler} für solche Integrale zum Teil mühsam gefundenen Beziehungen mit größter Leichtigkeit aus den allgemeinen Eigenschaften jener Funktionen ableiten lassen. Umgekehrt lässt sich stets $\Pi z$, wenn $z$ eine rationale Größe ist, durch einige solche bestimmte Integrale darstellen.

Nicht weniger bemerkenswert ist die aus der Differentiation von $\Pi z$ entstehende, ebenfalls transzendente Funktion oder vielmehr
\[
\frac{\mathrm{d}\log\Pi z}{\mathrm{d}z}=\frac{\mathrm{d}\Pi z}{\Pi z\,.\,\mathrm{d}z}
\]
die der Verfasser mit $\Psi z$ bezeichnet hat und die ebenfalls eine besondere \textit{Benennung} verdiente. Von den zahlreichen bemerkenswerten Eigenschaften dieser Funktion, die in der Abhandlung aufgestellt sind, führen wir hier nur die eine an: Allgemein lässt sich $\Psi z-\Psi 0$, wenn $z$ eine rationale Größe ist, auf Logarithmen und Kreisfunktionen zurückführen. $\Psi 0$ selbst ist aber die bekannte, von \textsc{Euler} und anderen untersuchte Zahl $0{,}5772156649\,.\,.\,.\,.$, negativ genommen. Der Verfasser teilt sie hier nach einer von ihm selbst durchgeführten Rechnung \SourceLeaf{211}%
auf 23 Dezimalstellen mit, deren letzte etwas von \textsc{Mascheroni}s Bestimmung abweichen. Im Übrigen hängen sowohl $\Pi z$ als auch $\Psi z$ mit mehreren bemerkenswerten Integralen für bestimmte Werte der veränderlichen Größe zusammen.

Diesem dritten Abschnitt ist außerdem eine Tafel für $\log\Pi z$ und für $\Psi z$ beigefügt, die unter der Aufsicht von Professor \textsc{Gauss} von Herrn\ \textsc{Nicolai} mit größter Sorgfalt berechnet wurde und in der das Argument $z$ alle einzelnen Hundertstel von 0 bis 1 durchläuft. Aus der Theorie dieser Funktionen ist klar, dass sich alle anderen Werte leicht auf diese Werte von $z$ zurückführen lassen.

\par\Needspace{9\baselineskip}\begin{center}
\rule{0.6\linewidth}{0.4pt}\par\medskip
Göttingische gelehrte Anzeigen.\quad 1814 September 26.\par\medskip
\rule{0.6\linewidth}{0.4pt}
\end{center}\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1814 September 26.}{de-anzeige1814}

Der königlichen Gesellschaft wurde am 16.\ September von Professor \textsc{Gauss} eine Vorlesung mit dem Titel vorgelegt:

\begin{center}
\textit{Methodus nova integralium valores per approximationem inveniendi.}
\end{center}

Unter den verschiedenen Methoden zur näherungsweisen Bestimmung von Integralen oder, wie es in der Sprache der älteren Analytiker hieß, zur näherungsweisen Quadratur krummliniger Figuren ist die auf der Interpolation beruhende \textsc{Newton}-\textsc{Cotes}sche Methode eine der brauchbarsten. \textsc{Newton} hatte eine Lösung der Aufgabe angegeben, durch eine beliebige Anzahl gegebener Punkte eine parabolische Kurve zu ziehen. Deren stets leicht ausführbare Quadratur kann dann näherungsweise an die Stelle der Quadratur der eigentlich vorgegebenen, durch jene Punkte gehenden Kurve treten, und zwar umso genauer, je mehr Punkte man verwendet. \textsc{Newton} hatte es jedoch bei dieser allgemeinen Andeutung belassen und nur gleichsam als Beispiel für vier in gleichen Abständen liegende Ordinaten $A$, $B$, $C$, $D$ den näherungsweisen Flächeninhalt zwischen der ersten und der letzten bei deren Abstand $=R$ durch $(\frac{1}{8}A+\frac{3}{8}B+\frac{3}{8}C+\frac{1}{8}D)R$ angegeben. \textsc{Cotes}, der unabhängig davon bereits im Jahr 1707 und noch vor dem Erscheinen von \textsc{Newtons} Schrift \textit{Methodus differentialis} ähnliche Untersuchungen angestellt hatte, wurde durch die elegante Form, in der \textsc{Newton} das Endergebnis des obigen Beispiels dargestellt hatte (\textit{pulcherrima et}
\SourceLeaf{212}
\textit{utilissima regula} nennt es \textsc{Cotes}), dazu bewogen, diese Regeln weiter bis zum Fall von 11 Ordinaten auszudehnen. Die gesuchte Fläche erscheint dabei stets als Produkt der Basis, also des Abstands der äußersten Ordinaten, mit der Summe der mit bestimmten Zahlenkoeffizienten multiplizierten Ordinaten. Zwei vom Anfang und Ende gleich weit entfernte Ordinaten haben dabei stets gleiche Koeffizienten. Diese Quadraturkoeffizienten gibt \textsc{Cotes} bis zum Fall von 11 Ordinaten am Schluss der Abhandlung \textit{de methodo differentiali} an, die einen Teil der \textit{Harmonia mensurarum} bildet, ohne das Verfahren, mit dem er sie berechnet hat, näher zu erläutern. Vielleicht ist es dieser bescheidenen Kürze, mit der nur das Endergebnis dargestellt wird, zuzuschreiben, dass diese schöne und zweckmäßige Methode den Analytikern weniger bekannt und von ihnen weniger benutzt zu sein scheint, als sie es verdient.

Dieser Methode liegt durchweg die Voraussetzung gleicher Abstände zwischen den Ordinaten zugrunde. Auf den ersten Blick scheint diese Voraussetzung allerdings am einfachsten und natürlichsten zu sein. Die Frage war noch nicht aufgeworfen worden, ob es dennoch vorteilhafter sein könnte, Ordinaten in ungleichen Abständen zugrunde zu legen. Zur Entscheidung dieser Frage musste zunächst die Theorie der Quadraturkoeffizienten in uneingeschränkter Allgemeinheit entwickelt und der Genauigkeitsgrad des Ergebnisses bestimmt werden. Es zeigte sich, dass die Bedingungen, von denen dieser Genauigkeitsgrad abhängt, so beschaffen sind, dass man ihn durch zweckmäßig gewählte Ordinaten in ungleichen Abständen tatsächlich verdoppeln kann. Mit einer beliebigen Anzahl passend gewählter Ordinaten reicht man also ebenso weit wie mit der doppelten Anzahl von Ordinaten in gleichen Abständen. Diese Untersuchungen bilden zusammen mit der vollständigen Theorie der zweckmäßigsten Wahl der Ordinaten, der dabei zu verwendenden Quadraturkoeffizienten und der Bestimmung des Genauigkeitsgrades dieses Verfahrens den Hauptinhalt der vorliegenden Abhandlung.

Von der kurzen Entwicklung der Theorie der \textsc{Cotes}schen Quadraturkoeffizienten, die der Verfasser voranschicken zu müssen glaubte, berühren wir hier nur dasjenige, was den Genauigkeitsgrad der damit gefundenen näherungsweisen Integrale betrifft. Vor allem muss bemerkt werden, dass die Anwendbarkeit dieser Methode ebenso wie die der Interpolation voraussetzt, dass sich die Ordinaten innerhalb des zu quadrierenden Bereichs
\SourceLeaf{213}
durch eine konvergente Reihe darstellen lassen. Es sei \(x\) die Abszisse und \(y\) die Ordinate; das Integral \(\int y\,\mathrm{d}x\) werde von \(x=g\) bis \(x=h\) verlangt. Man führe anstelle von \(x\) eine andere veränderliche Größe ein, indem man etwa \(x=g+(h-g)t\) oder auch \(x=\frac12(g+h)+\frac12(h-g)u\) setzt. Dann muss sich \(y\) durch Reihen wie
\[
\alpha+\alpha^{\prime}t+\alpha^{\prime\prime}tt+\alpha^{\prime\prime\prime}t^3+\text{usw.}
\]
oder
\[
\varbeta+\varbeta^{\prime}u+\varbeta^{\prime\prime}uu+\varbeta^{\prime\prime\prime}u^3+\text{usw.}
\]
darstellen lassen, die konvergieren, die erste zumindest, solange \(t\), die zweite, solange \(u\) nicht größer als 1 wird. Der Kürze halber kann man daher den Koeffizienten \(\alpha^{\prime}\) und \(\beta^{\prime}\) die Ordnung 1, den Koeffizienten \(\alpha^{\prime\prime}\) und \(\beta^{\prime\prime}\) die Ordnung 2 und so weiter zuweisen. Unter dieser Voraussetzung wird gezeigt, dass die Fehler bei der \textsc{Cotes}schen Methode zwar mit wachsender Anzahl zugrunde gelegter Werte von \(y\) stets von höherer Ordnung werden, jedoch so, dass eine ungerade Anzahl und die nächstgrößere gerade Anzahl immer Fehler derselben Ordnung hervorbringen. Für drei Ordinaten ist der Fehler also sehr nahe \(=\frac{1}{120}(h-g)\alpha^{\prime\prime\prime\prime}\), für vier Ordinaten nahe \(=\frac{1}{270}(h-g)\alpha^{\prime\prime\prime\prime}\), sodann für fünf Ordinaten nahe \(=\frac{1}{2688}(h-g)\alpha^{\mathrm{VI}}\) und für sechs Ordinaten nahe \(=\frac{11}{52500}(h-g)\alpha^{\mathrm{VI}}\) und so weiter. Daraus erkennt man, dass es im Allgemeinen vorteilhaft sein wird, bei der Anwendung der \textsc{Cotes}schen Methode eine ungerade Anzahl von Ordinaten zu verwenden.

Der Verfasser geht anschließend zur allgemeinen Untersuchung über, in der die Einschränkung gleicher Abstände zwischen den Ordinaten entfällt. Sind hier \(A,A^{\prime},A^{\prime\prime}\) usw. die Werte von \(y\), die entsprechenden Werte von \(t\) dagegen \(a,a^{\prime},a^{\prime\prime}\) usw. oder \(b,b^{\prime},b^{\prime\prime}\) usw. die entsprechenden Werte von \(u\) und beträgt ihre Anzahl \(n+1\), so hat das näherungsweise Integral wiederum die Form
\[
(h-g)(RA+R^{\prime}A^{\prime}+R^{\prime\prime}A^{\prime\prime}+\text{usw.})
\]
Dabei sind \(R,R^{\prime},R^{\prime\prime}\) usw. Zahlenkoeffizienten, die unabhängig von der Funktion \(y\) allein durch \(a,a^{\prime},a^{\prime\prime}\) usw. oder durch \(b,b^{\prime},b^{\prime\prime}\) usw. bestimmt werden. Die Untersuchungen des Verfassers liefern für diese Bestimmung das folgende Ergebnis. Es sei
\[
T=(t-a)(t-a^{\prime})(t-a^{\prime\prime})\,\ldotp\,\ldotp\,\ldotp\,\ldotp
\]
\SourceLeaf{214}
Die Multiplikation dieses Polynoms in \(t\), das bis zum Grad \(n+1\) reicht, mit der unendlichen Reihe, die den Logarithmus von \(\frac{t}{t-1}\) darstellt, nämlich
\[
t^{-1}+\frac12t^{-2}+\frac13t^{-3}+\text{usw.}
\]
ergebe das Produkt \(T^{\prime}+T^{\prime\prime}\). Dabei bezeichnet \(T^{\prime}\) das darin enthaltene Polynom in \(t\) und \(T^{\prime\prime}\) die übrige, mit negativen Potenzen von \(t\) ins Unendliche fortlaufende Reihe. Unter dieser Voraussetzung erhält man die Quadraturkoeffizienten \(R,R^{\prime},R^{\prime\prime}\) usw., indem man in \(\frac{T^{\prime}\mathrm{d}t}{\mathrm{d}T}\) für \(t\) der Reihe nach die Werte \(a,a^{\prime},a^{\prime\prime}\) usw. einsetzt. Auf ähnliche und noch etwas bequemere Weise leitet man diese Koeffizienten aus \(b,b^{\prime},b^{\prime\prime}\) usw. ab, indem man die Funktion
\[
(u-b)(u-b^{\prime})(u-b^{\prime\prime})\,\ldotp\,\ldotp\,\ldotp\,\ldotp
\]
mit \(U\) und ihr Produkt mit der unendlichen Reihe
\[
u^{-1}+\frac13u^{-3}+\frac15u^{-5}+\text{usw.}
\]
mit \(U^{\prime}+U^{\prime\prime}\) bezeichnet (sodass \(U^{\prime}\) das darin enthaltene Polynom in \(u\) darstellt) und dann in \(\frac{U^{\prime}\mathrm{d}u}{\mathrm{d}U}\) für \(u\) der Reihe nach die Werte \(b,b^{\prime},b^{\prime\prime}\) usw. einsetzt. Anstelle der rationalen Funktionen \(\frac{T^{\prime}\mathrm{d}t}{\mathrm{d}T},\frac{U^{\prime}\mathrm{d}u}{\mathrm{d}U}\) lassen sich auch Polynome in \(t\) und \(u\) finden, die an ihre Stelle treten können und für deren Bestimmung der Verfasser eine allgemeine Methode entwickelt.

Der Genauigkeitsgrad der Integrationsformel hängt nun von der Beschaffenheit der Reihe \(T^{\prime\prime}\) oder \(U^{\prime\prime}\) ab. Im Allgemeinen hat der Fehler zwar die Ordnung \(n+1\); fallen jedoch einige der ersten Glieder dieser Reihen weg, so hat der Fehler eine höhere Ordnung. Beginnt also \(T^{\prime\prime}\) erst mit der Potenz \(t^{-m}\) oder \(U^{\prime\prime}\) mit der Potenz \(u^{-m}\), so hat der Fehler die Ordnung \(n+m\).

Daraus ergab sich, dass man, soweit die Werte \(a,a^{\prime},a^{\prime\prime}\) usw. oder \(b,b^{\prime},b^{\prime\prime}\) usw. beliebig gewählt werden können, diese so bestimmen können muss, dass die ersten \(n+1\) Glieder von \(T^{\prime\prime}\) oder \(U^{\prime\prime}\) tatsächlich wegfallen. Damit erhält der Fehler der Integrationsformel die Ordnung \(2n+2\). Die Untersuchung geht deshalb dazu über, diejenigen Funktionen \(T\) und \(U\) für jeden Wert von \(n\) zu bestimmen, die die angegebene Bedingung erfüllen. Der beschränkte Raum erlaubt
\SourceLeaf{215}
uns nicht, hier auf die Einzelheiten dieser Untersuchung einzugehen: Wir bemerken deshalb nur, dass diese Funktionen einem sehr einfachen Fortschreitungsgesetz folgen und eng mit der Entwicklung der Reihen
\[
\begin{aligned}
&t^{-1}+\tfrac{1}{2}t^{-2}+\tfrac{1}{3}t^{-3}+\tfrac{1}{4}t^{-4}+\mathit{usw.}\\
&u^{-1}+\tfrac{1}{3}u^{-3}+\tfrac{1}{5}u^{-5}+\tfrac{1}{7}u^{-7}+\mathit{usw.}
\end{aligned}
\]
in Kettenbrüche zusammenhängen, die der Verfasser in einer früheren Abhandlung [\textit{Disquisitiones generales circa seriem infinitam}
\(1+\frac{\alpha.\beta}{1.\gamma}x+\mathit{usw.}\)] angegeben hat.\,---
Die Lösung der Gleichung \(T=0\) oder \(U=0\) liefert dann offenbar die Werte von \(a,a^{\prime},a^{\prime\prime}\) usw. oder \(b,b^{\prime},b^{\prime\prime}\) usw. Die Werte der Quadraturkoeffizienten werden nach den allgemeinen Regeln bestimmt, die in diesem Fall noch besondere Vereinfachungen zulassen. Allerdings werden in den meisten Fällen sowohl die Werte von \(a,a^{\prime},a^{\prime\prime}\) usw. als auch die Quadraturkoeffizienten irrationale Größen sein. Das ist jedoch an sich ganz gleichgültig, sobald ihre Zahlenwerte ein für alle Mal mit einem angemessenen Genauigkeitsgrad berechnet sind. Ist dies geschehen, so wird die Anwendung dieser Methode auf eine beliebige Anzahl von Ordinaten wenig oder gar nicht mehr Mühe machen als die Anwendung der \textsc{Cotes}schen Methode auf dieselbe Anzahl. Letztere müsste dagegen auf eine doppelt so große Anzahl angewandt werden, um ungefähr dieselbe Genauigkeit des Ergebnisses zu liefern wie erstere.

Um für die Anwendung dieser neuen Methode nichts zu wünschen übrig zu lassen, hat der Verfasser außerdem die Zahlenwerte von \(a,a^{\prime},a^{\prime\prime}\) usw. sowie von \(R,R^{\prime},R^{\prime\prime}\) usw., auf 16 Dezimalstellen berechnet, mitgeteilt, zugleich mit den \textsc{Brigg}schen Logarithmen der letzteren auf 10 Dezimalstellen, alles bis zum Fall von sieben Ordinaten. In diesem letzten Fall ergibt sich für den Fehler der Integrationsformel näherungsweise \(=\frac{1}{176679360}\alpha^{\mathrm{XIV}}\). Daraus kann man schließen, dass in den meisten praktisch vorkommenden Fällen bereits eine kleinere Anzahl ausreichen wird. Um die Anwendung der Regeln und ihre relative Genauigkeit noch deutlicher zu veranschaulichen, ist als Beispiel die Berechnung von \(\int\frac{\mathrm{d}x}{\log x}\) von \(x=100000\) bis \(x=200000\) beigefügt. Bereits bei der Verwendung von vier Werten beträgt der Fehler nur \(\frac{1}{56000000}\) des Ganzen. Bei einer größeren Anzahl geht er in den unvermeidlichen Fehlern unter, die selbst die größeren Logarithmentafeln noch übrig lassen.
\par\begin{center}\rule{0.22\linewidth}{0.3pt}\end{center}

\clearpage\selectlanguage{ngerman}\fancyhead[L]{\small NACHLASS.}\pdfbookmark[0]{BESTIMMUNG UNSERER REIHE DURCH EINE DIFFERENTIALGLEICHUNG ZWEITER ORDNUNG.}{de-nachlass216}\hypertarget{de-nachlass216}{}\zlabel{de-nachlass216}
\SourceLeaf{216}
\begin{center}
\textbf{NACHLASS.}\par\medskip
\textbf{BESTIMMUNG UNSERER REIHE}\par\medskip
\textbf{DURCH EINE DIFFERENTIALGLEICHUNG ZWEITER ORDNUNG.}\par\medskip
\rule{0.08\linewidth}{0.3pt}\par\bigskip
\end{center}
\SixthArticle{38}
Setzen wir der Kürze halber \(F(\alpha,\beta,\gamma,x)=P\), so haben wir \mbox{nach Artikel 4}
\[
\frac{\mathrm{d}P}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}
F(\alpha+1,\beta+1,\gamma+1,x)
\]
und durch erneutes Differenzieren daraus
\[
\frac{\mathrm{dd}P}{\mathrm{d}x^2}
=\frac{\alpha\beta(\alpha+1)(\beta+1)}{\gamma(\gamma+1)}
F(\alpha+2,\beta+2,\gamma+2,x)
\]
Damit liefert Gleichung IX aus Artikel 10
\[
\text{[80]}\qquad
0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)
\frac{\mathrm{d}P}{\mathrm{d}x}-(x-xx)\frac{\mathrm{dd}P}{\mathrm{d}x^2}
\]
Diese Differentialgleichung zweiter Ordnung kann als genauere Definition unserer Funktion angesehen werden. Da aber \(P=F(\alpha,\beta,\gamma,x)\) nur eine partikuläre und keine allgemeine Lösung ist (weil keine Konstanten hinzugekommen sind), muss man die Bedingung hinzufügen, dass \(P\) mit dem Wert 1 für \(x=0\) beginnt und zugleich für denselben Wert von \(x\)
\(\frac{\mathrm{d}P}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}\)
sowie
\(\frac{\mathrm{dd}P}{\mathrm{d}x^2}
=\frac{\alpha\beta(\alpha+1)(\beta+1)}{\gamma(\gamma+1)}\)
angesetzt werden.

Für jeden Wert von \(x\), zu dem man vom Wert \(x=0\) aus in stetigen Schritten gelangt, ohne jedoch den Wert \(x=1\) zu erreichen, für den \(x-xx=0\) ist, wird \(P\) also eine vollständig bestimmte Größe sein. Offenbar kann man aber \emph{auf diese Weise} zu positiven reellen Werten von \(x\), die größer als eins sind, nur über imaginäre Werte gelangen.\SourceLeaf{217} Da dies auf unendlich viele verschiedene Arten ohne Verletzung der Stetigkeit geschehen kann, ist noch nicht klar, ob demselben Wert von \(x\) mehrere, ja sogar unendlich viele verschiedene Werte von \(P\) entsprechen, wie es bekanntermaßen bei mehreren geläufigeren transzendenten Funktionen vorkommt. Eine ausführlichere Erörterung dieses Gegenstands behalten wir uns für später vor, da hier vor allem der Fall behandelt wird, in dem \(x\) kleiner als die positive Einheit oder zumindest nicht größer als diese genommen wird und \(P\) gleich der Summe der Reihe \(F(\alpha,\beta,\gamma,x)\) ist.

\SixthArticle{39}
Schreibt man in Gleichung 80 \(1-y\) anstelle von \(x\), so geht sie über in
\[
\begin{aligned}&0=\alpha\beta P-(\alpha+\beta+1-\gamma-(\alpha+\beta+1)y)
\frac{\mathrm{d}P}{\mathrm{d}y}\\&-(y-yy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}\end{aligned}
\]
Diese hat eine ähnliche Form wie die frühere. Daraus ergibt sich sofort eine andere partikuläre Lösung:
\[
\begin{aligned}&P=F(\alpha,\beta,\alpha+\beta+1-\gamma,y)\\&=F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
Nach bekannten Grundsätzen folgt daraus die allgemeine Lösung der Gleichung 80,
\[
\begin{aligned}&\text{[81]}\qquad
P=MF(\alpha,\beta,\gamma,x)\\&+NF(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
wobei \(M,N\) beliebige Konstanten bezeichnen.

Nebenbei bemerken wir hier noch: Auf die Form der Gleichung 80 lässt sich leicht die folgende allgemeinere Gleichung zurückführen:
\[
0=AP+(B+Cy)\frac{\mathrm{d}P}{\mathrm{d}y}
+(D+Ey+Fyy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}
\]
Die Wurzeln der Gleichung \(0=D+Ey+Fyy\) seien nämlich \(y=a,y=b\), oder \(D+Ey+Fyy\) sei identisch gleich dem Produkt \(F(y-a)(y-b)\). Offenbar geht sie dann durch die Setzung \(\frac{y-a}{b-a}=x\) und die Bestimmung von \(\alpha,\beta,\gamma\) derart, dass
\[
\alpha\beta=\frac{A}{F},\quad
\alpha+\beta+1=\frac{C}{F},\quad
\gamma=-\frac{B+aC}{F(b-a)}
\]
gilt, in Gleichung 80 über.

\SixthArticle{40}
Mithilfe der Differentialgleichung 80 lassen sich mehrere sehr bemerkenswerte Sätze über unsere Reihe herleiten, teils allgemeine, teils speziellere. Wir zweifeln nicht daran, dass noch viele weitere und bedeutendere verborgen liegen, die künftigen Untersuchungen vorbehalten sind. Stellen wir hier diejenigen zusammen, die wir bisher aufdecken konnten.
\par\SourceLeaf{218}
Setzen wir $P=(1-x)^\mu P^{\prime}$, so folgt
\[
\begin{aligned}
\frac{\mathrm{d}P}{\mathrm{d}x}&=-\mu(1-x)^{\mu-1}P^{\prime}+(1-x)^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\
\frac{\mathrm{dd}P}{\mathrm{d}x^2}&=\mu(\mu-1)(1-x)^{\mu-2}P^{\prime}-2\mu(1-x)^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\&\qquad+(1-x)^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}
\end{aligned}
\]
Setzt man diese Werte in Gleichung 80 ein und dividiert durch $(1-x)^{\mu-1}$, so erhält man
\[
\begin{aligned}
0={}&P^{\prime}\{\alpha\beta(1-x)+(\gamma-(\alpha+\beta+1)x)\mu-x(\mu\mu-\mu)\}\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{(\gamma-(\alpha+\beta+1)x)-2\mu x\}(1-x)\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}\{x-xx\}(1-x)
\end{aligned}
\]
Bestimmen wir $\mu$ so, dass der Faktor von $P^{\prime}$ durch $1-x$ teilbar wird. Das geschieht, wenn man entweder $\mu=0$ oder $\mu=\gamma-\alpha-\beta$ setzt. Die erste Annahme würde nichts Neues ergeben; durch Einsetzen des letzteren Wertes erhält man jedoch
\[
\begin{aligned}&0=P^{\prime}\{\alpha\beta-\alpha\gamma-\beta\gamma+\gamma\gamma\}-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-(2\gamma-\alpha-\beta+1)x\}\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}\{x-xx\}\end{aligned}
\]
oder
\[
\begin{aligned}&0=P^{\prime}(\gamma-\alpha)(\gamma-\beta)-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-((\gamma-\alpha)+(\gamma-\beta)+1)x\}\\&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(x-xx)\end{aligned}
\]
Dies hat genau dieselbe Form wie Gleichung 80. Da nun für $x=0$ offenbar $P^{\prime}=1$ und $\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}=\frac{\alpha\beta}{\gamma}-\mu=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma}$ gelten, ist die Lösung dieser Gleichung ersichtlich $P^{\prime}=F(\gamma-\alpha,\gamma-\beta,\gamma,x)$. Somit gilt allgemein
\[
\text{[82]}\qquad F(\gamma-\alpha,\gamma-\beta,\gamma,x)=(1-x)^{\alpha+\beta-\gamma}F(\alpha,\beta,\gamma,x)
\]
Hieraus ist die Umformung der Reihe
\[
1+\frac{2\,.\,8}{9}x+\frac{3\,.\,8\,.\,10}{9\,.\,11}xx+\frac{4\,.\,8\,.\,10\,.\,12}{9\,.\,11\,.\,13}x^3+\text{usw.}=F(2,4,\tfrac{9}{2},x)
\]
in
\[
\begin{aligned}&(1-x)^{-\frac{3}{2}}\left(1+\frac{1\,.\,5}{2\,.\,9}x+\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,9\,.\,11}xx+\text{usw.}\right)\\&=(1-x)^{-\frac{3}{2}}F(\tfrac{5}{2},\tfrac{1}{2},\tfrac{9}{2},x)\end{aligned}
\]
herzuleiten, die wir in den Berliner Astronomischen Ephemeriden für 1814, S. 257 [Zusatz zu Art. 90 und 100 der Theoria motus] ohne Beweis angegeben hatten.

\SixthArticle{41}

Setzen wir nun $P=x^\mu P^{\prime}$, sodass sich ergibt
\[
\begin{aligned}
\frac{\mathrm{d}P}{\mathrm{d}x}&=\mu x^{\mu-1}P^{\prime}+x^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\\
\frac{\mathrm{dd}P}{\mathrm{d}x^2}&=(\mu\mu-\mu)x^{\mu-2}P^{\prime}+2\mu x^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}+x^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}
\end{aligned}
\]
\SourceLeaf{219}
Setzt man diese Werte in 80 ein und dividiert durch $x^{\mu-1}$, so erhält man
\[
\begin{aligned}
0={}&P^{\prime}\{\alpha\beta x-(\gamma-(\alpha+\beta+1)x)\mu-(1-x)(\mu\mu-\mu)\}\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}\{\gamma-(\alpha+\beta+1)x+2\mu(1-x)\}x\\
&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(xx-x^3)
\end{aligned}
\]
Der Faktor von $P^{\prime}$ in dieser Formel wird durch $x$ teilbar, wenn man $\mu=0$ oder $\mu=1-\gamma$ setzt. Der letztere Wert liefert
\[
\begin{aligned}
0={}&P^{\prime}(\alpha\beta+\alpha+\beta+1-2\gamma-\alpha\gamma-\beta\gamma+\gamma\gamma)\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}x}(2-\gamma-(\alpha+\beta+3-2\gamma)x)\\
&-\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}x^2}(x-xx)
\end{aligned}
\]
Der Vergleich dieser Gleichung mit 80, deren Form genau ähnlich ist, zeigt, dass das, was dort $P$, $\alpha$, $\beta$, $\gamma$ war, hier $P^{\prime}$, $\alpha+1-\gamma$, $\beta+1-\gamma$, $2-\gamma$ ist. Da wir die allgemeine Lösung jener Gleichung angegeben haben, ist ersichtlich, dass für $P^{\prime}$ die folgende Formel gelten wird:
\[
\begin{aligned}
P^{\prime}={}&MF(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&+NF(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
wobei $M$, $N$ konstante Größen bezeichnen, oder
\[
\begin{aligned}
&\text{[83]}\qquad F(\alpha,\beta,\gamma,x)\\&=Mx^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&+Nx^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
wobei die Konstanten $M$, $N$ von den Elementen $\alpha$, $\beta$, $\gamma$ abhängen werden.

\SixthArticle{42}

Aus Gleichung 82 folgt
\[
\begin{aligned}
&F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\&=(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)\\[5pt]
&F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)\\&=x^{\gamma-1}F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)
\end{aligned}
\]
Setzt man daher
\[
\frac{1}{N}=f(\alpha,\beta,\gamma),\qquad-\frac{M}{N}=g(\alpha,\beta,\gamma)
\]
\SourceLeaf{220}
so wird Gleichung 83 zu
\[
\begin{aligned}
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&=f(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma,x)\\
&\quad+g(\alpha,\beta,\gamma)(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
Mithilfe von Formel 82 lässt sich dieselbe Gleichung auch folgendermaßen schreiben:
\[
\begin{aligned}
&x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)=\\
&f(\alpha,\beta.\gamma)(1-x)^{\gamma-\alpha-\beta}F(\gamma-\alpha,\gamma-\beta,\gamma,x)
\\&+g(\alpha,\beta,\gamma)x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)
\end{aligned}
\]
Oder man dividiert durch \(x^{1-\gamma}\) und ersetzt \(\alpha,\beta,\gamma\) jeweils durch \(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma\); dann erhält man
\[
\begin{aligned}
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&\quad=g(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)F(\alpha,\beta,\gamma,x)\\
&\qquad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
Da dies mit der vorhergehenden Formel identisch sein muss, haben wir
\[
g(\alpha,\beta,\gamma)=f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)
\]
und somit
\[
\begin{aligned}
\text{[84]}\quad &F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=f(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma,x)\\
&\quad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta}x^{1-\gamma}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
\SixthArticle{43}
Um nun die Beschaffenheit der Funktion \(f(\alpha,\beta,\gamma)\) zu ermitteln, setzen wir \(x=0\). Dann ist offenbar \(F(\alpha,\beta,\gamma,x)=1.\ x^{1-\gamma}=0\), sofern \(1-\gamma\) eine positive Größe ist. Nach Gleichung 48 haben wir aber
\[
F(\alpha,\beta,\alpha+\beta+1-\gamma,1)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Unter derselben Einschränkung ist also bewiesen:
\[
\text{[85]}\qquad f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Dass diese Formel allgemein gilt, beweisen wir jedoch folgendermaßen.
\par\SourceLeaf{221}
Durch Differenzieren der Gleichung 84 erhält man
\[
\begin{aligned}
&-\frac{\alpha\beta}{\alpha+\beta+1-\gamma}F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&=\frac{\alpha\beta}{\gamma}f(\alpha,\beta,\gamma)F(\alpha+1,\beta+1,\gamma+1.\ x)\\
&\quad+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}\\&\qquad\Bigl\{((1-\gamma)(1-x)-(\gamma-\alpha-\beta)x)F(1-\alpha,1-\beta,2-\gamma,x)\\
&\qquad+\frac{(1-\alpha)(1-\beta)}{2-\gamma}(x-xx)F(2-\alpha,2-\beta,3-\gamma,x)\Bigr\}
\end{aligned}
\]
Nach Formel IX aus Artikel 10 ergibt sich aber, wenn man \(\alpha,\beta,\gamma\) durch \(-\alpha,-\beta,1-\gamma\) ersetzt,
\[
\begin{aligned}
&(1-\gamma)(2-\gamma)F(-\alpha,-\beta,1-\gamma,x)\\&=(2-\gamma)(1-\gamma+(\alpha+\beta-1)x)F(1-\alpha,1-\beta,2-\gamma,x)\\
&\quad+(1-\alpha)(1-\beta)(x-xx)F(2-\alpha,2-\beta,3-\gamma,x)
\end{aligned}
\]
Dadurch geht die vorhergehende Gleichung über in
\[
\begin{aligned}
&F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&=-\frac{\alpha+\beta+1-\gamma}{\gamma}f(\alpha,\beta,\gamma)F(\alpha+1,\beta+1,\gamma+1.\ x)\\
&\quad-\frac{(\alpha+\beta+1-\gamma)(1-\gamma)}{\alpha\beta}f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}F(-\alpha,-\beta,1-\gamma,x)
\end{aligned}
\]
Ersetzt man dagegen in Gleichung 84 \(\alpha,\beta,\gamma\) durch \(\alpha+1,\beta+1,\gamma+1\), so folgt
\[
\begin{aligned}
&F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\
&\quad=f(\alpha+1,\beta+1,\gamma+1)F(\alpha+1,\beta+1,\gamma+1,x)\\
&\qquad+f(\alpha+1-\gamma,\beta+1-\gamma,1-\gamma)\\&\qquad(1-x)^{\gamma-\alpha-\beta-1}x^{-\gamma}F(-\alpha,-\beta,1-\gamma,x)
\end{aligned}
\]
Da leicht zu erkennen ist, dass diese beiden Gleichungen identisch sein müssen, gilt allgemein
\[
f(\alpha+1,\beta+1,\gamma+1)=\frac{\alpha+\beta+1-\gamma}{-\gamma}f(\alpha,\beta,\gamma)
\]
oder, wenn man \(\alpha,\beta,\gamma\) durch \(\alpha-1,\beta-1,\gamma-1\) ersetzt,
\[
\begin{aligned}
f(\alpha,\beta,\gamma)&=\frac{\alpha+\beta-\gamma}{1-\gamma}f(\alpha-1,\beta-1,\gamma-1)\\
&=\frac{\alpha+\beta-\gamma\,.\,\alpha+\beta-\gamma-1}{1-\gamma\,.\,2-\gamma}f(\alpha-2,\beta-2,\gamma-2)
\end{aligned}
\]
usw. Daraus lässt sich leicht schließen, dass allgemein für jeden ganzzahligen Wert von \(k\)
\[
f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha+\beta-\gamma-k)\Pi(k-\gamma)}.f(\alpha-k,\beta-k,\gamma-k)
\]
gilt.
\par\SourceLeaf{222}
Sofern aber $1-(\gamma-k)$ oder $k+1-\gamma$ eine positive Größe ist, haben wir bewiesen (Formel 85):
\[
f(\alpha-k,\beta-k,\gamma-k)
=\frac{\Pi(\alpha+\beta-\gamma-k)\Pi(k-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Da man nun $k$, welchen Wert auch $\gamma$ haben mag, stets so groß wählen kann, dass $k+1-\gamma$ eine positive Größe wird, gilt \textit{allgemein}
\[
f(\alpha,\beta,\gamma)
=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
und daher
\[
f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)
=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}
\]
sodass unsere Formel lautet
\[
\begin{aligned}[c]
[86]\quad &F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}F(\alpha,\beta,\gamma,x)\\
&\quad+\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{1-\gamma}\\&\qquad(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)
\end{aligned}
\]
oder, wenn man $\gamma$ durch $\alpha+\beta+1-\gamma$ ersetzt,
\[
\begin{aligned}[c]
[87]\quad &F(\alpha,\beta,\gamma,1-x)\\
&=\frac{\Pi(\gamma-1)\Pi(\gamma-\alpha-\beta-1)}{\Pi(\gamma-\alpha-1)\Pi(\gamma-\beta-1)}F(\alpha,\beta,\alpha+\beta+1-\gamma,x)\\
&\quad+\frac{\Pi(\gamma-1)\Pi(\alpha+\beta-\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{\gamma-\alpha-\beta}\\&\qquad(1-x)^{1-\gamma}F(1-\alpha,1-\beta,\gamma+1-\alpha-\beta,x)
\end{aligned}
\]

Wenn man es vorzieht, kann man schreiben

in Formel 86
\[
\begin{aligned}&\text{für }(1-x)^{\gamma-\alpha-\beta}F(1-\alpha,1-\beta,2-\gamma,x)\\&\ .\ .\ .\ .\ F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\end{aligned}
\]
in Formel 87
\[
\begin{aligned}&\text{für }(1-x)^{1-\gamma}F(1-\alpha,1-\beta,\gamma+1-\alpha-\beta,x)\\&\ .\ .\ .\ .\ F(\gamma-\alpha,\gamma-\beta,\gamma+1-\alpha-\beta,x)\end{aligned}
\]

\SixthArticle{44}

Wird also dem vierten Element einer Reihe unserer Form ein Wert zwischen $0{,}5$ und $1$ gegeben, so lässt sich ihrer langsameren Konvergenz durch die vorhergehenden Formeln abhelfen. Diese zerlegen sie nämlich in zwei andere ähnliche Reihen,
\SourceLeaf{223}
die umso schneller konvergieren, je langsamer die ursprüngliche Reihe konvergierte. Auszunehmen sind jedoch die besonderen Fälle, in denen diese Umformung nicht gelingt, nämlich immer dann, wenn in der umzuformenden Reihe die Differenz zwischen dem dritten Element und der Summe der beiden ersten Elemente eine ganze Zahl ist. Ist nämlich in Formel 86 $\gamma$ $=0$ oder gleich einer negativen ganzen Zahl, so wird $F(\alpha,\beta,\gamma,x)$ offenbar eine unbrauchbare Reihe (Artikel 2) und der Faktor $\Pi(\gamma-2)$ unendlich. Ist dagegen $\gamma$ eine positive ganze Zahl größer als eins, so werden $F(1-\alpha,1-\beta,2-\gamma,x)$ und $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$ unbrauchbare Reihen und $\Pi(-\gamma)$ unendlich. Ist schließlich $\gamma=1$, so leiden die beiden umgeformten Reihen $F(\alpha,\beta,\gamma,x)$ und $F(1-\alpha,1-\beta,2-\gamma,x)$ oder $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$, die folglich mit $F(\alpha,\beta,\gamma,x)$ identisch wird, zwar nicht unter diesem Nachteil. Dennoch ist die Umformung nutzlos, da jede der beiden umgeformten Reihen mit dem unendlichen Koeffizienten $\Pi(-1)$ multipliziert wird. Es wird sich daher lohnen zu zeigen, wie sich auch in diesen Fällen eine langsamere Konvergenz in eine schnellere überführen lässt.

\SixthArticle{45}

Sei $k$ eine positive ganze Zahl (oder auch $=0$), und bezeichnen wir die ersten $k+1$ Glieder der Reihe $F(\alpha,\beta,\gamma,x)$ mit $X$. Das nächste Glied ist dann
\[
=\frac{\alpha.\alpha+1.\alpha+2\ .\ .\ .\ .\ \alpha+k.\beta.\beta+1.\beta+2\ .\ .\ .\ .\ \beta+k}
{1\ .\ 2\ .\ 3\ .\ .\ .\ .\ k+1.\gamma.\gamma+1.\gamma+2\ .\ .\ .\ .\ \gamma+k}x^{k+1}
\]
das sich auch so darstellen lässt:
\[
\frac{\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}\ .\
\frac{\Pi(\alpha+k)\Pi(\beta+k)}{\Pi(k+1)\Pi(\gamma+k)}x^{k+1}
\]
und ebenso die folgenden Glieder. Daraus folgt:
\[
\mathrm{I.}\qquad
\frac{\Pi(\alpha+\beta-\gamma)(\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\ .\ F(\alpha,\beta,\gamma,x)
\quad\text{lässt sich ausdrücken durch}
\]
\[
\begin{aligned}&\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\ .\ X\\&+\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\\&\qquad\Sigma\left\{\frac{\Pi(\alpha+k+t)\Pi(\beta+k+t)}{\Pi(k+t+1)\Pi(\gamma+k+t)}x^{k+1+t}\right\}\end{aligned}
\]
wenn man sich für $t$ alle Werte $0,1,2,3$ usw. bis ins Unendliche eingesetzt denkt.

Ebenso lässt sich $F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)$ ausdrücken durch
\[
\frac{\Pi(1-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\Sigma\left(\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi t\,\Pi(1-\gamma+t)}x^t\right)
\]
wobei $t$ wie zuvor bestimmt wird. Da nun die Beziehungen $\Pi(1-\gamma)=(1-\gamma)\Pi(-\gamma)$ und $\Pi(\gamma-1)=-(1-\gamma)\Pi(\gamma-2)$ gelten, gilt offenbar
\SourceLeaf{224}
\[
\begin{aligned}[c]
\mathrm{II.}\qquad&\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-2)}{\Pi(\alpha-1)\Pi(\beta-1)}x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
&=-\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\\&\qquad\Sigma\left\{\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi t\,\Pi(1-\gamma+t)}x^{1+t-\gamma}\right\}
\end{aligned}
\]
Daher lässt sich Formel 86 auch folgendermaßen darstellen:
\[
\begin{aligned}[c]
&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}X\\
&\quad+\frac{\Pi(\alpha+\beta-\gamma)\Pi(-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\\&\qquad\Sigma\Bigl\{\frac{\Pi(\alpha+k+t)\Pi(\beta+k+t)}{\Pi(k+t+1)\Pi(\gamma+k+t)}x^{k+1+t}
\\&\qquad-\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi t}x^{1+t-\gamma}\Bigr\}
\end{aligned}
\]
Dieser Ausdruck zeigt unmittelbar, dass jede der Differenzen unter dem Zeichen $\Sigma$ $=0$ wird, wenn man $\gamma=-k$ setzt. Da aber zugleich $\Pi(\gamma-1)$ hier unendlich groß wird, kann das Produkt offenbar endlich sein. Um seinen Wert durch endliche Größen auszudrücken, setzen wir zunächst $\gamma+k=\omega$; daraus folgt
\[
\Pi(\gamma-1).\gamma.(\gamma+1)(\gamma+2)\ .\ .\ .\ .\ (\gamma+k-1)\omega=\Pi\omega
\]
oder
\[
\Pi(\gamma-1)=\frac{\Pi\omega}{\omega(\omega-1)(\omega-2)\ .\ .\ .\ .\ (\omega-k)}
\]
Es kommt also im Wesentlichen darauf an, dass wir sehen, was aus
\[
\begin{aligned}&\frac{1}{\omega}\Bigl\{\frac{\Pi(\alpha-\gamma+t+\omega)\Pi(\beta-\gamma+t+\omega)}{\Pi(t-\gamma+1+\omega)\Pi(t+\omega)}x^{1+t-\gamma+\omega}\\&\qquad-\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi t}x^{1+t-\gamma}\Bigr\}\end{aligned}
\]
wird, wenn $\omega$ gegen null abnimmt. Nach bekannten Grundsätzen ergibt sich daraus jedoch
\[
-\frac{\mathrm{d}U}{\mathrm{d}\gamma}
\]
wenn wir der Kürze halber
\[
\frac{\Pi(\alpha-\gamma+t)\Pi(\beta-\gamma+t)}{\Pi(t-\gamma+1)\Pi(t-k-\gamma)}x^{1+t-\gamma}=U
\]
setzen und allein $\gamma$ als veränderlich betrachten. Daraus folgt aber
\[
\begin{aligned}&\frac{\mathrm{d}U}{U\mathrm{d}\gamma}
=-\Psi(\alpha-\gamma+t)-\Psi(\beta-\gamma+t)\\&\qquad+\Psi(t-\gamma+1)+\Psi(t-k-\gamma)-\log x\end{aligned}
\]
Daher folgt für $\gamma=-k$
\SourceLeaf{225}
\[
\begin{aligned}[c]
[88]\quad &F(\alpha,\beta,\alpha+\beta+1+k,1-x)\\
&=\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha+k)\Pi(\beta+k)}X\\
&\quad+\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(\alpha+k)\Pi(\beta+k)(-1)(-2)\ldotp\ldotp\ldotp\ldotp(-k)}\\&\qquad\Sigma\{(\log x\\
&\qquad+\Psi(\alpha+t+k)+\Psi(\beta+t+k)-\Psi(t+k+1)-\Psi t)
\\&\qquad\frac{\Pi(\alpha+t+k)\Pi(\beta+t+k)}{\Pi(t+k+1)\Pi t}x^{1+t+k}\}\\
&=\frac{\Pi(\alpha+\beta+k)\Pi k}{\Pi(\alpha+k)\Pi(\beta+k)}X
\pm\frac{\Pi(\alpha+\beta+k)x^{1+k}}{\Pi(\alpha-1)\Pi(\beta-1)\Pi(k+1)}Y
\end{aligned}
\]
Dabei gilt
\[
\begin{aligned}[c]
&Y=\{\log x+\Psi(\alpha+k)+\Psi(\beta+k)-\Psi(k+1)-\Psi(0)\}\\&\qquad F(\alpha+k+1,\beta+k+1,k+2,x)\\
&+A\frac{\alpha+k+1.\beta+k+1}{1. k+2}x\\
&+(A+B)\frac{\alpha+k+1.\alpha+k+2.\beta+k+1.\beta+k+2}{1.2. k+2. k+3}xx\\
&+(A+B+C)\\&\qquad\frac{\alpha+k+1.\alpha+k+2.\alpha+k+3.\beta+k+1.\beta+k+2.\beta+k+3}{1.2.3. k+2. k+3. k+4}x^3\\
&+\text{usw.}
\end{aligned}
\]
und
\[
\begin{aligned}[c]
A&=\frac{1}{\alpha+k+1}+\frac{1}{\beta+k+1}-\frac{1}{k+2}-1\\
B&=\frac{1}{\alpha+k+2}+\frac{1}{\beta+k+2}-\frac{1}{k+3}-\frac12\\
C&=\frac{1}{\alpha+k+3}+\frac{1}{\beta+k+3}-\frac{1}{k+4}-\frac13,\\
&\text{usw.}
\end{aligned}
\]
und das obere oder untere Zeichen ist zu nehmen, je nachdem, ob $k$ eine gerade oder eine ungerade Zahl ist.

\SixthArticle{46}
Auf diese Weise wird also $F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)$ umgeformt, wenn $\gamma$ den Wert $0$ hat oder eine negative ganze Zahl ist. Den Fall $\gamma=+1$ können wir genau ebenso behandeln; oder wir setzen kürzer in den vorangegangenen Überlegungen $k=-1$. Dann verschwindet $X$ vollständig, und wir erhalten:
\SourceLeaf{226}
\[
\begin{aligned}[c]
[89]\quad &F(\alpha,\beta,\alpha+\beta,1-x)\\
&=-\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)}
\\&\qquad\{\log x+\Psi(\alpha-1)+\Psi(\beta-1)-2\Psi(0)\}F(\alpha,\beta,1,x)\\
&\quad-\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)}
\{A\frac{\alpha.\beta}{1}x\\
&\quad+(A+B)\frac{\alpha.\alpha+1.\beta.\beta+1}{1.2.1.2}xx\\
&\quad+(A+B+C)\frac{\alpha.\alpha+1.\alpha+2.\beta.\beta+1.\beta+2}{1.2.3.1.2.3}x^3\\
&\quad+\text{usw.}\}
\end{aligned}
\]
Dabei gilt
\[
\begin{aligned}&A=\frac1\alpha+\frac1\beta-2,\\&
B=\frac1{\alpha+1}+\frac1{\beta+1}-\frac22.\\&
C=\frac1{\alpha+2}+\frac1{\beta+2}-\frac23,\\&\text{usw.}\end{aligned}
\]
So erhalten wir zum Beispiel für $\alpha=\frac12$, $\beta=\frac12$ (vergleiche Formeln 52, 71)
\[
\begin{aligned}[c]
[90]\quad &F(\tfrac12,\tfrac12,1,1-x)\\
&=-\frac1\pi\log\tfrac1{16}x. F(\tfrac12,\tfrac12,1,x)\\
&\quad-\frac1\pi\{2.\frac{1.1}{2.2}x
\\&\qquad+(2+\tfrac13)\frac{1.1.3.3}{2.2.4.4}xx
\\&\qquad+(2+\tfrac13+\tfrac2{15})\frac{1.1.3.3.5.5}{2.2.4.4.6.6}x^3\\
&\qquad+(2+\tfrac4{3.4}+\tfrac4{5.6}+\tfrac4{7.8})
\frac{1.1.3.3.5.5.7.7}{2.2.4.4.6.6.8.8}x^4+\text{usw.}\}\\
&=-\frac1\pi\{\log\tfrac1{16}xF(\tfrac12,\tfrac12,1,x)
\\&\qquad+\tfrac12x+\tfrac{21}{64}xx+\tfrac{185}{768}x^3+\tfrac{18655}{98304}x^4\\
&\qquad+\tfrac{102501}{655360}x^5+\tfrac{1394239}{10485760}x^6+\text{usw.}\}
\end{aligned}
\]
Den dritten Fall schließlich, in dem $\gamma$ eine positive ganze Zahl größer als eins ist, braucht man nicht gesondert zu behandeln, denn es gilt
\[
\begin{aligned}&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&=x^{\gamma-1}F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)\end{aligned}
\]
und die Umformung der Reihe $F(\alpha+1-\gamma,\beta+1-\gamma,\alpha+\beta+1-\gamma,1-x)$ für $\gamma>1$ führt von selbst auf den ersten Fall zurück.

\SixthArticle{47}
Wir gehen zu anderen Umformungen über, unter denen die Substitution $x=\frac{y}{y-1}$ die erste Stelle einnehmen soll. Daraus folgt $\mathrm{d}x=-\frac{\mathrm{d}y}{(y-1)^2}$ und somit
\[
\frac{\mathrm{d}P}{\mathrm{d}x}=-\frac{\mathrm{d}P}{\mathrm{d}y}(1-y)^2,
\quad\text{nochmaliges Differenzieren ergibt}
\]
\[
\mathrm{d}\frac{\mathrm{d}P}{\mathrm{d}x}=-(1-y)^2\mathrm{d}\frac{\mathrm{d}P}{\mathrm{d}y}
+2(1-y)\mathrm{d}P,\quad\text{somit}
\]
\[
\frac{\mathrm{dd}P}{\mathrm{d}x^2}=+(1-y)^4\frac{\mathrm{dd}P}{\mathrm{d}y^2}
-2(1-y)^3\frac{\mathrm{d}P}{\mathrm{d}y}
\]
\SourceLeaf{227}
Setzt man diese Werte ein, so geht Gleichung 80 über in
\[
\begin{aligned}&0=\alpha\beta P+(1-y)(\gamma+(\alpha+\beta-1-\gamma)y)\frac{\mathrm{d}P}{\mathrm{d}y}\\&+(1-y)(y-yy)\frac{\mathrm{dd}P}{\mathrm{d}y^2}\end{aligned}
\]
Um aber eine Gleichung von ähnlicher Form wie 80 zu erhalten, setzen wir $P=(1-y)^\mu P^{\prime}$. Daraus folgt
\[
\begin{aligned}[c]
\frac{\mathrm{d}P}{\mathrm{d}y}
&=-\mu(1-y)^{\mu-1}P^{\prime}+(1-y)^\mu\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\
\frac{\mathrm{dd}P}{\mathrm{d}y^2}
&=(\mu\mu-\mu)(1-y)^{\mu-2}P^{\prime}-2\mu(1-y)^{\mu-1}\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}
\\&\qquad+(1-y)^\mu\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}
\end{aligned}
\]
Nach dem Einsetzen dieser Ausdrücke und der Division durch $(1-y)^\mu$ ergibt sich
\[
\begin{aligned}[c]
&0=P^{\prime}\{\alpha\beta-\mu(\gamma+(\alpha+\beta-1-\gamma)y+y(\mu\mu-\mu)\}\\
&+\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\{\gamma+(\alpha+\beta-1-\gamma)y-2\mu y\}(1-y)\\
&+\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\{y-yy\}(1-y)
\end{aligned}
\]
Bestimmen wir $\mu$ so, dass der Faktor von $P^{\prime}$ durch $1-y$ teilbar wird. Dies erreicht man, indem man entweder $\mu=\alpha$ oder $\mu=\beta$ setzt. Der erste Wert verwandelt die vorangehende Gleichung in
\[
\begin{aligned}&0=\alpha(\beta-\gamma)P^{\prime}+(\gamma-(\gamma+\alpha+1-\beta)y)\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\&+(y-yy)\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
oder
\[
\begin{aligned}&0=\alpha(\gamma-\beta)P^{\prime}-(\gamma-(\gamma-\beta+\alpha+1)y)\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}\\&-(y-yy)\frac{\mathrm{dd}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
die so zu erfüllen ist, dass für $y=0$ die Gleichungen $P^{\prime}=1$ und $\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}=\frac{\alpha(\gamma-\beta)}{\gamma}$ gelten. Daraus folgt aber $P^{\prime}=F(\alpha,\gamma-\beta,\gamma,y)$, und somit gilt
\[
\begin{aligned}&[91]\quad F(\alpha,\beta,\gamma,x)=(1-y)^\alpha F(\alpha,\gamma-\beta,\gamma,y)\\&=(1-x)^{-\alpha}F(\alpha,\gamma-\beta,\gamma,-\tfrac{x}{1-x})\end{aligned}
\]
Hätten wir für $\mu$ den anderen Wert $\beta$ genommen, so hätte sich auf genau dieselbe Weise ergeben:
\[
[92]\quad F(\alpha,\beta,\gamma,x)=(1-x)^{-\beta}F(\beta,\gamma-\alpha,\gamma,-\tfrac{x}{1-x})
\]
Diese Formel folgt auch von selbst aus der vorangehenden, wenn man lediglich die Elemente $\alpha$, $\beta$ vertauscht. Mithilfe der eben gefundenen Formel lassen sich die Werte unserer Reihen für negative Werte des vierten Elements stets auf die Werte ähnlicher Reihen für positive, zwischen $0$ und $1$ liegende Werte des vierten Elements zurückführen, denn es gilt
\[
F(\alpha,\beta,\gamma,-x)=(1+x)^{-\alpha}F(\alpha,\gamma-\beta,\gamma,\tfrac{x}{1+x})
\]
\SourceLeaf{228}

\Needspace{28\baselineskip}
\SixthArticle{48}

Es wird sich lohnen, zu zeigen, wie mithilfe der Umformungen 82,91 alle in Artikel 5 gesammelten Formeln sehr leicht allein aus dem binomischen Lehrsatz abgeleitet werden können. Die Formeln I---IV folgen daraus unmittelbar. Die Formeln VI---IX folgen von selbst, wenn \(e^x\) als Grenzwert der Potenz \(\left(1+\frac{x}{i}\right)^i\) oder \(\left(1-\frac{x}{i}\right)^{-i}\) und \(\log x\) als Grenzwert von \(i(x^{\frac{1}{i}}-1)\) betrachtet wird, während \(i\) ins Unendliche wächst. Ferner folgen aus
\[
\begin{aligned}[c]
\cos n\varphi+\BareRoot{-1}.\sin n\varphi&=(\cos\varphi+\BareRoot{-1}.\sin\varphi)^n\\
\cos n\varphi-\BareRoot{-1}.\sin n\varphi&=(\cos\varphi-\BareRoot{-1}.\sin\varphi)^n
\end{aligned}
\]
durch Subtraktion und Addition die Formeln XVIII und XXII und daraus nach Formel 82 sogleich XIX und XXIII; daraus wiederum werden nach Formel 91 XVI, XVII, XX und XXI abgeleitet. Setzt man \(t\) anstelle von \(nt\) und nimmt \(n\) unendlich an, so folgen aus XVI und XX die Formeln XI und XII; nimmt man dagegen \(n\) unendlich klein an, so folgen aus XVI---XVIII die Formeln XIII---XV.

\SixthArticle{49}

Aus der Substitution \(x=\frac{1}{y}\) ergibt sich ebenso
\[
\begin{aligned}&0=\alpha\beta P-(\alpha+\beta-1-(\gamma-2)y)y\frac{\mathrm{d}P}{\mathrm{d}y}\\&+(yy-y^3)\frac{\mathrm{d}\mathrm{d}P}{\mathrm{d}y^2}\end{aligned}
\]
Setzt man dann \(P=y^\mu P^{\prime}\), so ergibt sich
\[
\begin{aligned}[c]
&\mathrm{I.}\qquad 0=P^{\prime}(\alpha\beta-\mu(\alpha+\beta-1)\\&\qquad+\mu(\gamma-2)y+(\mu\mu-\mu)(1-y))\\
&-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}(\alpha+\beta-1-(\gamma-2)y-2\mu(1-y))y\\
&+(yy-y^3)\frac{\mathrm{d}\mathrm{d}P^{\prime}}{\mathrm{d}y^2}
\end{aligned}
\]
Damit der Faktor von \(P^{\prime}\) durch \(y\) teilbar wird, muss man entweder \(\mu=\alpha\) oder \(\mu=\beta\) setzen; der erste Wert liefert
\[
\begin{aligned}&\mathrm{II.}\qquad
0=P^{\prime}\alpha(\gamma-\alpha-1)-\frac{\mathrm{d}P^{\prime}}{\mathrm{d}y}(\beta-\alpha-1-(\gamma-2\alpha-2)y)\\&+(y-yy)\frac{\mathrm{d}\mathrm{d}P^{\prime}}{\mathrm{d}y^2}\end{aligned}
\]
deren \textit{partikuläre} Lösung lautet
\[
P^{\prime}=F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y)
\]
\par\SourceLeaf{229}
Die Gleichung I wird also durch die partikuläre Lösung
\[
P=y^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y).
\]
erfüllt, und ebenso liefert der andere Wert \(\mu=\beta\) eine andere partikuläre Lösung
\[
P=y^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,y)
\]
woraus sich die allgemeine Lösung ergibt:
\[
\begin{aligned}&P=Ay^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,y)\\&+By^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,y)\end{aligned}
\]
Hier bezeichnen \(A,B\) Konstanten, die jedoch nicht beliebig, sondern vollständig bestimmt sind, da \(P\) nicht die allgemeine Lösung der Gleichung 80, sondern nur eine partikuläre ist. Damit uns aber die Bestimmung der Werte der Konstanten \(A,B\) nicht auf unnütze Umwege führt, werden wir dieselbe Gleichung auf andere Weise aus dem bereits Entwickelten ableiten.

Setzt man in Gleichung 91 \(-\frac{x}{1-x}=1-z\) und ersetzt in Gleichung 86 \(\beta\) durch \(\gamma-\beta\), \(\gamma\) durch \(\alpha+1-\beta\) und \(x\) durch \(z\), so folgt
\[
\begin{aligned}[c]
&(1-x)^\alpha F(\alpha,\beta,\gamma,x)\\&=
\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}F(\alpha,\gamma-\beta,\alpha+1-\beta,z)\\
&+\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}z^{\beta-\alpha}F(\beta,\gamma-\alpha,\beta+1-\alpha,z)
\end{aligned}
\]
Nach den Gleichungen 91, 92 gilt aber
\[
\begin{aligned}[c]
&F(\alpha,\gamma-\beta,\alpha+1-\beta,z)\\&=(1-z)^{-\alpha}F\left(\alpha,\alpha+1-\gamma,\alpha+1-\beta,-\frac{z}{1-z}\right)\\[5pt]
&F(\beta,\gamma-\alpha,\beta+1-\alpha,z)\\&=(1-z)^{-\beta}F\left(\beta,\beta+1-\gamma,\beta+1-\alpha,-\frac{z}{1-z}\right)
\end{aligned}
\]
Setzen wir diese Ausdrücke sowie \(z=\frac{1}{1-x}\), \(1-z=-\frac{x}{1-x}\), \(-\frac{z}{1-z}=\frac{1}{x}\) ein, so haben wir
\[
\begin{aligned}[c]
&[93]\qquad F(\alpha,\beta,\gamma,x)\\&=
\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}(-x)^{-\alpha}F\left(\alpha,\alpha+1-\gamma,\alpha+1-\beta,\frac{1}{x}\right)\\
&+\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}(-x)^{-\beta}F\left(\beta,\beta+1-\gamma,\beta+1-\alpha,\frac{1}{x}\right)
\end{aligned}
\]
\Needspace{12\baselineskip}
Dies stimmt mit der oben gefundenen Gleichung überein, wenn man
\[
\begin{aligned}[c]
A&=\frac{\Pi(\gamma-1)\Pi(\beta-\alpha-1)}{\Pi(\gamma-\alpha-1)\Pi(\beta-1)}(-1)^\alpha\\
B&=\frac{\Pi(\gamma-1)\Pi(\alpha-\beta-1)}{\Pi(\alpha-1)\Pi(\gamma-\beta-1)}(-1)^\beta
\end{aligned}
\]
setzt.
\SourceLeaf{230}
Dabei ist zu beachten, dass
\[
\begin{array}{rcl}
(-1)^\alpha&=&\cos\alpha k\pi+\BareRoot{-1}\,.\sin\alpha k\pi\\
(-1)^\beta&=&\cos\beta k\pi+\BareRoot{-1}\,.\sin\beta k\pi
\end{array}
\]
gilt, wobei \(k\) ohne nähere Festlegung eine beliebige ungerade ganze Zahl bezeichnet.

\SixthArticle{50}
Durch Gleichung 93 wird der Wert unserer Funktion für Werte des vierten Elements, die größer als eins sind, auf den Fall zurückgeführt, in dem das vierte Element kleiner als eins ist. Zugleich ist ersichtlich, dass zu \textit{negativen} Werten des vierten Elements, die größer als eins sind, stets ein reeller Wert der Funktion \(F\) gehört, während zu positiven Werten nur dann ein reeller Funktionswert gehören kann, wenn \(\alpha\) und \(\beta\) entweder ganze Zahlen oder rationale Brüche mit ungeraden Nennern sind; in den übrigen Fällen lässt \(F(\alpha,\beta,\gamma,x)\) für einen positiven Wert von \(x\) größer als eins nur imaginäre Werte zu.

\SixthArticle{51}
Die bisher entwickelten Beziehungen zwischen mehreren Funktionen \(F\) waren sämtlich linear; wir fügen eine andere von verschiedener Art hinzu. Es sei
\[
\begin{array}{rcl}
P&=&F(\alpha,\beta,\gamma,x)\\
Q&=&x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\\
R&=&F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)
\end{array}
\]
sodass \(P,\ Q.\ R\) drei partikuläre Lösungen der Gleichung 80 sind, oder
\[
\begin{aligned}
\mathrm{I.}\quad&0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dP}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}P}{\mathrm dx^2}\\[4pt]
\mathrm{II.}\quad&0=\alpha\beta Q-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dQ}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}Q}{\mathrm dx^2}\\[4pt]
\mathrm{III.}\quad&0=\alpha\beta R-(\gamma-(\alpha+\beta+1)x)\dfrac{\mathrm dR}{\mathrm dx}\\&\qquad-(x-xx)\dfrac{\mathrm{dd}R}{\mathrm dx^2}
\end{aligned}
\]
Multipliziert man die erste Gleichung mit \(Q\) und die zweite mit \(P\) und subtrahiert, so ergibt sich
\[
\begin{aligned}&0=(\gamma-(\alpha+\beta+1)x)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}\\&+(x-xx)\frac{Q\mathrm{dd}P-P\mathrm{dd}Q}{\mathrm dx^2}\end{aligned}
\]
Diese Gleichung wird durch Multiplikation mit \(x^{\gamma-1}(1-x)^{\alpha+\beta-\gamma}\) integrierbar und liefert
\SourceLeaf{231}
\[
[94]\qquad A=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}
\]
Ganz ebenso ergibt sich
\[
\begin{array}{rl}
[95]&B=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\dfrac{R\mathrm dQ-Q\mathrm dR}{\mathrm dx}\\[11pt]
[96]&C=x^\gamma(1-x)^{\alpha+\beta+1-\gamma}\dfrac{R\mathrm dP-P\mathrm dR}{\mathrm dx}
\end{array}
\]
Die Konstanten \(A,\ B,\ C\) lassen sich nach der folgenden Methode leicht bestimmen.

Für \(x=0\) gilt \(P=1\); ferner wird \(x^\gamma Q=xF(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x)\) zu \(=0\) für \(x=0\); sein durch \(\mathrm dx\) geteiltes Differential, nämlich \(\gamma x^{\gamma-1}Q+x^\gamma\frac{\mathrm dQ}{\mathrm dx}\), wird jedoch \(=1\). Daraus folgt \(\frac{x^\gamma\mathrm dQ}{\mathrm dx}=1-\gamma\) für \(x=0\) und somit
\[
A=\gamma-1
\]
Um auch \(B\) und \(C\) zu bestimmen, nehmen wir die folgende Gleichung wieder auf:
\[
R=f(\alpha,\beta,\gamma)P+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)Q
\]
Durch Differenzieren erhält man daraus
\[
\frac{\mathrm dR}{\mathrm dx}=f(\alpha,\beta,\gamma)\frac{\mathrm dP}{\mathrm dx}+f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\frac{\mathrm dQ}{\mathrm dx}
\]
Multipliziert man die erste mit \(\frac{\mathrm dQ}{\mathrm dx}\) und die zweite mit \(Q\) und subtrahiert, so ergibt sich
\[
\frac{Q\mathrm dR-R\mathrm dQ}{\mathrm dx}=f(\alpha,\beta,\gamma)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}\quad\mbox{somit}
\]
\[
B=(1-\gamma)f(\alpha,\beta,\gamma)=\frac{\Pi(\alpha+\beta-\gamma)\Pi(1-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}
\]
Ebenso liefert die Subtraktion, wenn man die erste Gleichung mit \(\frac{\mathrm dP}{\mathrm dx}\) und die zweite mit \(P\) multipliziert,
\[
\frac{R\mathrm dP-P\mathrm dR}{\mathrm dx}=f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\frac{Q\mathrm dP-P\mathrm dQ}{\mathrm dx}
\]
und somit
\[
\begin{aligned}&C=(\gamma-1)f(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma)\\&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)}\end{aligned}
\]
Wenn man es vorzieht, lassen sich diese drei Gleichungen auch so darstellen, dass die Ableitungen \(\frac{\mathrm dP}{\mathrm dx},\ \frac{\mathrm dQ}{\mathrm dx},\ \frac{\mathrm dR}{\mathrm dx}\) durch endliche Funktionen ausgedrückt werden; so lautet zum Beispiel Formel 96
\SourceLeaf{232}
\[
\begin{aligned}
{}[97]\quad&\frac1\gamma F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)\\&\qquad F(\alpha+1,\beta+1,\gamma+1,x)\\
&+\frac1{\alpha+\beta+1-\gamma}F(\alpha+1,\beta+1,\alpha+\beta+2-\gamma,1-x)\\&\qquad F(\alpha,\beta,\gamma,x)\\
&=\frac{\Pi(\alpha+\beta-\gamma)\Pi(\gamma-1)}{\Pi\alpha\Pi\beta}x^{-\gamma}(1-x)^{\gamma-\alpha-\beta-1}
\end{aligned}
\]
\SixthArticle{52}
Bezeichnet man die Funktion $F(-\alpha,-\beta,1-\gamma,x)$ mit $S$, so ergibt sich
\[
0=\alpha\beta S-(1-\gamma+(\alpha+\beta-1)x)\frac{\mathrm dS}{\mathrm dx}-(x-xx)\frac{\mathrm{dd}S}{\mathrm dx^2}
\]
Verbindet man diese Gleichung mit I des vorigen Artikels, so ergibt sich
\[
0=\alpha\beta\left(\frac{S\mathrm dP+P\mathrm dS}{\mathrm dx}\right)
-(1-2x)\frac{\mathrm dP}{\mathrm dx}\mathbin{.}\frac{\mathrm dS}{\mathrm dx}
-(x-xx)\frac{\mathrm dS\mathrm{dd}P+\mathrm dP\mathrm{dd}S}{\mathrm dx^2}
\]
Diese Gleichung ist integrierbar und liefert
\[
\mathrm{Const.}=\alpha\beta PS-(x-xx)\frac{\mathrm dP}{\mathrm dx}\mathbin{.}\frac{\mathrm dS}{\mathrm dx}
\]
Der Wert der konstanten Größe $=\alpha\beta$, wie sich aus $x=0$ von selbst ergibt. Bevorzugen Sie eine endliche Form, so haben Sie
\[
\begin{aligned}
{}[98]\quad&F(\alpha,\beta,\gamma,x)F(-\alpha,-\beta,1-\gamma,x)\\
&-\frac{\alpha\beta}{\gamma-\gamma\gamma}\\&\qquad(x-xx)F(\alpha+1,\beta+1,\gamma+1,x)\\&\qquad F(1-\alpha,1-\beta,2-\gamma,x)=1
\end{aligned}
\]
Formen Sie hier jede der vier Funktionen nach Formel 82 um und schreiben Sie dann $\gamma-\alpha,\gamma-\beta$ für $\alpha,\beta$, so erhalten Sie
\[
\begin{aligned}
{}[99]\quad&(1-x)F(\alpha,\beta,\gamma,x)F(1-\alpha,1-\beta,1-\gamma,x)\\
&-\frac{\gamma-\alpha\mathbin{.}\gamma-\beta}{\gamma-\gamma\gamma}\\&\qquad xF(\alpha,\beta,\gamma+1,x)F(1-\alpha,1-\beta,2-\gamma,x)=1
\end{aligned}
\]

\begin{center}\textit{Einige spezielle Sätze.}\end{center}
\SixthArticle{53}
Alle bisher von uns hergeleiteten Beziehungen sind insofern von größter Allgemeinheit, als die Elemente $\alpha,\beta,\gamma$ keinen Bedingungen unterliegen. Darüber hinaus haben wir jedoch mehrere andere gefunden, die besondere Bedingungen zwischen den Elementen $\alpha,\beta,\gamma$ voraussetzen: Zweifellos liegen noch weit mehr verborgen, und vielleicht lassen sich künftig selbst die hier mitgeteilten aus höheren Prinzipien herleiten.
\par\SourceLeaf{233}
Setzen wir zunächst in Gleichung 80 $x=\frac{4y}{(1+y)^2}$, so ist
\[
\mathrm dx=\mathrm dy\mathbin{.}\frac{4(1-y)}{(1+y)^3}
\]
und somit
\[
\begin{aligned}
\frac{\mathrm dP}{\mathrm dx}&=\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(1+y)^3}{4(1-y)}\\
\frac{\mathrm{dd}P}{\mathrm dx}&=\mathrm d\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(1+y)^3}{4(1-y)}\\&\qquad+\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac{(2-y)(1+y)^2}{2(1-y)^2}\mathrm dy\\
\frac{\mathrm{dd}P}{\mathrm dx^2}&=\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac{(1+y)^6}{16(1-y)^2}\\&\qquad+\frac{(2-y)(1+y)^5}{8(1-y)^3}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}
\end{aligned}
\]
Dadurch wird jene Gleichung zu
\[
\begin{aligned}
0={}&\alpha\beta P\\
&-(\gamma(1+y)^2-4(\alpha+\beta+1)y)\frac{1+y}{4(1-y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}\\
&-\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac{y(1+y)^2}4
-\frac{y(2-y)(1+y)}{2(1-y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}
\end{aligned}
\]
oder
\[
\begin{aligned}
&0=4\alpha\beta(1-y)P\\
&-(\gamma(1+y)^2-4(\alpha+\beta+1)y-2y(2-y)(1+y))\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)(1+y)^2\frac{\mathrm{dd}P}{\mathrm dy^2}\\
&0=4\alpha\beta(1-y)P\\
&-(1+y)(\gamma-(4\alpha+4\beta-2\gamma)y+(\gamma-2)yy)\frac{\mathrm dP}{\mathrm dy}\\
&-(1+y)^2(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
Setzt man $P=(1+y)^{2\alpha}Q$, so folgt daraus
\[
\begin{aligned}
\mathrm I.\quad 0={}&2\alpha(2\beta-\gamma+(2\alpha+1-\gamma)y)Q\\
&-(\gamma-(4\beta-2\gamma)y+(\gamma-4\alpha-2)yy)\frac{\mathrm dQ}{\mathrm dy}\\
&-(y-yy)(1+y)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Nimmt man nun $\beta=\alpha+\frac12$ an, so erhält diese Gleichung die folgende Form:
\[
\begin{aligned}
0={}&2\alpha(2\alpha+1-\gamma)Q\\
&-(\gamma-(4\alpha+2-\gamma)y)\frac{\mathrm dQ}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Deren Lösung ist
\[
Q=F(2\alpha,2\alpha+1-\gamma,\gamma,y)
\]
\SourceLeaf{234}
sodass sich ergibt:
\[
\begin{aligned}&[100]\quad(1+y)^{2\alpha}F(2\alpha,2\alpha+1-\gamma,\gamma,y)\\&=F(\alpha,\alpha+\tfrac12,\gamma,\tfrac{4y}{(1+y)^2})\end{aligned}
\]
\SixthArticle{54}
Nehmen wir statt der Beziehung $\beta=\alpha+\frac12$ die Beziehung $\gamma=2\beta$ an, so wird Gleichung I des vorigen Artikels zu
\[
\begin{aligned}
0={}&2\alpha(2\alpha+1-2\beta)yQ\\
&-(2\beta-(4\alpha+2-2\beta)yy)\frac{\mathrm dQ}{\mathrm dy}\\
&-y(1-yy)\frac{\mathrm{dd}Q}{\mathrm dy^2}
\end{aligned}
\]
Setzt man nun $yy=z$, so ist
\[
\begin{aligned}
\frac{\mathrm dQ}{\mathrm dy}&=2y\frac{\mathrm dQ}{\mathrm dz}\\
\frac{\mathrm{dd}Q}{\mathrm dy^2}&=4yy\frac{\mathrm{dd}Q}{\mathrm dz^2}+\frac{2\mathrm dQ}{\mathrm dz}
\end{aligned}
\]
und somit
\[
\begin{aligned}
0={}&\alpha(\alpha+\tfrac12-\beta)Q\\
&-(\beta+\tfrac12-(2\alpha+\tfrac32-\beta)z)\frac{\mathrm dQ}{\mathrm dz}\\
&-(z-zz)\frac{\mathrm{dd}Q}{\mathrm dz^2}
\end{aligned}
\]
Deren Lösung ist
\[
Q=F(\alpha,\alpha+\tfrac12-\beta,\beta+\tfrac12,z)
\]
und daher haben wir
\[
\begin{aligned}&[101]\quad(1+y)^{2\alpha}F(\alpha,\alpha+\tfrac12-\beta,\beta+\tfrac12,yy)\\&=F(\alpha,\beta,2\beta,\tfrac{4y}{(1+y)^2})\end{aligned}
\]
\SixthArticle{55}
Setzen wir zweitens $x=4y-4yy$, so ist
\[
\begin{aligned}
\mathrm dx&=4\mathrm dy(1-2y)\\
\frac{\mathrm dP}{\mathrm dx}&=\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac1{4(1-2y)}\\
\frac{\mathrm{dd}P}{\mathrm dx^2}&=\frac{\mathrm{dd}P}{\mathrm dy^2}\mathbin{.}\frac1{16(1-2y)^2}
+\frac{\mathrm dP}{\mathrm dy}\mathbin{.}\frac1{8(1-2y)^3}
\end{aligned}
\]
und Gleichung 80 wird dadurch zu
\SourceLeaf{235}
\[
\begin{aligned}
&0=4\alpha\beta P\\
&-(\gamma-(4\alpha+4\beta+2)y+(4\alpha+4\beta+2)yy)\frac1{(1-2y)}\mathbin{.}\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
Um den Bruch im zweiten Glied zu beseitigen, muss man $\gamma=\alpha+\beta+\frac12$ setzen; daraus ergibt sich
\[
\begin{aligned}
0={}&4\alpha\beta P\\
&-(\alpha+\beta+\tfrac12-(2\alpha+2\beta+1)y)\frac{\mathrm dP}{\mathrm dy}\\
&-(y-yy)\frac{\mathrm{dd}P}{\mathrm dy^2}
\end{aligned}
\]
Deren Lösung ist
\[
P=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)
\]
und daher haben wir
\[
\begin{aligned}&[102]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,4y-4yy)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)\end{aligned}
\]
Würden wir in dieser Gleichung $y$ durch $1-y$ ersetzen, so ergäbe sich
\[
F(\alpha,\beta,\alpha+\beta+\tfrac12,4y-4yy)=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,1-y)
\]
Daraus scheint das Paradoxon zu folgen:
\[
F(2\alpha,2\beta,\alpha+\beta+\tfrac12,y)=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,1-y)
\]
Diese Gleichung ist gewiss falsch. Um dies aufzulösen, müssen wir uns daran erinnern, sorgfältig zwischen den beiden Bedeutungen des Symbols $F$ zu unterscheiden: Es stellt nämlich \textit{entweder} die Funktion dar, deren Beschaffenheit durch die Differentialgleichung 80 ausgedrückt wird, \textit{oder} allein die Summe der unendlichen Reihe. Die letztere liefert stets eine vollständig bestimmte Größe, solange das vierte Element zwischen $-1$ und $+1$ liegt; Sie müssen jedoch darauf achten, diese Grenzen nicht zu überschreiten, da sonst überhaupt keine Bedeutung mehr übrig bleibt. Die erstere Bedeutung stellt dagegen eine allgemeine Funktion dar, die sich stets nach dem Gesetz der Stetigkeit ändert, wenn sich das vierte Element in stetigem Fluss ändert, gleichgültig, ob Sie ihm reelle oder imaginäre Werte geben, sofern Sie stets die Werte 0 und 1 vermeiden. Daraus ist ersichtlich, dass die Funktion im letzteren Sinn für gleiche Werte des vierten Elements ungleiche Werte annehmen kann, nachdem ein Übergang oder vielmehr eine Rückkehr durch imaginäre Größen erfolgt ist; der von der \textit{Reihe} $F$
\SourceLeaf{236}
dargestellte Wert ist nur einer davon. Es liegt daher überhaupt kein Widerspruch darin, dass \textit{irgendein} Wert der Funktion $F(\alpha,\beta,\alpha+\beta+\frac12,4y-4yy)$ gleich $F(2\alpha,2\beta,\alpha+\beta+\frac12,y)$ ist, während ein \textit{anderer} Wert $=F(2\alpha,2\beta,\alpha+\beta+\frac12,1-y)$ wird; und es wäre ebenso widersinnig, daraus auf die Gleichheit dieser Werte zu schließen, wie wenn man aus $\mathrm{Arc.\ sin}\frac12=30^{0}$, $\mathrm{Arc.\ sin}\frac12=150^{0}$ auf $30^{0}=150^{0}$ schließen wollte. --- Nehmen wir aber das Symbol $F$ in der weniger allgemeinen Bedeutung, nämlich so, dass es allein die Summe der Reihe $F$ darstellt, so setzen die Überlegungen, durch die wir Gleichung 102 hergeleitet haben, notwendig voraus, dass $y$ nur so weit vom Wert 0 an wächst, bis $x=1$ erreicht ist, also bis $y=\frac12$. Genau an diesem Punkt wird jedoch die \textit{Stetigkeit} der Reihe $P=F(\alpha,\beta,\alpha+\beta+\frac12,4y-4yy)$ unterbrochen, da $\frac{\mathrm dP}{\mathrm dy}$ offenbar plötzlich von einem positiven (endlichen) zu einem negativen Wert springt. \Needspace{12\baselineskip}
In dieser Bedeutung lässt Gleichung 102 also keine Ausdehnung über die Grenzen von $y=\frac12-\BareRoot{\frac12}$ bis $y=\frac12$ hinaus zu. Wenn Sie es vorziehen, können Sie dieselbe Gleichung auch folgendermaßen darstellen:
\[
\begin{aligned}&[103]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,x)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\sqrt{1-x}}2)\end{aligned}
\]
oder so:
\[
\begin{aligned}&[104]\quad F(\alpha,\beta,\alpha+\beta+\tfrac12,1-x)\\&=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\end{aligned}
\]
Daraus folgt als Korollar (Formel 48):
\[
\begin{aligned}
{}[105]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac12)&=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12)}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)}\\
&=\frac{\Pi(\alpha+\beta-\tfrac12)\BareRoot{\pi}}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)}
\end{aligned}
\]
\SixthArticle{56}
Wendet man Formel 87 auf Gleichung 104 an, so folgt
\[
\begin{aligned}&[106]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&=AF(\alpha,\beta,\tfrac12,x)+B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
Daraus ist ersichtlich, dass die Reihe
\[
F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-t}2)
\]
durch die Reihe
\[
\begin{aligned}&A+Bt+A\frac{\alpha\mathbin{.}\beta}{1\mathbin{.}\tfrac12}\mathbin{.}tt\\&+B\frac{\alpha+\tfrac12\mathbin{.}\beta+\tfrac12}{1\mathbin{.}\tfrac32}t^3\\&+A\frac{\alpha\mathbin{.}\alpha+1\mathbin{.}\beta\mathbin{.}\beta+1}{1\mathbin{.}2\mathbin{.}\tfrac12\mathbin{.}\tfrac32}t^4+\text{usw.}\end{aligned}
\]
dargestellt werden kann, wenn man der Kürze halber Folgendes setzt:
\SourceLeaf{237}
\[
\begin{aligned}&A=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12)}{\Pi(\alpha-\tfrac12)\Pi(\beta-\tfrac12)},\\&
B=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac32)}{\Pi(\alpha-1)\Pi(\beta-1)}\end{aligned}
\]
Hieraus darf man schließen, dass
\[
\begin{aligned}&[107]\quad F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=AF(\alpha,\beta,\tfrac12,x)-B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
Sollte jemandem dieser Schluss nicht hinreichend gerechtfertigt erscheinen (obwohl es nicht schwierig wäre, ihn über jeden Zweifel zu erheben), so könnten wir auf folgende Weise zu derselben Gleichung gelangen. Aus Gleichung 87 ergibt sich
\[
\begin{aligned}
&F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=CF(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\
&\quad+D\left(\frac{1-x}4\right)^{\frac12-\alpha-\beta}F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)
\end{aligned}
\]
wenn man der Kürze halber Folgendes setzt:
\[
\begin{aligned}&C=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac12-\alpha-\beta)}{\Pi(\alpha-\beta-\tfrac12)\Pi(\beta-\alpha-\tfrac12)},\\&
D=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(\alpha+\beta-\tfrac32)}{\Pi(2\alpha-1)\Pi(2\beta-1)}\end{aligned}
\]
Aus Gleichung 104 lässt sich aber leicht herleiten:
\[
\begin{aligned}
&F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)\\&=F(\tfrac12-\alpha,\tfrac12-\beta,\tfrac32-\alpha-\beta,1-x)\\
&=EF(\tfrac12-\alpha,\tfrac12-\beta,\tfrac12,x)\\&\qquad+G\BareRoot{x}\mathbin{.}F(1-\alpha,1-\beta,\tfrac32,x)
\end{aligned}
\]
Dabei setzt man der Kürze halber:
\[
\begin{aligned}&E=\frac{\Pi(\tfrac12-\alpha-\beta)\Pi(-\tfrac12)}{\Pi(-\alpha)\Pi(-\beta)},\\&
G=\frac{\Pi(\tfrac12-\alpha-\beta)\Pi(-\tfrac32)}{\Pi(-\tfrac12-\alpha)\Pi(-\tfrac12-\beta)}\end{aligned}
\]
Hieraus folgt wiederum nach Gleichung 82
\[
\begin{aligned}
&F(1-2\alpha,1-2\beta,\tfrac32-\alpha-\beta,\tfrac{1-\BareRoot{x}}2)\\
&\quad=E(1-x)^{\alpha+\beta-\frac12}F(\alpha,\beta,\tfrac12,x)\\&\qquad+G\BareRoot{x}\mathbin{.}(1-x)^{\alpha+\beta-\frac12}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)
\end{aligned}
\]
Setzt man dies ein, so ergibt sich mit
\[
AC+DE2^{2\alpha+2\beta-1}=M,\quad BC+DG2^{2\alpha+2\beta-1}=N
\]
\[
\begin{aligned}&F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&=MF(\alpha,\beta,\tfrac12,x)+N\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\end{aligned}
\]
Deren \textit{Form} stimmt mit Gleichung 107 überein. Nun könnten wir zwar allein aus der Natur der Funktion $\Pi$ die Beziehungen $M=A$, $N=-B$ herleiten, da sich nach den Gleichungen 55, 56 leicht zeigen lässt, dass
\[
\begin{aligned}&C=\frac{\cos(\alpha-\beta)\pi}{\cos(\alpha+\beta)\pi},\\&
\frac{DE2^{2\alpha+2\beta-1}}A=-\frac{2\sin\alpha\pi\sin\beta\pi}{\cos(\alpha+\beta)\pi},\\&
\frac{DG2^{2\alpha+2\beta-1}}B=-\frac{2\cos\alpha\pi\cos\beta\pi}{\cos(\alpha+\beta)\pi},\end{aligned}
\]
\SourceLeaf{238}
Doch nicht einmal diese Arbeit ist nötig. Denn setzt man $x=0$, so muss offenbar gelten:
\[
M=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac12)=A
\]
Differenziert man dagegen jene Gleichung, so ergibt sich
\[
\begin{aligned}
&x^{-\frac12}\frac{\alpha\beta}{\alpha+\beta+\tfrac12}F(2\alpha+1,2\beta+1,\alpha+\beta+\tfrac32,\tfrac{1+\BareRoot{x}}2)\\
&\quad=2\alpha\beta MF(\alpha+1,\beta+1,\tfrac32,x)\\
&\qquad+\tfrac23(\alpha+\tfrac12)(\beta+\tfrac12)N\BareRoot{x}\mathbin{.}F(\alpha+\tfrac32,\beta+\tfrac32,\tfrac52,x)\\&\qquad+\tfrac12Nx^{-\frac12}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)
\end{aligned}
\]
und setzt man darin $x=0$, so folgt
\[
\begin{aligned}
N&=\frac{2\alpha\beta}{\alpha+\beta+\tfrac12}F(2\alpha+1,2\beta+1,\alpha+\beta+\tfrac32,\tfrac12)\\
&=\frac{2\alpha\beta}{\alpha+\beta+\tfrac12}\mathbin{.}\frac{\Pi(\alpha+\beta+\tfrac12)\Pi(-\tfrac12)}{\Pi\alpha\Pi\beta}\\
&=\frac{\Pi(\alpha+\beta-\tfrac12)\Pi(-\tfrac32)}{\Pi(\alpha-1)\Pi(\beta-1)}=-B
\end{aligned}
\]

\SixthArticle{57}
Durch Kombination der Gleichungen 106, 107 erhalten wir demnach
\[
\begin{aligned}
{}[108]\quad&2AF(\alpha,\beta,\tfrac12,x)\\
&\quad=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&\qquad+F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)
\end{aligned}
\]
\[
\begin{aligned}
{}[109]\quad&2B\BareRoot{x}\mathbin{.}F(\alpha+\tfrac12,\beta+\tfrac12,\tfrac32,x)\\
&\quad=F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1-\BareRoot{x}}2)\\&\qquad-F(2\alpha,2\beta,\alpha+\beta+\tfrac12,\tfrac{1+\BareRoot{x}}2)
\end{aligned}
\]
Ersetzen Sie in Gleichung 109 $\alpha$ durch $\alpha-\frac12$ und $\beta$ durch $\beta-\frac12$, so werden Sie leicht erkennen, dass sich ergibt:
\[
\begin{aligned}
{}[110]\quad&\frac{\alpha-\tfrac12\mathbin{.}\beta-\tfrac12}{\alpha+\beta-\tfrac12}A\BareRoot{x}\mathbin{.}F(\alpha,\beta,\tfrac32,x)\\
&\quad=F(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\tfrac{1+\BareRoot{x}}2)\\&\qquad-F(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\tfrac{1-\BareRoot{x}}2)
\end{aligned}
\]

\clearpage\selectlanguage{german}\fancyhead[L]{\small BEMERKUNGEN.}\pdfbookmark[0]{Bemerkungen}{de-nachlass-bemerkungen}\hypertarget{de-nachlass-bemerkungen}{}\zlabel{de-nachlass-bemerkungen}\SourceLeaf{239}
\begin{center}\textbf{BEMERKUNGEN.}\par\smallskip\rule{.15\linewidth}{.4pt}\end{center}
In der Handschrift bildet die \textit{Determinatio seriei nostrae per aequationem differentialem etc.} den zweiten Teil einer Abhandlung mit dem Titel \lq\textit{Disquisitiones generales circa functiones a serie infinita $1+\frac{\alpha.\beta}{1.\gamma}x+$ etc. pendentes auctore} \textsc{Carolo Friderico Gauss} \textit{societati regiae traditae Nov.} 1811.\rq\ Der erste Teil ist nach einer ausführlicheren Ausarbeitung der Einzelheiten in die bekannte, 1812 am 30. Januar veröffentlichte Abhandlung übergegangen. Dabei wurden aus 27 Artikeln 37, und die 65 nummerierten Gleichungen wurden auf 79 vermehrt. An diese schließen sich in der Handschrift die Nummern der Artikel und Gleichungen des zweiten Teils an; zur Bequemlichkeit des Lesers hat man sie jedoch auf die Nummern der veröffentlichten Abhandlung folgen lassen und auch die vorkommenden Verweise auf diese bezogen.

Das Handexemplar der gedruckten Abhandlung \textit{Disqu. gen. circa seriem etc.} enthält zu Artikel 28 die Aufzeichnung
\[
\begin{aligned}&\textit{Die beste Definition von }\Pi\textit{ ist, dass}\\&
\Pi m=\int_{-\infty}^{+\infty}e^{(m+1)x}e^{-e^x}\,\mathrm dx\end{aligned}
\]
ferner die Gleichung 58 auch noch in dieser Form:
\[
\begin{aligned}&[58]\qquad \log\Pi z=(z+\tfrac12)\log z-z+\tfrac12\log2\pi\\&+\tfrac16.\tfrac12 P+\tfrac18.\tfrac23 Q+\tfrac1{10}.\tfrac34 R\\&+\tfrac1{12}.\tfrac45 S+\text{usw.}\end{aligned}
\]
Sie lässt sich unmittelbar aus 61, 62 und 57 herleiten.

In einem Notizbuch ist mithilfe der Gleichung 58 in der \textsc{Euler}'schen Form der Wert von $\log\Pi(10+i)$ und daraus der von $\log\Pi i$ als
$9{,}7173075-17^{0}16^{\prime}57^{\prime\prime}693\,i$ und
$\Pi i=+0{,}4980156-0{,}1549496i$ berechnet (nach dem Jahr 1847).

Artikel 48 ist hier so wiedergegeben, wie er nach vielfachen Streichungen von Wörtern und ganzen Sätzen in der Handschrift gelesen werden muss; nach der Absicht des Verfassers dürften jedoch wohl noch die Wörter \lq\textit{e solo theoremate binomiali}\rq\ wegzulassen sein.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{.4\linewidth}{.4pt}\end{center}

\clearpage\fancyhead[L]{\small ANZEIGE.}\pdfbookmark[0]{Anzeigen. 1815 Juli 1.}{de-anzeige-1815-pfaff}\hypertarget{de-anzeige-1815-pfaff}{}\zlabel{de-anzeige-1815-pfaff}\SourceLeaf{240}
\begin{center}\textbf{A N Z E I G E N.}\par\bigskip
\rule{.85\linewidth}{.4pt}\par
Göttingische gelehrte Anzeigen.\quad1815 Juli 1.\par
\rule{.85\linewidth}{.4pt}\end{center}
Der Königlichen Gesellschaft hat Herr Professor \textsc{Gauss} eine handschriftliche Abhandlung von Herrn Professor \textsc{Pfaff} in Halle mit folgendem Titel vorgelegt:
\begin{center}\textit{Methodus generalis, aequationes differentiarum partialium, nec non aequationes differentiales vulgares, utrasque primi ordinis, inter quotcunque variabiles, complete integrandi.}\end{center}
Die Theorie der partiellen Differentialgleichungen erster Ordnung verdankt \textsc{Lagrange} bekanntlich zwei wichtige Erweiterungen: ihre allgemeine Integration entweder dann, wenn sie bei beliebig vielen Variablen die partiellen Ableitungen nur linear enthalten, oder ohne Einschränkung ihrer Form, wenn es nur drei Variablen gibt. Über diese beiden Fälle war man bisher eigentlich noch nicht hinausgekommen, und das von \textsc{Lagrange} bei partiellen Differentialgleichungen in drei Variablen angewandte Verfahren würde bei einer größeren Anzahl besondere Schwierigkeiten bereiten. Wir müssen es daher als eine bemerkenswerte Bereicherung der Integralrechnung ansehen, dass es dem scharfsinnigen Verfasser der vorliegenden Abhandlung gelungen ist, die allgemeine Integration der partiellen Differentialgleichungen erster Ordnung für \textit{jede} Anzahl von Variablen zu finden. Er hat bei dieser Untersuchung einen eigenen Weg gewählt\SourceLeaf{241}%
 und sie mit einem anderen, nicht weniger interessanten Zweig der Integralrechnung verknüpft: der Theorie der gewöhnlichen Differentialgleichungen (erster Ordnung) zwischen mehr als zwei Variablen. Deren wahre Natur hat uns bekanntlich erst \textsc{Monge} erkennen gelehrt, obwohl dieser Geometer ihre Integration nur für die einfachsten Fälle vollendet hat. Für diese Art von Differentialgleichungen gibt Herr \textsc{Pfaff} die allgemeine Integration an; die Integration der partiellen Differentialgleichungen erscheint dann nur als ein besonderer Fall davon. Bei diesen Untersuchungen wird die allgemeine Integration der Differentialgleichungen jeder Ordnung zwischen zwei Variablen \textit{vorausgesetzt}. Das ist durchaus angemessen, ebenso wie man in den höheren Teilen der Mathematik die allgemeine Auflösung algebraischer Gleichungen postuliert.

\Needspace{12\baselineskip}
Wir glauben, den Freunden der höheren Mathematik einen willkommenen Dienst zu erweisen, wenn wir ihnen durch diese Anzeige jene schöne Erweiterung der Integralrechnung zugänglich machen. Ein Auszug aus der 144 Quartseiten umfassenden Abhandlung, in dem wir dem Verfasser Schritt für Schritt folgen und nichts Wesentliches übergehen wollten, würde freilich den uns zugestandenen Raum weit überschreiten. Wir wollen daher versuchen, uns allein an die \textit{Sache} zu halten und das Wesentliche in einer etwas veränderten Darstellung so herauszuarbeiten, dass Kenner es sich vollständig aneignen können.

Als Hauptoperation des gesamten Verfahrens ist die Reduktion eines Differentialausdrucks
\[
\Omega=p\,\mathrm dx+p^{\prime}\mathrm dx^{\prime}+p^{\prime\prime}\mathrm dx^{\prime\prime}+\text{usw.}+p^{(n-1)}\mathrm dx^{(n-1)}
\]
in dem jeder Koeffizient $p,p^{\prime},p^{\prime\prime}$ usw. eine Funktion der Variablen $x,x^{\prime},x^{\prime\prime}$ usw. ist, auf die Form
\[
\Omega=\lambda(q\,\mathrm dy+q^{\prime}\mathrm dy^{\prime}+q^{\prime\prime}\mathrm dy^{\prime\prime}+\text{usw.}+q^{(n-2)}\mathrm dy^{(n-2)});
\]
anzusehen, sodass $\lambda,y,y^{\prime},y^{\prime\prime}$ usw. Funktionen von $x,x^{\prime},x^{\prime\prime}$ usw. sind, dagegen $q,q^{\prime},q^{\prime\prime}$ usw. Funktionen von $y,y^{\prime},y^{\prime\prime}$ usw., und die Anzahl dieser letzteren Variablen um eins kleiner ist als die Anzahl der Variablen $x,x^{\prime},x^{\prime\prime}$ usw.

Diese Transformation, die wir der Kürze halber mit (I) bezeichnen wollen, ist auf den Fall beschränkt, dass $n$ eine gerade Zahl ist. Wir werden weiter unten\SourceLeaf{242}%
 darlegen, wie sie auszuführen ist, und sie hier vorläufig voraussetzen, um den Überblick nicht zu unterbrechen.
\par
Wenn $n$ eine ungerade Zahl ist, wäre die Transformation I nur unter besonderen Bedingungen zwischen den Koeffizienten $p,p^{\prime},p^{\prime\prime}.\,.\,.$ möglich; allgemein lässt sich in diesem Fall jedoch $\Omega$ auf die Form
\[
p^{*}\mathrm{d}x+\lambda(q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{usw.}
+q^{(n-3)}\mathrm{d}y^{(n-3)})
\]
bringen. Man betrachte dazu zunächst $x$ in $\Omega$ als konstant und transformiere unter dieser Voraussetzung nach (I) den Ausdruck
\[
p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\mathrm{usw.}
+p^{(n-1)}\mathrm{d}x^{(n-1)}
\]
in dem die Anzahl der Variablen $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}.\,.\,.$ nun gerade ist, in
\[
\lambda(q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{usw.}
+q^{(n-3)}\mathrm{d}y^{(n-3)})=\lambda\Omega^{\prime}
\]
\Needspace{13\baselineskip}
Hier sind also $q,q^{\prime},q^{\prime\prime}$ usw. Funktionen von $y,y^{\prime},y^{\prime\prime}$ usw.; diese wiederum sind, ebenso wie $\lambda$, Funktionen von $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}.\,.\,.\,.$. Von diesen Größen muss jedoch die erste, $x$, als konstant behandelt werden, um aus der Entwicklung von $\lambda\Omega^{\prime}$ den Ausdruck
\[
p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\mathrm{usw.}
\]
zu erhalten. Das zusätzliche Glied, das entsteht, wenn bei jener Entwicklung auch $x$ als variabel betrachtet wird, ist
\[
=(q\cdot\frac{\mathrm{d}y}{\mathrm{d}x}
+q^{\prime}\cdot\frac{\mathrm{d}y^{\prime}}{\mathrm{d}x}
+q^{\prime\prime}\cdot\frac{\mathrm{d}y^{\prime\prime}}{\mathrm{d}x}+\mathrm{usw.})\lambda\mathrm{d}x
\]
Um die obige Form zu erhalten, braucht man daher nur
\[
p^{*}=p-\lambda(q\cdot\frac{\mathrm{d}y}{\mathrm{d}x}
+q^{\prime}\cdot\frac{\mathrm{d}y^{\prime}}{\mathrm{d}x}
+q^{\prime\prime}\cdot\frac{\mathrm{d}y^{\prime\prime}}{\mathrm{d}x}+\mathrm{usw.})
\]
zu setzen. Diese Transformation von $\Omega$ in $p^{*}\mathrm{d}x+\lambda\Omega^{\prime}$, die auf ungerade Werte von $n$ beschränkt ist, wollen wir mit II bezeichnen. Offenbar kann dieselbe Reduktion erneut auf $\Omega^{\prime}$ angewandt und
\[
\begin{aligned}
&\Omega^{\prime}=q^{*}\mathrm{d}y+\lambda^{\prime}(r\mathrm{d}z+r^{\prime}\mathrm{d}z^{\prime}+r^{\prime\prime}\mathrm{d}z^{\prime\prime}+\mathrm{usw.}\\&\qquad+r^{(n-5)}\mathrm{d}z^{(n-5)})\\
&=q^{*}\mathrm{d}y+\lambda^{\prime}\Omega^{\prime\prime}
\end{aligned}
\]
\SourceLeaf{243}
gesetzt werden, dann wiederum $\Omega^{\prime\prime}=r^{*}\mathrm{d}z+\lambda^{\prime\prime}\Omega^{\prime\prime\prime}$, bis man schließlich zu einem Ausdruck gelangt, der nur eine Variable enthält. Damit ist also $\Omega$ auf die Form
\[
p^{*}\mathrm{d}x+\lambda q^{*}\mathrm{d}y+\lambda\lambda^{\prime}r^{*}\mathrm{d}z+\mathrm{usw.}
\]
oder auf die Form
\[
P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z+\mathrm{usw.}
\]
gebracht. Hier gilt für die Anzahl der Variablen $x,y,z$ usw. $=\frac12(n+1)$, und sämtliche $n$ Größen $y,z$ usw., $P,Q,R$ usw. sind Funktionen von $x,x^{\prime},x^{\prime\prime}$ usw. Dieses Reduktionsverfahren sei mit III bezeichnet.

\Needspace{19\baselineskip}
Wendet man dieses Verfahren III im Fall einer ursprünglich gegebenen geraden Anzahl von Variablen auf den durch Reduktion I erhaltenen Ausdruck
\[
q\mathrm{d}y+q^{\prime}\mathrm{d}y^{\prime}+q^{\prime\prime}\mathrm{d}y^{\prime\prime}+\mathrm{usw.}
\]
an, so gelangt dadurch
\[
\begin{aligned}&\Omega=p\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+\mathrm{usw.}
+p^{(n-1)}\mathrm{d}x^{(n-1)}\\&\qquad\text{in die Form}\end{aligned}
\]
\[
Q\mathrm{d}y+R\mathrm{d}z+\mathrm{usw.}
\]
sodass die Anzahl der Variablen $y,z$ usw. $=\frac12 n$ gilt und alle $n$ Größen $Q,R$ usw., $y,z$ usw. Funktionen von $x,x^{\prime},x^{\prime\prime}$ usw. werden. Diese Reduktion sei mit IV bezeichnet.

Diese allgemeine Transformierbarkeit der Differentialausdrücke nach III und IV ist ein ebenso neuer wie bemerkenswerter Lehrsatz. Er wird in der Abhandlung von Herrn \textsc{Pfaff} zwar nicht ausdrücklich ausgesprochen, lässt sich aber leicht aus den dortigen Untersuchungen folgern.

Daraus lassen sich nun die Lösungen der am Anfang dieser Anzeige genannten Aufgaben leicht ableiten.

\Needspace{17\baselineskip}
\medskip
1) Um die Differentialgleichung
\[
0=p\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+\mathrm{usw.}
\]
oder
\[
0=\Omega
\]
\SourceLeaf{244}
zu integrieren, in der $p,p^{\prime},p^{\prime\prime}$ usw. gegebene Funktionen der $n$ Variablen $x,x^{\prime},x^{\prime\prime}$ usw. sind, setzt man bei geradem $n$ nach IV
\[
\Omega=Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\mathrm{usw.}
\]
wobei $Q,y.R,z,S,u$ usw. zusammen $n$ gegebene Funktionen von $x,x^{\prime},x^{\prime\prime}$ sind. Die Differentialgleichung
\[
0=Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\mathrm{usw.}
\]
ist also der vorgegebenen gleichwertig, und ihre allgemeinste Integration ist im folgenden System von $\frac12 n$ Gleichungen enthalten:
\[
\begin{aligned}&0=\varphi(y,z,u\ \mathrm{usw.}),\\&
\frac1Q\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}y}
\\&=\frac1R\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}z}
\\&=\frac1S\cdot\frac{\mathrm{d}\varphi(y,z,u.\,.\,.)}{\mathrm{d}u}=\mathrm{usw.}\end{aligned}
\]
Dabei bezeichnet $\varphi$ eine beliebige Funktion, und die Ableitungen sind selbstverständlich \textit{partielle}. Soweit durch die Gleichung
$0=\varphi(y,z,u\ \mathrm{usw.})$
die Größe $y$ durch die übrigen bestimmt werden kann, lässt sich die Lösung auch durch folgende Gleichungen darstellen:
\[
\begin{gathered}
y=\psi(z,u.\,.\,.\,.)\\
\frac{\mathrm{d}\psi(z,u.\,.\,.\,.)}{\mathrm{d}z}=-\frac RQ\\
\frac{\mathrm{d}\psi(z,u.\,.\,.\,.)}{\mathrm{d}u}=-\frac SQ\\
\text{u.\,s.\,f.}
\end{gathered}
\]
Genau genommen wäre diese Lösung jedoch weniger allgemein, da die beliebige Funktion $\varphi(y,z,u.\,.\,.\,.)$ auch solche umfasst, in denen $y$ nicht vorkommt.

\Needspace{17\baselineskip}
\medskip
2) Zur Integration derselben Differentialgleichung bei ungeradem $n$ setzt man $\Omega$ nach III in folgende Form:
\[
\Omega=P\mathrm{d}x+Q\mathrm{d}y+R\mathrm{d}z+\mathrm{usw.}
\]
Hier sind $P,Q,y,R,z$ usw. zusammen $n$ gegebene Funktionen von $x,x^{\prime},x^{\prime\prime}$ usw. Die allgemeinste Integration der Differentialgleichung $\Omega=0$ beruht dann auf folgendem System von $\frac12(n+1)$ Gleichungen:
\[
\begin{aligned}&0=\varphi(x,y,z.\,.\,.),\\&
\frac1P\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}x}
=\frac1Q\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}y}
\\&=\frac1R\cdot\frac{\mathrm{d}\varphi(x,y,z.\,.\,.)}{\mathrm{d}z}=\mathrm{usw.}\end{aligned}
\]
\par\SourceLeaf{245}
3) Die allgemeine Integration einer gegebenen partiellen Differentialgleichung erster Ordnung, also einer endlichen Gleichung zwischen den partiellen Ableitungen
\[
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime}}=p^{\prime},\qquad
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime\prime}}=p^{\prime\prime},\qquad
\frac{\mathrm{d}x}{\mathrm{d}x^{\prime\prime\prime}}=p^{\prime\prime\prime},\quad\text{u.\,s.\,f.}
\]
und $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ usw. (wobei $x$ eine noch zu bestimmende Funktion der $m$ Variablen $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ usw. bezeichnet), ist nichts anderes als die allgemeine Integration der gewöhnlichen Differentialgleichung
\[
0=-\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\text{usw.}
\]
Da aufgrund jener endlichen Gleichung eine der Größen $p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ usw., etwa $p^{\prime}$, als Funktion der übrigen Größen $p^{\prime\prime},p^{\prime\prime\prime}$ usw. und von $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ usw. dargestellt werden kann, ist die eben angegebene Differentialgleichung als eine zwischen den $2m$ Variablen $x,x^{\prime},x^{\prime\prime}$ usw., $p^{\prime\prime},p^{\prime\prime\prime}$ usw. zu betrachten, in der die Differentiale $\mathrm{d}p^{\prime\prime},\mathrm{d}p^{\prime\prime\prime}$ usw. den Koeffizienten $0$ haben. Um die Integration auszuführen, bringt man daher den Differentialausdruck
\[
-\mathrm{d}x+p^{\prime}\mathrm{d}x^{\prime}+p^{\prime\prime}\mathrm{d}x^{\prime\prime}+p^{\prime\prime\prime}\mathrm{d}x^{\prime\prime\prime}+\text{usw.}
\]
auf die Form
\[
Q\mathrm{d}y+R\mathrm{d}z+S\mathrm{d}u+\text{usw.}
\]
wobei die $2m$ Größen $Q,y,R,z,S.\ u$ usw. bekannte Funktionen von $x,x^{\prime},x^{\prime\prime}\, .\, .\, .\, .\, p^{\prime\prime},p^{\prime\prime\prime}\, .\, .\, .\, .$ sind. Die Integration ist dann in demselben Gleichungssystem wie oben (1) enthalten. Denkt man sich daraus $p^{\prime\prime},p^{\prime\prime\prime}$ usw. eliminiert, so bleibt eine endliche Gleichung zwischen $x,x^{\prime},x^{\prime\prime}.x^{\prime\prime\prime}$ usw. zurück. Die \emph{wirkliche} Elimination kann freilich nur ausgeführt werden, soweit für $\varphi$ \emph{bestimmte} Funktionen angenommen werden. Dieser Umstand beruht jedoch auf der Natur des Problems und nicht auf der Unvollkommenheit der Analyse, die, solange sie beim Allgemeinen bleibt, die Lösung nur in jener Form geben kann.

Im Übrigen sieht man unmittelbar, dass wir auf ähnliche Weise auch \emph{mehrere} gleichzeitig bestehende partielle Differentialgleichungen integrieren können.

Uns bleibt jetzt nur noch, eine allgemeine Methode\SourceLeaf{246}%
 für die oben mit (I) bezeichnete Transformation anzugeben. Welche Funktionen von $x,x^{\prime},x^{\prime\prime}$ usw. auch für $y,y^{\prime},y^{\prime\prime}$ usw. angenommen werden, so ist klar, dass sich, wenigstens allgemein gesprochen, durch Elimination die Größen $x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ usw. als Funktionen von $x,y,y^{\prime},y^{\prime\prime}$ usw. darstellen lassen, deren Differentiation $n-1$ Gleichungen ergibt:
\[
\begin{aligned}
\mathrm{d}x^{\prime}&=\xi^{\prime}\mathrm{d}x+\alpha^{\prime}\mathrm{d}y+\varbeta^{\prime}\mathrm{d}y^{\prime}+\gamma^{\prime}\mathrm{d}y^{\prime\prime}+\text{usw.}\\
\mathrm{d}x^{\prime\prime}&=\xi^{\prime\prime}\mathrm{d}x+\alpha^{\prime\prime}\mathrm{d}y+\varbeta^{\prime\prime}\mathrm{d}y^{\prime}+\gamma^{\prime\prime}\mathrm{d}y^{\prime\prime}+\text{usw.}\\
\mathrm{d}x^{\prime\prime\prime}&=\xi^{\prime\prime\prime}\mathrm{d}x+\alpha^{\prime\prime\prime}\mathrm{d}y+\varbeta^{\prime\prime\prime}\mathrm{d}y^{\prime}+\gamma^{\prime\prime\prime}\mathrm{d}y^{\prime\prime}+\text{usw.}\quad\text{u.\,s.\,w.}
\end{aligned}
\]
Hier sind also die Koeffizienten $\xi^{\prime},\xi^{\prime\prime},\xi^{\prime\prime\prime}$ usw., $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ usw. Funktionen von $x,y,y^{\prime},y^{\prime\prime}$ usw. In dieser Hinsicht werden wir ihre partiellen Ableitungen nach $x$ durch Einschließen in Klammern kennzeichnen. Offenbar können jene Größen auch als Funktionen von $x,x^{\prime},x^{\prime\prime},x^{\prime\prime\prime}$ usw. betrachtet werden; in dieser Hinsicht wollen wir die partiellen Ableitungen nach $x$ ohne Klammern schreiben, sodass $\left(\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}x}\right)$ sorgfältig von $\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}x}$ unterschieden werden muss. Dasselbe gilt für $\left(\frac{\mathrm{d}p}{\mathrm{d}x}\right)$ und $\frac{\mathrm{d}p}{\mathrm{d}x}$ usw. Damit nun $\Omega$ nach Einsetzen jener Werte von $\mathrm{d}x^{\prime},\mathrm{d}x^{\prime\prime},\mathrm{d}x^{\prime\prime\prime}$ usw. die vorgeschriebene Form erhält, muss offenbar \emph{erstens} $\mathrm{d}x$ wegfallen, also folgende Bedingungsgleichung [1] gelten:
\[
0=p+p^{\prime}\xi^{\prime}+p^{\prime\prime}\xi^{\prime\prime}+p^{\prime\prime\prime}\xi^{\prime\prime\prime}+\text{usw.}
\]
Ferner sollen die Koeffizienten von $\mathrm{d}y,\mathrm{d}y^{\prime},\mathrm{d}y^{\prime\prime}$ usw., nämlich
\[
\begin{aligned}
p^{\prime}\alpha^{\prime}+p^{\prime\prime}\alpha^{\prime\prime}+p^{\prime\prime\prime}\alpha^{\prime\prime\prime}+\text{usw.}&=A\\
p^{\prime}\beta^{\prime}+p^{\prime\prime}\beta^{\prime\prime}+p^{\prime\prime\prime}\beta^{\prime\prime\prime}+\text{usw.}&=B\\
p^{\prime}\gamma^{\prime}+p^{\prime\prime}\gamma^{\prime\prime}+p^{\prime\prime\prime}\gamma^{\prime\prime\prime}+\text{usw.}&=C,\quad\text{u.\,s.\,w.}
\end{aligned}
\]
die Form $\lambda q,\lambda q^{\prime},\lambda q^{\prime\prime}$ usw. erhalten, sodass $q,q^{\prime},q^{\prime\prime}$ usw. nur Funktionen von $y,y^{\prime},y^{\prime\prime}$ usw. werden. Damit dies geschieht, müssen wir \emph{zweitens} fordern [2]:
\[
\frac{1}{A}\cdot\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)
=\frac{1}{B}\cdot\left(\frac{\mathrm{d}B}{\mathrm{d}x}\right)
=\frac{1}{C}\cdot\left(\frac{\mathrm{d}C}{\mathrm{d}x}\right)\text{usw.}
=\frac{1}{\lambda}\cdot\left(\frac{\mathrm{d}\lambda}{\mathrm{d}x}\right)
\]
Nun ist aber
\[
\begin{aligned}
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)={}&
p^{\prime}\left(\frac{\mathrm{d}\alpha^{\prime}}{\mathrm{d}x}\right)
+p^{\prime\prime}\left(\frac{\mathrm{d}\alpha^{\prime\prime}}{\mathrm{d}x}\right)
+p^{\prime\prime\prime}\left(\frac{\mathrm{d}\alpha^{\prime\prime\prime}}{\mathrm{d}x}\right)+\text{usw.}\\
&+\alpha^{\prime}\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime}\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime\prime}\left(\frac{\mathrm{d}p^{\prime\prime\prime}}{\mathrm{d}x}\right)+\text{usw.}
\end{aligned}
\]
\SourceLeaf{247}
Setzt man hier
\[
\left(\frac{\mathrm{d}\alpha^{\prime}}{\mathrm{d}x}\right)=\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}y},\qquad
\left(\frac{\mathrm{d}\alpha^{\prime\prime}}{\mathrm{d}x}\right)=\frac{\mathrm{d}\xi^{\prime\prime}}{\mathrm{d}y}.\quad\text{usw.}
\]
ein und subtrahiert
\[
\begin{aligned}
0={}&\frac{\mathrm{d}p}{\mathrm{d}y}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}y}+\text{usw.}\\
&+p^{\prime}\cdot\frac{\mathrm{d}\xi^{\prime}}{\mathrm{d}y}
+p^{\prime\prime}\cdot\frac{\mathrm{d}\xi^{\prime\prime}}{\mathrm{d}y}+\text{usw.}
\end{aligned}
\]
also die Gleichung, die durch Differentiation von [1] nach $y$ entsteht, so ergibt sich
\[
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)=
\left\{\begin{aligned}
&\phantom{-\frac{\mathrm{d}p}{\mathrm{d}y}}+\alpha^{\prime}\cdot\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)
+\alpha^{\prime\prime}\cdot\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)+\text{usw.}\\
&-\frac{\mathrm{d}p}{\mathrm{d}y}-\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}
-\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}y}-\text{usw.}
\end{aligned}\right.
\]
\Needspace{22\baselineskip}
Da man ferner
\[
\begin{aligned}
\left(\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}\right)&=\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime}}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime}}+\text{usw.}\\
\left(\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}\right)&=\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x}
+\xi^{\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x^{\prime}}
+\xi^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime\prime}}{\mathrm{d}x^{\prime\prime}}+\text{usw.},\quad\text{u.\,s.\,w.}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\mathrm{d}p}{\mathrm{d}y}&=\alpha^{\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime}}
+\alpha^{\prime\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime\prime}}
+\alpha^{\prime\prime\prime}\cdot\frac{\mathrm{d}p}{\mathrm{d}x^{\prime\prime\prime}}+\text{usw.}\\
\frac{\mathrm{d}p^{\prime}}{\mathrm{d}y}&=\alpha^{\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime}}
+\alpha^{\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime}}
+\alpha^{\prime\prime\prime}\cdot\frac{\mathrm{d}p^{\prime}}{\mathrm{d}x^{\prime\prime\prime}}+\text{usw.},\quad\text{u.\,s.\,w.}
\end{aligned}
\]
hat, erhält man nach diesen Substitutionen
\[
\left(\frac{\mathrm{d}A}{\mathrm{d}x}\right)=k^{\prime}\alpha^{\prime}+k^{\prime\prime}\alpha^{\prime\prime}+k^{\prime\prime\prime}\alpha^{\prime\prime\prime}+\text{usw.}
\]
wobei
\[
\begin{array}{r@{}l@{}l@{}l@{}l@{}l}
k^{\prime}={}&(1,0)&\quad *\quad&+(1,2)\xi^{\prime\prime}&+(1,3)\xi^{\prime\prime\prime}&+\text{usw.}\\
k^{\prime\prime}={}&(2,0)&+(2,1)\xi^{\prime}&\quad *\quad&+(2,3)\xi^{\prime\prime\prime}&+\text{usw.}\\
k^{\prime\prime\prime}={}&(3,0)&+(3,1)\xi^{\prime}&+(3.2)\xi^{\prime\prime}-&\quad *\quad&+\text{usw.}
\end{array}
\]
\Needspace{9\baselineskip}
usw. gilt, wenn man der Kürze halber allgemein
\[
\frac{\mathrm{d}p^{(\mu)}}{\mathrm{d}x^{(\nu)}}
-\frac{\mathrm{d}p^{(\nu)}}{\mathrm{d}x^{(\mu)}}
\]
mit $(\mu,\nu)$ bezeichnet, sodass allgemein $(\mu,\mu)=0$ und $(\nu,\mu)=-(\mu.\nu)$ gelten.
Ferner sieht man leicht, dass auch
\[
\begin{aligned}
\left(\frac{\mathrm{d}B}{\mathrm{d}x}\right)&=k^{\prime}\beta^{\prime}+k^{\prime\prime}\beta^{\prime\prime}+k^{\prime\prime\prime}\beta^{\prime\prime\prime}+\text{usw.}\\
\left(\frac{\mathrm{d}C}{\mathrm{d}x}\right)&=k^{\prime}\gamma^{\prime}+k^{\prime\prime}\gamma^{\prime\prime}+k^{\prime\prime\prime}\gamma^{\prime\prime\prime}+\text{usw.}
\end{aligned}
\]
\SourceLeaf{248}
usw. gilt und daher die Gleichungen [2] erfüllt sind, wenn \(k^{\prime},\,k^{\prime\prime},\,k^{\prime\prime\prime}\) usw. den Größen \(p^{\prime}.\,p^{\prime\prime},\,p^{\prime\prime\prime}\) usw. jeweils proportional werden. Setzt man außerdem noch
\[
k=\quad *\quad +(0,1)\xi^{\prime}+(0,2)\xi^{\prime\prime}+(0,3)\xi^{\prime\prime\prime}+\text{usw.}
\]
so hat man die identische Gleichung
\[
0=k+k^{\prime}\xi^{\prime}+k^{\prime\prime}\xi^{\prime\prime}+k^{\prime\prime\prime}\xi^{\prime\prime\prime}+\text{usw.}
\]
Aus ihr und [1] folgt leicht, dass auch \(k\) der Größe \(p\) proportional sein muss; diese letzte Proportionalität kann an die Stelle der Gleichung [1] treten. Mithilfe der \(n-1\) Gleichungen
\[
\frac{k}{p}=\frac{k^{\prime}}{p^{\prime}}=\frac{k^{\prime\prime}}{p^{\prime\prime}}=\frac{k^{\prime\prime\prime}}{p^{\prime\prime\prime}}=\text{u.\ s.\ w.}
\]
können nun die bisher unbekannten Funktionen \(\xi^{\prime},\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) usw., deren Anzahl ebenfalls \(n-1\) ist, bestimmt werden. Eine nähere Betrachtung zeigt jedoch, dass diese Bestimmung nur für gerade Werte von \(n\) ausführbar ist. Bei ungeradem \(n\) fällt stets, sobald alle Größen \(\xi^{\prime}.\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) usw. bis auf eine eliminiert sind, auch diese von selbst weg, und es bleibt nur eine \emph{Bedingungsgleichung} zwischen \(p,\,p^{\prime},\,p^{\prime\prime}\) usw. übrig. Darin liegt der Grund, weshalb die Transformation (I) auf gerade Werte von \(n\) beschränkt werden muss.

Die Bedingungen der Transformation I sind also jetzt darauf zurückgeführt, dass die partiellen Ableitungen \(\bigl(\frac{\mathrm{d}x^{\prime}}{\mathrm{d}x}\bigr),\ \bigl(\frac{\mathrm{d}x^{\prime\prime}}{\mathrm{d}x}\bigr),\ \bigl(\frac{\mathrm{d}x^{\prime\prime\prime}}{\mathrm{d}x}\bigr)\) usw., soweit \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) usw. als Funktionen von \(x,\,y,\,y^{\prime},\,y^{\prime\prime}\) usw. betrachtet werden, die jetzt als bekannte Funktionen von \(x,\,x^{\prime},\,x^{\prime\prime}\) usw. dargestellten Werte \(\xi^{\prime},\xi^{\prime\prime},\xi^{\prime\prime\prime}\) usw. annehmen. Dies lässt sich auch so ausdrücken: Soweit \(y,\,y^{\prime},\,y^{\prime\prime}\) usw. als konstant und damit \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) usw. nur als Funktionen der Variablen \(x\) betrachtet werden, müssen die folgenden \(n-1\) Differentialgleichungen erfüllt sein:
\[
\mathrm{d}x^{\prime}=\xi^{\prime}\mathrm{d}x,\qquad
\mathrm{d}x^{\prime\prime}=\xi^{\prime\prime}\mathrm{d}x,\qquad
\mathrm{d}x^{\prime\prime\prime}=\xi^{\prime\prime\prime}\mathrm{d}x,\quad\text{u.\ s.\ w.}
\]
oder, wenn man die ursprünglichen Gleichungen vorzieht, aus deren Kombination diese eigentlich entstanden sind, die folgenden:
\SourceLeaf{249}
\[
\begin{aligned}
&\quad *\qquad +\frac{(0,1)}{p}\mathbin{.}\mathrm{d}x^{\prime}
 +\frac{(0,2)}{p}\mathbin{.}\mathrm{d}x^{\prime\prime}
 +\frac{(0,3)}{p}\mathbin{.}\mathrm{d}x^{\prime\prime\prime}+\text{usw.}\\
&=\frac{(1,0)}{p^{\prime}}\mathbin{.}\mathrm{d}x\qquad *\quad
 +\frac{(1,2)}{p^{\prime}}\mathbin{.}\mathrm{d}x^{\prime\prime}
 +\frac{(1,3)}{p^{\prime}}\,\mathrm{d}x^{\prime\prime\prime}+\text{usw.}\\
&=\frac{(2,0)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x
 +\frac{(2,1)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x^{\prime}\qquad *\quad
 +\frac{(2,3)}{p^{\prime\prime}}\mathbin{.}\mathrm{d}x^{\prime\prime\prime}+\text{usw.}\\
&=\text{u.\ s.\ w.}
\end{aligned}
\]
Die Integration dieser Gleichungen gehört jedoch in das Gebiet der gewöhnlichen Integralrechnung und wird hier vorausgesetzt. Sie enthält, allgemein gesprochen, \(n-1\) voneinander unabhängige Konstanten \(H,\,H^{\prime},\,H^{\prime\prime},\,H^{\prime\prime\prime}\) usw., die als gegebene Funktionen von \(x^{\prime},\,x^{\prime\prime},\,x^{\prime\prime\prime}\) usw. erscheinen, sodass man \(n-1\) endliche Gleichungen erhält:
\[
H=X,\qquad H^{\prime}=X^{\prime},\qquad H^{\prime\prime}=X^{\prime\prime},\quad\text{u.\ s.\ w.}
\]
Dabei bezeichnen \(X,\,X^{\prime},\,X^{\prime\prime}\) usw. diese Funktionen. Aus dieser Analyse folgt also, dass die vorgeschriebenen Bedingungen erfüllt sind, wenn man eben diese Funktionen für \(y,\,y^{\prime},\,y^{\prime\prime}\) usw. wählt oder
\[
y=X,\qquad y^{\prime}=X^{\prime},\qquad y^{\prime\prime}=X^{\prime\prime},\quad\text{u.\ s.\ w.}
\]
setzt.

\Needspace{32\baselineskip}
Eine Bemerkung wollen wir hier noch hinzufügen. Wir haben mit Bedacht angegeben, dass die Integration \emph{allgemein gesprochen} \(n-1\) voneinander unabhängige Konstanten liefert. In besonderen Fällen gilt dies nicht mehr, nämlich dann, wenn die Koeffizienten \(p,\,p^{\prime},\,p^{\prime\prime}\) usw. so beschaffen sind, dass die obigen \(n-1\) Differentialgleichungen nicht voneinander unabhängig sind, sondern eine schon aus einer Kombination der übrigen abgeleitet werden kann. Hier ist auch die Bestimmung von \(\xi^{\prime},\,\xi^{\prime\prime},\,\xi^{\prime\prime\prime}\) usw. durch Elimination nicht mehr ausführbar. Dieser Fall müsste eigentlich als Ausnahme gesondert behandelt werden. Wir begnügen uns hier jedoch umso eher mit einer \emph{kurzen Andeutung}, wie man dabei vorgehen kann, da der Verfasser ihn nicht berührt hat. Um das Vorige anwenden zu können, braucht man nur diejenige der obigen Differentialgleichungen, die bereits in den anderen enthalten ist, durch irgendeine andere beliebige lineare Gleichung zwischen \(\mathrm{d}x,\,\mathrm{d}x^{\prime},\,\mathrm{d}x^{\prime\prime}\) usw. zu ersetzen, die in diesen noch nicht enthalten ist. Am bequemsten ist es stets, eines dieser Differentiale \(=0\) zu setzen oder eine der Variablen \(x,\,x^{\prime},\,x^{\prime\prime}\) usw.\SourceLeaf{250}
 als konstant zu behandeln, zum Beispiel \(x\), sofern nicht zufällig \(\mathrm{d}x=0\) schon aus den vorhandenen Gleichungen folgt. In diesem Fall ist eine der Integralgleichungen
\[
H=x
\]
und wenn man \(y=x\) setzt, lässt sich zeigen, dass sich im transformierten Ausdruck für \(\Omega\) stets von selbst \(q=0\) ergibt.

\begin{center}\rule{0.25\linewidth}{0.3pt}\end{center}

\clearpage
\fancyhead[L]{\small LOGARITHMENTAFELN.}\pdfbookmark[0]{Bemerkungen über Logarithmentafeln}{de-logarithmentafeln}\hypertarget{de-logarithmentafeln}{}\zlabel{de-logarithmentafeln}
\begin{center}
BEMERKUNGEN ÜBER LOGARITHMENTAFELN.
\end{center}

\begin{center}
\rule{0.65\linewidth}{0.3pt}\\
Monatliche Correspondenz, herausgegeben von Freiherrn von \textsc{Zach}. 1802 Nov.\\
\rule{0.65\linewidth}{0.3pt}
\end{center}

\begin{center}2.\end{center}

Zu dem auf S. 497 des vorigen Heftes veröffentlichten Verzeichnis aller Druckfehler der Stereotypausgabe von \textsc{Callet}s Logarithmentafeln hat Dr. \textsc{Gauss} freundlicherweise noch folgende Errata mitgeteilt:

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}\begin{tabular}{@{}p{0.30\linewidth}lll@{}}
\textit{Log. Sin. de Seconde en Seconde}
& \(4^{0}\;15^{\prime}\;5^{\prime\prime}\quad\sin 8.8690096\) & lies & \(8.8700096\) \\
& \(4\quad15\quad6\quad\sin 8.8690379\) & --- & \(8.8700379\) \\
\textit{Log. Sin. de} \(10\) \textit{en} \(10\) \textit{Secondes}
& \(\mathrm{Arc}\,21^{0}\;27^{\prime}\;20^{\prime\prime}\) & lies & \(21^{0}\;27^{\prime}\;30^{\prime\prime}\).
\end{tabular}
\end{center}

Für \(33^{0}\) unten statt 59 Deg. lies 56 Deg. (nur in einigen Abzügen).

\Needspace{9\baselineskip}\pdfbookmark[1]{Göttingische gelehrte Anzeigen. 1811 Mai 25.}{de-prasse-1811}
\begin{center}
\rule{0.60\linewidth}{0.3pt}\\
Göttingische gelehrte Anzeigen. 1811 Mai 25.\\
\rule{0.60\linewidth}{0.3pt}
\end{center}

\textit{Logarithmische Tafeln für die Zahlen, Sinus und Tangenten, neu geordnet
von \textup{\textsc{Moritz von Prasse}}, ordentlichem Professor der Mathematik zu Leipzig.} 80 Seiten in Oktav. Leipzig. In Kommission bei P. J. Besson.

Diese Tafeln enthalten dasselbe wie die beliebten kleinen Tafeln von \textsc{Lalande}: die Logarithmen aller Zahlen bis 10000 und die Logarith\SourceLeaf{251}%
men der Sinus und Tangenten für jede einzelne Minute des Quadranten, alles auf fünf Dezimalstellen. Herr von \textsc{Prasse} hat dies jedoch bei einem nicht viel größeren Format auf ein Drittel der Seitenzahl reduziert. Dazu hat er die bei größeren Tafeln übliche Anordnung übernommen, jeweils zehn Logarithmen in eine Zeile zu setzen und die ersten Ziffern nur einmal anzugeben; dabei mussten allerdings sämtliche Differenzen wegfallen. So scheint an Bequemlichkeit wieder verloren zu gehen, was an Kürze gewonnen wird. Da sich dies jedoch nur nach tatsächlichem Gebrauch beurteilen lässt, hat der Rezensent, der an \textsc{Lalande}s kleine Tafeln gewöhnt war, diese eine Zeit lang beiseitegelegt und versucht, die vorliegenden zu benutzen. Er hat festgestellt, dass bei den Logarithmen der Zahlen, die hier 31, bei \textsc{Lalande} 111 Seiten einnehmen, der Vorteil, viel weniger blättern zu müssen, jene kleinen Unbequemlichkeiten deutlich überwiegt; daher benutzt er diese neuen Tafeln gern. Anders war seine Erfahrung bei den trigonometrischen Tafeln, die hier 40, bei \textsc{Lalande} 90 Seiten einnehmen. Dies liegt besonders daran, dass bei Herrn von \textsc{Prasse} die Bögen von 0 bis 90 Grad fortlaufen und dadurch die Sinus und Tangenten von den Kosinus und Kotangenten getrennt sind. Das ist umso lästiger, als man sehr häufig etwa den Sinus und Kosinus eines Bogens zugleich braucht oder, ohne den Bogen selbst zu benötigen, aus dem Sinus oder der Tangente den Kosinus bestimmen will. Hier würde er daher stets \textsc{Lalande}s Tafeln vorziehen. Er hätte gewünscht, dass Herr von \textsc{Prasse} stattdessen jede Seite in der Mitte noch einmal durch eine waagerechte Linie geteilt hätte. Damit wäre jene unangenehme Trennung vermieden worden, während die Unterbringung auf dem kleinen Raum dennoch möglich geblieben wäre.

Außerdem unterscheiden sich diese Tafeln dadurch, dass die letzte Ziffer jedes Logarithmus, wenn sie erhöht worden ist, in einer anderen Schrift gesetzt wird. Herr von P. glaubt, damit eine größere Rechengenauigkeit fördern zu können. Da man jedoch in der Praxis meist mit Logarithmen rechnen muss, die zu interpolieren sind, lässt sich jener Umstand nur umständlich berücksichtigen. Wenn man meint, dass Logarithmen, die nur bis auf eine halbe Einheit der fünften Dezimalstelle zuverlässig sind, keine hinreichend genauen Ergebnisse liefern können, tut man besser daran, größere Tafeln mit sechs oder sieben Dezimalstellen zu verwenden. Der Rezensent kann diese Anordnung daher nicht für sehr nützlich halten, obwohl sie, allgemein gesprochen, die Genauigkeit der \SourceLeaf{252}
Rechnung durchaus \emph{verdoppeln} kann, zumal die kursiven Ziffern neben den anderen dem Auge unangenehm und stellenweise nicht scharf genug sind. Sonst ist der Druck sauber; nur werden diejenigen, die solche Tafeln viel benutzen, stärkeres Papier wünschen.

\par\Needspace{30\baselineskip}\pdfbookmark[1]{Prasse. 1814 Dezember 19.}{de-prasse1814}
\begin{center}
\rule{0.63\linewidth}{0.3pt}\\
Göttingische gelehrte Anzeigen. 1814 Dezember 19.\\
\rule{0.63\linewidth}{0.3pt}
\end{center}

\emph{Tables logarithmiques pour les nombres, les sinus et les tangentes, disposées
dans un nouvel ordre par M. \textup{\textsc{de Prasse}}, professeur des mathématiques à Berlin} (zu
Leipzig) \emph{corrigées et précédées d’une introduction traduite de l’allemand et accompagnée de notes et d’un avertissement par} M. \textsc{Halma} 1814. Paris. 80 Seiten. Preis
Ein Franc.

Ein neuer Druck der handlichen Tafeln von \textsc{Prasse}, die wir in diesen Blättern [1811 Mai 25] angezeigt haben. Durch einen um drei Jahre längeren Gebrauch haben wir unser damaliges Urteil über die Anordnung der Tafeln, die der französische Herausgeber unverändert beibehalten hat, in jeder Hinsicht bestätigt gefunden. Was die Schönheit von Druck und Papier betrifft, scheint uns die französische Ausgabe der deutschen eher nachzustehen; mehrere Druckfehler der letzteren sind hier jedoch berichtigt. Auch wenn man bei einem Werk dieser Art, das der verstorbene von \textsc{Prasse} gewiss nicht des Gewinns wegen, sondern im Dienst der Wissenschaft auf eigene Kosten unternommen hat, nicht weiter untersuchen will, inwieweit Herr \textsc{Halma} zu einem neuen Druck berechtigt war, kann man sich doch nur wundern, dass er aus Sorge, seinerseits wieder nachgedruckt zu werden, die einzelnen Exemplare mit seinem Namenszug versehen hat und den Nachdruckern mit gerichtlichen Schritten droht.
\SourceLeaf{253}

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Tafel zur bequemeren Berechnung. 1812.}{de-gauss1812log}
\begin{center}
\rule{0.66\linewidth}{0.3pt}\\
Monatliche Correspondenz, herausgegeben von Freiherrn von \textsc{Zach}. 1812. Nov.\\
\rule{0.66\linewidth}{0.3pt}
\end{center}

\emph{Tafel zur bequemeren Berechnung des Logarithmus der Summe oder Differenz zweier Größen, die selbst nur durch ihre Logarithmen gegeben sind. Von Herrn Professor} \textsc{Gauss}.

Je weiter die Rechenaufgaben der Astronomen beständig zunehmen, desto wichtiger wird für sie jede Erleichterung, auch wenn sie für sich genommen nur klein ist. Die \emph{Monatliche Correspondenz} hat sich darin schon vielfach verdient gemacht, indem sie verschiedene Tafeln aufgenommen hat, deren geringer Umfang eine gesonderte Veröffentlichung nicht erlaubte. Ich veröffentliche darin daher gern eine kleine Tafel, die zwar nicht eigentlich astronomisch ist, aber doch besonders den rechnenden Astronomen willkommen sein wird. Sie könnte künftig sehr zweckmäßig mit einem neuen Druck der kleinen Tafeln von \textsc{La
Lande} verbunden werden. Die Aufgabe, die sie erleichtern soll, tritt bei astronomischen Rechnungen ständig auf; sonst erfordert sie ein dreimaliges oder, wenn man eine einfache Umformung anwendet, doch notwendigerweise ein zweimaliges Nachschlagen in den Logarithmentafeln. Hier wird dies auf ein einziges Nachschlagen reduziert. Die Idee dazu hat meines Wissens \textsc{Leonelli} zuerst angegeben; er wollte eine solche Tafel jedoch für Rechnungen mit 14 Dezimalstellen aufstellen, und gerade dies kann ich nicht für zweckmäßig halten. In diesem Umfang würde sie einen großen Folioband füllen, ihre Berechnung würde ungeheuer viel Arbeit und Zeit erfordern, und sie wäre fast nie und immer nur von geringem Nutzen. Denn so genaue Rechnungen kommen so selten vor---in der eigentlichen praktischen Astronomie nie---, dass die verhältnismäßig doch nur kleine Erleichterung weder die Aufstellung noch auch nur den Kauf einer solchen Tafel lohnen würde. Ich habe diese Tafel schon vor vielen Jahren für meinen eigenen Gebrauch bei Rechnungen mit 5 Dezimalstellen aufgestellt, die in der Praxis am häufigsten sind. Die Erleichterung, die zwar \emph{jedes Mal} klein, bei vielen Tausend Wiederholungen aber sehr beträchtlich ist, hat mir die aufgewandte Mühe bereits reichlich vergolten. Es wäre zu wünschen, dass jemand die Arbeit auf sich nähme, eine ähnliche Tafel in 10 oder 100 Mal so großem Umfang für Rechnungen mit 7 Dezimalstellen zu \SourceLeaf{254}
erstellen, die den gewöhnlichen Logarithmentafeln als sehr wertvolle Ergänzung beigefügt werden könnte.

Die Anordnung der aus drei Spalten bestehenden Tafel ist sehr einfach. Die erste Spalte \(A\) geht von 0 bis 2 in Schritten von je einem Tausendstel, von dort bis \(3,4\) in Hundertsteln und von \(3,4\) bis \(5,0\) in Zehnteln. Mit \(5,0\) kann die Tafel für 5 Dezimalstellen als abgeschlossen gelten, da die zweite Spalte für diesen und für größere Werte von \(A\) verschwindet und die Zahlen der dritten Spalte denen der ersten gleich werden. Schreibt man eine Zahl der ersten Spalte als \(A=\log m\), so steht in der zweiten Spalte \(B=\log(1+\frac{1}{m})\) und in der dritten Spalte \(C=\log(1+m)\), sodass stets \(C=A+B\) gilt. Man kann die Zahlen der drei Spalten daher auch als das Doppelte der Logarithmen der Tangenten, Kosekanten und Sekanten der Winkel von \(45^{0}\) bis \(90^{0}\) betrachten. Die Anwendung ist folgende:

\begin{center}
I.\quad \emph{Aus den Logarithmen zweier Größen \(a,b\) den Logarithmus ihrer Summe bestimmen.}
\end{center}

Es sei \(\log a\) der größere Logarithmus. Mit \(\log a-\log b\) geht man in die Spalte \(A\) und entnimmt daneben entweder der zweiten Spalte \(B\) oder der dritten Spalte \(C\). Dann gilt
\[
\begin{aligned}
&\log(a+b)=\log a+B\\
\text{oder}\qquad &\log(a+b)=\log b+C.
\end{aligned}
\]

\Needspace{13\baselineskip}\begin{center}
II.\quad \emph{Aus den Logarithmen zweier Größen \(a,b\) den Logarithmus ihrer Differenz bestimmen.}
\end{center}

\emph{Erstens:} Ist die Differenz der Logarithmen \(\log a-\log b\) größer als \(0,30103\), so sucht man sie in \(C\). Damit erhält man
\[
\begin{aligned}
&\log(a-b)=\log a-B\\
\text{oder}\qquad &\log(a-b)=\log b+A
\end{aligned}
\]

\emph{Zweitens:} Ist \(\log a-\log b\) kleiner als \(0,30103\), so sucht man dies in \(B\). Damit erhält man
\[
\begin{aligned}
&\log(a-b)=\log a-C\\
\text{oder}\qquad &\log(a-b)=\log b-A
\end{aligned}
\]
\SourceLeaf{255}
Für jede Aufgabe gibt es daher zwei Lösungswege. Es ist jedoch ratsam, sich an einen bestimmten zu gewöhnen, damit die Benutzung der Tafel leichter zur Gewohnheit wird. Für mich war dabei die jeweils zuerst angegebene Methode am bequemsten.

\Needspace{12\baselineskip}\begin{center}\textit{Beispiele:}\end{center}

I. Um aus $\log a=0{,}36173$ und $\log b=0{,}23045$ den Logarithmus der Summe zu bestimmen, sucht man $0{,}13128$ in $A$. Dabei erhält man
\[
\begin{array}{rcr}
B&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}24033\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}36173\\\hline
\log(a+b)&\cdot\;\cdot&0{,}60206
\end{array}
\qquad
\begin{array}{rcr}
C&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}37161\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}23045\\\hline
&&0{,}60206
\end{array}
\]

II. Aus $\log a=0{,}89042$ und $\log b=0{,}24797$ soll der Logarithmus der Differenz bestimmt werden. Da $\log a-\log b=0{,}64245$ größer als $0{,}30103$ ist, sucht man dies in der Spalte $C$; daneben findet man
\[
\begin{array}{rcr}
B&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}11227\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}89042\\\hline
\log(a-b)&\cdot\;\cdot&0{,}77815
\end{array}
\qquad
\begin{array}{rcr}
A&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}53018\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}24797\\\hline
&&0{,}77815
\end{array}
\]

III. Aus $\log a=0{,}25042$ und $\log b=0{,}19033$ soll der Logarithmus der Differenz bestimmt werden. Hier ergibt $\log a-\log b=0{,}06009$, in $B$ aufgesucht,
\[
\begin{array}{rcr}
C&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}88871\\
\log a&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}25042\\\hline
\log(a-b)&\cdot\;\cdot&9{,}36171
\end{array}
\qquad
\begin{array}{rcr}
A&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}82862\\
\log b&\cdot\;\cdot\;\cdot\;\cdot\;\cdot&0{,}19033\\\hline
&&9{,}36171
\end{array}
\]

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Pasquich. 1817 Oktober 4.}{de-pasquich1817}
\begin{center}
\rule{0.65\linewidth}{0.4pt}\\
Göttingische gelehrte Anzeigen. 1817 Oktober 4.\\
\rule{0.65\linewidth}{0.4pt}
\end{center}

\textit{Abgekürzte Logarithmisch-Trigonometrische Tafeln, mit neuen Zusätzen zur
Abkürzung und Erleichterung trigonometrischer Rechnungen, herausgegeben von }\textsc{Joh.}
\textsc{Pasquich}\textit{, Director der Königl. Ofner Sternwarte.} Leipzig. In der Weidmannschen Buchhandlung 1817. XXXII und 228 Seiten in Oktav. (Auch mit lateinischem Titel.)
\par\SourceLeaf{256}
Kleinere Logarithmentafeln mit fünf Dezimalstellen sind bei allen, die viel mit Zahlen rechnen, besonders bei Astronomen, sehr beliebt. Denn die Fälle, in denen sie ausreichen, sind tatsächlich häufig, ja die häufigeren; ein bequemes Format und ein mäßiger Umfang erleichtern die Arbeit sehr. Die kleinen sauberen Tafeln von \textsc{Lalande} und die von \textsc{Prasse} sind allgemein verbreitet. Bei Letzteren ist die Unterbringung auf engem Raum so weit wie möglich getrieben, zum Teil allerdings auf Kosten der Bequemlichkeit. Wie die Vorrede berichtet, wurde die Herausgabe der vorliegenden Tafeln, die ebenfalls nur fünf Stellen bieten, durch den Wunsch veranlasst, den \textsc{Gauss} 1812 in der Monatlichen Correspondenz geäußert hatte: Die dort erstmals gedruckte Tafel zur bequemen Berechnung der Logarithmen von Summen und Differenzen möge in eine neue Ausgabe von \textsc{Lalande}s Tafeln aufgenommen werden. Der neue Druck dieser Hilfstafel in der vorliegenden Sammlung wird denen willkommen sein, die den ersten Druck nicht zur Verfügung hatten oder denen ihre Benutzung in der M. C. zu umständlich war. Außerdem zeichnet sich diese Sammlung durch eine neue Hilfstafel aus, die Herr \textsc{Pasquich} berechnet und den trigonometrischen Tafeln beigefügt hat; darauf werden wir unten näher eingehen.

Die Logarithmen der Zahlen reichen wie bei \textsc{Lalande} und von \textsc{Prasse} bis 10000 und sind hier wie dort in ihrer natürlichen Reihenfolge gedruckt. Allerdings vermisst man zwei Erleichterungen, die \textsc{Lalande}s Tafeln bieten: Zum einen fehlen die \textit{Differenzen}, zum anderen werden die untersten Logarithmen jeder Spalte oben in der folgenden nicht wiederholt. Bei \textsc{Prasse}s Tafeln fehlen diese Annehmlichkeiten zwar ebenfalls, doch gleicht der geringe Platzbedarf der Tafel dies mehr als aus: Dort bieten 24 Seiten genau dasselbe, was bei \textsc{Pasquich} auf 56 Seiten in einem erheblich größeren Format steht. Dies scheinen nur Kleinigkeiten zu sein, und für alle, die nur gelegentlich Logarithmen nachschlagen, sind sie es auch; nicht aber für diejenigen, die ständig Logarithmentafeln zur Hand haben müssen.

\Needspace{14\baselineskip}Bei den trigonometrischen Tafeln enthält jede linke Seite die Logarithmen der Sinus, Kosinus, Tangenten und Kotangenten, und zwar so, dass drei Seiten jeweils zwei Grade umfassen. Diese durch das gewählte Format und die Schrift bedingte Anordnung scheint uns etwas unbequem; \SourceLeaf{257}
wir hätten entweder ein kleineres Format mit jeweils einem halben Grad auf einer Seite oder ein wenig längeres mit kleinerer Schrift vorgezogen, sodass ein ganzer Grad auf die Seite gekommen wäre, wie in \textsc{Shervins} Tafeln. Von diesen Logarithmen sind jeweils nur die vier, drei oder zwei letzten Ziffern gedruckt, solange die vorhergehenden unverändert bleiben. Dadurch wurde die Arbeit für den Abschreiber, den Setzer und den Korrektor erleichtert, und die Tafeln erhalten ein saubereres Aussehen. Dennoch können wir diese Anordnung bei Tafeln für den täglichen Gebrauch nicht uneingeschränkt billigen: Das Auge muss sich immer die, wenn auch geringe, Mühe machen, in der Spalte erst nach oben zu gehen und die übrigen Ziffern zu suchen. Die Differenzen der Logarithmen sind hier bereits durch 60 geteilt. Diese Anordnung wurde auch in einigen anderen Tafeln gewählt, um die Interpolation zu erleichtern. Ob dies tatsächlich eine Erleichterung ist, hängt von den Gewohnheiten des Rechners ab. Der Rezensent findet \textsc{Lalande}s Tafeln, in denen die ganzen Differenzen angegeben sind, in dieser Hinsicht zumindest nicht unbequemer. Da die Zahlen, mit denen gerechnet wird, klein sind, führt ein einigermaßen geübter Rechner die zur Interpolation nötigen Operationen leicht im Kopf aus und findet fast immer Gelegenheit, einen Vorteil des jeweiligen Falls zu nutzen. Dabei hat man außerdem die angenehme Gewissheit, das Interpolationsergebnis so genau wie möglich zu erhalten. Bei der von Herrn \textsc{Pasquich} gewählten Anordnung ist dagegen, allgemein gesprochen, der Interpolationsfehler etwas größer; dies hier näher auszuführen, wäre nicht am Platz.

\Needspace{24\baselineskip}Die rechte Seite enthält bei den trigonometrischen Tafeln die Quadrate der Sinus, Kosinus, Tangenten und Kotangenten. Sie sollen die Interpolation erleichtern, wenn aus dem Logarithmus eines Sinus, Kosinus, einer Tangente oder Kotangente der Logarithmus einer der drei anderen trigonometrischen Funktionen bestimmt werden soll, ohne den Bogen selbst zu benötigen. Diese Operation kommt tatsächlich äußerst häufig vor. Beim gewöhnlichen Verfahren erfordert die Interpolation eine Multiplikation und eine Division, während mit der Hilfstafel von Herrn \textsc{Pasquich} eine Multiplikation ausreicht. Für die Interpolation hinreichend genau gilt nämlich:
\SourceLeaf{258}
\[
\begin{aligned}
\Delta\log\cos\varphi&=-\operatorname{tang}\varphi^{2}.\Delta\log\sin\varphi\\
\Delta\log\operatorname{tang}\varphi&=-\Delta\log\operatorname{cotang}\varphi=(1+\operatorname{tang}\varphi^{2}).\Delta\log\sin\varphi\\
\Delta\log\sin\varphi&=-\operatorname{cotang}\varphi^{2}.\Delta\log\cos\varphi\\
\Delta\log\operatorname{tang}\varphi&=-\Delta\log\operatorname{cotang}\varphi=-(1+\operatorname{cotang}\varphi^{2}).\Delta\log\cos\varphi\\
\Delta\log\sin\varphi&=\cos\varphi^{2}.\Delta\log\operatorname{tang}\varphi=-\cos\varphi^{2}.\Delta\log\operatorname{cotang}\varphi\\
\Delta\log\cos\varphi&=-\sin\varphi^{2}.\Delta\log\operatorname{tang}\varphi=\sin\varphi^{2}.\Delta\log\operatorname{cotang}\varphi
\end{aligned}
\]
Der Rezensent muss jedoch gestehen, dass er das gewöhnliche Interpolationsverfahren dennoch nicht nur ebenso bequem, sondern sogar bequemer findet. Zum einen kostet es stets einige Mühe, sich die sechs obigen Formeln so zur Gewohnheit zu machen, dass man sie ohne jedes Nachdenken oder ohne ein besonderes Blatt daneben richtig anwendet. Zum anderen ist es umständlich, den Multiplikationsfaktor erst auf der anderen Seite nachzuschlagen oder vielmehr zusammenzusuchen, da auch hier die oben erwähnte Trennung der ersten und letzten Ziffern beim Druck gewählt wurde. Schließlich hat man beim gewöhnlichen Verfahren immer nur mit kleinen Zahlen zu tun, mit denen man leicht im Kopf rechnet. Die Quadrate in \textsc{Pasquich}s Tafeln sind dagegen mit fünf Dezimalstellen angegeben; natürlich braucht man diese nicht alle, doch gerade deshalb stören sie, wie jeder erfahrene Rechner weiß. Außerdem können wir nicht unerwähnt lassen, dass das gewöhnliche Verfahren, allgemein gesprochen, \textit{genauer} ist als diese aufwendigere Interpolation. Die Gründe für diese Behauptung, bei der man nach einer weniger genauen Prüfung vielleicht gerade das Gegenteil annehmen könnte, würden hier zu viel Raum beanspruchen. Wir begnügen uns damit, das Gesagte durch ein Beispiel zu erläutern. Soll zu \(\log\cos\varphi=9{,}92478\) der \(\log\operatorname{tang}\varphi\) bestimmt werden, so erhält man den Proportionalteil aus \textsc{Pasquich}s Tafel durch die Berechnung von \(4\times(1+2{,}4170)=13{,}668\) oder gerundet \(=14\), also \(\log\operatorname{tang}\varphi=9{,}80850\). Das gewöhnliche Verfahren liefert den Proportionalteil ebenso bequem durch die Berechnung von \(\frac{4\times28}{9}=12\frac49\), gerundet \(=12\), und den gesuchten Logarithmus \(=9{,}80848\). In diesem Beispiel ist auch das Ergebnis des gewöhnlichen Verfahrens genauer. In anderen Fällen kann das Verhältnis auch umgekehrt sein, doch im Durchschnitt wird der Vorteil in dieser Hinsicht beim gewöhnlichen Verfahren liegen. Wir wollen im Übrigen nicht bestreiten, dass dieser Teil der Tafel, auch wenn die Interpolation dadurch nicht gewinnt, gelegentlich für \SourceLeaf{259}
andere Zwecke willkommen sein kann. Doch die Bequemlichkeit logarithmischer Handtafeln für den täglichen Gebrauch nimmt natürlich in demselben Verhältnis ab, in dem ihr Umfang wächst. Wir bemerken noch, dass im ersten Grad die trigonometrischen Logarithmen von \(10\) zu \(10\) Sekunden bis \(56\) Minuten und in den vier letzten Minuten von \(20\) zu \(20\) Sekunden angegeben sind.

Die Tafel von \textsc{Gauss} für die Logarithmen der Summen und Differenzen ist völlig unverändert abgedruckt. Es scheint uns jedoch inkonsequent, wenn der Verfasser in der Einleitung den Nutzen einer ähnlichen Tafel mit sieben Dezimalstellen bezweifelt. Ist eine solche Tafel zweckmäßig eingerichtet, so ist ihr Nutzen bei genauen Rechnungen genauso groß wie der Nutzen der hier wieder abgedruckten Tafeln bei Rechnungen mit fünf Dezimalstellen. Bei den kleineren wie bei den größeren Tafeln wird die dadurch mögliche Zeitersparnis natürlich nur für diejenigen spürbar, die \textit{viel} zu rechnen haben. Wir dürfen nun bald das Erscheinen einer solchen größeren Tafel erwarten, die von kundiger Hand berechnet ist.

\par\Needspace{10\baselineskip}\pdfbookmark[1]{Matthiessen. 1819 Januar 30.}{de-matthiessen1819}\medskip\hrule\smallskip
\begin{center}
Göttingische gelehrte Anzeigen. 1819 Januar 30.
\end{center}
\smallskip\hrule\medskip

[E. A. \textsc{Matthiessen}.] \textit{Tafel zur bequemern Berechnung des Logarithmen der
Summe oder Differenz zweier Grössen, welche selbst nur durch ihre Logarithmen gegeben sind.} Altona 1818. Bei J. F. Hammerich. Einleitung 33 S. Die Tafeln
212 S. in Quart. (Titel und Einleitung auch in lateinischer Sprache.)

Bei etwas umfangreicheren Rechnungen ist jede Abkürzung wertvoll; auch Hilfsmittel, die bei einmaliger Anwendung nur einen kleinen Vorteil bieten, werden durch häufig wiederkehrenden Gebrauch wichtig. Ein solches Hilfsmittel ist eine 1812 erstmals in der Monatlichen Correspondenz veröffentlichte Tafel, mit der sich aus den Logarithmen zweier Größen unmittelbar die Logarithmen ihrer Summe oder Differenz ableiten lassen: Man erreicht mit einmaligem Nachschlagen, wozu sonst dreimaliges oder wenigstens zweimaliges nötig wäre. Mit einer solchen Tafel wird man manche \SourceLeaf{260} Formeln mit Vorteil in ihrer ursprünglichen Gestalt beibehalten können, denen man sonst durch Einführung von Hilfswinkeln eine für die Rechnung bequemere Form zu geben sucht. Die erwähnte Tafel war nur für Rechnungen mit fünf Dezimalstellen bestimmt: Gerade weil solche Rechnungen am häufigsten vorkommen, war dies das nächstliegende Bedürfnis. Der bei ihrer Veröffentlichung geäußerte Wunsch, jemand möge sich die Mühe machen, eine ähnliche Tafel in größerem Umfang und mit sieben Dezimalstellen zu berechnen, hat die vorliegenden Tafeln veranlasst. Ihr Verfasser, Herr \textsc{Matthiessen}, hat sich mit dieser mühsamen Arbeit ein Recht auf den Dank aller erworben, die viel mit logarithmischen Rechnungen zu tun haben. Die Vorrede berichtet über die vom Verfasser zur Berechnung verwendete Methode und über seine lobenswerte Sorgfalt, die Tafel durchgehend auch in der letzten Ziffer zuverlässig zu machen. Bei Tafeln dieser Art ist auch die äußere Einrichtung keineswegs gleichgültig. Der Verfasser hatte zunächst eine Anordnung im Sinn, die die Tafel auf den kleinstmöglichen Raum zusammendrängen sollte. Da die Tafel aber ausschließlich dazu bestimmt ist, die Rechnungen zu \textit{erleichtern}, würde dieser Zweck ganz verfehlt, wenn ihre Anordnung zu verwickelt wäre und mühsame Aufmerksamkeit erforderte. Nach reiflicher Überlegung entschloss sich der Verfasser daher mit Recht, jene zwar sinnreiche Anordnung aufzugeben und stattdessen eine einfachere zu wählen, obwohl sich der Umfang des Bandes dadurch erheblich vergrößerte. Vielleicht wird mancher Benutzer mit uns wünschen, der Verfasser wäre darin noch etwas weiter gegangen und hätte die Spalten \(B\) und \(C\) jeweils vollständig abdrucken lassen; ihre letzten vier, beiden gemeinsamen Ziffern stehen nur einmal da. Das hätte die Übersicht noch bequemer gemacht, ohne das Format zu vergrößern, wenn eine etwas kleinere Schrift gewählt worden wäre. Das wäre ohne Nachteil, vielleicht sogar mit Vorteil für das gefällige Aussehen möglich gewesen. Auch die fast zu strenge Sparsamkeit bei den Ziffern, von denen in der Regel nur die vierte abgedruckt ist, solange die vorangehenden unverändert bleiben, und bei den Proportionalteilen, die immer nur einmal angegeben sind und daher manchmal ein Zurück- oder Vorblättern erfordern, beeinträchtigt die Bequemlichkeit etwas. Schließlich hätten wir gewünscht, der letzte Teil der Tafel auf S. 212 wäre in einem zehnmal so großen Umfang gegeben, um die zweiten Differenzen unmerklich zu machen; dazu wäre \SourceLeaf{261} nur eine zusätzliche Seite nötig gewesen. Alle diese Bemerkungen, die zum Teil auch auf individueller Gewöhnung beruhen mögen, sollen das Verdienst dieser Arbeit keineswegs schmälern. Es wird gewiss von allen anerkannt, die Gelegenheit haben werden, sie zu benutzen.

\par\Needspace{40\baselineskip}\pdfbookmark[1]{Gauss an Schumacher. 1822 November 25.}{de-schumacher1822}\begin{center}\rule{0.72\linewidth}{0.3pt}\par Astronomische Nachrichten, herausg. v. \textsc{Schumacher}. Nr. 24. Beilage 2. 1822 Dec.\par\rule{0.72\linewidth}{0.3pt}\end{center}

\begin{center}
\textsc{Gauss} an \textsc{Schumacher}.
\end{center}
\begin{flushright}
Göttingen 1822. Nov. 25.
\end{flushright}
--- --- Den von Herrn Professor \textsc{Encke} geäußerten Wunsch nach Logarithmentafeln mit 6 Ziffern habe ich schon öfter selbst gehegt, und Sie werden sich gewiss vielfachen Dank erwerben, wenn Sie solche Tafeln veranlassen. Alles, was Herr \textsc{Encke} über ihre äußere Einrichtung und ihren Inhalt sagt, unterschreibe ich als meine eigene Meinung; nur die Proportionalteile scheinen mir überflüssig, und alles Überflüssige beeinträchtigt den leichten, übersichtlichen Gebrauch. Bei solchen Dingen hängt freilich manches von individueller Gewöhnung ab. Wenn aber einige Benutzer von Tafeln anders gewöhnt sind als ich, so gibt es wohl auch andere mit denselben Gewohnheiten. Daher berühre ich noch einen Umstand, nämlich den Wechsel der \(4^{\mathrm{ten}}\) Ziffer in den Logarithmentafeln. Sie kennen die Einrichtung, die dafür in \textsc{Callet}'s Tafeln getroffen ist und die einige als Verbesserung betrachtet haben. Ich gestehe, dass ich der entgegengesetzten Meinung bin: Die \textit{regelmäßige} Einteilung durch horizontale Linien von 5 zu 5 Zeilen, wie sie in \textsc{Sherwin}'s und anderen Tafeln besteht, halte ich bei häufigem Gebrauch für \textit{viel} wesentlicher und bequemer. Daher mag ich mich auch niemals der \textsc{Callet}'schen Logarithmen bedienen. In meiner langjährigen Praxis kenne ich keinen einzigen Fall, in dem mich der Gebrauch der \textsc{Sherwin}'schen Tafeln bei der \(4^{\mathrm{ten}}\) Ziffer zu einem Rechenfehler verleitet hätte. Daher lege ich auch auf die Sternchen bei \textsc{Vega} und in anderen Tafeln gar keinen Wert und halte mich wegen des besseren Papiers und der schöneren Ziffern lieber an die \textsc{Sherwin}'schen. Wer solche Warnzeichen schätzt, kann in seinem Exemplar an den betreffenden Stellen leicht rote oder grüne Punkte anbringen. ---

\clearpage\fancyhead[L]{\small ANZEIGEN. LOGARITHMISCHE TAFELN.}
\SourceLeaf{262}
\pdfbookmark[1]{Babbage. 1828 Januar 19.}{de-babbage1828}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen. 1828 Januar 19.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Table of logarithms of the natural numbers, from} 1 \textit{to} 108000, \textit{by} \textsc{Charles}
\textsc{Babbage.} \textit{Stereotyped. London. Printed for J. Mawman.} 1827. 202 S. gr. 8.

Dieser neue Druck der Logarithmentafeln zeichnet sich vor anderen durch eine bewusstere Beachtung kleiner Nebenumstände aus. Wer nur gelegentlich einige Logarithmen in den Tafeln nachschlagen muss, verlangt von ihnen hauptsächlich größtmögliche Richtigkeit. Für andere jedoch, denen die Tafeln ein tägliches Arbeitsgerät sind, werden selbst die geringfügigsten Umstände wichtig, die den bequemen Gebrauch beeinflussen können. Farbe, Stärke und Schönheit des Papiers; Format; Größe, Schärfe und gefällige Form der Drucktypen; Beschaffenheit der Druckerschwärze; Anordnung der Zahlen, damit man das Gesuchte schnell und sicher findet, ohne die Augen zu ermüden; Vorhandensein von allem, was man braucht, aber auch Abwesenheit von allem, was man nicht braucht und was die Übersicht nur stören würde: All diese Umstände erhalten eine gewisse Bedeutung bei einer Tätigkeit, die man täglich hundertmal wiederholt. Freilich hängt manches von der Eigenart und Gewohnheit des Rechnenden ab, sodass wohl nicht eine Ausgabe allen am besten gefallen kann. Für Kurzsichtige ist ein großes Format unbequem, und sie bevorzugen kleinere Drucktypen, während es bei Weitsichtigen umgekehrt ist. Weniger geübte Rechner schätzen diesen oder jenen Zusatz, den geübtere Rechner, die mehrere Teile der Operationen mühelos im Kopf ausführen, lieber weglassen würden, weil alles Überflüssige nur stört. Dennoch gibt es auch allgemein gültige Regeln. Der Herausgeber der vorliegenden Tafeln hat in der Vorrede ein Dutzend solcher Vorschriften zusammengestellt, die er aus dem Vergleich vieler Logarithmentafeln abgeleitet hat. Sie leuchten meist unmittelbar ein, obwohl einige wohl nur mit Einschränkungen anzuerkennen sein dürften.

Am meisten unterscheidet sich die gegenwärtige Ausgabe der Logarithmentafeln von anderen dadurch, dass sie auf farbiges (gelbes) Papier gedruckt ist. Man gewöhnt sich bald daran und findet es, besonders zum Gebrauch bei künstlichem Licht, \SourceLeaf{263} angenehmer als weißes. Die Anordnung ist im Wesentlichen die übliche. Nach einem Wechsel der dritten Ziffer ist bei den übrigen Logarithmen derselben Zeile die vierte Ziffer in anderen Drucktypen gesetzt, die etwa halb so groß wie die übrigen sind. Für den Referenten, der auf solche Warnzeichen überhaupt wenig Wert legt, haben diese Typen auch nach einigen Monaten des Gebrauchs noch nicht das fremdartig Störende verloren. Er würde die in \textsc{Vega}’s Tafel verwendeten Sternchen oder die Punkte vorziehen, die in die besseren Exemplare von \textsc{Taylor}’s Tafeln eingedruckt sind. Sternchen wollte der Herausgeber nicht verwenden, weil sonst die Spalten zu breit geworden wären und dann kein Raum geblieben wäre, um die als Sekunden aufgefassten Zahlen in Grade, Minuten und Sekunden umzuwandeln. Der Referent hätte diese Umrechnungsspalte, die genauso eingerichtet ist wie in \textsc{Callet}’s Tafeln, gern entbehrt. Ein geübter Rechner wird für eine so leicht im Kopf auszuführende Umrechnung nicht erst die Tafeln aufschlagen. Zweckmäßig ist aber, dass der Herausgeber diese Spalten wenigstens durch eine kräftige Linie von der Logarithmentafel getrennt hat. Schließlich ist der Fall, in dem die letzte Ziffer erhöht wurde, weil der fortgesetzte Logarithmus als achte Ziffer 5 oder mehr gehabt hätte, durch einen Punkt unter dieser siebten Ziffer gekennzeichnet. Diese Einrichtung ist wenigstens besser als die von \textsc{Prasse} gewählte Kennzeichnung durch anders geformte Drucktypen. Doch behalten auch so einige Ziffern noch etwas unangenehm Fremdartiges, das nach unserer schon bei der Anzeige der \textsc{Prasse}’schen Tafeln in diesen Blättern [1811 Mai 25] geäußerten Ansicht durch den Nutzen nicht aufgewogen wird.

Im Übrigen lassen Drucktypen und Papier bei dieser Ausgabe der Logarithmentafeln nichts zu wünschen übrig, und auf die Richtigkeit ist die größte Sorgfalt verwendet worden. Bei einer Ausgabe, die den kleinen, für den bequemen Gebrauch wichtigen Umständen so viel Sorgfalt widmet, fällt die spärliche Angabe der Proportionalteile auf: Häufig muss man zurück- oder vorblättern, um die gerade benötigten zu finden.
\SourceLeaf{264}

\pdfbookmark[1]{Hassler. 1831 März 31.}{de-hassler1831}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par Göttingische gelehrte Anzeigen. 1831 März 31.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Tabulae logarithmicae et trigonometricae notis septem decimalibus expressae.}
\textit{In forma minima. Purgatae ab erroribus praecedentium tabularum cura} F. K. \textsc{Hassler.} New York. G. C. und H. Carvill.

Diese transatlantische Ausgabe der Logarithmentafeln zeichnet sich durch die ganz vorzügliche Sauberkeit ihres Stereotypdrucks aus. Sie enthält durchgehend auf sieben Dezimalstellen die Logarithmen der Zahlen bis 100000 sowie die Logarithmen der Sinus, Tangenten, Kosinus und Kotangenten im ersten Grad für jede Sekunde, in den beiden folgenden Graden in Abständen von zehn Sekunden und in allen übrigen Graden des Quadranten in Abständen von dreißig Sekunden. Dazu kommen die natürlichen Sinus und Tangenten durchgehend in Abständen von dreißig Sekunden. Und dies alles auf 312 Seiten in Kleinoktav oder Großduodez. Eine solche Verdichtung war freilich nur mit sehr kleinen Drucktypen zu erreichen. Bei aller Schönheit dürften sie für die meisten nicht kurzsichtigen Augen zum täglichen Gebrauch beinahe zu klein sein. Auf die Richtigkeit scheint ganz besondere Sorgfalt verwendet worden zu sein; wenigstens ist uns bei dem eine Zeit lang versuchten häufigen Gebrauch kein einziger Druckfehler aufgefallen.

\pdfbookmark[1]{Auflösung quadratischer Gleichungen. 1840.}{de-quadratisch1840}\par\Needspace{10\baselineskip}\begin{center}\rule{0.7\linewidth}{0.4pt}\par \textsc{Vega} und \textsc{Hülsse.} Sammlung mathematischer Tafeln. 1840.\par\rule{0.7\linewidth}{0.4pt}\end{center}

\noindent\textit{Lösung quadratischer Gleichungen in der Form, dass nicht die Koeffizienten}
\textit{der Gleichung selbst, sondern ihre Logarithmen gegeben sind und man auch}
\textit{nicht die Wurzeln selbst (oder eine von ihnen), sondern ihre Logarithmen}
\textit{zur weiteren Verwendung benötigt.}

Die Durchführung dieser Aufgabe allein mithilfe der gewöhnlichen Logarithmentafeln erfordert notwendig viermaliges Nachschlagen. Zweimaliges Nachschlagen genügt, wenn man entweder die trigonometrischen Logarithmentafeln oder die Tafeln für Logarithmen von Summen und \SourceLeaf{265} Differenzen verwendet. Einmaliges Nachschlagen genügt, wenn die letztere Tafel wie hier um die Zusatzspalten $D$, $E$ und $F$ erweitert ist.

Die vierte Spalte, $D$, enthält $B+C$, die fünfte, $E$, enthält $A+C$,
die sechste, $F$, enthält $B-A$. Nehmen wir an, dass die Zahlen selbst, zu denen die Logarithmen $A$, $B$, $C$ gehören, jeweils $a$, $b$, $c$ sind. Dann enthielte also die vierte Spalte die Logarithmen von $bc$, die fünfte die von $ac$, die
sechste die von $\frac{b}{a}$.

Es sei noch darauf hingewiesen, dass die Logarithmen in der sechsten Spalte $F$, die bis zu $A=0{,}208$ positiv sind, von $A=0{,}209$
an negativ werden (S.\ 640). Es ist ziemlich gleichgültig, ob sie in dieser negativen Form oder wie hier durch ihre Komplemente angegeben werden. So könnte zum Beispiel für $A=0{,}367$ unter $F$ stehen $-0{,}21180$ oder, wie hier, $9{,}78820$.

Bei der Anwendung dieser Zusatzspalten auf die Lösung der quadratischen Gleichung
\[
pxx+qx+r=0
\]
selbst sind vier verschiedene Fälle zu unterscheiden:
\begin{enumerate}
\item[I.] $p$ und $r$ haben gleiche Vorzeichen und $\frac{qq}{pr}$ ist nicht kleiner als $4$;
\item[II.] $p$ und $r$ haben gleiche Vorzeichen und $\frac{qq}{pr}$ ist kleiner als $4$;
\item[III.] $p$ und $r$ haben entgegengesetzte Vorzeichen und $-\frac{pr}{qq}$ ist größer als $2$;
\item[IV.] $p$ und $r$ haben entgegengesetzte Vorzeichen und $-\frac{pr}{qq}$ ist kleiner als $2$.
\end{enumerate}
Der Fall, in dem $-\frac{pr}{qq}=2$ ist, kann sowohl zu III.\ als auch zu IV.\ gerechnet werden.

\Needspace{24\baselineskip}
Im Fall II.\ sind die Wurzeln imaginär; in den übrigen Fällen erhält man jede der beiden Wurzeln auf zwei Arten. Das folgende Schema macht alles leicht überschaubar. Dabei ist
\[
\frac{q}{p}=h,\quad \frac{r}{q}=g
\]
gesetzt, teils zur Abkürzung, teils weil die Rechnung tatsächlich in dieser Form am bequemsten ausgeführt wird.

\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.7}\begin{tabular}{rlll}
 & & \emph{Erste Wurzel.} & \emph{Zweite Wurzel.} \\
I. & $+\frac{h}{g}=bc=d$ & $-\frac{h}{b}=-gc$ & $-gb=-\frac{h}{c}$ \\
II. & $+\frac{h}{g}<4$ & Imaginär. & Imaginär. \\
III. & $-\frac{g}{h}=ac=e$ & $+ha=-\frac{g}{c}$ & $+\frac{g}{a}=-hc$ \\
IV. & $-\frac{g}{h}=\frac{b}{a}=f$ & $+\frac{h}{a}=-\frac{g}{b}$ & $+ga=-hb$
\end{tabular}\endgroup
\end{center}
\par
\SourceLeaf{266}
Die Beweise dieser Regeln wird jeder leicht selbst entwickeln können. Zum Überfluss sei noch ein Anwendungsbeispiel angegeben.

\begin{center}
\begin{tabular}{rl}
Es sei gegeben & $\log p=0{,}69897$ \\
 & $\log q=0{,}84510$ \\
 & $\log r=0{,}77815\,\mathrm{n}$ \\
Also & $\log h=0{,}14613$ \\
 & $\log g=9{,}93305\,\mathrm{n}$ \\
 & $\log(-\frac{g}{h})=9{,}78692$
\end{tabular}
\end{center}

Man erkennt unmittelbar, dass hier der Fall IV.\ vorliegt und daher $9{,}78692$ in der sechsten Spalte unter $B-A$ oder $F$ zu suchen ist. Von der Tafel (S.\ 643) wäre hier nur Folgendes nötig:
\begin{center}
\begin{tabular}{c|c|c}
$A$ & $B$ & $B-A$ oder $F$ \\
$0{,}367$ & $0{,}15520$ & $9{,}78820$ \\
$0{,}368$ & $0{,}15489$ & $9{,}78689$
\end{tabular}
\end{center}
Zu $F=9{,}78692$ gehört also
\begin{center}
\begin{tabular}{l}
$A=0{,}36798=\log a$, woraus $\log\frac{h}{a}=9{,}77815$, $\log ga=0{,}30103\,\mathrm{n}$ oder \\
$B=0{,}15490=\log b$, woraus $\log(-\frac{g}{b})=9{,}77815$, $\log(-hb)=0{,}30103\,\mathrm{n}$.
\end{tabular}
\end{center}

\expandafter\def\csname HistoricalNoteText21\endcsname{Ich habe große Teile der Tafel in dieser Hinsicht prüfen lassen. Unter Tausenden von Fällen wurde jedoch nur eine einzige Ausnahme gefunden, nämlich bei dem Bogen \(27^{0}54^{\prime}0^{\prime\prime}\). Diese Ausnahme sowie etwaige andere, die noch hier und da vorkommen sollten, kann ich nur einem Versehen und keiner Absicht zuschreiben.}

\par\Needspace{12\baselineskip}\pdfbookmark[1]{Vega. Thesaurus Logarithmorum. 1851.}{de-vega1851}
\begin{center}
\rule{0.7\linewidth}{0.4pt}\par
Astronomische Nachrichten. Nr.\ 756. 1851. Mai 2.\par
\rule{0.7\linewidth}{0.4pt}
\end{center}
\begin{center}\emph{Einige Bemerkungen zu} \textsc{Vega}'s \emph{Thesaurus Logarithmorum, von Herrn}\par
\emph{Geheimen Hofrat} \textsc{Gauss}.\end{center}

\textsc{Vega}s \emph{Thesaurus Logarithmorum} ist bekanntlich größtenteils ein Neudruck der größeren \textsc{Vlacq}'schen Logarithmentafeln. In der Vorrede nennt \textsc{Vega} eine beträchtliche Anzahl von Fehlern im Original, die er verbessert hat. Er fügt hinzu, dass er außerdem eine sehr große Zahl von Unrichtigkeiten in der letzten Ziffer der Logarithmen berichtigt habe, die eine, zwei, drei oder vier Einheiten betrugen. Mit gleicher Sorgfalt seien auch die neu hinzugekommenen Tafeln berechnet, geprüft und berichtigt worden, insbesondere also die in \SourceLeaf{267} den beiden ersten Graden für jede einzelne Sekunde angegebenen Logarithmen der trigonometrischen Größen. \textsc{Vega} scheint sich nun mit der Hoffnung geschmeichelt zu haben, seine Tafeln seien auf diese Weise beinahe fehlerfrei geworden. Um \emph{vollkommen} fehlerfreie Tafeln zu erhalten, verspricht er für die erste Anzeige jedes etwa noch verbliebenen Fehlers, der eine falsche Rechnung verursachen könne (\emph{pro sphalmatibus calculum turbantibus}), eine Prämie von einem Dukaten zu bezahlen. Ob diese auf den $1^{\mathrm{sten}}$ Oktober $1794$ datierte Auslobung jemals Folgen hatte, ist mir nicht bekannt.

Ich bin unsicher, ob \textsc{Vega} sich ganz klargemacht hatte, welche Fehler als mögliche Ursache falscher Rechnungen zu betrachten seien. Für alle Tafeln, die theoretisch feststehende irrationale Größen darstellen sollen, gilt bekanntlich der Grundsatz, dass der Tabellenwert dem wahren Wert stets so nahe kommen soll, wie es bei der gewählten Zahl von Dezimalstellen möglich ist. Die Abweichung darf folglich niemals mehr als eine halbe Einheit der letzten Dezimalstelle betragen. Jeder Verstoß gegen diese strenge Norm ist ein Fehler, der einen Rechner, der sich auf die strenge Übereinstimmung verlässt, möglicherweise zu einem falschen Ergebnis führen kann. Gibt man diese strenge Auslegung auf und berücksichtigt bei seinem Urteil die \emph{Erheblichkeit} der Unrichtigkeit, so gerät die Entscheidung in den Bereich der Willkür. Der bereits erwähnte Umstand, dass \textsc{Vega} selbst von Korrekturen an den \textsc{Vlacq}'schen Tafeln spricht, die nur eine Einheit in der letzten Stelle betrugen, und dass er vollkommene Fehlerfreiheit als sein Ziel bezeichnet, scheint allerdings darauf hinzudeuten, dass er die strenge Auslegung im Sinn hatte. Auch habe ich den ersten Teil des Thesaurus, der die Logarithmen der fortlaufenden ganzen Zahlen enthält, bei sehr vielen gelegentlichen Vergleichen mit Bestimmungen auf mehr Stellen stets als sehr korrekt befunden.

Seit jener Zeit sind bei mehreren anderen Logarithmentafeln ähnliche Preise für die erste Anzeige von Fehlern in den Zahlen ausgesetzt worden, um ihre Richtigkeit zu vervollkommnen. Ich weiß jedoch nicht, ob diese Angebote Erfolg hatten, mit Ausnahme des $1847$ bei Tauchnitz in Leipzig von \textsc{Köhler} herausgegebenen logarithmisch-trigonometrischen Handbuchs. Der Verleger dieser Tafeln versprach beim ersten Erscheinen, für die erste \SourceLeaf{268} innerhalb einer festgesetzten Frist eingereichte Anzeige jedes Fehlers, der falsche Ergebnisse verursachen könne, einen Louisdor zu bezahlen. Nach einem gedruckten Bericht vom 1. Juli 1848 wurde diese Prämie für vier angezeigte Fehler tatsächlich ausgezahlt. Lobende Erwähnung verdient dabei, dass einer dieser Fehler jene Bedingung nur unter Anerkennung der obigen strengen Auslegung erfüllen konnte. Der Logarithmus von \(103000\), der auf \(12\) Stellen genau
\[
=5{,}012837224705
\]
ist, war nämlich in den ersten Drucken mit acht Ziffern als
\[
=5{,}01283723
\]
angegeben, während die nach dem Grundsatz gerundete Zahl \(5{,}01283722\) ist. Es ist zu wünschen, dass diese Entscheidung in ähnlichen künftigen Fällen als Präzedenzfall anerkannt wird.

Hätte \textsc{Vega} sich zu derselben strengen Auslegung bekannt, so hätte es ihm leicht wie König Shiram ergehen können, dessen Kornkammern nicht ausreichten, um dem Erfinder des Schachspiels die versprochene Belohnung zu gewähren.

\Needspace{42\baselineskip}
Dass die von \textsc{Vega} angebotene Belohnung ihn unter jener Voraussetzung teuer zu stehen kommen konnte, lässt sich schon ohne jedes Nachrechnen an einem Umstand erkennen, der leicht zu bestätigen ist, meines Wissens aber sonst noch nirgends zur Sprache gebracht wurde. In der Tafel der Logarithmen trigonometrischer Größen sind die Zahlen der Sinusspalte beinahe ausnahmslos\HistoricalNote{21} genau gleich der Summe der Zahlen der Kosinus- und der Tangentenspalte. Da alle diese Zahlen nur gerundete Werte der genauen irrationalen Größen sind, ist klar, dass jene Gleichheit bei streng richtiger Rundung in allen Fällen ausbleiben wird, in denen die Abweichungen von den genauen Werten in der zweiten und dritten Spalte dasselbe Vorzeichen haben und ihre Summe mehr als eine halbe Einheit der letzten Dezimalstelle beträgt. Man erkennt leicht, dass bei einer großen \SourceLeaf{269} Zahl von Fällen dieser Ausnahmefall im Durchschnitt einmal unter vieren vorkommen wird. Tatsächliche Zählungen in solchen siebenstelligen Tafeln, bei denen auf die Richtigkeit der letzten Ziffer sorgfältig geachtet wurde, bestätigen dies. (Eine solche Zählung in den erwähnten \textsc{Köhler}'schen Tafeln bei den \(900\) einzelnen Minuten von \(30^{0}0^{\prime}\) bis \(44^{0}59^{\prime}\) ergab beispielsweise genau \(225\) solche Fälle; diese vollkommene Übereinstimmung ist allerdings als zufällig anzusehen.) \textsc{Vega}s Thesaurus enthält die Logarithmen der Sinus, Kosinus und Tangenten von \(22680\) Bögen. Unter der Voraussetzung, dass sämtliche Zahlen in zwei dieser Spalten genau nach dem Grundsatz gerundet sind, darf man daher mit einer geringen Unsicherheit nach oben oder unten in der dritten Spalte \(5670\) Logarithmen erwarten, die um eine Einheit unrichtig angegeben sind. Für den Preis so vieler Dukaten wären wohl geeignete Personen zur vollständigen Neuberechnung bereit gewesen.

Welche beiden Spalten die ursprünglichen sind, lässt sich durch Vergleich mit anderen, auf mehr als zehn Stellen zuverlässigen Bestimmungen erkennen: schon an wenigen Bögen und mit Gewissheit, wenn die Voraussetzung der strengen Richtigkeit der ursprünglichen Spalten zutrifft; andernfalls aber wenigstens mit überwiegender Wahrscheinlichkeit an einer etwas größeren Zahl.

\Needspace{42\baselineskip}
Einiges dazu Brauchbare findet sich bereits am Schluss der Dezimaltafeln, die \textsc{Hobert} und \textsc{Ideler} 1799 veröffentlicht haben. Sie wurden zwar nur mit sieben Ziffern gedruckt, waren aber im Manuskript auf doppelt so viele ausgearbeitet. Dort werden \(138\) fehlerhafte Logarithmen aus \textsc{Vega}s Thesaurus angegeben. Um genau der Regel zu entsprechen, benötigen \(127\) davon eine Korrektur um eine Einheit in der zehnten Stelle, \(10\) eine Korrektur um zwei Einheiten und einer um drei Einheiten. Von den \(127\) entfallen \(49\) auf Sinus, \(35\) auf Kosinus und \(43\) auf Tangenten; die übrigen \(11\) Korrekturen um \(2\) oder \(3\) Einheiten betreffen ausschließlich Tangenten. Die betreffenden Bögen sind die durch \(27\) Minuten messbaren; die nicht mit aufgeführten sind diejenigen, deren Logarithmen keine Korrektur benötigten. Diese Vergleiche hätten übrigens auch ohne die handschriftlichen \textsc{Hobert-Ideler}'schen Tafeln vorgenommen werden können, da die allgemein verbreiteten \textsc{Callet}'schen Tafeln die Logarithmen der Sinus und Kosinus für alle Tausendstel des Quadranten auf \(14\) Ziffern enthalten. Entnimmt man ihnen außerdem das Benötigte für alle Bögen unter \SourceLeaf{270} zwei Grad, die durch \(5^{\prime}24^{\prime\prime}\), aber nicht durch \(27^{\prime}\) messbar sind, so erhält man einen Vergleich von \textsc{Vega}s Logarithmen für \(118\) Bögen mit genaueren Bestimmungen. Die Ergebnisse sind in der folgenden Übersicht (I) zusammengestellt:
\[
\begin{array}{rccc}
 & \mathrm{Sin.} & \mathrm{Cos.} & \mathrm{Tang.} \\
0 & 65 & 75 & 54 \\
1 & 53 & 43 & 53 \\
2 &    &    & 10 \\
3 &    &    & 1
\end{array}
\]
Die Zahlen etwa der letzten Spalte bedeuten, dass von \(118\) Tangentenlogarithmen \(54\) richtig angegeben sind, \(53\) eine Korrektur um eine Einheit in der zehnten Stelle benötigen, \(10\) eine Korrektur um zwei Einheiten und einer eine Korrektur um drei Einheiten. Daraus folgt bereits entschieden, dass \emph{keine} Spalte der \textsc{Vega}'schen Tafel durchgehend richtig angegeben ist, und mit überwiegender Wahrscheinlichkeit, dass die Tangentenlogarithmen die abgeleiteten sind: Sie entstehen durch einfache Subtraktion der Zahlen der Kosinusspalte von denen der Sinusspalte.

\Needspace{22\baselineskip}
Die Verfasser der erwähnten Dezimaltafeln hätten aus ihrem Manuskript übrigens doppelt so viele Vergleiche geben können. Eine noch viel größere Ausbeute erhält man jedoch aus der höchst wertvollen Tafel von \textsc{Brigg}'s in der nach dessen Tod von \textsc{Gellibrand} 1633 herausgegebenen Trigonometria Britannica. Sie liefert die Logarithmen der Sinus und Kosinus für alle Hundertstel der gewöhnlichen Grade auf \(14\) Ziffern, und \textsc{Callet} hat ihr die oben erwähnten Zahlen entnommen. Sie enthält das Material, um \textsc{Vega}s Tafeln bei \(1060\) Bögen, also insgesamt \(3180\) Logarithmen, prüfen zu können. Ich selbst habe diese Prüfung jedoch auf \(81\) Bögen oder \(243\) Logarithmen von \(14^{0}0^{\prime}\) bis \(18^{0}0^{\prime}\) beschränkt. Das Ergebnis folgt hier (II):
\[
\begin{array}{rccc}
 & \mathrm{Sin.} & \mathrm{Cos.} & \mathrm{Tang.} \\
0 & 29 & 56 & 36 \\
1 & 52 & 25 & 42 \\
2 &    &    & 3
\end{array}
\]
\par
\SourceLeaf{271}
Fasst man die Gruppen (I) und (II) zusammen und zählt dabei die beiden gemeinsamen Bögen nur einmal, so erhält man für 190 Bögen folgende Ausbeute (III):
\begin{center}
\begin{tabular}{rrrr}
 & Sin. & Cos. & Tang. \\
0 & 89 & 126 & 87 \\
1 & 101 & 64 & 90 \\
2 & & & 12 \\
3 & & & 1
\end{tabular}
\end{center}
Will man diese Zahlen zur Schätzung des Verhältnisses richtiger zu unrichtigen Logarithmen verwenden, muss man zunächst einen kleinen Abzug machen. In (I) ist der Logarithmus des Sinus von $45^{0}$ zweimal gezählt, nämlich zugleich auch als $\log\cos45^{0}$. Außerdem ist in der Tangentenspalte der Logarithmus der Tangente von $45^{0}$ mitgezählt, der jedoch rational ist. Dasselbe gilt für (III). Für den genannten Zweck muss man das Ergebnis daher so ausdrücken: Von 568 geprüften irrationalen Logarithmen erwiesen sich 301 als richtig und 267 als unrichtig. Dürfte man dieses Verhältnis als im Durchschnitt zutreffend ansehen, so wären unter den 68038 irrationalen Logarithmen in \textsc{Vega}s Thesaurus nach der Wahrscheinlichkeit etwa 31983 fehlerhafte anzunehmen; die Kotangenten sind dabei, wie angemessen, nicht mitgezählt.

\Needspace{36\baselineskip}
Wahrscheinlich ist diese Zahl aber noch erheblich zu klein. In meinen Papieren finde ich für einige Gruppen von Bögen eine vor längerer Zeit zu anderen Zwecken auf 14 Ziffern ausgeführte Berechnung der trigonometrischen Logarithmen. Diese Bögen schreiten nicht sprunghaft, sondern in denselben Abständen wie \textsc{Vega}s Tafeln fort. Daraus geht wenigstens hervor, dass das obige Ergebnis (III) noch keinen richtigen Maßstab für die Ungenauigkeit dieser Tafeln liefert. Während unter jenen 190 Bögen kein einziger Fall vorkommt, in dem der Logarithmus eines Sinus oder Kosinus um mehr als \textit{eine} Einheit verbessert werden müsste, sind solche Fälle bei den Bögen keineswegs selten, die \textit{nicht} in der Trigonometria Britannica vorkommen und für die das Vergleichsmaterial daher erst durch eine besondere Rechnung beschafft werden muss. Ich füge deshalb die Ergebnisse jener Rechnungen bei, da sie unserer Vorstellung vom Grad der Ungenauigkeit der Zahlen in \textsc{Vega}s Thesaurus eine festere Grundlage geben können.
\par
\SourceLeaf{272}
Der Vergleich der Zahlen im Thesaurus für die 21 Bögen von $15^{0}38^{\prime}20^{\prime\prime}$ bis $15^{0}41^{\prime}40^{\prime\prime}$ mit genauer berechneten Werten hat ergeben (IV):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&4&12&1\\
1&9&8&8\\
2&6&1&6\\
3&2&&4\\
4&&&2
\end{tabular}\end{center}
Die größten Abweichungen treten bei folgenden Bögen auf:
\[
\begin{array}{l l r r r}
15^{0}40^{\prime}20^{\prime\prime},&\text{wo die Korrekturen}&+3,&-1,&+4\\
15\quad41\quad30,&\text{wo folgende}&+3,&0,&+4
\end{array}
\]
an den Logarithmen des Sinus, des Kosinus und der Tangente anzubringen sind.

\Needspace{11\baselineskip}Ebenso ergab der Vergleich von \textsc{Vega}s Zahlen für die 93 Bögen von $1^{0}19^{\prime}52^{\prime\prime}$ bis $1^{0}21^{\prime}24^{\prime\prime}$ mit genauerer Rechnung Folgendes (V):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&38&30&17\\
1&39&56&41\\
2&15&7&22\\
3&1&&11\\
4&&&2
\end{tabular}\end{center}
Die größten Abweichungen treten bei den Bögen $1^{0}20^{\prime}10^{\prime\prime}$ und $1^{0}20^{\prime}15^{\prime\prime}$ auf; die nötigen Korrekturen betragen beim ersten $-2,+1,-4$ und beim anderen $-2,+2,-4$.

\Needspace{28\baselineskip}
Die Gruppen IV und V haben nicht denselben Ursprung. Die Zahlen des Thesaurus für Gruppe IV stammen aus \textsc{Vlacq}'s Trigonometria Artificialis; die anderen gehören zu den neu hinzugekommenen, die unter \textsc{Vega}s Leitung und Aufsicht von Leutnant \textsc{Dorfmund} berechnet wurden. Nach den obigen Übersichten erscheinen die letzteren etwas weniger ungenau als die ersteren, obwohl Gruppe IV zu wenige Fälle für ein sicheres Urteil umfasst. Jedenfalls liefert die Zusammenfassung beider Gruppen eine Schätzung \SourceLeaf{273} der gesamten Ungenauigkeit der Tafeln, die eher etwas zu günstig als umgekehrt ausfallen wird. Die Zusammenfassung ergibt für 114 Bögen (VI):
\begin{center}\begin{tabular}{r r r r}
& Sin. & Cos. & Tang.\\
0&42&42&18\\
1&48&64&49\\
2&21&8&28\\
3&3&&15\\
4&&&4
\end{tabular}\end{center}
Unter 342 Logarithmen sind hier also nur 102. die keiner Verbesserung bedürfen, gegenüber 240 ungenauen. Nach diesem Verhältnis wären unter den 68038 irrationalen Logarithmen 47746 ungenaue zu erwarten.

Die Summe der Quadrate der Abweichungen ergibt sich für die Sinus zu 159, für die Kosinus zu 96 und für die Tangenten zu 360. Als mittleren Fehler kann man daher für die Sinus $1{,}18$, für die Kosinus $0{,}92$ und für die Tangenten $1{,}78$ annehmen. Danach kann man nicht daran zweifeln, dass die Tangentenlogarithmen die abgeleiteten sind.

\begin{samepage}
Dass die Zahlen der Kosinusspalte weniger ungenau sind als die der Sinusspalte, liegt wohl ohne Zweifel wenigstens teilweise daran, dass bei den ersteren die zum Auffüllen erforderlichen Interpolationsmethoden einfacher sind. Möglicherweise haben jedoch noch andere Ursachen mitgewirkt, über die sich nur unsichere Vermutungen aufstellen ließen.
\begin{center}\bigskip\rule{.3\linewidth}{.4pt}\end{center}
\end{samepage}

\expandafter\def\csname HistoricalNoteText22\endcsname{Diesen Teil der Lösung hat bereits der berühmte \textsc{Euler} mit einer von der unseren etwas verschiedenen Methode gegeben. \textit{Inst. Calc. Integr.} Bd. II, S. 432.}

\clearpage
\fancyhead[L]{\small THEORIE DER INTERPOLATION}
\pdfbookmark[0]{Theorie der Interpolation nach einer neuen Methode behandelt}{de-interpolation-nachlass}\hypertarget{de-interpolation-nachlass}{}\zlabel{de-interpolation-nachlass}
\begingroup
\GaussNewcommand{\arraystretch}{1.35}
\SourceLeaf{274}
\begin{center}\textbf{NACHLASS.}\par\bigskip
\textbf{THEORIE DER INTERPOLATION}\par\medskip
\textbf{NACH EINER NEUEN METHODE BEHANDELT.}\par\medskip
\rule{.15\linewidth}{.4pt}\end{center}
\InterpolationArticle{1}
\textsc{Aufgabe.}\quad\textit{Die Summe der Reihe zu finden}
\[
\begin{aligned}
&\frac{a^n}{(a-b)(a-c)(a-d)(a-e)\ldots}\\[5pt]
&+\frac{b^n}{(b-a)(b-c)(b-d)(b-e)\ldots}\\
&+\frac{c^n}{(c-a)(c-b)(c-d)(c-e)\ldots}\\[5pt]
&+\frac{d^n}{(d-a)(d-b)(d-c)(d-e)\ldots}\\
&+\frac{e^n}{(e-a)(e-b)(e-c)(e-d)\ldots}+\text{usw.}
\end{aligned}
\]
\textit{wobei $a,b,c,d,e$ $m$ verschiedene Größen sind und $n$ eine beliebige ganze Zahl ist, positiv, negativ oder auch 0.}

\textit{Lösung.}\quad Der Kürze halber setze man
\[
\begin{aligned}
\frac1{(a-b)(a-c)(a-d)(a-e)\ldots}&=\alpha\\
\frac1{(b-a)(b-c)(b-d)(b-e)\ldots}&=\beta\\
\frac1{(c-a)(c-b)(c-d)(c-e)\ldots}&=\gamma\\
\frac1{(d-a)(d-b)(d-c)(d-e)\ldots}&=\delta,\ \text{usw.}
\end{aligned}
\]
sodass die gesuchte Summe, die wir mit $S^n$ bezeichnen wollen, $=\alpha a^n+\beta b^n+\gamma c^n+\delta d^n+$ usw. wird. Bezeichnet $x$ eine unbestimmte Größe, so ergibt sich offenbar aus der Entwicklung der Summe
\SourceLeaf{275}
\[
P=\frac\alpha{1-ax}+\frac\beta{1-bx}+\frac\gamma{1-cx}+\frac\delta{1-dx}+\text{usw.}
\]
in eine Reihe nach aufsteigenden Potenzen von $x$
\[
S^{0}+S^1x+S^2xx+S^3x^3+\text{usw.}\quad\text{ins Unendliche}
\]
Man setze $(1-ax)(1-bx)(1-cx)(1-dx)\ldots=Q$; dann ist $Q$ eine ganzrationale Funktion der Unbestimmten $x$, die bis zum $m^{\mathrm{ten}}$ Grad reicht; $PQ$ wird dagegen eine ganzrationale Funktion vom $m-1^{\mathrm{ten}}$ Grad, nämlich $=$
\[
\begin{aligned}
&\alpha(1-bx)(1-cx)(1-dx)\ldots\\
&+\beta(1-ax)(1-cx)(1-dx)\ldots\\
&+\gamma(1-ax)(1-bx)(1-dx)\ldots\\
&+\delta(1-ax)(1-bx)(1-cx)\ldots\\
&+\text{usw.}
\end{aligned}
\]
Bei näherer Betrachtung erkennt man, dass durch die Einsetzung $x=\frac1a$ alle Glieder außer dem ersten verschwinden, dieses aber übergeht in
\[
\alpha(1-\tfrac ba)(1-\tfrac ca)(1-\tfrac da)\ldots=\frac1{a^{m-1}}
\]
In gleicher Weise verschwinden durch die Einsetzung $x=\frac1b$ alle Glieder außer dem zweiten, das $=\frac1{b^{m-1}}$ wird. Ebenso geht durch die Einsetzungen $x=\frac1c$, $x=\frac1d$ usw. $PQ$ in $\frac1{c^{m-1}}$, $\frac1{d^{m-1}}$ usw. über. Daraus folgt, dass $PQ-x^{m-1}$ bei allen diesen Einsetzungen den Wert 0 erhält, was nur möglich ist, wenn es identisch $=0$ ist, also $PQ=x^{m-1}$; andernfalls hätte nämlich die Gleichung $PQ-x^{m-1}=0$, deren Grad den $m-1^{\mathrm{ten}}$ nicht übersteigt, $m$ verschiedene Wurzeln $\frac1a,\frac1b,\frac1c,\frac1d\ldots$.

Es sei nun
\[
Q=1-Ax+Bxx-Cx^3+Dx^4-\text{usw.}
\]
wobei $A$ die Summe der Größen $a,b,c,d\ldots$, $B$ die Summe ihrer Produkte aus je zweien, $C$ die Summe ihrer Produkte aus je dreien usw. bezeichnet. Da aus der Entwicklung des Bruchs $\frac{x^{m-1}}Q=P$
\[
S^{0}+S^1x+S^2xx+S^3x^3+\text{usw.}
\]
hervorgehen muss, gilt offenbar erstens $S^{0}=0$, $S^1=0$, $S^2=0$ usw. bis $S^{m-2}=0$\HistoricalNote{22}; dann
\SourceLeaf{276}
ist dagegen $S^{m-1}=1$, $S^m=A$, und schließlich werden die weiteren Glieder als Glieder einer rekurrenten Reihe nach folgendem Gesetz bestimmt:
\[
\begin{aligned}
S^m&=A\\
S^{m+1}&=AS^m-BS^{m-1}=AA-B\\
S^{m+2}&=AS^{m+1}-BS^m+CS^{m-1}=A^3-2BA+C\\
&\text{usw.}
\end{aligned}
\]
Hieraus lässt sich zwar leicht schließen, dass $S^{m+1}$ $=aa+bb+cc+\ldots+B$ ist, also die Summe der Quadrate zusammen mit der Summe aller Produkte aus je zwei verschiedenen der Größen $a,b,c,d\ldots$. Um aber deutlicher zu erkennen, wie die folgenden Glieder aus den Elementen $a,b,c,d\ldots$ gebildet werden, bemerken wir, dass $\frac1Q$ das Produkt der Reihen
\[
\begin{aligned}
&1+ax+aaxx+a^3x^3+\text{usw.}\\
&1+bx+bbxx+b^3x^3+\text{usw.}\\
&1+cx+ccxx+c^3x^3+\text{usw.}\\
&1+dx+ddxx+d^3x^3+\text{usw.}\\
&\text{usw.}
\end{aligned}
\]
ist. Dieses Produkt ist $=\Sigma a^\lambda b^\mu c^\nu\ldots\times x^{\lambda+\mu+\nu.\,.}$, wobei den Exponenten $\lambda,\mu,\nu\ldots$ alle ganzzahligen Werte von 0 bis ins Unendliche zu geben und diese auf alle möglichen Arten zu kombinieren sind. Um also in der Reihe, in die $\frac1Q$ entwickelt wird, den Koeffizienten des Gliedes mit $x^{n+1-m}$ zu erhalten, muss die Zahl $n+1-m$ auf alle möglichen Arten in $n$ ganzzahlige Teile $\lambda+\mu+\nu+.\,.$ zerlegt werden (wobei auch ein Teil 0 zugelassen ist), und zwar unter Zulassung aller Vertauschungen dieser Teile; dann sind die einzelnen Produkte $a^\lambda b^\mu c^\nu\ldots$ zu addieren. Ihre Summe ist der gesuchte Koeffizient und zugleich $=S^n$. Bei einiger Aufmerksamkeit erkennt man, dass die folgende Regel dieser vollständig gleichwertig ist: Aus den $m$ Größen $a,b,c,d\ldots$ sind alle Kombinationen von $n+1-m$ Elementen mit Wiederholungen zu bilden und jeweils als Produkte aufzufassen; deren Summe ist $=S^n$. Somit ist wie oben $S^{m+1}$ die Summe aller Produkte aus je zwei der Größen $a,b,c,d\ldots$, verschiedenen wie gleichen; $S^{m+2}$ die Summe aller Produkte aus je drei verschiedenen oder gleichen Größen usw.

Es bleibt uns nur noch zu zeigen, wie die Summe unserer Folge für negative Werte von $n$ zu bestimmen ist. Dazu bringen wir das erste Glied der Summe $S^{-n}$, nämlich $\frac{a^{-n}}{(a-b)(a-c)(a-d)\ldots}$, in folgende Form
\SourceLeaf{277}
\[
\pm\frac1{abcd\ldots}\times\frac{(\frac1a)^{m+n-2}}{(\frac1a-\frac1b)(\frac1a-\frac1c)(\frac1a-\frac1d)\ldots}
\]
\Needspace{15\baselineskip}
wobei das obere oder untere Zeichen zu wählen ist, je nachdem, ob $m$ ungerade oder gerade ist; dieselbe Umformung lässt sich auch auf die übrigen Glieder anwenden. Bezeichnet daher das Zeichen $T$ den Ausdruck, der aus $\frac1a,\frac1b,\frac1c,\frac1d.\,.$ ebenso entsteht wie $S$ aus $a,b,c,d\ldots$, so ist offenbar $S^{-n}=\pm\frac{T^{m+n-2}}{abcd\ldots}$. Auf diese Weise ist also dieser Fall auf den vorhergehenden zurückgeführt, und es ergibt sich
\[
S^{-1}=\pm\frac1{abcd\ldots},\qquad S^{-2}=\pm\frac{\frac1a+\frac1b+\frac1c+\frac1d+.\,.}{abcd\ldots},
\]
$S^{-3}$ ist gleich dem Produkt aus $\pm\frac1{abcd\ldots}$ und der Summe aller Produkte aus je zwei der Größen $\frac1a,\frac1b,\frac1c,\frac1d\ldots$, verschiedenen oder gleichen, usw.
\InterpolationArticle{2}
Wir wenden die vorhergehende Untersuchung auf den Fall an, dass den Größen $a,b,c,d$ imaginäre Werte gegeben werden. So gelangen wir sehr leicht zu einigen bemerkenswerten Beziehungen, deren Behandlung nach einer anderen Methode größere Schwierigkeiten bereiten würde. Es sei $E$ die Basis der natürlichen Logarithmen, $i$ die imaginäre Größe $\BareRoot{-1}$; anstelle der reellen Größen $a,b,c\ldots$ betrachten wir die imaginären Größen $E^{ia},E^{ib},E^{ic},E^{id}\ldots$ und $E^{-ia},E^{-ib},E^{-ic},E^{-id}\ldots$ und setzen
\[
\begin{aligned}
&\frac{E^{ina}}{(E^{ia}-E^{ib})(E^{ia}-E^{ic})(E^{ia}-E^{id})\ldots}\\
&+\frac{E^{inb}}{(E^{ib}-E^{ia})(E^{ib}-E^{ic})(E^{ib}-E^{id})\ldots}\\
&+\frac{E^{inc}}{(E^{ic}-E^{ia})(E^{ic}-E^{ib})(E^{ic}-E^{id})\ldots}\\
&+\frac{E^{ind}}{(E^{id}-E^{ia})(E^{id}-E^{ib})(E^{id}-E^{ic})\ldots}+\text{usw.}=S^n,\quad\text{und}
\end{aligned}
\]
\[
\begin{aligned}
&\frac{E^{-ina}}{(E^{-ia}-E^{-ib})(E^{-ia}-E^{-ic})(E^{-ia}-E^{-id})\ldots}\\
&+\frac{E^{-inb}}{(E^{-ib}-E^{-ia})(E^{-ib}-E^{-ic})(E^{-ib}-E^{-id})\ldots}\\
&+\frac{E^{-inc}}{(E^{-ic}-E^{-ia})(E^{-ic}-E^{-ib})(E^{-ic}-E^{-id})\ldots}\\
&+\frac{E^{-ind}}{(E^{-id}-E^{-ia})(E^{-id}-E^{-ib})(E^{-id}-E^{-ic})\ldots}+\text{usw.}=T^n
\end{aligned}
\]
\SourceLeaf{278}
\Needspace{14\baselineskip}
Bezeichnet man also die Anzahl der Größen $a,b,c,d\ldots$ mit $m$, so sind $S^{0},S^1,S^2\ldots S^{m-2}$ sowie $T^{0},T^1,T^2\ldots T^{m-2}$ sämtlich $=0$; ferner ist $S^{m-1}=T^{m-1}=1$; $S^m$ ist die Summe der Größen $E^{ia},E^{ib},E^{ic},E^{id}\ldots$; $S^{m+1}$ die Summe aller Produkte aus je zwei verschiedenen oder gleichen; $S^{m+2}$ die Summe der Produkte aus je dreien usw. Ebenso sind die Werte der Summen $T^m,T^{m+1},T^{m+2}$ usw. aus den Größen $E^{-ia},E^{-ib},E^{-ic},E^{-id}\ldots$ zu bilden.

\Needspace{21\baselineskip}
Da nun bekanntlich $E^{ix}+E^{-ix}=2\cos x$, $E^{ix}-E^{-ix}=2i\sin x$ gilt, erkennt man leicht, dass der Wert des Ausdrucks $\frac12(S^n+T^n)$, der für $n=0,1,2\ldots m-2$ $=0$, für $n=m-1$ dagegen $=1$ ist, für $n=m$
\[
=\cos a+\cos b+\cos c+\cos d\,.\,.\,.\,.
\]
wird; ebenso wird $\frac12(S^{m+1}+T^{m+1})$ die Summe der Kosinus aller Winkel, die durch Addition von \textit{je zwei} verschiedenen oder gleichen der Winkel $a,b,c,d.\,.$ entstehen; $\frac12(S^{m+2}+T^{m+2})$ wird die Summe der Kosinus aller Winkel, die durch Addition von \textit{je drei} derselben Winkel entstehen, usw. Ebenso ist $\frac{S^n-T^n}{2i}=0$ für $n=0,1,2\ldots m-1$; ferner $=\sin a+\sin b+\sin c+\sin d+.\,.$ für $n=m$; und ebenso ist $\frac{S^{m+1}-T^{m+1}}{2i}$ die Summe der Sinus aller Winkel, die durch Addition von je zwei verschiedenen oder gleichen der Winkel $a,b,c,d\ldots$ entstehen; $\frac{S^{m+2}-T^{m+2}}{2i}$ die Summe der Sinus aller Winkel, die durch Kombination von je drei derselben Winkel entstehen, usw.

Wir betrachten nun die Glieder der Summen $S^n,T^n$ näher. Es ist
\[
\begin{aligned}E^{ia}-E^{ib}&=E^{\frac12i(a+b)}(E^{\frac12i(a-b)}-E^{\frac12i(b-a)})\\
&=2iE^{\frac12i(a+b)}\sin\tfrac12(a-b)\end{aligned}
\]
ebenso
\[
E^{ia}-E^{ic}=2iE^{\frac12i(a+c)}\sin\tfrac12(a-c)\quad\text{usw.}
\]
Daher wird der Nenner des ersten Gliedes in $S^n$
\[
=(2i)^{m-1}E^{\frac12i(b+c+d\ldots+(m-1)a)}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots
\]
und, mit der Setzung $a+b+c+d+\ldots=s$, dieses Glied selbst
\[
=\frac{E^{i((n+1-\frac12m)a-\frac12s)}}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
In gleicher Weise gilt
\[
E^{-ia}-E^{-ib}=-2iE^{-\frac12i(a+b)}\sin\tfrac12(a-b)
\]
woraus schließlich das erste Glied der Summe $T^n$ hervorgeht als
\SourceLeaf{279}
\[
=\frac{\pm E^{-i((n+1-\frac12m)a-\frac12s)}}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
\Needspace{24\baselineskip}
wobei das obere oder untere Zeichen gilt, je nachdem, ob $m$ ungerade oder gerade ist. Indem wir dies zum ersten Glied der Summe $S^n$ addieren oder davon subtrahieren, schließen wir \textit{erstens}, dass bei ungeradem $m$ das erste Glied der Summe $\frac12(S^n+T^n)$
\[
=\frac{\cos((n+1-\frac12m)a-\frac12s)}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
und das erste Glied der Summe $\frac{S^n-T^n}{2i}$
\[
=\frac{\sin((n+1-\frac12m)a-\frac12s)}{(2i)^{m-1}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
\textit{zweitens}, dass bei geradem $m$ das erste Glied der Summe $\frac12(S^n+T^n)$
\[
=\frac{\sin((n+1-\frac12m)a-\frac12s)}{2^{m-1}i^{m-2}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
und das erste Glied der Summe $\frac{S^n-T^n}{2i}$
\[
=\frac{-\cos((n+1-\frac12m)a-\frac12s)}{2^{m-1}i^{m-2}\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}
\]
wird. Die folgenden Glieder der Ausdrücke $\frac12(S^n+T^n)$, $\frac{S^n-T^n}{2i}$ sind offenbar dem ersten vollständig analog und gehen daraus allein durch Vertauschung des Zeichens $a$ mit $b,c,d\ldots$ hervor. Bezeichnen wir nun mit $k$ einen beliebigen Winkel und setzen wir $n+1-\frac12m=\lambda$, so gelangen wir mithilfe der Formeln
\[
\begin{aligned}
\cos(\lambda a+k)&=\cos(k+\tfrac12s)\cos(\lambda a-\tfrac12s)\\&\qquad-\sin(k+\tfrac12s)\sin(\lambda a-\tfrac12s)\\
\sin(\lambda a+k)&=\cos(k+\tfrac12s)\sin(\lambda a-\tfrac12s)\\&\qquad+\sin(k+\tfrac12s)\cos(\lambda a-\tfrac12s)
\end{aligned}
\]
\Needspace{24\baselineskip}
ohne Schwierigkeit zur Summation folgender Reihen
\[
\begin{aligned}
&\frac{\cos(\lambda a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}\\
&+\frac{\cos(\lambda b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\ldots}\\
&+\frac{\cos(\lambda c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\ldots}\\
&+\frac{\cos(\lambda d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\ldots}+\text{usw.}=U^\lambda
\end{aligned}
\]
und
\SourceLeaf{280}
\[
\begin{aligned}
&\frac{\sin(\lambda a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\ldots}\\
&+\frac{\sin(\lambda b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\ldots}\\
&+\frac{\sin(\lambda c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\ldots}\\
&+\frac{\sin(\lambda d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\ldots}+\text{usw.}=V^\lambda.
\end{aligned}
\]
\Needspace{27\baselineskip}
\begin{center}\textit{Erster Fall: $m$ ist ungerade.}\end{center}
In diesem Fall ist für $\lambda$ keine ganze Zahl, sondern eine um den Bruch $\frac12$ vermehrte ganze Zahl erforderlich, also die Hälfte einer ungeraden Zahl. Die \textit{negativen} Werte von $\lambda$ brauchen nicht betrachtet zu werden, da $\cos(-\lambda a+k)=\cos(\lambda a-k)$ und $\sin(-\lambda a+k)=-\sin(\lambda a-k)$ gilt und daher die Summation für einen negativen Wert aus derjenigen für den entgegengesetzten positiven Wert allein durch Änderung von $k$ in $-k$ unmittelbar folgt. Diese Bemerkung gilt offenbar auch im folgenden Fall. Nun erkennt man leicht, dass für $n=0,1,\ldots m-2$, also für $\lambda=-\frac12m+1,-\frac12m+2,\ldots\frac12m-1$ oder, wenn wir die negativen Werte weglassen, für $\lambda=\frac12,\frac32,\frac52\ldots\frac12m-1$ sowohl $U^\lambda=0$ als auch $V^\lambda=0$ gilt; ferner gelten die Beziehungen
\[
\begin{aligned}
U^{\frac12m}&=(2i)^{m-1}\cos(\tfrac12s+k),\\V^{\frac12m}&=(2i)^{m-1}\sin(\tfrac12s+k)\\
U^{\frac12m+1}&=(2i)^{m-1}\{\cos(\tfrac12s+k+a)+\cos(\tfrac12s+k+b)\\&\qquad+\cos(\tfrac12s+k+c)\\
&\qquad+\cos(\tfrac12s+k+d)+\text{usw.}\}\\
V^{\frac12m+1}&=(2i)^{m-1}\{\sin(\tfrac12s+k+a)+\sin(\tfrac12s+k+b)\\&\qquad+\sin(\tfrac12s+k+c)\\
&\qquad+\sin(\tfrac12s+k+d)+\text{usw.}\}
\end{aligned}
\]
$U^{\frac12m+2}$ oder $V^{\frac12m+2}$ ist gleich dem Produkt aus $(2i)^{m-1}$ und der Summe der Kosinus oder Sinus aller Winkel, die entstehen, wenn $\frac12s+k$ zu je zwei verschiedenen oder gleichen der Winkel $a,b,c,d\ldots$ addiert wird; $U^{\frac12m+3}$ oder $V^{\frac12m+3}$ ist gleich dem Produkt aus $(2i)^{m-1}$ und der Summe der Kosinus oder Sinus aller Winkel, die entstehen, wenn $\frac12s+k$ zu je drei derselben Winkel addiert wird, usw. Übrigens braucht kaum daran erinnert zu werden, dass eine Potenz der imaginären Größe $i$ bei einem Exponenten, der das Doppelte einer geraden Zahl ist, $=+1$ wird, bei einem Exponenten, der das Doppelte einer ungeraden Zahl ist, dagegen $=-1$.
\Needspace{24\baselineskip}
\begin{center}\textit{Zweiter Fall: $m$ ist gerade.}\end{center}
In diesem Fall muss $\lambda$ eine ganze Zahl sein, und für $\lambda=0,1,2\ldots\frac12m-1$ gilt sowohl $U^\lambda=0$ als auch $V^\lambda=0$. Ferner gelten die Beziehungen
\SourceLeaf{281}
\[
\begin{aligned}
U^{\frac12m}&=2^{m-1}i^{m-2}\sin(\tfrac12s+k),\\
V^{\frac12m}&=-2^{m-1}i^{m-2}\cos(\tfrac12s+k);\\
U^{\frac12m+1}&=2^{m-1}i^{m-2}\{\sin(\tfrac12s+k+a)+\sin(\tfrac12s+k+b)\\&\qquad+\sin(\tfrac12s+k+c)\\
&\qquad+\sin(\tfrac12s+k+d)+\text{usw.}\}\\
V^{\frac12m+1}&=-2^{m-1}i^{m-2}\{\cos(\tfrac12s+k+a)+\cos(\tfrac12s+k+b)\\&\qquad+\cos(\tfrac12s+k+c)\\
&\qquad+\cos(\tfrac12s+k+d)+\text{usw.}\}
\end{aligned}
\]
$U^{\frac12m+2},U^{\frac12m+3}$ usw. sind gleich dem Produkt aus $2^{m-1}i^{m-2}$ und der Summe der Sinus aller Winkel, die entstehen, wenn $\frac12s+k$ zu je zwei, drei usw. verschiedenen oder gleichen der Winkel $a,b,c\ldots$ addiert wird; $V^{\frac12m+2},U^{\frac12m+3}$ usw. sind gleich dem Produkt aus $-2^{m-1}i^{m-2}$ und der Summe der Kosinus aller Winkel, die entstehen, wenn $\frac12s+k$ zu je zwei, drei usw. derselben Winkel addiert wird.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.35}
\InterpolationArticle{3}
Es sei $X$ eine Funktion der Unbestimmten $x$ von der Form
\[
\alpha+\beta x+\gamma xx+\delta x^3+\text{usw.}
\]
die nicht bis ins Unendliche fortgesetzt wird, sondern abbricht und nicht über das Glied mit $x^{m-1}$ hinausgeht, sodass die Anzahl der Koeffizienten nicht größer als $m$ ist. Sind dann für $m$ verschiedene Werte von $x$, nämlich $a,b,c,d\ldots$, die entsprechenden Werte von $X$ bekannt, nämlich $=A,B,C,D\ldots$, so lässt sich daraus der Wert von $X$, der einem beliebigen anderen Wert von $x$ entspricht, auf folgende Weise übersichtlich ermitteln. Es sei $t$ der neue Wert von $x$ und $T$ der entsprechende Wert von $X$, sodass die folgenden $m+1$ Gleichungen gelten
\[
\begin{aligned}
A&=\alpha+\beta a+\gamma aa+\delta a^3+\ldots\\
B&=\alpha+\beta b+\gamma bb+\delta b^3+\ldots\\
C&=\alpha+\beta c+\gamma cc+\delta c^3+\ldots\\
D&=\alpha+\beta d+\gamma dd+\delta d^3+\ldots\\
&\text{usw.}\\
T&=\alpha+\beta t+\gamma tt+\delta t^3+\ldots
\end{aligned}
\]
\endgroup
\par
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{282}
Man multipliziere diese Gleichungen der Reihe nach mit
\[
\begin{gathered}
\frac{1}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.\,.}(a-t)}\\[4pt]
\frac{1}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.\,.}(b-t)}\\[4pt]
\frac{1}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.\,.}(c-t)}\\[4pt]
\frac{1}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.\,.}(d-t)}\\
\text{usw.}\\
\frac{1}{(t-a)(t-b)(t-c)\mathinner{.\,.\,.\,.}}
\end{gathered}
\]
und addiere die Produkte, sodass sich ergibt
\[
\begin{aligned}
&\frac{A}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}(a-t)}\\
&{}+\frac{B}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}(b-t)}\\
&{}+\frac{C}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}(c-t)}\\
&{}+\frac{D}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}(d-t)}\\
&{}+\text{usw.}\\
&{}+\frac{T}{(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}=W
\end{aligned}
\]
Aus Artikel 1, wo $m$ dasselbe bezeichnete, was für uns hier $m+1$ ist, folgt dann leicht $W=0$; durch Multiplikation mit $(t-a)(t-b)(t-c)\mathinner{.\,.\,.}$ ergibt sich daher
\[
\begin{aligned}
T={}&\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}A\\
&{}+\frac{(t-a)(t-c)(t-d)\mathinner{.\,.\,.}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}}B\\
&{}+\frac{(t-a)(t-b)(t-d)\mathinner{.\,.\,.}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}}C\\
&{}+\frac{(t-a)(t-b)(t-c)\mathinner{.\,.\,.}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}}D\\
&{}+\text{usw.}
\end{aligned}
\]
\InterpolationArticle{4}
Die im vorhergehenden Artikel gefundene Formel ist so beschaffen, dass ohne jede Rechnung unmittelbar erkennbar ist: Wird für $t$ eine der Größen $a,b,c,d\mathinner{.\,.}$ eingesetzt, so ergibt sich der
entsprechende Wert $A,B,C,D\mathinner{.\,.}$. Nicht nur in dieser Hinsicht empfiehlt sie sich: Für den praktischen Gebrauch ist sie sicherlich bei Weitem die bequemste, wenigstens wenn nur ein ein\SourceLeaf{283}%
ziger Wert von $X$ aus den gegebenen Werten zu berechnen ist. Sind mehrere
zu ermitteln, so kann mitunter die folgende Umformung unserer Formel
vorzuziehen sein
\[
\begin{aligned}
T={}&A+(t-a)\left(\frac{A}{a-b}+\frac{B}{b-a}\right)\\
&{}+(t-a)(t-b)\left(\frac{A}{(a-b)(a-c)}+\frac{B}{(b-a)(b-c)}+\frac{C}{(c-a)(c-b)}\right)\\
&{}+(t-a)(t-b)(t-c)\left(\frac{A}{(a-b)(a-c)(a-d)}+\frac{B}{(b-a)(b-c)(b-d)}\right.\\
&\qquad\left.{}+\frac{C}{(c-a)(c-b)(c-d)}+\frac{D}{(d-a)(d-b)(d-c)}\right)\\
&{}+\text{usw.}
\end{aligned}
\]
(Sie lässt sich aus der Formel von Artikel 3 sehr leicht herleiten, wenn man sich die Anzahl der Größen
$a,b,c,d\mathinner{.\,.\,.}$ von der einen $a$ zu den beiden $a,b$, dann zu den drei $a,b,c$ usw. allmählich wachsend denkt
und jeden auf diese Weise entstehenden Wert von $T$ vom folgenden subtrahiert.)
Man bezeichne die Koeffizienten wie folgt:
\[
\begin{gathered}\frac{A}{a-b}+\frac{B}{(b-a)},\quad
\frac{A}{(a-b)(a-c)}+\frac{B}{(b-a)(b-c)}+\frac{C}{(c-a)(c-b)}\text{ usw.}\\
=A^{\prime},\ A^{\prime\prime}\text{ usw.}\end{gathered}
\]
\Needspace{23\baselineskip}
Ferner bezeichne $B^{\prime},B^{\prime\prime}$ usw. das, was aus $A^{\prime},A^{\prime\prime}$ usw. entsteht, wenn für $a,b,c\mathinner{.\,.\,.}$
der Reihe nach $b,c,d\mathinner{.\,.\,.}$ und für $A,B,C\mathinner{.\,.\,.}$ der Reihe nach $B,C,D\mathinner{.\,.\,.}$ geschrieben wird; ebenso bezeichne $C^{\prime},C^{\prime\prime}$ usw. das, was aus $A^{\prime},A^{\prime\prime}$ usw. entsteht, wenn für $a,b,c\mathinner{.\,.\,.}$ der Reihe nach $c,d,e\mathinner{.\,.\,.}$ und für $A,B,C\mathinner{.\,.\,.}$ der Reihe nach $C,D,E\mathinner{.\,.\,.}$ eingesetzt wird, und so weiter. Dann erhalten wir
\[
\begin{array}{lll}
A^{\prime}=\dfrac{A-B}{a-b},&B^{\prime}=\dfrac{B-C}{b-c},&C^{\prime}=\dfrac{C-D}{c-d}\ \mathinner{.\,.\,.}\\[5pt]
A^{\prime\prime}=\dfrac{A^{\prime}-B^{\prime}}{a-c},&B^{\prime\prime}=\dfrac{B^{\prime}-C^{\prime}}{b-d},&C^{\prime\prime}=\dfrac{C^{\prime}-D^{\prime}}{c-e}\ \mathinner{.\,.\,.}\\[5pt]
A^{\prime\prime\prime}=\dfrac{A^{\prime\prime}-B^{\prime\prime}}{a-d},&B^{\prime\prime\prime}=\dfrac{B^{\prime\prime}-C^{\prime\prime}}{b-e},&C^{\prime\prime\prime}=\dfrac{C^{\prime\prime}-D^{\prime\prime}}{c-f}\ \mathinner{.\,.\,.}\\
\text{usw.}&&
\end{array}
\]
und
\[\begin{aligned}
T&=A+A^{\prime}(t-a)+A^{\prime\prime}(t-a)(t-b)\\&+A^{\prime\prime\prime}(t-a)(t-b)(t-c)+\mathinner{.\,.}
\end{aligned}\]
Die Anzahl der hier zu berechnenden Größen $A^{\prime},B^{\prime},C^{\prime}$ usw. beträgt $m-1$, die Anzahl der
Größen $A^{\prime\prime},B^{\prime\prime},C^{\prime\prime}$ usw. beträgt $m-2$ und so weiter.
\InterpolationArticle{5}
Auch die folgende Änderung der Formel von Artikel 3 lässt sich
mit Nutzen anwenden. Es sei $\mathfrak{X}$ eine beliebige ganzrationale Funktion der Unbestimmten $x$, jedoch nicht über den
\SourceLeaf{284}
$m-1^{\mathrm{ten}}$ Grad hinausgehend; ferner seien $\mathfrak{A},\mathfrak{B},\mathfrak{C}.\mathfrak{D}\mathinner{.\,.\,.\,.}\mathfrak{T}$ ihre Werte für $x=a,b,c,d\mathinner{.\,.\,.}t$
der Reihe nach. Dann gilt nach Artikel 1
\[
\begin{aligned}
0={}&\frac{\mathfrak{A}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}(a-t)}\\
&{}+\frac{\mathfrak{B}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}(b-t)}\\
&{}+\frac{\mathfrak{C}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}(c-t)}\\
&{}+\frac{\mathfrak{D}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}(d-t)}\\
&{}+\text{usw.}\\
&{}+\frac{\mathfrak{T}}{(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}
\end{aligned}
\]
Hieraus lässt sich leicht herleiten
\[
\begin{aligned}
T={}&\mathfrak{T}\\
&{}+\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}(A-\mathfrak{A})\\
&{}+\frac{(t-a)(t-c)(t-d)\mathinner{.\,.\,.}}{(b-a)(b-c)(b-d)\mathinner{.\,.\,.}}(B-\mathfrak{B})\\
&{}+\frac{(t-a)(t-b)(t-d)\mathinner{.\,.\,.}}{(c-a)(c-b)(c-d)\mathinner{.\,.\,.}}(C-\mathfrak{C})\\
&{}+\frac{(t-a)(t-b)(t-c)\mathinner{.\,.\,.}}{(d-a)(d-b)(d-c)\mathinner{.\,.\,.}}(D-\mathfrak{D})\\
&{}+\text{usw.}
\end{aligned}
\]
\Needspace{12\baselineskip}
Wird die Funktion $\mathfrak{X}$ so gewählt, dass sie die Werte der Funktion $X$, nämlich $A,B,C,D\mathinner{.\,.\,.}$,
annähernd darstellt, so gewinnen wir den Vorteil, dass die Koeffizienten
$\frac{(t-b)(t-c)(t-d)\mathinner{.\,.\,.}}{(a-b)(a-c)(a-d)\mathinner{.\,.\,.}}$ usw.
nur mit kleinen Größen zu multiplizieren sind. Für $\mathfrak{X}$ kann auch eine konstante Größe
angenommen werden, zum Beispiel eine der Größen $A,B,C,D\mathinner{.\,.\,.}$; in diesem Fall fällt ein Glied aus dem Wert von
$T$ weg. Oder $\mathfrak{X}$ kann so bestimmt werden, dass zwei oder mehr dieser Größen
durch $\mathfrak{X}$ dargestellt werden; dann fallen ebenso viele Glieder aus $T$ weg.
\InterpolationArticle{6}
Das Vorhergehende beruht auf der Voraussetzung, dass die Funktion $X$ nicht über die Potenz
$x^{m-1}$ hinausgeht oder dass die $m^{\mathrm{te}}$ Differenz zusammen mit den höheren Differenzen verschwindet; in
diesem Fall ist die Interpolationsmethode streng richtig. Trifft aber jene Voraussetzung
nicht zu, so zielt die Interpolation nur darauf, anstelle der Funktion $X$ die \textit{einfachste} Funktion zu finden, die den vorgegebenen Werten $A,B,C,D\mathinner{.\,.\,.}$ genügt. Damit wir nun
den Fehler beurteilen können, der durch die vernachlässigten höheren Differenzen entsteht,
\SourceLeaf{285}
seien die Glieder in \(X\) nach der Potenz \(x^{m-1}\) die folgenden: \(\mu x^m+\nu x^{m+1}+\text{usw.}\). Somit gilt in Artikel 3
nicht \(W=0\), sondern, wie aus Artikel 1 folgt, \(W=\mu+\nu(a+b+c+d+\mathinner{.\,.\,.}+t)+\text{usw.}\)
Daher muss zu dem dort angegebenen Wert von \(T\) noch Folgendes hinzugefügt werden
\[
(t-a)(t-b)(t-c)(t-d)\mathinner{.\,.\,.}\times\{\mu+\nu(a+b+c+d+\mathinner{.\,.\,.}+t)+\text{usw.}\}
\]

\endgroup

\expandafter\def\csname HistoricalNoteText23\endcsname{Zur Kontrolle der Rechnung dient die aus Artikel 5 leicht herzuleitende Bemerkung, dass die Summe dieser Koeffizienten \(=1\) sein muss.}

\expandafter\def\csname HistoricalNoteText24\endcsname{Unter Hinzufügung derselben Einschränkung, die wir in Artikel 10 angegeben haben.}

\InterpolationArticle{7}
Der in der Praxis häufigste Fall liegt vor, wenn \(a,b,c,d\mathinner{.\,.\,.}\) eine arithmetische Folge bilden. Setzt man den Abstand \(=1\), sodass \(b=a+1,\ c=a+2\)
usw. gilt, so wird die Formel von Artikel 4 zu
\[
\begin{aligned}
T={}&A\\
&+(t-1)(B-A)\\
&+(t-1)(t-2)\left(\frac{C-2B+A}{2}\right)\\
&+(t-1)(t-2)(t-3)\left(\frac{D-3C+3B-A}{6}\right)\\
&+\text{usw.}
\end{aligned}
\]
oder
\[\begin{aligned}
T&=A+A^{\prime}(t-1)+A^{\prime\prime}(t-1)(t-2)\\&+A^{\prime\prime\prime}(t-1)(t-2)(t-3)+\mathinner{.\,.}
\end{aligned}\]
wobei \(A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}\) usw. nach dem folgenden Algorithmus berechnet werden
\[
\begin{array}{lll}
A^{\prime}=B-A,&B^{\prime}=C-B,&C^{\prime}=D-C\quad\text{usw.}\\
2A^{\prime\prime}=B^{\prime}-A^{\prime},&2B^{\prime\prime}=C^{\prime}-B^{\prime},&2C^{\prime\prime}=D^{\prime}-C^{\prime}\quad\text{usw.}\\
3A^{\prime\prime\prime}=B^{\prime\prime}-A^{\prime\prime},&3B^{\prime\prime\prime}=C^{\prime\prime}-B^{\prime\prime},&3C^{\prime\prime\prime}=D^{\prime\prime}-C^{\prime\prime}\quad\text{usw.}
\end{array}
\]
usw. Diese Formel stimmt mit der üblichen Interpolationsformel durch Differenzen vollständig überein.

\Needspace{42\baselineskip}
\InterpolationArticle{8}
Sind für genügend viele Werte von \(x\), die in der arithmetischen Folge
\(a,a+1,a+2\mathinner{.\,.\,.}\) fortschreiten, die entsprechenden Werte der Funktion \(X\) bekannt, sodass eine Folge von \(m\)
aufeinanderfolgenden Werten von \(x\) nach Belieben zur Berechnung von \(T\) gewählt werden kann:
so entsteht die Frage, \emph{welche} Werte für diesen Zweck am besten vorzuziehen sind, wenn wir weder mehr als \(m\) verwenden noch über die \(m-1^{\mathrm{te}}\) Differenz hinausgehen wollen?
\SourceLeaf{286}
Offenbar ist dies so zu entscheiden, dass der aus der Differenz \(m^{\mathrm{ten}}\) Ordnung entstehende Fehler
möglichst klein wird; dieser Fehler ist
\[
=(t-a)(t-a-1)(t-a-2)\mathinner{.\,.\,.\,.}(t-a-m+1)\frac{\Delta}{1.2.3\mathinner{.\,.\,.} m}
\]
wenn die zu \(x=a,a+1,a+2,\mathinner{.\,.\,.} a+m-1\) gehörigen Glieder verwendet werden, oder
\[
=(t-a-1)(t-a-2)(t-a-3)\mathinner{.\,.\,.\,.}(t-a-m)\frac{\Delta}{1.2.3\mathinner{.\,.\,.} m}
\]
wenn die zu \(x=a+1,a+2,a+3,\mathinner{.\,.\,.} a+m\) gehörigen Glieder verwendet werden, oder
\[
=(t-a+1)(t-a)(t-a-1)\mathinner{.\,.\,.}(t-a-m+2)\frac{\Delta}{1.2.3\mathinner{.\,.\,.\,.}m}
\]
wenn die zu \(x=a-1,a,a+1,\mathinner{.\,.\,.} a+m-2\) gehörigen Glieder verwendet werden, wobei
\(\Delta\) die Differenz \(m^{\mathrm{ten}}\) Ordnung bezeichnet, die hier, da die Differenzen höherer Ordnungen
unberücksichtigt bleiben, als konstant angesehen werden kann. Sind also die \(m\) Glieder,
die zu \(x=a,a+1,a+2,\mathinner{.\,.\,.} a+m-1\) gehören, die geeignetsten, so muss von jenen
drei Ausdrücken der erste der kleinste sein und somit ohne Rücksicht auf das Vorzeichen \(t-a<\)
oder wenigstens nicht \(>t-a-m\) gelten, ebenso \(t-a+1>\) oder wenigstens nicht \(<t-a-m+1\).
Aus der ersten Bedingung folgt leicht, dass \(t-a-m\) eine negative Größe sein muss, die zwischen \(-\frac12m\) und \(-\infty\) liegt; daher liegt \(t-a\) zwischen \(+\frac12m\) und \(-\infty\). Aus
der zweiten Bedingung dagegen folgt, dass \(t-a+1\) eine positive Größe ist und zwischen \(\frac12m\) und
\(+\infty\) liegt; folglich liegt \(t-a\) zwischen \(\frac12m-1\) und \(\frac12m\). Hieraus folgt: Ist \(m\) eine gerade Zahl, so sind die zur Interpolation zu verwendenden Werte so zu wählen, dass
die erste Hälfte auf der einen, die zweite auf der anderen Seite des gesuchten Gliedes liegt. Ist dagegen
\(m\) ungerade, so sind diejenigen Glieder zu wählen, deren mittleres dem gesuchten möglichst nahe liegt.
Liegt in diesem Fall \(t\) genau in der Mitte zwischen zwei aufeinanderfolgenden Werten von \(x\), so macht es hinsichtlich des Fehlers aus der vernachlässigten Differenz \(m^{\mathrm{ten}}\) Ordnung im Allgemeinen keinen Unterschied, ob das dem gesuchten vorangehende oder das ihm folgende Glied als mittleres
der zu verwendenden Glieder gewählt wird.

\InterpolationArticle{9}
\emph{Beispiele.} I. Es sei \(\log.\sin 24^{0}30^{\prime}\) zu bestimmen, wenn die Logarithmen der Sinus für jeden einzelnen Grad vorliegen, wobei die vierten und höheren Differenzen vernachlässigt werden. In
diesem Fall verwenden wir also nach den Regeln des vorhergehenden Artikels die Logarithmen der Sinus
der Bögen \(23^{0},24^{0},25^{0},26^{0}\). Bezeichnen wir diese mit \(A,B,C,D\), so ergibt sich nach der Formel von Artikel 3 der gesuchte Logarithmus
\SourceLeaf{287}
\[
=-\frac{1}{16}A+\frac{9}{16}B+\frac{9}{16}C-\frac{1}{16}D
\]
\Needspace{11\baselineskip}
dessen Zahlenwert sich aus
\[
\begin{aligned}
A&=9{,}5918780\\
B&=9{,}6093133\\
C&=9{,}6259483\\
D&=9{,}6418420
\end{aligned}
\]
als \(9{,}6177271.5\) ergibt; die Tafeln geben \(9{,}6177270\).

Hätten wir hier anstelle von \(\log.\sin 23^{0}\) den Logarithmus von \(\sin 27^{0}=E=9{,}6570468\) verwendet, so hätte die Formel
\[
+\frac{5}{16}B+\frac{15}{16}C-\frac{5}{16}D+\frac{1}{16}E
\]
den Wert \(9{,}6177267\,.\,375\) ergeben.

Die Formel des vorhergehenden Artikels gibt für diesen Fall den aus der vernachlässigten vierten Differenz
\(\Delta\) entstehenden Fehler als \(=\frac{3}{128}\Delta\), wenn \(A,B,C,D\), dagegen als \(=-\frac{5}{128}\Delta\), wenn \(B,C,D\)\raisebox{-0.3ex}{:}\,\(E\) verwendet werden; dieser Fehler ist zum berechneten Wert zu addieren. In unserem Beispiel gilt
\(\Delta=-0{,}0000066\); die daraus berechnete Korrektur bringt beide Rechnungen mit den Tafeln in Übereinstimmung.

II. Es sei die Zeit des Neumonds am 16. Juni 1806 aus den Längen der Sonne und des Mondes für
die einzelnen Tage zu berechnen, wobei die Differenzen bis einschließlich zur vierten
zu berücksichtigen sind. In den Pariser Ephemeriden stehen für den wahren Mittag des Ortes die folgenden Werte

\begin{center}
\begin{tabular}{r@{\qquad}rrr@{\qquad}rrr}
&\multicolumn{3}{c}{Sonnenlänge}&\multicolumn{3}{c}{Mondlänge}\\
1806 Juni 14&\(82^{0}\)&\(39^{\prime}\)&\(12^{\prime\prime}\)&\(53^{0}\)&\(19^{\prime}\)&\(15^{\prime\prime}\)\\
15&83&36&30&67&29&43\\
16&84&33&48&81&59&52\\
17&85&31&7&96&44&9\\
18&86&28&24&111&35&30
\end{tabular}
\end{center}

Hier sind die gegebenen Werte von \(x\) die Differenzen zwischen der Sonnen- und der Mondlänge, die entsprechenden Werte von \(X\) die Zeiten, die vom Mittag des 16. Juni an gezählt werden; gesucht ist der Wert von \(X\), der dem Wert \(x=0\) entspricht. Somit gilt
\SourceLeaf{288}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-29^{0}&19^{\prime}&57^{\prime\prime}&=&-105596^{\prime\prime}&A&=&-2\\
b&=&-16&6&47&=&-58007&B&=&-1\\
c&=&-2&33&56&=&-9236&C&=&0\\
d&=&+11&13&2&=&+40382&D&=&+1\\
e&=&+25&7&6&=&+90426&E&=&+2\\
t&=&0&&&&&&&
\end{array}
\]
\Needspace{23\baselineskip}
Hieraus wird berechnet
\[
\begin{aligned}
\frac{(t-b)(t-c)(t-d)(t-e)}{(a-b)(a-c)(a-d)(a-e)}&=+0{,}0149084\\[5pt]
\frac{(t-a)(t-c)(t-d)(t-e)}{(b-a)(b-c)(b-d)(b-e)}&=-0{,}1050660\\[5pt]
\frac{(t-a)(t-b)(t-d)(t-e)}{(c-a)(c-b)(c-d)(c-e)}&=+0{,}9624567\\[5pt]
\frac{(t-a)(t-b)(t-c)(t-e)}{(d-a)(d-b)(d-c)(d-e)}&=+0{,}1434435\\[5pt]
\frac{(t-a)(t-b)(t-c)(t-d)}{(e-a)(e-b)(e-c)(e-d)}&=-0{,}0157429
\end{aligned}
\]
Werden diese Koeffizienten\HistoricalNote{23} der Reihe nach mit \(-2,-1,0,1,2\) multipliziert, so ist die Summe der Produkte
\(=+0{,}1872069\); der Neumond ist daher am 16. Juni um \(4^{\mathrm h}29^{\prime}34^{\prime\prime}7\) wahrer Pariser
Zeit oder \(4^{\mathrm h}29^{\prime}41^{\prime\prime}4\) mittlerer Zeit; die Connaissance des tems gibt \(4^{\mathrm h}27^{\prime}42^{\prime\prime}\).

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{37\baselineskip}
\InterpolationArticle{10}
Es sei \(X\) eine Funktion des unbestimmten Bogens \(x\) von der Form
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos 2x+\alpha^{\prime\prime\prime}\cos 3x+\text{usw.}\\
&\quad+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\text{usw.}
\end{aligned}
\]
die nicht bis ins Unendliche fortgesetzt wird, sondern mit \(\cos mx\) und \(\sin mx\) abbricht, sodass
die Anzahl der Koeffizienten (Unbekannten) \(2m+1\) beträgt. Für ebenso viele verschiedene Werte von \(x\), nämlich \(a,b,c,d\) usw., seien die entsprechenden Werte der Funktion \(X\) gegeben,
nämlich \(A,B,C,D\mathinner{.\,.\,.}\) (Werte von \(x\), deren Differenz ein ganzer Umfang oder ein Vielfaches davon ist, können hier offenbar nicht als verschieden gelten). Aus
diesen Daten wird eine Formel für den Wert \(T\) gesucht, den die Funktion \(X\) für einen beliebigen anderen
Wert von \(x\), nämlich \(t\), annimmt. Es gelten somit \(2m+2\) Gleichungen
\SourceLeaf{289}
\[
\begin{aligned}
A&=\alpha+\alpha^{\prime}\cos a+\alpha^{\prime\prime}\cos 2a+\alpha^{\prime\prime\prime}\cos 3a+\text{usw.}\\
 &\quad+\beta^{\prime}\sin a+\beta^{\prime\prime}\sin 2a+\beta^{\prime\prime\prime}\sin 3a+\text{usw.}\\
B&=\alpha+\alpha^{\prime}\cos b+\alpha^{\prime\prime}\cos 2b+\alpha^{\prime\prime\prime}\cos 3b+\text{usw.}\\
 &\quad+\beta^{\prime}\sin b+\beta^{\prime\prime}\sin 2b+\beta^{\prime\prime\prime}\sin 3b+\text{usw.}\\
C&=\alpha+\alpha^{\prime}\cos c+\alpha^{\prime\prime}\cos 2c+\alpha^{\prime\prime\prime}\cos 3c+\text{usw.}\\
 &\quad+\beta^{\prime}\sin c+\beta^{\prime\prime}\sin 2c+\beta^{\prime\prime\prime}\sin 3c+\text{usw.}\\
D&=\alpha+\alpha^{\prime}\cos d+\alpha^{\prime\prime}\cos 2d+\alpha^{\prime\prime\prime}\cos 3d+\text{usw.}\\
 &\quad+\beta^{\prime}\sin d+\beta^{\prime\prime}\sin 2d+\beta^{\prime\prime\prime}\sin 3d+\text{usw.}\\
 &\text{usw.}\\
T&=\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos 2t+\alpha^{\prime\prime\prime}\cos 3t+\text{usw.}\\
 &\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin 2t+\beta^{\prime\prime\prime}\sin 3t+\text{usw.}
\end{aligned}
\]
Man multipliziere diese Gleichungen der Reihe nach mit
\[
\begin{gathered}
\frac{1}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[6pt]
\frac{1}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[6pt]
\frac{1}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[6pt]
\frac{1}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
\text{usw.}\\[6pt]
\frac{1}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}}
\end{gathered}
\]
und addiere die Produkte, sodass sich ergibt
\[
\begin{aligned}
&\frac{A}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[6pt]
+{}&\frac{B}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[6pt]
+{}&\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[6pt]
+{}&\frac{D}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
+{}&\text{usw.}\\[6pt]
+{}&\frac{T}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}=W
\end{aligned}
\]
\SourceLeaf{290}
Dann folgt aus Artikel 2, wo $m$ dasselbe war, was hier $2m+2$ ist, sodass der zweite Fall vorliegt, $W=0$; durch Multiplikation mit
\[
\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}
\]
ergibt sich daher
\[
\begin{aligned}
T={}&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}}A\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}}B\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}}C\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\mathinner{.\,.\,.\,.}}
{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}}D\\[5pt]
&+\text{usw.}
\end{aligned}
\]
\Needspace{16\baselineskip}
Da diese Formel ohne Einschränkung für jeden beliebigen Wert von $t$ gilt, ist offenbar, dass nach Entwicklung der Sinusprodukte in den Zählern in Kosinus und Sinus von Vielfachen
der Bögen das Ergebnis und
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\alpha^{\prime\prime\prime}\cos3t+\text{usw.}\\
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\beta^{\prime\prime\prime}\sin3t+\text{usw.}
\end{aligned}
\]
\emph{identisch} sein müssen; dadurch werden die Koeffizienten $\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ usw. bekannt. Ferner ist die Formel für $T$ in der hier angegebenen Gestalt so beschaffen, dass ohne Rechnung unmittelbar erkennbar ist: Wird für $t$ der Reihe nach $a,b,c,d$ usw. eingesetzt, so werden die vorgegebenen Werte $A,B,C,D$
usw. genau angenommen.

\InterpolationArticle{11}

Wäre die Anzahl der gegebenen Werte $A,B,C,D$ usw. um eins kleiner, als
wir vorausgesetzt haben, nämlich $=2m$, so würden sie nicht zur Bestimmung der $2m+1$ unbekannten Koeffizienten ausreichen, sofern nicht eine Beziehung zwischen ihnen bekannt wäre. In diesem Fall kann also der allgemeine Ausdruck für $T$ nur so angegeben werden, dass er eine unbekannte Konstante enthält. Die Überlegungen des vorhergehenden Artikels lassen sich hier nicht anwenden, da die Summe $W=0$, die aus Artikel 2 entnommen wurde, auf der Voraussetzung beruhte, dass die Anzahl der
Größen $A,B\mathinner{.\,.\,.}T$ gerade ist. Die im vorhergehenden Artikel für $T$ gefundene Formel genügt zwar im Allgemeinen den Werten $A,B$ usw., ob ihre Anzahl gerade
oder ungerade ist; bei geringer Aufmerksamkeit erkennt man aber, dass die Entwicklung der Sinusprodukte
in unserem Fall einen Ausdruck ergibt, der dem vorgegebenen nicht ähnelt, sondern die folgende Form hat
\SourceLeaf{291}
\[
\begin{aligned}
&\mathfrak{A}\cos\tfrac12t+\mathfrak{A}^{\prime}\cos\tfrac32t+\mathfrak{A}^{\prime\prime}\cos\tfrac52t+\text{usw.}\\
&\quad+\mathfrak{B}\sin\tfrac12t+\mathfrak{B}^{\prime}\sin\tfrac32t+\mathfrak{B}^{\prime\prime}\sin\tfrac52t+\text{usw.}
\end{aligned}
\]
Für diesen Fall muss daher ein anderer Weg eingeschlagen werden.

Man multipliziere $X$ mit $\cos(\tfrac12x+k)$. Setzt man als letzte Glieder in $X$ die Glieder $\alpha^m\cos mx+\beta^m\sin mx$ an, so ergibt sich
\[
\begin{aligned}
&\alpha\cos(\tfrac12x+k)+\tfrac12\alpha^{\prime}\cos(\tfrac32x+k)\\&\qquad+\tfrac12\alpha^{\prime\prime}\cos(\tfrac52x+k)+\mathinner{.\,.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\alpha^m\cos((m+\tfrac12)x+k)\\
&+\tfrac12\alpha^{\prime}\cos(\tfrac12x-k)+\tfrac12\alpha^{\prime\prime}\cos(\tfrac32x-k)\\&\qquad+\tfrac12\alpha^{\prime\prime\prime}\cos(\tfrac52x-k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\alpha^m\cos((m-\tfrac12)x-k)\\
&\hspace{2em}+\tfrac12\beta^{\prime}\sin(\tfrac32x+k)+\tfrac12\beta^{\prime\prime}\sin(\tfrac52x+k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\beta^m\sin((m+\tfrac12)x+k)\\
&+\tfrac12\beta^{\prime}\sin(\tfrac12x-k)+\tfrac12\beta^{\prime\prime}\sin(\tfrac32x-k)\\&\qquad+\tfrac12\beta^{\prime\prime\prime}\sin(\tfrac52x-k)+\mathinner{.\,.\,.}\\
&\hspace{2.01em}+\tfrac12\beta^m\sin((m-\tfrac12)x-k)
\end{aligned}
\]
Wird nun in diesem Ausdruck für $x$ der Reihe nach $a,b,c,d\mathinner{.\,.\,.\,.}t$ eingesetzt, das
jeweilige Ergebnis mit
\[
\begin{aligned}
&\frac{1}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[1ex]
&\frac{1}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\
&\text{usw.}\\[1ex]
&\frac{1}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
\end{aligned}
\]
multipliziert und die Summe der Produkte $=W$ gesetzt, so folgt aus dem, was wir in Artikel 2
(im ersten Fall, wo $m$ dasselbe war, was hier $2m+1$ ist) angegeben haben, leicht
\[
\begin{aligned}
W={}&\tfrac12(2i)^{2m}\alpha^m\cos(\tfrac12(a+b+c+d+\mathinner{.\,.\,.}+t)+k)\\
&+\tfrac12(2i)^{2m}\beta^m\sin(\tfrac12(a+b+c+d+\mathinner{.\,.\,.}+t)+k)
\end{aligned}
\]
Andererseits gilt
\endgroup
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{292}
\[
\begin{aligned}
W={}&\frac{A\cos(\tfrac12a+k)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(a-t)}\\[5pt]
&+\frac{B\cos(\tfrac12b+k)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(b-t)}\\[5pt]
&+\frac{C\cos(\tfrac12c+k)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}\sin\tfrac12(c-t)}\\[5pt]
&+\frac{D\cos(\tfrac12d+k)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}\sin\tfrac12(d-t)}\\[5pt]
&+\text{usw.}\\[5pt]
&+\frac{T\cos(\tfrac12t+k)}{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}
\end{aligned}
\]
Setzen wir nun die Größe $k$, die völlig beliebig ist, $=-\tfrac12t$,
die Summe dagegen $a+b+c+d+\mathinner{.\,.\,.}=s$ (unter Ausschluss von $t$), so ergibt sich durch Multiplikation mit
$\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}$
\[
\begin{aligned}
T={}&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\mathinner{.\,.\,.\,.}}A\cos\tfrac12(t-a)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\mathinner{.\,.\,.\,.}}B\cos\tfrac12(t-b)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-d)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\mathinner{.\,.\,.\,.}}C\cos\tfrac12(t-c)\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\mathinner{.\,.\,.\,.}}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\mathinner{.\,.\,.\,.}}D\cos\tfrac12(t-d)\\[5pt]
&+\text{usw.}\\[5pt]
&+2^{2m-1}i^{2m}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\mathinner{.\,.\,.}\\[5pt]
&\qquad\times\{\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s\}
\end{aligned}
\]
\Needspace{31\baselineskip}
Zu dieser Formel fügen wir noch einige Bemerkungen hinzu

I. Es gilt $i^{2m}=+1$ oder $-1$, je nachdem, ob $m$ gerade oder ungerade ist.

II. Da die Formel ohne Einschränkung für jeden beliebigen Wert von $t$ gilt, muss sie nach
Entwicklung der Sinusprodukte in Sinus und Kosinus von Vielfachen der Bögen mit der Formel
für $X$, wenn für $x$ der Wert $t$ geschrieben wird, identisch sein, also mit
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\text{usw.}\\[5pt]
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\text{usw.}
\end{aligned}
\]
III. Somit sind alle Koeffizienten $\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ usw. durch die bekannten Größen und die einzige Unbekannte
$\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s$ bestimmt; ist daher
zusätzlich eine Beziehung zwischen ihnen gegeben, so lassen sie sich alle leicht vollständig angeben.
\par\SourceLeaf{293}
\Needspace{14\baselineskip}
IV. Wird dagegen nur ein Ausdruck von derselben Form wie
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\alpha^{\prime\prime}\cos2t+\text{usw.}\\[5pt]
&\quad+\beta^{\prime}\sin t+\beta^{\prime\prime}\sin2t+\text{usw.}
\end{aligned}
\]
gesucht (ob er mit diesem identisch ist oder nicht), der die vorgegebenen Werte
$A,B,C,D$ usw. darstellt, wenn für $t$ der Reihe nach $a,b,c,d$ usw. eingesetzt wird, so wird die Größe
$\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s$ aus einer unbekannten zu einer \emph{beliebigen} Größe, die man, wenn man will, sogar $=0$
setzen darf; tatsächlich ist unsere Formel für $T$ so beschaffen, dass man ihr diese Eigenschaft ohne
Rechnung unmittelbar ansieht.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{40\baselineskip}
\InterpolationArticle{12}
Es lohnt sich, eine Transformation, die derjenigen analog ist, die wir in Artikel 4 erläutert haben,
auch auf die Formeln von Artikel 10 und dem vorangehenden Artikel anzuwenden, wenn dort $\alpha^m\cos\tfrac12s+\beta^m\sin\tfrac12s=0$
gesetzt wird; dadurch lassen sich diese beiden verschiedenen Fälle unter einer einzigen Formel zusammenfassen.
Die Anzahl der Größen $a,b,c,d\mathinner{.\,.\,.}$ wachse daher schrittweise
von einer $a$ auf zwei $a,b$, dann auf drei $a,b,c$ usw.; man entwickle abwechselnd
nach den Artikeln 10 und 11 den Wert, den $t$ unter jeder dieser Voraussetzungen annimmt, und ziehe schließlich
jeden Wert vom unmittelbar folgenden ab, und zwar so:
\[
\begin{aligned}
&A\\[5pt]
&\frac{\sin\tfrac12(t-b)}{\sin\tfrac12(a-b)}A\cos\tfrac12(t-a)\\[5pt]
&+\frac{\sin\tfrac12(t-a)}{\sin\tfrac12(b-a)}B\cos\tfrac12(t-b)\\[5pt]
&\frac{\sin\tfrac12(t-b)\sin\tfrac12(t-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}A\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}B\\[5pt]
&+\frac{\sin\tfrac12(t-a)\sin\tfrac12(t-b)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}C\\[5pt]
&\text{usw.}
\end{aligned}
\]
Hier ist die Differenz zwischen dem ersten und zweiten Wert
\[
=\sin\tfrac12(t-a)\cos\tfrac12(t-b)
\left\{\frac{A}{\sin\tfrac12(a-b)}+\frac{B}{\sin\tfrac12(b-a)}\right\}
\]
Die Differenz zwischen dem zweiten und dritten Wert ist
\[
\begin{aligned}
={}&\sin\tfrac12(t-a)\sin\tfrac12(t-b)\left\{
\frac{A\cos\tfrac12(a-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}\right.\\[5pt]&\qquad\left.
+\frac{B\cos\tfrac12(b-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}\right.\\[5pt]&\qquad\left.
+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}\right\}
\end{aligned}
\]
Setzt man diese Operation weiter fort, so ergibt sich leicht das allgemeine Gesetz. Setzt man nämlich
\SourceLeaf{294}
\[
\begin{aligned}
A^{\prime}={}&\frac{A}{\sin\tfrac12(a-b)}+\frac{B}{\sin\tfrac12(b-a)}\\[5pt]
A^{\prime\prime}={}&\frac{A\cos\tfrac12(a-c)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)}\\[5pt]
&+\frac{B\cos\tfrac12(b-c)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)}\\[5pt]
&+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)}\\[5pt]
A^{\prime\prime\prime}={}&\frac{A}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)}\\[5pt]
&+\frac{B}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)}\\[5pt]
&+\frac{C}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)}\\[5pt]
&+\frac{D}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)}\\[5pt]
\end{aligned}\]
\[\begin{aligned}
A^{\prime\prime\prime\prime}={}&\frac{A\cos\tfrac12(a-e)}{\sin\tfrac12(a-b)\sin\tfrac12(a-c)\sin\tfrac12(a-d)\sin\tfrac12(a-e)}\\[5pt]
&+\frac{B\cos\tfrac12(b-e)}{\sin\tfrac12(b-a)\sin\tfrac12(b-c)\sin\tfrac12(b-d)\sin\tfrac12(b-e)}\\[5pt]
&+\frac{C\cos\tfrac12(c-e)}{\sin\tfrac12(c-a)\sin\tfrac12(c-b)\sin\tfrac12(c-d)\sin\tfrac12(c-e)}\\[5pt]
&+\frac{D\cos\tfrac12(d-e)}{\sin\tfrac12(d-a)\sin\tfrac12(d-b)\sin\tfrac12(d-c)\sin\tfrac12(d-e)}\\[5pt]
&+\frac{E}{\sin\tfrac12(e-a)\sin\tfrac12(e-b)\sin\tfrac12(e-c)\sin\tfrac12(e-d)}
\end{aligned}
\]
usw., so gilt
\[
\begin{aligned}
T={}&A+A^{\prime}\sin\tfrac12(t-a)\cos\tfrac12(t-b)\\[5pt]
&+A^{\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\\[5pt]
&+A^{\prime\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\cos\tfrac12(t-d)\\[5pt]
&+A^{\prime\prime\prime\prime}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\sin\tfrac12(t-d)\\[5pt]
&+A^{\mathrm{V}}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\\[5pt]&\qquad \sin\tfrac12(t-d)\sin\tfrac12(t-e)\cos\tfrac12(t-f)\\[5pt]
&+A^{\mathrm{VI}}\sin\tfrac12(t-a)\sin\tfrac12(t-b)\sin\tfrac12(t-c)\\[5pt]&\qquad \sin\tfrac12(t-d)\sin\tfrac12(t-e)\sin\tfrac12(t-f)\\[5pt]
&+\text{usw.}
\end{aligned}
\]
Diese Reihe ist auf so viele Glieder fortzusetzen, wie Werte der Funktion $X$
gegeben sind.

Die Koeffizienten $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime},A^{\prime\prime\prime\prime}$ usw. lassen sich auch mit dem folgenden Algorithmus berechnen.
Mit $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime},B^{\prime\prime\prime\prime}$ usw. werde bezeichnet, was aus ihnen jeweils wird, wenn
\[
a,\quad A,\quad b,\quad B,\quad c,\quad C,\quad d,\quad D\quad\text{usw.}
\]
der Reihe nach übergehen in
\[
b,\quad B,\quad c,\quad C,\quad d,\quad D,\quad e,\quad E\quad\text{usw.}
\]
Ferner sollen die Übergänge
\[\begin{gathered}
A^{\prime},A^{\prime\prime},A^{\prime\prime\prime},A^{\prime\prime\prime\prime}\text{ usw.}\quad\text{in}\quad C^{\prime},C^{\prime\prime},C^{\prime\prime\prime},C^{\prime\prime\prime\prime}\text{ usw.}\quad
\\[5pt]\text{oder in}\quad D^{\prime},D^{\prime\prime},D^{\prime\prime\prime},D^{\prime\prime\prime\prime}\text{ usw. usw.}
\end{gathered}\]
erfolgen, wenn
\SourceLeaf{295}
\[
a,\ A,\ b,\ B,\ c,\ C,\ d,\ D\quad\text{usw.}
\]
der Reihe nach übergehen in
\[
c,\ C,\ d,\ D,\ e,\ E,\ f,\ F\quad\text{usw.}
\]
oder in
\[
d,\ D,\ e,\ E,\ f,\ F,\ g,\ G\quad\text{usw.}
\]
\hspace*{2em}usw.

Dann gilt
\[\begin{gathered}
A^{\prime}=\frac{A-B}{\sin\tfrac12(a-b)},\\[5pt]
B^{\prime}=\frac{B-C}{\sin\tfrac12(b-c)},\\[5pt]
C^{\prime}=\frac{C-D}{\sin\tfrac12(c-d)}\quad\text{usw.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime}=\frac{A^{\prime}\cos\tfrac12(a-c)-B^{\prime}}{\sin\tfrac12(a-c)},\\[5pt]
B^{\prime\prime}=\frac{B^{\prime}\cos\tfrac12(b-d)-C^{\prime}}{\sin\tfrac12(b-d)}\quad\text{usw.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime\prime}=\frac{A^{\prime\prime}\cos\tfrac12(a-c)+A^{\prime}\sin\tfrac12(a-c)-B^{\prime\prime}}{\sin\tfrac12(a-d)},\\[5pt]
B^{\prime\prime\prime}=\frac{B^{\prime\prime}\cos\tfrac12(b-d)+B^{\prime}\sin\tfrac12(b-d)-C^{\prime\prime}}{\sin\tfrac12(b-e)}\quad\text{usw.}
\end{gathered}\]
\[\begin{gathered}
A^{\prime\prime\prime\prime}=\frac{A^{\prime\prime\prime}\cos\tfrac12(a-e)-B^{\prime\prime\prime}}{\sin\tfrac12(a-e)},\\[5pt]
B^{\prime\prime\prime\prime}=\frac{B^{\prime\prime\prime}\cos\tfrac12(b-f)-C^{\prime\prime\prime}}{\sin\tfrac12(b-f)}\quad\text{usw.}
\end{gathered}\]
\[\begin{gathered}
A^{\mathrm{V}}=\frac{A^{\prime\prime\prime\prime}\cos\tfrac12(a-e)+A^{\prime\prime\prime}\sin\tfrac12(a-e)-B^{\prime\prime\prime\prime}}{\sin\tfrac12(a-f)},\\[5pt]
B^{\mathrm{V}}=\frac{B^{\prime\prime\prime\prime}\cos\tfrac12(b-f)+B^{\prime\prime\prime}\sin\tfrac12(b-f)-C^{\prime\prime\prime\prime}}{\sin\tfrac12(b-g)}\quad\text{usw.}
\end{gathered}\]
\[
A^{\mathrm{VI}}=\frac{A^{\mathrm{V}}\cos\tfrac12(a-g)-B^{\mathrm{V}}}{\sin\tfrac12(a-g)},\qquad
B^{\mathrm{VI}}=\frac{B^{\mathrm{V}}\cos\tfrac12(b-h)-C^{\mathrm{V}}}{\sin\tfrac12(a-h)}\quad\text{usw.}
\]
usw.

Das Bildungsgesetz ist hier hinreichend ersichtlich, wenn man nur beachtet, dass die Zähler in den Werten für $A^{\prime\prime}$, $A^{\prime\prime\prime}$, $A^{\prime\prime\prime\prime}$, $A^{\mathrm{V}}$, $A^{\mathrm{VI}}$ usw. (der Wert für $A^{\prime}$ ist von dieser Regel auszunehmen) abwechselnd aus zwei oder drei Teilen bestehen.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{23\baselineskip}
\InterpolationArticle{13}
\textsc{Satz.}\quad\textit{Ist $X$ eine Funktion des Bogens $x$ von der Form $(F)$}
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos 2x+\alpha^{\prime\prime\prime}\cos 3x+\text{usw.}\\[5pt]
&\phantom{\alpha}+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\text{usw.}
\end{aligned}
\]
\textit{oder von der Form $(G)$}
\[
\begin{aligned}
&\gamma\cos\tfrac12x+\gamma^{\prime}\cos\tfrac32x+\gamma^{\prime\prime}\cos\tfrac52x+\text{usw.}\\[5pt]
&+\delta\sin\tfrac12x+\delta^{\prime}\sin\tfrac32x+\delta^{\prime\prime}\sin\tfrac52x+\text{usw.}
\end{aligned}
\]
\textit{und ist nach Einsetzung von $x=a$ der Wert der Funktion $X$ $=0$, so ist $X$ durch $\sin\tfrac12(x-a)$ teilbar, und der Quotient hat im ersten Fall die Form $G$, im zweiten die Form $F$.}

\textit{Beweis.\quad Erster Fall.}\quad Ersetzt man in der Funktion $X$ jedes Glied $\cos nx$ durch $\cos nx-\cos na$, jedes Glied $\sin nx$ hingegen durch $\sin nx-\sin na$,
\SourceLeaf{296}
und schließlich $\alpha$ durch $\alpha-\alpha$ oder $0$, so heben sich die auf diese Weise hinzugefügten konstanten Glieder offenbar gegenseitig auf, sodass die Funktion $X$ unverändert bleibt. Jedes einzelne Glied von $X$ ist nun durch $\sin\tfrac12(x-a)$ teilbar, nämlich
\[
\begin{aligned}
\frac{\cos nx-\cos na}{\sin\tfrac12(x-a)}
&=-2\sin((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{-}\text{usw.}\\[5pt]
&\phantom{=}{-}2\sin((\tfrac12x+(n-\tfrac12)a)
\end{aligned}
\]
\[
\begin{aligned}
\frac{\sin nx-\sin na}{\sin\tfrac12(x-a)}
&=+2\cos((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac52)x-\tfrac52a)\\[5pt]
&\phantom{=}{+}\text{usw.}\\[5pt]
&\phantom{=}{+}2\cos(\tfrac12x+(n-\tfrac12)a)
\end{aligned}
\]
Beide Koeffizienten lassen sich offenbar auf die Form $G$ bringen; daher ist auch die ganze Funktion $X$ durch $\sin\tfrac12(x-a)$ teilbar, und der Quotient lässt sich auf die Form $G$ bringen. Q.~E.~D.

\Needspace{40\baselineskip}
\textit{Zweiter Fall.}\quad Ersetzt man in der Funktion $X$ jedes Glied $\cos nx$ (wobei $n$ nun nicht wie zuvor eine ganze Zahl, sondern die Hälfte einer ungeraden ganzen Zahl bezeichnet) durch $\cos nx-\cos\tfrac12(x-a)\cos na$, jedes Glied $\sin nx$ hingegen durch $\sin nx-\cos\tfrac12(x-a)\sin na$, so heben sich die Glieder, die auf diese Weise zur Funktion $X$ hinzukommen, offenbar gegenseitig auf, sodass $X$ unverändert bleibt. Jedes einzelne Glied von $X$ ist nun durch $\sin\tfrac12(x-a)$ teilbar, nämlich
\[
\begin{aligned}
\frac{\cos nx-\cos\tfrac12(x-a)\cos na}{\sin\tfrac12(x-a)}\qquad\\[5pt]&=-2\sin((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{-}2\sin((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{-}\text{usw.}\\[5pt]
&\phantom{=}{-}2\sin(x+(n-1)a)\\[5pt]
&\phantom{=}{-}\sin na
\end{aligned}
\]
\[
\begin{aligned}
\frac{\sin nx-\cos\tfrac12(x-a)\sin na}{\sin\tfrac12(x-a)}\qquad\\[5pt]&=+2\cos((n-\tfrac12)x+\tfrac12a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac32)x+\tfrac32a)\\[5pt]
&\phantom{=}{+}2\cos((n-\tfrac52)x+\tfrac52a)\\[5pt]
&\phantom{=}{+}\text{usw.}\\[5pt]
&\phantom{=}{+}2\cos(x+(n-1)a)\\[5pt]
&\phantom{=}{+}\cos na
\end{aligned}
\]
\SourceLeaf{297}
wie sich durch Multiplikation leicht bestätigt. Beide Quotienten haben die Form $F$. Daher ist die ganze Funktion $X$ durch $\sin\tfrac12(x-a)$ teilbar, und der Quotient lässt sich auf die Form $F$ bringen. Q.~E.~D.

\Needspace{32\baselineskip}
\InterpolationArticle{14}
\textsc{Satz.}\quad\textit{Wird eine Funktion $X$ von der Form $F$ oder $G$ für mehrere verschiedene\HistoricalNote{24} Werte von $x$, nämlich $a$, $b$, $c$, $d$ usw., $=0$, so ist sie durch das Produkt}
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\,.
\]
\textit{teilbar, und der Quotient hat dieselbe Form wie $X$ oder die andere Form, je nachdem, ob die Anzahl der Werte $a$, $b$, $c$, $d$ $.\,.\,.\,.$ gerade oder ungerade ist.}

\textit{Beweis.}\quad Man setze $X=X^{\prime}\sin\tfrac12(x-a)$, und $M$ sei der Wert von $X^{\prime}$ für $x=b$. Dann ist $M\sin\tfrac12(b-a)$ der Wert von $X$ für $x=b$; da dieser $=0$ sein muss, gilt notwendig $M=0$. Also ist $X^{\prime}$ durch $\sin\tfrac12(x-b)$ teilbar und aus demselben Grund der daraus entstehende Quotient durch $\sin\tfrac12(x-c)$, und so weiter. Daher ist $X$ teilbar durch das Produkt
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\quad\text{Q.~E.~D.}
\]
Der zweite Teil des Satzes ist so offensichtlich, dass kein Beweis nötig ist.

Im Übrigen ist der umgekehrte Satz ebenso offensichtlich: Ist $X$ durch das Produkt
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\ .\,.\,.\,.
\]
teilbar, so wird sein Wert $=0$, wenn $x$ irgendeiner der Werte $a$, $b$, $c$, $d$ usw. zugewiesen wird.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{37\baselineskip}
\InterpolationArticle{15}
Aus dem vorangehenden Satz folgt: Sind die Werte einer Funktion $X$ von der Form $F$ für $x=a$, $b$, $c$, $d$ usw. der Reihe nach $A$, $B$, $C$, $D$ usw., so muss jede andere ähnliche Funktion des Bogens $x$, die denselben Werten genügt, in der Formel $X+PY$ enthalten sein, wobei wir mit $P$ das Produkt
\[
\sin\tfrac12(x-a)\sin\tfrac12(x-b)\sin\tfrac12(x-c)\sin\tfrac12(x-d)\quad\text{usw.}
\]
bezeichnen, mit $Y$ dagegen eine unbestimmte Funktion des Bogens $x$, die von der Form $F$ oder von der Form
\SourceLeaf{298}
\(G\) ist, je nachdem, ob die Anzahl der Werte \(a,b,c,d\) usw., die wir mit \(\mu\) bezeichnen werden, gerade oder ungerade ist. Wir bemerken nun:

I. In den Artikeln 10, 11 und 12 haben wir gezeigt, wie eine Funktion \(X\) von \(m^{\mathrm{ter}}\) Ordnung bestimmt wird (die also nicht über \(\cos mx\) und \(\sin mx\) hinausgeht), die den \(\mu\) vorgegebenen Werten \(A,B,C,D\) usw. genügt, wobei \(m\) \(=\frac{1}{2}\mu-\frac{1}{2}\) oder \(\frac{1}{2}\mu\) ist, je nachdem, ob \(\mu\) ungerade oder gerade ist. Das Produkt \(P\) ist offenbar von \({\frac{1}{2}\mu}^{\mathrm{ter}}\) Ordnung. Ist daher \(\mu\) ungerade und somit \(Y\) von \({\frac{1}{2}}^{\mathrm{ter}}\) oder höherer Ordnung, so ist \(PY\) mindestens von \({\frac{1}{2}\mu+\frac{1}{2}}^{\mathrm{ter}}\) Ordnung und folglich von höherer Ordnung als \(X\). Daraus folgt, dass andere Funktionen als \(X\), die denselben vorgegebenen Werten genügen, nur von höherer Ordnung sein können. Ist dagegen \(\mu\) gerade, so ist \(PY\) nur dann von \({\frac{1}{2}\mu}^{\mathrm{ter}}\) Ordnung, wenn für \(Y\) eine bestimmte Größe genommen wird; in diesem Fall gibt es also zwar unendlich viele Funktionen von ähnlicher Form und gleicher Ordnung wie \(X\), die denselben Werten genügen, doch sind sie alle in der Form \(X+hP\) enthalten, wobei \(h\) eine bestimmte Größe bezeichnet. Dieselben Folgerungen ergeben sich unmittelbar aus der Methode, mit der wir in den Artikeln 10 und 11 die Funktion \(X\) hergeleitet haben.

\Needspace{26\baselineskip}
II. Ist umgekehrt von anderswoher eine Funktion \(X^{\prime}\) bekannt, die zwar allen vorgegebenen Werten \(A,B,C,D\) usw. genügt, aber von höherer Ordnung ist als nötig, so lässt sich die Funktion \(Y\) so bestimmen, dass \(X^{\prime}+PY\) auf \({\frac{1}{2}\mu-\frac{1}{2}}^{\mathrm{te}}\) oder \({\frac{1}{2}\mu}^{\mathrm{te}}\) Ordnung herabgesetzt wird (je nachdem, ob \(\mu\) ungerade oder gerade ist). Die höchsten Glieder in \(X^{\prime}\) seien \(K\cos nx+L\sin nx\), diejenigen in \(P\) seien \(k\cos\frac{1}{2}\mu x+l\sin\frac{1}{2}\mu x\); als höchste Glieder in \(Y\) nehme man
\[
\rho=-\frac{2(Kk+Ll)}{kk+ll}\cos(n-\tfrac{1}{2}\mu)x
     +\frac{2(Kl-Lk)}{kk+ll}\sin(n-\tfrac{1}{2}\mu)x
\]
Durch Rechnung ergibt sich dann, dass die Koeffizienten von \(\cos nx\) und \(\sin nx\) in \(X^{\prime}+PY\) \(=0\) werden, sofern \(n>\frac{1}{2}\mu\) gilt; ebenso werden aus den höchsten Gliedern der entwickelten Funktion \(X^{\prime}+P\rho\) (die von \({n-1}^{\mathrm{ter}}\) Ordnung sein werden) die nächstniedrigeren Glieder in \(Y\) (von \({n-\frac{1}{2}\mu-1}^{\mathrm{ter}}\) Ordnung) bestimmt. Diese Operation ist so lange zu wiederholen, bis \(X^{\prime}+PY\) auf eine nicht höhere Ordnung als \(\frac{1}{2}\mu\) herabgesetzt ist, also auf \({\frac{1}{2}\mu-\frac{1}{2}}^{\mathrm{te}}\) Ordnung, wenn \(\mu\) ungerade ist, und auf \({\frac{1}{2}\mu}^{\mathrm{te}}\) Ordnung, wenn \(\mu\) gerade ist. Dass sich diese Herabsetzung nicht weiter fortführen lässt, ist ohne Schwierigkeit einzusehen.

\Needspace{46\baselineskip}
III. Im ersten Fall (wenn \(\mu\) ungerade ist) werden wir auf diese Weise also notwendig dieselbe Funktion \(X\) erhalten, die wir nach der oben angegebenen Methode aus den gegebenen Werten \(A,B,C,D\) usw. bestimmt hätten. Im zweiten Fall liefert die eben erläuterte Methode dagegen eine Funktion, die zwar von derselben Ordnung ist wie die Funktion, die nach der Methode von Artikel 12 oder nach der Methode von Artikel 11 entsteht, wenn das letzte Glied
\SourceLeaf{299}
\(=0\) gesetzt wird, die aber von dieser verschieden sein kann. Die erstere Funktion sei \(X^{\prime\prime}\), die letztere \(X^{\prime\prime\prime}\); also gilt \(X^{\prime\prime\prime}=X^{\prime\prime}+hP\), wobei \(h\) eine bestimmte Größe bezeichnet. Wir setzen als höchste Glieder in \(X^{\prime\prime}\) \(K^{\prime}\cos\frac{1}{2}\mu x+L^{\prime}\sin\frac{1}{2}\mu x\), in \(X^{\prime\prime\prime}\) dagegen \(K^{\prime\prime}\cos\frac{1}{2}\mu x+L^{\prime\prime}\sin\frac{1}{2}\mu x\) an, sodass \(K^{\prime\prime}=K^{\prime}+hk\), \(L^{\prime\prime}=L^{\prime}+hl\) gilt. Nun lässt sich aus Artikel 11 oder Artikel 12 ohne Schwierigkeit zeigen: Bezeichnet man die Summe \(a+b+c+d+\text{usw.}\) mit \(s\), so gilt \(K^{\prime\prime}\cos\frac{1}{2}s+L^{\prime\prime}\sin\frac{1}{2}s=0\), woraus folgt
\[
\begin{aligned}
h&=-\frac{K^{\prime}\cos\frac{1}{2}s+L^{\prime}\sin\frac{1}{2}s}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\\[5pt]
K^{\prime\prime}&=\phantom{-}\frac{K^{\prime}l-L^{\prime}k}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\sin\tfrac{1}{2}s\\[5pt]
L^{\prime\prime}&=-\frac{K^{\prime}l-L^{\prime}k}
              {k\cos\frac{1}{2}s+l\sin\frac{1}{2}s}\cos\tfrac{1}{2}s
\end{aligned}
\]
Ebenso leicht lässt sich zeigen, dass
\[
k=\pm\frac{\cos\frac{1}{2}s}{2^{\mu-1}},\quad
l=\pm\frac{\sin\frac{1}{2}s}{2^{\mu-1}}
\]
wobei das obere Zeichen gilt, wenn \(\frac{1}{2}\mu\) gerade ist, das untere, wenn es ungerade ist. Daher wird in den eben angegebenen Werten für \(K^{\prime\prime}\) und \(L^{\prime\prime}\) der Nenner \(=\pm\frac{1}{2^{\mu-1}}\), und somit gilt
\[
\begin{aligned}
K^{\prime\prime}&=\phantom{-}(K^{\prime}\sin\tfrac{1}{2}s-L^{\prime}\cos\tfrac{1}{2}s)\sin\tfrac{1}{2}s\\[5pt]
L^{\prime\prime}&=-(K^{\prime}\sin\tfrac{1}{2}s-L^{\prime}\cos\tfrac{1}{2}s)\cos\tfrac{1}{2}s
\end{aligned}
\]

\Needspace{46\baselineskip}
\InterpolationArticle{16}

Bisher haben wir Funktionen betrachtet, in denen sowohl Kosinus als auch Sinus vorkommen. Sehr häufig fehlen jedoch entweder diese oder jene; es ist zweckmäßig, diese Arten von Funktionen gesondert zu behandeln. Beide Fälle ließen sich zwar auf den bisher betrachteten allgemeinen Fall zurückführen; es scheint jedoch noch zweckmäßiger, diese Untersuchung auf das Problem von Artikel 3 zurückzuführen.

\textit{Erstens}, steht fest, dass alle Koeffizienten \(\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}\) usw. in der Funktion \(X\) (Artikel 10) \(=0\) sind, so vermindert sich die Anzahl der Unbekannten auf \(m+1\), und es genügt daher, für ebenso viele verschiedene Werte von \(x\) die entsprechenden Werte der Funktion \(X\) zu kennen. Da sich in diesem Fall der Wert der Funktion \(X\) nicht ändert, wenn für \(x\) \(-x\) eingesetzt wird, dürfen offenbar nicht nur solche Werte von \(x\) als verschieden gelten, deren Differenz einem Umfang oder einem Vielfachen davon gleich ist, sondern auch solche, deren Summe \(0\) oder einem Umfang oder einem Vielfachen davon gleich ist. Allgemein müssen zwei Werte von \(x\), damit sie als verschieden gelten dürfen, un\SourceLeaf{300}%
gleiche Kosinuswerte haben. In diesem Sinn seien die \(m+1\) gegebenen Werte der Funktion \(X\) die Größen \(A, B, C, D\) usw., die den Werten von \(x\), nämlich \(a, b, c, d\) usw., entsprechen; gesucht ist ein allgemeiner Ausdruck für den Wert \(T\), den die Funktion für \(x=0\) annimmt.
Da sich die Funktion \(X\) in unserem Fall auch auf die Form
\[
\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}(\cos x)^2+\gamma^{\prime\prime\prime}(\cos x)^3+\text{usw.}+\gamma^m(\cos x)^m
\]
bringen lässt, gilt nach Artikel 3
\[
\begin{aligned}
T={}&\frac{(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\mathinner{.\,.\,.}}\,A\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos b-\cos a)(\cos b-\cos c)(\cos b-\cos d)\mathinner{.\,.\,.}}\,B\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos d)\mathinner{.\,.\,.}}{(\cos c-\cos a)(\cos c-\cos b)(\cos c-\cos d)\mathinner{.\,.\,.}}\,C\\[5pt]
&+\frac{(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)\mathinner{.\,.\,.}}{(\cos d-\cos a)(\cos d-\cos b)(\cos d-\cos c)\mathinner{.\,.\,.}}\,D\\[5pt]
&+\text{usw.}
\end{aligned}
\]

\Needspace{46\baselineskip}
\textit{Zweitens}, verschwinden alle Koeffizienten \(\alpha,\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}\) usw., so beträgt die Anzahl der Unbekannten \(m\), und es genügt daher, die Werte der Funktion \(X\) für ebenso viele verschiedene Werte von \(x\) zu kennen. Da der Wert der Funktion \(X\) für \(x=-t\) aus dem Wert für
\(x=+t\) unmittelbar folgt (durch bloße Umkehrung des Vorzeichens), können diese Werte auch hier nicht als verschieden gelten. Daraus folgt leicht, dass hier wie im vorangehenden Fall nur solche Werte von \(x\) als verschieden gelten, deren Kosinuswerte ungleich sind. Da ferner der Wert der Funktion \(X\) für \(x=0,180^{0},360^{0}\)
usw. und allgemein für einen Wert von \(x\), dessen Sinus \(=0\) ist, von selbst \(=0\) wird
und somit schon durch die Natur des Problems gegeben ist, setzen wir voraus, dass ein solcher Wert nicht unter den \(m\) gegebenen Werten mitgezählt wird. Da nun bekanntlich
\[
\frac{\sin nx}{\sin x}=2\cos(n-1)x+2\cos(n-3)x+2\cos(n-5)x+\mathinner{.\,.\,.}+2\cos x
\]
für einen geraden Wert von \(n\) und
\[
=2\cos(n-1)x+2\cos(n-3)x+2\cos(n-5)x+\mathinner{.\,.}+2\cos 2x+1
\]
für einen ungeraden Wert von \(n\) gilt, folgt leicht, dass \(\frac{X}{\sin x}\) auf die Form
\[
\delta+\delta^{\prime}\cos x+\delta^{\prime\prime}(\cos x)^2+\delta^{\prime\prime\prime}(\cos x)^3+\text{usw.}+\delta^{m-1}(\cos x)^{m-1}
\]
\SourceLeaf{301}
gebracht werden kann. Da die Werte der Funktion \(\frac{X}{\sin x}\) für \(x=a,b,c,d\mathinner{.\,.\,.}\)
\(=\frac{A}{\sin a},\frac{B}{\sin b},\frac{C}{\sin c},\frac{D}{\sin d}\mathinner{.\,.\,.\,.}\) werden, ergibt sich daher nach demselben Artikel 3
\[
\begin{aligned}
T={}&\frac{\sin t(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin a(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\mathinner{.\,.\,.}}\,A\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin b(\cos b-\cos a)(\cos b-\cos c)(\cos b-\cos d)\mathinner{.\,.\,.}}\,B\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos d)\mathinner{.\,.\,.}}{\sin c(\cos c-\cos a)(\cos c-\cos b)(\cos c-\cos d)\mathinner{.\,.\,.}}\,C\\[5pt]
&+\frac{\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)\mathinner{.\,.\,.}}{\sin d(\cos d-\cos a)(\cos d-\cos b)(\cos d-\cos c)\mathinner{.\,.\,.}}\,D\\[5pt]
&+\text{usw.}
\end{aligned}
\]
Im Übrigen ist in beiden Fällen die Formel für \(T\) mit der Funktion \(X\) identisch, wenn
\(t\) in \(x\) geändert wird, da jene ohne Einschränkung für jeden beliebigen Wert von \(t\) gilt.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{17}
Aus algebraischen Grundsätzen folgt leicht: Bezeichnet man im ersten Fall des vorigen Artikels das Produkt
\[
(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\text{ usw.}
\]
und im zweiten Fall das Produkt
\[
\sin t(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\text{ usw.}
\]
mit \(P\), so muss jede zu \(X\) ähnliche Funktion, die denselben Werten
\(A,B,C,D\) usw. für \(x=a,b,c,d\) usw. genügt, notwendig in der Form \(X+PY\)
enthalten sein, wobei \(Y\) eine unbestimmte Funktion des Bogens \(x\) von der Form
\[
\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\gamma^{\prime\prime\prime}\cos 3x+\text{usw.}
\]
Der umgekehrte Satz, dass nämlich jede in der Form \(X+PY\) enthaltene Funktion jenen Werten genügt, ist selbstverständlich. Ferner ist offenbar das Produkt
\(P\) von \(m+1^{\mathrm{ter}}\) Ordnung, also von der nächsthöheren Ordnung als \(X\); daher gibt es keine andere zu
\(X\) ähnliche Funktion, die denselben Werten genügt, außer einer von höherer Ordnung
als \(X\).

Ist umgekehrt von anderswoher eine Funktion \(X^{\prime}\) bekannt, die zwar zu \(X\) ähnlich, aber von höherer Ordnung ist
und den vorgegebenen Werten \(A,B,C,D\) usw. genügt, so lässt sich die Funktion \(Y\)
von der von uns angegebenen Form so bestimmen, dass \(X^{\prime}+PY\) auf
\endgroup
\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{302}
\noindent
\(m^{\mathrm{te}}\) Ordnung herabgesetzt wird; daraus muss notwendig eben die Funktion \(X\) hervorgehen, die aus den Werten \(A,B,C,D\) usw.
nach der Methode des vorigen Artikels gewonnen wird. Da sich die Methode zur Bestimmung des höchsten Gliedes
der Funktion \(Y\) und danach der Reihe nach der niedrigeren Glieder als Sonderfall
aus der in Artikel 15, II angegebenen Methode ableiten lässt, ist es nicht nötig, hier
länger dabei zu verweilen.

\Needspace{19\baselineskip}
\InterpolationArticle{18}
Alle vorangegangenen Untersuchungen beruhen auf der Bedingung, dass \(X\) eine Reihe ist, die mit dem Kosinus und Sinus des Bogens \(mx\) abbricht. Gilt diese Bedingung
nicht, so reichen so viele Werte von \(X\), wie wir bisher als bekannt vorausgesetzt haben, offenbar nicht
zur vollständigen Bestimmung aus; der in den verschiedenen von uns betrachteten Fällen angegebene Ausdruck für \(T\) bedarf dann einer Korrektur, die von den folgenden Koeffizienten
in \(X\) abhängt und sich durch die Summationen der Artikel 1 und 2 leicht angeben lässt. Konvergiert dagegen
die Reihe \(X\), ob sie nun ins Unendliche fortläuft oder irgendwo abbricht, so stark,
dass die auf \(\cos mx\) und \(\sin mx\) folgenden Teile als verschwindend angesehen werden können,
so darf auch jene Korrektur vernachlässigt werden, und wir werden damit einen zumindest näherungsweise
richtigen Wert von \(T\) gewonnen haben. Wie es sich damit auch verhalten mag, stellt \(T\) gewiss die einfachste der wahren Funktion ähnliche Funktion
dar, durch die allen vorgegebenen Werten genügt werden kann.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{19}
Besonders häufig und daher der größten Aufmerksamkeit würdig ist der Fall, in dem
die Werte des Bogens \(x\), für die Werte der Funktion \(X\) gegeben sind, eine arithmetische Folge bilden, deren Gliederdifferenz dem Quotienten entspricht, der
bei der Teilung des ganzen Umfangs in ebenso viele Teile entsteht, wie Glieder vorhanden sind. Würde also
die Folge über ihr letztes Glied hinaus fortgesetzt, so würden ihre ersten Glieder, um einen ganzen Umfang vermehrt, der Reihe nach wiederkehren. Nachdem wir oben die Hauptpunkte der allgemeinen Untersuchung abgeschlossen haben, werden wir diesen Fall, in dem
die gegebenen Glieder gleichsam eine vollständige \emph{Periode} bilden, als krönenden Abschluss gesondert ausführlicher behandeln. Bevor wir jedoch diese Untersuchung selbst beginnen, sind zwei
Hilfssätze voranzuschicken.

\textsc{Erster Hilfssatz.} \emph{Bilden die Bögen \(a,b,c,d\) usw., deren Anzahl \(\mu\) ist,
eine arithmetische Folge, in der die Gliederdifferenz \(b-a=c-b=d-c\)
usw. \(=\frac{360^{0}}{\mu}\) ist, so wird das Produkt aus \(\mu\) Faktoren \(P=\)}
\SourceLeaf{303}
\[
\begin{aligned}
&\sin\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\ \mathrm{usw.}
\end{aligned}
\]
\noindent\emph{\(=\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\), wobei das obere oder das untere Zeichen gilt, je nachdem, ob \(\mu\) gerade oder ungerade ist.}

\emph{Beweis.} Dieser Satz lässt sich zwar leicht aus einem anderen herleiten, den der berühmte \textsc{Euler} in \emph{Introd. in Anal. Infin.} I, \S. 240 angegeben hat; damit hier jedoch nichts zu fehlen scheint, werden wir einen anderen Beweis kurz erläutern.

\Needspace{30\baselineskip}
I. Wird das Produkt \(P\) zunächst in die Form
\[
\begin{aligned}
&\cos\frac12(t-a-180^{0})\cos\frac12(t-b-180^{0})\\[5pt]&\qquad\cos\frac12(t-c-180^{0})\cos\frac12(t-d-180^{0})\mathinner{.\,.\,.}
\end{aligned}
\]
\noindent gebracht und dann nach den bekannten Regeln der Sinusrechnung in eine Summe von Kosinusgrößen entwickelt, so sieht man leicht, dass daraus eine Funktion entweder von der Form \(F\) oder von der Form \(G\)
(Artikel 13) hervorgeht, die bis auf \(\frac12\mu^{\mathrm{te}}\) Ordnung steigt, und dass ihr \emph{höchstes} Glied
\[
\begin{aligned}
&=\frac{1}{2^{\mu-1}}\cos\frac12(\mu t-a-b-c-d-\mathrm{usw.}-\mu\times180^{0})\\[5pt]
&=\frac{1}{2^{\mu-1}}\cos\bigl(\frac12\mu(t-a-360^{0})+90^{0}\bigr)\\[5pt]
&=-\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a-360^{0})\\[5pt]
&=-\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a)\cos\mu\times180^{0}\\[5pt]
&=\mp\frac{1}{2^{\mu-1}}\sin\frac12\mu(t-a)
\end{aligned}
\]
\noindent wird, wobei das obere Zeichen für einen geraden Wert von \(\mu\) gilt, das untere für einen ungeraden.

\Needspace{11\baselineskip}
II. Da \(\sin\frac12\mu(t-a)\) \(=0\) wird, wenn \(t\) einer der Werte \(a.\ b,c,d\) usw.
zugewiesen wird, ist nach dem Satz von Artikel 14 \(\sin\frac12\mu(t-a)\) durch das Produkt \(P\) teilbar;
der Quotient ist jedoch notwendig eine bestimmte Größe \(=h\), da \(\sin\frac12\mu(t-a)\) und \(P\)
von derselben Ordnung sind. Aus der Gleichung \(P=\frac1h\sin\frac12\mu(t-a)\) folgt aber offenbar (nach I),
dass \(h=\mp2^{\mu-1}\) ist, also \(P=\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\)\quad Q.~E.~D.

\Needspace{32\baselineskip}
\textsc{Zweiter Hilfssatz.} \emph{Verhalten sich die Bögen \(a,b,c,d\mathinner{.\,.\,.}\) so wie im ersten Hilfssatz, so wird das Produkt aus \(\mu\) Faktoren}
\[
\begin{aligned}
&(\cos t-\cos a)(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\mathinner{.\,.\,.}
\end{aligned}
\]
\noindent\emph{\(=\frac{\cos\mu t-\cos\mu a}{2^{\mu-1}}\)}

\emph{Beweis.} Da
\SourceLeaf{304}
\[
\begin{aligned}
&\cos t-\cos a=2\sin\frac12(t-a)\sin\frac12(-t-a)\\[5pt]
&\cos t-\cos b=2\sin\frac12(t-b)\sin\frac12(-t-b)\\[5pt]
&\cos t-\cos c=2\sin\frac12(t-c)\sin\frac12(-t-c)\\[5pt]
&\cos t-\cos d=2\sin\frac12(t-d)\sin\frac12(-t-d)\\[5pt]
&\mathrm{usw.}
\end{aligned}
\]
\noindent wird das Produkt aus diesen Faktoren nach dem ersten Hilfssatz
\[
\begin{aligned}
&=2^{\mu}\times\mp\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}}\times\mp\frac{\sin\frac12\mu(-t-a)}{2^{\mu-1}}\\[5pt]
&=\frac{\sin\frac12\mu(t-a)\sin\frac12\mu(-t-a)}{2^{\mu-2}}=\frac{\cos\mu t-\cos\mu a}{2^{\mu-1}}\quad\mathrm{Q.\ E.\ D.}
\end{aligned}
\]

\Needspace{19\baselineskip}
Da
\[
\begin{aligned}
&\sin\frac12\mu(t-a)=-\sin\frac12\mu(t-b)\\[5pt]&=\sin\frac12\mu(t-c)=-\sin\frac12\mu(t-d)\ \mathrm{usw.}
\end{aligned}
\]
\noindent und außerdem \(\cos\mu a=\cos\mu b=\cos\mu c=\cos\mu d\) usw. gilt, wird offenbar das Produkt
im ersten Hilfssatz auch
\[
\begin{aligned}
&=\pm\frac{\sin\frac12\mu(t-b)}{2^{\mu-1}}\\[5pt]&=\mp\frac{\sin\frac12\mu(t-c)}{2^{\mu-1}}=\pm\frac{\sin\frac12\mu(t-d)}{2^{\mu-1}}\ \mathrm{usw.}
\end{aligned}
\]
\noindent und ebenso das Produkt im zweiten Hilfssatz auch
\[
\begin{aligned}
&=\frac{\cos\mu t-\cos\mu b}{2^{\mu-1}}=\frac{\cos\mu t-\cos\mu c}{2^{\mu-1}}\\[5pt]&=\frac{\cos\mu t-\cos\mu d}{2^{\mu-1}}\ \mathrm{usw.}
\end{aligned}
\]

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{20}
Betrachten wir zunächst den allgemeinen Fall von Artikel 10, in dem \(X\) die Form
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos2x+\alpha^{\prime\prime\prime}\cos3x+\mathinner{.\,.\,.}+\alpha^{(m)}\cos mx\\[5pt]
&\quad+\beta^{\prime}\sin x+\beta^{\prime\prime}\sin2x+\beta^{\prime\prime\prime}\sin3x+\mathinner{.\,.\,.}+\beta^{(m)}\sin mx
\end{aligned}
\]
\noindent hat und \(\mu=2m+1\) ist. Hier gilt daher
\[
\begin{aligned}
&\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}=\frac{\sin\frac12\mu(t-a)}{2^{\mu-1}\sin\frac12(t-a)}\\[5pt]
&=\frac{1}{2^{\mu-1}}\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos m(t-a)\bigr)
\end{aligned}
\]
\noindent und somit, wenn \(a\) für \(t\) eingesetzt wird,
\[
\begin{aligned}
&\sin\frac12(a-b)\sin\frac12(a-c)\sin\frac12(a-d)\mathinner{.\,.\,.}=\frac{\mu}{2^{\mu-1}}
\end{aligned}
\]
\SourceLeaf{305}
In der Formel von Artikel 10 für \(T\) wird also der Koeffizient von \(A\)
\[
\begin{aligned}
&=\frac{1}{\mu}(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos m(t-a))
\end{aligned}
\]
Ebenso gilt
\[
\begin{aligned}
&\sin\frac12(t-a)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}
=-\frac{\sin\frac12\mu(t-b)}{2^{\mu-1}\sin\frac12(t-b)}\\[5pt]
&=-\frac{1}{2^{\mu-1}}(1+2\cos(t-b)+2\cos2(t-b)\\[5pt]&\qquad{}+2\cos3(t-b)+\mathinner{.\,.\,.}+2\cos m(t-b))
\end{aligned}
\]
und
\[
\begin{aligned}
&\sin\frac12(b-a)\sin\frac12(b-c)\sin\frac12(b-d)\mathinner{.\,.\,.}=-\frac{\mu}{2^{\mu-1}}
\end{aligned}
\]
Somit wird der Koeffizient von \(B\) in der Formel für \(T\)
\[
\begin{aligned}
&=\frac{1}{\mu}(1+2\cos(t-b)+2\cos2(t-b)\\[5pt]&\qquad{}+2\cos3(t-b)+\mathinner{.\,.\,.}+2\cos m(t-b))
\end{aligned}
\]
Die Koeffizienten von \(C,D\) usw. werden ganz ähnlich sein; daraus folgt schließlich,
dass
\[
\begin{aligned}
&T=\frac{1}{\mu}(A+B+C+D+\mathinner{.\,.\,.})\\[5pt]
&+\frac{2}{\mu}(A\cos a+B\cos b+C\cos c+D\cos d+\mathinner{.\,.\,.})\cos t\\[5pt]
&+\frac{2}{\mu}(A\sin a+B\sin b+C\sin c+D\sin d+\mathinner{.\,.\,.})\sin t\\[5pt]
&+\frac{2}{\mu}(A\cos2a+B\cos2b+C\cos2c+D\cos2d+\mathinner{.\,.\,.})\cos2t\\[5pt]
&+\frac{2}{\mu}(A\sin2a+B\sin2b+C\sin2c+D\sin2d+\mathinner{.\,.\,.})\sin2t\\[5pt]
&+\mathrm{usw.}\\[5pt]
&+\frac{2}{\mu}(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathinner{.\,.\,.})\cos mt\\[5pt]
&+\frac{2}{\mu}(A\sin ma+B\sin mb+C\sin mc+D\sin md+\mathinner{.\,.\,.})\sin mt
\end{aligned}
\]
Da diese Formel mit
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos t+\beta^{\prime}\sin t+\alpha^{\prime\prime}\cos2t+\beta^{\prime\prime}\sin2t+\mathrm{usw.}\\[5pt]&\qquad{}+\alpha^{(m)}\cos mt+\beta^{(m)}\sin mt
\end{aligned}
\]
identisch sein muss, ergeben sich daraus unmittelbar die Werte der Koeffizienten \(\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\)
usw.
\InterpolationArticle{21}
Bricht die Reihe für \(X\) nicht mit den Gliedern \(\cos mx\) und \(\sin mx\) ab, ob
sie nun ins Unendliche fortläuft oder endlich ist, so wird der im vorigen Artikel für \(T\) gefundene Wert unvoll\SourceLeaf{306}%
ständig sein; ebenso werden die dort angegebenen Werte der einzelnen Koeffizienten \(\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\) usw.
einer Korrektur bedürfen. Diese lässt sich durch die folgende Methode bequemer bestimmen als durch die Summation von Artikel 2. Zunächst bemerken wir, dass
\[
\begin{aligned}
&\cos na+\cos nb+\cos nc+\cos nd+\mathinner{.\,.\,.}=\mu\cos na\\[5pt]
&\sin na+\sin nb+\sin nc+\sin nd+\mathinner{.\,.\,.}=\mu\sin na
\end{aligned}
\]
gilt, wenn \(n\) eine durch \(\mu\) teilbare ganze Zahl ist; dagegen gilt
\[
\begin{aligned}
&\cos na+\cos nb+\cos nc+\cos nd+\mathinner{.\,.\,.}=0\\[5pt]
&\sin na+\sin nb+\sin nc+\sin nd+\mathinner{.\,.\,.}=0
\end{aligned}
\]
wenn \(n\) eine durch \(\mu\) nicht teilbare ganze Zahl ist. Im ersten Fall ist die Sache selbstverständlich;
im zweiten sei die erste Summe \(=P\), die zweite \(=Q\), woraus leicht folgt, dass
\[
\begin{aligned}
&P\cos n(b-a)-Q\sin n(b-a)=P\\[5pt]
&P\sin n(b-a)+Q\cos n(b-a)=Q
\end{aligned}
\]
Multipliziert man die erste Gleichung mit \(\cos n(b-a)-1\), die zweite mit \(\sin n(b-a)\),
so ergibt sich durch Addition und Streichung der sich gegenseitig aufhebenden Glieder
\[
\begin{aligned}
&2P(1-\cos n(b-a))=0
\end{aligned}
\]
Ebenso erhält man, wenn die erste Gleichung mit \(\sin n(b-a)\), die zweite mit
\(1-\cos n(b-a)\) multipliziert wird, durch Addition
\[
\begin{aligned}
&2Q(1-\cos n(b-a))=0
\end{aligned}
\]
Im ersten Fall nun (in dem \(n\) durch \(\mu\) teilbar ist und daher \(\cos n(b-a)=1\) gilt)
sind diese Gleichungen Identitäten; im zweiten dagegen (in dem \(n\) nicht durch \(\mu\) teilbar ist und somit \(\cos n(b-a)=\cos\frac{n}{\mu}\times360^{0}\) nicht \(=1\) sein kann) können sie nur gelten, wenn \(P=0\) und \(Q=0\) gilt.

\Needspace{30\baselineskip}
Setzen wir nun, dass auf die Glieder \(\alpha^m\cos mx+\varbeta^m\sin mx\) im Ausdruck der Funktion \(X\)
\[
\begin{aligned}
&\phantom{{}+{}}\alpha^{m+1}\cos(m+1)x+\alpha^{m+2}\cos(m+2)x+\mathrm{usw.}\\[5pt]
&+\beta^{m+1}\sin(m+1)x+\beta^{m+2}\sin(m+2)x+\mathrm{usw.}
\end{aligned}
\]
folgen und dass der im vorigen Artikel unter der Voraussetzung, diese Teile fehlten, für \(T\) gefundene (unvollständige)
Wert
\SourceLeaf{307}
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos t+\gamma^{\prime\prime}\cos2t+\gamma^{\prime\prime\prime}\cos3t+\mathinner{.\,.\,.}+\gamma^m\cos mt\\[5pt]
&\phantom{\gamma}\;+\delta^{\prime}\sin t+\delta^{\prime\prime}\sin2t+\delta^{\prime\prime\prime}\sin3t+\mathinner{.\,.\,.}+\delta^m\sin mt
\end{aligned}
\]
ist, sodass \(\gamma=\frac{1}{\mu}(A+B+C+D+\mathrm{usw.})\) usw. gilt. Für \(A,B,C,D\)
usw. setze man ihre Werte ein, nämlich
\[
\begin{aligned}
&A=\alpha+\alpha^{\prime}\cos a+\alpha^{\prime\prime}\cos2a+\mathinner{.\,.\,.}+\alpha^m\cos ma\\[5pt]&\qquad{}+\alpha^{m+1}\cos(m+1)a\mathinner{.\,.\,.}\\[5pt]
&+\beta^{\prime}\sin a+\beta^{\prime\prime}\sin2a+\mathinner{.\,.\,.}+\beta^m\sin ma\\[5pt]&\qquad{}+\beta^{m+1}\sin(m+1)a\mathinner{.\,.\,.}\\[5pt]
&\mathrm{usw.}
\end{aligned}
\]
und es ergibt sich durch die eben angegebene Summation
\[
\begin{aligned}
&\gamma=\alpha+\alpha^{\mu}\cos\mu a+\alpha^{2\mu}\cos2\mu a+\alpha^{3\mu}\cos3\mu a+\mathrm{usw.}\\[5pt]
&+\beta^{\mu}\sin\mu a+\beta^{2\mu}\sin2\mu a+\beta^{3\mu}\sin3\mu a+\mathrm{usw.}\\[5pt]
&\gamma^{\prime}=\alpha^{\prime}+(\alpha^{\mu-1}+\alpha^{\mu+1})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-1}+\alpha^{2\mu+1})\cos2\mu a+\mathrm{usw.}\\[5pt]
&+(\beta^{\mu-1}+\beta^{\mu+1})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-1}+\beta^{2\mu+1})\sin2\mu a+\mathrm{usw.}\\[5pt]
&\delta^{\prime}=\beta^{\prime}-(\beta^{\mu-1}-\beta^{\mu+1})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-1}-\beta^{2\mu+1})\cos2\mu a-\mathrm{usw.}\\[5pt]
&-(\alpha^{\mu-1}-\alpha^{\mu+1})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-1}-\alpha^{2\mu+1})\sin2\mu a-\mathrm{usw.}\\[5pt]
&\gamma^{\prime\prime}=\alpha^{\prime\prime}+(\alpha^{\mu-2}+\alpha^{\mu+2})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-2}+\alpha^{2\mu+2})\cos2\mu a+\mathrm{usw.}\\[5pt]
&+(\beta^{\mu-2}+\beta^{\mu+2})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-2}+\beta^{2\mu+2})\sin2\mu a+\mathrm{usw.}\\[5pt]
&\delta^{\prime\prime}=\beta^{\prime\prime}-(\beta^{\mu-2}-\beta^{\mu+2})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-2}-\beta^{2\mu+2})\cos2\mu a-\mathrm{usw.}\\[5pt]
&-(\alpha^{\mu-2}-\alpha^{\mu+2})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-2}-\alpha^{2\mu+2})\sin2\mu a-\mathrm{usw.}
\end{aligned}
\]
usw., bis zu
\[
\begin{aligned}
&\gamma^m=\alpha^m+(\alpha^{\mu-m}+\alpha^{\mu+m})\cos\mu a\\[5pt]&\qquad{}+(\alpha^{2\mu-m}+\alpha^{2\mu+m})\cos2\mu a+\mathrm{usw.}\\[5pt]
&+(\beta^{\mu-m}+\beta^{\mu+m})\sin\mu a\\[5pt]&\qquad{}+(\beta^{2\mu-m}+\beta^{2\mu+m})\sin2\mu a+\mathrm{usw.}\\[5pt]
&\delta^m=\beta^m-(\beta^{\mu-m}-\beta^{\mu+m})\cos\mu a\\[5pt]&\qquad{}-(\beta^{2\mu-m}-\beta^{2\mu+m})\cos2\mu a-\mathrm{usw.}\\[5pt]
&-(\alpha^{\mu-m}-\alpha^{\mu+m})\sin\mu a\\[5pt]&\qquad{}-(\alpha^{2\mu-m}-\alpha^{2\mu+m})\sin2\mu a-\mathrm{usw.}
\end{aligned}
\]
Konvergiert daher die Reihe so stark, dass \(\alpha^{m+1},\beta^{m+1},\alpha^{m+2},\beta^{m+2}\) usw. vernachlässigt werden
können, so darf man die Werte \(\gamma,\gamma^{\prime},\delta^{\prime}\) usw. für die wahren Werte \(\alpha,\alpha^{\prime},\beta^{\prime}\) usw. nehmen.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\InterpolationArticle{22}
Wir gehen zum anderen Fall von Artikel 11 über, in dem die Reihe \(X\) zwar dieselbe bleibt wie in Artikel 20, die Anzahl der gegebenen Werte aber um eins kleiner ist als
die Anzahl der unbekannten Koeffizienten, nämlich \(=2m=\mu\). Hier gilt
\SourceLeaf{308}
\[
\begin{aligned}
&\cos\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}\\[5pt]
&=-\frac{\sin\frac12\mu(t-a)\cos\frac12(t-a)}{2^{\mu-1}\sin\frac12(t-a)}\\[5pt]
&=-\frac{\cos\frac12(t-a)}{2^{\mu-2}}\bigl(\cos\frac12(t-a)+\cos\frac32(t-a)\\[5pt]&\qquad{}+\cos\frac52(t-a)+\mathinner{.\,.\,.}+\cos\frac{\mu-1}{2}(t-a)\bigr)\\[5pt]
&=-\frac{1}{2^{\mu-1}}\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}+2\cos(m-1)(t-a)\\[5pt]
&\qquad +\cos m(t-a)\bigr)
\end{aligned}
\]
In der Formel von Artikel 11 für $T$ wird also der Koeffizient von $A$
\[
\begin{aligned}
&=\frac1\mu\bigl(1+2\cos(t-a)+2\cos2(t-a)\\[5pt]&\qquad{}+2\cos3(t-a)+\mathinner{.\,.\,.}\\[5pt]
&\qquad +2\cos(m-1)(t-a)+\cos m(t-a)\bigr)
\end{aligned}
\]
Ganz ähnliche Ausdrücke (wenn nur $a$ in $b,c,d$ usw. geändert wird) findet man für die Koeffizienten von $B,C,D$ usw. Schließlich wird der letzte Teil von $T$
\[
\begin{aligned}
&2^{2m-1}i^{2m}\sin\frac12(t-a)\sin\frac12(t-b)\sin\frac12(t-c)\sin\frac12(t-d)\mathinner{.\,.\,.}\\[5pt]&\qquad\times\{\alpha^m\cos\frac12s+\varbeta^m\sin\frac12s\}
\end{aligned}
\]
zu
\[
\begin{aligned}
&=-i^{2m}\sin m(t-a)\{\alpha^m\cos(ma+(2m-1)90^{0})\\[5pt]&\qquad{}+\varbeta^m\sin(ma+(2m-1)90^{0})\}\\[5pt]
&=-\sin m(t-a)(\alpha^m\sin ma-\varbeta^m\cos ma)
\end{aligned}
\]
Daraus folgt schließlich
\[
\begin{aligned}
&T=\frac1\mu(A+B+C+D+\mathrm{usw.})\\[5pt]
&\quad+\frac2\mu(A\cos a+B\cos b+C\cos c+D\cos d+\mathrm{usw.})\cos t\\[5pt]
&\quad+\frac2\mu(A\sin a+B\sin b+C\sin c+D\sin d+\mathrm{usw.})\sin t\\[5pt]
&\quad+\frac2\mu(A\cos2a+B\cos2b+C\cos2c+D\cos2d+\mathrm{usw.})\cos2t\\[5pt]
&\quad+\frac2\mu(A\sin2a+B\sin2b+C\sin2c+D\sin2d+\mathrm{usw.})\sin2t\\[5pt]
&\quad+\mathrm{usw.}\\[5pt]
&\quad+\frac1\mu(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathrm{usw.})\cos mt\\[5pt]
&\quad+\frac1\mu(A\sin ma+B\sin mb+C\sin mc+D\sin md+\mathrm{usw.})\sin mt\\[5pt]
&\quad+(\alpha^m\sin ma-\beta^m\cos ma)\\[5pt]&\qquad(\sin ma\cos mt-\cos ma\sin mt)
\end{aligned}
\]
Stellt man diesen Ausdruck nach Weglassung seines letzten Teils durch
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos t+\gamma^{\prime\prime}\cos2t+\mathrm{usw.}+\gamma^m\cos mt\\[5pt]
&\quad+\delta^{\prime}\sin t+\delta^{\prime\prime}\sin2t+\mathrm{usw.}+\delta^m\sin mt
\end{aligned}
\]
\SourceLeaf{309}
dar, so haben offenbar alle Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ usw. genau dieselben Werte wie im vorigen Artikel, wo $\mu=2m+1$ war, mit Ausnahme der beiden letzten $\gamma^m,\delta^m$, die dort doppelt so groß waren. Ferner ist klar, dass alle Koeffizienten
$\alpha,\alpha^{\prime},\alpha^{\prime\prime}\mathinner{.\,.\,.}\alpha^{m-1},\beta^{\prime},\beta^{\prime\prime}\mathinner{.\,.\,.}\beta^{m-1}$ jeweils gleich $\gamma,\gamma^{\prime},\gamma^{\prime\prime}\mathinner{.\,.\,.}\gamma^{m-1},\delta^{\prime},\delta^{\prime\prime}\mathinner{.\,.\,.}\delta^{m-1}$ und damit bekannt werden, während zwischen den beiden letzten $\alpha^m,\beta^m$ die Gleichungen
\[
\begin{aligned}
&\alpha^m=\gamma^m+(\alpha^m\sin ma-\beta^m\cos ma)\sin ma\\[5pt]
&\beta^m=\delta^m-(\alpha^m\sin ma-\beta^m\cos ma)\cos ma
\end{aligned}
\]
bestehen, die jedoch (wie sich aus der Natur der Aufgabe vorhersehen ließ) zur vollständigen Bestimmung der Koeffizienten $\alpha^m,\beta^m$ nicht ausreichen. Da nämlich
\[
\begin{aligned}
&\cos ma=-\cos mb=\cos mc=-\cos md\ \mathrm{usw.}
\end{aligned}
\]
und
\[
\begin{aligned}
&\sin ma=-\sin mb=\sin mc=-\sin md\ \mathrm{usw.}
\end{aligned}
\]
und daher
\[
\begin{aligned}
&\gamma^m=\frac{\cos ma}{\mu}(A-B+C-D+\mathrm{usw.})\\[5pt]
&\delta^m=\frac{\sin ma}{\mu}(A-B+C-D+\mathrm{usw.})
\end{aligned}
\]
gilt, erkennt man leicht, dass beide Gleichungen in der einzigen Gleichung
\[
\begin{aligned}
&\alpha^m\cos ma+\beta^m\sin ma=\frac1\mu(A-B+C-D+\mathrm{usw.})
\end{aligned}
\]
enthalten sind. Es muss also außerdem eine weitere Beziehung zwischen $\alpha^m$ und $\beta^m$ gegeben sein, damit sich beide Koeffizienten vollständig bestimmen lassen.

\Needspace{36\baselineskip}
\InterpolationArticle{23}
Bricht die Reihe $X$ nicht mit $\cos mx$ und $\sin mx$ ab, so wird der im vorigen Artikel gefundene Wert von $T$
unvollständig sein, und die Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. werden von den wahren Werten
$\alpha,\alpha^{\prime},\beta^{\prime}$ usw. abweichen. Man erkennt leicht, dass sich, wenn die Koeffizienten der folgenden Glieder in $X$ mit denselben Zeichen bezeichnet werden, die wir in Artikel 21 verwendet haben,
für $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. bis zu $\gamma^{m-1},\delta^{m-1}$ genau dieselben Werte ergeben,
die wir dort hergeleitet haben; die beiden letzten werden dagegen
\[
\begin{aligned}
&\gamma^m=\frac12\alpha^m+\frac12(\alpha^m+\alpha^{3m})\cos\mu a\\[5pt]&\qquad{}+\frac12(\alpha^{3m}+\alpha^{5m})\cos2\mu a+\mathrm{usw.}\\[5pt]
&\qquad +\frac12(\beta^m+\beta^{3m})\sin\mu a+\frac12(\beta^{3m}+\beta^{5m})\sin2\mu a+\mathrm{usw.}\\[5pt]
&\delta^m=\frac12\beta^m-\frac12(\beta^m-\beta^{3m})\cos\mu a\\[5pt]&\qquad{}-\frac12(\beta^{3m}-\beta^{5m})\cos2\mu a-\mathrm{usw.}\\[5pt]
&\qquad -\frac12(\alpha^m-\alpha^{3m})\sin\mu a-\frac12(\alpha^{3m}-\alpha^{5m})\sin2\mu a-\mathrm{usw.}
\end{aligned}
\]
\SourceLeaf{310}
In diesem Fall darf man also die Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}\mathinner{.\,.\,.}\gamma^{m-1},\delta^{m-1}$ für die wahren Werte
$\alpha,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}\mathinner{.\,.\,.}\alpha^{m-1},\beta^{m-1}$ nehmen, soweit die folgenden Koeffizienten $\alpha^{m+1},\beta^{m+1}$ usw.
vernachlässigt werden können; auf die beiden letzten $\gamma^m,\delta^m$ darf dieser Schluss jedoch nicht ausgedehnt werden, sofern sie nicht selbst als vernachlässigbar angesehen werden können.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{40\baselineskip}
\InterpolationArticle{24}
Durch die seit Artikel 20 dargestellte Untersuchung sind wir dahin gelangt, dass wir bei gegebenen $\mu$
Werten der Funktion $X$ des veränderlichen Winkels $x$, die eine vollständige Periode bilden, eine Funktion $(X^{\prime})=$
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathinner{.\,.\,.}+\gamma^m\cos mx\\[5pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\mathinner{.\,.\,.}+\delta^m\sin mx
\end{aligned}
\]
angeben können, die allen diesen Werten genügt, wobei die Zahl $m$, welche die Ordnung dieser Funktion ausdrückt, entweder $=\frac12\mu-\frac12$ oder $=\frac12\mu$ ist, je nachdem, ob $\mu$ ungerade oder
gerade ist. Aus den Artikeln 15 und 19 folgt, dass jede andere ähnliche Funktion, die denselben Werten genügt, in der Form $X^{\prime}+Y\sin\frac12\mu(x-a)$ enthalten sein muss,
wobei $Y$ eine unbestimmte Funktion des Winkels $x$ von der Form $G$ oder $F$ (Artikel 13) bezeichnet, je nachdem, ob $\mu$
ungerade oder gerade ist. Im ersten Fall gibt es außer $X^{\prime}$ keine andere ähnliche Funktion, die denselben
Werten genügt, außer einer von höherer Ordnung; daher wird $X^{\prime}$ mit $X$ identisch sein, wenn
feststeht, dass $X$ die $m^{\mathrm{te}}$ Ordnung nicht überschreitet. Im zweiten Fall genügen zwar unendlich viele
andere ähnliche Funktionen der $m^{\mathrm{ten}}$ Ordnung denselben Werten; alle stimmen jedoch darin
überein, dass sie in der Form $X^{\prime}+h\sin m(x-a)$ enthalten sind, wobei
$h$ eine feste Größe bezeichnet. Wenn also feststeht, dass $X$ die $m^{\mathrm{te}}$ Ordnung nicht überschreitet,
werden sich $X$ und $X^{\prime}$ jedenfalls höchstens in den Koeffizienten von $\cos mx$ und $\sin mx$
unterscheiden; in der Funktion $X^{\prime}$ wird jedoch zwischen diesen Koeffizienten die Gleichung
$\gamma^m\sin ma-\delta^m\cos ma=0$ gelten. Ferner ist klar: Ist von anderswoher eine Funktion $X^{\prime\prime}$ bekannt, die eine ähnliche Form wie $X^{\prime}$ hat und denselben Werten genügt, so genügt ihnen jede Funktion $X^{\prime\prime}+Y\sin\frac12\mu(x-a)$; dabei lässt sich $Y$ so bestimmen, dass diese Funktion die $m^{\mathrm{te}}$ Ordnung nicht überschreitet. \Needspace{35\baselineskip}
Zu diesem Zweck bemerken wir: Wird ein Teil von $Y$ durch $K\cos(\kappa x+k)$ dargestellt, wobei $K$
einen festen Koeffizienten, $k$ einen festen Winkel und $\kappa$ eine Zahl bezeichnet, die entweder ganzzahlig ist oder den Bruchteil
$\frac12$ hat (je nachdem, ob $\mu$ gerade oder ungerade ist)---auf diese Form lassen sich die einzelnen Teile bringen, wenn Kosinus und Sinus desselben Winkels zusammengefasst werden---, so wird der entsprechende Teil des Produkts $Y\sin\frac12\mu(x-a)$ durch
\SourceLeaf{311}
\[
\begin{aligned}
&\frac12K\sin((\kappa+\frac12\mu)x+k-\frac12\mu a)\\[5pt]&\qquad{}-\frac12K\sin((\kappa-\frac12\mu)x+k+\frac12\mu a)
\end{aligned}
\]
oder, was dasselbe ist, durch
\[
\begin{aligned}
&L\sin(\lambda x+l)-L\sin((\lambda-\mu)x+l+\mu a)
\end{aligned}
\]
dargestellt, wobei $\lambda$ eine ganze Zahl bezeichnet. Daher darf in $X^{\prime\prime}$ jeder Teil $L\sin(\lambda x+l)$ durch $L\sin((\lambda-\mu)x+l+\mu a)$ ersetzt werden und dieser auf ähnliche Weise wiederum durch
$L\sin((\lambda-2\mu)x+l+2\mu a)$, dann durch $L\sin((\lambda-3\mu)x+l+3\mu a)$ usw. Um einen entsprechenden Schluss auf Kosinus auszudehnen, genügt die Bemerkung, dass anstelle der Sinus Kosinus auftreten,
wenn nur $l$ durch $l+90^{0}$ ersetzt wird. \Needspace{18\baselineskip}
Daraus folgt: Kommt in $X^{\prime\prime}$ ein Glied
$L\cos\lambda x$ vor, wobei $\lambda$ eine ganze Zahl größer als $\frac12\mu$ bezeichnet, die sich daher in die Form
$\lambda=\nu\mu\pm\lambda^{\prime}$ bringen lässt, sodass $\nu$ ganzzahlig und $\lambda^{\prime}$ nicht größer als $\frac12\mu$ ist, so darf dieses Glied durch
\[
\begin{aligned}
&L\cos(\pm\lambda^{\prime}x+\nu\mu a)=L\cos\nu\mu a\cos\lambda^{\prime}x\mp L\sin\nu\mu a\sin\lambda^{\prime}x
\end{aligned}
\]
ersetzt werden; ebenso darf ein solches Glied $L\sin\lambda x$ durch
\[
\begin{aligned}
&L\sin(\pm\lambda^{\prime}x+\nu\mu a)=L\sin\nu\mu a\cos\lambda^{\prime}x\pm L\cos\nu\mu a\sin\lambda^{\prime}x
\end{aligned}
\]
ersetzt werden. Auf diese Weise wird die Funktion $X^{\prime\prime}$ offenbar auf eine andere reduziert, die gewiss höchstens von der
$\frac12\mu^{\mathrm{ten}}$ Ordnung ist.

\Needspace{27\baselineskip}
Durch diese Operation geht also $X^{\prime\prime}$ stets in $X^{\prime}$ selbst über, wenn $\mu$
ungerade ist; im anderen Fall, in dem $\mu$ gerade ist, dagegen gewiss in eine Funktion, die
sich nur in den Koeffizienten von $\cos mx$ und $\sin mx$ von der Funktion $X^{\prime}$ unterscheiden
kann. Um aus jenen Koeffizienten die entsprechenden Koeffizienten in $X^{\prime}$ herzuleiten, kann die allgemeine Methode von Artikel 15 angewandt werden. Aus ihr folgt ohne Schwierigkeit: Sind
die letzten Glieder in jener Funktion $K\cos mx+L\sin mx$, so müssen sie, damit die Funktion $X^{\prime}$ entsteht, durch
\[
\begin{aligned}
&\quad(K\cos ma+L\sin ma)\cos ma\cos mx\\[5pt]
&+(K\cos ma+L\sin ma)\sin ma\sin mx
\end{aligned}
\]
ersetzt werden. Diese Glieder werden $=K\cos mx+L\sin mx$, wenn zwischen $K$ und $L$ die Gleichung $K\sin ma=L\cos ma$
gilt, wie sich durch Rechnung leicht bestätigt; dann ist jene Funktion also bereits vollständig mit $X^{\prime}$ identisch.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\SourceLeaf{312}
\Needspace{35\baselineskip}
\InterpolationArticle{25}
Wenn die Funktion $X$ nicht mit den Gliedern $\cos mx$, $\sin mx$ abbricht, sondern weiter fortläuft, und die Koeffizienten der folgenden Glieder noch zu beträchtlich sind, als dass man sie vernachlässigen dürfte, werden die Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. in der Funktion $X^{\prime}$, die den $\mu$ Werten der Funktion $X$ genügt, welche für $x=a,b,c,d$ usw. eine vollständige Periode bilden, von den entsprechenden Koeffizienten $\alpha,\alpha^{\prime},\beta^{\prime}$ usw. merklich abweichen. Wenn wir also anstelle der Periode $x=a,b,c,d$ usw. eine andere Periode von $\mu$ Gliedern, etwa für $x=a^{\prime},b^{\prime},c^{\prime},d^{\prime}$ usw., auf ähnliche Weise behandeln und eine Funktion der $m^{\mathrm{ten}}$ Ordnung entwickeln, die diesen neuen Werten der Funktion $X$ genügt, und sie wie $X^{\prime}$ durch den Ausdruck
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+.\,.\,.+\gamma^m\cos mx\\[5pt]
&\phantom{\gamma}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+.\,.\,.+\delta^m\sin mx
\end{aligned}
\]
darstellen, so werden wir für die Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. nun Werte erhalten, die von den zuvor gefundenen merklich verschieden sind. Hieraus wird ersichtlich, wie diese Koeffizienten als \textit{veränderlich} betrachtet werden dürfen. Da nämlich aus den Artikeln 21, 23 hervorgeht, dass jeder von ihnen durch den Winkel $\mu a^{\prime}$ ebenso bestimmt wird wie die früheren Werte durch den Winkel $\mu a$, kann jeder Koeffizient als Funktion des unbestimmten Winkels $y$ betrachtet werden, ähnlich wie $X$ eine Funktion des Winkels $x$ ist. \Needspace{34\baselineskip}
Nehmen wir nun an, dass $\mu\nu=\pi$ Werte der Funktion $X$, die eine vollständige Periode bilden, für
\[
\begin{aligned}
&x=a,a^{\prime},a^{\prime\prime},.\,.\,.b,b^{\prime},b^{\prime\prime},.\,.\,.c,c^{\prime},c^{\prime\prime},.\,.\,.d,d^{\prime},d^{\prime\prime}.\,.\,.\text{ usw.}
\end{aligned}
\]
bekannt sind, sodass
\[
\begin{aligned}
&a^{\prime}=a+\tfrac1\pi360^{0}.\\[5pt]
&a^{\prime\prime}=a+\tfrac2\pi360^{0}\text{ usw.}\\[5pt]
&b=a+\tfrac\nu\pi360^{0}=a+\tfrac1\mu360^{0},\\[5pt]
&b^{\prime}=a+\tfrac{\nu+1}\pi360^{0}=a^{\prime}+\tfrac1\mu360^{0}\text{ usw.}\\[5pt]
&c=a+\tfrac{2\nu}\pi360^{0}=a+\tfrac2\mu360^{0}\text{ usw.}
\end{aligned}
\]
gilt und ersichtlich ist, dass sich diese Periode von $\pi$ Gliedern in $\nu$ Perioden von $\mu$ Gliedern für
\[
\begin{aligned}
&x=a,\ b,\ c,\ d\text{ usw.}\\[5pt]
&x=a^{\prime},\ b^{\prime},\ c^{\prime},\ d^{\prime}\text{ usw.}\\[5pt]
&x=a^{\prime\prime},\ b^{\prime\prime},\ c^{\prime\prime},\ d^{\prime\prime}\text{ usw.}\\[5pt]
&\text{usw.}
\end{aligned}
\]
zerlegen lässt. Wenn wir also für jede einzelne Periode auf die gezeigte Weise die Funktion
\SourceLeaf{313}
$X^{\prime}$ entwickeln, erhalten wir $\nu$ Werte jedes Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime}$ usw., die nacheinander den folgenden Werten von $y$ entsprechen:
\[
\begin{aligned}
&y=\mu a,\\[5pt]
& y=\mu a^{\prime}=\mu a+\tfrac1\nu360^{0},\\[5pt]
& y=\mu a^{\prime\prime}=\mu a+\tfrac2\nu360^{0}\text{ usw.}
\end{aligned}
\]
\textit{und daher vollständige Perioden von $\nu$ Gliedern bilden}. \Needspace{40\baselineskip}
Somit lässt sich nach unserer Methode jeder Koeffizient $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. durch einen Ausdruck der Form
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos y+\varepsilon^{\prime\prime}\cos2y+.\,.\,.\,.+\varepsilon^n\cos ny\\[5pt]
&\phantom{\varepsilon}+\zeta^{\prime}\sin y+\zeta^{\prime\prime}\sin2y+.\,.\,.\,.+\zeta^n\sin ny
\end{aligned}
\]
darstellen, wobei $n$ entweder $=\tfrac12\nu-\tfrac12$ oder $=\tfrac12\nu$ ist, je nachdem, ob $\nu$ ungerade oder gerade ist. Offenbar erhält ein solcher Ausdruck bei der Einsetzung von $y=\mu b,\mu c,\mu d$ usw. denselben Wert wie bei $y=\mu a$; ebenso bei $y=\mu b^{\prime},\mu c^{\prime},\mu d^{\prime}$ usw. denselben wie bei $y=\mu a^{\prime}$, und so weiter. Werden daher in
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\text{ usw.}\\[5pt]
&\phantom{\gamma}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\text{ usw.}
\end{aligned}
\]
für die einzelnen Koeffizienten $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. diese Funktionen des unbestimmten Winkels $y$ eingesetzt, so entsteht eine Funktion $Z$, die zwei Winkel $x,y$ enthält; dabei geht $Z$ in die aus der ersten Periode hergeleitete Funktion $X^{\prime}$ über, wenn für $y$ einer der Werte $\mu a,\mu b,\mu c,\mu d$ usw. eingesetzt wird. Wird dagegen für $y$ einer der Werte $\mu a^{\prime},\mu b^{\prime},\mu c^{\prime},\mu d^{\prime}$ usw. genommen, so geht $Z$ in die aus der zweiten Periode gewonnene Funktion über. Hieraus folgt schließlich: Schreibt man in $Z$ für $y$ unmittelbar $\mu x$, sodass eine Funktion von $x$ allein entsteht ($X^{\prime\prime}$), so wird diese so beschaffen sein, dass sie für alle $\pi$ Werte von $x$ den vorgegebenen Werten der Funktion $X$ genügt.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{22\baselineskip}
\InterpolationArticle{26}
Wäre die Methode der Artikel 20, 22 auf alle $\pi$ vorgegebenen Werte unmittelbar angewandt worden, ohne sie zuvor in $\nu$ kleinere Perioden zu zerlegen, so wäre eine Funktion ($X^{\prime\prime\prime}$) der $\tfrac12\pi-\tfrac12^{\mathrm{ten}}$ oder $\tfrac12\pi^{\mathrm{ten}}$ Ordnung entstanden, je nachdem, ob $\pi$ ungerade oder gerade ist; diese werden wir nun mit der Funktion $X^{\prime\prime}$ vergleichen. Da die letztere, wenn sie gehörig reduziert ist, offenbar bis zur $\mu n+m^{\mathrm{te}}$ Ordnung reicht, werden wir drei Fälle unterscheiden.

I. Sind sowohl $\mu$ als auch $\nu$ ungerade, so wird $\mu n+m=\tfrac12\mu\nu-\tfrac12=\tfrac12\pi-\tfrac12$ sein. Hieraus ist klar, dass $X^{\prime\prime}$ mit $X^{\prime\prime\prime}$ vollständig identisch sein muss.

\Needspace{31\baselineskip}
II. Ist $\mu$ gerade und $\nu$ ungerade, so ergibt sich $\mu n+m=\tfrac12\mu\nu=\tfrac12\pi$, und somit ist $X^{\prime\prime}$ von dersel\SourceLeaf{314}%
ben Ordnung wie $X^{\prime\prime\prime}$. Daher genügt es, die letzten Glieder beider Funktionen zu vergleichen. Es ist nicht schwer zu sehen, dass diese letzten Glieder in $X^{\prime\prime}$ ausschließlich aus den Gliedern $\gamma^m\cos mx+\delta^m\sin mx$ entstehen, und zwar aus denjenigen Gliedern der Koeffizienten $\gamma^m,\delta^m$, welche $\cos ny$ und $\sin ny$ oder $\cos\mu nx$ und $\sin\mu nx$ enthalten. Diese Glieder seien
\[
\begin{aligned}
&\text{in }\gamma^m\quad.\,.\,.\,.\quad k\cos\mu nx+l\sin\mu nx\\[5pt]
&\text{in }\delta^m\quad.\,.\,.\,.\quad k^{\prime}\cos\mu nx+l^{\prime}\sin\mu nx
\end{aligned}
\]
Hieraus entsteht in $X^{\prime\prime}$
\[
\begin{aligned}
&(k\cos\mu nx+l\sin\mu nx)\cos mx\\[5pt]
&\qquad{}+(k^{\prime}\cos\mu nx+l^{\prime}\sin\mu nx)\sin mx
\end{aligned}
\]
woraus die folgenden Glieder der $\mu n+m^{\mathrm{ten}}$ Ordnung hervorgehen:
\[
\begin{aligned}
&\tfrac12(k-l^{\prime})\cos(\mu n+m)x+\tfrac12(l+k^{\prime})\sin(\mu n+m)x
\end{aligned}
\]
Nun lässt sich zwar ohne Schwierigkeit \textit{aus der Bildung der Koeffizienten} zeigen, dass
\[
\begin{aligned}
&(k-l^{\prime})\sin(\mu n+m)a=(l+k^{\prime})\cos(\mu n+m)a
\end{aligned}
\]
\Needspace{46\baselineskip}
doch ziehen wir die folgende Methode vor, die eleganter erscheint. Aus Artikel 24 folgt, dass
\[
\begin{aligned}
&\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y=0
\end{aligned}
\]
\textit{sowohl} dann gilt, wenn für $y$ der Wert $\mu a$ und für $\gamma^m,\delta^m$ die aus der ersten Periode hergeleiteten Werte eingesetzt werden,
\textit{als auch} dann, wenn für $y$ der Wert $\mu a^{\prime}$ und für $\gamma^m,\delta^m$ die aus der zweiten Periode hergeleiteten Werte eingesetzt werden, usw. Werden also für $\gamma^m,\delta^m$ die gefundenen unbestimmten Ausdrücke eingesetzt, sodass $\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y$ zu einer Funktion des Winkels $y$ von der Form $G$ wird, die bis zur $n+\tfrac12=\tfrac12\nu$ Ordnung reicht, so wird diese für alle $\nu$ Werte von $y$, nämlich $\mu a,\mu a^{\prime},\mu a^{\prime\prime}$ usw., $=0$ und ist daher nach Artikel 14 durch
\[
\begin{aligned}
&\sin\tfrac12(y-\mu a)\sin\tfrac12(y-\mu a^{\prime})\sin\tfrac12(y-\mu a^{\prime\prime})\text{ usw.}
\end{aligned}
\]
teilbar, somit auch durch $\sin\tfrac12\nu(y-\mu a)$, und folglich von der Form $h\sin\tfrac12\nu(y-\mu a)$, wobei $h$ eine feste Größe ist. Daher müssen die letzten Glieder der entwickelten Funktion $\gamma^m\sin\tfrac12y-\delta^m\cos\tfrac12y$
\[
\begin{aligned}
&-h\sin\tfrac12\pi a\cos\tfrac12\nu y+h\cos\tfrac12\pi a\sin\tfrac12\nu y
\end{aligned}
\]
sein und alle vorangehenden verschwinden; jene letzten Glieder werden aber offenbar
\SourceLeaf{315}
\[
\begin{aligned}
&=-\tfrac12(l+k^{\prime})\cos(n+\tfrac12)y+\tfrac12(k-l^{\prime})\sin(n+\tfrac12)y
\end{aligned}
\]
Somit wird
\[
\begin{aligned}
&\tfrac12(k-l^{\prime})=h\cos\tfrac12\pi a=h\cos\tfrac12(\mu n+m)a\\[5pt]
&\tfrac12(l+k^{\prime})=h\sin\tfrac12\pi a=h\sin\tfrac12(\mu n+m)a\qquad\text{Q.~E.~D.}
\end{aligned}
\]
sein. Diese Gleichung wird aber genau das Kriterium für die letzten Koeffizienten der Funktion
$X^{\prime\prime\prime}$ sein, wie in Artikel 24 gezeigt worden ist; daher wird auch in diesem Fall die Funktion $X^{\prime\prime}$ mit $X^{\prime\prime\prime}$
vollständig identisch sein.

\Needspace{32\baselineskip}
III. Ist $\nu$ gerade, so ergibt sich $\mu n+m=\tfrac12\pi+m$, und somit ist $X^{\prime\prime}$ von höherer Ordnung
als $X^{\prime\prime\prime}$. Es ist aber leicht zu sehen, dass alle Glieder in $X^{\prime\prime}$, welche die
$\tfrac12\pi^{\mathrm{te}}$ Ordnung überschreiten, ausschließlich aus denjenigen Gliedern der einzelnen
Koeffizienten $\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ usw. hervorgehen, welche $\cos ny$ und
$\sin ny$ oder $\cos\mu nx$ und $\sin\mu nx$ enthalten. Diese Glieder seien im Ausdruck für
einen beliebigen Koeffizienten $\gamma^\lambda$ oder $\delta^\lambda$ gleich $k\cos\mu nx+l\sin\mu nx$;
aus ihnen entsteht in $X^{\prime\prime}$
\[
\begin{aligned}
&(k\cos\mu nx+l\sin\mu nx)\cos\lambda x\quad\text{im ersten Fall}\\[5pt]
&\text{oder}\quad(k\cos\mu nx+l\sin\mu nx)\sin\lambda x\quad\text{im zweiten Fall}
\end{aligned}
\]
und hieraus
\[
\begin{aligned}
&\tfrac12k\cos(\mu n+\lambda)x+\tfrac12l\sin(\mu n+\lambda)x\\[5pt]
&+\tfrac12k\cos(\mu n-\lambda)x+\tfrac12l\sin(\mu n-\lambda)x
\end{aligned}
\]
im ersten Fall und
\[
\begin{aligned}
&-\tfrac12l\cos(\mu n+\lambda)x+\tfrac12k\sin(\mu n+\lambda)x\\[5pt]
&+\tfrac12l\cos(\mu n-\lambda)x-\tfrac12k\sin(\mu n-\lambda)x
\end{aligned}
\]
im zweiten Fall. Nach Artikel 24 muss man aber für $\cos(\mu n+\lambda)x$
oder $\cos(\tfrac12\pi+\lambda)x$ den Ausdruck $\cos\pi a\cos(\tfrac12\pi-\lambda)x+\sin\pi a\sin(\tfrac12\pi-\lambda)x$ einsetzen,
und für $\sin(\mu n+\lambda)x$ oder $\sin(\tfrac12\pi+\lambda)x$ den Ausdruck
$\sin\pi a\cos(\tfrac12\pi-\lambda)x-\cos\pi a\sin(\tfrac12\pi-\lambda)x$.
Daher werden wir im ersten Fall
\[
\begin{aligned}
&\tfrac12(k+k\cos\pi a+l\sin\pi a)\cos(\tfrac12\pi-\lambda)x\\[5pt]
&+\tfrac12(l+k\sin\pi a-l\cos\pi a)\sin(\tfrac12\pi-\lambda)x
\end{aligned}
\]
und im zweiten Fall
\[
\begin{aligned}
&\tfrac12(l-l\cos\pi a+k\sin\pi a)\cos(\tfrac12\pi-\lambda)x\\[5pt]
&-\tfrac12(k+l\sin\pi a+k\cos\pi a)\sin(\tfrac12\pi-\lambda)x
\end{aligned}
\]
\SourceLeaf{316}
erhalten. Aus der Gleichung $k\sin\tfrac12\pi a=l\cos\tfrac12\pi a$ aber, die in beiden Fällen
zwischen $k$ und $l$ gelten muss (Artikel 24), folgt ohne Schwierigkeit
\[
\begin{aligned}
&\tfrac12(k+k\cos\pi a+l\sin\pi a)=k\\[5pt]
&\tfrac12(l+k\sin\pi a-l\cos\pi a)=l
\end{aligned}
\]
\Needspace{32\baselineskip}
Hieraus folgt schließlich, dass man für diejenigen Teile in $X^{\prime\prime}$, die aus den letzten Gliedern
\[
\begin{aligned}
&k\cos ny+l\sin ny
\end{aligned}
\]
eines jeden Koeffizienten $\gamma^\lambda$ oder $\delta^\lambda$ hervorgehen würden,
wobei $\lambda$ einen Index größer als 0 bezeichnet, unmittelbar
\[
\begin{aligned}
&k\cos(\tfrac12\pi-\lambda)x+l\sin(\tfrac12\pi-\lambda)x\\[5pt]
&\qquad\text{im ersten Fall, oder}\\[5pt]
&l\cos(\tfrac12\pi-\lambda)x-k\sin(\tfrac12\pi-\lambda)x\\[5pt]
&\qquad\text{im zweiten Fall}
\end{aligned}
\]
einsetzen darf. Auf diese Weise erhalten wir anstelle der Funktion $X^{\prime\prime}$, die bis zur $\tfrac12\pi+m^{\mathrm{te}}$
Ordnung reichen würde, eine andere, $X^{\prime\prime\prime\prime}$, welche die $\tfrac12\pi^{\mathrm{te}}$
Ordnung nicht überschreitet. Es bleibt daher nur noch, die Koeffizienten des Kosinus und Sinus des Winkels
$\tfrac12\pi x$, die in dieser Funktion offenbar dieselben geblieben sind wie in $X^{\prime\prime}$, mit
den entsprechenden Koeffizienten in $X^{\prime\prime\prime}$ zu vergleichen. Bei einiger Aufmerksamkeit
sieht man aber, dass diese Glieder ausschließlich aus dem ersten Koeffizienten $\gamma$ entstehen, und zwar
aus dessen letzten Gliedern. Werden diese durch $k\cos ny+l\sin ny$ dargestellt, so werden jene
$k\cos\tfrac12\pi x+l\sin\tfrac12\pi x$ und sind daher notwendig mit den entsprechenden Gliedern in
$X^{\prime\prime\prime}$ identisch. Hieraus folgt also, dass die Funktion $X^{\prime\prime\prime\prime}$, die nach den
soeben gegebenen Vorschriften anstelle der Funktion $X^{\prime\prime}$ erhalten wird, mit der Funktion $X^{\prime\prime\prime}$
vollständig identisch wird.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{45\baselineskip}
\InterpolationArticle{27}
Für den Fall also, dass die Anzahl der vorgegebenen Werte der Funktion $X$, die eine vollständige Periode bilden, eine zusammengesetzte Zahl $=\pi=\mu\nu$ ist, haben wir in den Artikeln 25, 26 gelernt, durch Zerlegung jener Periode in $\nu$ Perioden von $\mu$ Gliedern dieselbe Funktion herzuleiten, die allen gegebenen Werten genügt, wie sie bei unmittelbarer Anwendung der allgemeinen Theorie auf die gesamte Periode entstehen würde. Dass die erstere Methode die Mühe der mechanischen Rechnung stärker vermindert, wird aber die Praxis denjenigen lehren, der es versucht. Es wird nun keiner weiteren Erklärung bedürfen, wie jene Zerlegung noch weiter ausgedehnt und auf den Fall angewandt werden kann, dass die Gesamtzahl aller vorgegebenen Werte aus drei oder mehr Faktoren zusammengesetzt ist, etwa wenn die Zahl $\mu$
\SourceLeaf{317}
wieder zusammengesetzt wäre; in diesem Fall lässt sich offenbar jede Periode von $\mu$ Gliedern in mehrere kleinere Perioden unterteilen. Von den vielen anderen Bemerkungen, die der praktischen Anwendung dienen, werden wir hier nur die folgenden berühren. Die Werte solcher Summen wie
\[
\begin{aligned}
&A\cos\lambda a+B\cos\lambda b+C\cos\lambda c\\[5pt]
&\qquad{}+D\cos\lambda d+\text{usw.}=p\\[5pt]
&A\sin\lambda a+B\sin\lambda b+C\sin\lambda c\\[5pt]
&\qquad{}+D\sin\lambda d+\text{usw.}=q
\end{aligned}
\]
(wobei wir wie zuvor $b-a=c-b=d\quad c\ \text{usw.}=\tfrac1\mu360^{\mathord{0}}=\Delta$ voraussetzen)
lassen sich häufig, sofern noch nicht $a=0$ gilt, bequemer durch die Formeln
\[
\begin{aligned}
&A+B\cos\lambda\Delta+C\cos2\lambda\Delta\\[5pt]
&\qquad{}+D\cos3\lambda\Delta+\text{usw.}=P\\[5pt]
&B\sin\lambda\Delta+C\sin2\lambda\Delta\\[5pt]
&\qquad{}+D\sin3\lambda\Delta+\text{usw.}=Q
\end{aligned}
\]
$p=P\cos a-Q\sin a$, $q=P\sin a+Q\cos a$ bestimmen, oder auch, indem man
$\frac QP=\operatorname{tang}\varphi$ und $\frac P{\cos\varphi}=\frac Q{\sin\varphi}=R$ setzt,
durch die Formeln $p=R\cos(\varphi+a)$, $q=R\sin(\varphi+a)$.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{45\baselineskip}
\InterpolationArticle{28}
\textit{Beispiel.} In der vom angesehenen Baron \textsc{de Zach} herausgegebenen gelehrten Korrespondenz, Band X, S. 188, findet sich eine Tafel, welche die nördliche und südliche Grenze des Zodiaks der \textit{Pallas} angibt. Die Deklination jeder der beiden Grenzen wird als periodische Funktion der Rektaszension betrachtet, die in jener Tafel in Schritten von fünf Grad fortschreitet. Zur Veranschaulichung der vorangehenden Untersuchungen werden wir hier eine Anwendung auf die nördliche Grenze machen; deren Deklination wird also für uns $X$ und deren Rektaszension $x$ sein. Aus jener Tafel entnehmen wir die folgende Periode von 12 Gliedern:
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{r|r r l c r}
x&\multicolumn{5}{c}{X}\\ \hline
0^{\mathord{0}}&6^{\mathord{0}}&48^{\prime}&\text{N.}&=+&408^{\prime}\\
30&1&29&.\,.\,.\,.\,.\,.\,.&+&89\\
60&1&6&\text{S.}\,.\,.&-&66\\
90&0&10&\text{N.}\,.\,.\,.&+&10\\
120&5&38&.\,.\,.\,.\,.\,.\,.&+&338\\
150&13&27&.\,.\,.\,.\,.\,.\,.&+&807\\
180&20&38&.\,.\,.\,.\,.\,.\,.&+&1238\\
210&25&11&.\,.\,.\,.\,.\,.\,.&+&1511\\
240&26&23&.\,.\,.\,.\,.\,.\,.&+&1583\\
270&24&22&.\,.\,.\,.\,.\,.\,.&+&1462\\
300&19&43&.\,.\,.\,.\,.\,.\,.&+&1183\\
330&13&24&.\,.\,.\,.\,.\,.\,.&+&804
\end{array}
\]}
\SourceLeaf{318}
\Needspace{47\baselineskip}
Teilen wir diese Periode zunächst in drei Perioden von je vier Gliedern:
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{r r|r r|r r}
a=0^{\mathord{0}}&A=+408&a^{\prime}=30^{\mathord{0}}&A^{\prime}=+89&a^{\prime\prime}=60^{\mathord{0}}&A^{\prime\prime}=-66\\
b=90^{\mathord{0}}&B=+10&b^{\prime}=120^{\mathord{0}}&B^{\prime}=+338&b^{\prime\prime}=150^{\mathord{0}}&B^{\prime\prime}=+807\\
c=180^{\mathord{0}}&C=+1238&c^{\prime}=210^{\mathord{0}}&C^{\prime}=+1511&c^{\prime\prime}=240^{\mathord{0}}&C^{\prime\prime}=+1583\\
d=270^{\mathord{0}}&D=+1462&d^{\prime}=300^{\mathord{0}}&D^{\prime}=+1183&d^{\prime\prime}=330^{\mathord{0}}&D^{\prime\prime}=+804
\end{array}
\]}
In der Formel
\[
\begin{aligned}
&X^{\prime}={}\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x\\[5pt]
&+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x
\end{aligned}
\]
ergibt sich also
\[
\begin{aligned}
&\gamma=\tfrac14(A+B+C+D)=779^{\prime}{,}5\\[5pt]
&\gamma^{\prime}=\tfrac12(A\cos a+B\cos b+C\cos c+D\cos d)\\[5pt]
&=\tfrac12(A-C)=-415^{\prime}{,}0\\[5pt]
&\delta^{\prime}=\tfrac12(A\sin a+B\sin b+C\sin c+D\sin d)\\[5pt]
&=\tfrac12(B-D)=-726^{\prime}{,}0\\[5pt]
&\gamma^{\prime\prime}=\tfrac14(A\cos2a+B\cos2b+C\cos2c+D\cos2d)\\[5pt]
&=\tfrac14(A-B+C-D)\\[5pt]
&=+43^{\prime}{,}5\\[5pt]
&\delta^{\prime\prime}=\tfrac14(A\sin2a+B\sin2b+C\sin2c+D\sin2d)=0
\end{aligned}
\]
und entsprechend für die zweite und dritte Periode. Auf diese Weise entsteht
{\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{l|r|r|r|r|r|r}
\text{Für die Periode}&\text{bei }y=4x&\gamma&\gamma^{\prime}&\delta^{\prime}&\gamma^{\prime\prime}&\delta^{\prime\prime}\\ \hline
\text{erste}&0^{\mathord{0}}&+779{,}5&-415{,}0&-726{,}0&+43{,}5&0\\
\text{zweite}&120^{\mathord{0}}&+780{,}2&-404{,}5&-721{,}4&+9{,}9&+17{,}1\\
\text{dritte}&240^{\mathord{0}}&+782{,}0&-413{,}5&-713{,}3&+11{,}7&-20{,}3
\end{array}
\]}
\Needspace{42\baselineskip}
Hier wird ferner $\gamma$ durch die Formel
\[
\begin{aligned}
&\tfrac13(779^{\prime}{,}5+780{,}2+782{,}0)\\[5pt]
&+\tfrac23(779{,}5+780{,}2\cos120^{\mathord{0}}+782{,}0\cos240^{\mathord{0}})\cos4x\\[5pt]
&+\tfrac23(780{,}2\sin120^{\mathord{0}}+782{,}0\sin240^{\mathord{0}})\sin4x
\end{aligned}
\]
oder durch
\[
\begin{aligned}
&780{,}6-1{,}1\cos4x-1{,}0\sin4x,\quad\text{und ebenso}
\end{aligned}
\]
\[
\begin{aligned}
&\gamma^{\prime}\quad\text{durch}\quad-411{,}0-4{,}0\cos4x+5{,}2\sin4x\\[5pt]
&\delta^{\prime}\quad\text{durch}\quad-720{,}2-5{,}8\cos4x-4{,}7\sin4x\\[5pt]
&\gamma^{\prime\prime}\quad\text{durch}\quad+21{,}7+21{,}8\cos4x-1{,}1\sin4x\\[5pt]
&\delta^{\prime\prime}\quad\text{durch}\quad-1{,}1+1{,}1\cos4x+21{,}6\sin4x
\end{aligned}
\]
dargestellt. Werden diese Werte in $X^{\prime}$ eingesetzt, so entsteht die folgende Formel, welche die 12 vorgegebenen Werte darstellt:
\SourceLeaf{319}
\[
\begin{aligned}
&+780{,}6\\[5pt]
&-411{,}0\cos x-720{,}2\sin x\\[5pt]
&+43{,}4\cos2x-2{,}2\sin2x\\[5pt]
&-4{,}3\cos3x+5{,}5\sin3x\\[5pt]
&-1{,}1\cos4x-1.0\sin4x\\[5pt]
&+0{,}3\cos5x-0{,}3\sin5x\\[5pt]
&+0{,}1\cos6x
\end{aligned}
\]
\Needspace{42\baselineskip}
Teilen wir zweitens dieselbe Periode in vier Perioden von je drei Gliedern, deren jeder also durch eine Formel erster Ordnung
\[
\begin{aligned}
&X^{\prime}=\gamma+\gamma^{\prime}\cos x+\delta^{\prime}\sin x
\end{aligned}
\]
genügt werden muss. Hier findet sich
\begin{center}
\begin{tabular}{r|c|r|r|r}
Für die Periode & bei $y=3x$ & $\gamma$ & $\gamma^{\prime}$ & $\delta^{\prime}$\\\hline
erste & $0^{0}$ & $+776{,}3$ & $-368{,}3$ & $-718{,}8$\\
zweite & $90^{0}$ & $+786{,}0$ & $-414{,}5$ & $-676{,}0$\\
dritte & $180^{0}$ & $+785{,}0$ & $-453{,}0$ & $-721{,}1$\\
vierte & $270^{0}$ & $+775{,}0$ & $-408{,}2$ & $-765{,}0$
\end{tabular}
\end{center}
woraus sich die folgenden Formeln zur Darstellung von $\gamma,\gamma^{\prime},\delta^{\prime}$ herleiten:
\[
\begin{aligned}
&\gamma\quad.\,.\,.\,.\quad+780{,}6-4{,}3\cos3x+5{,}5\sin3x\\[5pt]
&\qquad{}+0{,}1\cos6x\\[5pt]
&\gamma^{\prime}\quad.\,.\,.\,.\quad-411{,}0+42{,}3\cos3x-3{,}2\sin3x\\[5pt]
&\qquad{}+0{,}3\cos6x\\[5pt]
&\delta^{\prime}\quad.\,.\,.\,.\quad-720{,}2+1{,}2\cos3x+44{,}5\sin3x\\[5pt]
&\qquad{}+0{,}3\cos6x
\end{aligned}
\]
Werden diese Werte in $\gamma+\gamma^{\prime}\cos x+\delta^{\prime}\sin x$ eingesetzt und die letzten Teile in $\gamma,\gamma^{\prime},\delta^{\prime}$, die $\cos6x$ enthalten, nach den Vorschriften von Artikel 26 behandelt, so ergibt sich genau dieselbe Formel, zu der wir oben gelangt sind.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{46\baselineskip}
\InterpolationArticle{29}
Es bleiben die Fälle, in denen in der Funktion $X$ nur Kosinus oder nur Sinus vorkommen, die wir in den Artikeln 16, 17 allgemein behandelt haben. Wie zuvor werden wir voraussetzen, dass eine Periode von $\mu$ Gliedern gegeben ist, etwa $X=A,B,C,D$ usw. für $x=a,b,c,d$ usw. Hier sind jedoch zwei Fälle sorgfältig zu unterscheiden, da sie verschieden behandelt werden müssen:

der $1^{\mathrm{te}}$ Fall, in dem $a$ das Komplement eines der folgenden Werte $b,c,d$ usw. zu $360^{0}$ oder zu $0$ oder zu einem Vielfachen des Umfangs ist. Dieses Glied sei $a+\frac{k}{\mu}360^{0}$,
\SourceLeaf{320}
und es sei $a+\frac{k}{\mu}360^{0}+a=l\times360^{0}$ oder $a=(\mu l-k)\frac{180}{\mu}$. Daher wird in diesem Fall $a$ durch $\frac{180}{\mu}$ teilbar sein, also $\sin\mu a=0$; ferner gilt $b=(\mu l-k+2)\frac{180^{0}}{\mu}$ und $\sin\mu b=0$, und ebenso für die folgenden Werte $c,d$ usw. Unter der Voraussetzung also, dass $a$ kleiner als $\frac{360^{0}}{\mu}$, aber nicht negativ ist (was zulässig ist, da man von allen $a,b,c,d$ usw. das nächstkleinere Vielfache des ganzen Umfangs abziehen und den kleinsten der Reste, der jene Eigenschaft haben wird, als Anfang der Periode nehmen darf), wird entweder $a=0$ und $b=\frac1\mu360^{0}$, $c=\frac2\mu360^{0}$, $d=\frac3\mu360^{0}$ usw. gelten; oder $a=\frac1\mu180^{0}$, $b=\frac3\mu180^{0}$, $c=\frac5\mu180^{0}$, $d=\frac7\mu180^{0}$ usw.

\Needspace{22\baselineskip}
und der $2^{\mathrm{te}}$ Fall, in dem es nicht das Komplement irgendeines der folgenden Werte $b,c,d$ usw. zu $360^{0}$ oder $0$ oder einem Vielfachen des Umfangs ist. Hier wird $a$ nicht durch $\frac{180^{0}}{\mu}$ teilbar sein, also $\sin\mu a=\sin\mu b=\sin\mu c=\sin\mu d$ usw. nicht $=0$.

Im letzteren Fall kann die allgemeine Methode des Artikels 16 sofort angewandt werden. Im ersteren müssen dagegen von den Werten $a,b,c,d$ usw. (die wir als unter $360^{0}$ reduziert voraussetzen) zuvor alle verworfen werden, die größer als $180^{0}$ sind, da sich ihre Komplemente zu $360^{0}$ unter den übrigen finden; außerdem, wenn sie vorkommen, die Werte $0$ und $180^{0}$, sofern in der Funktion $X$ nur Sinus auftreten. Da die Anwendung der allgemeinen Methode auf diese Weise jedoch weniger zweckmäßig wäre, werden wir diesen Fall unten auf andere Weise erledigen. Wir werden nun mit dem Fall beginnen, in dem $\sin\mu a$ nicht $=0$ ist.
\Needspace{37\baselineskip}
\InterpolationArticle{30}
Zunächst sei $X$ eine Funktion der Form
\[
\begin{aligned}
&\alpha+\alpha^{\prime}\cos x+\alpha^{\prime\prime}\cos2x+\alpha^{\prime\prime\prime}\cos3x+.\,.\,.+\alpha^{n}\cos nx
\end{aligned}
\]
somit muss $\mu=n+1$ sein. Hier gilt nach dem zweiten Lemma des Artikels 19
\[
\begin{aligned}
&(\cos t-\cos b)(\cos t-\cos c)(\cos t-\cos d)\ \text{usw.}
\\[5pt]
&=\frac1{2^{\mu-1}}\times\frac{\cos\mu t-\cos\mu a}{\cos t-\cos a}\\[5pt]
&=\frac1{2^{\mu-1}\sin a}\{\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{usw.}+2\sin a\cos(\mu-1)t\}
\end{aligned}
\]
Es lässt sich nämlich leicht bestätigen, dass das Produkt aus der Summe im zweiten Teil dieser Gleichung und $\cos t-\cos a$ den Wert $=\sin a(\cos\mu t-\cos\mu a)$ erhält. Daher ergibt sich auch, wenn man $a$ für $t$ schreibt,
\[
\begin{aligned}
&(\cos a-\cos b)(\cos a-\cos c)(\cos a-\cos d)\ \text{usw.}
\\[5pt]
&=\frac1{2^{\mu-1}\sin a}\{\sin\mu a+2\sin(\mu-1)a\cos a\\[5pt]
&\qquad+2\sin(\mu-2)a\cos2a+\text{usw.}+2\sin a\cos(\mu-1)a\}
\end{aligned}
\]
\Needspace{14\baselineskip}
Die Summe in diesem Ausdruck wird $=\mu\sin\mu a$, wie daraus ersichtlich ist, dass
\SourceLeaf{321}
\[
\begin{aligned}
&\text{zweites Glied}=\sin\mu a+\sin(\mu-2)a\\[5pt]
&\text{letztes Glied}=\sin\mu a-\sin(\mu-2)a\\[5pt]
&\text{ferner, drittes Glied}=\sin\mu a+\sin(\mu-4)a\\[5pt]
&\text{vorletztes Glied}=\sin\mu a-\sin(\mu-4)a\\[5pt]
&\text{usw.}
\end{aligned}
\]
\Needspace{46\baselineskip}
Hieraus folgt, dass der Koeffizient von $A$ in der Formel des Artikels 16 für $T$ gleich
\[
\begin{aligned}
&\frac1{\mu\sin\mu a}\{\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{usw.}+2\sin a\sin(\mu-1)t\}
\end{aligned}
\]
wird. Ganz ähnliche Ausdrücke ergeben sich für die Koeffizienten von $B,C,D$ usw., indem man lediglich $a$ in $b,c,d$ usw. ändert. Setzt man daher
\[
\begin{aligned}
&\varepsilon=\frac1\mu(A+B+C+D+\text{usw.})\\[5pt]
&\varepsilon^{\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-1)a+B\sin(\mu-1)b\\[5pt]
&\qquad{}+C\sin(\mu-1)c+D\sin(\mu-1)d+\text{usw.}\}\\[5pt]
&\varepsilon^{\prime\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-2)a+B\sin(\mu-2)b\\[5pt]
&\qquad{}+C\sin(\mu-2)c+D\sin(\mu-2)d+\text{usw.}\}\\[5pt]
&\varepsilon^{\prime\prime\prime}=\frac2{\mu\sin\mu a}\{A\sin(\mu-3)a+B\sin(\mu-3)b\\[5pt]
&\qquad{}+C\sin(\mu-3)c+D\sin(\mu-3)d+\text{usw.}\}\\[5pt]
&\text{usw.}\\[5pt]
&\varepsilon^{n}=\frac2{\mu\sin\mu a}(A\sin a+B\sin b\\[5pt]
&\qquad{}+C\sin c+D\sin d+\text{usw.})
\end{aligned}
\]
so wird
\[
\begin{aligned}
&T=\varepsilon+\varepsilon^{\prime}\cos t+\varepsilon^{\prime\prime}\cos2t+\varepsilon^{\prime\prime\prime}\cos3t+\text{usw.}\\[5pt]
&\qquad{}+\varepsilon^{n}\cos nt
\end{aligned}
\]
Da diese Formel allgemein für jeden beliebigen Wert von $t$ gelten muss, wird sie notwendig mit $X$ identisch werden, wenn man $t$ in $x$ ändert, und somit werden die Koeffizienten $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ usw. jeweils $\alpha^{\prime},\alpha^{\prime},\alpha^{\prime\prime}$ usw. gleich sein.
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\begingroup
\Needspace{45\baselineskip}
\InterpolationArticle{31}
Da die oben erläuterten Regeln eine Funktion $X^{\prime}$ der Form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+.\,.\,.+\gamma^{m}\cos mx\\[5pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+.\,.\,.\,.+\delta^{m}\sin mx
\end{aligned}
\]
liefern, die alle $\mu$ gegebenen Werte erfüllt und in der $m=\frac12\mu-\frac12$ oder $\frac12\mu$ gilt, je nachdem, ob $\mu$ ungerade oder gerade ist, lohnt es sich, diese Funktion mit der eben gefundenen Funktion
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos x+\varepsilon^{\prime\prime}\cos2x+\varepsilon^{\prime\prime\prime}\cos3x+.\,.\,.\\[5pt]
&\qquad{}+\varepsilon^{\mu-1}\cos(\mu-1)x
\end{aligned}
\]
\endgroup
\SourceLeaf{322}
zu vergleichen, die wir mit $X^{\prime\prime}$ bezeichnen werden. Vergleicht man die in den Artikeln 20, 22 angegebenen Werte der Koeffizienten
$\gamma,\gamma^{\prime},\delta^{\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ usw. mit den eben gefundenen Werten der Koeffizienten
$\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ usw., so findet man
\[
\begin{aligned}
&\varepsilon=\gamma\\[5pt]
&\varepsilon^{\prime}=\gamma^{\prime}-\delta^{\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-1}=\delta^{\prime}\operatorname{cosec}\mu a\\[5pt]
&\varepsilon^{\prime\prime}=\gamma^{\prime\prime}-\delta^{\prime\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-2}=\delta^{\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\varepsilon^{\prime\prime\prime}=\gamma^{\prime\prime\prime}-\delta^{\prime\prime\prime}\operatorname{cotang}\mu a,
\\[5pt]
&\varepsilon^{\mu-3}=\delta^{\prime\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\text{usw., bis zu}\\[5pt]
&\left(\tfrac12\right)\varepsilon^m=\gamma^m-\delta^m\operatorname{cotang}\mu a,
\\[5pt]
&\left(\tfrac12\right)\varepsilon^{\mu-m}=\delta^m\operatorname{cosec}\mu a
\end{aligned}
\]
\Needspace{20\baselineskip}
Der Faktor $\tfrac12$, der $\varepsilon^m$ und $\varepsilon^{\mu-m}$ vorangestellt ist, gilt nur, wenn $\mu$ gerade ist, und muss weggelassen werden, wenn $\mu$ ungerade ist. Auf diese Weise sind im letzteren Fall, in dem $\mu-m=m+1$ gilt, offenbar alle $\mu$ Koeffizienten $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ usw. durch $\gamma,\gamma^{\prime},\delta^{\prime}$ usw. bestimmt; im ersteren dagegen, in dem $m=\mu-m$ gilt, haben wir für den Koeffizienten $\varepsilon^{\frac12\mu}$ zwei Werte $2\gamma^{\frac12\mu}-2\delta^{\frac12\mu}\cot\mu a$, $2\delta^{\frac12\mu}\operatorname{cosec}\mu a$, deren Gleichheit sich aus der Gleichung $\gamma^{\frac12\mu}\sin\tfrac12\mu a=\delta^{\frac12\mu}\cos\tfrac12\mu a$ leicht erkennen lässt und für die wir daher auch diesen Wert $\gamma^{\frac12\mu}-\delta^{\frac12\mu}\operatorname{cotg}\mu a+\delta^{\frac12\mu}\operatorname{cosec}\mu a$ annehmen können.

\Needspace{25\baselineskip}
Hieraus lässt sich leicht ableiten, dass in beiden Fällen
\[
\begin{aligned}
&X^{\prime\prime}-(X^{\prime}-\delta^{\prime}\sin x-\delta^{\prime\prime}\sin2x-\delta^m\sin3x-\text{usw.}-\delta^m\sin mx)\\[5pt]
&=-\operatorname{cotg}\mu a(\delta^{\prime}\cos x+\delta^{\prime\prime}\cos2x+\delta^{\prime\prime\prime}\cos3x+\mathinner{.\,.\,.}+\delta^m\cos mx)\\[5pt]
&\quad+\operatorname{cosec}\mu a(\delta^{\prime}\cos(\mu-1)x+\delta^{\prime\prime}\cos(\mu-2)x+\mathinner{.\,.\,.}+\delta^m\cos(\mu-m)x)
\end{aligned}
\]
gilt. Daraus ist ersichtlich, dass $X^{\prime\prime}$ aus $X^{\prime}$ hervorgeht, wenn man für jeden Term $\delta^\lambda\sin\lambda x$
\[
\begin{aligned}
&-\operatorname{cotg}\mu a\,\delta^\lambda\cos\lambda x+\operatorname{cosec}\mu a\,\delta^\lambda\cos(\mu-\lambda)x
\end{aligned}
\]
oder
\[
\begin{aligned}
&\frac{-\delta^\lambda\cos\mu a\cos\lambda x+\delta^\lambda\cos(\mu-\lambda)x}{\sin\mu a}
\end{aligned}
\]
setzt. Den Vergleich dieser Regel mit den Erläuterungen in Artikel 24 überlassen wir den Lesern.

\Needspace{28\baselineskip}
\InterpolationArticle{32}
Wenn die Funktion $X$ mit $\cos nx$ nicht abbricht, sondern weiter fortläuft, wobei die folgenden Terme durch $\alpha^\mu\cos\mu x+\alpha^{\mu+1}\cos(\mu+1)x+\text{usw.}$ ausgedrückt werden, werden wir erhalten
\SourceLeaf{323}
\[
\begin{aligned}
&\varepsilon=\alpha+\alpha^\mu\cos\mu a+\alpha^{2\mu}\cos2\mu a+\text{usw.}\\[5pt]
&\varepsilon^{\prime}=\frac{1}{\sin\mu a}\{\alpha^{\prime}\sin\mu a+\alpha^{\mu+1}\sin2\mu a+\alpha^{2\mu+1}\sin3\mu a+\text{usw.}\\[5pt]
&\qquad-\alpha^{2\mu-1}\sin\mu a-\alpha^{3\mu-1}\sin2\mu a-\alpha^{4\mu-1}\sin3\mu a-\text{usw.}\}\\[5pt]
&\varepsilon^{\prime\prime}=\frac{1}{\sin\mu a}\{\alpha^{\prime\prime}\sin\mu a+\alpha^{\mu+2}\sin2\mu a+\alpha^{2\mu+2}\sin3\mu+\text{usw.}\\[5pt]
&\qquad-\alpha^{2\mu-2}\sin\mu a-\alpha^{3\mu-2}\sin2\mu a-\alpha^{4\mu-2}\sin3\mu a-\text{usw.}\}\\[5pt]
&\text{usw.}\\[5pt]
&\varepsilon^{\rho-1}=\frac{1}{\sin\mu a}\{\alpha^{\mu-1}\sin\mu a+\alpha^{2\mu-1}\sin2\mu a+\alpha^{3\mu-1}\sin3\mu a+\text{usw.}\\[5pt]
&\qquad-\alpha^{\mu+1}\sin\mu a-\alpha^{2\mu+1}\sin2\mu a-\alpha^{3\mu+1}\sin3\mu a-\text{usw.}\}
\end{aligned}
\]
\Needspace{46\baselineskip}
Aus diesen Formeln lässt sich beurteilen, inwieweit der Unterschied der Koeffizienten $\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime}$ usw. von den wahren $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. vernachlässigt werden darf. In diesem Fall wird also die Funktion $X^{\prime\prime}$ nicht $X$ selbst sein, mit der sie jedoch darin übereinstimmt, dass sie alle $\mu$ gegebenen Werte erfüllt. Alle ähnlichen Funktionen, die diesen Werten genügen, werden aber in der Form $X^{\prime\prime}+Y(\cos\mu x-\cos\mu a)$ enthalten sein, wobei $Y$ eine unbestimmte Funktion des Bogens $x$ von derselben Form wie $X$ bezeichnet, also ohne Sinus. Die Funktion $X^{\prime\prime}$ wird die einzige von der $\mu-1^{\mathrm{ten}}$ Ordnung sein: Jede andere ähnliche Funktion, die den gegebenen Werten genügt, wird zu einer höheren Ordnung aufsteigen. Wäre eine solche Funktion $X^{\prime\prime\prime}$ anderweitig bekannt, so wären alle ähnlichen Funktionen, durch die die gegebenen Werte dargestellt werden, auch in dieser Form $X^{\prime\prime\prime}+Y(\cos\mu x-\cos\mu a)$ enthalten, und $Y$ könnte so bestimmt werden, dass eine auf die $\mu-1^{\mathrm{te}}$ Ordnung erniedrigte Funktion hervorgeht, die eben $X^{\prime\prime}$ sein wird. Die einfachste Methode hierzu scheint jedoch darin zu bestehen, zunächst aus $X^{\prime\prime\prime}$ nach Artikel 24 die Funktion $X^{\prime}$ und hieraus nach Artikel 31 $X^{\prime\prime}$ abzuleiten. Es sei also irgendein Term in $X^{\prime\prime\prime}$ gleich $L\cos\lambda x$, und man setze $\lambda=k\mu+\lambda^{\prime}$, sodass $\lambda^{\prime}<\mu$ und $k$ ganzzahlig ist. Dann muss nach Artikel 24 für jenen Term in $X^{\prime}$
\[
\begin{aligned}
&L\cos k\mu a\cos\lambda^{\prime}x-L\sin k\mu a\sin\lambda^{\prime}x,
\\[5pt]
&\qquad\text{wenn }\lambda^{\prime}<\tfrac12\mu,\quad\text{jedoch nicht }\lambda^{\prime}=0\\[5pt]
&L\cos(k+1)\mu a\cos(\mu-\lambda^{\prime})x+L\sin(k+1)\mu a\sin(\mu-\lambda^{\prime})x.
\\[5pt]
&\qquad\text{wenn }\lambda^{\prime}>\tfrac12\mu\\[5pt]
&L\cos\tfrac12\mu a\cos(k+\tfrac12)\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad{}+L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\sin\tfrac12\mu x,
\\[5pt]
&\qquad\text{wenn }\lambda^{\prime}=\tfrac12\mu
\end{aligned}
\]
geschrieben werden. \Needspace{38\baselineskip}
Hieraus ergibt sich in $X^{\prime\prime}$ nach dem vorigen Artikel im ersten Fall
\[
\begin{aligned}
&L\cos k\mu a\cos\lambda^{\prime}x+L\sin k\mu a\operatorname{cotang}\mu a\cos\lambda^{\prime}x\\[5pt]
&\qquad{}-L\sin k\mu a\operatorname{cosec}\mu a\cos(\mu-\lambda^{\prime})x
\end{aligned}
\]
im zweiten Fall
\[
\begin{aligned}
&L\cos(k+1)\mu a\cos(\mu-\lambda^{\prime})x-L\sin(k+1)\mu a\operatorname{cotg}\mu a\cos(\mu-\lambda^{\prime})x\\[5pt]
&\qquad+L\sin(k+1)\mu a\operatorname{cosec}\mu a\cos\lambda^{\prime}x
\end{aligned}
\]
\SourceLeaf{324}
im dritten Fall
\[
\begin{aligned}
&L\cos\tfrac12\mu a\cos(k+\tfrac12)\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad{}-L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\operatorname{cotg}\mu a\cos\tfrac12\mu x\\[5pt]
&\qquad+L\sin\tfrac12\mu a\cos(k+\tfrac12)\mu a\operatorname{cosec}\mu a\cos\tfrac12\mu x
\end{aligned}
\]
welcher Ausdruck sich in allen drei Fällen auf
\[
\begin{aligned}
&\frac{L\sin(k+1)\mu a\cos\lambda^{\prime}x-L\sin k\mu a\cos(\mu-\lambda^{\prime})x}{\sin\mu a}
\end{aligned}
\]
reduziert. Wenn aber $\lambda^{\prime}=0$ ist, haben wir in $X^{\prime}$ lediglich $L\cos k\mu a$, welcher Term unverändert in $X^{\prime\prime}$ beibehalten wird.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{28\baselineskip}
\InterpolationArticle{33}
Zweitens sei $X$ eine Funktion der Form
\[
\begin{aligned}
&\beta^{\prime}\sin x+\beta^{\prime\prime}\sin2x+\beta^{\prime\prime\prime}\sin3x+\text{usw.}+\beta^n\sin nx
\end{aligned}
\]
somit muss $\mu=n$ sein. Hier wird nach Artikel 30 der Koeffizient von $A$ in der zweiten Formel des Artikels 16 für $T$
\[
\begin{aligned}
&=\frac{1}{\mu\sin\mu a}\times\frac{\sin t}{\sin a}(\sin\mu a+2\sin(\mu-1)a\cos t\\[5pt]
&\qquad{}+2\sin(\mu-2)a\cos2t+\text{usw.}\\[5pt]
&\qquad+2\sin a\cos(\mu-1)t)\\[5pt]
&=\frac{1}{\mu\sin\mu a}(2\cos(\mu-1)a\sin t+2\cos(\mu-2)a\sin2t\\[5pt]
&\qquad{}+2\cos(\mu-3)a\sin3t+\text{usw.}\\[5pt]
&\qquad+2\cos a\sin(\mu-1)t+\sin\mu t)
\end{aligned}
\]
\Needspace{37\baselineskip}
Ganz ähnliche Ausdrücke ergeben sich für die Koeffizienten von $B,C,D$ usw., indem man lediglich den Bogen $a$ in $b,c,d$ usw. ändert. Setzt man daher
\[
\begin{aligned}
&\zeta^{\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-1)a+B\cos(\mu-1)b\\[5pt]
&\qquad{}+C\cos(\mu-1)c+D\cos(\mu-1)d+\text{usw.}\}\\[5pt]
&\zeta^{\prime\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-2)a+B\cos(\mu-2)b\\[5pt]
&\qquad{}+C\cos(\mu-2)c+D\cos(\mu-2)d+\text{usw.}\}\\[5pt]
&\zeta^{\prime\prime\prime}=\frac{2}{\mu\sin\mu a}\{A\cos(\mu-3)a+B\cos(\mu-3)b\\[5pt]
&\qquad{}+C\cos(\mu-3)c+D\cos(\mu-3)d+\text{usw.}\}\\[5pt]
&\text{usw.}\\[5pt]
&\zeta^{\mu-1}=\frac{2}{\mu\sin\mu a}\{A\cos a+B\cos b+C\cos c+D\cos d+\text{usw.}\}\\[5pt]
&\zeta^\mu=\frac{1}{\mu\sin\mu a}\{A+B+C+D+\text{usw.}\}
\end{aligned}
\]
so wird
\[
\begin{aligned}
&T=\zeta^{\prime}\sin t+\zeta^{\prime\prime}\sin2t+\zeta^{\prime\prime\prime}\sin3t+\text{usw.}+\zeta^\mu\sin\mu t
\end{aligned}
\]
Da diese Formel allgemein für jeden beliebigen Wert von $t$ gilt, wird sie notwendig
\SourceLeaf{325}
mit $X$ identisch sein. Ändert man $t$ in $x$, so werden daher die Koeffizienten $\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}$ usw. jeweils $\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}$ usw. gleich sein.

\Needspace{41\baselineskip}
\InterpolationArticle{34}
Wenn wie in Artikel 31 alle gegebenen Werte durch eine solche Funktion
\[
\begin{aligned}
&X^{\prime}={}\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\text{usw.}+\gamma^{m}\cos mx\\[5pt]
&+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\text{usw.}+\delta^{m}\sin mx
\end{aligned}
\]
erfüllt worden sind, wobei $m=\tfrac{1}{2}\mu-\tfrac{1}{2}$ oder $=\tfrac{1}{2}\mu$ ist, je nachdem, ob $\mu$ ungerade oder gerade ist, liefert der Vergleich dieser Funktion mit der folgenden
\[
\begin{aligned}
&X^{\prime\prime}=\zeta^{\prime}\sin x+\zeta^{\prime\prime}\sin 2x+\zeta^{\prime\prime\prime}\sin 3x+\text{usw.}+\zeta^{\mu}\sin\mu x
\end{aligned}
\]
die wir im vorigen Artikel gewonnen haben, diese Gleichungen:
\[
\begin{aligned}
&\zeta^{\mu}=\gamma\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime}=\delta^{\prime}+\gamma^{\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-1}=\gamma^{\prime}\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime\prime}=\delta^{\prime\prime}+\gamma^{\prime\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-2}=\gamma^{\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\zeta^{\prime\prime\prime}=\delta^{\prime\prime\prime}+\gamma^{\prime\prime\prime}\operatorname{cotg}\mu a,\\[5pt]
&\zeta^{\mu-3}=\gamma^{\prime\prime\prime}\operatorname{cosec}\mu a\\[5pt]
&\text{usw., bis zu}\\[5pt]
&(\tfrac{1}{2})\zeta^{m}=\delta^{m}+\gamma^{m}\operatorname{cotg}\mu a,\\[5pt]
&(\tfrac{1}{2})\zeta^{\mu-m}=\gamma^{m}\operatorname{cosec}\mu a
\end{aligned}
\]
\Needspace{40\baselineskip}
Hier gilt der Faktor $\tfrac{1}{2}$, der den Koeffizienten $\zeta^{m},\zeta^{\mu-m}$ vorangestellt ist, nur für den Fall, dass $\mu$ gerade ist; im anderen Fall, in dem $\mu$ ungerade ist, muss er dagegen weggelassen werden. Im letzteren Fall, in dem $\mu-m=m+1$ gilt, haben wir somit für jeden Koeffizienten $\zeta^{\prime},\zeta^{\prime\prime}$ usw. einen durch $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ usw. und $\delta^{\prime},\delta^{\prime\prime}$ usw. bestimmten Wert; im ersteren dagegen, in dem $\mu-m=m$ gilt, für den Koeffizienten $\zeta^{\frac{1}{2}\mu}$ zwei gleiche Werte, für die auch der Wert $\delta^{\frac{1}{2}\mu}+\gamma^{\frac{1}{2}\mu}\operatorname{cotg}\mu a+\gamma^{\frac{1}{2}\mu}\operatorname{cosec}\mu a$ angenommen werden kann. Hieraus folgt
\[
\begin{aligned}
&X^{\prime\prime}={}X^{\prime}-\gamma-\gamma^{\prime}\cos x-\gamma^{\prime\prime}\cos 2x-\text{usw.}-\gamma^{m}\cos mx\\[5pt]
&+\operatorname{cotg}\mu a(\gamma^{\prime}\sin x+\gamma^{\prime\prime}\sin 2x+\gamma^{\prime\prime\prime}\sin 3x+\text{usw.}+\gamma^{m}\sin mx)\\[5pt]
&+\operatorname{cosec}\mu a(\gamma\sin\mu x+\gamma^{\prime}\sin(\mu-1)x\\[5pt]
&\qquad{}+\gamma^{\prime\prime}\sin(\mu-2)x+\text{usw.}+\gamma^{\mu-m}\sin(\mu-m)x).
\end{aligned}
\]
Daher ergibt sich aus $X^{\prime}$ die Funktion $X^{\prime\prime}$, indem man für $\gamma$ den Ausdruck $\gamma\operatorname{cosec}\mu a\sin\mu x=\frac{\gamma\sin\mu x}{\sin\mu a}$ und für jeden Term $\gamma^{\lambda}\cos\lambda x$
\SourceLeaf{326}
\[
\begin{aligned}
&\gamma^{\lambda}\operatorname{cotg}\mu a\sin\lambda x\\[5pt]
&\qquad{}+\gamma^{\lambda}\operatorname{cosec}\mu a\sin(\mu-\lambda)x
\\[5pt]
&\text{oder}\quad
\frac{\gamma^{\lambda}\cos\mu a\sin\lambda x+\gamma^{\lambda}\sin(\mu-\lambda)x}{\sin\mu a}
\end{aligned}
\]
schreibt. Die Leser mögen diese Regel selbst mit dem vergleichen, was wir in Artikel 24 angegeben haben.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{32\baselineskip}
\InterpolationArticle{35}
Wenn die Funktion $X$ nicht mit $\sin nx$ abbricht, sondern weiterläuft und die folgenden Terme durch $\delta^{\mu+1}\sin(\mu+1)x+\delta^{\mu+2}\sin(\mu+2)x$ usw. ausgedrückt werden, so werden wir haben:
\[
\begin{aligned}
&\zeta^{\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime}\sin\mu a+\delta^{\mu+1}\sin 2\mu a+\delta^{2\mu+1}\sin 3\mu a+\text{usw.}\\[5pt]
&\qquad+\delta^{2\mu-1}\sin\mu a+\delta^{3\mu-1}\sin 2\mu a+\delta^{4\mu-1}\sin 3\mu a+\text{usw.}\}\\[5pt]
&\zeta^{\prime\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime\prime}\sin\mu a+\delta^{\mu+2}\sin 2\mu a+\delta^{2\mu+2}\sin 3\mu a+\text{usw.}\\[5pt]
&\qquad+\delta^{2\mu-2}\sin\mu a+\delta^{3\mu-2}\sin 2\mu a+\delta^{4\mu-2}\sin 3\mu a+\text{usw.}\}\\[5pt]
&\zeta^{\prime\prime\prime}={}\frac{1}{\sin\mu a}\{\delta^{\prime\prime\prime}\sin\mu a+\delta^{\mu+3}\sin 2\mu a+\delta^{2\mu+3}\sin 3\mu a+\text{usw.}\\[5pt]
&\qquad+\delta^{2\mu-3}\sin\mu a+\delta^{3\mu-3}\sin 2\mu a+\delta^{4\mu-3}\sin 3\mu a+\text{usw.}\}
\end{aligned}
\]
usw. Für den letzten Koeffizienten dagegen
\[
\begin{aligned}
&\zeta^{\mu}=\frac{1}{\sin\mu a}(\delta^{\mu}\sin\mu a+\delta^{2\mu}\sin 2\mu a+\delta^{3\mu}\sin 3\mu a+\text{usw.})
\end{aligned}
\]
\Needspace{40\baselineskip}
Diese Formeln zeigen, inwieweit der Unterschied zwischen $X$ und $X^{\prime\prime}$ vernachlässigt werden kann. Diese letztere Formel wird unter allen ähnlichen, die den $\mu$ vorgelegten Werten genügen, die einfachste sein; alle diese werden aber in der Formel $X^{\prime\prime}+Y\sin x(\cos\mu x-\cos\mu a)$ enthalten sein, wobei $Y$ wie in Artikel 32 eine unbestimmte Funktion des Bogens $x$ bezeichnet, die frei von Sinusgliedern ist. Und allgemein: Ist $X^{\prime\prime\prime}$ irgendeine Funktion derselben Form wie $X$, d. h. nur Sinusglieder enthaltend, die den $\mu$ gegebenen Werten genügt, so wird die Formel $X^{\prime\prime\prime}+Y\sin x(\cos\mu x-\cos\mu a)$ alle derartigen Funktionen enthalten; bei geeigneter Bestimmung von $Y$ kann sie auf die $\mu^{\mathrm{te}}$ Ordnung herabgesetzt werden, wobei notwendig die Funktion $X^{\prime\prime}$ selbst hervorgehen muss. Ganz ähnlich wie in Artikel 32 ergibt sich hierzu folgende allgemeine Regel: Für jeden Term in $X^{\prime\prime\prime}$ von der Form $L\sin\lambda x$, wobei $\lambda$ größer als $\mu$ ist, muss man in $X^{\prime\prime}$, indem man $\lambda=k\mu+\lambda^{\prime}$ setzt, sodass $k\mu$ dasjenige Vielfache von $\mu$ ist, das unmittelbar unter $\lambda$ liegt, und somit $\lambda^{\prime}$ zwischen den Grenzen $1$ und $\mu$ einschließlich liegt, die Terme
\[
\begin{aligned}
&L\frac{\sin(k+1)\mu a}{\sin\mu a}\sin\lambda^{\prime}x+L\frac{\sin k\mu a}{\sin\mu a}\sin(\mu-\lambda^{\prime})x
\end{aligned}
\]
einsetzen, die sich, sooft $\lambda^{\prime}=\mu$ wird, auf den einzigen Term $L\frac{\sin\lambda a}{\sin\mu a}\sin\mu x$ reduzieren.
\SourceLeaf{327}
\Needspace{25\baselineskip}
\InterpolationArticle{36}
Die im vorigen Artikel und in Artikel 32 angegebenen Transformationen lassen sich übersichtlicher aus einem gewissen allgemeinen Satz ableiten, den wir hier noch kurz berühren wollen, da er auch für sich recht elegant ist.

\textsc{Satz.} \textit{Es bezeichnen $\lambda,\lambda^{\prime},\lambda^{\prime\prime}$ beliebige ganze Zahlen. Ferner bezeichne $\mu$ eine ganze Zahl, welche die Unterschiede zwischen ihnen, $\lambda^{\prime}-\lambda,\lambda^{\prime\prime}-\lambda^{\prime},\lambda-\lambda^{\prime\prime}$, teilt (z. B. die Einheit), $x$ einen unbestimmten Bogen und $a$ einen bestimmten Bogen: Die Funktionen}
\[
\begin{aligned}
&P=\sin(\lambda^{\prime}-\lambda^{\prime\prime})a\cos\lambda x+\sin(\lambda^{\prime\prime}-\lambda)a\cos\lambda^{\prime}x+\sin(\lambda-\lambda^{\prime})a\cos\lambda^{\prime\prime}x\\[5pt]
&Q=\sin(\lambda^{\prime}-\lambda^{\prime\prime})a\sin\lambda x+\sin(\lambda^{\prime\prime}-\lambda)a\sin\lambda^{\prime}x+\sin(\lambda-\lambda^{\prime})a\cos\lambda^{\prime\prime}x
\end{aligned}
\]
\textit{werden durch} $\cos\mu x-\cos\mu a$ \textit{teilbar sein.}

\Needspace{29\baselineskip}
\textit{Beweis.} Wenn $\lambda$ durch $\mu$ teilbar ist, sodass auch $\lambda^{\prime},\lambda^{\prime\prime}$ durch $\mu$ teilbar sein werden, bestätigt sich leicht, dass der Wert von $P,Q$ bei der Einsetzung $x=a$ identisch $=0$ ist; daher wird $P$ durch die folgenden Ersetzungen nicht geändert:
\[
\begin{array}{lll}
\cos\lambda x&\text{wird ersetzt durch}&\cos\lambda x-\cos\lambda a\\
\cos\lambda^{\prime}x&&\cos\lambda^{\prime}x-\cos\lambda^{\prime}a\\
\cos\lambda^{\prime\prime}x&&\cos\lambda^{\prime\prime}x-\cos\lambda^{\prime\prime}a
\end{array}
\]
und ebenso wenig $Q$ durch die Ersetzungen:
\[
\begin{array}{lll}
\sin\lambda x&\text{wird ersetzt durch}&\displaystyle\sin\lambda x-\frac{\sin\lambda a\sin\mu x}{\sin\mu a}\\[6pt]
\sin\lambda^{\prime}x&&\displaystyle\sin\lambda^{\prime}x-\frac{\sin\lambda^{\prime}a\sin\mu x}{\sin\mu a}\\[6pt]
\sin\lambda^{\prime\prime}x&&\displaystyle\sin\lambda^{\prime\prime}x-\frac{\sin\lambda^{\prime\prime}a\sin\mu x}{\sin\mu a}
\end{array}
\]
\Needspace{32\baselineskip}
Diese sechs Ausdrücke sind aber durch $\cos\mu x-\cos\mu a$ teilbar; dies für den ersten und vierten bei einem positiven Wert von $\lambda$ gezeigt zu haben, genügt. Durch Multiplikation bestätigt sich nämlich leicht, dass
\[
\begin{aligned}
&\sin\mu a(\cos\lambda x-\cos\lambda a)\\[5pt]
&=(\cos\mu x-\cos\mu a)\{2\sin\mu a\cos(\lambda-\mu)x+2\sin 2\mu a\cos(\lambda-2\mu)x\\[5pt]
&\quad \qquad+2\sin 3\mu a\cos(\lambda-3\mu)x+\text{usw.}+2\sin(\lambda-\mu)a\cos\mu x+\sin\lambda a\}
\end{aligned}
\]
\[
\begin{aligned}
&\sin\mu a\sin\lambda x-\sin\lambda a\sin\mu x\\[5pt]
&=(\cos\mu x-\cos\mu a)\{2\sin\mu a\sin(\lambda-\mu)x+2\sin 2\mu a\sin(\lambda-2\mu)x\\[5pt]
&\quad \qquad+2\sin 3\mu a\sin(\lambda-3\mu)x+\text{usw.}+2\sin(\lambda-\mu)a\sin\mu x\}
\end{aligned}
\]
Der Fall, in dem $\lambda$ negativ ist, führt von selbst auf diesen zurück. Hieraus ist ersichtlich, dass die Funktionen
\SourceLeaf{328}
$P$, $Q$ aus durch $\cos\mu x-\cos\mu a$ teilbaren Teilen zusammengesetzt und daher auch selbst durch diesen Divisor teilbar sind.

\Needspace{34\baselineskip}
II. Wenn $\lambda$ nicht durch $\mu$ teilbar ist, sei $l$ eine beliebige ganze, durch $\mu$ teilbare Zahl, und man setze $\lambda=l+\theta$, $\lambda^{\prime}=l^{\prime}+\theta$, $\lambda^{\prime\prime}=l^{\prime\prime}+\theta$; dann werden auch $l^{\prime}$, $l^{\prime\prime}$ durch $\mu$ teilbar sein. Nun ist ersichtlich, dass, wenn man
\[
\begin{aligned}
&\sin(l^{\prime}-l^{\prime\prime})a\cos lx+\sin(l^{\prime\prime}-l)a\cos l^{\prime}x+\sin(l-l^{\prime})a\cos l^{\prime\prime}x=P^{\prime}\\[5pt]
&\sin(l^{\prime}-l^{\prime\prime})a\sin lx+\sin(l^{\prime\prime}-l)a\sin l^{\prime}x+\sin(l-l^{\prime})a\sin l^{\prime\prime}x=Q^{\prime}
\end{aligned}
\]
setzt,
\[
\begin{aligned}
&P=P^{\prime}\cos\theta x-\theta^{\prime}\sin\theta x,\quad Q=P^{\prime}\sin\theta x+Q^{\prime}\cos\theta x,
\end{aligned}
\]
wird und dass die Funktionen $P^{\prime}$, $Q^{\prime}$, da sie zum bereits erledigten ersten Fall gehören, durch $\cos\mu x-\cos\mu a$ teilbar sind: Daher werden offensichtlich auch $P$ und $Q$ durch $\cos\mu x-\cos\mu a$ teilbar sein. Q.~E.~D. Im Übrigen ist der Beweis des ersten Falles so geführt, dass er, sooft $\sin\mu a=0$ ist, nicht ohne gewisse Erläuterungen angewendet werden kann; dann wird aber $P=0$, $Q=0$, sodass es überhaupt keines Beweises bedarf.

\Needspace{24\baselineskip}
Setzt man daher $\lambda-\lambda^{\prime}=k\mu$, $\lambda-\lambda^{\prime\prime}=(k+1)\mu$, so sind ersichtlich durch $\cos\mu x-\cos\mu a$ teilbar
\[
\begin{aligned}
&\sin\mu a\cos\lambda x-\sin(k+1)\mu a\cos\lambda^{\prime}x+\sin k\mu a\cos(\lambda^{\prime}-\mu)x\\[5pt]
&\sin\mu a\sin\lambda x-\sin(k+1)\mu a\sin\lambda^{\prime}x+\sin k\mu a\sin(\lambda^{\prime}-\mu)x
\end{aligned}
\]
und somit auch
\[
\begin{aligned}
&\displaystyle\cos\lambda x-\frac{\sin(k+1)\mu a\cos\lambda^{\prime}x-\sin k\mu a\cos(\mu-\lambda^{\prime})x}{\sin\mu a}\\[5pt]
&\displaystyle\sin\lambda x-\frac{\sin(k+1)\mu a\sin\lambda^{\prime}x+\sin k\mu a\sin(\mu-\lambda^{\prime})x}{\sin\mu a}
\end{aligned}
\]
woraus der Grund für die Substitutionen in den Artikeln 32, 35 sogleich hervorleuchtet: Denn der Quotient der letzteren Division wird nur aus Sinusgliedern bestehen und somit offensichtlich wiederum durch $\sin x$ teilbar sein.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{46\baselineskip}
\InterpolationArticle{37}

In den Artikeln 30---36 haben wir angenommen, dass $\sin\mu a$ nicht $=0$ sei: Es bleibt daher, dieselben Untersuchungen für den Fall wieder aufzunehmen, in dem $\sin\mu a=0$ ist. Hier werden wir sogleich $a=0$ oder $a=\frac{180^{\mathord{0}}}{\mu}$ voraussetzen.
\SourceLeaf{329}
\par Zunächst sei $X$ eine Funktion der Form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{usw.}+\gamma^n\cos nx
\end{aligned}
\]
sodass die Anzahl der unbekannten Koeffizienten $=1+n$ ist. Wir wissen bereits, dass von allen vorgelegten Werten der Funktion $X$ diejenigen verworfen werden müssen, die einem Argumentwert größer als $180^{\mathord{0}}$ entsprechen: Hier sind daher vier Fälle zu unterscheiden:

1) Wenn $\mu$ gerade und $a=0$ ist, so wird $180^{\mathord{0}}$ der $\frac12\mu+1^{\mathrm{te}}$ Wert von $x$ sein; da die folgenden also verworfen werden müssen, bleiben $\frac12\mu+1$ Werte übrig. Daher muss $n=\frac12\mu$ sein.

2) Es sei $\mu$ gerade und $a=\frac{180^{\mathord{0}}}{\mu}$. Der $\frac12\mu^{\mathrm{te}}$ Wert von $x$ wird $180^{\mathord{0}}-\frac{180^{\mathord{0}}}{\mu}$ sein; die folgenden, die größer als $180^{\mathord{0}}$ werden, sind zu verwerfen. Daher muss $n=\frac12\mu-1$ sein.

3) Wenn $\mu$ ungerade und $a=0$ ist, so ergibt sich für den Wert $\frac12\mu+\frac12^{\mathrm{te}}=180^{\mathord{0}}-\frac{180^{\mathord{0}}}{\mu}$, und

4) Wenn $\mu$ ungerade und $a=\frac{180^{\mathord{0}}}{\mu}$ ist, so ergibt sich für den Wert $\frac12\mu+\frac12^{\mathrm{te}}=180^{\mathord{0}}$: Die folgenden müssen in beiden Fällen verworfen werden, sodass $n=\frac12\mu-\frac12$ sein wird.

\Needspace{32\baselineskip}
Da nun die in den vorigen Artikeln angewendete Methode auf den gegenwärtigen Fall, in dem zuvor ein Teil der gegebenen Werte von der vollständigen Periode abgeschnitten werden müsste, nicht ohne gewisse Umwege angewendet werden könnte, ziehen wir die folgende Methode vor.

Wird nach den Vorschriften der Artikel 20, 22 eine Funktion der Form
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{usw.}+\gamma^m\cos mx\\[5pt]
&{}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin2x+\mathrm{usw.}+\delta^m\sin mx
\end{aligned}
\]
gesucht, die allen $\mu$ gegebenen Werten genügt und in der $m=\frac12\mu-\frac12$ oder $=\frac12\mu$ ist, je nachdem, ob $\mu$ ungerade oder gerade ist, so werden die Koeffizienten $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ usw. von selbst $=0$. Denn bei einem Ausdruck wie
\[
\begin{aligned}
&A\sin\lambda a+B\sin\lambda b+C\sin\lambda c+D\sin\lambda d+\mathrm{usw.}
\end{aligned}
\]
ist leicht ersichtlich, dass entweder der erste Teil $=0$ wird, der letzte $=-B\sin\lambda b$, der vorletzte $=-C\sin\lambda c$, der drittletzte $=-D\sin\lambda d$ usw., nämlich wenn $a=0$ ist; oder der letzte $=-A\sin\lambda a$, der vorletzte $=-B\sin\lambda b$, der drittletzte $=-C\sin\lambda c$ usw., wenn $a=\frac{180^{\mathord{0}}}{\mu}$ ist, da für solche Werte von $x$, von denen der eine den anderen zu $360^{\mathord{0}}$ ergänzt, die Werte der Funktion $X$ gleich sind. \Needspace{46\baselineskip}
Daher wird die Funktion
\[
\begin{aligned}
&X^{\prime}=\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos2x+\mathrm{usw,}+\gamma^m\cos mx
\end{aligned}
\]
\SourceLeaf{330}
in der die Koeffizienten $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ usw. durch die Formeln
\[
\begin{aligned}
&\gamma = \frac{1}{\mu}(A+B+C+D+\mathrm{usw.})\\[5pt]
&\gamma^{\prime} = \frac{2}{\mu}(A\cos a+B\cos b+C\cos c+D\cos d+\mathrm{usw.})\\[5pt]
&\gamma^{\prime\prime} = \frac{2}{\mu}(A\cos 2a+B\cos 2b+C\cos 2c+D\cos 2d+\mathrm{usw.})
\end{aligned}
\]
usw., der letzte aber, wenn $\mu$ gerade und somit $m=\frac12\mu$ ist, durch diese
\[
\begin{aligned}
&\gamma^m=\frac{1}{\mu}(A\cos ma+B\cos mb+C\cos mc+D\cos md+\mathrm{usw.})
\end{aligned}
\]
bestimmt werden, notwendig mit der Funktion $X$ identisch sein, sofern diese nicht von höherem Grad ist, als wir oben festgelegt haben. Denn in den Fällen $3$ und $4$ ist $X$ von der $\frac12\mu-\frac12{}^{\mathrm{ten}}$ Ordnung, d. h. von derselben wie $X^{\prime}$ und daher nach Artikel 24 mit $X^{\prime}$ identisch. Im ersten Fall ist $X$ von derselben Ordnung wie $X^{\prime}$ und im zweiten von keiner höheren; daher werden in beiden Fällen alle Terme wenigstens bis zur $\frac12\mu-1^{\mathrm{ten}}$ Ordnung in beiden Funktionen übereinstimmen (Artikel 24). Dass auch die Terme von der $\frac12\mu^{\mathrm{ten}}$ Ordnung in diesen Funktionen übereinstimmen müssen, geht nach demselben Artikel 24 daraus hervor, dass in $X$ die Bedingungsgleichung $K\sin ma=L\cos ma$ gilt; es wird nämlich $L=0$ und im ersten Fall $\sin ma=0$, im zweiten aber, wo $X$ nur bis zur Ordnung $\frac12\mu-1$ ansteigt, $K=0$. Im zweiten Fall scheint übrigens $X^{\prime}$ von höherer Ordnung zu sein als $X$; aber in diesem Fall verschwindet auch der Term von der $\frac12\mu^{\mathrm{ten}}$ Ordnung in $X^{\prime}$, da
\[
\begin{aligned}
&\gamma^{\frac12\mu}=\frac{1}{\mu}(A\cos 90^{{\mathord{0}}}+B\cos 270^{{\mathord{0}}}+C\cos 450^{{\mathord{0}}}+D\cos 630^{{\mathord{0}}}+\mathrm{usw.})=0
\end{aligned}
\]
sodass auch in diesem Fall $X^{\prime}$ tatsächlich von der $m-1^{\mathrm{ten}}$ Ordnung oder der $\frac12\mu-1^{\mathrm{ten}}$ ist.

\Needspace{46\baselineskip}
\InterpolationArticle{38}

Wenn die Funktion $X$ nicht mit dem Term $\cos nx$ abbricht, sondern weiterläuft, so wird, wenn die folgenden Terme durch \hfill\break{}
$\alpha^{n+1}\cos(n+1)x+\alpha^{n+2}\cos(n+2)x+\mathrm{usw.}$ bezeichnet werden, nach den Artikeln 21, 23
\[
\begin{aligned}
&\gamma = \alpha\pm\alpha^{\mu}+\alpha^{2\mu}\pm\mathrm{usw.}\\[5pt]
&\gamma^{\prime} = \alpha^{\prime}\pm\alpha^{\mu-1}\pm\alpha^{\mu+1}+\alpha^{2\mu-1}+\alpha^{2\mu+1}\pm\mathrm{usw.}\\[5pt]
&\gamma^{\prime\prime} = \alpha^{\prime\prime}\pm\alpha^{\mu-2}\pm\alpha^{\mu+2}+\alpha^{2\mu-2}+\alpha^{2\mu+2}\pm\mathrm{usw.}\\[5pt]
&\gamma^{\prime\prime\prime} = \alpha^{\prime\prime\prime}\pm\alpha^{\mu-3}\pm\alpha^{\mu+3}+\alpha^{2\mu-3}+\alpha^{2\mu+3}\pm\mathrm{usw.}
\end{aligned}
\]
und so fort bis zum letzten Koeffizienten $\gamma^m$, wenn $\mu$ ungerade ist, oder bis zum vorletzten $\gamma^{m-1}$, wenn $\mu$ gerade ist; das untere Zeichen gilt hier, sooft $a=\frac{180^{{\mathord{0}}}}{\mu}$ ist, also
\SourceLeaf{331}
in den Fällen $2$ und $4$, das obere in den Fällen $1$ und $2$; schließlich wird für den letzten Koeffizienten im ersten Fall
\[
\begin{aligned}
&\gamma^m=\alpha^m+\alpha^{3m}+\alpha^{5m}+\mathrm{usw.}
\end{aligned}
\]
im zweiten Fall dagegen $\gamma^m=0$ sein. Diese Gleichungen zeigen, inwieweit es zulässig sein könnte, den Unterschied zwischen den Funktionen $X$ und $X^{\prime}$ zu vernachlässigen. Diese letztere Funktion wird unter allen, die den $\mu$ vorgelegten Werten genügen, die einfachste sein; alle diese werden in der Form $X^{\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$ enthalten sein, die in den Fällen $1$ und $3$ auf $X^{\prime}+Y\sin\frac12\mu x$, in den Fällen $2$ und $4$ dagegen auf $X^{\prime}+Y\cos\frac12\mu x$ zurückgeht. Soll dieser Ausdruck aber dieselbe Form wie $X$ haben, d. h. frei von Sinusgliedern sein, so muss offenbar $Y$ sein
\[
\begin{aligned}
&\text{im ersten Fall von der Form} \quad  g\sin x+g^{\prime}\sin 2x+g^{\prime\prime}\sin 3x+\mathrm{usw.}\\[5pt]
&\text{im zweiten Fall von der Form} \quad  g+g^{\prime}\cos x+g^{\prime\prime}\cos 2x+\mathrm{usw.}\\[5pt]
&\text{im dritten Fall von der Form} \quad  g\sin\frac12 x+g^{\prime}\sin\frac32 x+g^{\prime\prime}\sin\frac52 x+\mathrm{usw.}\\[5pt]
&\text{im vierten Fall von der Form} \quad  g\cos\frac12 x+g^{\prime}\cos\frac32 x+g^{\prime\prime}\cos\frac52 x+\mathrm{usw.}
\end{aligned}
\]
\Needspace{36\baselineskip}
Und allgemeiner: Bezeichnet $X^{\prime\prime}$ irgendeine der Funktion $X$ ähnliche Funktion, die den $\mu$ vorgelegten Werten genügt, so werden alle derartigen Formen in der Formel $X^{\prime\prime}+Y\sin\frac12\mu x$ oder $X^{\prime\prime}+Y\cos\frac12\mu x$ enthalten sein, wobei $Y$ eine unbestimmte Funktion von der eben angegebenen Form bezeichnet. Dies lässt sich so ausführen, dass die Funktion auf die Ordnung $\frac12\mu$, $\frac12\mu-1$, $\frac12\mu-\frac12$, $\frac12\mu-\frac12$ herabgesetzt hervorgeht und offenbar mit $X^{\prime}$ identisch sein wird. Die allgemeine Regel zur Herabsetzung einer solchen Funktion $X^{\prime\prime}$ auf $X^{\prime}$ ergibt sich leicht aus Artikel 24. Für jeden Term $L\cos\lambda x$ in $X^{\prime\prime}$ muss man in $X^{\prime}$, indem man $\lambda=k\mu\pm\lambda^{\prime}$ setzt, sodass $\lambda^{\prime}$ nicht größer als $\frac12\mu$ ist, den Term $\pm L\cos\lambda^{\prime}x$ einsetzen; dabei ist das untere Zeichen zu nehmen, sooft zugleich $a=\frac{180^{{\mathord{0}}}}{\mu}$ und $k$ gerade ist, das obere in den übrigen Fällen; schließlich muss, sooft im zweiten Fall, d. h. für $a=\frac{180^{{\mathord{0}}}}{\mu}$ und einen geraden Wert von $\mu$, $\lambda^{\prime}=\frac12\mu$ wird, für $L\cos\lambda x$ sogleich $0$ in $X^{\prime}$ gesetzt, also jener Term ganz weggelassen werden.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{37\baselineskip}
\InterpolationArticle{39}

Wenn zweitens die Funktion $X$ von der Form
\[
\begin{aligned}
&\beta^{\prime}\sin x+\beta^{\prime\prime}\sin 2x+\beta^{\prime\prime\prime}\sin 3x+\mathrm{usw.}+\beta^n\sin nx
\end{aligned}
\]
und somit die Anzahl der unbekannten Koeffizienten $=n$ ist, so muss auch die Anzahl der gegebenen Werte,
\SourceLeaf{332}
nach Abzug der überflüssigen, $=n$ sein, damit sie zur vollständigen Bestimmung der Koeffizienten hinreichen. Da nun in diesem Fall diejenigen Werte der Funktion $X$ als überflüssig zu verwerfen sind, die einem Wert von $x$ größer als $180^{0}$ sowie den Werten $0$ und $180^{0}$ entsprechen, werden wir für die vier oben unterschiedenen Fälle haben:
\[
\begin{array}{rllcl}
1.&\text{wenn }\mu\text{ gerade},&a=0,&\text{gilt}&n=\frac12\mu-1\\
2.&\text{wenn }\mu\text{ gerade},&a=\frac{180^{0}}{\mu},&\text{gilt}&n=\frac12\mu\\
3.&\text{wenn }\mu\text{ ungerade},&a=0.&\text{gilt}&n=\frac12\mu-\frac12\\
4.&\text{wenn }\mu\text{ ungerade},&a=\frac{180^{0}}{\mu},&\text{gilt}&n=\frac12\mu-\frac12
\end{array}
\]
\Needspace{34\baselineskip}
Nun werden ganz ähnlich wie in Artikel 37 in der Funktion
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\text{usw.}+\gamma^m\cos mx\\[6pt]
&{}+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\text{usw.}+\delta^m\sin mx
\end{aligned}
\]
die nach den Artikeln 20, 22 gewonnen wird, allen $\mu$ Werten genügt und in der $m$ entweder $=\frac12\mu-\frac12$ oder $=\frac12\mu$ ist, die Koeffizienten $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ usw. von selbst verschwinden. Denn da in der Reihe $A,B,C,D$ usw. die letzten Terme in umgekehrter Reihenfolge im vorliegenden Fall entweder $=-B,-C,-D$ usw. oder $=-A,-B,-C$ usw. werden, je nachdem, ob $a=0$ oder $=\frac{180^{0}}{\mu}$ ist, und überdies im ersteren Fall $A=0$ gilt, wird offenbar
\[
\begin{aligned}
&A\cos\lambda a+B\cos\lambda b+C\cos\lambda c+D\cos\lambda d+\text{usw.}
\end{aligned}
\]
für jeden beliebigen Wert von $x$ $=0$ sein. \Needspace{46\baselineskip}
Daher wird die Funktion $X^{\prime}=$
\[
\begin{aligned}
&\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\delta^{\prime\prime\prime}\sin 3x+\text{usw.}+\delta^m\sin mx
\end{aligned}
\]
in der die Koeffizienten $\delta^{\prime}$, $\delta^{\prime\prime}$, $\delta^{\prime\prime\prime}$ usw. durch die Gleichungen
\[
\begin{aligned}
&\delta^{\prime}=\frac2\mu(A\sin a+B\sin b+C\sin c+D\sin d+\text{usw.})\\[6pt]
&\delta^{\prime\prime}=\frac2\mu(A\sin 2a+B\sin 2b+C\sin 2c+D\sin 2d+\text{usw.})\\[6pt]
&\delta^{\prime\prime\prime}=\frac2\mu(A\sin 3a+B\sin 3b+C\sin 3c+D\sin 3d+\text{usw.})
\end{aligned}
\]
usw., der letzte aber, wenn $\mu$ gerade und somit $m=\frac12\mu$ ist, durch diese
\[
\begin{aligned}
&\delta^m=\frac1\mu(A\sin ma+B\sin mb+C\sin mc+D\sin md+\text{usw.})
\end{aligned}
\]
bestimmt werden, notwendig mit $X$ identisch sein, was sich ebenso wie in Artikel 37 leicht beweisen lässt. Übrigens steigt die Funktion $X^{\prime}$ im ersten Fall, wo $a=0$ und $\mu$ gerade ist, tatsächlich nur bis zur Or\SourceLeaf{333}%
dnung $\frac12\mu-1$ an, da
\[
\begin{aligned}
&\delta^m=\frac1\mu(A\sin 0+B\sin 180^{0}+C\sin 360^{0}+D\sin 540^{0}+\text{usw.})\\[6pt]
&=0
\end{aligned}
\]
\Needspace{46\baselineskip}
\InterpolationArticle{40}
Wenn die Funktion $X$ nicht von der $n^{\mathrm{ten}}$ Ordnung ist, wie wir angenommen haben, sondern weiterläuft, so werden die folgenden Gleichungen zeigen, wie der Unterschied zwischen $X^{\prime}$ und $X$ von den folgenden Koeffizienten abhängt (s. Artikel 21, 23):
\[
\begin{aligned}
&\delta^{\prime}=\varbeta^{\prime}\mp\varbeta^{\mu-1}\pm\varbeta^{\mu+1}-\varbeta^{2\mu-1}+\varbeta^{2\mu+1}\mp\text{usw.}\\[6pt]
&\delta^{\prime\prime}=\varbeta^{\prime\prime}\mp\varbeta^{\mu-2}\pm\varbeta^{\mu+2}-\varbeta^{2\mu-2}+\varbeta^{2\mu+2}\mp\text{usw.}\\[6pt]
&\delta^{\prime\prime\prime}=\varbeta^{\prime\prime\prime}\mp\varbeta^{\mu-3}\pm\varbeta^{\mu+3}-\varbeta^{2\mu-3}+\varbeta^{2\mu+3}\mp\text{usw.}
\end{aligned}
\]
und so fort bis zum letzten Koeffizienten $\delta^m$ oder zum vorletzten $\delta^{m-1}$, je nachdem, ob $\mu$ ungerade oder gerade ist; die oberen Zeichen gelten hier, wenn $a=0$ ist, die unteren, wenn $a=\frac{180^{0}}{\mu}$ ist: Schließlich gilt für den letzten Koeffizienten im Fall (1) $\delta^m=0$, im Fall (2) dagegen
$\delta^m=\varbeta^m-\varbeta^{3m}+\varbeta^{5m}-\varbeta^{7m}+\text{usw.}$
Alle periodischen Funktionen, die den $\mu$ vorgelegten Werten genügen und unter denen $X^{\prime}$ die einfachste ist, werden in der Form $X^{\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$ oder allgemeiner in der Form $X^{\prime\prime}+Y\sin(\frac12\mu x-\frac12\mu a)$ enthalten sein, wobei $X^{\prime\prime}$ irgendeine solche Funktion bezeichnet; diese Formel geht für die Fälle 1 und 3 auf $X^{\prime\prime}+Y\sin\frac12\mu x$, für die Fälle 2 und 4 dagegen auf $X^{\prime\prime}+Y\cos\frac12\mu x$ zurück. Aber $Y$ muss, da wir keine anderen Funktionen betrachten als solche, die $X$ ähnlich sind, d. h. nur aus Sinusgliedern bestehen, notwendig sein:
\[
\begin{array}{ll}
\text{im Fall 1 von der Form}&g+g^{\prime}\cos x+g^{\prime\prime}\cos 2x+\text{usw.}\\
\text{im Fall 2 von der Form}&g\sin x+g^{\prime}\sin 2x+g^{\prime\prime}\sin 3x+\text{usw.}\\
\text{im Fall 3 von der Form}&g\cos\frac12x+g^{\prime}\cos\frac32x+g^{\prime\prime}\cos\frac52x+\text{usw.}\\
\text{im Fall 4 von der Form}&g\sin\frac12x+g^{\prime}\sin\frac32x+g^{\prime\prime}\sin\frac52x+\text{usw.}
\end{array}
\]
\Needspace{26\baselineskip}
Die Funktion $Y$ wird sich hier so bestimmen lassen, dass eine auf die Ordnung $\frac12\mu-1$, $\frac12\mu$, $\frac12\mu-\frac12$, $\frac12\mu-\frac12$ herabgesetzte Funktion hervorgeht, die notwendig mit $X^{\prime}$ identisch sein wird. Für die Herabsetzung der Funktion $X^{\prime\prime}$ auf $X^{\prime}$ gilt folgende allgemeine Regel:

Jeder Term in $X^{\prime\prime}$ von der Form $L\sin\lambda x=L\sin(k\mu\pm\lambda^{\prime})x$ werde entweder in $\pm L\sin\lambda^{\prime}x$ verwandelt (sooft $a=0$ oder $k$ gerade ist) oder in $\mp L\sin\lambda^{\prime}x$ (sooft weder $a=0$ noch $k$ gerade ist, d. h. sooft zugleich $a=\frac{180^{0}}{\mu}$ und $k$ ungerade ist): Schließlich werde, sooft im
\SourceLeaf{334}
ersten Fall, d. h. für \(a=0\) und einen geraden Wert von \(\mu\), \(\lambda^{\prime}=\frac12\mu\) wird, der Term \(L\sin\lambda x\) ganz vernichtet.

\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\Needspace{46\baselineskip}
\InterpolationArticle{41}

Da alle in den Artikeln 29---40 betrachteten besonderen Fälle vollständig auf den allgemeinen Fall in den Artikeln 20---28 zurückgeführt sind, werden auch alle Kunstgriffe, durch die in diesem Fall die Rechnung abgekürzt wird, wie die von uns in den Artikeln 25, 26, 27 erläuterten, auf jene anwendbar sein. Daher wird es nicht nötig sein, bei dieser Untersuchung zu verweilen, die das folgende, zu den Artikeln 39, 40 gehörige Beispiel abschließen wird.

Die Mittelpunktsgleichung für den neuen Planeten \textit{Juno} ist mit der Exzentrizität \(0{,}254236\) nach der indirekten Methode in Schritten von jeweils zehn Grad wie folgt berechnet worden

\[
\begin{array}{r|r|rrrcr}
\multicolumn{2}{c|}{}&
\multicolumn{5}{c}{\text{Mittelpunktsgleichung}=X}\\
\multicolumn{2}{r|}{\text{Mittlere Anomalie}=x}&-&+&&&\\ \hline
0^{\mathord{0}}&360^{\mathord{0}}&0&&&&0\\
10&350&3^{\mathord{0}}&50^{\prime}&38^{\prime\prime}30&\cdot\ \cdot\ \cdot\ \cdot&13838^{\prime\prime}30\\
20&340&7&38&21{,}47&\cdot\ \cdot\ \cdot\ \cdot&27501{,}47\\
30&330&11&20&8{,}79&\cdot\ \cdot\ \cdot\ \cdot&40808{,}79\\
40&320&14&52&48{,}06&\cdot\ \cdot\ \cdot\ \cdot&53568{,}06\\
50&310&18&12&49{,}21&\cdot\ \cdot\ \cdot\ \cdot&65569{,}21\\
60&300&21&16&17{,}02&\cdot\ \cdot\ \cdot\ \cdot&76577{,}02\\
70&290&23&58&42{,}92&\cdot\ \cdot\ \cdot\ \cdot&86322{,}92\\
80&280&26&14&55{,}85&\cdot\ \cdot\ \cdot\ \cdot&94495{,}85\\
90&270&27&58&52{,}36&\cdot\ \cdot\ \cdot\ \cdot&100732{,}36\\
100&260&29&3&28{,}13&\cdot\ \cdot\ \cdot\ \cdot&104608{,}13\\
110&250&29&20&33{,}68&\cdot\ \cdot\ \cdot\ \cdot&105633{,}68\\
120&240&28&41&2{,}10&\cdot\ \cdot\ \cdot\ \cdot&103262{,}10\\
130&230&26&55&22{,}77&\cdot\ \cdot\ \cdot\ \cdot&96922{,}77\\
140&220&23&55&2{,}70&\cdot\ \cdot\ \cdot\ \cdot&86102{,}70\\
150&210&19&35&0{,}79&\cdot\ \cdot\ \cdot\ \cdot&70500{,}79\\
160&200&13&57&40{,}52&\cdot\ \cdot\ \cdot\ \cdot&50260{,}52\\
170&190&7&16&58{,}33&\cdot\ \cdot\ \cdot\ \cdot&26218{,}33\\
180&180&0&&&&0
\end{array}
\]

\Needspace{15\baselineskip}
Wir zerlegen diese Periode von \(36\) Gliedern in sechs kleinere zu je sechs Gliedern; die sechs in jeder Periode enthaltenen Werte der Funktion \(X\) werden durch eine Formel von folgender Art dargestellt werden
\[
\begin{aligned}
&\gamma+\gamma^{\prime}\cos x+\gamma^{\prime\prime}\cos 2x+\gamma^{\prime\prime\prime}\cos 3x\\[6pt]
&\quad+\delta^{\prime}\sin x+\delta^{\prime\prime}\sin 2x+\delta^{\prime\prime\prime}\sin 3x
\end{aligned}
\]
\SourceLeaf{335}
wobei wir für die Koeffizienten \(\gamma,\gamma^{\prime},\delta^{\prime}\) usw. die folgenden Werte finden:

\begin{landscape}\thispagestyle{empty}\begingroup\fontsize{9}{12}\selectfont\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\[
\begin{array}{l|r|r|r|r|r|r|r|r}
\text{Periode}&y=6x&\gamma&\gamma^{\prime}&\gamma^{\prime\prime}&\gamma^{\prime\prime\prime}&\delta^{\prime}&\delta^{\prime\prime}&\delta^{\prime\prime\prime}\\ \hline
\text{erste}&0^{\mathord{0}}&0&0&0&0&
-103830{,}165&
+15406{,}638&0\\
\text{zweite}&60&+56^{\prime\prime}205&-217^{\prime\prime}757&+761^{\prime\prime}671&-1528{,}825&-103937{,}346&+15841{,}387&-882{,}667\\
\text{dritte}&120&+56{,}115&-217{,}467&+760{,}805&-1527{,}397&-104151{,}314&+16709{,}402&-2645{,}530\\
\text{vierte}&180&0&0&0&0&-104258{,}100&+17142{,}684&-3525{,}740\\
\text{fünfte}&240&-56{,}115&-217{,}467&-760{,}805&+1527{,}397&-104151{,}314&+16709{,}402&-2645{,}530\\
\text{sechste}&300&-56{,}205&-217{,}757&-761{,}671&+1528{,}825&-103937{,}346&+15841{,}387&-882{,}667
\end{array}
\]
\endgroup\end{landscape}

\Needspace{39\baselineskip}
Die einzelnen Koeffizienten \(\gamma,\gamma^{\prime},\gamma^{\prime\prime},\gamma^{\prime\prime\prime},\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}\) werden wiederum auf eine Form von folgender Art zurückgeführt werden
\[
\begin{aligned}
&\varepsilon+\varepsilon^{\prime}\cos 6x+\varepsilon^{\prime\prime}\cos 12x+\varepsilon^{\prime\prime\prime}\cos 18x\\[6pt]
&\quad+\zeta^{\prime}\sin 6x+\zeta^{\prime\prime}\sin 12x+\zeta^{\prime\prime\prime}\sin 18x
\end{aligned}
\]
es lässt sich aber ohne Mühe erkennen, dass für die ersten vier \(\varepsilon,\varepsilon^{\prime},\varepsilon^{\prime\prime},\varepsilon^{\prime\prime\prime}\) verschwinden müssen; und für die letzten drei \(\zeta^{\prime},\zeta^{\prime\prime},\zeta^{\prime\prime\prime}\). Auf diese Weise findet sich
\[
\begin{aligned}
&\gamma=+64^{\prime\prime}{,}848\sin 6x+0^{\prime\prime}{,}052\sin 12x\\[6pt]
&\gamma^{\prime}=-251^{\prime\prime}{,}277\sin 6x-0^{\prime\prime}{,}167\sin 12x\\[6pt]
&\gamma^{\prime\prime}=+879^{\prime\prime}{,}002\sin 6x+0^{\prime\prime}{,}500\sin 12x\\[6pt]
&\gamma^{\prime\prime\prime}=-1764^{\prime\prime}{,}511\sin 6x-0^{\prime\prime}{,}824\sin 12x\\[6pt]
&\delta^{\prime}=-104044^{\prime\prime}{,}264+213^{\prime\prime}{,}968\cos 6x+0^{\prime\prime}{,}132\cos 12x\\[6pt]
&\qquad{}+0^{\prime\prime}{,}000\cos 18x\\[6pt]
&\delta^{\prime\prime}=+16275^{\prime\prime}{,}150-868^{\prime\prime}{,}020\cos 6x-0^{\prime\prime}{,}489\cos 12x\\[6pt]
&\qquad{}-0^{\prime\prime}{,}003\cos 18x\\[6pt]
&\delta^{\prime\prime\prime}=-1763^{\prime\prime}{,}689+1762^{\prime\prime}{,}868\cos 6x+0^{\prime\prime}{,}819\cos 12x\\[6pt]
&\qquad{}+0^{\prime\prime}{,}002\cos 18x
\end{aligned}
\]

\Needspace{24\baselineskip}
Setzt man diese Werte für \(\gamma,\gamma^{\prime}\) usw. ein und beachtet die Regeln des vorangehenden Artikels, so ergibt sich für die Mittelpunktsgleichung die folgende Funktion, in der die einzelnen Koeffizienten bis auf ein Hundertstel einer Bogensekunde genau sind.

\[
\begin{array}{r|r}
-104044^{\prime\prime}264\sin x&-1^{\prime\prime}643\sin 9x\\
+16275{,}150\sin 2x&+0{,}494\sin 10x\\
-3527{,}378\sin 3x&-0{,}149\sin 11x\\
+873{,}511\sin 4x&+0{,}052\sin 12x\\
-232{,}622\sin 5x&-0{,}017\sin 13x\\
+64{,}848\sin 6x&+0{,}006\sin 14x\\
-18{,}655\sin 7x&-0{,}004\sin 15x\\
+5{,}491\sin 8x&+0{,}003\sin 16x
\end{array}
\]

\Needspace{36\baselineskip}
\SourceLeaf{336}
Auf diese Weise verhält sich die Rechnung offenbar so, als würde anstelle des Bogens \(x\) ein anderer, \(x^{\prime}=x-a\), eingeführt. Häufig kann die Rechnung auch sehr erleichtert werden, wenn anstelle der Funktion \(X\) eine andere, \(X-\mathfrak{x}\), verwendet wird, wobei für \(\mathfrak{x}\) jede beliebige der Funktion \(X\) ähnliche Funktion angenommen werden kann, sofern sie die \(\frac12\mu-\frac12{}^{\mathrm{te}}\) Ordnung bei einem ungeraden Wert oder die \(\frac12\mu^{\mathrm{te}}\) Ordnung bei einem geraden Wert von \(\mu\) nicht überschreitet und im letzteren Fall die Koeffizienten der Glieder \(\cos\frac12\mu x\) und \(\sin\frac12\mu x\) (falls sie so weit ansteigt) im erforderlichen Verhältnis \((\cos\frac12\mu a:\sin\frac12\mu a)\) stehen. Offenbar werden, wenn die Werte der Funktion \(\mathfrak{x}\) für \(x=a.b,c,d\) usw. der Reihe nach \(\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}\) usw. sind, die Werte der Funktion \(X-\mathfrak{x}\) für dieselben Werte der Reihe nach \(A-\mathfrak{A},B-\mathfrak{B},C-\mathfrak{C},D-\mathfrak{D}\) usw. sein; wird ferner die diesen Werten genügende Funktion \(Z\) nach den vorangehenden Regeln aufgesucht, so wird die Funktion \(\mathfrak{x}+Z\) mit derjenigen identisch sein, die aus der unmittelbaren Anwendung dieser Regeln auf die Werte der Funktion \(X\) selbst hervorginge. Die Funktion \(\mathfrak{x}\) muss aber stets so bestimmt werden, dass die vorgelegten Werte der Funktion \(X\) durch sie nahezu wiedergegeben werden, wodurch die Größen \(A-\mathfrak{A},B-\mathfrak{B},C-\mathfrak{C},D-\mathfrak{D}\) usw. klein und für die Rechnung leichter handhabbar werden. Übrigens kann für \(\mathfrak{x}\) auch eine konstante Größe angenommen werden, z. B. diese, \(\frac1\mu(A+B+C+D+\text{usw.})\), die den unveränderlichen Teil der gesuchten Funktion bildet.

\begin{center}\rule{0.28\linewidth}{0.4pt}\end{center}
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small BEMERKUNGEN.}\pdfbookmark[0]{Bemerkungen zur Interpolation}{de-interpolation-bemerkungen}\hypertarget{de-interpolation-bemerkungen}{}\zlabel{de-interpolation-bemerkungen}\SourceLeaf{337}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begin{center}\rule{3em}{0.3pt}\end{center}

Die vorliegende Abhandlung über Interpolation ist die erneute Ausarbeitung einer Untersuchung, von der ein früherer Entwurf im Oktober 1805 begonnen worden zu sein scheint. Sie enthält die Methoden, die bei der Berechnung der Ausdrücke für die durch Störungskräfte hervorgerufenen Änderungen der Elemente einer Planetenbahn vielfach angewandt worden sind. Dieser Ermittlung der Störungen steht ein anderes Verfahren zur Seite, das unmittelbar die Werte der Bahnelemente für einzelne Zeitpunkte ergibt und das, wie aus den im vorgefundenen handschriftlichen Nachlass aufgezeichneten abschließenden Formeln hervorgeht, auf folgenden Prinzipien beruht.

\Needspace{28\baselineskip}
Bilden die Werte des Arguments, für die die Werte der Funktion gegeben sind, eine arithmetische Folge, und hat man ein Argument $x$ eingeführt, das bei jenen Werten wie die ganzen Zahlen fortschreitet, bezeichnet die gegebenen Werte mit $fx$, führt deren aufeinanderfolgende Differenzenreihen ein:
\[
\begin{aligned}
&f(x+1)-fx=f^{1}(x+\frac12),\\[6pt]
&f^{1}(x+\frac12)-f^{1}(x-\frac12)=f^{2}x,\\[6pt]
&f^{2}(x+1)-f^{2}x=f^{3}(x+\frac12)\ \mbox{usw.}
\end{aligned}
\]
ferner deren mit beliebigen Anfangsgliedern beginnende Summenreihen
\hfill\break{}
$f^{-1}(x+\nobreak{}\tfrac12),\allowbreak{}\ f^{-2}x,\allowbreak{}\ f^{-3}(x+\nobreak{}\tfrac12)$ usw.,
für die
\[
\begin{aligned}
&fx=f^{-1}(x+\frac12)-f^{-1}(x-\frac12),\\[6pt]
&f^{-1}(x+\frac12)=f^{-2}(x+1)-f^{-2}x\ \mbox{usw.}
\end{aligned}
\]
schließlich die Mittelwerte der aufeinanderfolgenden Glieder der so entstandenen Reihen, nämlich
\[
\begin{aligned}
&\mathinner{.\,.\,.} f^{-1}x=\frac12f^{-1}(x+\frac12)+\frac12f^{-1}(x-\frac12),\\[6pt]
&f(x+\frac12)=\frac12f(x+1)+\frac12fx,\\[6pt]
&f^{1}x=\frac12f^{1}(x+\frac12)+\frac12f^{1}(x-\frac12)\mathinner{.\,.\,.}
\end{aligned}
\]
also in übersichtlicher Anordnung zusammengestellt das folgende System von gegebenen und daraus zunächst berechneten Werten
\SourceLeaf{338}

\begin{landscape}\thispagestyle{empty}\begingroup\fontsize{9}{12}\selectfont\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.3}
\[
\begin{array}{ccc|cc||cc||cc|ccc}
 & \mbox{M. W.} & \mbox{II. Summe.} & \mbox{M. W.} & \mbox{I. Summe} & \mbox{gegeb. W.} & \mbox{M. W.} & \mbox{I. Differ.} & \mbox{M. W.} & \mbox{II. Differ.} & \mbox{M. W.} & \\
 & & \cdot & \cdot & & \cdot & & & \cdot & \cdot & & \\
 & \cdot & & & \cdot & & \cdot & \cdot & & & \cdot & \cdot \\
 & & f^{-2}(x-1) & f^{-1}(x-1) & & f(x-1) & & & f^{1}(x-1) & f^{2}(x-1) & & \\
\cdot & f^{-2}(x-\tfrac12) & & & f^{-1}(x-\tfrac12) & & f(x-\tfrac12) & f^{1}(x-\tfrac12) & & & f^{2}(x-\tfrac12) & \cdot \\
 & & f^{-2}x & f^{-1}x & & fx & & & f^{1}x & f^{2}x & & \\
\cdot & f^{-2}(x+\tfrac12) & & & f^{-1}(x+\tfrac12) & & f(x+\tfrac12) & f^{1}(x+\tfrac12) & & & f^{2}(x+\tfrac12) & \cdot \\
 & & f^{-2}(x+1) & f^{-1}(x+1) & & f(x+1) & & & f^{1}(x+1) & f^{2}(x+1) & & \\
\cdot & \cdot & & & \cdot & & \cdot & \cdot & & & \cdot & \cdot \\
 & & \cdot & \cdot & & \cdot & & & \cdot & \cdot & &
\end{array}
\]
\endgroup\end{landscape}

\Needspace{30\baselineskip}
so gibt Artikel 4, wenn man $1.$ für $t,\allowbreak{}\ a,\allowbreak{}\ b,\allowbreak{}\ c,\allowbreak{}\ d,\allowbreak{}\ e\ldotp\ldotp$
der Reihe nach $x+t,\allowbreak{}\ x,\allowbreak{}\ x+1,\allowbreak{}\ x-1,\allowbreak{}\ x+2,\allowbreak{}\ x-2$, $2.$ für
$t,\allowbreak{}\ a,\allowbreak{}\ b,\allowbreak{}\ c,\allowbreak{}\ d,\allowbreak{}\ e\ldotp\ldotp$ der Reihe nach $x+t,\allowbreak{}\ x,\allowbreak{}\ x-1,\allowbreak{}\ x+1,\allowbreak{}\ x-2,\allowbreak{}\ x+2\mathinner{.\,\allowbreak{}.\,\allowbreak{}.}$ einsetzt,
$3.$ aus den entsprechenden Seiten der beiden so erhaltenen Gleichungen die halbe Summe bildet,
$4.$ aus denselben Gleichungen, nachdem zuvor in der zweiten $x+1$ und $t-1$ der Reihe nach für $x$ und $t$ eingesetzt worden sind,
die halbe Summe bildet und $5.$ in der zuletzt erhaltenen Gleichung $t=\tfrac12$ setzt,
die folgenden Gleichungen für die durch Interpolation zu bestimmenden Werte $\varphi(x+\nobreak{}t)$ und
$\varphi(x+\nobreak{}\tfrac12)$ derjenigen Funktion $\varphi x$, die bei jedem ganzzahligen Wert
von $x$ der gegebenen Größe $fx$ gleich wird:
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}(x+\frac12)+\frac{t\cdot t-1}{1\cdot2}f^{2}x
\\[6pt]
&\qquad{}+\frac{t\cdot t-1\cdot t+1}{1\cdot2\cdot3}f^{3}(x+\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n-1)}f^{2n}x
\\[6pt]
&\qquad{}+\frac{\Pi(t+n)}{\Pi(2n+1)\cdot\Pi(t-n-1)}f^{2n+1}(x+\frac12)\ldotp\ldotp
\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}(x-\frac12)+\frac{t\cdot t+1}{1\cdot2}f^{2}x
\\[6pt]
&\qquad{}+\frac{t\cdot t+1\cdot t-1}{1\cdot2\cdot3}f^{3}(x-\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n)}{\Pi 2n\cdot\Pi(t-n)}f^{2n}x
\\[6pt]
&\qquad{}+\frac{\Pi(t+n)}{\Pi(2n+1)\cdot\Pi(t-n-1)}f^{2n+1}(x-\frac12)\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+t)={}fx+t\cdot f^{1}x+\frac{t\cdot t}{1\cdot2}f^{2}x
+\frac{t\cdot t-1\cdot t+1}{1\cdot2\cdot3}f^{3}x+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n)}t f^{2n}x
+\frac{\Pi(t+n)}{\Pi(2n+1)\Pi(t-n-1)}f^{2n+1}x\\[6pt]
&\qquad{}+\mathinner{.\,.\,.}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
&\varphi(x+t)={}f(x+\frac12)+(t-\frac12)f^{1}(x+\frac12)
+\frac{t\cdot t-1}{1\cdot2}f^{2}(x+\frac12)
\\[6pt]
&\qquad{}+\frac{t\cdot t-1}{1\cdot2}(t-\frac12)f^{3}(x+\frac12)+\ldotp\ldotp\\[6pt]
&+\frac{\Pi(t+n-1)}{\Pi 2n\cdot\Pi(t-n-1)}f^{2n}(x+\frac12)
\\[6pt]
&\qquad{}+\frac{\Pi(t+n-1)}{\Pi(2n+1)\cdot\Pi(t-n-1)}(t-\frac12)f^{2n+1}(x+\frac12)+\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\varphi(x+\frac12)={}f(x+\frac12)-\frac18f^{2}(x+\frac12)
+\frac{3}{128}f^{4}(x+\frac12)\\[6pt]
&\qquad{}-\frac{5}{1024}f^{6}(x+\frac12)
+\frac{35}{32768}f^{8}(x+\frac12)\mathinner{.\,.\,.}\\[6pt]
&+(-1)^n\frac{\Pi 2n}{\Pi n\cdot\Pi n}\,2^{-4n}\cdot f^{2n}(x+\frac12)+\mathinner{.\,.\,.}
\end{aligned}
\]
\Needspace{14\baselineskip}
Die Koeffizienten von $f^m$ in der dritten, vierten und fünften Gleichung sind gleich den Koeffizienten von
$(2i\sin\omega)^m$ in den Reihenentwicklungen der Reihe nach für
$\cos 2t\omega+i\dfrac{\sin 2t\omega}{\cos\omega},\allowbreak{}\allowbreak \quad
\dfrac{\cos(2t-\nobreak{}1)\omega}{\cos\omega}+i\sin(2t-\nobreak{}1)\omega$
und $\dfrac{1}{\cos\omega}$ nach Potenzen der Größe $2i\sin\omega$.
\Needspace{28\baselineskip}
\par\SourceLeaf{339}
Setzt man nun
\[
\begin{aligned}
&\Phi(x+\frac12)={}f^{-1}(x+\frac12)+\frac{1}{24}f^{1}(x+\frac12)
-\frac{17}{5760}f^{3}(x+\frac12)\\[6pt]
&\qquad{}+\frac{367}{967680}f^{5}(x+\frac12)
-\frac{27859}{164486400}f^{7}(x+\frac12)\\[6pt]
&+\frac{1295803}{122624409600}f^{9}(x+\frac12)-\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\Phi x={}f^{-1}x-\frac{1}{12}f^{1}x+\frac{11}{720}f^{3}x
-\frac{191}{60480}f^{5}x+\frac{2497}{3628800}f^{7}x\\[6pt]
&-\frac{14797}{95800320}f^{9}x+\frac{92427157}{2615348736000}f^{11}x-\mathinner{.\,.\,.}
\end{aligned}
\]
\[
\begin{aligned}
&\Psi x={}f^{-2}x+\frac{1}{12}fx-\frac{1}{240}f^{2}x
+\frac{31}{60480}f^{4}x-\frac{289}{3628800}f^{6}x\\[6pt]
&+\frac{317}{22809600}f^{8}x-\ldotp\ldotp
\end{aligned}
\]
\[
\begin{aligned}
&\Psi(x+\frac12)=f^{-2}(x+\frac12)-\frac{1}{24}f(x+\frac12)
+\frac{17}{1920}f^{2}(x+\frac12)\\[6pt]
&\qquad{}-\frac{367}{193536}f^{4}(x+\frac12)+\ldotp-\ldotp\ldotp
\end{aligned}
\]
\Needspace{30\baselineskip}
indem man als Koeffizienten von $f^m$ in diesen vier Gleichungen die Koeffizienten nimmt, die bei den
Entwicklungen der Reihe nach für
$\dfrac{1}{2i\omega},\allowbreak{}\allowbreak \ \dfrac{1}{2i\omega\cos\omega},\allowbreak{}\allowbreak \ -\dfrac{1}{4\omega\omega},\allowbreak{}\allowbreak \ -\dfrac{1}{4\omega\omega\cos\omega}$
noch Potenzen von $2i\sin\omega$ entstehen,
so sind $\Phi(x+\nobreak{}\tfrac12),\allowbreak{}\ \Phi x,\allowbreak{}\ \Psi x,\allowbreak{}\ \Psi(x+\nobreak{}\tfrac12)$ die besonderen Werte solcher Funktionen
$\Phi(x+\nobreak{}t),\allowbreak{}\ \Psi(x+\nobreak{}t)$,
für die die Gleichungen
\[
\begin{aligned}
&\Phi(x+t)-\Phi(x+t_0)=\int_{t_0}^{t}\varphi(x+t)\,dt),\\[6pt]
&\Psi(x+t)-\Psi(x+t_1)=\int_{t_1}^{t}\Phi(x+t)\,dt
\end{aligned}
\]
gelten; sie werden also bestimmten Integralen von $\varphi(x+\nobreak{}t)\,\allowbreak{}dt$ und
$\varphi(x+\nobreak{}t)\cdot dt\cdot dt$ gleich, wenn
man die Anfangswerte der Summenreihen
\hfill\break{}
$f^{-1}(x-\nobreak{}\tfrac12),\allowbreak{}\ f^{-1}(x+\nobreak{}\tfrac12)\ldotp\ldotp,\allowbreak{}\ f^{-2}x,\allowbreak{}\ f^{-2}(x+\nobreak{}1)\ldotp\ldotp$
auf geeignete Weise auswählt.

Die Herleitung der Reihen für $\Phi$ und $\Psi$ aus der dritten und vierten der obigen Gleichungen für
$\varphi(x+\nobreak{}t)$ erhält man unmittelbar, wenn man die Integrationen so ausführt, dass zunächst die Ausdrücke für
\hfill\break{}
$\Phi(x+\nobreak{}\tfrac12)-\Phi(x-\nobreak{}\tfrac12),\allowbreak{}\quad \Phi(x+\nobreak{}1)-\Phi x,\allowbreak{}\quad
\Psi(x+\nobreak{}1)-2\Psi x+\Psi(x-\nobreak{}1)$ und
$\Psi(x+\nobreak{}\tfrac32)-2\Psi(x+\nobreak{}\tfrac12)+\Psi(x-\nobreak{}\tfrac12)$
entstehen.
\begin{flushright}\textsc{Schering.}\end{flushright}
\begin{center}\rule{9em}{0.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}\thispagestyle{empty}\pdfbookmark[0]{Bestimmung der Anziehung}{de-attraction-title}\hypertarget{de-attraction-title}{}\zlabel{de-attraction-title}\SourceLeaf{340}
\vspace*{1.5em}
\begin{center}
\textbf{BESTIMMUNG DER ANZIEHUNG}

AUF EINEN BELIEBIGEN PUNKT GEGEBENER LAGE,

\textbf{DIE EIN PLANET AUSÜBEN WÜRDE, WENN SEINE MASSE}

ÜBER SEINE GESAMTE BAHN

\textbf{IM VERHÄLTNIS DER ZEIT, IN DER DIE EINZELNEN TEILE DURCHLAUFEN WERDEN,}

GLEICHMÄSSIG VERTEILT WÄRE

\bigskip
VON

\bigskip
CARL FRIEDRICH GAUSS

\bigskip
DER KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN 1818, AM 17. JANUAR, VORGELEGT.

\bigskip
\rule{0.7\linewidth}{0.4pt}

Commentationes societatis regiae scientiarum Gottingensis recentiores. Vol.~\textsc{iv}.

Göttingen \textsc{mdcccxviii}.

\rule{0.7\linewidth}{0.4pt}
\end{center}
\clearpage\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}\SourceLeaf{342}
{\small\begin{center}
BESTIMMUNG DER ANZIEHUNG\\
AUF EINEN BELIEBIGEN PUNKT GEGEBENER LAGE,\\
DIE EIN PLANET AUSÜBEN WÜRDE, WENN SEINE MASSE\\
ÜBER SEINE GESAMTE BAHN\\
IM VERHÄLTNIS DER ZEIT, IN DER DIE EINZELNEN TEILE DURCHLAUFEN WERDEN,\\
GLEICHMÄSSIG VERTEILT WÄRE.
\end{center}}

\begin{center}\rule{2cm}{0.3pt}\end{center}
\Needspace{23\baselineskip}
\AttractionArticle{1}
Die säkularen Veränderungen, welche die Elemente einer Planetenbahn durch die Störung eines anderen Planeten erfahren, sind von dessen Lage in seiner Bahn unabhängig und wären dieselben, ob der störende Planet sich nach \textsc{Keplers} Gesetzen in einer elliptischen Bahn bewegte oder ob man sich seine Masse so gleichmäßig über die Bahn verteilt dächte, dass den sonst in gleichen Zeitintervallen durchlaufenen Bahnteilen nun gleiche Massenteile zugewiesen würden, sofern die Umlaufzeiten des gestörten und des störenden Planeten nicht kommensurabel sind. Dieses elegante Theorem lässt sich, wenn es bisher niemand ausdrücklich ausgesprochen hat, zumindest sehr leicht aus den Grundsätzen der physischen Astronomie beweisen. Somit bietet sich ein Problem dar, das sowohl an sich als auch wegen der verschiedenen Kunstgriffe, die seine Lösung erfordert, große Aufmerksamkeit verdient: die Anziehung einer Planetenbahn oder, wenn du lieber willst. eines elliptischen Rings, dessen Dicke unendlich klein und nach dem soeben erläuterten Gesetz veränderlich ist, auf einen beliebigen Punkt gegebener Lage genau zu bestimmen.

\Needspace{40\baselineskip}
\AttractionArticle{2}
Bezeichnet man die Exzentrizität der Bahn mit $e$ und die exzentrische Anomalie eines beliebigen Punktes darin mit $E$, so wird dem Element $\mathrm{d}E$ dieser Anomalie das Element der mittleren Anomalie $(1-e\cos E)\mathrm{d}E$ entsprechen; daher wird sich das Massenelement, das dem kleinen Bahnteil zuzuweisen ist, dem jene Elemente entsprechen, zur gesamten Masse, die wir als Einheit annehmen werden, verhalten wie $(1-e\cos E)\mathrm{d}E$ zu $2\pi$, wobei $\pi$ den Halbkreisumfa\SourceLeaf{343}%
ng für den Radius 1 ausdrückt. Setzt man also den Abstand des angezogenen Punktes vom Punkt der Bahn $=\rho$, so wird die vom Bahnelement erzeugte Anziehung sein
\[
\begin{aligned}
&=\frac{(1-e\cos E)\mathrm{d}E}{2\pi\rho\rho}
\end{aligned}
\]
Wir werden die große Halbachse mit $a$ und die kleine Halbachse mit $b$ bezeichnen und jene als Abszissenlinie, den Mittelpunkt der Ellipse aber als Ursprung annehmen. Daher wird $aa-bb=aaee$ sein, die Abszisse des Bahnpunktes $=a\cos E$, die Ordinate $=b\sin E$. Schließlich werden wir den Abstand des angezogenen Punktes von der Bahnebene mit $C$ bezeichnen und die übrigen, zur großen und kleinen Achse parallelen Koordinaten mit $A$ und $B$. Nach diesen Vorbereitungen wird die Anziehung des Bahnelements in zwei zur großen und kleinen Achse parallele Anziehungen und eine dritte, zur Bahnebene senkrechte Anziehung zerlegt werden, nämlich
\[
\begin{aligned}
&\frac{(A-a\cos E)(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\xi\\[6pt]
&\frac{(B-b\sin E)(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\eta\\[6pt]
&\frac{C(1-e\cos E)\mathrm{d}E}{2\pi\rho^3}=\mathrm{d}\zeta
\end{aligned}
\]
wo $\rho=\surd\bigl((A-a\cos E)^2+(B-b\sin E)^2+CC\bigr)$.

Integriert man diese Differentiale von $E=0$ bis $E=360^{0}$, so werden sich die Teilanziehungen $\xi,\eta,\zeta$ in den den Koordinatenrichtungen entgegengesetzten Richtungen ergeben, aus denen sich die gesamte Anziehung zusammensetzen wird. und die sich nach der bekannten Methode auf beliebige andere Richtungen beziehen lassen.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{32\baselineskip}
\AttractionArticle{3}
Es kommt nun darauf an, durch Einführung einer anderen Variablen anstelle von $E$ den Wurzelausdruck in eine einfachere Form zu bringen. Zu diesem Zweck werden wir setzen
\[
\begin{aligned}
&\cos E=\frac{\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T},\\[6pt]
&
\sin E=\frac{\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T}
\end{aligned}
\]
Dabei sind jedoch die neun Koeffizienten $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. offenbar nicht völlig beliebig, sondern müssen gewissen Bedingungen genügen, die vor allem zu untersuchen sind. Zunächst bemerken wir, dass die Einsetzung dieselbe bleibt, wenn alle Koeffizienten mit demselben Faktor multipliziert werden, sodass man ohne Verlust an Allgemeinheit einem von ihnen einen festen Wert zuweisen, z. B. $\gamma=1$ setzen dürfte: Dennoch sollen der Eleganz halber alle neun noch eine Weile unbestimmt bleiben. Ferner weisen wir darauf hin, dass Werte ausge\SourceLeaf{344}%
schlossen werden müssen, bei denen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ oder $\beta,\beta^{\prime},\beta^{\prime\prime}$ den $\gamma,\gamma^{\prime}.\gamma^{\prime\prime}$ jeweils proportional wären: Andernfalls bliebe $E$ nicht mehr unbestimmt. Somit können $\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime},\gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime},\gamma\alpha^{\prime}-\gamma^{\prime}\alpha$ nicht zugleich verschwinden.

\Needspace{20\baselineskip}
Offenbar müssen die Koeffizienten $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. so beschaffen sein, dass identisch gilt
\[
\left.\begin{aligned}
 &(\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T)^2\\[5pt]
+&(\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T)^2\\[5pt]
-&(\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)^2
\end{aligned}\right\}=0
\]
weshalb diese Funktion notwendig die Form
\[
\begin{aligned}
&k(\cos T^2+\sin T^2-1)
\end{aligned}
\]
haben muss. Hieraus erhalten wir sechs Bedingungsgleichungen
\[
\left.\begin{aligned}
-\alpha\alpha-\beta\beta+\gamma\gamma&=k\\[5pt]
-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime}&=-k\\[5pt]
-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}&=-k\\[5pt]
-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime}&=0\\[5pt]
-\alpha^{\prime\prime}\alpha-\beta^{\prime\prime}\beta+\gamma^{\prime\prime}\gamma&=0\\[5pt]
-\alpha\alpha^{\prime}-\beta\beta^{\prime}+\gamma\gamma^{\prime}&=0
\end{aligned}\right\}\quad\mathrm{(I)}
\]
\Needspace{27\baselineskip}
Von diesen Gleichungen hängen mehrere andere ab, deren Entwicklung sich lohnen wird. Setzt man der Kürze halber
\[
\begin{aligned}
&\alpha\beta^{\prime}\gamma^{\prime\prime}+\alpha^{\prime}\beta^{\prime\prime}\gamma+\alpha^{\prime\prime}\beta\gamma^{\prime}
-\alpha\beta^{\prime\prime}\gamma^{\prime}-\alpha^{\prime}\beta\gamma^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}\gamma
\\[6pt]
&\qquad{}=\varepsilon\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad\text{(II)}
\end{aligned}
\]
so werden durch Verbindung der Gleichungen (I) leicht die folgenden neun hergeleitet:
\[
\left.\begin{aligned}
\varepsilon\alpha&=-k(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})\\[5pt]
\varepsilon\beta&=-k(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})\\[5pt]
\varepsilon\gamma&=+k(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\\[5pt]
\varepsilon\alpha^{\prime}&=+k(\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta)\\[5pt]
\varepsilon\beta^{\prime}&=+k(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)\\[5pt]
\varepsilon\gamma^{\prime}&=-k(\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha)\\[5pt]
\varepsilon\alpha^{\prime\prime}&=+k(\beta\gamma^{\prime}-\gamma\beta^{\prime})\\[5pt]
\varepsilon\beta^{\prime\prime}&=+k(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})\\[5pt]
\varepsilon\gamma^{\prime\prime}&=-k(\alpha\beta^{\prime}-\beta\alpha^{\prime})
\end{aligned}\right\}\quad\mathrm{(III)}
\]
\Needspace{38\baselineskip}
\SourceLeaf{345}
Aus den ersten drei dieser Gleichungen leiten wir wiederum die folgende her:
\[
\begin{aligned}
&\varepsilon\alpha(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})+\varepsilon\beta(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})+\varepsilon\gamma(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\\[6pt]
&=-k(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})^2-k(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})^2\\[6pt]
&\qquad{}+k(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})^2
\end{aligned}
\]
der die folgende gleichwertig ist:
\[
\begin{aligned}
&\varepsilon\varepsilon=k(-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime})(-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[6pt]
&\qquad{}-k(-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime})^2
\end{aligned}
\]
Diese geht mithilfe der Gleichungen 2, 3, 4 in (I) in die folgende über:
\[
\begin{aligned}
&\varepsilon\varepsilon=k^3\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\text{(IV)}
\end{aligned}
\]
Ebenso leicht werden aus den Gleichungen (I) die folgenden hergeleitet:
\[
\left.\begin{aligned}
(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime})^2&=-k(k-\alpha^{\prime}\alpha^{\prime}-\alpha^{\prime\prime}\alpha^{\prime\prime})\\[5pt]
(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})^2&=-k(k-\beta^{\prime}\beta^{\prime}-\beta^{\prime\prime}\beta^{\prime\prime})\\[5pt]
(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})^2&=+k(k+\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[5pt]
(\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta)^2&=+k(k+\alpha\alpha-\alpha^{\prime\prime}\alpha^{\prime\prime})\\[5pt]
(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)^2&=+k(k+\beta\beta-\beta^{\prime\prime}\beta^{\prime\prime})\\[5pt]
(\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha)^2&=-k(k-\gamma\gamma+\gamma^{\prime\prime}\gamma^{\prime\prime})\\[5pt]
(\beta\gamma^{\prime}-\gamma\beta^{\prime})^2&=+k(k+\alpha\alpha-\alpha^{\prime}\alpha^{\prime})\\[5pt]
(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})^2&=+k(k+\beta\beta-\beta^{\prime}\beta^{\prime})\\[5pt]
(\alpha\beta^{\prime}-\beta\alpha^{\prime})^2&=-k(k-\gamma\gamma+\gamma^{\prime}\gamma^{\prime})
\end{aligned}\right\}\quad\text{(V)}
\]

\Needspace{14\baselineskip}
Als Beispiel schreiben wir die Entwicklung der ersten hin, nach deren Muster die übrigen leicht zu bilden sein werden. Die Gleichungen 4, 2, 3 in (I) liefern nämlich
\[
\begin{aligned}
&(\gamma^{\prime}\gamma^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime})^2-(\gamma^{\prime}\gamma^{\prime}-\beta^{\prime}\beta^{\prime})(\gamma^{\prime\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime})\\[6pt]
&\qquad{}=\alpha^{\prime}\alpha^{\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}-(\alpha^{\prime}\alpha^{\prime}-k)(\alpha^{\prime\prime}\alpha^{\prime\prime}-k)
\end{aligned}
\]
Diese Gleichung ergibt entwickelt unmittelbar die erste in (V) selbst.

\Needspace{26\baselineskip}
Aus diesen Gleichungen (V) schließen wir, dass der Wert $k=0$ in unserer Untersuchung nicht zulässig ist; denn dann würden alle neun Größen $\beta^{\prime}\gamma^{\prime\prime}-\nobreak{}\gamma^{\prime}\beta^{\prime\prime}$ usw. notwendig verschwinden, d. h. die Koeffizienten $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ würden sowohl den $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$ als auch den $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ proportional werden. Daher kann auch wegen der Gleichung IV die Größe $\varepsilon$ nicht verschwinden; folglich muss $k$ notwendig eine positive Größe sein, sofern alle Koeffizienten $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ usw. reell sein sollen. Verbindet man die ersten drei Gleichungen in (III) mit den ersten drei in (V), so ergeben sich die folgenden neuen, die offenbar davon abhängen, dass der Wert von $k$ nicht verschwindet:
\SourceLeaf{346}
\[
\left.\begin{aligned}
\alpha\alpha-\alpha^{\prime}\alpha^{\prime}-\alpha^{\prime\prime}\alpha^{\prime\prime}&=-k\\[5pt]
\beta\beta-\beta^{\prime}\beta^{\prime}-\beta^{\prime\prime}\beta^{\prime\prime}&=-k\\[5pt]
\gamma\gamma-\gamma^{\prime}\gamma^{\prime}-\gamma^{\prime\prime}\gamma^{\prime\prime}&=+k
\end{aligned}\right\}\quad\text{(VI)}
\]
\Needspace{20\baselineskip}
Die Verbindung der übrigen würde dieselben ergeben. Diesen fügen wir schließlich die folgenden drei hinzu:
\[
\left.\begin{aligned}
\beta\gamma-\beta^{\prime}\gamma^{\prime}-\beta^{\prime\prime}\gamma^{\prime\prime}&=0\\[5pt]
\gamma\alpha-\gamma^{\prime}\alpha^{\prime}-\gamma^{\prime\prime}\alpha^{\prime\prime}&=0\\[5pt]
\alpha\beta-\alpha^{\prime}\beta^{\prime}-\alpha^{\prime\prime}\beta^{\prime\prime}&=0
\end{aligned}\right\}\quad\text{(VII)}
\]
Sie werden leicht aus den Gleichungen III hergeleitet; z. B. liefern die zweite, fünfte und achte:
\[
\begin{aligned}
&\varepsilon\beta\gamma-\varepsilon\beta^{\prime}\gamma^{\prime}-\varepsilon\beta^{\prime\prime}\gamma^{\prime\prime}=-k\gamma(\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime})\\[6pt]
&\qquad{}-k\gamma^{\prime}(\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma)-k\gamma^{\prime\prime}(\gamma\alpha^{\prime}-\alpha\gamma^{\prime})=0
\end{aligned}
\]
Offenbar hängen auch diese Gleichungen vom Ausschluss des Wertes $k=0$ ab\HistoricalNote{25}.

\Needspace{36\baselineskip}
Da, wie wir schon oben bemerkt haben, alle Koeffizienten $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ usw. mit demselben Faktor multipliziert werden dürfen, wobei der Wert von $k$ mit dem Quadrat desselben Faktors multipliziert hervorgehen wird, werden wir von nun an stets annehmen
\[
\begin{aligned}
&k=1
\end{aligned}
\]
Dabei wird notwendig auch entweder $\varepsilon=+1$ oder $\varepsilon=-1$ sein. Offenbar müssen also die neun Koeffizienten $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ usw., zwischen denen sechs Bedingungsgleichungen bestehen, auf drei voneinander unabhängige Größen zurückführbar sein, was sich am bequemsten durch drei Winkel auf folgende Weise ausführen lässt:
\[
\begin{aligned}
&\alpha=\cos L\operatorname{tang}N\\[6pt]
&\beta=\sin L\operatorname{tang}N\\[6pt]
&\gamma=\sec N\\[6pt]
&\alpha^{\prime}=\cos L\cos M\sec N\pm\sin L\sin M\\[6pt]
&\beta^{\prime}=\sin L\cos M\sec N\mp\cos L\sin M\\[6pt]
&\gamma^{\prime}=\cos M\operatorname{tang}N\\[6pt]
&\alpha^{\prime\prime}=\cos L\sin M\sec N\mp\sin L\cos M\\[6pt]
&\beta^{\prime\prime}=\sin L\sin M\sec N\pm\cos L\cos M\\[6pt]
&\gamma^{\prime\prime}=\sin M\operatorname{tang}N
\end{aligned}
\]

\SourceLeaf{347}\noindent Dabei beziehen sich von den doppelten Vorzeichen die oberen auf den Fall $\varepsilon=+1$, die unteren auf den Fall $\varepsilon=-1$. Die analytische Behandlung lässt sich jedoch zum größten Teil ohne Verwendung dieser Winkel eleganter durchführen. Im Übrigen wäre es nicht schwierig, sowohl diesen Winkeln als auch den übrigen in dieser Untersuchung vorkommenden Hilfsgrößen eine geometrische Bedeutung zuzuweisen; diese für unseren Zweck nicht notwendige Deutung überlassen wir jedoch dem kundigen Leser zur Erläuterung.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{37\baselineskip}
\AttractionArticle{4}

Setzt man jetzt im Ausdruck für den Abstand $\rho$ für $\cos E$ und $\sin E$ die oben angenommenen Werte ein, so wird er in die folgende Form übergehen:
\[
\rho=\frac{\surd\left(\begin{gathered}G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2\\[5pt]
+2H\cos T\sin T+2H^{\prime}\sin T+2H^{\prime\prime}\cos T\end{gathered}\right)}{\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T}
\]
Dabei werden wir die Koeffizienten $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ usw. so bestimmen, dass unter Wahrung der sechs Bedingungsgleichungen
\[
\left.\begin{aligned}
-\alpha\alpha-\beta\beta+\gamma\gamma&=1\\[5pt]
-\alpha^{\prime}\alpha^{\prime}-\beta^{\prime}\beta^{\prime}+\gamma^{\prime}\gamma^{\prime}&=-1\\[5pt]
-\alpha^{\prime\prime}\alpha^{\prime\prime}-\beta^{\prime\prime}\beta^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}&=-1\\[5pt]
-\alpha^{\prime}\alpha^{\prime\prime}-\beta^{\prime}\beta^{\prime\prime}+\gamma^{\prime}\gamma^{\prime\prime}&=0\\[5pt]
-\alpha^{\prime\prime}\alpha-\beta^{\prime\prime}\beta+\gamma^{\prime\prime}\gamma&=0\\[5pt]
-\alpha\alpha^{\prime}-\beta\beta^{\prime}+\gamma\gamma^{\prime}&=0
\end{aligned}\right\}\quad\text{[1]}
\]
und damit auch der übrigen aus ihnen hervorgehenden gilt
\[
\begin{aligned}
&H=0,\quad H^{\prime}=0,\quad H^{\prime\prime}=0
\end{aligned}
\]
\Needspace{24\baselineskip}
Auf diese Weise wird das Problem, allgemein gesprochen, bestimmt sein. Bezeichnen wir also den Nenner von $\rho$ mit $t$, so muss die folgende Funktion der drei Größen $t$, $t\cos E$, $t\sin E$
\[
\begin{aligned}
&(AA+BB+CC)tt+aa(t\cos E)^2+bb(t\sin E)^2-2aAt\, .\, t\cos E\\[6pt]
&\qquad{}-2bBt\, .\, t\sin E
\end{aligned}
\]
durch die Einsetzung
\[
\begin{aligned}
&t\cos E=\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T\\[6pt]
&t\sin E=\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T\\[6pt]
&t=\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T
\end{aligned}
\]
\SourceLeaf{348}
in
\[
\begin{aligned}
&G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2
\end{aligned}
\]
übergehen. \Needspace{28\baselineskip}
Offenbar ist dies dasselbe, als wenn du sagtest, die folgende Funktion der drei Unbestimmten $x,y,z$, nämlich $(W)$,
\[
\begin{aligned}
&aaxx+bbyy+(AA+BB+CC)zz-2aAxz-2bByz
\end{aligned}
\]
müsse durch die Einsetzung
\[
\begin{aligned}
&x=\alpha u+\alpha^{\prime}u^{\prime}+\alpha^{\prime\prime}u^{\prime\prime}\\[6pt]
&y=\beta u+\beta^{\prime}u^{\prime}+\beta^{\prime\prime}u^{\prime\prime}\\[6pt]
&z=\gamma u+\gamma^{\prime}u^{\prime}+\gamma^{\prime\prime}u^{\prime\prime}
\end{aligned}
\]
in die folgende Funktion der Unbestimmten $u,u^{\prime},u^{\prime\prime}$
\[
\begin{aligned}
&Guu+G^{\prime}u^{\prime}u^{\prime}+G^{\prime\prime}u^{\prime\prime}u^{\prime\prime}
\end{aligned}
\]
übergehen. \Needspace{36\baselineskip}
Da aber aus diesen Formeln mithilfe der Gleichungen [1] leicht folgt
\[
\begin{aligned}
&u=-\alpha x-\beta y+\gamma z\\[6pt]
&u^{\prime}=\alpha^{\prime}x+\beta^{\prime}y-\gamma^{\prime}z\\[6pt]
&u^{\prime\prime}=\alpha^{\prime\prime}x+\beta^{\prime\prime}y-\gamma^{\prime\prime}z
\end{aligned}
\]
wird die Funktion $W$ offenbar mit der folgenden identisch sein müssen
\[
\begin{aligned}
&G(-\alpha x-\beta y+\gamma z)^2
+G^{\prime}(\alpha^{\prime}x+\beta^{\prime}y-\gamma^{\prime}z)^2
\\[6pt]
&\qquad{}+G^{\prime\prime}(\alpha^{\prime\prime}x+\beta^{\prime\prime}y-\gamma^{\prime\prime}z)^2
\end{aligned}
\]
woraus wir sechs Gleichungen erhalten
\[
\left.
\begin{aligned}
aa&=G\alpha\alpha+G^{\prime}\alpha^{\prime}\alpha^{\prime}+G^{\prime\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}\\[5pt]
bb&=G\beta\beta+G^{\prime}\beta^{\prime}\beta^{\prime}+G^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}\\[5pt]
AA+BB+CC&=G\gamma\gamma+G^{\prime}\gamma^{\prime}\gamma^{\prime}+G^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}\\[5pt]
bB&=G\beta\gamma+G^{\prime}\beta^{\prime}\gamma^{\prime}+G^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}\\[5pt]
aA&=G\gamma\alpha+G^{\prime}\gamma^{\prime}\alpha^{\prime}+G^{\prime\prime}\gamma^{\prime\prime}\alpha^{\prime\prime}\\[5pt]
0&=G\alpha\beta+G^{\prime}\alpha^{\prime}\beta^{\prime}+G^{\prime\prime}\alpha^{\prime\prime}\beta^{\prime\prime}
\end{aligned}
\right\}\quad [2]
\]

Aus diesen zwölf Gleichungen [1] und [2] werden unsere Unbekannten $G,\allowbreak G^{\prime},\allowbreak G^{\prime\prime},\allowbreak \alpha,\allowbreak \alpha^{\prime},\allowbreak \alpha^{\prime\prime}$ usw. zu bestimmen sein.
\SourceLeaf{349}
\Needspace{36\baselineskip}
\AttractionArticle{5}

Durch Verbindung der Gleichungen [1] und [2] werden die folgenden leicht hergeleitet:
\[
\begin{aligned}
&-\alpha aa+\gamma aA=\alpha G\\[6pt]
&-\beta bb+\gamma bB=\beta G\\[6pt]
&\gamma(AA+BB+CC)-\alpha aA-\beta bB=\gamma G
\end{aligned}
\]
woraus weiter folgt
\[
\begin{aligned}
&\alpha=\frac{\gamma aA}{aa+G}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[3]}\\[6pt]
&\beta=\frac{\gamma bB}{bb+G}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\quad.\,.\,.\,.\,.\,.}\quad\text{[4]}\\[6pt]
&AA+BB+CC-\frac{aaAA}{aa+G}-\frac{bbBB}{bb+G}=G
\end{aligned}
\]
Die letzte können wir auch so ausdrücken
\[
\begin{aligned}
&\frac{AA}{aa+G}+\frac{BB}{bb+G}+\frac{CC}{G}=1\quad\mathinner{.\,.\,.\,.\,.\,.}\quad\text{[5]}
\end{aligned}
\]

\Needspace{37\baselineskip}
Ebenso leiten wir durch Verbindung der Gleichungen [1] und [2] her
\[
\begin{aligned}
&\alpha^{\prime}aa-\gamma^{\prime}aA=\alpha^{\prime}G^{\prime}\\[6pt]
&\beta^{\prime}bb-\gamma^{\prime}bB=\beta^{\prime}G^{\prime}\\[6pt]
&-\gamma^{\prime}(AA+BB+CC)+\alpha^{\prime}aA+\beta^{\prime}bB=\gamma^{\prime}G^{\prime}
\end{aligned}
\]
und hieraus
\[
\begin{aligned}
&\alpha^{\prime}{}=\frac{\gamma^{\prime}aA}{aa-G^{\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.}\quad\text{[6]}\\[6pt]
&\beta^{\prime}{}=\frac{\gamma^{\prime}bB}{bb-G^{\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[7]}\\[6pt]
&\frac{AA}{aa-G^{\prime}}+\frac{BB}{bb-G^{\prime}}-\frac{CC}{G^{\prime}}=1\quad\mathinner{.\,.\,.\,.\quad.\,.}\quad\text{[8]}
\end{aligned}
\]
\Needspace{34\baselineskip}
und auf ganz ähnliche Weise
\[
\begin{aligned}
&\alpha^{\prime\prime}{}=\frac{\gamma^{\prime\prime}aA}{aa-G^{\prime\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[9]}\\[6pt]
&\beta^{\prime\prime}{}=\frac{\gamma^{\prime\prime}bB}{bb-G^{\prime\prime}}\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[10]}\\[6pt]
&\frac{AA}{aa-G^{\prime\prime}}+\frac{BB}{bb-G^{\prime\prime}}-\frac{CC}{G^{\prime\prime}}=1\quad\mathinner{.\,.\,.\,.\,.\,.}\quad\text{[11]}
\end{aligned}
\]
Somit ist offenbar, dass $G,-G^{\prime},-G^{\prime\prime}$ die Wurzeln der Gleichung sind
\[
\begin{aligned}
&\frac{AA}{aa+x}+\frac{BB}{bb+x}+\frac{CC}{x}=1\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[12]}
\end{aligned}
\]
\SourceLeaf{350}
die, gehörig entwickelt, folgendermaßen lautet
\[
\begin{aligned}
&x^3-(AA+BB+CC-aa-bb)xx\\[6pt]
&\qquad{}+(aabb-aaBB-aaCC-bbAA-bbCC)x\\[6pt]
&-aabbCC=0\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad\text{[13]}
\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{41\baselineskip}
\AttractionArticle{6}

Über die Beschaffenheit dieser kubischen Gleichung ist nun Folgendes zu beachten.

I.\quad Aus dem letzten Glied der Gleichung \(-aabbCC\) wird geschlossen, dass sie gewiss eine reelle Wurzel hat, und zwar entweder eine positive oder, wenn \(C=0\), eine der Null gleiche. Bezeichnen wir diese nichtnegative reelle Wurzel mit \(g\).

II.\quad Subtrahiert man von der so dargestellten Gleichung 12
\[
\begin{aligned}
&x=\frac{AAx}{aa+x}+\frac{BBx}{bb+x}+CC
\end{aligned}
\]
diese Gleichung\textperiodcentered
\[
\begin{aligned}
&g=\frac{AAg}{aa+g}+\frac{BBg}{bb+g}+CC
\end{aligned}
\]
und dividiert durch \(x-g\), so entsteht eine neue Gleichung, welche die beiden übrigen Wurzeln enthält
\[
\begin{aligned}
&1=\frac{aaAA}{(aa+x)(aa+g)}+\frac{bbBB}{(bb+x)(bb+g)}
\end{aligned}
\]
und, gehörig geordnet und gelöst, \([14]\) liefert
\[
\begin{aligned}
&2x=\frac{aaAA}{aa+g}+\frac{bbBB}{bb+g}-aa-bb\\[6pt]
&\qquad{}\pm\surd\!\left(\begin{gathered}\left(aa-bb-\frac{aaAA}{aa+g}+\frac{bbBB}{bb+g}\right)^2
\\[6pt]+\frac{4aabbAABB}{(aa+g)(bb+g)}\end{gathered}\right)
\end{aligned}
\]
Da die Größe unter dem Wurzelzeichen ihrer Natur nach positiv oder wenigstens nichtnegativ ist, zeigt dieser Ausdruck, dass auch die beiden übrigen Wurzeln stets reell sind.

\Needspace{28\baselineskip}
III.\quad Subtrahiert man aber die so dargestellten Gleichungen voneinander
\[
\begin{aligned}
&gx=\frac{AAgx}{aa+x}+\frac{BBgx}{bb+x}+gCC\\[6pt]
&gx=\frac{AAgx}{aa+g}+\frac{BBgx}{bb+g}+xCC
\end{aligned}
\]
und dividiert durch \(g-x\), so ergibt sich die Gleichung, welche die beiden übrigen Wurzeln enthält, in dieser Form:
\[
\begin{aligned}
&0=\frac{AAgx}{(aa+g)(aa+x)}+\frac{BBgx}{(bb+g)(bb+x)}+CC
\end{aligned}
\]
die offenbar, wenn \(g\) eine positive Größe ist, durch einen positiven Wert von \(x\) nicht erfüllt werden kann. Daraus schließen wir, dass unsere kubische Gleichung nicht mehr als eine positive Wurzel haben kann.
\SourceLeaf{351}\par
\Needspace{25\baselineskip}
IV.\quad Wann immer also \(0\) nicht unter den Wurzeln unserer Gleichung ist, wird notwendigerweise eine positive Wurzel mit zwei negativen vorhanden sein. Wann immer aber \(C=0\) und somit \(0\) eine der Wurzeln ist, wird die Gleichung
\[
\begin{aligned}
&xx-(AA+BB-aa-bb)x+aabb-aaBB-bbAA=0
\end{aligned}
\]
die übrigen enthalten, woraus diese Wurzeln durch
\[
\begin{aligned}
&\frac12(AA+BB-aa-bb)\pm\frac12\surd\!\left((AA-BB-aa+bb)^2+4AABB\right)
\end{aligned}
\]
ausgedrückt werden. Hier werden wiederum drei Fälle zu unterscheiden sein.

\Needspace{20\baselineskip}
\textit{Erstens}, wenn das letzte Glied \(aabb-aaBB-bbAA\) positiv ist (d.\ h.\ wenn der angezogene Punkt in der Ebene der anziehenden Ellipse \textit{innerhalb} der Kurve liegt), werden beide Wurzeln, da sie reell sein müssen, dasselbe Vorzeichen haben; und da sie nicht beide positiv sein können, werden sie notwendigerweise negativ sein. Dies kann übrigens auch unabhängig von dem schon Bewiesenen daraus geschlossen werden, dass der mittlere Koeffizient, den man so darstellen kann
\[
\begin{aligned}
&(aabb-aaBB-bbAA)\left(\frac1{aa}+\frac1{bb}\right)+\frac{bbAA}{aa}+\frac{aaBB}{bb}
\end{aligned}
\]
in diesem Fall offenbar positiv ist.

\textit{Zweitens}, wenn das letzte Glied negativ ist oder der angezogene Punkt in der Ebene der Ellipse \textit{außerhalb} der Kurve liegt, wird notwendigerweise die eine Wurzel positiv, die andere negativ sein.

\Needspace{18\baselineskip}
\textit{Drittens} aber, wenn das letzte Glied selbst verschwände oder der angezogene Punkt auf dem Umfang der Ellipse selbst läge, würde auch die zweite Wurzel \(=0\) und die dritte
\[
\begin{aligned}
&=-\frac{bbAA}{aa}-\frac{aaBB}{bb}
\end{aligned}
\]
also negativ werden. Diesen physikalisch unmöglichen Fall, in dem die Anziehung selbst unendlich groß würde, werden wir von unserer Untersuchung, wenigstens an dieser Stelle, ausschließen.

\Needspace{46\baselineskip}
\AttractionArticle{7}

Zur Bestimmung der Koeffizienten \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) finden wir aus den Gleichungen \(1,3,4,6,7,9,10\)
\SourceLeaf{352}
\[
\left.\begin{aligned}
\gamma&=\frac{1}{\surd{\bigl(1-(\frac{aA}{aa+G})^2-(\frac{bB}{bb+G})^2\bigr)}}\\[9pt]
\gamma^{\prime}&=\frac{1}{\surd{\bigl((\frac{aA}{aa-G^{\prime}})^2+(\frac{bB}{bb-G^{\prime}})^2-1\bigr)}}\\[9pt]
\gamma^{\prime\prime}&=\frac{1}{\surd{\bigl((\frac{aA}{aa-G^{\prime\prime}})^2+(\frac{bB}{bb-G^{\prime\prime}})^2-1\bigr)}}
\end{aligned}\right\}\quad[15]
\]
Aus diesen Gleichungen, gehörig mit 5, 8, 11 verbunden, folgt auch:
\[
\left.\begin{aligned}
\gamma&=\surd{\frac{G}{(\frac{AG}{aa+G})^2+(\frac{BG}{bb+G})^2+CC}}\\[9pt]
\gamma^{\prime}&=\surd{\frac{G^{\prime}}{(\frac{AG^{\prime}}{aa-G^{\prime}})^2+(\frac{BG^{\prime}}{bb-G^{\prime}})^2+CC}}\\[9pt]
\gamma^{\prime\prime}&=\surd{\frac{G^{\prime\prime}}{(\frac{AG^{\prime\prime}}{aa-G^{\prime\prime}})^2+(\frac{BG^{\prime\prime}}{bb-G^{\prime\prime}})^2+CC}}
\end{aligned}\right\}\quad[16]
\]
Diese letzteren Ausdrücke zeigen, dass keine der Größen $G,G^{\prime},G^{\prime\prime}$ negativ sein kann, wenn $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ reell sein sollen.

\Needspace{34\baselineskip}
In dem Fall also, in dem nicht $C=0$ gilt, muss $G$ notwendigerweise der positiven Wurzel der Gleichung $B$ gleichgesetzt werden; und somit ist offenbar, dass $-G^{\prime}$ der einen negativen Wurzel und $-G^{\prime\prime}$ der anderen gleich sein muss\HistoricalNote{26}; welche Wurzel wir aber für $-G^{\prime}$ und welche für $-G^{\prime\prime}$ annehmen, wird völlig willkürlich sein.

Wann immer $C=0$ und der angezogene Punkt innerhalb der Kurve liegt, müssen notwendigerweise die beiden negativen Wurzeln der Gleichung 13 für $-G^{\prime}$ und $-G^{\prime\prime}$ angenommen und folglich $G=0$ gesetzt werden. Da jedoch in diesem Fall die erste Formel in 16 unbestimmt wird, werden wir an ihrer Stelle die erste Formel in 15 beibehalten, die
\[
\begin{aligned}
&\gamma=\frac{1}{\surd{\bigl(1-\frac{AA}{aa}-\frac{BB}{bb}\bigr)}}
\end{aligned}
\]
liefert. \Needspace{24\baselineskip}
Wann immer aber für $C=0$ der angezogene Punkt außerhalb der Ellipse liegt. ist die positive Wurzel der Glei\SourceLeaf{353}%
chung 13 $=G$ und entweder die negative Wurzel $=-G^{\prime}$ und $G^{\prime\prime}=0$ oder die negative Wurzel $=-G^{\prime\prime}$ und $G^{\prime}=0$ zu setzen; den Koeffizienten $\gamma^{\prime\prime}$ oder $\gamma^{\prime}$ werden wir jedoch durch die Formel
\[
\begin{aligned}
&\frac{1}{\surd{\bigl(\frac{AA}{aa}+\frac{BB}{bb}-1\bigr)}}
\end{aligned}
\]
finden. In dem schon ausgeschlossenen Fall, in dem der angezogene Punkt auf dem Umfang der Ellipse selbst liegend angenommen würde, würden die Koeffizienten $\gamma$ und $\gamma^{\prime}$ oder $\gamma$ und $\gamma^{\prime\prime}$ unendlich werden, was anzeigt, dass unsere Transformation auf diesen Fall überhaupt nicht anwendbar ist.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{29\baselineskip}
\AttractionArticle{8}
Obwohl die Formeln 15, 16 zur Bestimmung der Koeffizienten $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ ausreichen könnten, lassen sich doch noch elegantere angeben. Dazu werden wir die Gleichung [5] mit $aabb-GG$ multiplizieren, woraus sich nach einer kleinen Umformung ergibt
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}-AAG+\frac{bbBB(aa+G)}{bb+G}-BBG+\frac{aabbCC}{G}-CCG\\[6pt]
&\qquad{}=aabb-GG
\end{aligned}
\]
Aus der Beschaffenheit der kubischen Gleichung folgt aber
\[
\begin{aligned}
&\text{Summe der Wurzeln}\quad G-G^{\prime}-G^{\prime\prime}=AA+BB+CC-aa-bb\\[8pt]
&\text{Produkt der Wurzeln}\quad GG^{\prime}G^{\prime\prime}=aabbCC
\end{aligned}
\]
\Needspace{24\baselineskip}
Dadurch geht die vorangehende Gleichung in die folgende über:
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}+\frac{bbBB(aa+G)}{bb+G}+G^{\prime}G^{\prime\prime}-G(G-G^{\prime}-G^{\prime\prime}+aa+bb)\\[6pt]
&\qquad{}=aabb-GG
\end{aligned}
\]
die man auch so darstellen kann
\[
\begin{aligned}
&\frac{aaAA(bb+G)}{aa+G}+\frac{bbBB(aa+G)}{bb+G}-(aa+G)(bb+G)\\[6pt]
&\qquad{}+(G+G^{\prime})(G+G^{\prime\prime})=0
\end{aligned}
\]
\Needspace{30\baselineskip}
Hierdurch wird der Wert des Koeffizienten $\gamma$ aus der ersten Formel in [15] in den folgenden umgewandelt:
\[
\begin{aligned}
&\gamma=\surd{\frac{(aa+G)(bb+G)}{(G+G^{\prime})(G+G^{\prime\prime})}}\quad.\,.\,.\,.\,.\,.\,.\,.\quad[17]
\end{aligned}
\]
Durch eine ganz ähnliche Analysis findet man
\[
\begin{aligned}
&\gamma^{\prime}=\surd{\frac{(aa-G^{\prime})(bb-G^{\prime})}{(G+G^{\prime})(G^{\prime\prime}-G^{\prime})}}\quad.\,.\,.\,.\,.\,.\,.\,.\quad[18]
\end{aligned}
\]
\[
\begin{aligned}
&\gamma^{\prime\prime}=\surd{\frac{(aa-G^{\prime\prime})(bb-G^{\prime\prime})}{(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}}\quad.\,.\,.\,.\,.\,.\,.\quad[19]
\end{aligned}
\]
\SourceLeaf{354}
\par Nachdem die Koeffizienten $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ gefunden sind, werden die übrigen $\alpha,\beta,\alpha^{\prime},\beta^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime}$ daraus durch die Formeln 3, 4, 6, 7, 9, 10 hergeleitet werden.

\Needspace{43\baselineskip}
\AttractionArticle{9}
Man sieht leicht, dass die Vorzeichen der Wurzelausdrücke, durch die wir $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ bestimmt haben, nach Belieben gewählt werden können. Es lohnt sich aber zu untersuchen, wie das Vorzeichen der Größe $\varepsilon$ mit diesen Vorzeichen zusammenhängt. Dazu betrachten wir die dritte Gleichung in III, Art. 3.
\[
\begin{aligned}
&\varepsilon\gamma=\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime}
\end{aligned}
\]
die durch die Formeln 6, 7, 9, 10 in diese übergeht:
\[
\begin{aligned}
&\varepsilon\gamma=\frac{abAB\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime})(bb-G^{\prime\prime})}-\frac{abAB\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime\prime})(bb-G^{\prime})}\\[8pt]
&=\frac{ab(aa-bb)AB(G^{\prime\prime}-G^{\prime})\gamma^{\prime}\gamma^{\prime\prime}}{(aa-G^{\prime})(aa-G^{\prime\prime})(bb-G^{\prime})(bb-G^{\prime\prime})}
\end{aligned}
\]
Aus der Betrachtung der Gleichung 13 leiten wir aber leicht ab
\[
\begin{aligned}
&(aa+G)(aa-G^{\prime})(aa-G^{\prime\prime})=aa(aa-bb)AA\\[8pt]
&(bb+G)(bb-G^{\prime})(bb-G^{\prime\prime})=-bb(aa-bb)BB
\end{aligned}
\]
\Needspace{22\baselineskip}
Dadurch wird die vorangehende Gleichung zu
\[
\begin{aligned}
&\varepsilon\gamma=\frac{(aa+G)(bb+G)(G^{\prime}-G^{\prime\prime})\gamma^{\prime}\gamma^{\prime\prime}}{ab(aa-bb)AB}
\end{aligned}
\]
die, mit der Gleichung 17 verbunden,
\[
\begin{aligned}
&\gamma\gamma^{\prime}\gamma^{\prime\prime}=\frac{\varepsilon ab(aa-bb)AB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}
\end{aligned}
\]
liefert. \Needspace{33\baselineskip}
Hieraus ist ersichtlich, dass, wenn für $-G^{\prime}$ die dem Betrag nach größere negative Wurzel der kubischen Gleichung gewählt ist und zugleich die Koeffizienten $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ sämtlich positiv genommen sind, $\varepsilon$ dasselbe Vorzeichen erhält wie $AB$; und dass dasselbe geschieht, wenn bei allen vier Bedingungen oder bei zweien von ihnen die entgegengesetzte Wahl getroffen ist, das Gegenteil aber, wenn du eine oder drei Bedingungen umgekehrt hast. Außerdem sind noch die folgenden Beziehungen zu beachten, die sich leicht aus den vorangehenden herleiten lassen:
\SourceLeaf{355}
\[
\begin{aligned}
&\alpha\alpha^{\prime}\alpha^{\prime\prime}=\frac{\varepsilon aabAAB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\beta\beta^{\prime}\beta^{\prime\prime}=-\frac{\varepsilon abbABB}{(G+G^{\prime})(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\alpha\beta=\frac{abAB}{(G+G^{\prime})(G+G^{\prime\prime})}\\[8pt]
&\alpha^{\prime}\beta^{\prime}=-\frac{abAB}{(G+G^{\prime})(G^{\prime}-G^{\prime\prime})}\\[8pt]
&\alpha^{\prime\prime}\beta^{\prime\prime}=\frac{abAB}{(G+G^{\prime\prime})(G^{\prime}-G^{\prime\prime})}
\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{42\baselineskip}
\AttractionArticle{10}

Unsere Formeln können in gewissen Fällen unbestimmt werden, die gesondert betrachtet werden müssen. Untersuchen wir zunächst den Fall, in dem die negativen Wurzeln $-G^{\prime}$, $-G^{\prime\prime}$ der kubischen Gleichung gleich werden, sodass die Koeffizienten $\gamma^{\prime}$, $\gamma^{\prime\prime}$ durch die Formeln 18, 19 unendliche Werte zu erhalten scheinen, die aber tatsächlich unbestimmt sind.

Setzt man in Formel 14 $g=G$, so ist ersichtlich, dass, damit die beiden Werte von $x$, das heißt $-G^{\prime}$ und $-G^{\prime\prime}$, gleich werden, notwendig gelten muss
\[
\begin{aligned}
&AB=0,\quad aa-bb-\frac{aaAA}{aa+G}+\frac{bbBB}{bb+G}=0
\end{aligned}
\]
\par Da $aa-bb$ seiner Natur nach entweder eine positive Größe oder $=0$ ist, erkennt man hieraus leicht, dass gelten muss
\[
\begin{aligned}
&B=0
\end{aligned}
\]
\[
\begin{aligned}
&aa-bb=\frac{aaAA}{aa+G},\quad\text{oder}\quad aa+G=\frac{aaAA}{aa-bb}
\end{aligned}
\]
Setzt man diese Werte in Gleichung 14 ein, so ergibt sich
\[
\begin{aligned}
&G^{\prime}=G^{\prime\prime}=bb
\end{aligned}
\]
Setzt man ferner den Wert $x=-bb$ in die kubische Gleichung 13 ein, so ergibt sich
\[
\begin{aligned}
&(aa-bb)(CC+bb)=bbAA
\end{aligned}
\]
Sooft diese Bedingungsgleichung zugleich mit der Gleichung $B=0$ gilt, tritt der hier behandelte Fall ein. \Needspace{31\baselineskip}
Und da
\[
\begin{aligned}
&G=\frac{aaAA}{aa-bb}-aa=\frac{aaCC}{bb}
\end{aligned}
\]
\noindent\SourceLeaf{356}
gilt, liefert Formel 17
\[
\begin{aligned}
&\gamma=\surd{\frac{aabbAA}{(aa-bb)(aaCC+b^4)}}
=\surd{\frac{aaCC+aabb}{aaCC+b^4}}
\end{aligned}
\]
und dann liefern die Formeln 3, 4
\[
\begin{aligned}
&\alpha=\frac{\gamma(aa-bb)}{aA}=\frac{\gamma bbA}{a(CC+bb)}
=\surd{\frac{bb(aa-bb)}{aaCC+b^4}}
\\[6pt]
&\qquad{}=\surd{\frac{b^4AA}{(CC+bb)(aaCC+b^4)}}
\end{aligned}
\]
\[
\begin{aligned}
&\beta=0
\end{aligned}
\]
\Needspace{29\baselineskip}
\par Die Werte der Koeffizienten $\gamma^{\prime}$, $\gamma^{\prime\prime}$ bleiben durch die Formeln 18, 19 in diesem Fall unbestimmt, und ebenso die Werte der übrigen Koeffizienten $\alpha^{\prime}$, $\beta^{\prime}$, $\alpha^{\prime\prime}$, $\beta^{\prime\prime}$. Dennoch lassen sich durch einen dieser Koeffizienten alle fünf übrigen ausdrücken; zum Beispiel ergibt sich aus Formel 6
\[
\begin{aligned}
&\alpha^{\prime}=\frac{\gamma^{\prime}aA}{aa-bb}
\end{aligned}
\]
und dann
\[
\begin{aligned}
&\beta^{\prime}=\surd{(1-\alpha^{\prime}\alpha^{\prime}+\gamma^{\prime}\gamma^{\prime})},\\[6pt]
&
\gamma^{\prime\prime}=\surd{(\gamma\gamma-1-\gamma^{\prime}\gamma^{\prime})},\\[6pt]
&
\alpha^{\prime\prime}=\frac{\gamma^{\prime\prime}aA}{aa-bb},\\[6pt]
&
\beta^{\prime\prime}{}=\surd{(1-\alpha^{\prime\prime}\alpha^{\prime\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime})}
\end{aligned}
\]
\Needspace{19\baselineskip}
Eleganter wird dies aber auf folgende Weise ausgeführt. Aus
\[
\begin{aligned}
&\gamma\gamma=1+\alpha\alpha,\quad
\alpha\alpha^{\prime}=\gamma\gamma^{\prime},\quad
1=\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}-\gamma^{\prime}\gamma^{\prime}
\end{aligned}
\]
folgt
\[
\begin{aligned}
&\beta^{\prime}\beta^{\prime}+\frac{\gamma^{\prime}\gamma^{\prime}}{\alpha\alpha}
=1-\alpha^{\prime}\alpha^{\prime}+\frac{\gamma\gamma\gamma^{\prime}\gamma^{\prime}}{\alpha\alpha}=1
\end{aligned}
\]
\Needspace{32\baselineskip}
\par Daher können wir setzen
\[
\begin{aligned}
&\beta^{\prime}=\cos f,\quad\gamma^{\prime}=\alpha\sin f,\quad\alpha^{\prime}=\gamma\sin f
\end{aligned}
\]
Dann finden wir aus den Formeln
\[
\begin{aligned}
&\varepsilon\alpha^{\prime\prime}=\beta\gamma^{\prime}-\gamma\beta^{\prime},\quad
\varepsilon\beta^{\prime\prime}=\gamma\alpha^{\prime}-\alpha\gamma^{\prime},\quad
\varepsilon\gamma^{\prime\prime}=\beta\alpha^{\prime}-\alpha\beta^{\prime},\quad
\varepsilon\varepsilon=1
\end{aligned}
\]
\[
\begin{aligned}
&\alpha^{\prime\prime}=-\varepsilon\gamma\cos f,\quad
\beta^{\prime\prime}=\varepsilon\sin f,\quad
\gamma^{\prime\prime}=-\varepsilon\alpha\cos f
\end{aligned}
\]
Der Wert des Winkels $f$ ist hier beliebig, und ebenso kann nach Belieben entweder $\varepsilon=+1$ oder $\varepsilon=-1$ gesetzt werden.

\Needspace{43\baselineskip}
\AttractionArticle{11}

Sind $G^{\prime}$, $G^{\prime\prime}$ ungleich, so können die Werte der Koeffizienten $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ durch die Formeln 17, 18, 19 nicht unbestimmt sein. Sooft aber eine der Größen
\noindent\SourceLeaf{357}
$aa-G^{\prime}$, $bb-G^{\prime}$, $aa-G^{\prime\prime}$, $bb-G^{\prime\prime}$ verschwindet, scheint der Wert des Koeffizienten $\alpha^{\prime}$, $\beta^{\prime}$, $\alpha^{\prime\prime}$, $\gamma^{\prime\prime}$ durch die Formel 6, 7, 9 beziehungsweise 10 auf den ersten Blick unbestimmt zu bleiben; ein wenig Aufmerksamkeit wird jedoch zeigen, dass es sich anders verhält.

Nehmen wir zum Beispiel an, dass $aa-G^{\prime}=0$ gilt; dann wird nach Gleichung 18 $\gamma^{\prime}=0$ und ebenso nach Gleichung 7 $\beta^{\prime}=0$ (sofern nicht zugleich $aa=bb$ gilt), woraus notwendig $\alpha^{\prime}=\pm1$ folgen muss. Gilt aber zugleich $aa=bb$, so liefert die Formel, die in Art. 5 der sechsten vorangeht, $\alpha^{\prime}A+\beta^{\prime}B=0$; diese Gleichung ergibt zusammen mit $\alpha^{\prime}\alpha^{\prime}+\beta^{\prime}\beta^{\prime}=1$
\[
\begin{aligned}
&\alpha^{\prime}=\frac{B}{\surd{(AA+BB)}},\quad
\beta^{\prime}=\frac{-A}{\surd{(AA+BB)}}
\end{aligned}
\]
\par Diese Ausdrücke können offenbar nicht unbestimmt sein, es sei denn, es gilt zugleich $A=0$, $B=0$; dann werden wir aber auf den bereits im vorangehenden Artikel betrachteten Fall zurückkommen.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{30\baselineskip}
\AttractionArticle{12}

Nachdem wir gezeigt haben, wie sich die zwölf Größen $G$, $G^{\prime}$, $G^{\prime\prime}$, $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$, $\beta$. $\beta^{\prime}$, $\beta^{\prime\prime}$, $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ vollständig bestimmen lassen, gehen wir zur Entwicklung des Differentials $\mathrm dE$ über. Setzen wir
\[
\begin{aligned}
&t=\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[20]
\end{aligned}
\]
sodass gilt
\[
\begin{aligned}
&t\cos E=\alpha+\alpha^{\prime}\cos T+\alpha^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[21]
\end{aligned}
\]
\[
\begin{aligned}
&t\sin E=\beta+\beta^{\prime}\cos T+\beta^{\prime\prime}\sin T\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[22]
\end{aligned}
\]
\Needspace{27\baselineskip}
Hieraus leiten wir ab
\[
\begin{aligned}
&t\,\mathrm dE=\cos E\,\mathrm d.\,t\sin E-\sin E\,\mathrm d.\,t\cos E\\[8pt]
&=\cos E(\beta^{\prime\prime}\cos T-\beta^{\prime}\sin T)\mathrm dT
-\sin E(\alpha^{\prime\prime}\cos T-\alpha^{\prime}\sin T)\mathrm dT
\end{aligned}
\]
und daher
\[
\begin{aligned}
&tt\,\mathrm dE=(\alpha\beta^{\prime\prime}-\alpha^{\prime\prime}\beta)\cos T\,\mathrm dT
+(\alpha^{\prime}\beta-\beta^{\prime}\alpha)\sin T\,\mathrm dT
\\[6pt]
&\qquad{}+(\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime})\mathrm dT\\[8pt]
&=\varepsilon\gamma^{\prime}\cos T\,\mathrm dT
+\varepsilon\gamma^{\prime\prime}\sin T\,\mathrm dT
+\varepsilon\gamma\,\mathrm dT=\varepsilon t\,\mathrm dT
\end{aligned}
\]
oder
\[
\begin{aligned}
&t\,\mathrm dE{}=\varepsilon\,\mathrm dT\quad
\mathinner{\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;\ldotp}\quad[23]
\end{aligned}
\]
\Needspace{18\baselineskip}
\par Es ist zu beachten, dass die Größe $t$ ihrer Natur nach stets positiv ist, wenn der Koeffizient $\gamma$ positiv ist, oder stets negativ, wenn $\gamma$ negativ ist. Da nämlich
$(\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)^2+(\gamma^{\prime\prime}\cos T-\gamma^{\prime}\sin T)^2=\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}=\gamma\gamma-1$ gilt, wird stets
\noindent\SourceLeaf{358}
$\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T$, ohne Rücksicht auf das Vorzeichen, kleiner als $\gamma$ sein. Hieraus schließen wir, dass, sooft $\varepsilon\gamma$ eine positive Größe ist, die Variablen $E$ und $T$ stets zusammen zunehmen; ist aber $\varepsilon\gamma$ eine negative Größe, so muss die eine Variable stets abnehmen, während die andere zunimmt.

\Needspace{28\baselineskip}
\AttractionArticle{13}

Der Zusammenhang zwischen den Variablen $E$ und $T$ wird durch die folgenden Überlegungen noch deutlicher. Setzt man $\surd{(\gamma\gamma-1)}=\delta$, sodass $\delta\delta=\alpha\alpha+\beta\beta=\gamma^{\prime}\gamma^{\prime}+\gamma^{\prime\prime}\gamma^{\prime\prime}$ gilt, so leiten wir aus den Gleichungen 20, 21, 22 ab
\[
\begin{aligned}
&t(\delta+\alpha\cos E+\beta\sin E)\\[8pt]
&\quad=\gamma\delta+\alpha\alpha+\beta\beta
+(\gamma^{\prime}\delta+\alpha\alpha^{\prime}+\beta\beta^{\prime})\cos T
+(\gamma^{\prime\prime}\delta+\alpha\alpha^{\prime\prime}+\beta\beta^{\prime\prime})\sin T\\[8pt]
&\quad=(\gamma+\delta)(\delta+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)
\end{aligned}
\]
\Needspace{30\baselineskip}
\par Ebenso folgt aus den Gleichungen 21, 22
\[
\begin{aligned}
&t(\alpha\sin E-\beta\cos E)=\varepsilon(\gamma^{\prime}\sin T-\gamma^{\prime\prime}\cos T)
\end{aligned}
\]
Setzt man
\[
\begin{aligned}
&\frac{\alpha}{\delta}=\cos L,\quad
\frac{\beta}{\delta}=\sin L,\quad
\frac{\gamma^{\prime}}{\delta}=\cos M,\quad
\frac{\gamma^{\prime\prime}}{\delta}=\sin M
\end{aligned}
\]
so erhalten diese Gleichungen die folgende Form:
\[
\begin{aligned}
&t(1+\cos(E-L))=(\gamma+\delta)(1+\cos(T-M))
\end{aligned}
\]
\[
\begin{aligned}
&t\sin(E-L)=\varepsilon\sin(T-M)
\end{aligned}
\]
woraus sich durch Division wegen $(\gamma+\delta)(\gamma-\delta)=1$ ergibt
\[
\begin{aligned}
&\mathrm{tang}\,\frac12(E-L)=\varepsilon(\gamma-\delta)\mathrm{tang}\,\frac12(T-M)
\end{aligned}
\]
\[
\begin{aligned}
&\mathrm{tang}\,\frac12(T-M)=\varepsilon(\gamma+\delta)\mathrm{tang}\,\frac12(E-L)
\end{aligned}
\]
\Needspace{18\baselineskip}
\par Hieraus ergibt sich nicht nur dieselbe Folgerung, zu der wir am Ende des vorangehenden Artikels gelangt sind; außerdem ist auch ersichtlich, dass, wenn der Wert von $E$ um 360 Grad zunimmt, der Wert von $T$ um ebenso viel entweder zu- oder abnimmt, je nachdem, ob $\varepsilon\gamma$ eine positive oder eine negative Größe ist. Setzt man ferner $\delta=\mathrm{tang}\,N$, $\gamma=\sec N$, so wird offenbar gelten
\[
\begin{aligned}
&\gamma-\delta=\mathrm{tang}(45^{0}-\frac12N),\quad
\gamma+\delta=\mathrm{tang}(45^{0}+\frac12N)
\end{aligned}
\]
\SourceLeaf{359}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{42\baselineskip}
\AttractionArticle{14}

Durch Verbindung der Gleichungen 20, 21, 22 mit den Gleichungen des Art. 5 erhalten wir:
\[
\begin{aligned}
&at(A-a\cos E)=\alpha G-\alpha^{\prime}G^{\prime}\cos T-\alpha^{\prime\prime}G^{\prime\prime}\sin T\\[8pt]
&bt(B-b\sin E)=\beta G-\beta^{\prime}G^{\prime}\cos T-\beta^{\prime\prime}G^{\prime\prime}\sin T
\end{aligned}
\]
\par Setzt man daher zur Abkürzung
\[
\begin{aligned}
&(\alpha G-\alpha^{\prime}G^{\prime}\cos T-\alpha^{\prime\prime}G^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=aX\\[8pt]
&(\beta G-\beta^{\prime}G^{\prime}\cos T-\beta^{\prime\prime}G^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=bY\\[8pt]
&C(\gamma+\gamma^{\prime}\cos T+\gamma^{\prime\prime}\sin T)\\[8pt]
&\quad(\gamma-e\alpha+(\gamma^{\prime}-e\alpha^{\prime})\cos T+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\sin T)=Z
\end{aligned}
\]
so ergibt sich
\[
\begin{aligned}
&\mathrm d\xi=\frac{\varepsilon X\,\mathrm dT}{2\pi t^3\rho^3},\qquad
\mathrm d\eta=\frac{\varepsilon Y\,\mathrm dT}{2\pi t^3\rho^3},\qquad
\mathrm d\zeta=\frac{\varepsilon Z\,\mathrm dT}{2\pi t^3\rho^3}
\end{aligned}
\]
\Needspace{23\baselineskip}
\par Es gilt aber
\[
\begin{aligned}
&t\rho=\pm\surd{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)}
\end{aligned}
\]
wobei das obere oder untere Vorzeichen gilt, je nachdem, ob $t$ eine positive oder eine negative Größe ist (denn $\rho$ wird seiner Natur nach stets positiv genommen), das heißt, je nachdem, ob der Koeffizient $\gamma$ positiv oder negativ ist. Hieraus folgt
\[
\begin{aligned}
&\frac{\varepsilon\,\mathrm dT}{2\pi t^3\rho^3}
=\pm\frac{\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
wobei die Wahl des Vorzeichens vom Vorzeichen der Größe $\gamma\varepsilon$ abhängt.

\Needspace{27\baselineskip}
Um nun die Werte von $\xi,\eta,\zeta$ zu erhalten, müssen wir die Differentiale von dem Wert von $T$, dem $E=0$ entspricht, bis zu dem Wert integrieren, dem $E=360^{0}$ entspricht; oder auch, was offenbar auf dasselbe hinausläuft, von dem Wert von $T$, dem ein beliebiger Wert von $E$ entspricht, bis zu dem Wert, dem der Wert von $E$, vermehrt um $360^{0}$, entspricht. Wir dürfen daher von $T=0$ bis $T=360^{0}$ integrieren, sooft $\varepsilon\gamma$ eine positive Größe ist, oder von $T=360^{0}$ bis $T=0$, sooft $\varepsilon\gamma$ negativ ist. Somit gilt offenbar unabhängig vom Vorzeichen von $\varepsilon\gamma$:
\[
\begin{aligned}
&\xi=\int\frac{X\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\eta=\int\frac{Y\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\zeta=\int\frac{Z\,\mathrm dT}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
wobei die Integrationen von $T=0$ bis $T=360^{0}$ zu erstrecken sind.
\SourceLeaf{360}
\Needspace{43\baselineskip}
\AttractionArticle{15}

Man erkennt ohne Schwierigkeit, dass die Integrale
\[
\begin{aligned}
&\int\frac{\cos T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\sin T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\cos T\sin T\,\mathrm dT}{(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
von $T=180^{0}$ bis $T=360^{0}$ erstreckt Werte erhalten, die denen gleich sind, die sie bei Erstreckung von $T=0$ bis $T=180^{0}$ erhalten, jedoch mit entgegengesetzten Vorzeichen; daher werden diese Integrale, von $T=0$ bis $T=360^{0}$ erstreckt, offenbar $=0$. Hieraus schließen wir. dass
\[
\begin{aligned}
&\xi{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\alpha G-(\gamma^{\prime}-e\alpha^{\prime})\alpha^{\prime}G^{\prime}\cos T^2\\-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\alpha^{\prime\prime}G^{\prime\prime}\sin T^2)\,\mathrm dT\end{gathered}}{2\pi a(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\eta{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\beta G-(\gamma^{\prime}-e\alpha^{\prime})\beta^{\prime}G^{\prime}\cos T^2\\-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\beta^{\prime\prime}G^{\prime\prime}\sin T^2)\,\mathrm dT\end{gathered}}{2\pi b(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}\\[8pt]
&\zeta{}=\int\frac{\begin{gathered}((\gamma-e\alpha)\gamma+(\gamma^{\prime}-e\alpha^{\prime})\gamma^{\prime}\cos T^2\\+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\gamma^{\prime\prime}\sin T^2)C\,\mathrm dT\end{gathered}}{2\pi(G+G^{\prime}\cos T^2+G^{\prime\prime}\sin T^2)^{\frac32}}
\end{aligned}
\]
\Needspace{38\baselineskip}
wobei die Integrale von $T=0$ bis $T=360^{0}$ zu erstrecken sind. Bezeichnen wir daher die Werte der über dasselbe Intervall erstreckten Integrale
\[
\begin{aligned}
&\int\frac{\cos T^2\,\mathrm dT}{2\pi((G+G^{\prime})\cos T^2+(G+G^{\prime\prime})\sin T^2)^{\frac32}}\\[8pt]
&\int\frac{\sin T^2\,\mathrm dT}{2\pi((G+G^{\prime})\cos T^2+(G+G^{\prime\prime})\sin T^2)^{\frac32}}
\end{aligned}
\]
mit $P,Q$, so ergibt sich
\[
\begin{aligned}
&a\xi=((\gamma-e\alpha)\alpha G-(\gamma^{\prime}-e\alpha^{\prime})\alpha^{\prime}G^{\prime})P\\[6pt]
&\qquad{}+((\gamma-e\alpha)\alpha G-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\alpha^{\prime\prime}G^{\prime\prime})Q\\[8pt]
&b\eta=((\gamma-e\alpha)\beta G-(\gamma^{\prime}-e\alpha^{\prime})\beta^{\prime}G^{\prime})P\\[6pt]
&\qquad{}+((\gamma-e\alpha)\beta G-(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\beta^{\prime\prime}G^{\prime\prime})Q\\[8pt]
&\zeta=((\gamma-e\alpha)\gamma+(\gamma^{\prime}-e\alpha^{\prime})\gamma^{\prime})CP\\[6pt]
&\qquad{}+((\gamma-e\alpha)\gamma+(\gamma^{\prime\prime}-e\alpha^{\prime\prime})\gamma^{\prime\prime})CQ
\end{aligned}
\]
womit unser Problem vollständig gelöst ist.
\SourceLeaf{361}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{44\baselineskip}
\AttractionArticle{16}

Was die Größen $P,Q$ betrifft, so wird offenbar jede von ihnen
\[
\begin{aligned}
&=\frac{1}{2(G+G^{\prime})^{\frac32}}
\end{aligned}
\]
sooft $G^{\prime}=G^{\prime\prime}$ gilt; in allen übrigen Fällen sind sie dagegen den transzendenten Größen zuzurechnen. Wie sich diese durch Reihen ausdrücken lassen, ist hinreichend bekannt. Wir hoffen jedoch, dass es den Lesern willkommen sein wird, wenn wir bei dieser Gelegenheit die Bestimmung dieser und anderer transzendenter Größen durch einen besonderen, höchst bequemen Algorithmus erläutern, den wir schon seit vielen Jahren häufig benutzt haben und den wir an anderer Stelle ausführlicher behandeln wollen.

\Needspace{36\baselineskip}
Es seien $m,n$ zwei positive Größen, und wir setzen
\[
\begin{aligned}
&m^{\prime}=\frac12(m+n),\qquad n^{\prime}=\surd{mn}
\end{aligned}
\]
sodass $m^{\prime},n^{\prime}$ das arithmetische beziehungsweise geometrische Mittel zwischen $m$ und $n$ sind. Wir werden voraussetzen, dass das geometrische Mittel stets positiv genommen wird. Ebenso sei
\[
\begin{aligned}
&m^{\prime\prime}=\frac12(m^{\prime}+n^{\prime}),\qquad n^{\prime\prime}=\surd{m^{\prime}n^{\prime}}\\[8pt]
&m^{\prime\prime\prime}=\frac12(m^{\prime\prime}+n^{\prime\prime}),\qquad n^{\prime\prime\prime}=\surd{m^{\prime\prime}n^{\prime\prime}}
\end{aligned}
\]
und so fort. Auf diese Weise werden die Folgen $m,m^{\prime},m^{\prime\prime},m^{\prime\prime\prime}$ usw. und $n,n^{\prime},n^{\prime\prime},n^{\prime\prime\prime}$ usw. sehr rasch gegen einen \emph{gemeinsamen Grenzwert} konvergieren, den wir mit $\mu$ bezeichnen und einfach das \emph{arithmetisch-geometrische Mittel} zwischen $m$ und $n$ nennen werden. Wir werden nun beweisen, dass $\frac1\mu$ der Wert des Integrals
\[
\begin{aligned}
&\int\frac{\mathrm dT}{2\pi\surd{(mm\cos T^2+nn\sin T^2)}}
\end{aligned}
\]
ist, erstreckt von $T=0$ bis $T=360^{0}$.

\Needspace{40\baselineskip}
\emph{Beweis.} Wir nehmen an, dass die Variable $T$ durch eine andere $T^{\prime}$ so ausgedrückt werde, dass
\[
\begin{aligned}
&\sin T=\frac{2m\sin T^{\prime}}{(m+n)\cos T^{\prime 2}+2m\sin T^{\prime 2}}
\end{aligned}
\]
und man wird leicht erkennen, dass, während $T^{\prime}$ vom Wert $0$ bis zu $90^{0},180^{0},270^{0},360^{0}$ zunimmt, auch $T$, wenn auch in ungleichen Intervallen, von $0$ bis zu $90^{0},180^{0},270^{0},360^{0}$ wächst. Nach gehöriger Entwicklung findet man
\[
\begin{aligned}
&\frac{\mathrm dT}{\surd{(mm\cos T^2+nn\sin T^2)}}
=\frac{\mathrm dT^{\prime}}{\surd{(m^{\prime}m^{\prime}\cos T^{\prime 2}+n^{\prime}n^{\prime}\sin T^{\prime 2})}}
\end{aligned}
\]
\SourceLeaf{362}
\Needspace{34\baselineskip}
und somit sind die Werte der Integrale
\[
\begin{gathered}\int\frac{\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)},\\[7pt]
\int\frac{\mathrm{d}T^{\prime}}{2\pi\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}\end{gathered}
\]
einander gleich, wenn jede der beiden Variablen vom Wert $0$ bis zum Wert $360^{0}$ erstreckt wird. Da man auf dieselbe Weise weiter fortfahren darf, ist klar, dass diesen Werten auch der Wert des Integrals
\[
\int\frac{\mathrm{d}\Theta}{2\pi\surd(\mu\mu\cos\Theta^2+\mu\mu\sin\Theta^2)}
\]
von $\Theta=0$ bis $\Theta=360^{0}$ gleich ist; dieser wird offenbar $=\frac{1}{\mu}$. Q.~E.~D.

\Needspace{44\baselineskip}
\AttractionArticle{17}
Aus der Gleichung, welche die Beziehung zwischen $T$ und $T^{\prime}$ angibt,
\[
(m-n)\sin T.\sin T^{\prime2}=2m\sin T^{\prime}-(m+n)\sin T
\]
folgt leicht
\[
\begin{aligned}
\surd(mm\cos T^2+nn\sin T^2)&=m-(m-n)\sin T.\sin T^{\prime}\\[6pt]
\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})&=m\mathop{\mathrm{cotang}}T.\mathop{\mathrm{tang}}T^{\prime}
\end{aligned}
\]
und hieraus mit Hilfe derselben Gleichung
\[
\begin{aligned}
&\sin T.\sin T^{\prime}.\surd(mm\cos T^2+nn\sin T^2)+m^{\prime}(\cos T^2-\sin T^2)\\[6pt]
&=\cos T.\cos T^{\prime}.\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})-\tfrac12(m-n)\sin T^{\prime2}
\end{aligned}
\]
\par Multipliziert man diese Gleichung mit
\[
\frac{\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}
=\frac{\mathrm{d}T^{\prime}}{\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}
\]
so ergibt sich
\[
\begin{aligned}&\frac{m^{\prime}(\cos T^2-\sin T^2)\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&=-\frac{\tfrac12(m-n)\sin T^{\prime2}\mathrm{d}T^{\prime}}{\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}+\mathrm{d}.\sin T^{\prime}\cos T\end{aligned}
\]
\Needspace{30\baselineskip}
\par Multiplizieren wir diese Gleichung mit $\frac{m-n}{\pi}$, setzen wir
$m^{\prime}(m-n)=\tfrac12(mm-nn)$,
$(m-n)^2=4(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})$,
$\sin T^{\prime2}=\tfrac12-\tfrac12(\cos T^{\prime2}-\sin T^{\prime2})$ ein und integrieren von den Werten $T$ und $T^{\prime}=0$ bis $360^{0}$, so haben wir:
\[
\begin{aligned}
&(mm-nn)\int\frac{(\cos T^2-\sin T^2).\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}\\[6pt]
&=-\frac{2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})}{\mu}\\[7pt]&\quad+2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})\int\frac{(\cos T^{\prime2}-\sin T^{\prime2})\mathrm{d}T^{\prime}}{2\pi\surd(m^{\prime}m^{\prime}\cos T^{\prime2}+n^{\prime}n^{\prime}\sin T^{\prime2})}
\end{aligned}
\]
\SourceLeaf{363}
Da sich das bestimmte Integral auf der rechten Seite auf dieselbe Weise umformen lässt, wird das Integral
\[
\int\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}
\]
offenbar durch die sehr rasch konvergierende unendliche Reihe
\[
-\frac{\begin{gathered}2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})+4(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})\\+8(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})+\mathrm{usw.}\end{gathered}}{(mm-nn)\mu}
=-\frac{\nu}{\mu}
\]
ausgedrückt werden.
\Needspace{31\baselineskip}
\par Die numerische Rechnung wird am bequemsten durch Logarithmen ausgeführt, wenn wir
\[
\begin{gathered}\tfrac14\surd(mm-nn)=\lambda,\quad\tfrac14\surd(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})=\lambda^{\prime},\\[6pt]\tfrac14\surd(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})=\lambda^{\prime\prime}\ \mathrm{usw.}\end{gathered}
\]
setzen; daraus wird sich ergeben:
\[
\lambda^{\prime}=\frac{\lambda\lambda}{m^{\prime}},\quad
\lambda^{\prime\prime}=\frac{\lambda^{\prime}\lambda^{\prime}}{m^{\prime\prime}},\quad
\lambda^{\prime\prime\prime}=\frac{\lambda^{\prime\prime}\lambda^{\prime\prime}}{m^{\prime\prime\prime}}\ \mathrm{usw.}\quad\text{und}
\]
\[
\nu=\frac{2\lambda^{\prime}\lambda^{\prime}+4\lambda^{\prime\prime}\lambda^{\prime\prime}+8\lambda^{\prime\prime\prime}\lambda^{\prime\prime\prime}+\mathrm{usw.}}{\lambda\lambda}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small BESTIMMUNG DER ANZIEHUNG}
\Needspace{40\baselineskip}
\AttractionArticle{18}
Durch die hier erläuterte Methode lassen sich sogar \textit{unbestimmte} Integrale (die beim Wert der Variablen $=0$ beginnen) mit größter Eleganz angeben. Nimmt man nämlich an, dass $T^{\prime\prime}$ durch $m^{\prime},\ n^{\prime},\ T^{\prime}$ ebenso bestimmt werde wie $T^{\prime}$ durch $m.\ n,\ T$, und ebenso wiederum $T^{\prime\prime\prime}$ durch $m^{\prime\prime},\ n^{\prime\prime},\ T^{\prime\prime}$, und so fort, so werden auch für jeden bestimmten Wert von $T$ die Werte der Glieder der Folge $T,\ T^{\prime},\ T^{\prime\prime},\ T^{\prime\prime\prime}$ usw. sehr rasch gegen einen Grenzwert $\Theta$ konvergieren, und es wird gelten:
\[
\int\frac{\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}=\frac{\Theta}{\mu}
\]
\[
\begin{aligned}&\int\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&=-\frac{\nu\Theta}{\mu}\\[7pt]&\quad+\frac{\begin{gathered}\lambda^{\prime}\cos T\sin T^{\prime}+2\lambda^{\prime\prime}\cos T^{\prime}\sin T^{\prime\prime}\\+4\lambda^{\prime\prime\prime}\cos T^{\prime}\sin T^{\prime\prime\prime}+\mathrm{usw.}\end{gathered}}{\lambda\lambda}\end{aligned}
\]
\par Doch möge es genügen, dies hier nebenbei angedeutet zu haben, da es für unseren Zweck nicht erforderlich ist.

\Needspace{40\baselineskip}
\AttractionArticle{19}
Setzen wir nun $m=\surd(G+G^{\prime})$, $n=\surd(G+G^{\prime\prime})$, so werden sich die Werte der Größen $P,\ Q$ leicht auf die transzendenten Größen $\mu,\ \nu$ zurückführen lassen. Da nämlich $P,\ Q$ die Werte der Integrale
\SourceLeaf{364}
\[
\begin{gathered}\int\frac{\cos T^2\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}},\\[7pt]\int\frac{\sin T^2\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\end{gathered}
\]
bei Erstreckung von $T=0$ bis $T=360^{0}$ sind, ist zunächst unmittelbar ersichtlich, dass
\[
mmP+nnQ=\frac{1}{\mu}\quad .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\quad[24]
\]
\Needspace{36\baselineskip}
\par Ferner gilt
\[
\begin{aligned}
&\frac{(\cos T^2-\sin T^2)\mathrm{d}T}{2\pi\surd(mm\cos T^2+nn\sin T^2)}\\[7pt]&\quad+\frac{(mm\cos T^2-nn\sin T^2)\mathrm{d}T}{2\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\\[6pt]
&\qquad=\frac{(mm\cos T^4-nn\sin T^4)\mathrm{d}T}{\pi(mm\cos T^2+nn\sin T^2)^{\frac32}}\\[6pt]
&\qquad=\mathrm{d}.\frac{\cos T\sin T}{\pi\surd(mm\cos T^2+nn\sin T^2)}
\end{aligned}
\]
\par Integriert man diese Gleichung von $T=0$ bis $T=360^{0}$, so ergibt sich
\[
-\frac{\nu}{\mu}+mmP-nnQ=0\quad .\, .\, .\, .\, .\, .\, .\, .\, .\quad[25]
\]
\par Aus der Verbindung der Gleichungen 24, 25 schließen wir schließlich:
\[
P=\frac{1+\nu}{2mm\mu},\qquad Q=\frac{1-\nu}{2nn\mu}
\]
\begin{center}\rule{0.22\textwidth}{0.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small ANZEIGE. BESTIMMUNG DER ANZIEHUNG}
\pdfbookmark[0]{ANZEIGE. BESTIMMUNG DER ANZIEHUNG}{de-work-native366}\hypertarget{de-work-native366}{}\zlabel{de-work-native366}
\SourceLeaf{366}
\selectlanguage{german}
\begin{center}
\textbf{ANZEIGE.}
\end{center}
\begin{center}
\rule{0.62\linewidth}{0.4pt}\\[6pt]
Göttingische gelehrte Anzeigen.\quad 1818 Februar 9.\\[6pt]
\rule{0.62\linewidth}{0.4pt}
\end{center}

Am $17^{\mathrm{ten}}$ Januar übergab Herr Hofrat \textsc{Gauss} der Königlichen Gesellschaft eine Vorlesung:

\begin{center}
\textit{Determinatio attractionis, quam in punctum quodlibet positionis datae exerceret
planeta, cuius massa per totam eius orbitam, ratione temporis, quo singulae partes
describuntur, uniformiter esset dispertita.}
\end{center}

\Needspace{27\baselineskip}
Nach einem Lehrsatz, den vielleicht bisher noch niemand ausdrücklich ausgesprochen hat, der sich aber aus den Grundlagen der physikalischen Astronomie leicht beweisen lässt, sind die säkularen Veränderungen einer Planetenbahn durch die Störung eines anderen Planeten dieselben, ob der störende Planet seine elliptische Bahn nach Keplers Gesetzen tatsächlich durchläuft oder ob man annimmt, seine Masse sei auf den Umfang der Ellipse so verteilt, dass auf Stücke der Ellipse, die sonst in gleich großen Zeiten durchlaufen werden. gleich große Anteile der gesamten Masse entfallen: vorausgesetzt, dass die Umlaufzeiten des gestörten und des störenden Planeten nicht in einem rationalen Verhältnis zueinander stehen. Die Aufgabe, die den Gegenstand dieser Abhandlung bildet, nämlich die nicht angenäherte, sondern genaue, nicht von mäßiger Exzentrizität der Ellipse abhängige. sondern allgemeine Bestimmung der Anziehung, die ein elliptischer Ring von unendlich kleiner und nach obigem
\SourceLeaf{367}
Gesetz unveränderlicher Dicke auf jeden Punkt im Raum ausübt, ist daher für die physikalische Astronomie von hohem Interesse. Sie ist aber auch in rein mathematischer Hinsicht nicht weniger bemerkenswert, wegen der verschiedenen Kunstgriffe, die ihre vollständige Lösung erfordert.

\Needspace{40\baselineskip}
Von der Lösung selbst lässt sich hier nicht gut ein Auszug geben. Der Verfasser hat eine rein analytische Behandlung gewählt; Kenner, die ihr aufmerksam folgen, werden leicht die geometrischen Entsprechungen der einzelnen in der Untersuchung vorkommenden Größen erkennen und sehen, wie sie sich in eine geometrische Form umgießen lässt. Hier möge es genügen, nur das Endergebnis anzuführen. Drei unbekannte Größen $G,\ G^{\prime},\ G^{\prime\prime}$ werden durch die Wurzeln einer kubischen Gleichung bestimmt, aus deren Beschaffenheit sich beweisen lässt, dass sie stets drei reelle Wurzeln hat. Die nach einer beliebigen Richtung zerlegte Anziehung des elliptischen Ringes wird dann durch einen Ausdruck der Form $pP+qQ$ dargestellt, wobei $p$ und $q$ algebraisch von $G,\ G^{\prime},\ G^{\prime\prime}$ abhängen, während $P$ und $Q$ die bestimmten Werte der Integrale
\[
\int\frac{\cos T^{2}\,.\,\mathrm{d}T}
{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}
\]
\[
\int\frac{\sin T^{2}\,.\,\mathrm{d}T}
{2\pi(mm\cos T^{2}+nn\sin T^{2})^{\frac{3}{2}}}
\]
bedeuten, wenn die Integrationen von $T=0$ bis $T=360^{0}=2\pi$ erstreckt werden, und wobei
\[
m=\surd(G+G^{\prime}),\quad n=\surd(G+G^{\prime\prime})
\]
\Needspace{45\baselineskip}
\par Da diese Integrale (ausgenommen $m=n$) transzendenter Natur sind. und bekanntermaßen mit anderen viel behandelten transzendenten Größen der Störungsrechnung zusammenhängen, konnte die Lösung, nachdem sie bis zu diesem Punkt geführt war, als vollendet angesehen werden. Der Verfasser hat jedoch diese erste sich ihm bietende Gelegenheit benutzt, um die ersten Grundzüge eines \textit{neuen Algorithmus} anzugeben, den er schon seit vielen Jahren zur Bestimmung dieser transzendenten Größen benutzt hat und über den er künftig eine ausführliche, zu vielen bemerkenswerten Ergebnissen führende Untersuchung veröffentlichen wird. Hier können nur die Hauptsätze unter Weglassung der Beweise angeführt werden. Leitet man aus zwei gegebe\SourceLeaf{368}%
nen positiven Größen $m$ und $n$ weitere Größen $m^{\prime},\ m^{\prime\prime},\ m^{\prime\prime\prime}$ usw., $n^{\prime},\ n^{\prime\prime},\ n^{\prime\prime\prime}$ usw. nach folgenden Regeln ab:
\[
\begin{array}{ll}
m^{\prime}=\frac{1}{2}(m+n),&n^{\prime}=\surd mn\\[0.4em]
m^{\prime\prime}=\frac{1}{2}(m^{\prime}+n^{\prime}),&n^{\prime\prime}=\surd m^{\prime}n^{\prime}\\[0.4em]
m^{\prime\prime\prime}=\frac{1}{2}(m^{\prime\prime}+n^{\prime\prime}),&n^{\prime\prime\prime}=\surd m^{\prime\prime}n^{\prime\prime}\ \mbox{usw.}
\end{array}
\]
\Needspace{27\baselineskip}
das heißt, sind $m^{\prime},\ n^{\prime}$ das arithmetische beziehungsweise geometrische Mittel zwischen $m$ und $n$ und ebenso $m^{\prime\prime},\ n^{\prime\prime}$ das arithmetische und geometrische Mittel zwischen $m^{\prime}$ und $n^{\prime}$ und so fort, so nähern sich die Glieder sowohl der Folge $m,\ m^{\prime},\ m^{\prime\prime},\ m^{\prime\prime\prime}$ usw. als auch der Folge $n,\ n^{\prime},\ n^{\prime\prime},\ n^{\prime\prime\prime}$ usw. äußerst schnell einem gemeinsamen Grenzwert $=\mu$, den der Verfasser das arithmetisch-geometrische Mittel von $m$ und $n$ nennt. Offenbar ist $\mu$ zugleich das arithmetisch-geometrische Mittel von $m^{\prime}$ und $n^{\prime}$ oder überhaupt von je zwei zusammengehörigen Gliedern der beiden Folgen. Der Verfasser beweist nun, dass $\frac{1}{\mu}$ der Wert des Integrals
\[
\int\frac{\mathrm{d}T}{2\pi\surd(mm\cos T^{2}+nn\sin T^{2})}
\]
ist, wenn die Integration von $T=0$ bis $T=360^{0}$ erstreckt wird. Man wird leicht sehen, dass sich dies auch folgendermaßen hätte aussprechen lassen: Ergibt die Entwicklung der Funktion
\[
\frac{1}{\surd(\alpha+\beta\cos\psi)}
\]
die Reihe
\[
A+B\cos\psi+C\cos2\psi+D\cos3\psi+\mathrm{usw.}
\]
so ist $\frac{1}{A}$ stets das arithmetisch-geometrische Mittel der beiden Größen $\surd(\alpha+\nobreak{}\beta)$ und $\surd(\alpha-\nobreak{}\beta)$.

\Needspace{38\baselineskip}
Ein zweiter, ebenso wichtiger Satz besagt, dass, wenn man die Summe der unendlichen, stets sehr schnell konvergierenden Reihe
\[
2(m^{\prime}m^{\prime}-n^{\prime}n^{\prime})+4(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})+8(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})+\mbox{usw.}
\]
bei der die Zahlenkoeffizienten eine geometrische Folge bilden, $=(mm-nn)\nu$ setzt, der Wert des Integrals
\[
\int\frac{\cos2T\,.\,\mathrm{d}T}
{2\pi\surd(mm\cos T^{2}+nn\sin T^{2})}
\]
\SourceLeaf{369}
von $T=0$ bis $T=360^{0}$ erstreckt $=-\frac{\nu}{\mu}$ wird. Offenbar ist hierdurch auch der zweite Koeffizient der obigen Reihe bekannt, nämlich $B=-\frac{\nu}{2\mu}$, wenn man $m=\surd(\alpha+\varbeta)$, $n=\surd(\alpha-\varbeta)$ gesetzt hat. Alle folgenden Koeffizienten $C$, $D$ usw. werden jedoch bekanntlich durch die beiden ersten $A$ und $B$ algebraisch und einfach bestimmt. Für die numerische Berechnung der Größen $m^{\prime}m^{\prime}-n^{\prime}n^{\prime}$, $m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime}$ usw. wird in der Abhandlung selbst noch ein besonderes, sehr bequemes Verfahren angegeben.
\par
Die Anwendung auf die transzendenten Größen der vorliegenden Untersuchung ergibt schließlich noch die einfachen Ausdrücke
\[
P=\frac{1+\nu}{2mm\mu},\qquad Q=\frac{1-\nu}{2nn\mu}
\]
\Needspace{32\baselineskip}
\par Aufmerksamen Lesern wird nicht entgehen, wie viele interessante Aufgaben, die mit den hier betrachteten transzendenten Größen zusammenhängen, durch den erläuterten Algorithmus mit größter Leichtigkeit gelöst werden. Als Beispiel führen wir hier die Rektifikation der Ellipse an. Setzt man ihre halbe große Achse $=m$, ihre halbe kleine Achse $=n$, so wird der Umfang
\[
\begin{aligned}&=\frac{2\pi}{\mu}\bigl\{m^{\prime}m^{\prime}-2(m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime})\bigr.\\[5pt]&\qquad\bigl.-4(m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime})-8(m^{\prime\prime\prime\prime}m^{\prime\prime\prime\prime}-n^{\prime\prime\prime\prime}n^{\prime\prime\prime\prime})-\mathrm{usw.}\bigr\}\end{aligned}
\]
Ein anderes Beispiel ist die Dauer der Pendelschwingungen bei endlichen Bögen; sie verhält sich zur Dauer der unendlich kleinen Schwingungen wie die Einheit zum arithmetisch-geometrischen Mittel zwischen $1$ und dem Kosinus eines Viertels des gesamten Schwingungsbogens.
\Needspace{14\baselineskip}
\par
Schließlich muss noch bemerkt werden, dass der Verfasser glaubte, diese Ergebnisse in ihrer ursprünglichen Form darstellen zu müssen, so wie er sie schon vor vielen Jahren unabhängig von ähnlichen Untersuchungen \textsc{Lagranges} und \textsc{Legendres} gefunden hatte, obwohl sie zum Teil leicht aus den Entdeckungen dieser Geometer hätten abgeleitet werden können: teils weil jene Form ihm wesentliche Vorzüge zu haben schien, teils weil sie gerade so den Anfang einer viel ausgedehnteren Theorie bilden, in der seine Arbeit eine ganz andere Richtung genommen hat als die der genannten Geometer.
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL}
\pdfbookmark[0]{ARITHMETISCH-GEOMETRISCHES MITTEL}{de-work-native370}\hypertarget{de-work-native370}{}\zlabel{de-work-native370}
\SourceLeaf{370}
\selectlanguage{ngerman}
\begin{center}
\textbf{NACHLASS.}\par
\textbf{[ARITHMETISCH-GEOMETRISCHES MITTEL.]}\par
\textbf{TEIL I.}\par
\textbf{ÜBER DEN URSPRUNG UND DIE}\\\textbf{ALLGEMEINEN EIGENSCHAFTEN}\par
\textbf{ARITHMETISCH-GEOMETRISCHER MITTEL.}\par
\rule{0.09\linewidth}{0.4pt}\par
\end{center}
\AGMArticle{1}
\Needspace{22\baselineskip}
Es seien $\left\{\begin{array}{l}a,\allowbreak \ a^{\prime},\allowbreak \ a^{\prime\prime},\allowbreak \ a^{\prime\prime\prime}\ .\,\allowbreak .\,\allowbreak .\,\allowbreak .\\ b,\allowbreak \ b^{\prime},\allowbreak \ b^{\prime\prime},\allowbreak \ b^{\prime\prime\prime}\ .\,\allowbreak .\,\allowbreak .\,\allowbreak .\end{array}\right\}$ zwei Folgen von Größen, die nach der Regel gebildet werden, dass
ihre entsprechenden Glieder \textit{Mittel} zwischen den vorhergehenden Gliedern sind,
und zwar die Glieder der oberen Folge arithmetische, die der unteren geometrische Mittel; also
\[
\begin{aligned}&a^{\prime}=\tfrac12(a+b),\quad b^{\prime}=\surd ab,\\[6pt]&a^{\prime\prime}=\tfrac12(a^{\prime}+b^{\prime}),\quad b^{\prime\prime}=\surd a^{\prime}b^{\prime},\\[6pt]&a^{\prime\prime\prime}=\tfrac12(a^{\prime\prime}+b^{\prime\prime}),\quad b^{\prime\prime\prime}=\surd a^{\prime\prime}b^{\prime\prime}\ \mathrm{usw.}\end{aligned}
\]
Wir nehmen dabei an, dass $a$, $b$ reell und positiv sind und für die Quadratwurzeln
überall die positiven Werte genommen werden. So können die Folgen beliebig weit fortgesetzt
werden; alle ihre Glieder sind vollständig bestimmt und haben positive reelle Werte. Zunächst ergeben sich unmittelbar die folgenden Beobachtungen:
\par
I. Ist $a=b$, so sind alle Glieder beider Folgen $=a=b$.
\par
II. Sind dagegen $a$, $b$ ungleich, so ist $(a^{\prime}-b^{\prime})(a^{\prime}+b^{\prime})=\tfrac14(a-b)^2$; daraus
folgt $b^{\prime}<a^{\prime}$, und ebenso ist $b^{\prime\prime}<a^{\prime\prime}$, $b^{\prime\prime\prime}<a^{\prime\prime\prime}$ usw., das heißt, jedes Glied der unteren Folge ist kleiner als das entsprechende Glied der oberen. Daher
nehmen wir in diesem Fall auch $b<a$ an.
\par
\Needspace{13\baselineskip}
III. Unter derselben Voraussetzung gilt $a^{\prime}<a$, $b^{\prime}>b$; $a^{\prime\prime}<a^{\prime}$, $b^{\prime\prime}>b^{\prime}$ usw.; die obere
Folge nimmt also beständig ab, die untere beständig zu. Daraus ist ersichtlich,
dass beide einen Grenzwert haben; diese Grenzwerte lassen sich zweckmäßig mit $a^{\infty}$, $b^{\infty}$ bezeichnen.
\par
\Needspace{19\baselineskip}
IV. Schließlich folgt aus $\frac{a^{\prime}-b^{\prime}}{a-b}=\frac{(a-b)}{4(a^{\prime}+b^{\prime})}=\frac{a-b}{2(a+b)+4b^{\prime}}$ die Ungleichung $a^{\prime}-\nobreak{}b^{\prime}<\nobreak{}\tfrac12(a-\nobreak{}b)$;
ebenso ist $a^{\prime\prime}-b^{\prime\prime}<\tfrac12(a^{\prime}-b^{\prime})$ usw. Daraus folgt, dass $a-b$, $a^{\prime}-b^{\prime}$,
\SourceLeaf{371}
$a^{\prime\prime}-b^{\prime\prime}$, $a^{\prime\prime\prime}-b^{\prime\prime\prime}$ usw. eine beständig abnehmende Folge bilden, deren
Grenzwert $=0$ ist. Somit gilt $a^{\infty}=b^{\infty}$, das heißt, die obere und die untere Folge haben denselben
Grenzwert, wobei die erste stets größer, die zweite stets kleiner bleibt als dieser.
\par
Diesen Grenzwert nennen wir das \textit{arithmetisch-geometrische Mittel zwischen $a$ und $b$}
und bezeichnen ihn mit $\mathrm{M}(a,b)$.
\Needspace{35\baselineskip}
\AGMArticle{2}
Die Wurzeln der Gleichung $xx-2ax+bb=0$ sind reell und positiv, sofern
$a\geqq b$ gilt; ihr arithmetisches Mittel ist $a$, ihr geometrisches $b$. Bezeichnet
man also eine Wurzel, und zwar die größere, wenn sie ungleich sind, mit ${}^{\prime}\!a$, die andere mit ${}^{\prime}\!b$, so lässt sich ${}^{\prime}\!a$ als das Glied der oberen Folge vor $a$ auffassen, und ebenso ${}^{\prime}\!b$ als das Glied der unteren Folge vor $b$. Bezeichnet man in gleicher Weise die Wurzeln wie folgt,
\begingroup\fontsize{9}{11}\selectfont
\begingroup\setlength{\arraycolsep}{2pt}
\[
\begin{array}{@{}lllll@{}}
\mathrm{Gleichung}&xx-2\,{}^{\prime}\!ax+{}^{\prime}\!b\,{}^{\prime}\!b=0&\mbox{größere Wurzel mit}&{}^{\prime\prime}\!a&\mathrm{kleinere\ mit}\ {}^{\prime\prime}\!b\\[6pt]
&xx-2\,{}^{\prime\prime}\!ax+{}^{\prime\prime}\!b\,{}^{\prime\prime}\!b=0&&{}^{\prime\prime\prime}\!a&\hfill{}^{\prime\prime\prime}\!b\\[6pt]
&xx-2\,{}^{\prime\prime\prime}\!ax+{}^{\prime\prime\prime}\!b\,{}^{\prime\prime\prime}\!b=0&&{}^{\prime\prime\prime\prime}\!a&\hfill{}^{\prime\prime\prime\prime}\!b
\end{array}
\]\endgroup
\endgroup
so lassen sich ${}^{\prime}\!a$, ${}^{\prime\prime}\!a$, ${}^{\prime\prime\prime}\!a$ usw. als Fortsetzung der oberen Folge nach links auffassen und ${}^{\prime}\!b$, ${}^{\prime\prime}\!b$, ${}^{\prime\prime\prime}\!b$ usw. als Fortsetzung der unteren. Damit
liegen nun zwei Folgen vor, die sich in beiden Richtungen ins Unendliche fortsetzen lassen:
\[
\begin{array}{@{}ll@{}}
.\,.\,.\,.\ {}^{\prime\prime\prime\prime}\!a,\;{}^{\prime\prime\prime}\!a,\;{}^{\prime\prime}\!a,\;{}^{\prime}\!a,\; a,\; a^{\prime},\; a^{\prime\prime},\; a^{\prime\prime\prime},\; a^{\prime\prime\prime\prime}\ .\,.\,.\,.\,.&\mathrm{(I)}\\[6pt]
.\,.\,.\,.\ {}^{\prime\prime\prime\prime}\!b,\;{}^{\prime\prime\prime}\!b,\;{}^{\prime\prime}\!b,\;{}^{\prime}\!b,\; b,\; b^{\prime},\; b^{\prime\prime},\; b^{\prime\prime\prime},\; b^{\prime\prime\prime\prime}\ .\,.\,.\,.\,.&\mathrm{(II)}
\end{array}
\]
\Needspace{32\baselineskip}
\par Jedes Glied der Folge (I) ist also größer als das entsprechende Glied der Folge (II); die erste nimmt von links nach rechts beständig ab und von rechts nach links
zu; die zweite nimmt von links nach rechts beständig zu und in der entgegengesetzten Richtung ab.
Nach rechts haben beide Folgen denselben Grenzwert; nach links dagegen wächst (I)
über jede Schranke hinaus, während (II) den Grenzwert $0$ hat, sofern nicht alle Glieder beider Folgen gleich sind. Denn ${}^{\prime}\!a=a+\surd(aa-bb)$; ${}^{\prime}\!b=a-\surd(aa-bb)$;
daraus folgt ${}^{\prime}\!a\,{}^{\prime}\!a-{}^{\prime}\!b\,{}^{\prime}\!b=4a\surd(aa-bb)>4(aa-bb)$, und ebenso ${}^{\prime\prime}\!a\,\allowbreak {}^{\prime\prime}\!a-{}^{\prime\prime}\!b\,\allowbreak {}^{\prime\prime}\!b>4({}^{\prime}\!a\,\allowbreak {}^{\prime}\!a-{}^{\prime}\!b\,\allowbreak {}^{\prime}\!b)$
usw. Somit ist ersichtlich, dass die Folge $aa-bb$, ${}^{\prime}\!a\,{}^{\prime}\!a-{}^{\prime}\!b\,{}^{\prime}\!b$, ${}^{\prime\prime}\!a\,{}^{\prime\prime}\!a-{}^{\prime\prime}\!b\,{}^{\prime\prime}\!b$ usw. und folglich auch die Folge
$a$, ${}^{\prime}\!a$, ${}^{\prime\prime}\!a$ usw. jede Schranke überschreiten kann; ferner gilt $\frac{{}^{\prime}\!b}{b}=\frac{b}{{}^{\prime}\!a}<\frac{b}{a}$ und ebenso $\frac{{}^{\prime\prime}\!b}{{}^{\prime}\!b}<\frac{{}^{\prime}\!b}{{}^{\prime}\!a}$ usw.,
das heißt, $\frac{{}^{n+1}\!b}{{}^{n}\!b}$ lässt sich durch Vergrößerung von $n$ unter jede Schranke bringen; daher ist der Grenzwert
der Folge $b$, ${}^{\prime}\!b$, ${}^{\prime\prime}\!b$ usw.\nobreak{} $=0$.
\Needspace{9\baselineskip}
\SourceLeaf{372}
\par 
Aus der Definition des arithmetisch-geometrischen Mittels ist der folgende Satz so ersichtlich,
dass es nun keiner weiteren Erläuterung bedarf:

\textsc{Satz.}\quad \textit{Das Mittel zwischen beliebigen entsprechenden Gliedern der Folgen I, II ist dasselbe wie zwischen $a$ und $b$.}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL}
\Needspace{32\baselineskip}
\AGMArticle{3}

Um deutlicher zu zeigen, wie rasch sich die Folgen (I) und (II) nach rechts
ihrem Grenzwert nähern und wie nach links die erste wächst und die zweite
abnimmt, führen wir hier einige Beispiele an:

\Needspace{20\baselineskip}\begin{center}\textit{Beispiel} 1.\quad $a=1,\ b=0{,}2$\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[

\]\endgroup

Hier unterscheiden sich $a^{\mathrm V}$, $b^{\mathrm V}$ erst in der $23.$ Ziffer;
${}^{\mathrm V}b$ ist kleiner als $(\frac{1}{10})^{40}$;
${}^{\prime\prime\prime\prime}a$, ${}^{\mathrm V}a$, ${}^{\mathrm{VI}}a$ usw.
bilden praktisch eine geometrische Folge, deren Quotient $=2$ ist.

\Needspace{20\baselineskip}\begin{center}\textit{Beispiel} 2.\quad $a=1,\ b=0{,}6$.\end{center}
\begingroup\small\setlength{\arraycolsep}{0pt}
\[%
\]\endgroup

\Needspace{35\baselineskip}
\AGMArticle{4}

Außer den Folgen
\[
%
\]
seien zwei weitere gegeben,
\[
%
\]
die in gleicher Weise gebildet sind; und nehmen wir an, dass zwei Glieder der letzteren
zu zwei Gliedern der ersteren \textit{proportional} sind, zum Beispiel $a:b=c:d$ oder $a:c=b:d=1:n$.
Dann stehen alle Glieder von I zu den Gliedern von III und alle von II zu denen von IV
(die relativ zu $a$, $b$, $c$, $d$ entsprechende Stellen einnehmen) in demselben Verhältnis, also
\SourceLeaf{374}
\[
\begin{gathered}c^{\prime}=na^{\prime},\quad c^{\prime\prime}=na^{\prime\prime},\quad c^{\prime\prime\prime}=na^{\prime\prime\prime},\\ {}^{\prime}c={}^{\prime}an,\quad d^{\mathrm V}=nb^{\mathrm V},\quad{}^{\mathrm V}d={}^{\mathrm V}bn\end{gathered}
\]
Daraus lässt sich leicht ableiten, dass auch der Grenzwert der Folgen I, II zum Grenzwert der Folgen
III, IV im Verhältnis $1$ zu $n$ steht, oder allgemein $\mathrm M(na,nb)=n\mathrm M(a,b)$.
Es gilt also allgemein $\mathrm M(a,b)=a\mathrm M(1,\frac{b}{a})=b\mathrm M(\frac{a}{b},1)$.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL}
\Needspace{36\baselineskip}
\AGMArticle{5}

\textsc{Aufgabe.}\quad \textit{Das arithmetisch-geometrische Mittel zwischen der Zahl $1+x$, die größer als eins ist, und eins durch eine nach Potenzen von $x$ fortschreitende Reihe auszudrücken.}

\textit{Lösung.}\quad Da $\mathrm M(1,1)=1$ ist, nehmen wir an
\[
\mathrm M(1+x,1)=1+h^{\prime}x+h^{\prime\prime}x^2+h^{\prime\prime\prime}x^3+h^{\prime\prime\prime\prime}x^4+\text{usw.}
\]
wobei $h^{\prime}$, $h^{\prime\prime}$, $h^{\prime\prime\prime}$, $h^{\prime\prime\prime\prime}$ konstante, von $x$ unabhängige Koeffizienten sind.
Es sei $x=2t+tt$; dann ist
\[
\begin{aligned}&\mathrm M(1+x,1)=\mathrm M(1+t+\tfrac12tt,\ 1+t)\\&=(1+t)\mathrm M(1+\frac{\tfrac12tt}{1+t},1).\end{aligned}
\]
Daher ergibt sich
\[
\begin{aligned}
&1+h^{\prime}(2t+tt)+h^{\prime\prime}(2t+tt)^2+h^{\prime\prime\prime}(2t+tt)^3+\text{usw.}\\[6pt]
={}&1+t+h^{\prime}(\tfrac12tt)+h^{\prime\prime}\frac{\tfrac14t^4}{1+t}+h^{\prime\prime\prime}\frac{\tfrac18t^6}{(1+t)^2}+\text{usw.}
\end{aligned}
\]
\Needspace{29\baselineskip}
Hieraus ergeben sich die Gleichungen
\[
\begin{aligned}
2h^{\prime}&=1\\[6pt]
4h^{\prime\prime}+h^{\prime}&=\tfrac12h^{\prime}\\[6pt]
8h^{\prime\prime\prime}+4h^{\prime\prime}&=0\\[6pt]
16h^{\prime\prime\prime\prime}+12h^{\prime\prime\prime}+h^{\prime\prime}&=\tfrac14h^{\prime\prime}\\[6pt]
32h^{\mathrm V}+32h^{\prime\prime\prime\prime}+6h^{\prime\prime\prime}&=-\tfrac14h^{\prime\prime}\\[6pt]
64h^{\mathrm{VI}}+80h^{\mathrm V}+24h^{\prime\prime\prime\prime}+h^{\prime\prime\prime}&=\tfrac14h^{\prime\prime}+\tfrac18h^{\prime\prime\prime}\\[6pt]
128h^{\mathrm{VII}}+192h^{\mathrm{VI}}+80h^{\mathrm V}+8h^{\prime\prime\prime\prime}&=-\tfrac14h^{\prime\prime}-\tfrac28h^{\prime\prime\prime}\\[6pt]
256h^{\mathrm{VIII}}+448h^{\mathrm{VII}}+240h^{\mathrm{VI}}+40h^{\mathrm V}+h^{\prime\prime\prime\prime}&=\tfrac14h^{\prime\prime}+\tfrac38h^{\prime\prime\prime}+\tfrac1{16}h^{\prime\prime\prime\prime}
\end{aligned}
\]
usw.\quad woraus folgt
\[
\begin{gathered}h^{\prime}=\tfrac12,\quad h^{\prime\prime}=-\tfrac1{16},\quad h^{\prime\prime\prime}=\tfrac1{32},\\ h^{\prime\prime\prime\prime}=-\tfrac{21}{1024},\quad h^{\mathrm V}=\tfrac{31}{2048},\quad h^{\mathrm{VI}}=-\tfrac{195}{16384}\end{gathered}
\]
Daher
\[
\begin{aligned}&\mathrm M(1+x,1)=1+\tfrac12x-\tfrac1{16}xx+\tfrac1{32}x^3\\&\quad-\tfrac{21}{1024}x^4+\tfrac{31}{2048}x^5-\tfrac{195}{16384}x^6\ \text{usw.}\end{aligned}
\]
Übrigens ist leicht zu erkennen, dass das Mittel zwischen $1$ und der Zahl
\SourceLeaf{375}
\(1-x\), die kleiner als eins ist, \(1-h^{\prime}x+h^{\prime\prime}xx-h^{\prime\prime\prime}x^3+\text{usw.}=1-\frac12x-\frac1{16}xx-\frac1{32}x^3-\frac{21}{1024}x^4-\text{usw.}\) sein wird.
Da diese Koeffizienten kein offenkundiges Gesetz erkennen lassen, gehen wir über diese Reihen hinweg
und versuchen einen anderen Weg, der zu größerem Erfolg führen wird.

\Needspace{29\baselineskip}
\AGMArticle{6}

\textsc{Aufgabe.} \textit{Das arithm.-geom. Mittel zwischen \(1+x\) und \(1-x\) durch eine nach Potenzen von \(x\) fortschreitende Reihe auszudrücken.}

\textit{Lösung.} Da
\[
\mathrm{M}(1+x,1-x)=(1-x)\mathrm{M}(1+\frac{2x}{1-x},1)
\]
ergibt sich aus der Reihe des vorigen Artikels sofort, wenn dort \(\frac{2x}{1-x}\) für \(x\) eingesetzt wird,
\[
\begin{aligned}&\mathrm{M}(1+\frac{2x}{1-x},1)=1+x+\frac34xx+\frac34x^3\\&\quad+\frac{43}{64}x^4+\frac{43}{64}x^5+\frac{161}{256}x^6+\text{usw.}\end{aligned}
\]
und hieraus
\[
\mathrm{M}(1+x,1-x)=1-\frac14xx-\frac5{64}x^4-\frac{11}{256}x^6+\text{usw.}
\]

\Needspace{31\baselineskip}
Die Koeffizienten dieser Reihe lassen sich auch unabhängig von der Reihe des vorigen Artikels durch das folgende Verfahren ermitteln. Es werde \(x=\nobreak{}\frac{2t}{1+tt}\) gesetzt; dann ist
\[
\begin{aligned}&\mathrm{M}(1+x,1-x)=\mathrm{M}(\frac{1-tt}{1+tt},1)\\&=\frac1{1+tt}\mathrm{M}(1+tt,1-tt)\end{aligned}
\]
Daher ergibt sich, wenn
\[
\mathrm{M}(1+x,1-x)=1+\alpha xx+\beta x^4+\gamma x^6+\delta x^8+\text{usw.}
\]
gesetzt wird (denn dass Potenzen von \(x\) mit ungeradem Exponenten nicht vorkommen, ist von selbst klar)
\[
\begin{aligned}
&(1+tt)\{1+\alpha(\frac{2t}{1+tt})^2+\beta(\frac{2t}{1+tt})^4\\&\quad+\gamma(\frac{2t}{1+tt})^6+\delta(\frac{2t}{1+tt})^8+\text{usw.}\}\\[6pt]
&\qquad=1+\alpha t^4+\beta t^8+\gamma t^{12}+\delta t^{16}+\text{usw.}
\end{aligned}
\]
\Needspace{29\baselineskip}
Hieraus ergeben sich die Gleichungen
\[
\begin{aligned}
1+4\alpha&=0\\&\qquad\text{daraus }\alpha=-\frac14\\[6pt]
-4\alpha+16\beta&=\alpha\\&\qquad\beta=-\frac5{64}\\[6pt]
4\alpha-48\beta+64\gamma&=0\\&\qquad\gamma=-\frac{11}{256}\\[6pt]
-4\alpha+96\beta-320\gamma+256\delta&=\beta\\&\qquad\delta=-\frac{29}{1024}-\frac5{16384}=-\frac{469}{16384}\\[6pt]
&\text{usw.}\qquad\text{usw.}
\end{aligned}
\]
\Needspace{23\baselineskip}
Auch in dieser Reihe folgen die Koeffizienten keinem einfachen Gesetz; wird aber eins durch
diese Reihe dividiert, so ergibt sich
\SourceLeaf{376}
\[
\begin{aligned}&\frac1{\mathrm{M}(1+x,1-x)}=1+\frac14xx+\frac9{64}x^4+\frac{25}{256}x^6\\&\quad+\frac{1225}{16384}x^8+\text{usw.}\end{aligned}
\]
wobei wir auf den ersten Blick sehen, dass die Koeffizienten die Quadrate der Wurzeln
\(\frac12,\allowbreak \ \frac12.\frac34,\allowbreak \ \frac12.\frac34.\frac56,\allowbreak \ \frac12.\frac34.\frac56.\frac78\)
sind und somit nach einem sehr einfachen Gesetz fortschreiten. Doch das Verfahren, durch
das wir zu diesem sehr schönen Schluss gelangt sind, hat lediglich die Kraft
eines induktiven Schlusses; wir nehmen uns vor, ihn in den folgenden Untersuchungen
zur Gewissheit zu erheben.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL}
\Needspace{39\baselineskip}
\AGMArticle{7}

Setzt man
\[
\frac1{\mathrm{M}(1+x,1-x)}=1+Axx+Bx^4+Cx^6+\text{usw.}
\]
und wie im vorigen Artikel \(x=\frac{2t}{1+tt}\), so haben wir
\[
\begin{aligned}
&1+A(\frac{2t}{1+tt})^2+B(\frac{2t}{1+tt})^4\\&\quad+C(\frac{2t}{1+tt})^6+D(\frac{2t}{1+tt})^8+\text{usw.}\\[6pt]
&=1+tt+At^4+At^6+Bt^8+Bt^{10}\\&\quad+Ct^{12}+Ct^{14}+Dt^{16}+Dt^{18}+\text{usw.}
\end{aligned}
\]
woraus sich die Gleichungen ergeben
\[
\begin{aligned}
4A&=1\\[6pt]
-8A+16B&=A\\[6pt]
12A-64B+64C&=A\\[6pt]
-16A+160B-384C+256D&=B\qquad\text{usw.}
\end{aligned}
\]
\Needspace{31\baselineskip}
und hieraus \(A=\frac14,\allowbreak \ B=\frac14.\frac9{16},\allowbreak \ C=\frac14.\frac9{16}.\frac{25}{36},\allowbreak \ D=\frac14.\frac9{16}.\frac{25}{36}.\frac{49}{64}\), wie oben;
doch die Begründung des Gesetzes ließe sich hieraus nur mühsamer herleiten; daher ziehen wir das folgende Verfahren vor. Aus der Gleichung
\[
\begin{aligned}&\frac{2t}{1+tt}+A(\frac{2t}{1+tt})^3+B(\frac{2t}{1+tt})^5+\text{usw.}\\&=2t(1+At^4+Bt^8.\;.\;.)\end{aligned}
\]
ergeben sich die folgenden Gleichungen:
\[
\begin{array}{@{}rcl@{\quad}r@{}}
1&=&1&[1]\\[6pt]
0&=&1-4A&[2]\\[6pt]
A.&=&1-12A+16B&[3]\\[6pt]
0&=&1-24A+80B-64C&[4]\\[6pt]
B&=&1-40A+240B-448C+256D&[5]\\[6pt]
0&=&1-60A+560B-1792C+2304D-1024E&[6]
\end{array}
\]
\SourceLeaf{377}
\Needspace{40\baselineskip}
deren Koeffizienten sich leicht durch eine allgemeine Formel erfassen lassen: Die \(n^{\mathrm{te}}\) Gleichung wird nämlich lauten
\[
\begin{aligned}
M={}&1-4A\times\frac{n.n-1}{1.2}\\&\quad+16B\times\frac{n+1.n.n-1.n-2}{1.2.3.4}\\&\quad-64C\times\frac{n+2.n+1.n.n-1.n-2.n-3}{1.2.3.4.5.6}\\[6pt]
&+256D\times\frac{n+3.n+2.n+1.n.n-1.n-2.n-3.n-4}{1.2.3.4.5.6.7.8}-\text{usw.}
\end{aligned}
\]
wobei \(M\) entweder \(=0\) sein wird (wenn \(n\) gerade ist) oder gleich dem \(\frac12(n+\nobreak{}1)^{\mathrm{ten}}\) Glied der Reihe
\(1,\ A,\ B,\ C,\ D\) usw. (wenn \(n\) ungerade ist). Aus diesen Gleichungen leiten wir nun die folgenden neuen ab\HistoricalNote{27}.
\[
\begin{aligned}
\relax [2],\quad&0=1-4A\\[6pt]
4[3]-[1],\quad&4A-1=3-48A+64B\\[6pt]
9[4]-4[2],\quad&0=5-200A+720B-576C\\[6pt]
16[5]-9[3],\quad&16B-9A=7-532A+3696B-7168C\\&\quad+4096D\\[6pt]
25[6]-16[4],\quad&0=9-1116A+12720B\\&\quad-43776C+57600D-25600E
\end{aligned}
\]
\Needspace{41\baselineskip}
usw., wobei sich die Koeffizienten leicht durch ein allgemeines Gesetz erfassen lassen. Die \(n^{\mathrm{te}}\) Gleichung wird nämlich lauten
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]&=(2n-1)(1-4A\times\frac{3nn-3n+2}{1.2}
\\&\quad+16B\times\frac{n.n-1.5nn-5n+6}{1.2.3.4}\\[6pt]
&-16C\times\frac{n+1.n.n-1.n-2.7nn-7n+12}{1.2.3.4.5.6}\\[6pt]
&+64D\times\frac{n+2.n+1.n.n-1.n-2.n-3.9nn-9n+20}{1.2.3.4.5.6.7.8}-\text{usw.})\quad\text{\textsuperscript{**)}}
\end{aligned}
\]\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{\csname HistoricalNoteText28\endcsname}\endgroup
wobei das Fortschreiten der Faktoren offenkundig ist (das heißt, neben den einfachen Faktoren enthält jeder Koeffizient einen quadratischen Faktor der Form \(knn-kn+\frac14(kk-1)\)). Diese Gleichungen
lassen sich auf folgende Weise einfacher darstellen, indem ihre rechten Seiten jeweils in zwei
Teile zerlegt werden (mit Ausnahme der ersten Gleichung, die unverändert beibehalten wird):
\[
\begin{aligned}
0&=1-4A\\[6pt]
4A-1&=\{3-36A\\[6pt]
&\phantom{=\{}-12A+64B\}\\[6pt]
0&=\{5-180A+400B\\[6pt]
&\phantom{=\{}-20A+320B-576C\}\\[6pt]
16B-9A&=\{7-504A+2800B-3136C\\[6pt]
&\phantom{=\{}-28A+896B-4032C+4096D\}\\[6pt]
0&=\{9-1080A+10800B-28224C+20736D\\[6pt]
&\phantom{=\{}-36A+1920B-15552C+36864D-25600E\}
\end{aligned}
\]
\SourceLeaf{378}
\Needspace{39\baselineskip}
nämlich allgemein die \(n^{\mathrm{te}}\) Gleichung
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]
&=(2n-1)\Biggl\{\begin{aligned}
1&-3.4A\frac{n. n-1}{1.2}
\\&\quad+5.16B\frac{n+1. n. n-1. n-2}{1.2.3.4}
\\&\quad-7.64C\frac{n+2. n+1.\;.\;.\;. n-3}{1.2.\;.\;.6}\\[6pt]
&-4A\frac{2}{1.2}
\\&\quad+16B\frac{n. n-1.16}{1.2.3.4}
\\&\quad-64C\frac{n+1. n. n-1. n-2.54}{1.2.3.4.5.6}
\end{aligned}\\[6pt]
&\qquad\begin{aligned}
&.\;.\;.\;.\;.\pm k.2^{k-1}K
\frac{n+\frac{k-3}{2}. n+\frac{k-5}{2}. n+\frac{k-7}{2}.\;.\;. n-\frac{k-1}{2}}
{1.2.3.\;.\;.\;. k-1}.\;.\;.\\[6pt]
&.\;.\;.\;.\;.\pm 2^{k-1}K
\frac{n+\frac{k-5}{2}. n+\frac{k-7}{2}.\;.\;.\;. n-\frac{k-3}{2}.\frac14(k-1)^3}
{1.2.\;.\;.\;.\;.\;.\;.\;.\;. k-1}.\;.\;.
\end{aligned}\Biggr\}
\end{aligned}
\]
wobei \(k\) ohne weitere Bestimmung eine beliebige ungerade Zahl bezeichnet, sodass die Gleichungen die folgende Form annehmen
\[
\begin{aligned}
0&=1-4A\\[6pt]
4A-1&=3(1-4A)-4(9A-16B)\\[6pt]
0&=5(1-4A)-20(9A-16B)+16(25B-36C)\\[6pt]
16B-9A&=7(1-4A)-56(9A-16B)+112(25B-36C)\\&\quad-64(49C-64D)\\[6pt]
0&=9(1-4A)-120(9A-16B)\\&\quad+432(25B-36C)-576(49C-64D)\\[6pt]
&\qquad+256(81D-100E)
\end{aligned}
\]
\Needspace{38\baselineskip}
usw., und allgemein die \(n^{\mathrm{te}}\) Gleichung
\[
\begin{aligned}
&nnN-(n-1)^2L\\[6pt]
&=(2n-1)(1-4A)\\&\quad-4\frac{2n-1. n. n-1}{1.2.3}(9A-16B)\\&\quad+16\frac{2n-1. n+1. n. n-1. n-2}{1.2.3.4.5}(25B-36C)\\[6pt]
&\qquad-64\frac{2n-1. n+2. n+1. n. n-1. n-2. n-3}{1.2.3.4.5.6.7}(49C-64D)+\text{usw.}
\end{aligned}
\]
wobei die Allgemeingültigkeit des offenkundigen Gesetzes unmittelbar aus der Rechnung folgt. Hieraus ist aber ersichtlich,
dass notwendig gilt
\[
\begin{gathered}0=1-4A,\quad 0=9A-16B,\quad 0=25B-36C,\\[6pt]
0=49C-64D,\quad 0=81D-100E\end{gathered}
\]
\textit{usw. bis ins Unendliche,} und somit
\[
\begin{gathered}A=\tfrac14,\\ B=\tfrac14.\tfrac9{16},\\[6pt]
C=\tfrac14.\tfrac9{16}.\tfrac{25}{36},\\[6pt]
D=\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{64},\\[6pt]
E=\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{64}.\tfrac{81}{100}\end{gathered}
\]
\textit{und so fort ins Unendliche.} W.~z.~b.~w.
\SourceLeaf{379}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL}
\Needspace{43\baselineskip}
\AGMArticle{8}
Wenn wir
\[
1+\tfrac14xx+\tfrac14.\tfrac9{16}x^4
+\tfrac14.\tfrac9{16}.\tfrac{25}{36}x^6+\text{usw.}=y
\]
setzen, so ergibt sich
\[
\begin{aligned}&\tfrac12xx+\tfrac14.\tfrac94x^4\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{6}x^6\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{36}.\tfrac{49}{8}x^8
+\text{usw.}=\frac{x\mathrm{d}y}{\mathrm{d}x}\end{aligned}
\]
und
\[
\begin{aligned}&xx+\tfrac14.9x^4+\tfrac14.\tfrac9{16}.25x^6\\&\quad+\tfrac14.\tfrac9{16}.\tfrac{25}{36}.49x^8+\text{usw.}\\&=\frac{xx\mathrm{dd}y}{\mathrm{d}x^2}+\frac{x\mathrm{d}y}{\mathrm{d}x}\end{aligned}
\]
woraus unmittelbar folgt
\[
\frac{xx\mathrm{dd}y}{\mathrm{d}x^2}+3\frac{x\mathrm{d}y}{\mathrm{d}x}+y
=\frac1{xx}\left(xx\frac{\mathrm{dd}y}{\mathrm{d}x^2}+\frac{x\mathrm{d}y}{\mathrm{d}x}\right)
\]
oder
\[
(x^3-x)\frac{\mathrm{dd}y}{\mathrm{d}x^2}
+(3xx-1)\frac{\mathrm{d}y}{\mathrm{d}x}+xy=0
\]
Auf diese Weise sind also unsere arithmetisch-geometrischen Mittel auf Integralgrößen
zurückgeführt worden und liefern eine partikuläre Lösung dieser Differentialgleichung zweiter Ordnung.

\Needspace{12\baselineskip}
Das vollständige Integral derselben Gleichung ist\hfill\\{}
\(\dfrac{\mathfrak{A}}{\mathrm{M}(1+x,\,1-x)}+\dfrac{\mathfrak{B}}{\mathrm{M}(1,x)}\).

\Needspace{32\baselineskip}
Es sei \(\varphi\) ein beliebiger Winkel. Der Wert des Integrals
\(\int\cos\varphi^2\mathrm{d}\varphi\) von \(\varphi=0\) bis
\(\varphi=\pi\) wird, wie allgemein bekannt ist, \(=\tfrac12\pi\) sein; ebenso ist
der Wert des Integrals \(\int\cos\varphi^4\mathrm{d}\varphi\) zwischen denselben Grenzen
\(=\tfrac12.\tfrac34\pi\); für den Wert des Integrals gilt
\(\int\cos\varphi^6\mathrm{d}\varphi=\tfrac12.\tfrac34.\tfrac56\pi\)
usw. --- schließlich ist, wie von selbst klar ist, \(\int\mathrm{d}\varphi=\pi\).
Hieraus ist ersichtlich, dass der Wert des Integrals
\[
\begin{aligned}&\int\mathrm{d}\varphi\times
\bigl(1+\tfrac12x^2\cos\varphi^2\\&\quad+\tfrac12.\tfrac34x^4\cos\varphi^4\\&\quad+\tfrac12.\tfrac34.\tfrac56x^6\cos\varphi^6+\text{usw.}\bigr)\end{aligned}
\]
oder dieses Integrals \(\int\dfrac{\mathrm{d}\varphi}{\surd(1-xx\cos\varphi^2)}\)
\(=\pi y\) wird, wenn es von \(\varphi=0\) bis \(\varphi=\pi\) genommen
und dabei die Größe \(x\) als konstant betrachtet wird.

\Needspace{25\baselineskip}
Wird nun angenommen, dass die Funktion \(\dfrac1{\surd(1-xx\cos\varphi^2)}\) in eine Reihe der Form
\[
P+2Q\cos2\varphi+2R\cos4\varphi+2S\cos6\varphi+\text{usw.}
\]
entwickelt wird, sodass die Koeffizienten \(P,Q,R,S\) usw. allein von \(x\) abhängen, so wird der vollständige Wert
des oben angegebenen Integrals lauten
\[
P\varphi+Q\sin2\varphi+\tfrac12R\sin4\varphi+\tfrac13S\sin6\varphi
+\text{usw.}+\text{Konst.}
\]
\SourceLeaf{380}
\Needspace{31\baselineskip}
und somit wird der Wert innerhalb der zuvor angegebenen Grenzen $=P\varphi$ sein, woraus $y=P$ folgt. Nun bemerken wir,
dass, weil $\frac{1}{y}=\mathrm{M}(1+x,1-x)$ ist, auch
$\frac{1}{y}=\mathrm{M}(1,\surd(1-xx))$ gilt. Hieraus lässt sich sehr leicht der folgende
allgemeinere Satz herleiten: Wenn ein Ausdruck der Form
$\frac{\alpha}{\surd(\beta-\gamma\cos\varphi^{2})}=W$
in eine nach den Kosinus der Winkel $2\varphi$, $4\varphi$, $6\varphi$ usw.
fortschreitende Reihe entwickelt und deren konstantes Glied mit $P$ bezeichnet wird, die größten
und kleinsten Werte von $W$ aber (nämlich $\frac{\alpha}{\surd(\beta-\gamma)}$ und
$\frac{\alpha}{\surd\beta}$) mit $v,v^{\prime}$, so wird $\frac{1}{P}$ das arithmetisch-geometrische Mittel zwischen $\frac{1}{v}$ und $\frac{1}{v^{\prime}}$ sein. Zunächst gelten
die vorangegangenen Überlegungen allerdings nur für den Fall, dass $\gamma$ eine positive
Größe ist; sie lassen sich aber sehr leicht auch auf den Fall ausdehnen, dass $\gamma$ negativ ist.
In diesem Fall ergibt sich nämlich $W=\frac{\alpha}{\surd(\beta-\gamma+\gamma\cos\psi^{2})}$,
wenn $\psi=90-\varphi$ gesetzt wird; somit ist $\frac{1}{P}$ das Mittel zwischen
$\frac{\surd\beta}{\alpha}$ und $\frac{\surd(\beta-\gamma)}{\alpha}$. Wie oben.
\Needspace{28\baselineskip}
Übrigens ist leicht zu erkennen, dass sich derselbe Satz ohne jede Änderung auch auf Ausdrücke der Form $\frac{\alpha}{\surd(\beta+\gamma\cos\varphi)}$ erstreckt, sodass nämlich
$\frac{1}{\text{Konst. Glied}}$ wird
\[
\begin{gathered}\\=\mathrm{M}\left(\frac{1}{\text{Maximalwert}},\frac{1}{\text{Minimalwert}}\right)\\=\mathrm{M}\left(\frac{\surd(\beta-\gamma)}{\alpha},
                 \frac{\surd(\beta+\gamma)}{\alpha}\right)\end{gathered}
\]
denn solche Funktionen werden auf die Form
$\frac{\alpha}{\surd(\beta-\gamma+2\gamma\cos\psi^{2})}$ zurückgeführt, die der eben besprochenen
völlig ähnlich ist, wenn $\varphi=2\psi$ geschrieben wird\HistoricalNote{29}.

\Needspace{24\baselineskip}
Schließlich bemerken wir, dass im Folgenden ein viel allgemeinerer Beweis derselben
Sätze aus ursprünglicheren Prinzipien gegeben werden wird; außerdem werden wir bald auch lehren, alle
übrigen Koeffizienten $Q,R,S$ usw. durch ebenso bequeme Verfahren zu ermitteln.
An dieser Stelle wird diese Untersuchung auch den Nutzen haben, diese Forschungen denjenigen
lieber zu machen, die für die Erhabenheit und göttliche Schönheit ewiger Wahrheiten keinen Sinn haben
und ihren Wert allein nach dem Nutzen zu beurteilen wissen, den sie den Zweigen der
angewandten Mathematik bringen können. Niemand verkennt, von welch großem Nutzen
eine Entwicklung der Koeffizienten $P,Q,R,S$ usw., die so rasch ist wie die aus diesen Prinzipien
hervorgehende, für die physische Astronomie oder die Theorie der Planetenstörungen ist.

\par\begin{center}\rule{.15\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small TRANSZENDENTE FUNKTIONEN}
\pdfbookmark[0]{TEIL II. TRANSZENDENTE FUNKTIONEN}{de-agm-pars2}\hypertarget{de-agm-pars2}{}\zlabel{de-agm-pars2}
\SourceLeaf{381}
\begin{center}
\textbf{TEIL II.}\par
\textbf{ÜBER DIE TRANSZENDENTEN FUNKTIONEN, DIE AUS DER DIFFERENTIATION}\par
\textbf{ARITHMETISCH-GEOMETRISCHER MITTEL ENTSTEHEN.}
\end{center}
\par\begin{center}\rule{.15\linewidth}{.4pt}\end{center}
\Needspace{43\baselineskip}
\AGMArticle{9}
Es seien
\[
\left\{\begin{array}{llllll}
x,&x^{\prime},&x^{\prime\prime},&x^{\prime\prime\prime}\; .\; .\; .\; .&&\text{(I)}\\[6pt]
y,&y^{\prime},&y^{\prime\prime},&y^{\prime\prime\prime}\; .\; .\; .\; .&&\text{(II)}
\end{array}\right.
\]
Folgen, die ebenso gebildet sind wie die Folgen in Artikel 1, nämlich so, dass jeder Term in
$\left\{\begin{array}{c}\mathrm{I}\\\mathrm{II}\end{array}\right\}$ das
$\left\{\begin{array}{c}\text{arithmetische}\\\text{geometrische}\end{array}\right\}$
Mittel zwischen den beiden vorhergehenden Termen ist, und somit $x^{\infty}=y^{\infty}=\mathrm{M}(x,y)$:
Offenbar sind alle diese Größen und daher auch ihr Grenzwert Funktionen
der beiden Variablen $x,y$ und ändern sich, sobald die eine oder beide
eine Änderung erfahren. Hier werden wir nur von unendlich kleinen Änderungen sprechen.
\Needspace{24\baselineskip}
Es ergibt sich daher
\[
\begin{aligned}&\mathrm{d}x^{\prime}=\tfrac12\mathrm{d}x+\tfrac12\mathrm{d}y,\\&
\mathrm{d}y^{\prime}=\tfrac12\surd\frac{y}{x}. \mathrm{d}x
+\tfrac12\surd\frac{x}{y}. \mathrm{d}y\\&=\tfrac12\frac{y^{\prime}}{x}\mathrm{d}x+\tfrac12\frac{y^{\prime}}{y}\mathrm{d}y\end{aligned}
\]
und. ebenso
\[
\begin{aligned}&\mathrm{d}x^{\prime\prime}=\tfrac12\mathrm{d}x^{\prime}+\tfrac12\mathrm{d}y^{\prime},\\&
\mathrm{d}y^{\prime\prime}=\tfrac12\frac{y^{\prime\prime}}{x^{\prime}}. \mathrm{d}x^{\prime}
+\tfrac12\frac{y^{\prime\prime}}{y^{\prime}}\mathrm{d}y^{\prime}\quad\text{usw.}\end{aligned}
\]
Auf diese Weise könnten die Differentiale aller Terme in I und II durch die Differentiale von
$x,y$ mithilfe von Substitutionen ausgedrückt werden; das Gesetz der Folge würde dabei aber in sehr
unübersichtlicher Form hervortreten. Um es uns möglichst deutlich vor Augen zu führen, werden wir die folgenden
Abkürzungen verwenden: Wir werden schreiben
\Needspace{20\baselineskip}
\SourceLeaf{382}
\[
\begin{array}{lll}
\dfrac{\mathrm{d}x}{x}+\dfrac{\mathrm{d}y}{y}=f,&
\dfrac{\mathrm{d}x^{\prime}}{x^{\prime}}+\dfrac{\mathrm{d}y^{\prime}}{y^{\prime}}=f^{\prime},&
\dfrac{\mathrm{d}x^{\prime\prime}}{x^{\prime\prime}}+\dfrac{\mathrm{d}y^{\prime\prime}}{y^{\prime\prime}}=f^{\prime\prime}\quad\mathrm{usw.}\\[7pt]
\dfrac{\mathrm{d}x}{x}-\dfrac{\mathrm{d}y}{y}=g,&
\dfrac{\mathrm{d}x^{\prime}}{x^{\prime}}-\dfrac{\mathrm{d}y^{\prime}}{y^{\prime}}=g^{\prime},&
\dfrac{\mathrm{d}x^{\prime\prime}}{x^{\prime\prime}}-\dfrac{\mathrm{d}y^{\prime\prime}}{y^{\prime\prime}}=g^{\prime\prime}\quad\mathrm{usw.}
\end{array}
\]
\Needspace{34\baselineskip}
woraus sich sofort ergibt
\[
\begin{aligned}
f^{\prime}&=\tfrac12\left(\frac{\mathrm{d}x}{x^{\prime}}+\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{x^{\prime}}+\frac{\mathrm{d}y}{y}\right)\\&=f+\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})+\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(y-x^{\prime})\\[7pt]
&=f+\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})-\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(x-x^{\prime})\\&=f+\tfrac12 g\frac{x-x^{\prime}}{x^{\prime}}
\end{aligned}
\]
und auf ganz ähnliche Weise
\[
f^{\prime\prime}=f^{\prime}+\tfrac12 g^{\prime}\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}},\quad
f^{\prime\prime\prime}=f^{\prime\prime}+\tfrac12 g^{\prime\prime}\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}\quad\mathrm{usw.}
\]
\Needspace{27\baselineskip}
Ebenso ergibt sich
\[
\begin{aligned}&g^{\prime}=\tfrac12\left(\frac{\mathrm{d}x}{x^{\prime}}-\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{x^{\prime}}-\frac{\mathrm{d}y}{y}\right)\\&=\tfrac12\frac{\mathrm{d}x}{xx^{\prime}}(x-x^{\prime})+\tfrac12\frac{\mathrm{d}y}{yx^{\prime}}(y-x^{\prime})\\&=\tfrac12 g\left(\frac{x-x^{\prime}}{x^{\prime}}\right)\end{aligned}
\]
und auf dieselbe Weise \(g^{\prime\prime}=\tfrac12 g^{\prime}\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}},\quad
g^{\prime\prime\prime}=\tfrac12 g^{\prime\prime}\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}\) usw.
Daraus ist auch ersichtlich, dass
\(f^{\prime}=f+g^{\prime},\ f^{\prime\prime}=f+g^{\prime}+g^{\prime\prime},\ f^{\prime\prime\prime}=f+g^{\prime}+g^{\prime\prime}+g^{\prime\prime\prime}\) usw.
\Needspace{25\baselineskip}
Ohne Mühe erkennt man, dass die Folge
\(\frac{g^{\prime}}{g},\frac{g^{\prime\prime}}{g},\frac{g^{\prime\prime\prime}}{g}\) usw.
äußerst schnell unter jede Grenze abnimmt; daher werden wir durch eine äußerst schnell konvergierende unendliche Reihe erhalten
\[
\begin{aligned}&f^\infty=f+g\Bigl\{\tfrac12\frac{x-x^{\prime}}{x^{\prime}}
+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}\\&\qquad+\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}\cdot\frac{x^{\prime\prime}-x^{\prime\prime\prime}}{x^{\prime\prime\prime}}
+\mathrm{usw.}\Bigr\},\\&g^\infty=0\end{aligned}
\]\Needspace{24\baselineskip}

daher
\[
\begin{aligned}
\frac{2\mathrm{d}x^\infty}{x^\infty}
&=\frac{2\mathrm{d}y^\infty}{y^\infty}
=\frac{2\mathrm{d}\mathrm{M}(x,y)}{\mathrm{M}(x,y)}\\[7pt]
&=\frac{\mathrm{d}x}{x}+\frac{\mathrm{d}y}{y}\\&\quad+\left\{\frac{\mathrm{d}x}{x}-\frac{\mathrm{d}y}{y}\right\}\times
\left\{\tfrac12\frac{x-x^{\prime}}{x}+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}+\mathrm{usw.}\right\}
\end{aligned}
\]
\Needspace{28\baselineskip}
oder
\[
\begin{aligned}
&\mathrm{d}\mathrm{M}(x,y)=\mathrm{M}(x,y)\times\Bigl\{\\&\quad\frac{\mathrm{d}x}{x}\times\left(\tfrac12+\tfrac14\frac{x-x^{\prime}}{x^{\prime}}+\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}+\mathrm{usw.}\right)\\&\quad+\frac{\mathrm{d}y}{y}\times\left(\tfrac12-\tfrac14\frac{x-x^{\prime}}{x^{\prime}}-\tfrac18\frac{x-x^{\prime}}{x^{\prime}}\cdot\frac{x^{\prime}-x^{\prime\prime}}{x^{\prime\prime}}-\mathrm{usw.}\right)\Bigr\}
\end{aligned}
\]
\Needspace{39\baselineskip}
\par Eine etwas bequemere Rechnung erhalten wir auf folgende Weise: Es ergibt sich
\[
\begin{aligned}&\frac{x-x^{\prime}}{x^{\prime}}=\frac{x-y}{x+y}=\frac{(x-y)^2}{xx-yy}\\&=\frac{(x+y)^2-4xy}{xx-yy}=4\frac{x^{\prime}x^{\prime}-y^{\prime}y^{\prime}}{xx-yy}\text{\textsuperscript{*)}}\end{aligned}
\]\footnotetext{\csname HistoricalNoteText30\endcsname}
woraus folgt
\[
\begin{aligned}
&\mathrm{d}\mathrm{M}(x,y)=\frac{\mathrm{M}(x,y)}{2(xx-yy)}\times\Bigl\{\\&\quad\frac{\mathrm{d}x}{x}\times\bigl(xx-yy+2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})\\&\qquad+4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})+8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}).\;.\;.\bigr)\\&\quad+\frac{\mathrm{d}y}{y}\times\bigl(xx-yy-2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})\\&\qquad-4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})-8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime}).\;.\;.\bigr)\Bigr\}
\end{aligned}
\]
\Needspace{26\baselineskip}
\SourceLeaf{383}
\par 
Damit sich die Rechnung mithilfe von Logarithmen möglichst leicht ausführen lässt, fügen wir die folgenden Formeln hinzu, die sich unmittelbar aus dem Algorithmus der Folgen I. II ergeben:
\[
(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})=\frac{(xx-yy)^2}{16x^{\prime}x^{\prime}},\quad
x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}=\frac{(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})^2}{16x^{\prime\prime}x^{\prime\prime}}\quad\mathrm{usw.}
\]
Diese zeigen zugleich sofort, wie schnell unsere Reihen konvergieren müssen.

\par Wenn es mehr zusagt, können auch die folgenden Formeln verwendet werden:
\[
x^{\prime}x^{\prime}-y^{\prime}y^{\prime}=\tfrac14(x-y)^2,\quad
x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime}=\tfrac14(x^{\prime}-y^{\prime})^2\quad\mathrm{usw.}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small TRANSZENDENTE FUNKTIONEN}
\Needspace{43\baselineskip}
\AGMArticle{10}
Die folgenden Beispiele werden zeigen, wie schnell diese Reihen konvergieren:

\Needspace{13\baselineskip}\par I. Es sei \(x=\surd 2,\ y=1\) (vgl. Artikel 3). Hier gilt \(xx-yy=1\)
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rcll}
2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})&=\tfrac12(x-y)^2=&0{,}0857864376&2690\\[7pt]
4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})&=(x^{\prime}-y^{\prime})^2=&0{,}\mathord{.}\mathord{.}\mathord{.}3203980&4927\\[7pt]
8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime})&=2(x^{\prime\prime}-y^{\prime\prime})^2=&0{,}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}22&3462\\[7pt]
16(x^{\prime\prime\prime\prime}x^{\prime\prime\prime\prime}-y^{\prime\prime\prime\prime}y^{\prime\prime\prime\prime})&=4(x^{\prime\prime\prime}-y^{\prime\prime\prime})=&0{,}&\\[7pt]
\cline{2-4}
&\mathrm{Summe}\quad=&0{,}0861068379&10
\end{array}
\]
\endgroup
Daraus folgt
\[
\begin{aligned}&\mathrm{d}\mathrm{M}(x,y)=\mathrm{M}(x,y)\times
\Bigl\{\frac{\mathrm{d}x}{2\surd 2}\times1{,}0861068379.\;.\;.\\&\quad+\frac{\mathrm{d}y}{2}\times0{,}9138931621.\;.\;.\Bigr\}\end{aligned}
\]
oder in Zahlen
\[
=\mathrm{d}x\times0{,}460082\mathord{.}\mathord{.}\mathord{.}\mathord{.}
+\mathrm{d}y\times0{,}5474860839
\]
\Needspace{25\baselineskip}
\Needspace{8\baselineskip}\par II. Es sei
\[
\begin{gathered}x=5{,}202778+2{,}784072=7{,}986850,\\[7pt]
y=5{,}202778-2{,}784072=2{,}418706\end{gathered}
\]
wobei \(x,y\) die größten und kleinsten Abstände zwischen Jupiter und Ceres sind (unter Vernachlässigung der Exzentrizität und der Neigung der Ebenen). Daher
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{lll}
x=7{,}9868500&y=2{,}4187060&xx-y^{\prime}y^{\prime}=59{,}\\[7pt]
x^{\prime}=5{,}2027780&y^{\prime}=4{,}395207&2(x^{\prime}x^{\prime}-y^{\prime}y^{\prime})=1{,}28\\[7pt]
x^{\prime\prime}=4{,}7989925&y^{\prime\prime}=4{,}781975&4(x^{\prime\prime}x^{\prime\prime}-y^{\prime\prime}y^{\prime\prime})=\\[7pt]
x^{\prime\prime\prime}=4{,}7904838&y^{\prime\prime\prime}=4{,}790476&8(x^{\prime\prime\prime}x^{\prime\prime\prime}-y^{\prime\prime\prime}y^{\prime\prime\prime})=\\[7pt]
x^{\prime\prime\prime\prime}=4{,}790480&&
\end{array}
\]
\endgroup

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small TRANSZENDENTE FUNKTIONEN}
\Needspace{10\baselineskip}
\AGMArticle{11}
Nun auch leicht die folgenden Koeffizienten der Reihe

\par\noindent\hfill\rule{0.25\linewidth}{0.4pt}\hfill\mbox{}\par
\clearpage\selectlanguage{german}\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\pdfbookmark[0]{FORTSETZUNG DER UNTERSUCHUNGEN ÜBER DAS ARITHMETISCH-GEOMETRISCHE MITTEL}{de-agm-fortsetzung}\hypertarget{de-agm-fortsetzung}{}\zlabel{de-agm-fortsetzung}
\SourceLeaf{384}
\begin{center}\bfseries
FORTSETZUNG DER UNTERSUCHUNGEN

ÜBER DAS ARITHMETISCH-GEOMETRISCHE MITTEL.

\rule{0.08\linewidth}{0.3pt}
\end{center}
[Die weiteren Untersuchungen von \textsc{Gauss} über das arithmetisch-geometrische Mittel sind so unvollständig, nur in den Endformeln und mit so wechselnder Bezeichnung niedergeschrieben, dass fast jeder Überblick fehlen würde, wenn der Abdruck nur jene Formeln ohne begleitende Erläuterung wiedergäbe. In den folgenden Artikeln habe ich die im Nachlass gefundenen Stellen hervorgehoben und durch einen Gedankengang verbunden, der vielleicht \textsc{Gauss} dazu veranlasst hat, die betreffenden Ergebnisse unter einem erkennbaren gemeinsamen Gesichtspunkt aufzustellen.]

\Needspace{43\baselineskip}
\AGMArticle{12}
[An mehreren Stellen verwendet \textsc{Gauss} neben den in den vorhergehenden Artikeln betrachteten beiden ursprünglichen Folgen von Größen $(a,b)$, die sich auf dasselbe arithmetisch-geometrische Mittel beziehen, auch noch eine dritte Folge von Größen $(c)$. Diese hängt mit jenen durch die Gleichung $aa=bb+cc$ zusammen, die für jeden gemeinsamen Index der drei Glieder $(a,b,c)$ gilt. Nach den Festlegungen in Artikel 2 können die Gleichungen zur Berechnung der rückwärts und vorwärts folgenden, aus $a,b,c$ abgeleiteten Größen in die folgende Form gebracht werden:
\SourceLeaf{385}
\Needspace{10\baselineskip}
\[
\begin{aligned}&.\ .\quad{}^{\prime\prime}a={}^{\prime} a+{}^{\prime} c,\quad{}^{\prime} a=a+c,\quad a,\\&\qquad2a^{\prime}=a+b,\quad2a^{\prime\prime}=a^{\prime}+b^{\prime},\quad.\ .\\[9pt]&.\ .\quad{}^{\prime\prime}b={}^{\prime} a-{}^{\prime} c,\quad{}^{\prime} b=a-c,\quad b,\\&\qquad b^{\prime}b^{\prime}=ab; \quad b^{\prime\prime}b^{\prime\prime}=a^{\prime}b^{\prime},\quad.\ .\\[9pt]&.\ .\quad{}^{\prime\prime}c{}^{\prime\prime}c=4{}^{\prime} a{}^{\prime} c,\quad{}^{\prime} c{}^{\prime} c=4ac,\quad c,\\&\qquad2c^{\prime}=a-b,\quad2c^{\prime\prime}=a^{\prime}-b^{\prime},\quad.\ .\end{aligned}
\]
\Needspace{18\baselineskip}
Hieraus ergibt sich unmittelbar, dass, während
\Needspace{10\baselineskip}
\[
\begin{aligned}&\mathrm{M}(a,b)=\mathrm{M}(a^{\mathrm{n}},b^{\mathrm{n}})=\mathrm{M}({}^{\mathrm{n}}a,{}^{\mathrm{n}}b)\\&=\lim a^{\mathrm{m}}=\lim b^{\mathrm{m}}\quad\hbox{für}\quad m=\infty\end{aligned}
\]
gilt,
\Needspace{10\baselineskip}
\[
\begin{aligned}&\mathrm{M}(a,c)=2^n\mathrm{M}(a^{\mathrm{n}},c^{\mathrm{n}})=2^{-n}\mathrm{M}({}^{\mathrm{n}}a,{}^{\mathrm{n}}c)\\&=\lim\frac{{}^{\mathrm{m}}a}{2^m}=\lim\frac{{}^{\mathrm{m}}c}{2^m}\quad\hbox{für}\quad m=\infty\end{aligned}
\]
gilt und sich damit die dem ersten Beispiel in Artikel 3 angefügte Bemerkung, dass ${}^{\mathrm{n}}a,{}^{\mathrm{n}+1}a,{}^{\mathrm{n}+2}a$ ungefähr wie die Glieder einer geometrischen Folge mit dem Quotienten $2$ zunehmen, als allgemein gültig erweist; ferner, dass für den in Beispiel 4 von Artikel 3 berechneten Fall $a=b\surd2=c\surd2$ bei jedem $n$: ${}^{\mathrm{n}}a=2^n.a^{\mathrm{n}}$, ${}^{\mathrm{n}}b=2^n.c^{\mathrm{n}}$, ${}^{\mathrm{n}}c=2^n.b^{\mathrm{n}}$ gilt.

\Needspace{12\baselineskip}
\par Die Art, wie sich jene Größen ihren Grenzwerten nähern, ergibt sich aus den folgenden Reihenentwicklungen
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)&=a^{\mathrm{n}}-c^{\mathrm{n}+1}-c^{\mathrm{n}+2}\\&\quad-.\;.\;.-c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)&=b^{\mathrm{n}}+c^{\mathrm{n}+1}-c^{\mathrm{n}+2}\\&\quad-.\;.\;.-c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)&=2^{-n}.{}^{\mathrm{n}}a-2^{-n-1}.{}^{\mathrm{n}+1}b-2^{-n-2}.{}^{\mathrm{n}+2}b\\&\quad-.\;.\;.-2^{-n-m}.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)&=2^{-n}.{}^{\mathrm{n}}c+2^{-n-1}.{}^{\mathrm{n}+1}b-2^{-n-2}.{}^{\mathrm{n}+2}b\\&\quad-.\;.\;.-2^{-n-m}.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)^2&=a^{\mathrm{n}}.a^{\mathrm{n}}-\frac12c^{\mathrm{n}}.c^{\mathrm{n}}-\frac32c^{\mathrm{n}+1}.c^{\mathrm{n}+1}\\&\quad-.\;.\;.-\frac32c^{\mathrm{n}+\mathrm{m}}.c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,b)^2&=b^{\mathrm{n}}.b^{\mathrm{n}}+\frac12c^{\mathrm{n}}.c^{\mathrm{n}}-\frac32c^{\mathrm{n}+1}.c^{\mathrm{n}+1}\\&\quad-.\;.\;.-\frac32c^{\mathrm{n}+\mathrm{m}}.c^{\mathrm{n}+\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)^2&=2^{-2n}.{}^{\mathrm{n}}c.{}^{\mathrm{n}}c+\frac12 2^{-2n}.{}^{\mathrm{n}}b.{}^{\mathrm{n}}b-\frac32 2^{-2n-2}.{}^{\mathrm{n}+1}b.{}^{\mathrm{n}+1}b\\&\quad-.\;.\;.\qquad-\frac32 2^{-2n-2m}.{}^{\mathrm{n}+\mathrm{m}}b.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathrm{M}(a,c)^2&=2^{-2n}.{}^{\mathrm{n}}a.{}^{\mathrm{n}}a-\frac12 2^{-2n}.{}^{\mathrm{n}}b.{}^{\mathrm{n}}b-\frac32 2^{-2n-2}.{}^{\mathrm{n}+1}b.{}^{\mathrm{n}+1}b\\&\quad-.\;.\;.\qquad-\frac32 2^{-2n-2m}.{}^{\mathrm{n}+\mathrm{m}}b.{}^{\mathrm{n}+\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,b)&=\surd a^{\mathrm{n}}-\surd c^{\mathrm{n}+2}-\surd c^{\mathrm{n}+4}\\&\quad-.\;.\;.-\surd c^{\mathrm{n}+2\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,b)&=\surd b^{\mathrm{n}}+\surd c^{\mathrm{n}+2}-\surd c^{\mathrm{n}+4}\\&\quad-.\;.\;.-\surd c^{\mathrm{n}+2\mathrm{m}}-.\;.\;.\end{aligned}
\]
\Needspace{12\baselineskip}
\SourceLeaf{386}
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,c)&=\surd2^{-n}.{}^{\mathrm{n}}a-\surd2^{-n-2}.{}^{\mathrm{n}+2}b-\surd2^{-n-4}.{}^{\mathrm{n}+4}b\\&\quad-.\;.\;.-\surd2^{-n-2m}.{}^{\mathrm{n}+2\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\mathrm{M}(a,c)&=\surd2^{-n}.{}^{\mathrm{n}}c+\surd2^{-n-2}.{}^{\mathrm{n}+2}b-\surd2^{-n-4}.{}^{\mathrm{n}+4}b\\&\quad-.\;.\;.-\surd2^{-n-2m}.{}^{\mathrm{n}+2\mathrm{m}}b-.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}&\displaystyle=\frac1{2^n}\log4\frac{a^{\mathrm{n}}}{c^{\mathrm{n}}}-\frac1{2^n}\log\frac{a^{\mathrm{n}}}{a^{\mathrm{n}+1}}\\&\quad-.\;.\;.-\frac1{2^{n+m}}\log\frac{a^{\mathrm{n}+\mathrm{m}}}{a^{\mathrm{n}+\mathrm{m}+1}}-.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}&\displaystyle=\frac1{2^n}\log4\frac{b^{\mathrm{n}+1}}{c^{\mathrm{n}}}+\frac3{2^{n+1}}\log\frac{b^{\mathrm{n}+2}}{b^{\mathrm{n}+1}}\\&\quad+.\;.\;.+\frac3{2^{n+m}}\log\frac{b^{\mathrm{n}+\mathrm{m}+1}}{b^{\mathrm{n}+\mathrm{m}}}+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}&\displaystyle=\frac1{2^n}\log2\frac{{}^{\mathrm{n}}a}{{}^{\mathrm{n}}b}-\frac1{2^n}\log2\frac{{}^{\mathrm{n}}a}{{}^{\mathrm{n}+1}a}\\&\quad-.\;.\;.-\frac1{2^{n+m}}\log2\frac{{}^{\mathrm{n}+\mathrm{m}}a}{{}^{\mathrm{n}+\mathrm{m}+1}a}-.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\displaystyle\frac\pi2.\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}&\displaystyle=\frac1{2^n}\log2\frac{{}^{\mathrm{n}+1}c}{{}^{\mathrm{n}}b}+\frac3{2^{n+1}}\log\frac12\frac{{}^{\mathrm{n}+2}c}{{}^{\mathrm{n}+1}c}\\&\quad+.\;.\;.+\frac3{2^{n+m}}\log\frac12\frac{{}^{\mathrm{n}+\mathrm{m}+1}c}{{}^{\mathrm{n}+\mathrm{m}}c}+.\;.\end{aligned}
\]
\Needspace{27\baselineskip}
\par In den letzten vier Gleichungen ist $\frac\pi2$ anstelle der für beständig wachsendes $m$ geltenden Grenzwerte von jeweils
\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{\mathrm{M}(a^{\mathrm{m}},c^{\mathrm{m}})}{\mathrm{M}(a^{\mathrm{m}},b^{\mathrm{m}})}.\log4\frac{a^{\mathrm{m}}}{c^{\mathrm{m}}};\\[9pt]
\frac{\mathrm{M}(a^{\mathrm{m}},c^{\mathrm{m}})}{\mathrm{M}(a^{\mathrm{m}},b^{\mathrm{m}})}.\log4\frac{b^{\mathrm{m}+1}}{c^{\mathrm{m}}},\\[9pt]
\frac{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}b)}{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}c)}.\log4\frac{{}^{\mathrm{m}}a}{{}^{\mathrm{m}}b},\\[9pt]
\frac{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}b)}{\mathrm{M}({}^{\mathrm{m}}a,{}^{\mathrm{m}}c)}.\log2\frac{{}^{\mathrm{m}+1}c}{{}^{\mathrm{m}}b}\end{gathered}
\]
\Needspace{25\baselineskip}
gesetzt, also anstelle des Grenzwerts von $\mathrm{M}(1,\varepsilon)\log\frac4\varepsilon$ für positive Werte von $\varepsilon$, die bis auf null abnehmen. Aus jenen Gleichungen, in denen die zu logarithmierenden Werte, sobald sie alle reell sind, vom zweiten Glied der Folge an beständig bis zur Einheit hin abnehmen, wie die Beziehungen
\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{a^{\prime}}a=1-\frac{c^{\prime}}a,\\[7pt]
\left(\frac{b^{\prime}}b\right)^4=1+\frac{cc}{bb},\\[7pt]
\frac{{}^{\prime} a}a=2-\frac{{}^{\prime} b}a,\\[7pt]
\left(\frac12\frac{{}^{\prime} c}c\right)^4=1+\frac{bb}{cc}\end{gathered}
\]
leicht erkennen lassen, folgt zunächst, dass die gesuchte Größe völlig bestimmt ist und zum Beispiel, wenn man $a=b\surd2=c\surd2$ setzt, zwischen den Grenzen $\frac94\log2$ und $\frac{10}4\log2$ liegt. Die obigen Gleichungen gelten auch für komplexe Werte der Variablen, wenn man $n=0$ setzt und diejenigen Werte von $\log{}^{\mathrm{m}}a$, $\log{}^{\mathrm{m}}c$, $\log a$, $\log b$, $\log c$, $\log a^{\mathrm{m}}$, $\log b^{\mathrm{m}}$ zugrunde legt, die durch stetige Änderung aus den reellen Größen folgen. Nimmt man nun als ein System $(a,b,c)$ dasjenige, das der Bedingung $a=b\surd2=c\surd2$ unterliegt und aus reellen Größen besteht, und als anderes System $(\alpha,\beta,\gamma)$ dasjenige, für das $\alpha=c$, $\beta=b\surd{-1}$, $\gamma=a=b\surd2=c\surd2$ gilt und die durch Wurzelziehen zu bestimmenden Werte von $\beta^{\mathrm{m}}$ und ${}^{\mathrm{m}}\gamma$ positive Realteile erhalten, so kann man ein drittes veränderliches System $(A,B,C)$ aufstellen, das von dem einen $(a,b,c)$ zum anderen $(\alpha,\beta,\gamma)$ stetig übergeht, und zwar
\SourceLeaf{387}
so, dass bei diesem Übergang keine der Variablen ${}^{\mathrm{m}}A$, ${}^{\mathrm{m}}C$, $A$, $B$, $C$, $A^{\mathrm{m}}$, $B^{\mathrm{m}}$ den Wert null berührt oder einen negativen Realteil erhält. Die letzte jener Gleichungen gilt also, wenn $n$ gleich null gesetzt wird, sowohl für das System $(a,b,c)$ als auch für $(\alpha,\beta,\gamma)$, und da
\Needspace{10\baselineskip}
\[
\begin{gathered}\mathrm{M}(\alpha,\beta)=\tfrac12(1+\surd{-1})\mathrm{M}(a,b),\\[7pt]
\mathrm{M}(\alpha,\gamma)=\mathrm{M}(a,c)=\mathrm{M}(a,b)\end{gathered}
\]
gilt, ergibt sich $\frac{\pi}{2}\surd{-1}=\log\surd{-1}$; somit hat $\pi$ die übliche Bedeutung als Verhältniszahl der Länge des Kreisumfangs zum Durchmesser.

\Needspace{16\baselineskip}
\par Mithilfe dieser Betrachtung lässt sich auch die Richtigkeit der folgenden, von \textsc{Gauss} aufgezeichneten Bemerkung zeigen, der ich die hier verwendete Bezeichnungsweise zugrunde lege und ein von \textsc{Gauss} berechnetes Beispiel folgen lasse:]
\par \textit{Die arithmetisch-geometrischen Mittel gestalten sich anders, wenn man für eines der $b^{\prime}, b^{\prime\prime}, b^{\prime\prime\prime}\ .\ .$ den negativen Wert wählt; doch sind alle Ergebnisse in der folgenden Form enthalten:}
\Needspace{10\baselineskip}
\[
\frac{1}{\mathfrak{M}(a,b)}=\frac{1}{\mathrm{M}(a,b)}+\frac{4ik}{\mathrm{M}(a,c)}
\]
[wobei $k$ eine ganze reelle Zahl bezeichnet.]

\Needspace{38\baselineskip}
\par \textit{Beispiel für einen imaginären Wert des A. G. Mittels}
\Needspace{10\baselineskip}
\[
\begin{array}[t]{r@{\,=\,}r l r}
a&3.0000000&\log\ .\ .&0.4771213\\
b&1.0000000&&0.0000000\\[6pt]
a^{\prime}&2.0000000&&0.3010300\\
b^{\prime}&1.7320508&&0.2385606\\[6pt]
a^{\prime\prime}&1.8660254&&0.2709175\\
b^{\prime\prime}&1.8612098&&0.2697953\\[6pt]
a^{\prime\prime\prime}&1.8636176&&0.2703568\\
b^{\prime\prime\prime}&1.8636159&&0.2703564\\[6pt]
a^{\prime\prime\prime\prime}&1.8636167&&0.2703566\\\hline
\end{array}
\]
\Needspace{10\baselineskip}
\[
\begin{array}[t]{r@{\,=\,}l l r}
a&3.0000000&\log\ .\ .&0.4771213\\
c&2.8284270&&0.4515450\\[6pt]
\frac12\mathbin{.}{}^{\prime}a&2.9142\mathrm{i}35&&0.4645214\\[6pt]
\frac12\mathbin{.}{}^{\prime}c&2.9129510&&0.4643332\\[6pt]
\frac14\mathbin{.}{}^{\prime\prime}a&2.9135822&&0.4644273\\[4pt]\hline
\end{array}
\]
\Needspace{43\baselineskip}
\SourceLeaf{388}
\begingroup\small\setlength{\arraycolsep}{2pt}
\Needspace{10\baselineskip}
\[
\begin{array}{r@{\,=\,}r@{}l r r r r}
a&3.0000000&&\log\ .\ .\ 0.4771213&0&&\\
b&1.0000000&&0.0000000&360^{0}&&\\[6pt]
a^{\prime}&2.0000000&&0.3010300&0&&\\
b^{\prime}&-1.7320508&&0.2385606&180^{0}&&\\[6pt]
a^{\prime\prime}&0.1339746&&9.1270225&0&&\\
b^{\prime\prime}&&{}+1.8612098\,i&0.2697953&90^{0}&&\\[6pt]
a^{\prime\prime\prime}&0.0669873&{}+0.9306049\,i&9.9698876&85^{0}&52^{\prime}&58^{\prime\prime}10\\
b^{\prime\prime\prime}&0.3530969&{}+0.3530969\,i&9.6984089&45&0&0\\[6pt]
a^{\prime\prime\prime\prime}&0.2100421&{}+0.6418509\,i&9.8295254&\SourceUncertain{71^{0}}{71}&52&46.58\\
b^{\prime\prime\prime\prime}&0.2836930&{}+0.6208239\,i&9.8341482&65&26&29.05\\[6pt]
a^{\mathrm{V}}&0.2468676&{}+0.6313374\,i&9.8311572&68&38&36.05\\
b^{\mathrm{V}}&0.2470649&{}+0.6324002\,i&9.8318368&68&39&37.82\\[6pt]
a^{\mathrm{VI}}&0.24699625&{}+0.6318688\,i&9.8314971&68&39&6.95\\
b^{\mathrm{VI}}&0.24699625&{}+0.6318685\,i&9.8314970&68&39&6.93\\[6pt]
a^{\mathrm{VII}}&0.24699625&{}+0.63186865\,i&9.83149705&68&39&6.94\\\hline
\end{array}
\]
\endgroup
\Needspace{10\baselineskip}
\[
\begin{aligned}&\frac{1}{\mathfrak{M}(a,b)}=+0.5365910-1.3728774\,i\\&=\frac{1}{\mathrm{M}(a,b)}+\frac{4i}{\mathrm{M}(a,c)}\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{34\baselineskip}
\AGMArticle{13}
[Die Differentiale erster Ordnung der einzelnen Glieder des vollständigen Algorithmus eines arithmetisch-geometrischen Mittels sind in Artikel 9 auf zweierlei Weise zueinander in Beziehung gesetzt. Die eine Beziehung umfasst nur die Differentiale der Logarithmen der Quotienten jener Größen. Sie ergibt sich aus der wiederholten Anwendung der beiden Relationen $aa=bb+cc$, $\frac{a^{\prime}}{c^{\prime}}=\frac{a+b}{a-b}$ und kann unter Verwendung der im vorhergehenden Artikel gewonnenen Ergebnisse zu einer Bestimmung des Differentials des Quotienten zweier zusammengehöriger arithmetisch-geometrischer Mittel erweitert und so dargestellt werden, dass $\frac{1}{cc}\,\mathrm{d}\log\frac{a}{b}$, das mit $\Delta$ bezeichnet werden mag, für jedes positive und negative $n$, wobei ein negativer nachstehender Index $n$ als gleichbedeutend mit einem voranstehenden positiven Index von gleichem absoluten Betrag verstanden wird,
\SourceLeaf{389}
\Needspace{10\baselineskip}
\[
\begin{aligned}&\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{a^{\mathrm{n}}a^{\mathrm{n}}}\,\mathrm{d}\log\frac{c^{\mathrm{n}}}{b^{\mathrm{n}}}\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{b^{\mathrm{n}}b^{\mathrm{n}}}\,\mathrm{d}\log\frac{c^{\mathrm{n}}}{a^{\mathrm{n}}}\\&=\frac{1}{2^{n}}\mathbin{.}\frac{1}{c^{\mathrm{n}}c^{\mathrm{n}}}\,\mathrm{d}\log\frac{a^{\mathrm{n}}}{b^{\mathrm{n}}}\\&=\frac{\pi}{2}\mathbin{.}\frac{1}{\mathrm{M}(a,b)\mathbin{.}\mathrm{M}(a,c)}\,\mathrm{d}\log\frac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}\end{aligned}
\]
ist. \Needspace{21\baselineskip}
Die andere Beziehung erstreckt sich auch auf die Differentiale der Logarithmen von Produkten aus zwei Gliedern. Sie folgt aus $b^{\prime}b^{\prime}=ab$ und ${}^{\prime}c{}^{\prime}c=4ac$ in der Form
\Needspace{10\baselineskip}
\[
\begin{aligned}
\mathrm{d}\log(a^{\mathrm{m}}\mathbin{.} b^{\mathrm{m}})&=\mathrm{d}\log(a^{\mathrm{m}+1}\mathbin{.} b^{\mathrm{m}+1})\\&\quad-\Delta\mathbin{.}2^{m+1}\mathbin{.} c^{\mathrm{m}+1}\mathbin{.} c^{\mathrm{m}+1}\\[3pt]
\mathrm{d}\log({}^{\mathrm{m}}a\mathbin{.}{}^{\mathrm{m}}c)&=\mathrm{d}\log({}^{\mathrm{m}+1}a\mathbin{.}{}^{\mathrm{m}+1}c)\\&\quad+\Delta\mathbin{.}\frac{1}{2^{m+1}}\mathbin{.}{}^{\mathrm{m}+1}b\mathbin{.}{}^{\mathrm{m}+1}b
\end{aligned}
\]
\Needspace{20\baselineskip}
und ergibt, wenn man $m$ bis zur unendlichen Grenze wachsen lässt, die in Artikel 9 aufgestellte Gleichung und die ihr entsprechende, nämlich:
\Needspace{10\baselineskip}
\[
\begin{aligned}
2\,\mathrm{d}\log\mathrm{M}(a,b)&=\mathrm{d}\log(a^{\mathrm{n}}\mathbin{.} b^{\mathrm{n}})\\&\quad+\Delta\{2^{n+1}\mathbin{.} c^{\mathrm{n}+1}\mathbin{.} c^{\mathrm{n}+1}+\ .\ +2^{n+m}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}+\ .\}\\[3pt]
2\,\mathrm{d}\log\mathrm{M}(a,c)&=\mathrm{d}\log({}^{\mathrm{n}}a\mathbin{.}{}^{\mathrm{n}}c)\\&\quad-\Delta\{2^{-n-1}\mathbin{.}{}^{\mathrm{n}+1}b\mathbin{.}{}^{\mathrm{n}+1}b+\ .\ +2^{-n-m}\mathbin{.}{}^{\mathrm{n}+\mathrm{m}}b\mathbin{.}{}^{\mathrm{n}+\mathrm{m}}b+\ .\}
\end{aligned}
\]
\Needspace{22\baselineskip}
\par Hieraus kann durch Elimination der Differentiale mithilfe des oben gefundenen Ausdrucks für $\Delta$ die Gleichung
\Needspace{10\baselineskip}
\[
\begin{aligned}
\frac{4}{\pi}\mathrm{M}(a,b)\,\mathrm{M}(a,c)&=.\ .-2^{-\mu+n}\mathbin{.}{}^{\mu-\mathrm{n}}b\mathbin{.}{}^{\mu-\mathrm{n}}b\\&\quad-.\ .-2^{n-1}\mathbin{.} b^{\mathrm{n}-1}\mathbin{.} b^{\mathrm{n}-1}\\
&{}+2^{n}\mathbin{.} a^{\mathrm{n}}\mathbin{.} a^{\mathrm{n}}-2^{n+1}\mathbin{.} c^{\mathrm{n}+1}\mathbin{.} c^{\mathrm{n}+1}\\&\quad-.\ .-2^{n+m}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}\mathbin{.} c^{\mathrm{n}+\mathrm{m}}-.\ .
\end{aligned}
\]
abgeleitet werden, die \textsc{Gauss} neben der im vorigen Artikel wiedergegebenen ersten Gleichung für $\frac{\pi}{2}\frac{\mathrm{M}(a,b)}{\mathrm{M}(a,c)}$ aufgezeichnet hat, ohne den Weg anzudeuten, auf dem sie gefunden worden waren.]
\Needspace{30\baselineskip}
\AGMArticle{14}
\par [Für die totalen Differentiale zweiter Ordnung findet man unmittelbar aus den Ausdrücken für $\Delta$, dass jedes System von Gliedern $a,b,c$ mit gemeinsamem Index die drei Gleichungen
\Needspace{10\baselineskip}
\[
\begin{aligned}
\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{b}\mathbin{.}\mathrm{d}\log a&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{b}\right)\\[4pt]
\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{a}\mathbin{.}\mathrm{d}\log b&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{c}{a}\right)\\[4pt]
\frac{1}{\Delta}\,\mathrm{d}\log\frac{a}{b}\mathbin{.}\mathrm{d}\log c&=\tfrac12\,\mathrm{d}\left(\frac{1}{\Delta}\,\mathrm{d}\log\frac{a}{b}\right)
\end{aligned}
\]
\Needspace{15\baselineskip}
erfüllt. Multipliziert man darin die Zähler und Nenner unter den zweimal zu differenzierenden Logarithmen der Reihe nach mit $a,b,c$ und zerlegt alle Logarith\SourceLeaf{390}men von Quotienten in Differenzen von Logarithmen, so erkennt man leicht, dass der Ausdruck
\Needspace{10\baselineskip}
\[
\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}\mathbin{.}\mathrm d\log b^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}b^{\mathrm n}\right)
\]
der mit $D$ bezeichnet werden soll, seinen Wert nicht ändert, wenn man statt
$a^{\mathrm n}$ und $b^{\mathrm n}$ setzt: $a^{\mathrm n}$ und $c^{\mathrm n}$ oder
$b^{\mathrm n}$ und $c^{\mathrm n}$. Nimmt man das Mittel der beiden letzten so entstandenen Ausdrücke und berücksichtigt, dass
\Needspace{10\baselineskip}
\[
\mathrm d\log a^{\mathrm n}+\mathrm d\log b^{\mathrm n}
=2\mathrm d\log b^{\mathrm n+1}
\]
ist, so folgt, dass man in jenem Ausdruck ohne Änderung seines Wertes statt der beiden genannten Größen auch $c^{\mathrm n}$ und $b^{\mathrm n+1}$ setzen kann; ferner, wenn man darin wieder $\mathrm d\log c^{\mathrm n}$ durch
$\frac12\mathrm d\log a^{\mathrm n+1}+\frac12\mathrm d\log c^{\mathrm n+1}$ ersetzt,
dass man mit demselben Ergebnis $a^{\mathrm n+1}$ und $b^{\mathrm n+1}$ statt
$a^{\mathrm n}$ und $b^{\mathrm n}$ setzen kann. \Needspace{23\baselineskip}
Der Wert jenes Differentialausdrucks ist also unabhängig von $n$ und demnach gleich
\Needspace{23\baselineskip}
\[
\begin{aligned}
D&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log b^{\mathrm n}\mathbin{.}\mathrm d\log c^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log b^{\mathrm n}c^{\mathrm n}\right)\\[6pt]
&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log c^{\mathrm n}\mathbin{.}\mathrm d\log a^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log c^{\mathrm n}a^{\mathrm n}\right)\\[6pt]
&=\displaystyle\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}\mathbin{.}\mathrm d\log b^{\mathrm n}
-\frac12\mathrm d\left(\frac{1}{\Delta}\,\mathrm d\log a^{\mathrm n}b^{\mathrm n}\right)\\[6pt]
&=\displaystyle\mathrm M(a,b)\,\mathrm d\left\{\frac{1}{\Delta}\,\mathrm d\frac{1}{\mathrm M(a,b)}\right\}\\&=\mathrm M(a,c)\,\mathrm d\left\{\frac{1}{\Delta}\,\mathrm d\frac{1}{\mathrm M(a,c)}\right\}
\end{aligned}
\]
\Needspace{22\baselineskip}
\par Setzt man $a$ als unveränderlich voraus, so wird
\Needspace{10\baselineskip}
\[
D=\Delta bbcc=-bb\,\mathrm d\log b=cc\,\mathrm d\log c
\]
und es entsteht die in Artikel 8 aus der Reihenentwicklung abgeleitete Differentialgleichung, die für
$\frac{a}{\mathrm M(a,c)}$ und $\frac{a}{\mathrm M(a,b)}$ als Werte von $\mu$ gilt:
\Needspace{10\baselineskip}
\[
\mathrm{dd}\mu-\frac{\mathrm d\Delta}{\Delta}\mathbin{.}\mathrm d\mu
-\Delta\Delta bbcc\mathbin{.}\mu=0
\]
Aus ihr ergeben sich nach den Untersuchungen in der Abhandlung
`\textit{Determinatio seriei nostrae per aequationem differentialem secundi ordinis}'
auch wieder die Darstellungen durch die Reihen von \textsc{Gauss}:
\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{a}{\mathrm M(a,b)}=F\left(\frac12,\frac12,1,\frac{cc}{aa}\right),\\[7pt]
\frac{a}{\mathrm M(a,c)}=F\left(\frac12,\frac12,1,\frac{bb}{aa}\right)\end{gathered}
\]
\SourceLeaf{391}
und als Spezialfälle der dortigen Gleichungen [90] und [96] der oben in Artikel 12 gefundene Grenzwert von $\mathrm M(1,\varepsilon)\log\frac{4}{\varepsilon}$ und die im vorigen Artikel aufgestellte Differentialgleichung erster Ordnung zwischen
$\mathrm M(a,b)$ und $\mathrm M(a,c)$.]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{36\baselineskip}
\AGMArticle{15}
[Die Differentialgleichung zweiter Ordnung für die Glieder der Folge des arithmetisch-geometrischen Mittels nimmt eine Form an, in der sie nur Differentiale von Quotienten der Veränderlichen enthält, wenn man mit einer beliebigen Größe $e$ den Ausdruck
$D+\mathrm d(\frac{1}{\Delta}\,\allowbreak \mathrm d\log e)+\frac{1}{\Delta}(\mathrm d\log e)^2$
bildet. Dieser wird nämlich
\Needspace{10\baselineskip}
\[
\begin{aligned}&-\surd(eea^{\mathrm n}b^{\mathrm n})\mathbin{.}\mathrm d
\left(\frac{1}{\Delta a^{\mathrm n}b^{\mathrm n}}\mathbin{.}\mathrm d
\surd\frac{a^{\mathrm n}b^{\mathrm n}}{ee}\right)\\&\quad-\frac{1}{4\Delta}\left(\mathrm d\log\frac{a^{\mathrm n}}{b^{\mathrm n}}\right)^2\end{aligned}
\]
ein Ausdruck, dessen Wert also unabhängig von $n$ ist und sich auch nicht ändert, wenn man $b^{\mathrm n}$ und $c^{\mathrm n}$ oder $c^{\mathrm n}$ und
$a^{\mathrm n}$ statt $a^{\mathrm n}$ und $b^{\mathrm n}$ setzt. Er verwandelt sich für beständig wachsende positive und für negative $n$ in
\Needspace{10\baselineskip}
\[
\begin{gathered}-e\mathrm M(a,b)\mathbin{.}\mathrm d
\left\{\frac{1}{\Delta\mathrm M(a,b)^2}\,\mathrm d\frac{\mathrm M(a,b)}{e}\right\}
\\[7pt]\mbox{und in}\\[7pt]
-e\mathrm M(a,c)\mathbin{.}\mathrm d
\left\{\frac{1}{\Delta\mathrm M(a,c)^2}\,\mathrm d\frac{\mathrm M(a,c)}{e}\right\}\end{gathered}
\]
dagegen für $n$ gleich null und für $a$, $b$, $c$ als besondere Werte von $e$ jeweils in $+\Delta bbcc,\quad-\Delta ccaa,\quad-\Delta aabb.$

\Needspace{24\baselineskip}
\par Setzt man also zur Abkürzung
\Needspace{10\baselineskip}
\[
\begin{gathered}\surd\frac{a}{\mathrm M(a,b)}=p,\\[7pt]
\surd\frac{b}{\mathrm M(a,b)}=q,\\[7pt]
\surd\frac{c}{\mathrm M(a,b)}=r,\\[7pt]
-\pi\frac{\mathrm M(a,b)}{\mathrm M(a,c)}=\log y\end{gathered}
\]
\Needspace{25\baselineskip}
so wird unter Berücksichtigung der Gleichung für $\Delta$ in Artikel 13:
\Needspace{23\baselineskip}
\[
\begin{aligned}
\displaystyle\frac{\Delta}{2}\mathrm M(a,b)^2
&=\displaystyle\frac14\mathrm d\log y\\&=\frac{1}{p^4}\,\mathrm d\log\frac{r}{q}\\&=\frac{1}{q^4}\,\mathrm d\log\frac{r}{p}\\&=\frac{1}{r^4}\,\mathrm d\log\frac{p}{q}\\[8pt]
&=\displaystyle-\frac{pp}{q^4r^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)\\&=\frac{qq}{r^4p^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{qq}\right)\\&=\frac{rr}{p^4q^4}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{rr}\right)
\end{aligned}
\]
\Needspace{18\baselineskip}
und die Ausdrücke von $-\frac{\Delta}{2}\mathrm M(a,c)^2$ in
\Needspace{10\baselineskip}
\[
\begin{gathered}\surd\frac{a}{\mathrm M(a,c)},\\[7pt]
\surd\frac{c}{\mathrm M(a,c)},\\[7pt]
\surd\frac{b}{\mathrm M(a,c)},\\[7pt]
-\pi\frac{\mathrm M(a,c)}{\mathrm M(a,b)}\end{gathered}
\]
erhalten dieselbe Form.
\Needspace{25\baselineskip}
\par Die Elimination von je zwei der drei Größen $p,q,r$ ergibt
\Needspace{10\baselineskip}
\[
\begin{aligned}&\left\{\frac{1}{p^4}\frac{1}{\mathrm d\log y}\,\mathrm d\log
\left[\frac{16}{p^6}\frac{1}{\mathrm d\log y}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)\right]\right\}^{2}\\&\quad-\frac{16}{p^6}\frac{1}{\mathrm d\log y}\,\mathrm d
\left(\frac{1}{\mathrm d\log y}\mathbin{.}\mathrm d\frac{1}{pp}\right)-1=0\end{aligned}
\]
\SourceLeaf{392}%
als Differentialgleichung sowohl für $p$ als auch für $q$ und für $r$, also für
$\surd{\frac{a}{\mathrm M(a,b)}}$, $\surd{\frac{b}{\mathrm M(a,b)}}$ und
$\surd{\frac{c}{\mathrm M(a,b)}}$; ebenso auch, wenn man darin
$-\pi\frac{\mathrm M(a,c)}{\mathrm M(a,b)}=\log z$ statt $\log y$ gesetzt denkt,
als Differentialgleichung für $\surd{\frac{a}{\mathrm M(a,c)}}$,
$\surd{\frac{c}{\mathrm M(a,c)}}$ und $\surd{\frac{b}{\mathrm M(a,c)}}$.]

\Needspace{28\baselineskip}
\AGMArticle{16}
[Die Darstellung der Quotienten der Größen $a,b,c,\mathrm M(a,b),\mathrm M(a,c)$ durch Reihen, die nach Potenzen von $y^{\frac14}$ oder $z^{\frac14}$ fortschreiten, lässt sich mithilfe der Fundamentalsätze des hier zu untersuchenden Algorithmus zum Beispiel auf folgende Weise ausführen.

Nach der Definition von $y$ und dem in Artikel 12 für den rückwärts verlängerten Algorithmus aufgestellten Satz gilt:
\Needspace{10\baselineskip}
\[
-\pi\frac{\mathrm M(a,b)}{\mathrm M(a,c)}
=-\pi\frac{\mathrm M(a^{\mathrm n},b^{\mathrm n})}{2^n\mathrm M(a^{\mathrm n},c^{\mathrm n})}=\log y
\]
Also ist nach den Gleichungen in Artikel 12 der Grenzwert von\hfill\\{}
$\frac12y^{-2^{n-2}}\cdot\surd{\frac{c^{\mathrm n}}{\mathrm M(a^{\mathrm n},b^{\mathrm n})}}$ für ein beständig wachsendes $n$ oder, was dasselbe ist, der Grenzwert von $\frac12y^{-\frac14}r(y)$,
wobei $r(y)$ statt $\surd{\frac{c}{\mathrm M(a,b)}}$ gesetzt ist, für positives $y^{\frac14}$, das bis auf null abnimmt, gleich eins.

\Needspace{27\baselineskip}
Bezeichnen wir ferner $\surd{\frac{a}{\mathrm M(a,b)}}$ und $\surd{\frac{b}{\mathrm M(a,b)}}$ durch $p(y)$ und $q(y)$, so folgt aus
$aa=bb+cc$ und den beiden Gleichungen für $\surd{\mathrm M(a,b)}$ in Artikel 12
\Needspace{10\baselineskip}
\[
\begin{aligned}p(y)&=1+r(y^4)+r(y^{16})+r(y^{64})\\&\quad+.\;.+r(y^{2^{2n}})+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(y)&=1-r(y^4)+r(y^{16})+r(y^{64})\\&\quad+.\;.+r(y^{2^{2n}})+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}r(y)^4&=p(y)^4-q(y)^4\end{aligned}
\]
\Needspace{25\baselineskip}
Die Reihen für $p,q,r$, die nach ganzen Potenzen von $y^{\frac14}$ fortschreiten und diese Bedingungen erfüllen, findet man, soweit man die Entwicklung ausführt, von der Form:
\Needspace{10\baselineskip}
\[
\begin{aligned}p(y)&=1+2y+2y^4+2y^9\\&\quad+.\;.+2y^{nn}+.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(y)&=1-2y+2y^4-2y^9\\&\quad+.\;.\pm2y^{nn}\mp.\;.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}r(y)&=2y^{\frac14}+2y^{\frac94}+2y^{\frac{25}4}+2y^{\frac{49}4}\\&\quad+.\;.+2y^{(n+\frac12)^2}+.\;.\;.\end{aligned}
\]

\Needspace{29\baselineskip}
\SourceLeaf{393}%
Dass das hier angedeutete Gesetz zur Bildung der Glieder allgemein gültig ist, scheint \textsc{Gauss} unter anderem auch auf folgende Weise bewiesen zu haben. Neben den entsprechenden Gleichungen, die sich auf Reihen mit zwei Argumenten beziehen und weiter unten in den Artikeln 23 und 25 ihren Platz finden werden, hat \textsc{Gauss} sich die folgende Aufzeichnung gemacht:]

\begingroup\itshape
Zur Theorie der Zerlegung der Zahlen in vier Quadrate.

Der Satz: Das Produkt zweier Summen von vier Quadraten ist selbst eine Summe von vier Quadraten, wird am einfachsten so dargestellt:

Es seien $l,m,\lambda,\mu,\lambda^{\prime},\mu^{\prime}$ sechs komplexe Zahlen, sodass $\lambda,\lambda^{\prime}$ und $\mu,\mu^{\prime}$ jeweils konjugiert sind.
Mit $\mathrm N$ bezeichne man die Norm. Dann ist
\Needspace{10\baselineskip}
\[
(\mathrm Nl+\mathrm Nm)(\mathrm N\lambda+\mathrm N\mu)
=\mathrm N(l\lambda+m\mu)+\mathrm N(l\mu^{\prime}-m\lambda^{\prime})
\]
\par\endgroup
\Needspace{20\baselineskip}
[und somit auch
\Needspace{18\baselineskip}
\[
\begin{aligned}
&\{\mathrm N(n+in_{\prime})+\mathrm N(n_{\prime\prime}+in_{\prime\prime\prime})\}
\\&\quad\{\mathrm N(1-i)+\mathrm N(1+i)\}\\
&\qquad=\mathrm N\{(n+n_{\prime}+n_{\prime\prime}-n_{\prime\prime\prime})
\\&\qquad\quad+i(-n+n_{\prime}+n_{\prime\prime}+n_{\prime\prime\prime})\}\\
&\qquad\quad+\mathrm N\{(n+n_{\prime}-n_{\prime\prime}+n_{\prime\prime\prime})
\\&\qquad\quad-i(+n-n_{\prime}+n_{\prime\prime}+n_{\prime\prime\prime})\}
\end{aligned}
\]
Hieraus lassen sich leicht die beiden folgenden Sätze ableiten. In ihnen beziehen sich verschiedene Darstellungen einer Zahl als Summe von vier Quadratzahlen auf die verschiedenen Wertesysteme der vier Wurzeln unter Berücksichtigung sowohl der Vorzeichen als auch der Reihenfolge der Wurzeln; ferner wird die Null zu den geraden Zahlen gerechnet.

\Needspace{10\baselineskip}
Ist das Vierfache einer Zahl von der Form $4k+1$ durch vier ungerade Quadratzahlen darstellbar, so ist die Zahl selbst halb so oft durch eine ungerade und drei gerade Quadratzahlen darstellbar. Umgekehrt ist, wenn eine Zahl auf die letztere Weise darstellbar ist, ihr Vierfaches doppelt so oft auf die erstere Weise darstellbar.

\Needspace{10\baselineskip}
Ist das Vierfache einer Zahl von der Form $4k+3$ durch vier ungerade Quadratzahlen darstellbar, so ist die Zahl selbst halb so oft durch eine gerade und drei ungerade Quadratzahlen darstellbar. Umgekehrt ist, wenn eine Zahl auf die letztere Weise darstellbar ist, ihr Vierfaches doppelt so oft auf die erstere Weise darstellbar.

\Needspace{21\baselineskip}
Mithilfe dieser beiden Sätze lässt sich unmittelbar beweisen, dass die obigen Reihen der Gleichung $r(y)^4=p(y)^4-q(y)^4$ genügen, und ferner durch \SourceLeaf{394}%
die wiederholte Anwendung dieser Beziehung, dass, wenn man nach dem Schema
\Needspace{10\baselineskip}
\[
p+q=2p^{\prime\prime},\quad p-q=2r^{\prime\prime},\quad(p^{\prime\prime})^4-(r^{\prime\prime})^4=(q^{\prime\prime})^4
\]
aus den Werten der Quadrate der beiden ersten Reihen, nämlich $pp$ und $qq$, als Anfangsgliedern die Glieder des Algorithmus eines arithmetisch-geometrischen Mittels für positive gerade Indizes bildet, auch
\Needspace{10\baselineskip}
\[
p^{2\mathrm n}=p(y^{2^{2n}}),\quad q^{2\mathrm n}=q(y^{2^{2n}}),\quad r^{2\mathrm n}=r(y^{2^{2n}})
\]
gilt. Durch Übergang zum Grenzwert von $n$ ergibt sich also nach Artikel 12:
\Needspace{10\baselineskip}
\[
\mathrm M(pp,qq)=1,\qquad
\frac\pi2\frac{\mathrm M(pp,qq)}{\mathrm M(pp,rr)}=-\tfrac12\log y\ ]
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{30\baselineskip}
\AGMArticle{17}
[Aus den im vorhergehenden Artikel abgeleiteten Eigenschaften der durch die dort aufgestellten Reihen definierten Funktionen $p,q,r$ folgt, dass, wenn $a,b,c$ drei Größen sind, die die Gleichung $aa=bb+cc$ erfüllen, sie in die Form
\Needspace{10\baselineskip}
\[
\begin{gathered}a=\mathrm M(a,b)\cdot(py)^2,\\[5pt] b=\mathrm M(a,b)\cdot(qy)^2,\\[5pt] c=\mathrm M(a,b)\cdot(ry)^2\end{gathered}
\]
gebracht werden können und dann $\frac{\log y}{\pi}=-\frac{\mathrm M(a,b)}{\mathrm M(a,c)}$ gelten muss. Setzt man ferner
\Needspace{10\baselineskip}
\[
\begin{gathered}a=\mathrm M(a,c)\cdot(pz)^2,\\[5pt] c=\mathrm M(a,c)\cdot(qz)^2,\\[5pt] b=\mathrm M(a,b)\cdot(rz)^2\end{gathered}
\]
so wird
\Needspace{10\baselineskip}
\[
\frac{\log z}{\pi}=-\frac{\mathrm M(a,c)}{\mathrm M(a,b)}=\frac{\pi}{\log y}.
\]
Den Satz, der sich durch die Verbindung dieser beiden Darstellungen ergibt, hat \textsc{Gauss} so ausgesprochen, dass die Funktionen
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathfrak P t&=1+2e^{-\pi t}+2e^{-4\pi t}+2e^{-9\pi t}\\&\quad+.\;.+2e^{-nn\pi t}+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathfrak Q t&=1-2e^{-\pi t}+2e^{-4\pi t}-2e^{-9\pi t}\\&\quad+.\;.\pm2e^{-nn\pi t}\mp.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\mathfrak R t&=2e^{-\frac14\pi t}+2e^{-\frac94\pi t}+2e^{-\frac{25}4\pi t}\\&\quad+.\;.+2e^{-(n+\frac12)^2\pi t}+.\;.\end{aligned}
\]
\Needspace{10\baselineskip}
den Gleichungen
\SourceLeaf{395}
\[
\begin{gathered}\mathfrak{P}t=\frac1{\surd t}\mathfrak{P}\frac1t,\\[5pt]
\mathfrak{Q}t=\frac1{\surd t}\mathfrak{R}\frac1t,\\[5pt]
\mathfrak{R}t=\frac1{\surd t}\mathfrak{Q}\frac1t\end{gathered}
\]
genügen, wobei die Vorzeichen der Quadratwurzeln so zu wählen sind, dass der Realteil positiv ist.

\Needspace{25\baselineskip}
Aus dieser und der anderen von ihm aufgezeichneten Eigenschaft derselben Funktionen, dass nämlich
\Needspace{10\baselineskip}
\[
\begin{gathered}\mathfrak{P}t=\mathfrak{Q}(t+i),\\[5pt]
\mathfrak{Q}t=\mathfrak{P}(t+i),\\[5pt]
\mathfrak{R}t=\surd i.\mathfrak{R}(t+i)\end{gathered}
\]
ist, scheint \textsc{Gauss} den folgenden Satz abgeleitet zu haben:]

\begin{itshape}
Es seien $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ ganze reelle Zahlen, $\alpha\delta-\beta\gamma=1$,
$\dfrac{\alpha t-\beta i}{\delta+\gamma ti}=t^{\prime}$.

\Needspace{35\baselineskip}
Wir unterscheiden 6 Fälle, je nachdem modulo 2
\Needspace{18\baselineskip}
\[
\begin{array}{r@{\;}c@{\quad}cccccc}
\alpha&\equiv&1&1&1&0&1&0\\
\beta&\equiv&0&1&0&1&1&1\\
\gamma&\equiv&0&0&1&1&1&1\\
\delta&\equiv&1&1&1&1&0&0
\end{array}
\]
Dann ist
\Needspace{18\baselineskip}
\[
\begin{array}{r@{\;}c@{\quad}cccccc}
h\mathfrak{P}t^{\prime}&=&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{R}t&\mathfrak{R}t&\mathfrak{Q}t&\mathfrak{P}t\\
h\mathfrak{Q}t^{\prime}&=&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{R}t&\mathfrak{R}t\\
h\mathfrak{R}t^{\prime}&=&\mathfrak{R}t&\mathfrak{R}t&\mathfrak{P}t&\mathfrak{Q}t&\mathfrak{P}t&\mathfrak{Q}t
\end{array}
\]
\Needspace{10\baselineskip}
\[
h=\surd i^\lambda(\delta+\gamma ti)
\]
\end{itshape}

[Dabei hat $\lambda$ für die Faktoren der drei Funktionen $\mathfrak{P},\allowbreak \mathfrak{Q},\allowbreak \mathfrak{R}$ im Allgemeinen verschiedene Werte.]

\begin{itshape}
\Needspace{24\baselineskip}
Ist hier $t=\dfrac{\surd d+bi}{a}$, $t^{\prime}=\dfrac{\surd d+b^{\prime}i}{a^{\prime}}$,
$-d=bb-ac=b^{\prime}b^{\prime}-a^{\prime}c^{\prime}$, so geht die Form $(a,\allowbreak b,\allowbreak c)$ in $(a^{\prime},\allowbreak b^{\prime},\allowbreak c^{\prime})$ über, und zwar durch die Transformation
$\left(\begin{smallmatrix}\delta,\allowbreak &-\beta\\-\gamma,\allowbreak &\alpha\end{smallmatrix}\right)$.

\Needspace{14\baselineskip}
Zusammenhang zwischen den Formen mit dem negativen Determinanten $-p$ und den summatorischen Funktionen.

Sind nämlich die Formen $(a,\allowbreak b,\allowbreak c)$ $(A,\allowbreak B,\allowbreak C)$ äquivalent, so ist die Funktion $f$ zu betrachten, für die $ft\equiv fu$ gilt, sowohl wenn $\dfrac{t-u}{i}$ eine ganze Zahl ist, als auch wenn
$t=\dfrac1u$.
\par
Jeder Klasse entspricht dann ein bestimmter Wert von $f\dfrac{\surd p+bi}{a}$.
\end{itshape}

\SourceLeaf{396}
\Needspace{34\baselineskip}
\AGMArticle{18}

[Mit dem Algorithmus des arithmetisch-geometrischen Mittels hat \textsc{Gauss} einen anderen verbunden, der ebenfalls wie jener von zwei gegebenen Größen ausgeht, die hier $\alpha$ und $\beta$ heißen sollen. Er kann auf eine Form gebracht werden, die viele Analogien zu jenem erkennen lässt, wenn nämlich
\Needspace{10\baselineskip}
\[
\begin{aligned}
4a^{\prime}a^{\prime}&=(a+b)^2,\quad b^{\prime}b^{\prime}=ab,\quad\text{usw.}\\
4\alpha^{\prime}\alpha^{\prime}&=(\alpha+\beta)^2,\quad\beta^{\prime}\beta^{\prime}=\alpha\beta,\quad\text{usw.}
\end{aligned}
\]
gesetzt wird. Ebenso wie die bisherigen Untersuchungen durch Einführung der die Gleichung $aa=bb+cc$ erfüllenden Größe $c$ erheblich übersichtlicher wurden, erreicht man hier eine entsprechende Vereinfachung der Formeln, wenn man $\gamma$ durch die Gleichung $\alpha\alpha=\beta\beta+\gamma\gamma$ und $\delta$ durch
\Needspace{10\baselineskip}
\[
\begin{aligned}bc(b\gamma-c\beta)&=ca(a\gamma-c\alpha)\\&=ab(b\alpha-a\beta)\\&=abc\delta\end{aligned}
\]
sowie $\gamma^{\mathrm n}$, $\delta^{\mathrm n}$ durch dieselben Gleichungen einführt, nachdem allen Zeichen der Index $n$ gegeben wurde. Von den zwischen diesen Größen bestehenden Beziehungen werden die folgenden bei der Untersuchung dieses Algorithmus vielfach verwendet:
\Needspace{26\baselineskip}
\[
\begin{gathered}\frac{\alpha+\beta}{a+b}=\frac{\gamma-\delta}{c},\\[5pt]
\frac{\alpha-\beta}{a-b}=\frac{\gamma+\delta}{c},\\[5pt]
\frac{\alpha+\gamma}{a+c}=\frac{\beta+\delta}{b},\\[5pt]
\frac{\alpha-\gamma}{a-c}=\frac{\beta-\delta}{c},\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{aligned}
\alpha^{\prime}&=\frac1{a^{\prime}}\left(\frac{\alpha+\beta}{2}\right)^2
=\frac1{c^{\prime}}\left(\frac{\gamma-\delta}{2}\right)^2,\quad
\beta^{\prime}=\frac1{b^{\prime}}\alpha\beta\\
\gamma^{\prime}&=\frac1{c^{\prime}}\left(\frac{\alpha-\beta}{2}\right)^2
=\frac1{a^{\prime}}\left(\frac{\gamma+\delta}{2}\right)^2,\quad
\delta^{\prime}=\frac1{b^{\prime}}\gamma\delta
\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\alpha\alpha+\delta\delta&=\beta\beta+\gamma\gamma
\\&=\frac ab(\alpha\beta+\gamma\delta)\\&=\frac ac(\alpha\gamma-\beta\delta)
\\&=a(\alpha^{\prime}+\gamma^{\prime})\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\alpha\alpha-\gamma\gamma&=\beta\beta-\delta\delta
\\&=\frac bc(\beta\gamma-\alpha\delta)\\&=\frac ba(\alpha\beta-\gamma\delta)
\\&=b(\alpha^{\prime}-\gamma^{\prime})\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\alpha\alpha-\beta\beta&=\gamma\gamma-\delta\delta
\\&=\frac ca(\alpha\gamma+\beta\delta)\\&=\frac cb(\beta\gamma+\alpha\delta)
\\&=2c\surd{\alpha^{\prime}\gamma^{\prime}}\end{aligned}
\]
\Needspace{18\baselineskip}
Die Grenzwerte der Glieder in den sieben Folgen von Größen $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ lassen sich auf diese vier zurückführen:

\SourceLeaf{397}
\Needspace{10\baselineskip}
\[
k=\mathrm M(a,b)=\lim a^{\mathrm n}=\lim b^{\mathrm n}
\]
\Needspace{26\baselineskip}
\[
\begin{aligned}
\surd y&=e^{-\frac\pi2\frac{\mathrm M(a,b)}{\mathrm M(a,c)}}
=\lim{}^{2^n}\!\surd{\frac{c^{\mathrm n}}{4a^{\mathrm n}}}\\
&=\frac{c}{4a}\cdot\frac a{a^{\prime}}\cdot\surd{\frac{a^{\prime}}{a^{\prime\prime}}}
\cdot{}^{2^2}\!\surd{\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}}\\&\quad\cdot{}^{2^3}\!\surd{\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}}
.\;.{}^{2^{n-1}}\!\surd{\frac{a^{\mathrm n-1}}{a^{\mathrm n}}}.\;.
\end{aligned}
\]
\Needspace{26\baselineskip}
\[
\begin{aligned}
\frac xk&=\lim{}^{2^n}\!\surd{\frac{\alpha^{\mathrm n}}{k}}
=\lim{}^{2^n}\!\surd{\frac{\beta^{\mathrm n}}{k}}\\
&=\frac\beta b\cdot\surd{\frac ba\frac\alpha\beta}
\cdot{}^{2^2}\!\surd{\frac{b^{\prime}}{a^{\prime}}\frac{\alpha^{\prime}}{\beta^{\prime}}}
\\&\quad\cdot{}^{2^3}\!\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}\frac{\alpha^{\prime\prime}}{\beta^{\prime\prime}}}
.\;.\;.{}^{2^n}\!\surd{\frac{b^{\mathrm n-1}}{a^{\mathrm n-1}}\frac{\alpha^{\mathrm n-1}}{\beta^{\mathrm n-1}}}.\;.
\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\frac xk\surd y.\eta^{\pm1}
=\lim{}^{2^{n-1}}\!\surd{\left[\surd{\frac{\gamma^{\mathrm n}}{4k}}\pm\surd{\frac{\delta^{\mathrm n}}{4k}}\right]}
\]
\Needspace{18\baselineskip}
Wenn $\alpha$ und $\beta$ sowie alle Größen $a^{\mathrm n}$, $b^{\mathrm n}$ positiv sind, nehmen
$\dfrac{a^{\mathrm n}}{b^{\mathrm n}}$ und $\dfrac{a^{\mathrm n}a^{\mathrm n}}{b^{\mathrm n}\beta^{\mathrm n}}$ von den Werten
$\dfrac{a^{\prime}}{b^{\prime}}$ und $\dfrac{a^{\prime}a^{\prime}}{b^{\prime}\beta^{\prime}}$ beständig bis auf eins ab;
die vorstehenden Ausdrücke ergeben also einen bestimmten Wert für $x$.
Dasselbe folgt für $\eta$, wenn $\gamma$, $\delta$ und alle $c^{\mathrm n}$ und $b^{\mathrm n}$ positiv sind, aus
\Needspace{26\baselineskip}
\[
\begin{aligned}
\frac xk y^{\frac12}\eta&=\lim{}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{k}}
=\lim{}^{2^n}\!\surd{\frac{\delta^{\mathrm n}}{k}}\\
&=\frac\delta b\cdot\surd{\frac ba\frac\gamma\delta}
\cdot{}^{2^2}\!\surd{\frac{b^{\prime}}{a^{\prime}}\frac{\gamma^{\prime}}{\delta^{\prime}}}
\\&\quad\cdot{}^{2^3}\!\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}\frac{\gamma^{\prime\prime}}{\delta^{\prime\prime}}}
.\;.\;.{}^{2^n}\!\surd{\frac{b^{\mathrm n-1}}{a^{\mathrm n-1}}\frac{\gamma^{\mathrm n-1}}{\delta^{\mathrm n-1}}}.\;.\;.
\end{aligned}
\]
\Needspace{25\baselineskip}
wenn aber $\delta$ negativ ist, aus der von \textsc{Gauss} verwendeten Substitution
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta}{\gamma}}
=\mathrm{tang}\,U\cdot\surd{\frac ab}
=\mathrm{tang}\,V\cdot\surd{\frac ba}
\\=\surd{(\mathrm{tang}\,U\cdot\mathrm{tang}\,V)}
=\mathrm{tang}\,U^{\prime}\\
U+V=2V^{\prime}
\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta^{\prime}}{\gamma^{\prime}}}
=\mathrm{tang}\,2U^{\prime}\cdot\surd{\frac{a^{\prime}}{b^{\prime}}}
=\mathrm{tang}\,2V^{\prime}\cdot\surd{\frac{b^{\prime}}{a^{\prime}}}
\\=\surd{(\mathrm{tang}\,2U^{\prime}\cdot\mathrm{tang}\,2V^{\prime})}
=\mathrm{tang}\,2U^{\prime\prime}\\
U^{\prime}+V^{\prime}=2V^{\prime\prime}
\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta^{\prime\prime}}{\gamma^{\prime\prime}}}
=\mathrm{tang}\,4U^{\prime\prime}\cdot\surd{\frac{a^{\prime\prime}}{b^{\prime\prime}}}
=\mathrm{tang}\,4V^{\prime\prime}\cdot\surd{\frac{b^{\prime\prime}}{a^{\prime\prime}}}
\\=\surd{(\mathrm{tang}\,4U^{\prime\prime}\cdot\mathrm{tang}\,4V^{\prime\prime})}
=\mathrm{tang}\,4U^{\prime\prime\prime}\\
U^{\prime\prime}+V^{\prime\prime}=2V^{\prime\prime\prime}
\end{gathered}
\]
\Needspace{26\baselineskip}
\[
\begin{gathered}
\surd{\frac{-\delta^{\mathrm n}}{\gamma^{\mathrm n}}}
=\mathrm{tang}\,2^nU^{\mathrm n}\cdot\surd{\frac{a^{\mathrm n}}{b^{\mathrm n}}}
=\mathrm{tang}\,2^nV^{\mathrm n}\cdot\surd{\frac{b^{\mathrm n}}{a^{\mathrm n}}}
\\=\surd{(\mathrm{tang}\,2^nU^{\mathrm n}\cdot\mathrm{tang}\,2^nV^{\mathrm n})}
=\mathrm{tang}\,2^nU^{\mathrm n+1}\\
U^{\mathrm n}+V^{\mathrm n}=2V^{\mathrm n+1}
\end{gathered}
\]
weil dann
\Needspace{32\baselineskip}
\[
\begin{aligned}
\sin U^2&=\frac bc\frac{-\delta}{\alpha},\\[4pt]&\quad
\cos U^2=\frac ac\frac\gamma\alpha,\\[4pt]&\quad
aa\sin U^2+bb\cos U^2=ab\frac\beta\alpha\\[4pt]
\sin V^2&=\frac ac\frac{-\delta}{\beta},\\[4pt]&\quad
\cos V^2=\frac bc\frac\gamma\beta,\\[4pt]&\quad
aa\cos V^2+bb\sin V^2=ab\frac\alpha\beta
\end{aligned}
\]
ist und diese Gleichungen auch gelten, wenn $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n},\allowbreak \alpha^{\mathrm n},\allowbreak \beta^{\mathrm n},\allowbreak \gamma^{\mathrm n},\allowbreak \delta^{\mathrm n},\allowbreak 2^nU^{\mathrm n},\allowbreak 2^nV^{\mathrm n}$
statt $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak U,\allowbreak V$ gesetzt werden, sodass sich
\Needspace{10\baselineskip}
\[
\eta^{\pm\frac12}
=\lim e^{\pm iU^{\mathrm n}}=\lim e^{\pm iV^{\mathrm n}}=e^{\pm iu}
\]
ergibt.

\SourceLeaf{398}
\Needspace{24\baselineskip}
Für $\delta=0$ verschwinden alle $\delta^{\mathrm n}$, und es wird
\Needspace{26\baselineskip}
\[
\begin{gathered}\frac\alpha a=\frac\beta b=\frac\gamma c=.\;.
\\={}^{2^n}\!\surd{\frac{\alpha^{\mathrm n}}{a^{\mathrm n}}}
={}^{2^n}\!\surd{\frac{\beta^{\mathrm n}}{b^{\mathrm n}}}
={}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{c^{\mathrm n}}}=\frac xk,\\[5pt]
{}^{2^n}\!\surd{\frac{\gamma^{\mathrm n}}{\alpha^{\mathrm n}}\frac{a^{\mathrm n}}{c^{\mathrm n}}}=\eta=1,\\[5pt] u=0\end{gathered}
\]
\Needspace{25\baselineskip}
Vergleicht man die Grenzwerte $k,\allowbreak y,\allowbreak x,\allowbreak \eta,\allowbreak u$, zu denen man gelangt, wenn man bei der Bildung des kombinierten Algorithmus von den Größen $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$ ausgegangen ist, mit den Grenzwerten $k^{\prime},\allowbreak y^{\prime},\allowbreak x^{\prime},\allowbreak \eta^{\prime},\allowbreak u^{\prime}$, zu denen man gelangte, wenn man bei einem solchen Algorithmus von den bestimmten zuvor erhaltenen Größen $a^{\prime},\allowbreak b^{\prime},\allowbreak \alpha^{\prime},\allowbreak \beta^{\prime}$ als Anfangsgliedern ausginge, so erkennt man unmittelbar, dass
\Needspace{18\baselineskip}
\[
\begin{gathered}k^{\prime}=k,\\[5pt] y^{\prime}=yy,\\[5pt]\frac{x^{\prime}}{k^{\prime}}=\frac{xx}{kk},\\[5pt]
\eta^{\prime}=\eta\eta,\\[5pt] u^{\prime}=2u\end{gathered}
\]
gelten muss und dass die nach diesem Gesetz gebildeten Gleichungen die den $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak \alpha^{\mathrm n},\allowbreak \beta^{\mathrm n}$ entsprechenden Grenzwerte $k^{\mathrm n},\allowbreak y^{\mathrm n},\allowbreak x^{\mathrm n},\allowbreak \eta^{\mathrm n},\allowbreak u^{\mathrm n}$ ergeben.

\Needspace{25\baselineskip}
Aus den Gleichungen von der Form:
\Needspace{18\baselineskip}
\[
\begin{gathered}\frac{c^{\prime}}{a^{\prime}}=\frac{a-b}{a+b},\\[5pt]
\frac{c^{\prime}}{a^{\prime}}\frac{\gamma^{\prime}}{\alpha^{\prime}}=\left(\frac{\alpha-\beta}{\alpha+\beta}\right)^2,\\[5pt]
\frac{c^{\prime}}{a^{\prime}}\frac{\alpha^{\prime}}{\gamma^{\prime}}=\left(\frac{\gamma-\delta}{\gamma+\delta}\right)^2\end{gathered}
\]
folgt, dass, wenn alle Glieder des Algorithmus positiv werden, $y$, $y\eta$ und
$\dfrac1\eta$ kleiner als eins sind.

\Needspace{28\baselineskip}
Die von \textsc{Gauss} angegebene Methode zur Bestimmung des Grenzwerts für
$U^{\mathrm n}$ und $V^{\mathrm n}$ sowie die Bestimmung von $\dfrac xk$ mithilfe jener Winkel führt bei Zahlenrechnungen sehr rasch zum Ziel. Weniger bequem für Zahlenrechnungen sind die obigen Formeln zur Bestimmung eines reellen $\eta$ und des zugehörigen $\dfrac xk$. Dieser Umstand wird der Anlass gewesen sein, dass \textsc{Gauss} den Algorithmus:]
\Needspace{10\baselineskip}
\[
\begin{aligned}
A^{\prime}&=\frac{A+B}{2},\quad B^{\prime}=\frac{2ABa^{\prime}}{b^{\prime}(A+B)}\\
A^{\prime\prime}&=\frac{A^{\prime}+B^{\prime}}{2},\quad B^{\prime\prime}=\frac{2A^{\prime}B^{\prime}a^{\prime\prime}}{b^{\prime}(A^{\prime}+B^{\prime})}
\end{aligned}
\]
usw. [mit dem Grenzwert]
\Needspace{10\baselineskip}
\[
\begin{aligned}\frac Hk&=\frac Bb\surd{\frac{bA}{aB}}
\cdot{}^{4}\!\surd{\frac{b^{\prime}A^{\prime}}{a^{\prime}B^{\prime}}}
\\&\quad\cdot{}^{8}\!\surd{\frac{b^{\prime\prime}A^{\prime\prime}}{a^{\prime\prime}B^{\prime\prime}}}
\cdot{}^{16}\!\surd{\frac{b^{\prime\prime\prime}A^{\prime\prime\prime}}{a^{\prime\prime\prime}B^{\prime\prime\prime}}}.\;.\end{aligned}
\]
\Needspace{25\baselineskip}
[aufgestellt hat, der sich auf den obigen zurückführen lässt, wenn man
$A=\alpha$, $B=\beta$ setzt, weil dann
\SourceLeaf{399}
\Needspace{26\baselineskip}
\[
\begin{gathered}A^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\alpha^{\mathrm n}}{\beta^{\mathrm n}}}\cdot\surd{\alpha\beta},\\[9pt]
B^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\beta_{\mathrm n}}{\alpha^{\mathrm n}}}\cdot\surd{\alpha\beta},\\[9pt] H=x\end{gathered}
\]
wird. Die Bestimmung eines reellen $\eta$ ist in den Aufzeichnungen von \textsc{Gauss} durch eine Lücke unvollendet geblieben. Sie ergibt sich aber, wenn man aus $C=\gamma$ und $D=\delta$ denselben Algorithmus wie eben aus $A$ und $B$ bildet; denn dann sind:
\Needspace{26\baselineskip}
\[
\begin{gathered}
C^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\gamma^{\mathrm n}}{\delta^{\mathrm n}}}\surd{\gamma\delta},\\[7pt]
D^{\mathrm n}=\dfrac{b^{\mathrm n+1}}{b^{\prime}}\surd{\dfrac{\delta^{\mathrm n}}{\gamma^{\mathrm n}}}\surd{\gamma\delta}\\
\begin{aligned}\dfrac{H}{k}y^{\frac12}\eta&=\dfrac{D}{b}\cdot\surd{\dfrac{bC}{aD}}\cdot
{}^{4}\!\surd{\dfrac{b^{\prime}C^{\prime}}{a^{\prime}D^{\prime}}}\\&\quad\cdot{}^{8}\!\surd{\dfrac{b^{\prime\prime}C^{\prime\prime}}{a^{\prime\prime}D^{\prime\prime}}}\cdot
{}^{16}\!\surd{\dfrac{b^{\prime\prime\prime}C^{\prime\prime\prime}}{a^{\prime\prime\prime}D^{\prime\prime\prime}}}.\;.\;.\end{aligned}\end{gathered}
\]
und diese Größen $C,\allowbreak D$ nähern sich rasch dem Wert $\frac{k}{b^{\prime}}\surd{\gamma\delta}$, während $\gamma^{\mathrm n}$ und $\delta^{\mathrm n}$ zugleich entweder erheblich wachsen oder abnehmen, sobald $\frac{x}{k}y^{\frac12}\eta$ von eins abweicht.]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{28\baselineskip}
\AGMArticle{19}

[Die Beziehungen zwischen den Differentialen der zu untersuchenden Größen sind besonders einfach, wenn $a$ und $b$ unverändert bleiben; dann ergibt sich unmittelbar aus den Bedingungsgleichungen zwischen Gliedern mit gleichem Index, dass der Ausdruck
$\frac{1}{2^n}\frac{1}{b^{\mathrm n}}\surd{\frac{\beta^{\mathrm n}\delta_{\mathrm n}}{\alpha^{\mathrm n}\gamma^{\mathrm n}}}\cdot\mathrm{d}\log\frac{\delta^{\mathrm n}}{\beta^{\mathrm n}}$
seinen Wert nicht ändert, wenn darin der Reihe nach $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ statt $\beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak \alpha$ eingesetzt werden. Die beiden so erhaltenen Ausdrücke lassen sich zu einem dem ersten entsprechenden Ausdruck für den Index $n+1$ vereinigen; der Wert dieses Ausdrucks ist also auch vom Index $n$ unabhängig. Durch den Übergang zum Grenzwert und den Vergleich mit den Differentialen der auf verschiedene Weise gebildeten Quotienten ergibt sich
\Needspace{24\baselineskip}
\[
\begin{aligned}\dfrac{1}{k}\mathrm{d}\log\eta
&=\dfrac{1}{a}\surd{\dfrac{\alpha\delta}{\beta\gamma}}\cdot\mathrm{d}\log\dfrac{\delta}{\alpha}
\\[7pt]&=\dfrac{1}{b}\surd{\dfrac{\beta\delta}{\alpha\gamma}}\cdot\mathrm{d}\log\dfrac{\delta}{\beta}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\gamma\delta}{\alpha\beta}}\cdot\mathrm{d}\log\dfrac{\delta}{\gamma}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\delta^{\prime}}{\beta^{\prime}}}\cdot\mathrm{d}\log\dfrac{\delta\delta}{\delta^{\prime}}
\\[7pt]&=\dfrac{1}{a}\surd{\dfrac{\beta\gamma}{\alpha\delta}}\cdot\mathrm{d}\log\dfrac{\gamma}{\beta}
\\[7pt]&=\dfrac{1}{b}\surd{\dfrac{\alpha\gamma}{\beta\delta}}\cdot\mathrm{d}\log\dfrac{\gamma}{\alpha}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\alpha\beta}{\gamma\delta}}\cdot\mathrm{d}\log\dfrac{\alpha}{\beta}
\\[7pt]&=\dfrac{1}{c}\surd{\dfrac{\beta^{\prime}}{\delta^{\prime}}}\cdot\mathrm{d}\log\dfrac{\beta^{\prime}}{\beta\beta}\end{aligned}
\]
\Needspace{16\baselineskip}
eine Beziehung, die also immer gilt, wenn die Indizes von $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak \eta$ um gleich viele Einheiten erhöht werden. Hieraus folgt der von \textsc{Gauss} aufgezeichnete Satz:]
\Needspace{12\baselineskip}
\[
\begin{aligned}\int\dfrac{\mathrm{d}U}{\surd{(aa\sin U^2+bb\cos U^2)}}
&=\int\dfrac{\mathrm{d}V}{\surd{(aa\cos V^2+bb\sin V^2)}}\\[6pt]&=\dfrac{u}{k}\end{aligned}
\]

\Needspace{22\baselineskip}
\SourceLeaf{400}
[Mithilfe der Gleichung für $\mathrm{d}\log\frac{\beta^{\prime}}{\beta\beta}$ lassen sich durch ihre wiederholte Anwendung unmittelbar die Reihen für die Differentiale der einzelnen Größen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ aufstellen; für ein negatives $\delta$ entsteht:
\Needspace{22\baselineskip}
\[
\begin{aligned}\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\alpha}{x}}{\mathrm{d}u}+2c^{\prime}\sin 2V^{\prime}
&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\beta}{x}}{\mathrm{d}u}
\\[7pt]&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\gamma}{x}}{\mathrm{d}u}+a\dfrac{\sin V}{\cos U}
\\[7pt]&=\dfrac{k}{2}\dfrac{\mathrm{d}\log\dfrac{\delta}{x}}{\mathrm{d}u}-b\dfrac{\cos V}{\sin U}
\\[7pt]&=c^{\prime}\sin 2V^{\prime}+c^{\prime\prime}\sin 2^2V^{\prime\prime}+c^{\prime\prime\prime}\sin 2^3V^{\prime\prime\prime}+.\;.\;.\text{]}\end{aligned}
\]

\Needspace{24\baselineskip}
\AGMArticle{20}

[Die Differentiale zweiter Ordnung, die sich auf die Größe $\eta$ als einzige unabhängige Variable beziehen, lassen sich unmittelbar durch Differentiation der Differentialgleichung erster Ordnung herleiten. Die Bestimmung ihrer Werte lässt sich so darstellen, dass die Ausdrücke von der Form
\Needspace{12\baselineskip}
\[
\dfrac{\mathrm{d}}{\mathrm{d}\log\eta}
\left[\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}\right]
+\tfrac12\dfrac{\mathrm{d}\log\dfrac{\alpha\beta}{\gamma\delta}}{\mathrm{d}\log\eta}
\cdot\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}
\]
für die mit einem beliebigen gemeinsamen Index versehenen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ verschwinden, in welcher Reihenfolge $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ auch darin eingesetzt werden. Multipliziert man Zähler und Nenner innerhalb des zweimal zu differenzierenden Logarithmus mit $\beta$, ersetzt $\alpha\beta$ durch $b^{\prime}\beta^{\prime}$ und die Ableitungen erster Ordnung durch ihre Werte, so erhält man für zwei aufeinanderfolgende Indizes:
\Needspace{12\baselineskip}
\[
\dfrac{\mathrm{dd}\log\dfrac{\beta^{\prime}}{\beta\beta}}{(\mathrm{d}\log\eta)^2}
+2\dfrac{a^{\prime}c^{\prime}}{kk}\dfrac{\delta^{\prime}}{\beta^{\prime}}
-2\dfrac{ac}{kk}\dfrac{\delta}{\beta}-\tfrac12\dfrac{cc}{kk}=0
\]
\Needspace{24\baselineskip}
und hieraus durch wiederholte Anwendung dieser Gleichung und mithilfe der in Artikel 13 für $\mathrm{d}\log\mathrm{M}(a,\allowbreak b)$ gefundenen Reihe die Gleichung
\Needspace{22\baselineskip}
\[
\begin{aligned}\dfrac{\mathrm{d}\log\dfrac{b}{k}}{\mathrm{d}\log y}
&=\dfrac{\mathrm{dd}\log\dfrac{\alpha}{x}}{(\mathrm{d}\log\eta)^2}-\tfrac12\dfrac{ac}{kk}\dfrac{\gamma}{\alpha}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\beta}{x}}{(\mathrm{d}\log\eta)^2}+\tfrac12\dfrac{ac}{kk}\dfrac{\delta}{\beta}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\gamma}{x}}{(\mathrm{d}\log\eta)^2}-\tfrac12\dfrac{ac}{kk}\dfrac{\alpha}{\gamma}
\\[7pt]&=\dfrac{\mathrm{dd}\log\dfrac{\delta}{x}}{(\mathrm{d}\log\eta)^2}+\tfrac12\dfrac{ac}{kk}\dfrac{\beta}{\delta}\end{aligned}
\]
die gültig bleibt, wenn $a,\allowbreak b,\allowbreak c,\allowbreak \alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ mit einem beliebigen gemeinsamen, von null verschiedenen Index versehen werden.

\Needspace{16\baselineskip}
\SourceLeaf{401}
Durch die Verbindung dieses Ergebnisses mit der im vorhergehenden Artikel gefundenen Entwicklung von $\mathrm{d}\log\frac{\alpha}{x}$ ergibt sich die von \textsc{Gauss} gefundene Auswertung des Integrals:]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\int\surd{(aa\sin U^2+bb\cos U^2)}\,\mathrm{d}U
\\[7pt]&=\int\dfrac{aabb\,\mathrm{d}V}{(aa\cos V^2+bb\sin V^2)^{\frac32}}\\
&=\dfrac{u}{k}\{a^{\prime}a^{\prime}-2c^{\prime\prime}c^{\prime\prime}-4c^{\prime\prime\prime}c^{\prime\prime\prime}-8c^{\prime\prime\prime\prime}c^{\prime\prime\prime\prime}-.\;.\}\\
&\quad+c^{\prime}\sin 2V^{\prime}-c^{\prime\prime}\sin 4V^{\prime\prime}\\&\quad-c^{\prime\prime\prime}\sin 8V^{\prime\prime\prime}-c^{\prime\prime\prime\prime}\sin 16V^{\prime\prime\prime\prime}-.\;.\;.\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{28\baselineskip}
\AGMArticle{21}

[Bildet man die Gleichungen zwischen den Ableitungen von $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ nach der Größe $y$ als unabhängiger Variablen, so müssen dieselben Koeffizienten dieser Ableitungen entstehen wie in den Gleichungen für die Differentiale nach $\eta$. Da sich die letzteren Gleichungen so darstellen lassen, dass die Verhältnisse zwischen den Ableitungen von Quotienten bestimmt werden, müssen die genannten Koeffizienten auch zu diesen Ableitungen umgekehrt proportional sein. Ersetzt man sie durch deren Kehrwerte, so erkennt man, dass auch die übrigen Glieder jener Gleichungen durch solche Ableitungen dargestellt werden können, und zwar so, dass der Ausdruck von der Form
\Needspace{10\baselineskip}
\[
\dfrac{\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\beta}}{\mathrm{d}\log y}\right]}
{\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\beta}}{\mathrm{d}\log\eta}\right]}
-\tfrac12\dfrac{\mathrm{d}\log\dfrac{\alpha\beta}{xx}}{\mathrm{d}\log\eta}
\]
für einen beliebigen gemeinsamen Index der Zeichen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ seinen Wert nicht ändert, in welcher Reihenfolge die Größen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ auch miteinander vertauscht werden. Vergleicht man diesen Ausdruck, der sich auf $\frac{\delta}{\beta},\allowbreak \frac{\alpha\gamma}{xx},\allowbreak \eta,\allowbreak y$ bezieht, mit demjenigen für $\frac{\delta^{\prime}}{\beta^{\prime}}=\frac{\gamma\delta}{\alpha\beta},\allowbreak \frac{\alpha^{\prime}\gamma^{\prime}}{x^{\prime}x^{\prime}},\allowbreak \eta^{\prime}=\eta\eta,\allowbreak y^{\prime}=yy$ und beachtet, dass nach Artikel 19
\Needspace{14\baselineskip}
\[
\begin{gathered}\left[\dfrac{\mathrm{d}\log\dfrac{\alpha}{\beta}}{\mathrm{d}\log\eta}\right]^2
=\dfrac{\mathrm{d}\log\dfrac{\gamma^{\prime}}{\beta^{\prime}}}{\mathrm{d}\log\eta}\cdot
\dfrac{\mathrm{d}\log\dfrac{\alpha^{\prime}}{\beta^{\prime}}}{\mathrm{d}\log\eta},\\[9pt]
\left[\dfrac{\mathrm{d}\log\dfrac{\delta}{\gamma}}{\mathrm{d}\log\eta}\right]^2
=\dfrac{\mathrm{d}\log\dfrac{\delta^{\prime}}{\alpha^{\prime}}}{\mathrm{d}\log\eta}\cdot
\dfrac{\mathrm{d}\log\dfrac{\delta^{\prime}}{\gamma^{\prime}}}{\mathrm{d}\log\eta}\end{gathered}
\]
gilt, so ergibt sich, dass der Wert jenes Ausdrucks auch vom Index der Zeichen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ unabhängig und, wie aus den Grenzwerten folgt, gleich null sein muss.
\Needspace{22\baselineskip}
\SourceLeaf{402}

Um die Ableitung nach $y$ jeder einzelnen der vier Größen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ zu bestimmen, wird es zunächst erforderlich sein, jenen Ausdruck so umzuformen, dass er nur zwei der Größen enthält. Dies kann zum Beispiel mithilfe der im vorhergehenden Artikel bestimmten, nach $\eta$ genommenen zweiten Ableitungen der Quotienten geschehen, sodass alle Ausdrücke
\Needspace{12\baselineskip}
\[
\begin{aligned}&\dfrac{\mathrm d\log\dfrac{\alpha}{\beta}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\log\dfrac{\alpha}{\beta}}{(\mathrm d\log\eta)^2}
\\[8pt]&{}-\dfrac12\dfrac{\mathrm d\log\dfrac{\alpha\beta}{xx}}{\mathrm d\log\eta}
\cdot\dfrac{\mathrm d\log\dfrac{\alpha}{\beta}}{\mathrm d\log\eta}\end{aligned}
\]
verschwinden, in welcher Reihenfolge $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ auch miteinander vertauscht werden und welcher gemeinsame Index ihnen und den Zeichen $y,\allowbreak x,\allowbreak \eta$ gegeben wird. Ersetzt man $\frac{\alpha}{\beta}$ durch $\frac{b^{\prime}\beta^{\prime}}{\beta\beta}$, $\alpha\beta$ durch $b^{\prime}\beta^{\prime}$ und nach dem vorhergehenden Artikel
\Needspace{14\baselineskip}
\[
\begin{gathered}\dfrac{\mathrm d\log\dfrac{b^{\prime}}{k}}{2\mathrm d\log y}
\quad\text{durch}\\[9pt]
\dfrac{\mathrm d\mathrm d\log\dfrac{\beta^{\prime}}{x}}{(2\mathrm d\log\eta)^2}
+\dfrac12\left[\dfrac{\mathrm d\log\dfrac{\beta\beta}{\beta^{\prime}}}{\mathrm d\log\eta}\right]^2\end{gathered}
\]
so erkennt man, dass der Ausdruck
\Needspace{12\baselineskip}
\[
\begin{aligned}&\dfrac{\mathrm d\log\dfrac{\beta}{x}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\log\dfrac{\beta}{x}}{(\mathrm d\log\eta)^2}
\\[8pt]&{}-\dfrac12\left[\dfrac{\mathrm d\log\dfrac{\beta}{x}}{\mathrm d\log\eta}\right]^2\end{aligned}
\]
seinem Wert nach unverändert bleibt, nicht nur, wie eben gefunden, wenn $\beta$ mit $\alpha$ oder $\gamma$ oder $\delta$ vertauscht wird, sondern auch, wenn diesen Größen zugleich mit $y,\allowbreak x,\allowbreak \eta$ ein beliebiger gemeinsamer Index gegeben wird. Für einen beständig wachsenden Index verschwindet der Wert des Ausdrucks, und durch Multiplikation mit $\frac12\surd {\frac{\beta}{x}}$ entsteht demnach
\Needspace{10\baselineskip}
\[
\dfrac{\mathrm d\surd {\dfrac{\alpha}{x}}}{\mathrm d\log y}
-\dfrac{\mathrm d\mathrm d\surd {\dfrac{\alpha}{x}}}{(\mathrm d\log\eta)^2}=0
\]
als partielle Differentialgleichung für jede der Größen $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$.]

\Needspace{26\baselineskip}
\AGMArticle{22}
[Die Werte aller Glieder des Algorithmus hängen von vier Größen ab. Als solche dürfen $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$ angenommen werden, aber auch $k,\allowbreak y,\allowbreak x,\allowbreak \eta$, weil diese sich unabhängig voneinander ändern können. Sämtliche Gleichungen zwischen den Gliedern der Folgen lassen sich so darstellen, dass sie sowohl in Bezug auf $a,\allowbreak b,\allowbreak c,\allowbreak .\;. a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n},\allowbreak k$ als auch in Bezug auf

\SourceLeaf{403}

\Needspace{10\baselineskip}
\[
\begin{gathered}\dfrac{\alpha}{k},\ \dfrac{\beta}{k},\ \dfrac{\gamma}{k},\ \dfrac{\delta}{k}\ .\;.\;.\\[8pt]\
{}^{2^n}\!\surd {\dfrac{\alpha^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\beta^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\gamma^{\mathrm n}}{k}},\
{}^{2^n}\!\surd {\dfrac{\delta^{\mathrm n}}{k}},\ \dfrac{x}{k}\end{gathered}
\]
homogen sind. Die Verhältnisse zwischen den letzteren hängen also nicht von $k$ und $x$, sondern allein von $y$ und $\eta$ ab; wir können also
\Needspace{14\baselineskip}
\[
\begin{gathered}\alpha=x P(y,\eta)^2,\\[5pt]
\beta=x Q(y,\eta)^2,\\[5pt]
\gamma=x R(y,\eta)^2,\\[5pt]
\delta=x S(y,\eta)^2\end{gathered}
\]
setzen. Aus den Betrachtungen in Artikel 18 folgt dann, dass diese Funktionen $P,\allowbreak \ Q,\allowbreak \ R,\allowbreak \ S$ dieselben bleiben, wenn $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta,\allowbreak x,\allowbreak y,\allowbreak \eta$ mit einem beliebigen Index versehen werden. \Needspace{16\baselineskip}
Aus demselben Artikel folgt auch, mit der in Artikel 15 verwendeten Bezeichnung, für die mit einem gleichen Index versehenen $a,\allowbreak b. c,\allowbreak y$
\[
\begin{aligned}
P(y,1)&=py=\surd {\dfrac ak}=\surd {\dfrac a{\mathrm M(a,b)}}\\
Q(y,1)&=qy=\surd {\dfrac bk}\\
R(y,1)&=ry=\surd {\dfrac ck}\\
S(y,1)&=0
\end{aligned}
\]
ferner als Gleichungen, die denjenigen entsprechen, durch die die Größen $\gamma$ und $\delta$ bestimmt wurden:
\Needspace{24\baselineskip}
\[
\begin{gathered}
qqrr(qqRR-rrQQ)\\[4pt]=rrpp(ppRR-rrPP)\\
=ppqq(qqPP-ppQQ)\\[4pt]=ppqqrrSS\\[4pt]
\dfrac{PP+QQ}{p(yy)}=\dfrac{RR-SS}{r(yy)}.\\[9pt]
\dfrac{PP-QQ}{r(yy)}=\dfrac{RR+SS}{p(yy)}\\[4pt]
\dfrac{PP+RR}{p(\surd  y)}=\dfrac{QQ+SS}{q(\surd  y)},\\[9pt]
\dfrac{PP-RR}{q(\surd  y)}=\dfrac{QQ-SS}{p(\surd  y)}
\end{gathered}
\]
\Needspace{12\baselineskip}
und als Gleichungen, die das Bildungsgesetz des Algorithmus darstellen:
\[
\begin{aligned}
2p(yy)\cdot P(yy,\eta\eta)&=PP+QQ,\\[5pt]
2p(yy)\cdot R(yy,\eta\eta)&=RR+SS\\[5pt]
2r(yy)\cdot R(yy,\eta\eta)&=PP-QQ,\\[5pt]
2r(yy)\cdot P(yy,\eta\eta)&=RR-SS\\[5pt]
q(yy)\cdot Q(yy,\eta\eta)&=PQ,\\[5pt]
q(yy)\cdot S(yy,\eta\eta)&=RS
\end{aligned}
\]
wobei alle Funktionen, neben denen kein Argument steht, sich auf die einfachen $y$ und $\eta$ beziehen.

\Needspace{22\baselineskip}
\SourceLeaf{404}

Zur Berechnung der Werte der Funktionen, die zu gegebenen Werten von $\frac ab=\frac{pp}{qq}$ und $U$ oder $V$ gehören, erhält man aus der Formel von \textsc{Gauss} für $H$ oder $x$, wenn man zur Abkürzung
\Needspace{10\baselineskip}
\[
\begin{aligned}&(a^{\mathrm n}\sin 2^{\mathrm n} U^{\mathrm n})^2+(b^{\mathrm n}\cos 2^{\mathrm n} U^{\mathrm n})^2\\[5pt]&=b^{\mathrm n} b^{\mathrm n}\Delta^{\mathrm n}\Delta^{\mathrm n}\end{aligned}
\]
setzt, die Gleichungen:
\Needspace{18\baselineskip}
\[
\begin{aligned}
Q&=q\cdot\surd \Delta\cdot{}^{4}\!\surd {\Delta^{\prime}}\cdot{}^{8}\!\surd {\Delta^{\prime\prime}}\cdot{}^{16}\!\surd {\Delta^{\prime\prime\prime}}.\;.\;.\\[9pt]
P&=\dfrac pq Q\dfrac1\Delta\\[9pt]
R&=\dfrac rq Q\dfrac{\cos U}{\Delta}\\[9pt]
S&=\dfrac pr Q\dfrac{\sin U}{\Delta}i
\end{aligned}
\]

\Needspace{20\baselineskip}
Die Bestimmung der Größen $k,\allowbreak y,\allowbreak x,\allowbreak \eta$ als Grenzwerte zeigt, dass bei geeigneter, hier noch zulässiger Wahl der Vorzeichen der Funktionen $P,\allowbreak Q,\allowbreak R,\allowbreak S$ für bis auf null abnehmende Werte von $y,\allowbreak y\eta,\allowbreak \frac1\eta$ die Ausdrücke
\Needspace{16\baselineskip}
\[
\begin{gathered}P(y,\eta),\\[6pt] Q(y,\eta).\\[6pt]
\dfrac{R(y,\eta)}{y^{\frac14}\eta^{\frac12}},\\[6pt]
\dfrac{S(y,\eta)}{y^{\frac14}\eta^{\frac12}}\end{gathered}
\]
\Needspace{16\baselineskip}
sich dem Grenzwert eins nähern, dass aber für ein beständig abnehmendes $y$ und ein endliches reelles $u$ die Ausdrücke
\[
\begin{gathered}P(y,e^{2iu}),\\[6pt] Q(y,e^{2iu}),\\[6pt]
\dfrac{R(y,e^{2iu})}{2y^{\frac14}\cos u},\\[6pt]
\dfrac{S(y,e^{2iu})}{i2y^{\frac14}\sin u}\end{gathered}
\]
jenen Grenzwert haben.

\Needspace{16\baselineskip}
Die Funktionen $P,\allowbreak Q,\allowbreak R,\allowbreak iS$ haben reelle Werte für ein komplexes $\eta^{\frac12}$ von der Form $e^{iu}$ und bleiben bis auf $iS$, das nur sein Vorzeichen wechselt, unverändert, wenn man $u$ in $-u$ umwandelt; es gilt also
\Needspace{10\baselineskip}
\[
\begin{aligned}\dfrac{P(y,\dfrac1\eta)}P
&=\dfrac{Q(y,\dfrac1\eta)}Q
\\[7pt]&=\dfrac{R(y,\dfrac1\eta)}R
\\[7pt]&=\dfrac{-S(y,\dfrac1\eta)}S=1
\text{]}\end{aligned}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{28\baselineskip}
\AGMArticle{23}
[Bildet man denselben Algorithmus wie zuvor für $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ nun für $A,\allowbreak B,\allowbreak C,\allowbreak D$ und setzt $A=\gamma,\allowbreak \ B=\delta$, so gilt offenbar für jedes $n$: $A^{\mathrm n}=\gamma^{\mathrm n},\allowbreak \ B^{\mathrm n}=\delta^{\mathrm n},\allowbreak \ C^{\mathrm n}=\alpha^{\mathrm n},\allowbreak \ D^{\mathrm n}=\beta^{\mathrm n}$ und somit für die Grenzwerte $K,\allowbreak H$, die
\SourceLeaf{405}
$x,\allowbreak \eta$ entsprechen: $\frac{x}k=\frac Kk\cdot y^{\frac12}\cdot H,\allowbreak \ \frac{x}k y^{\frac12}\eta=\frac Kk$; demnach gelten die Funktionalgleichungen
\Needspace{14\baselineskip}
\[
\begin{aligned}\dfrac{R(y,\dfrac1{y\eta})}P
&=\dfrac{S(y,\dfrac1{y\eta})}Q
\\[7pt]&=\dfrac{P(y,\dfrac1{y\eta})}R
\\[7pt]&=\dfrac{Q(y,\dfrac1{y\eta})}S
\\[7pt]&=y^{-\frac14}\eta^{-\frac12}\end{aligned}
\]

Setzt man dagegen $A=\beta,\allowbreak \ B=\alpha$, so wird $C=-\delta,\allowbreak \ D=-\gamma$, und für jedes $n$, das gleich oder größer als eins ist: $A^{\mathrm n}=\alpha^{\mathrm n},\allowbreak \ B^{\mathrm n}=\beta^{\mathrm n},\allowbreak \ C^{\mathrm n}=\gamma^{\mathrm n},\allowbreak \ D=\delta^{\mathrm n}$; man erhält also:
\Needspace{14\baselineskip}
\[
\begin{aligned}\dfrac{Q(y,-\eta)}P
&=\dfrac{P(y,-\eta)}Q
\\[7pt]&=-\dfrac{iS(y,-\eta)}R
\\[7pt]&=-\dfrac{iR(y,-\eta)}S\\[7pt]&=1\end{aligned}
\]

\Needspace{22\baselineskip}
Setzt man schließlich $2\surd {A^{\prime\prime}}=\surd \alpha+\surd \beta,\allowbreak \ 2\surd {C^{\prime\prime}}=\surd \alpha-\surd \beta$, so gilt für jedes $n\geqq1$
\[
\begin{gathered}
2A^{\mathrm n+1}=\surd {a^{\mathrm n}\alpha^{\mathrm n}}+\surd {b^{\mathrm n}\beta^{\mathrm n}},\\[7pt]
2C^{\mathrm n+1}=\surd {a^{\mathrm n}\alpha^{\mathrm n}}-\surd {b^{\mathrm n}\beta^{\mathrm n}}\\[7pt]
2B^{\mathrm n+1}=\surd {b^{\mathrm n}\alpha^{\mathrm n}}+\surd {a^{\mathrm n}\beta^{\mathrm n}},\\[7pt]
2D^{\mathrm n+1}=\surd {b^{\mathrm n}\alpha^{\mathrm n}}-\surd {a^{\mathrm n}\beta^{\mathrm n}}\\[7pt]
2\surd {A^{\mathrm n+2}}=\surd {\alpha^{\mathrm n}}+\surd {\beta^{\mathrm n}},\\[7pt]
2\surd {C^{\mathrm n+2}}=\surd {\alpha^{\mathrm n}}-\surd {\beta^{\mathrm n}},\\[7pt]
4A^{\mathrm n+1}C^{\mathrm n+1}=c^{\mathrm n}\gamma^{\mathrm n}\\[7pt]
\left(\dfrac Kk\right)^4=\dfrac{x}k,\\[7pt] HH=\eta
\end{gathered}
\]
also:
\Needspace{12\baselineskip}
\[
\begin{aligned}
2P(y^4,\eta\eta)&=P+Q,\\[6pt]2R(y^4,\eta\eta)&=P-Q\\[6pt]
2P(yy,\eta)^2&=pP+qQ,\\[6pt]2R(yy,\eta)^2&=pP-qQ\\[6pt]
2Q(yy,\eta)^2&=qP+pQ.\\[6pt]2S(yy,\eta)^2&=qP-pQ
\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}
p(\surd  y)\cdot P(\surd  y,\eta)&=PP+RR,\\[6pt]
q(\surd  y)\cdot P(\surd  y,\eta)&=QQ-SS,\\[6pt]
r(\surd  y)\cdot R(\surd  y,\eta&=2PR\\[6pt]
q(\surd  y)\cdot Q(\surd  y,\eta)&=PP-RR,\\[6pt]
p(\surd  y)\cdot Q(\surd  y,\eta)&=QQ+SS,\\[6pt]
r(\surd  y)\cdot S(\surd  y,\eta&=2QS
\end{aligned}
\]
wobei sich wiederum diejenigen Funktionen, denen keine Argumente beigefügt sind, auf die einfachen $y$ und $\eta$ beziehen.

Der so erhaltene neue Algorithmus, bei dem man von den Funktionen $P,\allowbreak Q,\allowbreak R,\allowbreak S$ mit den Argumenten $y,\allowbreak \eta$ zu den Funktionen mit den Argumenten $yy,\allowbreak \eta$ übergeht, ist offenbar der von \textsc{Gauss} in Artikel 16 der \textit{Determinatio attractionis quam in punctum quodvis positionis datae exerceret planeta etc.}\ verwendete.

Die Beziehungen zwischen den Funktionen, die sich auf die beiden beliebigen Werte $\xi,\allowbreak \eta$ des zweiten Arguments beziehen, und denjenigen Funktionen mit den zweiten Argumenten $\xi\eta$ und $\frac\xi\eta$ lassen sich auf verschiedene Weise mit
\SourceLeaf{406}
Hilfe des für $\alpha,\allowbreak \beta$ aufgestellten Algorithmus herleiten. Die Methode mit den am wenigsten umfangreichen Entwicklungen scheint diejenige zu sein, die sich auf Funktionen bezieht, bei denen neben den zweiten Argumenten $\xi\eta$ und $\frac{\xi}{\eta}$ als erstes Argument das Quadrat des ersten Arguments der Funktionen auftritt, die $\xi,\allowbreak \eta$ als zweites Argument haben.]

\Needspace{22\baselineskip}
\AGMArticle{24}
[Beim Algorithmus des arithmetisch-geometrischen Mittels ergeben die durch Rückwärtsverlängerung entstehenden Glieder mithilfe der Gleichungen
\Needspace{12\baselineskip}
\[
\begin{aligned}\dfrac{a_{\mathrm n}}{{}^{\mathrm n}\!a}&=\dfrac{c_{\mathrm n}}{{}^{\mathrm n}\!c}\\[7pt]&=\dfrac{b_{\mathrm n}}{{}^{\mathrm n}\!b}\\[7pt]&=\dfrac{1}{2^{\mathrm n}}\end{aligned}
\]
\Needspace{28\baselineskip}
die Glieder $a_{\mathrm n},\allowbreak c_{\mathrm n},\allowbreak b_{\mathrm n}$, die ebenso von $a,\allowbreak c$ abhängen wie $a^{\mathrm n},\allowbreak b^{\mathrm n},\allowbreak c^{\mathrm n}$ von $a,\allowbreak b$. Vertauscht man dementsprechend beim kombinierten Algorithmus gleichzeitig $b$ mit $c$ und $\beta$ mit $\gamma$ und lässt $\alpha$ unverändert, so wechselt $\delta$ nur sein Vorzeichen; wir erhalten also einen Algorithmus, der ebenso von $a,\allowbreak c,\allowbreak \alpha,\allowbreak \gamma$ abhängt wie der bisher betrachtete von $a,\allowbreak b,\allowbreak \alpha,\allowbreak \beta$, wenn wir setzen
\[
\begin{gathered}
\alpha_0=\alpha,\\[7pt]\gamma_0=\beta,\\[7pt]\beta_0=\gamma,\\[7pt]\delta_0=-\delta\\[8pt]
\begin{aligned}
\alpha_1&=\dfrac{1}{a_1}\left(\dfrac{\alpha_0+\gamma_0}{2}\right)^2
\\[6pt]&=\dfrac{1}{b_1}\left(\dfrac{\beta_0-\delta_0}{2}\right)^2,
\\[7pt]\gamma_1&=\dfrac{1}{c_1}\alpha_0\gamma_0\\[8pt]
\beta_1&=\dfrac{1}{b_1}\left(\dfrac{\alpha_0-\gamma_0}{2}\right)^2
\\[6pt]&=\dfrac{1}{a_1}\left(\dfrac{\beta_0+\delta_0}{2}\right)^2,
\\[7pt]\delta_1&=\dfrac{1}{c_1}\beta_0\delta_0
\end{aligned}
\end{gathered}
\]
\Needspace{20\baselineskip}
und so weiter bis zu den Grenzwerten:
\[
\begin{gathered}
\lim a_{\mathrm n}=\lim c_{\mathrm n}=\mathrm{M}(a,c)=l\\[7pt]
\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{b_{\mathrm n}}{4l}}=e^{-\dfrac{\pi}{2}\dfrac{\mathrm{M}(a,c)}{\mathrm{M}(a,b)}}=\surd  z\\[7pt]
\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{\alpha_{\mathrm n}}{l}}=\lim{}^{2^{\mathrm n}}\!\surd {\dfrac{\gamma_{\mathrm n}}{l}}=\dfrac{\lambda}{l}\\[7pt]
{}^{2^{n-1}}\!\surd {\left[\surd {\dfrac{\beta_{\mathrm n}}{4l}}\mathbin{\pm}\surd {\dfrac{\delta_{\mathrm n}}{4l}}\right]}=\dfrac{\lambda}{l}z^{\frac12}\zeta^{\pm1}
\end{gathered}
\]
Es sind also $\alpha,\allowbreak \gamma,\allowbreak \beta,\allowbreak -\delta$ ebensolche Funktionen von $l,\allowbreak z,\allowbreak \lambda,\allowbreak \zeta$ wie $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta$ von $k,\allowbreak y,\allowbreak x,\allowbreak \eta$. Da $\frac{l}{\lambda}$ allein von $y$ und $\eta$ abhängt, und zwar auf dieselbe Weise wie $\frac{\lambda}{l}$ von $\eta$ und $y$, muss für $\frac{\log y}{\pi}=\frac{\pi}{\log z}$,

\SourceLeaf{407}

\Needspace{22\baselineskip}
\[
\begin{aligned}\dfrac{P(z,\zeta)}{P(y,\eta)}&=\dfrac{R(z,\zeta)}{Q(y,\eta)}\\[7pt]&=\dfrac{Q(z,\zeta)}{R(y,\eta)}\\[7pt]&=\dfrac{iS(z,\zeta)}{S(y,\eta)}\\[7pt]&=T(y,\eta)\\[7pt]&=\dfrac{1}{T(z,\zeta)}\end{aligned}
\]
\Needspace{10\baselineskip}
gelten. Dabei ist außer $T$ auch noch $\zeta$ als Funktion von $y,\allowbreak \eta$ zu bestimmen, und zwar $\zeta$ so, dass $y,\allowbreak \eta,\allowbreak \zeta$ der Reihe nach mit $z,\allowbreak \zeta,\allowbreak \eta$ vertauscht werden können, also so, dass
\[
\begin{aligned}\dfrac{\log y}{\pi}&=\dfrac{\pi}{\log z}\\[7pt]&=\varphi[(\log\eta)^2,(\log\zeta)^2]\\[7pt]&=\dfrac{1}{\varphi[(\log\zeta)^2,(\log\eta)^2]}\end{aligned}
\]
gilt.

\Needspace{24\baselineskip}
Für $P,\allowbreak Q,\allowbreak R$ als Quadratwurzeln aus $\frac{\alpha}{x},\allowbreak \frac{\beta}{x},\allowbreak \frac{\gamma}{x}$ sind hier gleiche Vorzeichen gewählt, weil nach Artikel 18 $\eta$ und $\zeta$ zugleich den Wert $1$ annehmen und somit nach den Artikeln 22 und 17
\[
\begin{aligned}\dfrac{P(z,1)}{P(y,1)}&=\dfrac{R(z,1)}{Q(y,1)}\\[7pt]&=\dfrac{Q(z,1)}{R(y,1)}\\[7pt]&=T(y,1)\\[7pt]&=\dfrac{1}{T(z,1)}\\[7pt]&=\dfrac{pz}{py}\\[7pt]&=\dfrac{rz}{qy}\\[7pt]&=\dfrac{qz}{ry}\\[7pt]&=\surd {\dfrac{-\log y}{\pi}}\\[7pt]&=\surd {\dfrac{\pi}{-\log z}}\end{aligned}
\]
gilt. Dabei ist dasjenige Vorzeichen der Quadratwurzel zu nehmen, für das der reelle Teil positiv ist.

Verwandelt man die zweiten Argumente $\zeta,\allowbreak \eta$ in ihre Kehrwerte, so bleiben $P,\allowbreak Q,\allowbreak R$ unverändert und $S$ wechselt nur sein Vorzeichen; es gilt also
\Needspace{5\baselineskip}
\[
T(y,\eta)=T(y,\tfrac{1}{\eta})
\]
und eine entsprechende Bedingung gilt für $y$ als Funktion von $\eta,\allowbreak \zeta$, was durch die oben angegebene Form der $\varphi$-Funktion angedeutet sein soll.

\Needspace{18\baselineskip}
Transformiert man in der Gleichung, durch die $T$ eingeführt wurde, die $P,\allowbreak Q,\allowbreak R,\allowbreak S$ so, dass die Argumente $z,\allowbreak \zeta,\allowbreak y,\allowbreak \eta$ einmal in $z,\allowbreak -\zeta,\allowbreak y,\allowbreak \frac{1}{y\eta}$ und dann in $\surd  z,\allowbreak \zeta,\allowbreak yy,\allowbreak \eta\eta$ übergehen, und berücksichtigt man, dass
\[
\begin{aligned}\dfrac{p\surd  z}{pyy}&=\dfrac{r\surd  z}{qyy}\\[7pt]&=\dfrac{q\surd  z}{ryy}\\[7pt]&=\surd {\dfrac{-\log yy}{\pi}}\\[7pt]&=\surd {\dfrac{\pi}{-\log\surd  z}}\end{aligned}
\]
gilt, so erhält man
\Needspace{24\baselineskip}
\[
\begin{gathered}\begin{aligned}\dfrac{Q(z,-\zeta)}{R(y,\dfrac{1}{y\eta})}&=\dfrac{iS(z,-\zeta)}{S(y,\dfrac{1}{y\eta})}\\[7pt]&=\dfrac{P(z,-\zeta)}{R(y,\dfrac{1}{y\eta})}\\[7pt]&=\dfrac{R(z,-\zeta)}{Q(y,\dfrac{1}{y\eta})}\\[7pt]&=y^{\frac14}\eta^{\frac12}T(y,\eta)\\[7pt]&=T(y,\tfrac{1}{y\eta})\end{aligned}\\[10pt]\begin{aligned}\dfrac{P(\surd  z,\zeta)}{P(yy,\eta\eta)}&=\dfrac{R(\surd  z,\zeta)}{Q(yy,\eta\eta)}\\[7pt]&=\dfrac{Q(\surd  z,\zeta)}{R(yy,\eta\eta)}\\[7pt]&=\dfrac{iS(\surd  z,\zeta)}{S(yy,\eta\eta)}\\[7pt]&=2\surd {\dfrac{\pi}{-\log yy}}\cdot T(y,\eta)^2\\[7pt]&=T(yy,\eta\eta)\end{aligned}\end{gathered}
\]

\SourceLeaf{408}

\Needspace{22\baselineskip}
\[
\begin{gathered}\begin{aligned}\dfrac{\log y}{\pi}&=\dfrac{\pi}{\log z}\\[7pt]&=\varphi[(\log\eta)^2,(\log\zeta)^2]\\[7pt]&=\varphi[(\log\eta)^2,(\pi i+\log\zeta)^2]\end{aligned}\\[10pt]\begin{aligned}\dfrac{\log yy}{\pi}&=\dfrac{\pi}{\log\surd  z}\\[7pt]&=2\varphi[(\log\eta)^2,\log\zeta)^2]\\[7pt]&=\varphi[(\log\eta\eta)^2,(\log\zeta)^2]\end{aligned}\end{gathered}
\]
und daher
\Needspace{8\baselineskip}
\[
\begin{gathered}
T(y,\eta)=\surd {\dfrac{-\log y}{\pi}}\cdot e^{\frac{(\log\eta)^2}{4\log y}}\\[7pt]
\dfrac{\log y}{\pi}=\dfrac{\pi}{\log z}=\mathbin{\pm}i\cdot\dfrac{\log\eta}{\log\zeta}
\end{gathered}
\]
Dabei ist das Vorzeichen der Quadratwurzel so zu wählen, dass ihr reeller Teil positiv ist, das Vorzeichen von $\mathbin{\pm}i\frac{\log\eta}{\log\zeta}$ hingegen so, dass der reelle Teil dieses Ausdrucks negativ ist.]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\Needspace{28\baselineskip}
\AGMArticle{25}
[Aus den Funktionalgleichungen für $P,\allowbreak Q,\allowbreak R,\allowbreak S$, die bei der Verwandlung des zweiten Arguments $\eta$ in seinen Kehrwert, bei dessen Vorzeichenwechsel und bei dessen Multiplikation mit dem ersten Argument $y$ gelten, sowie aus den bekannten Werten der Funktionen für $\eta=1$ oder auch aus der in Artikel 21 für die allgemeinen Funktionen aufgestellten partiellen Differentialgleichung folgt: Wenn sich $P,\allowbreak Q,\allowbreak R,\allowbreak S$ in Reihen nach wachsenden ganzzahligen Potenzen von $y^{\frac14}$ und $\eta^{\frac12}$ entwickeln lassen, müssen diese
\Needspace{30\baselineskip}
\[
\begin{aligned}
P(y,\eta)&=1+y(\eta+\eta^{-1})\\[4pt]&\quad{}+y^4(\eta^2+\eta^{-2})\\[4pt]&\quad{}+y^9(\eta^3+\eta^{-3})\\[4pt]&\quad{}+y^{16}(\eta^4+\eta^{-4})+\,+\,.\\[10pt]
Q(y,\eta)&=1-y(\eta+\eta^{-1})\\[4pt]&\quad{}+y^4(\eta^2+\eta^{-2})\\[4pt]&\quad{}-y^9(\eta^3+\eta^{-3})\\[4pt]&\quad{}+y^{16}(\eta^4+\eta^{-4})-\,+\,.\\[10pt]
R(y,\eta)&=y^{\frac14}(\eta^{\frac12}+\eta^{-\frac12})+y^{\frac94}(\eta^{\frac32}+\eta^{-\frac32})\\[4pt]&\quad{}+y^{\frac{25}4}(\eta^{\frac52}+\eta^{-\frac52})\\[4pt]&\quad{}+y^{\frac{49}4}(\eta^{\frac72}+\eta^{-\frac72})+\,+\,.\\[10pt]
S(y,\eta)&=y^{\frac14}(\eta^{\frac12}-\eta^{-\frac12})-y^{\frac94}(\eta^{\frac32}-\eta^{-\frac32})\\[4pt]&\quad{}+y^{\frac{25}4}(\eta^{\frac52}-\eta^{-\frac52})\\[4pt]&\quad{}-y^{\frac{49}4}(\eta^{\frac72}-\eta^{-\frac72})+\,-\,.
\end{aligned}
\]
sein.

\Needspace{24\baselineskip}
Dass die Reihen $P,\allowbreak Q$, mit dem Grenzwert $\surd  H$ multipliziert, die Größen $\surd  A,\allowbreak \surd  B$ darstellen, auf die sich der von \textsc{Gauss} verwendete und am Schluss von Artikel 18 wiedergegebene Algorithmus bezieht, ist im handschriftlichen Nachlass als besonderer Satz ausgesprochen; zugleich ist bemerkt, dass]
\SourceLeaf{409}

\Needspace{24\baselineskip}
\[
\begin{aligned}
\operatorname{tang}\tfrac12 U
 &=\dfrac{\begin{gathered}y^{\frac18}\sin\dfrac12u-y^{\frac98}\sin\dfrac32u\\[3pt]+y^{\frac{25}8}\sin\dfrac52u-y^{\frac{49}8}\sin\dfrac72u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac18}\cos\dfrac12u+y^{\frac98}\cos\dfrac32u\\[3pt]+y^{\frac{25}8}\cos\dfrac52u+y^{\frac{49}8}\cos\dfrac72u+\mathord{.}\,\mathord{.}\end{gathered}}\\[14pt]
\operatorname{tang} U^{\prime}
 &=\dfrac{\begin{gathered}y^{\frac14}\sin u-y^{\frac94}\sin3u\\[3pt]+y^{\frac{25}4}\sin5u-y^{\frac{49}4}\sin7u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac14}\cos u+y^{\frac94}\cos3u\\[3pt]+y^{\frac{25}4}\cos5u+y^{\frac{49}4}\cos7u+\mathord{.}\,\mathord{.}\end{gathered}}\\[14pt]
\operatorname{tang}2U^{\prime\prime}
 &=\dfrac{\begin{gathered}y^{\frac12}\sin2u-y^{\frac92}\sin6u\\[3pt]+y^{\frac{25}2}\sin10u-y^{\frac{49}2}\sin14u+\mathord{.}\,\mathord{.}\end{gathered}}{\begin{gathered}y^{\frac12}\cos2u+y^{\frac92}\cos6u\\[3pt]+y^{\frac{25}2}\cos10u+y^{\frac{49}2}\cos14u+\mathord{.}\,\mathord{.}\end{gathered}}
\end{aligned}
\]
[wird. Für den Satz, dass die Reihen $P$, $Q$ den Funktionalgleichungen genügen, die den besprochenen Algorithmus bestimmen und oben in Artikel 22 zusammengestellt sind, hat \textsc{Gauss} wahrscheinlich noch einen weiteren Beweis geführt, neben dem Beweis, der sich auf die Verwandlung jener Reihen in unendliche Produkte stützt und in der unten folgenden Abhandlung ‘Hundert Theoreme über die neue Transzendente’ enthalten ist, wie er sich leicht aus den oben in Artikel 16 gegebenen Andeutungen ergibt.]

\Needspace{24\baselineskip}
\AGMArticle{26}
[Bezeichnen wir, abweichend von der in den vorhergehenden Artikeln verwendeten Schreibweise, die ersten Ableitungen der Funktionen $P(y,\allowbreak \eta)$, $Q(y,\allowbreak \eta)$, $R(y,\allowbreak \eta)$, $S(y,\allowbreak \eta)$ nach der Größe $\log\eta$ als unabhängiger Variablen mit $P^{\prime}$, $Q^{\prime}$, $R^{\prime}$, $S^{\prime}$ und die zweiten Ableitungen nach derselben Größe mit $P^{\prime\prime}$, $Q^{\prime\prime}$, $R^{\prime\prime}$, $S^{\prime\prime}$, ferner die ersten Ableitungen der Funktionen $py$, $qy$, $ry$ nach $\log y$ als unabhängiger Variablen mit $p^{\prime}$, $q^{\prime}$, $r^{\prime}$, so folgt aus den für $a$, $b$, $c$, $\alpha$, $\beta$, $\gamma$, $\delta$ gefundenen Differentialgleichungen:
\Needspace{12\baselineskip}
\[
\begin{aligned}\dfrac{qr^{\prime}-rq^{\prime}}{qrp^4}&=\dfrac{pr^{\prime}-rp^{\prime}}{rpq^4}
 \\[7pt]&=\dfrac{qp^{\prime}-pq^{\prime}}{pqr^4}\\[7pt]&=\tfrac14\end{aligned}
\]
\Needspace{20\baselineskip}
\[
\begin{aligned}\dfrac{PS^{\prime}-SP^{\prime}}{ppQR}&=\dfrac{QS^{\prime}-SQ^{\prime}}{qqPR}
 \\[7pt]&=\dfrac{RS^{\prime}-SR^{\prime}}{rrPQ}\\[7pt]&=\dfrac{QR^{\prime}-RQ^{\prime}}{ppPS}
 \\[7pt]&=\dfrac{PR^{\prime}-RP^{\prime}}{qqQS}\\[7pt]&=\dfrac{QP^{\prime}-PQ^{\prime}}{rrRS}\\[7pt]&=1\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}-4\dfrac{Q^{\prime}}Q&=(ry)^2\mathbin{.}\dfrac{S(yy,\eta\eta)}{Q(yy,\eta\eta)}\\[6pt]&\quad{}+
(ryy)^2\mathbin{.}\dfrac{S(y^4,\eta^4)}{Q(y^4,\eta^4)}\\[6pt]&\quad{}+
(ry^4)^2\mathbin{.}\dfrac{S(y^8,\eta^8)}{Q(y^8,\eta^8)}+\mathord{.}\,\mathord{.}\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\dfrac{P^{\prime}P^{\prime}-PP^{\prime\prime}}{PP}+\tfrac14pprr\dfrac{RR}{PP}
 &=\dfrac{Q^{\prime}Q^{\prime}-QQ^{\prime\prime}}{QQ}-\tfrac14pprr\dfrac{SS}{QQ}
\\[8pt]&=\dfrac{R^{\prime}R^{\prime}-RR^{\prime\prime}}{RR}+\tfrac14pprr\dfrac{PP}{RR}
 \\[8pt]&=\dfrac{S^{\prime}S^{\prime}-SS^{\prime\prime}}{SS}-\tfrac14pprr\dfrac{QQ}{SS}
\\[8pt]&=-\dfrac{q^{\prime}}q\\[8pt]&=\tfrac18\{(ry)^4+2(ryy)^4+4(ry^4)^4+8(ry^8)^4+\mathord{.}\,\mathord{.}\}
\end{aligned}
\]

\SourceLeaf{410}

\Needspace{8\baselineskip}
\[
\dfrac{\mathrm d\mathrm dP}{(\mathrm d\log\eta)^2}
 =\dfrac{\mathrm dP}{\mathrm d\log y},
\]
wobei jede der Funktionen $P$, $Q$, $R$, $S$ der letzten Gleichung genügt. Die vorhergehende mehrfache Gleichung zwischen den ersten und zweiten Ableitungen der Funktionen nach der Größe $\log\eta$ findet sich, soweit sie $P$ und $S$ betrifft, in \textsc{Gauss}' handschriftlichem Nachlass an einer von den übrigen Untersuchungen dieser Funktionen getrennten Stelle. Dort sind $P$, $S$, $p$, $r$ durch ihre Reihen in einer für diese besondere Entwicklung etwas bequemeren Form als der hier verwendeten definiert; \Needspace{14\baselineskip}
dann heißt es,] \textit{so wird}
\[
\begin{aligned}
P^{\prime}P^{\prime}-PP^{\prime\prime}&=-\dfrac{\mathrm dp(yy)}{\mathrm d\log y}\mathbin{.}P(yy,\eta\eta)\\[5pt]&\quad{}-
\dfrac{\mathrm dr(yy)}{\mathrm d\log y}\mathbin{.}R(yy,\eta\eta)\\[9pt]
S^{\prime}S^{\prime}-SS^{\prime\prime}&=+\dfrac{\mathrm dr(yy)}{\mathrm d\log y}\mathbin{.}P(yy,\eta\eta)\\[5pt]&\quad{}-
\dfrac{\mathrm dp(yy)}{\mathrm d\log y}\mathbin{.}R(yy,\eta\eta)
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}
PP&=+p(yy)\mathbin{.}P(yy,\eta\eta)+r(yy)\mathbin{.}R(yy,\eta\eta)\\
SS&=-r(yy)\mathbin{.}P(yy,\eta\eta)+p(yy)\mathbin{.}R(yy,\eta\eta)
\end{aligned}
\]
\Needspace{10\baselineskip}
\textit{hier ist noch zu bemerken (dessen Beweis jedoch tiefer liegt)}
\[
\begin{aligned}&p(yy)\mathbin{.}\dfrac{\mathrm dr(yy)}{\mathrm d\log y}
-r(yy)\mathbin{.}\dfrac{\mathrm dp(yy)}{\mathrm d\log y}
\\[6pt]&=\tfrac12p(yy)\mathbin{.}r(yy)\mathbin{.}\{p(yy)^4-r(yy)^4\}\end{aligned}
\]
\Needspace{10\baselineskip}
\textit{also}
\[
\begin{aligned}&\dfrac{P^{\prime}P^{\prime}-PP^{\prime\prime}}{PP}-\dfrac{S^{\prime}S^{\prime}-SS^{\prime\prime}}{SS}
\\[6pt]&=-\tfrac12\left(\dfrac{PP}{SS}+\dfrac{SS}{PP}\right)
\mathbin{.}p(yy)\mathbin{.}r(yy)\mathbin{.}\{p(yy)^2-r(yy)^2\}\end{aligned}
\]
\Needspace{14\baselineskip}
\textit{ferner findet man}
\[
\begin{aligned}
PS^{\prime}-SP^{\prime}={}&\tfrac12\left\{\begin{gathered}y^{\frac18}+3y^{\frac98}\\[3pt]-5y^{\frac{25}8}
 -7y^{\frac{49}8}+9y^{\frac{81}8}+\mathord{.}-\mathord{.}-\mathord{.}\end{gathered}\right\}\times\\[10pt]
&\times\left\{\begin{gathered}y^{\frac18}(\eta^{\frac12}+\eta^{-\frac12})
\\[3pt]-y^{\frac98}(\eta^{\frac32}+\eta^{-\frac32})
\\[3pt]-y^{\frac{25}8}(\eta^{\frac52}+\eta^{-\frac52})
 +\mathord{.}+\mathord{.}-\mathord{.}-\end{gathered}\right\}
\end{aligned}
\]
\Needspace{6\baselineskip}
\textit{Das Quadrat des zweiten Faktors auf der anderen Seite der vorstehenden Gleichung wird}
\[
=r\mathbin{.}Q(y,\eta\eta)+q\mathbin{.}R(y,\eta\eta)
\]
\Needspace{6\baselineskip}
\textit{Der erste Faktor wird}
\[
=\{p(yy)^2+r(yy)^2\}{}^4\!\surd \tfrac12
 \{p(yy)^2-r(yy)^2\}p(yy)ryy)\ ?
\]
\Needspace{12\baselineskip}
\textit{Zusammen wird, reductis reducendis}

\SourceLeaf{411}

\[
\begin{aligned}
(PS^{\prime}-SP^{\prime})^2={}&\tfrac14\{p(yy)^2+r(yy)^2\}\\[6pt]&\quad\{p(yy)P(yy,\eta\eta)-r(yy)R(yy,\eta\eta)\}\times\\
&\times\{r(yy)P(yy,\eta\eta)+p(yy)R(yy,\eta\eta)\}\\[10pt]
={}&\tfrac14\{[p(yy)^2-r(yy)^2]PP+2p(yy)r(yy)SS\}\times\\
&\times\{2p(yy)r(yy)PP-[p(yy)^2-r(yy)^2]SS\}
\end{aligned}
\]
\Needspace{16\baselineskip}
\textit{Setzt man also}
\[
\eta=e^{i\varphi}
\]
\[
\dfrac{-iS}{P}\surd {\dfrac{p(yy)^2-r(yy)^2}{2p(yy)r(yy)}}=\sin\theta
\]
\textit{so wird}
\[
\mathrm d\varphi=
\dfrac{2\,\mathrm d\theta}
 {\surd {\left(\begin{gathered}{}[p(yy)^2-r(yy)^2]\cos\theta^2\\[3pt]{}+
[p(yy)^2+r(yy)^2]\sin\theta^2\end{gathered}\right)}}
\]
\[
\cos\theta=\dfrac RP\surd {\dfrac{p(yy)^2+r(yy)^2}{2p(yy)r(yy)}}
\]
\begin{center}\rule{0.23\textwidth}{0.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage
\SourceLeaf{412}
\fancyhead[L]{\small ARITHMETISCH-GEOMETRISCHES MITTEL.}
\pdfbookmark[1]{Arithmetisch-geometrische Mittel}{de-agm-numerical-table}
\begin{center}
\textit{Arithmetisch-geometrische Mittel zwischen Eins und den Sinuswerten der einzelnen Halbgrade.}\par
\medskip
\begingroup\fontsize{9}{10.2}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.0}
\endgroup\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\SourceLeaf{413}\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN I.}\pdfbookmark[0]{Elegantere Eigenschaften des Integrals}{de-lemniscatic-i}\hypertarget{de-lemniscatic-i}{}\zlabel{de-lemniscatic-i}

\begin{center}
\textbf{ELEGANTERE EIGENSCHAFTEN DES INTEGRALS $\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^4)}$.}
\end{center}
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\LemnArticle{1}
Den Wert dieses Integrals von $x=0$ bis $x=1$ bezeichnen wir stets mit $\frac12\varpi$. Die Variable $x$ bezeichnen wir in Bezug auf das Integral mit sin lemn, in Bezug auf die Ergänzung des Integrals zu $\frac12\varpi$ dagegen mit cos lemn. Somit gilt
\[
\begin{gathered}\slemn\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}=x,\\[8pt]
\clemn\left(\tfrac12\varpi-\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}\right)=x\end{gathered}
\]
Die Variable $x$ kann als Radiusvektor der Kurve, das Integral dagegen als der entsprechende Kurvenbogen betrachtet werden; die Kurve wird dann diejenige sein, die man Lemniskate genannt hat. Dies genügt zum Verständnis des Folgenden.
\Needspace{12\baselineskip}
\LemnArticle{2}
\[
\begin{gathered}1=ss+cc+sscc\\[6pt]\text{oder}\quad
2=(1+ss)(1+cc)=\left(\dfrac1{ss}-1\right)\left(\dfrac1{cc}-1\right)\end{gathered}
\]
\[
s=\surd\dfrac{1-cc}{1+cc},\qquad c=\surd\dfrac{1-ss}{1+ss}
\]
\[
\begin{aligned}
\slemn(a\pm b)&=\dfrac{sc^{\prime}\pm s^{\prime}c}{1\mp scs^{\prime}c^{\prime}}\\[10pt]
\clemn(a\pm b)&=\dfrac{cc^{\prime}\mp ss^{\prime}}{1\pm ss^{\prime}cc^{\prime}}
\end{aligned}
\]
\[
\slemn(-a)=-\slemn a,\qquad \clemn(-a)=\clemn a
\]
\Needspace{14\baselineskip}
\[
\begin{array}{ll}
\slemn k\varpi=0&\slemn(k+\dfrac12)\varpi=\pm1\\[10pt]
\clemn k\varpi=\pm1&\clemn(k+\dfrac12)\varpi=0
\end{array}
\]

\SourceLeaf{414}

Dabei bezeichnet $k$ eine beliebige positive oder negative ganze Zahl; das obere Vorzeichen ist zu nehmen, wenn $k$ gerade ist, das untere, wenn es ungerade ist.
\Needspace{16\baselineskip}
\LemnArticle{3}
\[
\begin{aligned}\slemn\varphi&=s\end{aligned}
\]
\[
\begin{aligned}\slemn2\varphi&=sc(1+ss)\dfrac2{1+s^4}=sc(1+cc)\dfrac2{1+c^4}\end{aligned}
\]
\[
\begin{aligned}\slemn3\varphi&=s\dfrac{3-6s^4-s^8}{1+6s^4-3s^8}\end{aligned}
\]
\[
\begin{aligned}\slemn4\varphi\\[3pt]&=4sc(1+ss)\dfrac{1-5s^4-5s^8+s^{12}}{1+20s^4-26s^8+20s^{12}+s^{16}}\end{aligned}
\]
\[
\begin{aligned}\slemn5\varphi&=s.\dfrac{5-2s^4+s^8}{1-2s^4+5s^8}\\[5pt]&\quad .\dfrac{1-12s^4-26s^8+52s^{12}+s^{16}}{1+52s^4-26s^8+12s^{12}+s^{16}}\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\slemn n\varphi=s.\dfrac{\begin{gathered}n-\dfrac{n.nn-1.nn+6}{60}s^4\\[5pt]{}-\dfrac{n^6-13n^4+36nn+420.n.nn+1}{10080}s^8\mathord{.}\mathord{.}\mathord{.}\end{gathered}}{\begin{gathered}1+\dfrac{n.n.nn-1}{12}s^4\\[5pt]{}-\dfrac{nn.nn-1.nn-4.nn+75}{10080}s^8\mathord{.}\mathord{.}\mathord{.}\end{gathered}}
\]
\[
\begin{aligned}\clemn\varphi&=c\end{aligned}
\]
\[
\begin{aligned}\clemn2\varphi&=-\dfrac{1-2cc-c^4}{1+2cc-c^4}=\dfrac{1-2ss-s^4}{1+2ss+s^4}\end{aligned}
\]
\[
\begin{aligned}\clemn3\varphi&=c\dfrac{1-4ss-6s^4-4s^6+s^8}{1+4ss-6s^4+4s^6+s^8}\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}\clemn4\varphi\\[3pt]&=\dfrac{\begin{gathered}1-8ss-12s^4+8s^6-38s^8\\[3pt]{}-8s^{10}-12s^{12}+8s^{14}+s^{16}\end{gathered}}{\begin{gathered}1+8ss-12s^4-8s^6-38s^8\\[3pt]{}+8s^{10}-12s^{12}-8s^{14}+s^{16}\end{gathered}}\end{aligned}
\]
\Needspace{28\baselineskip}
\LemnArticle{4}
\[
\begin{aligned}\operatorname{arc\,sin\,lemn}x&=x+\dfrac12.\dfrac15x^5+\dfrac{1.3}{2.4}\dfrac19x^9\\[6pt]&\quad{}+\dfrac{1.3.5}{2.4.6}\dfrac1{13}x^{13}+\dfrac{1.3.5.7}{2.4.6.8}\dfrac1{17}x^{17}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}\slemn\varphi&=\varphi-\dfrac1{10}\varphi^5+\dfrac1{120}\varphi^9-\dfrac{11}{15600}\varphi^{13}\\[6pt]&\quad{}+\dfrac{211}{3536000}\varphi^{17}-\dfrac{1607}{318240000}\varphi^{21}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
P\varphi&=\varphi-\dfrac1{60}\varphi^5-\dfrac1{10080}\varphi^9\\[6pt]&\quad{}+\dfrac{23}{259459200}\varphi^{13}+\dfrac{107}{207484333056000}\varphi^{17}+\mathord{.}\mathord{.}\mathord{.}\\[12pt]
&=\varphi-\dfrac2{1.2.3.4.5}\varphi^5-\dfrac{36}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}9}\varphi^9\\[6pt]&\quad{}+\dfrac{552}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}13}\varphi^{13}+\dfrac{5136}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}17}\varphi^{17}+\dfrac{5146848}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}21}\varphi^{21}\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
Q\varphi&=1+\dfrac1{12}\varphi^4-\dfrac1{10080}\varphi^8\\[6pt]&\quad{}+\dfrac{17}{19958400}\varphi^{12}+\dfrac{283}{435891456000}\varphi^{16}\mathord{.}\mathord{.}\\[12pt]
&=1+\dfrac2{1.2.3.4}\varphi^4-\dfrac4{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}8}\varphi^8\\[6pt]&\quad{}+\dfrac{408}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}12}\varphi^{12}+\dfrac{13584}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}16}\varphi^{16}\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\SourceLeaf{415}
\[
\begin{aligned}\clemn\varphi&=1-\varphi\varphi+\dfrac12\varphi^4-\dfrac3{10}\varphi^6\\[6pt]&\quad{}+\dfrac7{40}\varphi^8-\dfrac{61}{600}\varphi^{10}+\dfrac{71}{1200}\varphi^{12}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\left.\begin{matrix}p\varphi\\q\varphi\end{matrix}\right\}
&=1\mp\dfrac12\varphi\varphi-\dfrac1{24}\varphi^4\mp\dfrac1{240}\varphi^6\\[6pt]&\quad{}+\dfrac{17}{40320}\varphi^8\mp\dfrac1{403200}\varphi^{10}+\dfrac{37}{159667200}\varphi^{12}\\[6pt]
&\quad\pm\dfrac{113}{4151347200}\varphi^{14}+\dfrac{4171}{6974263296000}\varphi^{16}\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{10\baselineskip}
Die Formeln für $P$, $Q$, $p$, $q$ konvergieren, ins Unendliche fortgesetzt, schneller als jede vorgegebene Konvergenzgeschwindigkeit; die Formel für $\slemn\varphi$ wird dagegen divergieren, wenn $\varphi$ $>\frac{\varpi}{\surd2}$ gesetzt wird, oder $\varphi^4>\frac{\varpi^4}{4}$, die Formel für $\clemn\varphi$ hingegen wird divergieren, wenn $\varphi>\varpi$
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN I.}
\par\Needspace{8\baselineskip}\pdfbookmark[0]{Einige neue Formeln zu den lemniskatischen Funktionen}{de-lemn-new-formulas}\hypertarget{de-lemn-new-formulas}{}\zlabel{de-lemn-new-formulas}\begin{center}\textit{Einige neue Formeln zu den lemniskatischen Funktionen.}\end{center}\selectlanguage{german}
Es sei $\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^4)}=\varphi$, oder
\Needspace{10\baselineskip}
\[
\begin{aligned}\varphi&=x+\dfrac12.\dfrac15x^5+\dfrac{1.3}{2.4}.\dfrac19x^9\\[6pt]&\quad{}+\dfrac{1.3.5}{2.4.6}\dfrac1{13}x^{13}\mathord{.}\mathord{.}\end{aligned}
\]

Man hat dann
\Needspace{10\baselineskip}
\[
\begin{aligned}\varphi\varphi&=xx+\dfrac35.\dfrac13x^6+\dfrac{3.7}{5.9}.\dfrac15x^{10}\\[6pt]&\quad{}+\dfrac{3.7.11}{5.9.13}.\dfrac17x^{14}.\end{aligned}
\]
Es sei $x=\slemn\varphi$, $y=\slemn\psi$, $z=\slemn(\varphi+\psi)$

so hat man
\Needspace{10\baselineskip}
\[
\begin{aligned}z&=\dfrac{x\surd(1-y^4)+y\surd(1-x^4)}{1+xxyy}\\[6pt]&=\dfrac{xx-yy}{x\surd(1-y^4)-y\surd(1-x^4)}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\dfrac{1-zz}{1+zz}&=\dfrac{-2xy+\surd(1-x^4)\surd(1-y^4)}{1+xx+yy-xxyy}\\[6pt]&=\dfrac{1-xx-yy-xxyy}{2xy+\surd(1-x^4)\surd(1-y^4)}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd\dfrac{1-z^4}{zz}&=\dfrac{\begin{gathered}x(1+y^4)\surd(1-x^4)\\[3pt]{}-y(1+x^4)\surd(1-y^4)\end{gathered}}{(1+xxyy)(xx-yy)}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd(1-z^4)&=\dfrac{\begin{gathered}(1-xxyy)\surd(1-x^4)\surd(1-y^4)\\[3pt]{}-2xy(xx+yy)\end{gathered}}{(1+xxyy)^2}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd(1-zz)&=\dfrac{\begin{gathered}\surd(1-xx)\surd(1-yy)\\[3pt]{}-xy\surd(1+xx)\surd(1+yy)\end{gathered}}{1+xxyy}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\surd(1+zz)&=\dfrac{\begin{gathered}\surd1+xx)\surd(1+yy)\\[3pt]{}+xy\surd(1-xx)\surd(1-yy)\end{gathered}}{1+xxyy}\end{aligned}
\]

\SourceLeaf{416}
\Needspace{16\baselineskip}
Die einfachste Art, $\slemn\varphi$ in eine Reihe nach Potenzen von $\varphi$ zu entwickeln, scheint die folgende zu sein: Man hat
\Needspace{8\baselineskip}
\[
\slemn(1+i)\varphi=\dfrac{(1+i)\slemn\varphi}{\surd(1-\slemn\varphi^4)}
\]
Setzt man also
\Needspace{8\baselineskip}
\[
(\slemn\varphi)^{-2}=\varphi^{-2}(1+\alpha\varphi^4+\beta\varphi^8+\gamma\varphi^{12}\mathord{.}\mathord{.}\mathord{.}\mathord{.})
\]
und folglich
\Needspace{10\baselineskip}
\[
\begin{aligned}(\slemn(1+i)\varphi)^{-2}&=-\tfrac12i\varphi^{-2}(1-4\alpha\varphi^4+16\beta\varphi^8\\[6pt]&\quad{}-64\gamma\varphi^{12}\mathord{.}\mathord{.}\mathord{.})\end{aligned}
\]
also
\Needspace{10\baselineskip}
\[
\begin{aligned}
\slemn\varphi^2&=-2i(\slemn(1+i)\varphi)^{-2}+(\slemn\varphi)^{-2}\\[6pt]
&=5\alpha\varphi\varphi-15\beta\varphi^6+65\gamma\varphi^{10}-255\delta\varphi^{14}\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
Man hat also
\Needspace{10\baselineskip}
\[
\begin{aligned}(1+\alpha t+\beta t^2+\gamma t^3+\delta t^4+\mathord{.}\mathord{.}\mathord{.})\\[6pt]&\quad(5\alpha-15\beta t+65\gamma t^2-255\delta t^3\\[5pt]&\quad{}+1025\varepsilon t^4\mathord{.}\mathord{.}\mathord{.})=1\end{aligned}
\]
\Needspace{10\baselineskip}
Hieraus
\[
\begin{aligned}5\alpha=1\\[5pt]&\alpha=\dfrac15\\[5pt]&\quad=\dfrac15\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}3\beta=\alpha\alpha\\[5pt]&\beta=\dfrac1{75}\\[5pt]&\quad=\dfrac1{3.25}\\[5pt]&\quad=\dfrac1{15}\alpha\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}13\gamma=2\alpha\beta\\[5pt]&\gamma=\dfrac2{4875}\\[5pt]&\quad=\dfrac2{3.5^3.13}\\[5pt]&\quad=\dfrac2{65}\beta\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}51\delta=14\alpha\gamma-3\beta\beta\\[5pt]&\delta=\dfrac1{82875}\\[5pt]&\quad=\dfrac1{3.5^3.13.17}\\[5pt]&\quad=\dfrac1{34}\gamma\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}205\varepsilon=50\alpha\delta-10\beta\gamma\\[5pt]&\varepsilon=\dfrac2{6215625}\\[5pt]&\quad=\dfrac2{9.5^5.13.17}\\[5pt]&\quad=\dfrac2{75}\delta\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}819\zeta=206\alpha\varepsilon-54\beta\delta+13\gamma\gamma\\[5pt]&\zeta=\dfrac2{242409375}\\[5pt]&\quad=\dfrac2{3^3.5^5.13^2.17}\\[5pt]&\quad=\dfrac1{39}\varepsilon\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}3277\eta=818\alpha\zeta-202\beta\varepsilon+38\gamma\delta\\[5pt]&\eta=\dfrac4{19527421875}\\[5pt]&\quad=\dfrac4{3.5^7.13^2.17.29}\\[5pt]&\quad=\dfrac{18}{725}\zeta\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}13107\theta=3278\alpha\eta-822\beta\zeta+218\gamma\varepsilon-51\delta\delta,\\[5pt]&\theta=\dfrac{223}{44815433203125}\\[5pt]&\quad=\dfrac{223}{3^4.5^8.13^2.17^2.29}\\[5pt]&\quad=\dfrac{223}{9180}\eta\end{aligned}
\]
Der Grenzwert des Verhältnisses zweier aufeinanderfolgender Glieder ist
\Needspace{6\baselineskip}
\[
(2{,}6220\mathord{.}\mathord{.})^4:1=47{,}27:1
\]

\SourceLeaf{417}

In sehr guter Näherung gilt
\Needspace{8\baselineskip}
\[
\zeta=\dfrac{92}{(2\varpi)^{24}},\qquad
\eta=\dfrac{108}{(2\varpi)^{28}},\qquad
\theta=\dfrac{124}{(2\varpi)^{32}}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\log P&=\log\varphi-\dfrac1{12}\alpha\varphi^4-\dfrac1{56}\beta\varphi^8
\\[6pt]&\quad{}-\dfrac1{132}\gamma\varphi^{12}-\dfrac1{240}\delta\varphi^{16}
\\[6pt]&\quad{}-\dfrac1{380}\varepsilon\varphi^{20}-\dfrac1{552}\zeta\varphi^{24}\mathord{.}\mathord{.}\mathord{.}\\[6pt]
&=\log\varphi-\dfrac1{60}\varphi^4-\dfrac1{4200}\varphi^8
\\[6pt]&\quad{}-\dfrac1{321750}\varphi^{12}-\dfrac1{19890000}\varphi^{16}
-\dfrac1{1180968750}\varphi^{20}\\[6pt]
&\quad-\dfrac{22}{1756255921875}\varphi^{24}-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\log\operatorname{sin\,lemn}\varphi
&=\log\varphi-\dfrac36\alpha\varphi^4+\dfrac7{28}\beta\varphi^8
\\[6pt]&\quad{}-\dfrac{33}{66}\gamma\varphi^{12}+\dfrac{127}{120}\delta\varphi^{16}
\\[6pt]&\quad{}-\dfrac{513}{190}\varepsilon\varphi^{20}+\dfrac{2047}{276}\zeta\varphi^{24}\mathord{.}\mathord{.}\\[6pt]
&=\log\varphi-\dfrac1{10}\varphi^4+\dfrac1{300}\varphi^8
\\[6pt]&\quad{}-\dfrac1{4875}\varphi^{12}+\dfrac{127}{9945000}\varphi^{16}
-\dfrac3{3453125}\varphi^{20}\\[6pt]
&\quad+\dfrac{89}{1454456250}\varphi^{24}-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
Die Koeffizienten $\alpha$, $\beta$, $\gamma$ usw. lassen sich auch mithilfe der folgenden Gleichung bestimmen
\[
\begin{aligned}1+\alpha t+\beta tt+\gamma t^3+\mathord{.}\mathord{.}\mathord{.}
\\[6pt]&=\left(\begin{gathered}1+\dfrac3{2.3}\alpha t+\dfrac7{8.7}\beta tt
\\[4pt]{}+\dfrac{33}{32.11}\gamma t^3+\dfrac{127}{128.15}\delta t^4\mathord{.}\mathord{.}\mathord{.}\end{gathered}\right)^2\end{aligned}
\]
Die bequemste Art, $\log\operatorname{cos\,lemn}\varphi$ in eine Reihe zu entwickeln, ist die folgende. Es gilt
\Needspace{10\baselineskip}
\[
\begin{aligned}\dfrac{\mathrm d\log\operatorname{cos\,lemn}\varphi}{\mathrm d\varphi}
&=-\dfrac{2\mathrm d\varphi^{\prime}}{\mathrm d\log\operatorname{sin\,lemn}\varphi}
\\[7pt]&=-(1-i)\operatorname{sin\,lemn}(1+i)\varphi\end{aligned}
\]
Hieraus ergibt sich
\Needspace{18\baselineskip}
\[
\begin{aligned}
\log\operatorname{cos\,lemn}\varphi
&=-\varphi\varphi-\dfrac2{15}\varphi^6-\dfrac2{75}\varphi^{10}
\\[6pt]&\quad{}-\dfrac{44}{6825}\varphi^{14}-\dfrac{422}{248625}\varphi^{18}
\\[6pt]&\quad{}-\dfrac{6428}{13673375}\varphi^{22}\\[6pt]
&\quad-\dfrac{6044}{44890625}\varphi^{26}
-\dfrac{20824792}{527240390625}\varphi^{30}-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
P\dfrac{\mathrm d^4P}{\mathrm d\varphi^4}
-4\dfrac{\mathrm dP}{\mathrm d\varphi}\, .\,\dfrac{\mathrm d^3P}{\mathrm d\varphi^3}
+3\left(\dfrac{\mathrm d\mathrm dP}{\mathrm d\varphi^2}\right)^2=2PP
\]
\Needspace{24\baselineskip}
\[
\begin{aligned}
P\varphi&=\varphi-\dfrac2{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}5}\varphi^5
-\dfrac{36}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}9}\varphi^9
\\[6pt]&\quad{}+\dfrac{552}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}13}\varphi^{13}
+\dfrac{5136}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}17}\varphi^{17}
\\[6pt]&\quad{}+\dfrac{5146848}{1\mathord{.}\mathord{.}\mathord{.}\mathord{.}21}\varphi^{21}-\mathord{.}\mathord{.}\\[6pt]
&=\varphi-\dfrac1{4.3.5}\varphi^5-\dfrac1{32.9.5.7}\varphi^9
\\[6pt]&\quad{}+\dfrac{23}{128.81.25.7.11.13}\varphi^{13}
\\[6pt]&\quad{}+\dfrac{107}{2048.243.125.49.11.13.17}\varphi^{17}\\[6pt]
&\quad+\dfrac{23.37}{8192.729.625.49.11.13.17.19}\varphi^{21}-\mathord{.}\mathord{.}
\end{aligned}
\]
\SourceLeaf{418}
\Needspace{12\baselineskip}
\[
\begin{aligned}
P\psi\varpi&=+2.6220575\,\psi\\
&\phantom{{}={}}-2.0656648\,\psi^5\\
&\phantom{{}={}}-0.5811918\,\psi^9\\
&\phantom{{}={}}+0.0245475\,\psi^{13}\\
&\phantom{{}={}}+0.0001890\,\psi^{17}\\
&\phantom{{}={}}+0.0000620\,\psi^{21}
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
P\tfrac12\varpi=+1.2453446
={}^{4}\!\surd\tfrac12\, .\,e^{\dfrac18\pi}
\]
\Needspace{8\baselineskip}
\[
\dfrac{\mathrm d\mathrm d\log Q}{\mathrm d\varphi^2}=\dfrac{PP}{QQ}
\]
\Needspace{18\baselineskip}
Die Halbierung lässt sich sehr bequem folgendermaßen ausführen
\Needspace{16\baselineskip}
\[
\begin{aligned}
\operatorname{cos\,lemn}\varphi&=\operatorname{tang}u\\[8pt]
\operatorname{sin\,lemn}\varphi&=\surd\cos2u\\[8pt]
\operatorname{cos\,lemn}\varphi&=\surd\operatorname{tang}\tfrac12(45^{0}+u)\\[8pt]
\operatorname{sin\,lemn}\varphi&=\surd\operatorname{tang}\tfrac12(45^{0}-u)
\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
\operatorname{sin\,lemn}(\varphi+i\psi)&=r(\cos v+i\sin v)\\[8pt]
\operatorname{sin\,lemn}\varphi^2&=\operatorname{tang}\Phi\\[8pt]
\operatorname{sin\,lemn}\psi^2&=\operatorname{tang}\Psi\\[8pt]
r&=\surd\operatorname{tang}(\Phi+\Psi)\\[8pt]
\operatorname{tang}v&=\surd\dfrac{\operatorname{tang}2\Psi}{\operatorname{tang}2\Phi}
\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\operatorname{sin\,lemn}(\varphi+\psi)
&=\dfrac{\surd(\cos2\Phi\sin2\Psi)+\surd(\sin2\Phi\cos2\Psi)}{\cos(\Phi-\Psi)\, .\,\surd2}\\[8pt]
&=\dfrac{\sin(\Psi-\Phi)\, .\,\surd2}{\surd(\cos2\Phi\sin2\Psi)-\surd(\sin2\Phi\cos2\Psi)}
\end{aligned}
\]
\Needspace{16\baselineskip}
Es sei
\Needspace{12\baselineskip}
\[
\operatorname{sin\,lemn}A=x,\qquad
\operatorname{sin\,lemn}B=y,\qquad
\operatorname{sin\,lemn}\dfrac{A+B}{1+i}=z
\]
so ist
\Needspace{10\baselineskip}
\[
\begin{aligned}(1+i)z&=\dfrac{\begin{gathered}\surd(1+xx)(1-yy)\\[3pt]{}-\surd(1-xx)(1+yy)\end{gathered}}{x-y}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}\dfrac{1-i}{z}&=\dfrac{\begin{gathered}\surd1+xx)(1-yy)\\[3pt]{}+\surd(1-xx)(1+yy)\end{gathered}}{x+y}\end{aligned}
\]
\SourceLeaf{419}
\Needspace{10\baselineskip}
\[
\dfrac{\operatorname{sin\,lemn}\dfrac{A-B}{1+i}}
{\operatorname{sin\,lemn}\dfrac{A+B}{1+i}}
=\dfrac{\operatorname{sin\,lemn}A-\operatorname{sin\,lemn}B}
{\operatorname{sin\,lemn}A+\operatorname{sin\,lemn}B}
\]
\Needspace{8\baselineskip}
\[
pp=QQ-PP,\qquad qq=QQ+PP
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}P(a-b)\, .\,Q(a+b)&=Pa\, .\,Qa\, .\,\surd(Qb^4-Pb^4)\\[5pt]&\quad{}-Pb\, .\,Qb\, .\,\surd(Qa^4-Pa^4)\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P(a-b)\, .\,P(a+b)&=Pa^2\, .\,Qb^2-Qa^2\, .\,Pb^2\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q(a-b)\, .\,Q(a+b)&=Pa^2\, .\,Pb^2+Qa^2\, .\,Qb^2\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}
q(a-b)\, .\,q(a+b)&=pa^2\, .\,Pb^2+qa^2\, .\,Qb^2\\
&=pb^2\, .\,Pa^2+qb^2\, .\,Qa^2
\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(a-b)\, .\,Q(a+b)&=qa\, .\,qb\, .\,Qa\, .\,Qb\\[5pt]&\quad{}-pa\, .\,pb:Pa\, .\,Pb\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(a-b)\, .\,P(a+b)&=qa\, .\,pb\, .\,Pa\, .\,Qb\\[5pt]&\quad{}+pa\, .\,qb\, .\,Qa\, .\,Pb\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
P\varphi&=P\\[4pt]
Q\varphi&=Q\\[4pt]
p\varphi&=\surd(QQ-PP)\\[4pt]
q\varphi&=\surd(QQ+PP)
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
P2\varphi&=2PQ\surd(Q^4-P^4)\\[4pt]
Q2\varphi&=Q^4+P^4\\[4pt]
p2\varphi&=Q^4-2QQPP-P^4\\[4pt]
q2\varphi&=Q^4+2QQPP+P^4
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P3\varphi&=3Q^8P-6Q^4P^5-P^9\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q3\varphi&=Q^9+6Q^5P^4-3QP^8\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}p3\varphi&=\surd(QQ-PP)\, .\,(Q^8-4Q^6PP\\[5pt]&\quad{}-6Q^4P^4-4QQP^6+P^8)\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q3\varphi&=\surd(QQ+PP)\, .\,(Q^4+4Q^6PP\\[5pt]&\quad{}-6Q^4P^4+4QQP^6+P^8)\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}P4\varphi&=4PQ\surd(Q^4-P^4)\\[5pt]&\quad{}\, .\,(Q^{12}-5Q^8P^4-5Q^4P^8+P^{12})\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}Q4\varphi&=Q^{16}+20Q^{12}P^4-26Q^8P^8\\[5pt]&\quad{}+20Q^4P^{12}+P^{16}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}p4\varphi&=Q^{16}-8Q^{14}PP-12Q^{12}P^4\\[5pt]&\quad{}-8Q^{10}P^6+38Q^8P^8+8Q^6P^{10}\\[5pt]&\quad{}-12Q^4P^{12}+8QQP^4+P^{16}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}q4\varphi&=Q^{16}+8Q^{14}PP-12Q^{12}P^4\\[5pt]&\quad{}+8Q^{10}P^6+38Q^8P^8-8Q^6P^{10}\\[5pt]&\quad{}-12Q^4P^{12}-8QQP^4+P^{16}\end{aligned}
\]

\SourceLeaf{420}
\Needspace{30\baselineskip}
\[
\begin{aligned}
\dfrac{Qn\varphi}{Q\varphi^{nn}}
&=1+\dfrac1{12}(n^4-nn)\left(\dfrac{P\varphi}{Q\varphi}\right)^4
\\[5pt]&\quad{}-\dfrac1{10080}(n^8+70n^6\\[5pt]&\quad{}-371n^4+300nn)\left(\dfrac{P\varphi}{Q\varphi}\right)^8\\[7pt]
&\quad+\dfrac1{19958400}(17n^{12}+165n^{10}\\[5pt]&\quad{}+4191n^8-106865n^6+426492n^4\\[7pt]
&\quad-324000nn)\, .\,\left(\dfrac{P\varphi}{Q\varphi}\right)^{12}\\[7pt]
&=1+\dfrac1{12}nn(n-1)\left(\dfrac{P\varphi}{Q\varphi}\right)^4
\\[5pt]&\quad{}-\dfrac1{10080}nn(nn-1)(nn-4)(nn+75)\left(\dfrac{P\varphi}{Q\varphi}\right)^8\\[7pt]
&\quad+\dfrac1{19958400}nn(nn-1)(nn-4)(nn-9)\\[5pt]&\quad{}(17n^4+403nn+9000)\, .\,\left(\dfrac{P\varphi}{Q\varphi}\right)^{12}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
Pi\varphi&=iP\varphi\\[4pt]
Qi\varphi&=Q\varphi\\[4pt]
pi\varphi&=q\varphi\\[4pt]
qi\varphi&=p\varphi
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
P(1+i)\varphi&=(1+i)PQ\\[4pt]
Q(1+i)\varphi&=\surd(Q^4-P^4)=pq\\[4pt]
p(1+i)\varphi&=QQ-iPP\\[4pt]
q(1+i)\varphi&=QQ+iPP
\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P(2+i)\varphi&=(2+i)PQ^4-iP^5\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q(2+i)\varphi&=Q^5-(1-2i)QP^4\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}p(2+i)\varphi&=\surd(QQ+PP)\\[5pt]&\quad{}\, .\,\{Q^4-(2+2i)QQPP+P^4\}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}q(2+i)\varphi&=\surd(QQ-PP)\\[5pt]&\quad{}\, .\,\{Q^4+(2+2i)QQPP+P^4\}\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}P(3+i)\varphi&=(3+i)PQ^3-(2+6i)P^5Q^5\\[5pt]&\quad{}+(3+i)P^9Q\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}Q(3+i)\varphi&=\surd(Q^4-P^4)\\[5pt]&\quad{}\, .\,\{Q^8+(2+8i)P^4Q^4+P^8\}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}p(3+i)\varphi&=Q^{10}-(4-3i)Q^8PP\\[5pt]&\quad{}-(2-4i)Q^6P^4+(4+2i)Q^4P^6\\[5pt]&\quad{}-(3+4i)QQP^8-iP^{10}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}q(3+i)\varphi&=Q^{10}+(4-3i)Q^8PP\\[5pt]&\quad{}-(2-4i)Q^6P^4-(4+2i)Q^4P^6\\[5pt]&\quad{}-(3+4i)QQP^8+iP^{10}\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}P(1+2i)\varphi&=(1+2i)PQ^4-P^5\end{aligned}
\]
\Needspace{8\baselineskip}
\[
\begin{aligned}Q(1+2i)\varphi&=Q^5-(1+2i)QP^4\end{aligned}
\]
\Needspace{10\baselineskip}
\[
\begin{aligned}P(1+3i)\varphi&=(1+3i)PQ^9-(6+2i)P^5Q^5\\[5pt]&\quad{}+(1+3i)P^9Q\end{aligned}
\]
\Needspace{6\baselineskip}
\[
\begin{aligned}Q(1+3i)\varphi&=Q^{10}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}P(1+4i)\varphi&=(1+4i)PQ^{16}-(20+12i)P^5Q^{12}\\[5pt]&\quad{}-(10-28i)P^9Q^8\\[5pt]&\quad{}+(12-20i)P^{13}Q^4+P^{17}\end{aligned}
\]
\Needspace{6\baselineskip}
\[
\begin{aligned}Q(1+4i)\varphi&=\end{aligned}
\]

\SourceLeaf{421}
\Needspace{14\baselineskip}
\[
\begin{aligned}
P(1+ni)\varphi
 &= (1+in)PQ^{nn}
 \\[5pt]&\quad{}-\left(\dfrac{nn.nn-1}{12}+\dfrac{n.nn-1.nn-4}{60}i\right)P^5Q^{nn-4}+{}\\[7pt]
 &= (1+in)PQ^{nn}\\[5pt]&\quad{}-\dfrac{n.nn-1.1+in.n-4i}{60}P^5Q^{nn-4}
\end{aligned}
\]
Unter den Zahlen $y=x,\ 2x+1,\ 2x+i,\ 2x-1,\ 2x-i$ ist immer wenigstens eine (oder drei oder alle), die die Lösung der Kongruenz $1-y^4\equiv zz$ nach einem beliebigen Modul ermöglicht.
\Needspace{28\baselineskip}
\[
\slemn X=x,\qquad \slemn Y=y,\qquad \slemn Z=z
\]
\Needspace{22\baselineskip}
\[
\begin{gathered}\slemn(X+Y+Z)=\\[7pt]
\dfrac{\begin{aligned}
 &-2xyz(xx+yy+zz-xxyyzz)\\[4pt]&\quad{}+x\surd(1-y^4).\surd(1-z^4)\\[3pt]&\quad{}.(1-yyzz+xxzz+xxyy)\\
 &+y\surd(1-x^4).\surd(1-z^4)\\[3pt]&\quad{}.(1+yyzz-xxzz+xxyy)\\
 &+z\surd(1-x^4).\surd(1-y^4)\\[3pt]&\quad{}.(1+yyzz+xxzz-xxyy)
\end{aligned}}{\begin{gathered}1+2yyzz+2xxzz+2xxyy+y^4z^4\\[4pt]{}+x^4z^4+x^4y^4-2x^4yyzz\\[4pt]{}-2xxy^4zz-2xxyyz^4\end{gathered}}\end{gathered}
\]

\Needspace{18\baselineskip}
Ist
\Needspace{14\baselineskip}
\[
\begin{array}{rll}
\varphi+\varphi^{\prime}+\varphi^{\prime\prime}=0,\\[5pt]&\slemn\varphi=x&\clemn\varphi=y\\[4pt]
&\slemn\varphi^{\prime}=x^{\prime}&\clemn\varphi^{\prime}=y^{\prime}\\[4pt]
&\slemn\varphi^{\prime\prime}=x^{\prime\prime}&\clemn\varphi^{\prime}=y^{\prime\prime}
\end{array}
\]
so ist
\Needspace{10\baselineskip}
\[
\begin{aligned}x(y-y^{\prime}y^{\prime\prime})&=x^{\prime}(y^{\prime}-yy^{\prime\prime})=x^{\prime\prime}(y^{\prime\prime}-yy^{\prime}),\\[7pt]&\qquad
y^{\prime\prime}=\dfrac{xy-x^{\prime}y^{\prime}}{xy^{\prime}-x^{\prime}y}\end{aligned}
\]
\Needspace{24\baselineskip}
\begin{center}
\small
\begin{tabular}{r|r|l}
\multicolumn{1}{c}{$Q$}&\multicolumn{1}{c}{}&\multicolumn{1}{c}{}\\
$-1+2i$&$5$&$1+(-1+2i)x^4$\\[9pt]
$-3$&$9$&$1+6x^4-3x^8$\\[9pt]
$+3+2i$&$13$&$\begin{aligned}[t]1+(-11+10i)x^4\\[3pt]{}+(7-4i)x^8+(3+2i)x^{12}\end{aligned}$\\[9pt]
$+1+4i$&$17$&$\begin{aligned}[t]1+(+12-20i)x^4\\[3pt]{}+(-10+28i)x^8-(20+12i)x^{12}\\[3pt]{}+(1+4i)x^{16}\end{aligned}$\\[9pt]
$5$&$25$&$\begin{aligned}[t]1+50x^4-125x^8\\[3pt]{}+300x^{12}-105x^{16}\\[3pt]{}-62x^{20}+5x^{24}\end{aligned}$
\end{tabular}
\end{center}

\Needspace{14\baselineskip}
für \hfill $x^4=+1$\quad und\quad $x^4=-1$\hfill\mbox{}

werden diese Funktionen jeweils den Quadraten und Würfeln
\Needspace{8\baselineskip}
\[
\begin{array}{rccccc}
\text{von}&1-i&-2&-2-2i&-4i&+8\\
\text{gleich für }M=&5&9&13&17&25
\end{array}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
Q(a+bi)\varphi={}&Q^{aa+bb}+\dfrac1{12}\{(a+bi)^4-(aa+bb)\}Q^{aa+bb-4}P^4\\[7pt]
&-\dfrac1{10080}\{(a+bi)^8+70(a+bi)^4(aa+bb)\\[5pt]&\quad{}-35(aa+bb)^2-336(a+bi)^4\\[5pt]&\quad{}+300(aa+bb)\}.\\[7pt]
&\quad.Q^{aa+bb-8}P^8\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\par\begin{center}\rule{.22\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}\pdfbookmark[0]{Über die Lemniskate}{de-de-curva-lemniscata}\hypertarget{de-de-curva-lemniscata}{}\zlabel{de-de-curva-lemniscata}\SourceLeaf{422}

\begin{center}
\textbf{ÜBER DIE LEMNISKATE.}\par\medskip
\rule{2cm}{0.3pt}
\end{center}

\CurvaArticle{1}{\textbf{1.}}
Setzt man das Integral $\int\frac{\mathrm{d}x}{\surd(1-x^4)}$ von $x=0$ bis $x=s$, $=\varphi$, so nennen wir $s$ den lemniskatischen Sinus von $\varphi$, $s=\sin\operatorname{lemn}\varphi$.

\Needspace{34\baselineskip}
\CurvaArticle{2}{\textbf{2.}}
Der Wert des Integrals von $x=0$ bis $x=1$ ist nach \textsc{Stirling} $=1.3110287771\;4605987$; wir haben diesen Wert unter Verwendung der Formel $\operatorname{arc}\sin\operatorname{lemn}\frac{7}{23}+2\operatorname{arc}\sin\operatorname{lemn}\frac12$ bis zur elften Ziffer als richtig gefunden (\textsc{Euler} hat $1.311031$). Für die Potenzen dieser Zahl, deren Doppeltes wir stets mit $\varpi$ bezeichnen werden, haben wir Folgendes gefunden
\Needspace{24\baselineskip}
\[
\begin{array}{r@{\quad}c@{\quad}r@{\quad}l@{\quad}l}
1& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &1.3110287771&4605990680&320.7\\[5pt]
2& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &1.7187964545&0509311.7&\\[5pt]
4& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &2.9542612520&1927863.4&\\[5pt]
5& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &3.8731215170&0712625\;4&\\[5pt]
6& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &5.0777737656&5251025.3&\\[5pt]
8& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &8.7276595451&8251569.0&\\[5pt]
9& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &11.4422128208&59&\\[5pt]
12& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &25.7837864151&41749&\\[5pt]
13& \mathord{.}\mathord{.}\mathord{.}\mathord{.} &33.8032859402&5&
\end{array}
\]

\SourceLeaf{423}
\Needspace{12\baselineskip}
\[
\begin{aligned}
\operatorname{log}\operatorname{brigg}\dfrac12\varpi&=0.1176122226\quad9692.2\\[5pt]
\operatorname{log}\operatorname{hyp}\dfrac12\varpi&=0.2708121550\quad7159155410\quad6425\\[5pt]
\operatorname{log}\operatorname{hyp}\varpi&=0.9639593356\quad3153686352\quad36577
\end{aligned}
\]
Den lemniskatischen Sinus von $(\tfrac12\varpi-a)$ werden wir den lemniskatischen Kosinus von $a$ nennen.

\Needspace{22\baselineskip}
\CurvaArticle{3}{\textbf{3.}}
Für die Gleichung
\Needspace{8\baselineskip}
\[
\dfrac{\mathrm{d}x}{\surd(1-x^4)}+\dfrac{\mathrm{d}y}{\surd(1-y^4)}=0
\]
findet sich das folgende vollständige Integral
\Needspace{12\baselineskip}
\[
\dfrac{x\surd\dfrac{1-yy}{1+yy}+y\surd\dfrac{1-xx}{1+xx}}
{1-xy\surd\dfrac{1-xx}{1+xx}\,\dfrac{1-yy}{1+yy}}=C
\]

Ein Integral derselben Gleichung ist aber
\Needspace{8\baselineskip}
\[
\operatorname{arc}\sin\operatorname{lemn}x+\operatorname{arc}\sin\operatorname{lemn}y=c
\]
\Needspace{24\baselineskip}
woraus folgt, dass $C$ eine Funktion von $c$ ist. Um zu sehen, welche, setzen wir $y=0$; dann wird $C=x$, $c=\operatorname{arc}\sin\operatorname{lemn}x$, also $c=\operatorname{arc}\sin\operatorname{lemn}C$ oder $C=\sin\operatorname{lemn}c$. Ist daher $\sin\operatorname{lemn}p=x$, $\sin\operatorname{lemn}q=y$, so wird
\Needspace{12\baselineskip}
\[
\sin\operatorname{lemn}(p+q)=
\dfrac{x\surd\dfrac{1-yy}{1+yy}+y\surd\dfrac{1-xx}{1+xx}}
{1-xy\surd\dfrac{1-xx}{1+xx}\,\dfrac{1-yy}{1+yy}}
\]

\Needspace{20\baselineskip}
Setzt man nun $p=\tfrac12\varpi$, $q=-a$, so folgt wegen
\Needspace{8\baselineskip}
\[
\sin\operatorname{lemn}(-a)=-\sin\operatorname{lemn}a,\quad
\sin\operatorname{lemn}\dfrac12\varpi=1
\]
\Needspace{10\baselineskip}
\[
\cos\operatorname{lemn}a=\surd\dfrac{1-\sin\operatorname{lemn}a^2}{1+\sin\operatorname{lemn}a^2}
\]
\Needspace{30\baselineskip}
Die vorangehende Form geht aber in die folgende über

\SourceLeaf{424}
\Needspace{14\baselineskip}
\[
\begin{aligned}\sin\operatorname{lemn}(p\pm q)&=\\[7pt]&\quad{}
\dfrac{\sin\operatorname{lemn}p\,\cos\operatorname{lemn}q\pm\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p}
{1\mp\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}\cos\operatorname{lemn}(p\pm q)&=\\[7pt]&\quad{}
\dfrac{\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q\mp\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q}
{1\pm\sin\operatorname{lemn}p\,\sin\operatorname{lemn}q\,\cos\operatorname{lemn}p\,\cos\operatorname{lemn}q}\end{aligned}
\]

\Needspace{24\baselineskip}
\noindent[Spätere Bemerkung:]

\noindent I.\hfill $\alpha+\varbeta+\gamma=180^{0}\;[=\varpi]$\hfill\mbox{}

Setzt man
\Needspace{12\baselineskip}
\[
\begin{array}{ll}
\sin\operatorname{lemn}\alpha=\operatorname{tang}a,&\cos\operatorname{lemn}\alpha=\cos A\\[5pt]
\sin\operatorname{lemn}\varbeta=\operatorname{tang}b,&\cos\operatorname{lemn}\varbeta=\cos B\\[5pt]
\sin\operatorname{lemn}\gamma=\operatorname{tang}c,&\cos\operatorname{lemn}\gamma=\cos C
\end{array}
\]
so sind $a,\ b,\ c,\ A,\ B,\ C$ Seiten und Winkel eines sphärischen Dreiecks, in dem
\Needspace{8\baselineskip}
\[
\dfrac{\sin A}{\sin a}=\dfrac{\sin B}{\sin b}=\dfrac{\sin C}{\sin c}=\surd2
\]

\Needspace{24\baselineskip}
\par\Needspace{7\baselineskip}\noindent II.\hfill $\alpha+\varbeta+\gamma=90^{0}\;[=\tfrac12\varpi]$\hfill\mbox{}

Setzt man
\Needspace{12\baselineskip}
\[
\begin{array}{ll}
\sin\operatorname{lemn}\alpha=\cos a,&\cos\operatorname{lemn}\alpha=-\operatorname{tang}A\\[5pt]
\sin\operatorname{lemn}\varbeta=\cos b,&\cos\operatorname{lemn}\varbeta=-\operatorname{tang}B\\[5pt]
\sin\operatorname{lemn}\gamma=\cos c,&\cos\operatorname{lemn}\gamma=-\operatorname{tang}C
\end{array}
\]
so sind $a,\ b,\ c,\ A,\ B,\ C$ wiederum Seiten und Winkel eines sphärischen Dreiecks, in dem
\Needspace{8\baselineskip}
\[
\dfrac{\sin A}{\sin a}=\dfrac{\sin B}{\sin b}=\dfrac{\sin C}{\sin c}=\surd\dfrac12
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{14\baselineskip}
\CurvaArticle{4}{[4.]}
Werden die Werte $s\;[=\sin\frac{\pi}{\varpi}\varphi]$, die $\sin\operatorname{lemn}\varphi=0$ ergeben, nach den bekannten Regeln als Erzeuger eines unendlichen Produkts aufgefasst und ebenso die Werte von $s$, die $\sin\operatorname{lemn}\varphi=\infty$ ergeben, und sei das erste Produkt $P\varphi$, das zweite $Q\varphi$, so wird man (was wir streng beweisen können) setzen dürfen
\[
\sin\operatorname{lemn}\varphi=\dfrac{P\varphi}{Q\varphi}
\]

\Needspace{26\baselineskip}
\SourceLeaf{425}
\noindent Es ist dabei
\Needspace{12\baselineskip}
\[
\begin{aligned}P\varphi &=\alpha s
 \Bigl(1+\dfrac{4ss}{(e^{\pi}-e^{-\pi})^{2}}\Bigr)
 \Bigl(1+\dfrac{4ss}{(e^{2\pi}-e^{-2\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1+\dfrac{4ss}{(e^{3\pi}-e^{-3\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}Q\varphi &=
 \Bigl(1-\dfrac{4ss}{(e^{\frac12\pi}+e^{-\frac12\pi})^{2}}\Bigr)
 \Bigl(1-\dfrac{4ss}{(e^{\frac32\pi}+e^{-\frac32\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1-\dfrac{4ss}{(e^{\frac52\pi}+e^{-\frac52\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\[
\begin{aligned}\alpha &=\dfrac{\varpi}{\pi}\end{aligned}
\]
\Needspace{28\baselineskip}
Setzt man ebenso
\Needspace{12\baselineskip}
\[
\begin{aligned}p\varphi &=c
 \Bigl(1-\dfrac{4ss}{(e^{\pi}+e^{-\pi})^{2}}\Bigr)
 \Bigl(1-\dfrac{4ss}{(e^{2\pi}+e^{-2\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1-\dfrac{4ss}{(e^{3\pi}+e^{-3\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}q\varphi &=
 \Bigl(1+\dfrac{4ss}{(e^{\frac12\pi}-e^{-\frac12\pi})^{2}}\Bigr)
 \Bigl(1+\dfrac{4ss}{(e^{\frac32\pi}-e^{-\frac32\pi})^{2}}\Bigr)
 \\[9pt]&\quad{}\Bigl(1+\dfrac{4ss^{\prime}}{(e^{\frac52\pi}-e^{-\frac52\pi})^{2}}\Bigr)\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\noindent so ist
\[
\cos\operatorname{lemn}\varphi=\dfrac{p\varphi}{q\varphi}
\]
\Needspace{26\baselineskip}
\CurvaArticle{5}{[5.]}
\Needspace{12\baselineskip}
\[
\begin{aligned}
{}^{4}\!\surd 2\, .\,P(\varphi+\dfrac12\varpi)&=p\varphi\\[5pt]
{}^{4}\!\surd 2\, .\,Q(\varphi+\dfrac12\varpi)&=q\varphi
\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}
p(\varphi+\dfrac12\varpi)&=-{}^{4}\!\surd 2\, .\,P\varphi\\[5pt]
q(\varphi+\dfrac12\varpi)&=\phantom{-}{}^{4}\!\surd 2\, .\,Q\varphi
\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}
Pi\psi\varpi&=ie^{\pi\psi\psi}P\psi\varpi\\[5pt]
Qi\psi\varpi&=e^{\pi\psi\psi}Q\psi\varpi\\[5pt]
pi\psi\varpi&=e^{\pi\psi\psi}q\psi\varpi\\[5pt]
qi\psi\varpi&=e^{\pi\psi\psi}p\psi\varpi
\end{aligned}
\]
\Needspace{18\baselineskip}
\noindent [Werden die an anderer Stelle untersuchten Reihen auf Seite 405 dieses Bandes
\Needspace{16\baselineskip}
\[
\begin{aligned}
&\varphi-\dfrac1{60}\varphi^{5}-\dfrac1{10080}\varphi^{9}+\mathord{.}\mathord{.}\\[5pt]
&1+\dfrac1{12}\varphi^{4}-\dfrac1{10080}\varphi^{8}+\mathord{.}\mathord{.}\\[5pt]
&1-\dfrac12\varphi\varphi-\dfrac1{24}\varphi^{4}-\mathord{.}\mathord{.}\mathord{.}\\[5pt]
&1+\dfrac12\varphi\varphi-\dfrac1{24}\varphi^{4}+\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\noindent der Reihe nach mit $\mathfrak{P}\varphi$, $\mathfrak{Q}\varphi$, $\mathfrak{p}\varphi$, $\mathfrak{q}\varphi$ bezeichnet, so gilt:]
\Needspace{16\baselineskip}
\[
\begin{aligned}
\mathfrak{P}\psi\varpi&=e^{\frac12\pi\psi\psi}P\psi\varpi
\\[5pt] \mathfrak{p}\psi\varpi&=e^{\frac12\pi\psi\psi}p\psi\varpi\\[5pt]
\mathfrak{Q}\psi\varpi&=e^{\frac12\pi\psi\psi}Q\psi\varpi
\\[5pt] \mathfrak{q}\psi\varpi&=e^{\frac12\pi\psi\psi}q\psi\varpi
\end{aligned}
\]

\Needspace{24\baselineskip}
\SourceLeaf{426}
\CurvaArticle{6}{[6.]}
Aus den oben angegebenen Ausdrücken folgt
\Needspace{22\baselineskip}
\[
\begin{aligned}
\sin\operatorname{lemn}\varphi
&=\dfrac{\dfrac{\pi}{\varpi}(e^{\frac12\pi}-e^{-\frac12\pi})}
        {e^{\frac12\pi}-2s+e^{-\frac12\pi}}
 -\dfrac{\dfrac{\pi}{\varpi}(e^{\frac12\pi}-e^{-\frac12\pi})}
        {e^{\frac12\pi}+2s+e^{-\frac12\pi}}\\[5pt]
&\quad-\dfrac{\dfrac{\pi}{\varpi}(e^{\frac32\pi}-e^{-\frac32\pi})}
        {e^{\frac32\pi}-2s+e^{-\frac32\pi}}
 +\dfrac{\dfrac{\pi}{\varpi}(e^{\frac32\pi}-e^{-\frac32\pi})}
        {e^{\frac32\pi}+2s+e^{-\frac32\pi}}\\[5pt]
&\quad+\text{usw.}\\[5pt]
\cos\operatorname{lemn}\varphi&= 
\end{aligned}
\]
\Needspace{14\baselineskip}
Hieraus folgt
\Needspace{14\baselineskip}
\[
\begin{aligned}\sin\operatorname{lemn}\psi\varpi
&=\dfrac{\pi}{\varpi}\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\sin\psi\pi
\\[7pt]&\quad{}-\dfrac{\pi}{\varpi}\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3\psi\pi
+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{16\baselineskip}
\CurvaArticle{7}{[7.]}
\Needspace{14\baselineskip}
\[
\begin{aligned}\log(1+\mu\cos\varphi)
&=2\Bigl\{\dfrac{\mu}{1+\surd(1-\mu\mu)}\cos\varphi
\\[7pt]&\quad{}-\Bigl(\dfrac{\mu}{1+\surd(1-\mu\mu)}\Bigr)^{2}\dfrac{\cos2\varphi}{2}
\\[7pt]&\quad{}+\Bigl(\dfrac{\mu}{1+\surd(1-\mu\mu)}\Bigr)^{3}\dfrac{\cos3\varphi}{3}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log Q\psi\varpi&=-\dfrac12\log2+\dfrac1{12}\pi\\[5pt]
&\quad+\dfrac{2}{e^{\pi}-e^{-\pi}}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{2\pi}-e^{-2\pi}}\cos4\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{2}{e^{3\pi}-e^{-3\pi}}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log P\psi\varpi&=\dfrac12\log2-\dfrac16\pi+\log\sin\psi\pi\\[5pt]
&\quad-\dfrac{2}{e^{2\pi}-1}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{4\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{6\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log q\psi\varpi&=-\dfrac14\log2+\dfrac1{12}\pi\\[5pt]
&\quad-\dfrac{2}{e^{\pi}-e^{-\pi}}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{2\pi}-e^{-2\pi}}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{3\pi}-e^{-3\pi}}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log p\psi\varpi&=\dfrac34\log2-\dfrac16\pi+\log\cos\psi\pi\\[5pt]
&\quad+\dfrac{2}{e^{2\pi}-1}\cos2\psi\pi
-\dfrac12\dfrac{2}{e^{4\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{2}{e^{6\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}
\log\sin\operatorname{lemn}\psi\varpi&=\log2-\dfrac14\pi+\log\sin\psi\pi\\[5pt]
&\quad-\dfrac{2}{e^{\pi}-1}\cos2\psi\pi
+\dfrac12\dfrac{2}{e^{2\pi}-1}\cos4\psi\pi
\\[7pt]&\quad{}-\dfrac13\dfrac{2}{e^{3\pi}-1}\cos6\psi\pi-\mathord{.}\mathord{.}
\end{aligned}
\]

\Needspace{36\baselineskip}
\SourceLeaf{427}
\Needspace{22\baselineskip}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}l@{\quad}l}
\log Q\psi\pi={}&-&0.0847742372&7&\\[5pt]
&+&0.0865895371&57&\cos2\psi\pi\\[5pt]
&-&0.0018674144&52&\cos4\psi\pi\\[5pt]
&+&0.0000537996&86&\cos6\psi\pi\\[5pt]
&-&17436&71&\cos8\psi\pi\\[5pt]
&+&602&81&\cos10\psi\pi\\[5pt]
&-&21&71&\cos12\psi\pi\\[5pt]
&+&&81&\cos14\psi\pi\\[5pt]
&-&&\phantom{0}3&\cos16\psi\pi
\end{array}
\]
\Needspace{16\baselineskip}
\[
\begin{array}{r@{\;}c@{\;}r@{\;}l@{\quad}l}
\log P\psi\varpi={}&\multicolumn{4}{l}{\log\sin\psi\pi}\\[5pt]
&-&0.1770251853&2&\\[5pt]
&-&0.0037418731&98&\cos2\psi\pi\\[5pt]
&-&34873&54&\cos4\psi\pi\\[5pt]
&-&43&42&\cos6\psi\pi\\[5pt]
&-&&\phantom{0}6&\cos8\psi\pi
\end{array}
\]
\Needspace{20\baselineskip}
\CurvaArticle{8}{[8.]}
\Needspace{18\baselineskip}
\[
\begin{aligned}\sin\operatorname{lemn}\psi\varpi
&=\\[8pt]&\quad{}\surd\dfrac{4}{e^{\frac12\pi}}\, .\,
\dfrac{\sin\psi\pi-e^{-2\pi}\sin3\psi\pi+e^{-6\pi}\sin5\psi\pi-\mathord{.}\mathord{.}}
{1+2e^{-\pi}\cos2\psi\pi+2e^{-4\pi}\cos4\psi\pi-\mathord{.}\mathord{.}}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}P\psi\varpi&=2^{\frac34}\surd\dfrac{\pi}{\varpi}\, .\,
\\[7pt]&\quad{}\bigl\{e^{-\frac14\pi}\sin\psi\pi-e^{-\frac94\pi}\sin3\psi\pi
+e^{-\frac{25}{4}\pi}\sin5\psi\pi-\mathord{.}\mathord{.}\bigr\}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}Q\psi\varpi&=\dfrac{1}{2^{\frac14}}\surd\dfrac{\pi}{\varpi}\, .\,
\\[7pt]&\quad{}\bigl\{1+2e^{-\pi}\cos2\psi\pi+2e^{-4\pi}\cos4\psi\pi-\mathord{.}\mathord{.}\bigr\}\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
1-2e^{-\pi}+2e^{-4\pi}-2e^{-9\pi}+\mathord{.}\mathord{.}\mathord{.}\mathord{.}
&=\surd\dfrac{\varpi}{\pi}\\[5pt]
e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}{4}\pi}+\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}\mathord{.}
&=\dfrac12\surd\dfrac{\varpi}{\pi}
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
\surd\dfrac{\varpi}{\pi}&=0.9135791381\;5611682140\;724259\\[5pt]
2e^{-\frac14\pi}&=0.9118762555\;3199247353\;1842589456\;058838833\\[5pt]
2e^{-\frac94\pi}&=0.0017028766\;8561031607\;1704906\\[5pt]
2e^{-\frac{25}{4}\pi}&=.\,.\,.\,.\,.\,.\,.\,.\,.59\;3851399312\;9644497731\;18\\[5pt]
2e^{-\frac{49}{4}\pi}&=.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\;.\,.\,.\,.\,.\,.3867\;40505991
\end{aligned}
\]

\Needspace{18\baselineskip}
\SourceLeaf{428}
\Needspace{18\baselineskip}
\[
\begin{aligned}
2e^{-\pi}&=0.0864278365\ 2754449954\ 8835474343\ 4560225514\\[5pt]
2e^{-4\pi}&=0.0000069746\ 8471241799\ 0983550387\ 96535\\[5pt]
2e^{-9\pi}&=\text{. .......... .105109703 5201288}\\[5pt]
2e^{-16\pi}&=\text{. .......... .......... .295807}
\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{20\baselineskip}
\CurvaArticle{9}{[9.]}
\Needspace{18\baselineskip}
\[
\begin{aligned}\dfrac{1}{\sin\operatorname{lemn}\psi\varpi}
&=\dfrac{\pi}{\varpi}\biggl(\dfrac{1}{\sin\psi\pi}
-\dfrac{4}{e^{\pi}+1}\sin\psi\pi
\\[7pt]&\quad{}-\dfrac{4}{e^{3\pi}+1}\sin3\psi\pi
-\dfrac{4}{e^{5\pi}+1}\sin5\psi\pi-.\,.\biggr).\end{aligned}
\]
\Needspace{24\baselineskip}
\[
\begin{aligned}
\dfrac{1}{P\psi\varpi}
&=\dfrac{\pi}{\varpi}\biggl[\dfrac{1}{\sin\psi\pi}
\\[7pt]&\quad{}-4(e^{-2\pi}-e^{-6\pi}+e^{-12\pi}-\mathord{.}\mathord{.}\mathord{.})\sin\psi\pi\\[5pt]
&-4(e^{-4\pi}-e^{-10\pi}+e^{-18\pi}-\mathord{.}\mathord{.}\mathord{.})\sin3\psi\pi\\[5pt]
&-4(e^{-6\pi}-e^{-14\pi}+e^{-24\pi}-\mathord{.}\mathord{.}\mathord{.})\sin5\psi\pi\\[5pt]
&-.\,.
\end{aligned}
\]
\Needspace{16\baselineskip}
\CurvaArticle{10}{[10].}
\Needspace{12\baselineskip}
\[
\begin{aligned}
\sin\operatorname{lemn}\psi\varpi&=\operatorname{tang}u\pi\\[5pt]
\pi\,\mathrm{d}u&=\varpi\cos\operatorname{lemn}\psi\varpi.\mathrm{d}\psi
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}\cos\operatorname{lemn}\psi\varpi
&=\dfrac{\pi}{\varpi}\biggl(
\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\cos\psi\pi
\\[7pt]&\quad{}+\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\cos3\psi\pi+\mathord{.}\mathord{.}\mathord{.}\biggr)\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}u\pi&=\dfrac{4}{e^{\frac12\pi}+e^{-\frac12\pi}}\sin\psi\pi
\\[7pt]&\quad{}+\dfrac13\dfrac{4}{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3\psi\pi+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
1+2p\cos\varphi+2pp\cos2\varphi+\mathord{.}\mathord{.}\mathord{.}
=\dfrac{\dfrac1p-p}{\dfrac1p+p-2\cos\varphi}
\]
\Needspace{12\baselineskip}
\[
1-2p\cos\varphi+2pp\cos2\varphi-\mathord{.}\mathord{.}\mathord{.}
=\dfrac{\dfrac1p-p}{\dfrac1p+p+2\cos\varphi}
\]
\Needspace{12\baselineskip}
\[
p\cos\varphi+p^3\cos3\varphi+\mathord{.}\mathord{.}\mathord{.}
=\dfrac{(\dfrac1p-p)\cos\varphi}{(\dfrac1p+p)^2-4\cos\varphi^2}
\]
\Needspace{12\baselineskip}
\[
2p\sin\varphi+\dfrac23p^3\sin3\varphi+\mathord{.}\mathord{.}\mathord{.}
=\operatorname{arc\,tang}\dfrac{2\sin\varphi}{\dfrac1p-p}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}\dfrac12u\pi
&=\operatorname{arc\,tang}\dfrac{2\sin\psi\pi}{e^{\frac12\pi}-e^{-\frac12\pi}}
\\[7pt]&\quad{}-\operatorname{arc\,tang}\dfrac{2\sin\psi\pi}{e^{\frac32\pi}-e^{-\frac32\pi}}+\mathord{.}\mathord{.}\mathord{.}\end{aligned}
\]

\Needspace{32\baselineskip}
\SourceLeaf{429}
\CurvaArticle{11}{[11.]}
\Needspace{28\baselineskip}
\[
\begin{aligned}
(P\psi\varpi)^2
&=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\cos\dfrac18\pi}
\\[6pt]&\quad{}(1+2e^{-2\pi}\cos4\psi\pi+2e^{-8\pi}\cos8\psi\pi+\mathord{.}\mathord{.}\mathord{.})\\[4pt]
&\quad-\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\sin\dfrac18\pi}
\\[7pt]&\quad{}(2e^{-\frac12\pi}\cos2\psi\pi+2e^{-\frac92\pi}\cos6\psi\pi
+2e^{-\frac{25}2\pi}\cos10\psi\pi+\mathord{.}\mathord{.}\mathord{.})
\end{aligned}
\]
\Needspace{22\baselineskip}
\[
\begin{aligned}
(Q\psi\varpi)^2
&=2^{\frac34}\cos\dfrac18\pi.\surd\dfrac\pi\varpi.
(1+2e^{-2\pi}\cos4\psi\pi+\mathord{.}\mathord{.}\mathord{.}\\[5pt]
&\quad+2^{\frac34}\sin\dfrac18\pi.\surd\dfrac\pi\varpi.
(2e^{-\frac12\pi}\cos2\psi\pi+\mathord{.}\mathord{.}\mathord{.}
\end{aligned}
\]
\Needspace{14\baselineskip}
\[
A=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac72}\cos\dfrac18\pi},
\qquad
B=\dfrac{\surd\dfrac\pi\varpi}{2^{\frac74}\sin\dfrac18\pi}
\]
\Needspace{20\baselineskip}
\[
\begin{aligned}
0.3522376226\ 6118372314&=A\\[5pt]
0.3535519576\ 3585935635&=2Be^{-\frac12\pi}\\[5pt]
0.0013155679\ 2352259042&=2Ae^{-2\pi}\\[5pt]
0.0000012329\ 5741446398&=2Be^{-\frac92\pi}\\[5pt]
\text{. .......... 0856752170}&=2Ae^{-8\pi}\\[5pt]
\text{. .......... ......1494}&=2Be^{-\frac{25}2\pi}
\end{aligned}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{18\baselineskip}
\CurvaArticle{12}{[12.]}
\begin{center}Verschiedene verborgene Reihensummationen.\end{center}
\Needspace{14\baselineskip}
\[
\begin{aligned}1^{0}\quad&
\biggl[\dfrac{2}{e^\pi+e^{-\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{2\pi}+e^{-2\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{3\pi}+e^{-3\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac{\varpi\varpi}{\pi\pi}-\dfrac{1}{2\pi}-\dfrac12\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}2^{0}\quad&
\biggl[\dfrac{2}{e^{\frac12\pi}-e^{-\frac12\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac32\pi}-e^{-\frac32\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac52\pi}-e^{-\frac52\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac{\varpi\varpi}{\pi\pi}-\dfrac{1}{2\pi}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}3^{0}\quad&
\biggl[\dfrac{2}{e^\pi-e^{-\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{2\pi}-e^{-2\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{3\pi}-e^{-3\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac16-\dfrac{1}{2\pi}\end{aligned}
\]
\Needspace{14\baselineskip}
\[
\begin{aligned}4^{0}\quad&
\biggl[\dfrac{2}{e^{\frac12\pi}+e^{-\frac12\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac32\pi}+e^{-\frac32\pi}}\biggr]^2
+\biggl[\dfrac{2}{e^{\frac52\pi}+e^{-\frac52\pi}}\biggr]^2+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac{1}{2\pi}\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}5^{0}\quad&
\dfrac{2}{e^{\frac12\pi}+e^{-\frac12\pi}}
+\dfrac{2}{e^{\frac32\pi}+e^{-\frac32\pi}}+\mathord{.}\mathord{.}\mathord{.}
\\[8pt]&=\dfrac12\dfrac\varpi\pi\end{aligned}
\]
\nopagebreak[4]
\[
\begin{aligned}6^{0}\quad&\end{aligned}
\]

\Needspace{18\baselineskip}
\SourceLeaf{430}
\CurvaArticle{13}{[13.]}
\begin{center}\textit{Zur Lemniskate gehörige Rechnungen.}\end{center}
\Needspace{18\baselineskip}
\[
\begin{aligned}
\{(\sin\operatorname{lemn}\dfrac25\varpi)^2
+(\sin\operatorname{lemn}\dfrac45\varpi)^2\}^2&=14\surd5-30\\[5pt]
\{(\sin\operatorname{lemn}\dfrac25\varpi)^2
-(\sin\operatorname{lemn}\dfrac45\varpi)^2\}^2&=10\surd5-22
\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{gathered}
\dfrac12(\sin\operatorname{lemn}\dfrac25\varpi)^4
+\dfrac12(\sin\operatorname{lemn}\dfrac45\varpi)^4
\\[5pt]=6\surd5-13\\[5pt]
=0.4164078649\ 9873817845\ 5042012387\ 65741
\end{gathered}
\]
\Needspace{16\baselineskip}
\[
\begin{gathered}
\{\dfrac12(\sin\operatorname{lemn}\dfrac25\varpi)^4
-\dfrac12(\sin\operatorname{lemn}\dfrac45\varpi)^4\}^4
\\[5pt]=340-152\surd5\\[5pt]
=0.1176674200\ 3196614580\ 5602352846\ 01228
\end{gathered}
\]
\Needspace{10\baselineskip}
\noindent daraus die Wurzel
\[
0.3430268503\ 0761971797\ 7310507555\ 85731
\]
\noindent also
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac45\varpi)^4
&=\\[5pt]&\quad{}0.0733810146\ 9111846047\ 7731504831\ 80010\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac25\varpi)^4
&=\\[5pt]&\quad{}0.7594347153\ 0635789643\ 2352519943\ 51472\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac45\varpi)^2
&=\\[5pt]&\quad{}0.2708893033\ 8999814497\ 30710\end{aligned}
\]
\Needspace{12\baselineskip}
\[
\begin{aligned}(\sin\operatorname{lemn}\dfrac25\varpi)^2
&=\\[5pt]&\quad{}0.8714555153\ 9155336074\ 646029\end{aligned}
\]
\Needspace{18\baselineskip}
\[
\begin{aligned}
Q\dfrac1{10}\varpi
&={}^{5}\!\surd(\dfrac34\cos\dfrac1{10}\pi+\dfrac14\sin\dfrac1{10}\pi)\\[5pt]
Q\dfrac2{10}\varpi
&={}^{5}\!\surd(\dfrac34\cos\dfrac1{10}\pi-\dfrac14\sin\dfrac1{10}\pi)
\end{aligned}
\]
\Needspace{18\baselineskip}
\CurvaArticle{14}{[14.]}
\begin{center}\textit{Lemniskatische Funktion.}\end{center}
\Needspace{10\baselineskip}
\[
\int\dfrac{\mathrm{d}x}{\surd(1-x^4)}=\varphi,
\qquad
\int\dfrac{\mathrm{d}X}{\surd(1-X^4)}=\Phi
\]
\Needspace{18\baselineskip}
\[
\begin{array}{rcccc}
\text{Es verhalten sich}&1&x&\surd(1-xx)&\surd(1+xx)\\[5pt]
\text{wie}&p&q&r&s\\[7pt]
\text{und}&1&X&\surd(1-XX)&\surd(1+XX)\\[5pt]
\text{wie}&P&Q&R&S\quad.
\end{array}
\]
\Needspace{18\baselineskip}
\noindent so verhalten sich die $\varphi+\Phi$ entsprechenden Größen

\SourceLeaf{431}
\begingroup\small\setlength{\arraycolsep}{4pt}\[
\begin{array}{@{}ll|l|l|l@{}}
\text{wie}&ppPP+qqQQ&pqRS+rsPQ&prPR-qsQS&psPS+qrQR\\
\text{oder}&pqRS-rsPQ&qqPP-ppQQ&qrPS-psQR&qsPR-prQS\\
\text{oder}&prPR+qsQS&qrPS+psQR&ppRR-qqSS&2pqPQ+rsRS\\
&&&=rrPP-ssQQ&\\
\text{oder}&psPS-qrQR&qsRR+prQS&rsRS-2pqPQ&ssPP+rrQQ\\
&&&&=ppSS+qqRR
\end{array}
\]\endgroup
\Needspace{12\baselineskip}
\noindent Es sei
\[
\begin{aligned}
\sin\operatorname{lemn}X&=x\\[5pt]
\sin\operatorname{lemn}Y&=y\\[5pt]
\sin\operatorname{lemn}Z&=z
\end{aligned}
\]
\Needspace{12\baselineskip}
\noindent und $X,\ Y,\ Z$ seien so voneinander abhängig, dass
\[
X+Y+Z=0
\]
\Needspace{10\baselineskip}
\noindent Man setze
\[
\int xx\,\mathrm{d}X=FX
\]
\noindent und
\[
FX+FY+FZ=u
\]
\Needspace{18\baselineskip}
\noindent Aus früher vorgekommenen Formeln folgt
\[
\begin{aligned}
xx-zz&=yz\surd(1-x^4)-xy\surd(1-z^4)\\[5pt]
yy-zz&=xz\surd(1-y^4)-xy\surd(1-z^4)\\[5pt]
xx-yy&=yz\surd(1-x^4)-xz\surd(1-y^4)
\end{aligned}
\]
\Needspace{16\baselineskip}
\noindent Aus
\[
\begin{aligned}
\mathrm{d}u&=\dfrac{xx\,\mathrm{d}x}{\surd(1-x^4)}
+\dfrac{yy\,\mathrm{d}y}{\surd(1-y^4)}
+\dfrac{zz\,\mathrm{d}z}{\surd(1-z^4)}\\[5pt]
0&=\dfrac{\mathrm{d}x}{\surd(1-x^4)}
+\dfrac{\mathrm{d}y}{\surd(1-y^4)}
+\dfrac{\mathrm{d}z}{\surd(1-z^4)}
\end{aligned}
\]
\Needspace{22\baselineskip}
\noindent folgt
\[
\begin{aligned}
\mathrm{d}u&=(yy-xx)\dfrac{\mathrm{d}y}{\surd(1-y^4)}
+(zz-xx)\dfrac{\mathrm{d}z}{\surd(1-z^4)}\\[5pt]
&=xz\,\mathrm{d}y+xy\,\mathrm{d}z-yz.\surd(1-x^4).
\\[7pt]&\quad{}\biggl[\dfrac{\mathrm{d}y}{\surd(1-y^4)}+\dfrac{\mathrm{d}z}{\surd(1-z^4)}\biggr]\\[5pt]
&=xz\,\mathrm{d}y+xy\,\mathrm{d}z+yz\,\mathrm{d}x=\mathrm{d}.xyz
\end{aligned}
\]
\Needspace{12\baselineskip}
\SourceLeaf{432}

also
\[
u=xyz
\]
Es ist folglich
\Needspace{12\baselineskip}
\[
\begin{aligned}F(a+b)&=Fa+Fb\\[7pt]&\quad{}-\sin\operatorname{lemn}a.\sin\operatorname{lemn}b.\sin\operatorname{lemn}(a+b)\end{aligned}
\]
Setzt man
\[
Fa-\frac{a}{90^{0}}F90^{0}=Ga
\]
\Needspace{12\baselineskip}
so ist
\[
\begin{aligned}G(a+b)&=Ga+Gb\\[7pt]&\quad{}-\sin\operatorname{lemn}a.\sin\operatorname{lemn}b.\sin\operatorname{lemn}(a+b)\end{aligned}
\]
\Needspace{10\baselineskip}
\[
Ga=\frac{\mathrm dQa}{Qa.\mathrm da}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{18\baselineskip}
\CurvaArticle{15}{[15.]}
\Needspace{16\baselineskip}
\[
\begin{aligned}\frac{\varpi}{\pi}&=\Bigl\{1+\Bigl(\frac12\Bigr)^2.\frac12+
\Bigl(\frac{1.3}{2.4}\Bigr)^2.\frac14+
\\[7pt]&\quad{}\Bigl(\frac{1.3.5}{2.4.6}\Bigr)^2\frac18+..\Bigr\}\surd {\frac12}\end{aligned}
\]
\Needspace{16\baselineskip}
\[
\begin{aligned}\frac{\varpi}{\pi}&=\Bigl(1+\frac{1.3}{4.4}.\frac19+
\frac{1.3.5.7}{4.4.8.8}.\frac1{81}+
\\[7pt]&\quad{}\frac{1.3.5.7.9.11}{4.4.8.8.12.12}.\frac1{729}+..\Bigr)\surd {\frac23}\end{aligned}
\]
\Needspace{20\baselineskip}
\[
\begin{aligned}\frac{\varpi}{\pi}-\frac2{\varpi}&=\Bigl(\frac14.\frac13+\frac{1.3.5}{4.4.8}.\frac1{27}+
\\[7pt]&\quad{}\frac{1.3.5.7.9}{4.4.8.8.12}.\frac1{243}+
\frac{1.3.5.7.9.11.13}{4.4.8.8.12.12.16}.\frac1{2187}+..\Bigr)\surd {\frac23}\end{aligned}
\]

\Needspace{26\baselineskip}
\CurvaArticle{16}{[16.]}
Setzt man
\[
\frac1{\mathrm M(1,\cos\varphi)}=N+a\cos2\varphi+b\cos4\varphi+\ .\ .\ .
\]
so ist
\begingroup\small\[
\begin{array}{rl@{\hspace{12pt}}rl}
N&=1.393203&-\frac1\pi\log(1-\cos2\varphi)&=+0.220635\\
a&=0.581803&&+0.636620\cos2\varphi\\
b&=0.309601&&+0.318310\cos4\varphi\\
c&=0.209449&&+0.212207\cos6\varphi\\
d&=0.157960&&+0.159155\cos8\varphi\\
e&=0.126704.&&+0.127324\cos10\varphi
\end{array}
\]\endgroup

\Needspace{16\baselineskip}
\SourceLeaf{433}

\Needspace{12\baselineskip}
\[
N=\left(\frac{3.3.7.7.11.11.15}{2.4.6.8.10.12.14}\ .\ .\ .\right)^2
=2\frac{\varpi\varpi}{\pi\pi}
\]
\Needspace{12\baselineskip}
\[
a=\frac12\left(\frac{5.5}{4.6}.\frac{9.9}{8.10}.\frac{13.13}{12.14}\ .\ .\ .\right)^2
=\frac4{\varpi\varpi}
\]
\Needspace{8\baselineskip}
\[
b=\frac29N
\]
\Needspace{10\baselineskip}
\[
\frac{\varpi}{\surd 8}=\frac{4.6.8.10.12.14}{5.5.9.9.13.13}\ .\ .\ .
\]
\Needspace{10\baselineskip}
\[
\frac{\varpi}{2}=\frac32.\frac45.\frac76.\frac89.\frac{11}{10}.\frac{12}{13}\ .\ .\ .
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{20\baselineskip}
\CurvaArticle{17}{[17.]}
\[
\begin{aligned}
&1+\Bigl(\frac12\Bigr)^3x^4+\Bigl(\frac12.\frac34\Bigr)^3x^8+
\\[7pt]&\quad{}\Bigl(\frac12.\frac34.\frac56\Bigr)^3x^{12}+\ .\ .\ .\\[5pt]
&=\Bigl\{1+\Bigl(\frac14\Bigr)^2x^4+\Bigl(\frac14.\frac58\Bigr)^2x^8+
\\[7pt]&\quad{}\Bigl(\frac14.\frac58.\frac9{12}\Bigr)^2x^{12}+\ .\ .\Bigr\}^2
\end{aligned}
\]
\Needspace{12\baselineskip}
\textit{Beweis.} Man setze
\[
1+\left(\frac14\right)^2x^4+\left(\frac14.\frac58\right)^2x^8+\ .\ .\ .=t
\]
\Needspace{12\baselineskip}
Schreibt man nun
\[
x(x^4-1)\frac{\mathrm{dd}t}{\mathrm dx^2}-(3x^4-1)\frac{\mathrm dt}{\mathrm dx}+x^3t=R,\quad R=0
\]
\Needspace{16\baselineskip}
so folgt auch
\[
\begin{aligned}&0=x\frac{\mathrm dR}{\mathrm dx}+R;\\[7pt]&\text{und auch}\quad
0=2xt\frac{\mathrm dR}{\mathrm dx}+2\left(t+3x\frac{\mathrm dt}{\mathrm dx}\right)R\end{aligned}
\]
\Needspace{24\baselineskip}
Durch Ausmultiplizieren erhält man
\[
\begin{aligned}
0={}&xx(x^4-1)\left(2t\frac{\mathrm d^3t}{\mathrm dx^3}+6\frac{\mathrm dt}{\mathrm dx}\frac{\mathrm{dd}t}{\mathrm dx^2}\right)
\\[7pt]&\quad{}+3x(3x^4-1)\left(2t\frac{\mathrm{dd}t}{\mathrm dx^2}+2\frac{\mathrm dt}{\mathrm dx}\frac{\mathrm dt}{\mathrm dx}\right)\\[5pt]
&+(19x^4-1)2t\frac{\mathrm dt}{\mathrm dx}+8x^3tt
\end{aligned}
\]
\Needspace{16\baselineskip}
oder, wenn man $tt=u$ setzt
\[
\begin{aligned}0&=xx(x^4-1)\frac{\mathrm d^3u}{\mathrm dx^3}+3x(3x^4-1)\frac{\mathrm{dd}u}{\mathrm dx^2}
\\[7pt]&\quad{}+(19x^4-1)\frac{\mathrm du}{\mathrm dx}+8x^3u\end{aligned}
\]
\Needspace{12\baselineskip}
Als Lösung dieser Gleichung findet man
\[
u=1+\left(\frac12\right)^3x^4+\left(\frac{1.3}{2.4}\right)^3x^8+\ .\ .
\]

\Needspace{18\baselineskip}
\SourceLeaf{434}

Da nun
\[
t=\frac{\surd 8}{\pi}\int\frac{\mathrm dz}{{}^{4}\!\surd{(1-z^4)(1-x^4z^4)}}
\]
von $z=0$ bis $z=1$, ergibt sich für $x=1$,
\[
t=\frac{\surd 8}{\pi}.\frac{\varpi}{2}=\frac{\varpi}{\pi}\surd 2
\]
\Needspace{14\baselineskip}
und folglich
\[
1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+
\left(\frac{1.3.5}{2.4.6}\right)^3+\ .\ .\ .=2\frac{\varpi\varpi}{\pi\pi}
\]
\Needspace{24\baselineskip}
\begin{center}\textit{Dasselbe auf andere Weise}\end{center}
Der Wert der Reihe
\[
1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+
\left(\frac{1.3.5}{2.4.6}\right)^3+\ .\ .
\]
ist
\[
=\frac4{\pi\pi}\iint\frac{\mathrm d\varphi\,\mathrm d\psi}{\surd {(1-\cos\varphi^2\cos\psi^2)}}
\]
von $\varphi=0$ bis $\varphi=90^{0}$ und von $\psi=0$ bis $\psi=90^{0}$.
\Needspace{18\baselineskip}
Setzt man also $\cos\varphi\cos\psi=\cos\upsilon$, so wird derselbe Wert
\[
=\frac4{\pi\pi}\iint\frac{\mathrm d\varphi\,\mathrm d\upsilon}{\surd {(\cos\varphi^2-\cos\upsilon^2)}}
\]
und zwar von $\upsilon=0$ bis $\upsilon=90^{0}$ und von $\varphi=0$ bis $\varphi=\upsilon$.
\Needspace{18\baselineskip}
Setzt man schließlich $\varphi+\upsilon=f$, $\upsilon-\varphi=g$, so wird unser Ausdruck
\[
=\frac2{\pi\pi}\iint\frac{\mathrm df.\mathrm dg}{\surd {\sin f\sin g}}
\]
von $g=0$ bis $g=90^{0}$ und von $f=g$ bis $f=180^{0}-g$.
\Needspace{16\baselineskip}
Es ist aber nicht schwer zu beweisen, dass das Integral denselben Wert erhält, wenn es
von $f=0$ bis $f=90^{0}$ und von $g=0$ bis $g=90^{0}$ genommen wird; daraus folgt sein Wert
\[
=2\frac{\varpi\varpi}{\pi\pi}
\]
wie oben.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\GaussNewcommand{\GaussIIITranscriptionDigits}[1]{\text{\ttfamily #1}}
\SourceLeaf{435}

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[0]{Sammlung von Rechnungen}{de-sammlung-rechnungen}\hypertarget{de-sammlung-rechnungen}{}\zlabel{de-sammlung-rechnungen}\centerline{[17.]}

\begin{center}\textit{Sammlung von Rechnungen,}\end{center}
hauptsächlich solcher, bei denen meine Methoden zur Bestimmung der Faktoren
großer Zahlen und die \textsc{Wolframschen} Logarithmentafeln benutzt wurden.

\Needspace{26\baselineskip}
\begin{center}\textit{Erste Rechnung für $e^{-\pi}=A$}\end{center}

Aus einer vorläufigen Näherung war bereits bekannt, dass $A$ bis auf die
$14^{\mathrm{te}}$ Ziffer gleich $0,0432139182\ 6377$ ist; folglich war $11.10^{10}A$ sehr genau gleich $4753531008$
$=128.243.152827$. Es stellte sich also die Frage, ob sich die Zahl $152827$ noch weiter in einfache
Faktoren zerlegen lässt.

\Needspace{26\baselineskip}
Die Division durch kleine Primzahlen gelang nicht; man musste daher
auf besondere Verfahren zurückgreifen. Verglich man die Zahl selbst und
verschiedene ihrer Vielfachen mit den nächstgelegenen Quadraten, so fand sich
unter anderem
\[
552^2\equiv950,\quad677^2\equiv152\quad\mathrm{mod.}\ 152827
\]
woraus man sofort schloss, dass
\[
1104^2\equiv3800,\quad3385^2\equiv3800
\]
und somit die Zahl $152827$ keine Primzahl ist, weil sonst die Quadrate zweier
Zahlen, die beide kleiner als die Hälfte dieser Zahl sind, unmöglich kongruent
sein könnten (\textit{Disqu. Arr. art.}\quad.). Mit der in diesem Werk gelehrten Methode
(\textit{art.}\quad) fand man nun die Faktoren der Zahl $152827$, nämlich $67.2281$.

\Needspace{26\baselineskip}
Man war also sicher, dass sich der hyperbolische Logarithmus von
\[
N=128.243.67.2281.11^{-1}.10^{-10}
\]
aus den vorhandenen Tafeln bestimmen lässt und dass er zugleich vom gegebenen
Logarithmus $-\pi$ nur in der $10^{\mathrm{ten}}$ Dezimalstelle abweichen kann.
Die Zahl, deren Logarithmus diese Differenz ist, musste also nur berechnet
und mit $N$ multipliziert werden, um $A$ zu erhalten,
\[
A=Ne^{\log11+10\log10-\log2281-\log2144-\log972-\pi}=Ne^\delta
\]

\Needspace{34\baselineskip}
\SourceLeaf{436}

Aus der \textsc{Wolframschen} Tafel ergab sich:

[Zur Abkürzung sind $\delta-\log(1+2135.10^{-13})=\delta^{\prime}$,
\hfill\break{} $\delta^{\prime}-\log(1+1443.10^{-17})=\delta^{\prime\prime}$ gesetzt.]

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[

\]\endgroup

\Needspace{20\baselineskip}
Um die Richtigkeit dieses Ergebnisses durch eine zweite Rechnung
zu bestätigen, multiplizierte man die Zahl $A$ mit $599.10^8$, was
$2588513703,999957..$ ergab. Somit blieb eine sehr einfache Rechnung übrig,
wenn sich die Zahl $2588513704$ in Faktoren kleiner als $10000$ zerlegen ließ.
Ein Versuch ergab $2588513704=8.7.17.2719027$. Es kam
also darauf an, ob $2719027$ eine Primzahl ist. Man fand, dass $-1848$ sicher
ein quadratischer Rest von $2719027$ sein muss, wenn diese Zahl eine Primzahl
ist, und dass sie in diesem Fall \textit{einmal} in der Form $3xx+616yy$ enthalten
sein muss; umgekehrt muss sie durch diese Form entweder gar nicht oder
\textit{mehr als einmal} darstellbar sein, wenn sie zusammengesetzt ist.
Die Ausschlussmethode zeigte jedoch, dass diese Zahl tatsächlich nur einmal
in der Form $3xx+616yy$, nämlich $2719027=3.197^2+616.65^2$,
\SourceLeaf{437}
enthalten ist. Daraus folgte mit Sicherheit, dass $2719027$ eine Primzahl und die
versuchte Methode daher diesmal nicht anwendbar ist.

\Needspace{18\baselineskip}
Nach einigen weiteren vergeblichen Versuchen kam man schließlich auf den
folgenden, der besser gelang. Die Zahl $A$ multipliziert mit $10^{14}$ ergab $4321391826377,25$
und die Zahl $4321391826375$ zerfiel in die Faktoren $125.81.13.32831087$. Dass
die Zahl $32831087$ keine Primzahl ist, folgte daraus, dass sie nicht in der
Form $xx+190yy$ enthalten war. Man wandte daher die erste der in den \textit{Disqui. Arr.}
gelehrten Methoden auf sie an und entdeckte, dass sie das Produkt
aus $373.8819$ ist.

\Needspace{30\baselineskip}
\begin{center}\textit{Zweite Rechnung für $e^{-\pi}=A$}\end{center}

$59.10^9A$ ergab sich sehr genau $=2549621178=54.13.3631939$. Die Zahl
$3631939$ zerfiel in die Faktoren $1091.3329$ (die aus
\[
3631939=40.232^2+19.279^2=40.300^2+19.41^2
\]
gefunden worden waren). Also
\[
\begin{aligned}59A&=702.1091.3329.10^{-9}\\[7pt]&\quad{}e^{9\log10+\log59-\log702-\log1091-\log3329-\pi}=Ne^\delta\end{aligned}
\]
\Needspace{29\baselineskip}
Aus \textsc{Wolframs} Tafel ergab sich [es sind $\delta-\log(1-17157.10^{-14})=\delta^{\prime}$,
$\frac12\delta^{\prime}\delta^{\prime}+\frac16\delta^{\prime3}=\varepsilon$ gesetzt]
\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[

\]\endgroup

\Needspace{9\baselineskip}
\SourceLeaf{438}

Zugleich lässt sich aus der Übereinstimmung beider Rechnungen schließen,
dass die Logarithmen von $2,3,5,11,13,59,67,1091,2281,3329$ in der
\textsc{Wolframschen} Tafel bis auf die letzte Ziffer richtig sind.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\GaussNewcommand{\GaussIIITranscriptionDigits}[1]{\text{\ttfamily #1}}
\Needspace{24\baselineskip}
\begin{center}\textit{Doppelte Berechnung von $e^{-\frac14\pi}=A$.}\end{center}
\begin{center}Erste Rechnung.\end{center}

Aus einer früheren Rechnung wusste man bereits, dass der
Wert von $A$ bis auf die letzte Ziffer $=0,4559381277\ 6599$ ist; daher war
$19.131.A$ oder $2489A=1134,8300000095$ oder $248900A$ sehr genau $=113483$.
Man fand $113483=283.401$ aus
\[
113483=311^2+58.17^2=79^2+58.43^2
\]
und damit
\[
\begin{aligned}2489A&=113483.10^{-2}.\\[7pt]&\quad{}e^{2\log10-\log283-\log401+\log2489-\frac14\pi}=Ne^\delta\end{aligned}
\]
\Needspace{24\baselineskip}
Aus \textsc{Wolframs} Tafeln erhielt man

[wenn zur Abkürzung
\[
\delta-\log(1+8428.10^{-15})=\delta^{\prime}
\]
gesetzt wird]:
\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{rcrlllll}
\delta&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.842825208}&\GaussIIITranscriptionDigits{2107272461}&\GaussIIITranscriptionDigits{7421888198}&\GaussIIITranscriptionDigits{29069513}&\\[5pt]
\delta^{\prime}&=&\GaussIIITranscriptionDigits{0,..........}&\GaussIIITranscriptionDigits{.....25208}&\GaussIIITranscriptionDigits{2142788053}&\GaussIIITranscriptionDigits{7419892695}&\GaussIIITranscriptionDigits{5615344103}&\\[5pt]
\frac12\delta^{\prime}\delta^{\prime}&=&&&&\GaussIIITranscriptionDigits{\phantom{0}317727033}&\GaussIIITranscriptionDigits{5630835760}&\\[5pt]
\frac12\delta^{\prime3}&=&&&&&\GaussIIITranscriptionDigits{\phantom{0000000}267}&\\[5pt]
e^{\delta^{\prime}}&=&\GaussIIITranscriptionDigits{1,..........}&\GaussIIITranscriptionDigits{.....25208}&\GaussIIITranscriptionDigits{2142788053}&\GaussIIITranscriptionDigits{7737619729}&\GaussIIITranscriptionDigits{1246180130}&\\[5pt]
e^\delta&=&\GaussIIITranscriptionDigits{1,..........}&\GaussIIITranscriptionDigits{.842825208}&\GaussIIITranscriptionDigits{2142790178}&\GaussIIITranscriptionDigits{3220163906}&\GaussIIITranscriptionDigits{2965706721}&\\[5pt]
2489A&&&&&&&\\[5pt]
&=&\GaussIIITranscriptionDigits{1134,8300000095}&\GaussIIITranscriptionDigits{6463331037}&\GaussIIITranscriptionDigits{8102578065}&\GaussIIITranscriptionDigits{2249279282}&\GaussIIITranscriptionDigits{5372958193}&\\[5pt]
A&=&\GaussIIITranscriptionDigits{0,4559381277}&\GaussIIITranscriptionDigits{6599623676}&\GaussIIITranscriptionDigits{5921294728}&\GaussIIITranscriptionDigits{0294194166}&\GaussIIITranscriptionDigits{04366}&
\end{array}
\]\endgroup

\Needspace{28\baselineskip}
\SourceLeaf{439}

\begin{center}\emph{Zweite Rechnung für $e^{-\frac14\pi}=A$}\end{center}

$113A$ ergab sich zu $51{,}52100843755$. Die Zahl $515210084352$ zerfiel in die Faktoren $27.131072.145583$.
Schließlich erhielt man aus
\[
4.145583=437^2+163.49^2=763^2+163
\]
$145583=197.739$, mithin
\[
\begin{aligned}113A&=96^3.788.739.10^{-10}.\\[7pt]&\quad{}e^{10\log10+\log113-3\log96-\log788-\log739-\frac14\pi}=Ne^\delta\end{aligned}
\]
\Needspace{19\baselineskip}
[und wenn $\delta-\log(1+4576.10^{-15})=\delta^{\prime}$ gesetzt wird]

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4575948387 & 0747214839 & 8399455217 & 14190720 & \\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,.\,.\,51612 & 8205796360 & 1919946163 & 4337976121 & \\[5pt]
+\tfrac12\delta^{\prime}\delta^{\prime} & 0{,} &  &  &  & 1331941624 & 0928492341 & \\[5pt]
1-e^{\delta^{\prime}} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,.\,.\,51612 & 8205796360 & 0588043539 & 3409483780 & \\[5pt]
e^\delta & 1{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & 4575978387 & 1794180021 & 9145023046 & 2961445343 & \\[5pt]
113A & 51{,} & 5210084375 & 5757475454 & 9106304267 & 3243940900 & 3220627240 & 5\\[5pt]
A & 0{,} & 4559381277 & 6599623676 & 5921294728 & 0294194166 & 0436523820 & \\[5pt]
\end{array}
\]\endgroup

\[
e^{-\frac14\pi}=0{,}4559382=3671.54.23.10^{-7}
\]

\Needspace{30\baselineskip}
\begin{center}\emph{Dritte Rechnung für $e^{-\frac14\pi}=A$.}\end{center}

$455938128=144.3166237$ Die Teiler der Zahl $3166237$ fand man, indem man die Periode der reduzierten Form
$(1,1779,-1396)$ entwickelte, in der die Form $(-1897,530,1521)$ die sechste war. Hieraus
\[
\begin{aligned}(11+28.1779)^2\equiv1521&=39^2,\\[6pt]&\text{und }3166237=107.127.233\end{aligned}
\]
\[
\begin{aligned}A&=455938128.10^{-9}.\\[7pt]&\quad{}e^{9\log10-\frac14\pi-\log455938128}=Ne^\delta\end{aligned}
\]
\Needspace{16\baselineskip}
[und $\delta-\log(1-513.10^{-12})=\delta^{\prime}$ gesetzt]:

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
-\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,5 & 1323578556 & 7221212746 & 8124092623 & 9185579000 & \\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,23578543 & 5636712701 & 8105102450 & 7737514264 & \\[5pt]
+\tfrac12\delta^{\prime}\delta^{\prime} &  &  &  & \phantom{00000}27797 & 3858291971 & 9406911797 & \\[5pt]
-\tfrac16\delta^{\prime3} &  &  &  &  & \phantom{00000000}21 & 8473957577 & \\[5pt]
1-e^{\delta^{\prime}} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,23578543 & 5636684904 & 4246810500 & 6804560044 & \\[5pt]
1-e^\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,5 & 1323578543 & 5515726975 & 9436016940 & 9818422176 & \\[5pt]
\end{array}
\]\endgroup

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small LEMNISKATISCHE FUNKTIONEN II.}
\Needspace{30\baselineskip}
\par\Needspace{8\baselineskip}\SourceLeaf{440}

\begin{center}\emph{Berechnung von $e^{-\frac94\pi}=A$.}\end{center}

Durch Näherung hatte man bereits $A=0{,}0008514383\ 42805$ gefunden. Nun fand sich
$8514383436=4.9.13.19.307.3119$, mithin sehr genau
\[
A=4.9.13.19.307.3119.10^{-13}
\]
aus \textsc{Wolframs} Tafel
\[
13\log10-\log3119-\log1842-\log1482-\frac94\pi=\delta
\]
\Needspace{23\baselineskip}
[und
\[
\begin{aligned}\delta-\log(1-9335.10^{-13})&=\delta^{\prime},\\[7pt]&
\delta^{\prime}-\log(1-285.10^{-16})=\delta^{\prime\prime}\end{aligned}
\]
gesetzt]:

\begingroup\footnotesize\setlength{\arraycolsep}{1pt}\GaussNewcommand{\arraystretch}{1.12}\[
\begin{array}{r@{\,=\,}r@{\;}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l@{\hspace{2pt}}l}
-\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,9 & 3352850560 & 8342583868 & 5326823995 & 3184946898 & 8\\[5pt]
-\delta^{\prime} & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,. & .\,.\,.\,2850517 & 2631458732 & 9539039720 & 5781872612 & 0\\[5pt]
-\delta^{\prime\prime} & 0{,} &  & .\,.\,.\,.\,.\,.\,.\,517 & 2631458326 & 8289039720 & 5396053412 & 0\\[5pt]
\tfrac12\delta^{\prime\prime}\delta^{\prime\prime} & 0{,} &  &  &  & \phantom{0000}133780 & 5810183616 & 8\\[5pt]
1-e^{\delta^{\prime\prime}} & 0{,} &  & .\,.\,.\,.\,.\,.\,.\,517 & 2631458326 & 8288905939 & 9585869795 & 2\\[5pt]
1-e^{\delta^{\prime}} & 0{,} &  & .\,.\,.\,2850517 & 2631458326 & 6814705974 & 3354407457 & 0\\[5pt]
1-e^\delta & 0{,} & .\,.\,.\,.\,.\,.\,.\,.\,.\,9 & 3352850517 & 2604848748 & 0300042494 & 7639127186 & 6\\[5pt]
A & 0{,} & 0008514383 & 4280515803 & 5852453295 & 4846487994 & 1872486024 & \\[5pt]
\multicolumn{2}{c}{}&\multicolumn{6}{r}{8176915}\\[5pt]
\end{array}
\]\endgroup

\[
e^{-\frac94\pi}\quad\text{ziemlich genau}\quad=4.11.13.29.3593.7^{-1}.10^{-10}
\]

\Needspace{24\baselineskip}
\begin{center}\emph{Hier nun die Berechnung für $e^{\frac12\pi}$.}\end{center}

Mit briggsschen Logarithmen finden wir näherungsweise $e^{\frac12\pi}=4{,}810484$.
Es ist aber $48104847=2293.37.7.81$ und
\[
\begin{gathered}
-\log81.259.2293+7\log10+\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,15214\ 7666454820\ 0537824776\ 3190\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,15214\ 7550690316\ 7468363738\ 6798\\[5pt]
e^{\frac12\pi}=4{,}8104773809\ 6535165547\ 3044648993\ 1536
\end{gathered}
\]

\Needspace{34\baselineskip}
\par\Needspace{8\baselineskip}\SourceLeaf{441}

\begin{center}\emph{Zweite Rechnung für $e^{\frac12\pi}$.}\end{center}

Wir finden $48104773808=195497.13^3.7.16$; es bleibt daher zu untersuchen, ob $195497$ keine Primzahl ist.
Wir versuchen es daher mit der Gleichung
\[
195497=16xx+\square
\]
Lim $x=111$, Ausgeschl. Werte $x=\text{---\ ---\ ---}$
\[
\begin{aligned}
195497&=44^2+193561=76^2+189721\\[6pt]&=356^2+68761=364^2+63001\\[5pt]
&=364^2+251^2\quad\text{also ist }195497\text{ prim.}
\end{aligned}
\]
\[
\frac{26905}{5593}=3+\tfrac47+\tfrac{16}{17}+\tfrac{14}{47}=4{,}8104773824\ 4\ .\ .
\]
\[
\begin{gathered}
\log\frac{7.799}{5.5381}+\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,3\ 0703542806\ 9410475204\ 9155\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,3\ 0703542802\ 2275098164\ 7660
\end{gathered}
\]

\Needspace{25\baselineskip}
\begin{center}\emph{Rechnung für $e^{-\frac12\pi}$}\end{center}

\[
\begin{aligned}e^{-\frac12\pi}\quad\text{näherungsweise}&=0{,}20787957\\[6pt]&=7151.19.17.9.10^{-8}\end{aligned}
\]
\[
\begin{gathered}
-\log51.57.7151+8\log10-\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,305\ 5019697961\ 8740193606\ 8277\\[5pt]
\mathrm{num}\log=1-0{,}.\,.\,.\,.\,.\,.\,.\,305\ 5019651296\ 1477199011\ 4138
\end{gathered}
\]
\Needspace{12\baselineskip}
Untersuchung der Teiler der Zahl $2078795763=99.20997937{,}005$
\begin{center}---\quad---\quad---\end{center}
\[
20997937=1848.34^2+4343^2\quad\text{Primzahl}
\]

\Needspace{23\baselineskip}
\begin{center}\emph{Zweite Rechnung für $e^{-\frac12\pi}$}\end{center}

\[
11.e^{-\frac12\pi}=2{,}286675339858378
\]
\[
228667536=81.16.176441
\]
\[
176441=880xx+yy=73.2417
\]
\[
\begin{gathered}
\log\frac{11}{144.657.2417}+8\log10-\tfrac12\pi\\[5pt]=-0{,}.\,.\,.\,.\,.\,.\,.\,.\,88\ 0825474705\ 3269478285\ 7110
\end{gathered}
\]
\par\nobreak\medskip\centerline{\rule{.44\linewidth}{.3pt}}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\selectlanguage{ngerman}\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. I.}\pdfbookmark[0]{Verschiedenes, vor allem über das Integral}{de-transscendentes-i}\hypertarget{de-transscendentes-i}{}\zlabel{de-transscendentes-i}\SourceLeaf{442}
\begin{center}
[I.]\par\medskip
\textbf{VERSCHIEDENES, VOR ALLEM ÜBER DAS INTEGRAL}
\[
\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}
\]
\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}
\end{center}
\[
\begin{gathered}\mu=\operatorname{tang}v,\\[7pt]
\frac{\pi}{\mathrm{M}\surd(1+\mu\mu)}
=\frac{\pi\cos v}{\mathrm{M}\cos v}=\varpi,\\[7pt]
\frac{\pi}{\mu\mathrm{M}\surd(1+\frac{1}{\mu\mu})}
=\frac{\pi\cos v}{\mathrm{M}\sin v}=\varpi^{\prime}\end{gathered}
\]
\Needspace{14\baselineskip}
\[
\begin{gathered}S\psi\varpi=\frac{\pi}{\mu\varpi}
\Bigl[
\frac{4\sin\psi\pi}{e^{\frac12\frac{\varpi^{\prime}}{\varpi}\pi}+e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}-\frac{4\sin3\psi\pi}{e^{\frac32\frac{\varpi^{\prime}}{\varpi}\pi}+e^{-\frac32\frac{\varpi^{\prime}}{\varpi}\pi}}
+ .\,.
\Bigr]=\frac{T\psi\varpi}{W\psi\varpi}\end{gathered}
\]
\[
\begin{gathered}W\psi\varpi=\surd\mathrm{M}\cos v\,.
\Bigl[1+e^{-\frac{\varpi^{\prime}}{\varpi}\pi}\,2\cos2\psi\pi
\\[7pt]\quad{}+e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}\,2\cos4\psi\pi+ .\,.\Bigr]\end{gathered}
\]
\Needspace{14\baselineskip}
\[
\begin{gathered}
T\psi\varpi=\surd\operatorname{cotg}v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[e^{-\frac14\frac{\varpi^{\prime}}{\varpi}\pi}\,2\sin\psi\pi
\\[7pt]\quad{}-e^{-\frac94\frac{\varpi^{\prime}}{\varpi}\pi}\,2\sin3\psi\pi+ .\,.\Bigr]
\\[7pt]
T\tfrac12\varpi=\surd\cos v
\end{gathered}
\]
\[
\left[\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}
=\varphi=\psi\varpi,\qquad S\varphi=\sin u\right]
\]
\Needspace{18\baselineskip}
\[
\begin{gathered}(S\psi\varpi)^{2}=A+2B\Bigl[
\frac{\cos2\psi\pi}{e^{\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}-\frac{2\cos4\psi\pi}{e^{2\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}}
\\[7pt]\quad{}+\frac{3\cos6\psi\pi}{e^{3\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-3\frac{\varpi^{\prime}}{\varpi}\pi}}
- .\,.\Bigr]\end{gathered}
\]
\Needspace{12\baselineskip}
\[
\begin{gathered}\text{Konstantes Glied}\quad
\\[7pt]\quad{}(S\varphi)^{2}=\frac{8\pi\pi}{\mu\mu\varpi\varpi}\,.
\frac{e^{-\frac{\varpi^{\prime}}{\varpi}\pi}+4e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+9e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+ .\,.}
{1+2e^{-\frac{\varpi^{\prime}}{\varpi}\pi}+2e^{-4\frac{\varpi^{\prime}}{\varpi}\pi}+ .\,.}\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. I.}

\Needspace{14\baselineskip}
\SourceLeaf{443}
\noindent Aufgabe.\quad Die Reihe ist zu summieren
\[
\begin{gathered}\Bigl[\frac{1}{x+\frac1x}\Bigr]^{2}
+\Bigl[\frac{1}{x^{3}+\frac1{x^{3}}}\Bigr]^{2}
+\Bigl[\frac{1}{x^{5}+\frac1{x^{5}}}\Bigr]^{2}+ .\,.
\\[7pt]\quad{}=\frac{\frac1{xx}+\frac4{x^{8}}+\frac9{x^{18}}+\frac{16}{x^{32}}+ .\,.}
{1+\frac2{xx}+\frac2{x^{8}}+\frac2{x^{18}}+ .\,.}\end{gathered}
\]
\[
\begin{gathered}
(T\psi\varpi)^{2}
=\frac{\cos v\surd\mathrm{M}\cos v}{2\cos\frac12v}
\\[7pt]\quad{}\Bigl[1+2e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\cos4\psi\pi
+2e^{-8\frac{\varpi^{\prime}}{\varpi}\pi}\cos8\psi\pi+ .\,.\Bigr]
\\[7pt]
\quad-\frac{\cos v\surd\mathrm{M}\cos v}{2\sin\frac12v}
\\[7pt]\quad{}\Bigl[2e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}\cos2\psi\pi
+2e^{-\frac92\frac{\varpi^{\prime}\pi}{\varpi}}\cos6\psi\pi+ .\,.\Bigr]
\end{gathered}
\]
\[
\begin{gathered}
(W\psi\varpi)^{2}
=\cos\tfrac12v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[1+2e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\cos4\psi\pi
+2e^{-8\frac{\varpi^{\prime}}{\varpi}\pi}\cos8\psi\pi+ .\,.\Bigr]
\\[7pt]
\quad+\sin\tfrac12v\,.\surd\mathrm{M}\cos v\,.
\\[7pt]\quad{}\Bigl[2e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi}\cos2\psi\pi
+2e^{-\frac92\frac{\varpi^{\prime}}{\varpi}\pi}\cos6\psi\pi+ .\,.\Bigr]
\end{gathered}
\]
\[
\begin{gathered}
T(\tfrac12\varpi-\varphi)^{2}=\cos v\,.(W\varphi^{2}-T\varphi^{2})
\\[7pt]
W(\tfrac12\varpi-\varphi)^{2}=\frac1{\cos v}\,.(\sin v^{2}\,T\varphi^{2}+\cos v^{2}\,W\varphi^{2})
\end{gathered}
\]
\[
\begin{gathered}T\psi\varpi\,.W(\tfrac12-\psi)\varpi
\\[7pt]\quad{}=\frac{\surd2\cos v\,.\surd\mathrm{M}\cos v}{{}^{4}\!\surd\sin v}
\\[7pt]\quad{}\Bigl[e^{-\frac{\varpi^{\prime}\pi}{8\varpi}}\sin\psi\pi
-e^{-\frac{9\varpi^{\prime}\pi}{8\varpi}}\sin3\psi\pi
+e^{-\frac{25\varpi^{\prime}\pi}{8\varpi}}\sin5\psi\pi- .\,.\Bigr]\end{gathered}
\]
\Needspace{32\baselineskip}
\noindent Wenn von
\[
\begin{gathered}(1+\alpha x)(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})(1+\tfrac{x^{5}}{\alpha})\ .\,.\,.=k\end{gathered}
\]
\noindent angenommen wird, dass es die Reihe
\[
.\,.+\frac{R}{\alpha\alpha}+\frac{Q}{\alpha}+P+Q\alpha+R\alpha\alpha+ .\,.
\]
\noindent ergibt, so erzeugt das folgende Produkt die darunterstehende Reihe
\[
\begin{gathered}(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac1{\alpha x})(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})\ .\,.\,.
\\[7pt]\quad{}=k\,.\frac{1+\frac1{\alpha x}}{1+\alpha x}\end{gathered}
\]
\[
\begin{gathered}
.\,.\,.+\frac{R}{x^{4}}\frac1{\alpha\alpha}
+\frac{Q}{xx}\frac1\alpha+P+Qxx\alpha+Rx^{4}\alpha\alpha+ .\,.
\\[7pt]
=.\,.\,.+\frac{Q}{x}\frac1{\alpha\alpha}+\frac{P}{x}\frac1\alpha
+\frac{Q}{x}+\frac{R}{x}\alpha+\frac{S}{x}\alpha\alpha+ .\,.
\end{gathered}
\]
\[
\begin{gathered}
(1+\alpha x)(1+\alpha x^{3})(1+\alpha x^{5})\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})(1+\tfrac{x^{3}}{\alpha})(1+\tfrac{x^{5}}{\alpha})\ .\,.\,.
\\[7pt]
=P\{1+x(\alpha+\tfrac1\alpha)
+x^{4}(\alpha\alpha+\tfrac1{\alpha\alpha})
+x^{9}(\alpha^{3}+\tfrac1{\alpha^{3}})+ .\,.\}
\end{gathered}
\]

\Needspace{28\baselineskip}
\SourceLeaf{444}
\noindent Wenn sich aus dem Quadrat
\[
.\,.+\frac{Q}{\alpha}+P+Q\alpha+ .\,.\,.
\]
\noindent ergibt, so ist
\[
\begin{gathered}
.\,.\,.+\frac{R}{x^{4}}\frac1{\alpha\alpha}+\frac{Q}{xx}\frac1\alpha
+P+Qxx\alpha+Rx^{4}\alpha\alpha+ .\,.\,.
\\[7pt]
=.\,.\,.+\frac{P}{xx}\frac1{\alpha\alpha}+\frac{Q}{xx}\frac1\alpha
+\frac{R}{xx}+\frac{S}{xx}\alpha+\frac{T}{xx}\alpha\alpha+ .\,.\,.
\end{gathered}
\]
\[
\begin{gathered}
(1+\alpha x)^{2}(1+\alpha x^{3})^{2}(1+\alpha x^{5})^{2}\ .\,.\,.
\\[7pt]\quad{}(1+\tfrac{x}{\alpha})^{2}(1+\tfrac{x^{3}}{\alpha})^{2}(1+\tfrac{x^{5}}{\alpha})^{2}\ .\,.\,.
\\[7pt]
=P\{1+xx(\alpha\alpha+\tfrac1{\alpha\alpha})
+x^{8}(\alpha^{4}+\tfrac1{\alpha^{4}})
+x^{18}(\alpha^{6}+\tfrac1{\alpha^{6}})+ .\,.\}
\\[7pt]
\quad+Q\{(\alpha+\tfrac1\alpha)
+x^{4}(\alpha^{3}+\tfrac1{\alpha^{3}})
+x^{12}(\alpha^{5}+\tfrac1{\alpha^{5}})
+x^{24}(\alpha^{7}+\tfrac1{\alpha^{7}})+ .\,.\}
\end{gathered}
\]
\[
\begin{gathered}
T\varphi=0,\quad \varphi=k\varpi+l\varpi^{\prime}\surd-1
\\[7pt]
W\varphi=0, \varphi=(k+\tfrac12)\varpi+(l+\tfrac12)\varpi^{\prime}\surd-1
\end{gathered}
\]
\[
\begin{gathered}T\psi\varpi=\frac{\varpi}{\pi}\sin\psi\pi
\\[7pt]\quad{}\Bigl[1+\frac{4\sin\psi\pi^{2}}
{\Bigl[e^{\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-\frac{\varpi^{\prime}}{\varpi}\pi}\Bigr]^{2}}\Bigr]
\\[7pt]\quad{}\Bigl[1+\frac{4\sin\psi\pi^{2}}
{\Bigl[e^{2\frac{\varpi^{\prime}}{\varpi}\pi}-e^{-2\frac{\varpi^{\prime}}{\varpi}\pi}\Bigr]^{2}}\Bigr]\ .\,.\,.\end{gathered}
\]
\[
x=e^{-\frac12\frac{\varpi^{\prime}}{\varpi}\pi};\qquad
\alpha=\cos\psi\pi+\varepsilon\sin\psi\pi
\]
\[
\begin{gathered}T\psi\varpi=\frac{\varpi}{\pi}\sin\psi\pi\,.
\frac{\begin{gathered}(1-x^{4}\alpha^{2})(1-x^{8}\alpha^{2})(1-x^{12}\alpha^{2})\ .\,.\,.
\\[5pt](1-\frac{x^{4}}{\alpha^{2}})(1-\frac{x^{8}}{\alpha^{2}})(1-\frac{x^{12}}{\alpha^{2}})\ .\,.\,.\end{gathered}}
{(1-x^{4})^{2}(1-x^{8})^{2}(1-x^{12})^{2}\ .\,.\,.}\end{gathered}
\]
\[
\begin{gathered}W\psi\varpi=
\frac{\begin{gathered}(1+xx\alpha\alpha)(1+x^{6}\alpha\alpha)(1+x^{10}\alpha\alpha)\ .\,.\,.
\\[5pt](1+\frac{x^{2}}{\alpha\alpha})(1+\frac{x^{6}}{\alpha\alpha})(1+\frac{x^{8}}{\alpha\alpha})\ .\,.\,.\end{gathered}}
{(1+xx)^{2}(1+x^{6})^{2}(1+x^{10})^{2}\ .\,.\,.}\end{gathered}
\]
\Needspace{12\baselineskip}
\noindent Bemerkung
\[
\frac{\text{Mittel zwischen }1\text{ und }\surd2-1}
{\text{Mittel zwischen }1\text{ und }\surd(2\surd2-2)}=\surd\tfrac12
\]
\[
\frac{\mathrm{M}\sin75^{0}}{\mathrm{M}\sin15^{0}}=\surd3
\]
\begin{center}\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{de-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\clearpage\selectlanguage{ngerman}\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. II.}\pdfbookmark[0]{Zur Theorie der transzendenten Funktionen}{de-transscendentes-ii}\hypertarget{de-transscendentes-ii}{}\zlabel{de-transscendentes-ii}\SourceLeaf{445}
\begin{center}[II.]\end{center}
\begin{center}\textbf{ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN GEHÖRIG.}\end{center}
\par\nobreak\medskip\centerline{\rule{.14\linewidth}{.4pt}}
\TransscendentArticle{1}
Es sei $\sum e^{-\alpha(k+\omega)^2}=T$, wobei für $k$ alle ganzen positiven und negativen
Zahlen eingesetzt werden, und
\[
T=A+2B\cos\omega P+2C\cos2\omega P+2D\cos3\omega P+\text{ usw.}
\]
\Needspace{15\baselineskip}
so gilt
\[
\begin{gathered}
A=\int T\,\mathrm{d}\omega,\qquad B=\int T\cos\omega P\mathbin{.}\mathrm{d}\omega,\qquad
\\[7pt]\quad{}C=\int T\cos2\omega P\mathbin{.}\mathrm{d}\omega,\\[7pt]
D=\int T\cos3\omega P\mathbin{.}\mathrm{d}\omega,\quad\text{usw.}
\end{gathered}
\]
\Needspace{18\baselineskip}
wobei alle Integrale von $\omega=0$ bis $\omega=1$ ausgedehnt werden. Es ist jedoch klar, dass jene Integrale zwischen diesen Grenzen mit den Integralen
\[
\begin{gathered}\int e^{-\alpha\omega\omega}\,\mathrm{d}\omega,\quad
\int e^{-\alpha\omega\omega}\cos\omega P\mathbin{.}\mathrm{d}\omega,\quad
\\[7pt]\quad{}\int e^{-\alpha\omega\omega}\cos2\omega P\mathbin{.}\mathrm{d}\omega,\quad
\int e^{-\alpha\omega\omega}\cos3\omega P\mathbin{.}\mathrm{d}\omega,\text{ usw.}\end{gathered}
\]
\Needspace{20\baselineskip}
übereinstimmen, wenn diese von $\omega=-\infty$ bis $\omega=+\infty$ ausgedehnt werden. Da nun allgemein
\[
\begin{gathered}
e^{-\alpha\omega\omega}\cos n\omega P\\[7pt]
=\tfrac12e^{-\alpha\omega\omega+in\omega P}+\tfrac12e^{-\alpha\omega\omega-in\omega P}
\\[7pt]\quad{}=\tfrac12e^{-\frac{nnPP}{4\alpha}}
\Bigl\{e^{-\alpha\Bigl(\omega-\frac{inP}{2\alpha}\Bigr)^2}
+e^{-\alpha\Bigl(\omega+\frac{inP}{2\alpha}\Bigr)^2}\Bigr\}
\end{gathered}
\]

\Needspace{8\baselineskip}
\SourceLeaf{446}
so folgt leicht, dass
\[
\int e^{-\alpha\omega\omega}\cos n\omega P\mathbin{.}\mathrm{d}\omega
=e^{-\frac{nn\pi\pi}{\alpha}}\surd\frac{\pi}{\alpha}
\]
\Needspace{12\baselineskip}
folglich
\[
\begin{gathered}T=\surd\frac{\pi}{\alpha}\mathbin{.}
\Bigl\{1+2e^{-\frac{\pi\pi}{\alpha}}\cos\omega P
\\[7pt]\quad{}+2e^{-4\frac{\pi\pi}{\alpha}}\cos2\omega P
+2e^{-9\frac{\pi\pi}{\alpha}}\cos3\omega P+\text{ usw.}\Bigr\}\end{gathered}
\]
\Needspace{9\baselineskip}
In einer anderen Form:
\[
\sum e^{-\alpha(k+\omega)^2}
=\surd\frac{\pi}{\alpha}\mathbin{.}e^{-\alpha\omega\omega}\mathbin{.}
\sum e^{-\frac{\pi\pi}{\alpha}\left(k+\frac{\alpha\omega i}{\pi}\right)^2}
\]
\Needspace{15\baselineskip}
Allgemeiner:
\[
\begin{gathered}
\sum e^{-\alpha(k+\omega)^2}\\[7pt]\quad{}\{\cos2(k+\omega)\alpha\psi-i\sin2(k+\omega)\alpha\psi\}\\[7pt]
=\surd\frac{\pi}{\alpha}\mathbin{.}
\sum e^{-\frac{\pi\pi}{\alpha}\Bigl(k-\frac{\alpha\psi}{\pi}\Bigr)^2}
\{\cos2k\omega\pi-i\sin2k\omega\pi\}
\end{gathered}
\]
\Needspace{17\baselineskip}
Oder, setzt man $\alpha\alpha^{\prime}=\pi\pi$ und $-\alpha\psi=\omega^{\prime}\pi$,
\[
\begin{gathered}
\sum e^{-\alpha(k+\omega)^2}\\[7pt]\quad{}\{\cos(2k+2\omega)\omega^{\prime}\pi-i\sin(2k+2\omega)\omega^{\prime}\pi\}\\[7pt]
=\surd\frac{\pi}{\alpha}\mathbin{.}\sum e^{-\alpha^{\prime}(k+\omega^{\prime})^2}
\{\cos2k\omega\pi-i\sin2k\omega\pi\}
\end{gathered}
\]
\[
\begin{gathered}\sum e^{-\alpha(k+\omega-\frac14)^2}-\sum e^{-\alpha(k+\omega+\frac14)^2}
\\[7pt]\quad{}=4\surd\frac{\pi}{\alpha}\mathbin{.}
\Bigl\{e^{-\frac{\pi\pi}{\alpha}}\sin\omega P
-3e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P+\text{ usw.}\Bigr\}\end{gathered}
\]
\Needspace{9\baselineskip}
Man kann den Lehrsatz auch so ausdrücken:
\[
\sum t e^{-\pi t^{4}kk-2\pi ttk\surd u-\frac12\pi u}
\]
ändert seinen Wert nicht, wenn $t$ in $\dfrac1t$ und $u$ in $-u$ umgewandelt wird.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{de-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. II.}

\Needspace{25\baselineskip}
\TransscendentArticle{2}
Man setze
\[
\begin{gathered}P=1+\frac{x^n\mathbin{.}1-x^{2n+1}}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\mathbin{.}1-x^{2n+2}\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^{2n+3}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
+\text{ usw.}\end{gathered}
\]
\[
\begin{gathered}Q=\frac{x^n}{1+x^n}
+\frac{x^{2n}\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
+\text{ usw.}\end{gathered}
\]
\[
R=P-Q
\]

\Needspace{26\baselineskip}
\SourceLeaf{447}
Zunächst bestimme man diese Differenz, indem man das erste, zweite, dritte Glied
und so weiter der Reihe $Q$ vom ersten, zweiten, dritten Glied der Reihe $P$ abzieht. So erhält man
\[
\begin{gathered}R=\frac1{1+x^n}
\\[7pt]\quad{}+\frac{x^n\mathbin{.}1-x^n}{1+x^n\mathbin{.}1+x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\mathbin{.}1-x^n\mathbin{.}1-x^{n+1}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}+\frac{x^{3n}\mathbin{.}1-x^n\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^n\mathbin{.}1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
+\text{usw.}\end{gathered}
\]
Wir bezeichnen diese Reihe mit $\varphi(x,n)$.

\Needspace{22\baselineskip}
Ferner bestimme man jene Differenz $R$, indem man das erste, zweite, dritte
Glied und so weiter der Reihe $Q$ vom zweiten, dritten, vierten Glied und so weiter der Reihe
$P$ abzieht. So erhält man
\[
\begin{gathered}R=1-\frac{x^{2n+1}}{1+x^{n+1}}
\\[7pt]\quad{}-\frac{x^{3n+2}\mathbin{.}1-x^{n+1}}{1+x^{n+1}\mathbin{.}1+x^{n+2}}
\\[7pt]\quad{}-\frac{x^{4n+3}\mathbin{.}1-x^{n+1}\mathbin{.}1-x^{n+2}}{1+x^{n+1}\mathbin{.}1+x^{n+2}\mathbin{.}1+x^{n+3}}
-\text{ usw.}\end{gathered}
\]
\Needspace{7\baselineskip}
oder offenbar
\[
R=1-x^{2n+1}\mathbin{.}\varphi(x,n+1)
\]
\Needspace{7\baselineskip}
folglich
\[
\varphi(x,n)=1-x^{2n+1}\mathbin{.}\varphi(x,n+1)
\]
\Needspace{9\baselineskip}
Dieser Schluss gilt allgemein, solange $n>1$. Unter dieser Einschränkung hat man demnach
\[
\varphi(x,n)=1-x^{2n+1}+x^{4n+4}-x^{6n+9}+x^{8n+16}-\text{ usw.}
\]
\Needspace{9\baselineskip}
Dagegen ist im Fall $n=0$ das letzte Glied von $Q$ nicht als verschwindend zu betrachten. Setzt man es $=T$, so wird der erste Wert von $R$ um
$T$ kleiner sein als der zweite, also
\[
T=1-x\varphi(x,1)-\varphi(x,0)
\]
\Needspace{9\baselineskip}
oder
\[
\begin{gathered}\varphi(x,0)=1-x\varphi(x,1)-T\\[7pt]\quad{}=1-x+x^4-x^9+x^{16}-\ .\ .\ -T\end{gathered}
\]
\Needspace{8\baselineskip}
also, da
\[
\varphi(x,0)=\tfrac12
\]
\Needspace{8\baselineskip}
und
\[
2T=\frac{1-x}{1+x}\mathbin{.}\frac{1-xx}{1+xx}\mathbin{.}\frac{1-x^3}{1+x^3}\mathbin{.}\frac{1-x^4}{1+x^4}\quad\text{usw.}
\]
\Needspace{10\baselineskip}
so erhält man
\SourceLeaf{448}
\[
\begin{gathered}\frac{1-x}{1+x}\,.\,\frac{1-xx}{1+xx}\,.\,\frac{1-x^3}{1+x^3}\,.\,\frac{1-x^4}{1+x^4}\ \text{usw.}
\\[7pt]\quad{}=1-2x+2x^4-2x^9+2x^{16}-\text{usw.}\end{gathered}
\]
\Needspace{17\baselineskip}
Der erste Teil ist hier
\[
\begin{gathered}
=1-x\,.\,1-x^3\,.\,1-x^5\,.\,1-x^7\ \text{usw.}\quad
\\[7pt]\quad{}\frac{1-xx}{1+x}\,.\,\frac{1-x^4}{1+xx}\,.\,\frac{1-x^6}{1+x^3}\ \text{usw.}\\[7pt]
=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)(1-x^5)^2(1-x^6)\ \text{usw.}
\end{gathered}
\]
\Needspace{10\baselineskip}
Bezeichnen wir ferner
\[
1-2x+2x^4-2x^9+2x^{16}\ \text{usw.}\quad\text{mit }Fx
\]
so gilt offenbar
\[
Fx\,.\,F(-x)=(Fxx)^2
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{de-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. II.}

\Needspace{26\baselineskip}
\TransscendentArticle{3}
Zieht man auf ähnliche Weise von der Reihe
\[
\begin{gathered}\frac{1-x^{2n+2}}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^n\,.\,1-x^{2n+4}\,.\,1-x^{n+2}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^{2n+6}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{usw.}\end{gathered}
\]
\Needspace{12\baselineskip}
die Reihe
\[
\begin{gathered}\frac{x^n\,.\,1-x^{n+2}}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{3n}\,.\,1-x^{n+2}\,.\,1-x^{n+4}\,.\,1-x^{n+6}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{usw.}\end{gathered}
\]
\Needspace{16\baselineskip}
ab, so erhält man erstens
\[
\begin{gathered}\frac{1-x^n}{1-x^{n+1}}
\\[7pt]\quad{}+\frac{x^n\,.\,1-x^n\,.\,1-x^{n+2}}{1-x^{n+1}\,.\,1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n}\,.\,1-x^n\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+1}\,.\,1-x^{n+3}\,.\,1-x^{n+5}}
+\text{usw.}=\psi(x,n)\end{gathered}
\]
\Needspace{15\baselineskip}
und zweitens
\[
\begin{gathered}
1+x^{n+1}+\frac{x^{2n+3}\,.\,1-x^{n+2}}{1-x^{n+3}}
\\[7pt]\quad{}+\frac{x^{2n+3}\,.\,x^{n+2}\,.\,1-x^{n+2}\,.\,1-x^{n+4}}{1-x^{n+3}\,.\,1-x^{n+5}}+\text{usw.}\\[7pt]
=1+x^{n+1}+x^{2n+3}\psi(x,n+2)
\end{gathered}
\]
\Needspace{8\baselineskip}
Man hat also, außer im Fall \(n=0\),
\Needspace{8\baselineskip}
\[
\psi(x,n)=1+x^{n+1}+x^{2n+3}\psi(x,n+2)
\]
folglich
\[
\psi(x,n)=1+x^{n+1}+x^{2n+3}+x^{3n+6}+x^{4n+10}+\text{usw.}
\]
\Needspace{10\baselineskip}
Dagegen hat man für den Fall \(n=0\)
\[
\begin{gathered}\psi(x,0)=1+x+x^3\psi(x,2)\\[7pt]\quad{}-\frac{1-x^2\,.\,1-x^4\,.\,1-x^6}{1-x\,.\,1-x^3\,.\,1-x^5}\ \text{usw.}\end{gathered}
\]
\Needspace{8\baselineskip}
\SourceLeaf{449}
folglich
\[
\frac{1-x^2\,.\,1-x^4\,.\,1-x^6\ .\ .\ .}{1-x\,.\,1-x^3\,.\,1-x^5\ .\ .\ .}
=1+x+x^3+x^6+x^{10}+\text{usw.}
\]

\Needspace{24\baselineskip}
\TransscendentArticle{4}
Wir bezeichnen
\[
1-x\,.\,1-xx\,.\,1-x^3\ \text{usw.}\qquad\text{mit }[x]
\]
so gilt:
\[
\begin{gathered}
1+x+x^3+x^6+\text{usw.}
\\[7pt]\quad{}=\frac{1-xx\,.\,1-x^4\,.\,1-x^6\ .\ .\ .}{1-x\,.\,1-x^3\,.\,1-x^5\ .\ .\ .}\\[7pt]\quad{}=\frac{[xx]^2}{[x]}\\[7pt]
=1+x\,.\,1+xx\,.\,1+x^3\,.\,1+x^4\,.\,1+x^5\ .\ .\ .\\[7pt]\quad{}1-x^2\,.\,1-x^4\,.\,1-x^{16}\ .\ .\ .
\end{gathered}
\]
\[
\begin{gathered}1-2x+2x^4-2x^9+\text{usw.}
\\[7pt]\quad{}=\frac{1-x\,.\,1-xx\,.\,1-x^3\ .\ .\ .}{1+x\,.\,1+xx\,.\,1+x^3\ .\ .\ .}\\[7pt]\quad{}=\frac{[x]^2}{[xx]}\end{gathered}
\]
\[
\begin{gathered}
1+2x+2x^4+2x^9+\text{usw.}
\\[7pt]\quad{}=\frac{1+x\,.\,1-xx\,.\,1+x^3\ .\ .\ .}{1-x\,.\,1+xx\,.\,1-x^3\ .\ .\ .}\\[7pt]\quad{}=\frac{[xx]^5}{[x]^2[x^4]^2}\\[7pt]
=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)(1+x^5)^2\ .\ .\ .
\end{gathered}
\]
\[
[-x]=\frac{[xx]^3}{[x][x^4]}
\]
\[
\begin{gathered}
(1+xy)(1+x^3y)(1+x^5y)\ .\ .\ .
\\[7pt]\quad{}\Bigl(1+\frac{x}{y}\Bigr)\Bigl(1+\frac{x^3}{y}\Bigr)\Bigl(1+\frac{x^5}{y}\Bigr)\ .\ .\ .\\[7pt]
\qquad=\frac{1}{[xx]}\Bigl\{1+x\Bigl(y+\frac{1}{y}\Bigr)+x^4\Bigl(yy+\frac{1}{yy}\Bigr)+x^9\Bigl(y^3+\frac{1}{y^3}\Bigr)+\,.\Bigr\}
\end{gathered}
\]

\Needspace{13\baselineskip}
\[
\begin{gathered}\text{usw.}+x^{(\omega-1)^2}+x^{\omega\omega}+x^{(\omega+1)^2}+\text{usw.}
\\[7pt]\quad{}=[xx]\frac{\ .\ .\ .1+x^{2\omega+3}\,.\,1+x^{2\omega+1}\,.\,1+x^{2\omega-1}\,.\,1+x^{2\omega-3}\ .\ .\ .}{x^{-\omega\omega}\,.\,x^{2\omega-1}\,.\,x^{2\omega-3}\ .\ .\ .}\end{gathered}
\]

\Needspace{23\baselineskip}
\[
[x]^3=1-3x+5x^3-7x^6+9x^{10}-\text{usw.}
\]
folgt leicht aus
\[
\begin{gathered}
\Bigl\{\Bigl(y-\frac{1}{y}\Bigr)x-\Bigl(y^3-\frac{1}{y^3}\Bigr)x^9+\Bigl(y^5-\frac{1}{y^5}\Bigr)x^{25}-\,.\,.\Bigr\}
\\[7pt]\quad{}\Bigl\{\Bigl(y+\frac{1}{y}\Bigr)x+\Bigl(y^3+\frac{1}{y^3}\Bigr)x^9+\Bigl(y^5+\frac{1}{y^5}\Bigr)x^{25}+\,.\,.\Bigr\}\\[7pt]
\qquad=\Bigl\{1-2x^8+2x^{32}-\,.\,.\Bigr\}
\\[7pt]\quad{}\Bigl\{\Bigl(yy-\frac{1}{yy}\Bigr)xx-\Bigl(y^6-\frac{1}{y^6}\Bigr)x^{18}+\text{usw.}\Bigr\}
\end{gathered}
\]
wenn man \(y=1+\omega\) setzt und daraus die Bedingungsgleichungen bildet.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{de-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. II.}

\Needspace{20\baselineskip}
\SourceLeaf{450}
\TransscendentArticle{5}
Das folgende Theorem gehört zu den Hauptsätzen dieser Theorie.
Bezeichnet man
\[
\begin{gathered}\{e^{-\frac{P\alpha}{24}}-e^{-\frac{25P\alpha}{24}}
-e^{-\frac{49P\alpha}{24}}\\[7pt]\quad{}+e^{-\frac{121P\alpha}{24}}
+e^{-\frac{169P\alpha}{24}}+\mathinner{..}\}\mathbin{.}{}^{4}\!\surd\alpha
\quad\text{mit }\varphi\alpha\end{gathered}
\]
so gilt
\[
\varphi\alpha=\varphi\frac{1}{\alpha}
\]
\Needspace{8\baselineskip}
Diese Funktion erreicht ihr Maximum für $\alpha=1$, wobei ihr Wert
\[
=0{,}7682255=\frac{1}{{}^{4}\!\surd2\mathbin{.}\surd1{,}19814\mathinner{..}}
={}^{4}\!\surd\tfrac12\mathbin{.}\surd\frac{\varpi}{\pi}
\]
Ferner gilt

\Needspace{8\baselineskip}
\[
(\varphi 2\lambda)^{24}=4(\varphi\lambda)^8(\varphi 4\lambda)^8
\{(\varphi\lambda)^8+(\varphi 4\lambda)^8\}
\]

\Needspace{8\baselineskip}
\[
\varphi\alpha=e^{-\frac{\alpha}{24}P}{}^{4}\!\surd\alpha\mathbin{.}
(1-e^{-aP})(1-e^{-2\alpha P})(1-e^{-3\alpha P})\ .\ .\ .
\]
oder

\Needspace{10\baselineskip}
\[
[x]=\frac{\varphi\frac{-\log x}{P}\mathbin{.}{}^{24}\!\surd\frac1x}
{{}^{4}\!\surd\frac{-\log x}{P}}
\]
\Needspace{13\baselineskip}
Es sei
\[
\begin{gathered}(1+xy)(1+x^3y)(1+x^5y)\ .\ .\ .
\\[7pt]\quad{}(1+\tfrac{x}{y})(1+\tfrac{x^3}{y})(1+\tfrac{x^5}{y})\ .\ .\ .=F(x,y)\end{gathered}
\]
\Needspace{13\baselineskip}
so gilt
\[
\begin{gathered}F\bigl[e^{-\frac12\alpha P},\quad e^{P\omega\surd\alpha}\bigr]
\mathbin{.}e^{-\frac{P}{24\alpha}}
\\[7pt]\quad{}=F\bigl[e^{-\frac12\frac{P}{\alpha}},\quad
e^{iP\omega\surd\frac1\alpha}\bigr]
\mathbin{.}e^{-\frac{P\alpha}{24}}\mathbin{.}e^{\frac12P\omega\omega},\end{gathered}
\]

\Needspace{20\baselineskip}
\TransscendentArticle{6}
Die Siebenteilung führt auf folgende Gleichung
\[
\begin{gathered}
b=\Bigl[\frac{1-2x+2x^4-\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2\\[7pt]
A=\Bigl[\frac{1+2x^7+2x^{28}+\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2\\[7pt]
B=\Bigl[\frac{1-2x^7+2x^{28}+\mathinner{..}}{1+2x+2x^4+\mathinner{..}}\Bigr]^2
\end{gathered}
\]

\Needspace{18\baselineskip}
\SourceLeaf{451}
\[
\begin{gathered}
A^8-\tfrac47A^6+\frac{16-32bb}{49}A^5-\frac{30}{343}A^4
\\[7pt]\quad{}+\frac{32-64bb}{2401}A^3
\\[7pt]\quad{}-\frac{20+768bb-768b^4}{16807}A^2\\[7pt]
+\frac{48-2144bb+6144b^4-4096\mathbin{.}b^6}{823543}A
-\frac1{823543}=0
\end{gathered}
\]

\Needspace{18\baselineskip}
\[
\begin{gathered}
B^8-\tfrac47bbB^6+\frac{16b^3-32b}{49}B^5-\frac{30b^4}{343}B^4
\\[7pt]\quad{}+\frac{32b^5-64b^3}{2401}B^3
\\[7pt]\quad{}-\frac{20b^6+768b^4-768b^2}{16807}B^2\\[7pt]
+\frac{48b^7-2144b^5+6144b^3-4096b}{823543}B
-\frac1{823543}=0
\end{gathered}
\]
\Needspace{8\baselineskip}
Ersetzt man in der ersten Gleichung $bb$ durch $1-bb$ und $A$ durch $-A$, so bleibt sie unverändert.

\Needspace{40\baselineskip}
\TransscendentArticle{7}
Für die Dreiteilung gilt
\[
\begin{array}{ccc}
a&b&\dfrac ba=t\\[5pt]
A&B&\dfrac BA=T
\end{array}
\]
\[
\begin{gathered}T^4+(12t-16t^3)T^3+6ttT^3\\[7pt]\quad{}-(16t-12t^3)T+t^4=0\end{gathered}
\]
oder
\[
(T-t)^4=16(t-t^3)(T-T^3)
\]
\[
\frac Aa=\frac{3t-t^3+T(1-3tt)}{3[T(1-tt)+t(1-TT)]}
\]
\Needspace{13\baselineskip}
Setzt man $T=\operatorname{tang}N$ und $t=\operatorname{tang}n$, so gilt
\[
\begin{gathered}
3\sin(2N-2n)^2=4\sin(N+3n)\mathbin{.}\sin(3N+n)\\[7pt]
\sin(N-n)^4=\sin4n\mathbin{.}\sin4N
\end{gathered}
\]

\Needspace{10\baselineskip}
\[
\begin{gathered}\frac{A\cos n}{a\cos N}=\frac{B\sin n}{b\sin N}
\\[7pt]\quad{}=\frac{2\sin(N+3n)}{3\sin(2N-2n)}
=\frac{\sin(2N-2n)}{2\sin(3N+n)}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\GaussNewcommand{\TransscendentArticle}[1]{\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. #1}{de-transscendentes-ii-art-#1}\centerline{[#1.]}\nobreak\smallskip}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. II.}

\Needspace{20\baselineskip}
\TransscendentArticle{8}
Zum Beweis der schönen Lehrsätze der Reziprozität wird Folgendes dienen:
I.\quad Das Produkt aus allen
\[
1-\frac{\eta}{ak+N}
\]
ist das Produkt aus allen
\SourceLeaf{452}
\[
\frac{1-\dfrac{\eta-N}{ak}}{1+\dfrac{N}{ak}}
\]
\noindent also
\[
\begin{gathered}=\frac{\sin\dfrac{N-\eta}{a}\pi}{\sin\dfrac{N}{a}\pi}\\[9pt]=e^{-\frac{\eta\pi i}{a}}\mathbin{.}
 \frac{1-e^{-\frac{2(N-\eta)}{a}\pi i}}{1-e^{-\frac{2N}{a}\pi i}}\\[9pt]=e^{\frac{\eta\pi i}{a}}\mathbin{.}
 \frac{1-e^{\frac{2(N-\eta)}{a}\pi i}}{1-e^{\frac{2N}{a}\pi i}}\end{gathered}
\]

\Needspace{19\baselineskip}
II. Sollen aber nur für $k$ die ungeraden Zahlen eingesetzt werden, so ist
jenes Produkt
\[
\begin{gathered}=\frac{\cos\dfrac{N-\eta}{a}\dfrac{\pi}{2}}{\cos\dfrac{N}{a}\dfrac{\pi}{2}}\\[9pt]=e^{-\frac{\eta\pi i}{2a}}\mathbin{.}
 \frac{1+e^{-\frac{N-\eta}{a}\pi i}}{1+e^{-\frac{N}{a}\pi i}}\\[9pt]=e^{\frac{\eta\pi i}{2a}}\mathbin{.}
 \frac{1+e^{\frac{N-\eta}{a}\pi i}}{1+e^{\frac{N}{a}\pi i}}\end{gathered}
\]
\Needspace{18\baselineskip}
Setzt man also $N=k^{\prime}\alpha^{\prime}$ und
\[
e^{-\frac{\alpha^{\prime}\pi i}{a}}=x\quad\text{und}\quad
e^{\frac{\eta\pi i}{a}}=y
\]
so ergibt sich für den Wert jenes Produkts
\[
=y^{-\frac12}\mathbin{.}\frac{1+x^k y}{1+x^k}
=y^{\frac12}\mathbin{.}\frac{1+x^{-k}\mathbin{.}\dfrac1y}{1+x^{-k}}
\]
\Needspace{8\baselineskip}
Folglich ist das Produkt aus allen Werten, wenn für $k^{\prime}$ alle ungeraden Zahlen eingesetzt werden,
\[
=(x,y)\frac{[x]^2[x^4]^2}{[xx]^4}
\]
\Needspace{15\baselineskip}
Es seien $m,n$ zwei beliebige positive reelle Größen und $\lambda$ reell oder
imaginär. Man setze
\[
e^{-\frac mn\pi}=x,\qquad e^{\frac\lambda n\pi}=y
\]
\Needspace{13\baselineskip}
Dann ist das Produkt aus allen
\[
1-\frac{\lambda}{km+k^{\prime}ni}
\]
für $k$ und $k^{\prime}$ alle ungeraden ganzen Zahlen eingesetzt, dem Obigen zufolge

\SourceLeaf{453}
\[
=(x,y)\frac{[x]^2[x^4]^2}{[xx]^4}
\]
\Needspace{9\baselineskip}
\noindent Offenbar ist aber obiges Produkt auch das Produkt aus allen
\[
1-\frac{\lambda i}{kmi+k^{\prime}n}
\]
\Needspace{12\baselineskip}
Setzt man also
\[
e^{-\frac nm\pi}=x^{\prime},\qquad e^{\frac\lambda m\pi i}=y^{\prime}
\]
so ist jenes Produkt
\[
=(x^{\prime},y^{\prime})\frac{[x^{\prime}]^2[x^{\prime4}]^2}{[x^{\prime}x^{\prime}]^4}
\]
\Needspace{19\baselineskip}
Folglich sind diese beiden Ausdrücke einander gleich, oder
\[
\begin{gathered}\frac{1+xy\mathbin{.}1+\dfrac xy\mathbin{.}1+x^3y\mathbin{.}1+\dfrac{x^3}y\mathinner{.\,.\,.}}
 {1+x\mathbin{.}1+x\mathbin{.}1+x^3\mathbin{.}1+x^3\mathinner{.\,.\,.}}\\[9pt]=
\frac{1+x^{\prime}y^{\prime}\mathbin{.}1+\dfrac{x^{\prime}}{y^{\prime}}\mathbin{.}1+x^{\prime3}y^{\prime}\mathbin{.}1+\dfrac{x^{\prime3}}{y^{\prime}}\mathinner{.\,.\,.}}
 {1+x^{\prime}\mathbin{.}1+x^{\prime}\mathbin{.}1+x^{\prime3}\mathbin{.}1+x^{\prime3}\mathinner{.\,.\,.}}\end{gathered}
\]
Diese Schlüsse bedürfen einer Verbesserung (alle geradezu noch einen konstanten Teil im Nenner).

\Needspace{19\baselineskip}
\TransscendentArticle{9}
\[
\begin{gathered}
\frac{x+4x^4+9x^9+16x^{16}+\mathinner{.\,.}}{1+2x+2x^4+2x^9+\mathinner{.\,.}}
\\[9pt]=\frac{x}{1-xx}-\frac{2xx}{1-x^4}+\frac{3x^3}{1-x^6}-\mathinner{.\,.\,.}
\qquad \mathrm{I}\\[9pt]=\frac{x}{(1+x)^2}+\frac{x^3}{(1+x^3)^2}+\frac{x^5}{(1+x^5)^2}+\mathinner{.\,.\,.}
\qquad \mathrm{II}
\end{gathered}
\]
also
\[
\begin{gathered}\tfrac12\log(1+2x+2x^4+2x^9+\mathinner{.\,.})\\[9pt]=\frac{x}{1+x}+\frac{x^3}{3(1+x^3)}+\frac{x^5}{5(1+x^5)}+\mathinner{.\,.\,.}\end{gathered}
\]
\Needspace{20\baselineskip}
I. Aus der Differentiation des Logarithmus des Ausdrucks in Produktform.

Wird I. entwickelt in
\[
\begin{array}{rrrrl}
x&+x^3&+x^5&+x^7&+\mathinner{.\,.\,.}\\
-2xx&-2x^6&-2x^{10}&-2x^{14}&-\mathinner{.\,.\,.}\\
+3x^3&+3x^9&+3x^{15}&+3x^{21}&+\mathinner{.\,.\,.}\\
-4x^4&-4x^{12}&-4x^{20}&-4x^{28}&-\mathinner{.\,.\,.}\\
\multicolumn{5}{c}{.\quad .\quad .\quad .\quad .\quad .}
\end{array}
\]
und werden die senkrechten Reihen einzeln summiert, so entsteht II.

\Needspace{13\baselineskip}
\SourceLeaf{454}
\[
\begin{gathered}(1+2x+2x^4+2x^9+\mathinner{.\,.})^4\\[7pt]=1+\frac{8x}{1-x}+\frac{16xx}{1+xx}+\frac{24x^3}{1-x^3}+\frac{32x^4}{1+x^4}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1-2x+2x^4-2x^9+\mathinner{.\,.})^4\\[7pt]=1-\frac{8x}{1+x}+\frac{16xx}{1+xx}-\frac{24x^3}{1+x^3}+\frac{32x^4}{1+x^4}-\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathinner{.\,.})^4\\[7pt]=\frac{16x}{1-xx}+\frac{48x^3}{1-x^6}+\frac{80x^5}{1-x^{10}}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1+2x+2x^4+2x^9+\mathinner{.\,.})^4\\[7pt]=1+\frac{8x}{(1-x)^2}+\frac{8xx}{(1+xx)^2}+\frac{8x^3}{(1-x^3)^2}+\frac{8x^4}{(1+x^4)^2}+\mathinner{.\,.\,.}\end{gathered}
\]
\[
\begin{gathered}(1-2x+2x^4-2x^9+\mathinner{.\,.})^4\\[7pt]=1-\frac{8x}{(1+x)^2}+\frac{8xx}{(1+xx)^2}-\frac{8x^3}{(1+x^3)^2}+\frac{8x^4}{(1+x^4)^2}-\mathinner{.\,.}\end{gathered}
\]
\[
\begin{gathered}(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathinner{.\,.})^4\\[7pt]=\frac{16(1+xx)x}{(1-xx)^2}+\frac{16(1+x^6)x^3}{(1-x^6)^2}+\frac{16(1+x^{10})x^5}{(1-x^{10})^2}+\mathinner{.\,.\,.}\end{gathered}
\]
\Needspace{27\baselineskip}
Die Reihen
\[
\begin{aligned}
p&=1+2x+2x^4+\mathrm{usw.},&\quad\frac1{pp}&=t\\
q&=1-2x+2x^4-\mathrm{usw.},&\quad\frac1{qq}&=u
\end{aligned}
\]
werden durch Differentialgleichungen am einfachsten auf folgende Art ausgedrückt
\[
\begin{array}{lll}
\dfrac{x\,\mathrm{d}t}{\mathrm{d}x}=t^{\prime},&
\dfrac{x\,\mathrm{d}t^{\prime}}{\mathrm{d}x}=t^{\prime\prime},&
\dfrac{x\,\mathrm{d}t^{\prime\prime}}{\mathrm{d}x}=t^{\prime\prime\prime}\\[9pt]
\dfrac{x\,\mathrm{d}u}{\mathrm{d}x}=u^{\prime},&
\dfrac{x\,\mathrm{d}u^{\prime}}{\mathrm{d}x}=u^{\prime\prime},&
\dfrac{x\,\mathrm{d}u^{\prime\prime}}{\mathrm{d}x}=u^{\prime\prime\prime}
\end{array}
\]
\[
\frac ut-\frac tu=2(tu^{\prime}-ut^{\prime})=-4u^3t^{\prime\prime}=+4t^3u^{\prime\prime}
\]
\[
\frac{t^{\prime\prime\prime}}{t^{\prime\prime}}+3\frac{t^{\prime}}t
=\surd\bigl(\frac1{t^4}+16\frac{t^{\prime\prime}}t\bigr)
\]
\par\nobreak\medskip\centerline{\rule{.28\textwidth}{.3pt}}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\selectlanguage{german}\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}\pdfbookmark[0]{Zur Theorie der neuen Transzendenten III}{de-transscendentes-iii}\hypertarget{de-transscendentes-iii}{}\zlabel{de-transscendentes-iii}\SourceLeaf{455}
\begin{center}
[III.]\par
\textbf{[ZUR THEORIE DER NEUEN TRANSZENDENTEN.]}\par
\rule{13mm}{0.3pt}
\end{center}
\Needspace{22\baselineskip}
Die Sätze über diejenigen Reihen und unendlichen Produkte, die zur Theorie der arithmetisch-geometrischen Mittel gehören, ordnen wir wie folgt:
\[
\begin{array}{r@{\qquad}l}
1.&1-x\mathbin{.}1-xx\mathbin{.}1-x^3\mathbin{.}1-x^4\mathinner{.\,.\,.}=[x]\\[7pt]
2.&1+x\mathbin{.}1+xx\mathbin{.}1+x^3\mathbin{.}1+x^4\mathinner{.\,.\,.}=\dfrac{[xx]}{[x]}\\[11pt]
3.&1-x\mathbin{.}1-x^3\mathbin{.}1-x^5\mathbin{.}1-x^7\mathinner{.\,.\,.}=\dfrac{[x]}{[xx]}\\[11pt]
4.&1+x\mathbin{.}1+x^3\mathbin{.}1+x^5\mathbin{.}1+x^7\mathinner{.\,.\,.}=\dfrac{[xx]^2}{[x][x^4]}\\[7pt]
5.&[-x]=\dfrac{[xx]^3}{[x][x^4]}
\end{array}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}6.\quad1+xy\mathbin{.}1+x^3y\mathbin{.}1+x^5y\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xy^{-1}\mathbin{.}1+x^3y^{-1}\mathbin{.}1+x^5y^{-1}\mathinner{.\,.\,.}\end{gathered}
\]
wird in die Reihe entwickelt
\[
\begin{gathered}Fx\mathbin{.}\{1+(y+y^{-1})x+(y^2+y^{-2})x^4\\[8pt]\quad{}+(y^3+y^{-3})x^9+\mathinner{.\,.\,.}\}\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}7.\quad\text{also}\quad
Fx=\frac{(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}}
{1-2x+2x^4-2x^9+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{[x]^2}{[xx]^2}\mathbin{.}
\frac{1}{1-2x+2x^4-2x^9+\mathinner{.\,.\,.}}\end{gathered}
\]

\Needspace{14\baselineskip}
\SourceLeaf{456}
\[
\begin{gathered}8.\quad Fx=
\frac{1+xx\mathbin{.}1+x^6\mathbin{.}1+x^{10}\mathinner{.\,.\,.}}
{1-2x^4+2x^{16}-2x^{36}+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{[x^4]^2}{[xx][x^8]}\mathbin{.}
\frac{1}{1-2x^4+2x^{16}-\mathinner{.\,.\,.}}\end{gathered}
\]

\Needspace{8\baselineskip}
\[
\begin{gathered}9.\quad [xx]Fx=[x^8]Fx^4=[x^{32}]Fx^{16}\\[8pt]\quad{}=[x^{128}]Fx^{64}=\mathrm{usw.}=1\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}10.\quad1-2x+2x^4-\mathinner{.\,.}
=\frac{[x]^2}{[xx]}
\\[8pt]\quad{}=\frac{1-x\mathbin{.}1-xx\mathbin{.}1-x^3\mathinner{.\,.}}
{1+x\mathbin{.}1+xx\mathbin{.}1+x^3\mathinner{.\,.}}\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}11.\quad1+2x+2x^4+\mathinner{.\,.}
=\frac{[xx]^5}{[x]^2[x^4]^2}
\\[8pt]\quad{}=\frac{1+x\mathbin{.}1-xx\mathbin{.}1+x^3\mathbin{.}1-x^4\mathinner{.\,.}}
{1-x\mathbin{.}1+xx\mathbin{.}1-x^3\mathbin{.}1+x^4\mathinner{.\,.}}\end{gathered}
\]
\Needspace{20\baselineskip}
Andere Beweise dieser Sätze.

Wenn man in 6 statt $y$ $xy$ schreibt, so wird
\[
\begin{gathered}
1+\frac{1}{yy}\mathbin{.}1+xxyy\mathbin{.}1+x^4yy\mathbin{.}1+x^6yy\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xxy^{-2}\mathbin{.}1+x^4y^{-2}\mathbin{.}1+x^6y^{-2}\mathinner{.\,.}\\[8pt]
\qquad=\frac{1}{[xx]}\{(1+y^{-2})+(y^2+y^{-4})xx+(y^4+y^{-6})x^6+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{16\baselineskip}
oder
\[
\begin{gathered}
12.\quad{}y+\frac{1}{y}\mathbin{.}1+xxyy\mathbin{.}1+x^4yy\mathbin{.}1+x^6yy\mathinner{.\,.\,.}
\\[8pt]\quad{}1+xxy^{-2}\mathbin{.}1+x^4y^{-2}\mathbin{.}1+x^6y^{-2}\mathinner{.\,.}\\[8pt]
\qquad=\frac{1}{[xx]x^{\frac14}}\{(y+y^{-1})x^{\frac14}+(y^3+y^{-3})x^{\frac94}+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{8\baselineskip}
Anderer Beweis
\[
13.\quad x^{\frac14}\frac{[x^4]^2}{[xx]}=x^{\frac14}+x^{\frac94}+\mathinner{.\,.\,.}
\]
\Needspace{10\baselineskip}
oder
\[
\begin{gathered}14.\quad\frac{[xx]^2}{[x]}=1+x+x^3+x^6+x^{10}+\mathinner{.\,.}
\\[8pt]\quad{}=\frac{1-xx\mathbin{.}1-x^4\mathinner{.\,.}}{1-x\mathbin{.}1-x^3\mathinner{.\,.}}\end{gathered}
\]
\Needspace{32\baselineskip}
Anderer Beweis.
\[
\begin{gathered}15.\quad(1-2x+2x^4-\mathinner{.\,.})\quad(1+2x+2x^4+\mathinner{.\,.})
\\[8pt]=(1-2xx+2x^8-\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}16.\quad(1-2x+2x^4-\mathinner{.\,.})^2+(1+2x+2x^4+\mathinner{.\,.})
\\[8pt]=2(1+2xx+2x^8+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}17.\quad(1+2x+2x^4+\mathinner{.\,.})^2(x^{\frac14}+x^{\frac94}+\mathinner{.\,.})
\\[8pt]=(x^{\frac18}+x^{\frac98}+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}18.\quad(1+2x+2x^4+\mathinner{.\,.})^2+(2x^{\frac14}+2x^{\frac94}+\mathinner{.\,.})^2
\\[8pt]=(1+2x^{\frac12}+2x^2+\mathinner{.\,.})^2\end{gathered}
\]
\[
\begin{gathered}19.\quad(1+2x+2x^4+\mathinner{.\,.})^4
\\[8pt]=(1-2x+2x^4-\mathinner{.\,.})^4+(2x^{\frac14}+2x^{\frac14}+\mathinner{.\,.})^4\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}

\Needspace{27\baselineskip}
\SourceLeaf{457}
Anwendung auf arithmetisch-geometrische Mittel.
\[
\begin{gathered}
20.\quad a=h(1+2x+2x^4+\mathinner{.\,.})^2\\[6pt]b=h(1-2x+2x^4-\mathinner{.\,.})^2\\[7pt]
a^{\prime}=h(1+2xx+2x^8+\mathinner{.\,.})^2\\[6pt]b^{\prime}=h(1-2xx+2x^8-\mathinner{.\,.})^2\\[7pt]
a^{\prime\prime}=h(1+2x^4+2x^{16}+\mathinner{.\,.})^2\\[6pt]b^{\prime\prime}=h(1-2x^4+2x^{16}-\mathinner{.\,.})^2\\[7pt]
a^{\prime\prime\prime}=h(1+2x^8+2x^{32}+\mathinner{.\,.})^2\\[6pt]b^{\prime\prime\prime}=h(1-2x^8+2x^{32}-\mathinner{.\,.})^2\\[5pt]
\qquad\mathrm{usw.}\qquad\mathrm{usw.}
\end{gathered}
\]

\Needspace{36\baselineskip}
\[
\begin{gathered}
c=\surd(aa-bb)\\[8pt]
c^{\prime}=\surd(a^{\prime}a^{\prime}-b^{\prime}b^{\prime})\\[7pt]=\tfrac12(a-b)=\dfrac{cc}{4a^{\prime}}=\dfrac{cc}{4a^{\prime}},
\\[7pt]\surd\dfrac{c^{\prime}}{4h}=\dfrac{c}{4}\dfrac{1}{\surd a^{\prime}h}\\[12pt]
c^{\prime\prime}=\surd(a^{\prime\prime}a^{\prime\prime}-b^{\prime\prime}b^{\prime\prime})\\[7pt]=\tfrac12(a^{\prime}-b^{\prime})=\dfrac{c^{\prime}c^{\prime}}{4a^{\prime\prime}}=\dfrac{c^4}{64a^{\prime}a^{\prime}a^{\prime\prime}},
\\[7pt]{}^{4}\!\surd\dfrac{c^{\prime\prime}}{4h}=\dfrac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}h^{\frac14}}\\[12pt]
c^{\prime\prime\prime}=\surd(a^{\prime\prime\prime}a^{\prime\prime\prime}-b^{\prime\prime\prime}b^{\prime\prime\prime})\\[7pt]=\tfrac12(a^{\prime\prime}-b^{\prime\prime})=\dfrac{c^{\prime\prime}c^{\prime\prime}}{4a^{\prime\prime\prime}}=\dfrac{c^8}{2^{14}{a^{\prime}}^4{a^{\prime\prime}}^2a^{\prime\prime\prime}},
\\[7pt]{}^{8}\!\surd\dfrac{c^{\prime\prime\prime}}{4h}=\dfrac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}{a^{\prime\prime\prime}}^{\frac18}h^{\frac18}}\\[7pt]
\qquad\mathrm{usw.}\\[7pt]\mathrm{usw.}
\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}21.\quad x^{\frac12}=\frac{c}{4{a^{\prime}}^{\frac12}{a^{\prime\prime}}^{\frac14}{a^{\prime\prime\prime}}^{\frac18}\mathinner{.\,.}}
\\[8pt]\quad{}=\frac{c}{4a^{\prime}}\Bigl[\frac{a^{\prime}}{a^{\prime\prime}}\Bigr]^{\frac12}
\Bigl[\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}\Bigr]^{\frac14}
\Bigl[\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}\Bigr]^{\frac18}\ \mathrm{usw.}\end{gathered}
\]

\Needspace{8\baselineskip}
\[
22.\quad x=\frac{a-b}{8a^{\prime\prime}}\left[\frac{a^{\prime\prime}}{a^{\prime\prime\prime}}\right]^{\frac12}
\left[\frac{a^{\prime\prime\prime}}{a^{\prime\prime\prime\prime}}\right]^{\frac14}\ \mathrm{usw.}
\]
\Needspace{14\baselineskip}
Ersetzt man in 6 $x$ durch $x^3$ und $y$ durch $-x$, so wird
\[
\begin{gathered}
1-x^4\mathbin{.}1-x^{10}\mathbin{.}1-x^{16}\mathinner{.\,.\,.}
\\[8pt]\quad{}1-x^2\mathbin{.}1-x^8\mathbin{.}1-x^{14}\mathinner{.\,.\,.}\\[8pt]
\qquad=\frac{1}{[x^6]}\{1-xx-x^4+x^{10}+x^{14}-x^{24}-x^{30}+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{7\baselineskip}
oder
\[
23.\quad[x]=1-x-xx+x^5+x^7-x^{12}-x^{15}+\mathrm{usw.}
\]
\Needspace{18\baselineskip}
Anderer Beweis.

Man ersetze in 6 $x$ durch $x^3$ und $y$ durch $+x$, so wird

\SourceLeaf{458}
\[
\begin{gathered}
24.\quad 1+x+xx+x^{5}+x^{7}+x^{12}+x^{15}+\mathrm{usw.}
 \\[8pt]\quad{}= [x^{3}]\mathbin{.}1+x\mathbin{.}1+xx\mathbin{.}1+x^{4}\mathbin{.}1+x^{5}\mathinner{.\,.}\\[8pt]
 \\[8pt]\quad{}=\frac{[xx][x^{3}]^{2}}{[x][x^{6}]}
\end{gathered}
\]
\Needspace{14\baselineskip}
Man ersetze in 6 $x$ durch $x^{3}$ und $y$ durch $xxy$, so wird
\[
\begin{gathered}
1+\frac{x}{y}+x^{5}y+\frac{x^{8}}{yy}+x^{16}yy+\mathrm{usw.}\\[8pt]
\qquad=1+\frac{x}{y}\mathbin{.}1+\frac{x^{7}}{y}\mathbin{.}1+\frac{x^{13}}{y}\mathinner{.\,.\,.}
  \\[8pt]\quad{}1+x^{5}y\mathbin{.}1+x^{11}y\mathbin{.}1+x^{17}y\mathinner{.\,.\,.}[x^{6}]
\end{gathered}
\]
\Needspace{14\baselineskip}
oder nach Ersetzung von $x$ durch $x^{3}$
\[
\begin{gathered}
x+\frac{x^{4}}{y}+x^{16}y+\frac{x^{25}}{yy}+x^{49}yy+\mathrm{usw.}\\[8pt]
\qquad=x\mathbin{.}1+\frac{x^{3}}{y}\mathbin{.}1+\frac{x^{21}}{y}\mathbin{.}1+\frac{x^{39}}{y}\mathinner{.\,.\,.}
  \\[8pt]\quad{}1+x^{15}y\mathbin{.}1+x^{33}y\mathbin{.}1+x^{51}y\mathinner{.\,.\,.}[x^{18}]
\end{gathered}
\]
\Needspace{16\baselineskip}
also
\[
\begin{gathered}
25.\quad x+x^{4}+x^{16}+x^{25}+x^{49}+\mathinner{.\,.}\\[8pt]
 =x\mathbin{.}1+x^{3}\mathbin{.}1+x^{15}\mathbin{.}1+x^{21}\\[8pt]\quad{}\mathbin{.}1+x^{33}\mathbin{.}1+x^{39}\mathinner{.\,.\,.}[x^{18}]
 \\[8pt]\quad{}=x\frac{[x^{6}]^{2}[x^{9}][x^{36}]}{[x^{3}][x^{12}][x^{18}]}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
26.\quad x-x^{4}-x^{16}+x^{25}+x^{49}-\mathrm{usw.}
 \\[8pt]\quad{}=x\mathbin{.}1-x^{3}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{33}\mathinner{.\,.}[x^{18}]\\[8pt]
 \\[8pt]\quad{}=x\frac{[x^{3}][x^{18}]^{2}}{[x^{6}][x^{9}]}
\end{gathered}
\]
\Needspace{28\baselineskip}
Da nun
\[
\begin{gathered}\frac{x\mathbin{.}1-x^{3}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{33}\mathinner{.\,.\,.}[x^{18}]}
     {x\mathbin{.}1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathbin{.}1-x^{21}\mathinner{.\,.\,.}}
 \\[8pt]\quad{}=\frac{[x^{18}]^{2}}{[x^{9}]}
\\[8pt]\quad{} =1+x^{9}+x^{27}+x^{54}+\mathinner{.\,.}\end{gathered}
\]
so ist
\[
\begin{gathered}
27.\quad x-x^{4}-x^{16}+x^{25}+x^{29}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac98}+x^{\frac{81}{8}}+x^{\frac{225}{8}}+x^{\frac{441}{8}}+\mathrm{usw.}\}
\end{gathered}
\]
\Needspace{27\baselineskip}
Ferner folgt aus 24, wenn man $x$ durch $x^{3}$ ersetzt, da
\[
\begin{gathered}\frac{1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.\,.}}
     {1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}}
 \\[8pt]\quad{}=\frac{[x^{6}][x^{9}]^{2}}{[x^{3}][x^{18}]}
\\[8pt]\quad{} =1+x^{3}+x^{6}+x^{15}+x^{21}+\mathinner{.\,.}\end{gathered}
\]
\[
\begin{gathered}28.\quad 1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.}
\\[8pt]\quad{} =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}+x^{\frac{25}{8}}+x^{\frac{49}{8}}+\mathrm{usw.}\}\end{gathered}
\]
\Needspace{16\baselineskip}
also aus der Verbindung von 27 und 28
\SourceLeaf{459}
\[
\begin{gathered}
29.\quad 1-2x+2x^{4}-2x^{9}+2x^{16}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-2x^{\frac98}+x^{\frac{25}{8}}+x^{\frac{49}{8}}-2x^{\frac{81}{8}}-\mathrm{usw.}\}
\end{gathered}
\]
\Needspace{24\baselineskip}
Ferner folgt aus 23
\[
x^{\frac18}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{121}{8}}+\mathinner{.\,.}
 =x^{\frac18}[x^{3}]
\]
also
\[
\begin{gathered}
30.\quad 1-2x^{3}+2x^{12}-2x^{27}+2x^{48}-\mathinner{.\,.}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{1}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{121}{8}}+x^{\frac{169}{8}}-\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{20\baselineskip}
Aus der Addition von 29 und 30
\[
\begin{gathered}
31.\quad \{1-2x+2x^{4}-2x^{9}+\mathinner{.\,.}\}\\[8pt]\quad{}+\{1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.}\}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{2}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}-x^{\frac98}-x^{\frac{81}{8}}+x^{\frac{121}{8}}+x^{\frac{169}{8}}-\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{20\baselineskip}
Aus der Addition von 28 und 30
\[
\begin{gathered}
32.\quad \{1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.}\}\\[8pt]\quad{}+\{1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.}\}\\[8pt]
 =1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\frac{2}{x^{\frac18}}
 \\[8pt]\quad{}\{x^{\frac18}+x^{\frac{121}{8}}+x^{\frac{169}{8}}+x^{\frac{529}{8}}+\mathinner{.\,.}\}
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}

\Needspace{17\baselineskip}
Ersetzt man in 6 $x$ durch $x^{6}$ und $y$ durch $xy$, so wird
\[
\begin{gathered}
1+x^{7}y\mathbin{.}1+x^{19}y\mathbin{.}1+x^{31}y\mathinner{.\,.\,.}\\[8pt]\quad{}1+\frac{x^{5}}{y}\mathbin{.}1+\frac{x^{17}}{y}\mathinner{.\,.\,.}[x^{12}]\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{x^{5}}{y}+x^{7}y+\frac{x^{22}}{yy}+x^{26}yy+\mathinner{.\,.}
\end{gathered}
\]
Man hat demnach die Zerlegungen in Faktoren

\Needspace{15\baselineskip}
\[
\begin{gathered}
33.\quad (1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.})\\[8pt]\quad{}+(1-2x^{9}+2x^{36}-2x^{81}+\mathinner{.\,.})\\[8pt]
 =2[x^{36}]\mathbin{.}1-x^{3}\mathbin{.}1-x^{9}\mathbin{.}1-x^{15}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1+x^{15}\mathbin{.}1+x^{21}\mathbin{.}1+x^{51}\mathbin{.}1+x^{57}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
34.\quad (1-2x+2x^{4}-2x^{9}+\mathinner{.\,.})\\[8pt]\quad{}+(1-2x^{3}+2x^{12}-2x^{27}+\mathinner{.\,.})\\[8pt]
 =2[x^{12}]\mathbin{.}1-x\mathbin{.}1-x^{3}\mathbin{.}1-x^{5}\mathbin{.}1-x^{7}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1+x^{5}\mathbin{.}1+x^{7}\mathbin{.}1+x^{17}\mathbin{.}1+x^{19}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
35.\quad (1+2x^{3}+2x^{12}+2x^{27}+\mathinner{.\,.})\\[8pt]\quad{}+(1+2x^{9}+2x^{36}+2x^{81}+\mathinner{.\,.})\\[8pt]
 =2[x^{36}]\mathbin{.}1+x^{3}\mathbin{.}1+x^{9}\mathbin{.}1+x^{15}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1-x^{15}\mathbin{.}1-x^{21}\mathbin{.}1-x^{51}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
36.\quad (1+2x+2x^{4}+2x^{9}+\mathinner{.\,.})\\[8pt]\quad{}+(1+2x^{3}+2x^{12}+2x^{27}+\mathinner{.\,.})\\[8pt]
 =2[x^{12}]\mathbin{.}1+x\mathbin{.}1+x^{3}\mathbin{.}1+x^{5}\mathbin{.}1+x^{7}\mathinner{.\,.\,.}\\[8pt]\quad{}
 1-x^{5}\mathbin{.}1-x^{7}\mathbin{.}1-x^{17}\mathbin{.}1-x^{19}\mathinner{.\,.\,.}
\end{gathered}
\]

\SourceLeaf{460}

Hieraus ergeben sich zugleich die Faktoren des letzten Teils in 31.

\Needspace{17\baselineskip}
Aus der Subtraktion von 28 und 30
\[
\begin{gathered}
37.\quad (1-2x^9+2x^{36}-2x^{81}+ .\,.)\\[8pt]\quad{}-(1-2x^3+2x^{12}- .\,.)\\[8pt]
\qquad=2\,.\,1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,
\\[8pt]\quad{}\frac{1}{x^{\frac18}}\bigl(x^{\frac{25}{8}}+x^{\frac{49}{8}}+x^{\frac{289}{8}}+x^{\frac{361}{8}}+ .\,.\bigr)
\end{gathered}
\]

\Needspace{18\baselineskip}
Ersetzt man in 6 $x$ durch $x^6$ und $y$ durch $x^5y$, so wird
\[
\begin{gathered}
1+x^{11}y\,.\,1+x^{23}y\,.\,1+x^{35}y\,.\,.\,.\,
\\[8pt]\quad{}1+\frac{x}{y}\,.\,1+\frac{x^{13}}{y}\,.\,1+\frac{x^{25}}{y}\,.\,.\,.\,.\,[x^{12}]\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{x}{y}+x^{11}y+\frac{x^{14}}{yy}+x^{34}yy+ .\,.\,.
\end{gathered}
\]

\Needspace{17\baselineskip}
Also die Zerlegung in Faktoren
\[
\begin{gathered}
38.\quad (1-2x^5+2x^{36}-2x^{81}+ .\,.)\\[8pt]\quad{}-(1-2x^3+2x^{12}- .\,.)\\[8pt]
=2x^3[x^{36}]\,.\,1+x^3\,.\,1+x^{33}\,.\,1+x^{39}\,.\,1+x^{69}\,.\,.\,.\,\\[8pt]\quad{}
1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
39.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)\\[8pt]\quad{}-(1-2x+2x^4- .\,.)\\[8pt]
=2x[x^{12}]\,.\,1+x\,.\,1+x^{11}\,.\,1+x^{13}\,.\,1+x^{23}\,.\,.\,.\,\\[8pt]\quad{}
1-x\,.\,1-x^3\,.\,1-x^5\,.\,.\,.
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
40.\quad (1+2x^3+2x^{12}+2x^{27}+ .\,.)\\[8pt]\quad{}-(1+2x^9+2x^{36}+ .\,.)\\[8pt]
=2x^3[x^{36}]\,.\,1-x^3\,.\,1-x^{33}\,.\,1-x^{39}\,.\,1-x^{69}\,.\,.\,.\,\\[8pt]\quad{}
1+x^3\,.\,1+x^9\,.\,1+x^{15}\,.\,.\,.
\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}
41.\quad (1+2x+2x^4+2x^9+ .\,.)\\[8pt]\quad{}-(1+2x^3+2x^{12}+ .\,.)\\[8pt]
=2x[x^{12}]\,.\,1-x\,.\,1-x^{11}\,.\,1-x^{13}\,.\,1-x^{23}\,.\,.\,.\,\\[8pt]\quad{}
1+x\,.\,1+x^3\,.\,1+x^5\,.\,.\,.
\end{gathered}
\]

\Needspace{18\baselineskip}
Aus der Subtraktion von 29 und 30 folgt
\[
\begin{gathered}
42.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)\\[8pt]\quad{}-(1-2x+2x^4- .\,.)\\[8pt]
\qquad=2\,.\,1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.\,
\\[8pt]\quad{}\frac{1}{x^{\frac18}}\bigl(x^{\frac98}-x^{\frac{25}{8}}-x^{\frac{49}{8}}+x^{\frac{81}{8}}+x^{\frac{225}{8}}- .\,.\bigr)
\end{gathered}
\]
Daraus folgt die Zerlegung des letzten Gliedes dieser Gleichung in Faktoren.

\Needspace{23\baselineskip}
Aus der Multiplikation von 34 und 39 folgt
\[
\begin{gathered}
43.\quad (1-2x^3+2x^{12}-2x^{27}+ .\,.)^2\\[8pt]\quad{}-(1-2x+2x^4- .\,.)^2\\[8pt]
\quad=4x[x^{12}]^2\,.\,(1-x)^2(1-x^3)^2(1-x^5)^2\,.\,.\,.\,\\[8pt]\quad{}
1+x\,.\,1+x^5\,.\,1+x^7\,.\,1+x^{11}\,.\,.\,.\\[8pt]
\quad=4x\frac{[x^{12}]^2[x]^2}{[xx]^2}\,.\,
\frac{[xx]^2[x^3][x^{12}]}{[x][x^4][x^6]^2}
\\[8pt]\quad{}=4x\frac{[x][x^3][x^{12}]^3}{[x^4][x^6]^2}
\end{gathered}
\]

\Needspace{24\baselineskip}
Ebenso aus der Multiplikation von 36 und 41

\SourceLeaf{461}
\[
\begin{gathered}
44.\quad (1+2x+2x^4+ .\,.)^2\\[8pt]\quad{}-(1+2x^3+2x^{12}+2x^{27}+ .\,.)^2\\[8pt]
\quad=4x[x^{12}]^2\,.\,(1+x)^2(1+x^3)^2(1+x^5)^2\,.\,.\,.\,\\[8pt]\quad{}
1-x\,.\,1-x^5\,.\,1-x^7\,.\,1-x^{11}\,.\,.\,.\\[8pt]
\quad=4x\frac{[x^{12}]^2[xx]^4}{[x]^2[x^4]^2}\,.\,
\frac{[x][x^6]}{[xx][x^3]}
\\[8pt]\quad{}=4x\frac{[xx]^3[x^6][x^{12}]^2}{[x][x^3][x^4]^2}
\end{gathered}
\]

\Needspace{23\baselineskip}
Also der Quotient
\[
\begin{gathered}
45.\quad \frac{(1-2x^3+2x^{12}-2x^{27}+ .\,.)^2-(1-2x+2x^4- .\,.)^2}
{(1+2x^3+2x^{12}+2x^{27}+ .\,.)^2-(1+2x+2x^4+ .\,.)^2}\\[8pt]
\qquad=-\Bigl(\frac{1-x}{1+x}\Bigr)^3
\Bigl(\frac{1-x^3}{1+x^3}\Bigr)
\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^3
\\[8pt]\quad{}\Bigl(\frac{1-x^7}{1+x^7}\Bigr)^3
\Bigl(\frac{1-x^9}{1+x^9}\Bigr)\,.\,.\,.\\[8pt]
\qquad=\frac{[x]^2[x^3]^2[x^4][x^{12}]}{[xx]^3[x^6]^3}
\end{gathered}
\]

\Needspace{18\baselineskip}
und das Produkt
\[
\begin{gathered}
45^{\mathrm b}.\quad \bigl\{(1-2x^3+2x^{12}- .\,.)^2-(1-2x+2x^4- .\,.)^2\bigr\}\\[8pt]
\quad\times\bigl\{(1+2x^3+2x^{12}+ .\,.)^2-(1+2x+2x^4+ .\,.)^2\bigr\}\\[8pt]
\qquad=-16xx\frac{[xx]^3[x^{12}]^5}{[x^4]^3[x^6]}
\end{gathered}
\]

\Needspace{18\baselineskip}
Aus $28+i\,30$ folgt
\[
\begin{gathered}
46.\quad (1-2x^9+2x^{36}- .\,.)\\[8pt]\quad{}-i(1-2x^3+2x^{12}- .\,.)\\[8pt]
\qquad=1-x^3\,.\,1-x^9\,.\,1-x^{15}\,.\,.\,.\,
\\[8pt]\quad{}\frac{1-i}{x^{\frac18}}\bigl(x^{\frac18}+ix^{\frac{25}{8}}+ix^{\frac{49}{8}}+x^{\frac{121}{8}}+ .\,.\bigr)
\end{gathered}
\]

\Needspace{22\baselineskip}
Nun findet man aus 6 nach dem, was zwischen 22 und 23 gezeigt wurde
\[
\begin{gathered}
1+x^4y\,.\,1+x^{10}y\,.\,1+x^{16}y\,.\,.\,.\,
\\[8pt]\quad{}1+\frac{xx}{y}\,.\,1+\frac{x^8}{y}\,.\,1+\frac{x^{14}}{y}\,.\,.\,.\,\\[8pt]\quad{}
1-x^6\,.\,1-x^{12}\,.\,.\,.\\[8pt]
\qquad=\\[8pt]\quad{}1+\frac{xx}{y}+x^4y+\frac{x^{10}}{yy}+x^{14}yy+ .\,.\,.
\end{gathered}
\]
\Needspace{19\baselineskip}
Also
\[
\begin{gathered}
1+x^4i\,.\,1-x^{10}i\,.\,1+x^{16}i\,.\,.\,.\,
\\[8pt]\quad{}1-\frac{xx}{i}\,.\,1+\frac{x^8}{i}\,.\,1-\frac{x^{14}}{i}\,.\,.\,.\,\\[8pt]\quad{}
1+x^6\,.\,1-x^{12}\,.\,1+x^{18}\,.\,.\,.\\[8pt]
\qquad=1+ixx+ix^4+x^{10}+x^{14}+ .\,.\,.
\end{gathered}
\]

\Needspace{22\baselineskip}
Daher die Zerlegung in Faktoren
\[
\begin{gathered}
47.\quad (1-2x^3+2x^{12}- .\,.)\\[8pt]\quad{}-i(1-2x+2x^4- .\,.)\\[8pt]
\qquad=1-x\,.\,1-x^3\,.\,1-x^5\,.\,.\,.\,\\[8pt]\quad{}
1-i\,.\,1+x^3\,.\,1-x^6\,.\,1+x^9\,.\,.\,.\\[8pt]
\qquad\quad\times1+ix\,.\,1+ixx\,.\,1-ix^4\,.\,1-ix^5\,.\,1+ix^7\,.\,1+ix^8\,.\,.\,.
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}
\par \SourceLeaf{462}

\Needspace{27\baselineskip}
und ferner
\[
\begin{gathered}
48.\quad{}
(1-2x^3+2x^{12}- .\,. )+i(1-2x+2x^4- .\,. )\\[8pt]
\quad=1-x\,.\,1-x^3\,.\,1-x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1+i\,.\,1+x^3\,.\,1-x^6\,.\,1+x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times1-ix\,.\,1-ixx\,.\,\\[8pt]\quad{}1+ix^4\,.\,\\[8pt]\quad{}1+ix^5\,.\,1-ix^7\,.\,1-ix^8\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{27\baselineskip}
\[
\begin{gathered}
49.\quad{}
(1+2x^3+2x^{12}+ .\,. )-i(1+2x+2x^4+ .\,. )\\[8pt]
\quad=1+x\,.\,1+x^3\,.\,1+x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1-i\,.\,1-x^3\,.\,1-x^6\,.\,1-x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times\\[8pt]\quad{}1-ix\,.\,1+ixx\,.\,\\[8pt]\quad{}1-ix^4\,.\,1+ix^5\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{27\baselineskip}
\[
\begin{gathered}
50.\quad{}
(1+2x^3+2x^{12}+ .\,. )+i(1+2x+2x^4+ .\,. )\\[8pt]
\quad=1+x\,.\,1+x^3\,.\,1+x^5\mathinner{.\,.\,.} \\[8pt]\quad{}1+i\,.\,1-x^3\,.\,1-x^6\,.\,1-x^9\mathinner{.\,.\,.}\\[8pt]
\qquad\\[8pt]\quad{}\times\\[8pt]\quad{}1+ix\,.\,1-ixx\,.\,\\[8pt]\quad{}1+ix^4\,.\,1-ix^5\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{40\baselineskip}
Also aus der Multiplikation von 47 und 48
\[
\begin{gathered}
51.\quad{}
(1-2x^3+2x^{12}-\mathinner{.\,.\,.})^2+(1-2x+2x^4-\mathinner{.\,.\,.})^2\\[8pt]
\quad=2(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^3)^2(1-x^6)^2(1+x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+xx\,.\,1+x^4\,.\,1+x^8\,.\,1+x^{10}\mathinner{.\,.\,.}\\[8pt]
\quad=2(1-x)^2(1-x^3)^2(1-x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^3)^2 1+x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times(1-x^6)^3(1-x^{12})^2\\[8pt]\quad{}\mathinner{.\,.\,.} 1+xx\,.\,1+x^4\,.\,1+x^6\,.\,1+x^8\mathinner{.\,.\,.}\\[8pt]
\quad=2\frac{[x]^2[x^6]^4}{[xx]^2[x^3]^2[x^{12}]^2}\,.\,\frac{[x^6]^3}{[x^{12}]}\,.\,\frac{[x^4]}{[xx]}
\\[8pt]\quad{}=\frac{2[x]^2[x^4][x^6]^7}{[x^2]^3[x^3]^2[x^{12}]^3}
\end{gathered}
\]

\Needspace{27\baselineskip}
und aus der Multiplikation von 49 und 50
\[
\begin{gathered}
52.\quad{}
(1+2x^3+2x^{12}+ .\,. )^2+(1+2x+2x^4+\mathinner{.\,.\,.})^2\\[8pt]
\quad=2(1+x)^2(1+x^3)^2(1+x^5)^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1-x^3)^2(1-x^6)^2(1-x^9)^2\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+xx\,.\,1+x^4\,.\,1+x^8\,.\,1+x^{10}\mathinner{.\,.\,.}\\[8pt]
\quad=2\frac{[xx]^4}{[x]^2[x^4]^2}[x^3]^2\frac{[x^4][x^6]}{[xx][x^{12}]}
\\[8pt]\quad{}=\frac{2[xx]^3[x^3]^2[x^6]}{[x]^2[x^4][x^{12}]}
\end{gathered}
\]

\Needspace{30\baselineskip}
und der Quotient
\[
\begin{gathered}
53.\quad{}
\frac{(1-2x^3+2x^{12}- .\,. )^2+(1-2x+2x^4- .\,. )^2}
{(1+2x^3+2x^{12}+ .\,. )^2+(1+2x+2x^4+ .\,. )^2}\\[8pt]
\quad=\Bigl(\frac{1-x}{1+x}\Bigr)^2\Bigl(\frac{1-x^3}{1+x^3}\Bigr)^2\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^2\mathinner{.\,.\,.}
\\[8pt]\quad{}\Bigl(\frac{1+x^3}{1-x^3}\Bigr)^2\Bigl(\frac{1+x^9}{1-x^9}\Bigr)^2\mathinner{.\,.\,.}\\[8pt]
\quad=\Bigl(\frac{1-x}{1+x}\Bigr)^2\Bigl(\frac{1-x^5}{1+x^5}\Bigr)^2\Bigl(\frac{1-x^7}{1+x^7}\Bigr)^2\mathinner{.\,.\,.}
\\[8pt]\quad{}=\frac{[x]^4[x^4]^2[x^6]^6}{[x^2]^6[x^3]^4[x^{12}]^2}
\end{gathered}
\]
\SourceLeaf{463}

\Needspace{20\baselineskip}
und das Produkt
\[
\begin{gathered}
54.\quad{}
\{(1-2x^3+ .\,. )^2+(1-2x+ .\,. )^2\}\\[8pt]\quad{}\ \{(1+2x^3+ .\,. )^2-(1+2x+ .\,. )^2\}\\[8pt]
\quad=4\frac{[x^6]^8}{[x^{12}]^4}=4(1-2x^6+2x^{24}- .\,. )^2
\end{gathered}
\]

\Needspace{26\baselineskip}
Aus Formel 23 folgt
\[
\begin{gathered}55.\quad{}
x+x^9+x^{25}+ .\,. \\[8pt]\quad{}=x\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}(1-x^{16}-x^{32}+x^{80}+x^{112}- .\,. )\end{gathered}
\]
\[
\frac32\ \text{Exponent}=\square-1
\]

\Needspace{20\baselineskip}
Aus Formel 26 folgt
\[
\begin{gathered}56.\quad{}
x^3+x^{27}+x^{75}+ .\,. \\[8pt]\quad{}=x\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}(x^2-x^{10}-x^{42}+x^{66}+x^{130}- .\,. )\end{gathered}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}\text{oder}\quad x^{\frac13}\,.\,1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}\\[8pt]\quad{}=A,\quad x^2=t^3\quad\text{gesetzt}\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}55.\quad{}
x+x^9+x^{25}+ .\,. \\[8pt]\quad{}=A(t-t^{25}-t^{49}+t^{121}+t^{169}-\mathinner{.\,.\,.})\end{gathered}
\]

\Needspace{12\baselineskip}
\[
\begin{gathered}56.\quad{}
x^3+x^{27}+x^{75}+ .\,. \\[8pt]\quad{}=A(t^4-t^{16}-t^{64}+t^{100}+t^{196}-\mathinner{.\,.\,.})\end{gathered}
\]

\Needspace{20\baselineskip}
Nun folgt aus der Zerlegung in Faktoren in 24 sehr leicht, wenn man \(x\) durch \(it\)
und \(y\) durch \(i\) ersetzt
\[
\begin{gathered}
it-it^4+it^{16}-it^{25}-it^{49}+ .\,.\\[8pt]
\quad=it\,.\,1-t^3\,.\,1+t^{15}\,.\,1+t^{21}\,.\,1-t^{33}\mathinner{.\,.\,.}\\[8pt]\quad{}1+t^{18}\,.\,1-t^{36}\,.\,1+t^{54}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{23\baselineskip}
Also aus 55---56
\[
\begin{gathered}
57.\quad{}
(x+x^9+x^{25}+ .\,. )-(x^3+x^{27}+x^{75}+ .\,. )\\[8pt]
\quad=x\,.\,1-xx\,.\,1+x^{10}\,.\,1+x^{14}\,.\,1-x^{22}\,.\,1-x^{26}\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+x^{12}\,.\,1-x^{24}\,.\,1+x^{36}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{23\baselineskip}
Und so sehr leicht
\[
\begin{gathered}
58.\quad{}
(x+x^9+x^{25}+ .\,. )+(x^3+x^{27}+x^{75}+ .\,. )\\[8pt]
\quad=x\,.\,1+xx\,.\,1-x^{10}\,.\,1-x^{14}\,.\,1+x^{22}\,.\,1+x^{26}\mathinner{.\,.\,.}\\[8pt]
\qquad\times1+x^{12}\,.\,1-x^{24}\,.\,1+x^{36}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\,.\,1+x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}

\Needspace{23\baselineskip}
Also durch Multiplikation
\SourceLeaf{464}

\[
\begin{gathered}
59.\quad{}
(x+x^9+x^{25}+ .\,. )^2-(x^3+x^{27}+x^{75}+ .\,. )^2\\[8pt]
\quad=xx\,.\,1-x^4\,.\,1-x^{20}\,.\,1-x^{28}\,.\,1-x^{44}\,.\,1-x^{52}\mathinner{.\,.\,.}\\[8pt]
\qquad\times(1+x^{12})^2(1-x^{24})^2(1+x^{36})^2\mathinner{.\,.\,.}\\[8pt]\quad{}(1+x^8)^2(1+x^{16})^2\mathinner{.\,.\,.}\\[8pt]
\quad=xx\frac{[x^4][x^{16}]^2[x^{24}]^7}{[x^8]^3[x^{12}]^3[x^{48}]^2}
\end{gathered}
\]

\Needspace{17\baselineskip}
Ebenso folgt aus der Zerlegung in Faktoren in 24, wenn man \(x\) durch \(t\) und
\(y\) durch \(-i\) ersetzt
\[
\begin{gathered}t+it^4-it^{16}-t^{25}-t^{49}\mathinner{.\,.\,.}\\[8pt]\quad{}=t\,.\,1+it^3\,.\,1-it^{15}\,.\,1+it^{21}\,.\,1-it^{33}\mathinner{.\,.\,.}[t^{18}]\end{gathered}
\]

\Needspace{19\baselineskip}
also
\[
\begin{gathered}
60.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})+i(x^3+x^{27}+x^{75}+\mathinner{.\,.})\\[8pt]
=x\,.\,1+ixx\,.\,1-ix^{10}\,.\,1+ix^{14}\,.\,1-ix^{22}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\mathinner{.\,.\,.}\\[8pt]\quad{}1-x^{12}\,.\,1-x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{19\baselineskip}
und ebenso
\[
\begin{gathered}
61.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})-i(x^3+x^{27}+x^{75}+\mathinner{.\,.})\\[8pt]
=x\,.\,1-ixx\,.\,1+ix^{10}\,.\,1-ix^{14}\,.\,1+ix^{22}\mathinner{.\,.\,.}\\[8pt]\quad{}1+x^8\,.\,1+x^{16}\mathinner{.\,.\,.}\\[8pt]\quad{}1-x^{12}\,.\,1-x^{24}\mathinner{.\,.\,.}
\end{gathered}
\]

\Needspace{21\baselineskip}
Also durch Multiplikation
\[
\begin{gathered}
62.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})^2+(x^3+x^{27}+ .\,. )^2\\[8pt]
\quad=xx\frac{[x^8]^2}{[x^4][x^{16}]}\,.\,\frac{[x^{12}][x^{48}]}{[x^{24}]^2}\,.\,\frac{[x^{16}]^2}{[x^8]^2}\,.\,[x^{12}]^2
\\[8pt]\quad{}=xx\frac{[x^{12}]^3[x^{16}][x^{48}]}{[x^4][x^{24}]^2}
\end{gathered}
\]

\Needspace{14\baselineskip}
Also das Produkt von 59 und 62
\[
\begin{gathered}63.\quad{}
(x+x^9+x^{25}+\mathinner{.\,.})^4-(x^3+x^{27}+x^{75}+\mathinner{.\,.})^4
\\[8pt]\quad{}=x^4\frac{[x^{16}]^3[x^{24}]^5}{[x^8]^3[x^{48}]}\end{gathered}
\]

\Needspace{27\baselineskip}
Aus der Multiplikation von 62 und 44 folgt
\[
\begin{gathered}
64.\quad{}
\{(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+ .\,. )^2+(x^{\frac32}+x^{\frac{27}2}+ .\,. )^2\}\\[8pt]
\quad\times\{(1+2x^2+2x^8+ .\,. )^2-(1+2x^6+2x^{24}+ .\,. )^2\}\\[8pt]
\quad=4xx\frac{[x^4]^3[x^{12}][x^{24}]^2}{[x^2][x^6][x^8]^2}\,.\,x\frac{[x^6]^3[x^8][x^{24}]}{[x^2][x^{12}]^2}
\\[8pt]\quad{}=4x^3\frac{[x^4]^3[x^6]^2[x^{24}]^3}{[x^2]^2[x^{12}][x^8]}
\end{gathered}
\]

\Needspace{31\baselineskip}
Durch Multiplikation von 59 und 44

\SourceLeaf{465}

\[
\begin{gathered}
65.\quad{}
\{(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+\mathinner{.\,.})^2
 -(x^{\frac32}+x^{\frac{27}2}+\mathinner{.\,.})^2\}\\[8pt]
\quad\times\{(1+2x^2+2x^8+\mathinner{.\,.})^2
 -(1+2x^6+2x^{24}+\mathinner{.\,.})^2\}\\[8pt]
\qquad=4x^3\frac{[xx][x^8]^2[x^{12}]^7}{[x^4]^3[x^6]^3[x^{24}]^2}
 \cdot\frac{[x^4]^3[x^{12}][x^{24}]^2}{[x^2][x^6][x^8]^2}\\[8pt]
\qquad=4x^3\frac{[x^{12}]^8}{[x^6]^4}
 \\[8pt]\quad{}=4(x^{\frac32}+x^{\frac{27}2}+x^{\frac{75}2}+\mathinner{.\,.})^4
\end{gathered}
\]

\Needspace{15\baselineskip}
Man hat ferner
\[
\begin{gathered}66.\quad{}
[x]=\frac{a^{\frac1{12}}b^{\frac13}(aa-bb)^{\frac1{24}}}
 {2^{\frac13}x^{\frac1{24}}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac ah=\frac{[x^2]^{10}}{[x]^4[x^4]^4}\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}67.\quad{}
[xx]=\frac{a^{\frac16}b^{\frac16}(aa-bb)^{\frac1{12}}}
 {2^{\frac23}x^{\frac1{12}}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac bh=\frac{[x]^4}{[xx]^2}\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}68.\quad{}
[x^4]=\frac{a^{\frac1{12}}b^{\frac1{12}}(aa-bb)^{\frac16}}
 {2^{\frac43}x^{\frac16}\mathord{\surd}h}
\\[8pt]\quad{}\qquad
\frac{aa-bb}{hh}=16x\frac{[x^4]^8}{[xx]^4}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}

\Needspace{27\baselineskip}
\textit{Für die Fünfteilung}\quad
$\left\{\begin{array}{cc}a&b\\A&B\end{array}\right\}$
\[
\begin{gathered}
\Bigl(\frac{a-A}{5A-a}\Bigr)^4=\frac{AA-BB}{aa-bb}\cdot\frac{BB}{bb}\\[8pt]
\Bigl(\frac{B-b}{5B-b}\Bigr)^4=\frac{AA-BB}{aa-bb}\cdot\frac{AA}{aa}\\[8pt]
\frac{a-A}{B-b}=\frac{5B-b}{5A-a}=\mathord{{}^{4}\!\surd}{\frac{aB}{bA}}
\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}
(a-A)(5A-a)^5=256Aabb(aa-bb)\\[8pt]
(B-b)(5B-b)^5=256Baab(aa-bb)
\end{gathered}
\]

\Needspace{14\baselineskip}
\[
\begin{gathered}
(a-A)^5(5A-a)=256AaBB(AA-BB)\\[8pt]
(B-b)^5(5B-b)=256AAbB(AA-BB)
\end{gathered}
\]

\Needspace{24\baselineskip}
\[
\begin{gathered}
a-A=\frac{4x[xx]^2[x^5][x^{20}]}{[x][x^4]}
 \\[8pt]\quad{}=2^{\frac43}\frac{a^{\frac16}A^{\frac16}B^{\frac5{12}}(AA-BB)^{\frac5{24}}}
 {b^{\frac1{12}}(aa-bb)^{\frac1{24}}}\\[1ex]
5A-a=4\frac{[x][x^4][x^{10}]^2}{[x^5][x^{20}]}
 \\[8pt]\quad{}=2^{\frac43}\frac{a^{\frac16}A^{\frac16}b^{\frac5{12}}(aa-bb)^{\frac5{24}}}
 {B^{\frac1{12}}(AA-BB)^{\frac1{24}}}
\end{gathered}
\]

\SourceLeaf{466}

\Needspace{27\baselineskip}
Zur Theorie der Fünfteilung gehören folgende Sätze. Wir bezeichnen
$1+xy\,.\,1+x^3y\,.\,1+x^5y\mathinner{.\,.\,.}1+\frac xy\,.\,1+\frac{x^3}y\,.\,1+\frac{x^5}y\mathinner{.\,.\,.}$
durch $(x,y)$, so ist
\[
\begin{gathered}
[69]\quad{}
(x,\alpha y).(x,\tfrac ya)
\\[8pt]\quad{}=P\{1+xx(yy+\tfrac1{yy})+x^8(y^4+\tfrac1{y^4})+\mathinner{.\,.}\}\\[8pt]
\quad+Q\{y+\tfrac1y+x^4(y^3+\tfrac1{y^3})+x^{12}(y^5+\tfrac1{y^5})+\mathinner{.\,.}\}
\end{gathered}
\]
wobei $P$, $Q$ von $y$ unabhängig sind.

\Needspace{13\baselineskip}
Also
\[
\begin{gathered}(x,\alpha i)(x,\tfrac ai)=(xx,\alpha\alpha)
 \\[8pt]\quad{}=P(1-2xx+2x^8-\mathinner{.\,.})=\frac{[xx]^2}{[x^4]}P\end{gathered}
\]
\Needspace{9\baselineskip}
oder
\[
P=(xx,\alpha\alpha)\frac{[x^4]}{[xx]^2}
\]

\Needspace{20\baselineskip}
Ferner für $y=-\alpha x$
\[
\begin{gathered}
(x,-\alpha\alpha x).(x,-x)=0\\[8pt]
=P(1+\tfrac1{aa}+\alpha\alpha x^4+\tfrac{x^4}{a^4}+\mathinner{.\,.})
 \\[8pt]\quad{}-Q(\alpha x+\tfrac1{ax}+\tfrac x{a^3}+\alpha^3x^7+\tfrac{x^7}{a^5}+\mathinner{.\,.\,.})
\end{gathered}
\]
\Needspace{16\baselineskip}
d.\ h.
\[
\begin{gathered}
P\{\alpha+\tfrac1a+x^4(\alpha^3+\tfrac1{a^3})+x^{12}(\alpha^5+\tfrac1{a^5})+\mathinner{.\,.}\}\\[8pt]
\quad=\frac Qx\{1+xx(\alpha\alpha+\tfrac1{aa})+x^8(\alpha^4+\tfrac1{a^4})+\mathinner{.\,.}\}
\end{gathered}
\]
\Needspace{10\baselineskip}
Nun ist
\[
P=\frac1{[xx]^2}\{1+xx(\alpha\alpha+\tfrac1{aa})+\mathinner{.\,.}\}
\]
\Needspace{10\baselineskip}
Also
\[
Q=\frac x{[xx]}\{(\alpha+\tfrac1a)+x^4(\alpha^3+\tfrac1{a^3})+\mathinner{.\,.\,.}\}
\]

\Needspace{30\baselineskip}
und unser Satz
\[
\begin{gathered}
70.\quad{}
(x,\alpha y).(x,\tfrac ya)\\[8pt]
=\frac1{[xx]^2}\left\{\begin{gathered}
\phantom{{}+x}\{1+xx(\alpha\alpha+\tfrac1{aa})+x^8(\alpha^4+\tfrac1{a^4})+\mathinner{.\,.}\}\\[8pt]
\quad\times\{1+xx(yy+\tfrac1{yy})+x^8(y^4+\tfrac1{y^4})+\mathinner{.\,.}\}\\[1ex]
+x\{\alpha+\tfrac1a+x^4(\alpha^3+\tfrac1{a^3})+x^{12}(\alpha^5+\tfrac1{a^5})+\mathinner{.\,.}\}\\[8pt]
\quad\times\{y+\tfrac1y+x^4(y^3+\tfrac1{y^3})+x^{12}(y^5+\tfrac1{y^5})+\mathinner{.\,.}\}
\end{gathered}\right\}
\end{gathered}
\]

\SourceLeaf{467}

\Needspace{18\baselineskip}
oder
\[
\begin{gathered}(x,\alpha y).(x,\tfrac ya)
 =\frac{[x^4]^2}{[xx]^2}\{(xx,\alpha\alpha).(xx,yy)
 \\[8pt]\quad{}+x\alpha y(xx,\alpha\alpha xx).(xx,xxyy)\}\end{gathered}
\]

\Needspace{19\baselineskip}
(Man kann auch leicht die Reihe, mit der $P$ multipliziert ist, $=0$ machen,
durch $y=ix$)
\[
71.\quad{}
(x,y)+(x,\tfrac xy)\mathord{{}^{4}\!\surd}{\frac x{yy}}
 =(x^{\frac14},y^{\frac12})\frac{[x^{\frac12}]}{[xx]}
\]

\Needspace{15\baselineskip}
\[
\begin{gathered}(x,\alpha x)=\frac1a(x,\tfrac xa),
\\[8pt]\quad{}\qquad
(x,\alpha xx)=\frac1{ax}(x,\alpha)\end{gathered}
\]

\Needspace{18\baselineskip}
Den Satz 70 kann man auch so formulieren
\[
\begin{gathered}72.\quad{}
(x,\alpha).(x,\beta)=\frac{[x^4]^2}{[xx]^2}
 \{(xx,\alpha\beta).(xx,\tfrac a\beta)
 \\[8pt]\quad{}+x\alpha(xx,\alpha\beta xx).(xx,\tfrac{axx}\beta)\}\end{gathered}
\]

\Needspace{18\baselineskip}
Hieraus folgt
\[
\begin{gathered}(x,\tfrac xa).(x,\tfrac x\beta)=\frac{[x^4]^2}{[xx]^2}
 \{(xx,\tfrac{xx}{a\beta}).(xx,\tfrac a\beta)
 \\[8pt]\quad{}+\alpha(xx,\alpha\beta).(xx,\tfrac{axx}\beta)\}\end{gathered}
\]

\Needspace{19\baselineskip}
hieraus ferner
\[
\begin{gathered}73.\quad{}
(x,\alpha).(x,\beta)+(x,\tfrac xa).(x,\tfrac x\beta)\mathord{\surd}{\frac x{a\beta}}
 \\[8pt]\quad{}=\frac{[x]^2}{[xx]^2}.(x^{\frac12},\mathord{\surd}{\alpha\beta}).(x^{\frac12},\mathord{\surd}{\tfrac\beta a})\end{gathered}
\]
\Needspace{25\baselineskip}
Nun ist
\[
\begin{gathered}
\frac{1+2x+2x^4+\mathinner{.\,.\,.}}{1+2x^5+2x^{20}+\mathinner{.\,.\,.}}
\\[8pt]\quad{}=\frac{(ix^{\frac52},ix^{\frac32}).(ix^{\frac52},-ix^{\frac12})}
 {(ix^{\frac52},-ix^{\frac32}).(ix^{\frac52},ix^{\frac12})}\\[1ex]
\\[8pt]\quad{}=\frac{(-x^5,xx)(-x^5,-x)+x(-x^5,-x^3)(-x^5,x^4)}
 {(-x^5,xx)(-x^5,-x)-x(-x^5,-x^3)(-x^5,x^4)}
\end{gathered}
\]

\Needspace{28\baselineskip}
Daraus folgt der erste zu beweisende Satz von selbst. Ebenso ist
\[
\begin{gathered}
\frac{1+2x+2x^4+\mathinner{.\,.\,.}}{1+2x^5+2x^{20}+\mathinner{.\,.\,.}}\\[8pt]
\quad=\dfrac{\begin{gathered}1-\varepsilon x\,.\,1-\varepsilon\varepsilon x\,.\,1-\varepsilon^3x\,.\,1-\varepsilon^4x\,.\,\\[6pt]1+\varepsilon xx\,.\,1+\varepsilon\varepsilon xx\,.\,1+\varepsilon^3xx\,.\,1+\varepsilon^4xx\mathinner{.\,.\,.}\end{gathered}}
 {\begin{gathered}1+\varepsilon x\,.\,1+\varepsilon\varepsilon x\,.\,1+\varepsilon^3x\,.\,1+\varepsilon^4x\,.\,\\[6pt]1-\varepsilon xx\,.\,1-\varepsilon\varepsilon xx\,.\,1-\varepsilon^3xx\,.\,1-\varepsilon^4xx\mathinner{.\,.\,.}\end{gathered}}\\[1ex]
\quad=\frac{1-\varepsilon^4\,.\,1-\varepsilon^3}{1+\varepsilon^4\,.\,1+\varepsilon}
 \cdot\frac{(ix^{\frac12},i\varepsilon x^{\frac12}).(ix^{\frac12},i\varepsilon\varepsilon x^{\frac12})}
 {(ix^{\frac12},-i\varepsilon x^{\frac12}).(ix^{\frac12},i\varepsilon\varepsilon x^{\frac12})}\\[1ex]
\quad=\frac{\varepsilon\varepsilon-\varepsilon^3\,.\,\varepsilon-\varepsilon^4}
 {\varepsilon\varepsilon+\varepsilon^3\,.\,\varepsilon+\varepsilon^4}
 \cdot\frac{(-x,-\varepsilon^3x).(-x,\varepsilon)-\varepsilon x(-x,\varepsilon^3xx)(-x,-\varepsilon x)}
 {(-x,-\varepsilon^3x).(-x,\varepsilon)+\varepsilon x(-x,\varepsilon^3xx)(-x,-\varepsilon x)}\\[1ex]
\quad=\frac{-\varepsilon+\varepsilon\varepsilon+\varepsilon^3-\varepsilon^4}
 {+\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4}
 \cdot\frac{(x,\varepsilon^3x).(x,-\varepsilon)+\varepsilon^3(x,-\varepsilon^3)(x,\varepsilon x)}
 {(x,\varepsilon^3x).(x,-\varepsilon)-\varepsilon^3(x,-\varepsilon^3)(x,\varepsilon x)}
\end{gathered}
\]
Daraus folgt der zweite zu beweisende Satz von selbst.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. III.}
\SourceLeaf{468}

\Needspace{21\baselineskip}
\[
\begin{gathered}
(x,x)=2(1+xx)^2(1+x^4)^2\mathinner{.\,.\,.}
       =2\frac{[x^4]^2}{[xx]^2}\\[8pt]
(x,1)=(1+x)^2\ (1+x^3)^2\mathinner{.\,.\,.}
       =\frac{[xx]^4}{[x]^2[x^4]^2}
\end{gathered}
\]

\Needspace{14\baselineskip}
Man hat also
\[
\begin{gathered}(x,\alpha)^2=\frac{[x^4]^2}{[xx]^2}
\Bigl\{(xx,\alpha\alpha)\frac{[x^4]^4}{[xx]^2[x^8]^2}
\\[8pt]\quad{}+2x\alpha(xx,\alpha\alpha xx)\frac{[x^8]^2}{[x^4]^2}\Bigr\}\end{gathered}
\]

\Needspace{24\baselineskip}
Durch die Entwicklung von $(x,y)^3$ erhält man
\[
\begin{gathered}P\Bigl\{1+x^3\Bigl(y^3+\frac{1}{y^3}\Bigr)+.\,.\Bigr\}
\\[8pt]\quad{}+Q\Bigl\{x^{\frac13}\Bigl(y+\frac1y\Bigr)
\\[8pt]\quad{}+x^{\frac43}\Bigl(yy+\frac1{yy}\Bigr)
+x^{\frac{16}3}\Bigl(y^4+\frac1{y^4}\Bigr)+.\,.\Bigr\}\end{gathered}
\]

\Needspace{16\baselineskip}
also für $y=-\varepsilon x$
\[
\begin{gathered}(1-\varepsilon\varepsilon)^3\frac{[x^6]^3}{[x^2]^3}
\\[8pt]\quad{}=Qx^{-\frac23}\{\varepsilon-\varepsilon\varepsilon
-(\varepsilon-\varepsilon\varepsilon)xx-\mathinner{.\,.\,.}\}\end{gathered}
\]
\Needspace{15\baselineskip}
oder
\[
\begin{gathered}3x^{\frac23}.\frac{[x^6]^3}{[x^2]^3}
\\[8pt]\quad{}=Q(1-xx-x^4+x^{10}+x^{14}-\mathinner{.\,.\,.})=[xx]Q\end{gathered}
\]
\Needspace{10\baselineskip}
also
\[
Q=3x^{\frac23}.\frac{[x^6]^3}{[xx]^4}
\]

\Needspace{25\baselineskip}
Durch Entwicklung von $(x,y).(x,-y)^2$ erhält man
\[
\begin{gathered}P^{\prime}\Bigl\{1+x^3\Bigl(y^3+\frac1{y^3}\Bigr)+\mathinner{.\,.\,.}\Bigr\}
\\[8pt]\quad{}+Q^{\prime}\Bigl\{x^{\frac13}\Bigl(y+\frac1y\Bigr)
+x^{\frac43}\Bigl(yy+\frac1{yy}\Bigr)+.\,.\Bigr\}\end{gathered}
\]

\Needspace{19\baselineskip}
\[
\begin{gathered}(1-\varepsilon\varepsilon)(1+\varepsilon\varepsilon)^2
\frac{[x^6][x^8][x^{12}]^3}{[xx][x^4]^3[x^{24}]}
\\[8pt]\quad{}=Q^{\prime}x^{-\frac23}(\varepsilon-\varepsilon\varepsilon)[xx]\end{gathered}
\]
\[
Q^{\prime}=-x^{\frac23}.\frac{[x^6][x^8][x^{12}]^3}{[xx]^2[x^4]^3[x^{24}]}
\]

\Needspace{36\baselineskip}
Man folgert hieraus leicht, dass man setzen darf
\[
T(x,y)^3+U(x,y)(x,-y)^2=(x^3,y^3)
\]
so dass $T$ und $U$ Funktionen von $x$ sind. Um sie zu bestimmen, setzen wir

\SourceLeaf{469}

\[
\begin{gathered}1)\qquad y=x\qquad\text{so wird}\qquad
T(x,x)^3=(x^3,x^3)\\[8pt]\quad{}\quad\text{oder}\quad
T=\tfrac14\frac{[x^{12}]^2[xx]^6}{[x^6]^2[x^4]^6}\end{gathered}
\]

\Needspace{11\baselineskip}
\[
2)\qquad y=-\varepsilon x\quad\text{so wird}\quad
T(x,-\varepsilon x)^2=U(x,+\varepsilon x)^2
\]
\Needspace{13\baselineskip}
oder
\[
T\frac{(1-\varepsilon\varepsilon)^2[x^6]^2}{[xx]^2}
=\frac{[x^{12}]^2[xx]^2}{[x^6]^2[x^4]^2}U(1+\varepsilon\varepsilon)^2
\]
\Needspace{9\baselineskip}
oder
\[
T=-\tfrac13 U\frac{[xx]^4[x^{12}]^2}{[x^6]^4[x^4]^2}
\]
\Needspace{9\baselineskip}
oder
\[
U=-\tfrac34\frac{[x^6]^2[xx]^2}{[x^4]^4}
\]

\Needspace{17\baselineskip}
folglich
\[
\begin{gathered}\frac{T\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^3
+U\dfrac{(x,-y)}{(x,y)}}
{T+U\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^2}
=\frac{(x^3,-y^3)}{(x^3,y^3)}\end{gathered}
\]
\Needspace{23\baselineskip}
also
\[
\begin{gathered}\frac{\dfrac{[xx]^4}{[x^4]^2}
\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^3
-3\dfrac{[x^6]^4}{[x^{12}]^2}\dfrac{(x,-y)}{(x,y)}}
{\dfrac{[xx]^4}{[x^4]^2}
-3\dfrac{[x^6]^4}{[x^{12}]^2}
\Bigl[\dfrac{(x,-y)}{(x,y)}\Bigr]^2}
=\frac{(x^3,-y^3)}{(x^3,y^3)}\end{gathered}
\]
\begin{center}\rule{.23\textwidth}{.3pt}\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\selectlanguage{german}\fancyhead[L]{\small HUNDERT SÄTZE ÜBER DIE NEUEN TRANSZENDENTEN.}\pdfbookmark[0]{Hundert Sätze über die neuen Transzendenten IV}{de-transscendentes-iv}\hypertarget{de-transscendentes-iv}{}\zlabel{de-transscendentes-iv}\SourceLeaf{470}

\Needspace{30\baselineskip}
\begin{center}
[IV.]\par
\bigskip
\textbf{HUNDERT SÄTZE ÜBER DIE NEUEN TRANSZENDENTEN.}\par
\medskip
\rule{.09\textwidth}{.3pt}\par
\bigskip
\pdfbookmark[1]{Art. 1}{de-transscendentes-iv-art-1}1.
\end{center}

\Needspace{19\baselineskip}
Es sei
\[
\begin{gathered}
T={}1+\frac{a^n-1}{a-1}.t
+\frac{a^n-1.a^n-a}{a-1.aa-1}.tt
\\[8pt]\quad{}+\frac{a^n-1.a^n-a.a^n-aa}{a-1.aa-1.a^3-1}.t^3\\[8pt]
+\frac{a^n-1.a^n-a.a^n-aa.a^n-a^3}
{a-1.aa-1.a^3-1.a^4-1}.t^4+\text{u.\,s.\,w.}
\end{gathered}
\]
wobei wir $n,a,t$ völlig unbestimmt lassen. Wenn $n$ eine nichtnegative ganze
Zahl ist, bricht die Reihe offenbar ab und besteht aus $n+1$ Gliedern; auch sind
dann, wie wir in der Abhandlung \textit{Summatio quarundam serierum singularium} gezeigt haben, alle Koeffizienten ganzrationale Funktionen von $a$. Ist aber $n$ gebrochen oder negativ, so trifft beides nicht zu.

\Needspace{20\baselineskip}
Multipliziert man $T$ mit $1+a^n t$, so erhält man
\[
\begin{gathered}T.(1+a^n t)=1+\frac{a^{n+1}-1}{a-1}.t
+\frac{a^{n+1}-1.a^{n+1}-a}{a-1.aa-1}.tt
\\[8pt]\quad{}+\frac{a^{n+1}-1.a^{n+1}-a.a^{n+1}-aa}{a-1.aa-1.a^3-1}.t^3
+\text{etc.}\end{gathered}
\]

\Needspace{20\baselineskip}
Betrachtet man also in $T$ das Element $n$ als veränderlich und verwendet
das Funktionszeichen $\Theta$ so, dass
\[
T=\Theta n
\]
so wird man haben
\[
\Theta(n+1)=(1+a^n t)\Theta n
\]

\Needspace{26\baselineskip}
Hieraus folgt der 1.\ \textsc{Satz.}

\SourceLeaf{471}

\Needspace{24\baselineskip}
\begin{center}
\textit{Wenn $n$ eine positive ganze Zahl bedeutet, ist}
\end{center}
\[
\begin{gathered}
1+\frac{a^n-1}{a-1}\,t
 +\frac{a^n-1.a^n-a}{a-1.aa-1}\,tt
 \\[8pt]\quad{}+\frac{a^n-1.a^n-a.a^n-aa}{a-1.aa-1.a^3-1}\,t^3
 +\text{etc.}\ .\ .
\\[8pt]
\qquad=(1+t)(1+at)(1+aat)(1+a^3t)\mathinner{.\,.\,.}(1+a^{n-1}t)
\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small HUNDERT SÄTZE ÜBER DIE NEUEN TRANSZENDENTEN.}

\Needspace{23\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{de-transscendentes-iv-art-2}\centerline{2.}\nobreak\smallskip
Wenn wir $T$ in folgender Form schreiben
\[
\begin{gathered}
1+\frac{1-a^n}{1-a}\,t
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.att
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.
  \frac{1-a^{n-2}}{1-a^3}\,a^3t^3
\\[8pt]
\qquad\\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}.
  \frac{1-a^{n-2}}{1-a^3}.\frac{1-a^{n-3}}{1-a^4}.a^6.t^4
 +\text{etc.}
\end{gathered}
\]
worin die Exponenten von $a$ die Dreieckszahlen sein werden, so ist ersichtlich,
dass das letzte Glied sein wird
\[
a^{\frac12(nn-n)}t^n=y^n
\]

\Needspace{26\baselineskip}
wenn wir $a^{\frac12(n-1)}t=y$ setzen. Die ganze Reihe wird dann,
indem wir das letzte Glied mit dem ersten, das vorletzte mit dem zweiten
usw. zusammenfassen, für ein gerades $n$
\[
\begin{gathered}
(1+y^n)+\frac{1-a^n}{1-a}\,t(1+y^{n-2})
 \\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\,at(1+y^{n-4})+.\ .
\\[8pt]
\qquad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}..\frac{1-a^{\frac12n+3}}{1-a^{\frac12n-1}}
 a^{\frac12(\frac12n-1)(\frac12n-2)}t^{\frac12n-1}(1+yy)
\\[8pt]
\qquad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}..\frac{1-a^{\frac12n+1}}{1-a^{\frac12n}}
 a^{\frac12.\frac12n.\frac12n-1}t^{\frac12n}
\end{gathered}
\]

\Needspace{19\baselineskip}
wobei das mittlere Glied isoliert stehen bleibt. Bezeichnen wir es
mit $A$ und setzen $a=xx$, so wird die Reihe
\[
\begin{gathered}
A\bigl\{1+\frac{1-x^n}{1-x^{n+2}}\,x(y+y^{-1})
 \\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}\,x^4(yy+y^{-2})
\\[8pt]
+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.
 \frac{1-x^{n-4}}{1-x^{n+6}}\,x^9(y^3+y^{-3})+\mathinner{.\,.}\bigr\}
\end{gathered}
\]
usw.; diese Reihe besteht aus $\frac12(n+2)$ Gliedern und bricht dann ab.

\Needspace{12\baselineskip}
Unser Produkt $(1+t)(1+at)(1+aat)..(1+a^{n-1}t)$ hingegen geht über in

\SourceLeaf{472}

\[
(1+\frac{y}{x^{n-1}})(1+\frac{y}{x^{n-3}})(1+\frac{y}{x^{n-5}})\mathinner{.\,.\,.}(1+x^{n-1}y)
\]

\Needspace{14\baselineskip}
Das Produkt der ersten Hälfte der Faktoren
\[
\begin{gathered}=\frac{y^{\frac12n}}{x^{\frac14nn}}.(1+\frac{x^{n-1}}y)(1+\frac{x^{n-3}}y)\\[8pt]\quad{}(1+\frac{x^{n-5}}y)\mathinner{.\,.}(1+\frac{x^3}y)(1+\frac{2}{y}\end{gathered}
\]
wozu noch die übrigen hinzukommen
\[
(1+xy)(1+x^3y(1+x^5y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\]

\Needspace{18\baselineskip}
Da nun
\[
\begin{gathered}A=\frac{1-x^{n+2}}{1-xx}.\frac{1-x^{n+4}}{1-x^4}.\frac{1-x^{n+6}}{1-x^6}\mathinner{.\,.}\frac{1-x^{2n}}{1-x^n}\\[8pt]\quad{}.\frac{y^{\frac12n}}{x^{\frac14nn}}\end{gathered}
\]

\Needspace{32\baselineskip}
gilt, so geht der erste \textsc{Satz} in den folgenden \textsc{zweiten} über: \textit{für ein gerades $n$ gilt:}
\[
\begin{gathered}
1+\frac{1-x^n}{1-x^{n+2}}.x(y+\frac1y)
\\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.x^4(yy+\frac1{yy})\\[8pt]
\quad\\[8pt]\quad{}+\frac{1-x^n}{1-x^{n+2}}.\frac{1-x^{n-2}}{1-x^{n+4}}.\frac{1-x^{n-4}}{1-x^{n+6}}.x^9(y^3+y^{-3})+\text{etc.}\\[8pt]
=(1+xy)(1+x^3y(1+x^5y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\\[8pt]\quad{}(1+\frac xy)(1+\frac{x^3}y)(1+\frac{x^5}y)\mathinner{.\,.\,.}(1+\frac{x^{n-1}}y)\\[8pt]
\quad\times\frac{1-xx}{1-x^{n+2}}.\frac{1-x^4}{1-x^{n+4}}.\frac{1-x^6}{1-x^{n+6}}\mathinner{.\,.}\frac{1-x^n}{1-x^{2n}}
\end{gathered}
\]

\Needspace{29\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{de-transscendentes-iv-art-3}\centerline{3.}\nobreak\smallskip
Ist $n$ ungerade, so hat die Reihe folgende Form:
\[
\begin{gathered}
(1+y^n)+\frac{1-a^n}{1-a}t(1+y^{n-2})
\\[8pt]\quad{}+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}att(1+y^{n-4})+\mathinner{.\,.}\\[8pt]
\quad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\mathinner{.\,.}\frac{1-a^{\frac12(n+3)}}{1-a^{\frac12(n-3)}}\\[8pt]\quad{}a^{\frac18(n-3)(n-5)}t^{\frac12(n-3)}(1+y^3)\\[8pt]
\quad+\frac{1-a^n}{1-a}.\frac{1-a^{n-1}}{1-aa}\mathinner{.\,.}\frac{1-a^{\frac12(n+3)}}{1-a^{\frac12(n-1)}}\\[8pt]\quad{}a^{\frac12.\frac12(n-1)\frac12(n-3)}t^{\frac12(n-1)}(1+y)
\end{gathered}
\]

\Needspace{17\baselineskip}
Setzen wir wie zuvor $a=xx$ und das Glied, das hier das letzte ist, $=Bx^{\frac14}.(y^{\frac12}+y^{-\frac12})$, so wird die Reihe
\[
\begin{gathered}
=B\{x^{\frac14}(y^{\frac12}+y^{-\frac12})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]
+\frac{1-x^{n-1}}{1-x^{n+3}}.\frac{1-x^{n-3}}{1-x^{n+5}}x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\}
\end{gathered}
\]

\SourceLeaf{473}

\Needspace{14\baselineskip}
Diese Reihe besteht aus $\frac12(n+1)$ Gliedern und bricht dann ab. Von unserem Produkt stellen wir die ersten $\frac12(n-1)$ Faktoren folgendermaßen dar
\[
\begin{gathered}\frac{y^{\frac12(n-1)}}{x^{\frac14(nn-1)}}.(1+\frac{x^{n-1}}y)(1+\frac{x^{n-3}}y)\\[8pt]\quad{}(1+\frac{x^{n-5}}y)\mathinner{.\,.}(1+\frac{xx}y)\end{gathered}
\]
wozu noch hinzukommt
\[
(1+y)(1+xxy)(1+x^4y)\mathinner{.\,.\,.}(1+x^{n-1}y)
\]

\Needspace{23\baselineskip}
Da nun
\[
\begin{gathered}
B=\frac{1-x^{n+3}}{1-xx}.\frac{1-x^{n+5}}{1-x^4}.\frac{1-x^{n+7}}{1-x^6}\mathinner{.\,.}\frac{1-x^{2n}}{1-x^{n-1}}.
\\[8pt]\quad{}\frac{x^{\frac14nn-n+\frac34}.y^{\frac12(n-1)}y^{\frac12}}{x^{\frac12nn-n+\frac12}.x^{\frac14}}\\[8pt]
=\frac{1-x^{n+3}}{1-xx}\mathinner{.\,.\,.}\frac{1-x^{2n}}{1-x^{n-1}}.\frac{y^{\frac12n}}{x^{\frac14nn}}
\end{gathered}
\]

\Needspace{29\baselineskip}
ergibt der erste \textsc{Satz} den folgenden \textsc{dritten}: \textit{für ein ungerades $n$ gilt}
\[
\begin{gathered}
x^{\frac14}(y^{\frac12}+y^{-\frac12})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}.x^{\frac94}(y^{\frac32}+y^{-\frac32})
\\[8pt]\quad{}+\frac{1-x^{n-1}}{1-x^{n+3}}.x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\\[8pt]
=x^{\frac14}(y^{\frac12}+y^{-\frac12})(1+xxy)(1+x^4y)(1+x^6y)\mathinner{.\,.\,.}(1+x^{n-1}y)\\[8pt]
\quad\times(1+\frac{xx}y)\quad(1+\frac{x^4}y)\quad(1+\frac{x^6}y)\mathinner{.\,.\,.\,.}(1+\frac{x^{n-1}}y)\\[8pt]
\quad\times\frac{1-xx}{1-x^{n+3}}.\frac{1-x^4}{1-x^{n+5}}.\frac{1-x^6}{1-x^{n+7}}\mathinner{.\,.\,.\,.\,.}\frac{1-x^{n-1}}{1-x^{2n}}
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small HUNDERT SÄTZE ÜBER DIE NEUEN TRANSZENDENTEN.}

\Needspace{32\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{de-transscendentes-iv-art-4}\centerline{4.}\nobreak\smallskip
Lässt man $n$ ins Unendliche wachsen, so gehen die Reihen und Produkte des zweiten und dritten Satzes in unendliche Reihen und Produkte über. In dieser Form lautet der \textsc{vierte Satz}
\[
\begin{gathered}
1+x(y+\frac1y)+x^4(yy+\frac1{yy})+x^9(y^3+\frac1{y^3})+\text{etc. in inf.}\\[8pt]
=(1+xy)(1+\frac xy)(1+x^3y)(1+\frac{x^3}y)\\[8pt]\quad{}(1+x^5y)(1+\frac{x^5}y)\mathinner{.\,.\,.}\\[8pt]
\quad\times(1-xx)(1-x^4)(1-x^6)(1-x^8)\mathinner{.\,.}
\end{gathered}
\]

\Needspace{19\baselineskip}
und \textsc{der fünfte}
\[
\begin{gathered}
x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]\quad{}+x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc. in inf.}\\[8pt]
=x^{\frac14}(y^{\frac12}+y^{-\frac12}).(1+xxy)(1+x^4y)(1+x^6y)\mathinner{.\,.}\\[8pt]
\quad\times(1+\frac{xx}y)\quad(1+\frac{x^4}y)\quad(1+\frac{x^6}y)\mathinner{.\,.}\\[8pt]
\quad\times(1-xx)\quad(1-x^4)\quad(1-x^6)\mathinner{.\,.}
\end{gathered}
\]

\SourceLeaf{474}

\Needspace{28\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{de-transscendentes-iv-art-5}\centerline{5.}\nobreak\smallskip
Die Funktionen, die durch den vierten und fünften Satz in unendliche Produkte entwickelt werden, sind von großer Wichtigkeit, und es wird gut sein, sie hier durch besondere Funktionszeichen zu bezeichnen. Wir schreiben daher
\[
P(x,y)=1+x(y+y^{-1})+x^4(yy+y^{-2})+x^9(y^3+y^{-3})+\text{etc.}
\]
\[
\begin{gathered}R(x,y)=x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})\\[8pt]\quad{}+x^{\frac{25}4}(y^{\frac52}+y^{-\frac52})+\text{etc.}\end{gathered}
\]
zugleich auch
\[
Q(x,y)=1-x(y+y^{-1})+x^4(yy+y^{-2})-x^9(y^3+y^{-3})+\text{etc.}
\]

\Needspace{25\baselineskip}
wobei also $Q(x,y)=P(-x,y)=P(x,-y)$ gilt. Der einfachste Wert, den man $y$ geben kann, ist $1$. Da die entsprechenden Werte unserer Funktion von besonders großer Wichtigkeit sind und häufig vorkommen werden, schreiben wir der Kürze wegen anstelle von $P(x,1),Q(x,1),R(x,1)$ einfach $Px,Qx,Rx$. Wir bemerken noch, dass ein Exponent, der sich nur auf das Argument einer Funktion bezieht, durch Klammern gekennzeichnet wird, wie bei $P(x^3)$. Ohne Klammern ist stets anzunehmen, dass er sich auf die Funktion bezieht, sodass $Px^3$ dasselbe bedeutet wie $(Px)^3$. Also
\[
\begin{gathered}
Px=1+2x+2x^4+\mathord{.}\\[8pt]
Qx=1-2x+2x^4-\mathord{.}\\[8pt]
Rx=2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\mathord{.}
\end{gathered}
\]

\Needspace{12\baselineskip}
Schließlich wollen wir in dieser Abhandlung mit dem Funktionszeichen $F$ das unendliche Produkt ausdrücken
\[
Fx=(1-x)(1-xx)(1-x^3)(1-x^4)\mathinner{.\,.\,.}
\]

\Needspace{22\baselineskip}
In diesen Zeichen lauten die beiden letzten Sätze
\[
\begin{gathered}\text{4.}\qquad P(x,y)=(1+xy)(1+\frac xy)(1+x^3y)(1+\frac{x^3}y)\\[8pt]\quad{}(1+x^5y)(1+\frac{x^5}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]
\[
\begin{gathered}\text{5.}\qquad R(x,y)=x^{\frac14}(y^{\frac12}+y^{-\frac12})(1+xxy)(1+\frac{xx}y)\\[8pt]\quad{}(1+x^4y)(1+\frac{x^4}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]
Und so ist offenbar
\[
\begin{gathered}\text{6.}\qquad Q(x,y)=(1-xy)(1-\frac xy)(1-x^3y)(1-\frac{x^3}y)\\[8pt]\quad{}(1-x^5y)(1-\frac{x^5}y)\mathinner{.\,.\,.} Fxx\end{gathered}
\]

\SourceLeaf{475}

\Needspace{22\baselineskip}
ferner, indem man $y=1$ setzt
\[
\begin{gathered}
7.\quad Px=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)\\[8pt]\quad{}(1+x^5)^2(1-x^6)\mathinner{.\,.\,.}\\[8pt]
8.\quad Qx=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)\\[8pt]\quad{}(1-x^5)^2(1-x^6)\mathinner{.\,.\,.}\\[8pt]
9.\quad Rx=2x^{\frac14}(1+xx)^2(1-xx)\\[8pt]\quad{}(1+x^4)^2(1-x^4)(1+x^6)^2(1-x^6)\mathinner{.\,.}
\end{gathered}
\]

\Needspace{18\baselineskip}
Setzt man hier $1+x=\dfrac{1-xx}{1-x}$, $1+x^3=\dfrac{1-x^6}{1-x^3}$ usw. ein, so gehen diese Ausdrücke in die folgenden über
\[
\begin{gathered}
10.\quad Px=\frac{(Fxx)^5}{(Fx)^2(Fx^4)^2}\\[8pt]
11.\quad Qx=\frac{(Fx)^2}{Fxx}\\[8pt]
12.\quad Rx=2x^{\frac14}\frac{(Fx^4)^2}{Fxx}
\end{gathered}
\]

\Needspace{29\baselineskip}
hieraus ergibt sich ferner
\[
\begin{gathered}
13.\quad Px.Qx=(Qxx)^2\\[8pt]
14.\quad Px.Rx=\tfrac12(R\mathord{\surd}{x})^2\qquad\text{oder was dasselbe ist}
\end{gathered}
\]
\[
Pxx.Rxx=\tfrac12(Rx)^2,\qquad Rxx=\frac{(Rx)^2}{2Pxx}
\]
\[
Qxx(Rx)^2=4x^{\frac12}.(Fx^4)^3\qquad\text{also}
\]
\[
\begin{gathered}15.\quad Fx\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{Q(x^{\frac12})(Rx^{\frac14})^2}{4x^{\frac18}}}
\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{P(x^{\frac12})Q(x^{\frac12})R(x^{\frac12})}{2x^{\frac18}}}
\\[8pt]\quad{}=\mathord{{}^{3}\!\surd}{\frac{(Qx)^2R(x^{\frac12})}{2x^{\frac18}}}\end{gathered}
\]

\Needspace{16\baselineskip}
ferner
\[
\begin{gathered}
16.\quad Px+Qx=2P(x^4)\\[8pt]
17.\quad Px-Qx=2R(x^4)
\end{gathered}
\]
Also durch Multiplikation nach 14
\[
18.\quad (Px)^2-(Qx)^2=2(Rxx)^2
\]

\Needspace{14\baselineskip}
Bezeichnet ferner $i$ die imaginäre Größe $\mathord{\surd}{-1}$, so gilt
\[
\begin{gathered}
19.\quad Px+iQx=(1+i)Q(ix)\\[8pt]
20.\quad Px-iQx=(1-i)P(ix)
\end{gathered}
\]

\Needspace{12\baselineskip}
Also durch Multiplikation

\SourceLeaf{476}

\[
21.\quad (Px)^2+(Qx)^2=2(Pxx)^2
\]
und aus der Multiplikation von 18 und 21 unter Heranziehung von 14
\[
22.\quad (Px)^4-(Qx)^4=(Rx)^4
\]

\Needspace{29\baselineskip}
Man sieht also, dass $(Pxx)^2$ das arithmetische Mittel zwischen $(Px)^2$ und $(Qx)^2$ ist. Da nach 13. die Größe $(Qxx)^2$ das geometrische Mittel zwischen denselben Größen darstellt und da (\textit{Theor. attract. el. p.}) bei zwei Größenreihen
\[
\begin{array}{llll}
m,&m^{\prime},&m^{\prime\prime},&m^{\prime\prime\prime}\mathinner{.\,.\,.}\\[8pt]
n,&n^{\prime},&n^{\prime\prime},&n^{\prime\prime\prime}\mathinner{.\,.\,.}
\end{array}
\]
die so verbunden sind, dass $m^{(\lambda)}$ stets das arithmetische und $n^{(\lambda)}$ das geometrische Mittel zwischen $m^{(\lambda-1)}$ und $n^{(\lambda-1)}$ ist, die gemeinsame Grenze das arithmetisch-geometrische Mittel von $m$, $n$ oder von irgendeinem Paar zusammengehöriger Größen der beiden Reihen genannt wird, ergibt sich der höchst wichtige \textsc{Satz} (23):

\textit{Das arithmetisch-geometrische Mittel zwischen $(Px)^2$ und $(Qx)^2$ ist stets $=1$.}

\Needspace{17\baselineskip}
Nach dem, was wir an der angegebenen Stelle bewiesen haben, ist also auch
\[
24.\quad\text{\textit{das Integral}}\qquad
\int\frac{\mathrm{d}\varphi}{\mathord{\surd}{((Px)^4\cos\varphi^2+(Qx)^4\sin\varphi^2)}}
\]
\textit{von $\varphi=0$ bis $\varphi=2\pi$ erstreckt $=2\pi$ oder auch von $\varphi=0$ bis $\varphi=\tfrac12k\pi$, wenn $k$ irgendeine ganze Zahl bedeutet, $=\tfrac12k\pi$.}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small HUNDERT SÄTZE ÜBER DIE NEUEN TRANSZENDENTEN.}

\Needspace{34\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{de-transscendentes-iv-art-6}\centerline{6.}\nobreak\smallskip
Um den Zusammenhang des Algorithmus des arithmetisch-geometrischen Mittels mit unseren Funktionen weiter zu entwickeln, bemerken wir zunächst, dass man, wenn
\[
\begin{gathered}\frac{n}{m}=\frac{(Qx)^2}{(Px)^2}\ \text{und}\ m=\mu Px^2,\\[8pt]\quad{}\qquad n=\mu Qx^2,\\[8pt]\quad{}\qquad mm-nn=\mu\mu(R)^4\end{gathered}
\]
gesetzt wird, hat

\SourceLeaf{477}

\[
\begin{gathered}
m^{\prime}=\mu(Pxx)^2, n^{\prime}=\mu(Qxx)^2,\\[6pt]m^{\prime}m^{\prime}-n^{\prime}n^{\prime}=\mu\mu(Rxx)^4\\[8pt]
m^{\prime\prime}=\mu(Px^4)^2,n^{\prime\prime}=\mu(Qx^4)^2,\\[6pt]m^{\prime\prime}m^{\prime\prime}-n^{\prime\prime}n^{\prime\prime}=\mu\mu(Rx^4)^4\\[8pt]
m^{\prime\prime\prime}=\mu(Px^8)^2,n^{\prime\prime\prime}=\mu(Qx^8)^2,\\[6pt]m^{\prime\prime\prime}m^{\prime\prime\prime}-n^{\prime\prime\prime}n^{\prime\prime\prime}=\mu\mu(Rx^8)^4\\[8pt]
m^{\prime\prime\prime\prime}=\mu(Px^{16})^2,n^{\prime\prime\prime\prime}=\mu(Qx^{16})^2,\\[6pt]m^{\prime\prime\prime\prime}m^{\prime\prime\prime\prime}-n^{\prime\prime\prime\prime}n^{\prime\prime\prime\prime}=\mu\mu(Rx^{16})^4
\end{gathered}
\]

\Needspace{18\baselineskip}
usw. oder allgemein
\[
\begin{gathered}m^{(\lambda)}=\mu(Px^{2^\lambda})^2,\\[8pt]\quad{}\qquad
n^{(\lambda)}=\mu(Qx^{2^\lambda})^2,\\[8pt]\quad{}\qquad
m^\lambda m^\lambda-n^\lambda n^\lambda=\mu\mu(Rx^{2^\lambda})^4\end{gathered}
\]

\Needspace{19\baselineskip}
und dass offenbar $\mu$ das arithmetisch-geometrische Mittel zwischen $m$ und $n$ selbst ist. Sobald wir also den Wert von $x$ bestimmen können, der vorgegebenen Werten von $m$ und $n$ entspricht, werden wir jedes Glied der Reihen
\[
\begin{array}{lll}
m,&m^{\prime},&m^{\prime\prime}\mathinner{.\,.}\\[8pt]
n,&n^{\prime},&n^{\prime\prime}\mathinner{.\,.}
\end{array}
\]
unmittelbar darstellen sowie die Reihen interpolieren und rückwärts fortsetzen können. Das nächstliegende Mittel zur Bestimmung von $x$ ist das folgende.

\Needspace{22\baselineskip}
Man sieht leicht, dass sich die Glieder der Reihe
\[
\begin{gathered}
h=\Bigl(\frac{Rx}{2}\Bigr)^4,\qquad
h^{\prime}=\Bigl(\frac{Rxx}{2}\Bigr)^2,\qquad
h^{\prime\prime}=\frac{Rx^4}{2},\qquad
\\[8pt]\quad{}h^{\prime\prime\prime}=\Bigl(\frac{Rx^8}{2}\Bigr)^{\frac12},\\[8pt]
h^{\prime\prime\prime\prime}=\Bigl(\frac{Rx^{16}}{2}\Bigr)^{\frac14},\qquad
h^{\mathrm{v}}=\Bigl(\frac{Rx^{32}}{2}\Bigr)^{\frac18}\mathinner{.\,.\,.}
\end{gathered}
\]
dem $x$ immer mehr nähern, sodass $x$ ihre Grenze ist. Man hat also
\[
x=h.\frac{h^{\prime}}{h}.\frac{h^{\prime\prime}}{h^{\prime}}.\frac{h^{\prime\prime\prime}}{h^{\prime\prime}}.\frac{h^{\prime\prime\prime\prime}}{h^{\prime\prime\prime}}\mathinner{.\,.\,.}
\]

\Needspace{22\baselineskip}
Nun gilt aber nach 14
\[
\begin{gathered}\frac{h}{h^{\prime}}=(Pxx)^2\ \text{und so}\ \frac{h^{\prime}}{h^{\prime\prime}}=Px^4,\\[8pt]\quad{}\qquad
\frac{h^{\prime\prime}}{h^{\prime\prime\prime}}=(Px^8)^{\frac12},\\[8pt]\quad{}\qquad
\frac{h^{\prime\prime\prime}}{h^{\prime\prime\prime\prime}}=(Px^{16})^{\frac14}\end{gathered}
\]

\Needspace{15\baselineskip}
Also
\[
\begin{gathered}
x=\frac{h}{(Pxx)^2.Px^4.(Px^2)^{\frac12}.(Px^{16})^{\frac14}\mathinner{.\,.}}\\[8pt]
=\frac{h}{\dfrac{m^{\prime}}{\mu}.\Bigl(\dfrac{m^{\prime\prime}}{\mu}\Bigr)^{\frac12}.\Bigl(\dfrac{m^{\prime\prime\prime}}{\mu}\Bigr)^{\frac14}.\Bigl(\dfrac{m^{\prime\prime\prime\prime}}{\mu}\Bigr)^{\frac18}\mathinner{.\,.\,.}}
\end{gathered}
\]

\SourceLeaf{478}

\Needspace{20\baselineskip}
wir haben folglich
\[
\begin{gathered}25.\quad x=\frac{mm-nn}{16m^{\prime}\mu\Bigl(\dfrac{m^{\prime\prime}}{\mu}\Bigr)^{\frac12}.\Bigl(\dfrac{m^{\prime\prime\prime}}{\mu}\Bigr)^{\frac14}.\Bigl(\dfrac{m^{\prime\prime\prime\prime}}{\mu}\Bigr)^{\frac18}\mathinner{.\,.}}\end{gathered}
\]
wofür man auch schreiben kann
\[
\begin{gathered}x=\frac{mm-nn}{16m^{\prime}m^{\prime\prime}}.\Bigl(\frac{m^{\prime\prime}}{m^{\prime\prime\prime}}\Bigr)^{\frac12}.\Bigl(\frac{m^{\prime\prime\prime}}{m^{\prime\prime\prime\prime}}\Bigr)^{\frac14}.\Bigl(\frac{m^{\prime\prime\prime\prime}}{m^{\mathrm{v}}}\Bigr)^{\frac18}\mathinner{.\,.\,.}\end{gathered}
\]
Da sich die Glieder $m^{\prime}$, $m^{\prime\prime}$, $m^{\prime\prime\prime}$ äußerst schnell der Gleichheit nähern, erhält man $x$ mit größter Bequemlichkeit.
\begin{center}\rule{0.25\textwidth}{0.3pt}\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. V.}\pdfbookmark[0]{Zur Theorie der neuen Transzendenten V}{de-transscendentes-v}\hypertarget{de-transscendentes-v}{}\zlabel{de-transscendentes-v}\SourceLeaf{479}

\begin{center}[V.]\par\rule{.10\linewidth}{.3pt}\end{center}

\Needspace{13\baselineskip}
\pdfbookmark[1]{Art. 1}{de-transscendentes-v-art-1}\begin{center}[1.]\par\emph{Allgemeiner Satz} (1827 Aug. 6)\end{center}
\[
\begin{gathered}P(x,ty).P\Bigl(x,\frac yt\Bigr)=P(xx,tt).P(xx,yy)\\[8pt]\quad{}+R(xx,tt).R(xx,yy)\end{gathered}
\]

\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{de-transscendentes-v-art-2}\centerline{[2.]}\nobreak\smallskip
Durch Zerlegung in Faktoren bestätigt sich leicht,
\[
(1+x)(1+x^3)(1+x^5)(1+x^7)\ .\ .\ .\ .=M
\]
gesetzt:
\[
\begin{gathered}
P(ix^{\frac32},\quad ix^{\frac12})=\frac{P(x,1)}{M}\\[8pt]
P(ix^{\frac32},-ix^{\frac12})=\frac{P(x^3,1)}{M}
\end{gathered}
\]

\Needspace{13\baselineskip}
also durch Addition
\[
\begin{gathered}
P(x,1)+P(x^3,1)=2M.P(x^6,-x)\\[8pt]
P(x,1)-P(x^3,1)=2Mx.P(x^6,-x^5)
\end{gathered}
\]

\Needspace{24\baselineskip}
also
\[
\begin{gathered}
P(x,1)^2-P(x^3,1)^2
\\[8pt]\quad{}=4MMx.F(x^{12}).(1-x)(1-x^5)\\[8pt]\quad{}(1-x^7)(1-x^{11})(1-x^{13})\ .\ .\ .\\[8pt]
\\[8pt]\quad{}=4MMx.\frac{Fx.F(x^6).F(x^{12})}{Fxx.F(x^3)}
\\[8pt]\quad{}=2\surd\frac{pP}{r}\ R^{\frac32}
\end{gathered}
\]

\Needspace{36\baselineskip}
\SourceLeaf{480}

\[
\begin{gathered}
P(x,xt)=\frac{1}{x^{\frac14}\surd t}R(x,t)\\[8pt]
R(x,xt)=\frac{1}{x^{\frac14}\surd t}P(x,t)
\end{gathered}
\]
\[
\begin{gathered}P(x,1)^2.P(x,y)^2=Q(x,1)^2.Q(x,y)^2\\[8pt]\quad{}+R(x,1)^2.R(x,y)^2\end{gathered}
\]
\[
\begin{gathered}
P(x,y).Q(x,y)=Q(xx,1).Q(xx,yy)\\[8pt]
P(x,y)^2+Q(x,y)^2=2P(xx,1).P(xx,yy)\\[8pt]
P(x,y)^2-Q(x,y)^2=2R(xx,1).R(xx,yy)
\end{gathered}
\]
\[
\begin{gathered}P(x,y).P(xx,yy)=P(x^6,1).P(x^3,y^3)
\\[8pt]\quad{}+\tfrac12\{P(x^{\frac23},1)-P(x^6,1)\}.
\{P(x^{\frac13},y)-P(x^3,y^3)\}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. V.}

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{de-transscendentes-v-art-3}\centerline{[3.]}\nobreak\smallskip
\[
\begin{gathered}
P(x^3,1)=P,\qquad Q(x^3,1)=Q,\qquad R(x^3,1)=R\\[8pt]
P(x,1)=p,\qquad Q(x,1)=q,\qquad R(x,1)=r
\end{gathered}
\]
\[
\begin{gathered}
pqr^3.P(x^3,y^3)=pqR.P(x,y)^3\\[8pt]\quad{}+3PQR.P(x,y).Q(x,y)^2\\[8pt]
pq^3r.P(x^3,y^3)=prQ.P(x,y)^3\\[8pt]\quad{}-3PQR.P(x,y).R(x,y)^2
\end{gathered}
\]
\[
\begin{gathered}
3pPQR=r^3Q-q^3R\\[8pt]
3qPQR=r^3P-p^3R\\[8pt]
3rPQR=p^3Q-q^3P
\end{gathered}
\]
\[
3PPQQ=PPqq+ppQQ+ppqq
\]
\[
\begin{gathered}
3pP=\frac{r^3}{R}-\frac{q^3}{Q}=\frac{3Q^3}{q}-\frac{3R^3}{r}\\[8pt]
3qQ=\frac{r^3}{R}-\frac{p^3}{P}=\frac{3P^3}{p}-\frac{3R^3}{r}\\[8pt]
3rR=\frac{p^3}{P}-\frac{q^3}{Q}=\frac{3Q^3}{q}-\frac{3P^3}{p}
\end{gathered}
\]

\Needspace{32\baselineskip}
\[
\begin{gathered}
\frac{r^4+3R^4}{rR}=\frac{q^4+3Q^4}{qQ}=\frac{p^4+3P^4}{pP}\\[8pt]
=4+24xx+24x^6+24x^8\\[8pt]\quad{}+48x^{14}+24x^{18}+24x^{24}+48x^{26}\\[8pt]
=8P(xx,1)P(x^6,1)-4Q(xx,1)Q(x^6,1)\\[8pt]\quad{}\ ?\quad\text{würde dann sein}\\[8pt]
=4\surd(pp+qq)(PP+QQ)-4\surd pqPQ\\[8pt]
=2\surd(pp+qq)(PP+QQ)+2\surd(pp-qq)(PP-QQ)
\end{gathered}
\]

\Needspace{13\baselineskip}
\SourceLeaf{481}

\[
\begin{gathered}
\frac{dp}{p}-\frac{dP}{P}=+\tfrac12qrQR.\frac{dx}{x}\\[8pt]
\frac{dq}{q}-\frac{dQ}{Q}=-\tfrac12prPR.\frac{dx}{x}\\[8pt]
\frac{dr}{r}-\frac{dR}{R}=+\tfrac12pqPQ.\frac{dx}{x}
\end{gathered}
\]

\Needspace{29\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{de-transscendentes-v-art-4}\centerline{[4.]}\nobreak\smallskip
Wie
\[
x^{\frac14}(y^{\frac12}+y^{-\frac12})+x^{\frac94}(y^{\frac32}+y^{-\frac32})+.\ +\ .\ .\ .
\]
durch $R(x,y)$ bezeichnet ist, so wollen wir noch
\[
x^{\frac14}(y^{\frac12}-y^{-\frac12})-x^{\frac94}(y^{\frac32}-y^{-\frac32})+.\ -\ .\ .\ .
\]
durch $S(x,y)$ bezeichnen. Dann gilt
\[
iS(x,y)=R(x,-y)
\]

\Needspace{19\baselineskip}
\[
\begin{gathered}
S(x,y)=\frac{\surd[Q(x,1)^2.P(x,y)^2-P(x,1)^2.Q(x,y)^2]}{R(x,1)}\\[8pt]
=\frac{\surd[P(x,1)^2.R(x,y)^2-R(x,1)^2.P(x,y)^2]}{Q(x,1)}
\end{gathered}
\]
\[
\begin{gathered}
R(x,y).S(x,y)=Q(xx,1).S(xx,yy)\\[8pt]
R(x,y)^2+S(x,y)^2=2P(xx,1).R(xx,yy)\\[8pt]
R(x,y)^2-S(x,y)^2=2R(xx,1).P(xx,yy)
\end{gathered}
\]

\Needspace{32\baselineskip}
\[
\begin{gathered}
R(x,y).R(x,z)+S(x,y).S(x,z)\\[8pt]\quad{}=2R(xx,yz).P\Bigl(xx,\frac yz\Bigr)\\[8pt]
R(x,y).R(x,z)-S(x,y).S(x,z)\\[8pt]\quad{}=2R\Bigl(xx,\frac yz\Bigr).P(xx,yz)\\[8pt]
R(x,y).S(x,z)+S(x,y).R(x,z)\\[8pt]\quad{}=2S(xx,yz).Q\Bigl(xx,\frac yz\Bigr)\\[8pt]
R(x,y).S(x,z)-S(x,y).R(x,z)\\[8pt]\quad{}=2S\Bigl(xx,\frac zy\Bigr).Q(xx,yz)
\end{gathered}
\]

\Needspace{22\baselineskip}
Setzt man
\[
\Sigma e^{-\theta(k+\alpha)^2}=(\theta,\alpha)
\]
wo $k$ alle ganzen Zahlen bedeutet, so sind die Sätze enthalten in
\[
\begin{gathered}(\theta,2\alpha).(\theta,2\beta)
\\[8pt]\quad{}=(2\theta,\alpha+\beta).(2\theta,\alpha-\beta)
\\[8pt]\quad{}+(2\theta,\alpha+\beta+\tfrac12).(2\theta,\alpha-\beta+\tfrac12)\end{gathered}
\]

\providecommand{\GaussCircleArrow}{\ensuremath{\mathord{\vcenter{\hbox{\setlength{\unitlength}{1pt}\begin{picture}(10,11)\linethickness{.55pt}\put(3.3,3.3){\circle{5.2}}\put(5.1,5.1){\line(1,1){3.2}}\put(5.6,8.3){\line(1,0){2.7}}\put(8.3,5.6){\line(0,1){2.7}}\end{picture}}}}}}

\Needspace{8\baselineskip}
\SourceLeaf{482}
auch ist
\[
(\theta,\alpha)=(\theta,-\alpha)
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. V.}

\Needspace{23\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{de-transscendentes-v-art-5}\centerline{[5.]}\nobreak\smallskip
Man setze
\[
\begin{gathered}
\cos\theta=\frac{R(x,y)}{P(x,y)}\,.\,\frac{p}{r},
\\[8pt]\quad{}\qquad i\sin\theta=\frac{S(x,y)}{P(x,y)}\,.\,\frac{q}{r}
\\[8pt]
\cos\tfrac12\theta=\frac{R(x^{\frac12},y^{\frac12})}{\surd 2rP(x,y)},
\\[8pt]\quad{}\qquad i\sin\tfrac12\theta=\frac{S(x^{\frac12},y^{\frac12})}{\surd 2rP(x,y)}
\\[8pt]
y=\cos u+i\sin u
\end{gathered}
\]

\Needspace{18\baselineskip}
dann gilt
\[
\begin{gathered}
P(x,y)\,\mathrm{d}\theta=pqQ(x,y)\,\mathrm{d}u
\\[8pt]
\mathrm{d}u=\frac{\mathrm{d}\theta}{\surd(p^4-r^4\cos\theta^2)}
=\frac{\mathrm{d}\theta}{\surd(p^4\sin\theta^2+q^4\cos\theta^2)}
\end{gathered}
\]
\[
\begin{gathered}R(x,y)=x^{\frac14}y^{\frac12}P(x,xy),
\\[8pt]\quad{}\qquad S(x,y)=x^{\frac14}y^{\frac12}Q(x,xy)\end{gathered}
\]

\Needspace{22\baselineskip}
Setzt man
\[
\sin\psi=\frac{rr}{pp}\cos\theta
\]
so gilt
\[
\begin{gathered}
\cos\psi=\frac{q}{p}\,.\,\frac{Q(x,y)}{P(x,y)},
\qquad \sin\psi=\frac{r}{p}\,.\,\frac{R(x,y)}{P(x,y)}
\\[8pt]
\mathrm{d}u=-\frac{\mathrm{d}\psi}{\surd(r^4-p^4\sin\psi^2)}
\end{gathered}
\]

\Needspace{40\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{de-transscendentes-v-art-6}\centerline{[6.]}\nobreak\smallskip
\[
\begin{gathered}
P(x,y)\,.\,P(x,z)=P(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}+R(xx,yz)\,.\,R(xx,\tfrac{y}{z})\\[8pt]
Q(x,y)\,.\,Q(x,z)=P(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}-R(xx,yz)\,.\,R(xx,\tfrac{y}{z})\\[8pt]
P(x,y)\,.\,Q(x,z)=Q(xx,yz)\,.\,Q(xx,\tfrac{y}{z})\\[8pt]\quad{}+S(xx,yz)\,.\,S(xx,\tfrac{y}{z})\\[8pt]
R(x,y)\,.\,R(x,z)=R(xx,yz)\,.\,P(xx,\tfrac{y}{z})\\[8pt]\quad{}+P(xx,yz)\,.\,R(xx,\tfrac{y}{z})
\end{gathered}
\]
\[
\begin{gathered}P(x,y)^2\,.\,P(x,z)^2+S(x,y)^2\,.\,S(x,z)^2
\\[8pt]\quad{}=Q(x,y)^2\,.\,Q(x,z)^2+R(x,y)^2\,.\,R(x,z)^2\end{gathered}
\]

\SourceLeaf{483}

\Needspace{42\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 7}{de-transscendentes-v-art-7}\centerline{[7.]}\nobreak\smallskip
\[
\begin{gathered}
R(x,1)^7\,.\,P(x^7,y^7)=\text{Produkt aus}\quad\frac{Fx^{14}}{(Fx^2)^7}\\[8pt]
\quad .\ R(x,1)\,.\,P(x,y)\\[8pt]
\quad .\ \{R(x,\varepsilon)\,.\,P(x,y)-S(x,\varepsilon)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon\varepsilon)\,.\,P(x,y)-S(x,\varepsilon\varepsilon)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^3)\,.\,P(x,y)-S(x,\varepsilon^3)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^4)\,.\,P(x,y)-S(x,\varepsilon^4)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^5)\,.\,P(x,y)-S(x,\varepsilon^5)\,.\,Q(x,y)\}\\[8pt]
\quad .\ \{R(x,\varepsilon^6)\,.\,P(x,y)-S(x,\varepsilon^6)\,.\,Q(x,y)\}\\[8pt]
=R(x^7,1)\,.\,P(x,y)^7-\ .\ .\ .\ .\ .\ .\ .\ .\ \\[8pt]\quad{}+7\frac{PQR}{pq}\,.\,P(x,y)\,.\,Q(x,y)^6
\end{gathered}
\]

\Needspace{27\baselineskip}
worin $\varepsilon^7=1$. Für den Beweis dient die folgende Gleichung, die sich leicht nachweisen lässt:
\[
\begin{gathered}
P(x,\varepsilon y)\,.\,P(x,\tfrac{y}{\varepsilon})
=P(xx,yy)\,.\,P(xx,\varepsilon\varepsilon)\\[8pt]\quad{}+R(xx,yy)\,.\,R(xx,\varepsilon\varepsilon)\\[8pt]
=\frac{P(x,y)^2+Q(x,y)^2}{2P(xx,1)}\,.\,P(xx,\varepsilon\varepsilon)
\\[8pt]\quad{}+\frac{P(x,y)^2-Q(x,y)^2}{2R(xx,1)}\,.\,R(xx,\varepsilon\varepsilon)\\[8pt]
=P(x,y)^2\,.\,\frac{R(x,\varepsilon)^2}{R(x,1)^2}
-Q(x,y)^2\,.\,\frac{S(x,\varepsilon)^2}{R(x,1)^2}
\end{gathered}
\]

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 8}{de-transscendentes-v-art-8}\centerline{[8.]}\nobreak\smallskip
\[
\begin{aligned}
P(x,1)&=p, & \frac{x\,\mathrm{d}p}{p\,\mathrm{d}x}&=p^{\prime}\\[8pt]
Q(x,1)&=q, & \frac{x\,\mathrm{d}q}{q\,\mathrm{d}x}&=q^{\prime}\\[8pt]
R(x,1)&=r, & \frac{x\,\mathrm{d}r}{r\,\mathrm{d}x}&=r^{\prime}
\end{aligned}
\]

\Needspace{29\baselineskip}
\[
\begin{gathered}
\tfrac12p^{\prime}=x-2xx+4x^3-4x^4+6x^5-8x^6\\[8pt]\quad{}+8x^7-8x^8+13x^9-12x^{10}\ .\ .\\[8pt]
\tfrac12q^{\prime}=-x-2xx-4x^3-4x^4-6x^5-8x^6\\[8pt]\quad{}-8x^7-8x^8-13x^9-12x^{10}\ .\ .\\[8pt]
4r^{\prime}=1+8xx-8x^4+32x^6-40x^8+48x^{10}\\[8pt]\quad{}-32x^{12}+64x^{14}-104x^{16}+104x^{18}\ .\ .
\end{gathered}
\]

\Needspace{22\baselineskip}
Der Koeffizient von $x^{2^\mu a^\alpha b^{\beta}c^\gamma\ .\ .}$, wenn $a,b,c\ .\ .$ Primzahlen sind, ist
\[
A\frac{a^{\alpha+1}-1}{a-1}\,.\,\frac{b^{\beta+1}-1}{b-1}\,.\,\frac{c^{\gamma+1}-1}{c-1}\ .\ .
\]
[wobei für jene drei Reihen der Reihe nach]
$A=2^\mu(-1)^{\mu+1},\ A=2^\mu,\ A=8(3-2^\mu)$

\Needspace{13\baselineskip}
\SourceLeaf{484}
\[
\begin{gathered}
4p^{\prime}-4q^{\prime}=r^4\\[8pt]
4r^{\prime}-4p^{\prime}=q^4\\[8pt]
4r^{\prime}-4q^{\prime}=p^4
\end{gathered}
\]

\Needspace{30\baselineskip}
\[
\begin{gathered}
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^2}{px^2}
=\frac{\mathrm{d}x}{x}\,.\,\tfrac12(qx)^2\,.\,(rx^2)^2\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^3}{px^3}
=\frac{\mathrm{d}x}{x}\,.\,\tfrac12(qx)\,.\,(rx)\,.\,(qx^3)\,.\,(rx^3)\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^4}{px^4}
=\frac{\mathrm{d}x}{x}\,.\,(qx)\,.\,(px^2)^2\,.\,(rx^4)\\[8pt]
\frac{\mathrm{d}px}{px}-\frac{\mathrm{d}px^5}{px^5}
=\frac{\mathrm{d}x}{4x}\,.\,
\frac{r^4qq(pp-3PP)+R^4QQ(25PP-15pp)}{ppqq-5PPQQ}
\end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. V.}
\providecommand{\GaussCircleArrow}{\ensuremath{\mathord{\vcenter{\hbox{\setlength{\unitlength}{1pt}\begin{picture}(10,11)\linethickness{.55pt}\put(3.3,3.3){\circle{5.2}}\put(5.1,5.1){\line(1,1){3.2}}\put(5.6,8.3){\line(1,0){2.7}}\put(8.3,5.6){\line(0,1){2.7}}\end{picture}}}}}}

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 9}{de-transscendentes-v-art-9}\centerline{[9.]}\nobreak\smallskip
Bei der $5^{\mathrm{plic.}}$ gilt (Aug. 29)
\[
\begin{aligned}
pp-PP&= A\,.\,\surd\frac{p}{P}, &5PP-pp&=B\surd\frac{P}{p}\\[8pt]
qq-QQ&=-A\,.\,\surd\frac{q}{Q}, &5QQ-qq&=B\surd\frac{Q}{q}\\[8pt]
\GaussCircleArrow\quad rr-RR&=A\,.\,\surd\frac{r}{R},
&5RR-rr&=-B\surd\frac{R}{r}
\end{aligned}
\]

\Needspace{25\baselineskip}
\[
\begin{gathered}AB=-2ppPP+2qqQQ+2rrRR=[16pqrPQR]^{\frac23},
\\[8pt]\quad{}\qquad\frac{A}{B}=\frac{PQR}{pqr}\end{gathered}
\]
\[
A=2^{\frac43}\,.\,\frac{(PQR)^{\frac56}}{(pqr)^{\frac16}},
\qquad B=2^{\frac43}\,.\,\frac{(pqr)^{\frac56}}{(PQR)^{\frac16}}
\]
also
\[
pp=(QR+qr)\,.\,\mathord{{}^{6}\!\surd}\frac{ppPP}{16qrQR}\quad\text{usw.}
\]
\[
5=-\frac{qr}{QR}+\frac{pr}{PR}+\frac{pq}{PQ}
\]
Siehe weiter unten [Art. 11.]

\Needspace{22\baselineskip}
Für die Ableitung dient u. a.
\[
\begin{gathered}
P(x^5,x^4)\,.\,P(x^5,-xx)
=P(x^{10},-xx)\,.\,P(x^{10},-x^6)\\[8pt]\quad{}+xP(x^{10},-x^4)\,.\,P(x^{10},-x^8)\\[8pt]
P(x^5,-x^4)\,.\,P(x^5,xx)
=P(x^{10},-xx)\,.\,P(x^{10},-x^6)\\[8pt]\quad{}-xP(x^{10},-x^4)\,.\,
P(x^{10},-x^8)
\end{gathered}
\]

\Needspace{24\baselineskip}
\SourceLeaf{485}
also durch Multiplikation
\[
\begin{gathered}
Q(x^{10},1)^2\, .\,P(x^{10},-x^8)\, .\,P(x^{10},-x^4)\\[8pt]
\quad=P(x^{10},-xx)^2\, .\,P(x^{10},-x^6)^2\\[8pt]\quad{}-xxP(x^{10},-x^4)^2\, .\,P(x^{10},-x^8)^2
\end{gathered}
\]
\[
\frac{(Fx^{10})^4}{(Fx^{20})^2}
=\frac{(Fx^4)^3(Fx^{10})^2}{Fx^2\, .\,Fx^{20}}
-xx\frac{Fx^2\, .\,(Fx^{20})^3}{Fx^4\, .\,Fx^{10}}
\]

\Needspace{13\baselineskip}
was mit \GaussCircleArrow{} identisch ist, nämlich
\[
p^{\frac16}q^{\frac16}(\tfrac12r)^{\frac23}
P^{\frac{1}{3}}
Q^{\frac{1}{3}}
(\tfrac12R)^{\frac23}=
\]

\Needspace{28\baselineskip}
Auch beweist man leicht
\[
\begin{gathered}
pp=PP+4\{x^{\frac15}+x^{\frac{16}5}+x^{\frac{36}5}+x^{\frac{81}5}+\, .\,.\}
\\[8pt]\quad{}\{x^{\frac45}+x^{\frac95}+x^{\frac{49}5}+x^{\frac{64}5}+\, .\,.\}\\[8pt]
=PP+4xP(x^5,x^4)\, .\,P(x^5,xx)\\[8pt]
=PP+4x\surd\{\tfrac pP\, .\,\tfrac{(Fx^{10})^5}{Fxx}\}\\[8pt]
=PP+4\surd\frac pP\, .\,\frac{\left(\frac{PQR}{2}\right)^{\frac56}}{\left(\frac{pqr}{2}\right)^{\frac16}}
\end{gathered}
\]

\Needspace{30\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 10}{de-transscendentes-v-art-10}\centerline{[10.]}\nobreak\smallskip
Bei der Dreiteilung gilt außerdem, wobei \(p,P\) usw.\ in ihrer bisherigen Bedeutung beibehalten
und \(P(x^{\frac13},1)=P^{0}\) gesetzt werden
\[
\begin{gathered}
\left(\frac{3PP-P^{0}P^{0}}{2}\right)^2=p^4-4\left(\frac{pqr}{2}\right)^{\frac43}\\[8pt]
\left(\frac{3QQ-Q^{0}Q^{0}}{2}\right)^2=q^4+4\left(\frac{pqr}{2}\right)^{\frac43}
\end{gathered}
\]
Wenn allgemein \(P(x,1),Q(x,1)\) gegeben sind und \(P(x^n,1),Q(x^n,1)\) gesucht werden,
wobei \(n\) ungerade ist, sind dem \(P(x^n,1)\) die Ausdrücke
\(\pm\surd\frac1n\, .\,P(x^{\frac1n},1)\)
oder \(\pm i\surd\frac1n\, .\,P(x^{\frac1n},1)\) zugeordnet, je nachdem \(n\) von der Form
\(4k+1\) oder \(4k-1\) ist.
Die Gleichung findet sich leicht aus Entwicklung der Summe der geraden Potenzen
der \(n+1\) Wurzeln.

\Needspace{34\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 11}{de-transscendentes-v-art-11}\centerline{[11.]}\nobreak\smallskip
Setzt man
\[
\begin{gathered}P(x^5,y^5)=\frac{R}{r^5}\, .\,P(x,y)^5
\\[8pt]\quad{}+A\, .\,P(x,y)^3Q(x,y)^2
+\frac{5PQR}{pqr^5}\, .\,P(x,y)Q(x,y)^4\end{gathered}
\]

\SourceLeaf{486}
so ist auch
\[
\begin{gathered}
Q(x^5,y^5)
=\frac{5PQR}{pqr^5}\, .\,P(x,y)^4\, .\,Q(x,y)\\[8pt]
\quad+A\, .\,P(x,y)^2\, .\,Q(x,y)^3
+\frac{R}{r^5}Q(x,y)^5
\end{gathered}
\]

\Needspace{25\baselineskip}
Setzt man hier \(y=1\), so erhält man
\[
\begin{gathered}
Ap^3q^3=Pq-\frac{R}{r^5}\, .\,p^5q
-\frac{5PQR}{r^5}\, .\,q^4\\[8pt]
=Qp-\frac{R}{r^5}\, .\,q^5p
-\frac{5PQR}{r^5}\, .\,p^4
\end{gathered}
\]
woraus die frühere Gleichung [Art.\ 9] folgt
\[
0=pQr-Pqr+pqR-5PQR
\]
daraus
\[
A=\frac{r(p^3P-q^3Q)-(p^4+q^4)R}{ppqqr^5}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. V.}

\Needspace{18\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 12}{de-transscendentes-v-art-12}\centerline{[12.]}\nobreak\smallskip
\textsc{Theorem.} Wenn der imaginäre Teil von \(t\) und \(\frac1t\) zwischen \(-i\) und
\(+i\) liegt, so ist der reelle Teil von
\[
\left(\frac{Qt}{Pt}\right)^2
\]
positiv.

\noindent\begin{minipage}{.45\linewidth}
Geometrisch zu beweisen
\end{minipage}\hfill
\resizebox{.47\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (770,270);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (85,73) -- (727,73);
\draw[line width=2.5bp] (86,221) -- (728,221);
\draw[line width=2.5bp] (92,81) -- (91,213);
\draw[line width=2bp] (101,85) .. controls (112,109) and (115,129.0) .. (100,141.0);
\draw[line width=2bp] (100,151.0) .. controls (115,168.0) and (112,187) .. (101,208);
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (72,52) {\scalebox{4}{\ensuremath{i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (247,38) {\scalebox{4}{\ensuremath{1+i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (62,140) {\scalebox{4}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (386,147) {\scalebox{3.65}{\textbf{Bereich für }$t$\textbf{ und }$\dfrac1t$}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}

\Needspace{20\baselineskip}
Unter dieser Bedingung ist also das arithmetisch-geometrische Mittel zwischen
\[
\mu P(\tfrac12t)^2\qquad\qquad\mu Q(\tfrac12t)^2
\]
indem man immer das geometrische Mittel zwischen \(m,n\) so nimmt, dass
\(\frac{\surd mn}{m}\) einen positiven reellen Teil hat,
\[
=\mu
\]
Ein solches Mittel nennen wir das einfachste Mittel.

\Needspace{26\baselineskip}
Ist das einfachste AG.\ Mittel zwischen \(m,n,=\mu\), das zwischen
\(m,\surd(mm-nn),=\frac\mu t\), so ist \(t\) der Kanon des Verhältnisses
\(\frac nm\), nämlich

\SourceLeaf{487}
\[
\frac mn=\left(\frac{Qt}{Pt}\right)^2
\]
dann ist das einfachste AG.\ Mittel zwischen \(m\) und \(-n\)
\[
=\frac\mu{1+2it}
\]
und der dazu gehörige Kanon
\[
=\frac t{1+2it}=\frac1{\frac1t+2i}
\]

\Needspace{19\baselineskip}
Die Gleichung
\[
\left(\frac{Qt}{Pt}\right)^2=A
\]
hat immer eine und nur eine Lösung in dem Bereich
\begin{center}
\resizebox{.48\linewidth}{!}{
\begin{tikzpicture}[x=1bp,y=-1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (800,250);
\begin{pgfinterruptboundingbox}
\draw[line width=2.5bp] (110,56) -- (757,56);
\draw[line width=2.5bp] (110,204) -- (755,205);
\draw[line width=2.5bp] (117,64) -- (116,196);
\draw[line width=2bp] (126,68) .. controls (137,92) and (140,112.0) .. (125,124.0);
\draw[line width=2bp] (125,134.0) .. controls (140,151.0) and (137,170) .. (126,191);
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (76,37) {\scalebox{3.9}{\ensuremath{\frac12 i}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (90,132) {\scalebox{4}{\ensuremath{0}}};
\node[inner sep=0pt,outer sep=0pt,rotate=0] at (415,132) {\scalebox{4}{\ensuremath{t}}};
\end{pgfinterruptboundingbox}
\end{tikzpicture}
}
\end{center}

\Needspace{17\baselineskip}
Es sei \(\alpha\delta-\beta\gamma=1,\)
\(\alpha\equiv\delta\equiv1\ (\mathrm{mod.}\,4),\)
\(\beta,\gamma\) gerade
\[
t^{\prime}=i\frac{\alpha t+\beta i}{\gamma t+\delta i}
\]
dann ist
\[
\left(\frac{Qt^{\prime}}{Pt^{\prime}}\right)^2=i^\gamma\left(\frac{Qt}{Pt}\right)^2
\]

\Needspace{28\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 13}{de-transscendentes-v-art-13}\centerline{[13.]}\nobreak\smallskip
Fünfteilung
\[
\begin{array}{ll}
a&A\\[8pt]
b&B\\[8pt]
c=\surd(aa-bb)&C=\surd(AA-BB)
\end{array}
\]
\[
2v=-aA+bB+cC
\]
\[
4v=aa-6aA+5AA=-(bb-6bB+5BB)=-(cc-6cC+5CC)
\]
\[
v=-A\surd(AA+v)+B\surd(BB-v)+C\surd(CC-v)
\]

\Needspace{18\baselineskip}
\SourceLeaf{488}

Wendet man die Elimination auf eine Gleichung
\[
\surd a+\surd b+\surd c+\surd d=0
\]
an, so ergibt sich
\[
0=\Sigma(a^4-4a^3b-2aabb+4aabc-24abcd)
\]

\Needspace{19\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 14}{de-transscendentes-v-art-14}\centerline{[14.]}\nobreak\smallskip
Die $7^{\mathrm{plication}}$ beruht auf
\[
\begin{gathered}
\relax[a\sin(\varphi+A)+b\sin(3\varphi+B)]^2\sin(\varphi+k)\\[8pt]
=\alpha\sin(\varphi+l)
 +\beta\sin(3\varphi+l)
 \\[8pt]\quad{}+\gamma\sin(5\varphi+l)+\delta\sin(7\varphi+l)
\end{gathered}
\]

\Needspace{28\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 15}{de-transscendentes-v-art-15}\centerline{[15.]}\nobreak\smallskip
Bei der Dreiteilung setzt man
\[
\surd\frac{q}{p}=n,\qquad \surd\frac{Q}{P}=N
\]
und erhält
\[
\frac{N^{4}
 -n^{4}}{1-nnNN}
 =2nN,\qquad
\frac{ppQQ-qqPP}{pP-qQ}=2\surd pPqQ
\]

proportional
\begingroup\small\setlength{\arraycolsep}{1.5pt}\[
\begin{array}{c|l||c|l||c|l}
p^4&3\cos\varphi\sin\varphi^3
&q^4&3\cos(60^{0}-\varphi)\sin(60^{0}-\varphi)^3
&r^4&3\cos(120^{0}-\varphi)\sin(120^{0}-\varphi)^3\\[8pt]
P^4&\cos\varphi^3\sin\varphi
&Q^4&\cos(60^{0}-\varphi)^3\sin(60^{0}-\varphi)
&R^4&\cos(120^{0}-\varphi)^3\sin(120^{0}-\varphi)
\end{array}
\]\endgroup

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{\small ZUR THEORIE DER NEUEN TRANSZENDENTEN. V.}

\Needspace{22\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 16}{de-transscendentes-v-art-16}\centerline{[16.]}\nobreak\smallskip
Wenn innerhalb einer begrenzten Figur überall
\[
\frac{\mathrm{dd}V}{\mathrm{d}x^2}
+\frac{\mathrm{dd}V}{\mathrm{d}y^2}=0
\]
an der Grenze hingegen $V$ konstant $=A$ ist, so ist notwendig auch im ganzen Raum $V=A$

\Needspace{20\baselineskip}
Beweis. Es sei $\mathrm{d}M$ ein Element der Fläche und
\[
\begin{gathered}\int\Bigl\{
\Bigl(\frac{\mathrm{d}V}{\mathrm{d}x}\Bigr)^2
+\Bigl(\frac{\mathrm{d}V}{\mathrm{d}y}\Bigr)^2
\\[8pt]\quad{}+\Bigl(\frac{\mathrm{dd}V}{\mathrm{d}x^2}
+\frac{\mathrm{dd}V}{\mathrm{d}y^2}\Bigr)(V-A)
\Bigr\}\mathrm{d}M=\Omega\end{gathered}
\]

\Needspace{25\baselineskip}
\SourceLeaf{489}

Wäre $V$ nicht konstant, so wäre offenbar das Integral \emph{positiv}. Allein das Integral ist auch
\[
\int(V-A)\left(\frac{\mathrm{d}V}{\mathrm{d}x}\mathrm{d}y
-\frac{\mathrm{d}V}{\mathrm{d}y}\mathrm{d}x\right)
\]
durch den Umfang der Figur ausgedehnt, also $=0$. Da dies mit dem Vorigen
im Widerspruch steht, so ist die Voraussetzung unzulässig.

Ähnliches findet mit drei Unbestimmten statt.

Es lassen sich hieraus manche schöne Folgerungen ziehen.

Ein Punkt kann innerhalb eines hohlen Raumes nicht im stabilen Gleichgewicht sein, wenn nicht innerhalb des ganzen Raums gar keine Wirkung statt
findet, weder im Fall der Abstoßung, noch der Anziehung.

\Needspace{20\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 17}{de-transscendentes-v-art-17}\centerline{[17.]}\nobreak\smallskip
Dass in der Peripherie einer Gleichgewichtsfigur keine \emph{negativen} Teile sein
können, beweist sich so. Gesetzt $AB$ wäre negativ, so wäre $V-A$ ($A$ Wert
von $V$ in der Peripherie) außen neben $AB$ positiv, neben den anderen Teilen negativ. Es wird daher einen endlichen Raum geben, wo dieses Positive gilt;
er sei innerhalb $ABCDE$; dann wäre er aber, da er an der Grenze $0$ ist, in
diesem Raum konstant, was ein Widerspruch ist.

Dieselbe Schlussart lässt sich auf drei Dimensionen anwenden.

\Needspace{18\baselineskip}
Bei drei Dimensionen findet, für die Fläche $s$, wo $V=\mathrm{Const.}$, noch das
schöne Theorem statt, dass $\int\frac{\mathrm{d}V}{\mathrm{d}\rho}\mathrm{d}s$,
wenn $\rho$ normal gegen $s$, $=4\pi M$, wo $M$
ganze Masse (vermutlich allemal die in einer solchen Fläche eingeschlossene
Masse, also ungerechnet die draußen liegende).

Vermutlich ist der Satz für \emph{jede} einhüllende Fläche gültig, ohne dass $V$
konstant zu sein braucht.

\Needspace{20\baselineskip}
Es seien zwei einander einschließende Flächen, in denen $V$ konstant ist,
nämlich jeweils $V=A$, $V=B$, $\mathrm{d}W$ ein Element des Raumes zwischen beiden,
$p$ die Anziehungskraft in jedem Punkt, dann ist
\[
\int pp\,\mathrm{d}W=(B-A)\, .\,4\pi M
\]
wenn $M$ die Masse im inneren Raum ist, wobei angenommen ist, dass im Raum
$W$ keine anziehende Masse ist.

\par\nopagebreak\begin{center}\rule{93.96bp}{0.35pt}\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\clearpage\fancyhead[L]{\small DAS WUNDERBARE PENTAGRAMM.}\pdfbookmark[0]{Das wunderbare Pentagramm}{de-pentagramma}\hypertarget{de-pentagramma}{}\zlabel{de-pentagramma}\SourceLeaf{490}

\begin{center}
\textbf{DAS WUNDERBARE PENTAGRAMM.}

\rule{39.96bp}{0.35pt}
\end{center}

\begin{center}
\resizebox{.94\linewidth}{!}{

}
\end{center}

\Needspace{38\baselineskip}
\SourceLeaf{491}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 1}{de-pentagramma-art-1}\centerline{[1.]}\nobreak\smallskip
\[
\begin{gathered}
\cos 1=\sin 2\, .\,\sin 5\\[8pt]
\cos 2=\sin 3\, .\,\sin 1\\[8pt]
\cos 3=\sin 4\, .\,\sin 2\\[8pt]
\cos 4=\sin 5\, .\,\sin 3\\[8pt]
\cos 5=\sin 1\, .\,\sin 4
\end{gathered}
\]
\[
\begin{gathered}
1=\cos 1\, .\,\operatorname{tang}3\, .\,\operatorname{tang}4\\[8pt]
 =\cos 2\, .\,\operatorname{tang}4\, .\,\operatorname{tang}5\\[8pt]
 =\cos 3\, .\,\operatorname{tang}5\, .\,\operatorname{tang}1\\[8pt]
 =\cos 4\, .\,\operatorname{tang}1\, .\,\operatorname{tang}2\\[8pt]
 =\cos 5\, .\,\operatorname{tang}2\, .\,\operatorname{tang}3
\end{gathered}
\]

\Needspace{23\baselineskip}
\[
\begin{array}{r@{\qquad}rcl}
8.&-\mathrm{d}1&=&\mathrm{d}2\, .\,\cos 4+\mathrm{d}5\, .\,\cos 3\\[8pt]
9.&-\mathrm{d}2&=&\mathrm{d}3\, .\,\cos 5+\mathrm{d}1\, .\,\cos 4\\[8pt]
10.&-\mathrm{d}3&=&\mathrm{d}4\, .\,\cos 1+\mathrm{d}2\, .\,\cos 5\\[8pt]
11.&-\mathrm{d}4&=&\mathrm{d}5\, .\,\cos 2+\mathrm{d}3\, .\,\cos 1\\[8pt]
12.&-\mathrm{d}5&=&\mathrm{d}1\, .\,\cos 3+\mathrm{d}4\, .\,\cos 2
\end{array}
\]
Die Elimination von $\mathrm{d}5$ aus $8$ und $12$ gibt
\[
\mathrm{d}1\, .\,\sin 3^2=-\mathrm{d}2\, .\,\cos 4+\mathrm{d}4\, .\,\cos 2\, .\,\cos 3
\]
Die Elimination von $\mathrm{d}3$ aus $9$ und $10$ hingegen
\[
\mathrm{d}2\, .\,\sin 5^2=-\mathrm{d}1\, .\,\cos 4+\mathrm{d}4\, .\,\cos 1\, .\,\cos 5
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small Das wunderbare Pentagramm}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 2}{de-pentagramma-art-2}\centerline{[2.]}\nobreak\smallskip
Das ebene Fünfeck, das durch die Zentralprojektion jenes sphärischen Fünfecks auf eine beliebige Ebene entsteht, hat die Eigenschaft, dass sich die von den einzelnen Eckpunkten zur gegenüberliegenden Seite gezogenen Normalen in einem Punkt schneiden (im Augenpunkt). Zugleich sind die Produkte der beiden Stücke, in die dieser gemeinsame Schnittpunkt jede Normale teilt, für alle gleich.

\providecommand{\EqOverGt}{\mathrel{\substack{=\\>}}}

\Needspace{30\baselineskip}
\SourceLeaf{492}

\begin{center}
\resizebox{.60\linewidth}{!}{

}
\end{center}
\[
\begin{gathered}\cos A=\alpha,\quad \cos B=\varbeta,\quad \cos C=\gamma,\\[9pt]\quad{}\quad \cos D=\delta,\quad \cos E=\varepsilon\end{gathered}
\]

Um die Eckpunkte in ganzen komplexen Zahlen ausgedrückt zu erhalten,
seien $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime},p^{\prime\prime\prime\prime}$ fünf komplexe ganze Zahlen, und zwar
\[
p=a+bi,\quad p^{\prime}=a^{\prime}+b^{\prime}i,\quad\text{usw.}
\]
Man setze
\[
a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime}=(1,3),\quad a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime}=(2,4)\quad\text{usw.}
\]

\Needspace{10\baselineskip}
und nehme für die Eckpunkte
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\resizebox{.98\linewidth}{!}{$\displaystyle \begin{array}{rccccc} & (1,3)(2,4)p, & (2,4)(3,0)p^{\prime}, & (3,0)(4,1)p^{\prime\prime}, & (4,1)(0,2)p^{\prime\prime\prime}, & (0,2)(1,3)p^{\prime\prime\prime\prime}\\[9pt] = & q, & q^{\prime}, & q^{\prime\prime}, & q^{\prime\prime\prime}, & q^{\prime\prime\prime\prime} \end{array}$}
\]\endgroup\par

\Needspace{14\baselineskip}
also
\[
\begin{gathered} q=(a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime})(a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime})a \\[9pt]\quad{}+(a^{\prime}a^{\prime\prime\prime}+b^{\prime}b^{\prime\prime\prime})(a^{\prime\prime}a^{\prime\prime\prime\prime}+b^{\prime\prime}b^{\prime\prime\prime\prime})bi\\[9pt] \qquad\text{usf.} \end{gathered}
\]
Dann gilt
\[
\begin{gathered} q^{\prime}-q=(ba^{\prime}-ab^{\prime})(2,4)(b^{\prime\prime\prime}-a^{\prime\prime\prime}i)\\[9pt]\quad{}=-(ba^{\prime}-ab^{\prime})(2,4)p^{\prime\prime\prime}i\\[9pt] \qquad\text{usf.} \end{gathered}
\]

\Needspace{24\baselineskip}
\SourceLeaf{493}

Der Schnitt von $qq^{\prime}$ mit $oq^{\prime\prime\prime}$ hat die komplexe Zahl $=$
\[
Q^{\prime\prime\prime}=\frac{(1,3)(2,4)(3,0)}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}}p^{\prime\prime\prime} \quad\text{usw.}
\]
Das oben erwähnte Produkt wird
\[
\begin{gathered}  =-(0,2)(1,3)(2,4)(3,0)(4,1)\\[9pt] Q^{\prime\prime\prime}-q=\frac{(1,3)(2,4)(ba^{\prime\prime\prime}-ab^{\prime\prime\prime})}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}} (b^{\prime\prime\prime}-a^{\prime\prime\prime}i)\\[9pt] q^{\prime}-Q^{\prime\prime\prime}=\frac{(2,4)(3,0)(a^{\prime}b^{\prime\prime\prime}-b^{\prime}a^{\prime\prime\prime})}{a^{\prime\prime\prime}a^{\prime\prime\prime}+b^{\prime\prime\prime}b^{\prime\prime\prime}} (b^{\prime\prime\prime}-a^{\prime\prime\prime}i) \end{gathered}
\]
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small Das wunderbare Pentagramm}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 3}{de-pentagramma-art-3}\centerline{[3.]}\nobreak\smallskip
Die Beziehungen zwischen den Seiten des sphärischen Fünfecks sind wie folgt
\begingroup\small\setlength{\arraycolsep}{3pt}\[
\begin{array}{cccc} \multicolumn{3}{c}{\text{Quadrate der}}&\text{Gleichungen}\\[9pt] \text{Tangenten}&\text{Sekanten}&\text{Kosekanten}&\\[9pt] \alpha&\gamma\delta&\frac{\gamma\delta}{\alpha}&1+\alpha=\gamma\delta\\[9pt] \beta&\delta\varepsilon&\frac{\delta\varepsilon}{\beta}&1+\beta=\delta\varepsilon\\[9pt] \gamma&\varepsilon\alpha&\frac{\varepsilon\alpha}{\gamma}&1+\gamma=\varepsilon\alpha\\[9pt] \delta&\alpha\beta&\frac{\alpha\beta}{\delta}&1+\delta=\alpha\beta\\[9pt] \varepsilon&\beta\gamma&\frac{\beta\gamma}{\varepsilon}&1+\varepsilon=\beta\gamma \end{array}
\]\endgroup
Diese Gleichungen sind nicht unabhängig; es gilt nämlich identisch:
\[
\begin{gathered} (1+\gamma)(1+\beta-\delta\varepsilon) -(1+\beta)(1+\gamma-\varepsilon\alpha) \\[9pt]\quad{}=\varepsilon\{(1+\beta)\alpha-(1+\gamma)\delta\}\\[9pt] \\[9pt]\quad{}=\varepsilon\{(\alpha\beta-\delta-1)-(\gamma\delta-\alpha-1)\} \end{gathered}
\]
und auf ähnliche Weise wird die fünfte aus dreien der übrigen abgeleitet.

\Needspace{16\baselineskip}
Aus zweien der Größen $\alpha,\beta,\gamma,\delta,\varepsilon$ folgen die übrigen
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\begin{array}{llll} \beta=\frac{1+\alpha+\gamma}{\alpha\gamma}, &\beta=\frac{1+\delta}{\alpha}, &\gamma=\frac{1+\alpha}{\alpha\beta-1}, &\beta=\frac{1+\varepsilon}{\alpha\varepsilon-1}\\[9pt] \delta=\frac{1+\alpha}{\gamma}, &\gamma=\frac{1+\alpha}{\delta}, &\delta=\alpha\beta-1, &\gamma=\alpha\varepsilon-1\\[9pt] \varepsilon=\frac{1+\gamma}{\alpha}, &\varepsilon=\frac{1+\alpha+\delta}{\alpha\delta}, &\varepsilon=\frac{1+\beta}{\alpha\beta-1}, &\delta=\frac{1+\alpha}{\alpha\varepsilon-1} \end{array}
\]\endgroup\par

\Needspace{24\baselineskip}
Beispiel

\SourceLeaf{494}

\[
\begin{array}{lccrrr} &\cos^{2}&\sin^{2}&&&\\[9pt] \alpha=9&\frac{1}{10}&\frac{9}{10}&71^{0}&33^{\prime}&56^{\prime\prime}\\[9pt] \beta=\frac{3}{2}&\frac{3}{5}&\frac{2}{5}&39&13&54\\[9pt] \gamma=2&\frac{1}{3}&\frac{2}{3}&54&44&7\\[9pt] \delta=5&\frac{1}{6}&\frac{5}{6}&65&54&19\\[9pt] \varepsilon=\frac{1}{3}&\frac{3}{4}&\frac{1}{4}&30&0&0 \end{array}
\]
Schöne Gleichung
\[
\begin{gathered}3+\alpha+\beta+\gamma+\delta+\varepsilon =\alpha\beta\gamma\delta\varepsilon \\[9pt]\quad{}=\surd(1+\alpha)(1+\beta)(1+\gamma)(1+\delta)(1+\varepsilon)\end{gathered}
\]
\par Der Flächeninhalt des sphärischen Pentagons ist $360^{0}$ minus die Summe der Seiten.
Setzt man die Summe $=S$ und
\[
(1+i\surd\alpha)(1+i\surd\beta)(1+i\surd\gamma) (1+i\surd\delta)(1+i\surd\varepsilon)=A+Bi
\]
so wird:
\[
\begin{gathered} A=\alpha\beta\gamma\delta\varepsilon.\cos S\\[9pt] B=\alpha\beta\gamma\delta\varepsilon.\sin S \end{gathered}
\]

\Needspace{24\baselineskip}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 4}{de-pentagramma-art-4}\centerline{[4.]}\nobreak\smallskip
\[
\begin{gathered} G(\alpha x+\beta y+\gamma z)^2 +G^{\prime}(\alpha^{\prime}x+\beta^{\prime}y+\gamma^{\prime}z)^2 \\[9pt]\quad{}+G^{\prime\prime}(\alpha^{\prime\prime}x+\beta^{\prime\prime}y+\gamma^{\prime\prime}z)^2\\[9pt] \quad=Axx+Byy+Czz+2ayz+2bxz+2cxy \end{gathered}
\]
\[
\begin{array}{rrrr} (A-G)\alpha+&c\beta+&b\gamma&=0\\[9pt] c\alpha+&(B-G)\beta+&a\gamma&=0\\[9pt] b\alpha+&a\beta+&(C-G)\gamma&=0 \end{array}
\]
\[
\begin{gathered}\{a(A-G)-bc\}\alpha\\[9pt]\quad{}=\{b(B-G)-ac\}\beta\\[9pt]\quad{}=\{c(C-G)-ab\}\gamma\end{gathered}
\]
\[
\frac{bc}{a(A-G)-bc}+\frac{ac}{b(B-G)-ac} +\frac{ab}{c(C-G)-ab}+1=0
\]
\[
\begin{gathered}(A-G)(B-G)(C-G)+2abc\\[9pt]\quad{}=aa(A-G)+bb(B-G)+cc(C-G)\end{gathered}
\]
\[
\alpha\alpha=\frac{1}{1+ \left(\frac{a(A-G)-bc}{b(B-G)-ac}\right)^2+ \left(\frac{a(A-G)-bc}{c(C-G)-ab}\right)^2}
\]

\Needspace{22\baselineskip}
\SourceLeaf{495}

Setzt man
\[
\frac{bc}{a(A-x)-bc}+\frac{ac}{b(B-x)-ac}+\frac{ab}{c(C-x)-ab}+1=\Omega
\]
so gilt identisch
\[
\begin{gathered} \{a(A-x)-bc\}\,\{b(B-x)-ac\}\,\{c(C-x)-ab\}\,\Omega\\[9pt] =-abc(x-G)(x-G^{\prime})(x-G^{\prime\prime}) \end{gathered}
\]

\Needspace{24\baselineskip}
Differenziert man und setzt nach der Differenziation $x=G$, so wird
\[
\begin{gathered} \{a(A-G)-bc\}\,\{b(B-G)-ac\}\{c(C-G)-ab\}\\[9pt] \times abc\Bigl\{\frac{1}{(a(A-G)-bc)^2}+\frac{1}{(b(B-G)-ac)^2}\\[9pt]\quad{}+\frac{1}{(c(C-G)-ab)^2}\Bigr\}\\[9pt] =abc(G-G^{\prime})(G-G^{\prime\prime}) \end{gathered}
\]
woraus
\[
\alpha=\surd{\frac{[b(B-G)-ac][c(C-G)-ab]}{[a(A-G)-bc](G-G^{\prime})(G-G^{\prime\prime})}}
\]

Die Schlüsse müssen abgeändert werden, wenn eine der Größen $a,b,c$
verschwindet. Die obige erste Gleichung für $G$ wäre dann eine Identität.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small Das wunderbare Pentagramm}
\providecommand{\EqOverGt}{\mathrel{\substack{=\\>}}}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 5}{de-pentagramma-art-5}\centerline{[5.]}\nobreak\smallskip
Gleichung der Punkte auf der Kegelfläche, auf der die Punkte $(1)\allowbreak(2)\allowbreak(3)\allowbreak(4)\allowbreak(5)$ liegen; die Spitze des Kegels liegt im Mittelpunkt der Kugel, der zugleich der Koordinatenursprung ist. Die $x$-Achse verläuft durch den Punkt $(3)$, also verläuft die $yz$-Ebene durch $(1)$ und $(5)$, und die $y$-Achse verläuft durch $(1)$
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c} &x&y&z\\[9pt] (3)&1&0&0\\[9pt] (4)&\cos1&0&\sin1\\[9pt] (5)&0&\cos3&\sin3\\[9pt] (1)&0&1&0\\[9pt] (2)&\cos5&\cos4&-\cos3\mathord{.}\sin5 \end{array}
\]
Gleichung
\[
(z\mathord{.}\cos1-x\mathord{.}\sin1)(z\mathord{.}\cos3-y\mathord{.}\sin3)\cos2=xy
\]

\Needspace{24\baselineskip}
\SourceLeaf{496}

oder
\[
zz=xz\surd{\alpha}+yz\surd{\gamma}+\frac{1+\alpha+\gamma}{\surd{\alpha\gamma}}xy
\]
Durch Veränderung der Koordinatenebenen lässt sich dieselbe in die Form
bringen
\[
z^{\prime}z^{\prime}=Lx^{\prime}x^{\prime}+My^{\prime}y^{\prime}
\]
Löst man die Gleichung auf
\[
t(2t-1)^2=\alpha\beta\gamma\delta\varepsilon(t-1)
\]
welche eine negative $(G)$ und zwei positive Wurzeln $(G^{\prime},G^{\prime\prime})$ hat, so wird
\[
\begin{gathered} Gz^{\prime}z^{\prime}+G^{\prime}x^{\prime}x^{\prime}+G^{\prime\prime}y^{\prime}y^{\prime}=0\\[9pt] GG^{\prime}G^{\prime\prime}=-\tfrac14\alpha\beta\gamma\delta\varepsilon\\[9pt] \qquad(G-1)(G^{\prime}-1)(G^{\prime\prime}-1)=-\tfrac14\\[9pt] (2G-1)(2G^{\prime}-1)(2G^{\prime\prime}-1)=-\alpha\beta\gamma\delta\varepsilon \end{gathered}
\]

\Needspace{18\baselineskip}
Für obiges Beispiel
\[
t(2t-1)^2=20(t-1)
\]
Wurzeln\quad
$-2{,}1973145,\quad+1{,}06931815,\quad+2{,}1279965$

Setzt man
\[
\alpha\beta\gamma\delta\varepsilon=\omega\quad\text{und}\quad \surd{\frac{(18\omega+1)^2}{(3\omega+1)^{3}}}=\cos3\psi
\]
so wird
\[
t=\tfrac13-\tfrac13\cos\psi\mathord{.}\surd{(3\omega+1)}
\]

\Needspace{44\baselineskip}
Das Verhalten der kubischen Gleichung
\[
\frac{t(2t-1)^2}{t-1}=\alpha\beta\gamma\delta\varepsilon
\]
(welche man am bequemsten mit \textsc{Weidenbach}s Tafel auflöst, wo für
$\frac{1-x}{1+x}=y$
gesucht werden muss $\frac{1}{yxx}=\alpha\beta\gamma\delta\varepsilon$, wonach dann
$2t-1=\frac1x$ wird) übersieht man durch folgende Tafel

\SourceLeaf{497}

\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\resizebox{.84\linewidth}{!}{$\displaystyle \begin{array}{r@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\quad}r} t&\alpha\beta\gamma\delta\varepsilon&t&\alpha\beta\gamma\delta\varepsilon&t&\alpha\beta\gamma\delta\varepsilon\\[9pt] \infty&\infty&+1.9&+16.6&+1.0&\infty\\[9pt] +10&+400.9&+1.8&+15.2&\mathord{.}\ \mathord{.}\ \mathord{.}\ \mathord{.}\ \mathord{.}&\text{negativ}\\[9pt] +9&+325.1&+1.7&+14.0&-1.0&\infty\\[9pt] +8&+257.1&+1.6&+12.9&-1.618034&+11.0901699\\[9pt] +7&+197.2&+1.5&+12.0&-2&+16.7\\[9pt] +6&+145.2&+1.4&+11.34&-3&+36.7\\[9pt] +5&+101.2&+1.309017&+11.0901699&-4&+64.8\\[9pt] +4&+65.3&+1.3&+11.09&-5&+100.8\\[9pt] +3&+37.5&+1.2&+11.76&-\infty&\infty\\[9pt] +2&+18&+1.1&+15.84&& \end{array}$}
\]\endgroup\par

\Needspace{9\baselineskip}
Damit also drei reelle Wurzeln existieren, muss
$\alpha\beta\gamma\delta\varepsilon\EqOverGt11.0901699$
oder $\frac{11}{2}+\frac{\surd{125}}{2}$ gelten; die Grenzwerte für $t$ sind also:
$+1.309017=\frac{3+\surd5}{4}$ und $-1.618034=-\frac{1+\surd5}{2}$.

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small Das wunderbare Pentagramm}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 6}{de-pentagramma-art-6}\centerline{[6].}\nobreak\smallskip
\noindent\hspace*{2em}$A,\,B,\,C,\,D,\,E$\quad die Eckpunkte des Polygons\par
\noindent\hspace*{2em}$a,\quad b,\quad c,\quad d,\quad e$\quad Pole der Diagonalen\par
\noindent\hspace*{2em}$0,\quad1,\quad2$\quad die drei Hauptachsen entsprechend den Wurzeln
$G,G^{\prime},G^{\prime\prime}$ der Gleichung
\[
\begin{gathered}\frac{t(2t-1)^2}{t-1}\\[9pt]\quad{}=(\operatorname{tang}AB\mathord{.}\operatorname{tang}BC\mathord{.}\operatorname{tang}CD\mathord{.}\operatorname{tang}DE\mathord{.}\operatorname{tang}EA)^2\end{gathered}
\]
wo für $G$ die negative Wurzel genommen werden mag; sodass
\[
Guu++G^{\prime}u^{\prime}u^{\prime}+G^{\prime\prime}u^{\prime\prime}u^{\prime\prime}=0
\]
wenn $u$ die Koordinaten irgendeines der Punkte $A,B,C,D,E$ bedeuten,
also zugleich $uu+u^{\prime}u^{\prime}+u^{\prime\prime}u^{\prime\prime}=1$.

\Needspace{18\baselineskip}
Die Quelle der Hauptsätze ist in den zwei Gleichungen enthalten
\[
\begin{gathered} \text{I.}\qquad\cos0A\mathord{.}\cos0b=-\frac{\operatorname{tang}EA\mathord{.}(2G-1-\operatorname{tang}AB^2)}{4(G-G^{\prime})(G-G^{\prime\prime})}\\[9pt] \text{II.}\qquad\cos0A\mathord{.}\cos0C=-\frac{2G-1-\frac{1}{\sin DE^2}}{4\cos BC\mathord{.}\cos AB(G-G^{\prime})(G-G^{\prime\prime})} \end{gathered}
\]

\Needspace{44\baselineskip}
\SourceLeaf{498}

Die Gleichung I. repräsentiert 30 Gleichungen, die II. hingegen 15, da alle
Permutationen der Achsen und der Eckpunkte erlaubt sind. Noch zierlicher
(in den anfänglichen Bezeichnungen, wo $\alpha=\operatorname{tang}CD^2$ usw.)
\begingroup\small\setlength{\arraycolsep}{3pt}\[
\resizebox{.95\linewidth}{!}{$\displaystyle \begin{array}{ll} \mathrm{I.}&\left\{\begin{aligned} \cos 0C\mathbin{.}\cos 0d&=\frac{1+\alpha-2G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\varepsilon=\mathfrak{A}\mathbin{.}\surd\varepsilon\\[9pt] \cos 0D\mathbin{.}\cos 0c&=\frac{1+\alpha-2G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\beta=\mathfrak{A}\mathbin{.}\surd\beta \end{aligned}\right.\\[18pt] \mathrm{II.}&\displaystyle \cos 0B\mathbin{.}\cos 0E=\frac{2\alpha+1-2\alpha G}{4(G^{\prime}-G)(G^{\prime\prime}-G)}\mathbin{.}\surd\beta\varepsilon=\mathfrak{a}\mathbin{.}\surd\beta\varepsilon \end{array}$}
\]\endgroup

\Needspace{28\baselineskip}
Die zehn Gleichungen I. können nur für neun gelten, weil die Multiplikation von fünfen dasselbe Resultat gibt wie die Multiplikation der fünf übrigen.
Es muss also zwischen den 10 Größen $\mathfrak{A},\mathfrak{a},\mathfrak{B},\mathfrak{b}$ usw. vier Bedingungsgleichungen geben, welche am zierlichsten so dargestellt werden
\[
\begin{gathered} \beta\mathfrak{b}\mathfrak{c}\mathfrak{C}=\varepsilon\mathfrak{e}\mathfrak{d}\mathfrak{D},\\[9pt] \gamma\mathfrak{c}\mathfrak{d}\mathfrak{D}=\alpha\mathfrak{a}\mathfrak{e}\mathfrak{E}\quad\text{usw. oder auch}\\[9pt] \beta\mathfrak{a}\mathfrak{A}\mathfrak{C}=\gamma\mathfrak{d}\mathfrak{B}\mathfrak{D},\\[9pt] \gamma\mathfrak{b}\mathfrak{B}\mathfrak{D}=\delta\mathfrak{e}\mathfrak{C}\mathfrak{E}\quad\text{usw.} \end{gathered}
\]
Es ist aber
\[
\begin{gathered}\cos 0A^2=\frac{\mathfrak{e}\mathfrak{a}\mathfrak{b}}{\mathfrak{c}\mathfrak{d}}\mathbin{.}\alpha =\frac{\mathfrak{D}\mathfrak{b}\gamma}{\mathfrak{E}} =\frac{\mathfrak{C}\mathfrak{c}\delta}{\mathfrak{B}}\quad\text{usw.,} \\[9pt]\quad{}\qquad\cos 0a^2=\frac{\mathfrak{C}\mathfrak{D}}{\mathfrak{a}}\quad\text{usw.}\end{gathered}
\]

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[L]{}
\fancyhead[C]{\small Das wunderbare Pentagramm}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 7}{de-pentagramma-art-7}\centerline{[7.]}\nobreak\smallskip
1843. April 20. Die exzentrischen Anomalien $\varphi,\varphi^{\prime},\varphi^{\prime\prime},\varphi^{\prime\prime\prime},\varphi^{\prime\prime\prime\prime}$ der Punkte
$A,B,C,D,E$ sind durch die Gleichungen verbunden ($G$ als negativ betrachtet)
\[
\begin{gathered} \frac{\sin\frac12(\varphi^{\prime\prime\prime}+\varphi^{\prime\prime})}{\cos\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} =\frac{G}{G^{\prime\prime}}\mathbin{.}\sin\varphi,\\[9pt]\quad{}\qquad \frac{\cos\frac12(\varphi^{\prime\prime\prime}+\varphi^{\prime\prime})}{\operatorname{cso}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} =\frac{G}{G^{\prime\prime}}\mathbin{.}\cos\varphi\\[9pt] \frac{\sin\frac12(\varphi^{\prime}+\varphi^{\prime\prime\prime\prime})}{\cos\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})} =\surd\frac{G(G-1)}{G^{\prime\prime}(G^{\prime\prime}-1)}\mathbin{.}\sin\varphi \\[9pt]\quad{}=\frac{G(2G-1}{G^{\prime\prime}(2G^{\prime\prime}-1)}\sin\varphi\\[9pt] \frac{\cos\frac12(\varphi^{\prime}+\varphi^{\prime\prime\prime\prime})}{\cos\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})} =\surd\frac{G(G-1)}{G^{\prime}(G^{\prime}-1)}\mathbin{.}\cos\varphi \\[9pt]\quad{}=\frac{G(2G-1)}{G^{\prime}(2G^{\prime}-1)}\cos\varphi \end{gathered}
\]

\Needspace{30\baselineskip}
Die Beziehungen zwischen den Winkeln $\varphi^{0},\varphi^{\prime},\varphi^{\prime\prime}$ sind am einfachsten auf
folgende Art darzustellen, $\surd\frac{G^{\prime}}{G^{\prime}-1}=\xi$, $\surd\frac{G^{\prime\prime}}{G^{\prime\prime}-1}=\eta$ gesetzt, wird $\xi\eta=$
\[
\begin{gathered}\frac{\operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{0})}{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime})}{\operatorname{tang}\frac12(\varphi^{0}-\varphi^{\prime\prime\prime\prime})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{0})} \\[9pt]\quad{}=\frac{\operatorname{tang}\frac12(\varphi^{0}-\varphi^{\prime\prime\prime})}{\operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{\prime})}\end{gathered}
\]
für $\frac{\xi\eta+1}{\xi\eta-1}$ gibt es einen ähnlichen Ausdruck, der sich hieraus leicht ableiten lässt.

\begin{landscape}
\SourceLeaf{499}

In Zahlen
\par\nopagebreak
\begingroup\small\relax\setlength{\arraycolsep}{2pt}\[
\resizebox{.98\linewidth}{!}{$\displaystyle \begin{array}{r@{\;}c@{\;}rrr@{\quad}rrr@{\quad}rrr@{\quad}rrr} &&&&&&&&&&&\log\operatorname{tang}&\log\operatorname{tang}&\log\Delta\\[9pt] \varphi^{0}&=&50^{0}&29^{\prime}&20^{\prime\prime}&80^{0}&54^{\prime}&55^{\prime\prime}&49^{0}&13^{\prime}&4^{\prime\prime}&0.79616&0.06418&9.81007\\[9pt] \varphi^{\prime}&=&92&56&38&55&49&27&15&16&12.5&0.16814&9.43617&9.182\\[9pt] \varphi^{\prime\prime}&=&162&8&14&83&48&52&59&41&16.5&0.96505&0.23313&9.97901\\[9pt] \varphi^{\prime\prime\prime}&=&260&34&22&64&29&16.5&21&13&39&0.32127&9.58931&9.33515\\[9pt] \varphi^{\prime\prime\prime\prime}&=&291&6&47&74&57&29&34&35&48&0.57068&9.83871&9. \end{array}$}
\]\endgroup\par

\hfill $0.73196=\log\xi\eta$\hspace*{.12\textwidth}\par

\end{landscape}
\par\medskip\Needspace{5\baselineskip}\pdfbookmark[1]{Art. 8}{de-pentagramma-art-8}\centerline{[8.]}\nobreak\smallskip
Die $\varphi,\varphi^{\prime},\varphi^{\prime\prime},\varphi^{\prime\prime\prime},\varphi^{\prime\prime\prime\prime}$ sind nichts anderes als die Amplituden zu fünf transzendenten Argumenten, welche um $\frac45K$ zunehmen (in der Bedeutung von \textsc{Jacobi}
p.\,31) und wo der Modul $k$
\[
\begin{gathered}=\surd\frac{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{G^{\prime\prime}G^{\prime\prime}}}{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}} =\sin\mu,\\[9pt]\quad{}\qquad \cos\mu=\surd\frac{\frac{1}{G^{\prime\prime}G^{\prime\prime}}-\frac{1}{GG}}{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}}\end{gathered}
\]
Das transzendente Argument selbst, unbestimmt genommen, ist
\[
=\int\frac{x\,\mathrm{d}y-y\,\mathrm{d}x}{\surd(xx+yy)}\mathbin{.} \surd\frac{\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}} {\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)xx+\left(\frac{1}{G^{\prime\prime}G^{\prime\prime}}-\frac{1}{GG}\right)yy}
\]

\Needspace{23\baselineskip}
$\Delta$ wird in der Bezeichnung von \textsc{Jacobi} verwendet, sodass $\Delta\varphi=\surd(1-kk\sin\varphi^2)$,
es sind
\par\nopagebreak
\begingroup\small\setlength{\arraycolsep}{2pt}\[
\resizebox{.98\linewidth}{!}{$\displaystyle \begin{array}{c|c|c|c|c} & & &\text{propositional}&\\[9pt] \text{die drei Größen}&\text{ebenso}&&\text{den Zahlen}&\text{oder}\\[9pt] \operatorname{tang}\frac12(\varphi^{\prime}-\varphi^{\prime\prime\prime\prime})& \operatorname{tang}\frac12(\varphi^{\prime\prime}-\varphi^{0})&\text{usw.}& G(2G-1)\surd\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)& \operatorname{tang}\operatorname{am}\frac45K\\[9pt] \operatorname{tang}\frac12(\varphi^{\prime\prime\prime}-\varphi^{\prime\prime})& \operatorname{tang}\frac12(\varphi^{\prime\prime\prime\prime}-\varphi^{\prime\prime\prime})&& -G\surd\left(\frac{1}{G^{\prime}G^{\prime}}-\frac{1}{GG}\right)& \operatorname{tang}\operatorname{am}\frac25K\\[9pt] \Delta\varphi^{0}&\Delta\varphi^{\prime}&&1&1 \end{array}$}
\]\endgroup\par

\par\nopagebreak\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[C]{}
\clearpage\fancyhead[L]{\small BEMERKUNGEN.}\pdfbookmark[0]{Bemerkungen}{de-final-bemerkungen}\hypertarget{de-final-bemerkungen}{}\zlabel{de-final-bemerkungen}\SourceLeaf{500}
\begin{center}\Large\textbf{BEMERKUNGEN.}\end{center}
\begin{center}\rule{.09\textwidth}{.4pt}\end{center}

In diesem dritten Band von \textsc{Gauss}’ Werken habe ich alle Abhandlungen und Aufsätze aus dem
Gebiete der allgemeinen Analysis und zwar speziell aus der Theorie der algebraischen Funktionen, der
\textsc{Gauss}’schen Reihen und der elliptischen Funktionen, sowie einige Mitteilungen das \textsc{Pfaff}sche Theorem
und die Konstruktion von Logarithmentafeln betreffend vereinigt. Sie bestehen aus einer Doktordissertation
(früher in Quart gedruckt); aus früher veröffentlichten Abhandlungen: fünf in den \textit{‘Commentationes societatis regiae scientiarum Gottingensis’} (Quart), einer in den \textit{‘Abhandlungen der Königlichen Gesellschaft der}
\textit{Wissenschaften zu Göttingen’} (Quart) und einer im \textsc{Crelle}schen \textit{‘Journal für reine und angewandte Mathematik’} (Quart); ferner aus sechs Anzeigen eigener Abhandlungen in den \textit{‘Göttingischen Gelehrten Anzeigen}
\textit{und Nachrichten’} (Oktav); aus zwölf Mitteilungen über nicht eigene Schriften in den \textit{‘Göttingischen gelehrten Anzeigen’} (Oktav) (von \textsc{Gauss} nicht unterzeichnet aber in Bezug auf seine Autorschaft durch die Akten
der Göttinger Universitäts-Bibliothek verifiziert), in der \textit{‘Monatlichen Correspondenz zur Beförderung der Erd-}
\textit{und Himmels-Kunde herausgegeben vom Freiherrn \textsc{von Zach}’} (Oktav), in den \textit{‘Astronomischen Nachrichten}
\textit{herausgegeben von \textsc{Schumacher}’} (Quart); und auch aus zwei Erläuterungen in der \textit{‘Monatlichen Correspondenz’}
und in \textsc{Vega}’s \textit{‘Sammlung von Hülfstafeln’} (Quart) zu den \textsc{Gauss}’schen Additions- und Subtraktions-Logarithmentafeln. Diese Tafeln selbst habe ich hier nicht abdrucken lassen, weil sie sehr verbreitet sind und
das Format dieser Werke zum Gebrauch solcher Tafeln unbequem sein würde.

Bei der Redaktion habe ich dieselben Grundsätze befolgt wie in den früheren Bänden. Zur besseren
Übersicht der Gegenstände in einem so umfangreichen Band sind die Hauptlehrsätze auf gleiche Weise
durch den Druck ausgezeichnet. Zum leichteren Gebrauch sowohl der älteren Ausgaben als der vorliegenden
habe ich bei den Verweisungen auf Schriften, die nicht in diesem Band selbst sich finden, statt des Ortes der
Veröffentlichungen die eigenen Titel sowie statt der Nummer der Seite die der Artikel angegeben. Auf
Seite 20 in Zeile 15 und 16 ist gemäß einer handschriftlichen Bemerkung \textit{‘objectionem secundam et quar\SourceLeaf{501}%
tam’} statt \textit{‘objectionem tertiam et quartam’} und in Zeile 19 ebenso \textit{‘objectionem tertiam’} statt \textit{‘objectionem}
\textit{primam’} gesetzt. Außerdem unterscheidet sich die vorliegende Ausgabe von den früheren derselben Schriften nur durch die Berichtigung einiger Druckfehler, wobei ich zum Teil die \textsc{Gauss}’schen Originalmanuskripte benutzen konnte.

Aus dem handschriftlichen Nachlass habe ich aufgenommen: die den Seiten 30 und 112 beigefügten Noten, den zweiten Teil der Abhandlung \textit{‘Disquisitiones generales circa seriem infinitam etc.’}, eine
ausführliche Abhandlung über Interpolation mit einigen in meinen Bemerkungen Seite 328 u.\,f. erläuterten
Zusätzen, und eine Reihe von Abhandlungen, die sich auf die elliptischen Funktionen beziehen.

Die handschriftlichen Aufzeichnungen habe ich hier wie auch früher bis auf Berichtigung von unerheblichen Schreibfehlern unverändert abdrucken lassen und meine Einschaltungen, die mit Ausnahme der
\textit{‘Fortsetzung der Untersuchungen über das arithmetisch-geometrische Mittel’} nur in kurzen Sätzen bestehen,
durch [Einklammerung] abgesondert. Die geschichtlichen Angaben und erforderlichen Zusätze für den Nachlass über hypergeometrische Reihen und Interpolation habe ich in den jenen Abhandlungen unmittelbar
folgenden Bemerkungen zusammengestellt.

\bigskip
Die Redaktion der \textsc{Gauss}’schen Arbeiten über elliptische Funktionen wurde seitens der Königlichen
Gesellschaft der Wissenschaften zu Göttingen von \textsc{Riemann} gewünscht und ihm zu diesem Zweck die Handschriften übergeben. Leider hat er weder eine schriftliche noch mündliche Mitteilung aus diesen seinen
Studien hinterlassen. Erst nach dem bedauernswerten allzufrühen Tode \textsc{Riemann}s und nachdem der vorliegende dritte Band bis auf jenen Teil gedruckt war, konnte ich die \textsc{Gauss}’schen Handschriften zu meiner Bearbeitung übernehmen.

\bigskip
\textsc{Gauss} hat von seinen Untersuchungen der Funktionen, die wir jetzt die elliptischen nennen, nur einen Teil veröffentlicht: eine Anwendung dieser Theorie auf die höhere Arithmetik in der \textit{Summatio quarundam serierum singularium} 1808 \textit{September} und eine Anwendung auf die Bestimmung der Säkularstörungen
der Planeten in der \textit{Determinatio attractionis, quam in punctum quodvis positionis datae exerceret planeta, si}
\textit{ejus massa per totam orbitam ratione temporis, quo singulae partes describuntur, uniformiter esset dipertita,} 1818
\textit{Januar.} Den größeren Teil hat er niedergelegt in einigen unvollständigen Entwürfen zu Anfängen verschiedener Abhandlungen und in zahlreichen zwischen andern Arbeiten sehr zerstreuten Aufzeichnungen einzelner
Formeln. Diese im handschriftlichen Nachlass befindlichen Untersuchungen habe ich hier in einzelnen
Gruppen zusammengestellt je nachdem sie vom Algorithmus des Arithmetisch-Geometrischen Mittels oder einem anderen diesem analogen und mit diesem in Verbindung gesetzten Algorithmus ausgehen oder aber
sich auf die speziellen lemniskatischen Funktionen beziehen oder endlich die Darstellungen der allgemeinen
Funktionen durch Produkte als wesentliches Hilfsmittel gebrauchen. Die Untersuchung des \textit{Pentagramma}
\textit{mirificum} bildet eine Anwendung der Fünfteilung der ganzen elliptischen Integrale.

\bigskip
Die Abhandlung mit den beiden Abschnitten \textit{de origine proprietatibusque generalibus numerorum mediorum arithmetico-geometricorum} und \textit{de functionibus transcendentibus quae ex differentiatione mediorum}
\providecommand{\TStart}{\hspace*{.5em}}\providecommand{\TCont}{\hspace*{1em}}\providecommand{\TD}{\hspace{.3em}.\hspace{.3em}.}
\SourceLeaf{502}
\textit{arithmetico-geometricorum oriuntur} bildet die erste und zwar eine sehr sorgfältig geschriebene Aufzeichnung in einem Handbuch, welches, wie der Titel besagt, von dem Jahre 1800 an benutzt ist. Die Beschäftigung mit diesem Gegenstande wird aber schon in einer viel früheren Zeit begonnen haben; nach Mitteilungen über eine mündliche Äußerung von \textsc{Gauss}, scheint er im Jahre 1794 die Beziehungen zwischen den arithmetisch-geometrischen Mitteln und den Potenzreihen, in denen die Exponenten mit den Quadratzahlen fortschreiten, gekannt zu haben.

Die Formeln für den in Art. 18. Seite 389. aufgenommenen Algorithmus, der die von \textsc{Gauss} eingeführten neuen Transzendenten mit den Quadratwerten der beiden Argumente zurückführt auf die Transzendenten mit den einfachen Argumentwerten, folgen in einem Handbuch unmittelbar auf eine astronomische Rechnung an deren Schlusse steht `\textit{geendigt d. 2. May} 1809'. Die Aufzeichnungen der anderen Untersuchungen über das Arithmetisch-Geometrische Mittel befinden sich teils auf einzelnen nicht datierten Blättern, teils erscheinen sie in den Handbüchern wegen ihrer Kürze an einigen, früher zu größerer Übersichtlichkeit zwischen verschiedenartigen Arbeiten leer gelassenen, Stellen niedergeschrieben und erlauben keine sichere Zeitangabe.

Wie schon in Art. 12 bemerkt, habe ich geglaubt zur Annehmlichkeit für den Leser diese sehr zerstückelten Untersuchungen durch eine zusammenhängende Darstellung vereinigen zu müssen selbst auf die Gefahr hin, hier einige Entwicklungen hinzustellen, die von \textsc{Gauss} nicht ausgeführt worden sind, wie z. B. die Ableitung der Differentialgleichung für das Arithmetisch-Geometrische Mittel ohne die Reihenentwicklung und die Darstellung durch bestimmte Integrale vorauszusetzen, eine Ableitung, die sich an die in Art. 10. ausgeführte Untersuchung anschließt und sich von der von Herrn \textsc{Borchardt} gegebenen ersten derartigen Ableitung unterscheidet. Die in Art. 17. angeregte Frage über den Zusammenhang zwischen den binären quadratischen Formen mit negativen Determinanten und den von \textsc{Gauss} gefundenen neuen Transzendenten findet ihre vollständigste Erledigung durch die Untersuchungen des Herrn \textsc{Kronecker} über diesen Gegenstand.

\medskip
Für die \textit{lemniskatischen Funktionen} besitzen wir die von \textsc{Gauss} in einem Handbuch verzeichnete Zeitbestimmung `\textit{Wir hatten begonnen, lemniskatische Funktionen zu betrachten} 1797. \textit{Januar.} 8.' Von den im Nachlass vorhandenen Aufzeichnungen scheint nach Papier und Form der Handschrift zu urteilen, die auf einem besonderen Blatte stehenden und hier von mir mit 1, 2, 3, 4 bezeichneten Artikel der \textit{ersten Gruppe} der Untersuchungen über die lemniskatischen Funktionen die früheste zu sein. Die folgenden hier auf Seite 406--412 unter der gemeinsamen von \textsc{Gauss} an mehreren Stellen gebrauchten Überschrift: `\textit{Einige neue Formeln die Lemniscatischen Functionen betreffend}' zusammengestellten Aufzeichnungen derselben ersten Gruppe gehören einer ungleich späteren Zeit an, die darin enthaltenen Resultate sind auch wohl viel früher gefunden und teils zur Gedächtnisprobe, teils in dem Streben recht elegante Formeln zu erhalten von Neuem niedergeschrieben und zwar in zwei Handbüchern, von denen das eine im `\textit{November} 1801' das andere `\textit{im Mai} 1809 \textit{angefangen}' ist. Die Funktionen sin. lemn. sowie cos. lemn. bezeichnet \textsc{Gauss} überall durch die aus der Zusammenziehung von \(s\) und \(l\) sowie von \(c\) und \(l\) gebildeten Schriftzüge. Da diese bis jetzt nicht in Druckzeichen vorhanden sind, so habe ich sie hier durch die Worte selbst ersetzt.

\SourceLeaf{503}

Von den Untersuchungen, welche sich vorzugsweise auf die Darstellung der lemniskatischen Funktionen durch unendliche Produkte und durch trigonometrische Reihen beziehen und welche ich als eine \textit{zweite Gruppe} zusammengestellt habe, bilden die ersten vier Artikel die \textit{Scheda prima} eines nach der Angabe des Titelblattes im Juli 1798 begonnenen Notizbuchs. Die Artikel 1, 2, 3 sind von \textsc{Gauss} selbst nummeriert, dann folgt im selben Heft unmittelbar der Inhalt von Art. [4.] [5.] Seite 415, und hiernach mit vielfachen Unterbrechungen durch astronomische Untersuchungen der Teil der in Art. [17.] Seite 431 aufgenommenen Rechnungen, der mit lateinischem Text erläutert ist, und die einzelnen Teile des Inhalts von Art. [6.] [7.] Seite 417,418. Der Inhalt von Art. [8.] [9.] [10.] Seite 418, 419, Art. [15.] [16.] Seite 423--425 findet sich zerstreut in einem 1799 November angefangenen Notizbuch. Die Aufzeichnungen der übrigen Untersuchungen gehören, vielleicht mit Ausschluss der Fünfteilung des ganzen lemniskatischen Bogens Art. [13.], wohl einer späteren Zeit an und befinden sich, außer den in Art. [14.] wiedergegebenen und in ein Handbuch nach dem 20. Febr. 1817 eingetragenen Summationsformeln für das lemniskatische Integral der zweiten Art, alle auf einzelnen Blättern.

\medskip
Die der Zeit nach erste unter den im handschriftlichen Nachlass erhaltenen die allgemeinen elliptischen Funktionen betreffenden Aufzeichnungen ist wohl die im November 1799 begonnene auf Seite 433--435 abgedruckte Abhandlung \textit{Zur Theorie der neuen Transscendenten} I. die sich in einem Notizbuch dessen Titelblatt die Aufschrift `\textit{Varia, imprimis de Integrali} \(\displaystyle\int\frac{\mathrm{d}u}{\surd(1+\mu\mu\sin u^{2})}\), \textit{Novembr.} 1799' trägt, zwischen Untersuchungen über ganz verschiedenartige Gegenstände zerstreut befindet.

\medskip
Die Abhandlung II. mit der Überschrift `\textit{Zur Theorie der transscendenten Functionen gehörig}' folgt in einem Handbuch unmittelbar nach den in der \textit{Theoria motus corporum coelestium} wiedergegebenen Hilfstafeln. Diese Untersuchungen, insbesondere die auf die Siebenteilung bezüglichen, werden wohl dem Jahre 1808 angehören und die Veranlassung zu einer Mitteilung an \textsc{Schumacher} gewesen sein.

\medskip
Die Abhandlung III. mit den Eingangsworten `Die Theoreme in Bezug auf diejenigen Reihen und unendlichen Produkte, welche zu der Theorie der Arithmetisch-Geometrischen Mittel gehören, ordnen wir so:' Seite 446--460 folgt in einem Handbuch unmittelbar nach einer astronomischen Rechnung, der die Bemerkung beigefügt ist `geendigt den 28. April 1809'.

\medskip
Die Abhandlung IV. `Hundert Theoreme über die neue Transscendente' Seite 461--469 steht auf einzelnen Blättern ohne irgendeine Zeitangabe.

\medskip
Die Abhandlung V. Seite 470--480 mit den Eingangsworten `Allgemeines Theorem' enthält die beiden Zeitangaben 1827 Aug. 6. und Aug. 29. Der letzte Teil dieses Aufsatzes bildet wohl eine der frühesten Vorarbeiten von \textsc{Gauss} für seine `Allgemeinen Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte' und lässt vermuten, dass er den Zusammenhang dieses Gebietes mit einem anderen Gebiete der Analysis, nämlich der \SourceLeaf{504}Theorie der Funktionen mit komplexen Argumenten erkannt habe, ein Zusammenhang welcher \textsc{Riemann} auf ein so fruchtbares Gebiet der Forschung geführt hat.

\medskip
Die Untersuchung des \textit{Pentagramma mirificum}, eines sphärischen Fünfecks, dessen fünf Diagonalen Quadranten sind, befindet sich an zwei getrennten Stellen in einem Handbuch, auf einem besonderen Blatte der Art.\,[4.]. Das, was ich hier als Art.\,[1.] und [2.] bezeichnet habe, ist vor dem 23. Januar 1836 geschrieben, das andere enthält in Art.\,[7.] die Zeitangabe 1843 April 20.

\medskip
Zwischen den unter Nr.\ I. zusammengestellten Untersuchungen über die neuen Transzendenten befindet sich auch der Anfang einer Abhandlung mit der Überschrift ‘\textit{Motus solidi a nullis viribus sollicitati}’. Das Problem ist dort bis zu dem bei der bekannten Auflösung auftretenden elliptischen Integral geführt, sodass zu vermuten steht, \textsc{Gauss} habe erkannt, dass die Gleichungen zur Bestimmung dieser Bewegung mit Hilfe der neuen Transzendenten in endlicher Form erscheinen.

Die Aufzeichnung der hier unter V. zusammengestellten Untersuchungen über die neuen Transzendenten, mit den Zeitangaben 1827 August 6 und August 29 ist wohl durch die \textsc{Jacobi}schen Briefe an \textsc{Schumacher} datiert aus Königsberg von 1827 Juni 13 und Aug.\ 2 deren ersterer die algebraischen Gleichungen für die Dreiteilung und Fünfteilung elliptischer Integrale der andere die Gleichung zwischen den trigonometrischen Tangenten der Argumente für die Transformation beliebigen Grades gibt, veranlasst worden. Diese beiden Briefe sind in der im Monat September 1827 ausgegebenen Nr.\ 123 der ‘Astronomischen Nachrichten’ veröffentlicht, aber im Original zuvor an \textsc{Gauss} mitgeteilt worden, wie aus den \textsc{Gauss}schen Briefen an \textsc{Schumacher} vom 4. und 19. Aug.\ 1827 hervorgeht. Die Beweise jener \textsc{Jacobi}schen Lehrsätze hat dieser selbst durch einen aus Königsberg vom 13. November 1827 datierten in der im Monat Dezember 1827 ausgegebenen Nr.\ 127 der ‘Astronomischen Nachrichten’ abgedruckten Briefe an \textsc{Schumacher} veröffentlicht.

Zu dieser Zeit war noch nicht, aber doch im selben Jahre, durch das zweite Heft des zweiten Bandes des \textsc{Crelle}schen Journals für reine und angewandte Mathematik die Abhandlung von \textsc{Abel} ‘\textit{Recherches sur les fonctions elliptiques} \S.\ I.\,---\,\S.\ VII.’ erschienen, und dieses war wohl diejenige Arbeit \textsc{Abel}s, von der \textsc{Gauss} am 30. Mai 1828 an \textsc{Schumacher} schreibt, ‘die, Ihnen gesagt, mir von meinen eigenen Untersuchungen wohl \(\frac{1}{3}\) vorweggenommen hat, und mit diesen zum Teil selbst bis auf die gewählten bezeichnenden Buchstaben übereinstimmt’.

Auf dieselbe Arbeit bezieht sich wohl die folgende Stelle eines Briefs von \textsc{Crelle} an \textsc{Abel} vom 15. Mai 1828: --- --- Folgendes schreibt mir Herr \textsc{Gauss} aus Göttingen, den ich ebenfalls gebeten hatte, mir etwas über die elliptischen Funktionen zu schicken, mit denen er sich, wie ich erfahren habe, seit mehr als 30 Jahren beschäftigt. ‘Andere Beschäftigungen hindern mich im Augenblick daran, diese Untersuchungen niederzuschreiben. Herr \textsc{Abel} ist mir um mindestens ein Drittel zuvorgekommen. Er hat gerade genau denselben Weg eingeschlagen, von dem ich 1798 ausgegangen bin. Daher wundert es mich keineswegs, dass er zum größten Teil zu denselben Ergebnissen gelangt ist. Da er außerdem in seiner Herleitung so viel Scharfsinn, Durchdringung und Eleganz gezeigt hat, halte ich mich dadurch von der Niederschrift meiner eigenen Untersuchungen für entbunden.’ --- ---

\SourceLeaf{505}

Auch über \textsc{Legendre} besitzen wir einen Ausspruch von \textsc{Gauss}. In einem Briefe ohne Datum schreibt er an \textsc{Olbers} ‘Sie verlangten in Ihrem letzten Briefe [wahrscheinlich derjenige ‘Bremen d.\ 16. Aug.\ 1817, \textit{Empfangen den 25. Aug.}’ bezeichnete; die Briefe aus jenen Monaten sind: O. an G. Juli 17. --- G. an O. Aug.\ 2. --- G. an O. der hier im Auszuge mitgeteilte ohne Datum --- O. an G. Nov.\ 2. --- G. an O. Dec.\ 2.], allerteuerster Freund, mein Urteil über \textsc{Mossotti}s in den Mailänder Ephemeriden gegebene Methode die Bahnen von H. K. zu berechnen. Als ich Ihnen neulich schrieb, war mir der Gegenstand nicht gegenwärtig genug, ob ich gleich jenen Aufsatz früher so weit gelesen hatte, dass ich ein Urteil darüber vorläufig gefasst hatte. In jenem Augenblicke erlaubte mir meine Zeit nicht, mich gleich wieder gehörig in die Sache hineinzustudieren, und ich überging daher Ihre Anfrage. Seitdem habe ich nun wieder Anlass genommen, jenen Aufsatz noch einmal zu lesen, und in den eigentlichen Geist weiter einzudringen, und ich will heute eine Stunde dazu anwenden mich mit Ihnen über diesen Gegenstand zu unterhalten.’

‘Geneigt, wie ich von jeher gewesen bin, jeden neuen originellen oder genialen Gedanken mit Liebe aufzunehmen\HistoricalNote{31}, wurde ich von der wirklich neuen Idee in \textsc{Mossotti}s Aufsatz bei meiner ersten Lektüre frappiert.’ --- ---

\medskip

\medskip
Es verdient noch besonders ausgesprochen zu werden, dass in Bezug auf die Theorie der Teilung des Lemniskatenbogens der handschriftliche Nachlass nichts enthält als die Hilfssätze, die der vorliegende Abdruck dazu bietet, während in dem Werk ‘\textit{Disquisitiones arithmeticae}’, das im Juli 1801 erschienen ist, Art.\ 335 der Sectio septima, de aequationibus circuli sectiones definientibus, gesagt wird --- ‘Im Übrigen reichen die Grundsätze der Theorie, deren Darstellung wir in Angriff nehmen, viel weiter, als sie hier ausgeführt werden. Denn sie lassen sich nicht nur auf die Kreisfunktionen, sondern mit gleichem Erfolg auf viele andere transzendente Funktionen anwenden, zum Beispiel auf diejenigen, die von dem Integral \(\displaystyle\int\frac{\mathrm{d}x}{\surd(1-x^{4})}\) abhängen, und außerdem auch auf verschiedene Arten von Kongruenzen. Da wir aber über jene transzendenten Funktionen ein umfangreiches eigenes Werk vorbereiten und die Kongruenzen in der Fortsetzung der arithmetischen Untersuchungen ausführlich behandelt werden sollen, erschien es angemessen, hier nur die Kreisfunktionen zu betrachten.’ ---

\textsc{Abel} und \textsc{Jacobi} haben \textsc{Gauss}’ Untersuchungen über die elliptischen Funktionen nicht vorgefunden, sie mussten dieses Gebiet der Wissenschaft von Neuem entdecken.

Die speziellen Beziehungen zwischen den Arbeiten von \textsc{Gauss} in diesem Gebiete der reinen Analysis und den Arbeiten von Anderen werde ich in einer besonderen Schrift im Zusammenhange mit einer Geschichte der gesamten wissenschaftlichen Tätigkeit von \textsc{Gauss} darzustellen versuchen, während ich in diesen seinen eigenen Werken angeschlossenen Bemerkungen nur die betreffenden aktenmäßigen Tatsachen aufgenommen habe.

\par Göttingen im Juni 1865.
\begin{flushright}
\textsc{Schering}.
\end{flushright}
\begin{center}
\rule{0.27\linewidth}{0.2pt}
\end{center}

\clearpage
\endgroup

\begingroup
\GaussNewcommand{\arraystretch}{1.45}
\fancyhead[C]{}
\providecommand{\TStart}{\hspace*{.5em}}\providecommand{\TCont}{\hspace*{1em}}\providecommand{\TD}{\hspace{.3em}.\hspace{.3em}.}
\clearpage\fancyhead[L]{\small INHALT.}\pdfbookmark[0]{Inhalt}{de-original-inhalt}\hypertarget{de-original-inhalt}{}\zlabel{de-original-inhalt}\SourceLeaf{506}

\begin{center}
\textbf{INHALT.}\par
\medskip
\textbf{GAUSS WERKE BAND III.\quad ANALYSIS.}\par
\medskip
\rule{2em}{0.4pt}
\end{center}
\begingroup\small
\setlength{\tabcolsep}{0pt}
\setlength{\LTleft}{0pt}\setlength{\LTright}{0pt}

\endgroup
\begin{center}\rule{7em}{0.4pt}\end{center}

\clearpage\fancyhead[L]{}\pdfbookmark[0]{Druckvermerk}{de-original-colophon}\hypertarget{de-original-colophon}{}\zlabel{de-original-colophon}\SourceLeaf{509}

\vspace*{0.24\textheight}
\begin{center}
{\large GÖTTINGEN,}\par
\medskip
\textbf{GEDRUCKT IN DER DIETERICHSCHEN\\UNIVERSITÄTS-DRUCKEREI}\par
\smallskip
\textsc{W. Fr. Kaestner.}
\end{center}
\clearpage
\endgroup

\clearpage\begingroup\raggedright\small
\section*{Literaturverzeichnis}
\pdfbookmark[0]{Literaturverzeichnis}{de-editorial-references}\hypertarget{de-editorial-references}{}\zlabel{de-editorial-references}
\begin{description}
\item[{\normalfont [WIII]}] Carl Friedrich Gauss. \emph{Werke. Dritter Band}. Issued by the K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen. Dieterichsche Universit\"ats-Druckerei, W.~Fr.~Kaestner, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [DG1866]}] Carl Friedrich Gauss. \emph{Disquisitiones generales circa seriem infinitam \ldots\ Pars prior}. In \emph{Werke. Dritter Band}, pp.~123--162. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [MN1866]}] Carl Friedrich Gauss. \emph{Methodus nova integralium valores per approximationem inveniendi}. In \emph{Werke. Dritter Band}, pp.~163--196. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1866. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN235999628}.

\item[{\normalfont [M1889]}] Carl Friedrich Gauss. \emph{Carl Friedrich Gauss' Untersuchungen \"uber h\"ohere Arithmetik}. German translation and edition by H.~Maser. Julius Springer, Berlin, 1889. \nolinkurl{https://gdz.sub.uni-goettingen.de/id/PPN373456743}.

\item[{\normalfont [MH1902]}] Carl Friedrich Gauss. \emph{General Investigations of Curved Surfaces of 1827 and 1825}. Translated with notes and a bibliography by James Caddall Morehead and Adam Miller Hiltebeitel. Princeton University Library, Princeton, New Jersey, 1902. Project Gutenberg eBook~36856. \nolinkurl{https://www.gutenberg.org/ebooks/36856}.

\item[{\normalfont [TL1983]}] Carl Friedrich Gauss. \emph{Another new proof of the theorem that every integral rational algebraic function of one variable can be resolved into real factors of the first or second degree} (1815). English translation by Paul Taylor, corrected by Bernard Leak, December 1983. Online edition: August 2003; revision 8~June 2007. \nolinkurl{https://www.paultaylor.eu/misc/gauss.html}.

\item[{\normalfont [GA2025]}] Ulrich G\"ortz. \emph{Algebra, Wintersemester 2021/22}. Lecture notes, Universit\"at Duisburg-Essen, Fakult\"at f\"ur Mathematik, Essen. Version 20~February 2025. Section~3.1, \emph{Ringe, Ringhomomorphismen und Ideale}. \nolinkurl{https://math.ug/a-ws2122/sect0006.html}.

\item[{\normalfont [GL2025]}] Ulrich G\"ortz. \emph{Lineare Algebra~II, Sommersemester 2021}. Lecture notes, Universit\"at Duisburg-Essen, Fakult\"at f\"ur Mathematik, Essen. Version 21~February 2025. Section~18.4, \emph{Quotienten von Ringen nach Idealen}. \nolinkurl{https://math.ug/la2-ss21/sec-quotient-ring.html}.

\item[{\normalfont [M2016]}] Nikolay Moshchevitin. \emph{Eine Bemerkung \"uber positiv definite quadratische Formen und rationale Punkte}. arXiv:1510.06214v3 [math.NT], 9~January 2016. DOI: \nolinkurl{10.48550/arXiv.1510.06214}. \nolinkurl{https://arxiv.org/abs/1510.06214v3}.

\item[{\normalfont [CC0]}] Creative Commons. \emph{CC0~1.0 Universal}. Version~1.0, 2009. \nolinkurl{https://creativecommons.org/publicdomain/zero/1.0/}.

\item[{\normalfont [PDM]}] Creative Commons. \emph{Public Domain Mark~1.0 Universal}. Version~1.0, 2010. \nolinkurl{https://creativecommons.org/publicdomain/mark/1.0/}.

\item[{\normalfont [AR2026]}] R. A. Askey and R. Roy. \emph{Gamma Function}. Chapter 5 in \emph{NIST Digital Library of Mathematical Functions}, F. W. J. Olver, A. B. Olde Daalhuis, D. W. Lozier, B. I. Schneider, R. F. Boisvert, C. W. Clark, B. R. Miller, B. V. Saunders, H. S. Cohl and M. A. McClain (eds.). National Institute of Standards and Technology, Gaithersburg, Maryland. Release 1.2.8, 15 September 2026. \nolinkurl{https://dlmf.nist.gov/5}.

\item[{\normalfont [D1964]}] Philip J. Davis. \emph{Gamma Function and Related Functions}. In Milton Abramowitz and Irene A. Stegun (eds.), \emph{Handbook of Mathematical Functions with Formulas, Graphs, and Mathematical Tables}, Chapter 6, pp. 253--293. National Bureau of Standards Applied Mathematics Series 55. U.S. Government Printing Office, Washington, D.C., 1964. \nolinkurl{https://www.nist.gov/mathematics-statistics/handbook-mathematical-functions-abramowitz-and-stegun}.

\item[{\normalfont [AS1964]}] Milton Abramowitz and Irene A. Stegun (eds.). \emph{Handbook of Mathematical Functions with Formulas, Graphs, and Mathematical Tables}. National Bureau of Standards Applied Mathematics Series 55. U.S. Government Printing Office, Washington, D.C., 1964. \nolinkurl{https://www.nist.gov/mathematics-statistics/handbook-mathematical-functions-abramowitz-and-stegun}.

\item[{\normalfont [W1]}] Carl Friedrich Gauss. \emph{Werke. Erster Band}. Zweiter Abdruck. Herausgegeben von der K\"oniglichen Gesellschaft der Wissenschaften zu G\"ottingen. K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, G\"ottingen, 1870. \nolinkurl{https://archive.org/details/werkecarlf01gausrich}.
\end{description}\endgroup

\clearpage
\endgroup
\end{document}